\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage{iftex}
\usepackage[ngerman,french,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{pdflscape}
\usepackage{adjustbox}
\usepackage{diagbox}
\usepackage{mathrsfs}
\usepackage{graphicx}
\usepackage{newunicodechar}
\usepackage{needspace}
\usepackage{tikz}\usetikzlibrary{decorations.pathreplacing}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\makeatletter\g@addto@macro\UrlBreaks{\do\-}\makeatother
\input{glyphtounicode}\pdfgentounicode=1

\newunicodechar{§}{\S{}}
\newunicodechar{—}{---}
\newunicodechar{“}{``}
\newunicodechar{”}{''}
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Ernst Steinitz, Mathematical Papers, 1894–1928. AI-transcribed original texts and English AI translations},
pdfsubject={Eighteen papers in German with English translations. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Ernst Steinitz},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\PanelTarget}[1]{\pdfdest name {Steinitz-1894-1928-#1} fit\relax\zref@labelbyprops{#1}{abspage}}
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\makeatletter
\newcounter{PrintedNote}
\newcommand{\RecordNote}{\stepcounter{PrintedNote}\begingroup
 \edef\NoteKey{\Here-note-\number\inputlineno-\arabic{PrintedNote}}%
 \zref@labelbyprops{\NoteKey}{abspage}\endgroup}
\newcounter{PrintedMark}
\newcommand{\RecordCall}{\stepcounter{PrintedMark}\begingroup
 \edef\CallKey{\Here-call-\number\inputlineno-\arabic{PrintedMark}}%
 \zref@labelbyprops{\CallKey}{abspage}\endgroup}
\AtBeginDocument{%
 \pretocmd{\@makefntext}{\noindent\RecordNote}{}{}%
 \apptocmd{\@footnotemark}{\RecordCall}{}{}}
\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Steinitz-1894-1928-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}

\newcommand{\THead}{\noindent{\sffamily\footnotesize\bfseries\color{Ink}\makebox[.099\linewidth][l]{NO.}TITLE\hfill\makebox[.109\linewidth][r]{ORIGINAL}\makebox[.109\linewidth][r]{ENGLISH}}\par\vskip 6pt\Rule}
\newcommand{\TRow}[4]{\par\vfil
\noindent\hbox to\linewidth{\vtop{\hsize=.099\linewidth\raggedright\sffamily\color{Ochre}\bfseries #1\par\vskip 1pt{\normalfont\sffamily\footnotesize\color{Ink}#2\par}}%
\parbox[t]{.678\linewidth}{\raggedright\Go{de-#1}{\strut#3}\par\vskip 1pt\Go{en-#1}{\itshape\strut#4}}%
\hfill\makebox[.109\linewidth][r]{\sffamily\bfseries\Go{de-#1}{\PageFor{de-#1}}}\makebox[.109\linewidth][r]{\sffamily\bfseries\Go{en-#1}{\PageFor{en-#1}}}}\par\vfil\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{1–8}\qquad\Go{list-2}{9–16}\qquad\Go{list-3}{17–23}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newmarks\PaperMarks
\newcommand{\TopID}{\firstmarks\PaperMarks}
\newcommand{\OtherName}{English}
\newcommand{\HereName}{German}
\newcommand{\Here}{de}
\newcommand{\Other}{en}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}%
 \edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Ernst Steinitz}\quad\HereName\enspace\textcolor{Hairline}{/}\enspace\Current%
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad
 \Go{\Other-\Current}{\OtherName\enspace\(\rightarrow\)}}\kern4pt\Rule}\endgroup}
\makeatletter
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\vbox{\hbox to\textwidth{\sffamily\footnotesize\Go{cover}{\bfseries Ernst Steinitz}\quad\textcolor{Ink}{Editorial appendix}\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\PaperStart}[3]{%
 \par\addvspace{21pt plus 2pt minus 3pt}\Needspace{13\baselineskip}%
 \marks\PaperMarks{#1}\nobreak
 \Drop{\Here-#1}{1}{#1. #3}\nobreak
 \noindent\hbox to\linewidth{\sffamily\small\color{Ochre}\bfseries
 \ifnum\pdfstrcmp{\Here}{de}=0 ARBEIT\else PAPER\fi\enspace #1\quad\textcolor{Hairline}{/}\quad #2\hfil
 \normalfont\small\sffamily\Go{\Other-#1}{\OtherName\enspace\PageFor{\Other-#1}\enspace\(\rightarrow\)}}\par\nobreak
 \vskip 4pt\Rule\nobreak\ignorespaces}
\makeatletter
\newcommand{\PlacePrint}[5]{\csgappto{StzSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3}{#3}}}}}
\AddToHook{shipout/foreground}{\csname StzSide@\number\c@page\endcsname}
\newcommand{\NFolio}[2]{\AtKey{\Here-f-#1-#2}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\makeatother

\newcommand{\Example}[1]{\AtKey{\Here-example-#1}}
\usepackage{titlesec}
\titleformat{\section}{\normalfont\large\bfseries\color{Ink}\filcenter}{}{0pt}{}
\titlespacing*{\section}{0pt}{16pt plus 3pt minus 2pt}{8pt plus 1pt}
\titleformat{\subsection}{\normalfont\bfseries\color{Ink}\filcenter}{}{0pt}{}
\titlespacing*{\subsection}{0pt}{12pt plus 2pt minus 2pt}{6pt plus 1pt}
\titleformat{\paragraph}[runin]{\normalfont\bfseries\color{Ink}}{}{0pt}{}
\titlespacing*{\paragraph}{0pt}{10pt plus 2pt}{.7em}
\newcommand{\PaperTitle}[1]{\par\nobreak\vskip 16pt{\centering\LARGE\color{Ink}\interlinepenalty=10000 #1\par}\nobreak\vskip 7pt\nobreak}
\newcommand{\SourceLine}[1]{{\centering\sffamily\footnotesize\color{Sea}#1\par}\nobreak\vskip 5pt\nobreak}
\providecommand{\Alpha}{\mathrm{A}}\providecommand{\Beta}{\mathrm{B}}\providecommand{\Epsilon}{\mathrm{E}}\providecommand{\Kappa}{\mathrm{K}}\providecommand{\Rho}{\mathrm{P}}
\let\leq\leqq\let\le\leqq\let\geq\geqq\let\ge\geqq
\let\epsilon\varepsilon\let\phi\varphi\let\rho\varrho
\renewcommand{\pmod}[1]{\;(\mathrm{mod.}\;#1)}
\newcommand{\Cf}{\ensuremath{\mathrm{Cf.}}}\newcommand{\Cff}{\ensuremath{\mathrm{Cff.}}}\newcommand{\BCf}{\ensuremath{\overline{\mathrm{Cf.}}}}
\newcommand{\Col}[3]{\begin{smallmatrix}#1\\#2\\#3\end{smallmatrix}}
\newcommand{\BR}[2]{\left.\begin{smallmatrix}#1\\#2\end{smallmatrix}\right\}}
\newcommand{\BL}[2]{\left\{\begin{smallmatrix}#1\\#2\end{smallmatrix}\right.}
\newcommand{\Sperr}[1]{\textls[150]{#1}}
\newcommand{\Zwei}{\raisebox{-1.25ex}[0pt][0pt]{\(\left\{\vphantom{\begin{matrix}X\\X\end{matrix}}\right.\)}}
\newcommand{\worksection}[1]{\section*{§ #1.}}
\newcommand{\Li}[2]{\par\noindent\hangindent=2.6em\hangafter=1\makebox[2.6em][l]{#1}\ignorespaces#2\par}
\newcommand{\STZtoc}[2]{\par\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\bfseries #1.}#2\par}
\newcommand{\Fn}[2]{\begingroup\renewcommand{\thefootnote}{#1}\footnote{#2}\addtocounter{footnote}{-1}\endgroup}
\newcommand{\SicMark}[1]{\hyperlink{sic-#1}{\textcolor{Ochre}{\raisebox{.75ex}{\scalebox{.62}{\(\circ\)}}}}}
\DeclareRobustCommand{\Sic}[1]{\ifmmode\mathclose{}\hbox{\SicMark{#1}}\else\SicMark{#1}\fi}
\makeatletter
\def\Fig@no#1-#2\relax{#2}\def\Fig@pap#1-#2\relax{#1}
\newcommand{\FigWord}[1]{\ifnum\Fig@pap#1\relax>16 \ifnum\Fig@pap#1\relax>18 Fig.\else\iflanguage{ngerman}{Figur}{Figure}\fi\else Fig.\fi}
\newcommand{\Fig}[2][]{\begin{tabular}[b]{@{}c@{}}\@nameuse{Fig@#2}\\[6pt]{\small\FigWord{#2}~\Fig@no#2\relax.#1}\end{tabular}}
\newcommand{\FigPlain}[1]{\@nameuse{Fig@#1}}
\makeatother
\newcommand{\FigText}[2]{\iflanguage{ngerman}{#1}{#2}}
\tikzset{stz/.style={line cap=round,line join=round,line width=.55pt,every node/.style={inner sep=1.2pt,font=\small}},
  strong/.style={line width=.9pt},fine/.style={line width=.35pt},broken/.style={dash pattern=on 3.2pt off 2.2pt},
  dots/.style={line width=.75pt,dash pattern=on 0pt off 2.3pt},dashdot/.style={dash pattern=on 5pt off 1.8pt on .8pt off 1.8pt}}
\allowdisplaybreaks

\makeatletter
\newcommand{\MidHead}[1]{\par\if@nobreak\else\addvspace{12pt plus 2pt minus 2pt}\needspace{5\baselineskip}\fi{\centering\bfseries #1\par}\nobreak\vskip 7pt plus 1pt minus 1pt\nobreak\@afterindenttrue\@afterheading}
\makeatother

\newcommand{\TocR}[3]{\par{\parindent=0pt\leftskip=4.4em\rightskip=3.4em plus 3em\parfillskip=-3.4em\relax\leavevmode\hskip-3em\makebox[3em][l]{#1}#2\nobreak\hfill\makebox[2.4em][r]{#3}\par}}
\newcommand{\TocH}[1]{\par\addvspace{3pt}{\parindent=0pt\leftskip=0pt #1\par}\nobreak}
\input{figures}

\begin{document}
\Drop{cover}{0}{Ernst Steinitz}
\noindent\Series{BILINGUAL READING EDITION}\hfill{\sffamily\small\color{Sea}1894\enspace–\enspace1928}\par
\vspace*{15mm}
\noindent{\LARGE\color{Ink}Ernst Steinitz}\par
\vskip 6mm
\noindent{\fontsize{31}{36}\selectfont\color{Ink}Mathematical Papers\par}
\vskip 5mm
\noindent{\Large\color{Ink}1894–1928}\par
\vskip 7mm\Rule\vskip 6mm
\noindent{\large Twenty-three papers on configurations, modules and linear congruences, the algebraic theory of fields, conditionally convergent series, attraction, convex bodies, polygons and polyhedra.\par}
\vskip 12mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 12pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{21}{25}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 12pt\Rule}
\noindent\Series{READ THE TEXTS}\par\vskip 7pt\Rule
\ReadingChoice{de-1}{AI-transcribed original texts}{German}
\ReadingChoice{en-1}{English translations}{AI translations of the twenty-three papers}
\endgroup
\vskip 11mm
\noindent\begin{minipage}[t]{.49\linewidth}
\Series{CONTENTS}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Papers 1–8}\par\smallskip
\Go{list-2}{Papers 9–16}\par\smallskip
\Go{list-3}{Papers 17–23}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{German–English glossary}\par\smallskip
\Go{symbols}{Notation in the papers}\par\smallskip
\Go{misprints}{Misprints of the prints}\par\smallskip
\Go{edition}{Texts, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small Papers 1–18 stand in the order of publication. Papers 19–23 were added later and follow in the same order. Select either title or page number in the contents to open the corresponding text.\par
\end{minipage}
\vskip 6mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Papers 1–8}
\Banner{CONTENTS\quad / \quad 1}{Papers 1–8}
\THead
\TRow{1}{1894}{Über die Construction der Configurationen \(n_3\)}{On the Construction of the Configurations \(n_3\)}
\TRow{2}{1897}{Über die Unmöglichkeit, gewisse Configurationen \(n_3\) in einem geschlossenen Zuge zu durchlaufen}{On the Impossibility of Traversing Certain Configurations \(n_3\) in a Closed Path}
\TRow{3}{1899}{Zur Theorie der Moduln}{On the Theory of Modules}
\TRow{4}{1899}{Stetigkeit und Differentialquotient}{Continuity and the Differential Quotient}
\TRow{5}{1901}{Zur Theorie der Abel'schen Gruppen}{On the Theory of Abelian Groups}
\TRow{6}{1901}{Die Geraden der Reyeschen Konfiguration}{The Lines of the Reye Configuration}
\TRow{7}{1905}{Über ein merkwürdiges Polyeder von einseitiger Gesamtfläche}{On a Remarkable Polyhedron with One-Sided Total Surface}
\TRow{8}{1906}{Über die Eulerschen Polyederrelationen}{On the Eulerian Polyhedron Relations}
\ContentsFoot\clearpage
\Drop{list-2}{0}{Papers 9–16}
\Banner{CONTENTS\quad / \quad 2}{Papers 9–16}
\THead
\TRow{9}{1908}{Beiträge zur Analysis situs}{Contributions to Analysis Situs}
\TRow{10}{1910}{Algebraische Theorie der Körper}{Algebraic Theory of Fields}
\TRow{11}{1912}{Rechteckige Systeme und Moduln in algebraischen Zahlkörpern. I}{Rectangular Systems and Modules in Algebraic Number Fields. I}
\TRow{12}{1912}{Rechteckige Systeme und Moduln in algebraischen Zahlkörpern. II}{Rectangular Systems and Modules in Algebraic Number Fields. II}
\TRow{13}{1913}{Bedingt konvergente Reihen und konvexe Systeme I}{Conditionally Convergent Series and Convex Systems I}
\TRow{14}{1914}{Bedingt konvergente Reihen und konvexe Systeme II}{Conditionally Convergent Series and Convex Systems II}
\TRow{15}{1916}{Bedingt konvergente Reihen und konvexe Systeme III}{Conditionally Convergent Series and Convex Systems III}
\TRow{16}{1922}{III A B 12. Polyeder und Raumeinteilungen}{III A B 12. Polyhedra and Divisions of Space}
\ContentsFoot\clearpage
\Drop{list-3}{0}{Papers 17–23}
\Banner{CONTENTS\quad / \quad 3}{Papers 17–23}
\THead
\TRow{17}{1927}{Über isoperimetrische Probleme bei konvexen Polyedern I}{On Isoperimetric Problems for Convex Polyhedra I}
\TRow{18}{1928}{Über isoperimetrische Probleme bei konvexen Polyedern II}{On Isoperimetric Problems for Convex Polyhedra II}
\TRow{19}{1897}{Homogene lineare Congruenzen}{Homogeneous Linear Congruences}
\TRow{20}{1903}{Über die linearen Transformationen, welche eine Determinante in sich überführen}{On the Linear Transformations That Carry a Determinant into Itself}
\TRow{21}{1905}{Über die Anziehung hyperboloidischer Schalen}{On the Attraction of Hyperboloidal Shells}
\TRow{22}{1910}{III A B 5a. Konfigurationen der projektiven Geometrie}{III A B 5a. Configurations of Projective Geometry}
\TRow{23}{1923}{Über die Maximalzahl der Doppelpunkte bei ebenen Polygonen von gerader Seitenzahl}{On the Maximal Number of Double Points in Plane Polygons with an Even Number of Sides}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\renewcommand{\Here}{de}\renewcommand{\Other}{en}\renewcommand{\HereName}{German}\renewcommand{\OtherName}{English}
\bookmark[dest=Steinitz-1894-1928-de-1,level=0]{AI-transcribed original texts}
\setcounter{footnote}{0}\selectlanguage{ngerman}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{1}{1894}{\texorpdfstring{Über die Construction der Configurationen \(n_3\)}{Über die Construction der Configurationen n₃}}
\PaperTitle{Über die Construction der Configurationen \(n_3\).}\SourceLine{Inaugural-Dissertation, Breslau 1894}

\begin{center} Inaugural-Dissertation\\ zur Erlangung der Doctorwürde\\ von der\\ hohen philosophischen Fakultät der Kgl. Universität Breslau\\ genehmigt\\ nebst den beigefügten Thesen\\ öffentlich zu verteidigen\\ am Sonnabend, den 17. März 1894\\ im Musiksaale der Universität\\ von\\ Ernst Steinitz\\ aus Breslau.\\ Opponenten:\\ Herr Hans Räck, cand. phil.\\ Herr Reinhold Pyrkosch, stud. phil.\\ Breslau, 1894.\\ Druck von Dr. R. Galle, Schuhbrücke No. 42. \end{center}

\begin{center} Seinem hochverehrten Lehrer\\[0.5em] {\Large Herrn Prof. Dr. Rosanes}\\[0.6em] gewidmet \end{center}

\begin{flushright} vom Verfasser. \end{flushright}

\NFolio{1}{5}Die Construktion der Configurationen \(n_3\) ist bisher nur für spezielle Fälle eingehend behandelt worden. Dass dieselbe im allgemeinen auf ein Problem zweiten Grades führt, also etwa auf die Aufgabe, die Doppelelemente zweier incidenter Punktreihen zu ermitteln, wurde von Martinetti erkannt, welcher auch eine Andeutung über den hierzu führenden Weg gegeben hat.\footnote{Martinetti. „Sulle configurazione\Sic{1-1} piane \(\mu_3\)“. Abschn. 3. Annali di matematica pura ed applicata. Ser. II. Bd. 15.} Dieser Gegenstand ist indessen interessant genug, um eine ausführlichere Behandlung zu verdienen. Im Folgenden soll eine solche gegeben werden.

Es sollen sich hieran Methoden zur linearen Herstellung der Cff.~\(n_3\) anschliessen. Schroeter\footnote{Schroeter. „Über lineare Construktionen zur Herstellung der \Example{12}Configurationen \(n_3\)“ und „Über die Bildungsweise und geometrische Construktion der Configurationen \(10_3\)“. Nachrichten der Königl. Gesellschaft der Wissenschaften zu Göttingen. 1888 und 1889.} hat zuerst für eine spezielle Klasse von Cff. ein derartiges Verfahren angegeben, welches auch bei vielen anderen Cff. angewendet werden kann. Wir werden sehen, dass bei den meisten Cff.~\(n_3\) eine lineare Construktion möglich ist. Die Construktionsmethoden, welche wir angeben werden, sind zwar nicht immer durchführbar, versagen aber nur in wenigen Fällen ihren Dienst.

\paragraph{\S 1.} Definition: Eine ebene Configuration \(n_3\) (Cf.~\(n_3\)) ist ein ebenes geometrisches Gebilde, bestehend aus \(n\) Geraden und \(n\) Punkten, welche eine solche Lage zu einander haben, \NFolio{1}{6}dass jede Gerade 3 Punkte enthält und durch jeden Punkt 3 Gerade hindurchgehen.

Wir bezeichnen die Punkte der Cf. mit \(n\) Zeichen z. B. den Ziffern \(1,2,\ldots,n\) und schreiben diese Ziffern in \(n\) Colonnen, deren jede eine Gerade der Cf. darstellen soll, indem sie die drei Ziffern enthält, welche die auf der Geraden liegenden Punkte bezeichnen. Auf diese Weise gelangen wir zu einer schematischen Darstellung der Cf. Jede Cf. lässt sich in mannigfacher Weise bezeichnen. Abgesehen davon, dass es gleichgiltig ist, wie wir die Colonnen des Schemas und wie wir die Elemente (Ziffern) innerhalb jeder einzelnen Colonne anordnen, ist auch die Reihenfolge, in welcher wir die Punkte der Cf. mit den Ziffern \(1,2,\ldots,n\) bezeichnen, willkürlich; wir werden daher zwei Cff. als gleich betrachten, wenn das Schema der einen durch eine Substitution der Zeichen \(1,2,\ldots,n\) in das der andern übergeht.

Aus der Definition der Cff.~\(n_3\) ergeben sich für ihre Bezeichnung folgende Eigenschaften:
\Li{1.}{Jede Colonne enthält 3 Elemente.}
\Li{2.}{Jedes Element kommt in 3 Colonnen vor.}
\Li{3.}{Eine Colonne darf nicht ein und dasselbe Element mehrfach enthalten.}
\Li{4.}{Zwei Colonnen dürfen nicht in mehr als einem Element übereinstimmen.}

Jede Gruppierung von \(n\) Elementen in \(n\) Colonnen, welche diese vier Eigenschaften besitzt, wollen wir als Schema einer Cf.~\(n_3\) oder, wenn ein Missverständnis ausgeschlossen ist, kurzweg als eine Cf.~\(n_3\), die Elemente auch als Cf.-Punkte, die Colonnen als Cf.-Geraden bezeichnen, auch wenn das Schema seine Entstehung einer geometrischen Cf. nicht verdankt. Wir wollen jetzt umgekehrt, von irgend einem solchen Schema ausgehend, untersuchen, wie sich geometrische Cff. herstellen lassen, welche dem gegebenen Schema entsprechen.

\paragraph{\S 2.} Zu einer für alle Cff.~\(n_3\) gültigen Construktion verhilft uns eine Eigenschaft, welche nicht nur diesen, sondern \NFolio{1}{7}allen Cff.~\(n_\mu\)\footnote{Unter einer Cf.~\(n_\mu\) verstehen wir hier eine Gruppierung von \(n\) Elementen in \(n\) Colonnen, bei welcher jede Colonne (Gerade) \(\mu\) Elemente (Punkte) enthält, jedes Element in \(\mu\) Colonnen vorkommt, und welche auch der dritten und vierten der für die Cff.~\(n_3\) aufgestellten Bedingungen genügt.} zukommt; wir wollen daher das Vorhandensein dieser Eigenschaft allgemein für die Cff.~\(n_\mu\) nachweisen.

Lehrsatz: In dem Schema einer jeden Cf.~\(n_\mu\) lassen sich die Elemente innerhalb der Colonnen in der Weise anordnen, dass jede Horizontalreihe\footnote{Wir stellen uns vor, dass die Colonnen der Cf. in der Weise neben einander geschrieben sind, dass neben dem \(k\)ten Element einer beliebigen Colonne das \(k\)te der nächstfolgenden zu stehen kommt.} jedes der Elemente \(1,2,\ldots,n\) einmal (und also auch nur einmal) enthält.

Um diesen Satz zu beweisen, zeigen wir zunächst, dass man die Punkte und Geraden der Cf. in der Weise einander zuordnen kann, dass je ein Punkt und eine durch diesen gehende Gerade einander entsprechen. Wir wollen annehmen, dass wir mit einer Anzahl von Punkten und Geraden eine solche Zuordnung bereits vorgenommen hätten, wir wollen den Complex dieses\Sic{1-2} Geraden mit \(A\), den der Punkte mit \(\mathfrak A\), ferner den Complex der übrigen Geraden mit \(B\), den der übrigen Punkte mit \(\mathfrak B\) bezeichnen. Es entspricht dann jedem Punkte von \(\mathfrak A\) eine durch ihn gehende Gerade von \(A\), und unsere Aufgabe wird offenbar darin bestehen, den Complex \(A\) so zu erweitern, dass er alle Geraden der Cf. umfasst. Dann wird der Complex \(\mathfrak A\) alle Punkte der Cf. enthalten, und die Complexe \(B\) und \(\mathfrak B\) werden verschwinden.

Wenn eine Gerade \(b\) von \(B\) einen Punkt \(\mathfrak b\) von \(\mathfrak B\) enthält, so können wir \(b\) und \(\mathfrak b\) einander zuordnen. Dadurch tritt der Punkt \(\mathfrak b\) aus \(\mathfrak B\) nach \(\mathfrak A\) und die Gerade \(b\) aus \(B\) nach \(A\) über. Dieses Verfahren ist nicht anwendbar, wenn alle Geraden von \(B\) nur Punkte von \(\mathfrak A\) enthalten.

Wir bezeichnen in diesem Falle alle Punkte von \(\mathfrak A\), welche auf einer Geraden von \(B\) enthalten sind, mit \(\mathfrak a_0\) \NFolio{1}{8}(und, wenn eine Unterscheidung notwendig ist, hinzugefügtem zweiten Index), die zugehörigen Geraden, — welche alle in \(A\) enthalten sein müssen, — mit \(a_0\), die auf diesen Geraden enthaltenen Punkte des Complexes \(\mathfrak A\), welche unter den Punkten \(\mathfrak a_0\) nicht vorkommen, mit \(\mathfrak a_1\), die zugehörigen Geraden mit \(a_1\), die in diesen Geraden enthaltenen Punkte von \(\mathfrak A\), welche unter den Punkten \(\mathfrak a_0\) und \(\mathfrak a_1\) sich nicht befinden, mit \(\mathfrak a_2\), die zugehörigen Geraden mit \(a_2\), u. s. f. Da \(n\) eine endliche Zahl ist, so müssen wir auf diese Weise schliesslich zu Punkten \(\mathfrak a_k\) gelangen, deren zugehörige Geraden \(a_k\) nur solche Punkte von \(\mathfrak A\) enthalten, welche sämtlich unter den Punkten \(\mathfrak a_0,\mathfrak a_1,\ldots,\mathfrak a_k\) bereits vorkommen. Wir teilen nun den Complex \(\mathfrak A\) in zwei Complexe \(\mathfrak A^0\) und \(\mathfrak A'\), deren erster alle Punkte \(\mathfrak a_0,\ldots,\mathfrak a_k\) enthält, während der andere aus den übrigen Punkten von \(\mathfrak A\) sich zusammensetzt. Werden die den Punkten von \(\mathfrak A^0\) zugehörigen Geraden einem Complex \(A^0\), die den Punkten von \(\mathfrak A'\) zugehörigen Geraden einem Complex \(A'\) zugewiesen, so bilden \(A^0\) und \(A'\) zusammen den Complex \(A\).

Nehmen wir an, dass eine Gerade des Complexes \(A^0\) z. B. \(a'_i\) \((i\leq k)\) einen Punkt des Complexes \(\mathfrak B\) z. B. \(\mathfrak b'\) enthielte. Ist \(\mathfrak a'_i\) der zu \(a'_i\) gehörige Punkt, so ist derselbe wenigstens in einer der Geraden \(a_{i-1}\) enthalten. Es sei \(a'_{i-1}\) eine solche Gerade, \(\mathfrak a'_{i-1}\) der zu ihr gehörige Punkt. Dann ist \(\mathfrak a'_{i-1}\) wenigstens in einer der Geraden \(a_{i-2}\) enthalten; es sei \(a'_{i-2}\) eine solche Gerade. In dieser Weise fortfahrend, gelangen wir zu einer Reihe von Punkten und Geraden
\[ \mathfrak b'\ a'_i\ \mathfrak a'_i\ a'_{i-1}\ \mathfrak a'_{i-1}\ \cdots\ a'_1\ \mathfrak a'_1\ a'_0\ \mathfrak a'_0\ b', \]
deren letzte \(b'\) eine der Geraden des Complexes \(B\) ist, welche den Punkt \(\mathfrak a'_0\) enthält. Diese Reihe hat folgende Eigenschaften. Jeder Punkt — mit Ausnahme von \(\mathfrak b'\) — ist der vorhergehenden Geraden zugeordnet und liegt auf dieser Geraden. Jeder Punkt liegt aber auch auf der folgenden Geraden. Wir können daher die Zuordnung in der Weise ändern, dass wir jedem Punkte die folgende Gerade entsprechen lassen. Hierbei bleiben die Punkte, welche vorher \NFolio{1}{9}dem Complex \(\mathfrak A\) angehörten, demselben erhalten, ebenso bleiben im Complex \(A\) alle die Geraden, welche vorher darin waren. Ferner aber tritt nun der Punkt \(\mathfrak b'\), dem jetzt die Gerade \(a'_i\) zugeordnet ist, aus \(\mathfrak B\) nach \(\mathfrak A\), und die Gerade \(b'\), welcher der Punkt \(\mathfrak a'_0\) zugehört, aus \(B\) nach \(A\) über.

Es ist jetzt nur noch der Fall zu untersuchen, dass keine Gerade des Complexes \(A^0\) einen Punkt des Complexes \(\mathfrak B\) enthält. Es können dann die Punkte des Complexes \(\mathfrak B\), da sie auch in keiner Geraden von \(B\) enthalten sind, nur in den Geraden des Complexes \(A'\) auftreten. Dies ist aber ebenfalls unmöglich. Die Punkte des Complexes \(\mathfrak A'\) nämlich, kommen, wie aus ihrer Definition unmittelbar hervorgeht, weder auf den Geraden von \(B\) noch auf denen von \(A^0\) vor, sind also auf die Geraden von \(A'\) allein angewiesen. Da nun \(\mathfrak A'\) ebenso viele Punkte enthält als \(A'\) Geraden, jeder Punkt aber in der Cf. \(\mu\) mal vorkommt und jede Gerade \(\mu\) Punkte enthält, so folgt, dass die Geraden von \(A'\) überhaupt nur die Punkte von \(\mathfrak A'\) enthalten. Mithin ist der Complex \(\mathfrak B\) und ebenso der Complex \(B\) überhaupt nicht mehr vorhanden, die gewünschte Zuordnung der Geraden und Punkte ist also bereits erreicht.

Wir wollen nun in jeder der Colonnen, welche die Geraden der Cf. bezeichnen, dasjenige Element an die erste Stelle setzen, welches den der Geraden zugehörigen Punkt bezeichnet. Dann wird die erste Horizontalreihe des Cf.-Schemas jedes Element einmal enthalten. Das Schema, welches nach Entfernung dieser Reihe zurückbleibt, bezeichnet offenbar eine Cf.~\(n_{\mu-1}\), für welche der allgemein für Cff.~\(n_\mu\) bewiesene Satz ebenfalls gelten muss. Wir können daher innerhalb der Colonnen des Schemas eine derartige Anordnung der Elemente treffen, dass die erste Horizontalreihe desselben — die zweite des ursprünglichen — jedes Element einmal enthält. Man ersieht sofort, dass man die Elemente der noch übrigen Horizontalreihen, welche stets eine Cf. bilden, so anordnen kann, dass auch jede dieser \NFolio{1}{10}Reihen jedes Element einmal enthält. Hiermit ist der oben ausgesprochene Satz vollständig bewiesen.

Wir wollen die oben angegebene Methode anwenden auf die
\[ \text{Cf.}\ 20_3\quad \begin{array}{rrrrrrrrrrrrrrrrrrrr} 1&1&1&2&2&2&3&3&4&4&5&5&6&6&6&8&9&11&11&12\\ 3&4&8&9&11&15&5&15&7&12&7&10&7&8&14&12&17&15&16&13\\ 10&9&17&16&14&18&13&19&13&16&14&18&20&10&19&19&20&20&17&18 \end{array} \]
Ordnen wir den Geraden
\[ \begin{array}{rrrrrrrrrrrrrrr} 1&2&2&3&3&4&4&5&5&6&6&6&9&11&12\\ 8&9&15&5&15&7&12&7&10&7&8&14&17&15&13\\ 17&16&18&13&19&13&16&14&18&20&10&19&20&20&18 \end{array} \]
dieser Cf. bez. die Punkte
\[ \begin{array}{rrrrrrrrrrrrrrr} 1&9&2&3&19&4&16&5&10&7&8&14&17&11&12 \end{array} \]
zu, so bilden diese Geraden den Complex \(A\), die zugehörigen Punkte den Complex \(\mathfrak A\). Der Complex \(B\) besteht aus den Geraden
\[ \begin{array}{rrrrr} 1&1&2&8&11\\ 3&4&11&12&16\\ 10&9&14&19&17, \end{array} \]
der Complex \(\mathfrak B\) aus den Punkten
\[ 6\quad 13\quad 15\quad 18\quad 20. \]
Alle auf den Geraden von \(B\) gelegenen Punkte gehören zu \(\mathfrak A\), es sind dies die Punkte \(\mathfrak a_0\). Unter den Punkten \(\mathfrak a_1\) sind jetzt die Punkte 5 und 7 zu verstehen.

Die zu \(\mathfrak B\) gehörigen Punkte
\[ 13\quad 18\quad 15\quad 6 \]
liegen bez. auf den mit \(a_0\) zu bezeichnenden Geraden
\[ \begin{array}{rrrr} 4&2&11&6\\ 7&5\Sic{1-3}&15&8\\ 13&18&20&10. \end{array} \]
Ordnen wir sie denselben zu und lassen dafür den Punkten
\[ 4\quad 2\quad 11\quad 8 \]
die Geraden
\[ \begin{array}{rrrr} 1&2&11&8\\ 4&11&16&12\\ 9&14&17&19 \end{array} \]
\NFolio{1}{11}entsprechen, so enthält \(B\) nur noch die Gerade \(\Col{1}{3}{10}\), \(\mathfrak B\) nur noch den Punkt 20. Es sind ferner zu bezeichnen mit
\[ \begin{array}{lll} \mathfrak a_0&\text{die Punkte}&1\quad 3\quad 10\quad\text{mit}\\ \mathfrak a_1&\text{die Punkte}&5\quad 8\quad 13\quad 17\quad 18\quad\text{mit}\\ \mathfrak a_2&\text{die Punkte}&2\quad 4\quad 7\quad 9\quad 12\quad 14\quad 15\quad 19\quad\text{mit}\\ \mathfrak a_3&\text{die Punkte}&6\quad 11\quad 16. \end{array} \]

\[ \begin{array}{l} \text{Punkt 20 liegt auf der zum Punkt 17 gehörigen Geraden}\ \Col{9}{17}{20}\\[1.6em] \text{Punkt 17 liegt auf der zum Punkt 1 gehörigen Geraden}\ \Col{1}{8}{17}\\[1.6em] \text{Punkt 1 liegt auf der zu }B\text{ gehörigen Geraden}\ \Col{1}{3}{10} \end{array} \]
Ordnen wir nun den Punkten
\[ 20\quad 17\quad 1 \]
die Geraden
\[ \begin{array}{rrr} 9&1&1\\ 17&8&3\\ 20&17&10 \end{array} \]
zu, so ist die gewünschte Zuordnung vollständig durchgeführt.

Setzen wir nun an die erste Stelle in einer jeden Colonne dasjenige Element, welches den der betreffenden Geraden zugeordneten Punkt bezeichnet, und lassen dann die erste Horizontalreihe des Schemas fort, so ergeben sich 3 Polygone:
\[ 1\;\;9\;\;17\;\;16\;\;2\;\;15\;\;3\;\;10\;\;8;\quad 4\;\;7\;\;14\;\;11\;\;20\;\;6\;\;19\;\;12;\quad 5\;\;13\;\;18, \]
welche die Cf. zusammensetzen.

Aus dieser Zerlegung der Cf. lassen sich leicht weitere Zerlegungen ableiten. Ordnen wir nämlich auch die zweite nnd\Sic{1-4} dritte Horizontalreihe so an, dass jede alle Elemente enthält — und dies ist, wenn man solche Anordnungen als \NFolio{1}{12}gleich betrachtet, welche in einander durch Vertauschung von Colonnen und Horizontalreihen übergeführt werden können, auf vierfache Weise möglich —, so ergeben sich nach Weglassung der zweiten oder dritten Horizontalreihe neue Darstellungen der Cf. als Cyklus von Polygonen. Die vier wesentlich verschiedenen möglichen Anordnungen sind
\[ \begin{array}{rrrrrrrrrrrrrrrrrrrr} \multicolumn{20}{c}{\text{I.}}\\ 4&20&11&9&18&19&1&6&17&13&5&2&15&7&14&8&16&3&12&10\\ 1&9&17&16&2&15&3&10&8&4&7&14&11&20&6&19&12&5&13&18\\ 9&17&16&2&15&3&10&8&1&7&14&11&20&6&19&12&4&13&18&5\\[0.7em] \multicolumn{20}{c}{\text{II.}}\\ 4&20&11&9&18&19&1&6&17&16&8&14&7&15&2&5&13&3&12&10\\ 1&9&17&16&2&15&3&10&8&4&12&19&6&20&11&14&7&5&13&18\\ 9&17&16&2&15&3&10&8&1&12&19&6&20&11&14&7&4&13&18&5\\[0.7em] \multicolumn{20}{c}{\text{III.}}\\ 4&20&11&9&18&19&1&6&17&16&8&14&7&15&2&5&13&10&12&3\\ 1&9&17&16&2&15&3&10&8&4&12&19&6&20&11&14&7&5&18&13\\ 9&17&16&2&15&3&10&8&1&12&19&6&20&11&14&7&4&18&13&5\\[0.7em] \multicolumn{20}{c}{\text{IV.}}\\ 4&20&11&9&18&19&1&6&17&13&5&2&15&7&14&8&16&10&12&3\\ 1&9&17&16&2&15&3&10&8&4&7&14&11&20&6&19&12&5&18&13\\ 9&17&16&2&15&3&10&8&1&7&14&11&20&6&19&12&4&18&13&5 \end{array} \]

Lassen wir in diesen Schemen der Reihe nach einmal die zweite, dann die dritte Horizontalreihe fort, so erhalten wir folgende 8 neue Zerlegungen der Cf. in Polygone:
\[ \begin{array}{rl} 1)&1\;\;10\;\;5\;\;14\;\;19\;\;3\;\;13\;\;7\;\;6\;\;8\;\;12\;\;18\;\;15\;\;20\;\;17;\quad 2\;\;11\;\;16\;\;4\;\;9.\\ 2)&1\;\;3\;\;5\;\;7\;\;20\;\;9\;\;16\;\;12\;\;13\;\;4;\quad 2\;\;14\;\;6\;\;10\;\;18;\quad 8\;\;19\;\;5\Sic{1-5}\;\;11\;\;17.\\ 3)&1\;\;10\;\;5\;\;7\;\;20\;\;17;\quad 2\;\;14\;\;6\;\;8\;\;19\;\;3\;\;13\;\;4\;\;9;\quad 11\;\;16\;\;12\;\;18\;\;15.\\ 4)&1\;\;3\;\;5\;\;14\;\;19\;\;15\;\;20\;\;9\;\;16\;\;4;\quad 2\;\;11\;\;17\;\;8\;\;12\;\;13\;\;7\;\;6\;\;10\;\;18.\\ 5)&1\;\;10\;\;18\;\;15\;\;11\;\;16\;\;12\;\;13\;\;4\;\;9\;\;2\;\;14\;\;6\;\;8\;\;19\;\;3\;\;5\;\;7\;\;20\;\;17.\\ 6)&1\;\;3\;\;13\;\;7\;\;6\;\;10\;\;5\;\;14\;\;19\;\;15\;\;20\;\;9\;\;16\;\;4;\quad 2\;\;11\;\;17\;\;8\;\;12\;\;18.\\ 7)&1\;\;10\;\;18\;\;15\;\;20\;\;17;\quad 2\;\;11\;\;16\;\;4\;\;9;\quad 3\;\;5\;\;14\;\;19;\quad 6\Sic{1-6}\;\;12\;\;13\;\;7.\\ 8)&1\;\;3\;\;13\;\;4;\quad 2\;\;14\;\;6\;\;10\;\;5\;\;7\;\;20\;\;9\;\;16\;\;12\;\;18;\quad 8\;\;19\;\;15\;\;11\;\;17. \end{array} \]

Aus diesen können in derselben Weise noch weitere abgeleitet werden.

\paragraph{\S 3.} \NFolio{1}{13}Der soeben geführte Beweis ist allgemein gültig und umschliesst auch den Fall, dass die Cf.~\(n_\mu\) in mehrere Cff. zerfällt. Der letztere Fall tritt z. B. stets dann ein, wenn der Complex \(A'\) verschwindet.

Lassen wir aus der Cf.~\(n_\mu\) \(\nu\) Horizontalreihen fort, so bleibt eine Cf.~\(n_{\mu-\nu}\) zurück, welche natürlich auch zerfallen kann. Für \(\nu=\mu-2\) erhalten wir ein Polygon oder einen Cyklus von Polygonen, von denen jede Seite noch \(\mu-2\) weitere Punkte der Cf. enthält, während durch jede Ecke noch \(\mu-2\) Geraden hindurchgehen. Wir ersehen hieraus, dass sich jede Cf.~\(n_\mu\) in mehreren geschlossenen Zügen derartig durchlaufen lässt, dass jede Gerade als Seite und jeder Punkt als Eckpunkt einmal vorkommt.

Wenn die gegebene Cf.~\(n_\mu\) zerfällt, so muss auch jede in ihr enthaltene Cf.~\(n_\nu\) \((\nu<\mu)\) zerfallen. Wir können diesen Satz aber nicht umkehren. Eine Cf.~\(n_\mu\) kann vollkommen geschlossen sein, so dass man also von jedem ihrer Punkte zu jedem andern, auf Cf.-Geraden fortschreitend, gelangen kann, und doch kann der Fall eintreten, dass jede in ihr enthaltene Cf.~\(n_{\mu-1}\) zerfällt. Solche Fälle treten auch schon bei den Cff.~\(n_3\) auf. Es lässt sich also nicht jede geschlossene Cf.~\(n_3\) in einem geschlossenen Zuge durchlaufen, man kann vielmehr für jede beliebige Zahl \(k\) Cff.~\(n_3\) bilden, die nicht zerfallen, und welche man doch nicht in weniger als in \(k\) Zügen durchlaufen kann.

\paragraph{\S 4.} Für die folgenden Untersuchungen, in denen wir uns nur noch mit den Cff.~\(n_3\) beschäftigen, sei vorausgesetzt, dass dieselben nicht zerfallen.

Sind in dem Schema einer Cf.~\(n_3\) die Elemente in der Weise angeordnet, dass jede Horizontalreihe jedes Element enthält, so bleibt diese Eigenschaft erhalten, wenn wir die Horizontalreihen vertauschen; auch bezeichnet nach dieser Vertauschung das Schema dieselbe Cf. wie vorher. Wir setzen nun eine beliebig gewählte Horizontalreihe an die erste Stelle, die beiden anderen bezeichnen eine Anzahl von Polygonen. Um dies noch deutlicher hervortreten zu lassen, nehmen wir, indem wir die Reihenfolge der Elemente innerhalb \NFolio{1}{14}der Colonnen beibehalten, folgende Anordnung der Colonnen vor: Wir wählen als erste Colonne eine beliebige und bestimmen die folgenden in der Weise, dass jedes zweite Element einer Colonne mit dem dritten der vorhergehenden identisch ist. Dies Verfahren lässt sich solange fortsetzen, bis wir zu einer Colonne gelangen, deren drittes Element mit dem zweiten der zuerst gewählten identisch ist. Wir bezeichnen die Gesamtheit der auf diese Weise erhaltenen Colonnen oder Geraden als einen Complex der Cf. Umfasst der Complex noch nicht alle Colonnen der Cf., so schreiten wir zur Bildung eines zweiten, indem wir aus den übrigen Colonnen wieder eine beliebige herausgreifen und in derselben Weise wie bei der Bildung des ersten Complexes jede folgende bestimmen. Ist die Cf. mit diesem zweiten Complexe noch nicht erschöpft, so bilden wir einen dritten, vierten u. s. f. Dass eine solche Bildungsweise möglich ist, erkennt man sofort aus dem Umstande, dass jede Horizontalreihe des Schemas jedes Element einmal enthält. Lassen wir die erste Horizontalreihe der Cf. fort, so bleibt von jedem Complex ein Polygon zurück, die zweite und ebenso die dritte Horizontalreihe des Complexes giebt zugleich die Reihenfolge an, in welcher die Ecken des Polygons auf einander folgen. Diese Eigenschaft bleibt erhalten, wenn wir die Colonnen eines Complexes cyklisch mit einander vertauschen; eine andere Vertauschung ist unstatthaft.

Wir wollen nun die Complexe, deren Anzahl \(k\) sei, in folgender Weise anordnen: Wir bestimmen zunächst als letzten Complex einen beliebigen; er werde mit \(C_k\), seine erste Horizontalreihe mit \(R_k\), das durch die beiden andern Reihen dargestellte Polygon mit \(P_k\) bezeichnet. Besteht die Cf. nicht nur aus diesem Complex, so können nicht alle Elemente von \(P_k\) in \(R_k\) enthalten sein, wenigstens eins derselben muss in der ersten Reihe eines anderen Complexes auftreten. Andernfalls würde nämlich der Complex \(C_k\) schon für sich allein eine Cf. bilden. Wir stellen einen solchen Complex an die vorletzte Stelle und nehmen mit seinen Colonnen eine cyklische Vertauschung in der Weise \NFolio{1}{15}vor, dass das erste Element der letzten Colonne zu den in \(P_k\) enthaltenen Elementen gehört. Der so bestimmte Complex heisse \(C_{k-1}\), \(R_{k-1}\) sei seine erste Horizontalreihe, \(P_{k-1}\) das in ihm enthaltene Polygon der Cf. Ist \(k>2\), so können nicht alle Punkte von \(P_{k-1}\) und \(P_k\) in den Reihen \(R_{k-1}\) und \(R_k\) vertreten sein, vielmehr muss wenigstens einer derselben in der ersten Reihe eines anderen Complexes vorkommen. Wir wählen einen solchen Complex zum drittletzten \(C_{k-2}\) und bewirken durch cyklische Vertauschung seiner Colonnen, dass das in \(R_{k-2}\) enthaltene Element von \(P_{k-1}\) oder \(P_k\) das erste Element der letzten Colonne von \(C_{k-2}\) wird. Es ist klar, wie dieses Verfahren fortzusetzen ist, und dass wir durch dasselbe zu einer Reihe von Complexen \(C_1,C_2,\ldots,C_k\) mit den ersten Horizontalreihen \(R_1,R_2,\ldots,R_k\) und den Polygonen \(P_1,P_2,\ldots,P_k\) gelangen, welche die Eigenschaft besitzen, dass der letzte Punkt der Reihe \(R_i\) \((i<k)\) als Punkt der zweiten und dritten Reihe erst in einem der folgenden Polygone \(P_{i+1},\ldots,P_k\) auftritt.

\paragraph{\S 5.} Nachdem die Colonnen der Cf. in dieser Weise angeordnet worden sind, wollen wir die Elemente der ersten Horizontalreihe des Schemas der Reihe nach durch die Zeichen \(\mathfrak r_1,\mathfrak r_2,\ldots,\mathfrak r_n\), die der zweiten durch die Zeichen \(\mathfrak p_1,\mathfrak p_2,\ldots,\mathfrak p_n\) ersetzen, jedes Element der dritten Reihe soll durch das Zeichen ersetzt werden, welches für dasselbe Element in der zweiten Reihe eintrat. Wir bezeichen\Sic{1-7} ferner mit \(r_i\) \((i=1,2,\ldots,n)\) diejenige Colonne, deren erstes Element \(\mathfrak r_i\), mit \(p_i\) diejenige Colonne, deren erstes Element den Punkt bezeichnet, welcher auch durch das Zeichen \(\mathfrak p_i\) dargestellt wird. Die für die Elemente und Colonnen eingeführte Bezeichnung werden wir auch für die Punkte und Geraden selbst gebrauchen. Es erhält also jeder Punkt und jede Gerade der Cf. auf diese Weise zwei Namen. Ist \(\alpha_i\) \((i=1,2,\ldots,k)\) die Anzahl der zum Complex \(C_i\) gehörigen Geraden, so haben wir folgendes Schema der Cf. \NFolio{1}{16}\[ \begin{array}{c} \text{Cf.}\ n_3\\[0.4em] \begin{array}{cccccccc} \mathfrak r_1&\mathfrak r_2&\cdots&\mathfrak r_{\alpha_1-1}&\mathfrak r_{\alpha_1}&\mathfrak r_{\alpha_1+1}&\cdots&\mathfrak r_{\alpha_1+\alpha_2}\\ \mathfrak p_1&\mathfrak p_2&\cdots&\mathfrak p_{\alpha_1-1}&\mathfrak p_{\alpha_1}&\mathfrak p_{\alpha_1+1}&\cdots&\mathfrak p_{\alpha_1+\alpha_2}\\ \mathfrak p_2&\mathfrak p_3&\cdots&\mathfrak p_{\alpha_1}&\mathfrak p_1&\mathfrak p_{\alpha_1+2}&\cdots&\mathfrak p_{\alpha_1+1} \end{array}\\ \cdots\cdots\cdots\cdots\cdots\cdots\\ \cdots\cdots\cdots\cdots\cdots\cdots\\ \cdots\cdots\cdots\cdots\cdots\cdots\\[0.3em] \begin{array}{cccccc} \mathfrak r_{n-\alpha_k-\alpha_{k-1}+1}&\cdots&\mathfrak r_{n-\alpha_k}&\mathfrak r_{n-\alpha_k+1}&\cdots&\mathfrak r_n\\ \mathfrak p_{n-\alpha_k-\alpha_{k+1}+1}\Sic{1-8}&\cdots&\mathfrak p_{n-\alpha_k}&\mathfrak p_{n-\alpha_k+1}&\cdots&\mathfrak p_n\\ \mathfrak p_{n-\alpha_k-\alpha_{k+1}+2}\Sic{1-8}&\cdots&\mathfrak p_{n-\alpha_k-\alpha_{k-1}+1}&\mathfrak p_{n-\alpha_k+2}&\cdots&\mathfrak p_{n-\alpha_k+1} \end{array} \end{array} \]

Wir setzen jetzt für die Punkte und Geraden der Cf. folgende normale Reihenfolge fest:
\[ \mathfrak p_1\ r_1\ \mathfrak p_2\ r_2\ \cdots\ \mathfrak p_{n-1}\ r_{n-1}\ \mathfrak p_n\ r_n. \]
Auf diese Reihenfolge ist stets Bezug genommen, wenn von zwei Elementen (Punkten, Geraden) der Cf. gesagt ist, dass das eine dem andern vorausgeht oder folgt. Ausdrücke wie „der erste Punkt“, „die letzte Gerade eines Polygons“ und ähnliche werden hiernach ebenfalls verständlich sein.

\paragraph{\S 6.} Man kann die Cf.~\(n_3\) auffassen als eine Gruppierung von \(n\) Geraden \(r_1,r_2,\ldots,r_n\) \((p_1,p_2,\ldots,p_n)\) und \(n\) Punkten \(\mathfrak p_1,\mathfrak p_2,\ldots,\mathfrak p_n\) \((\mathfrak r_1,\mathfrak r_2,\ldots,\mathfrak r_n)\), welche dadurch zustande kommt, dass diese zunächst als willkürlich gedachten Elemente nach einander \(3n\) Bedingungen (die nicht immer unabhängig sind) unterworfen werden, indem wir uns vorstellen, dass \(n\) Gerade und \(n\) Punkte in der Ebene so verschoben werden, dass sie die der Cf. entsprechende Lage erhalten. Wir suchen zunächst eine Figur herzustellen, bei welcher nur \(3n-1\) von den \(3n\) Bedingungen erfüllt sind: wir verzichten vorläufig darauf, dass die Gerade \(r_n\) den Punkt \(\mathfrak r_n\) enthalten soll. Es ist zu beachten, dass die fortgelassene Bedingung durch nichts vor den anderen ausgezeichnet ist. Da wir nämlich einen beliebigen Complex an die letzte Stelle setzten, und da mit den Geraden desselben jede cyklische Vertauschung vorgenommen werden durfte, so \NFolio{1}{17}kann jede Gerade der Cf. an die letzte Stelle treten, \(r_n\) ist also eine beliebige Gerade der Cf. Da ferner die Horizontalreihen des Schemas beliebig vertauscht werden durften, so ist \(\mathfrak r_n\) ein beliebiger Punkt der Geraden \(r_n\).

Wir construieren nun die in Rede stehende Figur in der Weise, dass wir die Punkte und Geraden in der normalen Reihenfolge
\[ \mathfrak p_1\ r_1\ \mathfrak p_2\ r_2\ \cdots\ \mathfrak p_n\ r_n \]
bestimmen und dafür sorgen, dass die \(3n-1\) noch bestehenden Bedingungen der Cf. erfüllt werden. Dass dies möglich ist, ersieht man leicht. Nehmen wir an, wir hätten die Elemente
\[ \mathfrak p_1\ r_1\ \mathfrak p_2\ r_2\ \cdots\ \mathfrak p_i\ r_i \]
bereits construiert. Es ist jetzt der Punkt \(\mathfrak p_{i+1}\) zu bestimmen. Wir unterscheiden nun zwei Fälle:

1. Ist \(\mathfrak p_{i+1}\) nicht der erste Punkt eines der Polygone \(P_1,\ldots,P_k\), so schreibt die Cf. dem Punkte vor auf den Geraden \(r_i,r_{i+1},p_{i+1}\) zu liegen. Von diesen Geraden ist \(r_{i+1}\) noch nicht construiert, wohl aber \(r_i\), bei \(p_{i+1}\) sind beide Fälle möglich. Je nachdem also \(p_{i+1}\) zu den schon construierten Geraden gehört oder nicht, ist der Punkt \(\mathfrak p_{i+1}\) in den Schnittpunkt der Geraden \(p_{i+1}\) und \(r_i\) zu verlegen, oder als beliebiger Punkt von \(r_i\) anzunehmen.

2. Ist \(\mathfrak p_{i+1}\) der erste Punkt eines Polygons, \(\mathfrak p_j\) der letzte Punkt desselben Polygons, so muss \(\mathfrak p_{i+1}\) auf den Geraden \(r_{i+1},r_j,p_{i+1}\) liegen, von denen höchstens \(p_{i+1}\) schon construiert ist. Je nachdem dies der Fall ist, oder nicht, ist \(\mathfrak p_{i+1}\) auf der Geraden \(p_{i+1}\) beliebig oder überhaupt beliebig anzunehmen.

Bei der Construktion der nun folgenden Geraden \(r_{i+1}\) sind ebenfalls zwei Fälle zu unterscheiden:

1. Ist \(r_{i+1}\) nicht die letzte Gerade eines Polygons, so müssen auf ihr die Punkte \(\mathfrak p_{i+1},\mathfrak p_{i+2},\mathfrak r_{i+1}\) enthalten sein. Von diesen haben wir den ersten schon ermittelt, den zweiten noch nicht. Je nachdem nun der Punkt \(\mathfrak r_{i+1}\) zu den schon construierten gehört oder nicht, muss \(r_{i+1}\) die Verbindungsgerade \NFolio{1}{18}von \(\mathfrak p_{i+1}\) und \(\mathfrak r_{i+1}\) oder eine beliebige Gerade des ersteren Punktes sein.

2. Ist \(r_{i+1}\) die letzte Gerade eines der Polygone \(P_1,P_2,\ldots,P_{k-1}\), \(r_h\) die erste Gerade desselben Polygons, so muss \(r_{i+1}\) die Punkte \(\mathfrak p_h,\mathfrak r_{i+1},\mathfrak p_{i+1}\) enthalten. Die Punkte \(\mathfrak p_h\) und \(\mathfrak p_{i+1}\) sind schon bestimmt worden, \(\mathfrak r_{i+1}\) dagegen noch nicht; denn bei unserer Anordnung der Cf.-Geraden müssen diejenigen Punkte, welche auf der letzten Geraden eines Polygons, aber auf dieser nicht als Ecke desselben, auftreten, Eckpunkte eines der folgenden Polygone sein. Wir haben also \(r_{i+1}\) als die Verbindungsgerade von \(\mathfrak p_h\) und \(\mathfrak p_{i+1}\) zu construieren.

Ist endlich \(\mathfrak p_m\) der erste Punkt des letzten Polygons und construieren wir \(r_n\) als die Verbindungsgerade \(\mathfrak p_m\mathfrak p_n\), so wird die construierte Figur \(3n-1\) Bedingungen der Cf. erfüllen.

\paragraph{\S 7.} Um auch noch die letzte Bedingung der Cf. zu erfüllen, suchen wir in der Reihe der Elemente
\[ \mathfrak p_1\ r_1\ \mathfrak p_2\ r_2\ \cdots\ \mathfrak p_n\ r_n \]
das letzte derjenigen auf, welche nach erfolgter Construktion der vorangehenden Elemente (und unter Vernachlässigung der letzten Cf.-Bedingung) noch nicht vollständig bestimmt sind, und suchen über dieses Element so zu verfügen, dass auch diese Bedingung erfüllt wird, wenn wir nach dem in § 6 angegebenen Verfahren die Construktion der Cf. zu Ende führen. Es ist klar, dass das gesuchte Element dem letzten Polygon (als Ecke oder Seite) angehört; denn der erste Punkt dieses Polygons (\(\mathfrak p_m\)) ist durch die vorangehenden Elemente noch nicht vollständig bestimmt. Es kann nun das gesuchte Element durch die vorausgehenden teilweise bestimmt sein, d. h. es kann dasselbe, wenn es ein Punkt ist, gezwungen sein, auf einer schon construierten Geraden zu liegen, oder, wenn es eine Gerade ist, so kann diese Gerade gezwungen sein, durch einen schon construierten Punkt zu gehen; doch ist auch der Fall möglich, dass das Element nach Construktion der vorhergehenden \NFolio{1}{19}noch völlig unbestimmt ist. Diesen Fall, welcher, wie aus den Erörterungen des § 6 hervorgeht, nur eintreten kann, wenn \(\mathfrak p_m\) (der erste Punkt des letzten Polygons) das gesuchte Element ist, kann man aber vermeiden. Da nämlich der Punkt \(\mathfrak r_{m-1}\) eine Ecke des letzten Polygons sein muss, so kann man durch cyklische Vertauschung der Ecken und Seiten des letzteren bewirken, dass \(\mathfrak p_m \equiv \mathfrak r_{m-1}\) wird. Es ist dann \(\mathfrak p_m\) auf der schon construierten Geraden \(r_{m-1}\) enthalten.

Es sei das gesuchte Element ein Punkt \(\mathfrak p_i\) und \(i>m\). Construieren wir in der § 6 angegebenen Weise die Punkte und Geraden
\[ \mathfrak p_1\ r_1\ \mathfrak p_2\ r_2\ \cdots\ \mathfrak p_{i-1}\ r_{i-1}, \]
deren Gesamtheit mit \(A\) bezeichnet sein möge, während die übrigen unter dem Zeichen \(B\) zusammengefasst werden sollen, so erkennt man leicht folgendes: Die Gerade \(p_i\) gehört zu \(B\); denn der Punkt \(\mathfrak p_i\) liegt auf den Geraden \(r_{i-1}\) und \(p_i\), von denen die erste zu \(A\) gehört; er wäre also wider die Voraussetzung völlig bestimmt, wenn auch \(p_i\) zu \(A\) gehörte. Ist nun
\[ p_i \equiv r_k,\quad \text{so ist}\quad \mathfrak p_i \equiv \mathfrak r_k \]
und es ist \(k>i\). Die Elemente
\[ \mathfrak r_i\ p_{i+1}\ \mathfrak r_{i+1}\ p_{i+2}\ \cdots\ p_n\ \mathfrak r_n \]
gehören mit Ausnahme des Punktes \(\mathfrak r_k\) sämtlich zu \(A\).

Man erkennt dies folgendermassen: Gehört ein von \(\mathfrak r_k\) verschiedener Punkt \(\mathfrak r_j\) \((j\geq i)\) zu \(B\), und ist \(\mathfrak r_j\equiv \mathfrak p_l\), so ist \(l>i\) (\(l=i\) ist nicht möglich; denn aus \(\mathfrak p_l\equiv \mathfrak p_i\) würde folgen \(\mathfrak r_j\equiv \mathfrak r_k\)). Wäre nun \(l>j\), so würde die Gerade \(r_j\), welche die Punkte \(\mathfrak r_j,\mathfrak p_j,\mathfrak p_{j+1}\)\footnote{\(\mathfrak r_j\) kann nicht \(\equiv \mathfrak r_n\) sein, sonst wäre \(\mathfrak p_l\,(\equiv \mathfrak r_n)\), da er der Geraden \(p_l\,(\equiv r_n)\) vorausgeht, durch die vorangehenden Elemente nicht völlig bestimmt, gehörte also entweder zu \(A\), oder wäre mit \(\mathfrak p_i\) identisch, während der Fall \(\mathfrak p_i \equiv \mathfrak r_j\) ausgeschlossen wurde.} enthält, nach Construktion aller vorangehenden Elemente
\[ \mathfrak p_1\ r_1\ \cdots\ \mathfrak p_j \]
noch nicht völlig bestimmt sein, dies ist aber nicht möglich, \NFolio{1}{20}da \(\mathfrak p_i\) das letzte derartige Element sein sollte und \(r_j\) auf \(\mathfrak p_i\) folgt. Es bleibt also nur die Möglichkeit übrig, dass \(j>l>i\) ist. (\(j=l\) ist nicht möglich, weil \(\mathfrak r_j\equiv \mathfrak p_l\) und \(\mathfrak p_j\) verschiedene Punkte der Geraden \(r_j\) sein sollen.) Da nun \(r_j\) zu \(B\) gehört und \(r_j\equiv p_l,\ j>l>i\) ist, so folgt, dass in der Reihe der Elemente
\[ \mathfrak r_i\ p_{i+1}\ \mathfrak r_{i+1}\ p_{i+2}\ \cdots\ p_n\ \mathfrak r_n \]
schon vor \(\mathfrak r_j\) ein von \(\mathfrak r_k\) verschiedenes Element (nämlich \(p_l\)) enthalten ist, welches zu \(B\) gehört. In gleicher Weise können wir aus der Existenz einer in der Reihe
\[ \mathfrak r_i\ p_{i+1}\ \cdots\ p_n\ \mathfrak r_n \]
erthaltenen\Sic{1-9} zu \(B\) gehörigen Geraden auf die Existenz eines ebensolchen (von \(\mathfrak r_k\) verschiedenen) Punktes schliessen, welcher in dieser Reihe vor der Geraden steht. Ist nämlich \(p_j\equiv r_l\) die in Rede stehende Gerade, so gehen durch \(\mathfrak p_j\) die Geraden \(r_{j-1}, r_j, p_j\equiv r_l\). Da nun \(p_j\equiv r_l\) in der Reihe
\[ \mathfrak r_i\ p_{i+1}\ \cdots\ p_n\ \mathfrak r_n \]
enthalten sein und zu \(B\) gehören soll, so ergiebt sich zunächst \(j>i,\ l\geq i\). Da der Punkt \(\mathfrak p_j\) nach Construktion der vorangehenden Elemente bestimmt sein soll (weil \(j>i\) ist), so muss die Gerade \(p_j\equiv r_l\), auf welcher er liegen soll, ihm (in der normalen Reihenfolge) vorangehen. Es folgt hieraus \(j>l\). Aus \(j>i\) folgt, dass \(\mathfrak p_j\) zu \(B\) gehört, aus \(j>l\), dass der Punkt \(\mathfrak p_j\equiv \mathfrak r_l\) in der Reihe der Elemente
\[ \mathfrak r_i\ p_{i+1}\ \cdots\ p_n\ \mathfrak r_n \]
vor der Geraden \(p_j\) steht. Es kann endlich \(\mathfrak r_l\) nicht mit \(\mathfrak r_k\) identisch sein; denn aus \(l=k\) würde folgen \(j=i\), während \(j>i\) sein muss.

Hieraus ersehen wir, dass jedem Elemente, welches
\Li{1)}{zu den Elementen \(\mathfrak r_i\ p_{i+1}\ \cdots\ p_n\ \mathfrak r_n\) gehört,}
\Li{2)}{von \(\mathfrak r_k\) verschieden ist,}
\Li{3)}{zu \(B\) gehört,}
\noindent ein Element (nach der unter 1) angegebenen Reihenfolge) vorangehen muss, welches dieselben drei Eigenschaften besitzt. \NFolio{1}{21}Dies führt zu einem Widerspruch, da die in Betracht kommenden Elemente nur in endlicher Zahl existieren.“\Sic{1-10}

Wenn wir nun auch die letzte Bedingung der Cf. berücksichtigen, so ergiebt sich aus dem Vorstehenden, dass die Elemente
\[ r_n\ \mathfrak p_n\ r_{n-1}\ \mathfrak p_{n-1}\ \cdots\ \mathfrak p_{k+1} \]
in dieser Reihenfolge sich als Verbindungsgerade und Schnittpunkte vorher bestimmter Elemente ermitteln lassen. Wir erhalten nämlich:
\[ \mathfrak p_m\mathfrak r_n=r_n,\ (r_n,p_n)=\mathfrak p_n,\ \mathfrak p_n\mathfrak r_{n-1}=r_{n-1},\ (r_{n-1},p_{n-1})=\mathfrak p_{n-1},\ \ldots,\ (r_{k+1},p_{k+1})=\mathfrak p_{k+1}. \]

Andererseits erhalten wir, sobald \(\mathfrak p_i\) auf der Geraden \(r_{i-1}\) angenommen worden ist:
\[ \mathfrak p_i\mathfrak r_i=r_i,\ (r_i,p_{i+1})=\mathfrak p_{i+1},\ \mathfrak p_{i+1}\mathfrak r_{i+1}=r_{i+1},\ \ldots,\ \mathfrak p_{k-1}\mathfrak r_{k-1}=r_{k-1},\ (r_{k-1},p_k)=\mathfrak p_k. \]

Die Cf. verlangt noch, dass die Punkte \(\mathfrak r_k\equiv \mathfrak p_i,\ \mathfrak p_k,\ \mathfrak p_{k+1}\) (resp. \(\mathfrak r_n,\ \mathfrak p_n,\ \mathfrak p_m\), falls \(k=n\) ist) in einer Geraden liegen. Setzen wir zunächst die Verbindungsgerade
\[ \mathfrak p_{k+1}\mathfrak p_k=r_k,\quad\text{den Schnittpunkt}\quad (r_k,r_{i-1})=\mathfrak p'_i, \]
so beschreibt, indem \(\mathfrak p_i\) die Gerade \(r_{i-1}\) durchläuft der Punkt \(\mathfrak p'_i\) eine projektive \Example{62}Punktreihe auf derselben Geraden. Damit alle Bedingungen der Cf. erfüllt sind, muss \(\mathfrak p'_i\equiv \mathfrak p_i\) werden. So gelangen wir zu der Aufgabe, die \Example{17}Doppelelemente zweier incidenter Punktreihen zu finden. Es giebt bekanntlich zwei solche Elemente, deren Ermittelung in der Regel eine quadratische Construktion erfordert.

In ganz ähnlicher Weise lassen sich die Fälle erledigen, dass \(\mathfrak p_i\) mit \(\mathfrak p_m\) identisch ist, oder dass das letzte durch die vorausgehenden Elemente noch nicht völlig bestimmte Element eine Gerade ist. Es kann daher auf eine Besprechung dieser Fälle verzichtet werden.

\MidHead{Lineare Construktionen.}

\paragraph{\S 8.} Wir haben gesehen, dass die Construktion einer jeden Cf.~\(n_3\) durch eine Anzahl linearer Operationen und eine einzige quadratische geleistet werden kann. In besonderen \NFolio{1}{22}Fällen reduciert sich aber die Aufgabe, die Doppelelemente zweier incidenter Punktreihen oder \Example{71}Strahlbüschel zu ermitteln, auf lineare Construktionen; wir sind dann imstande, die Cf.~\(n_3\) in allgemeinster Weise linear zu construieren. Auch ist, wenn das in §§ 6--7 angegebene Verfahren eine quadratische Construktion unvermeidlich macht, nicht ausgeschlossen, dass ein anderes Verfahren nur lineare Operationen erfordert.

Ist eine allgemeine lineare Construktion der Cf. nicht möglich, so gelingt es doch in den meisten Fällen, durch lineare Construktion gewisse Arten der verlangten Cf. herzustellen. Derartige Construktionen hat Schroeter zuerst für diejenigen Cff. angegeben, die sich als Polygone auffassen lassen, bei welchen immer die erste, zweite und vierte Ecke in einer Geraden liegen. Das Schroetersche Verfahren ist auch bei vielen andern Cff. anwendbar und ist auch von Schroeter selbst zur Herstellung derjenigen Cff.~\(10_3\) benutzt worden, bei denen eine allgemeine lineare Construktion nicht gelang. Im Folgenden soll, ohne dass eine besondere Voraussetzung über die zu behandelnden Cff. gemacht würde, ein Verfahren angegeben werden, nach welchem man zur linearen Herstellung derselben gelangt. Bei jeder Cf., auf welche wir dieses Verfahren anwenden wollen, bedarf es allerdings noch einer besonderen Untersuchung, da in gewissen Fällen das Verfahren illusorisch wird.

\paragraph{\S 9.} Wir haben, um zu einer allgemeinen Construktion der Cff.~\(n_3\) zu gelangen, in der Reihe ihrer Elemente
\[ \mathfrak p_1\ r_1\ \mathfrak p_2\ r_2\ \cdots\ \mathfrak p_n\ r_n \]
ein solches gesucht, welches durch die vorangehenden noch nicht vollständig bestimmt war, welches selbst aber im Verein mit diesen die folgenden Elemente bestimmte. Das gesuchte Element ist entweder ein Punkt \(\mathfrak p_i\) oder eine Gerade \(r_i\); wir wollen diese beiden Fälle vorläufig nicht unterscheiden und das Element mit \(\varepsilon_i\) bezeichnen. Der Fall, welchen wir früher vermieden, dass nämlich \(\varepsilon_i\) nach der Construktion der vorangehenden Elemente noch vollständig unbestimmt war, ist zwar für unseren gegenwärtigen Zweck \NFolio{1}{23}günstig, wir wollen ihn aber, da er sich nach der Betrachtung der übrigen Fälle leicht erledigen lässt, vorläufig ausschliessen.

Wir suchen nun in der Reihe der \(\varepsilon_i\) vorangehenden Elemente ein solches auf, welches durch die vorangehenden Elemente noch nicht völlig bestimmt ist, nach dessen Construktion aber die folgenden Elemente bis zu \(\varepsilon_i\) (mit Ausschluss von \(\varepsilon_i\) selbst) eindeutig bestimmt sind. Es ist klar, dass stets ein und nur ein solches Element vorhanden sein muss; wir wollen es \(\varepsilon_h\) nennen und durch die Zahl \(h\) ausdrücken, dass es mit \(\mathfrak p_h\) oder \(r_h\) identisch ist. \(\varepsilon_h\) kann nach der Construktion der vorausgegangenen Elemente noch völlig unbestimmt sein. Wir schliessen aber diesen Fall zunächst von der Betrachtung aus, da auch er sich später leicht erledigen lassen wird.

Das Element \(\varepsilon_i\) gehört stets dem letzten Polygon an, das Element \(\varepsilon_h\) entweder dem letzten oder dem vorletzten. Gehört es dem vorletzten an, so muss \(\varepsilon_i\) der erste Punkt des letzten Polygons sein. Diese Eigenschaft bleibt für die Cf. auch bestehen, wenn wir die Geraden des letzten Complexes cyklisch vertauschen. Wir wollen wieder eine derartige cyklische Vertauschung vornehmen, dass \(\mathfrak p_m\) (, der erste Punkt des letzten Polygons) identisch mit \(\mathfrak r_{m-1}\) wird.

Wir construieren nun die Elemente, welche \(\varepsilon_h\) vorangehen, nach dem in § 6 angegebenen Verfahren und wollen untersuchen, ob und wie es dann noch möglich ist, die Cf. mit alleiniger Anwendung des Lineals fertigzustellen. Wir bezeichnen die Gesamtheit der Elemente, welche \(\varepsilon_h\) vorausgehen:
\[ \mathfrak p_1\ r_1\ \mathfrak p_2\ r_2\ \cdots\ \mathfrak p_{h-1}\ r_{h-1}\ (\mathfrak p^h)\Sic{1-11} \]
mit \(A\), die der übrigen
\[ (\mathfrak p_h)\ r_h\ \mathfrak p_{h+1}\ r_{h+1}\ \cdots\ \mathfrak p_n\ r_n \]
mit \(B\).

Nach unseren Annahmen ist \(\varepsilon_h\) mit einem und nur einem Element von \(A\) incident, die beiden andern Elemente, mit denen \(\varepsilon_h\) incidiert, gehören also zu \(B\). Von diesen beiden ist stets das eine das auf \(\varepsilon_h\) unmittelbar folgende Element (\(\varepsilon_h\) kann nämlich nicht die letzte Gerade des Polygons \(P_{k-1}\) \NFolio{1}{24}sein, da diese durch die vorangehenden Elemente vollständig bestimmt ist), das andere wollen wir mit \(\eta^h\) bezeichnen. Von den mit \(\varepsilon_i\) incidenten Elementen muss eins und nur eins \(\varepsilon_i\) vorangehen, von den beiden andern folgt das eine unmittelbar auf \(\varepsilon_i\), das andere wollen wir mit \(\eta^i\) bezeichnen.

Die Elemente \(\varepsilon_h,\varepsilon_i,\eta^h,\eta^i\) treten in der Reihe
\[ \mathfrak p_1\ r_1\ \mathfrak p_2\ r_2\ \cdots\ \mathfrak p_n\ r_n \]
entweder in der Reihenfolge
\[ \varepsilon_h\ \varepsilon_i\ \eta^h\ \eta^i \quad\text{(Fall I.)} \]
oder in der Reihenfolge
\[ \varepsilon_h\ \varepsilon_i\ \eta^i\ \eta^h \quad\text{(Fall II.)} \]
oder in der Reihenfolge
\[ \varepsilon_h\ \eta^h\ \varepsilon_i\ \eta^i \quad\text{(Fall III.)} \]
auf.

Es wird sich zeigen, dass wir in den Fällen I und II die Cf. auf beliebig viele verschiedene Arten linear vervollständigen können, dass aber im Falle III keine lineare Lösung des Problems möglich ist.

Die letzte Gerade \(r_n\) enthält die drei Punkte \(\mathfrak r_n,\mathfrak p_n,\mathfrak p_m\). Es kann der Fall eintreten, dass \(\mathfrak r_n\) mit einem der Elemente \(\varepsilon_h,\varepsilon_i\), \(\mathfrak p_m\) mit dem andern identisch ist; es ist dann \(r_n\equiv \eta^h \equiv \eta^i\). Obwohl die Construktion der Cf. für diesen Fall keine Schwierigkeiten darbietet,\footnote{Der Fall kann durch dieselben Betrachtungen erledigt werden, wie Fall II.} wollen wir ihn doch für die Folge stets vermieden denken. Es ist zu zeigen, dass es stets möglich ist, ihn zu vermeiden. Wir führen den allgemeineren Nachweis, dass in allen Fällen, in denen — bei der vorliegenden Zerlegung in Complexe — die Cf. mehr als einen Complex enthält, durch blosse Aenderung in der Anordnung des letzten Complexes bewirkt werden kann, dass \(\mathfrak r_n\) von \(\varepsilon_h\) und \(\varepsilon_i\) verschieden ist und mithin, da der mit \(\mathfrak r_n\) identische Punkt \(\mathfrak p_s\) nach Construktion der vorangehenden Elemente nicht völlig bestimmt sein kann, zu \(A\) gehört. Ist nämlich die Anzahl \(k\) der Complexe \NFolio{1}{25}grösser als 1, so muss mindestens ein Element von \(R_k\) — es werde mit \(\mathfrak r\equiv \mathfrak p\) bezeichnet, — Ecke eines der vorangehenden Polygone sein, sonst würde \(C_k\) für sich allein eine Cf. bilden. Gehört \(\varepsilon_h\) dem letzten Polygone an, so gehört \(\mathfrak p\equiv \mathfrak r\) zu \(A\), und wir können durch cyklische Vertauschung der Colonnen von \(C_k\) bewirken, dass \(\mathfrak p\equiv \mathfrak r\) der erste Punkt der letzten Geraden wird, dieser also zu \(A\) gehört. Eine solche Vertauschung ist nicht statthaft, wenn \(\varepsilon_h\) dem vorletzten Polygone angehört, da in diesem Falle die Anordnung der Colonnen des letzten Complexes so getroffen werden sollte, dass \(\varepsilon_i\equiv \mathfrak p_m\) mit \(\mathfrak r_{m-1}\) identisch wurde. In diesem Falle kann \(\mathfrak r_n\) nicht mit \(\varepsilon_i\) identisch sein (da \(r_n\) die Punkte \(\mathfrak r_n,\mathfrak p_n,\mathfrak p_m\equiv\varepsilon_i\) enthält), es ist also nur der Fall zu erledigen, dass \(\mathfrak r_n\equiv\varepsilon_h\) wird. Tritt dies ein, so haben wir nur nötig, die zweite und dritte Horizontalreihe von \(C_k\) zu vertauschen und die Reihenfolge der Colonnen dieses Complexes umzukehren. Alsdann erhalten wir als \(P_k\) dasselbe Polygon wie früher nur mit umgekehrter Reihenfolge der Elemente. Bewirken wir nun durch eine cyklische Vertauschung der Colonnen des letzten Complexes, dass \(\varepsilon_i\equiv \mathfrak p_m\) mit \(\mathfrak r_{m-1}\) identisch wird, so wird das nun mit \(\varepsilon_h\) zu bezeichnende Element, mit dem vorher so bezeichneten identisch, der nun mit \(\mathfrak r_n\) zu bezeichnende Punkt aber von dem vorher so bezeichneten verschieden sein. Es folgt daraus die Verschiedenheit der Elemente \(\mathfrak r_n\) und \(\varepsilon_h\). Also gehört \(\mathfrak r_n\) zu \(A\).

\paragraph{\S 10.} Für alle Fälle gelten folgende Betrachtungen:

1. Die Elemente \(\varepsilon_h,\varepsilon_i,\eta^h,\eta^i\) sind stets von einander verschieden; von den Elementen \(\varepsilon_h\) und \(\eta^h\) ist das eine ein Punkt, das andere eine Gerade, dasselbe gilt von den Elementen \(\varepsilon_i\) und \(\eta^i\).

2. Jedes zu \(B\) gehörige, von \(\varepsilon_h,\varepsilon_i,\eta^h,\eta^i\) verschiedene Element ist incident mit dem unmittelbar vorhergehenden (abgesehen von \(r_n\) auch mit dem unmittelbar folgenden) und einem zu \(A\) gehörigen Elemente:

Ist \(\varepsilon\) eins der in Rede stehenden Elemente, so ist zunächst klar, dass \(\varepsilon\) mit dem unmittelbar vorhergehenden \NFolio{1}{26}Element incidiert. Denn diese Eigenschaft besitzt jedes Element der Cf., welches nicht erster Punkt eines Polygons ist. Dieser Fall kann aber von den zu \(B\) gehörigen Elementen nur \(\varepsilon_h\) und \(\varepsilon_i\) betreffen.

Da \(\varepsilon\) durch die vorangehenden Elemente vollständig bestimmt sein soll, so muss es mit zweien dieser Elemente incident sein. Das (der normalen Reihenfolge nach) erste Element, welches mit \(\varepsilon\) incident ist, bezeichnen wir mit \(\varepsilon'\); es liegt also zwischen \(\varepsilon'\) und \(\varepsilon\) noch ein mit \(\varepsilon\) incidentes Element, nämlich dasjenige, welches \(\varepsilon\) unmittelbar vorangeht. Es kann \(\varepsilon'\) mit keinem der Elemente \(\varepsilon_h\) und \(\varepsilon_i\) indentisch\Sic{1-12} sein, da das auf \(\varepsilon'\) folgende mit \(\varepsilon'\) incidente Element \(\varepsilon\) weder unmittelbar auf \(\varepsilon'\) folgt, noch mit \(\eta^h\) oder \(\eta^i\) identisch ist. \(\varepsilon'\) kann aber auch nicht identisch sein mit \(\eta^h\) oder \(\eta^i\). Jedes dieser Elemente ist nämlich incident mit dem ihm unmittelbar folgenden Elemente und mit zweien, die ihm vorausgehen; diese Eigenschaft hat aber für das Element \(\varepsilon'\) nicht statt. Wir wollen nun zeigen, dass \(\varepsilon'\) zu \(A\) gehört. Gehörte das Element \(\varepsilon'\) zu \(B\), so wäre es incident mit dem ihm unmittelbar vorausgehenden und — da es von \(r_n\) verschieden ist — auch mit dem ihm unmittelbar folgenden Elemente. Da \(\varepsilon'\) ausserdem mit \(\varepsilon\) incident ist, so würde sich ergeben, dass alle drei mit \(\varepsilon'\) incidenten Elemente zu \(B\) gehören. Hiermit ist folgendes erwiesen: Wenn unter den zu \(B\) gehörigen von \(\varepsilon_h,\varepsilon_i,\eta^h,\eta^i\) verschiedenen Elementen ein solches \((\varepsilon)\) enthalten ist, welches mit keinem Element von \(A\) incident ist, so geht demselben ein Element \((\varepsilon')\) voraus, welches ebenfalls zu \(B\) gehört, von \(\varepsilon_h,\varepsilon_i,\eta^h,\eta^i\) verschieden und mit keinem Element von \(A\) incident ist. Dies führt notwendig zu einem Widerspruch, da \(B\) nur eine endliche Anzahl von Elementen enthält. Hieraus ergiebt sich, dass \(\varepsilon\) mit einem Elemente \((\varepsilon')\) von \(A\) incident ist.

3. Das in der Reihe
\[ \mathfrak p_1\ r_1\ \mathfrak p_2\ r_2\ \cdots\ \mathfrak p_n\ r_n \]
zuletzt auftretende der Element\Sic{1-13} \(\varepsilon_h,\varepsilon_i,\eta^h,\eta^i\) also \(\eta^h\) oder \(\eta^i\) kann mit \(r_n\) identisch sein. Es ist alsdann einer der \NFolio{1}{27}Punkte \(\mathfrak r_n\) und \(\mathfrak p_m\) mit einem der Elemente \(\varepsilon_h\) oder \(\varepsilon_i\) identisch und nach § 9 auch nur einer dieser Punkte. Ist also \(\mathfrak p_m\equiv\varepsilon_h\) oder \(\varepsilon_i\), so gehört \(\mathfrak r_n\) zu \(A\); ist dagegen \(\mathfrak r_n\equiv\varepsilon_h\) oder \(\varepsilon_i\), so gehören \(\varepsilon_h\) und \(\varepsilon_i\) dem letzten Polygone an und sind von \(\mathfrak p_m\) verschieden; \(\mathfrak p_m\) gehört daher zu \(A\).

Sind \(\eta^h\) und \(\eta^i\) von \(r_n\) verschieden, also etwa mit \(\mathfrak p_s\) oder \(r_s\) identisch, so geben uns die Cf.-Bedingungen (mit Einschluss der letzten, welche die Incidenz von \(\mathfrak r_n\) und \(r_n\) ausspricht) eine Vorschrift für die Construktion der auf \(\eta\) folgenden Elemente:
\[ (r_s)\ \mathfrak p_{s+1}\ r_{s+1}\ \cdots\ \mathfrak p_n\ r_n \]

Es müssen nämlich (§ 10, 2) die Elemente
\[ (\mathfrak r_s)\ p_{s+1}\ \mathfrak r_{s+1}\ \cdots\ p_n\ r_n\Sic{1-14}\quad\text{sowie}\quad \mathfrak p_m \]
sämtlich zu \(A\) gehören; demnach erhalten wir als Schnittpunkte und Verbindungsgerade:
\[ \begin{gathered} \mathfrak p_m\mathfrak r_n=r_n,\quad (r_n,p_n)=\mathfrak p_n,\quad \mathfrak p_n\mathfrak r_{n-1}=r_{n-1},\quad (r_{n-1},p_{n-1})=\mathfrak p_{n-1},\ \ldots,\\ \mathfrak p_{s+2}\mathfrak r_{s+1}=r_{s+1},\quad (r_{s+1},p_{s+1})=\mathfrak p_{s+1},\quad (\mathfrak p_{s+1}\mathfrak r_s=r_s). \end{gathered} \]

Da den Bedingungen der Cf. zufolge \(\mathfrak p_{s+1}\) und \(r_s\) (oder \(r_s\) und \(\mathfrak p_s\)) incident sein sollen, so ergiebt sich folgendes:

Nachdem die zu \(A\) gehörigen Elemente der Reihe nach construiert worden sind, sind, wenn auch die letzte Bedingung der Cf. berücksichtigt wird, alle auf \(\eta\) folgende Elemente mitbestimmt. Wir construieren diese Elemente und fassen alle bisher construierten Elemente unter dem Zeichen \(A'\), die übrigen unter dem Zeichen \(B'\) zusammen. Alsdann haben wir bei der Wahl von \(\varepsilon_h\) und \(\varepsilon_i\) dafür zu sorgen, dass das durch diese Elemente bestimmte Element \(\eta\) mit dem unmittelbar folgenden zu \(A'\) gehörigen incident ist. An die Stelle des letzteren Elementes tritt in dem Falle, dass \(\eta^h\) oder \(\eta^i\equiv r_n\) ist, derjenige der Punkte \(\mathfrak r_n\) und \(\mathfrak p_m\), welcher zu \(A\) gehört.

\paragraph{\S 11.} Nehmen wir zunächst an, dass einer der Fälle I oder II (§ 9) vorliege. Wenn alsdann alle zu \(A'\) gehörige Elemente construiert worden sind, so können nach vollständig willkürlicher Wahl von \(\eta_i\)\Sic{1-15} die übrigen Elemente noch so bestimmt werden, dass von allen Bedingungen der \NFolio{1}{28}Cf. nur eine unerfüllt bleibt. In den beiden angenommenen Fällen liegt nämlich zwischen \(\varepsilon_h\) und \(\varepsilon_i\) keines der Elemente \(\eta^h\) und \(\eta^i\). Jedes zwischen \(\varepsilon_h\) und \(\varepsilon_i\) gelegene Element ist also (§ 10, 2) incident mit dem unmittelbar vorhergehenden, dem unmittelbar folgenden und einem zu \(A\) gehörigen Elemente. Ist also \(\varepsilon_i\) gewählt, so erhält man in umgekehrter Reihenfolge die zwischen \(\varepsilon_h\) und \(\varepsilon_i\) gelegenen Elemente mit Einschluss von \(\varepsilon_h\) selbst, ein jedes als Schnittpunkt resp. Verbindungsgerade des folgenden, soeben construierten Elementes mit einem solchen von \(A\). Jetzt sind aber auch, wie sich aus der Definition des Elementes \(\varepsilon_i\) ergiebt, alle auf \(\varepsilon_i\) folgende Elemente bestimmt und können nach dem in § 6 angegebenen Verfahren erhalten werden. Von diesen Elementen sind die auf \(\eta\) folgenden schon construiert, construieren wir daher die noch übrigen Elemente bis zu \(\eta\), so werden von den \(3n\) Bedingungen der Cf. \(3n-1\) erfüllt sein, eine aber nicht. Es wird nämlich bei willkürlicher Wahl von \(\varepsilon_i\) das Element \(\eta\) mit dem folgenden nicht incident sein. Damit auch diese Bedingung erfüllt sei, wird \(\varepsilon_i\) gezwungen sein Punkt oder Tangente einer Curve zu sein. Unsere Aufgabe wird es also sein, Punkte resp. Tangenten dieser Curve in beliebiger Zahl durch lineare Construktionen zu ermitteln.

Der Fall III (§ 9) ist von den beiden andern wesentlich verschieden, weil in diesem Falle das Element \(\eta^h\) zwischen \(\varepsilon_h\) und \(\varepsilon_i\) tritt und \(\eta^h\) mit keinem zu \(A'\) gehörigen Elemente incident ist.

Wir können, abgesehen von der Reihenfolge, in welcher die Elemente \(\varepsilon_h,\varepsilon_i,\eta^h,\eta^i\) auftreten, noch unterscheiden, welcher Art diese Elemente sind. Entweder nämlich ist
\[ \begin{array}{rll} &\text{a)}&\varepsilon_h=\mathfrak p_h,\ \varepsilon_i=\mathfrak p_i,\ \eta^h\text{ eine Gerade, }\eta^i\text{ eine Gerade,}\\ \text{oder}&\text{b)}&\varepsilon_i\Sic{1-16}=r_h,\ \varepsilon_i=r_i,\ \eta^h\text{ ein Punkt, }\eta^i\text{ ein Punkt}\\ \text{oder}&\text{c)}&\varepsilon_h=\mathfrak p_h,\ \varepsilon_i=r_i,\ \eta^h\text{ eine Gerade, }\eta^i\text{ ein Punkt}\\ \text{oder}&\text{d)}&\varepsilon_h=r_h,\ \varepsilon_i=\mathfrak p_i,\ \eta^h\text{ ein Punkt, }\eta^i\text{ eine Gerade.} \end{array} \]
Hiernach sind im ganzen 12 Fälle zu unterscheiden, die wir mit
\[ \begin{array}{cccc} \mathrm{Ia},&\mathrm{Ib},&\mathrm{Ic},&\mathrm{Id};\\ \mathrm{IIa},&\mathrm{IIb},&\mathrm{IIc},&\mathrm{IId};\\ \mathrm{IIIa},&\mathrm{IIIb},&\mathrm{IIIc},&\mathrm{IIId} \end{array} \]
\NFolio{1}{29}bezeichnen wollen.

Wir gehen zur Besprechung der einzelnen Fälle über.

\paragraph{\S 12. Fall I.} In den Fällen I und II kann \(\varepsilon_h\) nicht der erste Punkt des vorletzten Polygons sein; sonst hätten wir \(\eta^h=r_{m-1}\), \(i=m\), \(\varepsilon_i=\mathfrak p_m\). Es träte also \(\eta^h\) zwischen \(\varepsilon_h\) und \(\varepsilon_i\); dies entspricht aber dem Falle III. Im Falle I kann \(\varepsilon_h\) auch nicht der erste Punkt des letzten Polygons sein, hieraus würde nämlich folgen \(\eta^h=r_n=\eta\), und wir hätten den Fall II.

Um eine bestimmte Vorstellung vor Augen zu haben, erledigen wir zunächst den Fall Ia. Wir haben dann
\[ \varepsilon_h=\mathfrak p_h,\quad \varepsilon_i=\mathfrak p_i,\quad \eta^h=p_h,\quad \eta_i\Sic{1-17}=p_i \]
(oder, falls \(i=m\) ist, \(\eta^i=r_n\)).\footnote{Wir führen hier und im Folgenden nur die Fälle näher aus, in denen \(\varepsilon_h\) und \(\varepsilon_i\) dem letzten Polygon angehören; die Art der Construktion ist in den andern Fällen genau dieselbe.}

Es sei ferner
\[ \begin{gathered} \mathfrak p_h\equiv \mathfrak r_j,\quad \mathfrak p_i\equiv \mathfrak r_l,\quad\text{mithin}\quad p_h\equiv r_j,\quad p_i\equiv r_l\\ h<i<j<l. \end{gathered} \]

Wir nehmen hier sowie in den später zu behandelnden Fällen an, dass die zu \(A'\) gehörigen Elemente schon construiert worden sind. Wie in § 11 gezeigt wurde, ist es möglich nach willkürlicher Wahl von \(\mathfrak p_i\) die übrigen Elemente von \(B'\) so zu construieren, dass von sämtlichen Bedingungen der Cf. nur die eine unerfüllt bleibt, welche die Incidenz der Elemente \(p_i\equiv r_l\) und \(\mathfrak p_{l+1}\) vorschreibt. Statt dessen können wir aber bei dieser Construktion auch so verfahren, dass zwar die angegebene Bedingung erfüllt wird, dafür aber eine andere unberücksichtigt bleibt.

Nach § 10, 2 muss jedes der zu \(B\) gehörigen Elemente
\[ r_h\ \mathfrak p_{h+1}\ \cdots\ r_{i-1}\mid r_i\ \mathfrak p_{i+1}\ \cdots\ \mathfrak p_j\mid \mathfrak p_{j+1}\ r_{j+1}\ \cdots\ \mathfrak p_l \]
\NFolio{1}{30}mit einem Element von \(A'\) incident sein. Es gehören demnach zu \(A'\) die Elemente
\[ \mathfrak r_h\ p_{h+1}\ \mathfrak r_{h+1}\ p_{h+2}\ \cdots\ \mathfrak r_{i-1}\mid \mathfrak r_i\ p_{i+1}\ \cdots\ p_j\mid p_{j+1}\ \mathfrak r_{j+1}\ \cdots\ p_l; \]
ferner gehören zu \(A'\) die Elemente \(r_{h-1}\) und \(\mathfrak p_{l+1}\). Ist daher der Punkt \(\mathfrak p_i\) gewählt, so können wir den Vorschriften der Cf. gemäss folgende Construktionen ausführen:
\[ \begin{array}{rl} 1.&\mathfrak p_i\mathfrak r_{i-1}=r_{i-1},\ (r_{i-1},p_{i-1})=\mathfrak p_{i-1},\ \mathfrak p_{i-1}\mathfrak r_{i-2}=r_{i-2},\ \ldots,\ \mathfrak p_{h+1}\mathfrak r_h=r_h,\ (r_h,r_{h-1})=\mathfrak p_h.\\ 2.&\mathfrak p_i\mathfrak r_i=r_i,\ (r_i,p_{i+1})=\mathfrak p_{i+1},\ \ldots,\ (r_{j-1},p_j)=\mathfrak p_j.\\ 3.&\mathfrak p_i\mathfrak p_{l+1}=p_i\equiv r_l,\ (r_l,p_l)=\mathfrak p_l,\ \mathfrak p_l\mathfrak r_{l-1}=r_{l-1},\ (r_{l-1},p_{l-1})=\mathfrak p_{l-1},\ \ldots,\ (r_{j+1},p_{j+1})=\mathfrak p_{j+1}. \end{array} \]

Bei willkürlicher Wahl von \(\mathfrak p_i\) wird jetzt nur eine Cf.-Bedingung unerfüllt bleiben. Es werden nämlich in der Regel nicht die Punkte
\[ \mathfrak p_h\equiv \mathfrak r_j,\quad \mathfrak p_j\quad\text{und}\quad \mathfrak p_{j+1} \]
in einer Geraden (der Cf.-Geraden \(r_j\)) liegen.

Nun ersieht man aber leicht folgendes: Wenn der Punkt \(\mathfrak p_i\) sich in der Ebene bewegt, so werden die übrigen Elemente von \(B'\) ebenfalls sich bewegen. Insbesondere werden die Geraden
\[ \mathfrak p_i\mathfrak r_{i-1}=r_{i-1},\quad \mathfrak p_i\mathfrak r_i=r_i\quad\text{und}\quad \mathfrak p_i\mathfrak p_{l+1}=p_i\equiv r_l \]
sich um die festen Punkte \(\mathfrak r_{i-1}\), \(\mathfrak r_i\), \(\mathfrak p_{l+1}\) drehen, und es werden die Punkte
\[ \mathfrak p_h\equiv \mathfrak r_j,\quad \mathfrak p_j,\quad \mathfrak p_{j+1} \]
die festen Geraden \(r_{h-1}\), \(p_j\), \(p_{j+1}\) durchlaufen.

Hierbei wird der von \(r_{i+1}\)\Sic{1-18} beschriebene Strahlbüchel\Sic{1-19} auf die von \(\mathfrak p_h\) durchlaufene Punktreihe, der von \(r_i\) beschriebene Strahlbüschel auf die von \(\mathfrak p_j\) durchlaufene Punktreihe, der von \(r_l\) beschriebene Strahlbüschel auf die von \(\mathfrak p_{j+1}\) durchlaufene Punktreihe projektiv bezogen sein. Da nun die Punkte \(\mathfrak p_h\), \(\mathfrak p_j\), \(\mathfrak p_{j+1}\) in einer Geraden liegen sollen, so werden wir zu folgender Aufgabe geführt:

Gegeben sind drei Punkte, Mittelpunkte dreier Strahlbüschel, und drei Gerade, Träger dreier Punktreihen. Jedem \NFolio{1}{31}Strahlbüschel ist eine Punktreihe projektiv zugeordnet. Durch jeden Punkt \(\mathfrak p\) der Ebene geht ein Strahl eines jeden Büschels, jedem dieser drei Strahlen entspricht in der zugeordneten Punktreihe ein Punkt. Verlangt wird, solche Punkte zu ermitteln, für welche die auf diese Weise gewonnenen Punkte in einer Geraden liegen. Jede Lösung dieser Aufgabe liefert zugleich eine Lösung der dual gegenüberstehenden; denn diese verlangt, in der Ebene Geraden von der Beschaffenheit zu ermitteln, dass die drei den Schnittpunkten dieser Geraden mit den drei gegebenen entsprechenden Strahlen sich in einem Punkte schneiden. Es ist ohne Weiteres einleuchtend, dass mit der Lösung dieser Aufgabe der Fall Ib erledigt ist, in welchem \(\varepsilon_h=r_h\), \(\varepsilon_i=r_i\) ist.

Aber auch die Fälle Ic und Id ergeben sich aus denselben Betrachtungen. Im ersten der genannten Fälle ist
\[ \varepsilon_h=\mathfrak p_h,\quad \varepsilon_i=r_i,\quad \eta^h=p_h,\quad \eta^i=\mathfrak r_i; \]
ist ferner
\[ \mathfrak p_h\equiv \mathfrak r_j,\quad r_i\equiv p_l\quad\text{also}\quad p_h\equiv r_j,\quad \mathfrak r_i\equiv \mathfrak p_l, \]
so bestehen die Ungleichungen \(h\leq i<j<l\).

Man erkennt leicht, wie dieser Fall aus dem ersten (Ia) abzuleiten ist. Für \(\mathfrak p_i\) tritt die Gerade \(r_i\), für die drei von \(\mathfrak p_i\) ausgehenden Geraden
\[ \mathfrak p_i\mathfrak r_{i-1}=r_{i-1},\quad \mathfrak p_i\mathfrak r_i=r_i,\quad \mathfrak p_i\mathfrak p_{l+1}=r_l \]
treten die drei auf \(r_i\) liegenden Punkte
\[ (r_i,p_i)=\mathfrak p_i,\quad (r_i,p_{i+1})=\mathfrak p_{i+1},\quad (r_i,r_l)=\mathfrak r_i=\mathfrak p_l \]
ein; die Punkte \(\mathfrak p_h,\mathfrak p_j,\mathfrak p_{j+1}\) haben im vorliegenden Falle dieselbe Bedeutung wie im Falle Ia. Wenn wir nämlich die Gerade \(r_i\) in der Ebene sich bewegen lassen und für ihre jedesmalige Lage die noch fehlenden Elemente ermitteln, indem wir von den Bedingungen der Cf. nur die eine unberücksichtigt lassen, dass die Punkte \(\mathfrak p_h,\mathfrak p_j,\mathfrak p_{j+1}\) in einer Geraden liegen sollen, so zeigt sich, dass hierbei die Punkte \(\mathfrak p_i\) und \(\mathfrak p_h\) auf den Geraden \(p_i\) und \(r_{h-1}\), die Punkte \(\mathfrak p_{i+1}\) und \(\mathfrak p_j\) auf den Geraden \(p_{i+1}\) und \(p_j\), die Punkte \(\mathfrak p_l\) und \(\mathfrak p_{j+1}\) auf den Geraden \(r_l\) und \(p_{j+1}\) projektive Punktreihen durchlaufen.

\NFolio{1}{32}Hiernach ist es klar, dass die Construktion der Cf. an die Lösung folgender Aufgabe geknüpft ist: Gegeben sind drei Gerade \((p_i,p_{i+1},r_l)\), Träger dreier Punktreihen, ferner drei Gerade \((r_{h-1},p_j,p_{j+1})\), Träger dreier Punktreihen, deren jede einer der drei ersten projektiv zugeordnet ist. Gesucht werden solche Gerade, welche die drei ersten Geraden in Punkten schneiden, deren zugehörige wieder in einer Geraden liegen.

Auf die dual gegenüberstehende Aufgabe werden wir durch den Fall Id geführt.

\paragraph{\S 13. Fall II.} Wir behandeln zunächst den Fall IIa.

Wir haben
\[ \varepsilon_h=\mathfrak p_h,\quad \varepsilon_i=\mathfrak p_i,\quad \eta^i=p_i,\quad \eta^h=p_h. \]
Ist ferner
\[ \mathfrak p_h\equiv \mathfrak r_j,\quad \mathfrak p_i\equiv \mathfrak r_l,\quad\text{so wird}\quad p_i\equiv r_l,\quad p_h\equiv r_j \]
und es ist \(h<i<l<j\).

Unter den Elementen von \(A'\) sind (§ 10, 2) die folgenden sämtlich enthalten:
\[ \mathfrak r_h\ p_{h+1}\ \mathfrak r_{h+1}\ \cdots\ \mathfrak r_{i-1}\mid \mathfrak r_i\ p_{i+1}\ \mathfrak r_{i+1}\ \cdots\ p_l\mid p_{l+1}\ \mathfrak r_{l+1}\ p_{l+2}\ \cdots\ p_j \]
ebenso die Gerade \(r_{h-1}\) und der Punkt \(\mathfrak p_{j+1}\).

Wird der Punkt \(\mathfrak p_i\) beliebig in der Ebene angenommen, so werden durch ihn die noch nicht construierten Elemente der Cf. bestimmt. Wir erhalten nämlich:
\[ \begin{array}{rl} 1.&\mathfrak p_i\mathfrak r_{i-1}=r_{i-1},\ (r_{i-1},p_{i-1})=\mathfrak p_{i-1},\ \mathfrak p_{i-1}\mathfrak r_{i-2}=r_{i-2},\ \ldots,\ \mathfrak p_{h+1}\mathfrak r_h=r_h,\ (r_h,r_{h-1})=\mathfrak p_h\equiv \mathfrak r_j,\\ &\mathfrak r_j\mathfrak p_{j+1}=r_j,\ (r_j,p_j)=\mathfrak p_j,\ \mathfrak p_j\mathfrak r_{j-1}=r_{j-1},\ \ldots,\ (r_{l+1},p_{l+1})=\mathfrak p_{l+1}.\\ 2.&\mathfrak p_i\mathfrak r_i=r_i,\ (r_i,p_{i+1})=\mathfrak p_{i+1},\ \ldots,\ (r_{l-1},p_l)=\mathfrak p_l,\ \mathfrak p_l\mathfrak p_{l+1}=r_l. \end{array} \]

Bei diesem Verfahren wird von allen Bedingungen der Cf. nur die eine vernachlässigt, welche vorschreibt, dass der Punkt \(\mathfrak p_i\equiv r_l\)\Sic{1-20} auf der Geraden \(r_l\) liegen soll. Wenn sich der Punkt \(\mathfrak p_i\) in der Ebene bewegt, so verändern sich \NFolio{1}{33}auch die durch ihn bestimmten Elemente. Hierbei werden die Geraden \(r_{i-1}\) und \(r_i\) Strahlbüschel, die Punkte \(\mathfrak p_{l+1}\) und \(\mathfrak p_l\) Punktreihen beschreiben, welche zu jenen Strahlbüscheln bez. projektiv sind. Die Berücksichtigung der bisher noch nicht erfüllten Cf.-Bedingung führt uns demnach zu folgender Aufgabe:

Gegeben sind zwei Punkte (\(\mathfrak r_{i-1}\) und \(\mathfrak r_i\)), Mittelpunkte von Strahlbüscheln, und zwei Gerade (\(p_{l+1}\) und \(p_l\)), Träger von Punktreihen; jede Punktreihe ist auf eins der Strahlbüschel projectiv bezogen. Durch diese Beziehungen wird jedem Punkte der Ebene eine Gerade zugeordnet und umgekehrt dieser Geraden derselbe Punkt.\footnote{Diese Beziehung drückt eine reciproke Verwandtschaft 2ten Grades aus.} Durch jeden Punkt nämlich geht ein Strahl eines jeden Büschels und jedem dieser Strahlen entspricht ein Punkt der projektiv zugeordneten Punktreihe. Die Verbindungsgerade der so erhaltenen Punkte ist die dem gegebenen Punkte zugeordnete Gerade. Gesucht werden solche Punkte, welche auf der ihnen zugehörigen Geraden liegen. Durch jede Lösung dieser Aufgabe ist zugleich eine Gerade gefunden, welche durch den ihr entsprechenden Punkt geht. Die Aufgabe, derartige Geraden zu ermitteln, steht der zuvor angegebenen dual gegenüber. Durch ihre Lösung findet der Fall IIb seine Erledigung.

Vom Falle IIa ist der Fall IId kaum verschieden. Wir haben hier
\[ \begin{gathered} \varepsilon_h=r_h,\quad \varepsilon_i=\mathfrak p_i,\quad \eta^i=p_i,\quad \eta^h=r_h\Sic{1-21},\\ r_h\equiv p_j,\quad \mathfrak p_i\equiv \mathfrak r_l,\quad p_i\equiv r_l,\quad \mathfrak r_h\equiv \mathfrak p_j,\quad h<i<l<j. \end{gathered} \]

Die Elemente
\[ p_{h+1}\ \mathfrak r_{h+1}\ \cdots\ \mathfrak r_{i-1}\mid \mathfrak r_i\ p_{i+1}\ \cdots\ p_l\mid p_{l+1}\ \mathfrak r_{l+1}\ p_{l+2}\ \cdots\ \mathfrak r_{j+1}\Sic{1-22} \]
gehören sämtlich zu \(A'\), ebenso \(\mathfrak p_h\) und \(r_j\). Führen wir die folgenden Construktionen aus:
\[ \begin{array}{rl} 1.&\mathfrak p_i\mathfrak r_{i-1}=r_{i-1},\ (r_{i-1},p_{i-1})=\mathfrak p_{i-1},\ \mathfrak p_{i-1}\mathfrak r_{i-2}=r_{i-2},\ \ldots,\ (r_{h+1},p_{h+1})=\mathfrak p_{h+1},\ \mathfrak p_{h+1}\mathfrak p_h=r_h\equiv p_j,\\ &(p_j,r_j)=\mathfrak p_j,\ \mathfrak p_j\mathfrak r_{j-1}=r_{j-1},\ (r_{j-1},p_{j-1})=\mathfrak p_{j-1},\ \ldots,\ (r_{l+1},p_{l+1})=\mathfrak p_{l+1}.\\ 2.&\mathfrak p_i\mathfrak r_i=r_i,\ (r_i,p_{i+1})=\mathfrak p_{i+1},\ \ldots,\ (r_{l-1},p_l)=\mathfrak p_l,\ \mathfrak p_l\mathfrak p_{l+1}=r_l, \end{array} \]
\NFolio{1}{34}so gelten für die Elemente
\[ r_{i-1},\ r_i,\ \mathfrak p_{l+1},\ \mathfrak p_l,\ \mathfrak p_i,\ r_l \]
genau dieselben Betrachtungen wie im Falle IIa, wir werden daher hier zu derselben Aufgabe geführt wie dort. Der Fall IIc steht dem Falle IId dual gegenüber, er erfordert also keine neue Überlegung.

\paragraph{\S 14. Fall III.} Wir behandeln den Fall IIIa. Es ist
\[ \varepsilon_h=\mathfrak p_h,\quad \varepsilon_i=\mathfrak p_i,\quad \eta^h=p_h,\quad \eta^i=p_i\footnotemark \]
\footnotetext{Auf die unwesentlichen, die Art der Construktion in keiner Weise verändernden, Modifikationen, welche erforderlich sind, falls eines der Elemente \(\varepsilon_h\) und \(\varepsilon_i\) mit \(\mathfrak p_m\) identisch ist, gehen wir auch hier nicht näher ein.}
\[ \mathfrak p_h\equiv \mathfrak r_j,\quad \mathfrak p_i\equiv \mathfrak r_l,\quad p_h\equiv r_j,\quad p_i\equiv r_l\quad h<j<i<l. \]

Unter den in \(A'\) enthaltenen Elementen sind in unserem Falle auch die folgenden:
\[ \mathfrak r_h\ p_{h+1}\ \cdots\ p_j\mid p_{j+1}\ \mathfrak r_{j+1}\ \cdots\ \mathfrak r_{i-1}\mid \mathfrak r_i\ p_{i+1}\ \cdots\ p_l \]
ebenso \(\mathfrak p_{l+1}\).

Wir können nun folgende Construktionen ausführen:

1. Wir nehmen auf \(r_{h-1}\) den Punkt \(\mathfrak p_h\) beliebig an und ermitteln
\[ \mathfrak p_h\mathfrak r_h=r_h,\quad (r_h,p_{h+1})=\mathfrak p_{h+1},\ \ldots,\ (r_{j-1},p_j)=\mathfrak p_j. \]

2. Wir nehmen auf \(p_{j+1}\) den Punkt \(\mathfrak p_{j+1}\) willkürlich an und ermitteln
\[ \mathfrak p_{j+1}\mathfrak r_{j+1}=r_{j+1},\quad (r_{j+1},p_{j+2})=\mathfrak p_{j+2},\ \ldots,\ \mathfrak p_{i-1}\mathfrak r_{i-1}=r_{i-1}. \]

3. Wir legen durch \(\mathfrak r_i\) eine beliebige Gerade \(r_i\) und ermitteln
\[ (r_i,p_{i+1})=\mathfrak p_{i+1},\quad \mathfrak p_{i+1}\mathfrak r_{i+1}=r_{i+1},\ \ldots,\ (r_{l-1},p_l)=\mathfrak p_l,\quad \mathfrak p_l\mathfrak p_{l+1}=r_l. \]

Aus dieser Construktion ergiebt sich:

\NFolio{1}{35}Durchläuft \(\mathfrak p_h\) die Gerade \(r_{h-1}\), so beschreibt \(\mathfrak p_j\) auf \(p_j\) eine projektive Punktreihe.

Durchläuft \(\mathfrak p_{j+1}\) die Gerade \(p_{j+1}\), so beschreibt \(r_{i-1}\) einen projektiven Strahlbüschel um \(\mathfrak r_{i-1}\).

Dreht sich \(r_i\) um den Punkt \(\mathfrak r_i\), so beschreibt \(r_l\) einen projektiven Strahlbüschel um \(\mathfrak p_{l+1}\).

Berücksichtigen wir noch, dass die Punkte \(\mathfrak p_h\equiv \mathfrak r_j,\mathfrak p_j,\mathfrak p_{j+1}\) in einer Geraden \((r_j)\) liegen, und dass die Geraden \(r_{i+1}\)\Sic{1-23}, \(r_i\), \(r_l\equiv p_i\) durch einen Punkt \((\mathfrak p_i)\) gehen sollen — die einzigen nach unseren Construktionen in der Regel nicht erfüllten Cf.-Bedingungen, — so werden wir zu folgender Aufgabe geführt:

Es sind gegeben zwei projektive Punktreihen, eine zu einem Strahlbüschel projektive Punktreihe und zwei projektive Strahlbüschel. Es wird gefordert, entsprechende Elementenpaare von der Beschaffenheit zu ermitteln, dass die drei Punkte in einer Geraden liegen und die drei Geraden durch einen Punkt gehen. Auf dieselbe Aufgabe führt der Fall IIIb.

Aus ähnlichen Betrachtungen ergiebt sich, dass der Fall IIIc auf folgende Aufgabe führt:

Es sind drei Gradenpaare\Sic{1-24} \(a,a_1\); \(b,b_1\); \(c,c_1\) gegeben. Die Punkte von \(a\) sind auf die Punkte von \(a_1\), die Punkte von \(b\) auf die Punkte von \(b_1\), die Punkte von \(c\) auf die Punkte von \(c_1\) projektiv bezogen. Es sollen Punkte \(\mathfrak a,\mathfrak a_1\); \(\mathfrak b,\mathfrak b_1\); \(\mathfrak c,\mathfrak c_1\), welche bez. auf \(a,a_1\); \(b,b_1\); \(c,c_1\) gelegen sind, ermittelt werden in der Weise, dass \(\mathfrak a\) und \(\mathfrak a_1\), \(\mathfrak b\) und \(\mathfrak b_1\), \(\mathfrak c\) und \(\mathfrak c_1\) einander entsprechen und dass \(\mathfrak a,\mathfrak a_1\) und \(\mathfrak b\) in einer Geraden, \(\mathfrak b_1,\mathfrak c\) und \(\mathfrak c_1\) in einer zweiten Geraden liegen.

Der Fall IIId führt auf die dieser Aufgabe dual gegenüberstehende.

\paragraph{\S 15.} Es bleibt uns noch die Besprechung der beiden in § 9 ausgeschlossenen Fälle übrig.

Ist das Element \(\varepsilon_i\) durch die vorangehenden Elemente noch garnicht bestimmt, so muss \((i=m)\) \(\varepsilon_i\equiv \mathfrak p_m\) sein. Der Punkt \(\mathfrak r_{m-1}\) muss mit einer Ecke des letzten Polygons \NFolio{1}{36}identisch sein. Bewirken wir durch eine cyklische Vertauschung der Geraden des letzten Complexes, dass diese Ecke die erste des letzten Polygons wird, und ändern wir die Bezeichnung der Ecken und Seiten dieses Polygons so um, wie es der neuen Anordnung entspricht, so wird der vorher mit \(\mathfrak p_m\) bezeichnete Punkt jetzt etwa das Zeichen \(\mathfrak p_s\equiv \mathfrak r_t\) erhalten \((s>m,t\geq m)\). Man erkennt leicht, dass nun \(\varepsilon_h=\mathfrak p_m\equiv \mathfrak r_{m-1}\), \(\varepsilon_i=\mathfrak p_s\) oder \(=r_t\), \(\eta^i=p_s\) oder \(=\mathfrak r_t\), \(\eta^h=r_n=\eta\) wird, woraus sich ergiebt, dass wir einen der Fälle IIa oder IIc haben.

Ist das Element \(\varepsilon_h\) durch die vorhergehenden noch gar nicht bestimmt, so ist es erster Punkt des vorletzten oder letzten Polygons.

Es sei zunächst \(\varepsilon_h=\mathfrak p_h\) der erste Punkt des Polygons \(P_{k-1}\), dann ist \((i=m)\) \(\varepsilon_i=\mathfrak p_m\). Die Gerade \(p_h\) muss nun Seite eines der Polygone \(P_{k-1}\) oder \(P_k\) sein. Im ersteren Falle genügt es, eine Neuordnung der Complexe der Cf. in der Weise vorzunehmen, dass der Complex \(C_{k-1}\) an die letzte Stelle tritt — was immer möglich ist —; dann ist der vorliegende Fall auf den vorigen zurückgeführt.

Gehört die Gerade \(p_h\) dem letzten Complex an und ist \(p_h\equiv r_s\), also \(\mathfrak p_h\equiv \mathfrak r_s\) \((s>m)\), so haben wir folgende zu \(\mathfrak A'\)\Sic{1-25} gehörige Elemente
\[ \mathfrak r_h\ p_{h+1}\ \mathfrak r_{h+1}\ \cdots\ p_{m-1}\mid \mathfrak r_m\ p_{m+1}\ \cdots\ p_s\mid p_{s+1}\ \mathfrak r_{s+1}\ \cdots\ \mathfrak r_n. \]

Wir legen durch \(\mathfrak r_h\) die Gerade \(r_h\) beliebig hindurch und construieren folgende Elemente:
\[ (r_h,p_{h+1})=\mathfrak p_{h+1},\quad \mathfrak p_{h+1}\mathfrak r_{h+1}=r_{h+1},\ \ldots,\ (r_{m-2},p_{m-1})=\mathfrak p_{m-1}. \]

Wird nur\Sic{1-26} der Punkt \(\mathfrak r_{m-1}=\mathfrak p_m\) willkürlich gewählt, so ergiebt sich weiter:
\[ \begin{array}{rl} 1.&\mathfrak p_m\mathfrak r_m=r_m,\ (r_m,p_{m+1})=\mathfrak p_{m+1},\ \ldots,\ (r_{s-1},p_s)=\mathfrak p_s.\\ 2.&\mathfrak p_m\mathfrak r_n=r_n,\ (r_n,p_n)=\mathfrak p_n,\ \mathfrak p_n\mathfrak r_{n-1}=r_{n-1},\ \ldots,\ (r_{s+1},p_{s+1})=\mathfrak p_{s+1}.\\ 3.&\mathfrak p_m\mathfrak p_{m-1}=r_{m-1},\ (r_{m-1},r_h)=\mathfrak p_h\equiv \mathfrak r_s. \end{array} \]

Sollen alle Bedingungen der Cf. erfüllt sein, so müssen noch die Punkte \(\mathfrak p_s\), \(\mathfrak p_{s+1}\), \(\mathfrak r_s\) in einer Geraden \((r_s)\) liegen. \NFolio{1}{37}Man ersieht hieraus, dass dieser Fall zu derselben Aufgabe führt, wie der Fall Ia.

Den Fall, dass \(\varepsilon_h\) erster Punkt des letzten Polygons und nach Construktion der vorangegangenen Elemente noch ganz unbestimmt ist, wollen wir, um eine kurze Bezeichnung zu haben, „Fall IV“ benennen. Wir werden zeigen, dass dieser Fall sich stets durch cyklische Vertauschung der Geraden des letzten Complexes \(C_k\) auf einen der Fälle I oder II zurückführen lässt.

Jedes Element (Ecke, Seite) des letzten Polygons ist mit den beiden ihm benachbarten incident; dies gilt auch von dem ersten Punkt und der letzten Geraden des Polygons, wenn man diese Elemente als benachbarte auffasst. Es ist in unserem Falle das Element \(\varepsilon_h\) noch mit einem ihm nicht benachbarten Elemente incident, welches wir mit \(\eta_h\) bezeichnen; ebenso ist \(\varepsilon_i\) mit einem ihm nicht benachbarten Elemente \(\eta_i\) incident. Man erkennt leicht, dass von allen Ecken und Seiten des Polygons \(P_k\) nur die Elemente \(\varepsilon_h,\varepsilon_i,\eta_h,\eta_i\) die Eigenschaft haben, auch mit einem nicht benachbarten Elemente von \(P_k\) incident zu sein. Die Elemente \(\varepsilon_h,\varepsilon_i,\eta_h,\eta_i\) spielen daher eine ausgezeichnete Rolle, welche sie nicht verlieren, wenn die Geraden von \(C_k\) cyklisch vertauscht werden. Unter den Elementen \(\varepsilon_h,\varepsilon_i,\eta_h,\eta_i\) sind zwei Punkte und zwei Gerade; wir bezeichnen die Punkte mit \(\varepsilon_1\) und \(\varepsilon_2\), die durch \(\varepsilon_1\) gehende nicht benachbarte Gerade mit \(\eta_1\), die durch \(\varepsilon_2\) gehende nicht benachbarte Gerade mit \(\eta_2\). Die neu eingeführte Bezeichnung ist so zu verstehen, dass \(\varepsilon_1,\varepsilon_2,\eta_1,\eta_2\) immer diese ganz bestimmten Punkte und Geraden der Cf. angeben, unabhängig von der Stelle, welche dieselben infolge der Anordnung der Cf.-Elemente erhalten. Hingegen bezeichnen wir mit \(\varepsilon_h\) und \(\varepsilon_i\) (ohne den Indices \(h\) und \(i\) eine weitere Bedeutung beizulegen) bei den verschiedenen, durch cyklische Vertauschung der Geraden von \(C_k\) hervorgerufenen, Anordnungen das jedesmalige vorletzte resp. letzte Element, welches nach der Construction der vorangegangenen noch nicht bestimmt ist, ferner mit \(\eta_h\) und \(\eta_i\) die bez. mit \(\varepsilon_h\) \NFolio{1}{38}und \(\varepsilon_i\) incidenten aber nicht benachbarten Elemente. Aus der für die Elemente \(\varepsilon_1,\varepsilon_2,\eta_1,\eta_2\) charakteristischen Eigenschaft ergiebt sich, dass dieselben mit den Elementen \(\varepsilon_h,\varepsilon_i,\eta_h,\eta_i\) identisch sein müssen, nur wird die Reihenfolge, in welcher die Identitäten stattfinden, bei den cyklischen Vertauschungen sich verschieben. Doch kann diese Reihenfolge angegeben werden, sobald die Reihenfolge, in welcher die Elemente \(\varepsilon_1,\varepsilon_2,\eta_1,\eta_2\) auftreten, bekannt ist: Von diesen Elementen ist das zuerst auftretende mit \(\varepsilon_h\), von den übrigen dasjenige mit demselben Index mit \(\eta_h\), von den jetzt noch zurückbleibenden das vorausgehende mit \(\varepsilon_i\), das folgende mit \(\eta_i\) identisch. Es ist anch\Sic{1-27} leicht, jedesmal anzugeben, welcher Fall vorliegt. Wird einer der Punkte \(\varepsilon_1,\varepsilon_2\) erste Ecke des letzten Polygons, so haben wir den Fall IV, sonst tritt einer der Fälle I und II oder der Fall III ein, je nachdem die Indices der beiden zuerst auftretenden Elemente verschieden oder gleich sind.

Nehmen wir zunächst an, dass \(\varepsilon_1\) und \(\eta_2\) incident also auch benachbart sind, dann kann nicht zugleich \(\varepsilon_2\) auf \(\eta_1\) liegen, also können \(\varepsilon_2\) und \(\eta_1\) auch nicht benachbart sein. Bewirken wir durch eine cyklische Vertauschung, dass \(\eta_2\) die erste Seite von \(P_k\) wird, so ist \(\varepsilon_1\) entweder die zweite Ecke von \(P_k\), und wir haben einen der Fälle I und II, da \(\varepsilon_2\) und \(\eta_2\) nicht benachbart sind, oder \(\varepsilon_1\) wird die erste Ecke von \(P_k\). Im letzteren Falle können wir \(\eta_2\) zur letzten Seite von \(P_k\) machen; dann wird \(\varepsilon_1\) die letzte Ecke, die erste (\(\eta_2\) benachbarte) Ecke muss von \(\varepsilon_2\) verschieden sein. Diese Anordnung entspricht wieder einem der Fälle I und II.

Der Fall, dass der Punkf\Sic{1-28} \(\varepsilon_2\) auf der Geraden \(\eta_1\) liegt, ist von dem eben behandelten nur durch die Bezeichnung verschieden.

Wenn weder \(\varepsilon_1\) auf \(\eta_2\) noch \(\varepsilon_2\) auf \(\eta_1\) liegt, so können nicht zwei der Elemente \(\varepsilon_1,\varepsilon_2,\eta_1,\eta_2\) benachbart sein. Es ist daher möglich, durch cyklische Vertauschung der Geraden von \(C_k\) die Elemente \(\varepsilon_1,\varepsilon_2,\eta_1,\eta_2\) aus der Reihenfolge, in welcher sie auftreten, in jede andere überzuführen, welche aus der bestehenden durch cyklische Vertauschung gewonnen \NFolio{1}{39}werden kann. Machen wir zuerst \(\eta_1\), dann \(\eta_2\) zur ersten Seite von \(P_k\), so ist beidemal der Fall IV ausgeschlossen. Dass wir bei beiden Anordnungen den Fall III erhalten, ist nur dann möglich, wenn die betrachteten Elemente in der Reihenfolge \(\eta_1,\varepsilon_1,\eta_2,\varepsilon_2\) (resp. einer durch cyklische Vertauschung aus dieser abgeleiteten) auftreten. Machen wir jetzt aber z. B. \(\varepsilon_1\) zum zweiten Punkt von \(P_k\), so erhalten die Elemente die Reihenfolge \(\varepsilon_1\ \eta_2\ \varepsilon_2\ \eta_1\), und wir haben den Fall II.

Hiermit ist erwiesen, dass der Fall IV sich immer auf einen der Fälle I und II zurückführen lässt.

\paragraph{\S 16.} Man erkennt leicht, dass in den Fällen I und II das gesuchte Element \(\varepsilon_i\) Punkt oder Tangente einer durch die vorangegangene Construktion bestimmten Kurve dritter Ordnung resp. Klasse sein muss.

Wir kommen zunächst auf die Aufgabe zurück, auf welche wir bei der Besprechung des Falles Ia geführt wurden, und wollen jetzt die Mittelpunkte \((\mathfrak r_{i-1},\mathfrak r_i,\mathfrak p_{l+1})\) der drei Strahlbüschel mit \(\mathfrak A,\mathfrak B,\mathfrak C\), die Träger der drei Punktreihen mit \(A,B,C\) bezeichnen so, dass der Strahlbüschel \(\mathfrak A\) auf die Punktreihe \(A\), der Strahlbüschel \(\mathfrak B\) auf die Punktreihe \(B\), der Strahlbüschel \(\mathfrak C\) auf die Punktreihe \(C\) projektiv bezogen ist. Bezeichnet \(\mathfrak p\) einen in der Ebene variabelen Punkt und wird
\[ \mathfrak p\mathfrak A=a, \quad \mathfrak p\mathfrak B=b, \quad \mathfrak p\mathfrak C=c \]
gesetzt, sind endlich \(\mathfrak a,\mathfrak b,\mathfrak c\) die den Geraden \(a,b,c\) bez. auf den Punktreihen \(A,B,C\) zugeordneten Punkte, so sind diejenigen Punkte \(\mathfrak p\) zu ermitteln, für welche die Punkte \(\mathfrak a,\mathfrak b,\mathfrak c\) in einer Geraden liegen. Durchläuft nun \(\mathfrak p\) eine gerade Punktreihe, so beschreiben die Geraden \(a,b,c\) Strahlbüschel, die Punkte \(\mathfrak a,\mathfrak b,\mathfrak c\) Punktreihen, welche zu der von \(\mathfrak p\) beschriebenen also auch unter einander projektiv sind. Es werden also auf den Geraden \(A,B,C\), deren Punkte projektiv auf einander bezogen sind, solche Tripel zugeordneter Punkte gesucht, die in einer Geraden liegen. Indem \(\mathfrak p\) die gerade Punktreihe durchläuft, bewegt sich die Gerade \(\mathfrak a\mathfrak b\) \NFolio{1}{40}so, dass sie fortwährend einen Kegelschnitt \(\mathfrak K\), die Gerade \(\mathfrak a\mathfrak c\) so, dass sie einen Kegelschnitt \(\mathfrak K'\) berührt. Wenn die Punkte \(\mathfrak a,\mathfrak b,\mathfrak c\) in einer Geraden liegen, so ist dieselbe gemeinsame Tangente der beiden Kegelschnitte. Nun haben \(\mathfrak K\) und \(\mathfrak K'\) ausser \(a\)\Sic{1-29} im allgemeinen höchstens drei gemeinsame Tangenten. Hieraus folgt, dass die von \(\mathfrak p\) durchlaufene Gerade höchstens drei Punkte enthält, welchen die gewünschte Eigenschaft zukommt. Der geometrische Ort aller Punkte von der verlangten Beschaffenheit ist also eine Kurve dritter Ordnung. Nehmen wir an, wir hätten zwei Punkte \(\mathfrak p_1\) und \(\mathfrak p_2\) dieser Curve, so wird die Gerade \(\mathfrak p_1\mathfrak p_2\) noch einen dritten Punkt \(\mathfrak p_3\) der Kurve enthalten, welcher linear construiert werden kann. Wie sich nämlich aus dem vorstehenden ergiebt, kann diese Aufgabe zurückgeführt werden auf die Aufgabe: die vierte gemeinsame Tangente zweier algebraisch eindeutig bestimmter Kegelschnitte \(\mathfrak K\) und \(\mathfrak K'\) zu konstruieren, wenn drei gemeinsame Tangenten \(t_1,t_2,t_3\), bekannt sind. Zwei dieser Tangenten: \(t_1\) und \(t_2\) werden von den übrigen Tangenten des Kegelschnittes \(\mathfrak K\) in projektiven Punktreihen geschnitten, ebenso von den Tangenten des Kegelschnittes \(\mathfrak K'\). Hierdurch werden also die Punkte von \(t_2\) in doppelter Weise projektiv auf die Punkte von \(t_1\) bezogen. Wir haben daher auf \(t_1\) zwei (incidente) projektive Punktreihen, ein Doppelpunkt derselben ist der Schnittpunkt \((t_1,t_3)\), der andere kann daher durch lineare Construktion ermitttelt\Sic{1-30} werden. Dem so gewonnenen Punkte entspricht auf \(t_2\) ein und derselbe Punkt in doppelter Weise, und die Verbindungslinie der beiden Punkte ist die gesuchte vierte gemeinsame Tangente. Den Schnittpunkten \(\mathfrak a_3,\mathfrak b_3,\mathfrak c_3\) dieser Tangente mit den Geraden \(A,B,C\) entsprechen in den Strahlbüscheln \(\mathfrak A,\mathfrak B,\mathfrak C\) bez. die Geraden \(a_3,b_3,c_3\), welche durch den gesuchten Punkt \(\mathfrak p_3\) der Geraden \(\mathfrak p_1,\mathfrak p_2\) hindurchgehen.

Zu jedem Punkte \(\mathfrak p\) der verlangten Art gehört eine Gerade \(g=\mathfrak a\mathfrak b\mathfrak c\), und die Gesamtheit dieser Geraden umhüllt eine Kurve dritter Klasse. Wie aus zwei Punkten der Kurve dritter Ordnung der auf ihrer Verbindungsgeraden \NFolio{1}{41}gelegene dritte Punkt durch lineare Construktion gewonnen werden kann, so kann aus zwei Tangenten der Klassenkurve die dritte durch ihren Schnittpunkt gehende Tangente linear construiert werden. Diese liefert zugleich wieder einen neuen Punkt der Ordnungskurve.

Es ist unmittelbar ersichtlich, dass man in den Fällen Ib, c, d durch ganz analoge Construktionen zu neuen Elementen der betreffenden Kurven geführt wird, aber auch der Fall II wird durch ähnliche Betrachtungen erledigt. Sind nämlich \(\mathfrak A\) und \(\mathfrak B\) die Mittelpunkte der beiden in Betracht kommenden Strahlbüschel, \(A\) und \(B\) die Träger der beiden Punktreihen, von denen die erste auf den ersten Strahlbüschel, die zweite auf den zweiten projektiv bezogen ist, ist ferner \(\mathfrak p\) ein in der Ebene veränderlicher Punkt,
\[ \mathfrak p\mathfrak A=a, \quad \mathfrak p\mathfrak B=b, \]
\(\mathfrak a\) der dem Strahle \(a\) zugeordnete Punkt der Geraden \(A\), \(\mathfrak b\) der dem Strahle \(b\) zugeordnete Punkt der Geraden \(B\), so ist \(\mathfrak a\mathfrak b=g\) die dem Punkte \(\mathfrak p\) zugehörige Gerade. Beschreibt nun \(\mathfrak p\) eine gerade Punktreihe, so durchlaufen \(\mathfrak a\) und \(\mathfrak b\) projektive Punktreihen auf \(A\) und \(B\). Es wird daher dreimal vorkommen, dass die Punkte \(\mathfrak p,\mathfrak a,\mathfrak b\) in einer Geraden liegen, oder dass die Gerade \(g\) durch \(\mathfrak p\) hindurchgeht, und wir können, sobald auf der von \(\mathfrak p\) durchlaufenen Geraden zwei Punkte bekannt sind, für welche \(g\) durch \(\mathfrak p\) geht, den dritten derartigen Punkt durch lineare Construktion ermitteln.

Eine andere Methode, zu neuen Elementen der Kurve zu gelangen, ist die, dass man in einem Punkte die Tangente construiert und ihren Schnittpunkt mit der Kurve ermittelt, oder dass man, wenn es sich um die Tangenten einer Klassenkurve handelt, den Berührungspunkt der Tangente und die von diesem Punkte noch ausgehende Tangente ermittelt.

Alle diese Construktionen setzen voraus, dass man bereits Elemente der Kurve kennt. Dies ist aber der Fall. So erkennt man leicht, dass z. B. im Falle Ia die Punkte \(\mathfrak A,\mathfrak B,\mathfrak C\) \NFolio{1}{42}der gesuchten Kurve angehören. Im Falle II gilt von den Punkten \(\mathfrak A\) und \(\mathfrak B\) dasselbe, ein dritter Punkt lässt sich leicht angeben. Dem Schnittpunkte der Geraden \(A\) und \(B\) entspricht nämlich sowohl eine Gerade des Punktes \(\mathfrak A\) als auch eine solche des Punktes \(\mathfrak B\); diese schneiden sich in einem Punkte \(\mathfrak C\) der gesuchten Kurve. Ebenso entspricht der Geraden \(\mathfrak A\mathfrak B\) sowohl auf \(A\) als auch auf \(B\) ein Punkt; die Verbindungsgerade \(C\) dieser Punkte ist eine Tangente der Klassenkurve, deren Tangenten den Punkten der Ordnungskurve zugeordnet sind. Die dritten auf den Seiten des Dreiecks \(\mathfrak A,\mathfrak B,\mathfrak C\) gelegenen Punkte der Kurve dritter Ordnung sind die Schnittpunkte
\[ (\mathfrak B\mathfrak C,A),\quad (\mathfrak C\mathfrak A,B),\quad (\mathfrak A\mathfrak B,C). \]

\paragraph{\S 17.} Ganz anders liegen die Verhältnisse in den Fällen III. Die Betrachtung der Aufgabe, auf welche wir gelegentlich der Besprechung des Falles IIIc geführt wurden, lässt leicht erkennen, dass die Construktion von Punkten der verlangten Art allein mit Hilfe des Lineals im allgemeinen nicht möglich ist. Man erkennt dies schon daraus, dass es vorkommen kann, — und dieser Fall ist kein spezieller — dass ein reelles System von derartigen Punkten überhaupt nicht existiert. Wir nehmen die in § 14 eingeführte Bezeichnung wieder auf, verstehen aber unter \(\mathfrak a,\mathfrak a_1\); \(\mathfrak b,\mathfrak b_1\), \(\mathfrak c,\mathfrak c_1\) zunächst variabele Paare zugeordneter Punkte auf den Geraden \(a,a_1\); \(a\)\Sic{1-31}, \(b_1\); \(c,c_1\); es ist dann leicht folgendes zu erkennen:

Die Gesamtheit der Geraden \(\mathfrak a\mathfrak a_1\) umhüllt einen Kegelschnitt \(\mathfrak K\), die Gesamtheit der Geraden \(\mathfrak c\mathfrak c_1\) einen Kegelschnitt \(\mathfrak K_1\). Wenn nun die Gerade \(b\) den Kegelschnitt \(\mathfrak K\), die Gerade \(b_1\) den Kegelschnitt \(\mathfrak K_1\) in reellen Punkten schneidet, so zerfällt jede dieser Geraden in zwei Teile (\(b'\ b''\) und \(b'_1\ b_1''\)) derartig, dass von den Punkten des einen Teiles \((b',b_1')\) reelle, von den Punkten des anderen Teiles \((b'',b_1'')\) imaginäre Tangenten an die zugehörigen Kegelschnitte gehen. Ist nun die projektive Zuordnung der Punkte von \(b\) und \(b_1\) eine solche, dass der der Strecke \(b'\) entsprechende Teil von \(b_1\) ganz in die Strecke \(b_1''\) hineinfällt, so giebt es \NFolio{1}{43}kein Paar entsprechender Punkte \(\mathfrak b\) und \(\mathfrak b_1\), von denen der erste an den Kegelschnitt \(\mathfrak K\), der zweite an den Kegelschnitt \(\mathfrak K_1\) reelle Tangenten entsendet. Hieraus folgt die obige Behauptung ohne Weiteres. Ganz ebenso ist die Unmöglichkeit einer linearen Construktion in den Fällen IIIa, b, d zu erkennen.

\paragraph{\S 18.} Wir haben gesehen, dass es möglich ist, jede beliebige Cf.~\(n_3\) (welche nicht zerfällt) vermittelst linearer Construktion unter Hinzunahme von höchstens einer quadratischen zu construieren. Die angegebene Construktion ist eine ganz allgemeine, d. h.
\Li{1)}{jede durch eine solche Construktion erhaltene Figur ist eine Cf. der verlangten Art und}
\Li{2)}{jede Cf. der verlangten Art ist unter den durch solche Construktion herstellbaren Figuren enthalten.}

Soll auch die zweite Bedingung erfüllt sein, so ist die angegebene Construktion so zu verstehen, dass in allen Fällen, in denen zwei Gerade, deren Schnittpunkt ermittelt werden soll, zusammenfallen, an die Stelle des Schnittpunktes irgend ein Punkt dieser Geraden tritt und dass ebenso in allen Fällen, in denen zwei Punkte, deren Verbindungsgerade ermittelt werden soll, zusammenfallen, an die Stelle der Verbindungsgeraden eine beliebige durch diese Punkte gehende Gerade tritt.

Ueberhaupt dürfen bei der Construktion die speziellen Fälle nicht ausgeschlossen werden. Die Aufgabe, eine allgemeine Construktion anzugeben, welche alle Cff. der verlangten Art liefert, in denen nicht verschiedene Cf.-Punkte oder Cf.-Gerade zusammenfallen, ist von der von uns behandelten durchaus verschieden. Bei vielen Cff. zeigt es sich überdies, dass stets gewisse ihrer Geraden oder Punkte zusammenfallen müssen. Eine dieser Cff. ist die von Schroeter angegebene
\[ \text{Cf.}\ 10_3 \left\{ \begin{array}{rrrrrrrrrr} 1&1&1&2&2&3&3&4&5&8\\ 2&4&6&4&5&6&7&6&7&9\\ 3&5&7&8&9&8&9&10&10&10 \end{array} \right. \]

Will man eine Cf.~\(n_3\) linear construieren, so hat man bei ihrer Zerlegung in Polygone und der Anordnung dieser \NFolio{1}{44}Polygone darauf zu achten, dass der Fall III vermieden wird, da dieser Fall es in der Regel unmöglich macht, die Construktion der Cf. allein mit Hilfe des Lineals zu Ende zu führen. Da es in vielfacher Weise möglich ist, die Elemente des Schemas der Cf. so anzuordnen, dass jede Horizontalreihe jedes Element einmal enthält, da es ferner beliebig ist, welche beiden Horizontalreihen zur Bildung der Polygone verwandt werden, da endlich auch die Reihenfolge der Polygone und der Geraden innerhalb derselben verschiedenartig festgesetzt werden kann, so wird es in den meisten Fällen möglich sein, einen der Fälle I und II herbeizuführen. Ob dies bei jeder Cf. möglich ist oder ob es auch solche Cff. giebt, bei denen jede Anordnung auf den Fall III führt, konnte bisher nicht entschieden werden.

Bei den meisten Cff. scheint es möglich zu sein, durch verschiedene Anordnung ihrer Elemente jeden beliebigen der Fälle I, II, III herbeizuführen. Ordnen wir in der § 2 behandelten Cf. \(20_3\) die Elemente in folgender Weise an:
\[ \begin{array}{c} \begin{array}{rrr@{\hspace{2.4em}}rrrrrrrr} 10&3&12&7&14&8&16&13&5&2&15\\ 18&5&13&20&6&19&12&4&7&14&11\\ 5&13&18&6&19&12&4&7&14&11&20 \end{array}\\[1.8em] \begin{array}{rrrrrrrrr} 19&1&6&17&4&20&11&9&18\\ 15&3&10&8&1&9&17&16&2\\ 3&10&8&1&9&17&16&2&15 \end{array} \end{array} \]
so ergiebt sich
\[ \varepsilon_h=\Col{17}{18}{1}\Sic{1-32},\quad \varepsilon_i=9,\quad \eta^h=17,\quad \eta^i=\Col{9}{16}{2} \]
(Fall I).

Bei der folgenden Anordnung:
\[ \begin{array}{c} \begin{array}{rrr@{\hspace{2.4em}}rrrrrrrr} 10&3&12&7&14&8&16&13&5&2&15\\ 18&5&13&20&6&19&12&4&7&14&11\\ 5&13&18&6&19&12&4&7&14&11&20 \end{array}\\[1.8em] \begin{array}{rrrrrrrrr} 11&9&18&19&1&6&17&4&20\\ 17&16&2&15&3&10&8&1&9\\ 16&2&15&3&10&8&1&9&17 \end{array} \end{array} \]
ergiebt sich
\[ \varepsilon_h=\Col{9}{16}{2},\quad \varepsilon_i=\Col{1}{3}{10},\quad \eta^i=1,\quad \eta^h=9 \]
\NFolio{1}{45}(Fall II).

Bei einer dritten Anordnung
\[ \begin{array}{c} \begin{array}{rrrrrrrr@{\hspace{2.4em}}rrrrrrrrr} 7&14&8&16&13&5&2&15&19&1&6&7\Sic{1-33}&4&20&11&9&8\Sic{1-34}\\ 20&6&19&12&4&7&14&11&15&3&10&8&1&9&17&16&2\\ 6&19&12&4&7&14&11&20&3&10&8&1&9&17&16&2&15 \end{array}\\[1.8em] \begin{array}{rrr} 10&3&12\\ 18&5&13\\ 5&13&18 \end{array} \end{array} \]
endlich wird:
\[ \varepsilon_h=9,\quad \eta^h=\Col{9}{16}{2},\quad \varepsilon_i=18,\quad \eta^i=\Col{12}{13}{18} \]
(Fall III).

Alle diese drei Anordnungsweisen gehen aus einer einzigen Zerlegung der Cf. hervor, nämlich aus der in § 2 zuerst ermittelten Zerlegung in die Polygone
\[ 1\;\;9\;\;17\;\;16\;\;2\;\;15\;\;3\;\;10\;\;8;\quad 4\;\;7\;\;14\;\;11\;\;20\;\;6\;\;19\;\;12;\quad 5\;\;13\;\;18. \]

Die Fälle I und II führten zu der Aufgabe, von einer eindeutig bestimmten Kurve dritter Ordnung, von welcher gewisse Punkte bekannt sind, weitere Punkte durch lineare Construktion zu ermitteln (sowie auf die dual gegenüberstehende Aufgabe). Im allgemeinen genügt es schon, einen Punkt der Kurve zu kennen, um aus demselben beliebig viele andere abzuleiten, welche die ganze Kurve oder einen Zweig derselben so überdecken, dass alle Entfernungen je zweier aufeinanderfolgender kleiner sind als eine beliebig klein gegebene Strecke. In besonderen Fällen ist es aber, selbst wenn drei Punkte einer eindeutig bestimmten Kurve ohne Duppelpunkt\Sic{1-35} bekannt sind, unmöglich, durch lineare Construktionen irgend einen anderen Punkt der Kurve zu ermitteln. Es wird daher bei jeder Cf. die Anwendbarkeit der angegebenen Methoden zur linearen Herstellung noch einer besonderen Prüfung bedürfen.

\section*{Vita.} \NFolio{1}{46}Natus sum, Ernestus Steinitz, in vico, qui appellatur Laurahuette, d. XIII Iunii a. h. s. LXXI, patre Sigismundo, quem morte mihi ereptum valde lugeo, matre Augusta e gente Cohn. Postquam per decem annos Vratislaviae gymnasium Friderici frequentavi, maturitatis testimonium (a. h. s. LXXXX) adeptus sum. Paulo post in ordinem philosophorum receptus per octo semestria studiis praecipue mathematicis operam dedi primum Vratislaviae deinde Berolini, tum rursus Vratislaviae. Audivi viros illustrissimos: Baeumker, Dieterici, Hintze, Lipps, London, Meyer, Milch, Rosanes, Schmarsow, Schroeter (Vratislaviae); Aegidi, Delbrueck, Ebbinghaus, Frobenius, Fuchs, Grimm, Knoblauch, Kronecker, Planck, Schwarz (Berolini). Quibus omnibus viris gratias ago quam maximas, imprimis Iacobo Rosanes, quem summa cum benevolentia studiis meis favisse pio animo confiteor.

\section*{Thesen.}
\NFolio{1}{47}\Li{1.}{Die Elemente der Zahlentheorie sollten schon auf der Schule gelehrt werden.}
\Li{2.}{Die Wiedereinführung der lateinischen Sprache als Schriftsprache hätte für die mathematischen Wissenschaften viele Vorteile.}
\Li{3.}{Die Geometrie von \(n\) Dimensionen hat als mathematische Disciplin nicht weniger Realität wie die Geometrie von drei Dimensionen.}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{2}{1897}{\texorpdfstring{Über die Unmöglichkeit, gewisse Configurationen \(n_3\) in einem geschlossenen Zuge zu durchlaufen}{Über die Unmöglichkeit, gewisse Configurationen n₃ in einem geschlossenen Zuge zu durchlaufen}}
\PaperTitle{Über die Unmöglichkeit, gewisse Configurationen \(n_3\) in einem geschlossenen Zuge zu durchlaufen.}\SourceLine{Monatshefte für Mathematik und Physik 8 (1897), 293--296}

\begin{center} \NFolio{2}{293}Von Ernst Steinitz in Berlin. \end{center}

Die gewöhnlich von den \Cff\ \(n_3\) gegebene Definition gestattet es, zwei Configurationen \Cf\ \(m_3\) und \Cf\ \(m'_3\) als eine einzige \Cf\ \((m+m')_3\) aufzufassen. Wir wollen hieran festhalten und eine \Cf\ \(n_3\), welche sich in solcher Weise aus zwei \Cff\ zusammensetzt, „zerlegbar“ nennen.

Man kann die Eigenschaft einer \Cf\ \(n_3\), zerlegbar oder nicht zerlegbar zu sein, noch etwas anders darstellen. Jede Gerade der \Cf\ \(n_3\) besitzt 3 \Cf-Strecken oder kürzer „Strecken“, worunter die Verbindungen je zweier ihrer Punkte zu verstehen sind. Wir bezeichnen einen gebrochenen Linienzug, welcher sich aus Strecken zusammensetzt, als einen „Weg“, und nennen zwei Punkte „zusammenhangend“, wenn es möglich ist, von dem einen zu dem anderen auf einem Wege zu gelangen. Dann ist klar, dass zwei Punkte, die mit einem dritten zusammenhangen, auch miteinander zusammenhangen, und wenn wir eine \Cf\ \(n_3\) als zusammenhangend bezeichnen, wenn zwischen allen ihren Punkten Zusammenhang besteht, so ist eine zerlegbare \Cf\ \(n_3\) sicherlich unzusammenhangend; es ist aber auch leicht zu sehen, dass eine unzerlegbare \Cf\ \(n_3\) zusammenhangend ist.

Für \(n=7,8,9,10\) hat wohl zuerst Herr Schröter\footnote{Göttinger Nachrichten, 1889.} den Nachweis geführt, dass sich jede \Cf\ \(n_3\) in \emph{einem} geschlossenen Zuge durchlaufen lässt und sich demnach als ein sich selbst ein- und umbeschriebenes \(n\)-Eck darstellt, dessen Ecken die Punkte der \Cf\ sind, während jede der \(n\) Geraden eine ihrer drei Strecken als Seite liefert. Für \(n=11\) ist mir der Nachweis desselben Satzes gelungen; dass aber dieser Satz nicht, wie Herr S. Kantor\footnote{Wiener Sitzungsberichte, Bd. 84, II. S. 1305.} meint, für beliebiges \(n\) richtig ist, soll im Folgenden gezeigt werden.

Zunächst leuchtet ein, dass eine zerlegbare \Cf\ gewiss nicht in einem Zuge durchlaufen werden kann; aber auch wenn man von dieser trivialen Wahrheit absieht, bleibt der Kantor'sche Satz unrichtig. Um dies nachzuweisen, schicken wir einige Hilfsbetrachtungen voran.

Lehrsatz: \emph{Enthält eine zusammenhangende \Cf\ \(n_3\) die \Cf-Gerade 1, 2, 3, so ist es möglich, von jedem Punkte der \Cf\ zum Punkte 1 zu gelangen, ohne die Strecken 12 oder 13 zu benutzen.} (Anders ausgedrückt: \emph{Der Zusammenhang der Figur wird nicht aufgehoben, wenn man die Strecken 12 und 13 vernichtet.})

\emph{\NFolio{2}{294}Beweis.} Angenommen, es existierten auch Punkte, von denen aus man zu 1 nicht gelangen kann, ohne eine der Strecken 21 oder 31 zu beschreiten, so wollen wir die Gesammtheit dieser Punkte mit \(\mathfrak B\), die Gesammtheit der übrigen mit \(\mathfrak A\) bezeichnen. Dann gehören die Punkte 2 und 3 zu \(\mathfrak B\). Ist nämlich \(\mathfrak b\) irgend ein Punkt von \(\mathfrak B\), so giebt es, da die \Cf\ \(n_3\) zusammenhängt, einen von \(\mathfrak b\) nach 1 führenden Weg, von dem wir annehmen können, dass er den Punkt 1 nicht schon vor seinem Abschluss einmal erreicht. Nun muss dieser Weg aber nach Annahme eine der Strecken 21, 31, z.\,B. 21 enthalten, und da er den Punkt 1 erst bei seinem Abschluss erreicht, so muss 21 die letzte Strecke des Weges sein, und es wird daher der von \(\mathfrak b\) bis 2 führende Theil des Weges keine der Strecken 21, 31 enthalten. Gehörte nun einer der Punkte 2, 3 und also auch (weil sie durch die Strecke 23 verbunden sind) der andere der Gesammtheit \(\mathfrak A\) an, so könnte man von 2 nach 1, also auch von \(\mathfrak b\) nach 1 auf einem Wege gelangen, welcher keine der Strecken 21, 31 enthält. Das aber widerspricht der Voraussetzung, dass \(\mathfrak b\) zu \(\mathfrak B\) gehört. Wir bezeichnen nun mit \(A\) die Gesammtheit aller derjenigen Geraden, welche wenigstens einen Punkt von \(\mathfrak A\) enthalten, schließen aber hierbei die Gerade 1, 2, 3 aus, weil diese nach Vernichtung der Strecken 21, 31 eigentlich nur die beiden zu \(\mathfrak B\) gehörigen Punkte 2, 3 enthält. Dann ist sofort zu ersehen, dass nicht nur \emph{ein}, sondern \emph{jeder} Punkt irgend einer Geraden von \(A\) zu \(\mathfrak A\) gehört. Zählen wir daher, wie oft es vorkommt, dass irgend ein Punkt von \(\mathfrak A\) auf einer Geraden von \(A\) liegt, so wird die gesuchte Zahl gleich
\[ 3g \]
sein, wenn \(g\) die Anzahl der Geraden von \(A\) bedeutet. Dieselbe Zahl lässt sich aber noch anders bestimmen. Durch jeden Punkt von \(\mathfrak A\) gehen drei Gerade hindurch, welche nach Definition zu \(A\) gehören; ausgenommen ist nur der Punkt 1, durch ihn gehen nur zwei Gerade von \(A\), während die dritte, nämlich 1, 2, 3 nicht zu \(A\) gehört. Ist demnach \(\nu\) die Anzahl der zu \(\mathfrak A\) gehörigen Punkte, so wird die gesuchte Zahl gleich
\[ 3\nu-1 \]
sein, und wir erhalten die Gleichung
\[ 3g=3\nu-1 \]
welche offenbar unmöglich ist. Damit fällt aber die Annahme der Existenz solcher Punkte, von denen aus der Punkt 1 ohne Benutzung einer der Strecken 21, 31 nicht zu erreichen wäre.

Es seien nun \BCf\ \(n_3\) und \BCf\ \(m_3\) zwei bestimmte \emph{zusammenhangende} \Cff\ Die erste, deren Punkte wir mit \(1,2,\ldots,n\) bezeichnen, möge die Gerade 1, 2, 3, die zweite, deren Punkte wir mit \(1',2',\ldots,m'\) bezeichnen, die Gerade \(1',2',3'\) enthalten. Beide \Cff\ zusammen können wir als eine \Cf\ \((m+n)_3\) auffassen, welche natürlich nicht zusammenhängt. Denken wir uns aus der Geraden 1, 2, 3 den Punkt 1 entfernt und durch \(1'\), aus der Geraden \(1',2',3'\) \NFolio{2}{295}den Punkt \(1'\) entfernt und durch 1 ersetzt, so haben wir offenbar wieder das Schema einer bestimmten \Cf\ \((m+n)_3\), welche wir mit \BCf\ \((m+n)_3\) bezeichnen wollen, und es soll nun gezeigt werden, dass diese \BCf\ \((m+n)_3\) zusammenhängt.

Da die \BCf\ \(n_3\) nach Annahme zusammenhangend ist, so kann man von jedem ihrer Punkte zum Punkte 1 gelangen auf einem Wege, welcher die Strecken 21, 31 nicht enthält. Derselbe Weg existiert aber auch innerhalb der \BCf\ \((m+n)_3\); denn diese \Cf\ enthält alle Strecken der \BCf\ \(n_3\) mit Ausnahme von 21 und 31, welche durch \(21'\) und \(31'\) ersetzt wurden. Es stehen daher innerhalb der \BCf\ \((m+n)_3\) die durch die ungestrichenen Ziffern bezeichneten Punkte sämmtlich mit dem Punkt 1 und also auch untereinander im Zusammenhange. Dasselbe ergiebt sich für die durch gestrichene Ziffern bezeichneten Punkte der \BCf\ \((m+n)_3\), wenn man die Voraussetzung berücksichtigt, dass die \BCf\ \(m_3\) zusammenhängt. Da endlich die Strecken \(21'\), \(31'\), \(2'1\), \(3'1\) einen Übergaug\Sic{2-1} zwischen den Punkten der ersten und zweiten Kategorie vermitteln, so ist klar, dass alle Punkte der \BCf\ \((m+n)_3\) zusammenhangen. W.\,z.\,b.\,w.

Betrachten wir jetzt ein etwa existierendes zusammenhangendes \((m+n)\)-Eck, welches die Geraden und Punkte der \BCf\ \((m+n)_3\) als Seiten, bezw. Ecken enthält, so ist klar, dass in dem Schema dieses \((m+n)\)-Ecks Übergänge von gestrichenen zu ungestrichenen Ziffern und umgekehrt, enthalten sind. Es existieren aber im Ganzen nur die 4 Übergangsstrecken \(21'\), \(31'\), \(2'1\), \(3'1\), und da \(21'\) und \(31'\) derselben \Cf-Geraden angehören, so kann nur eine dieser beiden Strecken und aus dem nämlichen Grunde nur eine der Strecken \(2'1\), \(3'1\) als Seite des \((m+n)\)-Ecks auftreten. Aus alledem folgt, dass von den Strecken \(21'\) und \(31'\) eine und nur eine und ebenso von den Strecken \(2'1\) und \(3'1\) eine und nur eine eine Seite des \((m+n)\)-Ecks bildet, \emph{dass daher die Strecken 23 und \(2'3'\)} (da sie auch den Geraden \(1',2,3\) und \(1,2',3'\) angehören) \emph{sicherlich nicht Seiten des \((m+n)\)-Ecks sind.}

Hiermit ist erwiesen:

\emph{(1) Es existieren solche zusammenhangende \Cff, welche Strecken enthalten, die in keinem alle Geraden und Punkte der \Cf\ enthaltenden, einfachen, geschlossenen Linienzuge als Strecke auftreten können.}

Nehmen wir an, dass die \BCf\ \((m+n)_3\) sich in einem Zuge durchlaufen lasse, und dass die Strecke \(21'\) als Polygonseite auftrete, dann hat das Polygon offenbar folgendes Schema:

\begin{center} \begin{tikzpicture}[x=0.78cm,y=0.78cm] \node at (1.3,1.25) {\small gestr. Ziffern}; \node at (5.1,1.25) {\small ungestr. Ziffern}; \node at (8.9,1.25) {\small gestr. Ziffern}; \draw[decorate,decoration={brace,amplitude=3.5pt}] (0.0,0.95) -- (2.6,0.95); \draw[decorate,decoration={brace,amplitude=3.5pt}] (3.0,0.95) -- (7.2,0.95); \draw[decorate,decoration={brace,amplitude=3.5pt}] (7.6,0.95) -- (10.1,0.95); \draw[dotted,thick] (0,0) -- (2.45,0); \node at (2.75,0) {\(1'\)}; \node at (3.25,0) {\(2\)}; \draw[dotted,thick] (3.55,0) -- (6.75,0); \node at (7.05,0) {\(1\)}; \draw[dotted,thick] (7.35,0) -- (10.1,0); \draw[dotted,thick] (0,-0.15) -- (0,-1.2); \draw[dotted,thick] (10.1,-0.15) -- (10.1,-1.2); \draw[dotted,thick] (0,-1.2) -- (10.1,-1.2); \end{tikzpicture} \end{center}

\NFolio{2}{296}und man erkennt hieraus mit Leichtigkeit, dass das Schema

\begin{center} \begin{tikzpicture}[x=0.78cm,y=0.78cm] \node at (2.0,1.0) {\small ungestr. Ziffern}; \draw[decorate,decoration={brace,amplitude=3.5pt}] (0.0,0.72) -- (4.0,0.72); \node at (0,0) {\(2\)}; \draw[dotted,thick] (0.35,0) -- (3.2,0); \node at (3.55,0) {\(1,\)}; \end{tikzpicture} \end{center}

weil in der \BCf\ \(n_3\) die Punkte 2 und 1 verbunden sind, ein alle Geraden und Punkte der \BCf\ \(n_3\) enthaltendes \(n\)-Eck darstellt. Also:

\emph{(2) Lässt sich die \BCf\ \((m+n)_3\) in einem einfachen geschlossenen Linienzuge durchlaufen, welcher die Strecke \(21'\) enthält, so lässt sich die \BCf\ \(n_3\) in einem einfachen Zuge durchlaufen, welcher die Strecke 21 enthält.}

Wir wollen nun annehmen, dass bereits unsere \BCf\ \(n_3\) eine \Cf\ von der Art sei, wie sie unter (1) beschrieben ist und zwar, dass die Strecke 21 in keinem die \BCf\ \(n_3\) vollständig durchmessendem einfachen Linienzuge auftreten kann, dann folgt aus (2), dass sich auch die \BCf\ \((m+n)_3\) nicht in einem einfachen Linienzuge durchlaufen lässt, welcher die Strecke \(21'\) enthielte. Ein solcher Linienzug kann aber, wie oben gezeigt wurde, auch nicht die Strecke 23 enthalten. Hiermit ist erwiesen:

\emph{(3) Die Existenz solcher zusammenhangender \Cff, welche zwei auf derselben Geraden liegende Strecken enthalten, deren keine in irgend einem einfachen, die ganze \Cf\ durchlaufenden Linienzuge enthalten sind.}

Wir können jetzt wieder annehmen, dass unsere \BCf\ \(n_3\) bereits die unter (3) angegebene Beschaffenheit habe, und dass keine der Strecken 21 und 31 in einem einfachen, die ganze \Cf\ umfassenden Linienzuge enthalten sein kann. Ein einfacher Linienzug, welcher die ganze \BCf\ \((m+n)_3\) durchmisst, könnte alsdann weder die Strecke 23, noch (wie aus (2) folgt) eine der Strecken \(21'\) und \(31'\) enthalten. Dieser Linienzug enthielte also keine Strecke der Geraden \(1',2,3\), und dies ist ein Widerspruch.

Die \BCf\ \((m+n)_3\) lässt sich also jetzt nicht mehr in einem einfachen Zuge durchlaufen, und hiermit ist die Existenz zusammenhangender \Cff\ \(n_3\) nachgewiesen, für welche der Kantor'sche Satz nicht zutrifft.

Der Beweis enthält zugleich ein Verfahren, um \Cff\ der beschriebenen Art herzustellen, und man erkennt leicht, dass man durch fortgesetzte Anwendung des Verfahrens auch solche \Cff\ erzeugen kann, welche zusammenhangen, und doch nicht in weniger als \(k\) Zügen durchlaufen werden können, wie groß auch die natürliche Zahl \(k\) sei. Eine einfache Prüfung der Methode und die Erwägung, dass es für jedes \(n\geq 7\) \Cff\ giebt, zeigen, dass für jedes \(n\geq(3k-2)\cdot 7\) \Cff\ der angegebenen Beschaffenheit existieren müssen.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{3}{1899}{\texorpdfstring{Zur Theorie der Moduln}{Zur Theorie der Moduln}}
\PaperTitle{Zur Theorie der Moduln}\SourceLine{Mathematische Annalen 52 (1899), 1--57} \begin{center} \NFolio{3}{1}Von Ernst Steinitz in Charlottenburg. \end{center}

Die folgenden Untersuchungen beziehen sich auf diejenigen Moduln, deren Einführung in die Zahlentheorie man Dedekind verdankt. Im elften Supplement zu den von ihm herausgegebenen Dirichlet'schen Vorlesungen findet sich die Theorie der Moduln in ihren Grundzügen dargestellt. Ausserdem kommen hier noch zwei Arbeiten in Betracht: Frobenius: Theorie der linearen Formen mit ganzen Coefficienten; Frobenius und Stickelberger: Ueber Gruppen von vertauschbaren Elementen (Journal für die reine und angewandte Mathematik, Bd. 86, 88). In der letzteren ist der Zusammenhang zwischen den Moduln und den Gruppen vertauschbarer Elemente klargelegt, und es ist hiernach ein Leichtes, die Resultate, welche in der einen Theorie gewonnen werden, auf die andere zu übertragen. Daher werde ich mich, obgleich es nahe läge, gruppentheoretische Fragen mit in Betracht zu ziehen, auf die Behandlung der Moduln beschränken.

Ich führe zunächst die wichtigsten hierher gehörigen Sätze von Dedekind und Frobenius an in der Form und mit den Bezeichnungen, deren ich mich in der Folge stets bedienen werde.

\section*{§ 1. Rechteckige Systeme; ihre Eintheilung in Classen.}

\subsection*{1. Rechteckige Systeme.}

Mit grossen lateinischen Buchstaben werden im Folgenden Systeme von ganzen rationalen Zahlen\footnote{An dieser Voraussetzung, dass die Elemente ganze rationale Zahlen sind, wird stets festgehalten werden.} bezeichnet, die nach Zeilen und Colonnen geordnet sind. Auf solche Systeme sollen die Operationen: Addition, Subtraction, Multiplication in der Weise angewandt werden, wie dies allgemein üblich ist. Die Ausführbarkeit der Addition und \NFolio{3}{2}Subtraction erfordert, dass die rechteckigen Systeme gleich viele Zeilen und gleich viele Colonnen enthalten, die Ausführbarkeit der Multiplication, dass die Anzahl der Colonnen eines jeden Factors gleich der Anzahl der Zeilen des folgenden ist, das Product hat dann so viele Zeilen wie sein erster und so viele Colonnen wie sein letzter Factor.

Die Anzahl der Colonnen eines rechteckigen Systems \(A\) heisse sein Grad. Ist derselbe gleich \(n\) und \(0<k\le n\), so heisst der grösste gemeinsame Divisor der Determinanten \(k^{\text{ten}}\) Grades in \(A\) ,,der \(k^{\text{te}}\) Determinantentheiler von \(A\)``. Dabei sei noch bemerkt, dass der grösste gemeinsame Theiler gegebener Zahlen positiv genommen und nur dann \(=0\) gesetzt werden soll, wenn die Zahlen sämmtlich gleich Null sind. Ist die Anzahl \(r\) der Zeilen von \(A\) \(<n\), so sollen doch \(n\) Determinantentheiler gezählt werden, indem bestimmt wird, dass für \(k>r\) der \(k^{\text{te}}\) Determinantentheiler \(=0\) zu setzen ist. Die Anzahl der von 0 verschiedenen Determinantentheiler eines Rechtecks heisst sein ,,Rang``.

Ist das System \(A\) quadratisch, so wird es Diagonalsystem genannt, wenn alle Elemente ausserhalb der Diagonale verschwinden. Sind \(a_1,a_2,\ldots,a_n\) die Diagonalelemente eines solchen Systems, so soll dasselbe auch mit \(\operatorname{Dg}(a_1\mid a_2\mid\cdots\mid a_n)\) bezeichnet werden. Dieses Diagonalsystem heisst ein ,,Hauptsystem``, wenn keines der Elemente \(a\) negativ und ein jedes Divisor des folgenden ist. Ein quadratisches System \(A\) heisst \Example{80}unimodular, wenn seine ,,Norm`` \((\operatorname{Nm} A)\) --- d. h. der absolute Werth seiner Determinante --- gleich 1 ist. Mit dem Buchstaben \(E\) sollen stets nur unimodulare Systeme, mit dem Symbol \(E_+\) solche von der Determinante \(+1\) bezeichnet werden. Ist \(E^0\) das Diagonalsystem \(n^{\text{ten}}\) Grades, dessen sämmtliche Diagonalelemente gleich 1 sind, so bestehen für jedes quadratische System \(n^{\text{ten}}\) Grades \(A\) die Gleichungen \(AE^0=A\), \(E^0A=A\), und zu jedem unimodularen System \(E\) gehört ein zweites \(E^{-1}\), für welches
\[ EE^{-1}=E^{-1}E=E^0 \]
wird.

\subsection*{2. Eintheilung der quadratischen Systeme in Classen.}

Wir wollen uns nun zunächst auf die Betrachtung quadratischer Systeme beschränken.

\emph{Definition 1.} Sind \(A\) und \(B\) quadratische Systeme desselben Grades \(n\), und lässt \(A\) sich darstellen als ein Product, in welchem \(B\) als Factor enthalten ist, so wird gesagt: ,,Die Classe des Systems \(A\) \((\operatorname{Cl} A)\) ist theilbar durch die Classe des Systems \(B\)``.

Ist \(\operatorname{Cl} A\) theilbar durch \(\operatorname{Cl} B\), \(\operatorname{Cl} B\) theilbar durch \(\operatorname{Cl} C\), so ist, wie man sofort erkennt, auch \(\operatorname{Cl} A\) theilbar durch \(\operatorname{Cl} C\).

\emph{Definition 2.} Zwei Classen heissen gleich, wenn jede durch die andere theilbar ist.

Man überzeugt sich leicht von der Zulässigkeit dieser Definitionen. --- Die sämmtlichen quadratischen Systeme werden hiernach in \NFolio{3}{3}Classen eingetheilt, jede Classe ist durch ein einziges in ihr enthaltenes System vollständig bestimmt.

Es entstehen nun die Aufgaben: wenn zwei quadratische Systeme \(A\) und \(B\) gegeben sind, zu entscheiden, ob \(\operatorname{Cl} A\) durch \(\operatorname{Cl} B\) theilbar ist, bez. ob die Systeme \(A\) und \(B\) derselben Classe angehören. Diese Fragen werden durch zwei, wohl zuerst von Frobenius entwickelte im Folgenden als Fundamentalsatz I und II bezeichnete Theoreme entschieden.

\emph{Fundamentalsatz I.} Damit zwei quadratische Systeme \(A\) und \(B\) derselben Classe angehören, ist nothwendig und hinreichend, dass sie dieselben Determinantentheiler besitzen. Ist diese Forderung erfüllt, so lässt sich \(A\) stets in der Form
\[ A=EBE' \]
und, wenn überdies die Determinanten von \(A\) und \(B\) auch dem Vorzeichen nach übereinstimmen, auch in der Form
\[ A=E_+BE'_+ \]
darstellen.

Zu diesem Satze gesellt sich ein zweiter, welcher zugleich eine wichtige Eigenschaft der Determinantentheiler erkennen lässt.

Ia. Jede Classe enthält ein und nur ein Hauptsystem.

Ist \(\operatorname{Dg}(e_1\mid e_2\mid\cdots\mid e_n)\) ein Hauptsystem und sind \(d_1,d_2,\ldots,d_n\) seine Determinantentheiler, so ist \(d_k=e_1\cdot e_2\cdots e_k\). Sind daher \(d_1,d_2,\ldots,d_n\) die Determinantentheiler irgend eines quadratischen Systems, und sind die ersten \(r\) unter ihnen von 0 verschieden, so sind
\[ e_1=d_1,\qquad e_2={d_2\over d_1},\quad \ldots,\quad e_r={d_r\over d_{r-1}},\qquad e_{r+1}=0,\ldots,e_n=0 \]
die Elemente des Hauptsystems seiner Classe, also ist von den Quotienten
\[ {d_1\over 1},\quad {d_2\over d_1},\quad \ldots,\quad {d_r\over d_{r-1}} \]
jeder ein Divisor des folgenden.

Die Diagonalelemente des Hauptsystems heissen die ,,Elementartheiler`` oder ,,Invarianten`` seiner Classe oder auch eines jeden Systems dieser Classe. Classen werden im Folgenden durch grosse griechische Buchstaben oder auch durch Angabe ihrer Invarianten bezeichnet, indem, wenn \(a_1,a_2,\ldots,a_n\) die Invarianten von \(\operatorname{Cl} A=\Alpha\) sind,
\[ \Alpha=\operatorname{Cl}(a_1\mid a_2\mid\cdots\mid a_n) \]
gesetzt wird. Alle Systeme einer Classe \(\Alpha\) stimmen im Grade, Range, in der Norm und den Determinantentheilern überein, wesshalb auch vom Grade, Range u. s. w. der Classe \(\Alpha\) gesprochen werden kann.

\emph{Fundamentalsatz II.} Die Classe \(\Alpha\) ist dann und nur dann durch die Classe \(\Beta\) theilbar, wenn jede Invariante von \(\Alpha\) durch die entsprechende Invariante von \(\Beta\) theilbar ist.

Es mögen nun zur Erleichterung der Ausdrucksweise noch einige einfache Bezeichnungen eingeführt werden. Der grösste gemeinsame Theiler von \(s\) Zahlen \(a_1,a_2,\ldots,a_s\) werde mit
\[ (a_1,a_2,\ldots,a_s) \]
\NFolio{3}{4}bezeichnet, ihr kleinstes gemeinsames Vielfaches mit
\[ [a_1,a_2,\ldots,a_s]. \]
Das letztere ist, sobald eine der Zahlen \(a\) verschwindet, \(=0\) zu setzen, sonst positiv zu nehmen. --- Sind jetzt \(\Alpha_1,\Alpha_2,\ldots,\Alpha_s\) Classen \(n^{\text{ten}}\) Grades, ist
\[ \Alpha_i=\operatorname{Cl}(a_{i1}\mid a_{i2}\mid\cdots\mid a_{in})\qquad (i=1,\ldots,s) \]
und wird
\[ (a_{1k},a_{2k},\ldots,a_{sk})=d_k,\qquad [a_{1k},a_{2k},\ldots,a_{sk}]=c_k \qquad (k=1,\ldots,n) \]
gesetzt, so bilden \(d_1,d_2,\ldots,d_n\) das Invariantensystem einer gewissen Classe \(n^{\text{ten}}\) Grades, und dasselbe gilt von den Zahlen \(c_1,c_2,\ldots,c_n\). Die erste dieser Classen sei mit
\[ (\Alpha_1,\Alpha_2,\ldots,\Alpha_s), \]
die zweite mit
\[ [\Alpha_1,\Alpha_2,\ldots,\Alpha_s] \]
bezeichnet. \((\Alpha_1,\Alpha_2,\ldots,\Alpha_s)\) ist der grösste gemeinsame Divisor, \([\Alpha_1,\Alpha_2,\ldots,\Alpha_s]\) das kleinste gemeinsame Vielfache der Classen \(\Alpha_1,\Alpha_2,\ldots,\Alpha_s\), d. h. die sämmtlichen den Classen \(\Alpha_1,\ldots,\Alpha_s\) gemeinsamen Divisoren sind die sämmtlichen Divisoren von \((\Alpha_1,\ldots,\Alpha_s)\), und die sämmtlichen den Classen \(\Alpha_1,\Alpha_2,\ldots,\Alpha_s\) gemeinsamen Vielfachen sind die sämmtlichen Vielfachen von \([\Alpha_1,\ldots,\Alpha_s]\). --- Die Classe \(n^{\text{ten}}\) Grades, deren Invarianten alle gleich 1 sind, welche daher ein Divisor jeder Classe \(n^{\text{ten}}\) Grades ist, werde mit \(\Epsilon^{(n)}\) bezeichnet (bez. nur durch \(\Epsilon\), wenn der Grad aus dem Zusammenhange ersichtlich ist). --- Zwei Classen \(\Alpha,\Beta\) heissen relativ prim, wenn \((\Alpha,\Beta)=\Epsilon\) ist.

\subsection*{3. Classen von positiver Norm.}

Ist \(\Alpha=\operatorname{Cl}(a_1\mid a_2\mid\cdots\mid a_n)\) eine Classe von positiver Norm und \(\operatorname{Nm} \Alpha=a\) das Product der relativen Primzahlen \(a',a''\), so hat \(\Alpha\) nur einen Divisor \(\Alpha'\) von der Norm \(a'\) und einen Divisor \(\Alpha''\) von der Norm \(a''\). Diese Classen
\[ \Alpha'=\operatorname{Cl}((a_1,a')\mid(a_2,a')\mid\cdots\mid(a_n,a')), \]
\[ \Alpha''=\operatorname{Cl}((a_1,a'')\mid(a_2,a'')\mid\cdots\mid(a_n,a'')) \]
heissen ,,Componenten`` von \(\Alpha\), \(\Alpha\) ist in die Componenten \(\Alpha'\) und \(\Alpha''\) ,,zerlegbar``. Charakteristisch für diese Zerlegbarkeit sind die Relationen
\[ (\Alpha',\Alpha'')=\Epsilon, \qquad [\Alpha',\Alpha'']=\Alpha. \]
Die Zerlegung von \(\Alpha\) kann soweit fortgesetzt werden, bis man zu primären Classen gelangt, d. h. zu solchen Classen, deren Norm die Potenz einer Primzahl ist. Bezeichnet man allgemein, unter \(m\) eine \NFolio{3}{5}positive ganze Zahl, unter \(p\) eine Primzahl verstehend, mit \(\underset{p}{m}\) die höchste in \(m\) aufgehende Potenz von \(p\), und setzt man dementsprechend
\[ \underset{p}{\Alpha}=\operatorname{Cl}(\underset{p}{a_1}\mid\underset{p}{a_2}\mid\cdots\mid\underset{p}{a_n}), \]
so ist \(\underset{p}{\Alpha}\) die primäre Componente von \(\Alpha\), welche der Primzahl \(p\) entspricht. Für Primzahlen \(p\), die in \(\operatorname{Nm} \Alpha\) nicht aufgehen, wird \(\underset{p}{\Alpha}=\Epsilon\). Jede Classe \(\Alpha\) von positiver Norm lässt sich nur auf eine Weise in primäre Componenten zerlegen und ist das kleinste gemeinsame Vielfache derselben. Ist \(\Alpha\) durch \(\Beta\) teilbar, so ist für jede Primzahl \(p\) \(\underset{p}{\Alpha}\) durch \(\underset{p}{\Beta}\) theilbar, und wenn für jede Primzahl \(p\) \(\underset{p}{\Alpha}\) durch \(\underset{p}{\Beta}\) theilbar ist, so ist \(\Alpha\) durch \(\Beta\) theilbar. Sind \(\Alpha_1,\Alpha_2,\ldots,\Alpha_s,\Delta,\Gamma\) Classen von positiver Norm, so sind die Relationen
\[ (\Alpha_1,\Alpha_2,\ldots,\Alpha_s)=\Delta,\qquad [\Alpha_1,\Alpha_2,\ldots,\Alpha_s]=\Gamma \]
bez. äquivalent den Relationensystemen
\[ (\underset{p}{\Alpha_1},\underset{p}{\Alpha_2},\ldots,\underset{p}{\Alpha_s})=\underset{p}{\Delta}, \qquad [\underset{p}{\Alpha_1},\underset{p}{\Alpha_2},\ldots,\underset{p}{\Alpha_s}]=\underset{p}{\Gamma} . \]

\subsection*{4. Eintheilung der rechteckigen Systeme in Classen.}

Um nun auch alle rechteckigen Systeme in die Classen einzureihen, werde festgesetzt, dass jedes rechteckige System \(A\) der Classe angehören soll, welche dieselben Determinantentheiler besitzt wie \(A\). Werden die Invarianten der Classe \(\operatorname{Cl} A\) auch als Invarianten des Systems \(A\) bezeichnet, so gilt der Satz:

Sind \(A\) und \(B\) rechteckige Systeme, so ist, damit eine Gleichung von der Form
\[ A=P\cdot B\cdot Q \]
möglich sei, nothwendig und hinreichend, dass \(\operatorname{Rg} A\le \operatorname{Rg} B\) und jede positive Invariante von \(A\) durch die entsprechende Invariante von \(B\) theilbar ist.

Falls \(A\) und \(B\) gleichen Grad haben, kommt diese Bedingung darauf hinaus, dass \(\operatorname{Cl} A\) durch \(\operatorname{Cl} B\) theilbar sein muss. Haben die Rechtecke \(A\) und \(B\) gleichen Grad \((n)\) und dieselbe Anzahl von Zeilen \((r)\) und ist \(\operatorname{Cl} A\) durch \(\operatorname{Cl} B\) theilbar, so sind in einer Gleichung von der Form \(A=P\cdot B\cdot Q\) \(P\) und \(Q\) quadratische Systeme, und wenn \(\operatorname{Cl} A=\operatorname{Cl} B\) ist, so kann man es stets so einrichten, dass \(P\) und \(Q\) unimodular werden.

\section*{§ 2. Moduln.}

\NFolio{3}{6}Ein System von Zahlen heisst nach Dedekind ein ,,\Example{55}Modul``, wenn die Differenz zweier beliebiger Zahlen des Systems wieder dem System angehört. Der Modul \(\mathfrak a\) heisst theilbar durch den Modul \(\mathfrak b\) (ein Vielfaches von \(\mathfrak b\), \(\mathfrak b\) ein Divisor von \(\mathfrak a\)), wenn jede Zahl von \(\mathfrak a\) auch in \(\mathfrak b\) enthalten ist. Gehören die Zahlen
\[ \alpha_1,\alpha_2,\ldots,\alpha_r \]
dem Modul \(\mathfrak a\) an, so gilt dasselbe von jeder Zahl von der Form
\begin{equation} \alpha=c_1\alpha_1+c_2\alpha_2+\cdots+c_r\alpha_r, \tag{1} \end{equation}
worin die Coefficienten \(c\) ganze rationale Zahlen bedeuten. Der Modul \(\mathfrak a\) heisst ein endlicher, wenn man ihm eine endliche Anzahl von Zahlen \(\alpha_1,\alpha_2,\ldots,\alpha_r\) entnehmen kann so, dass jede Zahl von \(\mathfrak a\) in der Form (1) darstellbar ist. Von den Zahlen \(\alpha_1,\alpha_2,\ldots,\alpha_r\) heisst es dann, dass sie eine Basis von \(\mathfrak a\) bilden, und es werde dies gekennzeichnet, indem
\[ \mathfrak a=\operatorname{Md}(\alpha_1,\alpha_2,\ldots,\alpha_r) \]
gesetzt wird. Die Basis heisst eine reducirte, wenn der Ausdruck (1) nicht anders verschwinden kann, als indem alle Coefficienten verschwinden. Dann lässt sich jede Zahl \(\alpha\) von \(\mathfrak a\) nur auf eine Weise in die Form (1) bringen, jede Basis von \(\mathfrak a\) besteht aus wenigstens \(r\) Zahlen, und der Modul \(\mathfrak a\) wird ein \(r\)-gliedriger genannt. Jedes Vielfache eines \(r\)-gliedrigen Moduls ist höchstens \(r\)-gliedrig.

Hat man einen \(n\)-gliedrigen Modul
\[ \mathfrak e=\operatorname{Md}(\eta_1,\eta_2,\ldots,\eta_n), \]
betrachtet man nur Zahlen dieses Moduls, und nimmt man mit diesen Zahlen keine anderen Operationen als Addition und Subtraction vor, so können die Basiselemente \(\eta_1,\eta_2,\ldots,\eta_n\) als unbestimmte Grössen betrachtet werden. Es kommt dies darauf hinaus, an Stelle der in \(\mathfrak e\) enthaltenen Zahlen
\[ \eta=c_1\eta_1+\cdots+c_n\eta_n \]
die Systeme der \(n\) Coefficienten
\[ c_1,c_2,\ldots,c_n, \]
vermöge deren sich die Zahlen \(\eta\) aus den Zahlen \(\eta_1,\eta_2,\ldots,\eta_n\) zusammensetzen, zu betrachten. Ein solches Coefficientensystem denken wir uns stets in einer horizontalen Reihe angeordnet. Indem wir dies thun, im Uebrigen aber die bisher gebrauchten Bezeichnungen beibehalten, haben wir unter einem Modul eine Gesammtheit von Systemen oder ,,Zeilen`` \(\sigma\) zu verstehen, welche sich durch Subtraction reproduciren.

\NFolio{3}{7}Es sei nun
\[ \mathfrak a=\operatorname{Md}(\alpha_1,\alpha_2,\ldots,\alpha_r) \]
ein beliebiger Modul. Bildet man das Rechteck \(A\), dessen Zeilen \(\alpha_1,\alpha_2,\ldots,\alpha_r\) sind, so ist durch dasselbe der Modul \(\mathfrak a\) vollständig bestimmt. Wir bezeichnen das Rechteck \(A\) als eine Basis des Moduls \(\mathfrak a\) und setzen:
\[ \mathfrak a=\operatorname{Md} A. \]
Die nothwendige und hinreichende Bedingung dafür, dass der Modul \(\mathfrak b=\operatorname{Md} B\) durch den Modul \(\mathfrak a=\operatorname{Md} A\) theilbar sei, besteht offenbar in der Existenz einer Gleichung von der Form
\[ B=P\cdot A. \]
Hieraus ergiebt sich, wenn man die in § 1 angegebenen Definitionen und Sätze berücksichtigt:

Sind die Rechtecke \(A_1,A_2,\ldots\) Basen eines und desselben Moduls \(\mathfrak a\), so gehören sie alle derselben Classe an. Diese Classe werden wir zweckmässig als die Classe des Moduls \(\mathfrak a\) bezeichnen, sodass
\[ \operatorname{Cl} A_1=\operatorname{Cl} A_2=\cdots=\operatorname{Cl}\mathfrak a \]
wird. Indem wir nun die früher eingeführten Begriffe von der Classe auf die ihr angehörigen Moduln übertragen, ergiebt sich von selbst, was wir unter dem Grade, dem Range, der Norm eines Moduls \(\mathfrak a\) \((\operatorname{Gd}\mathfrak a,\operatorname{Rg}\mathfrak a,\operatorname{Nm}\mathfrak a)\), seinen Determinantentheilern und Invarianten werden zu verstehen haben. Man erkennt, dass der Rang eines Moduls dasselbe ist, was früher als seine Gliedrigkeit bezeichnet wurde, dass also ein Modul vom Range \(r\) \(r\)-gliedrig ist. --- Theilbarkeit kann natürlich nur zwischen Moduln desselben Grades stattfinden.

Ich führe nun einige wichtige Sätze aus der Theorie der Moduln an, von denen späterhin vielfach wird Gebrauch gemacht werden.

I. Ist \(\operatorname{Rg}\mathfrak a=r\), so besitzt der Modul \(\mathfrak a\) eine Basis von \(k\) Systemen dann und nur dann, wenn \(k\ge r\) ist. Da \(\operatorname{Gd}\mathfrak a\ge\operatorname{Rg}\mathfrak a\) ist, so besitzt jeder Modul \(n^{\text{ten}}\) Grades auch eine Basis von \(n\) Systemen (quadratische Basis).

II. Jeder Modul \(\mathfrak a\) besitzt eine quadratische Basis von der Form \(AE\), wo \(A\) das Hauptsystem von \(\operatorname{Cl}\mathfrak a\) ist.

Die Classe \(\Epsilon^{(n)}\) besitzt nur einen Modul, derselbe ist ein Divisor jedes Moduls \(n^{\text{ten}}\) Grades; er werde mit \(\mathfrak e^{(n)}\) (bez. \(\mathfrak e\)) bezeichnet. Jedes unimodulare System \(n^{\text{ten}}\) Grades ist eine Basis von \(\mathfrak e^{(n)}\). --- Satz II kann nun auch so formulirt werden:

IIa. Ist \(\operatorname{Cl}\mathfrak a=\Alpha=\operatorname{Cl}(a_1\mid a_2\mid\cdots\mid a_n)\), so kann man \(n\) Zeilen \(\alpha_1,\alpha_2,\ldots,\alpha_n\) angeben von der Beschaffenheit, dass
\[ \operatorname{Md}(\alpha_1,\alpha_2,\ldots,\alpha_n)=\mathfrak e, \qquad \operatorname{Md}(a_1\cdot\alpha_1,a_2\cdot\alpha_2,\ldots,a_n\cdot\alpha_n)=\mathfrak a \]
wird. Ist \(\operatorname{Rg}\mathfrak a=r\), so ist \(\mathfrak a\) auch gleich \(\operatorname{Md}(a_1\alpha_1,\ldots,a_r\alpha_r)\).

\NFolio{3}{8}III. Ist der Modul \(\mathfrak a\) ein Vielfaches von \(\mathfrak b\), so ist \(\operatorname{Cl}\mathfrak a\) ein Vielfaches von \(\operatorname{Cl}\mathfrak b\); und wenn die Classe \(\Alpha\) ein Vielfaches von \(\Beta\) ist, so besitzt jeder Modul von \(\Alpha\) wenigstens einen Divisor innerhalb \(\Beta\) und jeder Modul von \(\Beta\) wenigstens ein Vielfaches innerhalb \(\Alpha\).

IV. Ist \(\mathfrak a\) ein Vielfaches von \(\mathfrak b\), \(\operatorname{Cl}\mathfrak a\) ein Divisor von \(\operatorname{Cl}\mathfrak b\), so ist \(\mathfrak a=\mathfrak b\).

Sind \(\mathfrak a_1=\operatorname{Md} A_1\), \(\mathfrak a_2=\operatorname{Md} A_2\), \ldots, \(\mathfrak a_s=\operatorname{Md} A_s\) Moduln desselben Grades \(n\), so besitzen sie einen grössten gemeinsamen Divisor, d. h. es existirt ein bestimmter Modul \(\mathfrak d\) von der Beschaffenheit, dass jeder den Moduln \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\) gemeinsame Divisor ein Divisor von \(\mathfrak d\) ist, und umgekehrt. Das Rechteck, dessen Zeilen die sämmtlichen Zeilen der Rechtecke \(A_1,A_2,\ldots,A_s\) sind, ist eine Basis dieses Moduls. Die Moduln \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\) haben aber auch ein kleinstes gemeinsames Vielfaches, d. h. es existirt ein bestimmter Modul \(\mathfrak c\) von der Beschaffenheit, dass jedes den Moduln \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\) gemeinsame Vielfache ein Vielfaches von \(\mathfrak c\) ist, und umgekehrt. Einfache Ueberlegungen zeigen, wie man durch eine endliche Anzahl von Operationen eine Basis dieses Moduls \(\mathfrak c\) finden kann auch in den Fällen, in welchen unter den Moduln \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\) solche von verschwindender Norm sich vorfinden. Es werde mit
\[ (\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s), \qquad [\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s]\footnote{Bei Dedekind \(\mathfrak a_1+\mathfrak a_2+\cdots+\mathfrak a_s\) bez. \(\mathfrak a_1-\mathfrak a_2-\cdots-\mathfrak a_s\).} \]
der grösste gemeinsame Theiler bez. das kleinste gemeinsame Vielfache der Moduln \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\) bezeichnet.

Dass der Modul \(\mathfrak a\) ein Vielfaches des Moduls \(\mathfrak b\) ist, kann durch jede der Gleichungen
\[ (\mathfrak a,\mathfrak b)=\mathfrak b, \qquad [\mathfrak a,\mathfrak b]=\mathfrak a \]
ausgedrückt werden, aber auch, weil \((\mathfrak a,\mathfrak b)\) jedenfalls Divisor von \(\mathfrak b\) ist, (zufolge Satz IV) durch die Gleichung
\[ \operatorname{Cl}(\mathfrak a,\mathfrak b)=\operatorname{Cl}\mathfrak b. \]
Hierin hat man ein einfaches Mittel, um zu erkennen, ob von zwei Moduln \(\mathfrak a,\mathfrak b\), deren jeder durch eine Basis gegeben ist, der erste den zweiten zum Divisor hat. Da man nämlich dann auch eine Basis von \((\mathfrak a,\mathfrak b)\) hat, so kann man sofort die Classe des Moduls \((\mathfrak a,\mathfrak b)\) bestimmen, und hat nur zu sehen, ob dieselbe mit \(\operatorname{Cl}\mathfrak b\) identisch ist oder nicht.

V. Zwischen den Normen zweier Moduln \(\mathfrak a,\mathfrak b\), ihres grössten gemeinsamen Theilers und ihres kleinsten gemeinsamen Vielfachen besteht die Beziehung:
\[ \operatorname{Nm}\mathfrak a\cdot\operatorname{Nm}\mathfrak b =\operatorname{Nm}(\mathfrak a,\mathfrak b)\cdot\operatorname{Nm}[\mathfrak a,\mathfrak b]. \]

Ist \(A\) das Hauptsystem der Classe \(\Alpha\), so heisse der Modul \(\operatorname{Md} A\) der ,,Hauptmodul`` der Classe \(\Alpha\). --- Damit die Classe \(\Alpha\) durch \(\Beta\) theilbar \NFolio{3}{9}sei, ist nothwendig und hinreichend, dass der Hauptmodul von \(\Alpha\) durch den Hauptmodul von \(\Beta\) theilbar ist. Der grösste gemeinsame Theiler (bez. das kleinste gemeinsame Vielfache) der Hauptmoduln der Classen \(\Alpha_1,\Alpha_2,\ldots,\Alpha_s\) ist der Hauptmodul der Classe \((\Alpha_1,\Alpha_2,\ldots,\Alpha_s)\) (bez. \([\Alpha_1,\Alpha_3\Sic{3-1},\ldots,\Alpha_s]\)). Zwei Moduln \(\mathfrak a,\mathfrak b\) heissen relativ prim, wenn \((\mathfrak a,\mathfrak b)=\mathfrak e\) ist.

\subsection*{2. Unimodulare Transformationen.}

Sind \(A\) und \(B\) quadratische Systeme \(n^{\text{ten}}\) Grades, ist \(E\) ein unimodulares System desselben Grades und besteht zwischen \(A\) und \(B\) eine Gleichung von der Form
\begin{equation} A=CB, \tag{2} \end{equation}
so folgt
\begin{equation} AE=CBE. \tag{3} \end{equation}
Umgekehrt ist auch (2) eine Folge von (3). Dieses Resultat kann so ausgesprochen werden:

Ist \(\operatorname{Md} A\) theilbar durch \(\operatorname{Md} B\), so ist \(\operatorname{Md} AE\) theilbar durch \(\operatorname{Md} BE\), und umgekehrt. --- Von den Beziehungen
\begin{equation} \operatorname{Md} A=\operatorname{Md} B, \qquad \operatorname{Md} AE=\operatorname{Md} BE \tag{4} \end{equation}
ist daher jede eine Folge der andern. Für jede quadratische Basis \(A\) eines bestimmten Moduls \(\mathfrak a\) stellt also \(AE\) die Basis eines bestimmten zweiten Moduls \(\mathfrak a'\) dar. Wir sagen deshalb:

,,Der Modul \(\mathfrak a\) wird durch die unimodulare Transformation \([E]\) in den Modul \(\mathfrak a'\) übergeführt``

und setzen
\[ \mathfrak a'=\mathfrak a E. \]
Die inverse Transformation \([E^{-1}]\) führt \(\mathfrak a'\) in \(\mathfrak a\) zurück. ---

Aus der Aequivalenz der Gleichungen (2), (3) folgt weiter:

VI. Ist der Modul \(\mathfrak a\) durch den Modul \(\mathfrak b\) theilbar, so ist \(\mathfrak a E\) theilbar durch \(\mathfrak bE\), und umgekehrt.

Durch einfache Ueberlegung schliesst man hieraus:

VII. Der grösste gemeinsame Divisor (das kleinste gemeinsame Vielfache) der Moduln \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\) wird durch die unimodulare Transformation \([E]\) in den grössten gem. Theiler (bez. das kleinste gem. Vielfache) der transformirten Moduln übergeführt; oder die Relationen
\[ (\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s)E =(\mathfrak a_1E,\mathfrak a_2E,\ldots,\mathfrak a_sE), \]
\[ [\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s]E =[\mathfrak a_1E,\mathfrak a_2E,\ldots,\mathfrak a_sE] \]
bestehen identisch.

Ist \(A\) eine quadratische Basis des Moduls \(\mathfrak a\), \(\mathfrak aE=\mathfrak a'\), so ist \(\mathfrak a'=\operatorname{Md} AE\), \(\operatorname{Cl}\mathfrak a'=\operatorname{Cl} AE=\operatorname{Cl} A=\operatorname{Cl}\mathfrak a\). Ist umgekehrt \(\mathfrak a'=\operatorname{Md} A'\) \NFolio{3}{10}ein Modul der Classe \(\operatorname{Cl}\mathfrak a\), \(A'\) quadratisch, so kann (Fundamentalsatz I) \(A'=E_1AE_2\) gesetzt werden, und es folgt
\[ \mathfrak a'=\operatorname{Md} E_1AE_2=\operatorname{Md} AE_2=\mathfrak a E_2. \]
Also:

VIII. Ein Modul \(\mathfrak a\) kann durch unimodulare Transformationen in jeden Modul seiner Classe aber in keinen weiteren Modul übergeführt werden.

Hierauf beruht es, dass alle wesentlichen Eigenschaften eines Moduls durch seine Classe bestimmt sind.

Eine der wichtigsten von uns zu lösenden Aufgaben soll in der Bestimmung der Anzahl von Moduln bestehen, welche zu derselben (durch ihr Invariantensystem gegebenen) Classe \(\Alpha\) gehören. Wir bezeichnen diese Anzahl, welche eine ,,Function von \(\Alpha\)`` darstellt, mit
\[ \psi(\Alpha). \]
Man erkennt leicht, dass für Classen, deren Norm verschwindet, \(\psi(\Alpha)=\infty\) wird, mit Ausnahme des Falles, dass alle Invarianten von \(\Alpha\) verschwinden, in welchem offenbar \(\psi(\Alpha)=1\) zu setzen ist. Wir werden uns daher auf die Bestimmung der Function \(\psi\) für Classen von positiver Norm beschränken können.

\subsection*{3. Multiplication der Moduln mit einer Zahl.}

Sind \(\alpha_1,\alpha_2,\ldots,\alpha_r\) Zeilen von je \(n\) ganzen Zahlen und ist \(m\) eine beliebige ganze Zahl, so besteht der Modul \(\operatorname{Md}(m\alpha_1,m\alpha_2,\ldots,ma_r\Sic{3-2})\) aus allen Zeilen, welche aus den Zeilen des Moduls \(\operatorname{Md}(\alpha_1,\alpha_2,\ldots,\alpha_n\Sic{3-3})\) durch Multiplication mit \(m\) hervorgehen. Wir bezeichnen ihn mit ,,\(m\cdot\mathfrak a\)`` und wollen \(m>0\) voraussetzen. Ist alsdann \(\mathfrak a\) durch \(\mathfrak b\) theilbar, so folgt, dass \(m\mathfrak a\) durch \(m\mathfrak b\) theilbar ist, und umgekehrt. Hat der Modul \(\mathfrak a\) die Invarianten \(a_1,a_2,\ldots,a_n\), so hat \(m\mathfrak a\) die Invarianten \(ma_1,ma_2,\ldots,ma_n\); hat andererseits ein Modul \(\mathfrak c\) die Invarianten \(ma_1,ma_2,\ldots,ma_n\), so kann man \(\mathfrak c=m\mathfrak a'\) setzen, und es sind dann \(a_1,a_2,\ldots,a_n\) die Invarianten von \(\mathfrak a'\). Ist daher \(\Alpha=\operatorname{Cl}(a_1\mid a_2\mid\cdots\mid a_n)\) eine beliebige Classe und wird \(\operatorname{Cl}(ma_1\mid ma_2\mid\cdots\mid ma_n)=m\Alpha\) gesetzt, so enthalten die Classen \(\Alpha\) und \(m\Alpha\) gleich viele Moduln, d. h. es ist
\[ \text{IX.}\qquad \psi(m\cdot\Alpha)=\psi(\Alpha). \]

Die Classe \(\Epsilon\) enthält nur den Modul \(\mathfrak e\), mithin \(m\Epsilon\) nur den einzigen Modul \(m\mathfrak e\), so dass für jedes unimodulare System \(E\) \(m\mathfrak eE=m\mathfrak e\) wird.

X. Damit der Modul \(\mathfrak a\) Divisor bez. Vielfaches von \(m\mathfrak e\) sei, ist nothwendig (Satz III) und hinreichend, dass \(\operatorname{Cl}\mathfrak a=\Alpha\) Divisor bez. Vielfaches von \(m\Epsilon\) ist.

Ist nämlich die angegebene Bedingung erfüllt, so ist der Hauptmodul \(\mathfrak a'\) von \(\Alpha\) Divisor bez. Vielvaches\Sic{3-4} von \(m\mathfrak e\). Sodann kann (Satz VIII) \NFolio{3}{11}\(\mathfrak a=\mathfrak a'E\) gesetzt werden, woraus folgt, dass \(\mathfrak a\) Divisor bez. Vielfaches von \(m\mathfrak eE=m\mathfrak e\) ist. --- Ganz ähnlich beweist man den Satz:

XI. Ist \(\Alpha\) eine beliebige Classe desselben Grades wie \(\Epsilon\), \(\mathfrak a\) ein beliebiger Modul von \(\Alpha\), so ist
\[ \operatorname{Cl}(\mathfrak a,m\mathfrak e)=(\Alpha,m\Epsilon), \qquad \operatorname{Cl}[\mathfrak a,m\mathfrak e]=[\Alpha,m\Epsilon]. \]

\subsection*{4. Moduln von positiver Norm.}

XII. Ist \(\mathfrak a\) ein Modul der Classe \(\Alpha\), \(\operatorname{Nm}\mathfrak a=\operatorname{Nm} \Alpha=a>0\), \(a\) das Product der relativen Primzahlen \(a'\) und \(a''\), und sind \(\Alpha'\) und \(\Alpha''\) die Componenten von \(\Alpha\), deren Normen bez. \(a',a''\) sind, so hat \(\mathfrak a\) einen und nur einen Divisor \(\mathfrak a'\) in der Classe \(\Alpha'\) und ebenso einen und nur einen Divisor \(\mathfrak a''\) in der Classe \(\Alpha''\), und es ist
\[ \mathfrak a=[\mathfrak a',\mathfrak a'']. \]

XIII. Sind die Classen der Moduln \(\mathfrak a'\) und \(\mathfrak a''\) relativ prim, so ist
\[ \operatorname{Cl}[\mathfrak a',\mathfrak a'']=[\operatorname{Cl}\mathfrak a',\operatorname{Cl}\mathfrak a'']. \]

\emph{Beweise:} Dass unter den in XII angegebenen Voraussetzungen \(\mathfrak a\) einen Divisor \(\mathfrak a'\) in der Classe \(\Alpha'\) hat, besagt schon Satz III. Wir wollen nun zeigen, dass \(\mathfrak a\) ausser \(\mathfrak a'\) überhaupt keinen Divisor von der Norm \(a'\) hat. Hätte man nämlich noch einen zweiten solchen Modul \(\mathfrak a'_1\), so wären \(\mathfrak a'\) und \(\mathfrak a'_1\) Divisoren von \(\mathfrak a\) und (Satz X) von \(a'\cdot\mathfrak e\), mithin wäre \([\mathfrak a',\mathfrak a'_1]\) ein Divisor von \((\mathfrak a,a'\mathfrak e)\), \(\operatorname{Cl}[\mathfrak a',\mathfrak a'_1]\) ein Divisor von \(\operatorname{Cl}(\mathfrak a,a'\mathfrak e)=(\Alpha,a'\Epsilon)=\Alpha'=\operatorname{Cl}\mathfrak a'\), und aus Satz IV würde folgen \([\mathfrak a',\mathfrak a'_1]=\mathfrak a'\), d. h.: \(\mathfrak a'_1\) ist ein Divisor von \(\mathfrak a'\). Da aber die Normen von \(\mathfrak a'\) und \(\mathfrak a'_1\) positiv und gleich sind, so folgt \(\mathfrak a'_1=\mathfrak a'\). Es hat daher \(\mathfrak a\) nur einen Divisor \(\mathfrak a'\) in \(\Alpha'\) und ebenso nur einen Divisor \(\mathfrak a''\) in \(\Alpha''\). --- Aus dem Umstande, dass die Classen \(\Alpha'=\operatorname{Cl}\mathfrak a'\), \(\Alpha''=\operatorname{Cl}\mathfrak a''\) relativ prim sind, kann man schon schliessen, dass \([\mathfrak a',\mathfrak a'']\) der Classe \(\Alpha=[\Alpha',\Alpha'']\) angehört. Setzt man nämlich \(\operatorname{Cl}[\mathfrak a',\mathfrak a'']=\Alpha_1\), so ist \(\operatorname{Nm} \Alpha_1=\operatorname{Nm}[\mathfrak a',\mathfrak a'']\) theilbar durch \([a',a'']=a\), andererseits ist (Satz V)
\[ \operatorname{Nm} \Alpha_1=\operatorname{Nm}[\mathfrak a',\mathfrak a''] ={a'\cdot a''\over \operatorname{Nm}(\mathfrak a',\mathfrak a'')} ={a\over \operatorname{Nm}(\mathfrak a',\mathfrak a'')} \]
ein Divisor von \(a\), also \(\operatorname{Nm} \Alpha_1=a\). Die Moduln \(\mathfrak a',\mathfrak a''\), welche nach dem Vorhergehenden dadurch eindeutig bestimmt sind, dass sie die Normen \(a',a''\) haben und Divisoren von \([\mathfrak a',\mathfrak a'']\) sind, müssen demnach den Componenten \(\Alpha'_1,\Alpha''_1\) von \(\Alpha_1\) angehören, welche den Bedingungen \(\operatorname{Nm} \Alpha'_1=a'\), \(\operatorname{Nm} \Alpha''_1=a''\) genügen, und diese können mit \(\Alpha',\Alpha''\) nur dann identisch sein, wenn auch \(\Alpha_1=\Alpha\) ist. --- Da endlich \(\mathfrak a\) durch \(\mathfrak a',\mathfrak a''\), also auch durch \([\mathfrak a',\mathfrak a'']\) theilbar und \(\operatorname{Cl}\mathfrak a=\operatorname{Cl}[\mathfrak a',\mathfrak a'']\) ist, so folgt
\[ \mathfrak a=[\mathfrak a',\mathfrak a'']. \]
Hiermit sind die Sätze XII, XIII bewiesen.

\NFolio{3}{12}XIV. Ist der Modul \(\mathfrak a\) von der Norm \(a(>0)\) theilbar durch den Modul \(\mathfrak b\) von der Norm \(b\), ist \(a\) das Product der relativen Primzahlen \(a'\) und \(a''\) und sind \(\mathfrak a',\mathfrak a''\) die Divisoren von \(\mathfrak a\), welche die Normen \(a',a''\) haben, so haben die Moduln \(\mathfrak b'=(\mathfrak a',\mathfrak b)\), \(\mathfrak b''=(\mathfrak a'',\mathfrak b)\) die Normen \(b'=(a',b)\), \(b''=(a'',b)\), und ihr kleinstes gemeinsames Vielfaches ist \(\mathfrak b\).

\emph{Beweis:}
\[ \operatorname{Nm}[\mathfrak a',\mathfrak b] ={a'\cdot b\over \operatorname{Nm}(\mathfrak a',\mathfrak b)} \]
ist Divisor von \(a'\cdot b\) aber auch von \(\operatorname{Nm}\mathfrak a=a=a'\cdot a''\), also auch von \(a'\cdot(a'',b)=a'\cdot b''\). Mithin ist
\[ \operatorname{Nm}\mathfrak b'=\operatorname{Nm}(\mathfrak a',\mathfrak b) ={a'\cdot b\over \operatorname{Nm}[\mathfrak a',\mathfrak b]} \]
theilbar durch \({a'b\over a'b''}={b\over b''}=b'\). Andererseits ist \(\operatorname{Nm}\mathfrak b'\) offenbar Divisor von \((a',b)=b'\). Somit wird \(\operatorname{Nm}\mathfrak b'=b'\) und ebenso \(\operatorname{Nm}\mathfrak b''=b''\). Da \(b'\) und \(b''\) relativ prim sind, so folgt nach XII und XIII: \(\operatorname{Nm}[\mathfrak b',\mathfrak b'']=[b',b'']=\operatorname{Nm}\mathfrak b\), und da \(\mathfrak b\) durch \([\mathfrak b',\mathfrak b'']\) theilbar ist, so muss jetzt \([\mathfrak b',\mathfrak b'']=\mathfrak b\) sein.

Ist \(\mathfrak a'\) ein Divisor des Moduls \(\mathfrak a\) und \(\operatorname{Cl}\mathfrak a'=\Alpha'\) eine Componente von \(\operatorname{Cl}\mathfrak a=\Alpha\), so nennen wir \(\mathfrak a'\) eine ,,Componente von \(\mathfrak a\)``. Aus XII, XIII ergiebt sich, dass jeder Componente von \(\Alpha\) eine bestimmte Componente von \(\mathfrak a\), jeder Zerlegung von \(\Alpha\) in zwei Componenten \(\Alpha',\Alpha''\) eine Zerlegung von \(\mathfrak a\) in zwei Componenten \(\mathfrak a'\) und \(\mathfrak a''\) entspricht, so dass \([\mathfrak a',\mathfrak a'']=\mathfrak a\) ist. Setzt man für \(\mathfrak a'\) jeden Modul von \(\Alpha'\), für \(\mathfrak a''\) jeden Modul von \(\Alpha''\), so stellt \([\mathfrak a',\mathfrak a'']\) jeden Modul von \(\Alpha\) einmal dar, und mithin besteht die Relation
\begin{equation} \psi(\Alpha)=\psi(\Alpha')\cdot\psi(\Alpha''). \tag{5} \end{equation}
Die Zerlegung des Moduls \(\mathfrak a\) kann fortgesetzt werden, bis man zu seinen primären Componenten gelangt, deren Normen Primzahlpotenzen sind. Wir bezeichnen mit \(\underset{p}{\mathfrak a}\) die der Classe \(\underset{p}{\Alpha}\) angehörige Componente von \(\mathfrak a\). Aus XIV ergiebt sich nun der Satz:

XV. Sind \(\mathfrak a\) und \(\mathfrak b\) Moduln von positiver Norm, so ist für die Theilbarkeit von \(\mathfrak a\) durch \(\mathfrak b\) nothwendig und hinreichend, dass für jede Primzahl \(p\) \(\underset{p}{\mathfrak b}\) Divisor von \(\underset{p}{\mathfrak a}\) ist.

Hieraus folgt weiter

XVI. Sind \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\) Moduln von positiver Norm, so sind die Relationen
\[ (\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s)=\mathfrak d, \qquad [\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s]=\mathfrak c \]
bez. äquivalent den Relationensystemen
\[ (\underset{p}{\mathfrak a_1},\underset{p}{\mathfrak a_2},\ldots,\underset{p}{\mathfrak a_s})=\underset{p}{\mathfrak d}, \qquad [\underset{p}{\mathfrak a_1},\underset{p}{\mathfrak a_2},\ldots,\underset{p}{\mathfrak a_s}]=\underset{p}{\mathfrak c}. \]
Endlich gewinnt man aus (5) noch die Formel:
\NFolio{3}{13}\[ \text{XVII.}\qquad \psi(\Alpha)=\prod_p \psi(\underset{p}{\Alpha}), \]
in welcher das Product sich über alle Primzahlen oder auch nur über die in \(\operatorname{Nm} \Alpha\) aufgehenden erstreckt, da für die andern \(\underset{p}{\Alpha}=\Epsilon\), \(\psi(\underset{p}{\Alpha})=1\) wird.

\section*{§ 3. Congruenzen; die Functionen \(\varphi_r\) und \(\varphi\).}

Zwei Zeilen \(\sigma,\sigma'\) von je \(n\) Elementen heissen congruent nach dem Modul \(n^{\text{ten}}\) Grades \(\mathfrak a\) ---
\[ \sigma\equiv\sigma'\pmod{\mathfrak a} \]
--- wenn \(\sigma-\sigma'\) dem Modul \(\mathfrak a\) angehört. Sind \(R,R'\) Rechtecke \(n^{\text{ten}}\) Grades von je \(r\) Zeilen, so bedeutet
\[ R\equiv R'\pmod{\mathfrak a}, \]
dass jede Zeile von \(R\) der entsprechenden Zeile von \(R'\) congruent ist. Jede Zeile von \(n\) Elementen repräsentirt einen bestimmten Rest des Moduls \(\mathfrak a\) in dem Sinne, dass congruente Zeilen als Repräsentanten desselben Restes angesehen werden. Ebenso repräsentirt ein Rechteck \(n^{\text{ten}}\) Grades von \(r\) Zeilen einen bestimmten \(r\)-zeiligen Rest von \(\mathfrak a\). Aus der Congruenz
\[ R\equiv R'\pmod{\mathfrak a} \]
folgt
\[ RE\equiv R'E\pmod{\mathfrak aE}, \]
wenn \(E\) ein beliebiges unimodulares System bezeichnet. Die unimodulare Transformation \([E]\), welche \(\mathfrak a\) in \(\mathfrak aE\) überführt, führt also gleichzeitig jeden Rest von \(\mathfrak a\) in einen bestimmten Rest von \(\mathfrak a\cdot E\) über. Da die Transformation eindeutig umkehrbar ist, so wird durch dieselbe eine eindeutige Beziehung zwischen den Resten von \(\mathfrak a\) und \(\mathfrak aE\) hergestellt. Hieraus und aus § 2, VIII folgt, dass für alle Moduln einer Classe die Anzahl der Reste von bestimmter Zeilenzahl gleich gross ist. Die Betrachtung des Hauptmoduls einer Classe \(\Alpha\) zeigt, dass falls \(\operatorname{Nm} \Alpha\ne 0\) ist, die Anzahl der einzeiligen Reste eines Moduls von \(\mathfrak a\Sic{3-5}\) gleich \(\operatorname{Nm} \Alpha\) ist, und folglich ist die Anzahl der \(r\)-zeiligen Reste gleich \((\operatorname{Nm} \Alpha)^r\). Ist dagegen \(\operatorname{Nm} \Alpha=0\), so ist offenbar die Anzahl der Reste unendlich gross.

Fügt man zu einer Basis des Moduls \(\mathfrak a\) die Zeilen eines Rechtecks \(R\) hinzu, so entsteht eine Basis des Moduls
\[ (\mathfrak a,\operatorname{Md} R), \]
den wir der Kürze halber nur mit
\[ (\mathfrak a,R) \]
\NFolio{3}{14}bezeichnen wollen. \((\mathfrak a,R)\) ist Divisor von \(\mathfrak a\). Ist \(R\equiv R'\pmod{\mathfrak a}\) so wird
\[ (\mathfrak a,R')=(\mathfrak a,R). \]

Es werde jetzt \(\operatorname{Nm}\mathfrak a>0\) vorausgesetzt und es stelle die Gleichung
\[ \mathfrak a=[\mathfrak a',\mathfrak a''] \]
\NFolio{3}{15}eine Componentenzerlegung von \(\mathfrak a\) dar, sodass \((\mathfrak a',\mathfrak a'')=\mathfrak e\) ist. Jedem Reste \(R\) von \(\mathfrak a\) entspricht alsdann ein bestimmter Rest \(R'\) von \(\mathfrak a'\) und ein Rest \(R''\) von \(\mathfrak a''\), welche den Congruenzen
\begin{equation} R\equiv R'\pmod{\mathfrak a'}, \qquad R\equiv R''\pmod{\mathfrak a''} \tag{1} \end{equation}
genügen. Umgekehrt ergiebt sich leicht, (indem man z. B. die Anzahlen der Reste der Moduln \(\mathfrak a,\mathfrak a',\mathfrak a''\) vergleicht,) dass zu jeder Combination aus einem Reste von \(\mathfrak a'\) und einem Reste von \(\mathfrak a''\) mit gleicher Zeilenanzahl ein Rest \(R\) von \(\mathfrak a\) gehört, welcher durch die Congruenzen (1) bestimmt wird. --- Wir beweisen nun den Satz:

I. Stellt die Gleichung
\[ \mathfrak a=[\mathfrak a',\mathfrak a''] \]
eine Componentenzerlegung von \(\mathfrak a\) dar und bestehen zwischen den Resten \(R,R',R''\) von \(\mathfrak a,\mathfrak a',\mathfrak a''\) die Congruenzen (1), so besteht zwischen den Moduln
\[ \mathfrak b=(\mathfrak a,R), \qquad \mathfrak b'=(\mathfrak a',R'), \qquad \mathfrak b''=(\mathfrak a'',R'') \]
die Gleichung
\[ \mathfrak b=[\mathfrak b',\mathfrak b'']. \]

\emph{Beweis:} Es ist
\[ \mathfrak b'=(\mathfrak a',R')=(\mathfrak a',R)=((\mathfrak a,\mathfrak a'),R) =(\mathfrak a',(\mathfrak a,R))=(\mathfrak a',\mathfrak b), \]
ebenso \(\mathfrak b''=(\mathfrak a'',\mathfrak b)\), also (§ 2, XIV) \([\mathfrak b',\mathfrak b'']=\mathfrak b\).

Es bezeichne nun \(r\) eine positive ganze Zahl, und es werde die Anzahl der \(r\)-zeiligen Reste von \(\mathfrak a\), für welche
\[ (\mathfrak a,R)=\mathfrak e \]
wird, gleich
\[ \varphi_r(\mathfrak a) \]
gesetzt. Da für jeden Rest \(R\) und für jedes unimodulare System \(E\) die Relation
\[ (\mathfrak aE,RE)=(\mathfrak a,R)E \]
besteht, so hat für alle Moduln derselben Classe die Function \(\varphi_r\) denselben Werth. Es ist also \(\varphi_r(\mathfrak a)\) allein eine Function der Classe von \(\mathfrak a\); wir setzen deshalb, wenn \(\operatorname{Cl}\mathfrak a=\Alpha\) ist,
\[ \varphi_r(\mathfrak a)=\varphi_r(\Alpha). \]

Indem wir uns nun der Bestimmung der Function \(\varphi_r(\Alpha)\) zuwenden, schliessen wir den Fall, dass \(\operatorname{Nm} \Alpha=0\) ist, aus.

Stellt wieder
\[ \mathfrak a=[\mathfrak a',\mathfrak a''] \]
eine Componentenzerlegung von \(\mathfrak a\) dar, und wird für \(R\) jeder \(r\)-zeilige Rest von \(\mathfrak a\), für \(R',R''\) jede Combination aus einem \(r\)-zeiligen Rest von \(\mathfrak a'\) und einem ebensolchen von \(\mathfrak a''\) gesetzt, so jedoch, dass \(R,R',R''\) durch die Congruenzen (1) verbunden sind, so ergiebt sich aus I, dass die Gleichung
\begin{equation} (\mathfrak a,R)=\mathfrak e \tag{2} \end{equation}
äquivalent ist dem Gleichungssystem
\begin{equation} (\mathfrak a',R')=\mathfrak e, \qquad (\mathfrak a'',R'')=\mathfrak e. \tag{3} \end{equation}
Da nun (2) durch \(\varphi_r(\mathfrak a)\) Reste \(R\), (3) durch \(\varphi_r(\mathfrak a')\cdot\varphi_r(\mathfrak a'')\) Combinationen \(R',R''\) erfüllt wird, so folgt
\[ \varphi_r(\mathfrak a)=\varphi_r(\mathfrak a')\cdot\varphi_r(\mathfrak a''), \]
oder, wenn \(\operatorname{Cl}\mathfrak a'=\Alpha'\), \(\operatorname{Cl}\mathfrak a''=\Alpha''\) gesetzt wird,
\[ \varphi_r(\Alpha)=\varphi_r(\Alpha')\cdot\varphi_r(\Alpha''). \]
Durch Fortsetzung der Zerlegung von \(\Alpha\) bis auf primäre Componenten erhält man
\[ \text{II.}\qquad \varphi_r(\Alpha)=\prod_p \varphi_r(\underset{p}{\Alpha}). \]

Somit können wir uns darauf beschränken die Function \(\varphi_r\) für primäre Classen zu bestimmen.

Es sei \(A\) das Hauptsystem der primären Classe \(\Alpha=\underset{p}{\Alpha}\), also \(\operatorname{Md} A=\mathfrak a=\underset{p}{\mathfrak a}\) ihr Hauptmodul. Wir wollen annehmen, dass von den Invarianten \(\Alpha\) nur die \(q\) letzten durch \(p\) theilbar, die \(n-q\) ersten also gleich 1 seien. Soll für ein \(r\)-zeiliges Rechteck \(R\) \((\mathfrak a,R)=\mathfrak e\) werden, so müssen in dem aus den Zeilen von \(A\) und \(R\) gebildeten Rechteck die Determinanten \(n^{\text{ten}}\) Grades die Einheit zum grössten gemeinsamen Theiler haben. Offenbar ist dies nur möglich, wenn \(r\ge q\) ist. Für \(r<q\) wird daher \(\varphi_r(\Alpha)=0\). Wir setzen jetzt \(r\ge q\) voraus. Damit \((\mathfrak a,R)=\mathfrak e\) werde, ist nothwendig und hinreichend, dass die Determinanten \(q^{\text{ten}}\) Grades, welche man den letzten \(q\) Colonnen von \(R\) entnehmen kann, nicht sämmtlich durch \(p\) theilbar sind. --- Der Modul \((\mathfrak a,p\mathfrak e)\) ist der Hauptmodul der Classe \((\Alpha,p\Epsilon)\), deren erste \(n-q\) Invarianten gleich 1, deren letzte \(q\) Invarianten gleich \(p\) sind. Genügt das Rechteck \(R\) der Bedingung \((\mathfrak a,R)=\mathfrak e\), so ist auch \((\mathfrak a,p\mathfrak e,R)=\mathfrak e\); umgekehrt folgt aus \((\mathfrak a,p\mathfrak e,R)=\mathfrak e\), dass \((\mathfrak a,R)=\mathfrak e\) sein muss. Bedenkt man ferner, dass unter den Repräsentanten eines bestimmten \(r\)-zeiligen Restes von \((\mathfrak a,p\mathfrak e)\) genau
\[ \left({\operatorname{Nm}\mathfrak a\over p^q}\right)^r \]
nach dem Modul \(\mathfrak a\) incongruente Reste sich befinden, so erhält man die Beziehung
\begin{equation} \varphi_r(\mathfrak a)=\left({\operatorname{Nm}\mathfrak a\over p^q}\right)^r\cdot \varphi_r(\mathfrak a,p\mathfrak e). \tag{4} \end{equation}

\NFolio{3}{16}Zwei Rechtecke \(R_1,R_2\) sind modulo \((\mathfrak a,p\mathfrak e)\) congruent, wenn die von ihren \(q\) letzten Colonnen gebildeten Recktecke\Sic{3-6} \(R'_1,R'_2\) modulo \(p\) congruent sind. (Die Bezeichnung, dass zwei Rechtecke von gleichem Grade und gleicher Zeilenanzahl nach einer Zahl als Modul congruent sind, drückt aus, dass je zwei entsprechende Elemente dieser Rechtecke nach dieser Zahl congruent sind.) Mithin stellt \(\varphi_r(\mathfrak a,p\mathfrak e)\) die Anzahl der mod. \(p\) incongruenten Rechtecke von \(r\) Zeilen und \(q\) \((\le r)\) Colonnen dar, in denen nicht alle Determinanten \(q^{\text{ten}}\) Grades durch \(p\) theilbar sind. Diese Anzahl ist aber, wie eine einfache Berechnung ergiebt\footnote{Vergl. C. Jordan. Traité des substitutions Nr. 123.}, gleich
\[ p^{qr}\left(1-{1\over p^r}\right) \left(1-{1\over p^{r-1}}\right) \cdots \left(1-{1\over p^{r-q+1}}\right) \]
und mithin wird unter Berücksichtigung von (4)
\begin{equation} \varphi_r(\Alpha)=(\operatorname{Nm} \Alpha)^r \left(1-{1\over p^r}\right) \left(1-{1\over p^{r-1}}\right) \cdots \left(1-{1\over p^{r-q+1}}\right). \tag{5} \end{equation}
Diese Gleichung bleibt auch für \(q>r\) richtig, da in diesem Falle der Ausdruck auf der rechten Seite von (5) verschwindet.

Somit haben wir den folgenden Satz:

III. Ist \(\Alpha=\underset{p}{\Alpha}\) eine primäre Classe und sind \(q\) ihrer Invarianten durch \(p\) theilbar, (die übrigen also gleich 1), so ist
\[ \varphi_r(\Alpha)=(\operatorname{Nm} \Alpha)^r \left(1-{1\over p^r}\right) \left(1-{1\over p^{r-1}}\right) \cdots \left(1-{1\over p^{r-q+1}}\right). \]
Es ist bemerkenswerth, dass der Ausdruck für \(\varphi_r(\Alpha)\) den Grad der Classe \(\Alpha\) gar nicht enthält. Wir wollen nun aber noch eine Function in die Rechnung einführen, bei welcher dieser Grad eine Rolle spielt: Ist \(n\) der Grad von \(\Alpha\), so soll für \(\varphi_n(\Alpha)\) auch kurzweg \(\varphi(\Alpha)\) geschrieben werden. Für die Function \(\varphi\) gilt die Relation
\[ \text{IIa.}\qquad \varphi(\Alpha)=\prod_p \varphi(\underset{p}{\Alpha}). \]

Setzt man zur Abkürzung
\[ \vartheta(p,k)=\left(1-{1\over p}\right) \left(1-{1\over p^2}\right)\cdots \left({1\over p^k}\right)\Sic{3-7}\qquad (k>0), \]
\[ \vartheta(p,0)=1, \]
so ergiebt sich aus Satz III der folgende:

IIIa. Ist \(\Alpha=\underset{p}{\Alpha}\) eine primäre Classe \(n^{\text{ten}}\) Grades, und sind \(q\) ihrer Invarianten durch \(p\) theilbar (die ersten \(n-q\) also gleich 1), so ist
\[ \varphi(\Alpha)=(\operatorname{Nm} \Alpha)^n\cdot {\vartheta(p;n)\over \vartheta(p;n-q)}. \]

\section*{§ 4. \NFolio{3}{17}Isomorphismus; die Function \(\chi\).}

\subsection*{Definition des Isomorphismus.}

Lässt sich zwischen den Resten \(\rho\) eines Moduls \(\mathfrak a\) und den Resten \(\rho'\) eines Moduls \(\mathfrak a'\) eine solche eindeutige Beziehung herstellen, dass, wenn \(\rho_i,\rho_i'\) und \(\rho_k,\rho_k'\) zwei Paare zugeordneter Reste sind, stets \(\rho_i+\rho_k\), \(\rho_i'+\rho_k'\) ebenfalls ein Paar zugeordneter Reste bilden, so wird die getroffene Zuordnung eine ,,isomorphe`` Beziehung zwischen \(\mathfrak a\) und \(\mathfrak a'\) genannt. Zwei Moduln \(\mathfrak a,\mathfrak a'\), welche (wenigstens) eine isomorphe Beziehung zulassen, heissen ,,zu einander isomorph``\footnote{Die Bezeichnung isomorph ist der Gruppentheorie entnommen.}. Die Beziehung des Isomorphismus ist also stets eine wechselseitige.

Sind \(\rho_1,\rho_2,\ldots\) die sämmtlichen Reste von \(\mathfrak a\), \(\rho_1',\rho_2',\ldots\) (in dieser Reihenfolge) die isomorph zugeordneten Reste von \(\mathfrak a'\), so werde die vorliegende isomorphe Beziehung durch
\[ \rho_i\parallel \rho_i' \]
bezeichnet. Aus der Definition des Isomorphismus folgt leicht, dass allgemein
\[ \sum_i c_i\rho_i, \qquad \sum_i c_i\rho_i' \]
entsprechende Reste von \(\mathfrak a\) und \(\mathfrak a'\) sind. Ist \(\mathfrak a'\) isomorph zu \(\mathfrak a''\) und stellt
\[ \rho_i'\parallel \rho_i'' \]
eine isomorphe Beziehung zwischen \(\mathfrak a'\) und \(\mathfrak a''\) dar, so ist
\[ \rho_i\parallel \rho_i'' \]
eine isomorphe Beziehung zwischen \(\mathfrak a\) und \(\mathfrak a''\), welche ,,aus \(\rho_i\parallel\rho_i'\) und \(\rho_i'\parallel\rho_i''\) zusammengesetzt`` heisst. Setzt man die isomorphe Beziehung \(\rho_i\parallel\rho_i'\) nach einander mit den sämmtlichen verschiedenen isomorphen Beziehungen von \(\mathfrak a'\) zu \(\mathfrak a''\) zusammen, so erhält man ebensoviele isomorphe Beziehungen zwischen \(\mathfrak a\) und \(\mathfrak a''\), und mit diesen sind alle erschöpft. Bezeichnet man demnach mit
\[ \chi(\mathfrak a\parallel\mathfrak a') \]
die Anzahl der zwischen zwei Moduln \(\mathfrak a\) und \(\mathfrak a'\) bestehenden isomorphen Beziehungen, so gilt der Satz:

Ist \(\mathfrak a\) isomorph zu \(\mathfrak a'\), \(\mathfrak a'\) isomorph zu \(\mathfrak a''\), so ist \(\mathfrak a\) isomorph zu \(\mathfrak a'\Sic{3-8}\) und
\[ \chi(\mathfrak a\parallel\mathfrak a'')= \chi(\mathfrak a'\parallel\mathfrak a'')= \chi(\mathfrak a\parallel\mathfrak a'). \]

Die Moduln \(\mathfrak a,\mathfrak a',\mathfrak a''\) brauchen natürlich nicht alle verschieden zu sein. Nimmt man \(\mathfrak a=\mathfrak a''\) an, so erhält man --- den Isomorphismus von \(\mathfrak a\) und \(\mathfrak a''\Sic{3-9}\) vorausgesetzt ---
\[ \chi(\mathfrak a\parallel\mathfrak a')= \chi(\mathfrak a\parallel\mathfrak a)= \chi(\mathfrak a'\parallel\mathfrak a'). \]

\NFolio{3}{18}Eine isomorphe Beziehung eines Moduls \(\mathfrak a\) auf sich selbst kann als eine Permutation unter seinen Resten gedeutet werden. Die so erhaltenen Permutationen bilden eine Gruppe; \(\chi(\mathfrak a\parallel\mathfrak a)\), wofür wir auch einfach
\[ \chi(\mathfrak a) \]
schreiben, ist die Ordnung dieser Gruppe.

Es soll nun näher untersucht werden, unter welchen Bedingungen zwei Moduln \(\mathfrak a\) und \(\mathfrak a'\) isomorph sind. Man sieht leicht ein, dass dies der Fall ist, wenn sie derselben Classe angehören. Ist nämlich alsdann \([E]\) eine unimodulare Transformation, welche \(\mathfrak a\) in \(\mathfrak a'\) überführt, so wird (§ 2) durch dieselbe auch jeder Rest von \(\mathfrak a\) in einen Rest von \(\mathfrak a'\) verwandelt und auf diese Weise eine eindeutige Beziehung zwischen den Resten von \(\mathfrak a\) und \(\mathfrak a'\) hergestellt, die man als eine isomorphe sofort erkennt.

Umgekehrt möge jetzt gezeigt werden, dass zwei isomorphe Moduln \emph{desselben Grades} \(\mathfrak a,\mathfrak a'\) auch derselben Classe angehören müssen. Dabei kann auf Grund der vorangegangenen Betrachtungen, unbeschadet der Allgemeinheit des Beweises, vorausgesetzt werden, dass \(\mathfrak a\) und \(\mathfrak a'\) innerhalb ihrer Classen die Hauptmoduln sind. Es möge ferner der Fall, dass die Normen von \(\mathfrak a\) und \(\mathfrak a'\) verschwinden, ausgeschlossen werden, da derselbe für unseren Zweck nicht in Betracht kommt. Bezeichnet
\[ \rho_i\parallel \rho_i' \]
eine isomorphe Beziehung zwischen \(\mathfrak a\) und \(\mathfrak a'\), ist \(m\) irgend eine ganze Zahl, und setzt man für \(\rho_i,\rho_i'\) successive alle Reste von \(\mathfrak a,\mathfrak a'\), so gehört das System \(m\rho_i\) ebenso oft dem Modul \(\mathfrak a\) an, als das System \(m\rho_i'\) dem Modul \(\mathfrak a'\) angehört. Die Berechnung der gesuchten Anzahl gestaltet sich aber, wenn \(\mathfrak a,\mathfrak a'\) als Hauptmoduln vorausgesetzt werden, besonders einfach. Sind \(a_1,a_2,\ldots,a_n\) die Invarianten von \(\mathfrak a\), \(a_1',a_2',\ldots,a_n'\) diejenigen von \(\mathfrak a'\), so erkennt man sogleich, dass die Anzahl der Reste \(\rho_i\), für welche \(m\rho_i\) in \(\mathfrak a\) enthalten ist, gleich
\[ (m,a_1)\cdot(m,a_2)\cdots(m,a_n) \]
wird, und ebenso ergiebt sich für die Anzahl der Reste \(\rho_i'\), für welche \(m\cdot\rho_i'\) dem Modul \(\mathfrak a'\) angehört, der Ausdruck
\[ (m,a_1')\cdot(m,a_2')\cdots(m,a_n'). \]
Demnach muss für jede Zahl \(m\) die Gleichung
\[ (m,a_1)(m,a_2)\cdots(m,a_n)=(m,a_1')(m,a_2')\cdots(m,a_n') \]
bestehen, und dies kann, wie eine einfache Ueberlegung zeigt, nur der Fall sein, wenn
\[ a_1=a_1',\quad a_2=a_2',\quad\ldots,\quad a_n=a_n' \]
ist, wenn also \(\mathfrak a\) und \(\mathfrak a'\) derselben Classe angehören.

\NFolio{3}{19}Sehr wohl aber können zwei Moduln verschiedenen Grades isomorph sein; die Frage nach dem Isomorphismus zweier Moduln wird durch folgenden Satz erledigt.

I. Zwei Moduln sind dann und nur dann isomorph, wenn ihre Invariantensysteme nach Ausscheidung der Invarianten, welche sich auf \(1\) reduciren, identisch sind.

Um zu beweisen, dass die ausgesprochene Bedingung eine hinreichende ist, nehmen wir an, es habe der Modul \(\mathfrak a\) die Invarianten
\[ a_1=1,\ldots,a_r=1,a_{r+1},a_{r+2},\ldots,a_n, \]
der Modul \(\mathfrak a'\) die Invarianten
\[ a_1'=a_{r+1},\quad a_2'=a_{r+2},\quad\ldots,\quad a_{n-r}'=a_n, \]
dann ist zu zeigen, dass \(\mathfrak a\) und \(\mathfrak a'\) isomorph sind. Wir dürfen dabei \(\mathfrak a\) und \(\mathfrak a'\) als Hauptmoduln voraussetzen, und unter dieser Annahme gestaltet sich der Beweis sehr einfach. Bilden nämlich jetzt
\[ \rho_1,\rho_2,\ldots \]
ein vollständiges Restsystem in Bezug auf \(\mathfrak a\), und wird unter \(\rho_i'\) die Zeile verstanden, welche aus \(\rho_i\) durch Fortlassung der ersten \(r\) Elemente hervorgeht, so ergiebt sich ohne Weiteres, dass
\[ \rho_1',\rho_2',\ldots \]
ein vollständiges Restsystem von \(\mathfrak a'\) bilden, und dass durch
\[ \rho_i\parallel\rho_i' \]
eine isomorphe Beziehung zwischen \(\mathfrak a\) und \(\mathfrak a'\) dargestsllt\Sic{3-10} wird. Verbindet man das soeben erhaltene Resultat mit dem früheren, wonach Moduln gleichen Grades nur dann isomorph sind, wenn sie zu derselben Classe gehören, so wird die Nothwendigkeit der im Satze I ausgesprochenen Bedingung klar.

Für die Function \(\chi\) können aus diesem Satze einige einfache Folgerungen gezogen werden. Zunächst zeigt es sich, dass für alle Moduln \(\mathfrak a\) einer Classe \(\Alpha\) \(\chi\) denselben Werth hat, sodass das Symbol \(\chi(\mathfrak a)\) zweckmässig wird durch
\[ \chi(\Alpha) \]
ersetzt werden können. Sodann hat man den Satz:

II. Wenn die Invariantensysteme der Classen \(\Alpha\) und \(\Alpha'\) nach Ausscheidung der sich auf \(1\) reducirenden Invarianten identisch sind, so ist
\[ \chi(\Alpha)=\chi(\Alpha'). \]

\section*{§ 5. \NFolio{3}{20}Zusammenhang zwischen den Functionen \(\varphi\), \(\chi\), \(\psi\).}

Die von uns betrachteten Functionen \(\varphi,\chi,\psi\) stehen in einem sehr einfachen Zusammenhange, welcher durch die folgende Betrachtung klar wird.

Ist \(\Alpha\) eine Classe \(n^{\text{ten}}\) Grades, \(\mathfrak a\) ein Modul von \(\Alpha\), \(R\) ein \(r\)-zeiliger Rest von \(\mathfrak a\), so besteht, wie eine einfache Ueberlegung zeigt, der Satz: Damit
\begin{equation} (\mathfrak a,R)=\mathfrak e \tag{1} \end{equation}
sei, ist nothwendig und hinreichend, dass man zu jeder Zeile \(\rho\) von \(n\) Elementen eine Zeile \(\sigma\) von \(r\) Elementen finden könne, welche der Congruenz
\begin{equation} \sigma R\equiv\rho\pmod{\mathfrak a} \tag{2} \end{equation}
genügt. --- Nehmen wir nun an, die Gleichung (1) sei erfüllt und es sei \(r=n\), dann bilden die sämmtlichen \(\sigma\), für welche \(\sigma R\) in \(\mathfrak a\) enthalten ist, einen Modul \(\mathfrak a'\) vom Grade \(n\), die sämmtlichen \(\sigma\), welche einer Congruenz von der Form (2), worin \(\rho\) als gegeben zu betrachten ist, genügen, sind Repräsentanten eines bestimmten Restes von \(\mathfrak a'\), und umgekehrt: für alle Repräsentanten eines bestimmten Restes von \(\mathfrak a'\) stellt \(\sigma R\) einen und denselben Rest von \(\mathfrak a\) dar. Man erhält daher eine eindeutige Beziehung zwischen den Resten von \(\mathfrak a\) und \(\mathfrak a'\), indem man jedem Rest \(\sigma\) von \(\mathfrak a'\) den Rest \(\sigma R\) von \(\mathfrak a\) entsprechen lässt, und diese Beziehung ist, wie man leicht sieht, eine isomorphe. Daraus folgt, dass der Modul \(\mathfrak a'\) der Classe \(\Alpha\) angehört (§ 4, I). Wir wollen sagen, der Rest \(R\) von \(\mathfrak a\) gehöre zum Modul \(\mathfrak a'\) und wollen die durch \(R\) vermittelte isomorphe Beziehung mit \([R]\) bezeichnen.

Ist \(R'\) ebenfalls ein \(n\)-zeiliger der Bedingung (1) genügender Rest von \(\mathfrak a\), aber von \(R\) verschieden, so kann \(R'\) wohl zu demselben Modul \(\mathfrak a\Sic{3-11}\) gehören, aber die isomorphe Beziehung \([R']\) ist von \([R]\) verschieden. Anderenfalls nämlich müsste für jede Zeile \(\sigma\) die Congruenz
\[ \sigma R\equiv\sigma R'\pmod{\mathfrak a} \]
bestehen, und hieraus würde man, indem man für \(\sigma\) nach einander die Zeilen des Systems
\[ E^0=\begin{pmatrix} 1&0&0&\cdots&0\\ 0&1&0&\cdots&0\\ 0&0&1&\cdots&0\\ \vdots&&&&\\ 0&0&0&\cdots&1 \end{pmatrix} \]
setzt, die Congruenz
\[ R'\equiv R\pmod{\mathfrak a} \]
folgern.

\NFolio{3}{21}Andererseits lässt sich leicht zeigen, dass, wenn man für \(R\) jeden \(n\)-zeiligen der Bedingung (1) genügenden Rest von \(\mathfrak a\) setzt, durch das Symbol \([R]\) jede zwischen \(\mathfrak a\) und irgend einem Modul \(\mathfrak a'\) von \(\Alpha\) mögliche \emph{isomorphe} Beziehung einmal dargestellt wird. Ist nämlich eine solche Beziehung zwischen \(\mathfrak a\) und \(\mathfrak a'\) gegeben, werden durch dieselbe den durch die \(n\) Zeilen von \(E^0\) repräsentirten Resten von \(\mathfrak a'\) die Reste \(\rho_1,\rho_2,\ldots,\rho_n\) von \(\mathfrak a\) zugeordnet und ist \(R\) der von diesen gebildete \(n\)-zeilige Rest, so ergiebt die Definition des Isomorphismus, dass dem Rest \(\sigma\) von \(\mathfrak a'\) der Rest \(\sigma R\) von \(\mathfrak a\) entsprechen muss. Da somit jeder Rest von \(\mathfrak a\) in der Form \(\sigma R\) darstellbar ist, so ergiebt sich zunächst, dass \(R\) der Bedingung
\[ (\mathfrak a,R)=\mathfrak e \]
genügt, und sodann weiter, dass die vorliegende isomorphe Beziehung mit der durch das Symbol \([R]\) bezeichneten identisch ist.

Das Resultat dieser Betrachtungen ist, dass jeder der Reste \(R\), deren Anzahl gleich \(\varphi(\Alpha)\) ist, zu einem bestimmten der \(\psi(\Alpha)\) Moduln der Classe \(\Alpha\) gehört, und dass zu jedem Modul \(\mathfrak a'\) von \(\Alpha\) \(\chi(\Alpha)\) Reste \(R\) gehören, so viele nämlich, als isomorphe Beziehungen zwischen \(\mathfrak a\) und \(\mathfrak a'\) existiren. So gelangt man zu der wichtigen Relation
\[ \text{I.}\qquad \varphi(\Alpha)=\chi(\Alpha)\cdot\psi(\Alpha). \]

Aus dieser und den Formeln (§ 3, II; § 2, XVII) erhält man noch die Beziehung
\[ \chi(\Alpha)=\prod_p \chi(\underset{p}{\Alpha}), \]
welche sich natürlich auch leicht direct nachweisen liesse.

\section*{§ 6. Bestimmung der Functionen \(\psi\) und \(\chi\).}

Auf Grund der Sätze § 2, IX; § 4, II; § 5, I ist es nun leicht, die Functionen \(\psi\) und \(\chi\) zunächst als Quotienten aus Producten von \(\varphi\)-Functionen darzustellen.

Ist \(\Alpha=\operatorname{Cl}(a_1\mid a_2\mid\cdots\mid a_n)\) irgend eine Classe \(n^{\text{ten}}\) Grades von positiver Norm, und setzt man
\[ \Alpha'=\operatorname{Cl}\left(1\mid {a_2\over a_1}\mid {a_3\over a_1}\mid\cdots\mid {a_n\over a_1}\right), \]
\[ \Alpha_i=\operatorname{Cl}\left({a_{i+1}\over a_i}\mid {a_{i+2}\over a_i}\mid\cdots\mid{a_n\over a_i}\right)\qquad (i=1,2,\ldots,n-1) \]
\[ \Alpha_i'=\operatorname{Cl}\left(1\mid {a_{i+2}\over a_{i+1}}\mid {a_{i+3}\over a_{i+1}}\mid\cdots\mid {a_n\over a_{i+1}}\right), \]
sodass \(\Alpha_i\), \(\Alpha_i'\) Classen vom Grade \(n-i\) sind, so wird
\NFolio{3}{22}\[ \Alpha=a_1\cdot\Alpha',\qquad \Alpha_i={a_{i+1}\over a_i}\cdot\Alpha_i', \]
\[ \psi(\Alpha)=\psi(\Alpha'),\quad \psi(\Alpha_i)=\psi(\Alpha_i'),\quad \text{(\S~2, IX)}, \]
\[ \psi(\Alpha')={\varphi(\Alpha')\over\chi(\Alpha')},\quad \psi(\Alpha_i')={\varphi(\Alpha_i')\over\chi(\Alpha_i')},\quad \text{(\S~5, I)}, \]
\[ \chi(\Alpha')=\chi(\Alpha_1),\quad \chi(\Alpha_i')=\chi(\Alpha_{i+1}),\quad \text{(\S~4, II)}, \]
\[ \chi(\Alpha_1)={\varphi(\Alpha_1)\over\psi(\Alpha_1)},\quad \chi(\Alpha_{i+1})={\varphi(\Alpha_{i+1})\over\psi(\Alpha_{i+1})},\quad \text{(\S~5, I)}, \]
mithin
\[ \psi(\Alpha)={\varphi(\Alpha')\over\varphi(\Alpha_1)}\psi(\Alpha_1), \qquad \psi(\Alpha_i)={\varphi(\Alpha_i')\over\varphi(\Alpha_{i+1})}\psi(\Alpha_{i+1}). \]
Da \(\psi(\Alpha_{n-1})=1\) ist, \NFolio{3}{23}so folgt aus diesen Relationen
\[ \text{I.}\qquad \psi(\Alpha)={\varphi(\Alpha')\varphi(\Alpha_1')\cdots\varphi(\Alpha_{n-2}') \over \varphi(\Alpha_1)\varphi(\Alpha_2)\cdots\varphi(\Alpha_{n-1})}, \]
\[ \text{II.}\qquad \chi(\Alpha)={\varphi(\Alpha)\varphi(\Alpha_1)\cdots\varphi(\Alpha_{n-1}) \over \varphi(\Alpha')\varphi(\Alpha_1')\cdots\varphi(\Alpha_{n-2}')}. \]

Die weitere Ausrechnung, welche wir nur für die Function \(\psi\) durchführen wollen, erfordert, zunächst den Fall der primären Classe zu erledigen. Es sei also
\[ \operatorname{Cl}(a_1\mid a_2\mid\cdots\mid a_n)=\Alpha=\underset{p}{\Alpha}= \operatorname{Cl}(p^{r_1}\mid p^{r_2}\mid\cdots\mid p^{r_n}) \]
und somit
\[ r_1\le r_2\le\cdots\le r_n. \]
Mit \(e_1,e_2,\ldots,e_k\) seien die verschiedenen unter den Exponenten \(r\) in ihrer natürlichen Reihenfolge bezeichnet. Kommt \(e_1\) \(s_1\)mal, \(e_2\) \(s_2\)mal, \ldots, \(e_k\) \(s_k\)mal unter den Exponenten \(r\) vor, so ist
\begin{equation} s_1+s_2+\cdots+s_k=n. \tag{1} \end{equation}
Unter den Differenzen \(r_m-r_l\), in denen \(m>l\) ist, ist die Differenz \(e_i-e_h\) \((i>h)\) \(s_h\cdot s_i\)mal enthalten. Somit ist
\begin{align} \sum_{i>h}(e_i-e_h)s_i\cdot s_h&=\sum_{m>l}r_m-r_l \tag{2}\\ &=(1-n)r_1+(3-n)r_2+(5-n)r_3+\cdots+(n-3)r_{n-1}+(n-1)r_n. \notag \end{align}

Setzt man nun
\[ s_1+s_2+\cdots+s_i=t_i,\qquad (i=1,2,\ldots,k) \]
\[ \Alpha'=\operatorname{Cl}\left({a_1\over a_1}\mid{a_2\over a_2}\mid\cdots\mid{a_{t_1}\over a_{t_1}}\mid{a_{t_1+1}\over a_{t_1}}\mid\cdots\mid{a_n\over a_{t_1}}\right), \]
\[ \Alpha_i=\operatorname{Cl}\left({\alpha_{t_i+1}\over \alpha_{t_i}}\Sic{3-12}\mid{a_{t_i+2}\over a_{t_i}}\mid\cdots\mid{a_n\over a_{t_i}}\right), \]
\[ \Alpha_i'=\operatorname{Cl}\left({a_{t_i+1}\over a_{t_i+1}}\mid\cdots\mid{a_{t_{i+1}}\over a_{t_{i+1}}}\mid{a_{t_{i+1}+1}\over a_{t_{i+1}}}\mid\cdots\mid{a_n\over a_{t_{i+1}}}\right), \]
so folgt aus
\begin{equation} \begin{aligned} p^{e_1}&=a_1=a_2=\cdots=a_{t_1},\\ p^{e_2}&=a_{t_1+1}=\cdots=a_{t_2},\\ &\;\;\vdots\\ p^{e_k}&=a_{t_{k-1}+1}=\cdots=a_{t_k}, \end{aligned} \tag{3} \end{equation}
dass
\[ \psi(\Alpha)=\psi(\Alpha')={\varphi(\Alpha')\over\chi(\Alpha')}={\varphi(\Alpha')\over\varphi(\Alpha_1)}\psi(\Alpha_1), \]
\[ \psi(\Alpha_i)=\psi(\Alpha_i')={\varphi(\Alpha_i')\over\chi(\Alpha_i')}={\varphi(\Alpha_i')\over\varphi(\Alpha_{i+1})}\psi(\Alpha_{i+1}) \]
wird. Berücksichtigt man, dass \(\psi(\Alpha_{k-1})=1\) ist, so erhält man
\begin{equation} \psi(\Alpha)= {\varphi(\Alpha')\cdot\varphi(\Alpha_1')\cdots\varphi(\Alpha_{k-2}') \over \varphi(\Alpha_1)\cdot\varphi(\Alpha_2)\cdots\varphi(\Alpha_{k-1})}. \tag{4} \end{equation}

Es haben aber die Classen \(\Alpha'\), \(\Alpha_i\), \(\Alpha_i'\) bez. die Grade \(n\), \(n-t_i\), \(n-t_i\), während die Anzahlen ihrer durch \(p\) theilbaren Invarianten bez. gleich \(n-t_1\), \(n-t_i\), \(n-t_{i+1}\) sind; folglich ist (§ 3, IIIa)
\[ \varphi(\Alpha')=(\operatorname{Nm} \Alpha')^n {\vartheta(p;n)\over\vartheta(p;t_1)}=(\operatorname{Nm} \Alpha')^n {\vartheta(p;n)\over\vartheta(p;s_1)}, \]
\[ \varphi(\Alpha_i)=(\operatorname{Nm} \Alpha_i)^{n-t_i}\vartheta(p;n-t_i), \]
\[ \varphi(\Alpha_i')=(\operatorname{Nm} \Alpha_i')^{n-t_i} {\vartheta(p;n-t_i)\over\vartheta(p;t_{i+1}-t_i)} = (\operatorname{Nm} \Alpha_i')^{n-t_i}{\vartheta(p;n-t_i)\over\vartheta(p;s_{i+1})}, \]
also nach (4)
\begin{equation} \psi(\Alpha)= { (\operatorname{Nm} \Alpha')^n\cdot(\operatorname{Nm} \Alpha_1')^{n-t_1}\cdots(\operatorname{Nm} \Alpha_{k-2}')^{n-t_{k-2}} \over (\operatorname{Nm} \Alpha_1)^{n-t_1}\cdot(\operatorname{Nm} \Alpha_2)^{n-t_2}\cdots(\operatorname{Nm} \Alpha_{k-1})^{n-t_{k-1}} }\cdot  {\vartheta(p;n)\over\vartheta(p;s_1)\vartheta(p;s_2)\cdots\vartheta(p;s_k)}. \tag{5} \end{equation}
Nun ist
\[ { (\operatorname{Nm} \Alpha_{i-1}')^{n-t_{i-1}} \over (\operatorname{Nm} \Alpha_i)^{n-t_i} } =\left({\operatorname{Nm} \Alpha_{i-1}'\over\operatorname{Nm} \Alpha_i}\right)^{n-t_i}\cdot(\operatorname{Nm} \Alpha_{i-1}')^{t_i-t_{i-1}}=(\operatorname{Nm} \Alpha_{i-1}')^{t_i-t_{i-1}}, \]
daher
\begin{align} &{ (\operatorname{Nm} \Alpha')^n(\operatorname{Nm} \Alpha_1')^{n-t_1}\cdots(\operatorname{Nm} \Alpha_{k-2}')^{n-t_{k-2}} \over (\operatorname{Nm} \Alpha_1)^{n-t_1}(\operatorname{Nm} \Alpha_2)^{n-t_2}\cdots(\operatorname{Nm} \Alpha_{k-1})^{n-t_{k-1}} } \tag{6}\\ &\quad=\left({\operatorname{Nm} \Alpha'\over\operatorname{Nm} \Alpha_1'}\right)^{t_1} \left({\operatorname{Nm} \Alpha_1'\over\operatorname{Nm} \Alpha_2'}\right)^{t_2}\cdots \left({\operatorname{Nm} \Alpha_{k-3}'\over\operatorname{Nm} \Alpha_{k-2}'}\right)^{t_{k-2}} (\operatorname{Nm} \Alpha_{k-2}')^{t_{k-1}}. \notag \end{align}
\NFolio{3}{24}Ferner ergiebt sich
\[ {\operatorname{Nm} \Alpha_{i-1}'\over\operatorname{Nm} \Alpha_i'}=\left({a_{t_{i+1}}\over a_{t_i}}\right)^{n-t_i}, \qquad \operatorname{Nm} \Alpha_{k-2}'=\left({a_{t_k}\over a_{t_{k-1}}}\right)^{n-t_{k-1}}, \]
\begin{align} \prod_{i=1}^{k-2}\left({\operatorname{Nm} \Alpha_{i-1}'\over\operatorname{Nm} \Alpha_i'}\right)^{t_i}\cdot  (\operatorname{Nm} \Alpha_{k-2}')^{t_{k-1}} &=\prod_{i=1}^{k-1}\left({a_{t_{i+1}}\over a_{t_i}}\right)^{(n-t_i)t_i} \tag{7}\\ &=\prod_{i=1}^{n-1}\left({a_{i+1}\over a_i}\right)^{i(n-i)} =\prod_{i=1}^n a_i^{2i-1-n}. \notag \end{align}

Aus (5), (6), (7) erhält man jetzt
\[ \text{III.}\qquad \psi(\Alpha)=a_1^{1-n}\cdot a_2^{3-n}\cdot a_3^{5-n}\cdots a_{n-1}^{n-3}\cdot a_n^{n-1}\cdot  {\vartheta(p;n)\over\vartheta(p;s_1)\vartheta(p;s_2)\cdots\vartheta(p;s_k)} \]
oder, unter Berücksichtigung von (2), (3)
\[ \text{IIIa.}\qquad \psi(\Alpha)=p^{\sum_{i>h}s_i s_h(e_i-e_h)}\cdot  {\vartheta(p;n)\over\vartheta(p;s_1)\vartheta(p;s_2)\cdots\vartheta(p;s_k)}. \]

Führt man eine Function \(g(x;n,m)\)\footnote{Es ist dieselbe, welche in der Gauss'schen Abhandlung ,Summatio quarundam serierum singularium` mit \((n,m)\) bezeichnet wird.} ein durch die Gleichung
\begin{equation} g(x;n,m)= { (1-x^n)(1-x^{n-1})\cdots(1-x^{n-m+1}) \over (1-x)(1-x^2)\cdots(1-x^m) } \tag{8} \end{equation}
worin \(n\) eine ganze, \(m\) eine positive ganze Zahl bedeute, so ist
\begin{equation} g(x;n,m)=g(x{:}\,n-1,m)\Sic{3-13}+x^{n-m}g(x;n-1,m-1), \tag{9} \end{equation}
und diese Gleichung gilt auch für beliebiges ganzzahliges \(m\), wenn festgesetzt wird, dass
\begin{equation} g(x;n,0)=1, \tag{10} \end{equation}
\begin{equation} g(x;n,m)=0\qquad (m<0) \tag{11} \end{equation}
sein soll. Es gilt ferner die Beziehung
\begin{equation} g(x;n,m)=x^{m(n-m)}\cdot g\left({1\over x};n,m\right). \tag{12} \end{equation}
Aus den Gleichungen (9), (10), (11) folgt, dass \(g(x;n;m)\Sic{3-14}\) für \(n\ge0\) eine ganze Function von \(x\) ist, welche nur ganzzahlige nichtnegative Coefficienten besitzt. Für \(n\ge m\ge0\) besteht zwischen den Functionen \(g\) und \(\vartheta\) die Relation
\begin{equation} g\left({1\over x};n,m\right)={\vartheta(x;n)\over\vartheta(x;m)\vartheta(x;n-m)}. \tag{13} \end{equation}

\NFolio{3}{25}Wird zur Abkürzung
\begin{equation} \psi(\Alpha)=p^{\sum_{i>h}s_i s_h(e_i-e_h)}\cdot\bar\psi(\Alpha) =a_1^{1-n}\cdot a_2^{3-n}\cdots a_n^{n-1}\bar\psi(\Alpha) \tag{14} \end{equation}
gesetzt, so ergeben sich für die Functionen \(\psi\), \(\bar\psi\) die folgenden Ausdrücke
\begin{align} \bar\psi(\Alpha)&= {\vartheta(p;n)\over\vartheta(p;s_1)\vartheta(p;n-s_1)}\cdot{\vartheta(p;n-s_1)\over\vartheta(p;s_2)\vartheta(p;n-s_1-s_2)}\cdot  {\vartheta(p;n-s_1-s_2)\over\vartheta(p;s_3)\vartheta(p;n-s_1-s_2-s_3)}\cdots \tag{15}\\ &=g\left({1\over p};n,s_1\right)\cdot  g\left({1\over p};n-s_1,s_2\right)\cdots g\left({1\over p};n-s_1-\cdots-s_{k-2},s_{k-1}\right), \notag \end{align}
\begin{align} \psi(\Alpha)&=p^{\sum_{i>h}s_i s_h(e_i-e_h)}\bar\psi(\Alpha)=p^{\sum_{i>h}s_h s_i(e_i-e_h-1)}\cdot p^{\sum_{i>h}s_i s_h}\cdot\bar\psi(\Alpha) \tag{16}\\ &=p^{\sum_{i>h}s_i s_h(e_i-e_h-1)}\cdot p^{s_1(n-s_1)}g\left({1\over p};n,s_1\right)\cdot p^{s_2(n-s_1-s_2)}\cdot g\left({1\over p};n-s_1,s_2\right)\cdots. \notag \end{align}
\[ \text{IIIb.}\qquad \psi(\Alpha)=p^{\sum_{i>h}s_i s_h(e_i-e_h-1)}\cdot  g(p;n,s_1)\cdot g(p;n-s_1,s_2)\cdots g(p;n-s_1-\cdots-s_{k-2},s_{k-1}). \]
Aus dieser Darstellung erkennt man, dass \(\psi(\Alpha)\) eine ganze Function von \(p\) ist, ferner, dass der Coefficient der höchsten Potenz von \(p\) gleich 1 ist und dass die übrigen Coefficienten ganze nichtnegative Zahlen sind.

Hat man eine beliebige Classe \(\Alpha\) von positiver Norm, so wird durch § 2, XVII die Berechnung von \(\psi(\Alpha)\) auf den Fall der primären Classe zurückgeführt. Setzt man
\[ \prod_p\bar\psi(\underset{p}{\Alpha})=\bar\psi(\Alpha), \]
so ergiebt sich
\[ \psi(\Alpha)=\prod_p\left(\underset{p}{a_1}^{1-n}\cdot\underset{p}{a_2}^{3-n}\cdots\underset{p}{a_n}^{n-1}\cdot\bar\psi\,\underset{p}{\Alpha}\Sic{3-15}\right) =a_1^{1-n}\cdot a_2^{3-n}\cdots a_n^{n-1}\cdot\bar\psi(\Alpha), \]
sodass Gleichung (14) allgemeine Geltung besitzt.

Wendet man die gewonnenen Resultate auf den Fall \(n=2\) an, so erhält man für \(\Alpha=\operatorname{Cl}(a_1\mid a_2)\)
\[ \psi(\Alpha)={a_2\over a_1}\bar\psi(\Alpha) ={a_2\over a_1}\prod_p\bar\psi(\underset{p}{\Alpha}) ={a_2\over a_1}\prod_{(p,\frac{a_2}{a_1})=p}{\vartheta(p;2)\over(\vartheta(p;1))^2} ={a_2\over a_1}\prod_{(p,\frac{a_2}{a_1})=p}\left(1+{1\over p}\right), \]
\NFolio{3}{26}wo das Product sich auf die in \({a_2\over a_1}\) aufgehenden Primzahlen erstreckt.

\emph{Beispiel:} Für
\[ a_1=3,\quad a_2=90 \]
ist
\[ {a_2\over a_1}=30=2\cdot 3\cdot 5, \]
\[ \psi(\Alpha)=30\cdot{3\over2}\cdot{4\over3}\cdot{6\over5}=72. \]
Für
\[ n=3,\quad \Alpha=\operatorname{Cl}(a_1\mid a_2\mid a_3) \]
ist
\[ \psi(\Alpha)=\left({a_3\over a_1}\right)^2\bar\psi(\Alpha) =\left({a_3\over a_1}\right)^2 \prod_{(p,\frac{a_3}{a_1})=p}{\vartheta(p;3)\over\vartheta(p;1)\vartheta(p;2)}\cdot  \prod_{(p,\frac{a_2}{a_1},\frac{a_3}{a_2})=p} {\vartheta(p;2)\over\vartheta(p;1)\vartheta(p;1)}, \]
\[ \psi(\Alpha)=\left({a_3\over a_1}\right)^2\cdot  \prod_{(p,\frac{a_3}{a_1})=p}\left(1+{1\over p}+{1\over p^2}\right) \prod_{(p,\frac{a_2}{a_1},\frac{a_3}{a_2})=p} \left(1+{1\over p}\right), \]
wo das erste Product sich auf die in \({a_3\over a_1}\), das zweite auf die in \({a_2\over a_1}\) und \({a_3\over a_2}\) zugleich aufgehenden Primzahlen erstreckt.

\emph{Beispiel:} Für
\[ a_1=2,\qquad a_2=210,\qquad a_3=6930 \]
ist
\[ {a_3\over a_1}=3465=3^2\cdot5\cdot7\cdot11, \qquad {a_2\over a_1}=105=3\cdot5\cdot7, \qquad {a_3\over a_2}=33=3\cdot11. \]
\[ \psi(\Alpha)=(3465)^2\cdot {13\over9}\cdot {31\over25}\cdot {57\over49}\cdot {133\over121}\cdot {4\over3}=36\,661\,716. \]

\section*{§ 7. Einführung einiger Functionen, welche von mehreren Classen abhängen.}

Die Function \(\psi\) bildet die Grundlage für die Bestimmung anderer Functionen, welche für die Theorie der Moduln von Wichtigkeit sind und welche im Folgenden behandelt werden sollen. Dabei wollen wir nur Moduln und Classen von positiver Norm in Betracht ziehen.

Ein Modul \(\mathfrak a\) von positiver Norm hat, wie man leicht erkennt, nur eine endliche Anzahl von Divisoren, welche sich (§ 2, III) auf diejenigen Classen vertheilen, welche Divisoren von \(\operatorname{Cl}\mathfrak a\) sind. Wir wollen \NFolio{3}{27}nun diejenigen Divisoren von \(\mathfrak a\) ins Auge fassen, welche einer bestimmten Classe \(\Beta\) angehören. Sind
\[ \mathfrak b_1,\mathfrak b_2,\ldots,\mathfrak b_l \]
diese Moduln und bezeichnet \(E\) ein unimodulares System, so sind (§ 2, VI)
\[ \mathfrak b_1E,\mathfrak b_2E,\ldots,\mathfrak b_lE \]
die sämmtlichen Divisoren von \(\mathfrak aE\) innerhalb der Classe \(\Beta\). Hieraus folgt, dass die Anzahl der Divisoren von \(\mathfrak a\) innerhalb \(\Beta\) nur von den Classen \(\Alpha=\operatorname{Cl}\mathfrak a\) und \(\Beta\) abhängt. Wir bezeichnen diese Anzahl mit
\[ t(\Alpha\mid \Beta). \]
In gleicher Weise erkennt man, dass die Anzahl der Vielfachen, welche ein Modul \(\mathfrak b\) der Classe \(\Beta\) innerhalb der Classe \(\Alpha\) besitzt, allein eine Function der Classen \(\Alpha\) und \(\Beta\) ist. Sie sei mit
\[ v(\Alpha\mid \Beta) \]
bezeichnet. Die Anzahl der Modulpaare \(\mathfrak a_i,\mathfrak b_k\), welche den Bedingungen
\[ \operatorname{Cl}\mathfrak a_i=\Alpha, \qquad \operatorname{Cl}\mathfrak b_k=\Beta, \qquad (\mathfrak a_i,\mathfrak b_k)=\mathfrak b_k \]
genügen, wird durch jeden der Ausdrücke \(\psi(\Alpha)\cdot t(\Alpha\mid\Beta)\), \(\psi(\Beta)\cdot v(\Alpha\mid\Beta)\) dargestellt, also ist
\[ \text{I.}\qquad \psi(\Alpha)\cdot t(\Alpha\mid\Beta)=\psi(\Beta)\cdot v(\Alpha\mid\Beta). \]
Ferner ergeben sich aus § 2, XV die Formeln
\[ \text{II.}\qquad t(\Alpha\mid \Beta)=\prod_p t(\underset{p}{\Alpha}\mid \underset{p}{\Beta}), \]
\[ \text{III.}\qquad v(\Alpha\mid \Beta)=\prod_p v(\underset{p}{\Alpha}\mid \underset{p}{\Beta}). \]
Nach § 2, III wissen wir, dass \(t(\Alpha\mid \Beta)\) und \(v(\Alpha\mid \Beta)\) von 0 verschieden oder gleich 0 sind, je nachdem \(\Alpha\) durch \(\Beta\) theilbar ist oder nicht. Endlich gelten für jede Classe \(\Alpha\) die Beziehungen (§ 2, IV)
\[ \text{IV.}\qquad t(\Alpha\mid \Alpha)=v(\Alpha\mid \Alpha)=1. \]

Zu anderen Classenfunctionen wird man durch die folgenden Betrachtungen geführt.

Sind die Moduln \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\), welche nicht alle verschieden zu sein brauchen, Divisoren eines Moduls \(\mathfrak c\), so ist auch ihr kleinstes gemeinsames Vielfaches \([\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s]\) ein Divisor von \(\mathfrak c\). Man kann sich nun die Aufgabe stellen, zu gegebenem \(\mathfrak c\) \(s\) Moduln \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\) so zu bestimmen, dass
\[ [\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s]=\mathfrak c \]
wird, eine Aufgabe, die natürlich immer und im Allgemeinen auf vielfache Weise lösbar ist. Etwas Anderes aber ist es, wenn man die \NFolio{3}{28}Bedingung stellt, dass jeder der Moduln \(\mathfrak a_i\) einer bestimmten gegebenen Classe \(\Alpha_i\) angehören soll. Aus § 2, VII folgt der Satz: Ist es für irgend einen Modul \(\mathfrak c\) der Classe \(\Gamma\) möglich, ihn als kleinstes gemeinsames Vielfaches von \(s\) Moduln \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\) darzustellen, welche bez. den Classen \(\Alpha_1,\Alpha_2,\ldots,\Alpha_s\) angehören, so ist dasselbe für jeden Modul der Classe \(\Gamma\) möglich. Allgemeiner: Die Anzahl der Systeme von je \(s\) Moduln \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\), welche den Bedingungen
\[ \operatorname{Cl}\mathfrak a_1=\Alpha_1, \quad \operatorname{Cl}\mathfrak a_2=\Alpha_2, \quad\ldots\quad \operatorname{Cl}\mathfrak a_s=\Alpha_s; \qquad [\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s]=\mathfrak c \]
genügen, ist für jeden Modul \(\mathfrak c\) der Classe \(\Gamma\) die nämliche. Wir bezeichnen diese Anzahl mit
\[ \bar\gamma(\Gamma;\Alpha_1,\Alpha_2,\ldots,\Alpha_s), \]
sie stellt eine Function der Classen \(\Gamma,\Alpha_1,\ldots,\Alpha_s\) dar, die in Bezug auf \(\Alpha_1,\ldots,\Alpha_s\) symmetrisch ist. Die Frage, ob ein Modul \(\mathfrak c\) der Classe \(\Gamma\) sich darstellen lasse als kleinstes gemeinsames Vielfaches von \(s\) Moduln \(\mathfrak a_1,\ldots,\mathfrak a_s\), welche bez. den Classen \(\Alpha_1,\ldots,\Alpha_s\) angehören, fällt hiernach zusammen mit der Frage, ob \(\bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)>0\) ist. Die Entscheidung hierüber lässt sich natürlich in jedem gegebenen Falle durch eine endliche Anzahl von Versuchen herbeiführen. Es handelt sich aber darum, ob man nicht allgemeine, leicht zu übersehende Beziehungen aufstellen könne, deren Bestehen zwischen den Classen \(\Gamma,\Alpha_1,\ldots,\Alpha_s\) die notwendige und hinreichende Bedingung für das Nichtverschwinden der Function \(\bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)\) darstellt.

Nun erkennt man zunächst, dass \(\bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)\) nur dann von 0 verschieden sein kann, wenn \(\Gamma\) durch jede der Classen \(\Alpha_1,\ldots,\Alpha_s\) theilbar ist. Betrachtet man daher \NFolio{3}{29}die Classen \(\Alpha_1,\ldots,\Alpha_s\) als gegeben, so stellt ihr kleinstes gemeinsames Vielfaches \(\Gamma'=[\Alpha_1,\ldots,\Alpha_s]\) gewissermassen das Minimum unter denjenigen Classen \(\Gamma\) dar, für welche \(\bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)>0\) ausfällt, indem nämlich erstens \(\bar\gamma(\Gamma';\Alpha_1,\ldots,\Alpha_s)>0\) ist, weil der Hauptmodul von \(\Gamma'\) das kleinste gemeinsame Vielfache der Hauptmoduln von \(\Alpha_1,\ldots,\Alpha_s\) ist, und zweitens jede der Bedingung \(\bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)>0\) genügende Classe \(\Gamma\) ein Vielfaches von \(\Gamma'\) ist. Eine weitere Untersuchung zeigt, dass unter den in Rede stehenden Classen \(\Gamma\) auch ein Maximum existirt, d. h. eine unter ihnen, sie heisse \(\Gamma''\), ist durch alle theilbar. Die Bildungsweise der Classe \(\Gamma''\) soll bald angegeben werden.

Zu ganz analogen Resultaten wird man bei den Untersuchungen über den grössten gemeinsamen Theiler von Moduln geführt. Wir bezeichnen mit
\[ \bar\delta(\Delta;\Alpha_1,\ldots,\Alpha_s) \]
die Anzahl der Systeme von je \(s\) Moduln \(\mathfrak a_1,\ldots,\mathfrak a_s\), welche bez. den Classen \(\Alpha_1,\ldots,\Alpha_s\) entnommen sind und einen gegebenen Modul \(\mathfrak d\) der Classe \(\Delta\) zum grössten gemeinsamen Theiler haben. Betrachtet man die Classen \(\Alpha_1,\ldots,\Alpha_s\) als gegeben, so liegen die sämmtlichen Classen \(\Delta\), für welche \(\bar\delta(\Delta;\Alpha_1,\ldots,\Alpha_s)>0\) ist, zwischen einem Maximum \(\Delta'\) und einem Minimum \(\Delta''\), sodass
\[ \bar\delta(\Delta';\Alpha_1,\ldots,\Alpha_s)>0, \qquad \bar\delta(\Delta'';\Alpha_1,\ldots,\Alpha_s)>0 \]
und jede andere Classe der betrachteten Art Divisor von \(\Delta'\) und Vielfaches von \(\Delta''\) ist. Hierbei ist \(\Delta'\) offenbar der grösste gemeinsame Theiler der Classen \(\Alpha_1,\ldots,\Alpha_s\).

Um zu den Classen \(\Gamma''\), \(\Delta''\) zu gelangen, hat man folgendermassen zu verfahren. Es sei
\[ \Alpha_i=\operatorname{Cl}(a_{i1}\mid a_{i2}\mid\cdots\mid a_{in})\qquad (i=1,2,\ldots,s). \]
Man bilde aus den sämmtlichen \(s\cdot n\) Invarianten
\[ a_{11},\ldots,a_{1n},\ldots,a_{s1},\ldots,a_{sn} \]
der Classen \(\Alpha_1,\ldots,\Alpha_s\) ein Diagonalsystem \(K\) und bestimme dessen Classe \(\Kappa\). Diese ist vom Grade \(s\cdot n\) und offenbar unabhängig von der Reihenfolge der Classen \(\Alpha_1,\ldots,\Alpha_s\). Die ersten \(n\) Invarianten von \(\Kappa\) bilden das Invariantensystem einer Classe \(n^{\text{ten}}\) Grades, welche wir den ,,Grenztheiler`` der Classen \(\Alpha_1,\ldots,\Alpha_s\) nennen und mit
\[ (|\Alpha_1,\ldots,\Alpha_s|) \]
bezeichnen. Ebenso bilden die letzten \(n\) Invarianten von \(\Kappa\) das Invariantensystem einer Classe \(n^{\text{ten}}\) Grades. Dieselbe heisse das ,,Grenzvielfache`` der Classen \(\Alpha_1,\ldots,\Alpha_s\) und sei mit
\[ [|\Alpha_1,\ldots,\Alpha_s|] \]
bezeichnet. Sie bildet das oben erwähnte Maximum für die Classen \(\Gamma\), bei denen \(\bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)>0\) ist, und ebenso ist der Grenztheiler von \(\Alpha_1,\ldots,\Alpha_s\) das Minimum der Classen \(\Delta\), für welche \(\bar\delta(\Delta;\Alpha_1,\ldots,\Alpha_s)>0\) wird. Es ist nicht schwer, den Nachweis hierfür zu geben, ohne auf eine allgemeine Bestimmung der Functionen \(\bar\gamma\) und \(\bar\delta\) einzugehen. Es ersteht aber jetzt die Frage, ob auch umgekehrt für alle zwischen \([|\Alpha_1,\ldots,\Alpha_s|]\) und \([\Alpha_1,\ldots,\Alpha_s]\) gelegenen Classen \(\Gamma\) und für alle zwischen \((\Alpha_1,\ldots,\Alpha_s)\) und \((|\Alpha_1,\ldots,\Alpha_s|)\) gelegenen Classen \(\Delta\) die Functionen \(\bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)\) und \(\bar\delta(\Delta;\Alpha_1,\ldots,\Alpha_s)\) \(>0\) ausfallen. Die Entscheidung hierüber ist mir erst durch ein eingehendes Studium der Functionen \(\bar\gamma\) und \(\bar\delta\) möglich gewesen; er\Sic{3-16} hat sich gezeigt, dass die angeregte Frage zu bejahen ist. Damit hat man alsdann den folgenden Doppelsatz gewonnen, welcher namentlich auch für die Theorie der Gruppen von vertauschbaren Elementen von Interesse ist:

V. a. Damit ein Modul \(\mathfrak c\) der Classe \(\Gamma\) sich darstellen lasse als kleinstes gemeinsames Vielfaches von \(s\) Moduln \(\mathfrak a_1,\ldots,\mathfrak a_s\), welche bez. den Classen \(\Alpha_1,\ldots,\Alpha_s\) angehören, ist nothwendig und hinreichend, dass \NFolio{3}{30}\(\Gamma\) zwischen dem Grenzvielfachen und dem kleinsten gemeinsamen Vielfachen der Classen \(\Alpha_1,\ldots,\Alpha_s\) liegt.

b. Damit ein Modul \(\mathfrak d\) der Classe \(\Delta\) sich darstellen lasse als grösster gemeinsamer Theiler von \(s\) Moduln \(\mathfrak a_1,\ldots,\mathfrak a_s\), welche bez. den Classen \(\Alpha_1,\ldots,\Alpha_s\) angehören, ist nothwendig und hinreichend, dass \(\Delta\) zwischen dem grössten gemeinsamen Theiler und dem Grenztheiler der Classen \(\Alpha_1,\ldots,\Alpha_s\) liegt.

Im Folgenden wird der Nachweis dieses Satzes vollständig durch die Untersuchungen über die Functionen \(\bar\gamma\) und \(\bar\delta\) erledigt.

Aus § 2, XVI folgen die Relationen
\[ \text{VI.}\qquad \bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s) =\prod_p \bar\gamma(\underset{p}{\Gamma};\underset{p}{\Alpha_1},\ldots,\underset{p}{\Alpha_s}), \]
\[ \bar\delta(\Delta;\Alpha_1,\ldots,\Alpha_s) =\prod_p \bar\delta(\underset{p}{\Delta};\underset{p}{\Alpha_1},\ldots,\underset{p}{\Alpha_s}). \]
Man ersieht hieraus auch leicht, dass man, um den Nachweis von V zu führen, nur nöthig hat, ihn für primäre Classen zu erbringen.

\section*{§ 8. Die Functionen \(t\) und \(v\) dargestellt durch die Function \(\psi\).}

Wir wenden uns nun einer näheren Betrachtung der Functionen \(t(\Alpha\mid \Beta)\) und \(v(\Alpha\mid \Beta)\) zu und wollen zunächst zeigen, wie sich dieselben mit Hülfe von \(\psi\)-Functionen darstellen lassen. Es kann dies in verschiedener Weise geschehen.

Es sei \(\Alpha=\operatorname{Cl}(a_1\mid a_2\mid\cdots\mid a_n)\), \(\Beta=\operatorname{Cl}(b_1\mid b_2\mid\cdots\mid b_n)\), \(\mathfrak a\) ein beliebiger Modul von \(\Alpha\), endlich seien
\begin{equation} \mathfrak b_1,\mathfrak b_2,\ldots,\mathfrak b_{\psi(\Beta)} \tag{1} \end{equation}
die sämmtlichen Moduln von \(\Beta\). Der Modul \(\mathfrak a\) ist durch \(a_1\cdot\mathfrak e\) theilbar (§ 2, X); ist also \(\mathfrak a\) durch \(\mathfrak b_k\) theilbar, so ist \(\mathfrak a\) auch theilbar durch \([a_1\mathfrak e,\mathfrak b_k]\), und umgekehrt. Die Moduln
\begin{equation} [a_1\mathfrak e,\mathfrak b_1], [a_1\mathfrak e,\mathfrak b_2],\ldots, [a_1\mathfrak e,\mathfrak b_{\psi(\Beta)}] \tag{2} \end{equation}
gehören sämmtlich der Classe \([a_1\Epsilon,\Beta]\) an (§ 2, XI), und eine einfache Ueberlegung zeigt, dass jeder Modul von \([a_1\Epsilon,\Beta]\) in der Reihe (2) gleich oft, mithin
\[ {\psi(\Beta)\over\psi([a_1\Epsilon,\Beta])} \]
mal vorkommt. Da \(\mathfrak a\) durch \(t(\Alpha\mid [a_1\Epsilon,\Beta])\) Moduln der Classe \([a_1\Epsilon,\Beta]\) theilbar ist, so erhält man den Satz.

I. Ist \(a_1\) die erste Invariante der Classe \(\Alpha\), so ist
\[ t(\Alpha\mid \Beta)={\psi(\Beta)\over\psi([a_1\Epsilon,\Beta])}\cdot t(\Alpha\mid [a_1\Epsilon,\Beta]). \]
Ferner gilt der Satz:

\NFolio{3}{31}II. Haben die Classen
\[ \Alpha=\operatorname{Cl}(a_1\mid a_2\mid\cdots\mid a_n) \quad\text{und}\quad \Beta=\operatorname{Cl}(b_1\mid b_2\mid\cdots\mid b_n) \]
dieselbe erste Invariante \(a_1=b_1\) und wird
\[ \Alpha'=\operatorname{Cl}(a_2\mid\cdots\mid a_n), \qquad \Beta'=\operatorname{Cl}(b_2\mid\cdots\mid b_n) \]
gesetzt, so ist
\[ t(\Alpha\mid \Beta)=t(\Alpha'\mid \Beta'). \]

\emph{Beweis:} Es sei \(A\) das Hauptsystem von \(\Alpha\), \(\alpha\) seine erste Zeile, \(\operatorname{Md} A=\mathfrak a\), \(\mathfrak a'\) der Hauptmodul von \(\Alpha'\), \(\mathfrak b=\operatorname{Md} B\) irgend ein Divisor von \(\mathfrak a\) innerhalb der Classe \(\Beta\). Ist
\[ B=\begin{pmatrix} b_{11}&\ldots&b_{1n}\\ \vdots&&\vdots\\ b_{n1}&\ldots&b_{nn} \end{pmatrix} \]
und werden mit \(\beta_1,\beta_2,\ldots,\beta_n\) die Zeilen von \(B\) bezeichnet, so ist zunächst \(\mathfrak b=\operatorname{Md}(\beta_1,\ldots,\beta_n)\) und, weil \(\mathfrak a\) durch \(\mathfrak b\) theilbar ist, mithin die Zeile \(\alpha\) dem Modul \(\mathfrak b\) angehört,
\[ \mathfrak b=\operatorname{Md}(\alpha,\beta_1,\ldots,\beta_n). \]
Aus \(\operatorname{Cl} B=\Beta\), \(a_1=b_1\) folgt, dass die Elemente \(b_{ik}\) sämmtlich durch \(a_1\) theilbar sind. Setzt man nun \(b_{i1}=m_i a_1\) \((i=1,\ldots,n)\), \(\beta_i-m_i\alpha=\gamma_i\), so wird
\[ \mathfrak b=\operatorname{Md}(\alpha,\gamma_1,\ldots,\gamma_n). \]
In \(\gamma_i\) ist das erste Element \(=0\); bezeichnet \(\gamma_i'\) die nach Weglassung dieser Null zurückbleibende Zeile von \(n-1\) Elementen, so ist \(\mathfrak b'=\operatorname{Md}(\gamma_1',\ldots,\gamma_n')\) ein Modul \((n-1)^{\text{ten}}\) Grades. Ist
\begin{equation} B'=\begin{pmatrix} b_{11}'&\ldots&b_{1\,n-1}'\\ \vdots&&\vdots\\ b_{n-1\,1}'&\ldots&b_{n-1\,n-1}' \end{pmatrix} \tag{3} \end{equation}
irgend eine quadratische Basis dieses Moduls, so ist
\begin{equation} \bar B=\begin{pmatrix} a_1&0&\ldots&0\\ 0&b_{11}'&\ldots&b_{1\,n-1}'\\ \vdots&\vdots&&\vdots\\ 0&b_{n-1\,1}'&\ldots&b_{n-1\,n-1}''\Sic{3-17} \end{pmatrix} \tag{4} \end{equation}
eine Basis von \(\mathfrak b\). Aus \(\operatorname{Cl}\bar B=\Beta\) folgt leicht \(\operatorname{Cl}\mathfrak b'=\operatorname{Cl} B'=\Beta'\), und aus der Theilbarkeit von \(\mathfrak a\) durch \(\mathfrak b\) ergiebt sich, dass \(\mathfrak a'\) durch \(\mathfrak b'\) theilbar ist. Umgekehrt ist Folgendes leicht zu ersehen: Hat man zwei quadratische Systeme \(B'\), \(\bar B\), wie sie durch (3) und (4) dargestellt werden, und ist \(\operatorname{Md} B'=\mathfrak b'\) Divisor von \(\mathfrak a'\), \(\operatorname{Cl} B'=\Beta'\), so folgt, dass \(\operatorname{Md}\bar B=\mathfrak b\) Divisor von \(\mathfrak a\), \(\operatorname{Cl}\bar B=\Beta\) ist. Endlich erkennt man, dass in der angegebenen Weise der Modul \(\mathfrak b'\) durch den Modul \(\mathfrak b\) und ebenso der Modul \(\mathfrak b\) durch den Modul \(\mathfrak b'\) eindeutig bestimmt ist. Es hat also \(\mathfrak a\) \NFolio{3}{32}in der Classe \(\Beta\) ebensoviele Divisoren wie \(\mathfrak a'\) in der Classe \(\Beta'\), d. h. es ist
\[ t(\Alpha\mid\Beta)=t(\Alpha'\mid\Beta'). \]

Es sei jetzt \(\Alpha=\operatorname{Cl}(a_1\mid a_2\mid\cdots\mid a_n)\) theilbar durch \(\Beta=\operatorname{Cl}(b_1\mid b_2\mid\cdots\mid b_n)\) und es werde
\begin{equation} \left\{ \begin{aligned} \operatorname{Cl}(a_{i+1}\mid a_{i+2}\mid\cdots\mid a_n)&=\Alpha_i,\\ \operatorname{Cl}([a_i,b_{i+1}]\mid[a_i,b_{i+2}]\mid\cdots\mid[a_i,b_n])&=\Beta_i,\\ \operatorname{Cl}([a_{i+1},b_{i+1}]\mid[a_{i+1},b_{i+2}]\mid\cdots\mid[a_{i+1},b_n])&=\bar \Beta_i,\\ (i=0,1,\ldots,n-1)\phantom{{}=\bar \Beta_i,}& \end{aligned} \right. \tag{5} \end{equation}
gesetzt. Dann ist
\[ \bar \Beta_i=[a_{i+1}\Epsilon,\Beta_i] \]
und daher (Satz I)
\[ t(\Alpha_i\mid \Beta_i)={\psi(\Beta_i)\over\psi(\bar \Beta_i)}\cdot t(\Alpha_i\mid\bar \Beta_i), \]
ferner ist \([a_{i+1},b_{i+1}]=a_{i+1}\), woraus (Satz II)
\[ t(\Alpha_i\mid\bar \Beta_i)=t(\Alpha_{i+1}\mid \Beta_{i+1}) \]
folgt. Berücksichtigt man endlich, dass \(t(\Alpha_{n-1}\mid \Beta_{n-1})=1\) ist, so gelangt man zu der Formel
\[ \text{III.}\qquad t(\Alpha\mid \Beta)= {\psi(\Beta)\psi(\Beta_1)\cdots\psi(\Beta_{n-2}) \over \psi(\bar \Beta)\psi(\bar \Beta_1)\cdots\psi(\bar \Beta_{n-2})}. \]

Die Function \(v(\Alpha\mid \Beta)\) lässt sich unter Anwendung zweier Sätze, welche ein dualistisches Analogon zu den unter I und II angegebenen bilden, ebenfalls als Quotient aus Producten von \(\psi\)-Functionen darstellen. Dasselbe kann aber auch erreicht werden, indem man die Formeln § 7, I und die soeben für die Function \(t(\Alpha\mid \Beta)\) gefundene anwendet. Man erhält dann
\[ \text{IV.}\qquad v(\Alpha\mid \Beta)= {\psi(\Alpha)\psi(\Beta_1)\cdots\psi(\Beta_{n-2}) \over \psi(\bar \Beta)\psi(\bar \Beta_1)\cdots\psi(\bar \Beta_{n-2})}. \]

Die weitere Ausrechnung der Functionen \(t(\Alpha\mid \Beta)\) und \(v(\Alpha\mid \Beta)\), bei welcher wir uns auf primäre Classen beschränken können, soll erst an späterer Stelle erfolgen.

\section*{§ 9. Darstellung der Function \(\bar\gamma\) durch \(t\)-Functionen, der Function \(\bar\delta\) durch \(v\)-Functionen.}

Nachdem in § 8 gezeigt worden ist, wie sich die Functionen \(t\) und \(v\) durch \(\psi\)-Functionen ausdrücken lassen, soll nunmehr dargethan werden, wie man mit Hülfe der Functionen \(t\) und \(v\) die Functionen \(\bar\gamma\) und \(\bar\delta\) darstellen kann.

\NFolio{3}{33}Es seien \(\Alpha_1,\ldots,\Alpha_s,\Gamma,\Delta\) beliebige Classen \(n^{\text{ten}}\) Grades, und
\[ \mathfrak a^{(i)}_1,\mathfrak a^{(i)}_2,\ldots, \mathfrak a^{(i)}_{\psi(\Alpha_i)}\qquad (i=1,2,\ldots,s) \]
die sämmtlichen Moduln von \(\Alpha_i\). Die Anzahl der Systeme zu je \(s\) Moduln
\begin{equation} \mathfrak a^{(1)}_{q_1},\mathfrak a^{(2)}_{q_2},\ldots, \mathfrak a^{(s)}_{q_s}, \tag{1} \end{equation}
welche bez. den Classen \(\Alpha_1,\Alpha_2,\ldots,\Alpha_s\) angehören, beträgt
\[ \psi(\Alpha_1)\cdot\psi(\Alpha_2)\cdots\psi(\Alpha_s). \]
Die Anzahl der Systeme (1), für welche das kleinste gemeinsame Vielfache
\begin{equation} [\mathfrak a^{(1)}_{q_1},\mathfrak a^{(2)}_{q_2},\ldots, \mathfrak a^{(s)}_{q_s}] \tag{2} \end{equation}
gleich einem bestimmten Modul einer Classe \(\Theta\) wird, ist durch die Function \(\bar\gamma(\Theta;\Alpha_1,\ldots,\Alpha_s)\) dargestellt. Ist daher \(\mathfrak c\) irgend ein Modul von \(\Gamma\), so ist die Anzahl derjenigen Systeme (1), für welche (2) irgend ein der Classe \(\Theta\) angehöriger Divisor von \(\mathfrak c\) wird, gleich
\[ t(\Gamma\mid\Theta)\cdot\bar\gamma(\Theta;\Alpha_1,\ldots,\Alpha_s). \]
Um endlich die Anzahl aller Systeme (1) zu erhalten, für welche (2) irgend ein Divisor von \(\mathfrak c\) wird, hat man nur die Summe
\[ \sum_{\Theta}t(\Gamma\mid\Theta)\bar\gamma(\Theta;\Alpha_1,\ldots,\Alpha_s) \]
zu bilden, in welcher \(\Theta\) alle Classen \(n^{\text{ten}}\) Grades durchläuft. Bedenkt man aber, dass der Modul (2) stets und nur dann Divisor von \(\mathfrak c\) wird, wenn alle Moduln des Systems (1) Divisoren von \(\mathfrak c\) sind, so erkennt man, dass die zuletzt berechnete Anzahl auch durch den Ausdruck
\[ t(\Gamma\mid\Alpha_1)\cdot t(\Gamma\mid\Alpha_2)\cdots t(\Gamma\mid \Alpha_s) \]
dargestellt wird. Man erhält daher die Relation
\[ \text{I.}\qquad \sum_{\Theta}t(\Gamma\mid\Theta)\cdot\bar\gamma(\Theta;\Alpha_1,\ldots,\Alpha_s) =t(\Gamma\mid\Alpha_1)\cdots t(\Gamma\mid\Alpha_s). \]

Diese (für jedes System von Classen \(\Gamma,\Alpha_1,\ldots,\Alpha_s\) geltende) Relation reicht nun vollkommen hin, um die Function \(\bar\gamma\) zu definiren.

Zunächst erkennt man aus I, dass \(\bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)\) verschwindet, wenn \(\Gamma\) nicht Vielfaches jeder der Classen \(\Alpha_1,\ldots,\Alpha_s\) ist. In diesem Falle nämlich verschwindet das Product auf der rechten Seite von I. Setzen wir jetzt unsere Behauptung für alle Divisoren von \(\Gamma\) mit Ausnahme von \(\Gamma\) selbst als bewiesen voraus, so verschwindet für jedes von \(\Gamma\) verschiedene \(\Theta\) ein Factor des Productes unter dem Summenzeichen, während \(t(\Gamma\mid\Gamma)=1\) wird. Man erhält daher
\[ \bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)=0. \]
\NFolio{3}{34}Hieraus folgt, dass man für jede Classe \(\Gamma\) der Relation I die Form geben kann:
\begin{equation} \sum_{\substack{(\Theta,\Gamma)=\Theta\\(\Theta,\Gamma')=\Gamma'}} t(\Gamma\mid\Theta)\cdot\bar\gamma(\Theta;\Alpha_1,\ldots,\Alpha_s) =t(\Gamma\mid \Alpha_1)\cdots t(\Gamma\mid \Alpha_s), \tag{3} \end{equation}
wo \(\Gamma'\) das kleinste gemeinsame Vielfache der Classen \(\Alpha_1,\ldots,\Alpha_s\) bezeichnet und die Summation sich auf alle zwischen \(\Gamma\) und \(\Gamma'\) (mit Einschluss der Grenzen) liegende Classen \(\Theta\) erstreckt, wie dies durch die unter das Summenzeichen gesetzten Bedingungen
\[ (\Theta,\Gamma)=\Theta,\quad (\Theta,\Gamma')=\Gamma' \]
gekennzeichnet ist. Ist daher \(\Gamma=\Gamma'\), so erhält man einfach
\[ \bar\gamma(\Gamma';\Alpha_1,\ldots,\Alpha_s)=t(\Gamma'\mid \Alpha_1)\cdots t(\Gamma'\mid \Alpha_s), \]
ist aber \(\Gamma\) ein Vielfaches von \(\Gamma'\), jedoch von \(\Gamma'\) verschieden, so denken wir uns der Berechnung von \(\bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)\) die Berechnung derjenigen (nur in endlicher Anzahl verhandenen\Sic{3-18}) Ausdrücke \(\bar\gamma(\Theta;\Alpha_1,\ldots,\Alpha_s)\) vorangegangen, in denen \(\Theta\) zwischen \(\Gamma\) und \(\Gamma'\) liegt und von \(\Gamma\) verschieden ist. Man erhält dann aus (3)
\[ \text{Ia.}\quad \bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s) =t(\Gamma\mid \Alpha_1)\cdots t(\Gamma\mid \Alpha_s) -\sum_{\substack{(\Theta,\Gamma)=\Theta\\(\Theta,\Gamma')=\Gamma'\\\Theta\ne\Gamma}} t(\Gamma\mid\Theta)\bar\gamma(\Theta;\Alpha_1,\ldots,\Alpha_s), \]
und hier stehen auf der rechten Seite nur bekannte Grössen.

In gleicher Weise erhält man für \(\bar\delta\), wenn
\[ (\Alpha_1,\ldots,\Alpha_s)=\Delta' \]
gesetzt wird:
\[ \text{II.}\qquad \sum_{\Theta}v(\Theta\mid\Delta)\bar\delta(\Theta;\Alpha_1,\ldots,\Alpha_s) =v(\Alpha_1\mid\Delta)\cdots v(\Alpha_s\mid\Delta), \]
\[ \text{IIa.}\quad \bar\delta(\Delta;\Alpha_1,\ldots,\Alpha_s)=v(\Alpha_1\mid\Delta)\cdots v(\Alpha_s\mid\Delta) -\sum_{\substack{(\Theta,\Delta)=\Delta\\(\Theta,\Delta')=\Theta\\\Theta\ne\Delta}} v(\Theta\mid\Delta)\bar\delta(\Theta;\Alpha_1,\ldots,\Alpha_s). \]

Die Recursionsformeln Ia, IIa zeigen, dass man die Functionen \(\bar\gamma\) und \(\bar\delta\) aus \(t\)- bez. \(v\)-Functionen durch die Operationen Addition, Subtraction, Multiplication zusammensetzen kann. Diese Darstellung ist aber wesentlich complicirter als die Darstellung der Functionen \(t\) und \(v\) durch \(\psi\)-Functionen. Während nämlich bei dieser die Anzahl der darstellenden \(\psi\)-Functionen durch den Grad \(n\) der betrachteten Classen beschränkt ist, ist die Anzahl der bei der Darstellung der Functionen \(\bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)\), \(\bar\delta(\Delta;\Alpha_1,\ldots,\Alpha_s)\) verwandten \(t\)- und \(v\)-Functionen zwar in jedem einzelnen Falle eine endliche, sie ist aber, wenn \NFolio{3}{35}auch der Grad \(n\) und die Zahl \(s\) gegeben sind, an keine obere Grenze gebunden. Ferner wird durch die hier in den Formeln auftretende Subtraction die Beantwortung der Frage nach dem Verschwinden der \(\bar\gamma\)- und \(\bar\delta\)-Function sehr erschwert. Diese Schwierigkeiten werden beseitigt, indem es gelingt, die für die Functionen \(\bar\gamma\) und \(\bar\delta\) gewonnenen Ausdrücke umzuformen in Producte von Functionen, welche eine leichtere Uebersicht gestatten.

\section*{§ 10. Vorbereitende Betrachtungen.}

1. Wir beschränken uns von nun an auf die Betrachung\Sic{3-19} primärer Classen. Eine solche Classe
\[ \Alpha=\operatorname{Cl}(p^{r_1}\mid p^{r_2}\mid\cdots\mid p^{r_n}) \]
ist vollkommen bestimmt durch das Exponentensystem
\begin{equation} r_1,r_2,\ldots,r_n \tag{1} \end{equation}
und die Primzahl \(p\). Denken wir uns nur das Exponentensystem (1) gegeben, so haben wir es mit einer sog. ,,halbbestimmten`` primären Classe zu thun. Unter den kleinen griechischen Buchstaben sind im Folgenden stets halbbestimmte primäre Classen zu verstehen. Ist \(\alpha\) eine solche Classe und (1) das System ihrer Exponenten, so schreiben wir auch
\[ \alpha=\operatorname{cl}(r_1\mid r_2\mid\cdots\mid r_n). \]
Ist wie in § 6
\[ \begin{aligned} r_1&=\cdots=r_{s_1}=e_1,\\ r_{s_1+1}&=\cdots=r_{s_1+s_2}=e_2,\\ &\;\;\vdots\\ r_{n-s_k+1}&=\cdots=r_n=e_k, \end{aligned} \]
\[ e_1<e_2<\cdots<e_k, \]
so erhält man (§ 6, III; a, b)
\begin{align} \psi(\alpha) &=p^{\sum_{i>h}s_i s_h(e_i-e_h)} {\vartheta(p;n)\over \vartheta(p;s_1)\vartheta(p;s_2)\cdots\vartheta(p;s_k)} \tag{2}\\ &=p^{\sum_{i>h}s_i s_h(e_i-e_h-1)}\cdot  g(p;n,s_1)g(p;n-s_1,s_2)\cdots g(p;n-s_1-\cdots-s_{k-2},s_{k-1}) \notag \end{align}
als ganze Function der unbestimmten Primzahl \(p\).

Werden mehrere Classen \(\alpha,\beta,\ldots\) gleichzeitig betrachtet, so ist vorausgesetzt, dass für alle die unbestimmte Primzahl \(p\) dieselbe ist. Hiernach ist klar, was Ausdrücke wie ,,\(\alpha\) ist theilbar durch \(\beta\)`` u. a. bedeuten. Hat man \(s\) Classen
\[ \alpha_1,\alpha_2,\ldots,\alpha_s \]
und ist
\[ \alpha_i=\operatorname{cl}(a_{i1}\mid a_{i2}\mid\cdots\mid a_{in})\qquad (i=1,\ldots,s), \]
\[ \gamma'=[\alpha_1,\ldots,\alpha_s]=\operatorname{cl}(c'_1\mid\cdots\mid c'_n) \]
\NFolio{3}{36}ihr kleinstes gemeinsames Vielfaches,
\[ \delta'=(\alpha_1,\ldots,\alpha_s)=\operatorname{cl}(d'_1\mid\cdots\mid d'_n) \]
ihr grösster gemeinsamer Theiler, so ist \(c'_k\) \((k=1,\ldots,n)\) die grösste, \(d'_k\) die kleinste der Zahlen \(a_{1k},\ldots,a_{sk}\). Ferner ergiebt sich aus der in § 7 gegebenen Definition leicht, wie man das Grenzvielfache \(\gamma''=[|\alpha_1,\ldots,\alpha_s|]\) und den Grenztheiler \(\delta''=(|\alpha_1,\ldots,\alpha_s|)\) der Classen \(\alpha_1,\ldots,\alpha_s\) zu ermitteln hat: Man ordne die \(n\cdot s\) Exponenten von \(\alpha_1,\ldots,\alpha_s\) nach ihrer Grösse (sodass sie eine nirgends abnehmende Reihe bilden). Sind \(d''_1,\ldots,d''_n\) die \(n\) kleinsten, \(c''_1,\ldots,c''_n\) die \(n\) grössten, so ist
\[ \gamma''=\operatorname{cl}(c''_1\mid\cdots\mid c''_n),\qquad \delta''=\operatorname{cl}(d''_1\mid\cdots\mid d''_n). \]

Dass \(\alpha\) durch \(\beta\) theilbar ist, drücken wir durch die Ungleichung \(\alpha\ge\beta\) oder \(\beta\le\alpha\) aus; die Bezeichnungen \(\alpha>\beta\), \(\beta<\alpha\) schliessen die Gleichheit der Classen \(\alpha\) und \(\beta\) aus.

Ist die Ungleichung \(\alpha\ge\beta\) nicht erfüllt, so verschwinden \(t(\alpha\mid\beta)\) und \(v(\alpha\mid\beta)\) identisch, d. h. für jedes \(p\). Sonst ergiebt sich die Bedeutung von \(t(\alpha\mid\beta)\) und \(v(\alpha\mid\beta)\) aus den Formeln § 8, III, IV, ebenso wie die der Functionen \(\bar\gamma(\gamma;\alpha_1,\ldots,\alpha_s)\), \(\bar\delta(\delta;\alpha_1,\ldots,\alpha_s)\) aus den Formeln § 9, Ia, IIa. Alle diese Functionen sind, wie man leicht erkennt, ganze Functionen von \(p\). Die Darstellung gewinnt an Anschaulichkeit, wenn wir hierbei \(p\) als eine im reellen Gebiete beliebig veränderliche Grösse betrachten. Wir bringen dies äusserlich zum Ausdruck, indem wir den Buchstaben \(p\) durch \(x\) ersetzen.

2. Somit haben wir jetzt
\[ \begin{aligned} \psi(\alpha) &=x^{\sum_{i>h}s_i s_h(e_i-e_h)} {\vartheta(x;n)\over \vartheta(x;s_1)\cdots\vartheta(x;s_k)}\\ &=x^{\sum_{i>h}s_i s_h(e_i-e_h-1)} g(x;n,s_1)\cdots g(x;n-s_1-\cdots-s_{k-2},s_{k-1}), \end{aligned} \]
wo \(s_1,\ldots,s_k,e_1,\ldots,e_k\) ihre frühere Bedeutung haben. Sind also die Exponenten von \(\alpha\) nicht numerisch gegeben, so muss man, um den Ausdruck \(\psi(\alpha)\) bilden zu können, noch die Zahlen \(s_1,\ldots,s_k\) haben, d. h. es muss von zwei aufeinanderfolgenden Exponenten noch gesagt sein, ob sie gleich sind oder nicht. Noch grösseren Unbequemlichkeiten ist man bei den Functionen \(t\) und \(v\) ausgesetzt, und die Behandlung der Functionen \(\bar\gamma\) und \(\bar\delta\) wird dadurch ganz unübersichtlich. Man kann diese Schwierigkeiten beseitigen, indem man die Exponenten \NFolio{3}{37}durch andere Grössen ersetzt, welche unter dem Namen ,,Indices`` in die Betrachtung eingeführt werden mögen.

Als ,,Reihe der Indices`` einer Classe \(\alpha\) bezeichnen wir eine unendliche Reihe ganzer Zahlen
\[ a_1,a_2,a_3,\ldots, \]
deren \(h^{\text{tes}}\) Element \(a_h\) angiebt, wie viele Exponenten von \(\alpha\) kleiner als \(h\) sind. So gehören z. B. zu den Classen
\[ \operatorname{cl}(2\mid 3\mid 3\mid 5\mid 8);\qquad \operatorname{cl}(0\mid 4\mid 7) \]
die Reihen
\[ 0,0,1,3,3,4,4,4,5,5,5,\ldots; \qquad 1,1,1,1,2,2,2,3,3,\ldots. \]

Man erkennt leicht die Richtigkeit der folgenden Sätze:

1) Die Reihe der Indices einer Classe \(n^{\text{ten}}\) Grades \(\alpha\) ist eine unendliche niemals abnehmende Reihe ganzer nicht negativer Zahlen, welche bis zur Zahl \(n\) ansteigt.

2) Umgekehrt ist jede Reihe, welche die unter 1) angegebenen Eigenschaften besitzt, Reihe der Indices für eine gewisse Classe \(\alpha\) vom Grade \(n\).

3) Der Definition zufolge giebt der \(h^{\text{te}}\) Index von \(\alpha\) an, wie viele Exponenten \(<h\) sind.

4) Umgekeht\Sic{3-20} giebt der \(h^{\text{te}}\) Exponent von \(\alpha\) an, wie viele Indices \(<h\) sind.

Man kann sich die Reihe der Indices \(a_1,a_2,\ldots\) einer Classe \(\alpha\) auch nach der negativen Seite hin fortgesetzt denken. Es ist dann \(a_0=0\), \(a_{-1}=0\), \(a_{-2}=0,\ldots\) zu setzen.

Wir fügen nun zu den Sätzen 1) bis 4) noch die folgenden, deren Beweis ebenfalls leicht ist.

5) Sind \(\alpha\) und \(\beta\) Classen vom Grade \(n\), \(a_h\) (wo für \(h\) jede ganze Zahl zu setzen ist) die Indices von \(\alpha\), \(b_h\) die Indices von \(\beta\), so ist die Ungleichung \(\alpha\ge\beta\) dann und nur dann erfüllt, wenn für jedes \(h\), \(a_h\le b_h\) ist.

Es seien jetzt
\[ \alpha_1,\alpha_2,\ldots,\alpha_s \]
Classen \(n^{\text{trn}}\Sic{3-21}\) Grades und es werde
\[ [\alpha_1,\alpha_2,\ldots,\alpha_s]=\gamma',\quad (\alpha_1,\alpha_2,\ldots,\alpha_s)=\delta', \]
\[ [|\alpha_1,\alpha_2,\ldots,\alpha_s|]=\gamma'',\quad (|\alpha_1,\alpha_2,\ldots,\alpha_s|)=\delta'' \]
gesetzt; mit \(a_h^{(i)}\) \((i=1,2,\ldots,s)\), \(c'_h,d'_h,c''_h,d''_h\) seien die Indices der Classen \(\alpha_i\) \((i=1,2,\ldots,s)\), \(\gamma'\), \(\delta'\), \(\gamma''\), \(\delta''\) bezeichnet. Aus 5) folgt:

6) Der \(h^{\text{te}}\) Index \(c'_h\) des kleinsten gemeinsamen Vielfachen \(\gamma'\) von \(\alpha_1,\ldots,\alpha_s\) ist gleich dem kleinsten, der \(h^{\text{te}}\) Index \(d'_h\) des grössten gemeinsamen Theilers \(\delta'\) von \(\alpha_1,\ldots,\alpha_s\) gleich dem grössten unter den \(h^{\text{ten}}\) Indices \(a_h^{(1)},\ldots,a_h^{(s)}\) von \(\alpha_1,\ldots,\alpha_s\).

\NFolio{3}{38}Für die Reihen der Indices des Grenzvielfachen und des Grenztheilers erhält man den Satz:

7) Der \(h^{\text{te}}\) Index \(c''_h\) des Grenzvielfachen \(\gamma''\) der Classen \(\alpha_1,\ldots,\alpha_s\) ist gleich der grösseren der beiden Zahlen
\[ 0\quad\text{und}\quad n-\sum_{i=1}^s(n-a_h^{(i)})=\biggl(\sum_{i=1}^s a_h^{(i)}\biggr)-(s-1)n, \]
der \(h^{\text{te}}\) Index \(d''_h\) ihres Grenztheilers \(\delta''\) gleich der kleineren der beiden Zahlen
\[ n\quad\text{und}\quad \sum_{i=1}^s a_h^{(i)}. \]
Dabei sind mit \(a_h^{(i)}\) die Indices von \(\alpha_i\) bezeichnet worden.

Aus 4) ergiebt sich leicht:

8) Zwischen den Indices \(a_h\) und den Exponenten \(\bar a_1,\ldots,\bar a_n\) einer Classe \(\alpha\) besteht unter anderen die Relation
\[ (1-n)\bar a_1+(3-n)\bar a_2+(5-n)\bar a_3+\cdots+(n-1)\bar a_n =\sum_h a_h(n-a_h). \]

Die Grenzen, bis zu welchen die Summation erstreckt werden muss, brauchen nicht angegeben zu werden, da die Relation jedenfalls richtig ist, wenn man \(h\) alle ganzen Zahlen durchlaufen lässt.

3. In § 6 ist die Function \(g(x;n,m)\) eingeführt und für alle ganzzahligen Werthe von \(n\) und \(m\) definirt worden. Wir stellen hier einige Formeln und Satze\Sic{3-22}, welche diese Function betreffen und welche wir später brauchen, zusammen.
\[ \begin{array}{r@{\quad}l} 1)&\displaystyle g(x;n,m)={ (1-x^n)(1-x^{n-1})\cdots(1-x^{n-m+1})\over(1-x)(1-x^2)\cdots(1-x^m)}\quad\text{für}\quad m>0.\\[1.4ex] 2)&g(x;n,0)=1.\\ 3)&g(x;n,m)=0\quad\text{für}\quad m<0.\\ 4)&g(x;0,m)=0\quad\text{für}\quad m\gtrless 0,\qquad g(x;0,0)=1.\\ 5)&g(x;n,m)=g(x;n-1,m)+x^{n-m}g(x;n-1,m-1).\\ 6)&g(x;n,m)=g(x;n-1,m-1)+x^m g(x;n-1,m).\\ 7)&\displaystyle g(x;n,m)=x^{m(n-m)}g\left({1\over x};n,m\right).\\ 8)&g(x;s,q)\cdot g(x;s-q,r)=g(x;s,r)\cdot g(x;s-r,q).\\ 9)&g(x;-n,m)=(-1)^m x^{-mn-{m(m-1)\over2}}g(x;n+m-1,m).\\ 10)&g(x;n,m)=g(x;n,n-m)\quad\text{für}\quad n\ge 0.\\[0.5ex] 11)&\displaystyle g\left({1\over x};n,m\right)={\vartheta(x;n)\over\vartheta(x;m)\vartheta(x;n-m)}\quad\text{für}\quad n\ge m\ge 0. \end{array} \]

12) In allen Fällen giebt die Entwickelung von \(g\) nach Potenzen \NFolio{3}{39}von \(x\) nur eine endliche Anzahl positiver und negativer Potenzen und sind die Coefficienten ganze nicht negative Zahlen.

13) Für \(n\ge0\) ist \(g(x;n,m)\) eine ganze Function von \(x\), für \(n>0\), \(m\ge0\) verschwindet dieselbe nicht identisch.

\section*{§ 11. Die Functionen \(\psi(\alpha)\), \(t(\alpha\mid\beta)\), \(v(\alpha\mid\beta)\), dargestellt mit Hilfe der Indices.}

Hat die Classe
\[ \alpha=\operatorname{cl}(\bar a_1\mid\bar a_2\mid\cdots\mid\bar a_n) \]
die Indices \(a_h\), so stellt \(a_h-a_{h-1}\) die Anzahl derjenigen Exponenten dar, welche gleich \(h-1\) sind. Berücksichtigt man daher, dass \(\vartheta(x;0)=1\) ist, so erhält man nach § 6, III die Formel
\begin{equation} \psi(\alpha)=x^{(1-n)\bar a_1+(3-n)\bar a_2+\cdots+(n-1)\bar a_n}\cdot  {\vartheta(x;a)\Sic{3-23}\over\prod_h\vartheta(x;a_h-a_{h-1})}. \tag{1} \end{equation}
Es ist aber (§ 10, 2, 8))
\[ x^{(1-n)\bar a_1+(3-n)\bar a_2+\cdots+(n-1)\bar a_n}=x^{\sum_h(n-a_h)a_h}, \]
ferner
\[ \vartheta(x;n)=\prod_h{\vartheta(x;n-a_{h-1})\over\vartheta(x;n-a_h)}=\prod_h{\vartheta(x;a_h)\over\vartheta(x;a_{h-1})}, \]
\begin{align*} {\vartheta(x;n)\over\prod_h\vartheta(x;a_h-a_{h-1})} &=\prod_h {\vartheta(x;n-a_{h-1})\over\vartheta(x;n-a_h)\vartheta(x;a_h-a_{h-1})}\\ &=\prod_h {\vartheta(x;a_h)\over\vartheta(x;a_{h-1})\vartheta(x;a_h-a_{h-1})}\\ &=\prod_h g\left({1\over x};n-a_{h-1},n-a_h\right)\\ &=\prod_h g\left({1\over x};a_h,a_{h-1}\right)\qquad \text{(§ 10, 3, 11)),} \end{align*}
und daher unter Berücksichtigung von § 10, 3, 7)
\begin{align*} \text{I.}\quad \psi(\alpha)&=x^{\sum_h(n-a_h)a_h}\prod_h g\left({1\over x};n-a_{h-1},n-a_h\right)\\ &=x^{\sum_h(n-a_h)a_h}\prod_h g\left({1\over x};a_h,a_{h-1}\right)\\ &=x^{\sum_h(n-a_h)a_{h-1}}\prod_h g(x;n-a_{h-1},n-a_h)\\ &=x^{\sum_h(n-a_h)a_{h-1}}\prod_h g(x;a_h,a_{h-1}). \end{align*}

\NFolio{3}{40}Ist von den Classen
\[ \begin{aligned} \alpha&=\operatorname{cl}(a'_1\mid\cdots\mid a'_n),\\ \beta&=\operatorname{cl}(b'_1\mid\cdots\mid b'_n)=\beta_0 \end{aligned} \]
die erste durch die zweite theilbar, so ist (§ 8, III)
\begin{equation} t(\alpha\mid\beta)= {\psi(\beta)\cdot\varphi(\beta_1)\cdots\psi(\beta_{n-2}) \over \varphi(\bar\beta)\cdot\psi(\bar\beta_1)\cdots\psi(\bar\beta_{n-2})}\Sic{3-24} = {\psi(\beta)\cdot\psi(\beta_1)\cdots\psi(\beta_{n-1}) \over \psi(\bar\beta)\cdot\psi(\bar\beta_1)\cdots\psi(\bar\beta_{n-1})}. \tag{2} \end{equation}
Dabei ergiebt sich die Bedeutung der Classen
\[ \bar\beta=\bar\beta_0,\ \beta_i,\ \bar\beta_i\qquad (i=1,\ldots,n-1) \]
aus § 8, (5). Wir bezeichnen mit
\[ a_h,\ b_h=b_h^{(0)},\ \bar b_h^{(0)},\ b_h^{(i)},\ \bar b_h^{(i)}\qquad (i=1,\ldots,n-1) \]
die Indices der Classen
\[ \alpha,\ \beta=\beta_0,\ \bar\beta=\bar\beta_0,\ \beta_i,\ \bar\beta_i \]
und erhalten, weil \(\beta_i\) und \(\bar\beta_i\) \((i=0,\ldots,n-1)\) vom Grade \(n-i\) sind,
\[ \psi(\beta_i)=x^{\sum_h(n-i-b_h^{(i)})b_h^{(i)}}\prod_h g\left({1\over x};b_h^{(i)},b_{h-1}^{(i)}\right), \]
\[ \psi(\bar\beta_i)=x^{\sum_h(n-i-\bar b_h^{(i)})\bar b_h^{(i)}}\prod_h g\left({1\over x};\bar b_h^{(i)},\bar b_{h-1}^{(i)}\right), \]
also nach (2)
\begin{equation} t(\alpha\mid\beta) =x^{\sum_h\sum_{i=0}^{n-1}\{(n-i-b_h^{(i)})b_h^{(i)}-(n-i-\bar b_h^{(i)})\bar b_h^{(i)}\}} \prod_h\prod_{i=0}^{n-1} {g\left({1\over x};b_h^{(i)};b_{h-1}^{(i)}\right)\Sic{3-25}\over g\left({1\over x};\bar b_h^{(i)},\bar b_{h-1}^{(i)}\right)}. \tag{3} \end{equation}
Wir wollen den eben gefundenen Ausdruck so umformen, dass er nur die Indices von \(\alpha\) und \(\beta\) enthält.

Für \(a_h<i\) ist der Exponent von \(\alpha\) \(a'_i\ge h\), daher werden, wie aus § 8, (5) zu ersehen, \(b_h^{(i)}=0\), \(\bar b_h^{(i)}=0\),
\[ \text{für}\quad a_h=i\quad\text{ist}\quad a'_i<h\le a'_{i+1} \]
mithin
\[ \bar b_h^{(i)}=0, \qquad b_h^{(i)}=b_h-i=b_h-a_h, \]
\[ \text{für}\quad a_h>i\quad\text{ist}\quad a'_{i+1}<h, \]
daher wird
\[ b_h^{(i)}=\bar b_h^{(i)}=b_h-i. \]
Hieraus folgt
\begin{align*} (n-i-b_h^{(i)})b_h^{(i)}-(n-i-\bar b_h^{(i)})\bar b_h^{(i)}&=0\quad\text{für}\quad i\gtrless a_h,\\ &=(n-b_h)(b_h-a_h)\quad\text{für}\quad i=a_h, \end{align*}
\begin{equation} \sum_h\sum_{i=0}^{n-1}(n-i-b_h^{(i)})b_h^{(i)}-(n-i-\bar b_h^{(i)})\bar b_h^{(i)} =\sum_h(n-b_h)(b_h-a_h). \tag{4} \end{equation}
\NFolio{3}{41}Die Summe rechts ist über alle \(h\) zu erstrecken, für welche \(a_h\) einen der Werthe \(0,1,\ldots,n-1\) hat; da aber \(a_h\) ausserdem nur noch gleich \(n\) sein kann und in diesem Falle auch \(b_h=n\) wird, so brauchen wir dem \(h\) keine Beschränkung aufzuerlegen. Ferner ergiebt sich
\begin{align*} {g\left({1\over x};b_h^{(i)},b_{h-1}^{(i)}\right)\over g\left({1\over x};\bar b_h^{(i)},\bar b_{h-1}^{(i)}\right)}&=1\quad\text{für}\quad i\gtrless a_{h-1},\\ &=g\left({1\over x};b_h-a_{h-1},b_{h-1}-a_{h-1}\right)\quad\text{für}\quad i=a_{h-1}, \end{align*}
\begin{equation} \prod_h\prod_{i=0}^{n-1}{g\left({1\over x};b_h^{(i)},b_{h-1}^{(i)}\right)\over g\left({1\over x};\bar b_h^{(i)},\bar b_{h-1}^{(i)}\right)}=\prod_h g\left({1\over x};b_h-a_{h-1},b_{h-1}-a_{h-1}\right). \tag{5} \end{equation}
\begin{align*} \text{II.}\quad t(\alpha\mid\beta) &=x^{\sum_h(n-b_h)(b_h-a_h)}\cdot  \prod_h g\left({1\over x};b_h-a_{h-1},b_{h-1}-a_{h-1}\right)\\ &=x^{\sum_h(n-b_h)(b_{h-1}-a_{h-1})} \prod_h g(x;b_h-a_{h-1},b_{h-1}-a_{h-1})\\ &=x^{\sum_h(n-b_h)(b_h-a_h)}\cdot  \prod_h g\left({1\over x};b_h-a_{h-1},b_h-b_{h-1}\right)\\ &=x^{\sum_h(n-b_h)(b_{h-1}-a_{h-1})} \prod_h g(x;b_h-a_{h-1},b_h-b_{h-1})\\ &\qquad\text{(§ 10, 3, 10)).} \end{align*}
Nach § 7, I hat man jetzt
\begin{align} v(\alpha\mid\beta)={\psi(\alpha)\over\psi(\beta)}t(\alpha\mid\beta)&=x^{\sum_h\{(n-a_h)a_h-(n-b_h)b_h+(n-b_h)(b_h-a_h\}}\Sic{3-26} \tag{6}\\ &\quad\cdot\prod_h {g\left({1\over x};a_h,a_{h-1}\right)g\left({1\over x};b_h-a_{h-1},b_{h-1}-a_{h-1}\right)\over g\left({1\over x};b_h,b_{h-1}\right)}. \notag \end{align}
Es ist aber
\begin{equation} x^{\sum_h\{(n-a_h)a_h-(n-b_h)b_h+(n-b_h)(b_h-a_h)\}}=x^{\sum_h(b_h-a_h)a_h}, \tag{7} \end{equation}
und nach § 10, 3, 11) der Ausdruck hinter dem Productzeichen gleich
\NFolio{3}{42}\[ {\vartheta(x;a_h\Sic{3-27}\over\vartheta(x;a_{h-1})\vartheta(x;a_h-a_{h-1})}\cdot{\vartheta(x;b_{h-1})\vartheta(x;b_h-b_{h-1})\over\vartheta(x;b_h)}\cdot{\vartheta(x;b_h-a_{h-1})\over\vartheta(x;b_{h-1}-a_{h-1})\vartheta(x;b_h-b_{h-1})}. \]
Da nun
\[ \prod_h{\vartheta(x;a_h)\over\vartheta(x;a_{h-1})}=\vartheta(x;n),\qquad \prod_h{\vartheta(x;b_{h-1})\over\vartheta(x;b_h)}={1\over\vartheta(x;n)}, \]
\begin{align*} \prod_h{\vartheta(x;b_h-a_{h-1})\over\vartheta(x;a_h-a_{h-1})\vartheta(x;b_{h-1}-a_{h-1})}&=\prod_h{\vartheta(x;b_h-a_{h-1})\over\vartheta(x;a_h-a_{h-1})\vartheta(x;b_h-a_h)}\\ &=\prod_h g\left({1\over x};b_h-a_{h-1},b_h-a_h\right), \end{align*}
so geht (6) über in
\begin{align*} \text{III.}\quad v(\alpha\mid\beta)&=x^{\sum_h(b_h-a_h)a_h} \prod_h g\left({1\over x};b_h-a_{h-1},b_h-a_h\right)\\ &=x^{\sum_h(b_h-a_h)a_{h-1}} \prod_h g(x;b_h-a_{h-1},b_h-a_h)\\ &=x^{\sum_h(b_h-a_h)a_h} \prod_h g\left({1\over x};b_h-a_{h-1},a_h-a_{h-1}\right)\\ &=x^{\sum_h(b_h-a_h)a_{h-1}} \prod_h g(x;b_h-a_{h-1},a_h-a_{h-1}). \end{align*}

Alle diese Ausdrücke sind unter der Voraussetzung hergeleitet worden, dass \(\alpha\ge\beta\) ist. Ist aber diese Voraussetzung nicht erfüllt, so kann man \(h\) so wählen, dass \(b_{h-1}<a_{h-1}\le b_h\) ist, dann wird
\begin{align*} g\left({1\over x};b_h-a_{h-1},b_{h-1}-a_{h-1}\right)&=0,\\ g(x;b_h-a_{h-1},b_{h-1}-a_{h-1})&=0,\\ g\left({1\over x};b_h-a_{h-1},b_h-b_{h-1}\right)&=0,\\ g(x;b_h-a_{h-1},b_h-b_{h-1})&=0, \end{align*}
die vier unter II angegebenen Ausdrücke verschwinden also identisch, und dasselbe gilt von den vier Ausdrücken III. Da nun in dem hier besprochenen Fall thatsächlich \(t(\alpha\mid\beta)=0\), \(v(\alpha\mid\beta)=0\) ist, so bestehen die angegebenen Formeln ohne jede Einschränkung.

\section*{§ 12. Die Grade der Functionen \(\psi\), \(t\), \(v\), \(\bar\gamma\), \(\bar\delta\).}

\NFolio{3}{43}Da es im Folgenden nirgends mehr nöthig sein wird, Classen verschiedenen Grades neben einander zu betrachten, so sei jetzt festgesetzt, dass der Grad aller vorkommenden Classen mit \(n\) bezeichnet werde.

Die Formeln § 11, I zeigen, dass \(\psi(\alpha)\) eine ganze Function von \(x\) mit ganzzahligen Coefficienten ist, dass der Coefficient der höchsten Potenz von \(x\) gleich 1 und der Grad von \(\psi(\alpha)\) gleich
\begin{equation} \sum_h(n-a_h)a_h \tag{1} \end{equation}
ist, wenn mit \(a_h\) die Indices von \(\alpha\) bezeichnet werden. Ist \(\beta\) ein Divisor von \(\alpha\), so sind (§ 11, II, III) \(t(\alpha\mid\beta)\), \(v(\alpha\mid\beta)\) ebenfalls ganze Functionen von \(x\) mit ganzzahligen Coefficienten, und es ist auch bei ihnen der Coefficient der höchsten Potenz von \(x\) gleich 1. Als die Grade der Functionen \(t(\alpha\mid\beta)\), \(v(\alpha\mid\beta)\) ergeben sich, wenn mit \(b_h\) die Indices von \(\beta\) bezeichet\Sic{3-28} werden, die Ausdrücke
\begin{equation} \sum_h(n-b_h)(b_h-a_h), \tag{2} \end{equation}
\begin{equation} \sum_h(b_h-a_h)a_h. \tag{3} \end{equation}

Für die Functionen \(\bar\gamma(\gamma;\alpha_1,\ldots,\alpha_s)\), \(\bar\delta(\delta;\alpha_1,\ldots,\alpha_s)\) haben wir nach § 9, IIa, IIIa\Sic{3-29} die Relationen
\begin{equation} \left\{ \begin{aligned} \bar\gamma(\gamma;\alpha_1,\ldots,\alpha_s) &=t(\gamma\mid\alpha_1)\cdots t(\gamma\mid\alpha_s) -\sum_{\gamma'\le\mu<\gamma}t(\gamma\mid\mu)\bar\gamma(\mu;\alpha_1,\ldots,\alpha_s),\\ \bar\delta(\delta;\alpha_1,\ldots,\alpha_s) &=v(\alpha_1\mid\delta)\cdots v(\alpha_s\mid\delta) -\sum_{\delta'\ge\mu>\delta}v(\mu\mid\delta)\bar\delta(\mu;\alpha_1,\ldots,\alpha_s), \end{aligned} \right. \tag{4} \end{equation}
worin \(\gamma'=[\alpha_1,\ldots,\alpha_s]\), \(\delta'=(\alpha_1,\ldots,\alpha_s)\) ist und die Summation über alle diejenigen Classen \(\mu\) zu erstrecken ist, welche den unter den Summenzeichen angegebenen Bedingungen genügen. Aus (4) und den Eigenschaften der Functionen \(t\) und \(v\) ersieht man, dass \(\bar\gamma\) und \(\bar\delta\) ganze Functionen von \(x\) mit ganzzahligen Coefficienten sind, ferner, dass \(\bar\gamma\) verschwindet, wenn die Bedingung \(\gamma\ge\gamma'\) nicht erfüllt ist, dass \(\bar\delta\) verschwindet, wenn die Bedingung \(\delta\le\delta'\) nicht erfüllt ist.

Wir wollen zunächst den Grad von \(\bar\delta\) näher untersuchen und setzen \(\delta\le\delta'\) voraus. Der Coefficient der höchsten Potenz von \(x\) kann in keiner \(\bar\delta\)-Function negativ sein, weil die Function für keinen Primzahlwerth \NFolio{3}{44}von \(x\) negativ sein kann, indem sie alsdann eine gewisse Anzahl darstellt. Aus (4) folgt daher, dass der Grad von \(\bar\delta(\delta;\alpha_1,\ldots, \alpha_s)\) höchstens gleich dem Grade von \(v(\alpha_1\mid\delta)\cdots v(\alpha_s\mid\delta)\) d. i. --- wenn mit \(a_h^{(i)}\), \(d_h\) die Indices von \(\alpha_i\) \((i=1, \ldots,s)\), \(\delta\) bezeichnet werden ---
\begin{equation} \sum_{i=1}^s\sum_h(d_h-a_h^{(i)})a_h^{(i)} \tag{5} \end{equation}
sein kann und dass nur die beiden folgenden Fälle möglich sind:

Entweder sind die Grade der Functionen
\begin{equation} v(\mu\mid\delta)\bar\delta(\mu;\alpha_1,\ldots,\alpha_s) \tag{6} \end{equation}
\((\delta'\ge\mu>\delta)\) sämmtlich kleiner als der Ausdruck (5); dann erreicht \(\bar\delta\) den angegebenen Maximalgrad und der Coefficient der höchsten Potenz ist 1. Oder es steigt von den Functionen (6) eine bis zum Grade
\[ \sum_{i=1}^s\sum_h(d_h-a_h^{(i)})a_h^{(i)} \]
an, dann bleibt der Grad von \(\bar\delta\) hinter diesem Ausdruck zurück.

Wir wollen beweisen, dass die Function \(\bar\delta(\delta;\alpha_1, \ldots,\alpha_s)\) den angegebenen Maximalgrad (5) dann und nur dann erreicht, wenn die Classe \(\delta\), welche bereits als Divisor von \(\delta'\) vorausgesetzt wurde, ein Vielfaches des Grenztheilers \(\delta''\) der Classen \(\alpha_1, \ldots,\alpha_s\) ist. --- Bezeichnen wir zu diesem Zweck mit \(m_h\) die Indices der variabelen Classe \(\mu\), so ergiebt sich als Maximum für den Grad von
\[ v(\mu\mid\delta)\cdot\bar\delta(\mu;\alpha_1,\ldots,\alpha_s) \]
der Ausdruck
\begin{align} &\sum_h(d_h-m_h)m_h+\sum_{i=1}^s\sum_h(m_h-a_h^{(i)})a_h^{(i)} \notag\\ &\qquad =\sum_{i=1}^s\sum_h(d_h-a_h^{(i)})a_h^{(i)} -\sum_h\biggl\{(d_h-m_h)\biggl(\biggl(\sum_{i=1}^s a_h^{(i)}\biggr)-m_h\biggr)\biggr\}. \tag{7} \end{align}
Es wird ferner (§ 10, 2, 7) u. 5)) \(\delta\) dann und nur dann ein Vielfaches von \(\delta''\) sein, wenn für jedes \(h\)
\begin{equation} d_h\le\sum_{i=1}^s a_h^{(i)} \tag{8} \end{equation}
ist.

Ist nun diese Ungleichung beständig erfüllt, so folgt aus \(\mu>\delta\), dass kein Glied der Summe
\begin{equation} \sum_h\biggl\{(d_h-m_h)\biggl(\biggl(\sum_{i=1}^s a_h^{(i)}\biggr)-m_h\biggr)\biggr\} \tag{9} \end{equation}
\NFolio{3}{45}negativ wird. Dagegen muss wenigstens ein positives Glied in der Summe vorkommen, da die Gleichheit von \(\mu\) und \(\delta\) ausgeschlossen ist, also wenigstens für ein \(h\) die Differenz \(d_h-m_h\) und somit auch
\[ \biggl(\sum_{i=1}^s a_h^{(i)}\biggr)-m_h>0 \]
ausfällt. In dem betrachteten Falle ist daher der Ausdruck (7) für jedes \(\mu\) kleiner als der Ausdruck (5).

Wenn dagegen die Bedingungen (8) nicht durchweg erfüllt sind, so setzen wir
\[ [\delta,\delta'']=\mu', \]
dann ist der Index \(m'_h\) von \(\mu'\) gleich der kleineren der beiden Zahlen \(\sum_{i=1}^s a_h^{(i)}\) und \(d_h\), und die Classe \(\mu'\) kommt, weil \(\delta'\ge\mu'>\delta''\Sic{3-30}\) ist, unter den Classen \(\mu\) vor. Aus \(m'_h\le\sum_{i=1}^s a_h^{(i)}\) folgt nach dem soeben Bewiesenen, dass die Function \(\bar\delta(\mu';\alpha_1, \ldots,\alpha_s)\) wirklich bis zum Grade
\[ \sum_{i=1}^s\sum_h(m'_h-a_h^{(i)})a_h^{(i)} \]
die Function
\[ v(\mu'\mid\delta)\cdot\bar\delta(\mu';\alpha_1,\ldots,\alpha_s) \]
bis zum Grade
\[ \sum_{i=1}^s\sum_h(d_h-a_h^{(i)})a_h^{(i)} -\sum_h\biggl\{(d_h-m'_h)\biggl(\biggl(\sum_{i=1}^s a_h^{(i)}\biggr)-m'_h\biggr)\biggr\} \]
ansteigt, und da überdies das Product
\[ (d_h-m'_h)\biggl(\biggl(\sum_{i=1}^s a_h^{(i)}\biggr)-m'_h\biggr) \]
für jedes \(h\) verschwindet, so wird der Grad von
\[ v(\mu'\mid\delta)\cdot\bar\delta(\mu';\alpha_1,\ldots,\alpha_s) \]
gleich
\[ \sum_{i=1}^s\sum_h(d_h-a_h^{(i)})a_h^{(i)}. \]

In ganz ähnlicher Weise ergeben sich für die Function \(\bar\gamma(\gamma;\alpha_1, \ldots,\alpha_s)\) die folgenden Resultate:

\NFolio{3}{46}Ist \(\gamma\) ein Vielfaches von \(\gamma'=[\alpha_1, \ldots,\alpha_s]\), so ist \(\bar\gamma(\gamma;\alpha_1, \ldots,\alpha_s)\) höchstens vom Grade
\begin{equation} \sum_{i=1}^s\sum_h(n-a_h^{(i)})(a_h^{(i)}-c_h), \tag{10} \end{equation}
wo mit \(c_h\) die Indices von \(\gamma\) bezeichnet worden sind. Die Function \(\bar\gamma\) erreicht diesen Grad, wenn \(\gamma\) Divisor von \(\gamma''=[|\alpha_1, \ldots,\alpha_s|]\) ist, und der Coefficient der höchsten Potenz von \(x\) ist alsdann \(=1\); in den anderen Fällen wird der Maximalgrad nicht erreicht.

Da die Functionen \(\bar\gamma\) und \(\bar\delta\) in den Fällen, in welchen der angegebene Maximalgrad erreicht wird, nicht identisch verschwinden, so müssen sie, sobald \(x\) eine gewisse positive Grösse überschreitet, stets positiv bleiben. Es wird sich später zeigen, dass dies schon für \(x>1\) eintritt, dass daher die Functionen für keinen Primzahlwerth von \(x\) verschwinden. Ferner wird es sich herausstellen, dass in den übrigen Fällen, für welche bisher nur gezeigt wurde, dass jener Maximalgrad nicht erreicht wird, die Functionen \(\bar\gamma\) und \(\bar\delta\) identisch verschwinden.

Damit ist alsdann der Beweis des Satzes § 7, V vollständig geführt. Um aber dahin zu gelangen, genügt es nicht, die Grade der Functionen \(\bar\gamma\) und \(\bar\delta\) zu betrachten. Wir müssen ihre Natur näher untersuchen und wollen zunächst diejenigen Functionen ins Auge fassen, aus denen sich, wie später nachgewiesen wird, die Functionen \(\bar\gamma\) und \(\bar\delta\) durch Multiplication unter Hinzufügung eines Factors, der nur eine Potenz von \(x\) ist, herstellen lassen, in derselben Weise, wie die Functionen \(\psi,t,v\) mit Hilfe der \(g\)-Functionen ausgedrückt wurden.

\section*{§ 13. Die \(\omega\)-Functionen.}

1. Wir bezeichnen mit
\[ \omega(x\mid k\mid e\mid q_1,r_1;q_2,r_2;\ldots;q_s,r_s) \]
die Summe
\begin{equation} \sum_m(-1)^m x^{{m(m-1)\over2}-km}\cdot  g(x;e,m)g(x;q_1-m,r_1)g(x;q_2-m,r_2)\cdots g(x;q_s-m,r_s). \tag{1} \end{equation}

\(x\) heisst das Argument, \(k\) der erste, \(e\) der zweite Parameter der \(\omega\)-Functionen, \(q_1\) und \(r_1\) bilden das erste, \(q_2\) und \(r_2\) das zweite, \(\ldots\), \(q_s\) und \(r_s\) das \(s^{\text{te}}\) Parameterpaar. Alle Parameter sollen ganze Zahlen sein, und die Summe erstreckt sich über alle ganzen Zahlen \(m\). Ist \(e\ge0\), --- und auf diesen Fall können wir uns hier beschränken --- so ist nur eine endliche Anzahl von Gliedern der Summe von 0 verschieden. \NFolio{3}{47}Die \(\omega\)-Function ist dann eine rationale Function von \(x\), welche nur für \(x=0\) und \(x=\infty\) möglicherweise unendlich werden kann.

Die Function (1) soll eine ,,eigentliche`` \(\omega\)-Function heissen, wenn kein Parameter negativ und ferner
\[ q_i\ge \begin{cases}e\\ r_i \end{cases}\qquad(i=1,\ldots,s) \]
ist. In diesem Falle heisst der Ausdruck
\[ k+r_1+\cdots+r_s-e \]
die kritische Zahl der \(\omega\)-Function; ihre Bedeutung werden wir bald kennen lernen.

2. Wir behandeln zunächst die \(\omega\)-Function ohne Parameterpaare
\[ \omega(x\mid k\mid e)=\sum_m(-1)^m x^{{m(m-1)\over2}-km}\cdot g(x;e,m). \]

Es ist
\begin{equation} \omega(x\mid k\mid0)=1 \tag{2} \end{equation}
und für \(e>0\) folgt aus
\[ g(x;e,m)=g(x;e-1,m-1)+x^m g(x;e-1,m) \]
\begin{align} \omega(x\mid k\mid e) &=\sum_m(-1)^m x^{{m(m-1)\over2}-km}g(x;e-1,m-1)\tag{3}\\ &\quad+\sum_m(-1)^m x^{{m(m-1)\over2}-(k-1)m}\cdot g(x;e-1,m). \notag \end{align}

Da nun
\[ {m(m-1)\over2}-km={(m-1)(m-2)\over2}-(k-1)(m-1)-k, \]
also
\begin{align*} &\sum_m(-1)^m x^{{m(m-1)\over2}-km}\cdot g(x;e-1,m-1)\\ &\quad=-x^{-k}\sum_m(-1)^{m-1}x^{{(m-1)(m-2)\over2}-(k-1)(m-1)}\cdot g(x;e-1,m-1)\\ &\quad=-x^{-k}\sum_m(-1)^m x^{{m(m-1)\over2}-(k-1)m}\cdot g(x;e-1,m) \end{align*}
ist, so erhält man aus (3)
\begin{equation} \omega(x\mid k\mid e)=(1-x^{-k})\omega(x\mid k-1\mid e-1) \tag{4} \end{equation}
\NFolio{3}{48}und weiter, unter Berücksichtigung von (2),
\begin{equation} \omega(x\mid k\mid e)=(1-x^{-k})(1-x^{-k+1})\cdots(1-x^{-k+e-1}). \tag{5} \end{equation}
Die betrachtete \(\omega\)-Function sei nun eine eigentliche, also
\[ k\ge0, \qquad e\ge0. \]
Dann ist \(k-e\) die kritische Zahl und man sieht aus (5), dass die Function identisch verschwindet, wenn die kritische Zahl negativ ist, dass sie dagegen anderenfalls für jedes \(x>1\) einen positiven (von 0 verschiedenen) Werth hat.

3. Für die \(\omega\)-Function mit \(s\) Parameterpaaren, von welcher wir zunächst nur voraussetzen wollen, dass ihr zweiter Parameter \(e\) nicht negativ ist, erhält man durch Anwendung der Relation
\[ g(x;q_s-m,r_s)=g(x;q_s-1-m,r_s-1)+x^{r_s}g(x;q_s-1-m,r_s) \]
die Formel
\begin{align} &\omega(x\mid k\mid e\mid q_1,r_1;\ldots;q_s,r_s)\notag\\ &\quad=x^{r_s}\cdot\omega(x\mid k\mid e\mid q_1,r_1;\ldots;q_{s-1},r_{s-1};q_s-1,r_s)\notag\\ &\qquad+\omega(x\mid k\mid e\mid q_1,r_1;\ldots;q_{s-1},r_{s-1};q_s-1,r_s-1), \tag{6} \end{align}
und hieraus allgemeiner
\begin{align} &\omega(x\mid k\mid e\mid q_1,r_1;\ldots;q_s,r_s)\notag\\ &\quad=\sum_{l=0}^t C'_l\, \omega(x\mid k\mid e\mid q_1,r_1;\ldots;q_{s-1},r_{s-1};q_s-t,r_s-l), \tag{7} \end{align}
wo \(t\) irgend eine ganze nicht negative Zahl bezeichnet. Der Coefficient \(C'_l\) ist, wie man durch Induction leicht findet, gleich
\[ x^{(r_s-l)(t-l)}\cdot g(x;t,l), \]
das, worauf es uns ankommt, ist, dass er für jeden positiven Werth von \(x\) selbst positiv ist.

4. Wir betrachten den besonderen Fall, dass \(q_s=e\) ist, und setzen \(e\ge0\) voraus. Aus
\[ g(x;e,m)\cdot g(x;e-m,r_s)=g(x;e,r_s)\cdot g(x;e-r_s,m) \]
ergiebt sich:
\begin{align} &\omega(x\mid k\mid e\mid q_1,r_1;\ldots;q_{s-1},r_{s-1};e,r_s)\notag\\ &\quad=g(x;e,r_s)\omega(x\mid k\mid e-r_s\mid q_1,r_1;\ldots;q_{s-1},r_{s-1}). \tag{8} \end{align}
Die \(\omega\)-Function auf der rechten Seite enthält ein Parameterpaar weniger. Der Factor \(g(x;e,r_s)\) verschwindet, wenn \(r_s<0\) oder \(>e\) ist; sonst hat er für positives \(x\) einen positiven Werth.

5. Es sei jetzt
\[ \omega(x\mid k\mid e\mid q_1,r_1;\ldots;q_s,r_s) \]
eine eigentliche \(\omega\)-Function. Dann ist \(q_s-e\ge0\), und wenn wir \NFolio{3}{49}Formel (7) für \(t=q_s-e\) und darauf Formel (8) zur Anwendung bringen, so erhalten wir
\begin{align} &\omega(x\mid k\mid e\mid q_1,r_1,\ldots,q_s,r_s)\Sic{3-31}\notag\\ &\quad=\sum_{l=0}^{q_s-e}C'_l g(x;e,r_s-l)\cdot  \omega(x\mid k\mid e-r_s+l\mid q_1,r_1;\ldots;q_{s-1},r_{s-1}). \tag{9} \end{align}
Setzt man \(r_s-l=h\), so wird demnach
\begin{align} &\omega(x\mid k\mid e\mid q_1,r_1,\ldots,q_s,r_s)\notag\\ &\quad=\sum_{\BR{0}{r_s+e-q_s}\le h\le\BL{e}{r_s}} C'_{r_s-h}\cdot g(x;e,h)\cdot\omega(x\mid k\mid e-h\mid g_1\Sic{3-32},r_1;\ldots;q_{s-1},r_{s-1})\notag\\ &\quad=\sum_{\BR{0}{r_s+e-q_s}\le h\le\BL{e}{r_s}} C_h\cdot\omega(x\mid k\mid e-h\mid q_1,r_1;\ldots;q_{s-1},r_{s-1}). \tag{10} \end{align}
Die Summe erstreckt sich über alle \(h\), welche den Bedingungen
\[ \left.\begin{array}{r}0\\ r_s+e-q_s\end{array}\right\}\le h\le\left\{\begin{array}{l}e\\ r_s\end{array}\right. \]
genügen, und die Coefficienten \(C\) haben für jedes positive \(x\) einen positiven Werth. Die \(\omega\)-Functionen auf der rechten Seite von (10) sind eigentliche und enthalten nur \(k-1\Sic{3-33}\) Parameterpaare. Es ist daraus zu ersehen, dass man jede eigentliche \(\omega\)-Function linear und homogen durch eigentliche \(\omega\)-Functionen ohne Parameterpaare so ausdrücken kann, dass alle Coefficienten für positives \(x\) positiv werden.

Die kritische Zahl der betrachteten \(\omega\)-Function ist
\[ k+r_1+\cdots+r_s-e, \]
die Function
\[ \omega(x\mid k\mid e-h\mid g_1\Sic{3-34},r_1;\ldots;q_{s-1},r_{s-1}) \]
hat die kritische Zahl
\[ k+r_1+\cdots+r_{s-1}+h-e, \]
welche für alle in Betracht kommenden Werthe von \(h\)
\[ \le k+r_1+\cdots+r_s-e \]
ist. Daraus folgt, dass eine eigentliche \(\omega\)-Function mit negativer kritischer Zahl sich linear und homogen durch ebensolche \(\omega\)-Functionen ohne Parameterpaare ausdrücken lässt und mithin verschwindet.

Wir wollen nun annehmen, dass die kritische Zahl
\[ k+r_1+\cdots+r_s-e\ge0 \]
sei. Auf der rechten Seite von (10) verschwinden die \(\omega\)-Functionen mit negativer kritischer Zahl, es bleibt aber wenigstens noch eine \(\omega\)-Function zurück, deren kritische Zahl nicht negativ ist, diejenige \NFolio{3}{50}nämlich, welche man erhält, wenn man \(h\) gleich der kleineren der beiden Zahlen \(e\) und \(r_s\) setzt. Man erkennt hieraus, dass man in diesem Falle die \(\omega\)-Function durch eigentliche \(\omega\)-Functionen ohne Parameterpaare mit nicht negativer kritischer Zahl linear und homogen ausdrücken kann, und dass in diesem Ausdruck wenigstens eine derartige Function wirklich vorkommt. Da ferner die auftretenden Coefficienten für positives \(x\) selbst positiv sind, die \(\omega\)-Functionen aber, sobald \(x>1\) ist, so hat auch \(\omega(x\mid k\mid e\mid q_1,r_1;\ldots;q_s,r_s)\) für \(x>1\) einen positiven Werth.

Damit sind wir zu dem wichtigen Resultat gelangt:

I. Eine eigentliche \(\omega\)-Function, deren kritische Zahl \(<0\) ist, verschwindet identisch.

II. Eine eigentliche \(\omega\)-Function, deren kritische Zahl \(\ge0\) ist, hat für \(x>1\) einen positiven Werth.

\section*{§ 14. Die Functionen \(\bar t\) und \(\bar v\).}

Für \(e>0\) ist
\begin{equation} 0=\omega(x\mid0\mid e)=\sum_m(-1)^m x^{{m(m-1)\over2}}\cdot g(x;e,m). \tag{1} \end{equation}
Sind daher \(a,b,c\) ganze Zahlen, welche den Bedingungen
\begin{equation} 0\le c\le a<b \tag{2} \end{equation}
genügen, so geht, wenn man \(e\) durch \(b-a\) und \(m\) durch \(b-m\) ersetzt, Gleichung (1) über in
\[ \sum_m(-1)^{b-m}x^{{(b-m)(b-m-1)\over2}}\cdot g(x;b-a,b-m)=0, \]
und man erhält durch Multiplication mit
\[ x^{c(b-a)}\cdot g(x;b-c,a-c) \]
und unter Berücksichtigung der Identitäten
\begin{align*} g(x;b-a,b-m)g(x;b-c,a-c) &=g(x;m-c,a-c)g(x;b-c,b-m)\\ &=g(x;m-c,m-a)g(x;b-c,b-m) \end{align*}
die Relation
\begin{equation} \sum_m(-1)^{b-m}x^{{(b-m)(b-m-1)\over2}+c(b-a)}\cdot  g(x;m-c,m-a)g(x;b-c,b-m)=0. \tag{3} \end{equation}

Es seien nun \(\alpha\) und \(\beta\) zwei Classen, deren Indices mit \(a_h,b_h\) bezeichnet werden mögen. Die Summe
\begin{align} F_h&=\sum_{m_h}(-1)^{b_h-m_h}\cdot  x^{{(b_h-m_h)(b_h-m_h-1)\over2}+(m_h-a_h)a_{h-1}+(b_h-m_h)b_{h-1}}\tag{4}\\ &\quad\cdot g(x;m_h-a_{h-1},m_h-a_h)\cdot g(x;b_h-b_{h-1},b_h-m_h) \notag \end{align}
\NFolio{3}{51}hat dann für jedes \(h\), wenn \(m_h\) alle ganzen Zahlen durchläuft, nur eine endliche Anzahl nicht verschwindender Glieder. Man sieht ferner, dass \(F_h=1\) wird, wenn \(h\le0\) oder grösser ist als alle Exponenten von \(\alpha\) und \(\beta\).

Da man sich bei der Summation auf diejenigen Werthe von \(m_h\) beschränken kann, welche den Bedingungen
\begin{equation} b_h\ge m_h\ge\begin{cases}b_{h-1}\\ a_h \end{cases} \tag{5} \end{equation}
genügen, so verschwindet \(F_h\) für \(a_h>b_h\). \(F_h\) verschwindet aber auch, wenn \(a_{h-1}=b_{h-1}\) und zugleich \(a_h<b_h\) ist. Denn alsdann geht, wenn man \(a_{h-1}=b_{h-1}=c\), \(a_h=a\), \(b_h=b\) setzt, der Ausdruck (4) in (3) über und die Bedingung (2) ist erfüllt. Ist dagegen \(a_{h-1}=b_{h-1}\), \(a_h=b_h\), so ergiebt sich \(F_h=1\). Das Product
\[ \prod_hF_h \]
hat daher den Werth 1 oder 0, je nachdem die Classen \(\alpha\) und \(\beta\) gleich oder verschieden sind. Aus der in § 7 für die Functionen \(\bar\gamma\) und \(\bar\delta\) gegebenen Definition folgt für den Fall, dass die Anzahl \(s\) der in \(\bar\gamma(\gamma;\alpha_1,\ldots,\alpha_s)\), \(\bar\delta(\delta;\alpha_1, \ldots,\alpha_s)\) vorkommenden Classen \(\alpha\) sich auf 1 reducirt, \(\bar\gamma(\gamma;\alpha)=1\) oder \(=0\), \(\bar\delta(\delta;\alpha)=1\) oder \(=0\), je nachdem \(\gamma\) und \(\alpha\), bez. \(\delta\) und \(\alpha\) gleich oder verschieden sind. Man kann daher das für \(\prod_hF_h\) erhaltene Resultat ausdrücken durch die Gleichung
\begin{equation} \prod_hF_h=\bar\delta(\alpha;\beta). \tag{6} \end{equation}

Aus (4) folgt
\begin{align} \prod_hF_h =\sum_{\ldots,m_0,m_1,\ldots} \biggl\{&\biggl((-1)^{\sum_h(b_h-m_h)}\cdot  x^{\sum_h{(b_h-m_h)(b_h-m_h-1)\over2}+(b_h-m_h)b_{h-1}}\cdot  \prod_h g(x;b_h-b_{h-1},b_h-m_h)\biggr)\tag{7}\\ &\cdot\biggl(x^{\sum_h(m_h-a_h)a_{h-1}}\cdot  \prod_h g(x;m_h-a_{h-1},m_h-a_h)\biggr)\biggr\}. \notag \end{align}
\NFolio{3}{52}Man erhält ein Glied dieser Summe, indem man dem \(m_h\) für jedes \(h\) einen bestimmten Werth nach Belieben beilegt. Man darf sich aber auf solche Werthenreihen für \(m_h\) beschränken, welche den Bedingungen (5) genügen, andere Werthenreihen liefern verschwindende Glieder und dürfen also nach Willkür hinzugenommen oder fortgelassen werden. Man erhält daher die Summe (7) vollständig, wenn man alle diejenigen Werthenreihen \(m_h\) berücksichtigt, welche den Bedingungen
\begin{equation} \begin{gathered} b_h\ge m_h\ge a_h,\\ m_h\ge m_{h-1}, \end{gathered} \tag{8} \end{equation}
oder gar alle diejenigen, welche den Bedingungen
\begin{equation} m_h\ge m_{h-1}\ge0, \qquad \lim_{h=\infty}m_h=n \tag{9} \end{equation}
genügen. Die letzteren besagen genau, dass die \(m_h\) die Indices einer Classe \(\mu\) vom Grade \(n\) bilden, während durch (8) noch ausgedrückt wird, dass diese Classe die Ungleichung
\[ \alpha\ge\mu\ge\beta \]
erfüllt. Unter der Voraussetzung, dass die \(m_h\) die Indices einer Classe \(\mu\) bilden, ist der zweite Factor unter dem Summenzeichen in (7) nichts anderes als unsere Function \(v(\alpha\mid\mu)\), während der erste eine wohldefinirte Function von \(\beta\) und \(\mu\) darstellt, die mit \(\bar v(\mu\mid\beta)\) bezeichnet werden mag
\begin{equation} \bar v(\mu\mid\beta)=(-1)^{\sum_h(b_h-m_h)}\cdot  \prod_h x^{{(b_h-m_h)(b_h-m_h-1)\over2}+(b_h-m_h)b_{h-1}}\cdot  g(x;b_h-b_{h-1},b_h-m_h). \tag{10} \end{equation}
Die Gleichung (6) geht hiernach über in
\begin{equation} \sum_{\mu}v(\alpha\mid\mu)\bar v(\mu\mid\beta)=\bar\delta(\alpha;\beta), \tag{11} \end{equation}
wo die Summe über alle Classen \(\mu\) oder nur die zwischen \(\alpha\) und \(\beta\) gelegenen zu erstrecken ist.

Aus (11) folgt
\begin{align*} &\sum_\nu\sum_\mu v(\alpha\mid\nu)\bar v(\nu\mid\mu)v(\mu\mid\beta) =\sum_\mu\bar\delta(\alpha;\mu)v(\mu\mid\beta),\\ &\sum_\nu\sum_\mu v(\alpha\mid\nu)\bar v(\nu\mid\mu)v(\mu\mid\beta)=v(a\mid\beta)\Sic{3-35}, \tag{12} \end{align*}
ferner
\begin{equation} \bar v(\alpha\mid\beta)=\bar\delta(\alpha;\beta) -\sum_{\mu<\alpha}v(\alpha\mid\mu)\bar v(\mu\mid\beta). \tag{13} \end{equation}
Die Summe rechts erstreckt sich über die Classen \(\mu\), welche \(<\alpha\) sind; \NFolio{3}{53}ist also für alle diese Classen \(\bar v(\mu\mid\beta)\) bekannt, so lehrt (13), \(\bar v(\alpha\mid\beta)\) zu berechnen. Demnach ist durch die Relation (11) die Function \(\bar v(\alpha\mid\beta)\) vollkommen definirt.

Ist \(\alpha\) kein Vielfaches von \(\beta\), so ist \(\bar v(\alpha\mid\beta)=0\); man ersieht dies aus (13), wenn man für \(\mu<\alpha\) die Gleichung \(\bar v(\mu\mid\beta)=0\) als bewiesen annimmt.

Sodann zeigt (13), dass für \(\alpha=\beta\) \(\bar v(\alpha\mid\beta)=1\) wird. In beiden Fällen hat man:
\begin{equation} \sum_\mu\bar v(\alpha\mid\mu)v(\mu\mid\beta)=\bar\delta(\alpha;\beta). \tag{14} \end{equation}
Indem wir nun für den noch nicht betrachteten Fall \(\alpha>\beta\) die Richtigkeit von (14) beweisen wollen, können wir wieder für jede Classe \(\nu<\alpha\) die Gleichung
\[ \sum_\mu\bar v(\nu\mid\mu)v(\mu\mid\beta)=\bar\delta(\nu;\beta) \]
als bewiesen ansehen. Aus dieser folgt
\begin{align} \sum_{\nu<\alpha}\sum_\mu v(\alpha\mid\nu)\bar v(\nu\mid\mu)v(\mu\mid\beta) &=\sum_{\nu<\alpha}v(\alpha\mid\nu)\delta(\nu;\beta)\Sic{3-36},\notag\\ \sum_{\nu<\alpha}\sum_\mu v(\alpha\mid\nu)\bar v(\nu\mid\mu)v(\mu\mid\beta)&=v(\alpha\mid\beta). \tag{15} \end{align}
Subtrahirt man (15) von (12), so erhält man rechts Null und links
\[ \sum_\mu v(\alpha\mid\alpha)\bar v(\alpha\mid\mu)v(\mu\mid\beta) =\sum_\mu\bar v(\alpha\mid\mu)v(\mu\mid\beta). \]
Damit ist (14) allgemein bewiesen.

Für die Function
\begin{equation} \bar t(\mu\mid\beta)={\psi(\beta)\over\psi(\mu)}\cdot\bar v(\mu\mid\beta) \tag{16} \end{equation}
folgen aus
\[ t(\alpha\mid\mu)\bar t(\mu\mid\beta) ={\psi(\beta)\over\psi(\alpha)}v(\alpha\mid\mu)\bar v(\mu\mid\beta), \]
\[ \bar t(\alpha\mid\mu)t(\mu\mid\beta) ={\psi(\beta)\over\psi(\alpha)}\bar v(\alpha\mid\mu)v(\mu\mid\beta), \]
\[ {\psi(\beta)\over\psi(\alpha)}\bar\delta(\alpha;\beta)=\bar\delta(\alpha;\beta)=\bar\gamma(\alpha;\beta) \]
und unter Berücksichtigung von (11), (14)
\begin{equation} \sum_\mu t(\alpha\mid\mu)\bar t(\mu\mid\beta)=\bar\gamma(\alpha;\beta); \tag{17} \end{equation}
\begin{equation} \sum_\mu\bar t(\alpha\mid\mu)t(\mu\mid\beta)=\bar\gamma(\alpha;\beta). \tag{18} \end{equation}

\NFolio{3}{54}Die Ausrechnung von \(\bar t\) mit Hülfe der für \(v\) und \(\psi\) geltenden Formeln ergiebt nach (16)\footnote{Vgl. die Berechnung von \(v(\alpha\mid\beta)\), S. 41.}
\begin{equation} \bar t(\mu\mid\beta)=(-1)^{\sum_h(b_h-m_h)} \prod_h x^{{(b_h-m_h)(b_h-m_h-1)\over2}+(n-m_h)(b_{h-1}-m_{h-1})}\cdot  g(x;m_h-m_{h-1},b_{h-1}-m_{h-1}). \tag{19} \end{equation}

Nach § 9, I, II ist
\begin{equation} \sum_\mu t(\nu\mid\mu)\bar\gamma(\mu;\alpha_1,\ldots,\alpha_s) =t(\nu\mid\alpha_1)\cdot t(\nu\mid\alpha_2)\cdots t(\nu\mid\alpha_s), \tag{20} \end{equation}
\begin{equation} \sum_\mu v(\mu\mid\lambda)\bar\delta(\mu;\alpha_1,\ldots,\alpha_s) =v(\alpha_1\mid\lambda)\cdot v(\alpha_2\mid\lambda)\cdots v(\alpha_s\mid\lambda). \tag{21} \end{equation}
Multiplicirt man (20), (21) bez. mit \(\bar t(\gamma\mid\nu)\), \(\bar v(\lambda\mid\delta)\) und summirt man dann über \(\nu\) bez. \(\lambda\), so erhält man unter Anwendung von (18), (11) links
\[ \sum_{\nu,\mu}\bar t(\gamma\mid\nu)t(\nu\mid\mu)\bar\gamma(\mu;\alpha_1,\ldots,\alpha_s) =\sum_\mu\bar\gamma(\gamma;\mu)\cdot\bar\gamma(\mu;\alpha_1,\ldots,\alpha_s) =\bar\gamma(\gamma;\alpha_1,\ldots,\alpha_s), \]
bez.
\[ \sum_{\lambda,\mu}v(\mu\mid\lambda)\bar v(\lambda\mid\delta)\bar\delta(\mu;\alpha_1,\ldots,\alpha_s) =\sum_\mu\delta(\mu\mid\delta)\Sic{3-37}\cdot\bar\delta(\mu;\alpha_1,\ldots,\alpha_s) =\bar\delta(\delta;\alpha_1,\ldots,\alpha_s), \]
und somit die Gleichungen
\begin{equation} \bar\gamma(\gamma;\alpha_1, \ldots,\alpha_s)=\sum_\nu \bar t(\gamma\mid\nu)\cdot t(\nu\mid\alpha_1)\cdots t(\nu\mid\alpha\Sic{3-38}), \tag{22} \end{equation}
\begin{equation} \bar\delta(\delta;\alpha_1, \ldots,\alpha_s)=\sum_\lambda \bar v(\lambda\mid\delta)\cdot v(\alpha_1\mid\lambda)\cdots v(\alpha_s\mid\lambda). \tag{23} \end{equation}

\section*{§ 15. Darstellung von \(\bar\gamma\) und \(\bar\delta\) durch \(\omega\)-Functionen.}

Die beiden letzten Gleichungen führen unmittelbar zur Darstellung von \(\bar\gamma(\gamma;\alpha_1, \ldots,\alpha_s)\), \(\bar\delta(\delta;\alpha_1, \ldots,\alpha_s)\) durch \(\omega\)-Functionen. Es seien mit \(a_h^{(i)},c_h,d_h\) die Indices von \(\alpha_i\) \((i=1,\ldots,s)\), \(\gamma\), \(\delta\) bezeichnet.

Wir wollen nur die Function \(\bar\delta\) etwas eingehender behandeln. Man erhält, indem man die für die Functionen \(v,\bar v\) gefundenen Ausdrücke substituirt, die Gleichung
\begin{align} &\bar v(\mu\mid\delta)v(\alpha_1\mid\mu)\cdots v(\alpha_s\mid\mu)\notag\\ &=\prod_h\biggl\{(-1)^{d_h-m_h}\cdot  x^{{(d_h-m_h)(d_h-m_h-1)\over2}+(d_h-m_h)d_{h-1}+(m_h-a_h^{(1)})a_{h-1}^{(1)}+\cdots+(m_h-a_h^{(s)})a_{h-1}^{(s)}} \notag\\ &\qquad\cdot g(x;d_h-d_{h-1},d_h-m_h)g(x;m_h-a_{h-1}^{(1)},a_h^{(1)}-a_{h-1}^{(1)}) \cdots g(x;m_h-a_{h-1}^{(s)},a_h^{(s)}-a_{h-1}^{(s)})\biggr\}, \tag{1} \end{align}
\NFolio{3}{55}wo die \(m_h\) die Indices von \(\mu\) bedeuten. Um \(\bar\delta(\delta;\alpha_1, \ldots,\alpha_s)\) zu erhalten, hat man die Summe aller solcher Producte zu bilden, welche man für die verschiedenen Werthenreihen \(m_h\) erhält. Die \(m_h\) unterliegen dabei den für die Indices einer Classe \(n^{\text{ten}}\) Grades geltenden Beschränkungen. Da man aber sofort sieht, dass für jede Reihe von Zahlen \(m_h\), welche nicht Indices einer Classe \(n^{\text{ten}}\) Grades sind, das Product auf der rechten Seite von (1) verschwindet, so kann man die angegebene Beschränkung aufheben. Alsdann erhält man:
\begin{align} &\bar\delta(\delta;\alpha_1,\ldots,\alpha_s) =\sum_\mu \bar v(\mu\mid\delta)\cdot v(\alpha_1\mid\mu)\cdots v(\alpha_s\mid\mu)\notag\\ &=\prod_h\biggl\{\sum_{m_h}\biggl[(-1)^{d_h-m_h}\cdot  x^{{(d_h-m_h)(d_h-m_h-1)\over2}+(d_h-m_h)d_{h-1}+(m_h-a_h^{(1)})a_{h-1}^{(1)}+\cdots+(m_h-a_h^{(s)})a_{h-1}^{(s)}}\notag\\ &\qquad\cdot  g(x;d_h-d_{h-1},d_h-m_h)\cdot g(x;m_h-a_{h-1}^{(1)},a_h^{(1)}-a_{h-1}^{(1)})\cdots g(x;m_h-a_{h-1}^{(s)},a_h^{(s)}-a_{h-1}^{(s)})\biggr]\biggr\}. \tag{2} \end{align}
Setzt man zur Abkürzung
\begin{align} (d_h-a_h^{(1)})a_{h-1}^{(1)}+\cdots+(d_h-a_h^{(s)})a_{h-1}^{(s)}&=f_h, \tag{3}\\ a_{h-1}^{(1)}+\cdots+a_{h-1}^{(s)}-d_{h-1}&=k_{h-1}, \tag{4}\\ d_h-d_{h-1}&=e_h, \tag{5}\\ d_h-a_{h-1}^{(i)}=q_h^{(i)},\qquad a_h^{(i)}-a_{h-1}^{(i)}&=r_h^{(i)}\quad(i=1,\ldots,s), \tag{6} \end{align}
so wird die in (2) vorkommende Summe gleich
\[ x^{f_h}\omega(x\mid k_{h-1}\mid e_h\mid q_h^{(1)},r_h^{(1)};\ldots;q_h^{(s)},r_h^{(s)}), \]
und man erhält
\[ \text{I.}\qquad \bar\delta(\delta;\alpha_1, \ldots,\alpha_s)=\prod_h x^{f_h}\cdot  \omega(x\mid k_{h-1}\mid e_h\mid q_h^{(1)},r_h^{(1)};\ldots;q_h^{(s)},r_h^{(s)}). \]
Jede der hier auftretenden \(\omega\)-Functionen
\begin{equation} \omega_h=\omega(x\mid k_{h-1}\mid e_h\mid q_h^{(1)},r_h^{(1)};\ldots;q_h^{(s)},r_h^{(s)}) \tag{7} \end{equation}
wird dargestellt durch eine Summe, welche nur eine endliche Anzahl nicht verschwindender Glieder enthält, weil nach (5) \(e_h\ge0\) ist. Wenn \(h\le0\) \NFolio{3}{56}oder grösser ist als alle Exponenten der Classen \(\delta,\alpha_1,\ldots, \alpha_s\), so ist \(f_h=0\) und \(\omega_h=1\), weil alle Parameter von \(\omega_h\) ausser dem ersten gleich 0 werden. In dem Product I sind daher nur eine endliche Anzahl von Factoren von 1 verschieden.

Nach (5) und (6) ist
\begin{equation} e_h\ge0, \qquad r_h\ge0\Sic{3-39}. \tag{8} \end{equation}
Damit \(\bar\delta(\delta;\alpha_1, \ldots,\alpha_s)\) nicht identisch verschwinde, ist nothwendig und hinreichend, dass kein \(\omega_h\) verschwindet. Wir wollen annehmen, es sei dies der Fall, und sehen, welche Schlüsse wir daraus ziehen können.

Für \(h\le0\) ist \(q_h^{(i)}=0=r_h^{(i)}\). Ist jetzt \(h\) irgend eine ganze Zahl, für welche \(q_{h-1}^{(i)}\ge r_{h-1}^{(i)}\) ist, so hat man
\[ 0\le q_{h-1}^{(i)}-r_{h-1}^{(i)}=d_{h-1}-a_{h-1}^{(i)}\le d_h-a_{h-1}^{(i)}=q_h^{(i)}, \]
also
\[ q_h^{(i)}=0\Sic{3-40}. \]
Wäre nun \(q_h^{(i)}<r_h^{(i)}\), so würde aus \(r_h^{(i)}>q_h^{(i)}\ge0\) sich \(\omega_h=0\) ergeben. Dies widerspricht der Voraussetzung, und daher ist für jedes \(h\)
\begin{equation} q_h^{(i)}\ge r_h^{(i)}\qquad(i=1, \ldots,s). \tag{9} \end{equation}
Aus \(q_h^{(i)}-r_h^{(i)}=d_h-a_h^{(i)}=q_{h+1}^{(i)}-e_{h+1}\) folgt, dass die Bedingung (9) mit jeder der beiden folgenden äquivalent ist:
\begin{equation} d_h\ge a_h^{(i)}\qquad(i=1, \ldots,s), \tag{10} \end{equation}
\begin{equation} q_h^{(i)}\ge e_h\qquad(i=1,\ldots,s). \tag{11} \end{equation}

Für \(h\le0\) ist \(k_h=0\). Ist \(h\) irgend eine ganze Zahl, für welche \(k_{h-1}\ge0\) ist, so ist zufolge (8), (9), (10), (11) \(\omega_h\) eine eingentliche\Sic{3-41} \(\omega\)-Function. Ihre kritische Zahl ist
\[ k_{h-1}+r_h^{(1)}+\cdots+r_h^{(s)}-e_h=k_h \]
und muss, damit \(\omega_h\) nicht verschwindet, \(\ge0\) sein. Man hat also für jedes \(h\)
\begin{equation} k_h\ge0. \tag{12} \end{equation}

Umgekehrt ergiebt sich aus (8) bis (12), dass jedes \(\omega_h\) eine eigentliche \(\omega\)-Function mit nicht negativer kritischer Zahl ist, und hieraus folgt (§ 13, II) nicht nur, dass \(\bar\delta\) nicht identisch verschwindet, sondern auch, dass \(\bar\delta\) für jedes \(x>1\) einen positiven Werth hat. Die Relation (12) ist mit
\begin{equation} d_h\le\sum_{i=1}^s a_h^{(i)}, \tag{13} \end{equation}
\NFolio{3}{57}die Relation (10) mit (9) und (11) äquivalent, während (8) von selbst erfüllt ist. Die nothwendigen und hinreichenden Bedingungen für das Nichtverschwinden der Function
\[ \bar\delta(\delta;\alpha_1, \ldots,\alpha_s) \]
werden also durch die Relationen (10) und (13) dargestellt; und von diesen besagt die erste, dass \(\delta\) ein Divisor von \(\delta'=(\alpha_1, \ldots,\alpha_s)\), die zweite, dass \(\delta\) ein Vielfaches von \(\delta''=(|\alpha_1, \ldots,\alpha_s|)\) sein muss.

Für die Function \(\bar\gamma(\gamma;\alpha_1, \ldots,\alpha_s)\) erhält man in derselben Weise, wenn man hier
\[ \begin{gathered} (n-a_{h+1}^{(1)})(a_h^{(1)}-c_h)+\cdots+(n-a_{h+1}^{(s)})(a_h^{(s)}-c_h)=f_h,\\ (n-a_{h+1}^{(1)})+\cdots+(n-a_{h+1}^{(s)})-(n-c_{h+1})=k_{h+1},\\ c_{h+1}-c_h=e_h,\\ a_{h+1}^{(i)}-c_h=q_h^{(i)}, \qquad a_{h+1}^{(i)}-a_h^{(i)}=r_h^{(i)}\\ (i=1,\ldots,s) \end{gathered} \]
setzt,
\[ \text{II.}\qquad \bar\gamma(\gamma;\alpha_1, \ldots,\alpha_s)=\prod_h x^{f_h}\cdot  \omega(x\mid k_{h+1}\mid e_h\mid q_h^{(1)},r_h^{(1)};\ldots;q_h^{(s)},r_h^{(s)}). \]

Damit \(\bar\gamma\) nicht verschwinde, müssen alle
\[ \omega_h=\omega(x\mid k_{h+1}\mid e_h\mid q_h^{(1)},r_h^{(1)};\ldots;q_h^{(s)},r_h^{(s)}) \]
eigentliche \(\omega\)-Functionen mit nicht negativer kritischer Zahl werden, und es hat alsdann \(\bar\gamma\) für jedes \(x>1\) einen positiven Werth. Die nothwendigen und hinreichenden Bedingungen hierfür werden dargestellt durch die Relationen
\[ \begin{gathered} c_h\le a_h^{(i)},\\ c_h\ge n-\sum_{i=1}^s(n-a_h^{(i)}), \end{gathered} \]
von denen die erste besagt, dass \(\gamma\) ein Vielfaches von \(\gamma'=[\alpha_1, \ldots,\alpha_s]\), die zweite, dass \(\gamma\) ein Divisor von \(\gamma''=[|\alpha_1, \ldots,\alpha_s|]\) sein muss.

Hiermit ist Satz V, § 7 vollständig bewiesen.

Charlottenburg, den 9. April 1898.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{4}{1899}{\texorpdfstring{Stetigkeit und Differentialquotient}{Stetigkeit und Differentialquotient}}
\PaperTitle{Stetigkeit und Differentialquotient.}\SourceLine{Mathematische Annalen 52 (1899), 58--69}

\begin{center} \NFolio{4}{58}Von Ernst Steinitz in Charlottenburg. \end{center}

Dass es stetige Functionen giebt, welche an keiner Stelle einen \Example{15}Differentialquotienten besitzen, wurde von Weierstrass zuerst nachgewiesen. Den von ihm angegebenen Beispielen haben andere Autoren eine Reihe weiterer hinzugefügt. Im Folgenden sollen einige allgemeine Betrachtungen über Stetigkeit und Differentiirbarkeit von Functionen angestellt werden, aus denen sich die Existenz stetiger nicht-differentiirbarer Functionen naturgemäss ergiebt, sodass das Gewöhnliche des Falles in einer deutlichen und, wie ich hoffe, für Unterrichtszwecke geeigneten Weise hervorgehoben wird. Es wird sich dabei stets nur um (endliche) reelle, eindeutige Functionen einer reellen Veränderlichen handeln.

\worksection{1}

Es seien \(p\) und \(q\) zwei reelle Zahlen, \(q>p\), es sei \(A\) der Bereich aller Zahlen zwischen \(p\) und \(q\) (mit Einschluss der Grenzen) und \(f(x)\) eine in diesem Bereiche definirte stetige (reelle, eindeutige) Function. \(f(x)\) ist alsdann auch \Example{33}gleichmässig stetig. Ist
\[ a_0, a_1, a_2, \ldots \]
eine \Example{27}Fundamentalreihe von Zahlen in \(A\), so gehört ihr Grenzwerth \(a\) ebenfalls dem Bereiche \(A\) an, und aus der Stetigkeit von \(f(x)\) folgt, dass die zugehörigen Functionswerthe
\[ f(a_0), f(a_1), f(a_2), \ldots \]
eine Fundamentalreihe mit dem Grenzwerth \(f(a)\) bilden.

Hieraus können wir einen wichtigen Schluss ziehen. Ist \(B\) ein in \(A\) enthaltener Zahlbereich, (sodass also jede Zahl von \(B\) auch in \(A\) enthalten ist) und so beschaffen, dass jede Zahl von \(A\) als Grenzwerth einer Fundamentalreihe aus Zahlen von \(B\) darstellbar ist, so folgt, dass die stetige Function \(f(x)\) durch die Werthe, welche sie an den Stellen des Bereiches \(B\) annimmt, für den ganzen Bereich \(A\) mitbestimmt ist. Ist also \(\varphi(x)\) eine für den Bereich \(B\) definirte Function, \NFolio{4}{59}so kann es sicherlich nicht mehr als eine Function \(f(x)\) geben, deren Gültigkeitsbereich \(A\) ist, welche daselbst überall der Stetigkeitsbedingung genügt und an den Stellen von \(B\) mit der Function \(\varphi(x)\) übereinstimmt.

Natürlich wird aber nicht zu jeder für den Bereich \(B\) definirten Function \(\varphi(x)\) eine Function \(f(x)\) von der angegebenen Beschaffenheit existiren. Denn wenn eine solche vorhanden ist, so ergiebt sich, dass \(\varphi(x)\) folgende Eigenschaft besitzt: Ist \(\delta>0\) eine beliebig kleine Grösse, so kann man \(\varepsilon>0\) so bestimmen, dass für irgend zwei Stellen \(x_1\) und \(x_2\) des Bereiches \(B\), deren Differenz \(<\varepsilon\) ist, die Differenz der zugehörigen Functionswerthe \(\varphi(x_1)\) und \(\varphi(x_2)\) \(<\delta\) ausfällt. Dass andererseits, wenn \(\varphi(x)\) dieser Bedingung genügt, auch eine Function \(f(x)\) von der angegebenen Beschaffenheit existirt, ist leicht nachzuweisen. Ist nämlich \(a\) irgend eine Stelle von \(A\), so ergiebt sich aus der über \(\varphi(x)\) gemachten Voraussetzung, dass jeder Fundamentalreihe aus Stellen von \(B\)
\[ b_0,b_1,b_2,\ldots \]
deren Grenzwerth \(a\) ist, eine Fundamentalreihe
\[ \varphi(b_0),\varphi(b_1),\varphi(b_2),\ldots \]
entspricht und dass alle diese Fundamentalreihen denselben Grenzwerth haben. Indem man diesen Grenzwerth mit \(f(a)\) bezeichnet, gelangt man zu einer im ganzen Gebiete \(A\) eindeutig definirten Function \(f(x)\), von der man leicht erkennt, dass sie stetig ist und an den Stellen von \(B\) mit der Function \(\varphi(x)\) übereinstimmt.

Ich will von einer für irgend einen Bereich definirten Function \(\varphi(x)\) sagen, sie sei innerhalb dieses Bereiches stetig, wenn für irgend zwei Stellen \(x_1,x_2\) des Bereiches, sobald ihre Differenz nur hinlänglich klein ist, die Differenz \(\varphi(x_2)-\varphi(x_1)\) unter einer vorgegebenen Grösse bleibt. Dabei kommt nicht in Betracht, ob der Gültigkeitsbereich von \(\varphi(x)\) selbst stetig ist oder nicht. Dann kann das soeben erhaltene Resultat so ausgesprochen werden:

Die nothwendige und hinreichende Bedingung für die Existenz einer im Bereiche \(A\) stetigen Function \(f(x)\), welche an allen Stellen des Bereiches \(B\) mit einer für denselben definirten Function \(\varphi(x)\) übereinstimmt, ist die Stetigkeit der Function \(\varphi(x)\) innerhalb \(B\).

\worksection{2}

Um eine bestimmtere Vorstellung vor Augen zu haben, wählen wir als Bereich \(A\) die Zahlen zwischen \(0\) und \(1\) mit Einschluss der Grenzen. Es sei ferner \(m\) eine ganze positive Zahl \(>1\) und \(B\) der Inbegriff der rationalen Brüche von \(A\), deren Nenner eine Potenz \NFolio{4}{60}von \(m\) ist. Da jede Zahl zwischen \(0\) und \(1\) als Grenzwerth einer von solchen Brüchen gebildeten Fundamentalreihe darstellbar ist, so finden die in § 1 angestellten Ueberlegungen Anwendung, und wir haben, um die sämmtlichen im Bereiche \(A\) stetigen Functionen \(f(x)\) zu erhalten, nur die im Bereiche \(B\) stetigen Functionen \(\varphi(x)\) zu bilden, deren jeder eine bestimmte Function \(f(x)\) entspricht. Die Zahlen von \(B\) constituiren im Gegensatz zu denen von \(A\) eine abzählbare Menge, und hierauf beruht es, dass die Einführung des Bereiches \(B\) an Stelle von \(A\) thatsächlich den Ueberblick über die Gesammtheit der stetigen Functionen erleichtert.

Wir wollen uns auf solche Functionen beschränken, welche an der Stelle \(x=0\) verschwinden, aus welchen alle andern durch Addition einer Constanten abgeleitet werden können. \(\varphi(x)\) sei eine derartige im Bereiche \(B\) definirte Function, welche zunächst nicht stetig zu sein braucht. Die Zahlen von \(B\) können wir in der Weise anordnen, dass wir das Intervall \(0\ldots1\) zuerst in \(m\), dann in \(m^2,m^3\) gleiche Theile theilen u. s. w., und die erhaltenen Theilpunkte in ihrer natürlichen Aufeinanderfolge notiren, wie es das folgende Schema zeigt

\[ \begin{array}{ccccccccc} 0&&&&1\\[2mm] 0&&\frac1m&&\frac2m&\cdots&1\\[2mm] 0&\frac1{m^2}&\frac2{m^2}&\cdots&\frac1m&\frac{m+1}{m^2}&\cdots&\frac2m&\cdots 1\\ \cdots&&&&&&&& \end{array} \]

Setzen wir
\[ \varphi(1)-\varphi(0)=\Delta_{0,0}, \]
\[ \varphi\!\left(\frac{1}{m}\right)-\varphi(0)=\Delta_{1,0},\quad \varphi\!\left(\frac{2}{m}\right)-\varphi\!\left(\frac{1}{m}\right)=\Delta_{1,1},\ldots, \varphi(1)-\varphi\!\left(\frac{m-1}{m}\right)=\Delta_{1,m-1}, \]
allgemein
\begin{equation} \varphi\!\left(\frac{l+1}{m^k}\right)-\varphi\!\left(\frac{l}{m^k}\right)=\Delta_{k,l} \qquad \begin{pmatrix} k=0,1,\ldots\infty\\ l=0,1,\ldots m^k-1 \end{pmatrix}, \tag{1} \end{equation}
so sind nicht nur alle Differenzen \(\Delta_{k,l}\) durch die Function \(\varphi(x)\), sondern es ist auch umgekehrt, da \(\varphi(0)=0\) vorausgesetzt wurde, die Function \(\varphi(x)\) durch die Differenzen \(\Delta_{k,l}\) vollkommen bestimmt. Aus (1) folgt
\begin{equation} \Delta_{k,l}=\Delta_{k+1,lm}+\Delta_{k+1,lm+1}+\cdots+\Delta_{k+1,lm+m-1}. \tag{2} \end{equation}
Will man daher eine für den Bereich \(B\) gültige Function \(\varphi(x)\) in der Weise construiren, dass man ihre Werthdifferenzen \(\Delta_{k,l}\) vorschreibt, so hat man folgendermassen zu verfahren: Man wählt \(\Delta_{0,0}\) beliebig, theilt \(\Delta_{0,0}\) auf irgend eine Weise in \(m\) Theile \(\Delta_{1,0},\Delta_{1,1},\ldots,\Delta_{1,m-1}\), sodass \(\Delta_{1,0}+\cdots+\Delta_{1,m-1}=\Delta_{0,0}\) ist, theilt jede nun erhaltene Differenz \(\Delta\) wieder in \(m\) Theile und fährt damit in infinitum fort, wie es durch (2) vorgeschrieben ist. Alsdann ist durch die Bedingung \(\varphi(0)=0\) \NFolio{4}{61}und die vermöge (2) mit einander vereinbaren Gleichungen (1) die Function \(\varphi(x)\) im Bereiche \(B\) definirt. Natürlich muss, wenn nach der angegebenen Methode die Construction einer Function \(\varphi(x)\) durchgeführt werden soll, irgend eine Vorschrift angegeben werden, nach welcher die Theilung der Grössen \(\Delta\) zu vollziehen ist.

Die so erhaltene Function \(\varphi(x)\) wird im Allgemeinen nicht stetig sein; ist sie aber stetig, so gelangen wir durch sie weiter zu einer für den ganzen Bereich \(A\) gültigen und daselbst stetigen Function \(f(x)\), wie in § 1 gezeigt wurde.

\worksection{3}

Die Differenzen \(\Delta\) müssen, um zu einer im Bereiche \(B\) gültigen Function \(\varphi(x)\) zu führen, den Bedingungen § 2, (2) gemäss gewählt sein. Es entsteht nun die Frage: Welche weiteren Bedingungen kommen hinzu, wenn die Function \(\varphi(x)\) stetig ausfallen soll?

Wird mit \(\alpha_k\) \((0=0,1,\ldots\infty)\)\Sic{4-1} der grösste der absoluten Beträge von
\[ \Delta_{k,0},\Delta_{k,1},\ldots,\Delta_{k,m^k-1} \]
bezeichnet, so stellt \(\alpha_k\) einen Zuwachs der Function \(\varphi(x)\) dar, welcher einem Zuwachs der Variabelen um \(\frac{1}{m^k}\) entspricht, und da \(\lim_{k=\infty}\frac{1}{m^k}=0\) ist, so ergiebt sich als eine nothwendige Bedingung für die Stetigkeit von \(\varphi(x)\), dass auch
\begin{equation} \lim_{k=\infty}\alpha_k=0 \tag{1} \end{equation}
sein muss. Dass dieselbe aber nicht hinreichend ist, lässt sich leicht an Beispielen nachweisen. Es hat nun zwar keinerlei Schwierigkeiten, die Bedingung der Stetigkeit von \(\varphi(x)\) in Bedingungen für die Differenzen \(\Delta\) umzusetzen, aber diese gestalten sich nicht übersichtlich. Ich will mich deshalb darauf beschränken, eine sehr allgemeine Bedingung anzugeben, unter welcher man sicher zu einer stetigen Function geführt wird. Ich behaupte:

Wenn die Reihe der im Vorhergehenden definirten Grössen
\[ \alpha_0,\alpha_1,\alpha_2,\ldots \]
welche wir als die „Maximaldifferenzen“ bezeichnen können, nicht nur der Bedingung (1) sondern der weitergehenden Bedingung genügt, dass ihre Summe
\begin{equation} \alpha_0+\alpha_1+\alpha_2+\cdots \tag{2} \end{equation}
convergirt, so ist die durch die Gleichungen § 2, (1) definirte Function \(\varphi(x)\) stetig.

Um diese Behauptung zu beweisen, setzen wir unter Annahme der Convergenz der Summe (2)
\begin{equation} \sum_{k=i}^{\infty}\alpha_k=\mu_i\qquad (i=0,1,\ldots), \tag{3} \end{equation}
\NFolio{4}{62}dann ist
\begin{equation} \lim_{i=\infty}\mu_i=0. \tag{4} \end{equation}

Sind \(\frac{p}{m^k}\), \(\frac{q}{m^k}\) irgend zwei Zahlen in \(B\), so ergiebt sich aus der Definition der Grössen \(\alpha\)
\begin{equation} \left|\varphi\!\left(\frac{q}{m^k}\right)-\varphi\!\left(\frac{p}{m^k}\right)\right|\le |q-p|\cdot\alpha_k, \tag{5} \end{equation}
wo die Striche andeuten, dass der absolute Betrag der eingeschlossenen Grösse zu nehmen ist. Ist \(x\) eine zwischen \(\frac{l}{m^k}\) und \(\frac{l+1}{m^k}\) gelegene Zahl von \(B\),
\begin{equation} \frac{l}{m^k}\le x\le \frac{l+1}{m^k}, \tag{6} \end{equation}
so hat \(x\) die Form
\begin{equation} x=\frac{s}{m^{k+r}}\qquad (r\ge0), \tag{7} \end{equation}
und man kann, wenn \(x<\frac{l+1}{m^k}\) ist,
\begin{equation} x=\frac{l}{m^k}+\frac{c_1}{m^{k+1}}+\frac{c_3}{m^{k+2}}\text{\Sic{4-2}}+\cdots+\frac{c_r}{m^{k+r}} \tag{8} \end{equation}
und wenn \(\frac{l}{m^k}<x\) ist,
\begin{equation} \frac{l+1}{m^k}-\left(\frac{c'_1}{m^{k+1}}+\frac{c'_2}{m^{k+2}}+\cdots+\frac{c'_r}{m^{k+r}}\right) \tag{9} \end{equation}
setzen, so dass die Coefficienten \(c,c'\) ganze, den Bedingungen
\begin{equation} 0\le c\le m-1, \qquad 0\le c'\le m-1 \tag{10} \end{equation}
genügende Zahlen sind. Setzen wir zur Abkürzung
\[ \frac{l}{m^k}=x_0, \quad \frac{l+1}{m^k}=x'_0, \]
\[ \frac{l}{m^k}+\frac{c_1}{m^{k+1}}+\cdots+\frac{c_h}{m^{k+h}}=x_h, \quad \frac{l+1}{m^k}-\left(\frac{c'_1}{m^{k+1}}+\cdots+\frac{c'_h}{m^{k+h}}\right)=x'_h, \]
\[ (h=1,\ldots,r), \]
sodass \(x_r=x=x'_r\) wird, so folgt aus
\[ \begin{aligned} x_{h-1} &= \frac{l m^h+c_1m^{h-1}+\cdots+c_{h-1}m}{m^{k+h}},\\ x_h &= \frac{l m^h+c_1m^{h-1}+\cdots+c_{h-1}m+c_h}{m^{k+h}},\\ x'_{h-1} &= \frac{(l+1)m^h-\left(c'_1m^{h-1}+\cdots+c'_{h-1}m\right)}{m^{k+h}},\\ x'_h &= \frac{(l+1)m^h-\left(c'_1m^{h-1}+\cdots+c'_{h-1}m\right)-c'_h}{m^{k+h}} \end{aligned} \]
\NFolio{4}{63}unter Berücksichtigung von (5) und (10)
\[ \left|\varphi(x_h)-\varphi(x_{h-1})\right|\le c_h\alpha_{k+h}\le(m-1)\alpha_{k+h}, \]
\[ \left|\varphi(x'_h)-\varphi(x'_{h-1})\right|\le c'_h\alpha_{k+h}\le(m-1)\alpha_{k+h}, \]
mithin nach (3)
\[ \left|\varphi(x)-\varphi\!\left(\frac{l}{m^k}\right)\right|=|\varphi(x_r)-\varphi(x_0)|\le(m-1)\mu_{k+1}\le(m-1)\mu_k, \]
\[ \left|\varphi(x)-\varphi\!\left(\frac{l+1}{m^k}\right)\right|=|\varphi(x'_r)-\varphi(x'_0)|\le(m-1)\mu_{k+1}\le(m-1)\mu_k. \]
Die Ungleichungen
\begin{equation} \left|\varphi(x)-\varphi\!\left(\frac{l}{m^k}\right)\right|\le(m-1)\mu_k, \quad \left|\varphi(x)-\varphi\!\left(\frac{l+1}{m^k}\right)\right|\le(m-1)\mu_k \tag{11} \end{equation}
gelten aber auch, wenn \(x=\frac{l}{m^k}\) oder \(=\frac{l+1}{m^k}\) ist.

Es seien nun \(x_1\) und \(x_2\ge x_1\) zwei Zahlen in \(B\), deren Differenz \(<\frac{1}{m^k}\) ist. Bestimmt man die ganze Zahl \(l\) so, dass
\begin{equation} \frac{l}{m^k}\le x_1\le \frac{l+1}{m^k} \tag{12} \end{equation}
und somit nach (11)
\begin{equation} \left|\varphi(x_1)-\varphi\!\left(\frac{l+1}{m^k}\right)\right|\le(m-1)\mu_k \tag{13} \end{equation}
wird, so liegt \(x_2\) entweder zwischen \(\frac{l}{m^k}\) und \(\frac{l+1}{m^k}\) oder zwischen \(\frac{l+1}{m^k}\) und \(\frac{l+2}{m^k}\). In beiden Fällen ist
\begin{equation} \left|\varphi(x_2)-\varphi\!\left(\frac{l+1}{m^k}\right)\right|\le(m-1)\mu_k, \tag{14} \end{equation}
und folglich hat man
\begin{equation} |\varphi(x_2)-\varphi(x_1)|\le 2(m-1)\mu_k.\text{\Sic{4-3}} \tag{14} \end{equation}

Nach (4) ist aber \(\lim_{k=\infty}2(m-1)\mu_k=0\), und damit ist die Stetigkeit von \(\varphi(x)\) erwiesen.

Die Convergenz der Summe (2) stellt eine hinreichende aber nicht nothwendige Bedingung für die Stetigkeit von \(\varphi(x)\) dar. Wenn wir daher auf alle möglichen Arten Systeme von Grössen \(\Delta_{k,l}\) herstellen, zwischen denen die Relationen § 2, (2) bestehen und für welche die Summe \(\sum_{k=0}^{\infty}\alpha_k\) convergirt, so liefert zwar jedes derartige System eine stetige Function, aber die Gesammtheit der so erhaltenen Functionen stellt nur einen Theil aller stetigen Functionen dar.

\worksection{4}

\NFolio{4}{64}Die angegebene Methode zur Herstellung stetiger Functionen möge an einem einfachen Beispiel erläutert werden.

Wir wählen für \(\Delta_{0,0}\) irgend eine von \(0\) verschiedene Zahl, theilen \(\Delta_{0,0}\) auf irgend eine Weise in \(m\) Theile \(\Delta_{1,0},\ldots,\Delta_{1,m-1}\), nur sei vorausgesetzt, dass auch diese sämmtlichen von \(0\) verschieden sind. Wir wollen nun für die weitere Theilung folgende Vorschrift geben: Die \(m\) Theile, in welche irgend ein \(\Delta\) zerlegt wird, sollen in demselben Verhältniss zu einander stehen wie die \(m\) Theile \(\Delta_{1,0},\ldots,\Delta_{1,m-1}\), in welche \(\Delta_{0,0}\) zerfiel. Durch diese Vorschrift ist das ganze System der Differenzen \(\Delta\) bestimmt. Hat man \(\Delta_{k,l}\), so folgt aus
\[ \Delta_{1,0}+\cdots+\Delta_{1,m-1}=\Delta_{0,0}, \]
\[ \Delta_{k+1,lm}+\cdots+\Delta_{k+1,lm+m-1}=\Delta_{k,l}, \]
\[ \Delta_{k+1,lm}:\Delta_{k+1,lm+1}:\cdots:\Delta_{k+1,lm+m-1} =\Delta_{1,0}:\Delta_{1,1}:\cdots:\Delta_{1,m-1}, \]
dass
\[ \Delta_{k+1,lm}=\frac{\Delta_{k,l}}{\Delta_{0,0}}\Delta_{1,0}, \quad \Delta_{k+1,lm+1}=\frac{\Delta_{k,l}}{\Delta_{0,0}}\Delta_{1,1}\cdots \]
wird. Die angegebene Methode der Theilung der \(\Delta\) möge „periodisches Theilungsverfahren“ heissen. Setzt man zur Abkürzung
\[ \Delta_{1,0}=\delta_1, \quad \Delta_{1,1}=\delta_2, \quad\ldots\quad \Delta_{1,m-1}=\delta_m, \]
so ist bei einem periodischen Theilungsverfahren durch \(\delta_1,\ldots,\delta_m\) eine im Bereiche \(B\) gültige Function \(\varphi(x)\) bestimmt, welche der Bedingung \(\varphi(0)=0\) und den Gleichungen § 2, (1) genügt. Wir bezeichnen diese Function mit
\[ \varphi(x;\delta_1,\delta_2,\ldots,\delta_m). \]
Ist sie stetig, so entspricht ihr eine im ganzen Bereiche \(A\) gültige stetige Function, für die wir das Zeichen
\[ f(x;\delta_1,\delta_2,\ldots,\delta_m) \]
einführen. Um zu erkennen, wann die Function \(\varphi(x;\delta_1,\ldots,\delta_m)\) stetig wird, hat man die Maximaldifferenzen \(\alpha_0,\alpha_1,\ldots\) in Betracht zu ziehen. Man sieht sofort, dass dieselben in unserem Falle eine geometrische Reihe bilden. Die Bedingung \(\lim_{k=\infty}\alpha_k=0\) und die Bedingung der Convergenz der Summe \(\alpha_0+\alpha_1+\cdots\) fallen also hier in eine zusammen; sie sind erfüllt, wenn \(\alpha_1<\alpha_0\) ist. Wir können das so gewonnene Resultat folgendermassen aussprechen:

Damit ein periodisches Theilungsverfahren zu einer stetigen Function führe, ist nothwendig und hinreichend, dass die \(m\) Theile, in welche \(\Delta_{0,0}\) zerlegt wird, dem absoluten Betrage nach sämmtlich kleiner sind als \(\Delta_{0,0}\) selbst.

\NFolio{4}{65}Für \(m=2,3,4\) stellen
\[ f(x;1,2),\quad f(x;3,3,-2),\quad f(x;1,1,1,-1) \]
nach einem periodischen Theilungsverfahren gebildete stetige Functionen dar; denn in allen drei Fällen hat man
\[ |\delta_1+\delta_2+\cdots+\delta_m|>\delta_i\text{\Sic{4-4}} \qquad (i=1,2,\ldots m). \]
Schreibt man \(f_1(x)\), \(\varphi_1(x)\) für \(f(x;1,2)\), \(\varphi(x;1,2)\), so ergiebt sich
\[ f_1(0)=\varphi_1(0)=0, \quad f_1\!\left(\frac{1}{2}\right)=\varphi_1\!\left(\frac{1}{2}\right)=1, \quad f_1(1)=\varphi_1(1)=3, \]
\[ f_1\!\left(\frac{1}{4}\right)=\varphi_1\!\left(\frac{1}{4}\right)=\frac{1}{3}, \quad f_1\!\left(\frac{3}{4}\right)=\varphi_1\!\left(\frac{3}{4}\right)=\frac{5}{3}. \]

Für \(f_1\!\left(\frac{1}{3}\right)\) erhält man wegen
\[ \frac{1}{3}=\frac{1}{4}+\left(\frac{1}{4}\right)^2+\left(\frac{1}{4}\right)^3+\cdots \]
den Werth
\[ \frac{1}{3}+\frac{1}{3}\left(\frac{2}{9}\right)+\frac{1}{3}\left(\frac{2}{9}\right)^2+\cdots, \qquad f_1\!\left(\frac{1}{3}\right)=\frac{3}{7}. \]

Die Berechnung der Function \(f(x;\delta_1,\ldots,\delta_m)\) für bestimmte Werthe von \(x\) gestaltet sich hiernach sehr einfach. Sind die Zahlen \(\delta_1,\ldots,\delta_m\) rational, so erkennt man leicht, dass die Function für rationales \(x\) stets einen rationalen Werth annimmt.

\worksection{5}

Es sei \(f(x)\) wie zu Anfang eine für den Bereich \(A\) definirte stetige Function. Jedem Intervalle \(x_1\ldots x_2\), welches einen Theil des Intervalles \(0\ldots1\) darstellt, entspricht ein bestimmter \Example{16}Differenzenquotient
\[ \frac{f(x_2)-f(x_1)}{x_2-x_1}. \]
Um zu erkennen, ob die Function \(f(x)\) an der Stelle \(x=x_0\) einen Differentialquotienten besitzt, hat man für ein die Stelle \(x_0\) enthaltendes Intervall \(x_1\ldots x_2\) den Differenzenquotienten zu bilden und das Intervall \(x_1\ldots x_2\) auf die Stelle \(x_0\) zusammenzuziehen. Wenn bei jeder Art, in welcher diese Zusammenziehung erfolgen kann, der Differenzenquotient sich einem und demselben endlichen Grenzwerth nähert, so ist dieser Grenzwerth der Differentialquotient von \(f(x)\) an der Stelle \(x=x_0\). Andernfalls existirt an dieser Stelle kein endlicher Differentialquotient. Kann man z. B. das Intervall \(x_1\ldots x_2\) in der Weise zusammenziehen, dass der absolute Betrag von \(\frac{f(x_2)-f(x_1)}{x_2-x_1}\) über alle Grenzen wächst, so ist an der betrachteten Stelle kein endlicher Differentialquotient vorhanden. Der Differentialquotient kann nun noch einen \NFolio{4}{66}bestimmten unendlich grossen Werth \(+\infty\) oder \(-\infty\) haben, d. h. es kann der Differenzenquotient bei jeder Art der Zusammenziehung des Intervalles über alle positiven Zahlen hinaus wachsen oder unter alle negativen herabsinken, worauf jedoch zunächst nicht eingegangen werden soll. Wir wollen das die Stelle \(x_0\) einschliessende Intervall in folgender Weise verkleinern. Zu der Veränderlichen \(k\), welche bestimmt ist, die ganzen positiven Zahlen zu durchlaufen, ermitteln wir die ganze Zahl \(l_k\) so, dass \(x_0\) zwischen \(\frac{l_k}{m^k}\) und \(\frac{l_k+1}{m^k}\) mit Einschluss der unteren und (wenn \(x_0\ne1\) ist) Ausschluss der oben\Sic{4-5} Grenze liegt. Wird wieder mit \(\varphi(x)\) die im Bereiche \(B\) definirte, daselbst mit \(f(x)\) übereinstimmende Function bezeichnet und haben die \(\Delta_{k,l}\) ihre frühere Bedeutung, so wird für \(x_1=\frac{l_k}{m^k}\), \(x_2=\frac{l_k+1}{m^k}\)
\[ \frac{f(x_2)-f(x_1)}{x_2-x_1}=m^k\Delta_{k,l_k}. \]
Ist \(\lim_{k=\infty}m^k|\Delta_{k,l_k}|=\infty\), so ist an der Stelle \(x_0\) kein endlicher Differentialquotient vorhanden. Bezeichnet \(\beta_k\) die kleinste der absolut genommenen Differenzen \(|\Delta_{k,0}|,|\Delta_{k,1}|,\ldots,|\Delta_{k,m^k-1}|\), so stellt \(m^k\beta_k\) den kleinsten der zugehörigen Differenzenquotienten dar. Ist daher
\[ \lim_{k=\infty}m^k\beta_k=\infty, \]
so hat \(f(x)\) an keiner Stelle einen endlichen Differentialquotienten.

\worksection{6}

Aus dem letzten Resultat ergiebt sich ein einfaches Verfahren um stetige Functionen ohne (endlichen) Differentialquotienten zu construiren. Wir stellen ein System von Differenzen \(\Delta_{k,l}\) her, indem wir ein Verfahren angeben, nach welchem die Theilung der \(\Delta\) auszuführen ist (§ 2). Um sicher zu einer stetigen Function zu gelangen, wählen wir ein solches Verfahren, dass die sich ergebenden (absoluten) Maximaldifferenzen
\begin{equation} \alpha_0,\alpha_1,\alpha_2,\ldots \tag{1} \end{equation}
eine convergente Summe liefern (§ 3). Dann wird auch die in § 5 betrachtete Reihe der Minimaldifferenzen
\begin{equation} \beta_0,\beta_1,\beta_2,\ldots \tag{2} \end{equation}
eine convergente Summe haben. Dasselbe gilt in jedem Falle von der Reihe
\begin{equation} 1,\frac{1}{m},\frac{1}{m^2},\ldots \tag{3} \end{equation}
Wenn es nun gelingt die Convergenz der zweiten Summe so langsam \NFolio{4}{67}zu gestalten im Vergleich zur Convergenz der dritten, dass die aus entsprechenden Gliedern von (2) und (3) gebildeten Quotienten
\begin{equation} \beta_1\text{\Sic{4-6}},m\beta_1,m^2\beta_2,\ldots, \tag{4} \end{equation}
welche die Reihe der minimalen Differenzenquotienten bilden, über alle Grenzen wachsen, so wird die so gewonnene stetige Function an keiner Stelle differentiirbar sein (§ 5).

Dass man dies auf mannigfache Weise erreichen kann, ist sehr leicht zu sehen. Die einfachsten Beispiele hierfür erhalten wir unter Anwendung eines periodischen Theilungsverfahrens (§ 4). Alsdann nämlich wird die Reihe (4), ebenso wie die andern, eine geometrische. Die Bedingung \(\lim_{k=\infty}m^k\beta_k=\infty\) ist erfüllt, wenn \(m\beta_1>\beta_0\), wenn also \(\beta_1\), die kleinste der Differenzen \(|\Delta_{1,0}|\ldots|\Delta_{1,m-1}|\), grösser als \(\frac1m\beta_0=\frac1m|\Delta_{0,0}|\) ist. Man erhält somit, indem man dieses Ergebniss mit dem in § 4 gewonnenen zusammenfasst, folgende Vorschrift: Man stelle nach einem periodischen Theilungsverfahren ein System von Differenzen \(\Delta\) so her, dass die \(m\) Theile, in welche \(\Delta_{0,0}\) zerfällt, dem absoluten Betrage nach kleiner als \(\Delta_{0,0}\) aber grösser als \(\frac1m\Delta_{0,0}\) sind. Dann führt dieses System zu einer stetigen durchweg nicht differentiirbaren Function.

Eine solche Theilung ist stets möglich, wenn \(m>2\) ist. Die Functionen
\[ f(x;3,-2,3),\quad f(x;1,1,1,-1),\quad f(x;4,4,-5,-5,4,4) \]
sind Beispiele hierfür.

\worksection{7}

Bisher ist die Frage nach dem etwaigen Vorhandensein eines bestimmten unendlichgrossen Differentialquotienten unerörtert geblieben. Durch die in § 6 angegebene Methode ist es nicht ausgeschlossen, dass an gewissen Stellen ein unendlich grosser Differentialquotient auftritt. Es wird sich jetzt darum handeln, dies zu vermeiden. Beschränkt man sich, wie es hier geschehen soll, darauf, Functionen nach einem periodischen Theilungsverfahren herzustellen, so braucht man den am Schlusse von § 6 angegebenen Vorschriften nur noch eine weitere (für \(m>5\) ausführbare) hinzuzufügen, um auch das Zustandekommen unendlich grosser Differentialquotienten unmöglich zu machen. Realisirt findet sich diese Vorschrift bei der zuletzt angegebenen Function \(f(x;4,4,-5,-5,4,4)\) und möge an der Hand dieses Beispiels erläutert werden. --- Hier haben wir
\[ m=6, \qquad \Delta_{0,0}=6, \]
\[ \Delta_{1,0}=4,\quad \Delta_{1,1}=4,\quad \Delta_{1,2}=-5, \quad \Delta_{1,3}=-5, \quad \Delta_{1,4}=4, \quad \Delta_{1,5}=4. \]
\NFolio{4}{68}Wir betrachten neben den Differenzen \(\Delta_{1,l}\) die Summen, welche von benachbarten dieser Differenzen gebildet werden, also die Summen
\[ \begin{aligned} &\Delta_{1,0}+\Delta_{1,1},\quad \Delta_{1,1}+\Delta_{1,2},\quad \ldots,\quad \Delta_{1,m-2}+\Delta_{1,m-1},\\ &\Delta_{1,0}+\Delta_{1,1}+\Delta_{1,2},\quad \ldots,\quad \Delta_{1,m-3}+\Delta_{1,m-2}+\Delta_{1,m-1},\quad \ldots,\\ &\Delta_{1,0}+\Delta_{1,1}+\Delta_{1,2}+\cdots+\Delta_{1,m-1}. \end{aligned} \]
Jeder Differenz \(\Delta_{1,l}\) ordnen wir eine dieser Summen, die wir mit \(\Delta'_{1,l}\) bezeichnen, zu, und zwar so, dass unter den Summanden von \(\Delta'_{1,l}\) auch \(\Delta_{1,l}\) vorkommt. Bei dem vorliegenden Beispiel kann man nun \(\Delta'_{1,l}\) \((l=0,1,\ldots,m-1)\) so bestimmen, dass \(\Delta'_{1,l}\) und \(\Delta_{1,l}\) entgegengesetztes Vorzeichen haben --- indem man z. B.
\begin{align} \Delta'_{1,0}&=\Delta_{1,0}+\Delta_{1,1}+\Delta_{1,2}+\Delta_{1,3}, &\Delta'_{1,1}&=\Delta_{1,1}+\Delta_{1,2},\notag\\ \Delta'_{1,2}&=\Delta_{1,0}+\Delta_{1,1}+\Delta_{1,2}, &\Delta'_{1,3}&=\Delta_{1,3}+\Delta_{1,4}+\Delta_{1,5},\tag{1}\\ \Delta'_{1,4}&=\Delta_{1,3}+\Delta_{1,4}, &\Delta'_{1,5}&=\Delta_{1,2}+\Delta_{1,3}+\Delta_{1,4}+\Delta_{1,5} \notag \end{align}
setzt, sodass
\[ \Delta'_{1,0}=-2, \quad \Delta'_{1,1}=-1, \quad \Delta'_{1,2}=3, \quad \Delta'_{1,3}=3, \quad \Delta'_{1,4}=-1, \quad \Delta'_{1,5}=-2 \]
wird. Jedesmal, wenn ein solcher Fall vorliegt (und ausserdem die schon im vorigen Paragraphen angegebenen Bedingungen erfüllt sind), hat man es, wie nun gezeigt werden soll, mit einer Function zu thun, die an keiner Stelle einen endlichen oder auch unendlich grossen Differentialquotienten besitzt.

Es stellt \(\Delta_{1,l}\)\Sic{4-7} einen Functionszuwachs dar, welcher einen Zuwachs der Variabelen um \(\frac{\varepsilon_l}{m}\) entspricht, wenn \(\varepsilon_l\) die Anzahl der Summanden bezeichnet, aus denen \(\Delta'_{1,l}\) sich zusammensetzt. Der entsprechende Differenzenquotient ist
\[ \frac{1}{\varepsilon_l}m\cdot\Delta'_{1,l}=\mathfrak D_l\cdot m\Delta_{1,l}, \]
wo \(\mathfrak D_l\) für \(\frac1{\varepsilon_l}\cdot\frac{\Delta'_{1,l}}{\Delta_{1,l}}\) gesetzt ist. \(\mathfrak D_0,\mathfrak D_1,\ldots,\mathfrak D_{m-1}\) sind nach den\Sic{4-8} Vorangehenden negative Zahlen. Die Differenz \(\Delta_{k,l}\) zerfällt in die Summe
\[ \Delta_{k,l}=\Delta_{k+1,lm}+\cdots+\Delta_{k+1,lm+m-1}. \]
Wir verstehen unter
\[ \Delta'_{k+1,lm},\Delta'_{k+1,lm+1},\ldots,\Delta'_{k+1,lm+m-1} \]
diejenigen Grössen, welche man erhält, indem man in den Gleichungen (1) \(\Delta_{1,s},\Delta'_{1,s}\) \((s=0, \ldots,m-1)\) durch \(\Delta_{k+1,lm+s},\Delta'_{k+1,lm+s}\) ersetzt. Dann ist
\[ \frac{\Delta'_{k+1,lm+s}}{\Delta_{k+1,lm+s}}=\frac{\Delta'_{1,s}}{\Delta_{1,s}}, \]
jedes \(\Delta_{k,l}\), jedes \(\Delta'_{k,l}\) stellt einen Functionszuwachs dar, und die entsprechenden Differenzenquotienten sind
\[ m^k\Delta_{k,l}, \qquad \mathfrak D_l\cdot m^k\Delta_{k,l}. \]
\NFolio{4}{69}Dabei ist \(\mathfrak D_l\) gleich derjenigen der Zahlen \(\mathfrak D_0,\mathfrak D_1,\ldots,\mathfrak D_{m-1}\), deren Index \(\equiv l\pmod m\) ist.

Bedeutet \(x_0\) eine beliebige Stelle des Bereiches \(A\) und wird die ganze Zahl \(l_k\) so bestimmt, dass \(\frac{l_k}{m^k}\le x_0<\frac{l_{k+1}}{m^k}\)\Sic{4-9} ist, so entspricht nicht nur \(\Delta_{k,l_k}\) sondern auch \(\Delta'_{k,l_k}\) einem Intervalle, welches die Stelle \(x_0\) umschliesst. Die zugehörigen Differenzenquotienten sind
\[ m^k\Delta_{k,l_k}, \qquad \mathfrak D_{l_k}m^k\Delta_{k,l_k}. \]

Nach § 6 wächst der erste und daher auch der zweite mit \(k\) dem absoluten Werthe nach über alle Grenzen. Beide Quotienten haben ferner beständig entgegengesetztes Vorzeichen. Daher ist an der Stelle \(x_0\) weder ein endlicher noch ein bestimmter unendlich grosser Differentialquotient vorhanden. Man kann vielmehr innerhalb jedes noch so kleinen die Stelle \(x_0\) im Innern enthaltenden Intervalles \(x'_1\ldots x'_2\) ein zweites ebensolches Intervall \(x_1\ldots x_2\) bestimmen, für welches der Differenzenquotient \(\frac{f(x_2)-f(x_1)}{x_2-x_1}\) einen beliebig gegebenen Werth annimmt. Das Letztere folgt aus dem Vorhergehenden, wenn man berücksichtigt, dass der Differenzenquotient \(\frac{f(x_2)-f(x_1)}{x_2-x_1}\), abgesehen von solchen Stellen, an denen \(x_1=x_2\) wird, eine stetige Function der Variabelen \(x_1,x_2\) darstellt.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{5}{1901}{\texorpdfstring{Zur Theorie der Abel'schen Gruppen}{Zur Theorie der Abel'schen Gruppen}}
\PaperTitle{Zur Theorie der Abel'schen Gruppen}\SourceLine{Jahresbericht der Deutschen Mathematiker-Vereinigung 9 (1901), 80--85} \begin{center} \NFolio{5}{80}Von E. Steinitz in Charlottenburg. \end{center}

Unter den \emph{endlichen Gruppen} zeichnen sich diejenigen, deren Operationen \emph{\Example{81}vertauschbar} sind, die sog. \emph{commutativen} oder \emph{\Example{1}Abel'schen Gruppen} durch besondere Einfachheit und Übersichtlichkeit aus. Diese Übersichtlichkeit beruht darauf, daß wir imstande sind, die verschiedenen commutativen Gruppen durch bestimmte, mit ihnen in sehr einfachem Zusammenhange stehende Zahlen, ihre „\emph{Invarianten}“, zu charakterisieren. Aus jeder Abel'schen Gruppe kann man nämlich ein \emph{System \Example{24}erzeugender Operationen}
\[ A_1,A_2,\ldots,A_n \]
herausgreifen, welches folgende Eigenschaften besitzt: 1. Jede Operation läßt sich, und zwar nur auf eine Weise, als Product von Potenzen der Operationen \(A_1,\ldots,A_n\) darstellen. 2. Von den Ordnungen \(a_1,a_2,\ldots,a_n\) der Operationen \(A_1,A_2,\ldots,A_n\) ist jede durch die folgende teilbar. Dabei sind die \(a\) durch die Gruppe völlig bestimmt und bestimmen ihrerseits die Gruppe (wenn holoëdrisch isomorphe Gruppen nicht als verschieden angesehen werden). Sie heißen die „\emph{Invarianten}“ der Gruppe. Natürlich kann das Invariantensystem der Gruppe durch Hinzunahme von Invarianten vom Werte \(1\) beliebig verlängert werden, da man dem System der erzeugenden Operationen beliebig oft die Identität beifügen kann. \NFolio{5}{81}Die Anzahl der von \(1\) verschiedenen Invarianten heißt der „Rang“ der Gruppe und giebt an, wie viele Operationen zu ihrer Erzeugung erforderlich sind.

Damit in einer commutativen Gruppe \(\alpha=(a_1,a_2,\ldots)\), d. h. einer Gruppe \(\alpha\) mit den Invarianten \(a_1,a_2,\ldots\), eine mit
\[ \beta=(b_1,b_2,\ldots) \]
isomorphe Untergruppe vorhanden sei, ist notwendig und hinreichend, daß die Quotienten \(\frac{a_1}{b_1}\), \(\frac{a_2}{b_2}\), \(\ldots\) ganze Zahlen sind.

Mit diesen Sätzen und solchen Untersuchungen, welche sich mit ihrer Hilfe leicht erledigen lassen, ist jedoch die Theorie der Abel'schen Gruppen keineswegs erschöpft, und eine weitere Beschäftigung mit denselben führt bald zu Fragen, welche gänzlich neue Untersuchungen erfordern. Eine solche Frage betrifft die \emph{Zusammensetzung von Gruppen aus gegebenen Factoren} in dem zuerst von C. Jordan angegebenen Sinne. Sind
\[ \gamma=(c_1,c_2,\ldots),\qquad \alpha=(a_1,a_2,\ldots),\qquad \beta=(b_1,b_2,\ldots) \]
Abel'sche Gruppen, so wollen wir sagen: „\emph{\(\gamma\) ist in dem Product \(\alpha\cdot\beta\) enthalten}“, wenn \(\gamma\) eine mit \(\alpha\) isomorphe Untergruppe \(\alpha'\) besitzt, für welche überdies \(\frac{\gamma}{\alpha'}\) isomorph mit \(\beta\) ist. Wenn demnach unter dem \emph{Product} \(\alpha\cdot\beta\) die Gesamtheit der in \(\alpha\cdot\beta\) enthaltenen Gruppen verstanden wird, so zeigt die Untersuchung leicht, daß für diese Productenbildung zwar das \emph{commutative} und das \emph{associative} Gesetz gelten, daß aber keineswegs aus einer Gleichung von der Form \(\alpha\cdot\beta=\alpha\cdot\beta'\) die Gleichheit der Gruppen \(\beta\) und \(\beta'\) folgt. Es läßt sich indessen leicht die Rechnung mit commutativen Gruppen so gestalten, daß die formalen Rechnungsoperationen durchweg Giltigkeit haben. Dazu gelangt man, wenn man die Frage, ob eine Gruppe \(\gamma\) in dem Product \(\alpha\cdot\beta\) enthalten sei, dahin verschärft: \emph{Wie oft ist die Gruppe \(\gamma\) in \(\alpha\cdot\beta\) enthalten}, d. h. wie viele Untergruppen \(\alpha'\) besitzt \(\gamma\) von der Beschaffenheit, daß \(\alpha'\) mit \(\alpha\) und \(\frac{\gamma}{\alpha'}\) mit \(\beta\) isomorph ist? Wird diese Anzahl mit \(t(\gamma;\alpha,\beta)\) bezeichnet, so liegt es nahe, ein symbolisches Rechnen mit Gruppen durch die Gleichung
\[ \alpha\cdot\beta=\sum_{\pi} t(\pi;\alpha,\beta)\cdot\pi \]
zu definieren, welche das \emph{Product} zweier Gruppen als eine \emph{Summe} von Gruppen darstellt, als deren Summanden die nach obiger Bezeichnung \NFolio{5}{82}in dem Product \(\alpha\cdot\beta\) enthaltenen Gruppen \(\pi\) erscheinen, und zwar eine jede so oft, als sie in dem Product enthalten ist. Auf Grund der leicht nachzuweisenden Relation
\[ t(\gamma;\alpha,\beta)=t(\gamma;\beta,\alpha) \]
gilt für diese Rechnung das commutative Gesetz. Es folgt ferner aus einer Gleichung von der Form \(\alpha\cdot\beta=\alpha\cdot\beta'\), daß \(\beta=\beta'\) sein muss. Jede \emph{ganze Function von Gruppen} läßt sich auf Grund der definirenden Gleichung als eine \emph{lineare homogene Function} von Gruppen darstellen, und zwar \emph{nur auf eine} Weise.

Aber trotz dieser eleganten Eigenschaften der commutativen Gruppen ist man noch immer weit entfernt von der Beantwortung der Cardinalfrage nach den in einem Product \(\alpha\cdot\beta\) enthaltenen Gruppen. Diese verlangt, durch ein allgemeines Theorem über das Verschwinden oder Nichtverschwinden der Function \(t(\gamma;\alpha,\beta)\) zu entscheiden. (In jedem einzelnen gegebenen Falle kann natürlich die Entscheidung durch ein endliches Verfahren geliefert werden.) Für verschiedene specielle Fälle ergeben sich indessen mancherlei merkwürdige Resultate. Wenn z. B. von den Gruppen \(\alpha,\beta\) die eine, etwa \(\beta\), vom Range \(1\) ist, also nur ihre erste Invariante \(b_1\) einen von \(1\) verschiedenen Wert hat, so können die in \(\alpha\cdot\beta\) enthaltenen Gruppen leicht angegeben werden. Es sei
\[ \alpha=(a_1,a_2,\ldots),\qquad \gamma=(c_1,c_2,\ldots); \]
dann ergeben sich als notwendige und hinreichende Bedingungen dafür, daß \(\gamma\) in \(\alpha\cdot\beta\) enthalten sei:
\[ 1.\qquad c_1\cdot c_2\cdot c_3\cdots=a_1\cdot a_2\cdot a_3\cdots b_1. \]

2. \emph{Die Quotienten} \(\frac{c_1}{a_1}\), \(\frac{a_1}{c_2}\), \(\frac{c_2}{a_2}\), \(\frac{a_2}{c_3}\), \(\frac{c_3}{a_3}\), \(\frac{a_3}{c_4}\cdots\) \emph{müssen ganze Zahlen sein.}

Man kann diesen Satz noch in anderer Form aussprechen: Damit eine Gruppe \(\alpha=(a_1,a_2,\ldots)\) durch Hinzunahme einer einzigen erzeugenden Operation zu einer Gruppe \(\gamma=(c_1,c_2,\ldots)\) erweitert werden könne, ist notwendig und hinreichend, daß die Quotienten \(\frac{c_1}{a_1}\), \(\frac{a_1}{c_2}\), \(\frac{c_2}{a_2}\), \(\frac{a_2}{c_3}\), \(\ldots\) ganze Zahlen sind. --- Auch für den Fall, daß von den Gruppen \(\alpha,\beta\) die eine nur vom Range \(2\) (die andere beliebig) ist, habe ich die in \(\alpha\cdot\beta\) enthaltenen Gruppen bestimmt.

Ein weiterer specieller Fall: Von den Gruppen
\[ \alpha=(a_1,a_2,a_3),\qquad \beta=(b_1,b_2,b_3),\qquad \gamma=(c_1,c_2,c_3) \]
\NFolio{5}{83}sei keine von höherem als dritten Range. Damit \(\gamma\) in \(\alpha\cdot\beta\) enthalten sei, ist notwendig und hinreichend:
\[ 1.\qquad c_1\cdot c_2\cdot c_3=a_1\cdot a_2\cdot a_3\cdot b_1\cdot b_2\cdot b_3 \]

2. \emph{Die Quotienten}
\[ \begin{array}{llll} \dfrac{c_1}{a_1\cdot b_1},& \dfrac{a_1\cdot b_3}{c_1},& \dfrac{a_3\cdot b_1}{c_1},\\[1.1em] \dfrac{c_2}{a_1\cdot b_2},& \dfrac{c_2}{a_2\cdot b_1},& \dfrac{a_2\cdot b_3}{c_2},& \dfrac{a_3\cdot b_2}{c_2},\\[1.1em] \dfrac{c_3}{a_1\cdot b_3},& \dfrac{c_3}{a_2\cdot b_2},& \dfrac{c_3}{a_3\cdot b_1},& \dfrac{a_3\cdot b_3}{c_3} \end{array} \]
\emph{müssen ganze Zahlen sein.}

Bei diesen Untersuchungen kann man sich, wie leicht zu sehen, auf die Betrachtung solcher Abel'scher Gruppen beschränken, deren Ordnungen Potenzen einer und derselben Primzahl \(p\) sind. Es sei also jetzt
\[ \alpha=(p^{a_1},p^{a_2},\ldots),\qquad \beta=(p^{b_1},p^{b_2},\ldots),\qquad \gamma=(p^{c_1},p^{c_2},\ldots). \]
Dann liegt es nahe, die Frage nach dem Verschwinden oder Nichtverschwinden der Function \(t(\gamma;\alpha,\beta)\) in der Weise anzugreifen, daß man auf die allgemeine Bestimmung der Funktion \(t\) ausgeht. Eine solche Bestimmung habe ich mit Hilfe von Recursionsformeln durchgeführt. \(t(\gamma;\alpha,\beta)\) ist eine Function der Primzahl \(p\) und der Exponenten \(a_i,b_i,c_i\); betrachtet man die Exponenten als bestimmte gegebene Zahlen und \(t\) als Function von \(p\) allein, so lehrt die Untersuchung, daß \(t\) eine ganze rationale Function mit ganzzahligen Coefficienten ist, deren Grad die Zahl
\[ m=(c_1-a_1-b_1)+2(c_2-a_2-b_2)+3(c_3-a_3-b_3)+\cdots \]
sicherlich nicht übersteigt. Bezeichnet man daher den Coefficienten von \(p^m\) mit \(h(\gamma;\alpha,\beta)\), so ist \(h(\gamma;\alpha,\beta)\) von \(p\) unabhängig und kann nicht negativ sein, weil sonst für große Werte der Primzahl \(p\) die Function \(t(\gamma;\alpha,\beta)\) negative Werte annähme, was ihrer Natur als einer Anzahl widerspräche. --- Indessen die Form, in welcher sich die Function \(t(\gamma;\alpha,\beta)\) darbietet, ist nicht geeignet, allgemein entscheiden zu lassen, wann sie identisch (d. h. bei festbleibenden Exponenten \(a_i,b_i,c_i\) für jeden Wert von \(p\)) verschwindet, und wann nicht. Nach den bisherigen Untersuchungen können folgende Sätze als sehr wahrscheinlich gelten: 1. \emph{Wenn die Function \(t(\gamma;\alpha,\beta)\) nicht identisch verschwindet, so verschwindet sie für keinen Wert der Primzahl \(p\).} 2. \emph{Die Function \(t(\gamma;\alpha,\beta)\) steigt entweder wirklich bis zum Grade \(m\) an, oder sie verschwindet überhaupt identisch.} \NFolio{5}{84}Hiernach würde das Verschwinden und Nichtverschwinden der Function \(t(\gamma;\alpha,\beta)\) ganz unabhängig von \(p\) und durch das Verschwinden oder Nichtverschwinden von \(h(\gamma;\alpha,\beta)\) allein bedingt sein.

Der Coefficient \(h(\gamma;\alpha,\beta)\) läßt nun eine merkwürdige Darstellung zu, auf welche hier noch kurz eingegangen werden möge. Zu diesem Zweck denken wir uns eine natürliche Zahl \(n\) beliebig groß aber fest gewählt, ziehen sodann ausschließlich solche Gruppen
\[ \alpha=(p^{a_1},p^{a_2},\ldots,p^{a_n}) \]
in Betracht, deren Rang \(\leq n\) ist, und ordnen jeder solchen Gruppe eine bestimmte \emph{symmetrische Function von \(n\) Unbestimmten} \(x_1,x_2,\ldots,x_n\) zu, wie folgt. Die Exponenten \(a_1,a_2,\ldots,a_n\) genügen den Ungleichungen \(a_1\geq a_2\geq\cdots\geq a_n\geq0\), setzt man daher
\[ a'_i=a_i+n-i, \]
so bestehen zwischen den \(a'\) die Ungleichungen
\[ a'_1>a'_2>\cdots>a'_n\geq0. \]

Der Ausdruck
\[ S'(\alpha)=\sum \pm x_1^{a'_1}\cdot x_2^{a'_2}\cdot x_3^{a'_3}\cdots x_n^{a'_n}, \]
dessen Glieder aus \(x_1^{a'_1}\cdot x_2^{a'_2}\cdots x_n^{a'_n}\) hervorgehen, indem die Exponenten allen Permutationen unterworfen werden, wobei das Vorzeichen \(+\) oder \(-\) zu nehmen ist, je nachdem die Permutation der geraden oder ungeraden Klasse angehört, stellt eine \emph{\Example{6}alternirende} Function von \(x_1, \ldots,x_n\) dar. Wir wollen die in dieser Weise den Gruppen \(\alpha\) entsprechenden alternirenden Functionen \(S'(\alpha)\) als \emph{einfache alternirende Functionen} bezeichnen. Dann ist leicht zu sehen, daß jede alternirende Function sich, und zwar nur auf eine Weise, linear und homogen durch einfache alternirende Functionen ausdrücken läßt. Bezeichnet ferner \(D\) das Differenzenproduct von \(x_1, \ldots,x_n\), und wird die symmetrische Function \(S(\alpha)=\frac{S'(\alpha)}{D}\) als \emph{einfach symmetrische Function} bezeichnet, so ist klar, daß sich jede symmetrische Function, und zwar nur auf eine Weise, linear durch einfache symmetrische Functionen ausdrücken läßt. Wenn man nun das Product \(S(\alpha)\cdot S(\beta)\) zweier einfachen symmetrischen Functionen linear durch einfache symmetrische Functionen ausdrückt, so ergiebt sich das merkwürdige Resultat:
\[ S(\alpha)\cdot S(\beta)=\sum h(\gamma;\alpha,\beta)\cdot S(\gamma), \]
wo die Summe sich über diejenigen Gruppen \(\gamma\) erstreckt, deren Rang \(\leq n\) ist, und die Coefficienten \(h(\gamma;\alpha,\beta)\) die oben angegebene \NFolio{5}{85}Bedeutung haben. Hiernach käme alles darauf an zu entscheiden, welche Coefficienten in der Entwickelung von \(S(\alpha)\cdot S(\beta)\) \(>0\) ausfallen. Ob dadurch die Beantwortung unserer Frage erleichtert wird, bleibt freilich dahingestellt. Bisher ist mir selbst der Nachweis, daß in der Entwickelung von \(S(\alpha)\cdot S(\beta)\) niemals negative Coefficienten auftreten können, nicht anders möglich gewesen als auf dem Umwege über die Theorie der Abel'schen Gruppen.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{6}{1901}{\texorpdfstring{Die Geraden der Reyeschen Konfiguration}{Die Geraden der Reyeschen Konfiguration}}
\PaperTitle{Die Geraden der Reyeschen Konfiguration.}\SourceLine{Archiv der Mathematik und Physik (3) 1 (1901), 124--132}

\begin{center} \NFolio{6}{124}Von Ernst Steinitz in Charlottenburg. \end{center}

Die Reyesche Kf. und die zu ihr gehörige \emph{Transformationsgruppe} sind der Gegenstand zahlreicher Untersuchungen gewesen. Zweck dieser Notiz ist die Einführung einer symmetrischen Bezeichnung, welche, anknüpfend an allgemein geläufige Vorstellungen, viele von den merkwürdigen Eigenschaften der Kf. unmittelbar hervortreten läßt, aber auch bei allen weiteren Untersuchungen sich als ein brauchbares Hilfsmittel bewährt. Dabei fällt den Geraden der Kf. eine bedeutsame Rolle zu; ihre überaus einfache, aber bisher wenig beachtete Gruppierung nimmt die folgende Darstellung zum Ausgangspunkt.

Auf die in Rede stehende Kf. wurde zuerst Poncelet bei Betrachtung der Ähnlichkeitspunkte von 4 Kugeln aufmerksam. Bei 3 Kugeln bilden bekanntlich die 6 Ähnlichkeitspunkte die Figur eines vollständigen Vierseits, von dessen Seiten --- „Ähnlichkeitsachsen“ --- die eine die drei äußeren, die anderen je einen äußeren und zwei innere Ähnlichkeitspunkte enthalten. Geht man von vier Kugeln \(K_1,K_2,K_3,K_4\) aus, so erhält man 12 Ähnlichkeitspunkte, welche sich zu drei und drei auf 16 Ähnlichkeitsachsen verteilen. Von den letzteren gehen je 4 durch jeden der 12 Punkte.

Es bezeichne \(pqrs\) jede Anordnung der Ziffern \(1\,2\,3\,4\), \((pq)\) den äußeren, \((\overline{pq})\) den inneren Ähnlichkeitspunkt von \(K_p\) und \(K_q\); ferner \((pqr)\) die durch \((pq),(pr),(qr)\), endlich \((pq\overline r)\) die durch \((pq),(\overline{pr}),(\overline{qr})\) gehende Ähnlichkeitsachse. Dann lassen sich die Achsen zu dem folgenden quadratischen Tableau zusammenstellen:
\[ \begin{array}{cccc} (234) & (13\overline4) & (1\overline2 4) & (12\overline3)\\ (1\overline3 4) & (\overline2 34) & (123) & (\overline1 24)\\ (12\overline4) & (\overline1 23) & (2\overline3 4) & (134)\\ (1\overline2 3) & (124) & (\overline1 34) & (23\overline4). \end{array} \]

In diesem Tableau haben zwei Achsen, die weder derselben Zeile noch derselben Kolonne angehören, stets einen Ähnlichkeitspunkt gemein, während zwei zu derselben Zeile oder zu derselben Kolonne \NFolio{6}{125}gehörige Achsen keinen gemeinsamen Ähnlichkeitspunkt haben. Man sieht auch leicht, daß die Geradenpaare der letzteren Art windschief sind, wofern nur die Mittelpunkte der 4 Kugeln nicht in einer Ebene liegen.

\section*{I.}

Als „\emph{Reyesches System}“ bezeichnen wir \emph{ein System von 16 quadratisch angeordneten Geraden}
\begin{equation} \begin{matrix} a_{11}&a_{12}&a_{13}&a_{14}\\ a_{21}&a_{22}&a_{23}&a_{24}\\ a_{31}&a_{32}&a_{33}&a_{34}\\ a_{41}&a_{42}&a_{43}&a_{44} \end{matrix} \tag{1} \end{equation}
\emph{von der Beschaffenheit, daß die einer Zeile oder Kolonne zugehörigen Geraden zu einander windschief sind, während je 2 Geraden, die weder derselben Zeile noch derselben Kolonne angehören, einander schneiden.}

Es wurde bemerkt, daß die Ähnlichkeitsachsen von 4 Kugeln ein solches System bilden; doch soll darauf nicht weiter Bezug genommen werden. Für die \emph{Existenz} Reyescher Systeme wird später durch Angabe einer einfachen Konstruktion noch ein Beweis erbracht werden. Zunächst wollen wir jedoch, die Existenz voraussetzend, aus der Definition (1) einige Folgerungen ziehen.

Wenn man im Reyeschen System \((a_{ik})\) die Zeilen und ebenso die Kolonnen unter einander vertauscht, so bleibt sein Charakter erhalten. Diese Permutationen bezeichnen wir durch
\begin{equation} \begin{pmatrix} z_1&z_2&z_3&z_4&c_1&c_2&c_3&c_4\\ z_p&z_q&z_r&z_s&c_t&c_u&c_v&c_w \end{pmatrix}, \tag{2} \end{equation}
worin \(z_i\) und \(c_k\) (\(i,k=1,\ldots,4\)) diejenige Zeile und Kolonne angeben, welche das Element \(a_{ik}\) gemein haben, \(pqrs\) und \(tuvw\) aber irgend zwei Anordnungen der Ziffern \(1\,2\,3\,4\) bedeuten. Zu diesen \(4!\cdot4!=576\) Permutationen kommen noch ebensoviele Permutationen
\begin{equation} \begin{pmatrix} z_1&z_2&z_3&z_4&c_1&c_2&c_3&c_4\\ c_t&c_u&c_v&c_w&z_p&z_q&z_r&z_s \end{pmatrix}, \tag{3} \end{equation}
bei denen die Zeilen mit den Kolonnen vertauscht sind. Damit sind aber alle zulässigen Vertauschungen erschöpft; sie bilden insgesamt eine \emph{Gruppe} \(\mathfrak R\) von der Ordnung 1152. --- Auf die geometrische Bedeutung der Permutationen gehen wir später ein.

Operieren wir mit den Symbolen \(a_{ik}\) der Geraden wie mit unbestimmten Größen, so stellt \(\mathfrak R\) die Permutationsgruppe der Elemente \(a_{ik}\) dar, welche die Determinante \(\lvert a_{ik}\rvert\), abgesehen vom Vorzeichen, ungeändert läßt. Diejenigen Permutationen, welche auch das Vorzeichen nicht ändern, \NFolio{6}{126}bilden eine invariante Untergruppe \(\mathfrak R'\) von \(\mathfrak R\) vom Index 2, also von der Ordnung 576. Eine zweite invariante Untergruppe \(\mathfrak S\) von der Ordnung 576 wird von den Permutationen (2) gebildet. Jede solche Permutation ist das Produkt einer Zeilenpermutation
\[ \begin{pmatrix} z_1&z_2&z_3&z_4\\ z_p&z_q&z_r&z_s \end{pmatrix} \]
und einer Kolonnenpermutation
\[ \begin{pmatrix} c_1&c_2&c_3&c_4\\ c_t&c_u&c_v&c_w \end{pmatrix}, \]
welche in beliebiger Reihenfolge zu nehmen sind. Die Gruppe \(\mathfrak S\) ist daher das direkte Produkt aus der Gruppe \(\mathfrak S'\) der Zeilen- und der Gruppe \(\mathfrak S''\) der Kolonnenpermutationen. --- Von anderen invarianten Untergruppen führen wir noch eine Gruppe \(\mathfrak T\) von der Ordnung 16 an, welche das direkte Produkt ist aus der Gruppe \(\mathfrak T'\) der Zeilenpermutationen \(1\) (= Identität) \((z_1z_2)(z_3z_4)\), \((z_1z_3)(z_2z_4)\), \((z_1z_4)(z_2z_3)\) und der Gruppe \(\mathfrak T''\) der entsprechenden Kolonnenpermutationen. Die Gruppe \(\mathfrak T\) ist dadurch ausgezeichnet, daß alle ihre Operationen mit einander vertauschbar sind.

\section*{II.}

\emph{Die 24 Terme der Determinante \(\lvert a_{ik}\rvert\)}, deren 12 positives und 12 negatives Vorzeichen erhalten, \emph{lassen sich sehr einfach geometrisch interpretieren.} Die Faktoren eines jeden Terms repräsentieren 4 einander schneidende Geraden, welche also entweder alle durch einen Punkt gehen oder in einer Ebene liegen müssen. Es bezeichne \(pqrs\) irgend eine Anordnung der Ziffern \(1\,2\,3\,4\). Wir greifen von den 4 Geraden, welche durch die Faktoren von \(a_{1p}a_{2q}a_{3r}a_{4s}\) bezeichnet werden, 3 heraus, etwa \(a_{1p},a_{2q},a_{3r}\). Die Gerade \(a_{3s}\) schneidet (nach (1)) \(a_{1p}\) und \(a_{2q}\), ist dagegen zu \(a_{3r}\) windschief. Daraus folgt, daß unmöglich die Geraden \(a_{1p},a_{2q},a_{3r}\) gleichzeitig sowohl in einer Ebene liegen als auch durch einen Punkt gehen können. Da dies von irgend 3 der Geraden \(a_{1p},a_{2q},a_{3r},a_{4s}\) gilt, so sind nur zwei Fälle möglich: Die 4 Geraden gehen entweder durch einen Punkt, alsdann liegen keine 3 von ihnen in einer Ebene, oder sie liegen alle in einer Ebene, dann können nicht 3 von ihnen durch einen Punkt gehen. Wir sehen im ersten Falle den Schnittpunkt der Geraden, im zweiten ihre Verbindungsebene als das geometrische Bild des Determinantenterms \(a_{1p}a_{2q}a_{3r}a_{4s}\) an. Betrachten wir nun zwei Terme \(a_{1p}a_{2p}a_{3r}a_{4s}\)\Sic{6-1} und \(a_{1p}a_{2q}a_{3s}a_{4r}\), welche durch eine einzige Transposition zweier Kolonnenindices in einander übergehen. Ein jeder von ihnen stellt entweder den Schnittpunkt oder die Verbindungsebene der Geraden \(a_{1p}\) und \(a_{2q}\) dar; und da sie nicht beide das Nämliche darstellen können, weil sonst alle 6 Geraden \(a_{1p},a_{2q},a_{3r},a_{4s},a_{3s},a_{4r}\) einander schneiden würden, während doch \(a_{3r},a_{3s}\) windschief sein sollen, so muß der eine Term den Schnittpunkt, \NFolio{6}{127}der andere die Verbindungsebene repräsentieren. Als weitere Folgerung hieraus ergiebt sich, daß von den beiden Klassen, in welche die 24 Terme von \(\lvert a_{ik}\rvert\) zerfallen, die eine nur Punkte, die andere nur Ebenen darstellt. Diese 12 Punkte und 12 Ebenen, mit welchen alle Schnittpunkte und Verbindungsebenen der 16 Geraden erschöpft sind, stellen im Verein mit diesen Geraden die Reyesche Kf. dar. Die Betrachtung des quadratischen Systems \((a_{ik})\) und seiner Determinante zeigt nämlich sofort, daß jede Gerade mit 3 Punkten und 3 Ebenen inzident ist, daß die in einer Ebene gelegenen Geraden und Punkte ein vollständiges Vierseit, die durch einen Punkt gehenden Geraden und Ebenen ein vollständiges \Example{82}Vierkant bilden. Man sieht ferner, daß ein Punkt und eine Ebene dann und nur dann inzident sind, wenn die zugehörigen Determinantenterme durch eine einzige Transposition der Kolonnenindices in einander übergehen. Wenn man den Term \(a_{1p}a_{2q}a_{3r}a_{4s}\) durch das einfache Zeichen \(pqrs\) ersetzt, so ergiebt sich also:

\emph{Von den 24 Anordnungen der Ziffern \(1\,2\,3\,4\) stellen die zwölf der einen Klasse Punkte, die der anderen Klasse Ebenen dar. Ein Punkt und eine Ebene sind inzident, wenn die zugehörigen Anordnungen durch eine einzige Vertauschung zweier Elemente in einander übergehen (und nur dann).}

Anstatt des unter (1) beschriebenen Systems von Geraden kann man auch das soeben beschriebene System von Punkten und Ebenen der Betrachtung zu Grunde legen und von diesem zu jenem gelangen.

Im Anschluß hieran lassen sich leicht diejenigen Eigenschaften der Kf. ableiten, welche sich auf die Anordnung ihrer Punkte und Ebenen zu \emph{desmischen Tetraedern} beziehen und zur \emph{konjugierten Kf.} führen; doch soll hierauf nicht weiter eingegangen werden.

\section*{III.}

Eine einfache \emph{Konstruktion eines Reyeschen Systems}
\[ \begin{array}{c|ccc} a_{11}&a_{12}&a_{13}&a_{14}\\ \hline a_{21}&a_{22}&a_{23}&a_{24}\\ a_{31}&a_{32}&a_{33}&a_{34}\\ a_{41}&a_{42}&a_{43}&a_{44} \end{array} \]
erhält man, wenn man von denjenigen Geraden ausgeht, die zu einer Geraden, z.\,B. \(a_{11}\), windschief sind. Diese müssen zwei Gruppen \(a_{12},a_{13},a_{14};\ a_{21},a_{31},a_{41}\) von je 3 windschiefen Geraden bilden, und jede Gerade der einen Gruppe muß jede der anderen schneiden, so daß \NFolio{6}{128}also die Gruppen den beiden \Example{67}Regelscharen einer Fläche II. Ordnung angehören. Hat man die 6 Geraden den angegebenen Bedingungen gemäß gewählt, so folgt die Konstruktion der Geraden
\begin{equation} \begin{matrix} a_{22}&a_{23}&a_{24}\\ a_{32}&a_{33}&a_{34}\\ a_{42}&a_{43}&a_{44} \end{matrix}. \tag{4} \end{equation}
Jede von ihnen muß 2 von den Geraden \(a_{12},a_{13},a_{14}\) und 2 von den Geraden \(a_{21},a_{31},a_{41}\) schneiden, und da diese 4 Geraden ein windschiefes Viereck bilden, so muß die gesuchte Gerade eine Diagonale dieses Vierecks sein. Um die hierbei noch verbleibende Zweideutigkeit zu beseitigen, hat man noch eine Festsetzung darüber zu treffen, ob für das zu konstruierende Reyesche System \((a_{ik})\) die positiven Glieder der Determinante \(\lvert a_{ik}\rvert\) Punkte, die negativen Ebenen repräsentieren sollen oder umgekehrt. Jede dieser Festsetzungen führt zu einem bestimmten Reyeschen System. Es genügt, dies für die eine zu zeigen. Verfügen wir also: Die positiven Terme von \(\lvert a_{ik}\rvert\) sollen Punkte repräsentieren. Dann muß z.\,B. die Gerade \(a_{22}\) durch den Schnittpunkt von \(a_{13}\) und \(a_{41}\) und durch den von \(a_{14}\) und \(a_{31}\) gehen; sie liegt, so bestimmt, auch in der Verbindungsebene von \(a_{13}\) und \(a_{31}\) und in der von \(a_{14}\) und \(a_{41}\). In derselben Weise bestimmen sich alle Geraden (4), und man erkennt leicht, daß die bisher konstruierten Geraden den vorgeschriebenen Bedingungen genügen. Nun \emph{schneiden} die Geraden \(a_{22},a_{33},a_{44}\) einander; in einer \emph{Ebene} aber liegen sie \emph{nicht}, weil die durch \(a_{22}a_{33}\) bestimmte Ebene noch die zu \(a_{44}\) windschiefen Geraden \(a_{14},a_{41}\) enthält. Also gehen \(a_{22},a_{33},a_{44}\) durch einen Punkt. Auf diese Weise ergiebt sich, daß in der Determinante von (4) jeder der 3 positiven Terme einen Punkt als Schnittpunkt, jeder der 3 negativen eine Ebene als Verbindungsebene der durch seine Faktoren bezeichneten Geraden liefert. Nun hat aber jeder positive Term mit jedem negativen ein Element gemein, und es ist daher jeder von den 3 Schnittpunkten mit jeder der 3 Verbindungsebenen inzident. Daher müssen sich die 3 Ebenen in einer Geraden schneiden, welche auch die 3 Punkte enthält. Diese Gerade ist die einzige, welche die 9 Geraden (4) sämtlich schneidet; sie haben wir daher für \(a_{11}\) zu wählen. Endlich ergiebt sich, daß auch die letzte Bedingung erfüllt, daß nämlich \(a_{11}\) gegen \(a_{12},a_{13},a_{14},a_{21},a_{31},a_{41}\) windschief ist. Die Geraden \(a_{11}\) und \(a_{12}\) z.\,B. sind windschief, weil sie beide die 3 windschiefen Geraden \(a_{23},a_{33},a_{43}\) schneiden.

Bezeichnen wir den Schnittpunkt von \(a_{i1},a_{1k}\) mit \(P_{ik}\) (\(i,k=2,3,4\)), so haben die 5 Punkte \(P_{22},P_{23},P_{32},P_{33},P_{44}\) \emph{allgemeine} Lage, d.\,h. keine 4 von ihnen liegen in einer Ebene, und man kann die \NFolio{6}{129}Konstruktion in der Weise beginnen, daß man diese 5 Punkte in allgemeiner Lage, im übrigen willkürlich, wählt. Alsdann sind die Geraden \(a_{1i},a_{i1}\) (\(i=2,3,4\)) bestimmt und die Konstruktion ist wie oben fortzusetzen. Nun leuchtet ein, daß jede \emph{lineare Transformation (Kollineation} oder \emph{Korrelation)} ein Reyesches System wieder in ein solches überführt; aus den letzten Resultaten aber ergiebt sich mittels bekannter Schlüsse, \emph{daß} umgekehrt \emph{zu zwei Reyeschen Systemen \((a_{ik})\), \((b_{ik})\) stets eine bestimmte lineare Transformation gehört, welche jede Gerade \(a_{ik}\) in die} (durch dieselben Indices bezeichnete) \emph{Gerade \(b_{ik}\) überführt.} Je nachdem die die Punkte der Kf. bezeichnenden Terme der Determinanten \(\lvert a_{ik}\rvert\), \(\lvert b_{ik}\rvert\) gleiches oder verschiedenes Vorzeichen haben, ist die Transformation eine Kollineation oder Korrelation.

\section*{IV.}

Hiernach ist auch die \emph{geometrische Bedeutung der 1152 Permutationen} klar, welche ein Reyesches System \((a_{ik})\) in sich überführen: \emph{sie werden durch} ebenso viele völlig bestimmte \emph{lineare Transformationen verwirklicht}, und zwar diejenigen, welche das Vorzeichen der Determinante \((a_{ik})\) ungeändert lassen, durch Kollineationen, die andern durch Korrelationen. Die ersteren nämlich führen die Punkte der Reyeschen Kf. in einander über und ebenso die Ebenen, die letzteren vertauschen die Punkte mit den Ebenen. Wir bezeichnen diese Transformationen durch die Permutationen, welche sie unter den Geraden bez. unter den Zeilen und Kolonnen des Reyeschen Systems hervorrufen ((2) und (3)). Es ist sehr leicht, nach dieser Bezeichnung einen Überblick zu gewinnen über die Einteilung der Transformationen in Typen von solchen, die innerhalb der ganzen Gruppe \(\mathfrak R\) gleichberechtigt auftreten. Doch soll diese Einteilung hier nicht in allen Einzelheiten ausgeführt werden.

Die Transformation \((z_1z_2)\) ist von der zweiten Ordnung, d. h. ihre zweimalige Anwendung ergiebt die Identität. \((z_1z_2)\) kann also nur Polar- oder \Example{57}Nullsystem sein. Nun läßt aber \((z_1z_2)\) die Geraden von \(z_3\) ungeändert, und diese gehören, da sie windschief sind und 3 von ihnen von \(a_{44}\) geschnitten werden, die vierte aber nicht, keiner Regelschar an. \((z_1z_2)\) kann also nicht \Example{59}Polarsystem, sondern nur Nullsystem sein. Man kann dies auch daran erkennen, daß \((z_1z_2)\) jedes Element (Punkt, Ebene) der Kf. in ein mit ihm inzidentes überführt und die Punkte der Kf. nicht alle auf einer Fläche II. O. gelegen sind. So erhält man, den 6 Zeilen- und 6 Kolonnenpermutationen entsprechend, 12 Nullsysteme. Jedes Nullsystem ist bekanntlich eine „\emph{eigentliche}“ \emph{Transformation}, d. h. die bei der analytischen Darstellung auftretende Transformationsdeterminante ist positiv. Daher müssen auch allen aus beliebig vielen \NFolio{6}{130}Zeilen- und Kolonnentranspositionen resultierenden Permutationen eigentliche Transformationen entsprechen. Das sind aber die sämtlichen (unter (2) dargestellten) Permutationen der Gruppe \(\mathfrak S\). Um zu zeigen, daß die übrigen (unter (3) bezeichneten) Permutationen \emph{uneigentlichen Transformationen} entsprechen, hat man dies nur für eine von ihnen nachzuweisen; denn aus dieser einen ergeben sich durch Zusammensetzung mit allen Permutationen (2) alle Permutationen (3). Nun stellt sich aber die Transformation zweiter Ordnung \((z_1c_1)(z_2c_2)(z_3c_3)(z_4c_4)\), welche \(a_{ik}\) und \(a_{ki}\) vertauscht, indem sie die mit einem Punkt oder einer Ebene inzidenten Geraden \(a_{11}\ a_{22}\ a_{33}\ a_{44}\) in sich überführt, als eine zentrisch-involutorische Verwandtschaft und damit als uneigentliche Transformation dar.

\section*{V.}

Die 8 Geraden der Zeilen \(z_1\) und \(z_2\) werden durch das Nullsystem \((z_3z_4)\) nicht verändert, gehören mithin einem linearen Komplex an. Die durch die Nullsysteme \((z_2z_4)\) und \((z_3z_4)\) bestimmten Komplexe haben eine lineare Strahlen\Example{72}kongruenz gemein. Die 4 Geraden von \(z_1\) gehören dieser Kongruenz an, und sie bestimmen dieselbe, da sie in keiner Regelschar enthalten sind. Wir bezeichnen diese Kongruenz mit \(Z_1\) und allgemein die durch die Geraden von \(z_i\) bez. \(c_i\) bestimmte Kongruenz mit \(Z_i\) bez. \(C_i\). Da die Kongruenz \(Z_1\) in den durch die Nullsysteme \((z_2z_3)\), \((z_2z_4)\), \((z_3z_4)\) bestimmten Komplexen enthalten ist, so läßt jede der 6 Transformationen, welche nur die drei letzten Zeilen permutieren, jeden Strahl von \(Z_1\) ungeändert. Die Kollineation \((z_2z_3z_4)\) unterwirft die Punkte eines solchen Strahles einer cyklisch-projektiven Vertauschung von der Ordnung 3. Die Doppelpunkte einer solchen Projektivität sind bekanntlich konjugiert imaginär, dasselbe gilt daher auch von den Directricen der Kongruenz \(Z_1\). Die Strahlen von \(Z_1\) erfüllen den ganzen reellen Raum in der Art, daß jeder Punkt auf einem und nur auf einem Strahl von \(Z_1\) liegt. --- Gleiches gilt für jede der Kongruenzen \(Z_i\) und \(C_i\).

\emph{Zwei Kongruenzen \(Z_i\) (zwei Kongruenzen \(C_i\)) können einen reellen Strahl nicht gemein haben:} Nehmen wir an, \(Z_1\) und \(Z_2\) hätten die reelle Gerade \(g\) gemein. Dann läßt jedes Nullsystem \((z_iz_k)\) diese Gerade ungeändert, so daß \(g\) auch den Kongruenzen \(Z_3\) und \(Z_4\) angehört. \(g\) gehört ebenso zu der Kongruenz, welche die durch die Nullsysteme \((z_1z_2)\) und \((z_3z_4)\) bestimmten Komplexe gemein haben. Diese beiden Nullsysteme sind vertauschbar (liegen in Involution), und die aus ihnen komponierte involutorische Kollineation \((z_1z_2)(z_3z_4)\) führt jede Gerade der zuletzt erwähnten Kongruenz in sich selbst über, indem sie die Punkte der Geraden involutorisch paart. Auf diese Weise wird durch jede der 3 Kollineationen \((z_1z_2)(z_3z_4)\), \((z_1z_3)(z_2z_4)\), \((z_1z_4)(z_2z_3)\) unter \NFolio{6}{131}den Punkten von \(g\) eine Involution hervorgerufen; die drei Involutionen sind unter einander vertauschbar, und das Produkt zweier von ihnen ist die dritte. Nun ist bekannt, daß unter drei miteinander vertauschbaren reellen Involutionen in einem reellen Gebilde erster Stufe stets zwei sind, die reelle Doppelelemente besitzen, während die dritte kein reelles Doppelelement besitzt. (Handelt es sich um Involutionen unter den Punkten eines Kegelschnittes, so bilden die drei Involutionszentren ein Poldreieck.) Im vorliegenden Falle ist aber die Realität der Doppelelemente bedingt durch die Realität der Directricen, welche zu den durch die Involutionen \((z_1z_2)(z_3z_4)\), \((z_1z_3)(z_2z_4)\), \((z_1z_4)(z_2z_3)\) bestimmten Kongruenzen gehören. Daß diese Directricen sämtlich imaginär sind, würde durch eine nähere Untersuchung gezeigt werden können. Ohne weiteres aber leuchtet ein, daß zwischen den drei Kongruenzen kein Unterschied hinsichtlich der Realität ihrer Directricen bestehen kann, da durch die Transformationsgruppe \(\mathfrak S'\) mit den Zeilen auch die Kongruenzen und ihre Directricen vertauscht werden. So führt die Annahme einer reellen, den Kongruenzen \(Z_1\), \(Z_2\) gemeinsamen Geraden zu einem Widerspruch.

\section*{VI.}

Die weiteren Untersuchungen werden wesentlich erleichtert, wenn man die von v. Staudt begründete Theorie der imaginären Elemente zu Hilfe nimmt. --- Im Anschluß an den zuletzt geführten Beweis bemerken wir, \emph{daß eine den Kongruenzen \(Z_1\), \(Z_2\) gemeinsame Gerade auch nicht einen reellen Punkt enthalten kann.} Denn durch einen reellen Punkt geht nur ein Strahl der Kongruenz \(Z_1\), und zwar ein reeller, welcher also nicht zu \(Z_2\) gehören kann. Die Directricen einer Kongruenz \(Z_i(C_i)\) sind windschief. Die 8 Directricen von \(Z_1,\ldots,Z_4\) sind alle windschief; denn wenn etwa zwei zu \(Z_1\) bez. \(Z_2\) gehörige Directricen sich schnitten, so würden die beiden andern sich in dem conjugiert imaginären Punkte schneiden. Die Verbindungsgerade der beiden Punkte wäre eine reelle, \(Z_1\) und \(Z_2\) gemeinsame Gerade. --- Wir betrachten nun die Kongruenzen \(Z_1\) und \(C_1\). Die Directricen von \(Z_1(C_1)\) sind Leitstrahlen der durch \(a_{12},a_{13},a_{14}\) (\(a_{21},a_{31},a_{41}\)) bestimmten Regelschar, gehören also der durch \(a_{21},a_{31},a_{41}\) (\(a_{12},a_{13},a_{14}\)) bestimmten Regelschar an. Daher müssen die Directricen von \(C_1\) von den Directricen von \(Z_1\) geschnitten werden. Dasselbe gilt von jedem Kongruenzpaar \(Z_i,C_k\). Daher gehören die Directricen von \(Z_1,\ldots,Z_4\) einer Regelschar \(R'\), die von \(C_1,\ldots,C_4\) der zugehörigen \Example{49}Leitschar \(R''\) an.

Die Directricen von \(Z_1\) gehören als Strahlen der von \(a_{21},a_{31},a_{41}\) bestimmten Regelschar auch der Kongruenz \(C_1\) an. Allgemein ergiebt \NFolio{6}{132}sich: Die Directricen von jeder Kongruenz \(Z_i(C_i)\) sind in jeder Kongruenz \(C_i(Z_i)\) enthalten. Hieraus folgt weiter: \emph{Die Kongruenzen \(Z_i\) haben die Geraden der Regelschar \(R''\), die Kongruenzen \(C_i\) die Strahlen der zugehörigen Leitschar \(R'\) gemein. Die Fläche \(P\) zweiter Ordnung, welche diese Regelscharen enthält, ist imaginär.}

Die Directricen von \(Z_i\) und \(C_k\) bilden ein windschiefes Viereck. Die Diagonalen dieses Vierecks sind inbezug auf \(P\) polar; sie sind die einzigen Geraden, welche \(Z_i\) und \(C_k\) zugleich angehören, und sie sind reell, weil die Gegenecken des Vierecks konjugiert-imaginär sind. Eine von ihnen ist die Gerade \(a_{ik}\), die andere sei mit \(a'_{ik}\) bezeichnet (\(i,k=1,\ldots,4\)). Da das Polarsystem der Fläche \(P\) die Geraden \(a_{ik}\) und \(a'_{ik}\) vertauscht, so ist \((a'_{ik})\) ein Reyesches System, es heißt das zu \((a_{ik})\) „\emph{conjugierte}“ \emph{System}. Da beide Systeme reell sind, so stellt das Polarsystem von \(P\) eine reelle Transformation dar. Die Zeilen und Kolonnen von \((a'_{ik})\) bestimmen dieselben Kongruenzen wie die des ursprünglichen Systems. Von \((a'_{ik})\) ausgehend, gelangt man daher zu derselben Fläche \(P\) und erhält \((a_{ik})\) als konjugiertes System. --- Die zu \((a'_{ik})\) gehörige Transformationsgruppe ist mit der zu \((a_{ik})\) gehörigen Gruppe \(\mathfrak R\) identisch; denn man erkennt sofort, daß jede Transformation von \(\mathfrak R\) die Geraden \(a'_{ik}\) in derselben Weise wie die Geraden \(a_{ik}\) permutiert.

Die Operationen von \(\mathfrak R\) transformieren die Fläche \(P\) in sich, die Operationen von \(\mathfrak S\) führen, da sie nur die Zeilen (Kolonnen) und daher auch die Directricen der aus ihnen hervorgehenden Kongruenzen unter einander vertauschen, jede der Regelscharen \(R'\), \(R''\) in sich über, die übrigen Operationen von \(\mathfrak R\) vertauschen die beiden Regelscharen. Die Geraden der Regelschar \(R'(R'')\) werden, da sie den 4 Kongruenzen \(C_i(Z_i)\) (\(i,k=1,\ldots,4\)\Sic{6-3}) zugleich angehören, von den Operationen der Gruppe \(\mathfrak S''(\mathfrak S')\) nicht verändert.

Es stellt sich also \(\mathfrak R\) als Untergruppe einer Gruppe \(\mathfrak P\) dar, bestehend aus den sämtlichen Operationen, welche die Fläche II. O. \(P\) unverändert lassen. In \(\mathfrak P\) hat man eine Untergruppe \(\mathfrak Q\) vom Index 2, bestehend aus den Operationen, welche jede Regelscharen\Sic{6-2} von \(P\) in sich überführen. \(\mathfrak Q\) endlich hat zwei Untergruppen \(\mathfrak Q'\), \(\mathfrak Q''\), von denen die eine jeden Strahl der einen, die andere jeden Strahl der andern Regelschar in sich überführt. Die Operationen von \(\mathfrak Q'\) sind mit denen von \(\mathfrak Q''\) vertauschbar, und jede Operation von \(\mathfrak Q\) läßt sich, und zwar im wesentlichen nur auf eine Art, als ein Produkt aus einer Operation von \(\mathfrak Q'\) und einer solchen von \(\mathfrak Q''\) darstellen. Die Gruppen \(\mathfrak R,\mathfrak S,\mathfrak S',\mathfrak S''\) sind bez. in \(\mathfrak P,\mathfrak Q,\mathfrak Q',\mathfrak Q''\) als Untergruppen enthalten.

\begin{center} Charlottenburg, im Februar 1901.

\rule{3cm}{0.3pt} \end{center}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{7}{1905}{\texorpdfstring{Über ein merkwürdiges Polyeder von einseitiger Gesamtfläche}{Über ein merkwürdiges Polyeder von einseitiger Gesamtfläche}}
\PaperTitle{Über ein merkwürdiges Polyeder von einseitiger Gesamtfläche}\SourceLine{Journal für die reine und angewandte Mathematik 130 (1905), 281--307} \begin{center} \NFolio{7}{281}Von Herrn Ernst Steinitz in Berlin. \end{center}

Zweck der folgenden Zeilen ist, einige aus der Analysis situs \Example{22}einseitiger Flächen bekannte Tatsachen für den Fall der Polyeder und insbesondere an einem bestimmten Polyeder weiter zu verfolgen.

\section*{1. Ableitung und Beschreibung des einseitigen Heptaeders.}

Wir gehen von der Betrachtung eines regulären Oktaeders aus. Sein Mittelpunkt sei \(O\), seine Ecken, die sich zu drei Paaren von Gegenecken gruppieren \(X_-,X_+;Y_-,Y_+;Z_-,Z_+\). Zwecks bestimmterer Vorstellung sei das Oktaeder in der in Fig. 1 gezeichneten Lage gedacht, so daß also die Diagonale \(X_-X_+\) von links nach rechts, die Diagonale \(Y_-Y_+\) von vorn nach hinten, die Diagonale \(Z_-Z_+\) von unten nach oben gerichtet ist. Wir teilen nun die \(8\) Oktaederflächen in zwei Gruppen, die der positiven und der negativen, indem wir jeder Fläche dasjenige Vorzeichen beilegen, welches dem Produkt der in der Bezeichnung der Ecken verwandten Vorzeichen entspricht. Wir haben dann die positiven Flächen
\[ \alpha=X_+Y_-Z_-,\qquad \beta=X_-Y_+Z_-,\qquad \gamma=X_-Y_-Z_+,\qquad \delta=X_+Y_+Z_+, \]
und die negativen
\[ \alpha'=X_-Y_+Z_+,\qquad \beta'=X_+Y_-Z_+,\qquad \gamma'=X_+Y_+Z_-,\qquad \delta'=X_-Y_-Z_-. \]
Neben diesen beiden Gruppen von Flächen betrachten wir noch eine dritte, die der Quadrate
\[ \xi=Y_-Z_-Y_+Z_+, \qquad \eta=Z_-X_-Z_+X_+, \qquad \zeta=X_-Y_-X_+Y_+. \]
\NFolio{7}{282}Durch jede Oktaederkante geht je eine Fläche aus jeder dieser drei Gruppen. Lassen wir also irgend eine der drei Gruppen fort, so bilden die übrigen Flächen, indem durch jede Kante zwei von ihnen gehen, ein geschlossenes Polyeder. Wir erhalten so außer dem Oktaeder noch, durch Zusammenfassen der Quadrate und der positiven bezw. negativen Oktaederflächen, zwei unter einander gleichartige Heptaeder. Alle drei Polyeder haben dieselben Ecken und Kanten. --- Das Oktaeder kann auf \(24\)-fache Weise (durch Drehung um den Mittelpunkt \(O\)) mit sich selbst zur Deckung gebracht werden, außerdem gibt es noch \(24\) symmetrische Operationen (d. h. Spiegelungen und Drehspiegelungen), die dasselbe leisten. Von diesen Operationen führt die Hälfte --- nämlich \(12\) Drehungen und \(12\) symmetrische Operationen --- jedes der Heptaeder in sich über, die andere Hälfte vertauscht sie mit einander.

\begin{center} \Fig{7-1} \end{center}

Im folgenden beziehen wir uns auf das aus den Flächen
\[ \left\{ \begin{aligned} \alpha&=X_+Y_-Z_-,\quad \beta=X_-Y_+Z_-,\quad \gamma=X_-Y_-Z_+,\quad \delta=X_+Y_+Z_+,\\ \xi&=Y_-Z_-Y_+Z_+,\quad \eta=Z_-X_-Z_+X_+, \quad \zeta=X_-Y_-X_+Y_+ \end{aligned} \right.\tag{1.} \]
gebildete Heptaeder und bezeichnen es kurz als „\emph{einseitiges Heptaeder}“. Es ist in der Tat einseitig: Bewegen wir uns etwa auf der vom Mittelpunkt \(O\) abgewandten Seite der Fläche \(X_+Y_+Z_+\) (Fig. 1), so gelangen wir, die Kante \(X_+Y_+\) überschreitend, nach der unteren Seite von \(X_+Y_+X_-Y_-\), von da über die Kante \(X_-Y_-\) nach der von \(O\) abgewandten Seite von \(X_-Y_-Z_+\), von hier über die Kante \(Y_-Z_+\) nach der rechten Seite von \(Y_-Z_-Y_+Z_+\) und endlich über \(Y_+Z_+\) nach der dem Mittelpunkte zugekehrten Seite der Ausgangsfläche \(X_+Y_+Z_+\). Ohne die Anschauung zu Hilfe zu nehmen, können wir die Einseitigkeit des Polyeders nach Möbius so nachweisen. Wir betrachten die Reihe der durchwanderten Polygone, deren jedes mit dem folgenden benachbart ist, während das letzte mit dem ersten zusammenfällt, legen dem ersten einen beliebigen Umlaufssinn, etwa \(X_+Y_+Z_+\), bei und bestimmen den Umlaufssinn jedes folgenden so, daß die mit dem vorhergehenden gemeinsame Kante im entgegengesetzten Sinne durchlaufen wird. Wir erhalten dann:
\[ X_+Y_+Z_+, \quad Y_+X_+Y_-X_-, \quad X_-Y_-Z_+, \quad Z_+Y_-Z_-Y_+, \quad Z_+Y_+X_+ \]
\NFolio{7}{283}und erkennen, daß die als Anfangs- und Endpolygon auftretende Fläche in beiden Fällen verschiedenen Umlaufssinn erhält, was anzeigt, daß der durchlaufene Weg kontinuierlich von der einen Seite der Ausgangsfläche auf die andere führt. --- Es hat jedoch schon W. Dyck darauf hingewiesen, daß die zuletzt herbeigezogene Eigenschaft, wonach bei gewissen geschlossenen Wegen die Indikatrix (der Umlaufssinn) sich umkehrt, etwas der Fläche an sich Eigentümliches darstellt, die Einseitigkeit dagegen eine Beziehung der Fläche zu ihrer Umgebung ist und verloren gehen kann, wenn die Fläche in einer andern Umgebung, d. i. in einem Raum von anderen Zusammenhangsverhältnissen, betrachtet wird. Im Euklidischen und ebenso im projektiven Raum von drei Dimensionen sind allerdings die einseitigen Flächen zugleich diejenigen mit umkehrbarer Indikatrix und umgekehrt; in manchen andersartigen Räumen trifft dies jedoch nicht zu. Ein allgemeiner Satz über die Beziehungen zwischen Ein- und Zweiseitigkeit einerseits, Umkehrbarkeit und Nichtumkehrbarkeit der Indikatrix andererseits bei Gebilden von beliebig vielen Dimensionen soll in einem zweiten Artikel angegeben werden.

\begin{center} \Fig{7-2} \end{center}

Führt man auf dem einseitigen Heptaeder einen Schnitt längs des Kantenzuges \(X_+Y_-Z_+X_-Y_+Z_-X_+\) aus, so wird die Fläche in eine einfach zusammenhängende verwandelt und läßt sich in eine Ebene ausbreiten, wie Fig. 2 zeigt. Daß eine solche Umwandlung durch einen einzigen geschlossenen Schnitt herbeigeführt wird, zeigt, wie die Analysis situs lehrt, daß das Heptaeder, als einseitige Fläche von geringstem Zusammenhange, mit der projektiven Ebene gleichwertig, d. h. auf dieselbe ein-eindeutig und (im Sinne der projektiven Geometrie) stetig \NFolio{7}{284}abbildbar ist. Diese Abbildung soll uns im folgenden beschäftigen. --- In jeder der Diagonalen \(X_-X_+\), \(Y_-Y_+\), \(Z_-Z_+\) durchsetzen sich zwei Quadrate; die Punkte der Diagonalen sind also Doppelpunkte der Gesamtfläche, bis auf die Eckpunkte, welche einfach sind, und den Schnittpunkt \(O\), welcher dreifach zählt. Bei der in Rede stehenden Abbildung werden den Doppelpunkten je zwei, dem Punkt \(O\) drei verschiedene Punkte der Ebene entsprechen.

\section*{2. Einteilung der Ebene durch ein vollständiges Vierseit.}

Die Ebene der projektiven Geometrie wird durch vier Geraden \(a,b,c,d\), deren keine drei durch einen Punkt gehen, in sieben, im Sinne dieser Geometrie konvexe Gebiete, vier Dreiecke und drei Vierecke, eingeteilt, wenn der Zusammenhang im Unendlichen berücksichtigt wird. Die Ecken des vollständigen \Example{83}Vierseits seien
\[ \left\{ \begin{aligned} (a,d)&=X_-, &\qquad (b,c)&=X_+,\\ (b,d)&=Y_-, & (c,a)&=Y_+,\\ (c,d)&=Z_-, & (a,b)&=Z_+. \end{aligned} \right.\tag{2.} \]

Auf jeder der Geraden \(a,b,c,d\) haben wir drei Ecken und verstehen unter der durch zwei von ihnen bestimmten Strecke (Kante) natürlich immer diejenige (endliche oder unendlich lange), welche die dritte Ecke nicht enthält. Dies festgehalten sind die sieben Polygone durch die zyklische Folge ihrer Ecken bestimmt. Wir erhalten die Dreiecke
\[ \alpha=X_+Y_-Z_-,\quad \beta=X_-Y_+Z_-,\quad \gamma=X_-Y_-Z_+,\quad \delta=X_+Y_+Z_+ \]
und die Vierecke
\[ \xi=Y_+Z_+Y_-Z_-, \quad \eta=Z_+X_+Z_-X_-, \quad \zeta=X_+Y_+X_-Y_- \]
(Fig. 3). Diese Bezeichnung stimmt genau mit dem für das Heptaeder aufgestellten Schema (1.) überein. Die Elemente d. h. Ecken, Kanten und Flächen des Heptaeders sind also in derselben Weise gruppiert wie bei der Vierseitseinteilung der Ebene; beide Gebilde sind nach Eberhards Terminologie „\emph{isomorph}“.

Hiernach erkennt man leicht die Möglichkeit, das Heptaeder und die projektive Ebene Punkt für Punkt ein-eindeutig und (im Sinne der projektiven \NFolio{7}{285}Geometrie) stetig auf einander abzubilden, und zwar derartig, daß jeder Heptaederfläche das gleichbezeichnete Polygon der ebenen Einteilung entspricht. Man kann, um eine derartige Abbildung herzustellen, zunächst die gleichbenannten Kanten stetig auf einander beziehen und dann noch auf unendlich viele Arten für je zwei gleichbenannte Flächen eine eindeutige stetige Abbildung herstellen, bei welcher die bereits festgesetzte Beziehung auf den Kanten berücksichtigt wird.

\begin{center} \Fig{7-3} \end{center}

\section*{3. Das allgemeine einseitige Heptaeder.}

Durch irgend eine Kollineation wird jedes Polyeder in ein isomorphes verwandelt. Wollen wir jede Kollineation in Betracht ziehen, so müssen wir natürlich auch solche Polyeder zulassen, die sich ins Unendliche erstrecken. Nur für wenige Polyeder mit geringer Flächenzahl gilt die Umkehrung des eben ausgesprochenen Satzes, daß also isomorphe Polyeder auch kollinear sein müssen. Beim einseitigen Heptaeder trifft sie zu, sofern wir nur die Bedingungen stellen, \emph{daß das Polyeder} wirklich \emph{eine räumliche Figur und daß seine Flächen konvex}\footnote{Diese Voraussetzung halten wir stets fest.} \emph{sein sollen.} Sucht man nämlich in allgemeinster Weise ein Polyeder mit sieben Flächen
\[ \begin{gathered} X_+Y_+Z_+, X_+Y_-Z_-, X_-Y_+Z_-, X_-Y_-Z_+,\\ Y_+Z_+Y_-Z_-, Z_+X_+Z_-X_-, X_+Y_+X_-Y_- \end{gathered} \]
herzustellen, so erkennt man, weil von den drei Geraden \(X_-X_+\), \(Y_-Y_+\), \(Z_-Z_+\) je zwei in einer Vierecksebene liegen sollen, also sich schneiden müssen, daß diese Geraden alle drei entweder durch einen Punkt gehen oder in einer Ebene liegen müssen. Das letztere ist durch die Forderung der \emph{Räumlichkeit} ausgeschlossen. Die drei Geraden haben demnach einen \NFolio{7}{286}Schnittpunkt \(O\). Dieser darf mit keiner der \(6\) Ecken zusammenfallen, wenn anders wirkliche Vierecke entstehen sollen. Bei der Konstruktion des Heptaeders hat man also zunächst durch einen Punkt \(O\) drei Gerade zu ziehen, die nicht in einer Ebene liegen, und auf jeder von ihnen zwei von einander und von \(O\) verschiedene, im übrigen willkürliche Punkte \(X_-,X_+,Y_-,Y_+,Z_-,Z_+\) anzunehmen. Ist dies geschehen, so ist die weitere Konstruktion stets und nur auf eine Weise durchführbar. Zwar ist es bei der Konstruktion jeder Kante z. B. \(X_-Y_+\) zunächst zweifelhaft, welche der beiden sich zu der ganzen Geraden ergänzenden Verbindungsstrecken der Eckpunkte man zu nehmen hat; doch wird diese Mehrdeutigkeit durch die Forderung der \emph{Konvexität} behoben. Soll nämlich \(X_-Y_-X_+Y_+\) ein konvexes Viereck sein, so muß der Schnittpunkt der unbegrenzten Geraden \(Y_+X_-\) und \(Y_-X_+\) außerhalb der begrenzten Seiten \(Y_+X_-\) und \(Y_-X_+\) liegen. Hiernach hat man die \(6\) Gegenkantenpaare des Heptaeders
\[ \begin{array}{llllll} Y_+Z_+,&Y_+Z_-,&Z_+X_+,&Z_+X_-,&X_+Y_+,&X_+Y_-,\\ Y_-Z_-,&Y_-Z_+,&Z_-X_-,&Z_-X_+,&X_-Y_-,&X_-Y_+ \end{array} \]
so zu konstruieren, daß erst die Verlängerungen der Kanten eines jeden Paares sich schneiden. Dann begrenzen aber diese Kanten nicht nur drei konvexe Vierecke
\[ Y_-Z_-Y_+Z_+, \quad Z_-X_-Z_+X_+, \quad X_-Y_-X_+Y_+, \]
sondern auch vier Dreiecke
\[ X_+Y_-Z_-, \quad X_-Y_+Z_-, \quad X_-Y_-Z_+, \quad X_+Y_+Z_+. \]

Um nämlich zu zeigen, daß z. B. die Kanten \(Y_+Z_+\), \(Z_+X_+\), \(X_+Y_+\) ein Dreieck begrenzen und nicht etwa einen unpaaren Streckenzug bilden, hat man nur die Existenz einer Geraden bezw. Ebene nachzuweisen, welche nicht diese Strecken selbst, sondern ihre Ergänzungsstrecken schneidet. Dies ist aber, zufolge unserer Konstruktion, bei der Ebene \(X_-Y_-Z_-\), welche die Gegenkanten \(Y_-Z_-\), \(Z_-X_-\), \(X_-Y_-\) enthält, der Fall.

Hat man nun \emph{zwei} solche Heptaeder, deren Ecken wir durch dieselben Buchstaben \(X_-,\) \(X_+,\) \(Y_-,\) \(Y_+,\) \(Z_-,\) \(Z_+\) bezeichnen, so ist zu zeigen, daß es eine und nur eine Kollineation gibt, welche das erste Heptaeder in das zweite, und zwar jede Ecke in die gleichbenannte, überführt.

\NFolio{7}{287}Eine Kollineation, wie wir sie suchen, muß die Ebenen \(X_+Y_+Z_+\), \(X_-Y_-Z_-\), \(X_+Y_+X_-Y_-\), \(Y_+Z_+Y_-Z_-\), \(Z_+X_+Z_-X_-\) der ersten Figur in die gleichbenannten der zweiten überführen, und da keine vier dieser Ebenen durch einen Punkt gehen, so ist durch diese Bedingung eine Kollineation eindeutig bestimmt. Dieselbe führt, wie man sofort sieht, die Ecken des ersten Heptaeders in die gleichbenannten des zweiten, ferner aber, weil konvexe Polygone nur in konvexe übergehen können und weil, wie wir sahen, zufolge der geforderten Konvexität das Heptaeder durch seine Ecken bestimmt ist, auch die Flächen und Kanten des ersten Heptaeders in die gleichbenannten des zweiten über.

\section*{4. Flächenweise kollineare Abbildung des einseitigen Heptaeders auf die durch ein vollständiges Vierseit bewirkte Gebietseinteilung der Ebene.}

Wenn zwei isomorphe Polyeder in solcher Weise ein-eindeutig und stetig auf einander abgebildet sind, daß jeder geraden Strecke auf einer Fläche des einen wieder eine gerade Strecke auf dem andern entspricht oder, mit anderen Worten, daß je zwei entsprechende Flächen kollinear sind, so soll diese Abbildung eine „\emph{flächenweise kollineare}“ heißen. Es sei jedoch ausdrücklich betont, daß Eindeutigkeit und Stetigkeit der Abbildung auch für die Kanten gefordert wird. Hat man z. B. einen Würfel und ein beliebiges ihm isomorphes, von konvexen Vierecken gebildetes Hexaeder, so gibt es zu jedem Paare entsprechender Flächen eine bestimmte Kollineation, welche die eine in die andere überführt. Aber die Würfelkanten erfahren hierbei, da sie zu je zwei Flächen gehören, zwei Abbildungen, und diese sind im allgemeinen nicht identisch. Die in diesem Beispiel betrachtete Abbildung der beiden Polyeder ist also nicht flächenweise kollinear in unserem Sinne. --- Eine räumliche Kollineation, welche ein Polyeder in ein zweites überführt, liefert zugleich eine flächenweise kollineare Abbildung der beiden Polyeder auf einander; aber es leuchtet ein, daß nicht umgekehrt jede solche Abbildung in einer räumlichen Kollineation enthalten zu sein braucht. Im Falle des einseitigen Heptaeders ist indessen die durch die räumliche Kollineation gelieferte Abbildung die einzige flächenweise kollineare. Denn zunächst sind die Kollineationen der Vierecke durch die Zuweisung der \NFolio{7}{288}Ecken völlig bestimmt, sodann aber bestimmen die hiermit zugleich festgelegten projektiven Beziehungen der sämtlichen Kanten ihrerseits wieder die Kollineationen in den Dreiecken.

Wendet man den Ausdruck „flächenweise kollineare Abbildung“ analog wie bei Polyedern auch bei Gebietseinteilungen der Ebene an, so erkennt man, daß eine Kollineation der gesamten Ebene zugleich eine flächenweise kollineare Abbildung jeder in ihr enthaltenen Gebietseinteilung liefert, während nicht umgekehrt jede solche Abbildung einer jeden beliebigen Gebietseinteilung notwendig einer Kollineation der ganzen Ebene entspringt. Handelt es sich aber speziell um Gebietseinteilungen zweier Ebenen \(\varepsilon\) und \(\varepsilon'\), welche durch vollständige Vierseite \(abcd\) bezw. \(a'b'c'd'\) bewirkt werden, so zeigt man --- genau wie bei den Heptaedern ---, daß die durch Zuweisung der Geraden \(a,b,c,d\) und \(a',b',c',d'\) bestimmte Kollineation der gesamten Ebenen die einzige flächenweise kollineare Abbildung der Gebietseinteilungen liefert.

Nach dem Vorangehenden liegt die Frage nahe, \emph{ob unter den} unendlich vielen möglichen eindeutigen und stetigen \emph{Abbildungen eines einseitigen Heptaeders auf eine isomorph zugeordnete durch ein Vierseit \(abcd\) bewirkte Gebietseinteilung einer Ebene \(\varepsilon\) sich auch eine flächenweise kollineare befindet.} Daß es nicht mehr als eine geben kann, ist klar, es handelt sich also nur darum, zu beweisen, daß überhaupt eine existiert.

Wir bezeichnen wie bisher die Ecken des Heptaeders und die ihnen zugeordneten des Vierseits in der Ebene \(\varepsilon\) durch die nämlichen Buchstaben \(X_-X_+Y_-Y_+Z_-Z_+\), verstehen aber unter \(\alpha,\beta,\gamma,\delta;\xi,\eta,\zeta;\alpha',\beta',\gamma',\delta'\) nicht mehr die begrenzten Heptaeder- bezw. negativen Oktaederflächen, sondern die unbegrenzten Ebenen, in welchen jene Flächen liegen. Die Gegenkanten bringen wir durch Verlängerung zum Schnitt und bezeichnen die Schnittpunkte wie folgt
\[ \left\{ \begin{array}{ll} (Y_+Z_+,Y_-Z_-)=X_-^\infty,&(Y_+Z_-,Y_-Z_+)=X_+^\infty,\\ (Z_+X_+,Z_-X_-)=Y_-^\infty,&(Z_+X_-,Z_-X_+)=Y_+^\infty,\\ (X_+Y_+,X_-Y_-)=Z_-^\infty,&(X_+Y_-,X_-Y_+)=Z_+^\infty, \end{array}\right.\tag{3.} \]
so daß wir also auf jeder Kante drei Punkte haben, zu deren Bezeichnung die Buchstaben \(X,Y,Z\) und Vorzeichen mit negativem Produkt verwandt werden. Die sechs Schnittpunkte liegen zu je dreien auf vier Geraden
\[ X_-^\infty Y_+^\infty Z_+^\infty, \quad X_+^\infty Y_-^\infty Z_+^\infty, \quad X_+^\infty Y_+^\infty Z_-^\infty, \quad X_-^\infty Y_-^\infty Z_-^\infty, \]
\NFolio{7}{289}bilden also die Ecken eines vollständigen Vierseits, dessen Ebene wir mit \(\varepsilon^\infty\) bezeichnen; im Falle des im § 1 beschriebenen Heptaeders ist sie die unendlich ferne Ebene. Wie in \(\varepsilon^\infty\), so haben wir auch in jeder der Heptaederebenen ein vollständiges Vierseit. In der folgenden Tabelle sind dieselben zusammengestellt:
\[ \renewcommand{\arraystretch}{1.15} \left\{ \begin{array}{lllll} (\alpha)&X_-^\infty Y_+^\infty Z_+^\infty,&X_+Y_-Z_+^\infty,&X_+Y_+^\infty Z_-,&X_-^\infty Y_-Z_-,\\ (\beta)&X_-Y_+Z_+^\infty,&X_+^\infty Y_-^\infty Z_+,&X_+^\infty Y_+Z_-,&X_-Y_-^\infty Z_-,\\ (\gamma)&X_-Y_+^\infty Z_+,&X_+^\infty Y_-Z_+,&X_+^\infty Y_+^\infty Z_-^\infty,&X_-Y_-Z_-^\infty,\\ (\delta)&X_-^\infty Y_+Z_+,&X_+Y_-^\infty Z_+,&X_+Y_+Z_-^\infty,&X_-^\infty Y_-^\infty Z_-^\infty,\\ (\xi)&X_-^\infty Y_+Z_+,&X_+^\infty Y_-Z_+,&X_+^\infty Y_+Z_-,&X_-^\infty Y_-Z_-,\\ (\eta)&X_-Y_+^\infty Z_+,&X_+Y_-^\infty Z_+,&X_+Y_+^\infty Z_-,&X_-Y_-^\infty Z_-,\\ (\zeta)&X_-Y_+Z_+^\infty,&X_+Y_-Z_+^\infty,&X_+Y_+Z_-^\infty,&X_-Y_-Z_-^\infty. \end{array}\right.\tag{4.} \]
Jede der Ebenen wird durch das vollständige Vierseit in sieben Gebiete eingeteilt, von denen eines die begrenzte Heptaederfläche darstellt. Wir bilden nun die sieben Heptaederebenen kollinear auf die Ebene \(\varepsilon\) ab, indem wir den Geraden der in jenen Ebenen enthaltenen Vierseite die Geraden
\[ a=X_-Y_+Z_+, \quad b=X_+Y_-Z_+, \quad c=X_+Y_+Z_-, \quad d=X_-Y_-Z_- \]
der Ebene \(\varepsilon\) entsprechen lassen. Hierbei werden aber die sieben begrenzten Heptaederflächen auf die sieben gleichbezeichneten Gebiete von \(\varepsilon\) kollinear abgebildet, und wir haben, um nachzuweisen, daß diese Abbildung auch in dem oben angegebenen Sinne flächenweise kollinear ist, nur zu zeigen, daß auf den Kanten die Eindeutigkeit nicht verletzt ist. Dies aber ist klar, wenn wir die beiden projektiven Abbildungen einer Kante nicht nur innerhalb ihres Verlaufes, sondern auch auf ihrer Verlängerung verfolgen; denn alsdann haben wir auf der Geraden drei Punkte --- die Ecken des vollständigen Vierseits ---, von denen wir bereits wissen, daß ihnen in beiden Abbildungen dieselben Punkte entsprechen.

Die unter (4.) angegebenen vollständigen Vierseite sind die Schnitte der Heptaederebenen mit den negativen Oktaederebenen \(\alpha',\beta',\gamma',\delta'\). Hat das Heptaeder die halbreguläre Form, von der wir ausgingen, so bilden diese Ebenen ein reguläres Tetraeder, dessen Ecken \(A',B',C',D'\) (Fig. 1) im Verein mit denen des von \(\alpha,\beta,\gamma,\delta\) gebildeten regulären Tetraeders \NFolio{7}{290}\(ABCD\) die Ecken des dem Oktaeder umbeschriebenen Würfels darstellen. Die Heptaederebenen sind auf die Ebene \(\varepsilon\) und dadurch auch auf einander kollinear bezogen. Dabei hat, wie leicht ersichtlich, jede Dreiecksebene mit jeder Vierecksebene perspektive Lage; die Schnittkante zweier solcher Ebenen liegt nämlich in einer der Ebenen \(\alpha',\beta',\gamma',\delta'\) und die Kollineation erweist sich als identisch mit derjenigen Perspektivität, welche den Schnittpunkt der drei übrigen zum Zentrum hat. Hiernach kann man in einfachster Weise zu einem Punkte irgend einer Heptaederebene die entsprechenden in den übrigen finden und zu zwei beliebigen auf der Gesamtfläche des Heptaeders angenommenen Punkten denjenigen sie verbindenden Streckenzug konstruieren, welcher sich bei der Abbildung auf die Ebene in eine Gerade verwandelt.

Läßt man \(\varepsilon\) mit \(\varepsilon^\infty\) und die in \(\varepsilon\) liegenden Punkte \(X_-X_+Y_-Y_+Z_-Z_+\) mit \(X_-^\infty X_+^\infty Y_-^\infty Y_+^\infty Z_-^\infty Z_+^\infty\) zusammenfallen, so haben wir acht kollineare Ebenen, die sich in zwei Gruppen anordnen
\[ \alpha,\beta,\gamma,\delta \qquad\hbox{und}\qquad \xi,\eta,\zeta,\varepsilon^\infty. \]
Jede Ebene der einen Gruppe ist zu jeder der andern perspektiv und die Perspektivitätszentren sind die Ecken des Tetraeders \(\alpha'\beta'\gamma'\delta'\). Wir kommen damit auf das vielfach untersuchte System dreier Tetraeder in desmischer Lage; die Tetraeder \(\alpha\beta\gamma\delta\), \(\xi\eta\zeta\varepsilon^\infty\), \(\alpha'\beta'\gamma'\delta'\) bilden ein solches. In jedem desmischen Tetraedersystem sind \(24\) einseitige Heptaeder enthalten, man hat die Ebenen eines von ihnen, wenn man von den zwölf Ebenen des desmischen Systems diejenigen eines Tetraeders und noch irgend eine andere fortläßt. Ebenso liefert das konjugierte desmische System \(24\) einseitige Heptaeder. Es treten also diese Heptaeder in Gruppen von je \(48\) auf dergestalt, daß durch irgend eines von ihnen die ganze Gruppe bestimmt ist.

Wir wollen auf diese Beziehungen nicht weiter eingehen, dagegen den oben geführten Nachweis für die Möglichkeit der flächenweise kollinearen Abbildung von Heptaeder und Ebene noch in einem Punkte ergänzen. Wenn es sich zunächst nur darum handelt, \emph{eine zum einseitigen Heptaeder isomorphe polygonale Einteilung der Ebene} zu geben, so ist klar, daß die durch ein vollständiges Vierseit hervorgebrachte nicht die einzig mögliche ist. Wir brauchen z. B. nur die Ecken eines vollständigen Vierseits kontinuierlich zu verschieben und mit ihnen die zwölf Kanten, sodaß je drei Kanten, welche vorher zusammen eine Gerade ausmachten, nunmehr einen \NFolio{7}{291}unpaaren geschlossenen Streckenzug bilden, so wird die neue Figur (Fig. 4), solange die Verschiebungen unterhalb gewisser Grenzen liegen, nach wie vor eine zum Heptaeder isomorphe polygonale Einteilung der Ebene liefern. Es ist nun aber bemerkenswert, \emph{daß eine flächenweise kollineare Abbildung des Heptaeders auf die Ebene nur so möglich ist, daß die sieben den Heptaederflächen entsprechenden Gebiete der Ebene durch die Geraden eines vollständigen Vierseits gegen einander abgegrenzt sind.}

\begin{center} \Fig{7-4} \end{center}

Um den Nachweis zu führen, formulieren wir unsere Abbildungsaufgabe so:

Die Flächen eines einseitigen Heptaeders sollen auf eine Ebene abgebildet werden und zwar so, daß

1. die Abbildung jeder einzelnen Fläche kollinear ist,

2. die Punkte einer jeden Kante in den beiden zu den Flächen der Kante gehörigen Kollineationen dieselben Bilder haben,

3. die Abbildung des ganzen Heptaeders die Ebene einfach und lückenlos überdeckt.

Wir wollen zunächst einmal von der dritten Forderung ganz absehen und annehmen, es läge eine Abbildung des Heptaeders auf eine Ebene \(\varepsilon\) vor, welche die Bedingungen 1. und 2. erfüllt. Wir bezeichnen die Heptaederecken und -flächen wie früher. Jede Ecke nimmt an vier Kollineationen teil; aus 2. ergibt sich aber, daß alle vier Bilder zusammenfallen müssen. Wir bezeichnen auch hier wieder die Bilder wie die Ecken, denen sie entsprechen, bringen ferner auch in der Ebene \(\varepsilon\) die gegenüberliegenden Seiten der Vierecke \(Y_+Z_+Y_-Z_-\), \(Z_+X_+Z_-X_-\), \(X_+Y_+X_-Y_-\) durch Verlängerung zum Schnitt und führen für die Schnittpunkte die unter (3.) angegebene Bezeichnung ein. Wir denken uns ferner die kollinearen Abbildungen über die begrenzten Heptaederflächen hinaus fortgesetzt und auf die ganzen Ebenen ausgedehnt. Dann ist die Bedingung 2. auch auf den Verlängerungen der Kanten erfüllt. Fassen wir nun die Kollineationen der Vierecksebenen ins Auge, so ergibt sich, daß den in ihnen liegenden Punkten \(X_-^\infty X_+^\infty Y_-^\infty Y_+^\infty Z_-^\infty Z_+^\infty\) \NFolio{7}{292}die gleichbezeichneten Punkte von \(\varepsilon\) entsprechen. Aus 2. folgt aber, daß die Punkte \(X_-^\infty X_+^\infty Y_-^\infty Y_+^\infty Z_-^\infty Z_+^\infty\), wenn wir sie den Dreiecksebenen zurechnen, in den Kollineationen dieser dieselbe Abbildung erfahren. Nun liegen aber diese Punkte in den Dreiecksebenen \(\alpha,\beta,\gamma,\delta\) zu je dreien in einer Geraden \(X_-^\infty Y_+^\infty Z_+^\infty\), \(X_+^\infty Y_-^\infty Z_+^\infty\), \(X_+^\infty Y_+^\infty Z_-^\infty\), \(X_-^\infty Y_-^\infty Z_-^\infty\); dieselbe Lage müssen daher auch die so bezeichneten Punkte der Ebene \(\varepsilon\) haben.

Wir haben demnach jetzt in der Ebene \(\varepsilon\) weiter zu untersuchen, unter welchen Bedingungen die aus den Punkten \(X_-X_+Y_-Y_+Z_-Z_+\) abgeleiteten Punkte \(X_-^\infty X_+^\infty Y_-^\infty Y_+^\infty Z_-^\infty Z_+^\infty\) die angegebene Lage haben. Dies ist zunächst dann der Fall, wenn \(X_-X_+Y_-Y_+Z_-Z_+\) die Ecken eines vollständigen Vierseits sind, dann nämlich sind diese Punkte mit den Punkten \(X_-^\infty X_+^\infty Y_-^\infty Y_+^\infty Z_-^\infty Z_+^\infty\) identisch. Schließen wir diesen bereits behandelten Fall jetzt aus, so darf nicht jedes der vier Punktetripel
\[ X_-Y_+Z_+, \quad X_+Y_-Z_+, \quad X_+Y_+Z_-, \quad X_-Y_-Z_- \]
auf einer Geraden liegen. Nehmen wir an, daß die Punkte \(X_-Y_-Z_-\) nicht auf einer Geraden liegen, und betrachten wir die beiden Dreiecke
\[ X_-Y_-Z_- \quad\hbox{und}\quad X_+Y_+Z_+. \]
(Daß \(X_+,Y_+,Z_+\) nicht in einer Geraden liegen, folgt aus der kollinearen Abbildung des Heptaederdreiecks \(X_+Y_+Z_+\).) Hier liegen die Schnittpunkte homologer Seiten
\[ X_-^\infty=(Y_-Z_-,Y_+Z_+), \quad Y_-^\infty=(Z_-X_-,Z_+X_+), \quad Z_-^\infty=(X_-Y_-,X_+Y_+) \]
in einer Geraden. Die Punkte \(X_-^\infty,Y_-^\infty,Z_-^\infty\) sind von den Punkten \(X_-X_+Y_-Y_+Z_-Z_+\) verschieden. Denn es kann z. B., weil das Viereck \(X_+Y_+X_-Y_-\) wie das zu ihm kollineare des Heptaeders konvex sein muß, der Punkt \(Z_-^\infty\) mit keinem der Punkte \(X_+,Y_+,X_-,Y_-\), und weil \(Z_+\) nicht auf der Geraden \(X_+Y_+\), \(Z_-\) nicht auf der Geraden \(X_-Y_-\) liegt, auch nicht mit \(Z_+\) oder \(Z_-\) zusammenfallen. Die Punkte \(X_-^\infty,Y_-^\infty,Z_-^\infty\) sind auch wegen der kollinearen Beziehung, wie die gleichbenannten beim Heptaeder, von einander verschieden. Die sechs Geraden \(Y_+Z_+\), \(Z_+X_+\), \(X_+Y_+\), \(Y_-Z_-\), \(Z_-X_-\), \(X_-Y_-\) sind von einander verschieden; denn es kann z. B. keiner der beiden Punkte \(X_-,Y_-\) in die Gerade \(X_+Y_+\) fallen. Die sechs Geraden sind aber auch von der Geraden \(X_-^\infty Y_-^\infty Z_-^\infty\) verschieden. Denn wäre etwa \(X_+Y_+=X_-^\infty Y_-^\infty Z_-^\infty\), so müßte diese Gerade auch den auf \(Y_+X_-^\infty\) gelegenen Punkt \(Z_+\) enthalten, \NFolio{7}{293}während doch \(X_+,Y_+,Z_+\) nicht in einer Geraden liegen können. Unter diesen Umständen folgt aber für die beiden Dreiecke \(X_+Y_+Z_+\), \(X_-Y_-Z_-\) nach dem Desarguesschen Satze, daß die Verbindungslinien homologer Ecken \(X_-X_+\), \(Y_-Y_+\), \(Z_-Z_+\) durch einen Punkt \(O\) gehen müssen. Die Figur, zu welcher wir so gelangen, kann offenbar aufgefaßt werden als die Zentralprojektion eines räumlichen einseitigen Heptaeders auf die Ebene. Es ist nun ohne weiteres klar, daß die durch solche Projektion vermittelte Abbildung in der Tat die Bedingungen 1. und 2. erfüllt, es ist aber auch leicht zu sehen, daß sie die Bedingung 3. nicht befriedigt. Hat man nämlich ein ganz im Endlichen liegendes geschlossenes Polyeder, und schneidet man dasselbe durch eine Ebene, so erhält man als Schnitt geschlossene, endliche Streckenzüge, welche von einer durch keine Ecke gehenden Geraden in einer geraden Anzahl von Punkten geschnitten werden. Ein solches Polyeder wird also durch jede Gerade, die keine Kante schneidet, in einer geraden Anzahl von Punkten getroffen. Dasselbe gilt für jedes geschlossene Polyeder, welches zu einem ganz im Endlichen liegenden kollinear ist, und es kann daher die Projektion eines solchen Polyeders auf eine Ebene diese allenthalben --- abgesehen von einzelnen Geraden --- nur eine gerade Anzahl von Malen, also nicht einfach überdecken. Diese Schlußweise findet auf das einseitige Heptaeder Anwendung. --- Damit ist gezeigt, daß die eindeutige flächenweise kollineare Abbildung des einseitigen Heptaeders in die projektive Ebene nur die Gebietseinteilung eines vollständigen Vierseits ergeben kann.

\section*{5. Die Doppelfläche des einseitigen Heptaeders.}

\emph{Zu jeder einseitigen Fläche gehört eine bestimmte Doppelfläche.} Denkt man sich auf der einseitigen Fläche zunächst ein einfach zusammenhängendes Flächenstück abgegrenzt und auf die eine Seite desselben ein kongruentes Flächenstück aufgelegt, und setzt man diese Belegung sodann kontinuierlich fort, so wird dieselbe zuletzt eine zusammenhängende Fläche bilden, welche die ursprüngliche Fläche überall auf beiden Seiten bedeckt. Diese neue Fläche ist nun aber zweiseitig, da man bei ihr diejenige Seite, mit welcher sie auf der ursprünglichen Fläche aufliegt, von der andern unterscheiden kann. Im Falle eines einseitigen Polyeders wird die neue Fläche ebenfalls ein Polyeder, und zwar von der doppelten Anzahl von Ecken, Kanten und \NFolio{7}{294}Flächen sein. Dieses Polyeder hat nun noch die Eigentümlichkeit, daß seine Punkte paarweise zusammenfallen. Aber dieser Umstand ist irrelevant, wenn nur der Typus des Polyeders ins Auge gefaßt, d. h. zwischen isomorphen Polyedern nicht unterschieden wird; denn unter den vielen isomorphen Polyedern wird es im allgemeinen gewiß solche geben, welche jene Eigentümlichkeit nicht haben.

\begin{center} \Fig{7-1}\qquad \Fig{7-5} \end{center}

\emph{Jedem einseitigen Polyedertypus entspricht ein bestimmter zweiseitiger.} Im Falle des einseitigen Heptaeders muß sich die Doppelfläche aus sechs Vierecken und acht Dreiecken zusammensetzen, man erkennt in ihr leicht einen Typus, der durch ein sehr bekanntes halbreguläres Polyeder repräsentiert werden kann. Es ist das \emph{Kubooktaeder}, welches man etwa aus dem Würfel erhalten kann, indem man seine Ecken bis zu den Mitten der von ihnen ausgehenden Kanten durch Ebenen abschneidet. --- In den Figuren 1 und 5 sind Heptaeder und Kubooktaeder neben einander gestellt; von den Ecken des letzteren tragen je zwei gleiche Bezeichnung, dieselbe nämlich wie die ihnen isomorph zugeordnete des Heptaeders. Hiernach kann man sich durch Ablesen der Flächen davon überzeugen, daß in der Tat das Kubooktaeder zur Doppelfläche des Heptaeders isomorph ist. Es ist ferner das Heptaeder in seiner halbregulären Form und seine Kante gleich der des Kubooktaeders angenommen. Dadurch tritt noch die ganz besondere Eigentümlichkeit ein, daß die entsprechenden Flächen kongruent werden. \emph{Man kann daher das Kubooktaeder, indem man es längs gewisser Kanten aufschneidet, in bestimmter Weise zusammenfaltet und endlich wieder in denselben Punkten zusammenheftet, die vorher durch den Schnitt getrennt wurden, zu der Doppelfläche eines Heptaeders umgestalten, ohne dabei Gestalt oder Größe der Einzelflächen zu ändern.} Bei dieser Umformung werden je zwei Punkte des \NFolio{7}{295}Kubooktaeders, welche auf demselben durch seinen Mittelpunkt \(M\) gezogenen Durchmesser liegen, zu demselben Punkte des Heptaeders zusammengelegt. Es entsteht so eine zwei-eindeutige und flächenweise kongruente Abbildung von Kubooktaeder und Heptaeder. Die beiden Kubooktaederpunkte, welche einem Heptaederpunkte entsprechen, liefern nun wiederum ein und dasselbe Bild, wenn das Kubooktaeder aus seinem Mittelpunkte \(M\) auf eine Ebene \(\varepsilon\) projiziert wird. Aus beiden Abbildungen resultiert eine ein-eindeutige zwischen Heptaeder und Ebene \(\varepsilon\), welche, weil zusammengesetzt aus einer flächenweise kongruenten und einer flächenweise perspektiven, flächenweise kollinear sein muß. Ferner sieht man, daß die Kanten des Kubooktaeders sich zu vier regulären Sechsecken
\[ X_-Y_+Z_+X_-Y_+Z_+, \quad X_+Y_-Z_+X_+Y_-Z_+, \quad X_+Y_+Z_-X_+Y_+Z_-, \quad X_-Y_-Z_-X_-Y_-Z_- \]
anordnen, deren Ebenen durch \(M\) gehen, daß also die vorliegende Abbildung des Kubooktaeders auf die Ebene \(\varepsilon\) eine durch vier Gerade bewirkte Gebietseinteilung liefert. Hiermit ist die Möglichkeit der flächenweise kollinearen Abbildung einer solchen Gebietseinteilung auf das einseitige Heptaeder wiederum dargetan.

Der eben behandelte Fall ist nicht der einzige, in welchem ein konvexes Kubooktaeder --- so soll jetzt irgend ein mit dem sonst so genannten Polyeder isomorphes bezeichnet werden --- und die Doppelfläche eines einseitigen Heptaeders flächenweise kongruent sind. Stellen wir uns in den Figuren 1 und 5 statt der beiden kongruenten Würfel kongruente Parallelepipeda mit lauter gleichen Kanten, also rhombischen Flächen vor und verstehen wir nach wie vor unter \(X_-X_+Y_-Y_+Z_-Z_+\) in Fig. 1 die Flächen-, in Fig. 5 die Kantenmitten, so werden diese Figuren noch immer ein Heptaeder und ein Kubooktaeder mit kongruenten entsprechenden Flächen darstellen. Denn je zwei entsprechende Kanten sind gleich, nämlich halb so groß wie die zu ihnen parallele Flächendiagonale des Parallelepipeds, und die Vierecke sind Rechtecke. Geht man vom Heptaeder aus, so sieht man, daß die Doppelfläche eines beliebigen rechteckigen Heptaeders, welches also aus einem Oktaeder mit Mittelpunkt und gleich langen unter beliebigen Winkeln sich schneidenden Diagonalen entstanden ist, die Umwandlung in ein Kubooktaeder gestattet. Beschränkt man sich auf solche Kubooktaeder, deren Ecken Kantenmitten eines Parallelepipeds sind, so sind hiermit alle Fälle erledigt, in denen die in Rede stehende Umwandlung möglich ist. Denn, wenn wir auch nur ein gewöhnliches Parallelepipedon voraussetzen, die Betrachtung eines von den Mitten vierer Parallelkanten \NFolio{7}{296}gebildeten Parallelogramms --- und dieses ist zu zwei Parallelepipedflächen kongruent --- läßt erkennen, daß wir es mit einem Rhombus zu tun haben, da bei der Umformung zum Doppelheptaeder alle vier Seiten mit einander zur Deckung kommen. Heben wir aber jene Beschränkung auf, so gibt es noch andere Fälle.

Um die Frage ganz allgemein zu erledigen, bemerken wir zunächst, \emph{daß jedes konvexe Polyeder, welches der Doppelfläche eines einseitigen Polyeders flächenweise kongruent ist, notwendig einen Mittelpunkt besitzen muß.} Wenn wir nämlich die Doppelfläche in der Weise auf sich selbst abbilden, daß wir jedem Punkte den mit ihm zusammenfallenden zuordnen, so ist diese Abbildung eine flächenweise symmetrisch-kongruente. Daher ist auch das aus der Doppelfläche hervorgehende konvexe Polyeder zu sich selbst flächenweise symmetrisch-kongruent. Andererseits sind nach dem Cauchyschen Polyedersatz zwei isomorphe flächenweise kongruente bezw. symmetrisch-kongruente Polyeder auch als Ganzes kongruent bezw. symmetrisch-kongruent. Das von uns betrachtete konvexe Polyeder muß also durch eine symmetrische Operation in sich selbst übergeführt werden können. Diese symmetrische Operation vertauscht überdies die Polyederpunkte paarweise, ist also involutorisch. Nun gibt es aber nur zwei involutorische symmetrische Operationen: Spiegelung an einer Ebene und Spiegelung an einem Punkte (Inversion). Läge Spiegelung an einer Ebene vor, so müßte das Polyeder zu beiden Seiten der spiegelnden Ebene liegen, also von dieser geschnitten werden. Dann hätten wir aber auf dem Polyeder Punkte, die mit den ihnen entsprechenden zusammenfallen. Das wäre nur möglich, wenn das Polyeder sich selber schnitte, und dies ist durch die Konvexität ausgeschlossen. Es bleibt also nur Spiegelung an einem Punkte übrig, und dieser ist alsdann Mittelpunkt. --- Nehmen wir nun an, es liege ein konvexes Kubooktaeder vor, welches sich in die Doppelfläche eines Heptaeders umwandeln läßt, bezeichnen wir mit \(M\) seinen Mittelpunkt, und behalten wir im übrigen die frühere Bezeichnung bei, so enthält dasselbe zwei Vierecke \(\xi=Y_+Z_+Y_-Z_-\), zwei Vierecke \(\eta=Z_+X_+Z_-X_-\) und zwei Vierecke \(\zeta=X_+Y_+X_-Y_-\). Wir bezeichnen die Diagonalpunkte in diesen Vierecken bezw. durch \(O_\xi,O_\eta,O_\zeta\). Es sind dies im ganzen sechs Punkte, welche nach vollzogener Umwandlung in einen einzigen Punkt zusammenfallen. Da die Strecken \(X_+X_+\) und \(X_-X_-\) in \(M\) halbiert werden, so sind \(X_+X_-X_+X_-\) die Ecken eines Parallelogramms mit dem Mittelpunkt \(M\). Auf den Seiten dieses Parallelogramms liegen die \NFolio{7}{297}vier Punkte \(O_\eta O_\zeta O_\eta O_\zeta\), teilen wir in ihnen die Seiten, so erhalten wir acht Strecken, die zu je vier einander gleich sind. Es müssen nämlich die vier von den beiden Punkten \(X_+\) ausgehenden Strecken einander gleich sein, weil sie sämtlich beim Doppelheptaeder mit einander zur Deckung kommen; und aus demselben Grunde folgt die Gleichheit der vier von den beiden Punkten \(X_-\) ausgehenden Strecken. Hieraus ergibt sich, daß \(X_+X_-X_+X_-\) ein Rhombus, \(O_\eta O_\zeta O_\eta O_\zeta\) ein Rechteck ist; der Rhombus ist dem Rechteck umbeschrieben, seine Ecken liegen in den Winkelhalbierenden der Rechtecksdiagonalen. Dieselben Schlüsse gelten für die Vierecke \(Y_+Y_-Y_+Y_-\) und \(O_\zeta O_\xi O_\zeta O_\xi\), \(Z_+Z_-Z_+Z_-\) und \(O_\xi O_\eta O_\xi O_\eta\), woraus sich auch ergibt, daß die Punkte \(O_\xi,O_\eta,O_\zeta\) vom Mittelpunkt \(M\) gleichen Abstand haben müssen. Zu den bisher für das konvexe Kubooktaeder aus der Voraussetzung der Existenz eines flächenweise kongruenten Heptaeders abgeleiteten Bedingungen kommen nun noch solche, welche die Form von Ungleichungen haben und sich aus der Betrachtung der Winkel ergeben, welche in den Vierecken \(\xi,\eta,\zeta\) von den Diagonalen gebildet werden. Setzen wir
\[ \sphericalangle Y_+O_\xi Z_+=x,\qquad \sphericalangle Z_+O_\eta X_+=y,\qquad \sphericalangle X_+O_\zeta Y_+=z, \tag{5.} \]
so werden diese Winkel, wenn ein flächenweise kongruentes Heptaeder existiert, in diesem als die Seiten eines Dreikants auftreten; sie sind also den Ungleichungen unterworfen:
\[ \left\{ \begin{array}{l} x+y+z<2\pi\\ y+z>x\\ z+x>y\\ x+y>z. \end{array} \right.\tag{6.} \]

Wenn umgekehrt diese Ungleichungen und die vorher für das Kubooktaeder abgeleiteten Bedingungen erfüllt sind, so läßt es sich in die Doppelfläche eines Heptaeders verwandeln. Denn zunächst folgt aus dem Bestehen der Ungleichungen (6.), daß man ein Dreikant mit den Seiten \(x,y,z\) konstruieren kann. Trägt man sodann auf den Kanten desselben vom Scheitel \(O\) aus die in den Kubooktaedervierecken als Teile der Diagonalen auftretenden Stücke
\[ O_\eta X_+=O_\zeta X_+, \quad O_\zeta Y_+=O_\xi Y_+, \quad O_\xi Z_+=O_\eta Z_+, \]
auf den rückwärtigen Verlängerungen der Kanten die Strecken
\[ O_\eta X_-=O_\zeta X_-, \quad O_\zeta Y_-=O_\xi Y_-, \quad O_\xi Z_-=O_\eta Z_- \]
ab, und bezeichnet man die Endpunkte der Abtragungen \NFolio{7}{298}wiederum mit \(X_+,Y_+,Z_+,X_-,Y_-,Z_-\), so ergibt sich sofort, daß das aus diesen Punkten als Ecken konstruierte einseitige Heptaeder mit den durch (1.) bezeichneten Flächen dem Kubooktaeder flächenweise kongruent ist. --- Wir führen nun die Konstruktion eines Kubooktaeders der verlangten Art in folgender Weise aus. Um einen Punkt \(M\) beschreiben wir eine Kugel vom Radius \(r\) und ziehen drei nicht in einer Ebene gelegene Durchmesser \(O_\xi O_\xi,O_\eta O_\eta,O_\zeta O_\zeta\). Wir bezeichnen mit \(\xi',\eta',\zeta'\) die Ebenen der Rechtecke \(O_\eta O_\zeta O_\eta O_\zeta\), \(O_\zeta O_\xi O_\zeta O_\xi\), \(O_\xi O_\eta O_\xi O_\eta\) oder auch diese Rechtecke selbst, mit \(x_+,x_-;y_+,y_-;z_+,z_-\) die Halbierungslinien der Winkel, welche die in \(\xi',\eta',\zeta'\) liegenden Durchmesser mit einander bilden. Diese sechs Geraden liegen bekanntlich zu je dreien in vier Ebenen; bei der Wahl ihrer Bezeichnung ist darauf zu achten, daß das Tripel \(x_-y_-z_-\) in einer Ebene liegt, dann gilt dasselbe auch für die Tripel \(x_-y_+z_+\), \(x_+y_-z_+\), \(x_+y_+z_-\). Die bisher konstruierte Figur wollen wir als fest betrachten, nunmehr aber den festen Rechtecken \(\xi',\eta',\zeta'\) bewegliche Rhomben \(X_+X_-X_+X_-\), \(Y_+Y_-Y_+Y_-\), \(Z_+Z_-Z_+Z_-\) umbeschreiben, deren Ecken \(X_+,X_-,Y_+,Y_-,Z_+,Z_-\) bezw. auf den Geraden \(x_+,x_-,y_+,y_-,z_+,z_-\) gleiten. Als Anfangslage eines solchen Rhombus sei diejenige bezeichnet, bei welcher seine Seiten den Diagonalen des einbeschriebenen Rechtecks parallel also auch gleich \(2r\) sind und durch die Ecken des Rechtecks halbiert werden. Halten wir die drei Rhomben in irgend einer ihrer Lagen fest, so bilden ihre Ecken die Ecken eines Kubooktaeders, dessen Flächen durch (1.) angegeben werden, und damit dasselbe in die Doppelfläche eines Heptaeders verwandelt werden könne, ist nur noch notwendig, daß die unter (5.) definierten Winkel den Ungleichungen (6.) genügen. Nehmen wir nun aber zunächst die Rhomben alle drei in ihrer Anfangslage an, so erkennt man sofort, daß das Kubooktaeder jene besondere Form hat, welche sich aus einem Parallelepipedon mit gleichen Kanten durch Abschneiden der Ecken bis zu den Kantenmitten ableiten läßt, man sieht auch sogleich, daß es dem aus den sechs Punkten \(O_\xi,O_\xi,O_\eta,O_\eta,O_\zeta,O_\zeta\) als Ecken gebildeten einseitigen Heptaeder flächenweise kongruent ist. Bei der Anfangslage der Rhomben ist also das Kubooktaeder sicher konvex und es bestehen die Ungleichungen (6.). Läßt man jetzt die drei Rhomben sich (unabhängig von einander) bewegen, so werden sicherlich, so lange die Abweichungen von der Anfangslage unterhalb gewisser Grenzen bleiben, sowohl die Konvexität des Kubooktaeders als auch die Ungleichungen (6.) fortbestehen. So lange aber diese Ungleichungen bestehen, \NFolio{7}{299}kann auch das Kubooktaeder in die Doppelfläche eines einseitigen Heptaeders verwandelt werden. Das allgemeinste Kubooktaeder der verlangten Art ist also von \(7\) Konstanten abhängig. --- Unter den verschiedenen Lagen, welche die beweglichen Rhomben annehmen können, ist außer der Anfangslage noch diejenige bemerkenswert, bei welcher die Seiten der Rhomben auf den Diagonalen der Rechtecke senkrecht stehen und daher die Vierecksflächen des Kubooktaeders von der Kugel vom Radius \(r\) berührt werden. Es werden alsdann die Winkel \(x,y,z\) gleich den Winkeln zwischen den Flächen der aus den Kanten \(MO_\xi,MO_\eta,MO_\zeta\) gebildeten Ecke, und die Ungleichungen (6.) werden also Ungleichungen zwischen diesen Winkeln. Es läßt sich ferner unschwer nachweisen, daß in dem hier betrachteten Falle diese Ungleichungen gleichzeitig die Bedingungen für die Konvexität des Kubooktaeders darstellen.

\section*{6. Beziehungen zur elliptischen Geometrie.}

Im Vorhergehenden haben wir zwei ein-eindeutige Beziehungen betrachtet: eine solche zwischen dem Kubooktaeder und der Doppelfläche des einseitigen Heptaeders, welche flächenweise kongruent ist, und eine Beziehung zwischen dem einfachen Heptaeder und der durch ein vollständiges Vierseit eingeteilten Ebene. Die letztere ist flächenweise kollinear; es liegt die Frage nahe, ob nicht in besonderen Fällen die Kollineationen zu Kongruenzen werden können. Es kann dies in der Tat eintreten und zwar sowohl bei gewöhnlicher als auch bei elliptischer Maßbestimmung. Der letztere Fall ist besonders interessant und steht in enger Beziehung zu unseren letzten Untersuchungen. Wir wollen dies für einen besonderen Fall näher ausführen. Zunächst bemerken wir, daß die Betrachtungen des vorigen Paragraphen in der Hauptsache unverändert bleiben, wenn wir ihnen statt der gewöhnlichen eine elliptische oder hyperbolische Maßbestimmung zugrunde legen. Insbesondere gilt in allen drei Fällen: 1. Zieht man durch einen Punkt \(O\) drei Gerade unter rechten Winkeln, und beschreibt man um \(O\) eine Kugel vom Radius \(r\), so schneidet diese die Geraden in \(6\) Punkten, welche die Ecken eines aus regulären Dreiecken und Vierecken zusammengesetzten einseitigen Heptaeders bilden. 2. Zieht man durch einen Punkt \(M\) drei Gerade unter rechten Winkeln, ferner diejenigen sechs Geraden, welche die von den drei ersten gebildeten Winkel halbieren, so werden diese Winkelhalbierenden von einer um \(M\) mit \NFolio{7}{300}dem Radius \(\rho\) beschriebenen Kugel in \(12\) Punkten geschnitten, welche die Ecken eines aus regulären Dreiecken und Vierecken zusammengesetzten konvexen Kubooktaeders bilden. Von den \(24\) Kanten des Kubooktaeders werden vier reguläre Sechsecke gebildet, deren Ebenen durch \(M\) gehen. 3. Hat man sich für die Größe des Radius \(\rho\) entschieden, so kann man den Radius \(r\) so wählen, daß das Kubooktaeder und die Doppelfläche des Heptaeders flächenweise kongruent werden. --- Nehmen wir nun elliptische Maßbestimmung an, und bezeichnen wir mit \(\pi\) die Länge der ganzen Geraden. Lassen wir alsdann den Radius \(\rho\) wachsen und mit ihm zugleich den Radius \(r\) in der Weise, daß die zugehörigen Polyeder --- Kubooktaeder und Doppelheptaeder --- stets flächenweise kongruent bleiben. In dem Augenblick, wo \(\rho\) die Länge \(\frac{\pi}{2}\) erreicht, stößt jeder Punkt der Kugel vom Radius \(\rho\) mit dem entgegengesetzten Punkte zusammen, die Kugel degeneriert in eine Doppelebene. In dieselbe Doppelebene degeneriert auch das Kubooktaeder, indem die vier regulären Sechsecke in Doppelgerade übergehen. Zwei zusammenfallenden Punkten des Doppelheptaeders entsprechen wieder zwei zusammenfallende Punkte der Doppelebene, sodaß wir nun auch eine ein-eindeutige Beziehung zwischen dem einfachen Heptaeder und der einfachen Ebene erhalten, welche flächenweise kongruent ist. Der Radius \(r\) der dem Heptaeder umbeschriebenen Kugel ist gleich der halben Diagonale in den Quadraten also, wie leicht zu sehen, gleich \(\frac{\pi}{4}\).

Wird jetzt das Heptaeder, wie in § 1, längs des Kantenzuges \(X_+Y_-Z_+X_-Y_+Z_-X_+\) aufgeschnitten und in eine Ebene ausgebreitet, so werden sich die Schnittstellen wieder zusammenfügen, aus der Gesamtfläche wird eine Ebene. Wir wollen fernerhin dieses Heptaeder und alle, welche diese Eigenschaft mit ihm gemein haben, als „\emph{abwickelbar}“ bezeichnen. Es ist jedoch wohl zu beachten, daß eine kontinuierliche Überführung eines Heptaeders in eine Ebene ohne Zerschneidung niemals möglich ist, auch wenn während der Bewegung Änderungen der Längen zulässig sind. Dies beruht darauf, daß schon unter den geschlossenen Linien des projektiven Raumes zwei wesentlich verschiedene Arten existieren: die Linien der ersteren Art (paare Züge) werden von jeder Ebene und überhaupt von jeder geschlossenen Fläche in einer geraden Anzahl von Punkten geschnitten, die Linien der zweiten Art (unpaare Züge) von jeder Ebene in einer ungeraden Anzahl von Punkten. Nur Linien derselben Art lassen sich kontinuierlich (ohne Zerschneiden) \NFolio{7}{301}in einander überführen, und ebenso vermag eine Kollineation die Art einer Linie nicht zu ändern. Entsprechend hat man Flächen erster Art, welche nur geschlossene Linien der ersten Art, und Flächen zweiter Art, welche auch geschlossene Linien der zweiten Art enthalten, zu unterscheiden. Jede bei einer gewöhnlichen Maßbestimmung ganz im Endlichen liegende geschlossene Linie oder Fläche, daher auch jede zu einer solchen Linie oder Fläche kollineare ist von der ersten Art. Zwischen Heptaeder und Ebene besteht also der rein topologische Unterschied, daß das Heptaeder eine Fläche der ersten, die Ebene eine solche der zweiten Art ist.

Die Aufgabe, mit der wir uns hier beschäftigen wollen, ist die \emph{Bestimmung aller abwickelbaren einseitigen Heptaeder bezw. aller Gebietseinteilungen einer Ebene, welche durch Abwickelung eines Heptaeders entstehen können}. Nach den Ausführungen in § 4 und in Anbetracht des Umstandes, daß Kongruenz nur ein spezieller Fall der Kollineation ist, ist klar, daß nur solche Gebietseinteilungen in Frage kommen können, welche durch ein vollständiges Vierseit hervorgebracht werden.

Wir behandeln die Aufgabe zunächst für die gewöhnliche Geometrie, behalten die früheren Bezeichnungen bei und nehmen an, es läge ein Heptaeder und eine ihm flächenweise kongruente Einteilung einer Ebene \(\varepsilon\) vor. Den in den Flächen \(\xi,\eta,\zeta\) von \(\varepsilon\) liegenden Diagonalpunkten \(O_\xi,O_\eta,O_\zeta\) entsprechen auf dem Heptaeder drei in einen Punkt \(O\) zusammenfallende Punkte. Wegen der Kongruenz der Abbildung müssen, je nachdem \(O\) ein endlicher oder unendlich ferner Punkt ist, die Punkte \(O_\xi,O_\eta,O_\zeta\) entweder alle drei im Endlichen liegen oder alle drei unendlich fern sein. Letzteres ist aber ausgeschlossen, da \(O_\xi,O_\eta,O_\zeta\) nicht in einer Geraden liegen können, und es sind also \(O_\xi,O_\eta,O_\zeta\) endliche Punkte. Auf den Seiten des Diagonaldreiecks \(O_\xi O_\eta O_\zeta\) liegen die Eckenpaare \(X_+,X_-;Y_+,Y_-;Z_+,Z_-\) des Vierseits so, daß sie durch die Ecken des Dreiecks harmonisch getrennt werden. Nehmen wir an, daß die auf den endlichen Seiten von \(O_\xi O_\eta O_\zeta\) liegenden Vierseitsecken \(X_+,Y_+,Z_+\) seien. Dann müssen die Gleichungen bestehen
\[ O_\eta X_+=O_\zeta X_+, \qquad O_\zeta Y_+=O_\xi Y_+, \qquad O_\xi Z_+=O_\eta Z_+, \]
weil diese in \(\varepsilon\) liegenden Streckenpaare bezw. gleich den Strecken \(OX_+,OY_+,OZ_+\) der Heptaederfigur sein müssen. Es sind daher in \(\varepsilon\) die Punkte \(X_+,Y_+,Z_+\) Seitenmitten des Dreiecks \(O_\xi O_\eta O_\zeta\), woraus weiter folgt, daß \(X_-,Y_-,Z_-\) ins Unendliche fallen.

\NFolio{7}{302}Wir können dieses Resultat auch auf Grund einer allgemeinen Überlegung herleiten. Nehmen wir an, es läge irgend eine polygonale Einteilung der Ebene \(\varepsilon\) vor, und es existiere ein Polyeder der ersten Art (welches also nur paare Züge enthält), welches der Einteilung von \(\varepsilon\) flächenweise kongruent ist, dann ist leicht zu sehen, daß die unendlich ferne Gerade von \(\varepsilon\) vollständig aus Kanten der polygonalen Einteilung zusammengesetzt sein muß. Andernfalls nämlich könnte man eine Gerade \(g\) in \(\varepsilon\) ziehen, deren unendlich ferner Punkt auf keiner Einteilungskante läge. Diese Gerade würde durch die Einteilung von \(\varepsilon\) in eine Anzahl von Strecken eingeteilt werden, und es würde ihr auf dem Polyeder ein geschlossener aus ebensovielen Strecken sich zusammensetzender Zug entsprechen. Dieser Zug würde wie \(g\) einen einzigen unendlich fernen Punkt enthalten, und dieser würde keine Ecke sein, sondern im Innern einer Strecke liegen. Der geschlossene Zug wäre, weil er die unendlich ferne Ebene in einem Punkte schneidet, ein unpaarer, entgegen der über das Polyeder gemachten Voraussetzung. Diese Betrachtung, welche sich leicht nach verschiedenen Richtungen verallgemeinern läßt, zeigt auf unseren Fall angewandt, sofort, daß eine der Geraden des Vierseits die unendlich ferne sein muß, woraus dann wieder folgt, daß die von den drei andern gebildeten Ecken die Seitenmitten des Diagonaldreiecks \(O_\xi O_\eta O_\zeta\) sein müssen.

Vergleichen wir weiter die ebene Figur mit dem Heptaeder, so sehen wir, daß die Winkel des endlichen Dreiecks \(O_\xi O_\eta O_\zeta\) in \(\varepsilon\) in der Heptaederfigur als Seiten eines Dreikants erscheinen. Sie sind daher der Bedingung unterworfen, daß die Summe zweier von ihnen größer als der dritte ist, mit andern Worten, sie müssen spitz sein. Da diese Winkel mit denen des Dreiecks \(X_+Y_+Z_+\) übereinstimmen, so haben wir den Satz:

\emph{Damit bei gewöhnlicher Maßbestimmung eine Vierseitseinteilung die Abwickelung eines Heptaeders darstellen könne, muß notwendig eine Gerade des Vierseits die unendlich ferne und das von den drei andern gebildete endliche Dreieck spitzwinklig sein.}

Aber diese Bedingungen sind auch hinreichend. Denn sind sie erfüllt, so kann man zunächst eine dreiseitige Ecke konstruieren, welche die Winkel des Dreiecks \(X_+Y_+Z_+\) zu Seiten hat. Macht man alsdann die Kanten der Ecke entsprechend gleich den Dreiecksseiten, bezeichnet mit \(X_+,Y_+,Z_+\) ihre Endpunkte, verlängert sie rückwärts über den Scheitel \(O\) ins Unendliche und bezeichnet mit \(X_-,Y_-,Z_-\) ihre unendlich fernen Punkte, so ist sofort zu sehen, daß die Flächen des aus den letztgenannten Punkten als Ecken \NFolio{7}{303}konstruierten Heptaeders den gleichbezeichneten der Vierseitseinteilung kongruent sind.

Ganz ähnlich gestaltet sich die Untersuchung, wenn wir statt der gewöhnlichen Maßbestimmung eine elliptische zugrunde legen. Nehmen wir alsdann wieder an, es läge die ebene Abwickelung eines Heptaeders vor. Dann müssen zwischen den in dieser auftretenden Strecken, wie die Vergleichung beider Figuren lehrt, die Gleichungen bestehen:
\[ \left\{ \begin{array}{lll} O_\eta X_+=O_\zeta X_+, & O_\zeta Y_+=O_\xi Y_+, & O_\xi Z_+=O_\eta Z_+,\\ O_\eta X_-=O_\zeta X_-, & O_\zeta Y_-=O_\xi Y_-, & O_\xi Z_-=O_\eta Z_-. \end{array} \right.\tag{7.} \]

Ferner müssen die durch (5.) angegebenen Winkel \(x,y,z\), da sie beim Heptaeder als Seiten eines Dreikants auftreten, den Ungleichungen (6.) genügen. Sind andererseits diese Bedingungen erfüllt, so kann man zunächst ein Dreikant mit den Seiten \(x,y,z\) konstruieren. Wenn man sodann auf dessen Kanten und ihren rückwärtigen Verlängerungen die unter (7.) bezeichneten Strecken entsprechend abträgt, so gelangt man zu den Ecken eines mit der Vierseitseinteilung flächenweise kongruenten Heptaeders.

Den Bedingungen (6.) können wir eine mehr symmetrische Form geben, indem wir die Nebenwinkel \(x',y',z'\) von \(x,y,z\) einführen. Sie lauten alsdann:
\[ \left\{ \begin{array}{l} x+y+z<2\pi\\ x+y'+z'<2\pi\\ x'+y+z'<2\pi\\ x'+y'+z<2\pi \end{array} \right.\tag{\ensuremath{6^{\mathrm a}.}} \]
und besagen, daß in jedem der vier Dreiecke, in welche die Ebene durch die drei Geraden \(O_\eta O_\zeta\), \(O_\zeta O_\xi\), \(O_\xi O_\eta\) eingeteilt wird, die Winkelsumme \(<2\pi\), also der sphärische Exzeß \(<\pi\) sein muß. Da nun der Inhalt der ganzen Ebene \(=2\pi\), der Inhalt eines Dreiecks gleich seinem sphärischen Exzeß ist, so besagen jene Bedingungen, daß ein jedes der vier Dreiecke inhaltlich kleiner als die halbe Ebene sein muß. Werden also \(O_\xi,O_\eta,O_\zeta\) nur diesen Ungleichungen gemäß, sonst willkürlich gewählt, so bilden die Seitenmitten der zugehörigen vier Dreiecke die Ecken eines vollständigen Vierseits, welches die Abwickelungsfigur eines Heptaeders darstellt; und man hat so ein Vierseit der verlangten Art in allgemeinster Weise konstruiert. Nimmt man insbesondere die Ecken \(O_\xi,O_\eta,O_\zeta\) in den Abständen \(\frac{\pi}{2}\) von einander an, \NFolio{7}{304}so werden die zugehörigen Dreiecke regulär und kongruent, ihre Winkel rechte, das aus ihren Seitenmitten als Ecken konstruierte vollständige Vierseit gibt eine Einteilung in reguläre Dreiecke und Vierecke. Wir haben also den besonderen Fall, den wir im Anfange dieses Paragraphen als Grenzfall aus einem Kubooktaeder hergeleitet haben. Es ist aber leicht zu sehen, daß man auch die allgemeine Lösung der hier behandelten Aufgabe in der gleichen Weise als Grenzfall eines mit der Doppelfläche eines Heptaeders flächenweise kongruenten Kubooktaeders herleiten kann, am einfachsten, indem man von denjenigen Kubooktaedern ausgeht, die ganz am Ende von § 5 erwähnt wurden.

Wir wollen noch eine andere Lösung unserer Aufgabe mitteilen, bei welcher die für die Konstruktion lästigen Nebenbedingungen vermieden werden. In § 4 wurde gezeigt, daß es nur auf eine Art möglich ist, das einseitige Heptaeder auf die Vierseitseinteilung einer Ebene \(\varepsilon\) flächenweise kollinear abzubilden, und daß, wenn die \(7\) Kollineationen über die begrenzten Flächen hinaus in die unbegrenzten Ebenen fortgesetzt werden, die \(7\) unter (4.) angegebenen Vierseite in das Vierseit in \(\varepsilon\) übergehen. Hier haben wir es nun mit dem Fall zu tun, wo diese Kollineationen, so weit sie sich auf die begrenzten Heptaederflächen beziehen, Kongruenzen sind. Dann sind sie es aber auch in ihrem ganzen Umfange, und wir haben den Satz:

Wenn das einseitige Heptaeder abwickelbar ist, so sind die unter (4.) angegebenen Vierseite, welche die negativen Oktaederebenen \(\alpha',\beta',\gamma',\delta'\) aus den Heptaederebenen ausschneiden, dem bei der Abwickelung sich ergebenden Vierseite kongruent.

Aus der Kongruenz folgt die Gleichheit derjenigen in den Vierseiten auftretenden Kanten, welche nach Unterdrückung des Index \(\infty\) gleiche Bezeichnung tragen, also
\[ Y_+Z_+=Y_+^\infty Z_+=Y_+Z_+^\infty=Y_+^\infty Z_+^\infty,\quad\hbox{usw.}, \]
hieraus wieder ergibt sich, daß auch das auf \(\varepsilon^\infty\) durch \(\alpha',\beta',\gamma',\delta'\) ausgeschnittene Vierseit
\[ X_-^\infty Y_+^\infty Z_+^\infty, X_+^\infty Y_-^\infty Z_+^\infty, X_+^\infty Y_+^\infty Z_-^\infty, X_-^\infty Y_-^\infty Z_-^\infty \]
den übrigen genannten kongruent ist. --- Betrachten wir nun die in den Ebenen \(\alpha',\beta',\gamma',\delta'\) liegenden vollständigen Vierseite
\[ \renewcommand{\arraystretch}{1.2} \left\{ \begin{array}{lllll} (\alpha')&X_-^\infty Y_+Z_+,&X_-Y_+^\infty Z_+,&X_-Y_+Z_+^\infty,&X_-^\infty Y_+^\infty Z_+^\infty;\\ (\beta')&X_+^\infty Y_-Z_+,&X_+Y_-^\infty Z_+,&X_+Y_-Z_+^\infty,&X_+^\infty Y_-^\infty Z_+^\infty;\\ (\gamma')&X_+^\infty Y_+Z_-,&X_+Y_+^\infty Z_-,&X_+Y_+Z_-^\infty,&X_+^\infty Y_+^\infty Z_-^\infty;\\ (\delta')&X_-^\infty Y_-Z_-,&X_-Y_-^\infty Z_-,&X_-Y_-Z_-^\infty,&X_-^\infty Y_-^\infty Z_-^\infty. \end{array}\right.\tag{8.} \]
\NFolio{7}{305}Die in diesen vorkommenden Diagonalen
\[ X_-X_-^\infty, X_+X_+^\infty, Y_-Y_-^\infty, Y_+Y_+^\infty, Z_-Z_-^\infty, Z_+Z_+^\infty \]
sind identisch mit den Schnittgeraden
\[ (\alpha',\delta'),\quad(\beta',\gamma'),\quad(\beta',\delta'),\quad(\gamma',\alpha'),\quad(\gamma',\delta'),\quad(\alpha',\beta'), \]
die Diagonalpunkte sind daher die Ecken des Tetraeders \(\alpha'\beta'\gamma'\delta'\), und es werden also die Punktepaare \(X_-X_-^\infty\), \(X_+X_+^\infty\), \(Y_-Y_-^\infty\), \(Y_+Y_+^\infty\), \(Z_-Z_-^\infty\), \(Z_+Z_+^\infty\) durch die Ecken des Tetraeders harmonisch getrennt. Dies gilt für jedes Heptaeder. In dem jetzt betrachteten Falle zeigt es sich aber, daß in jedem der bei den Vierseiten (8.) auftretenden einfachen Vierecke z. B. \(X_+^\infty Y_-X_+Y_-^\infty\) je zwei gegenüberliegende Seiten gleich sind, woraus mittels Dreieckskongruenzen folgt, daß die Diagonalen einander halbieren. Der Schnittpunkt ist aber, wie wir sahen, eine Ecke des Tetraeders \(\alpha'\beta'\gamma'\delta'\). Betrachten wir daher eine der Diagonalen z. B. \(X_+X_+^\infty\), so sehen wir, daß die beiden auf ihr gelegenen Tetraederecken die Mittelpunkte der beiden Verbindungsstrecken von \(X_+\) mit \(X_+^\infty\) sind. Die beiden Verbindungsstrecken der betrachteten Tetraederecken sind mithin einander gleich, also gleich der Hälfte der ganzen Geraden d. i. \(=\frac{\pi}{2}\). Da dies für jedes Eckenpaar des Tetraeders \(\alpha'\beta'\gamma'\delta'\) gelten muß, haben wir den Satz:

\emph{Soll das einseitige Heptaeder abwickelbar sein, so müssen die Ecken des zugehörigen Tetraeders der negativen Oktaederflächen \(\alpha',\beta',\gamma',\delta'\) die Abstände \(\frac{\pi}{2}\) von einander haben.}

Wir wollen zeigen, daß diese Bedingung auch hinreichend ist, daß also die Abwickelbarkeit des Heptaeders lediglich von der Beschaffenheit des Tetraeders \(\alpha'\beta'\gamma'\delta'\) abhängt. Um dies in übersichtlicher Weise darzutun, gehen wir von der Konstruktion eines beliebigen einseitigen Heptaeders aus. Wir können dieselbe leisten, indem wir die mit dem Heptaeder verbundenen Ebenen \(\alpha',\beta',\gamma',\delta',\varepsilon^\infty\) als Ebenen in allgemeiner Lage, sonst willkürlich annehmen. Als Schnitte der Ebene \(\varepsilon^\infty\) mit den Kanten \((\alpha',\delta')\), \((\beta',\gamma')\), \((\beta',\delta')\), \((\gamma',\alpha')\), \((\gamma',\delta')\), \((\alpha',\beta')\) des Tetraeders \(\alpha'\beta'\gamma'\delta'\) erhalten wir sodann die Punkte \(X_-^\infty,X_+^\infty,Y_-^\infty,Y_+^\infty,Z_-^\infty,Z_+^\infty\) und endlich die Ecken \(X_-,X_+,Y_-,Y_+,Z_-,Z_+\) des Heptaeders als diejenigen Punkte derselben Kanten, welche von den erstgenannten Punkten durch die Tetraederecken harmonisch getrennt \NFolio{7}{306}werden. --- Es wird ferner der Raum durch die vier Ebenen \(\alpha',\beta',\gamma',\delta'\) in \(8\) Gebiete, begrenzte Tetraeder, eingeteilt, und jede fünfte Ebene von allgemeiner Lage dringt, wie die auf ihr ausgeschnittene Vierseitseinteilung zeigt, in \(7\) dieser Gebiete ein, in das achte nicht. So auch die Ebene \(\varepsilon^\infty\), und man erkennt leicht z. B. an dem speziellen Fall in § 1, wo \(\varepsilon^\infty\) die unendlich ferne Ebene ist und das Heptaeder innerhalb des endlichen Tetraeders \(\alpha'\beta'\gamma'\delta'\) liegt, daß in jedem Falle das Heptaeder in demjenigen von den \(8\) Gebieten vollständig enthalten ist, in welches die Ebene \(\varepsilon^\infty\) nicht eindringt.

Wenn nun die Abstände der Ecken von \(\alpha'\beta'\gamma'\delta'\) gleich \(\frac{\pi}{2}\) sind, so sind die \(8\) in Rede stehenden Tetraeder regulär und unter einander kongruent, die in ihren Flächen auftretenden Winkel sämtlich rechte, die Schnittgerade zweier der Ebenen \(\alpha',\beta',\gamma',\delta'\) steht senkrecht auf den beiden andern, und zwei auf ihr gelegene Punkte sind dann durch die auf ihr liegenden Ecken harmonisch getrennt, wenn diese die Mitten der Verbindungsstrecken jener Punkte sind. Zwei solche Punkte sind daher Spiegelbilder zu einander bezüglich jeder der beiden Tetraederebenen, welche nicht durch sie hindurchgehen, während bezüglich der beiden andern jeder natürlich sein eigenes Spiegelbild ist. Wenden wir dies auf die Punktepaare \(X_-X_-^\infty\), \(X_+X_+^\infty\), \(Y_-Y_-^\infty\), \(Y_+Y_+^\infty\), \(Z_-Z_-^\infty\), \(Z_+Z_+^\infty\) an, so erkennen wir, daß die in \(\alpha,\beta,\gamma,\delta,\xi,\eta,\zeta,\varepsilon^\infty\) enthaltenen, durch \(\alpha',\beta',\gamma',\delta'\) ausgeschnittenen Vierseite durch Spiegelung an diesen vier Ebenen nur unter einander vertauscht werden, und zwar ist jede der vier Ebenen \(\alpha,\beta,\gamma,\delta\) das Spiegelbild jeder der vier Ebenen \(\xi,\eta,\zeta,\varepsilon^\infty\) bezüglich einer der vier Ebenen \(\alpha',\beta',\gamma',\delta'\). Aus alledem folgt, daß die \(8\) Vierseite einander kongruent sind und ebenso also diejenigen einfachen Vierecke und Dreiecke, welche nach Unterdrückung des Index \(\infty\) gleiche Bezeichnung haben. Mithin ist auch das Heptaeder mit den Flächen (1.) zu der Einteilung von \(\varepsilon^\infty\) flächenweise kongruent.

Hiernach gelangen wir zu der folgenden allgemeinen Konstruktion: Man nehme vier Punkte \(A',B',C',D'\) in den Abständen \(\frac{\pi}{2}\) von einander an und eine Ebene \(\varepsilon'\), welche durch keinen von ihnen hindurchgeht, sonst aber ganz beliebig ist. Durch die Ebenen \(\alpha'=B'C'D'\), \(\beta'=C'D'A'\), \(\gamma'=D'A'B'\), \(\delta'=A'B'C'\) wird der Raum in \(8\) Tetraeder eingeteilt, in deren eines --- es heiße \(T\) --- die Ebene \(\varepsilon'\) nicht eintritt. Durch wiederholte Spiegelung von \(\varepsilon'\) an den Ebenen \(\alpha',\beta',\gamma',\delta'\) entstehen \(7\) weitere Ebenen; die in \(T\) gelegenen Teile derselben bilden ein einseitiges abwickelbares Heptaeder, für welches \NFolio{7}{307}\(\varepsilon^\infty=\varepsilon'\) wird, und die Abwickelung ergibt die Vierseitseinteilung, welche sowohl in \(\varepsilon'\) als auch in den Heptaederebenen auftritt.

Natürlich erhalten wir in jedem der \(8\) von \(\alpha',\beta',\gamma',\delta'\) gebildeten Tetraeder durch Zusammenfassen der darin enthaltenen Teile der Ebene \(\varepsilon\) und ihrer Spiegelbilder ein abwickelbares Heptaeder; alle diese Heptaeder gehen durch die Spiegelungen in einander über und die zugehörigen Ebenen \(\varepsilon^\infty\) sind die \(8\) Ebenen, aus deren Teilen sie sich zusammensetzen.

Allgemein gehen durch Spiegelungen eines beliebigen Punktes an den Ebenen \(\alpha',\beta',\gamma',\delta'\) insgesamt \(8\) Punkte hervor, welche sich auf die \(8\) von diesen gebildeten Tetraeder verteilen. Bezeichnen wir wieder mit \(T\) eines dieser Tetraeder und bilden wir den ganzen Raum acht-eindeutig auf \(T\) ab, indem wir jedem Punkte denjenigen seiner Spiegelpunkte zuordnen, welcher in \(T\) liegt, so wird eine Gerade, da sie durch die Schnittpunkte mit \(\alpha',\beta',\gamma',\delta'\) in vier Abschnitte zerfällt, in \(T\) einen aus vier Strecken bestehenden geschlossenen Zug als Bild liefern. Es ist klar, daß dieser Zug den Weg eines Lichtstrahls bezeichnet, der sich innerhalb \(T\) bewegt und an den Grenzflächen von \(T\) reflektiert wird. Lassen wir von einem Punkte innerhalb \(T\) ein ebenes Lichtstrahlenbüschel ausgehen, so werden die Strahlen in ihrem gesamten Verlauf eine Fläche erfüllen, welche als Abbildung einer Ebene des Raumes ein einseitiges abwickelbares Heptaeder darstellt. Haben wir ferner im Raume irgend eine zusammenhängende Fläche \(F\), so ist ihr Bild \(\Phi\) in \(T\) ebenfalls zusammenhängend, die einzelnen Teile von \(\Phi\) sind zu den entsprechenden von \(F\) kongruent bezw. symmetrisch. Auf der Fläche \(\Phi\) sind, wie überhaupt in \(T\), nur paare Linienzüge möglich.

Alle diese Betrachtungen sind mit ganz geringfügigen Modifikationen auch auf den Fall der gewöhnlichen Maßbestimmung anwendbar. Insbesondere ergibt sich auch hier, daß die Abwickelbarkeit des Heptaeders nur von den zugehörigen negativen Oktaederebenen abhängt. Von diesen müssen drei auf einander senkrecht stehen, die vierte muß ins Unendliche fallen. Nimmt man also drei zu einander senkrechte Ebenen \(\alpha',\beta',\gamma'\) an, ferner eine Ebene \(\varepsilon'\), welche weder durch den Schnittpunkt von \(\alpha',\beta',\gamma'\) geht, noch zu einer der Schnittgeraden parallel ist, und faßt man alle diejenigen Teile von \(\varepsilon'\) und den aus \(\varepsilon'\) durch (wiederholte) Spiegelungen an \(\alpha',\beta',\gamma'\) hervorgehenden Ebenen, welche in einen und denselben Oktanten fallen, zusammen, so hat man damit auf allgemeinste Weise ein abwickelbares einseitiges Heptaeder konstruiert.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{8}{1906}{\texorpdfstring{Über die Eulerschen Polyederrelationen}{Über die Eulerschen Polyederrelationen}}
\PaperTitle{Über die Eulerschen Polyederrelationen.}\SourceLine{Archiv der Mathematik und Physik (3) 11 (1906), 86--88}

\begin{center} \NFolio{8}{86}Von Ernst Steinitz in Berlin. \end{center}

Zwischen den Anzahlen \(e, f\) und \(k\) der Ecken, Flächen und Kanten eines konvexen Polyeders bestehen neben der Gleichung
\begin{equation} e+f=k+2 \end{equation}
noch die für jedes Polyeder geltenden Ungleichungen
\begin{equation} e\leq \frac{2}{3}k,\qquad f\leq \frac{2}{3}k, \end{equation}
welche, wie jene Gleichung, von Euler gefunden wurden. Euler hat aus den angegebenen Relationen einige einfache Schlüsse gezogen, z. B. den, daß es kein Polyeder mit 7 Kanten geben könne; dagegen hat er nicht geprüft, ob durch (1) und (2) die Bedingungen für \(e, f\) und \(k\) erschöpft sind. Da ich eine Bemerkung hierüber auch sonst nicht gefunden habe, so teile ich hier einen kurzen Beweis dafür mit, daß in der Tat, wenn man nur noch die Bedingung der Ganzzahligkeit für \(e, f\) und \(k\) hinzufügt, die Relationen (1) und (2) nicht nur notwendige sondern auch hinreichende Bedingungen dafür sind, daß konvexe Polyeder mit \(e\) Ecken, \(f\) Flächen und \(k\) Kanten existieren.

Wir gehen von der Betrachtung eines konvexen Polyeders aus, von dem wir voraussetzen, es besitze unter seinen Grenzflächen wenigstens \emph{ein} Dreieck und unter seinen Ecken wenigstens \emph{eine} dreiseitige. \(e'\), \(f'\) und \(k'\) seien die Anzahlen der Ecken, Flächen und Kanten des Polyeders. Wir können dann durch die folgenden beiden Prozesse aus diesem Polyeder ein neues erhalten:

Erster Prozeß: Innerhalb der Kanten \(OA\), \(OB\), \(OC\), welche von einer dreiseitigen Ecke \(O\) ausgehen, nehmen wir die Punkte \(A'\), \(B'\), \(C'\) an und schneiden von dem Polyeder das Tetraeder \(OA'B'C'\) ab. Es bleibt dann ein konvexes Polyeder mit \(e'+2\) Ecken, \(f'+1\) Flächen und \(k'+3\) Kanten zurück, welches wenigstens drei dreiseitige Ecken, nämlich \(A'\), \(B'\), \(C'\) und wenigstens ein Dreieck, nämlich \(A'B'C'\) besitzt.

Zweiter Prozeß: Es sei \(XYZ\) ein Dreieck des ursprünglichen Polyeders; \(\xi\), \(\eta\), \(\zeta\) seien die (unbegrenzten) von \(XYZ\) verschiedenen Polyederebenen, welche bezw. durch die Kanten \(YZ\), \(ZX\), \(XY\) noch hindurchgehen. Wir nehmen innerhalb des von der Ebene \(XYZ\) und den Ebenen \(\xi\), \(\eta\), \(\zeta\) begrenzten Gebietes, in welches man, aus dem Innern des Polyeders kommend, nach Überschreitung der Dreiecksfläche \(XYZ\) \NFolio{8}{87}gelangt, einen Punkt \(U\) an. Durch Vereinigung des ursprünglichen Polyeders mit dem Tetraeder \(UXYZ\) entsteht ein neues konvexes Polyeder mit \(e'+1\) Ecken, \(f'+2\) Flächen und \(k'+3\) Kanten, welches die dreiseitige Ecke \(U\) und die Dreiecke \(YZU\), \(ZXU\), \(XYU\) besitzt.

Da durch beide Prozesse Polyeder mit Dreiecken und dreiseitigen Ecken entstehen, so kann man diese Prozesse beliebig oft wiederholen. Wendet man \(\alpha\)-mal den ersten und \(\beta\)-mal den zweiten Prozeß an, so erhält man ein Polyeder mit \(e'+2\alpha+\beta\) Ecken, \(f'+\alpha+2\beta\) Flächen und \(k'+3\alpha+3\beta\) Kanten.

Um nun unsere Behauptung zu beweisen, nehmen wir an, es seien \(e, f, k\) irgend drei den Relationen (1) und (2) genügende ganze Zahlen. Dann haben wir zu zeigen, daß ein konvexes Polyeder mit \(e\) Ecken, \(f\) Flächen und \(k\) Kanten existiert. --- Zunächst folgt aus (1) und (2)
\begin{equation} e\geq \frac{1}{3}k+2,\qquad f\geq \frac{1}{3}k+2; \end{equation}
und diese Ungleichungen nehmen, wenn wir
\begin{equation} k=3q-r \end{equation}
setzen, wo \(q\) eine ganze Zahl, \(r\) eine der Zahlen 0, 1, 2 bezeichnet, die Form an
\[ e\geq q+2-\frac{1}{3}r,\qquad f\geq q+2-\frac{1}{3}r, \]
oder auch, weil \(e, f, r\) ganze Zahlen sind und \(0\leq \frac{1}{3}r<1\) ist, die Form
\[ e\geq q+2, \qquad f\geq q+2. \]

Setzen wir daher
\begin{equation} \alpha=e-q-2,\qquad \beta=f-q-2, \end{equation}
so sind \(\alpha\) und \(\beta\) ganze Zahlen \(\geq 0\). Aus (5), (4), (1) folgt
\[ e=q+2+\alpha,\qquad f=q+2+\beta, \]
\[ 3q-r=k=e+f-2=2q+2+\alpha+\beta, \]
\[ q=(2+r)+\alpha+\beta, \]
also
\begin{equation} \left\{ \begin{aligned} e&=(4+r)+2\alpha+\beta,\\ f&=(4+r)+\alpha+2\beta,\\ k&=(6+2r)+3\alpha+3\beta. \end{aligned} \right. \end{equation}

Wenn es nun ein konvexes Polyeder \(P\) mit \(4+r\) Ecken, \(4+r\) Flächen, \(6+2r\) Kanten gibt, welches sowohl Dreiecke als auch dreiseitige Ecken besitzt, so brauchen wir, wie die Gleichungen (6) zeigen, auf dasselbe nur \(\alpha\)-mal den ersten und \(\beta\)-mal den zweiten Prozeß anzuwenden, \NFolio{8}{88}um ein konvexes Polyeder mit \(e\) Ecken, \(f\) Flächen und \(k\) Kanten zu erhalten. Ein solches Polyeder \(P\) existiert aber in der Tat, nämlich für \(r=0\) die dreiseitige, für \(r=1\) die vierseitige, für \(r=2\) die fünfseitige Pyramide. --- Hiermit ist der Beweis erbracht.

Zusatz: Den Ungleichungen (2) kann man, indem man mittels (1) \(k\) eliminiert, die Form geben
\begin{equation} 2f\geq e+4,\qquad 2e\geq f+4; \end{equation}
und ebenso kann man umgekehrt aus den Ungleichungen (7), wenn man \(e+f-2=k\) setzt, die Ungleichungen (2) herleiten. Die Ungleichungen (7) sind daher notwendige und hinreichende Bedingungen dafür, daß zwei ganze Zahlen \(e\) und \(f\) die Anzahlen der Ecken und Flächen eines konvexen Polyeders sein können.

\begin{flushleft} Breslau, den 1. September 1906. \end{flushleft}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{9}{1908}{\texorpdfstring{Beiträge zur Analysis situs}{Beiträge zur Analysis situs}}
\PaperTitle{Beiträge zur Analysis situs}\SourceLine{Sitzungsberichte der Berliner Mathematischen Gesellschaft 7 (1908), 29--49}
\begin{center} Von Ernst Steinitz. \end{center}

\section*{I.}

\NFolio{9}{29}Während bei Euklides von den \emph{allgemeinen} Begriffen \emph{Linie} und \emph{Fläche} ausgegangen wird und sodann erst \emph{Gerade} und \emph{Ebene} als \emph{spezielle} Linien und Flächen charakterisiert werden, ist es in den modernen Systemen üblich, die Gerade und die Ebene direkt, und zwar als Grundbegriffe, einzuführen, jene allgemeinen Begriffe aber in der axiomatischen Grundlegung überhaupt nicht zu verwenden. Und man ist vielfach geneigt, eine solche Verwendung schlechthin als unzulässig zu erklären. Indessen haben gerade die vielen Untersuchungen, welche in neuester Zeit über die Grundlagen der Geometrie angestellt worden sind, immer deutlicher hervortreten lassen, daß es nicht angängig erscheint, apodiktisch zu erklären: \emph{dieser Begriff ist ein Grundbegriff\NFolio{9}{30}, jener ist es nicht}, oder: \emph{dieser Satz ist Axiom, jener muß bewiesen werden}, sondern daß man verschiedene Systeme von Grundbegriffen und Axiomen aufstellen kann, derart, daß ein Begriff oder Satz in dem einen System zu den Grundbegriffen bzw. Axiomen zählt, in dem andern nicht. So wird man auch nicht von vornherein ein System von der Hand weisen können, das mit Linien und Flächen als Grundbegriffen operiert. Man wird vielmehr zu prüfen haben, ob die über diese Begriffe in Form von Axiomen gemachten Aussagen widerspruchsfrei sind. Ist das der Fall, und ist man überdies geneigt, die Übereinstimmung mit der Anschauung zuzugestehen, so ist an der Zulässigkeit des Systems kein Zweifel mehr. Sein Wert kann nur nach seiner Leistungsfähigkeit eingeschätzt werden.

Nun gibt es in der Tat eine geometrische Disziplin, für welche die Verwendung der \emph{Allgemeinbegriffe} Linie und Fläche von Anbeginn ein Bedürfnis ist: die \emph{Analysis situs}. Für sie erweist sich der gewöhnliche Aufbau der Geometrie als unzweckmäßig, weil schon die primitivsten Tatsachen, die demjenigen, der, nicht gewohnt, sich an Definitionen zu halten, nur mit der Anschauung operiert, ganz selbstverständlich erscheinen, sich aus den üblichen Axiomen nur sehr mühsam ableiten lassen. Man denke z. B. an den Jordanschen Satz. Tatsächlich haben sich auch so hervorragende Mathematiker wie Riemann keineswegs gescheut, bei der Bearbeitung der Analysis situs auf die Anschauung zu rekurrieren. In neuerer Zeit ist vielfach der Versuch gemacht worden, dies durch analytische Behandlung zu vermeiden: dabei werden die größten Schwierigkeiten dadurch umgangen, daß man bei den definierenden Funktionen außer der Stetigkeit wenigstens noch Existenz und Stetigkeit der ersten Ableitungen voraussetzt. Aber wer sich mit Problemen der Analysis situs beschäftigt hat, wird sich kaum des Gefühls erwehren können, daß bei derartiger Behandlung Begriffe herbeigezogen werden, die dem Wesen der Sache fremd sind. Es ist mir auch kein Fall einer konsequenten analytischen Durchführung bekannt. Meines Erachtens ist das Verfahren Riemanns nur insofern ergänzungsbedürftig, als Riemann stillschweigend mit einer Gruppe von Axiomen operierte, die weder von ihm noch vor ihm irgendwo ausdrücklich postuliert waren.

Es ist deshalb gewiß als ein Fortschritt zu begrüßen, daß der Artikel über Analysis situs in der Enzyklopädie der mathematischen Wissenschaften\footnote{Enzyklopädie, III AB 3. Analysis situs von M. Dehn und P. Heegaard.} ein Axiomsystem bringt, welches für den Aufbau dieser Disziplin, wenigstens im dreidimensionalen Raum ausreicht. Dadurch werden natürlich die wichtigen und schwierigen Probleme, welche die Analysis situs im Rahmen der gewöhnlichen Geometrie darbietet, weder gelöst noch aus der Welt geschafft; aber es ist die Möglichkeit gegeben, eine Analysis situs als selbständige Disziplin \emph{in voller Strenge} weiterzuführen, ohne die Erledigung jener Fragen abwarten zu müssen.

Als Grundbegriffe oder Elemente haben wir in der Analysis situs zunächst den Punkt, die Strecke (worunter man sich eine zwei Punkte verbindende, sich selbst nicht schneidende Linie vorzustellen hat), das (einfach zusammenhängende) Flächenstück, das (einfache, kugelartige) Raumstück.\footnote{Die Ausführungen dieses Abschnitts haben lediglich den Zweck einer Einleitung. Von einer strengen Scheidung rein kombinatorischer und anschaulicher Betrachtungen ist deshalb abgesehen.} Wir wollen \NFolio{9}{31}diese Elemente gemeinsam als \emph{Zellen} bezeichnen und als \emph{Zellen 0ter, 1ter, 2ter, 3ter Dimension} unterscheiden. Ihnen schließen sich die \emph{Zellen \(n\)ter Dimension} an. Eine Zelle ist vorzustellen als eine Punktmenge, und wir haben an ihr \emph{innere Punkte} und solche der \emph{Begrenzung} zu unterscheiden. Eine Zelle \(n\)ter Dimension hat zur Begrenzung eine \emph{sphärische \Example{53}Mannigfaltigkeit} von \(n-1\) Dimensionen, welche sich in verschiedener Weise aus \((n-1)\)-dimensionalen Zellen aufbauen läßt. Es genügen zwei solche Zellen, die alsdann ihre gesamte Begrenzung gemein haben. --- Zelle und sphärische Mannigtaltigkeit\Sic{9-1} sind die einfachsten Repräsentanten \emph{berandeter} und (in sich) \emph{geschlossener Mannigfaltigkeiten}.

Zum allgemeinen Begriff der \(n\)-\emph{dimensionalen Mannigfaltigkeiten} gelangt man, indem man sich dieselben in näher zu definierender Weise aus \(n\)-dimensionalen Zellen als \emph{Polyeder} aufgebaut denkt. Als Elemente des Polyeders gelten seine \(n\)-dimensionalen Zellen, die \((n-1)\)-dimensionalen Zellen, aus denen sich die Begrenzungen der \(n\)-dimensionalen zusammensetzen, die \((n-2)\)-dimensionalen Zellen, welche die Begrenzungen der \((n-1)\)-dimensionalen bilden usf., endlich die Punkte, welche die Strecken oder Kanten begrenzen. Zwei Elemente \(a,b\) verschiedener Dimension sollen \emph{\Example{40}inzident} heißen, wenn dasjenige von kleinerer Dimension zur Begrenzung des andern gehört; bei gleicher Dimension sei Inzidenz gleichbedeutend mit Identität. Das Symbol \((a,b)\) werde gleich 1 oder 0 gesetzt, je nachdem \(a\) und \(b\) inzident sind oder nicht.

Nicht jeder Zellenbau gilt hier als Polyeder und damit als Mannigfaltigkeit. Die Vorstellung, es sei möglich den Aufbau einer \(n\)-dimensionalen Mannigfaltigkeit so zu vollziehen, daß irgendein gegebener innerer Punkt von ihr innerer Punkt einer Zelle wird, führt zu einem Gesetz, das wir als \emph{erstes Dualitätsgesetz} bezeichnen wollen. Es lautet:

\emph{Zu jedem geschlossenen \(n\)-dimensionalen Polyeder \(\mathfrak{P}\) existiert ein} reziprokes \(\mathfrak{P}'\) derart, daß ein-eindeutig den \(k\)-dimensionalen Zellen von \(\mathfrak{P}\) die \((n-k)\)-dimensionalen von \(\mathfrak{P}'\) und inzidenten Zellen wieder inzidente entsprechen.\footnote{Ein zweites, wohl zuerst von Poincaré bewiesenes Dualitätsgesetz sagt aus, daß reziproke Polyeder stets \Example{36}homöomorphe Mannigfaltigkeiten repräsentieren.}

Bei einer geschlossenen Mannigfaltigkeit \(\mathfrak{M}^{(n)}\)\footnote{Ein oberer in Klammern gesetzter Index bezeichnet hier und im folgenden stets die Dimension.} gehört jede \((n-1)\)-dimensionale Zelle der Begrenzung zweier, bei einer berandeten der Begrenzung zweier oder einer \(n\)-dimensionalen Zelle an. Die \((n-1)\)-dimensionalen Zellen der zweiten Art nebst den mit ihnen inzidenten Zellen geringerer Dimension heißen \emph{Randzellen}; sie bilden die \emph{Begrenzung} oder \emph{Berandung} der \(\mathfrak{M}^{(n)}\). Diese Berandung besteht aus einer oder mehreren geschlossenen \(\mathfrak{M}^{(n-1)}\).

Eins der wichtigsten Probleme der Analysis situs ist die Aufstellung der verschiedenen Typen von Mannigfaltigkeiten \(n\)ter Dimension. Gewöhnlich definiert man: Zwei Mannigfaltigkeiten heißen \emph{homöomorph} (äquivalent) oder \emph{von gleichem Typus}, wenn sie sich ein-eindeutig und stetig aufeinander abbilden lassen. Geht man jedoch von der rein kombinatorischen Auffassung der polyedrischen Mannigfaltigkeiten aus, als Systemen, welche durch die zwischen ihren Elementen bestehenden Inzidenzen bestimmt sind, so ist natürlich von der Einführung des Stetigkeitsbegriffs Abstand zu nehmen. Die Definition des Homöomorphismus muß also anders gefaßt werden. Dies geschieht \NFolio{9}{32}bei Dehn-Heegaard mittels des Begriffs der „\emph{internen Transformation}“ oder, wie wir auch sagen können „\emph{Zellteilung}“. Eine Strecke \(s^{(1)}=a^{(0)}b^{(0)}\) wird durch Einführung eines inneren Punktes \(c^{(0)}\) in zwei Strecken \(a^{(0)}c^{(0)}\) und \(c^{(0)}b^{(0)}\) „geteilt“. Um zur Teilung einer \(n\)-dimensionalen Zelle \(a^{(n)}\;(n>1)\) zu gelangen, hat man zunächst eine \((n-2)\)-dimensionale sphärische Mannigfaltigkeit \(\mathfrak K_{n-2}\) (im Falle \(n=2\) ein Punktepaar) anzunehmen, deren Elemente mit \(a^{(n)}\) inzidieren. Durch \(\mathfrak K_{n-2}\) zerfällt die Begrenzung von \(a^{(n)}\) in zwei Teile \(\mathfrak Z'_{n-1}\) und \(\mathfrak Z''_{n-1}\). Durch Einführung einer neuen \((n-1)\)-dimensionalen Zelle \(c^{(n-1)}\) wird jetzt \(a^{(n)}\) in zwei Zellen \(a_1^{(n)}\) und \(a_2^{(n)}\) „geteilt“, von denen die eine durch \(\mathfrak Z'_{n-1}\) und \(c^{(n-1)}\), die andere durch \(\mathfrak Z''_{n-1}\) und \(c^{(n-1)}\) begrenzt wird. Haben wir nun zwei Polyeder \(\mathfrak P_1\) und \(\mathfrak P_2\), so stellen beide homöomorphe Mannigfaltigkeiten dar: Erstens, wenn sie isomorph sind, d. h. wenn eine ein-eindeutige Beziehung zwischen ihren Elementen gleicher Dimension möglich ist, bei welcher inzidenten Elementen wieder inzidente entsprechen; zweitens, wenn sie durch interne Transformationen in isomorphe Polyeder übergeführt werden können. Dies ist die Definition des Homöomorphismus bei Dehn-Heegaard; daß sie mit unserer Anschauung übereinstimmt, müssen wir als Axiom hinnehmen.\footnote{Es kommen hier die Zerlegungsaxiome (a. a. O. S. 168/169) in Betracht. Die unter a) angeführten Axiome, durch welche die für den Homöomorphismus angegebenen Bedingungen als hinreichend charakterisiert werden, dürfte wohl jeder ohne weiteres als der Anschauung gemäß anerkennen. Die Aufstellung des Axioms b) hingegen, aus welchem die Notwendigkeit der Bedingungen folgen würde, scheint mir doch --- namentlich, wenn man zu höheren Dimensionen aufsteigt, aber auch schon im dreidimensionalen Gebiet --- gewagt. Seine Widerspruchslosigkeit genügt natürlich nicht. Ich habe mich noch nicht davon überzeugen können, ob man nicht doch genötigt sein könnte, für \(n\ge3\) eine allgemeinere Zellteilung dem Begriff des Homöomorphismus zugrunde zu legen. Ich komme bei anderer Gelegenheit auf diesen Punkt zurück, welcher eine ausführlichere Erörterung erfordert.}

Für die wichtigsten Fragen der Analysis situs ist die polyedrische Darstellung nur Mittel zum Zweck. Es werden uns hauptsächlich solche Eigenschaften interessieren, welche dem Typus als solchem zukommen, also von der jeweiligen polyedrischen Darstellung unabhängig sind, mithin bei internen Transformationen ungeändert bleiben und deshalb auch \emph{Invarianten} genannt werden. Unser Ziel wird sein, für die Mannigfaltigkeiten von \(n\) Dimensionen ein \emph{volles Invariantensystem} aufzustellen, d. h. ein System von der Beschaffenheit, daß die Übereinstimmung zweier Mannigfaltigkeiten in den Invarianten des Systems notwendig und hinreichend für den Homöomorphismus ist. Die drei Invarianten, welche bereits bei zweidimensionalen Mannigfaltigkeiten auftreten, sind: die \emph{\Example{11}Charakteristik}, die \emph{Zahl der Ränder}, das \emph{Verhalten der Indikatrix}.

Die Charakteristik \(C\), die bekannte Zahl \(e+f-k\) der gewöhnlichen Polyedertheorie, kann für (polyedrische) Mannigfaltigkeiten beliebiger Dimension definiert werden durch die Gleichung
\[C=\sum_a(-1)^{[a]}, \tag{1}\]
wo sich die Summe über alle Elemente \(a\) der betrachteten Mannigfaltigkeit \(\mathfrak M\) erstreckt und das Symbol \([a]\) die Dimension von \(a\) bezeichnet. Nach dem gewöhnlichen Eulerschen Satz ist \(C\) für sphärische Mannigfaltigkeiten zweiter \NFolio{9}{33}Dimension gleich 2, und die bekannte Verallgemeinerung für sphärische Mannigfaltigkeiten von \(n\) Dimensionen besagt, daß \(C\) gleich 2 oder 0, je nachdem \(n\) gerade oder ungerade ist. Hat man daher eine beliebige \(\mathfrak M^{(n)}\), und ist \(a\) irgend ein Element derselben, so ist die über die Elemente \(b\) der Begrenzung von \(a\) erstreckte Summe \(\sum_b(-1)^{[b]}\) gleich \(1-(-1)^{[a]}\). Erstrecken wir die Summe aber auch noch über das Element \(a\) selbst, so tritt noch \((-1)^{[a]}\) hinzu, und wir erhalten \(\sum_b(-1)^{[b]}=1\). Mit Hilfe des Symbols \((a,b)\) (s. S. 31) können wir dieser Gleichung die Form
\[\sum_b(a,b)\cdot(-1)^{[b]}=1 \qquad([b]\le[a]) \tag{2}\]
geben, wo sich die Summe über alle Elemente \(b\) von \(\mathfrak M^{(n)}\) erstreckt, welche der Bedingung \([b]\le[a]\) genügen. Wird (2) mit \((-1)^{[a]}\) multipliziert, so ergibt sich
\[ \sum_{a,b}(a,b)\cdot(-1)^{[a]+[b]}=\sum_a(-1)^{[a]}, \qquad([b]\le[a]) \]
also wegen (1)
\[C=\sum_{a,b}(a,b)\cdot(-1)^{[a]+[b]}. \qquad([b]\le[a]) \tag{3}\]
Hier erstreckt sich die Summe über alle Elementenpaare \(a,b\), wobei \(a\) auch \(=b\) sein kann, aber zwischen \(a,b\) und \(b,a\) nicht unterschieden wird. Gleichung (3) gilt für jede Mannigfaltigkeit \(\mathfrak M^{(n)}\). Ist \(\mathfrak M^{(n)}\) geschlossen, so erhält man nach dem ersten Dualitätsgesetz unmittelbar eine zu (2) analoge Gleichung
\[ \sum_a(a,b)\cdot(-1)^{n-[a]}=1. \qquad([a]\ge[b]) \]
Summieren wir diese für jedes Element \(b\) von \(\mathfrak M^{(n)}\) gültige Gleichung nach Multiplikation mit \((-1)^{[b]}\) über \(b\), so erhalten wir nach einfacher Umformung
\[ (-1)^n\cdot\sum_{a,b}(a,b)\cdot(-1)^{[a]+[b]} =\sum_b(-1)^{[b]}=C. \qquad([a]\ge[b]) \]
Die Vergleichung mit (3) ergibt
\[ C=(-1)^n\cdot C, \]
also für ungerades \(n\)\quad\(C=0\). D. h. \emph{jede geschlossene Mannigfaltigkeit ungerader Dimension hat die Charakteristik 0}, ein Satz, der wohl zuerst von Poincaré für \(n=3\), von Dehn-Heegaard allgemein bewiesen wurde. --- Bezeichnet man mit \(\alpha_{pq}\) die Anzahl der Inzidenzen von je einem Element \(p\)-ter und einem \(q\)-ter Dimension, wobei \(\alpha_{kk}=\alpha_k\) die Anzahl der Elemente \(k\)-ter Dimension wird, so kann man den Gleichungen (1), (3) die Form geben
\[C=\sum_p(-1)^p\alpha_p =\sum_{pq}(-1)^{p+q}\alpha_{pq}. \qquad(q\le p) \tag{4}\]
Die sphärischen Mannigfaltigkeiten ungerader Dimension sind also durch ihre Charakteristik in keiner Weise vor andern geschlossenen Mannigfaltigkeiten ausgezeichnet. Bei den Mannigfaltigkeiten gerader Dimension verhält es sich \NFolio{9}{34}anders, doch gibt es auch hier, wenn die Dimension \(\ge4\) ist, nichtsphärische Mannigfaltigkeiten mit der Charakteristik 2. Im Falle \(n=2\) hingegen kommt die Charakteristik 2 ausschließlich den sphärischen Mannigfaltigkeiten zu; alle andern, geschlossene wie berandete, haben eine Charakteristik \(<2\). Hierauf beruht die dominierende Stellung, welche der Eulersche Satz in der Theorie der gewöhnlichen Polyeder einnimmt.

Bei dem Begriff Indikatrix hat man zunächst die Zelle zu betrachten. An jeder Zelle kann man zwei Indikatrizen unterscheiden. Bei der Strecke ist \emph{Indikatrix} gleichwertig mit \emph{Richtungssinn}, bei der Flächenzelle mit \emph{Umlaufssinn}. Wir können auch sagen: der Flächenzelle erteilen wir eine bestimmte Indikatrix, indem wir jeder ihrer Begrenzungsstrecken eine bestimmte Indikatrix erteilen, und zwar so, daß ein Punkt, in welchem zwei Strecken aneinander grenzen, bei der einen als Endpunkt, bei der andern als Anfangspunkt erscheint. Ebenso erteilen wir einer dreidimensionalen Zelle eine bestimmte Indikatrix, indem wir jeder der begrenzenden Flächenzellen eine bestimmte Indikatrix erteilen, wobei das (Möbiussche Kanten-)Gesetz zu befolgen ist: Jede Kante \(s^{(1)}=a^{(0)}b^{(0)}\) erhält in der Indikatrix der einen von ihr begrenzten Flächenzelle die Richtung (Indikatrix) \(a^{(0)}b^{(0)}\), in der Indikatrix der andern die Richtung \(b^{(0)}a^{(0)}\). In gleicher Weise läßt sich die Indikatrix für Zellen höherer Dimension definieren, da ja das Möbiussche Gesetz sich ohne weiteres verallgemeinern läßt. Es wird hiernach auch klar sein, wie man die Fortsetzung einer für eine Zelle \(a^{(n)}\) einer \(\mathfrak M^{(n)}\) gegebenen Indikatrix auf einem von \(a^{(n)}\) ausgehenden und von Zelle zu Nachbarzelle fortschreitenden Wege zu verstehen hat. Machen wir einen geschlossenen Weg, so kann es sein, daß die Indikatrix am Ende mit der am Anfang übereinstimmt, oder daß beide entgegengesetzt sind. Führen alle geschlossenen Wege zur Ausgangsindikatrix zurück, so können wir für die ganze \(\mathfrak M^{(n)}\) zwei Indikatrizen auseinanderhalten. Andernfalls haben wir eine \(\mathfrak M^{(n)}\) mit umkehrbarer Indikatrix; die beiden Indikatrizen gehen ineinander über wie die verschiedenen Zweige einer analytischen Funktion.\footnote{Jedoch treten keine \emph{Verzweigungselemente} auf. Wollen wir in diesem Punkte den Vergleich aufrecht erhalten, so dürfen wir nicht Funktionen auf der Kugel betrachten, sondern gewisse Funktionen auf Riemannschen Flächen höheren Geschlechts.} Hinsichtlich des Verhaltens der Indikatrix hat man also zwei verschiedene Arten von Mannigfaltigkeiten zu unterscheiden.

Die Lehre vom \emph{Homöomorphismus zweidimensionaler Mannigfaltigkeiten} gipfelt in dem Nachweis des Satzes, daß für diese die Charakteristik, die Zahl der Ränder und das Verhalten der Indikatrix das \emph{volle} Invariantensystem darstellen. Bei Mannigfaltigkeiten von mehr Dimensionen ist dies nicht mehr der Fall. Schon Riemann und Betti haben es unternommen, weitere Invarianten aufzusuchen. Poincaré, der in dieser Richtung weiter arbeitete, fügte zu den „\emph{Bettischen Zahlen}“ (die bei ihm nicht ganz dieselbe Bedeutung haben, wie bei Betti) noch andere Invarianten unter dem Namen \emph{Torsionskoeffizienten} hinzu, ohne daß dadurch die Lehre vom Homöomorphismus auch nur für dreidimensionale Mannigfaltigkeiten erledigt würde.

Auf diese Untersuchungen, welche auf die rein arithmetische Theorie der Elementarteiler führen und sich mittels derselben verhältnismäßig einfach erledigen lassen, soll hier nicht eingegangen werden.

\section*{II.}

\NFolio{9}{35}Dagegen soll ein Punkt ausführlich erörtert werden, der an die vorangegangenen Betrachtungen über die Indikatrix anknüpft.

Bei den \emph{Flächen in unserem Raum} erkennen wir leicht, daß die \emph{einseitigen} eine \emph{umkehrbare}, die \emph{zweiseitigen} eine \emph{nichtumkehrbare Indikatrix} haben. Stellen wir uns vor, daß wir auf der Fläche gehen und dabei jeder Zelle, die wir passieren, diejenige Indikatrix beilegen, welche einer Drehung linksum entspricht; dann ist leicht zu sehen: einmal, daß dem Kantengesetz genügt wird, sodann, daß bei Zurücklegung eines geschlossenen Weges die Seite zugleich mit der Indikatrix erhalten bleibt oder gewechselt wird.

Der springende Punkt in dieser Betrachtung ist die Möglichkeit, zwischen einer Drehung linksum und einer Drehung rechtsum zu unterscheiden. In dieser Möglichkeit drückt sich die Tatsache aus, daß die Indikatrix unseres Raumes nicht umkehrbar ist. \emph{Wir machen also bei unserer Deduktion von einer Eigenschaft unseres Raumes Gebrauch, die nicht allen Mannigfaltigkeiten, auch nicht allen dreidimensionalen, zukommt.}

Die Nichtbeachtung dieses Umstandes ist die Quelle eines Fehlers geworden, der sich fast durch die ganze Literatur zieht. Immer wieder trifft man die Behauptung, die „Seite“ drücke nicht eine Beziehung einer \(\mathfrak M^{(n-1)}\) zu einer sie enthaltenden \(\mathfrak M^{(n)}\) aus, sondern sei eine innere Eigenschaft der \(\mathfrak M^{(n-1)}\). Offenbar faßt man den Sachverhalt so auf, als stelle der Begriff \emph{Indikatrix} die exakte Formulierung für den Begriff \emph{Seite} dar, für welchen die gewöhnlich mittels der Normalen gegebene Definition allerdings unzulänglich ist. Das Irrtümliche dieser Auffassung wurde meines Wissens nur von Dyck erkannt. In einer im Jahre 1888 erschienenen Arbeit heißt es (Math. Ann. Bd. 32, S. 474) in bezug auf \emph{Einseitigkeit} und \emph{Zweiseitigkeit}: „\emph{Diese letztere Eigenschaft ist indessen} --- wie ich bei anderer Gelegenheit ausführen will --- \emph{nur eine Lageneigenschaft der Flächen in unserm dreidimensionalen Raum, und sie kann verloren gehen, sofern wir von dieser Lage absehen.}“

Dyck ist indessen nicht mehr hierauf zurückgekommen, und seine Bemerkung ist offenbar nicht richtig verstanden worden, da sich niemand daran gekehrt hat, obwohl seine Arbeit wohlbekannt ist. Ich selbst bin vor einigen Jahren bei Untersuchungen über ein spezielles einseitiges Polyeder\footnote{Crelles Journal, Bd. 130, S. 281 ff.} den Irrtum gewahr worden, und zwar an folgendem Beispiel. Bezeichnet man mit \(x_k\;(k=0,\ldots n)\) die homogenen Punktkoordinaten im projektiven Raum \(\mathfrak R^{(n)}\), so stellt die Gleichung \(\sum x_k=0\) eine lineare \(\mathfrak M^{(n-1)}\) --- sie heiße \(\mathfrak A\) --- dar, welche in \(\mathfrak R^{(n)}\) einseitig ist. Wendet man auf \(\mathfrak A\) die Transformation \(y_k=|x_k|\;(k=0,\ldots n)\) an, wo die Striche den absoluten Wert bezeichnen, so geht \(\mathfrak A\) in eine homöomorphe Mannigfaltigkeit \(\mathfrak B\) über. (Die Beziehung zwischen \(\mathfrak A\) und \(\mathfrak B\) ist in den einzelnen Teilen, in welche \(\mathfrak A\) durch die linearen Mannigfaltigkeiten \(x_k=0\) zerschnitten wird, kollinear und, wenn wir die \(\mathfrak M^{(n-1)}\;\sum x_k^2=0\) als Fundamentalmannigfaltigkeit einer projektiven Maßbestimmung wählen, sogar kongruent.) Für \(n=3\) wird \(\mathfrak B\) das einseitige Heptaeder (und zwar, wenn man das Koordinatentetraeder regulär und \(\mathfrak A\) als unendlich ferne Ebene annimmt, das spezielle Heptaeder, welches in der zitierten Arbeit den Ausgangspunkt\NFolio{9}{36} bildet). Dagegen ist \(\mathfrak B\) für jedes gerade \(n\) zweiseitig. Die Tatsache, \emph{daß alsdann von den beiden homöomorphen Mannigfaltigkeiten \(\mathfrak A,\mathfrak B\) die eine ein-, die andere zweiseitig ist}, mag für den ersten Augenblick befremden, erscheint jedoch ganz trivial, wenn man beachtet, daß sie ja schon bei Linien auf Flächen in unserem Raum vorkommt. Haben wir nämlich in unserem Raum eine einseitige Fläche \(\mathfrak F\) und auf dieser eine geschlossene Linie \(l\), längs deren sich die Seite von \(\mathfrak F\) umkehrt, so ist auch \(l\) innerhalb \(\mathfrak F\) einseitig; d. h. man gelangt, wenn man in der Fläche \(\mathfrak F\) an einem Ufer von \(l\) entlang geht, nach einem Umlauf auf das andere Ufer. Aber die Linie \(l\) ist mit andern geschlossenen Linien von \(\mathfrak F\) homöomorph, die auch zweiseitig (in \(\mathfrak F\)) sein können. Ferner kann man durch \(l\) zweiseitige z. B. kugelartige Flächen legen, dann ist \(l\) auf diesen zweiseitig. So ist auch die Gerade der projektiven Geometrie \emph{einseitig} in der Ebene, \emph{zweiseitig} auf dem Hyperboloid. Mit einem Wort, \emph{nicht die Linie an sich ist ein- oder zweiseitig, sie ist es nur in ihrer Beziehung zur Fläche. Dasselbe nun begegnet uns bei Mannigfaltigkeiten jeder beliebigen Dimension.}

Natürlich muß man zunächst eine \emph{Definition des Begriffs Seite} haben. Eine solche erhält man aber sehr leicht, wenn man von dem polyedrischen Aufbau der Mannigfaltigkeiten ausgeht. Nehmen wir, um einen bestimmten Fall vor Augen zu haben, eine Fläche \(\mathfrak M^{(2)}\) innerhalb einer \(\mathfrak M^{(3)}\). An eine \emph{Flächenzelle} \(c^{(2)}\) von \(\mathfrak M^{(2)}\) grenzen dann zwei \emph{räumliche} Zellen \(a^{(3)}\) und \(b^{(3)}\), und wir können zunächst inbezug auf die Zelle \(c^{(2)}\) von einer \(a^{(3)}\)-\emph{Seite} und einer \(b^{(3)}\)-\emph{Seite} sprechen. Ist jetzt \(c_1^{(2)}\) eine \(c^{(2)}\) benachbarte Flächenzelle von \(\mathfrak M^{(2)}\), in welche man von \(c^{(2)}\) nach Überschreitung der Kante \(s^{(1)}\) gelangt, so haben wir an \(c_1^{(2)}\) angrenzend wieder zwei räumliche Zellen \(a_1^{(3)},b_1^{(3)}\). Die räumlichen Zellen, welche die Kante \(s^{(1)}\) enthalten, bilden einen Zyklus \(\mathfrak K\), welcher durch die Flächenzellen \(c^{(2)},c_1^{(2)}\) in zwei Gruppen \(\mathfrak A\) und \(\mathfrak B\) zerrissen wird derart, daß man, wenn ein Heraustreten aus dem Zyklus \(\mathfrak K\) und ein Überschreiten der Zellen \(c^{(2)}\) und \(c_1^{(2)}\) nicht gestattet ist, aus \(\mathfrak A\) nicht nach \(\mathfrak B\) gelangen kann. Von den räumlichen Zellen \(a^{(3)},b^{(3)}\) gehört die eine zu \(\mathfrak A\), die andere zu \(\mathfrak B\); dasselbe gilt von \(a_1^{(3)}\) und \(b_1^{(3)}\). Die beiden Gruppen \(\mathfrak A\) und \(\mathfrak B\) repräsentieren „\emph{die beiden Seiten der \(\mathfrak M^{(2)}\) an der Stelle} (Kante) \(s^{(1)}\)“. Es mögen etwa \(a^{(3)}\) und \(a_1^{(3)}\) zu \(\mathfrak A\), \(b^{(3)}\) und \(b_1^{(3)}\) zu \(\mathfrak B\) gehören. Dann sagen wir: „\emph{Von der \(a^{(3)}\)- (bzw. \(b^{(3)}\))-Seite von \(c^{(2)}\) gelangt man nach Überschreitung der Kante \(s^{(1)}\) auf die \(a_1^{(3)}\)- (bzw. \(b_1^{(3)}\))-Seite von \(c_1^{(2)}\).}“ Durch diese Festsetzungen, welche sich leicht ganz allgemein fassen lassen, wird der Begriff „Seite“ („Fortsetzung der Seite“) in einer Weise definiert, die offenbar vollkommen den Vorstellungen entspricht, welche man gewöhnlich mit diesem Begriff verbindet.

Nun gelangt man aber auch sehr leicht zu dem nachstehenden Theorem, welches die \emph{Beziehungen von Seite und Indikatrix} für eine \(\mathfrak M^{(n)}\) und eine in ihr gelegene \(\mathfrak M^{(n-1)}\) angibt. In bezug auf eine geschlossene Linie \(l\) einer \(\mathfrak M^{(n-1)}\), können wir fragen: erstens nach dem Verhalten der Seite von \(\mathfrak M^{(n-1)}\), zweitens nach dem Verhalten der Indikadrix\Sic{9-2} der \(\mathfrak M^{(n-1)}\), drittens (da die Linie \(l\) ja auch innerhalb der \(\mathfrak M^{(n)}\) verläuft) nach dem Verhalten der Indikatrix der \(\mathfrak M^{(n)}\). Es ergibt sich:

\emph{Wenn beim Durchlaufen der Linie \(l\) sowohl die Indikatrix von \(\mathfrak M^{(n-1)}\) als auch die von \(\mathfrak M^{(n)}\) erhalten bleibt, so führt \(l\) zur Ausgangsseite zurück. Dasselbe tritt ein, wenn beide Indikatrizen sich umkehren. Wenn dagegen eine von \NFolio{9}{37}beiden Indikatrizen erhalten bleibt, die andere sich umkehrt, so gelangt man nach Durchlaufen von \(l\) auf die entgegengesetzte Seite der \(\mathfrak M^{(n-1)}\).}\footnote{Auf diesen Satz bezieht sich die Bemerkung auf S. 283, Zeile 13 meiner oben zitierten Arbeit.}

An diese Überlegungen schließen sich eine Reihe weiterer Fragen an, von denen einige hier besprochen werden sollen. So liegt es nahe, nachdem in der „\emph{Seite}“ \emph{eine Beziehung zwischen einer \(\mathfrak M^{(n-1)}\) und einer \(\mathfrak M^{(n)}\)} erkannt ist, analoge Beziehungen zwischen Mannigfaltigkeiten zu suchen, bei denen die Dimensionsdifferenz \(>1\) ist. Solche sind in der Tat vorhanden. Haben wir z. B. in einer \(\mathfrak M^{(3)}\) eine Linie, so können wir diese an jeder Stelle in dem einen oder andern Sinne \emph{umkreisen}; und wenn wir uns für einen bestimmten Sinn entschieden haben, so können wir ihn längs der Linie kontinuierlich fortsetzen. Ist die Linie geschlossen, so entsteht die Frage, \emph{ob nach vollzogenem Umlauf der Sinn der Umkreisung mit dem ursprünglichen übereinstimmt oder nicht.} Wie mit einer Linie innerhalb einer \(\mathfrak M^{(3)}\), so verhält es sich allgemein mit einer \(\mathfrak M^{(n-2)}\) innerhalb einer \(\mathfrak M^{(n)}\): an jeder Stelle können wir die \(\mathfrak M^{(n-2)}\) in zweierlei Sinne umkreisen. Es entspricht dies dem Umstand, daß die \(n\)-dimensionalen Zellen, welche mit einer \((n-2)\)-dimensionalen der \(\mathfrak M^{(n-2)}\) inzidieren, einen Zyklus bilden. Wir haben hier offenbar eine ganz ähnliche Erscheinung, wie bei der \Example{38}Indikatrix einer Flächenzelle, nur daß diese durch einen Zyklus von Elementen \emph{geringerer} Dimension bestimmt wird, während bei der Betrachtung der \(\mathfrak M^{(n-2)}\) innerhalb einer \(\mathfrak M^{(n)}\) der Zyklus von Elementen \emph{höherer} Dimension gebildet wird. Dementsprechend stellen wir dem bisherigen Begriff der Indikatrix, für den wir zur Unterscheidung bisweilen die Bezeichnung „\emph{untere Indikatrix}“ gebrauchen, den Begriff „\emph{obere Indikatrix}“ gegenüber. Wir wollen ferner die Indikatrix, welche wir bei der \(n\)-dimensionalen Zelle kennen lernten, eine \emph{\(n\)-dimensionale (untere) Indikatrix} nennen und diese Bezeichnungsweise entsprechend bei der oberen Indikatrix verwenden. Dann können wir an jeder Stelle einer \(\mathfrak M^{(n-k)}\), die innerhalb einer \(\mathfrak M^{(n)}\) liegt, (in bezug auf die \(\mathfrak M^{(n)}\)) zwei entgegengesetzte \emph{obere Indikatrizen \(k^{\text{ter}}\) Dimension unterscheiden}. Der Begriff \emph{Seite} fällt nunmehr unter den Begriff \emph{obere Indikatrix}: es ist \emph{Seite \(=\) obere Indikatrix erster Dimension}. Als Verallgemeinerung unseres obigen Satzes für eine innerhalb einer \(\mathfrak M^{(n)}\) liegende \(\mathfrak M^{(n-k)}\) ergibt sich nun leicht: \emph{Nach Durchlaufung einer geschlossenen in der \(\mathfrak M^{(n-k)}\) gelegenen Linie \(l\) bleibt die obere Indikatrix der \(\mathfrak M^{(n-k)}\) (in bezug auf die \(\mathfrak M^{(n)}\)) erhalten, oder sie kehrt sich um, je nachdem bei diesem Umlauf die (unteren) Indikatrizen von \(\mathfrak M^{(n-k)}\) und \(\mathfrak M^{(n)}\) gleiches oder verschiedenes Verhalten zeigen.}

\section*{III.}

In Ergänzung unserer bisherigen Betrachtungen seien hier \emph{diejenigen Eigenschaften polyedrischer Mannigfaltigkeiten} aufgestellt, \emph{welche für eine abstrakte Begründung der zuletzt angegebenen Sätze ausreichen:}

1. \emph{Eine polyedrische Mannigfaltigkeit ist ein endliches System von Elementen.}

2. \emph{Jedem Element \(a\) wird eine \emph{Dimension} \([a]\) zugeschrieben; dieselbe ist gleich einer der Zahlen \(0,1,\ldots n\).}

\NFolio{9}{38}3. \emph{Zwei Elemente \(a,b\) heißen entweder inzident} (in Zeichen \((a,b)=1\) oder \((b,a)=1\)) \emph{oder nicht inzident} (\((a,b)=0\) oder \((b,a)=0\)).

4. \emph{Ist \([a]=[b]\), so ist dann und nur dann \((a,b)=1\), wenn \(a=b\) ist; ist \((a,b)=1,(b,c)=1,[a]\ge[b]\ge[c]\), so ist \((a,c)=1\).}

5. \emph{Jedes Element erster Dimension (Strecke) ist mit zwei Elementen \(0^{\text{ter}}\) Dimension (Ecken), jedes Element \((n-1)^{\text{ter}}\) Dimension mit ein oder zwei Elementen \(n^{\text{ter}}\) Dimension inzident.}

Hieran schließt sich die S. 31 gegebene Definition der \emph{Randelemente}.

6. \emph{Ist \((a,b)=1,[a]=[b]+2\), so gibt es genau zwei Elemente \(x\), welche den Bedingungen \([x]=[b]+1,(a,x)=1,(b,x)=1\) genügen.}

Unter einem \emph{Weg} verstehen wir eine geordnete Folge von Elementen \(a_1,a_2,\ldots a_p\) derart, daß \((a_1,a_2)=1,(a_2,a_3)=1,\ldots(a_{p-1},a_p)=1\) ist. Bezeichnet \(\mathfrak S\) ein Teilsystem von \(\mathfrak M^{(n)}\) oder auch das ganze System, so heißt \(\mathfrak S\) \emph{zusammenhängend}, wenn zu je zwei Elementen \(a,b\) allemal ein Weg mit \(a\) als Anfangs-, \(b\) als Endelement gefunden werden kann. Dann schließen sich an die bisherigen Bedingungen die folgenden:

7. \emph{\(\mathfrak M^{(n)}\) ist ein zusammenhängendes System.}

8. \emph{Ist \([a]\ge2\)} (bzw. \([b]\le n-2\)), \emph{so existieren Elemente} (d. h. es existiert wenigstens ein Element) \(x\), \emph{welche den Bedingungen \([x]<a,(a,x)=1\)} (bzw. \([x]>b,(b,x)=1\))\Sic{9-3} \emph{genügen, und diese Elemente bilden ein zusammenhängendes System.}

Im Falle \(n=2\) stellen die unter 1. bis 8. gemachten Angaben ein \emph{vollständiges} System von Grundbegriffen und Axiomen dar. Ist \(n>2\), so schließt sich der Bedingung 8. zunächst die folgende an:

9. \emph{Ist \((a,b)=1,[a]\ge[b]+3\), so existieren Elemente \(x\), welche den Bedingungen \((a,x)=1,(b,x)=1,[a]>[x]>[b]\) genügen; dieselben bilden ein zusammenhängendes System.}\footnote{Nunmehr ist es leicht, auch die für \(\mathfrak M^{(3)}\) vorauszusetzenden Eigenschaften \emph{vollständig} anzugeben. Formal am einfachsten gelangt man hierzu, wenn man den bisherigen Bedingungen noch die folgenden hinzufügt: Im Falle \([a]=3\) soll \(\displaystyle\sum_b(a,b)\cdot(-1)^{[b]}=1\), im Falle \([a]=0\) soll \(\displaystyle\sum(a,b)\cdot(-1)^{[b]}=0\) oder \(=-1\) sein, je nachdem \(a\) Randelement ist oder nicht.}

Wir führen nun einige weitere Bezeichnungen ein. Ein Weg \(a_1,a_2,\ldots a_p\), bei welchem das letzte Element \(a_p\) mit dem ersten \(a_1\) übereinstimmt, soll auch als \emph{geschlossener Weg} gelten können. Dann ist \(p-1\) die Zahl seiner Elemente, und wir unterscheiden den Weg von den Wegen nicht, welche durch zyklische Vertauschung aus ihm hervorgehn. --- Sind zwei Elemente \(a_{k-1}\) und \(a_{k+1}\) eines geschlossenen Weges \(w\) mit einander inzident, so ergibt die Fortlassung des Elementes \(a_k\) einen neuen geschlossenen Weg \(w'\); \(w\) und \(w'\) heißen \emph{Nachbarwege}. Den (einmaligen oder wiederholten) Übergang aus einem Wege zu einem benachbarten, bezeichnen wir als \emph{stetige Variation des Weges}; Wege, die durch stetige Variation aus einander hervorgehen, werden auch als \emph{homotop} bezeichnet. Ein einzelnes Element soll auch als geschlossener Weg angesehen werden dürfen. Alle geschlossenen Wege, welche sich auf ein einziges Element zusammenziehen lassen (hierher gehören z. B. alle, welche aus zwei oder drei \NFolio{9}{39}Elementen bestehen), sind (wie aus 7. folgt) unter einander homotop. Wir sagen: sie sind \emph{homotop} 0.

Ein System von Elementen der \(\mathfrak M^{(n)}\) soll \emph{Inzidenzgruppe} heißen, wenn es entweder nur aus einem einzigen Element oder aus mehreren Elementen besteht, die alle mit einander inzident sind. Eine Inzidenzgruppe kann höchstens \(n+1\) Elemente enthalten; sie heißt \emph{total}, wenn sie so viele enthält, sonst \emph{partiell}. Zwei totale Inzidenzgruppen sollen \emph{benachbart} heißen, wenn sie \(n\) Elemente gemein haben, sich also nur in einem unterscheiden. Ein System \(\sigma\) totaler Inzidenzgruppen nennen wir \emph{zusammenhängend}, wenn man von irgend einer zugehörigen Inzidenzgruppe ausgehend und immer zu Nachbargruppen (innerhalb \(\sigma\)) fortschreitend zu jeder andern Gruppe von \(\sigma\) gelangen kann. Die totalen Inzidenzgruppen, welche eine gegebene partielle enthalten, bilden, wie aus den Bedingungen 1. bis 9. gefolgert werden kann, allemal ein zusammenhängendes System.

Wir kommen nun zur \emph{Indikatrix}. Nach den früheren Erklärungen hätten wir einem Element \(a^{(n)}\) eine bestimmte Indikatrix dadurch zu erteilen, daß wir ein mit \(a^{(n)}\) inzidentes Element \(a^{(n-1)}\) wählen und diesem eine bestimmte Indikatrix geben. Dies geschieht aber wieder, indem ein mit \(a^{(n-1)}\) inzidentes Element \(a^{(n-2)}\) gewählt wird usf. Schließlich steigen wir so bis zu einer „Strecke“ \(a^{(1)}\) herab, deren Indikatrix nun durch die Angabe einer ihrer Ecken \(a^{(0)}\), (wir wollen ein für allemal festsetzen) derjenigen bestimmt wird, die als Anfangspunkt gelten soll. So würde also die Indikatrix von \(a^{(n)}\) durch eine totale, \(a^{(n)}\) enthaltende Inzidenzgruppe bestimmt werden. Die Möglichkeit aber, nach dem früher angegebenen Prinzip zwei Indikatrizen von \(a^{(n)}\) auseinander zu halten, \emph{läßt sich} (wenn \(n\ge3\)) \emph{nicht aus den Daten 1. bis 9. ableiten}, sondern ist als weitere bei der Definition der Mannigfaltigkeiten vorauszusetzende Eigenschaft zu formulieren. Indem wir gleich die duale Eigenschaft hinzufügen, sprechen wir die neue Bedingung so aus:

10. \emph{Die totalen Inzidenzgruppen, welche ein gegebenes Element \(a^{(n)}\) bzw. \(a^{(0)}\) enthalten, zerfallen in zwei Klassen derart, daß je zwei benachbarte allemal verschiedenen Klassen angehören.}

Ist nun \(a\) ein Element von \(\mathfrak M^{(n)}\), dessen Dimension \(>0\) und \(<n\) ist, so gehören zu \(a\) zwei Systeme \(a_u\) und \(a_o\) partieller Inzidenzgruppen, die so definiert sind: \(a_u\) (bzw. \(a_o\)) besteht aus denjenigen Inzidenzgruppen von je \([a]+1\) (bzw. \(n-[a]+1\)) Elementen, welche das Element \(a\) und außerdem nur Elemente enthalten, deren Dimension \(<[a]\) (bzw. \(>[a]\)) ist. Aus 10. folgt leicht, daß auch jedes der Systeme \(a_u\) und \(a_o\) in zwei Klassen \(a'_u\) und \(a''_u\) (bzw. \(a'_o\) und \(a''_o\)) zerfällt, derart, daß benachbarte Gruppen, d. h. solche, die sich nur um ein Element unterscheiden, verschiedenen Klassen angehören.\footnote{Im Falle, daß \([a]=n-1\) und \(a\) ein Randelement ist, besteht \(a_o\) allerdings nur aus einer einzigen Gruppe, doch empfiehlt es sich, auch in diesem Falle zwei Klassen \(a'_o\) und \(a''_o\) zu zählen, von denen allerdings eine leer ausgeht. Ähnliche Festsetzungen sind im Folgenden zu beachten.}

Wir nennen \(a'_u\) und \(a''_u\) \emph{die beiden unteren}, \(a'_o\) und \(a''_o\) \emph{die beiden oberen Indikatrizen des Elementes \(a\)}. Jede totale, \(a\) enthaltende Inzidenzgruppe „gehört“ zu einer der Indikatrizen \(a'_u,a''_u\), insofern als nach Weglassung derjenigen ihrer Elemente, deren Dimension \(>[a]\) ist, eine zu \(a'_u\) oder \(a''_u\) gehörige Inzidenzgruppe zurückbleibt. Analoges gilt für \(a'_o\) und \(a''_o\). --- Als weitere Folge \NFolio{9}{40}der bisherigen Annahmen ergibt sich dann ganz allgemein: Diejenigen totalen Inzidenzgruppen, welche eine gegebene partielle enthalten, zerfallen in zwei Klassen derart, daß benachbarte Gruppen verschiedenen Klassen angehören.

Besteht die partielle Inzidenzgruppe aus einem einzigen Element \(a\), so bezeichnen wir die beiden Klassen auch als \emph{„die beiden Indikatrizen der Mannigfaltigkeit \(\mathfrak M^{(n)}\) an der Stelle \(a\)“}. --- Wie man sogleich sieht, stimmen im Falle \([a]=n\) bzw. \([a]=0\) die beiden Indikatrizen von \(\mathfrak M^{(n)}\) an der Stelle \(a\) mit den beiden unteren bzw. oberen Indikatrizen des Elementes \(a\) überein; im Falle \(n>[a]>0\) repräsentieren diejenigen totalen Inzidenzgruppen, welche (zugleich) zu \(a'_u\) und \(a'_o\) oder zu \(a''_u\) und \(a''_o\) gehören, die eine, diejenigen, welche zu \(a'_u\) und \(a''_o\) oder zu \(a''_u\) und \(a'_o\) gehören, die andere Indikatrix von \(\mathfrak M^{(n)}\) an der Stelle \(a\).

Es seien nun \(a\) und \(b\) irgend zwei inzidente Elemente, \(a',a''\) bzw. \(b',b''\) die beiden Indikatrizen von \(\mathfrak M^{(n)}\) an der Stelle \(a\) bzw. \(b\), endlich seien \(c'\) und \(c''\) die beiden Klassen, in welche das System der totalen, \(a\) und \(b\) zugleich enthaltenden Inzidenzgruppen von \(\mathfrak M^{(n)}\) zerfällt. Dann gehören die Gruppen der Klasse \(c'\) sämtlich zu einer und derselben Indikatrix von \(a\) und ebenso sämtlich zu einer und derselben Indikatrix von \(b\). Nehmen wir an, sie gehörten zu den Indikatrizen \(a'\) und \(b'\), dann besteht \(c'\) (bzw. \(c''\)) aus denjenigen totalen Inzidenzgruppen, welche sowohl zu \(a'\) als auch zu \(b'\) (bzw. sowohl zu \(a''\) als auch zu \(b''\)) gehören. Wir sagen: der Weg von \(a\) nach \(b\) führt die Indikatrix \(a'\) in \(b'\), die Indikatrix \(a''\) in \(b''\) über. Damit ist die \emph{Fortsetzung der Indikatrix} definiert. --- Die eingeführten Bezeichnungen rechtfertigen sich durch den leicht zu beweisenden Satz: \emph{Wenn auf dem geschlossenen Wege \(w\) die Indikatrix sich umkehrt} (bzw. nicht umkehrt), \emph{so gilt dasselbe für alle Wege, die aus \(w\) durch stetige Variation hervorgehen.}

Lassen sich alle totalen Inzidenzgruppen der \(\mathfrak M^{(n)}\) so in zwei Klassen einteilen, daß benachbarte allemal verschiedenen Klassen angehören, so haben wir eine \(\mathfrak M^{(n)}\) mit \emph{nicht umkehrbarer Indikatrix}. Andernfalls gibt es Wege, auf denen sich die Indikatrix umkehrt. In diesem Falle können wir die Indikatrizen \(a',a''\), welche \(a\)\Sic{9-4} an den verschiedenen Stellen \(a\) besitzt als \emph{Elemente einer neuen Mannigfaltigkeit} \(\mathfrak M_1^{(n)}\) auffassen, indem wir festsetzen, daß allgemein \([a']=[a'']=[a]\) und \((a',b')\) dann und nur dann \(=1\) sein soll, wenn \((a,b)=1\) ist und überdies der von \(a\) nach \(b\) führende Weg die Indikatrix \(a'\) in die Indikatrix \(b'\) überführt. Die Mannigfaltigkeit \(\mathfrak M_1^{(n)}\) hat stets eine nicht umkehrbare Indikatrix und ihre Charakteristik ist doppelt so groß wie die von \(\mathfrak M^{(n)}\). --- Wichtig wird dieser Verdoppelungsprozeß dadurch, daß er, auf zwei homöomorphe Mannigfaltigkeiten \(\mathfrak M^{(n)},\mathfrak P^{(n)}\) angewendet, stets wieder zu zwei homöomorphen Mannigfaltigkeiten \(\mathfrak M_1^{(n)},\mathfrak P_1^{(n)}\) führt, sodaß also jedem Typus mit umkehrbarer Indikatrix ein solcher mit nicht umkehrbarer entspricht.\footnote{Der Beweis für diese letzte Behauptung kann natürlich, wenn \(n>2\), nicht auf Grund der Eigenschaften 1. bis 10. erbracht werden, da schon die Definition des Homöomorphismus noch auf weiteren Eigenschaften beruht. Im übrigen begegnet man beim Beweise natürlich keinen weiteren Schwierigkeiten als denen, die der Definition des Homöomorphismus im Wege stehen. Vgl. S. 32 Anm. Daß, falls \(\mathfrak M^{(n)}\) und \(\mathfrak P^{(n)}\) durch die Dehn-Heegaardschen internen Transformationen auseinander ableitbar sind, dies auch für \(\mathfrak M_1^{(n)}\) und \(\mathfrak P_1^{(n)}\) gilt, ist leicht zu sehen.} Dieses Entsprechen ist bei den geschlossenen Flächen (\(\mathfrak M^{(2)}\)) ein \NFolio{9}{41}ein-eindeutiges, da hier die verschiedenen Typen durch die Charakteristik vollständig auseinander gehalten werden, und diese bei den Typen mit umkehrbarer Indikatrix alle Werte \(\le1\), bei den andern alle graden Werte \(\le2\), also die doppelten jener annimmt.

Es sei \(\mathfrak M^{(\nu)}\) (\(\nu=n-k,\ 0<k<n\)) eine in der \(\mathfrak M^{(n)}\) gelegene Mannigfaltigkeit; d. h. es sei \(\mathfrak M^{(\nu)}\) ein Teilsystem von \(\mathfrak M^{(n)}\), bestehend aus Elementen \(0^{\text{ter}}\) bis \(\nu^{\text{ter}}\) Dimension, welche den Bedingungen 1. bis 10. genügen, wofern man darin \(n\) durch \(\nu\), \(\mathfrak M^{(n)}\) durch \(\mathfrak M^{(\nu)}\) ersetzt.\footnote{Der obigen Erklärung zufolge würde \(\mathfrak M^{(\nu)}\) in \(\mathfrak M^{(n)}\) singularitätenfrei sein. Diese Voraussetzung ist für das folgende unnötig und nur der größeren Anschaulichkeit wegen gemacht. Man kann allgemein \(\mathfrak M^{(\nu)}\) als die Abbildung einer \(\mathfrak P^{(\nu)}\) (deren Elemente von denen der \(\mathfrak M^{(n)}\) verschieden sind) auf die \(\mathfrak M^{(n)}\) auffassen, wobei folgende Regeln festzuhalten sind (vgl. Enzyklopädie III AB 3 Nr. 6): Jedem Element von \(\mathfrak P^{(\nu)}\) entspricht ein Element derselben Dimension von \(\mathfrak M^{(n)}\); inzidenten Elementen von \(\mathfrak P^{(\nu)}\) entsprechen inzidente von \(\mathfrak M^{(n)}\); zwei verschiedenen Elementen von \(\mathfrak P^{(\nu)}\), welche mit demselben \(\nu\)-dimensionalen Element inzident sind, entsprechen verschiedene Elemente von \(\mathfrak M^{(n)}\).} Es sei ferner \(w\) ein geschlossener, aus Elementen von \(\mathfrak M^{(\nu)}\) bestehender Weg, und es seien \(a\) und \(b\) zwei auf einander folgende Elemente von \(w\). An der Stelle \(a\) besitzt \(\mathfrak M^{(n)}\) zwei Indikatrizen \(a',a''\), ebenso \(\mathfrak M^{(\nu)}\) zwei Indikatrizen \(a'_1,a''_1\). Es bezeichne \(\mathfrak A\) das System derjenigen totalen Inzidenzgruppen, welche eine in bezug auf \(\mathfrak M^{(\nu)}\) totale Inzidenzgruppe mit dem Element \(a\) enthalten. Dann zerfällt \(\mathfrak A\) in vier Klassen: \(a'a'_1,a'a''_1,a''a'_1,a''a''_1\), welche so definiert sind: eine Inzidenzgruppe aus \(\mathfrak A\) zählt zur Klasse \(a'a'_1\), wenn sie selbst zur Indikatrix \(a'\) und die in ihr enthaltene, in bezug auf \(\mathfrak M^{(\nu)}\) totale Inzidenzgruppe zu \(a'_1\) gehört, usf. Diese vier Klassen fassen wir zu zwei und zwei zu Doppelklassen, nämlich \(a'a'_1+a''a''_1\) und \(a'a''_1+a''a'_1\) zusammen. Zwei benachbarte Inzidenzgruppen aus \(\mathfrak A\) gehören zu derselben oder zu verschiedenen Doppelklassen, je nachdem die Dimension der Elemente, in denen sie sich unterscheiden \(\le\nu\) oder \(>\nu\) ist. Ist daher \(\mathfrak a\) irgend ein \(\nu\)-dimensionales mit \(a\) inzidentes Element von \(\mathfrak M^{(\nu)}\), so entsprechen seine beiden oberen Indikatrizen \(\mathfrak a'_o\) und \(\mathfrak a''_o\) den beiden Doppelklassen in der Weise, daß alle \(\mathfrak a\) enthaltenden Inzidenzgruppen aus \(\mathfrak A\), welche zu \(\mathfrak a'_o\) gehören, in der einen, alle, welche zu \(\mathfrak a''_o\) gehören, in der anderen Doppelklasse enthalten sind. Hiernach sprechen wir von den beiden oberen Indikatrizen von \(\mathfrak M^{(\nu)}\) in bezug auf \(\mathfrak M^{(n)}\) an der Stelle \(a\) und bezeichnen dieselben durch die Doppelklassen \(a'a'_1+a''a''_1\) und \(a'a''_1+a''a'_1\), indem wir unter der Bezeichnung „obere Indikatrix \(a'a'_1+a''a''_1\)“ diejenigen oberen Indikatrizen der mit \(a\) inzidenten \(\nu\)-dimensionalen Elemente von \(\mathfrak M^{(\nu)}\) zusammenfassen, welche der Doppelklasse \(a'a'_1+a''a''_1\) entsprechen. Wenn beim Fortschreiten vom Element \(a\) zum folgenden Element \(b\) des Weges \(w\) die Indikatrizen \(a',a'',a'_1,a''_1\) bzw. in \(b',b'',b'_1,b''_1\) übergehen, so sagen wir: die obere Indikatrix (Doppelklasse) \(a'a'_1+a''a''_1\) geht in die obere Indikatrix (Doppelklasse) \(b'b'_1+b''b''_1\) über. Wesentlich ist dabei, daß ein \(\nu\)-dimensionales Element \(\mathfrak c\), welches mit \(a\) und \(b\) zugleich inzident ist, in \(a'a'_1+a''a''_1\) allemal dieselbe obere Indikatrix wie in \(b'b'_1+b''b''_1\) hat.

Unser oben (S. 37) über das Verhalten der oberen Indikatrix von \(\mathfrak M^{(\nu)}\) beim Durchlaufen eines geschlossenen Weges ausgesprochener Satz erscheint hier als unmittelbare Folge der letzten Definitionen und hat bei dieser Fassung \NFolio{9}{42}die Eigenschaften 1. bis 10. der \(\mathfrak M^{(n)}\) zur alleinigen Voraussetzung, gilt daher nicht nur für Mannigfaltigkeiten (da diese durch die Eigenschaften 1. bis 10. nicht vollständig charakterisirt sind) sondern auch für allgemeinere Komplexe.

Wollen wir aber --- indem wir uns jetzt auf den Fall \(\nu=n-1\) beschränken --- nachweisen, daß sich der Begriff \emph{„obere Indikatrix der \(\mathfrak M^{(n-1)}\)“} nach der \emph{jetzigen} Fassung mit dem Begriff \emph{„Seite“} deckt, falls wir die Seite wie früher (S. 36) definieren, so müssen wir noch \emph{von einer weiteren Eigenschaft der \(\mathfrak M^{(n)}\) Gebrauch machen}, die es zum Ausdruck bringt, \emph{daß überhaupt an jeder Stelle der \(\mathfrak M^{(n-1)}\) zwei Seiten unterschieden werden können.} Behalten wir unsere letzten Bezeichnungen bei, so wird jedem mit \(a\) inzidenten \((n-1)\)-dimensionalen Element \(\mathfrak a\) von \(\mathfrak M^{(n-1)}\) durch die Doppelklasse \(a'a'_1+a''a''_1\) eine bestimmte obere Indikatrix und damit ein bestimmtes der beiden mit \(\mathfrak a\) inzidenten \(n\)-dimensionalen Elemente zugeordnet. So entspricht der Doppelklasse \(a'a'_1+a''a''_1\) ein System \(\mathfrak T'\), bestehend aus einem oder mehreren Elementen von \(n\)-Dimensionen.\footnote{Läßt man zu, daß \((n-1)\)-dimensionale Zellen von \(\mathfrak M^{(n-1)}\) der Berandung von \(\mathfrak M^{(n)}\) angehören, so kann \(\mathfrak T'\) auch leer ausgehen.} Ein analoges System \(\mathfrak T''\) entspricht der Doppelklasse \(a'a''_1+a''a'_1\). Bezeichnet \(\mathfrak S\) das System derjenigen mit \(a\) inzidenten Elemente von \(\mathfrak M^{(n)}\), welche nicht zu \(\mathfrak M^{(n-1)}\) gehören\footnote{Dabei ist vorausgesetzt, daß \(a\) nicht Randelement von \(\mathfrak M^{(n-1)}\) ist; andernfalls hat man in \(\mathfrak S\) nur diejenigen Elemente aufzunehmen, welche, ohne zu \(\mathfrak M^{(n-1)}\) zu gehören, außer mit \(a\) noch mit einem Element von \(\mathfrak M^{(n-1)}\) inzident sind, das selbst mit \(a\) inzident und nicht Randelement von \(\mathfrak M^{(n-1)}\) ist.}, so sind \(\mathfrak T'\) und \(\mathfrak T''\) Teilsysteme von \(\mathfrak S\). Auf Grund der Eigenschaften 1. bis 10. läßt sich nun leicht beweisen, daß die Elemente von \(\mathfrak T'\) (ebenso die von \(\mathfrak T''\)) innerhalb \(\mathfrak S\) mit einander zusammenhängen. Da ferner jedes Element von \(\mathfrak S\) mit gewissen Elementen von \(\mathfrak T'\) oder \(\mathfrak T''\) inzident ist, so folgt, daß das System \(\mathfrak S\), sofern es nicht zusammenhängend ist, nur in zwei Systeme \(\mathfrak S'\) und \(\mathfrak S''\) zerfällt, deren jedes zusammenhängend ist und von denen das eine \(\mathfrak T'\), das andere \(\mathfrak T''\) enthält. \emph{Daß \(\mathfrak S\) aber wirklich zerfällt, ist hier als neue, von 1. bis 10. unabhängige Eigenschaft der Mannigfaltigkeiten einzuführen.} \(\mathfrak S'\) und \(\mathfrak S''\) repräsentieren \emph{die beiden Seiten von \(\mathfrak M^{(n-1)}\) an der Stelle \(a\)}, sie entsprechen den beiden oberen Indikatrizen. Sind ferner \(\mathfrak U'\) und \(\mathfrak U''\) die beiden Seiten von \(\mathfrak M^{(n-1)}\) an der folgenden Stelle \(b\) des Weges, und sind die \(\mathfrak S'\) und \(\mathfrak U'\) entsprechenden oberen Indikatrizen solche, die beim Fortschreiten von \(a\) nach \(b\) ineinander übergehn, so hat \(\mathfrak S'\) mit \(\mathfrak U'\), \(\mathfrak S''\) mit \(\mathfrak U''\), nicht aber \(\mathfrak S'\) mit \(\mathfrak U''\) oder \(\mathfrak S''\) mit \(\mathfrak U'\) gewisse Elemente gemein, so daß also auch der Fortsetzung der oberen Indikatrix die Fortsetzung der Seite in dem früher definierten Sinne entspricht.

\section*{IV.}

Unter den vielen Operationen, mittels deren man aus gegebenen Mannigfaltigkeiten neue ableiten kann, ist eine besonders bemerkenswert, die wir als \emph{Multiplikation} bezeichnen wollen. Fassen wir die Mannigfaltigkeiten als \emph{kontinuierliche Gebilde} auf, so besteht die Multiplikation zweier Mannigfaltigkeiten \(\mathfrak A\) und \(\mathfrak B\) darin, \emph{daß jede Kombination aus einem Element (Punkt) \NFolio{9}{43}von \(\mathfrak A\) und einem von \(\mathfrak B\) als Element einer neuen kontinuierlichen Mannigfaltigkeit \(\mathfrak A\cdot\mathfrak B\) angesehn wird}, deren Dimension gleich der Summe der Dimensionen von \(\mathfrak A\) und \(\mathfrak B\) ist. Für die Multiplikation gelten das kommutative und das assoziative Gesetz. Natürlich sind die meisten Mannigfaltigkeiten nicht in solche niedrigerer Dimensionen zerlegbar. Die einfachsten zerlegbaren Mannigfaltigkeiten sind die vom Typus der Zellen. Bezeichnet \(\mathfrak Z_n\) den Typus der \(n\)-dimensionalen Zelle, so hat man
\[ \mathfrak Z_p\cdot\mathfrak Z_q=\mathfrak Z_{p+q},\qquad \mathfrak Z_n=\mathfrak Z_1^n. \]
Es entspricht dies ganz der gewöhnlichen Auffassung des Rechtecks als Produktes zweier, des Quaders als Produktes dreier Strecken usf., nur daß von einer Unterscheidung homöomorpher Mannigfaltigkeiten abgesehen wird. Bezeichnen wir mit \(\mathfrak K_n\) die sphärische Mannigfaltigkeit von \(n\) Dimensionen, so stellen
\[ \mathfrak Z_1^2,\qquad \mathfrak Z_1\mathfrak K_1,\qquad \mathfrak K_1^2 \]
die einzigen zerlegbaren Flächen dar, Typen, die durch das Rechteck, den Mantel eines (begrenzten) Zylinders, die Ringfläche repräsentiert werden. Vom Typus der letzteren ist auch die Regelfläche \(\mathfrak F\) zweiten Grades. Die auf \(\mathfrak F\) gelegenen Regelscharen \(\mathfrak R,\mathfrak R'\) stellen Mannigfaltigkeiten vom Typus \(\mathfrak K_1\) dar, und jeder Punkt von \(\mathfrak F\) stellt als Schnittpunkt zweier Geraden eine Kombination von einem Element aus \(\mathfrak R\) und einem Element aus \(\mathfrak R'\) dar. Fassen wir aber eine (allgemeine) Fläche \(\mathfrak F\) vom zweiten Grade als komplexe Punktmannigfaltigkeit auf, so ist \(\mathfrak F\) vierdimensional, die Regelscharen \(\mathfrak R,\mathfrak R'\) sind zweidimensional und zwar vom Typus \(\mathfrak K_2\), so daß \(\mathfrak F\) den Typus \(\mathfrak K_2^2\) hat. Einen einfachen Repräsentanten desselben Typus stellt uns im projektiven Raum die Mannigfaltigkeit der reellen, orientierten d. h. mit Richtungssinn versehenen Geraden dar. Bedienen wir uns nämlich Plückerscher Koordinaten
\[ l_{23},l_{31},l_{12},l_{14},l_{24},l_{34} \qquad (l_{23}l_{14}+l_{31}l_{24}+l_{12}l_{34}=0), \]
so stellen zwei Systeme \(l_{pq},l'_{pq}\) dann dasselbe Element dar, wenn sie sich nur um einen \emph{positiven} Proportionalitätsfaktor unterscheiden, bei Unterscheidung um einen negativen haben wir dieselbe Gerade, aber mit verschiedenem Richtungssinn. Zwischen der Mannigfaltigkeit \(\mathfrak M\) der orientierten Geraden und der komplexen Punktmannigfaltigkeit der Fläche zweiten Grades \(\mathfrak F\), welcher wir die Gleichung
\[ x_1^2+x_2^2+x_3^2+x_4^2=0 \]
geben können, erhalten wir eine ein-eindeutige, stetige Beziehung, wenn wir dem Punkt \(\lambda x_1,\) \(\lambda x_2,\) \(\lambda x_3,\) \(\lambda x_4\) von \(\mathfrak F\) das Element
\[ l_{pq}=\lambda\lambda'(x_p x'_q-x_q x'_p)\cdot i \]
von \(\mathfrak M\) zuordnen, unter \(\lambda',x'_p,x'_q\) die zu \(\lambda,x_p,x_q\) konjugiert-komplexen Zahlen, unter \(i\) die imaginäre Einheit verstehend. Zwei konjugiert-komplexen Punkten von \(\mathfrak F\) entspricht dieselbe Gerade, aber mit verschiedenem Richtungssinn.

Ein Beispiel für eine zerlegbare Mannigfaltigkeit von fünf Dimensionen liefern uns die (reellen) Flächenelemente im projektiven Raum, wenn man \NFolio{9}{44}unter Flächenelement die Kombination aus einer Ebene mit einem auf ihr liegenden Punkt versteht. Setzen wir nämlich
\[\left\{ \begin{aligned} u_1&=\lambda_3x_2-\lambda_2x_3+\lambda_1x_4\\ u_2&=-\lambda_3x_1+\lambda_1x_3+\lambda_2x_4\\ u_3&=\lambda_2x_1-\lambda_1x_2+\lambda_3x_4\\ u_4&=-\lambda_1x_1-\lambda_2x_2-\lambda_3x_3 \end{aligned} \right. , \tag{1}\]
so wird
\[ u_1^2+u_2^2+u_3^2+u_4^2 =(\lambda_1^2+\lambda_2^2+\lambda_3^2)(x_1^2+x_2^2+x_3^2+x_4^2) \tag{2}\]
\[ u_1x_1+u_2x_2+u_3x_3+u_4x_4=0. \tag{3}\]
Gleichung (2) zeigt, daß bei Beschränkung auf reelle Größen, wenn, wie hier stets vorausgesetzt werden soll, weder die \(\lambda_k\) (\(k=1,2,3\)) noch die \(x_k\) (\(k=1,2,3,4\)) sämtlich verschwinden, auch die \(u_k\) nicht sämtlich verschwinden können. Daraus folgt weiter, daß bei festgehaltenen \(x_k\) linear unabhängigen Systemen \(\lambda_k\) auch linear unabhängige Systeme \(u_k\) entsprechen, ferner, daß durch die Gleichungen (1) wenn wir die \(\lambda_k\) variieren, alle Lösungen \(u_k\) der Gleichung (3) dargestellt werden. Wenn man daher \(x_k\) bezw. \(u_k\) als Koordinaten eines Punktes \(x\) bezw. einer Ebene \(u\) im projektiven Raum, die \(\lambda_k\) als Koordinaten eines Punktes \(\lambda\) in einer projektiven Ebene deutet, so stellt (3) die Bedingung dafür dar, daß \(x\) und \(u\) ein Flächenelement \((x\mid u)\) bestimmen. Aus dem Vorhergehenden folgt, daß die Gleichungen (1) eine ein-eindeutige Beziehung vermitteln zwischen den Kombinationen aus einem \(x\) und einem \(\lambda\) einerseits, den Flächenelementen \((x\mid u)\) andererseits. Werden also durch \(\mathfrak R_2\) und \(\mathfrak R_3\) die Typen bezeichnet, welche die Punktmannigfaltigkeiten der projektiven Ebene und des projektiven Raumes repräsentieren, so ist das System der Flächenelemente im projektiven Raum vom Typus \(\mathfrak R_2\cdot\mathfrak R_3\).

Ausgehend von der Gleichung \(\mathfrak Z_p\cdot\mathfrak Z_q=\mathfrak Z_{p+q}\) gelangen wir zu folgender Festsetzung der \emph{Multiplikation polyedrischer Mannigfaltigkeiten} \(\mathfrak A,\mathfrak B\) von \(m\) bezw. \(n\) Dimensionen:

Das Produkt \(\mathfrak A\cdot\mathfrak B=\mathfrak B\cdot\mathfrak A=\mathfrak C\) bezeichnet eine polyedrische Mannigfaltigkeit von \(m+n\) Dimensionen. Die Elemente von \(\mathfrak C\) werden durch die Kombinationen (Produkte) \(ab=ba\) aus je einem Element \(a\) von \(\mathfrak A\) und einem Element \(b\) von \(\mathfrak B\) bezeichnet. Es ist \([ab]=[a]+[b]\). Ist \([ab]\ge[a_1b_1]\), so ist \((ab,a_1b_1)=(a_1b_1,ab)=1\), wenn \((a,a_1)=1,(b,b_1)=1,[a]\ge[a_1],[b]\ge[b_1]\) ist; sonst ist \((ab,a_1b_1)=(a_1b_1,ab)=0\).

Man überzeugt sich leicht, daß das System \(\mathfrak C\) die im Abschnitt III aufgeführten Eigenschaften 1. bis 10. besitzen muß, sofern man nur eben diese bei \(\mathfrak A\) und \(\mathfrak B\) voraussetzt. Bei den Eigenschaften 1. bis 9. ergibt sich dies fast unmittelbar; zum Nachweis von 10. empfiehlt es sich, die totalen Inzidenzgruppen von \(\mathfrak C\) in zwei „Kategorien“ \(\varkappa',\varkappa''\) einzuteilen. Es sei nämlich \(\mathfrak c\) eine solche Gruppe, sie bestehe aus den Elementen \(c^{(0)},c^{(1)},\ldots c^{(m+n)}\), und es sei \(c^{(k)}=a_k\cdot b_k\) (\(k=0,\cdots m+n\)), wo \(a_k\) zu \(\mathfrak A\), \(b_k\) zu \(\mathfrak B\) gehört. Dann ist zu unterscheiden, ob die Summe \(\sum\limits_{k=0}^{m+n}[a_k]\) gerade oder ungerade ist, und hiernach \NFolio{9}{45}die Einteilung in die beiden Kategorien zu treffen. Wir hätten ebenso gut die Summe \(\sum\limits_{k=0}^{m+n}[b_k]\) bei der Einteilung zugrunde legen können; da aber
\[ \begin{aligned} \sum_{k=0}^{m+n}[a_k]+\sum_{k=0}^{m+n}[b_k] &=\sum_{k=0}^{m+n}[a_k]+[b_k] =\sum_{k=0}^{m+n}[c^{(k)}]\\ &=\sum_{k=0}^{m+n}k =\frac{(m+n)(m+n-1)}{2}\Sic{9-5}, \end{aligned} \]
also konstant ist, so erhalten wir beidemal dieselbe Einteilung. Unter den Elementen \(a_k\) sind \(m+1\) verschieden, sie bilden eine totale Inzidenzgruppe \(\mathfrak a\) von \(\mathfrak A\), ebenso die Elemente \(b_k\) eine solche \(\mathfrak b\) von \(\mathfrak B\). Nennen wir \(\mathfrak a\) und \(\mathfrak b\) die \emph{Komponenten} von \(\mathfrak c\), so hat zwar jede totale Inzidenzgruppe von \(\mathfrak C\) zwei bestimmte Komponenten, aber dieselben beiden Komponenten kommen verschiedenen totalen Inzidenzgruppen von \(\mathfrak C\) zu. Es sei jetzt \(c=ab\) irgend ein Element von \(\mathfrak C\), \(\gamma\) das System derjenigen totalen Inzidenzgruppen von \(\mathfrak C\), welche das Element \(c\) enthalten, endlich mögen \(a',a''\) bezw. \(b',b''\) die Indikatrizen bezeichnen, welche \(\mathfrak A\) bezw. \(\mathfrak B\) an der Stelle \(a\) bezw. \(b\) hat. Bei jeder Gruppe aus \(\gamma\) ist zu unterscheiden, ob ihre erste Komponente zu \(a'\) oder \(a''\), ob ihre zweite zu \(b'\) oder \(b''\), ob sie selbst zur Kategorie \(\varkappa'\) oder \(\varkappa''\) gehört. Das System \(\gamma\) zerfällt demgemäß in acht Systeme, welche durch die Symbole
\[ \begin{gathered} a'b'\varkappa',\ a'b'\varkappa'',\ a'b''\varkappa',\ a'b''\varkappa'',\\ a''b'\varkappa',\ a''b'\varkappa'',\ a''b''\varkappa',\ a''b''\varkappa'' \end{gathered} \]
gekennzeichnet sind. Sind \(\mathfrak c_1\) und \(\mathfrak c_2\) zwei benachbarte Inzidenzgruppen aus \(\gamma\), so findet man leicht, daß nur die beiden Fälle möglich sind: entweder stimmen \(\mathfrak c_1\) und \(\mathfrak c_2\) in beiden Komponenten überein --- dann gehören sie verschiedenen Kategorien an; oder \(\mathfrak c_1\) und \(\mathfrak c_2\) stimmen in einer Komponente überein, während die andern benachbart sind --- dann gehören sie zu derselben Kategorie. Faßt man daher die acht Teilsysteme von \(\gamma\) zu vier und vier in zwei Klassen
\[ a'b'\varkappa'+a'b''\varkappa''+a''b'\varkappa''+a''b''\varkappa' \]
und
\[ a'b'\varkappa''+a'b''\varkappa'+a''b'\varkappa'+a''b''\varkappa'' \]
zusammen, so gehören die benachbarten Gruppen \(\mathfrak c_1\) und \(\mathfrak c_2\) stets zu verschiedenen Klassen; d. h. \(\mathfrak C\) besitzt die Eigenschaft 10. Daraus ergeben sich auch leicht die weiter unten über die Indikatrix aufgestellten Sätze.

Von Interesse ist es, die Beziehungen zwischen den Invarianten eines Produkts und denen seiner Faktoren zu verfolgen.\footnote{Die tiefere Bedeutung der Multiplikation beruht natürlich darauf, daß der Typus des Produkts ungeändert bleibt, wenn man die Faktoren durch andere von demselben Typus ersetzt, woraus folgt, daß von einer Multiplikation der Typen gesprochen werden kann. Was den Beweis anlangt, so gilt das in S. 40, Anm. Gesagte auch hier.} Wir beschränken uns auf die schon früher betrachteten Invarianten:

1. Die \emph{Charakteristik}. Es ist
\[ \begin{aligned} \sum_c(-1)^{[c]} &=\sum_{a,b}(-1)^{[ab]} =\sum_{a,b}(-1)^{[a]+[b]}\\ &=\sum_a(-1)^{[a]}\cdot\sum_b(-1)^{[b]}, \end{aligned} \]
d. h. \emph{die Charakteristik eines Produkts ist gleich dem Produkt der Charakteristiken.}

2. Die \emph{Zahl der Ränder}. Man findet leicht: Sind beide Faktoren geschlossen, so ist das Produkt geschlossen. Ist ein Faktor geschlossen und besitzt der andere \(r\) Ränder, so hat das Produkt \(r\) Ränder. Sind beide Faktoren berandet, so hat das Produkt stets \emph{einen} Rand.

3. Die \emph{Indikatrix}. Hat keiner der Faktoren eine umkehrbare Indikatrix, so ist auch die Indikatrix des Produkts nicht umkehrbar; anderenfalls ist sie umkehrbar.

\NFolio{9}{46}Aus dem Satz über die Charakteristik folgt u. a., wenn man beachtet, daß die Charakteristik einer geschlossenen Fläche jeden (ganzzahligen) Wert \(\le2\) haben kann: die Charakteristik einer geschlossenen \(\mathfrak M^{(n)}\) kann, wenn \(n\) gerade und \(\ge4\) ist, jeden Wert haben. --- Das Verhalten der Indikatrix des Produkts \(\mathfrak C\) auf einem geschlossenen Wege \(w=c_1,c_2,\cdots c_p=c_1\) ist, wie leicht zu sehen, durch das Verhalten der Indikatrizen von \(\mathfrak A\) und \(\mathfrak B\) auf den Komponenten \(w_a\) und \(w_b\) von \(w\) bestimmt. Dabei sind als Komponenten von \(w\) die Wege \(w_a=a_1,a_2,\cdots a_p=a_1\), \(w_b=b_1,b_2,\cdots b_p=b_1\) bezeichnet, wo \(c_k=a_k\cdot b_k\) ist. Die Indikatrix von \(\mathfrak C\) bleibt auf dem Wege \(w\) erhalten, wenn die Indikatrizen von \(\mathfrak A\) und \(\mathfrak B\) auf den Wegen \(w_a\) und \(w_b\) beide erhalten bleiben oder sich beide umkehren. Andernfalls kehrt sich die Indikatrix von \(w\) um.

Ist \(b^{(0)}\) irgend ein Punkt von \(\mathfrak B\), so stellt das Produkt \(\mathfrak A'=\mathfrak A\cdot b^{(0)}\) eine in \(\mathfrak C\) gelegene, zu \(\mathfrak A\) isomorphe Mannigfaltigkeit dar. Die Elemente und Wege von \(\mathfrak A\) und \(\mathfrak A'\) entsprechen einander eindeutig. Es sei \(w_a=a_1,a_2,\cdots a_p=a_1\) ein geschlossener Weg auf \(\mathfrak A\), also \(w=a_1b^{(0)},a_2b^{(0)},\cdots a_pb^{(0)}=a_1b^{(0)}\) der entsprechende auf \(\mathfrak A'\). Betrachten wir \(w\) als Weg innerhalb \(\mathfrak C\), so stellt \(w_a\) die eine Komponente dar, die andere \(w_b\) besteht nur aus dem wiederholten Element \(b^{(0)}\). Da sich somit die Indikatrix von \(\mathfrak B\) längs \(w_b\) nicht umkehrt, so verhält sich die Indikatrix von \(\mathfrak C\) längs \(w\) wie die Indikatrix von \(\mathfrak A\) längs \(w_a\). Diese aber verhält sich wie die Indikatrix von \(\mathfrak A'\) längs \(w\). Daraus folgt nach dem Satz am Ende von Abschnitt II, daß die obere Indikatrix von \(\mathfrak A'\) in bezug auf \(\mathfrak C\) sich längs des Weges \(w\) nicht umkehrt; und da \(w\) ein beliebiger Weg auf \(\mathfrak A'\) ist, so ist diese Indikatrix (deren Dimension gleich der Dimension \(n\) von \(\mathfrak B\) ist) überhaupt nicht umkehrbar. Damit ist bewiesen: \emph{Jede Mannigfaltigkeit kann mit einer nicht umkehrbaren oberen Indikatrix von vorgeschriebener Dimension behaftet erscheinen.} Insbesondere gilt also: \emph{Jede Mannigfaltigkeit kann zweiseitig erscheinen.}

Eine in einer \(\mathfrak M^{(n)}\) gelegene (singularitätenfreie) \(\mathfrak M^{(n-1)}\), durch welche \(\mathfrak M^{(n)}\) in zwei Teile zerlegt wird, ist natürlich stets zweiseitig. Ebenso haben wir unserer ganzen Begriffsbildung gemäß die Randmannigfaltigkeiten von \(\mathfrak M^{(n)}\), an denen wir ja eine äußere und innere Seite unterscheiden können, als zweiseitig anzusehen. Es entsteht nun im Anschluß an die letzten Ergebnisse die Frage, ob zu einem gegebenen System von \(q\) geschlossenen Mannigfaltigkeiten \(\mathfrak M_1^{(n-1)},\mathfrak M_2^{(n-1)},\ldots\mathfrak M_q^{(n-1)}\) stets ein \(\mathfrak M^{(n)}\) mit \(q\) zu diesen Mannigfaltigkeiten homöomorphen Rändern gefunden werden kann. Die Frage ist zu verneinen. Es ergibt sich nämlich als eine notwendige Bedingung, daß die Summe der Charakteristiken von \(\mathfrak M_1^{(n-1)},\mathfrak M_2^{(n-1)},\ldots\mathfrak M_q^{(n-1)}\) gerade sein muß. Nehmen wir, um dies zu zeigen, an, es existiere eine \(\mathfrak M^{(n)}\), wie wir sie suchen, bezeichnen wir mit \(C'\) ihre Charakteristik, mit \(C_k\) (\(k=1,\cdots q\)) die Charakteristiken der \(\mathfrak M_k^{(n-1)}\), und setzen wir \(C=C_1+C_2+\cdots+C_q\). Ist \(\mathfrak M_1^{(n)}\) eine zu \(\mathfrak M^{(n)}\) isomorphe Mannigfaltigkeit, so haben wir eine ein-eindeutige Beziehung zwischen den Elementen von \(\mathfrak M^{(n)}\) und denen von \(\mathfrak M_1^{(n)}\). Indem wir die entsprechenden Randelemente identifizieren, fügen wir \(\mathfrak M^{(n)}\) und \(\mathfrak M_1^{(n)}\) zu einer geschlossenen Mannigfaltigkeit \(\mathfrak M_2^{(n)}\) zusammen, deren Charakteristik \(C''\), wie sofort zu sehen, durch die Gleichung \(C''=2C'-C\) gegeben wird. Ist \(n\) gerade, so sind die Charakteristiken \(C_k\) der geschlossenen Mannigfaltigkeiten \(\mathfrak M_k^{(n-1)}\) nach dem S. 33 bewiesenen Satz sämtlich 0; ist \(n\) ungerade, so ist nach demselben Satze \(C''=0\), und man hat \(C=2C'\). \emph{In jedem Falle muß also \(C\) gerade sein.}

\NFolio{9}{47}Im Falle \(n=3\) ist die eben abgeleitete Bedingung auch hinreichend. Um dies zu erkennen, betrachten wir zunächst zwei beliebige Mannigfaltigkeiten \(\mathfrak M_1^{(n)}\) und \(\mathfrak M_2^{(n)}\). Heften wir diese beiden, nachdem wir einer jeden eine ganz im Innern gelegene Zelle von \(n\) Dimensionen entnommen haben, mit den dadurch entstehenden sphärischen Rändern aneinander, so entsteht eine \(\mathfrak M^{(n)}\), deren gesamte Berandung aus den Rändern von \(\mathfrak M_1^{(n)}\) und denen von \(\mathfrak M_2^{(n)}\) besteht. Auf Grund dieser Bemerkung läßt sich der hier zu beweisende Satz auf zwei Spezialfälle reduzieren. Es wird zu zeigen sein:

a) Es gibt eine \(\mathfrak M^{(3)}\) mit einem Rand, der einen vorgeschriebenen geschlossenen Typus von gerader Charakteristik hat.

b) Es gibt eine \(\mathfrak M^{(3)}\) mit zwei Rändern, welche vorgeschriebene geschlossene Typen von ungerader Charakteristik haben.

Im Falle a) ist zu unterscheiden, ob der vorgeschriebene Typus eine nicht umkehrbare oder eine umkehrbare Indikatrix hat. Ist die Indikatrix nicht umkehrbar, so hat die Charakteristik die Form \(2-2p\) (\(p\ge0\)), und, wie bekannt, genügt die „Kugel mit \(p\) Henkeln“ den vorgeschriebenen Bedingungen. Ist die Indikatrix umkehrbar, so hat die Charakteristik die Form \(-2p\) (\(p\ge0\)). Hier gehen wir von irgend einer \(\mathfrak M^{(3)}\) mit umkehrbarer Indikatrix aus und nehmen in ihr eine geschlossene Linie \(l\) an, längs deren sich die Indikatrix von \(\mathfrak M^{(3)}\) umkehrt. Betrachten wir nun ein Gebiet \(\mathfrak T\), welches wohl mit hinreichender Deutlichkeit als „röhrenförmige Umgebung der Linie \(l\)“ bezeichnet wird, so erkennt man leicht, daß \(\mathfrak T\) \emph{eine} Randfläche hat, daß ihre Indikatrix umkehrbar, ihre Charakteristik \(=0\) ist. Nach Anbringung von \(p\) Henkeln sinkt die Charakteristik der Randfläche auf \(-2p\) und man hat eine \(\mathfrak M^{(3)}\) der gewünschten Art. --- Im Falle b) haben die vorgeschriebenen Charakteristiken die Form \(1-2p,1-2q\) (\(p\ge0,q\ge0\)). Wir multiplizieren den geschlossenen Flächentypus von der Charakteristik 1 mit einer Strecke. Es entsteht eine \(\mathfrak M^{(3)}\) mit zwei Rändern; beide haben die Charakteristik 1. Wir bringen an dem einen Rand \(p\), an dem anderen \(q\) Henkel an, wodurch die gewünschte \(\mathfrak M^{(3)}\) entsteht.

\emph{Während jede Mannigfaltigkeit zweiseitig erscheinen kann, kann nicht jede einseitig erscheinen.} --- Es sei eine Mannigfaltigkeit \(\mathfrak M^{(n)}\) und eine natürliche Zahl \(p\) gegeben. Wir suchen eine Mannigfaltigkeit \(\mathfrak M_1^{(n)}\) so zu konstruieren, daß zwischen \(\mathfrak M^{(n)}\) und \(\mathfrak M_1^{(n)}\) eine Beziehung der folgenden Art möglich ist: Jedem Element von \(\mathfrak M_1^{(n)}\) soll ein Element gleicher Dimension von \(\mathfrak M^{(n)}\) entsprechen, inzidenten Elementen von \(\mathfrak M_1^{(n)}\) sollen inzidente von \(\mathfrak M^{(n)}\), zwei verschiedenen Elementen von \(\mathfrak M_1^{(n)}\) sollen, falls sie mit einem und demselben \(n\)-dimensionalen Element inzident sind, verschiedene Elemente von \(\mathfrak M^{(n)}\) entsprechen. Jedem Element von \(\mathfrak M^{(n)}\) sollen ausnahmslos \(p\) verschiedene Elemente von \(\mathfrak M_1^{(n)}\) entsprechen. Wenn sich eine \(\mathfrak M_1^{(n)}\) mit solcher Beziehung konstruieren läßt, wollen wir sagen: Die Mannigfaltigkeit \(\mathfrak M^{(n)}\) läßt eine \emph{singularitätenfreie (zusammenhängende) \(p\)-fache Überdeckung zu.}

Nunmehr können wir folgenden Satz aufstellen: \emph{Damit eine \(\mathfrak M^{(n)}\) einseitig erscheinen könne} (allgemeiner: \emph{damit eine \(\mathfrak M^{(n)}\) als Mannigfaltigkeit mit umkehrbarer oberer Indikatrix von vorgeschriebener Dimension auftreten könne}), ist notwendig und hinreichend, daß sie eine singularitätenfreie zweifache Bedeckung zuläßt.

Beweis: 1. Die Bedingung ist \emph{notwendig}. --- Nehmen wir an, es sei \(\mathfrak M^{(n)}\) in \(\mathfrak M^{(n+k)}\) gelegen, und die obere Indikatrix von \(\mathfrak M^{(n)}\) sei umkehrbar. Dann \NFolio{9}{48}können wir die \emph{oberen} Indikatrizen \(a',a''\), welche \(\mathfrak M^{(n)}\) an den verschiedenen Stellen besitzt, als Elemente einer neuen Mannigfaltigkeit \(\mathfrak M_1^{(n)}\) auffassen, wie wir dies S. 40 für die \emph{unteren} Indikatrizen getan haben. Die ein-zweideutige Beziehung, welche wir so zwischen \(\mathfrak M^{(n)}\) und \(\mathfrak M_1^{(n)}\) erhalten, zeigt, daß \(\mathfrak M^{(n)}\) eine zweifache singularitätenfreie Überdeckung zuläßt.

2. Die Bedingung ist \emph{hinreichend}. --- Jetzt ist vorauszusetzen, daß zwischen \(\mathfrak A=\mathfrak M^{(n)}\) und einer \(\mathfrak M_1^{(n)}\) eine ein-zweideutige Beziehung der oben beschriebenen Art besteht. Es sei \(\mathfrak B=\mathfrak B^{(1)}\) eine Mannigfaltigkeit, bestehend aus einer Strecke mit ihren beiden Endpunkten \(b_1^{(0)},b_2^{(0)}\), und es werde \(\mathfrak M_1^{(n)}\cdot\mathfrak B=\mathfrak C\), \(\mathfrak M_1^{(n)}\cdot b_1^{(0)}=\overline{\mathfrak M}_1^{(n)}\) gesetzt. \(\overline{\mathfrak M}_1^{(n)}\) bildet einen Teil der Berandung von \(\mathfrak C\) und ist zu \(\mathfrak M_1^{(n)}\) isomorph, so daß also zwischen \(\mathfrak M^{(n)}\) und \(\overline{\mathfrak M}_1^{(n)}\) eine ein-zweideutige Beziehung statthat. Identifiziert man nun je zwei Elemente von \(\overline{\mathfrak M}_1^{(n)}\), welche demselben Element von \(\mathfrak M^{(n)}\) entsprechen, so werden aus \(\mathfrak C\) und \(\overline{\mathfrak M}_1^{(n)}\) neue Mannigfaltigkeiten --- sie mögen \(\mathfrak M^{(n+1)}\) und \(\overline{\mathfrak M}^{(n)}\) heißen ---, und es ist sofort zu sehen, daß \(\overline{\mathfrak M}^{(n)}\) isomorph zu \(\mathfrak M^{(n)}\) und innerhalb \(\mathfrak M^{(n+1)}\) einseitig ist. --- Es sei jetzt \(\mathfrak D^{(k-1)}\) irgend eine Mannigfaltigkeit von \(k-1\) Dimensionen, \(d^{(0)}\) ein Element von \(\mathfrak D^{(k-1)}\), und es werde \(\mathfrak M^{(n+1)}\mathfrak D^{(k-1)}=\mathfrak M^{(n+k)}\), \(\mathfrak M^{(n+1)}\cdot d^{(0)}=\overline{\mathfrak M}^{(n+1)}\), \(\overline{\mathfrak M}^{(n)}\cdot d^{(0)}=\overline{\overline{\mathfrak M}}^{(n)}\) gesetzt. Dann ist \(\overline{\mathfrak M}^{(n+1)}\) isomorph zu \(\mathfrak M^{(n+1)}\), und die obere Indikatrix von \(\overline{\mathfrak M}^{(n+1)}\) inbezug auf \(\mathfrak M^{(n+k)}\) ist nicht umkehrbar. \(\overline{\overline{\mathfrak M}}^{(n)}\) ist zu \(\overline{\mathfrak M}^{(n)}\) und \(\mathfrak M^{(n)}\) isomorph, und da \(\overline{\mathfrak M}^{(n)}\) in \(\mathfrak M^{(n+1)}\) einseitig ist, so ist auch \(\overline{\overline{\mathfrak M}}^{(n)}\) in \(\overline{\mathfrak M}^{(n+1)}\) einseitig. Man kann also einen geschlossenen Weg \(w\) in \(\overline{\overline{\mathfrak M}}^{(n)}\) angeben, längs dessen sich die Seite von \(\overline{\overline{\mathfrak M}}^{(n)}\) in bezug auf \(\overline{\mathfrak M}^{(n+1)}\) umkehrt. Auf diesem Wege zeigen dann die Indikatrizen von \(\overline{\overline{\mathfrak M}}^{(n)}\) und \(\overline{\mathfrak M}^{(n+1)}\) verschiedenes Verhalten. Die letztere Indikatrix verhält sich aber wie die von \(\mathfrak M^{(n+k)}\), da ja die obere Indikatrix von \(\overline{\mathfrak M}^{(n+1)}\) inbezug auf \(\mathfrak M^{(n+k)}\) nicht umkehrbar ist. Daher verhalten sich die Indikatrizen von \(\overline{\overline{\mathfrak M}}^{(n)}\) und \(\mathfrak M^{(n+k)}\) auf dem Wege \(w\) verschieden, und mithin ist die obere Indikatrix der zu \(\mathfrak A=\mathfrak M^{(n)}\) isomorphen Mannigfaltigkeit \(\overline{\overline{\mathfrak M}}^{(n)}\) in bezug auf \(\mathfrak M^{(n+k)}\) umkehrbar.

Hierzu noch einige Bemerkungen. --- Eine \(\mathfrak M^{(n)}\) mit umkehrbarer Indikatrix läßt, wie der S. 40 erklärte Verdoppelungsprozeß zeigt, eine zweifache Bedeckung zu, kann daher einseitig erscheinen. --- Es sei innerhalb einer Mannigfaltigkeit \(\mathfrak A=\mathfrak A^{(n)}\) eine zweite \(\mathfrak B=\mathfrak B^{(n-1)}\) gegeben; die Elemente von \(\mathfrak B\) seien durch \(b\), die nicht zu \(\mathfrak B\) gehörigen von \(\mathfrak A\) durch \(a\) bezeichnet. Wir wollen annehmen, daß ein Element \(b\) dann und nur dann Randelement von \(\mathfrak B\) ist, wenn es Randelement von \(\mathfrak A\) ist. Dann können wir den Satz aussprechen:

\emph{Wenn die Mannigfaltigkeit \(\mathfrak A\) durch \(\mathfrak B\) nicht zerstückt wird} (d. h. wenn die Elemente \(a\) ein zusammenhängendes System bilden), \emph{so kann \(\mathfrak A\) einseitig erscheinen.}

Zum Beweise denken wir uns \(\mathfrak A\) längs der Mannigfaltigkeit \(\mathfrak B\) „aufgeschnitten“, wodurch unserer Voraussetzung gemäß der Zusammenhang von \(\mathfrak A\) nicht aufgehoben wird, also eine neue Mannigfaltigkeit \(\mathfrak A'\) entsteht. Bei diesem Prozeß treten an die Stelle jedes Elementes \(b\) zwei Elemente \(b',b''\), welche den beiden Seiten von \(\mathfrak B\) an der Stelle \(b\) entsprechen, und \emph{konjugiert} heißen sollen. Die Elemente \(b',b''\) gehören der Berandung von \(\mathfrak A'\) an und stellen in ihrer Gesamtheit\NFolio{9}{49} ein System \(\mathfrak S'\) dar, welches aus einer einzigen \(\mathfrak M^{(n-1)}\) besteht, oder in zwei \(\mathfrak M^{(n-1)}\) zerfällt, je nachdem \(\mathfrak B\) innerhalb \(\mathfrak A\) ein- oder zweiseitig war. Es sei nun \(\mathfrak A''\) eine zu \(\mathfrak A'\) isomorphe Mannigfaltigkeit. Dann entspricht dem System \(\mathfrak S'\) von \(\mathfrak A'\) ein System \(\mathfrak S''\) von \(\mathfrak A''\), dessen Elemente nunmehr ebenfalls paarweise „konjugiert“ sind. Wir fügen jetzt \(\mathfrak A'\) und \(\mathfrak A''\) zu einer Mannigfaltigkeit \(\mathfrak A_1\) zusammen, indem wir jedes Element \(e'\) von \(\mathfrak S'\) mit demjenigen Element von \(\mathfrak S''\) identifizieren, welches zu dem \(e'\) auf \(\mathfrak S''\) entsprechenden Element \(e''\) konjugiert ist. Dann hat man eine ein-zweideutige Beziehung zwischen \(\mathfrak A\) und \(\mathfrak A_1\), von welcher man leicht sieht, daß sie den oben angegebenen Bedingungen entspricht. D. h. \(\mathfrak A\) ist zweifach überdeckbar, kann also einseitig erscheinen.

Hieraus folgt u. a.: \emph{Alle Flächentypen, mit Ausnahme des Kugel- und des Zellentypus können einseitig erscheinen.} Denn bis auf diese Ausnahmen lassen sich auf jeder Fläche Querschnitte oder geschlossene Schnitte ausführen, welche die Fläche nicht zerstücken. --- Daß andererseits Kugel- und Flächenzellentypus nur zweiseitig auftreten können, folgt daraus, daß sich auf ihnen jede geschlossene Linie auf einen Punkt zusammenziehen läßt. Es ist aber klar, daß eine geschlossene Linie, längs deren sich die obere Indikatrix einer Mannigfaltigkeit umkehrt, diese Eigenschaft bei stetiger Variation beibehält, also nicht auf ein Element zusammengezogen werden kann. Aus diesem Grunde können alle Mannigfaltigkeiten \(\mathfrak Z_n\) vom Typus der Zellen von \(n\) Dimensionen, sowie alle sphärischen Mannigfaltigkeiten \(\mathfrak K_n\), deren Dimension \(n>1\) ist, nur zweiseitig erscheinen. Doch gibt es, wenn \(n>2\) ist, noch andere \(\mathfrak M^{(n)}\) von dieser Beschaffenheit.

Einfache Beispiele hierfür können wir wieder mittels Multiplikation leicht bilden. Zunächst bemerken wir, daß, wenn man in einem Produkt \(\mathfrak C=\mathfrak A\cdot\mathfrak B\) einen geschlossenen Weg \(w\) mit den Komponenten \(w_a\) und \(w_b\) hat, welcher durch stetige Variation in einen Weg \(w'\) mit den Komponenten \(w'_a\) und \(w'_b\) übergeht, auch \(w_a\) in \(w'_a\) und \(w_b\) in \(w'_b\) stetig übergeführt werden kann. Es läßt sich aber auch unschwer nachweisen, daß umgekehrt zwei Wege \(w,w'\) von \(\mathfrak C\) stetig ineinander übergeführt werden können, sobald dies bei ihren Komponenten der Fall ist.\footnote{Beim Beweise braucht man sich nur auf die Eigenschaften 1. bis 4. (Abschnitt III) zu stützen.} Insbesondere folgt: Läßt sich sowohl auf \(\mathfrak A\) wie auf \(\mathfrak B\) jeder geschlossene Weg auf ein Element zusammenziehen, so gilt dasselbe für \(\mathfrak C=\mathfrak A\cdot\mathfrak B\). Durch Multiplikation von Zellen mit Sphären und von Sphären untereinander kann man also wieder Mannigfaltigkeiten bilden, welche nicht einseitig erscheinen können. (Solche Mannigfaltigkeiten werden daher auch durch jeden geschlossenen Schnitt oder Querschnitt zerstückt.) Daß man so in der Tat neue Mannigfaltigkeiten erhält, ist leicht zu sehen. So kann z. B. die Potenz \(\mathfrak K_{2q}^n\) (\(n>1\)) keine sphärische Mannigfaltigkeit sein; denn nach dem Satz über die Charakteristik eines Produkts beträgt ihre Charakteristik \(2^n\).

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{10}{1910}{\texorpdfstring{Algebraische Theorie der Körper}{Algebraische Theorie der Körper}}
\PaperTitle{Algebraische Theorie der Körper}\SourceLine{Journal für die reine und angewandte Mathematik 137 (1910), 167--309}

\begin{center} Von Herrn Ernst Steinitz in Berlin. \end{center}

\NFolio{10}{167}In dem vorliegenden Aufsatz ist der Begriff „Körper“ in derselben abstrakten und allgemeinen Weise gefaßt wie in H. Webers Untersuchungen \emph{über die allgemeinen Grundlagen der Galoisschen Gleichungstheorie}\footnote{Math. Ann. 43. S. 521.}, nämlich als ein System von Elementen mit zwei Operationen: Addition und Multiplikation, welche dem assoziativen und kommutativen Gesetz unterworfen, durch das distributive Gesetz verbunden sind und unbeschränkte und eindeutige Umkehrungen zulassen\footnote{Nur die Division durch Null ist auszuschließen.}. Während aber bei Weber das Ziel eine allgemeine, von der Zahlenbedeutung der Elemente unabhängige Behandlung der Galoisschen Theorie ist, steht für uns der Körperbegriff selbst im Mittelpunkt des Interesses. \emph{Eine Übersicht über alle möglichen Körpertypen zu gewinnen und ihre Beziehungen untereinander in ihren Grundzügen festzustellen}, kann als Programm dieser Arbeit gelten\footnote{Zu diesen allgemeinen Untersuchungen wurde ich besonders durch Hensels Theorie der algebraischen Zahlen (Leipzig, 1908) angeregt, in welcher der Körper der \(p\)-adischen Zahlen den Ausgangspunkt bildet, ein Körper, der weder den Funktionen- noch den Zahlkörpern im gewöhnlichen Sinne des Wortes beizuzählen ist.}. Da hierbei die der Arithmetik im engeren Sinn angehörigen Unterscheidungen zwischen ganzen und gebrochenen Größen nicht weiter zu verfolgen waren, wurde der Titel \emph{Algebraische Theorie der Körper} gewählt.

Durch die hier gekennzeichnete Tendenz ist auch der Weg, den wir einzuschlagen haben, vorgezeichnet. Wir werden von der Bildung der einfachsten Körper ausgehen und sodann die Methoden betrachten, durch \NFolio{10}{168}welche man von einem vorliegenden Körper durch Erweiterung zu einem umfassenderen gelangt. Die erste Aufgabe führt auf den Begriff des \emph{Primkörpers} und eine Unterscheidung der Körper nach der \emph{Charakteristik}. In jedem Körper ist ein kleinster Körper oder Primkörper enthalten; derselbe ist entweder vom Typus des Körpers der rationalen Zahlen (Charakteristik 0) oder vom Typus des Restklassensystems einer Primzahl \(p\) (Charakteristik \(p\)). Bei vielen Fragen ist die Charakteristik ohne Bedeutung, bei andern aber zeigt sich eine tiefgehende Verschiedenheit zwischen den Körpern von der Charakteristik 0 und denen von Primzahlcharakteristik. Zu einer analogen Unterscheidung gibt die Betrachtung der sog. \emph{einfachen} Erweiterungen Anlaß, welche durch Adjunktion eines einzigen Elementes erhalten werden können. Je nachdem ein solches Element einer algebraischen Gleichung des Grundkörpers genügt oder nicht, wird es als \emph{algebraisch} oder \emph{transzendent} (in bezug auf den Grundkörper) bezeichnet. Unter einer \emph{algebraischen Erweiterung} verstehen wir ganz allgemein eine jede, deren sämtliche Elemente algebraisch sind, während jede andere Erweiterung \emph{transzendent} heißt. Zu den algebraischen Erweiterungen gehören die \emph{endlichen}, welche dadurch charakterisiert sind, daß durch eine endliche Anzahl von Elementen des Erweiterungskörpers alle Elemente linear und homogen mit Koeffizienten aus dem Grundkörper dargestellt werden können. In der Literatur werden zumeist nur diese Erweiterungen als algebraisch bezeichnet. Die hierher gehörigen Untersuchungen bilden den Inhalt der Galoisschen Theorie.

Nach dem Vorgange von Cauchy, welcher zeigte, daß die Einführung der komplexen Zahlen durch Betrachtungen von Kongruenzen nach dem Modul \(x^2+1\) zu umgehen ist\footnote{Exerc. d'anal. et de phys. math. 4 (1847) S. 87.}, hat Kronecker nachgewiesen, daß auch jegliche Einführung von Irrationalitäten bei Behandlung algebraischer Probleme\footnote{Es handelt sich bei Kronecker stets nur um Probleme, die \emph{endliche} Erweiterungen erfordern.} vermieden werden kann, wenn man die Gleichungen durch Kongruenzen nach Modulsystemen ersetzt. Wir benutzen den Kroneckerschen Gedanken, um zunächst einmal nachzuweisen, daß zu einem Körper \(\mathfrak K\) und einer in \(\mathfrak K\) irreduziblen Funktion \(\varphi(x)\) ein Erweiterungskörper gefunden werden kann, der aus \(\mathfrak K\) durch Adjunktion einer Nullstelle von \NFolio{10}{169}\(\varphi(x)\) hervorgeht. Dabei gehen wir aber unter Einführung eines Symbols, durch welches wir alle Elemente des Erweiterungskörpers darstellen, und welches selbst Nullstelle von \(\varphi(x)\) wird, von der Schreibweise der \emph{Kongruenzen} wieder auf \emph{Gleichungen} über. Auf diesem ersten Ergebnis bauen sich die weiteren Untersuchungen synthetisch auf. Die hier befolgte Methode darf als ebenso \emph{rein arithmetisch} gelten wie die Methode der Kongruenzen, zu welcher der Übergang natürlich immer möglich und, wenn auch bisweilen unbequem, doch gar nicht zu verfehlen ist.

Aus dem Gebiet der endlichen Erweiterungen ist besonders die Tatsache hervorzuheben, daß die Galoissche Theorie, wie wir sie bei den algebraischen Zahlkörpern vorfinden, nicht bei allen Körpern in vollem Umfange besteht. Ein großer Teil jener Theorie beruht nämlich auf dem Satz, daß jede Gleichung mit verschwindender Diskriminante (mehrfachen Nullstellen) reduzibel sein muß. Aber eben dieser Satz gilt nicht allgemein. Dies gibt uns Anlaß die Körper in \emph{vollkommene} und \emph{unvollkommene} einzuteilen. Zu den ersteren gehören alle Körper von der Charakteristik 0, von den Körpern der Charakteristik \(p\) aber nur diejenigen, innerhalb deren die Ausziehung der \(p\)-ten Wurzel ausnahmslos möglich ist. Auf die Eigenschaften der unvollkommenen Körper mit ihren von der gewöhnlichen Galoisschen Theorie teilweise abweichenden Gesetzen bin ich etwas weiter eingegangen, als für die fortlaufende Untersuchung unbedingt nötig gewesen wäre. Eine besondere Behandlung erforderten noch die Körper mit nur endlich vielen Elementen. Obgleich in ihnen wie in allen andern vollkommenen Körpern die Sätze der Galoisschen Theorie uneingeschränkt gelten\footnote{Dies gilt auch z. B. bezüglich der von Weber für Körper mit unendlich vielen Elementen erledigten, für endliche Körper aber offen gelassenen Fragen; s. d. Schluß der zitierten Arbeit.}, muß die Beweisführung doch zum Teil anders gestaltet werden.

Unter dem Titel „\emph{ein Fundamentalsatz der allgemeinen Arithmetik}“ hat Kronecker in diesem Journal einen Aufsatz veröffentlicht\footnote{Bd. 100, S. 490. = Werke III, I, S. 209.}, der sich mit der Bestimmung eines Primmodulsystems beschäftigt, für welches eine gegebene ganze Funktion einer Variabeln sich als Produkt von Linearfaktoren darstellen läßt. Daß die Existenz eines solchen Primmodulsystems für die allgemeine Arithmetik von fundamentaler Bedeutung ist, ist fraglos; der \NFolio{10}{170}Hinweis auf den Fundamentalsatz der Algebra, durch welchen Kronecker die Bezeichnung seines Satzes als Fundamentalsatz rechtfertigt, erscheint aber nicht ganz zutreffend. Der Fundamentalsatz der Algebra gibt mehr; ihm würde im Gebiete der allgemeinen Arithmetik der Nachweis eines Primmodulsystems entsprechen, für welches \emph{jede} Funktion des betrachteten Rationalitätsbereichs in Linearfaktoren zerfällt. Die Behandlung dieses Problems lag insofern außerhalb des Kreises der Kroneckerschen Untersuchungen, als seine Erledigung die Einführung von \emph{unendlich vielen} Unbestimmten erfordert. Übersetzen wir das Problem in unsere Ausdrucksweise, so handelt es sich darum, einen gegebenen Körper zu einem \emph{algebraisch abgeschlossenen}, d. h. zu einem solchen Körper zu erweitern, in welchem jede ganze Funktion einer Unbestimmten in Linearfaktoren zerfällt. Diese Aufgabe gehört dem Gebiet der \emph{unendlichen} algebraischen Erweiterungen an, sie wird in § 16 zunächst für den Fall eines Primkörpers von Primzahlcharakteristik gelöst. Die hierbei verwendete Methode ist auch in andern Fällen, so z. B. bei den von Kronecker allein betrachteten natürlichen Rationalitätsbereichen anwendbar; sie erfordert keine Herbeiziehung von Prinzipien, die nicht von allen Mathematikern anerkannt würden. Anders steht es mit dem Nachweis, daß unsere Aufgabe, sofern man noch fordert, daß der Erweiterungskörper keine überflüssigen Elemente enthält, im wesentlichen\footnote{Die präzise Erklärung für diesen Ausdruck s. § 5.} nur \emph{eine} Lösung besitzt. Dieser Beweis kann z. B. schon für den Körper der rationalen Zahlen nicht ohne Benutzung des \emph{\Example{7}Auswahlprinzips} geführt werden. Dieses Prinzip erscheint auch unvermeidlich, wenn man den Beweis der Existenz einer algebraisch abgeschlossenen Erweiterung für \emph{jeden beliebigen} Körper führen will. Der auf dem Auswahlprinzip beruhende \emph{Wohlordnungssatz} von Zermelo bildet ein wesentliches Hilfsmittel für diesen Beweis\footnote{Die erste Anwendung des Wohlordnungssatzes auf ein arithmetisches Problem findet sich meines Wissens bei Hamel, Mathem. Ann. 60, S. 459.}. --- Noch stehen viele Mathematiker dem Auswahlprinzip ablehnend gegenüber. Mit der zunehmenden Erkenntnis, \emph{daß es Fragen in der Mathematik gibt, die ohne dieses Prinzip nicht entschieden werden können}, dürfte der Widerstand gegen dasselbe mehr und mehr schwinden. Dagegen erscheint es im Interesse der Reinheit der Methode zweckmäßig, das \NFolio{10}{171}genannte Prinzip so weit zu vermeiden, als die Natur der Frage seine Anwendung nicht erfordert. Ich habe mich bemüht, diese Grenze scharf hervortreten zu lassen.

Dies gilt auch von den Ausführungen des letzten Abschnitts, der von den \emph{transzendenten} Erweiterungen handelt. Unter ihnen erscheinen als die einfachsten die \emph{rein transzendenten}. Eine rein transzendente Erweiterung kommt im wesentlichen auf die Adjunktion von Unbestimmten hinaus, die eine endliche oder auch unendliche Menge von beliebiger Mächtigkeit bilden können. Der Wohlordnungssatz führt sofort zu der Erkenntnis, daß jede Erweiterung in eine rein transzendente und eine algebraische zerlegt werden kann.

Von hier aus läßt sich leicht die Stellung kennzeichnen, welche die von Kronecker betrachteten Körper innerhalb der Gesamtheit der Körper einnehmen. Bei Kronecker entwickelt sich der Körperbegriff in drei Stufen\footnote{Festschrift zu Kummers Doktorjubiläum § 1--3. Dieses Journal. Bd. 92, S. 1. = Werke II, S. 237.}. Den Ausgangspunkt bildet der „\emph{absolute Rationalitätsbereich}“ d. i. der Körper der rationalen Zahlen, also ein besonderer Primkörper. Von ihm gelangt man durch Adjunktion einer endlichen Anzahl von Unbestimmten, also durch eine spezielle rein transzendente Erweiterung zum „\emph{natürlichen Rationalitätsbereich}“, von diesem schließlich durch Adjunktion einer algebraischen Größe, d. h. durch eine spezielle algebraische Erweiterung zum „\emph{Gattungsbereich}“. --- Geht man statt dessen von einem \emph{beliebigen} Primkörper aus, nimmt man eine \emph{beliebige} rein transzendente, darauf eine \emph{beliebige} algebraische Erweiterung vor, so hat man damit ein Verfahren, durch welches man zu \emph{jedem} Körper gelangen kann.

Der vorliegende Aufsatz behandelt nur die \emph{Grundzüge} einer allgemeinen Körpertheorie. Weitergehende Untersuchungen sowie Anwendungen auf Geometrie, Zahlen- und Funktionentheorie beabsichtige ich in einigen weiteren Abhandlungen folgen zu lassen.

\begin{center} \rule{0.18\textwidth}{0.4pt} \end{center}

\emph{Inhaltsübersicht}: I. Grundlagen (§§ 1--6.); II. Algebraische Erweiterungen (§§ 7--15.); III. Unendliche algebraische Erweiterungen (§§ 16--21.); IV. Transzendente Erweiterungen (§§ 22--24.). --- (Ausführliches Inhaltsverzeichnis am Schluß der Arbeit.)

\NFolio{10}{172}\section*{§ 1. Systeme mit doppelter Komposition. Isomorphismus. Körper.}

Bezeichnet \(\mathfrak S\) ein System von Elementen, so verstehen wir unter einem \emph{Kompositionsgesetz des Systems} \(\mathfrak S\) irgendeine Festsetzung, durch welche jedem Paar \(a,b\) von Elementen dieses Systems, die auch gleich sein können, ein Element \(c\) desselben Systems zugeordnet wird. --- Unter einem \emph{System mit doppelter Komposition} verstehen wir ein solches, für welches \emph{zwei} Kompositionsgesetze gegeben sind, die wir \emph{Addition} und \emph{Multiplikation} nennen. Durch die Addition wird je zwei Elementen \(a,b\) ihre \emph{Summe} \(a+b\), durch die Multiplikation ihr \emph{Produkt} \(a\cdot b\) zugeordnet.

\emph{Isomorphismus.} Zwei Systeme \(\mathfrak S_1,\mathfrak S_2\) mit doppelter Komposition heißen \emph{isomorph} oder \emph{von gleichem (Kompositions-) Typus}, wenn es möglich ist, ihre Elemente ein-eindeutig so aufeinander zu beziehen, daß der Summe und dem Produkt irgend zweier Elemente des einen Systems in dem andern allemal die Summe und das Produkt der entsprechenden Elemente zugeordnet ist; die Beziehung selbst heißt eine isomorphe oder Isomorphismus.

\emph{\Example{47}Körper.} --- Bisher haben wir die beiden Kompositionsgesetze keiner weiteren Bedingung als der der Eindeutigkeit unterworfen. Führen wir weitere Bedingungen ein, so gelangen wir zu besonderen Arten von Systemen mit doppelter Komposition. Unter diesen sind von besonderer Wichtigkeit die \emph{Rationalitätsbereiche (Kronecker)} oder \emph{Körper (Dedekind)}, Systeme, welche die nachstehenden 7 Bedingungen erfüllen:

\Li{1.}{\emph{Das assoziative Gesetz der Addition:}
\[ (a+b)+c=a+(b+c), \]}

\Li{2.}{\emph{das kommutative Gesetz der Addition:}
\[ a+b=b+a, \]}

\Li{3.}{\emph{das assoziative Gesetz der Multiplikation:}
\[ (a\cdot b)\cdot c=a\cdot(b\cdot c), \]}

\Li{4.}{\emph{das kommutative Gesetz der Multiplikation:}
\[ a\cdot b=b\cdot a, \]}

\Li{5.}{\NFolio{10}{173}\emph{das distributive Gesetz:}
\[ a(b+c)=ab+ac, \]}

\Li{6.}{\emph{das Gesetz der unbeschränkten und eindeutigen Subtraktion:}}

\emph{Sind \(a,b\) Elemente des Systems, so gibt es in demselben ein und nur ein Element \(x\), für welches \(a+x=b\) wird.} --- Dieses Element sei mit \(b-a\) bezeichnet und die \emph{Differenz} von \(a\) und \(b\) genannt, so daß allgemein \(a+(b-a)=b\) wird.

Bevor wir die siebente und letzte Bedingung aufstellen, ziehen wir aus den vorangehenden einige einfache Folgerungen. Es seien \(a,b\) irgend zwei Elemente unseres Systems. Setzen wir \(a-a=x\), \(b-b=y\), so bestehen zufolge 6. die Gleichungen: \(a+x=a\), \(b=b+y\), und wenn wir diese addieren, so ergibt sich nach Anwendung von 1. und 2.: \((a+b)+x=(a+b)+y\) und hieraus nach 6. \(x=y\) oder \(a-a=b-b\). Es gibt also ein ausgezeichnetes Element --- wir nennen es \emph{Null} (0) ---, welches durch jede Differenz von der Form \(a-a\) dargestellt wird. --- Bezeichnen wieder \(a,b\) beliebige Elemente des Systems, so ist \(a\cdot b=a(b+0)=a\cdot b+a\cdot0\), daher \(a\cdot0=a\cdot b-a\cdot b=0\), d. h.: \emph{ein Produkt, in welchem ein Faktor 0 ist, ist selbst 0.} --- Nunmehr lassen wir die letzte Bedingung folgen:

\Li{7.}{\emph{das Gesetz der unbeschränkten und eindeutigen Division:}}

\emph{Das System enthält außer 0 noch wenigstens ein Element, und wenn \(a\) ein von 0 verschiedenes, \(b\) ein beliebiges Element des Systems ist, so gibt es in demselben ein und nur ein Element \(x\), für welches \(a\cdot x=b\) wird.} --- Wir nennen \(x\) den \emph{Quotienten} von \(b\) und \(a\), in Zeichen \(x=\frac ba\) oder \(=b:a\).

Sind alle 7 Bedingungen erfüllt, so heißt das System ein \emph{Körper}. Beispiele für Körper sind die Systeme der rationalen, der reellen, der komplexen Zahlen u. s. f. Die Bedeutung der angegebenen Bedingungen beruht darauf, daß alle in den genannten Körpern herrschenden Gesetze, soweit sie durch Gleichungen zwischen Aggregaten, die sich aus ihren Elementen rational zusammensetzen, ausdrückbar sind, als Folgerungen aus jenen Bedingungen erscheinen und sich daher in allen Körpern wiederfinden. Ohne dies in allen Einzelheiten auszuführen, wollen wir doch hier einige der wesentlichen Momente hervorheben: Sind \(a,b\) zwei von 0 verschiedene Elemente eines Körpers \(\mathfrak K\), so ist nach 7. \(a\cdot b\) von \(a\cdot0=0\) verschieden, d. h. \emph{ein Produkt ist nur dann gleich 0, wenn wenigstens ein Faktor\NFolio{10}{174} verschwindet.} --- Sind \(a\) und \(b\) von 0 verschieden, und bestimmt man \(x\) und \(y\) durch die Bedingungen \(a\cdot x=a\), \(b\cdot y=b\), so folgt \((ab)x=b(ax)=ba=(by)a=(ab)y\), \((ab)x=(ab)y\), mithin nach 7. \(x=y\). Bezeichnen wir also die Lösung der Gleichung \(ax=a\) mit \(\varepsilon\), so hat \(\varepsilon\) als einziges Element von \(\mathfrak K\) die Eigenschaft, mit jedem Element von \(\mathfrak K\) multipliziert, dieses unverändert zu lassen, und wird durch jeden Quotienten von der Form \(\frac aa\,(a\ne0)\) dargestellt. Dieses ausgezeichnete Element nennen wir die \emph{Einheit}; wir werden sie stets durch \(\varepsilon\) bezeichnen.

Zu den Sätzen, deren Beweis lediglich auf Grund der angegebenen 7 Bedingungen geführt werden kann, gehören auch die grundlegenden Sätze aus der Determinantentheorie. Insbesondere gilt für jeden Körper \(\mathfrak K\):

\Li{1)}{\(n\) lineare Gleichungen mit \(n\) Unbekannten
\[ \sum_{k=1}^{n} a_{ik}x_k=c_i,\qquad (i=1,\ldots,n) \]
worin die Koeffizienten \(a_{ik},c_i\) gegebene Elemente aus \(\mathfrak K\) sind, haben, wenn die Determinante \(|a_{ik}|\) nicht 0 ist, ein und nur ein Lösungssystem in \(\mathfrak K\).}

\Li{2)}{\(n\) homogene lineare Gleichungen mit \(n+1\) Unbekannten
\[ \sum_{k=0}^{n} a_{ik}x_k=0\qquad (i=1,\ldots,n) \]
besitzen wenigstens ein Lösungssystem, dessen Elemente nicht sämtlich 0 sind.}

Es sei endlich gleich an dieser Stelle darauf hingewiesen, daß es auch Körper gibt, die nur eine \emph{endliche} Anzahl von Elementen besitzen. So bilden die \(p\) Restklassen, welche zu einer Primzahl \(p\) als Modul gehören, ein System mit doppelter Komposition, welches alle 7 Bedingungen erfüllt, also ein Körper in unserem Sinne ist.

\section*{§ 2. Teilkörper, Erweiterung, Adjunktion.}

Ein Teilsystem \(\mathfrak K'\) eines Körpers \(\mathfrak K\) kann vermöge der in \(\mathfrak K\) herrschenden Kompositionsgesetze wiederum einen Körper darstellen. Offenbar ist hierzu notwendig und hinreichend, daß, wenn \(\alpha\) und \(\beta\) Elemente von \(\mathfrak K'\) sind, auch \(\alpha+\beta\), \(\alpha-\beta\), \(\alpha\cdot\beta\) und, falls \(\beta\ne0\), \(\frac{\alpha}{\beta}\) zu \(\mathfrak K'\) gehören. Wir sagen dann: \emph{der Körper \(\mathfrak K\) umfaßt den Körper \(\mathfrak K'\), \(\mathfrak K'\) ist in \(\mathfrak K\) enthalten}\NFolio{10}{175}, und nennen \(\mathfrak K'\) \emph{Teilkörper} von \(\mathfrak K\), \(\mathfrak K\) \emph{Erweiterungskörper} oder \emph{Erweiterung} von \(\mathfrak K'\). In der Regel werden wir zu den Teil- und Erweiterungskörpern eines Körpers diesen selbst hinzurechnen; wo dies nicht der Fall, wird es aus der Ausdrucksweise („wirkliche Erweiterung“, „echter Teilkörper“, „nur ein Teilkörper“) oder aus dem Zusammenhange zu ersehen sein. --- Man überzeugt sich nun sofort von der Giltigkeit des folgenden Satzes:

1. \emph{Bezeichnet \(\mathfrak S\) ein System von endlich oder unendlich vielen Teilkörpern eines Körpers \(\mathfrak K\), so gibt es in \(\mathfrak K\) Elemente (z. B. 0, \(\varepsilon\)), die in allen Körpern des Systems \(\mathfrak S\) vorkommen. Die Gesamtheit dieser Elemente stellt wiederum einen Körper dar.}

Wir wollen diesen Körper als den \emph{Durchschnitt} des Körpersystems \(\mathfrak S\) bezeichnen. --- Dem Satz 1. stellt sich ein zweiter, nicht minder wichtiger an die Seite:

2. \emph{Bezeichnet \(\mathfrak U\) ein System von endlich oder unendlich vielen Körpern von der Beschaffenheit, daß je zwei Körper \(\mathfrak K_1\), \(\mathfrak K_2\) aus \(\mathfrak U\) allemal in wenigstens einem Körper \(\mathfrak K_3\) des Systems \(\mathfrak U\) enthalten sind, so gibt es einen bestimmten (nicht notwendig in \(\mathfrak U\) vorkommenden) Körper \(\mathfrak K\), welcher alle Körper des Systems \(\mathfrak U\) zu Teilkörpern hat und keine anderen Elemente enthält als solche, welche in Körpern von \(\mathfrak U\) auftreten.}

Beweis: Es bezeichne \(\mathfrak K\) das System aller Elemente, welche in Körpern des Systems \(\mathfrak U\) auftreten. Hat man Elemente aus \(\mathfrak K\) in endlicher Anzahl \(a_1,a_2,\ldots,a_n\) und ist \(\mathfrak K_i\) (\(i=1,\ldots,n\)) ein Körper aus \(\mathfrak U\), welcher \(a_i\) enthält, so gibt es in \(\mathfrak U\) einen Körper \(\mathfrak K'_2\), welcher \(\mathfrak K_1\) und \(\mathfrak K_2\), einen Körper \(\mathfrak K'_3\), welcher \(\mathfrak K'_2\) und \(\mathfrak K_3\) enthält u. s. f. Es gibt also in \(\mathfrak U\) Körper, welche alle Körper \(\mathfrak K_i\) (\(i=1,\ldots,n\)) und damit alle Elemente \(a_i\) enthalten. Sind nun \(a,b\) irgend zwei Elemente aus \(\mathfrak K\), und ist \(\mathfrak K'\) irgend ein Körper aus \(\mathfrak U\), welcher \(a\) und \(b\) enthält, so haben \(a+b\) und \(a\cdot b\) in \(\mathfrak K'\) eine bestimmte Bedeutung. Ist \(\mathfrak K''\) irgendein anderer zu \(\mathfrak U\) gehöriger, \(a\) und \(b\) enthaltender Körper, so haben auch in diesem \(a+b\) und \(a\cdot b\) eine bestimmte Bedeutung. Daß aber \(a+b\) und \(a\cdot b\) in \(\mathfrak K''\) nichts anderes bezeichnen können wie in \(\mathfrak K'\) ist eine Folge der Voraussetzung, daß es einen Körper gibt, der \(\mathfrak K'\) und \(\mathfrak K''\) enthält. Somit sind Summe und Produkt zweier Elemente aus \(\mathfrak K\) unzweideutig definiert, d. h. \(\mathfrak K\) ist ein System mit doppelter Komposition. Aus dem Umstande, daß je zwei Elemente aus \NFolio{10}{176}\(\mathfrak K\) in Körpern aus \(\mathfrak U\) gleichzeitig auftreten, folgt nunmehr, daß die Kompositionsgesetze 2. und 4. des § 1 bestehen, ferner, daß wenigstens ein Element \(x_1\), und wenn \(a\ne0\), wenigstens ein Element \(x_2\) in \(\mathfrak K\) vorkommt, für welche \(a+x_1=b\), \(a\cdot x_2=b\) wird. Da auch drei Elemente aus \(\mathfrak K\) in einem Körper aus \(\mathfrak U\) vorkommen, so folgt, daß auch die Kompositionsgesetze 1., 3. und 5. erfüllt sind. Da endlich dasselbe auch für 4 Elemente \(a,b,x,y\) aus \(\mathfrak K\) gilt, so können die Gleichungen \(a+x=b\), \(a+y=b\) und, wenn \(a\ne0\), auch die Gleichungen \(a\cdot x=b\), \(a\cdot y=b\) nur dann bestehen, wenn \(x=y\) ist. Das System \(\mathfrak K\) ist also ein Körper, und es leuchtet unmittelbar ein, daß \(\mathfrak K\) alle Körper aus \(\mathfrak U\) enthält und nur solche Elemente besitzt, die in den Körpern aus \(\mathfrak U\) auftreten; ebenso aber auch, daß ein Körper, welcher diese beiden Eigenschaften besitzt, notwendig mit \(\mathfrak K\) identisch sein muß.

Ist der Körper \(\mathfrak K\) in dem Körper \(\mathfrak L\) enthalten, \(\mathfrak S\) irgend ein System von Elementen aus \(\mathfrak L\), so bezeichnen wir mit \(\mathfrak K(\mathfrak S)\) den Durchschnitt aller derjenigen Körper zwischen\footnote{Ein Körper liegt „zwischen“ \(\mathfrak K\) und \(\mathfrak L\), wenn er \(\mathfrak K\) enthält und in \(\mathfrak L\) enthalten ist.} \(\mathfrak K\) und \(\mathfrak L\), welche alle Elemente des Systems \(\mathfrak S\) enthalten. Von dem Körper \(\mathfrak K(\mathfrak S)\) sagen wir, er sei aus \(\mathfrak K\) durch \emph{Adjunktion} des Systems \(\mathfrak S\) hervorgegangen. \(\mathfrak K(\mathfrak S)\) kann gleich \(\mathfrak L\) sein, und ist z. B. dann gleich \(\mathfrak L\), wenn \(\mathfrak S=\mathfrak L\) ist. \(\mathfrak K(\mathfrak S)\) kann aber auch gleich \(\mathfrak K\) sein; dieser Fall tritt dann ein, wenn alle Elemente von \(\mathfrak S\) zu \(\mathfrak K\) gehören. Geht aus einem Körper \(\mathfrak K\) durch Adjunktion eines Systems \(\mathfrak S_1\) ein zweiter, aus diesem durch Adjunktion eines Systems \(\mathfrak S_2\) ein dritter hervor u. s. f., so bezeichnen wir, wenn nacheinander \(\mathfrak S_1,\mathfrak S_2,\ldots,\mathfrak S_n\) adjungiert wurden, den zuletzt erhaltenen Körper mit \(\mathfrak K(\mathfrak S_1,\mathfrak S_2,\ldots,\mathfrak S_n)\). Wie man leicht sieht, kommt es für das Endresultat auf die Reihenfolge der Systeme \(\mathfrak S\) nicht an. --- Es gehe aus einem Körper \(\mathfrak K\) durch Adjunktion eines Systems \(\mathfrak S\) von unendlich vielen Elementen der Körper \(\mathfrak K(\mathfrak S)\) hervor. Bezeichnen wir mit \(\mathfrak U\) das System derjenigen Körper, welche aus \(\mathfrak K\) durch Adjunktion je eines \emph{endlichen} Teilsystems von \(\mathfrak S\) hervorgehen. Dann sind alle Körper aus \(\mathfrak U\) in \(\mathfrak K(\mathfrak S)\) enthalten. Sind \(\mathfrak K_1,\mathfrak K_2\) irgend zwei Körper aus \(\mathfrak U\), so hat man \(\mathfrak K_1=\mathfrak K(\mathfrak S_1)\), \(\mathfrak K_2=\mathfrak K(\mathfrak S_2)\), wo \(\mathfrak S_1,\mathfrak S_2\) endliche Teilsysteme von \(\mathfrak S\) sind. Bezeichnet \(\mathfrak S_3\) dasjenige Teilsystem von \(\mathfrak S\), welches alle Elemente aus \(\mathfrak S_1\) und \(\mathfrak S_2\), aber kein anderes Element enthält, so ist auch \(\mathfrak S_3\) endlich; der \NFolio{10}{177}Körper \(\mathfrak K_3=\mathfrak K(\mathfrak S_3)\), welcher \(\mathfrak K_1\) und \(\mathfrak K_2\) enthält, gehört also auch zu \(\mathfrak U\). Somit erfüllt das System \(\mathfrak U\) die Voraussetzung des Satzes 2.; es existiert daher ein bestimmter Körper \(\mathfrak L\), welcher alle Körper des Systems \(\mathfrak U\), mithin auch \(\mathfrak K\) und alle Elemente aus \(\mathfrak S\), also auch \(\mathfrak K(\mathfrak S)\) enthält, der aber auch nur solche Elemente enthält, die in Körpern des Systems \(\mathfrak U\) auftreten. Da aber alle diese Elemente auch schon in \(\mathfrak K(\mathfrak S)\) auftreten, so ist der in Rede stehende Körper mit \(\mathfrak K(\mathfrak S)\) identisch. Wir erhalten daher den Satz:

3. \emph{Ist \(\mathfrak S\) ein unendliches System, so kommt jedes Element des Körpers \(\mathfrak K(\mathfrak S)\) --- ebenso jedes System von endlich vielen Elementen aus \(\mathfrak K(\mathfrak S)\) --- in einem Körper vor, der aus \(\mathfrak K\) durch Adjunktion eines endlichen Teilsystems von \(\mathfrak S\) hervorgeht.}

\section*{§ 3. Integritätsbereiche.}

Unter \emph{\Example{39}Integritätsbereich} soll hier ein System mit doppelter Komposition verstanden werden, welches die Bedingungen 1. bis 6. des § 1 erfüllt, nicht nur aus dem einen Elemente 0 besteht, eine Einheit besitzt, und in welchem das Produkt zweier von 0 verschiedener Elemente stets wieder von 0 verschieden ist. Unter Einheit ist dabei ein Element \(\varepsilon\) zu verstehen, für welches die Gleichung \(x\varepsilon=x\) durch alle Elemente des Systems befriedigt wird; es ist sofort zu sehen, daß nicht mehr als eine Einheit existieren kann.

Jeder Körper ist zugleich Integritätsbereich, während das System der ganzen Zahlen beweist, daß nicht jeder Integritätsbereich ein Körper ist. --- Die in § 2 über Körper angestellten Betrachtungen lassen sich ohne weiteres auf Integritätsbereiche ausdehnen. Ein Teilsystem \(\mathfrak J'\) eines Integritätsbereiches \(\mathfrak J\) stellt einen Integritätsbereich dar, wenn es die Einheit enthält, und wenn Summe, Differenz, Produkt zweier Elemente aus \(\mathfrak J'\) stets wieder zu \(\mathfrak J'\) gehören. Die Sätze 1., 2. des § 2 gelten, wie man sofort sieht, auch für Integritätsbereiche; man hat in ihnen nur das Wort (Teil-) Körper überall durch (Teil-) Integritätsbereich zu ersetzen. Die \emph{Adjunktion} bei Integritätsbereichen bezeichnen wir durch eckige Klammern, so daß \(\mathfrak J[\mathfrak S]\) einen Integritätsbereich \(\overline{\mathfrak J}\) darstellt, der den Integritätsbereich \(\mathfrak J\) und das Elementensystem \(\mathfrak S\) umfaßt und so beschaffen ist, daß \(\mathfrak S\) nicht schon in einem von \(\overline{\mathfrak J}\) verschiedenen zwischen \(\mathfrak J\) und \(\overline{\mathfrak J}=\mathfrak J[\mathfrak S]\) gelegenen Integritätsbereich\NFolio{10}{178} enthalten ist. Wenn \(\mathfrak J\) ein Körper ist, so hat man hiernach zwischen \(\mathfrak J[\mathfrak S]\) und \(\mathfrak J(\mathfrak S)\) zu unterscheiden. --- Nunmehr läßt sich, wie sofort ersichtlich, auch der Satz 3. des § 2 auf Integritätsbereiche ausdehnen.

Sind \(a\) und \(b\) Elemente eines Integritätsbereichs \(\mathfrak J\), so sagen wir: \emph{\(b\) ist teilbar durch \(a\), \(a\) geht in \(b\) auf, ist ein Teiler von \(b\)} u. s. f., wenn es in \(\mathfrak J\) ein Element \(x\) gibt, für welches die Gleichung \(ax=b\) erfüllt ist. Sind \(b\) und \(c\) durch \(a\) teilbar, so gilt dasselbe für \(b+c\), \(b-c\) und für \(b\cdot d\), wenn \(d\) ein beliebiges Element aus \(\mathfrak J\) ist. Der Begriff der Teilbarkeit ist jedoch ein relativer, von dem betrachteten Integritätsbereich abhängiger; ist das Element \(b\) in \(\mathfrak J\) durch \(a\) nicht teilbar, so kann es doch in einem erweiterten Bereiche durch \(a\) teilbar werden.

\emph{Quotientenbildung:} --- Es sei ein Integritätsbereich \(\mathfrak J\) in einem Körper \(\mathfrak L\) enthalten. Bezeichnen wir durch die einzelnen Buchstaben Elemente aus \(\mathfrak J\), so gilt in \(\mathfrak L\) nach den für jeden Körper bestehenden Gesetzen:

\Li{1)}{besteht eine der Gleichungen \(a=\frac{a'}{b'}\), \(\frac{a'}{b'}=a\), \(ab'=a'\), so bestehen auch die beiden anderen,}

\Li{2)}{aus \(\frac ab=\frac{a'}{b'}\) folgt \(ab'=a'b\), und umgekehrt,}

\Li{3)}{\(\displaystyle \frac ab+\frac{a'}{b'}=\frac{ab'+a'b}{bb'}\), \(\displaystyle \frac ab\cdot\frac{a'}{b'}=\frac{aa'}{bb'}\),}

\Li{4)}{\(\displaystyle \frac ab-\frac{a'}{b'}=\frac{ab'-a'b}{bb'}\), \(\displaystyle \frac ab:\frac{a'}{b'}=\frac{ab'}{a'b}\).}

Dabei ist natürlich vorausgesetzt, daß die Nenner von 0 verschieden sind, während im übrigen die Buchstaben beliebige Elemente aus \(\mathfrak J\) bezeichnen. Aus 3), 4) ist zu ersehen, daß diejenigen Elemente von \(\mathfrak L\), die sich als Quotienten von Elementen aus \(\mathfrak J\) darstellen, einen Körper \(\mathfrak K\) bilden, aus 1) --- weil hiernach \(\frac a\varepsilon=a\) ---, daß \(\mathfrak K\) den Integritätsbereich \(\mathfrak J\) umfaßt. Wir sagen: \(\mathfrak K\) geht durch \emph{Quotientenbildung} aus \(\mathfrak J\) hervor. Einen solchen Körper muß es also geben, sobald überhaupt \(\mathfrak J\) in einem Körper \(\mathfrak L\) enthalten sein kann. Um diese Möglichkeit zu prüfen, hat man daher nur zu untersuchen, ob es statthaft ist, für die Ausdrücke von der Form \(\frac ab\) die Begriffe \emph{Gleichheit, Summe, Produkt} durch 1), 2), 3) zu definieren, und ob man so zu einem \(\mathfrak J\) enthaltenden Körper gelangt. Daß dies in der Tat bei jedem Integritätsbereich \(\mathfrak J\) der Fall ist, ergibt sich leicht. Prüfen wir z. B. die \NFolio{10}{179}Definition der Gleichheit, so ergeben sich aus der Annahme \(\frac ab=\frac{a'}{b'}\), \(\frac{a'}{b'}=\frac{a''}{b''}\) nach 2) die Gleichungen \(ab'=a'b\), \(a'b''=a''b'\), aus diesen, nach den in \(\mathfrak J\) geltenden Gesetzen, durch Multiplikation: \(ab'a'b''=a'ba''b'\), also, da \(b'\ne0\) ist, \(ab''a'=a''ba'\) und, wenn \(a'\ne0\) ist, \(ab''=a''b\). Ist aber \(a'=0\), so folgt aus \(ab'=a'b\), \(a'b''=a''b'\), \(b\ne0\), \(b'\ne0\), daß \(a=0\), \(a''=0\), mithin wiederum \(ab''=a''b\) ist. In jedem Falle folgt so aus \(\frac ab=\frac{a'}{b'}\), \(\frac{a'}{b'}=\frac{a''}{b''}\), daß auch \(\frac ab=\frac{a''}{b''}\) ist; und Entsprechendes gilt auf Grund von 1) auch, wenn man nicht 3 Quotienten, sondern etwa nur zwei und ein einzelnes Element aus \(\mathfrak J\) betrachtet usf. Ferner folgt aus \(\frac ab=\frac{a'}{b'}\) auf Grund von 2), daß umgekehrt \(\frac{a'}{b'}=\frac ab\) ist. Endlich ist nach 2) stets \(\frac ab=\frac ab\). Was die Definitionen von Summe und Produkt anlangt, so hat man nachzuweisen, daß sie eindeutig sind, d. h. daß das Resultat sich nicht ändert, wenn man einen Summanden oder Faktor durch einen ihm gleichen ersetzt. Ist dies geschehen, so ist erwiesen, daß ein System mit doppelter Komposition vorliegt, und es ist weiter zu zeigen, daß alle 7 in § 1 angegebenen Bedingungen erfüllt sind. Auf Grund von 1) enthält der Körper dann den Integritätsbereich \(\mathfrak J\). --- Alle diese Untersuchungen erledigen sich in ähnlicher Weise wie der Nachweis für die Berechtigung der durch 1), 2) gegebenen Definition der Gleichheit, und es erübrigt sich daher, auf die Einzelheiten der Beweisführung näher einzugehen.

Der Körper \(\mathfrak K\), welcher aus \(\mathfrak J\) durch Quotientenbildung hervorgeht, ist natürlich, wenn \(\mathfrak J\) ein Körper ist, mit \(\mathfrak J\) identisch. Dieser Fall liegt immer vor, wenn \(\mathfrak J\) nur endlich viele, sagen wir \(m\) Elemente enthält. Denn sind alsdann \(a\,(\ne0)\) und \(b\) Elemente von \(\mathfrak J\), so durchläuft mit \(x\) zugleich \(ax\) alle \(m\) Elemente von \(\mathfrak J\), wird also einmal gleich \(b\), d. h. die Bedingung 7 des § 1 ist erfüllt, \(\mathfrak J\) ist ein Körper. --- Aus isomorphen Integritätsbereichen gehen durch Quotientenbildung, wie sofort ersichtlich, isomorphe Körper hervor.

\section*{§ 4. Primkörper. Charakteristik.}

Um einen Einblick in die verschiedenen möglichen Körpertypen zu gewinnen, haben wir zunächst auf die Bildung der einfachsten Körper auszugehen\NFolio{10}{180}, sodann zu untersuchen, wie aus einmal vorhandenen Körpern durch Erweiterung neue abgeleitet werden können. Die erste Aufgabe führt auf den Begriff des \emph{\Example{61}Primkörpers}. Hierunter verstehen wir einen Körper, welcher außer sich selbst keinen Teilkörper besitzt. Es gilt der Satz:

1. \emph{In jedem Körper \(\mathfrak K\) ist ein und nur ein Primkörper enthalten.} Es bezeichne nämlich \(\mathfrak U\) das System aller Teilkörper von \(\mathfrak K\), \(\mathfrak P\) ihren Durchschnitt. \(\mathfrak P\) ist selbst ein zu \(\mathfrak U\) gehöriger Körper, und wenn \(\mathfrak P'\) Teilkörper von \(\mathfrak P\) ist, so gehört \(\mathfrak P'\) ebenfalls zu \(\mathfrak U\), muß also \(\mathfrak P\) enthalten, daher mit \(\mathfrak P\) identisch sein. Somit ist \(\mathfrak P\) Primkörper. Ist andererseits \(\mathfrak T\) Teilkörper von \(\mathfrak K\), so ist \(\mathfrak P\) Teilkörper von \(\mathfrak T\); soll also \(\mathfrak T\) Primkörper sein, so muß \(\mathfrak T\) mit \(\mathfrak P\) identisch sein.

In gleicher Weise definieren wir als \emph{Prim-Integritätsbereich} einen solchen, welcher außer sich selbst keinen Integritätsbereich enthält. Der Durchschnitt aller in einem Integritätsbereiche \(\mathfrak J\) enthaltenen Integritätsbereiche stellt den einzigen in \(\mathfrak J\) enthaltenen Prim-Integritätsbereich dar.

Es sei nun \(\mathfrak K\) ein System, das wir zunächst nur als Integritätsbereich voraussetzen wollen, \(\alpha\) ein Element von \(\mathfrak K\). Wir setzen
\[ \alpha=1\alpha,\quad \alpha+\alpha=2\alpha,\quad 2\alpha+\alpha=3\alpha,\ldots, \]
wobei \(1,2,3,\ldots\) als abkürzende Zeichen, nicht aber als Elemente von \(\mathfrak K\) aufzufassen sind. Die Elemente \(\alpha,2\alpha,3\alpha,\ldots\) heißen die \emph{natürlichen Vielfachen von \(\alpha\)}. Bezeichnet ferner \(-n\) eine negative ganze Zahl, so setzen wir
\[ -(n\alpha)=(-n)\alpha. \]
Hierdurch ist für jede ganze Zahl \(m\) das Element \(m\alpha\) erklärt. Die Elemente \(m\alpha\) heißen die \emph{ganzzahligen Vielfachen von \(\alpha\)}. Für \(\alpha=\varepsilon\) ergeben sich, wenn \(m,m'\) ganze Zahlen bedeuten, sofort die Gleichungen
\[m\varepsilon+m'\varepsilon=(m+m')\varepsilon,\quad m\varepsilon-m'\varepsilon=(m-m')\varepsilon,\quad (m\varepsilon)\cdot(m'\varepsilon)=(mm')\varepsilon, \tag{1.}\]
aus denen hervorgeht, daß die ganzzahligen Vielfachen von \(\varepsilon\) einen Integritätsbereich \(\mathfrak J\) bilden. Da jeder in \(\mathfrak K\) enthaltene Integritätsbereich die Einheit \(\varepsilon\), also auch die ganzzahligen Vielfachen von \(\varepsilon\) enthält, so stellt \(\mathfrak J\) den in \(\mathfrak K\) enthaltenen Prim-Integritätsbereich dar. Ist \(\mathfrak K\) ein Körper, \(\mathfrak P\) der in \(\mathfrak K\) enthaltene Primkörper, so enthält \(\mathfrak P\) alle Elemente von \(\mathfrak J\), daher\NFolio{10}{181} auch alle Quotienten aus Elementen von \(\mathfrak J\). Da aber diese bereits einen Körper bilden, so ist mit ihnen der Primkörper \(\mathfrak P\) erschöpft.

\emph{Es sind nun zwei Fälle denkbar:} Entweder nämlich sind die ganzzahligen Vielfachen von \(\varepsilon\) alle voneinander verschieden, d. h. es ist nur dann \(m\varepsilon=m'\varepsilon\), wenn \(m=m'\) ist, oder es kann jene Gleichung auch ohne diese statthaben. Im ersten Fall hat man eine ein-eindeutige Beziehung zwischen \(\mathfrak J\) und dem System der ganzen Zahlen, welche sich zufolge (1.) als isomorph erweist. Ist \(\mathfrak K\) ein Körper, so folgt hieraus weiter, daß der in \(\mathfrak K\) enthaltene Primkörper \(\mathfrak P\) mit dem Körper der rationalen Zahlen isomorph ist. Im zweiten Falle gibt es natürliche Vielfache von \(\varepsilon\), die gleich 0 sind. Ist \(p\) die kleinste natürliche Zahl, für welche \(p\cdot\varepsilon=0\) wird, und sind \(m,m'\) natürliche Zahlen \(<p\), so folgt aus \(m\varepsilon\ne0\), \(m'\varepsilon\ne0\), daß \((mm')\varepsilon=(m\varepsilon)\cdot(m'\varepsilon)\ne0=p\varepsilon\), also \(mm'\ne p\) ist. \(p\) ist also nicht Produkt irgend zweier kleinerer Zahlen, mithin Primzahl. Wir nennen \(p\) die \emph{\Example{10}Charakteristik} von \(\mathfrak K\), während wir in dem zuerst besprochenen Falle \(\mathfrak K\) die \emph{Charakteristik} 0 beilegen. \emph{Sonach kommt jedem Integritätsbereich eine Charakteristik zu, welche entweder 0 oder eine Primzahl ist.} Ist die Charakteristik eine Primzahl \(p\), so folgt weiter, daß dann und nur dann \(m\varepsilon=m'\varepsilon\) wird, wenn \(m\equiv m'\pmod p\) ist. Dies zeigt in Verbindung mit den Gleichungen (1.), daß hier der Prim-Integritätsbereich \(\mathfrak J\) mit dem System der Restklassen der Primzahl \(p\) isomorph ist, und da dieses System bereits ein Körper ist, so wird hier \(\mathfrak J=\mathfrak P\). Somit ergibt sich:

2. \emph{Die einzigen Primkörper, welche existieren, sind die Körper vom Typus des Körpers der rationalen Zahlen (den wir fortan durch \(\mathfrak P_0\) bezeichnen) und die vom Typus des Restklassensystems einer Primzahl \(p\) (fortan durch \(\mathfrak P_p\) bezeichnet).}

Aus dem Vorangehenden folgt weiter:

3. \emph{Alle Teilkörper eines Körpers \(\mathfrak K\) haben dieselbe Charakteristik wie \(\mathfrak K\).}

Ist \(\alpha\) irgendein Element eines Körpers \(\mathfrak K\), \(m\) eine ganze Zahl, so ist \(m\alpha=(m\varepsilon)\cdot\alpha\); ist also \(\alpha\ne0\), so ist \(m\alpha\) nur dann \(=0\), wenn \(m\varepsilon=0\) ist. Also:

4. \emph{Ein ganzzahliges Vielfaches \(m\alpha\) eines von 0 verschiedenen Elementes \(\alpha\) im Körper \(\mathfrak K\) ist dann und nur dann \(=0\), wenn entweder \(m=0\) oder die Charakteristik von \(\mathfrak K\) eine Primzahl und \(m\) durch diese Primzahl teilbar ist.}

Natürlich gelten diese Sätze auch für Integritätsbereiche.

\NFolio{10}{182}\section*{§ 5. Äquivalente Erweiterungen. Einfache Erweiterungen. Transzendente und algebraische Elemente. Adjunktion eines transzendenten Elementes. Ganze und rationale Funktionen.}

Sind \(\mathfrak L\) und \(\mathfrak L'\) Erweiterungskörper eines Körpers \(\mathfrak K\), so sagen wir: \emph{\(\mathfrak L\) und \(\mathfrak L'\) stellen \emph{äquivalente} Erweiterungen von \(\mathfrak K\) dar}, wenn \(\mathfrak L\) und \(\mathfrak L'\) in der Weise isomorph aufeinander abgebildet werden können, daß jedes Element von \(\mathfrak K\) sich selbst entspricht. --- Die Äquivalenz zweier Erweiterungen \(\mathfrak L,\mathfrak L'\) setzt also den Isomorphismus voraus; es können aber sehr wohl auch nicht-äquivalente Erweiterungen eines Körpers isomorphe Körper ergeben. --- Liegt die Aufgabe vor, einen Körper so zu erweitern, daß der neu entstandene Körper gewissen Bedingungen genügt, und zeigt es sich, daß alle Erweiterungen, welche die gestellten Bedingungen erfüllen, äquivalent sind, so sagen wir, \emph{daß die Erweiterungsaufgabe im wesentlichen nur eine Lösung hat}. In diesem Sinne ist z. B. die Aufgabe, den Körper \(\mathfrak R\) der reellen Zahlen so zu erweitern, daß jedes Element des neuen Körpers einer algebraischen Gleichung in \(\mathfrak R\) genügt, aber nicht jedes schon in \(\mathfrak R\) enthalten ist, im wesentlichen nur auf eine Weise lösbar.

Als die einfachsten Erweiterungen eines Körpers \(\mathfrak K\) bieten sich diejenigen dar, welche aus \(\mathfrak K\) durch Adjunktion eines einzigen Elementes hervorgehen. Wir bezeichnen dieselben als \emph{\Example{20}einfache} Erweiterungen, und wir nennen, wenn \(\mathfrak L\) eine solche ist, jedes Element \(\alpha\) von \(\mathfrak L\), für welches \(\mathfrak K(\alpha)=\mathfrak L\) wird, ein \emph{primitives Element von \(\mathfrak L\) in bezug auf \(\mathfrak K\)}. --- Es gehe durch Adjunktion eines Elementes \(x\) aus \(\mathfrak K\) der Körper \(\mathfrak K(x)\) hervor. Zwischen \(\mathfrak K\) und \(\mathfrak K(x)\) liegt der Integritätsbereich \(\mathfrak K[x]\) (§ 3). Derselbe enthält alle Elemente von der Form
\[ c_0+c_1x+c_2x^2+\cdots+c_nx^n, \]
worin die Koeffizienten \(c\) beliebige Elemente aus \(\mathfrak K\) sind. Zur bequemeren Darstellung denken wir uns die genannten Elemente aus \(\mathfrak K[x]\) in der Form unendlicher Reihen
\[\sum c_k x^k \tag{1.}\]
geschrieben, wobei natürlich immer vorausgesetzt ist, daß von einem bestimmten\NFolio{10}{183} Index \(k\) an alle Koeffizienten gleich 0 sind. Dann gelten die Gleichungen:
\[\begin{cases} \displaystyle \sum a_kx^k+\sum b_kx^k=\sum(a_k+b_k)x^k,\\[0.45em] \displaystyle \left(\sum a_kx^k\right)\cdot\left(\sum b_kx^k\right)=\sum c_kx^k,\quad (c_k=a_0b_k+a_1b_{k-1}+\cdots+a_kb_0), \end{cases} \tag{2.}\]
und
\[\sum a_kx^k-\sum b_kx^k=\sum(a_k-b_k)x^k, \tag{3.}\]
aus denen hervorgeht, daß die Elemente der Form (1.) sich durch Addition, Subtraktion, Multiplikation reproduzieren. Da alle Elemente aus \(\mathfrak K\), so insbesondere auch \(\varepsilon\), unter den Elementen von der Form (1.) enthalten sind, so bilden diese Elemente einen \(\mathfrak K\) umfassenden Integritätsbereich und dieser muß, weil er auch \(x\) enthält, mit \(\mathfrak K[x]\) identisch sein. Der Körper \(\mathfrak K(x)\) enthält den Integritätsbereich \(\mathfrak K[x]\), also auch einen bestimmten Körper \(\mathfrak L\), der aus \(\mathfrak K[x]\) durch Quotientenbildung hervorgeht (§ 3). Da aber \(\mathfrak L\) sowohl \(\mathfrak K\) wie \(x\) umfaßt, so ist \(\mathfrak K(x)\) mit \(\mathfrak L\) identisch.

Wie bei der Bildung der einfachsten \emph{Körper}, so haben wir auch bei der Bildung der einfachsten \emph{Erweiterungen} zwei Fälle zu unterscheiden. Der erste entspricht der Annahme, daß zwei Elemente \(\sum a_kx^k\), \(\sum b_kx^k\) aus \(\mathfrak K[x]\) immer nur dann einander gleich sind, wenn für jedes \(k\) \(a_k=b_k\) wird, der zweite der gegenteiligen. Wir nennen im ersten Falle das Element \(x\) \emph{\Example{75}transzendent}, im zweiten \emph{algebraisch in bezug auf \(\mathfrak K\)}, und wollen gleich hier noch einige weitere für die Folge wichtige Bezeichnungen einführen: Ist \(\mathfrak L\) ein beliebiger Erweiterungskörper von \(\mathfrak K\), so heißen \(n\) Elemente \(\alpha_1,\ldots,\alpha_n\) von \(\mathfrak L\) \emph{linear abhängig} oder \emph{linear unabhängig in bezug auf \(\mathfrak K\)}, je nachdem eine lineare homogene Relation
\[ a_0\alpha_0+\cdots+a_n\alpha_n=0,\Sic{10-1} \]
in welcher die Koeffizienten \(a\) Elemente aus \(\mathfrak K\) und nicht sämtlich gleich 0 sind, existiert oder nicht existiert. Die Elemente \(\alpha_1,\ldots,\alpha_n\) brauchen nicht alle voneinander verschieden zu sein, aber es ist klar, daß sie, wenn gleiche unter ihnen vorkommen, stets linear abhängig sind. Wir bemerken ferner, daß die Elemente \(\alpha_1,\ldots,\alpha_n\) linear abhängig sind, wenn schon ein Teil von ihnen linear abhängig ist, und gelangen auf Grund hiervon zu einer Ausdehnung unserer Definition auf Systeme von unendlich vielen Elementen. Ein System \(\mathfrak S\) von unendlich vielen Elementen \NFolio{10}{184}aus \(\mathfrak L\) bezeichnen wir als linear abhängig oder unabhängig in bezug auf \(\mathfrak K\), je nachdem ein \emph{endliches} Teilsystem von \(\mathfrak S\), welches in bezug auf \(\mathfrak K\) linear abhängig ist, existiert oder nicht existiert. Die oben getroffene Unterscheidung zwischen (relativ) transzendenten und algebraischen Elementen kann nunmehr auch so formuliert werden: \emph{Das Element \(x\) ist in bezug auf \(\mathfrak K\) transzendent oder algebraisch, je nachdem seine Potenzen}
\[ \varepsilon,x,x^2,\ldots x^n,\ldots \]
\emph{in bezug auf \(\mathfrak K\) linear unabhängig oder abhängig sind.}

Wir fassen zunächst die Adjunktion eines \emph{transzendenten} Elementes ins Auge, die im gegenwärtigen Paragraphen allein behandelt werden soll. Hier gilt:

1. \emph{Jeder Körper \(\mathfrak K\) kann durch Adjunktion eines transzendenten Elementes \(x\) erweitert werden.}

Bilden wir nämlich mittels der Elemente von \(\mathfrak K\) alle Ausdrücke von der Form (1.), bestimmen wir, daß zwei solche Ausdrücke \(\sum a_kx^k\), \(\sum b_kx^k\) nur dann als gleich gelten sollen, wenn für jedes \(k\) \(a_k=b_k\) wird, und setzen wir die Gleichungen (2.) als Definitionen für Addition und Multiplikation fest, so haben wir ein \(\mathfrak K\) umfassendes System mit doppelter Komposition geschaffen, welches, wie die direkte Ausrechnung sofort ergibt, den Bedingungen 1.--6. des § 1 entspricht. Sind ferner \(\alpha=\sum a_kx^k\) und \(\beta=\sum b_kx^k\) zwei von 0 verschiedene Elemente dieses Systems, \(a_m,b_n\) die letzten von 0 verschiedenen Koeffizienten, so wird in dem Produkt \(\alpha\cdot\beta=\sum c_kx^k\) der Koeffizient \(c_{m+n}=a_m\cdot b_n\ne0\), also \(\alpha\cdot\beta\ne0\). Da das System auch eine Einheit enthält, so stellt es einen Integritätsbereich \(\mathfrak J\) dar, und da alle Elemente von \(\mathfrak J\) aus \(x\) und den Elementen von \(\mathfrak K\) durch Addition und Multiplikation gebildet sind, so ist \(\mathfrak J=\mathfrak K[x]\). Aus \(\mathfrak J\) erhält man aber, wie aus jedem Integritätsbereich, durch Quotientenbildung einen Körper, den Körper \(\mathfrak K(x)\).

2. \emph{Alle Erweiterungen eines Körpers, welche durch Adjunktion eines transzendenten Elementes entstehen, sind äquivalent.}

Denn sind \(\mathfrak K(x)\), \(\mathfrak K(y)\) zwei solche Erweiterungen, und ordnet man jedem Element von \(\mathfrak K(x)\), das man sich in der Form eines Quotienten zweier Elemente von der Form (1.) dargestellt denkt, dasjenige Element von \(\mathfrak K(y)\) zu, welches man erhält, indem man \(x\) durch \(y\) ersetzt, so ist \NFolio{10}{185}leicht zu sehen, daß man eine isomorphe Beziehung zwischen \(\mathfrak K(x)\) und \(\mathfrak K(y)\) hat, bei welcher jedes Element von \(\mathfrak K\) sich selbst entspricht.

Die Elemente des Körpers \(\mathfrak K(x)\) nennen wir auch \emph{rationale}, die des Integritätsbereiches \(\mathfrak K[x]\) \emph{ganze Funktionen der Transzendenten oder Unbestimmten \(x\) im Körper \(\mathfrak K\)} und verwenden zu ihrer Bezeichnung in der üblichen Weise die Funktionszeichen \(f(x)\), \(g(x)\), usw. Eine ganze Funktion
\[ f(x)=c_0+c_1x+\cdots+c_nx^n \]
heißt vom \emph{Grade \(n\)}, wenn \(c_n\ne0\) ist, so daß die ganzen Funktionen vom Grade 0 durch die von 0 verschiedenen Elemente aus \(\mathfrak K\) dargestellt werden. Dem Element 0 schreiben wir keinen Grad zu; wird jedoch von einer ganzen Funktion ausgesagt, daß ihr Grad unterhalb einer gewissen Grenze liegt, so soll immer der Fall mit inbegriffen sein, daß die Funktion gleich 0 ist.

Sind \(f(x)\) und \(g(x)\) ganze Funktionen der Unbestimmten \(x\) im Körper \(\mathfrak K\) und ist \(g(x)\ne0\), \(n\) der Grad von \(g(x)\), so kann man durch das bekannte Divisionsverfahren im Körper \(\mathfrak K\) zwei ganze Funktionen \(q(x)\) und \(r(x)\) so bestimmen, daß erstens
\[f(x)=q(x)\cdot g(x)+r(x) \tag{4.}\]
und zweitens der Grad von \(r(x)<n\) wird. Die Funktionen \(q(x)\) und \(r(x)\) sind durch die beiden Forderungen eindeutig bestimmt. Die Gleichung \(r(x)=0\) besagt, daß \(f(x)\) durch \(g(x)\) teilbar ist. Es kann auch sein, daß jede der Funktionen \(f(x)\), \(g(x)\) durch die andere teilbar ist; dann unterscheiden sie sich nur um einen Faktor vom Grade 0, der also ein Element aus \(\mathfrak K\) ist. Zwei solche Funktionen sind in allen die Teilbarkeit betreffenden Fragen als im wesentlichen gleich anzusehen. Auf der eindeutigen Bestimmtheit der in (4.) auftretenden Funktionen \(q(x),r(x)\) beruht es, daß es für diese Fragen (im Gegensatz zu den später behandelten der Irreduzibilität) gleichgiltig ist, in welchem Körper \(\mathfrak K\) die Funktionen betrachtet werden; es muß nur eben ein Körper sein, dem die Koeffizienten der Funktionen als Elemente angehören, während \(x\) in bezug auf ihn transzendent ist. --- Dies gilt auch für die Frage nach dem \emph{größten gemeinsamen Teiler} \(t(x)\) zweier ganzer Funktionen \(f(x),g(x)\), in welchem jeder gemeinsame Teiler von \(f(x)\) und \(g(x)\) aufgeht. \(t(x)\) ist gleich 0, wenn \NFolio{10}{186}\(f(x)=0\), \(g(x)=0\) ist, sonst von 0 verschieden und nur bis auf einen Faktor vom Grade 0 bestimmt. Um \(t(x)\) eindeutig zu fixieren, setzen wir fest, daß der Koeffizient der höchsten Potenz von \(x\) gleich der Einheit sein soll, und bezeichnen den so bestimmten größten gemeinsamen Teiler \(t(x)\) von \(f(x)\) und \(g(x)\) durch
\[ (f(x),g(x)). \]

Das Eulersche\Sic{10-2} Verfahren lehrt \(t(x)\) finden und in der Form
\[t(x)=f(x)\cdot g_1(x)+g(x)\cdot f_1(x) \tag{5.}\]
darstellen. Die hier auftretenden ganzen Funktionen \(f_1(x),g_1(x)\) sind eindeutig bestimmt, wenn gefordert wird, daß ihre Grade bzw. kleiner sein sollen als die Grade von \(f(x)\) und \(g(x)\); sie gehören wie \(t(x)\) zu jedem Körper, zu dem die Funktionen \(f(x),g(x)\) gehören. Durch die Gleichung
\[ (f(x),g(x))=\varepsilon \]
wird ausgedrückt, daß \(f(x)\) und \(g(x)\) teilerfremd sind.

Vom Eulerschen\Sic{10-3} Algorithmus aus gelangt man in bekannter Weise weiter zu den Sätzen

3. \emph{Ist \(f(x)\) zu \(g(x)\) teilerfremd, \(f(x)\cdot h(x)\) durch \(g(x)\) teilbar, so ist \(h(x)\) durch \(g(x)\) teilbar.}

4. \emph{Sind \(f(x)\) und \(h(x)\) zu \(g(x)\) teilerfremd, so ist auch \(f(x)\cdot h(x)\) zu \(g(x)\) teilerfremd.}

Es werde der Körper \(\mathfrak K\) durch Adjunktion eines transzendenten Elementes \(x\) zu \(\mathfrak K(x)\) erweitert. Jedes Element \(\xi\) von \(\mathfrak K(x)\) läßt sich dann auf unendlich viele Weisen als Quotient zweier Elemente \(f(x),g(x)\) von \(\mathfrak K[x]\) darstellen. Durch Kürzen mit dem größten gemeinsamen Teiler kann man bewirken, daß Zähler und Nenner teilerfremd sind, sodann kann durch Multiplikation von Zähler und Nenner mit einem Element aus \(\mathfrak K\) bewirkt werden, daß im Nenner der Koeffizient der höchsten Potenz gleich \(\varepsilon\) wird. So erhalten wir eine „reduzierte“ Darstellung von \(\xi\), und es gibt nur eine solche. Denn nehmen wir zwei reduzierte Darstellungen von \(\xi\) an
\[ \xi=\frac{f(x)}{g(x)}=\frac{f_1(x)}{g_1(x)}, \]
so folgt
\NFolio{10}{187}\[ f(x)\cdot g_1(x)=f_1(x)\cdot g(x), \]
und hieraus, weil \(g(x)\) zu \(f(x)\) teilerfremd ist, aber in dem Produkt \(f(x)\cdot g_1(x)\) aufgeht, daß \(g(x)\) in \(g_1(x)\) aufgehen muß. Ebenso muß \(g_1(x)\) in \(g(x)\) aufgehen, und da beide Funktionen \(\varepsilon\) zum Koeffizienten der höchsten Potenz haben, so ergibt sich \(g(x)=g_1(x)\), \(f(x)\cdot g(x)=f_1(x)\cdot g(x)\), also auch \(f(x)=f_1(x)\). --- Es bezeichne wieder \(\xi=\frac{f(x)}{g(x)}\) die reduzierte Darstellung des Elementes \(\xi\) aus \(\mathfrak K(x)\). Nehmen wir an, daß \(\xi\) in bezug auf \(\mathfrak K\) algebraisch ist. Dann besteht eine Relation von der Form
\[c_0+c_1\xi+\cdots+c_n\xi^n=0, \tag{6.}\]
in welcher die Koeffizienten \(c\) dem Körper \(\mathfrak K\) angehören und \(c_n\ne0\) angenommen werden darf. Wir dürfen aber, sofern \(\xi\ne0\), auch \(c_0\ne0\) annehmen. Denn wenn \(c_\mu\) der erste von 0 verschiedene Koeffizient ist, so folgt aus (6.) die Gleichung
\[ c_\mu+c_{\mu+1}\xi+\cdots+c_n\xi^{n-\mu}=0, \]
in welcher wieder das von \(\xi\) freie Glied ungleich 0 ist. Nehmen wir also gleich \(c_0\ne0\) an, so erhalten wir aus (6.) nach Multiplikation mit \((g(x))^n\) eine Gleichung, der wir die Formen
\[ g(x)\bigl[c_0(g(x))^{n-1}+\cdots+c_{n-1}(f(x))^{n-1}\bigr]=-c_n(f(x))^n, \]
\[ -c_0(g(x))^n=f(x)\bigl[c_1(g(x))^{n-1}+\cdots+c_n(f(x))^{n-1}\bigr] \]
geben können, aus denen ersichtlich ist, daß \((f(x))^n\) durch \(g(x)\), \((g(x))^n\) durch \(f(x)\) teilbar ist. Da aber \(f(x)\) und \(g(x)\) teilerfremd sind, so ist dies nach 4. nur möglich, wenn \(f(x)\) und \(g(x)\) vom Grade 0 sind, also \(\xi\) Element des Körpers \(\mathfrak K\) ist. Somit gilt der Satz:

5. \emph{In dem Körper \(\mathfrak K(x)\), welcher aus \(\mathfrak K\) durch Adjunktion eines transzendenten Elementes \(x\) hervorgeht, sind alle Elemente außer denen von \(\mathfrak K\) selbst in bezug auf \(\mathfrak K\) transzendent.}

Dieser Satz, welcher sein Gegenstück in dem Satz 3 des § 6 findet, zeigt, daß die Erweiterungen, welche durch die Adjunktion eines transzendenten Elementes erhalten werden, von denen, welche die Adjunktion eines algebraischen Elementes liefert, durchaus verschieden sind.

In dem Körper \(\mathfrak K(x)\), welcher aus \(\mathfrak K\) durch Adjunktion des transzendenten Elementes \(x\) hervorgeht, sind alle Elemente rationale Funktionen \NFolio{10}{188}von \(x\) oder natürlich auch von irgendeinem andern primitiven Elemente, während hingegen die Unterscheidung der Elemente von \(\mathfrak K(x)\) als \emph{ganze} und \emph{gebrochene} sich auf ein bestimmtes Element \(x\) bezieht. Ein von der Wahl des primitiven Elementes unabhängiger Begriff ist (wie noch gezeigt werden soll) der \emph{Grad einer rationalen Funktion} \(R(x)\). Ist \(R(x)=\frac{f(x)}{g(x)}\) die Darstellung von \(R(x)\) in reduzierter Form, und sind \(m\) und \(n\) die Grade von \(f(x)\) und \(g(x)\), so heißt die größere der Zahlen \(m\) und \(n\), und wenn beide gleich sind, die Zahl \(m=n\) der \emph{Grad} der rationalen Funktion \(R(x)\). Wir beweisen:

6. \emph{Eine rationale Funktion \(n\)-ten Grades von einer rationalen Funktion \(\nu\)-ten Grades (\(n>0\), \(\nu>0\)) ist eine Funktion vom Grade \(n\cdot\nu\).}

Es seien in reduzierter Darstellung
\[R(x)=\frac{f(x)}{g(x)},\qquad \Rho(x)=\frac{\varphi(x)}{\psi(x)} \tag{7.}\]
rationale Funktionen von \(x\) im Körper \(\mathfrak K\), \(n\) und \(\nu\) ihre Grade,
\[\begin{cases} f(x)=a_0x^n+\cdots+a_n,\qquad g(x)=b_0x^n+\cdots+b_n,\\ \varphi(x)=\alpha_0x^\nu+\cdots+\alpha_\nu,\qquad \psi(x)=\beta_0x^\nu+\cdots+\beta_\nu. \end{cases} \tag{8.}\]
Dann können weder die Elemente \(a_0,b_0\), noch die Elemente \(\alpha_0,\beta_0\) zugleich verschwinden. Da \(f(x)\) und \(g(x)\) teilerfremd sind, kann man zwei ganze Funktionen \(f_1(x),g_1(x)\), deren Grade \(<n\) sind, so bestimmen, daß
\[f(x)\cdot g_1(x)+g(x)\cdot f_1(x)=\varepsilon \tag{9.}\]
wird. Setzt man
\[\gamma=a_0\alpha_0^n+a_1\alpha_0^{n-1}\beta_0+\cdots+a_n\beta_0^n, \qquad \delta=b_0\alpha_0^n+b_1\alpha_0^{n-1}\beta_0+\cdots+b_n\beta_0^n, \tag{10.}\]
so ist im Falle \(\beta_0\ne0\)
\[ \gamma=f\!\left(\frac{\alpha_0}{\beta_0}\right)\beta_0^n, \qquad \delta=g\!\left(\frac{\alpha_0}{\beta_0}\right)\beta_0^n, \]
also nach (9.)
\[ \gamma g_1\!\left(\frac{\alpha_0}{\beta_0}\right)+\delta f_1\!\left(\frac{\alpha_0}{\beta_0}\right)=\beta_0^n\ne0, \]
und es können also \(\gamma\) und \(\delta\) nicht zugleich 0 sein. Dasselbe ist aber auch der Fall, wenn \(\beta_0=0\) ist. Denn alsdann ist \(\alpha_0\ne0\), \(\gamma=a_0\alpha_0^n\), \(\delta=b_0\alpha_0^n\), woraus, weil \(a_0\) und \(b_0\) nicht zugleich verschwinden, das Behauptete folgt. \NFolio{10}{189}Nun stellen aber \(\gamma\) und \(\delta\) die Koeffizienten der \(n\cdot\nu\)-ten Potenz von \(x\) in den ganzen Funktionen
\[\begin{cases} \sigma(x)=a_0\varphi^n+a_1\varphi^{n-1}\psi+\cdots+a_n\psi^n,\\ \tau(x)=b_0\varphi^n+b_1\varphi^{n-1}\psi+\cdots+b_n\psi^n \end{cases} \tag{11.}\]
dar (wo \(\varphi\) und \(\psi\) für \(\varphi(x)\) und \(\psi(x)\) geschrieben ist). Von den Funktionen \(\sigma(x)\) und \(\tau(x)\), deren keine, wie aus (11.) und (8.) ersichtlich ist, den Grad \(n\cdot\nu\) überschreitet, muß also wenigstens eine diesen Grad erreichen. Nach (8.) ist
\[\sigma(x)=f\!\left(\frac{\varphi}{\psi}\right)\psi^n, \qquad \tau(x)=g\!\left(\frac{\varphi}{\psi}\right)\psi^n, \tag{12.}\]
also wegen (7.)
\[R(\Rho(x))=\frac{\sigma(x)}{\tau(x)}. \tag{13.}\]
Aus (12.), (9.) folgt
\[\sigma(x)\cdot g_1\!\left(\frac{\varphi}{\psi}\right)\psi^{n-1}+\tau(x)\cdot f_1\!\left(\frac{\varphi}{\psi}\right)\psi^{n-1}=\psi^{2n-1}, \tag{14.}\]
und hierin sind \(g_1\!\left(\frac{\varphi}{\psi}\right)\psi^{n-1}\) und \(f_1\!\left(\frac{\varphi}{\psi}\right)\psi^{n-1}\) ganze Funktionen von \(x\). Setzen wir, indem wir die oben eingeführte Bezeichnung des größten gemeinsamen Teilers anwenden,
\[(\sigma(x),\tau(x))=t(x), \tag{15.}\]
\[(t(x),\psi(x))=u(x), \tag{16.}\]
so geht \(u(x)\) in \(\sigma(x)\), \(\tau(x)\), \(\psi(x)\), also zufolge (11.) auch in \(\varphi^n\) auf. Da aber \(\varphi(x)\) und \(\psi(x)\) teilerfremd sind, so muß \(u(x)=\varepsilon\) sein. Mithin ist \(t(x)\) zu \(\psi(x)\), also auch zu \(\psi^{2n-1}\) teilerfremd. Aus (15.), (14.) geht aber hervor, daß \(t(x)\) in \(\psi^{2n-1}\) aufgeht. Hiernach muß \(t(x)=\varepsilon\) sein, d. h. die Funktionen \(\sigma(x)\), \(\tau(x)\) sind teilerfremd, und da wenigstens eine von ihnen den Grad \(n\cdot\nu\), keine aber einen höheren Grad hat, so ist nach (13.) der Grad der rationalen Funktion \(R(\Rho(x))\) gleich \(n\cdot\nu\), w. z. b. w.

\NFolio{10}{190}Bei dem vorstehenden Beweise wurde der Satz benutzt, daß Gleichungen, welche zwischen rationalen Funktionen einer Transzendenten \(x\) in einem Körper \(\mathfrak K\) bestehen, richtig bleiben, wenn für \(x\) irgend ein Element des Körpers \(\mathfrak K\) oder auch irgend eines Erweiterungskörpers von \(\mathfrak K\) eingesetzt wird, sofern nur durch diese Substitution keine verschwindenden Nenner eingeführt werden. Dieser Satz ist eine unmittelbare Folge des Umstandes, daß für Gleichheit, Summe, Produkt zweier rationaler Funktionen eines transzendenten Elementes nur solche Festsetzungen getroffen wurden, welche auf Grund der allgemeinen Eigenschaften der Körper für jedes Element \(x\) gelten, mag dasselbe transzendent sein oder nicht.

Ist \(y\) ein Element des Körpers \(\mathfrak K(x)\), so ist \(\mathfrak K(y)\) ein Körper zwischen \(\mathfrak K\) und \(\mathfrak K(x)\). Jedes Element von \(\mathfrak K(y)\) hat, als rationale Funktion von \(x\) in \(\mathfrak K\) betrachtet, einen Grad, der nach 6. durch den Grad \(n\) des Elementes \(y\) teilbar ist. Soll \(y\) primitives Element von \(\mathfrak K(x)\) in bezug auf \(\mathfrak K\), also \(\mathfrak K(y)=\mathfrak K(x)\) sein, so muß auch der Grad des Elementes \(x\), das ist 1, durch \(n\) teilbar, also \(n=1\) sein. Diese Bedingung ist aber auch hinreichend. Ist nämlich \(y=\frac{ax+b}{cx+d}\) vom Grade 1, so ist, wie leicht zu sehen, \(ad-bc\ne0\), und es wird \(x=\frac{dy-b}{-cy+a}\); \(x\) gehört also dem Körper \(\mathfrak K(y)\) an, und es ist \(\mathfrak K(y)=\mathfrak K(x)\). Also:

7. \emph{Die primitiven Elemente des Körpers \(\mathfrak K(x)\) sind die rationalen Funktionen vom Grade 1.}

Ist \(z\) irgend ein Element des Körpers \(\mathfrak K(x)=\mathfrak K(y)\), der aus \(\mathfrak K\) durch Adjunktion des transzendenten Elementes \(x\) oder \(y\) entsteht, so kann \(z\) als rationale Funktion von \(x\) oder \(y\) dargestellt werden:
\[ z=R(x)=R_1(y). \]
Da \(y\), als Funktion von \(x\) betrachtet, vom Grade 1 ist, so ist nach 6. der Grad von \(R(x)\) in \(x\) gleich dem Grade von \(R_1(y)\) in \(y\). Somit ergibt sich:

8. \emph{Kann der Körper \(\mathfrak L\) aus \(\mathfrak K\) durch Adjunktion eines transzendenten Elementes erhalten werden, so kommt jedem Element von \(\mathfrak L\) in bezug auf \(\mathfrak K\) ein bestimmter Grad zu, welcher von der Wahl des primitiven Elementes unabhängig ist.}

Wir beweisen noch den Satz:

\NFolio{10}{191}9. \emph{Werden einem Körper \(\mathfrak K_0\) nacheinander \(n\) Elemente \(x_1,x_2,\ldots,x_n\) adjungiert, wodurch die Körper}
\[ \mathfrak K_0(x_1)=\mathfrak K_1, \quad \mathfrak K_1(x_2)=\mathfrak K_2,\ldots, \quad \mathfrak K_{n-1}(x_n)=\mathfrak K_n \]
\emph{entstehen, und ist jedes Element \(x_k\) \((k=1,\ldots,n)\) in bezug auf \(\mathfrak K_{k-1}\) transzendent, so ist jedes Element \(x_k\) transzendent in bezug auf den Körper, der aus \(\mathfrak K_0\) durch Adjunktion der übrigen \(n-1\) Elemente hervorgeht.}

Beweis: Wir zeigen zunächst, daß \(x_1\) in bezug auf den Körper \(\mathfrak K_0(x_2)\) transzendent ist. Wäre dies nämlich nicht der Fall, so hätte man eine Relation
\[c_0+c_1x_1+c_2x_1^2+\cdots+c_mx_1^m=0, \tag{17.}\]
in welcher die Koeffizienten \(c\) Elemente aus \(\mathfrak K_0(x_2)\) und nicht alle gleich 0 sind. Denkt man sich die Koeffizienten \(c\) als Quotienten von Elementen aus \(\mathfrak K_0[x_2]\) geschrieben und multipliziert man (17.) mit den Nennern, so erhält man eine Relation von derselben Form (17.), in welcher die Koeffizienten \(c\) nunmehr Elemente aus \(\mathfrak K_0[x_2]\) und ebenfalls nicht sämtlich gleich 0 sind. Es sei z. B.
\[ c_k=c_{k0}+c_{k1}x_2+\cdots+c_{kr}x_2^r\ne0; \]
dann ist wenigstens einer der Koeffizienten \(c_{k0},c_{k1},\ldots,c_{kr}\), die sämtlich Elemente aus \(\mathfrak K_0\) sind, etwa \(c_{kl}\), von 0 verschieden. Wird jetzt die linke Seite von (17.) nach Potenzen von \(x_2\) geordnet, so erhält man
\[C_0+C_1x_2+C_2x_2^2+\cdots+C_sx_2^s=0, \tag{18.}\]
wo die Koeffizienten \(C\) Elemente aus \(\mathfrak K_0[x_1]\), also auch aus \(\mathfrak K_0(x_1)\) sind und \(C_l\ne0\) ist, weil der Koeffizient der in \(C_l\) vorkommenden Potenz \(x_1^k\) gleich \(c_{kl}\ne0\) ist. Aus (18.) würde aber folgen, daß \(x_2\) in bezug auf \(\mathfrak K_0(x_1)=\mathfrak K_1\) algebraisch ist. Da dies gegen die Voraussetzung ist, so ist \(x_1\) in bezug auf \(\mathfrak K_0(x_2)\) transzendent. --- Hiermit ist im Falle \(n=2\) der Satz 9. bewiesen. Ist \(n>2\), so kann man induktiv verfahren. Die Körper \(\mathfrak K_2,\mathfrak K_3,\ldots,\mathfrak K_n\) gehen aus \(\mathfrak K_1\) hervor, indem nacheinander die \(n-1\) Elemente \(x_2,x_3,\ldots,x_n\) adjungiert werden. Da \(x_k\,(k\ge2)\) in bezug auf \(\mathfrak K_{k-1}\) transzendent ist, so ist als bewiesen zu erachten, daß jedes Element \(x_k\,(k\ge2)\) in bezug auf den Körper \(\mathfrak K'_k\) transzendent ist, welcher aus \(\mathfrak K_1\) durch Adjunktion der übrigen Elemente der Reihe \(x_2,x_3,\ldots,x_n\) hervorgeht. Dieser \NFolio{10}{192}Körper \(\mathfrak K'_k\) ist aber identisch mit dem Körper, der aus \(\mathfrak K_0\) durch Adjunktion der Elemente \(x_1,\ldots,x_n\) mit Ausnahme von \(x_k\) erhalten wird. Sonach ist nur noch zu zeigen, daß auch \(x_1\) in bezug auf \(\mathfrak K_0(x_2,x_3,\ldots,x_n)\) transzendent ist. Wird \(\mathfrak K_0(x_2)=\mathfrak K'_1\) gesetzt, so ist, wie bereits gezeigt wurde, \(x_1\) in bezug auf \(\mathfrak K'_1\) transzendent. Aus \(\mathfrak K'_1\) aber erhält man die Körper \(\mathfrak K_2,\mathfrak K_3,\ldots,\mathfrak K_n\), indem man nacheinander \(x_1,x_3,\ldots,x_n\) adjungiert. Da dies wieder nur \(n-1\) Elemente sind, so folgt, daß \(x_1\) in bezug auf \(\mathfrak K'_1(x_3,x_4,\ldots,x_n)\) transzendent ist, und da \(\mathfrak K'_1(x_3,x_4,\ldots,x_n)=\mathfrak K_0(x_2,x_3,\ldots,x_n)\) ist, so ist auch für diesen Fall die Behauptung erwiesen.

Von dem Körper \(\mathfrak K_n\) sagen wir, daß er aus \(\mathfrak K_0\) durch Adjunktion von \(n\) Transzendenten oder Unbestimmten \(x_1,x_2,\ldots,x_n\) hervorgeht, und nennen die Elemente von \(\mathfrak K_n\) \emph{rationale}, die des Integritätsbereiches \(\mathfrak K_0[x_1,x_2,\ldots,x_n]\) \emph{ganze Funktionen} dieser Unbestimmten. --- Durch mehrmalige Anwendung des Satzes 2. ergibt sich, daß allgemein zwei Erweiterungen \(\mathfrak L\) und \(\mathfrak M\) eines Körpers \(\mathfrak K\), deren jede durch Adjunktion von \(n\) Transzendenten aus \(\mathfrak K\) abgeleitet ist, äquivalent sind: Ist \(\mathfrak L=\mathfrak K(x_1,\ldots,x_n)\), \(\mathfrak M=\mathfrak K(y_1,\ldots,y_n)\), so gibt es eine bestimmte isomorphe Beziehung zwischen \(\mathfrak L\) und \(\mathfrak M\), welche den Elementen \(x_1,\ldots,x_n\) die Elemente \(y_1,\ldots,y_n\) zuordnet und jedes Element von \(\mathfrak K\) sich selbst entsprechen läßt.

\section*{§ 6. Adjunktion eines algebraischen Elementes.}

Ist \(f(x)\) eine ganze Funktion vom Grade \(n\) in einem Körper \(\mathfrak K\), \(\alpha\) ein Element aus \(\mathfrak K\), so erhält man durch Division mit \(x-\alpha\)
\[f(x)=(x-\alpha)q(x)+r, \tag{1.}\]
wo \(q(x)\) eine Funktion vom Grade \(n-1\) in \(\mathfrak K\) und \(r\) Element aus \(\mathfrak K\) ist. Aus (1.) folgt \(f(\alpha)=r\), also, wenn \(\alpha\) Nullstelle von \(f(x)\) d. h. \(f(\alpha)=0\) ist, die Zerlegung von \(f(x)\) in \((x-\alpha)\cdot q(x)\), woraus man weiter schließt, daß eine ganze Funktion vom Grade \(n\) in einem Körper nicht mehr als \(n\) Nullstellen haben kann. --- Aus der Darstellung des größten gemeinsamen Teilers \(t(x)\) zweier ganzer Funktionen \(f(x),g(x)\) in § 5, (5.) geht hervor, daß jede gemeinsame Nullstelle von \(f(x)\) und \(g(x)\) Nullstelle von \(t(x)\) sein muß, und daß daher teilerfremde Funktionen keine gemeinsame Nullstelle haben.

\NFolio{10}{193}\emph{Reduzible und irreduzible Funktionen.} --- Eine ganze Funktion \(f(x)\) vom Grade \(n\ge1\), deren Koeffizienten einem Körper \(\mathfrak K\) angehören, heißt \emph{reduzibel in \(\mathfrak K\)}, wenn es in \(\mathfrak K\) zwei ganze Funktionen kleineren Grades gibt, deren Produkt gleich \(f(x)\) ist; andernfalls heißt \(f(x)\) \emph{irreduzibel in \(\mathfrak K\)}. Ist \(\mathfrak K_1\) ein Teilkörper von \(\mathfrak K\) und gehören die Koeffizienten von \(f(x)\) schon dem Körper \(\mathfrak K_1\) an, so ist klar, daß die Funktion \(f(x)\), wenn sie in \(\mathfrak K\) irreduzibel ist, auch in \(\mathfrak K_1\) irreduzibel sein muß, dagegen kann \(f(x)\) in \(\mathfrak K_1\) irreduzibel, in \(\mathfrak K\) reduzibel sein. --- Da eine im Körper \(\mathfrak K\) irreduzible Funktion \(\varphi(x)\) zu jeder andern Funktion aus \(\mathfrak K\), in der sie nicht aufgeht, teilerfremd ist, so ist nach § 5, 4. das Produkt zweier ganzer Funktionen \(f(x),g(x)\) aus \(\mathfrak K\) nur dann durch \(\varphi(x)\) teilbar, wenn wenigstens eine der beiden Funktionen \(f(x),g(x)\) durch \(\varphi(x)\) teilbar ist. Hieraus folgert man in bekannter Weise, daß jede ganze Funktion \(f(x)\) aus \(\mathfrak K\) nur auf eine Art in irreduzible Faktoren zerlegbar ist. Dabei ist natürlich von Faktoren nullten Grades abzusehen\footnote{Über die Ausdehnung dieser Sätze auf Funktionen von mehreren Veränderlichen s. Weber, Math. Ann. 43, S. 521 ff., § 3.}.

Ist \(\varphi(x)\) eine ganze Funktion der Unbestimmten \(x\) im Körper \(\mathfrak K\), \(n\,(\ge1)\) ihr Grad und nennen wir zwei Elemente \(g_1(x),g_2(x)\) aus \(\mathfrak K[x]\) \emph{kongruent nach dem Modul \(\varphi(x)\)}
\[ g_1(x)\equiv g_2(x)\quad \mathrm{mod.}\ \varphi(x), \]
wenn \(g_1(x)-g_2(x)\) durch \(\varphi(x)\) teilbar ist, so sind alle Funktionen, die einer gegebenen kongruent sind, auch untereinander kongruent, und jede Funktion \(f(x)\) ist einer \emph{reduzierten} Funktion, d. h. einer Funktion kongruent, deren Grad \(<n\) ist. Aus zwei Kongruenzen
\[ g_1(x)\equiv g_2(x),\qquad h_1(x)\equiv h_2(x)\quad \mathrm{mod.}\ \varphi(x) \]
ergeben sich die Kongruenzen
\[ g_1(x)+h_1(x)\equiv g_2(x)+h_2(x),\qquad g_1(x)\cdot h_1(x)\equiv g_2(x)\cdot h_2(x)\quad \mathrm{mod.}\ \varphi(x). \]

Faßt man daher kongruente Funktionen zu einer \emph{Restklasse} zusammen, so werden durch zwei solche Klassen \(A,B\) zwei weitere \(C,D\) in der Weise eindeutig bestimmt, daß wenn \(g(x)\) irgendein Element aus \NFolio{10}{194}\(A\), \(h(x)\) ein solches aus \(B\) ist, allemal \(g(x)+h(x)\) zu \(C\), \(g(x)\cdot h(x)\) zu \(D\) gehört. Setzen wir also
\[ A+B=C,\qquad A\cdot B=D, \]
so bilden die \Example{68}Restklassen ein System mit doppelter Komposition, und aus dem Umstande, daß der Integritätsbereich \(\mathfrak K[x]\) die Bedingungen 1. bis 6. des § 1 erfüllt, ist dasselbe leicht für das Restklassensystem zu erschließen. Die \emph{Nullklasse}, die durch 0 bezeichnet werden möge, umfaßt hierbei die durch \(\varphi(x)\) teilbaren Funktionen. Ist \(\varphi(x)\) reduzibel, stellt
\[g(x)\cdot h(x)=\varphi(x) \tag{2.}\]
eine Zerlegung dar und bezeichnen \(A\) und \(B\) die Restklassen, zu welchen \(g(x)\) bzw. \(h(x)\) gehören, so hat man zufolge (2.)
\[ A\ne0,\qquad B\ne0,\qquad A\cdot B=0. \]
Nehmen wir dagegen an, daß \(\varphi(x)\) irreduzibel ist, so ist das Produkt zweier Funktionen nur dann durch \(\varphi(x)\) teilbar, wenn wenigstens ein Faktor durch \(\varphi(x)\) teilbar ist, und es ist also das Produkt zweier Restklassen nur dann gleich 0, wenn wenigstens ein Faktor gleich 0 ist. Hieraus ergibt sich weiter, daß aus \(A\ne0\), \(AB=AC\) stets \(B=C\) folgt. Sind endlich \(A\) und \(B\) zwei Restklassen, ist \(A\ne0\) und bezeichnen \(f(x),g(x)\) Funktionen aus \(A\) bzw. \(B\), so ist \(f(x)\) zu \(\varphi(x)\) teilerfremd; man kann also zwei Elemente \(\psi(x),\chi(x)\) in \(\mathfrak K[x]\) so bestimmen, daß
\[ f(x)\cdot\psi(x)+\varphi(x)\cdot\chi(x)=\varepsilon, \]
also
\[f(x)\cdot(\psi(x)\cdot g(x))\equiv g(x)\quad \mathrm{mod.}\ \varphi(x) \tag{3.}\]
wird. Bezeichnet \(C\) die Restklasse, welcher die Funktion \(\psi(x)\cdot g(x)\) angehört, so ist zufolge (3.)
\[ A\cdot C=B, \]
und somit erfüllt das Restklassensystem auch die Bedingung 7. des § 1. Wir erhalten also den Satz:

\NFolio{10}{195}1. \emph{Das zu der ganzen Funktion \(\varphi(x)\) aus \(\mathfrak K\) gehörige Restklassensystem stellt dann einen Körper dar, wenn \(\varphi(x)\) in \(\mathfrak K\) irreduzibel ist.}

Es sei nun \(\mathfrak K(j)\) ein Körper, der aus \(\mathfrak K\) durch Adjunktion eines algebraischen Elementes \(j\) hervorgeht. Dann sind die Potenzen
\[ \varepsilon,j,j^2,\ldots\quad\text{in inf.} \]
linear abhängig, und wenn \(n\) die kleinste Zahl ist, für welche
\[ \varepsilon,j,j^2,\ldots,j^n \]
linear abhängig sind, so besteht zwischen diesen Potenzen eine lineare homogene Relation mit Koeffizienten aus \(\mathfrak K\), deren letzter von 0 verschieden ist, also, da man durch ihn dividieren kann, gleich \(\varepsilon\) angenommen werden darf. Die so erhaltene Relation
\[a_0+a_1j+a_2j^2+\cdots+a_{n-1}j^{n-1}+j^n=0 \tag{4.}\]
ist eindeutig bestimmt. Denn hätte man eine zweite solche, so erhielte man durch Subtraktion eine lineare homogene Relation zwischen den Elementen \(\varepsilon,j,\ldots,j^{n-1}\), die doch linear unabhängig sein sollen. Wir betrachten nun den in \(\mathfrak K(j)\) enthaltenen Integritätsbereich \(\mathfrak K[j]\) (der sich nachträglich als mit \(\mathfrak K(j)\) identisch erweist) und vergleichen ihn mit einem Integritätsbereich \(\mathfrak K[x]\), der aus \(\mathfrak K\) durch Adjunktion eines transzendenten Elementes \(x\) hervorgeht. \(\mathfrak K[x]\) enthält die Funktion
\[ \varphi(x)=x^n+a_{n-1}x^{n-1}+\cdots+a_0, \]
welche zufolge (4.) die Nullstelle \(j\) hat. Sind \(g(x),h(x)\) Elemente aus \(\mathfrak K[x]\) und sind ihre Grade \(<n\), so ist, weil \(\varepsilon,j,\ldots,j^{n-1}\) linear unabhängig sind, \(g(j)\ne0\), \(h(j)\ne0\), und es folgt
\[ \varphi(j)=0\ne g(j)\cdot h(j) \]
und hieraus
\[ \varphi(x)\ne g(x)\cdot h(x), \]
d. h. \(\varphi(x)\) ist nicht das Produkt zweier Funktionen kleineren Grades in \(\mathfrak K\), also in \(\mathfrak K\) irreduzibel. Nach den angegebenen Sätzen über irreduzible Funktionen ist \(\varphi(x)\) die einzige irreduzible Funktion aus \(\mathfrak K\) mit \(j\) als Nullstelle, von einem Faktor aus \(\mathfrak K\) abgesehen, der aber hier durch die weitere \NFolio{10}{196}Forderung, daß der Koeffizient der höchsten Potenz gleich \(\varepsilon\) sein soll, auch fortfällt. Wir nennen den Grad \(n\) von \(\varphi(x)\) auch \emph{Grad des Elementes \(j\) in bezug auf \(\mathfrak K\)}, in Zeichen:
\[ n=[j:\mathfrak K]. \]
Wir ordnen nun jedem Element \(f(x)\) aus \(\mathfrak K[x]\) das Element \(f(j)\) aus \(\mathfrak K[j]\) zu. Ist \(f(x)\) vom Grade 0, also Element von \(\mathfrak K\), so wird \(f(j)=f(x)\); die Elemente von \(\mathfrak K[j]\), welche den Elementen von \(\mathfrak K[x]\) entsprechen, umfassen alle Elemente von der Form
\[ c_0+c_1j+\cdots+c_kj^k \]
mit beliebigen Koeffizienten \(c\) aus \(\mathfrak K\), erschöpfen also den Integritätsbereich \(\mathfrak K[j]\). Es entsprechen aber jedem Element von \(\mathfrak K[j]\) unendlich viele Elemente von \(\mathfrak K[x]\). Sind nämlich \(f_1(x),f_2(x)\) irgend zwei Elemente aus \(\mathfrak K[x]\), so kann man
\[f_1(x)-f_2(x)=q(x)\cdot\varphi(x)+r(x) \tag{5.}\]
setzen, wo \(q(x),r(x)\) Elemente aus \(\mathfrak K[x]\) sind und der Grad von \(r(x)<n\) ist. Hieraus folgt aber
\[ f_1(j)=f_2(j)+r(j), \]
und da \(r(j)\) nur dann gleich 0 sein kann, wenn \(r(x)=0\) ist, wenn also nach (5.) \(f_1(x)\equiv f_2(x)\) mod. \(\varphi(x)\) ist, so entsprechen einem Element aus \(\mathfrak K[j]\) die Elemente einer bestimmten Restklasse mod. \(\varphi(x)\), und wir haben also eine ein-eindeutige Beziehung zwischen diesen Restklassen und \(\mathfrak K[j]\). Da ferner aus
\[ f(x)+g(x)=h(x),\qquad f(x)\cdot g(x)=k(x) \]
stets
\[ f(j)+g(j)=h(j),\qquad f(j)\cdot g(j)=k(j) \]
folgt, so ist die Beziehung isomorph. Da \(\varphi(x)\) irreduzibel ist, so ergibt sich, daß das Restklassensystem ein Körper ist, es muß also auch das isomorphe System \(\mathfrak K[j]\) ein Körper sein; mithin wird \(\mathfrak K[j]=\mathfrak K(j)\). Da jede Restklasse genau \emph{eine} Funktion enthält, deren Grad \(<n\) ist, so wird in der Form
\NFolio{10}{197}\[c_0+c_1j+\cdots+c_{n-1}j^{n-1}, \tag{6.}\]
wenn für die Koeffizienten \(c\) beliebige Elemente aus \(\mathfrak K\) genommen werden, jedes Element aus \(\mathfrak K(j)\) genau einmal dargestellt.

Ist \(\mathfrak K(\bar j)\) eine zweite Erweiterung von \(\mathfrak K\), und ist \(\bar j\) Nullstelle derselben irreduziblen Funktion \(\varphi(x)\), so haben wir, wie zwischen \(\mathfrak K(j)\) und dem Restklassensystem mod. \(\varphi(x)\), so zwischen diesem System und \(\mathfrak K(\bar j)\) eine isomorphe Beziehung. Aus diesen resultiert ein Isomorphismus zwischen \(\mathfrak K(j)\) und \(\mathfrak K(\bar j)\), bei welchem nach dem Vorangehenden jedes Element von \(\mathfrak K\) sich selbst entspricht. Beide Erweiterungen sind also äquivalent. --- Andererseits ist leicht zu sehen, daß zu jeder irreduziblen Funktion \(\varphi(x)\) aus \(\mathfrak K\) wirklich eine Erweiterung \(\mathfrak K(j)\) gehört, bei welcher \(j\) eine Nullstelle von \(\varphi(x)\) ist. Bezeichnet nämlich \(\overline{\mathfrak L}\) den zu \(\varphi(x)\) gehörigen Restklassenkörper, so besteht eine isomorphe Beziehung \(\pi_0\) zwischen \(\mathfrak K\) und einem Teilkörper \(\overline{\mathfrak K}\) von \(\overline{\mathfrak L}\), durch welche jedem Element \(a\) von \(\mathfrak K\) die durch \(a\) repräsentierte Restklasse zugeordnet wird. Wir führen nun ein System \(\mathfrak S\) von neuen Elementen ein, die wir den nicht zu \(\overline{\mathfrak K}\) gehörigen Elementen von \(\overline{\mathfrak L}\) eindeutig zuordnen. Diese Zuordnung und \(\pi_0\) ergeben eine Abbildung \(\pi_1\) zwischen \(\overline{\mathfrak L}\) und dem System \(\mathfrak L=\mathfrak K+\mathfrak S\). Sind \(A,B,C,D\) Elemente aus \(\overline{\mathfrak L}\), \(a,b,c,d\) die entsprechenden aus \(\mathfrak L\) und ist \(A+B=C\), \(A\cdot B=D\), so wird, falls \(a\) und \(b\) zu \(\mathfrak K\) gehören, \(a+b=c\), \(a\cdot b=d\). Verfügen wir, daß auch andernfalls diese Gleichungen bestehen sollen, so wird \(\mathfrak L\) ein zu \(\overline{\mathfrak L}\) isomorpher Körper, der eine Erweiterung von \(\mathfrak K\) darstellt. Ist \(j\) dasjenige Element von \(\mathfrak L\), welches in dem Isomorphismus \(\pi_1\) der durch \(x\) repräsentierten Restklasse entspricht, so ergibt sich aus der Definition der Addition und Multiplikation von Restklassen sofort: \emph{Ein Element \(g(x)\) aus \(\mathfrak K[x]\) repräsentiert eine Restklasse, welcher durch \(\pi_1\) das Element \(g(j)\) aus \(\mathfrak L\) zugeordnet wird.} Daraus folgt aber, daß \(\varphi(j)=0\) und daß durch die Elemente von der Form \(g(j)\) der Körper \(\mathfrak L\) erschöpft, mithin \(\mathfrak L=\mathfrak K(j)\) wird. Also:

2. \emph{Durch jede irreduzible Funktion \(\varphi(x)\) aus \(\mathfrak K\) wird eine und --- abgesehen von äquivalenten Erweiterungen --- nur eine Erweiterung \(\mathfrak K(j)\) bestimmt, in welcher \(j\) Nullstelle von \(\varphi(x)\) ist.}

Ist \(\varphi(x)\) vom Grade \(n\) und sind \(\gamma_0,\gamma_1,\ldots,\gamma_n\) irgend welche \(n+1\) Elemente aus \(\mathfrak K(j)\), so können wir diese in der Form
\[ \gamma_i=c_{i0}+c_{i1}j+\cdots+c_{i,n-1}j^{n-1}\qquad (i=0,\ldots,n) \]
\NFolio{10}{198}mit Koeffizienten aus \(\mathfrak K\) darstellen. Aus dem in § 1 erwähnten Satz über lineare Gleichungen folgt, daß wir in \(\mathfrak K\) \(n+1\) Elemente \(b_0,\ldots,b_n\), die nicht alle 0 sind, so bestimmen können, daß \(\sum_{i=0}^n b_i\gamma_i=0\) wird. \(n+1\) Elemente sind also stets linear abhängig. Da dies auch für die Potenzen \(\varepsilon,\gamma,\gamma^2,\ldots,\gamma^n\) eines beliebigen Elementes von \(\mathfrak K(j)\) gilt, so haben wir den Satz:

3. \emph{Geht der Körper \(\mathfrak L\) aus \(\mathfrak K\) durch Adjunktion eines algebraischen Elementes \(j\) hervor, so sind alle Elemente von \(\mathfrak L\) algebraisch. Ist \(n\) der Grad von \(j\), so ist jedes System von mehr als \(n\) Elementen linear abhängig.}

\section*{§ 7. Grundlagen der algebraischen Erweiterungen.}

\emph{Algebraische Erweiterungen; \Example{4}algebraisch abgeschlossene Körper.} --- Nachdem in §§ 5 und 6 die einfachsten Erweiterungen, die primitiven, untersucht worden sind und zu einer Unterscheidung (relativ) algebraischer und transzendenter Elemente geführt haben, sollen nun zuerst die \emph{algebraischen} Erweiterungen näher betrachtet werden. Ein Körper \(\mathfrak L\) heißt \emph{algebraisch in bezug auf einen Teilkörper \(\mathfrak K\)} oder eine \emph{algebraische Erweiterung von \(\mathfrak K\)}, wenn jedes Element von \(\mathfrak L\) in bezug auf \(\mathfrak K\) algebraisch ist. Jeder Körper \(\mathfrak L\) enthält Elemente, die in bezug auf einen gegebenen Teilkörper \(\mathfrak K\) algebraisch sind. Denn es ist klar, daß jedes Element von \(\mathfrak K\) selbst in bezug auf \(\mathfrak K\) algebraisch und zwar vom Grade 1 ist. Ebenso sieht man sofort, daß ein nicht zu \(\mathfrak K\) gehöriges Element von \(\mathfrak L\), falls es in bezug auf \(\mathfrak K\) algebraisch ist, einen Grad \(>1\) hat, also Nullstelle einer in \(\mathfrak K\) irreduziblen Funktion von höherem als erstem Grade ist. Soll also eine algebraische Erweiterung \(\mathfrak L\) von \(\mathfrak K\) existieren, und zwar eine wirkliche d. h. von \(\mathfrak K\) verschiedene, so ist dazu notwendig, aber nach § 6, 2. auch hinreichend, daß es in \(\mathfrak K\) irreduzible Funktionen gibt, deren Grad \(>1\) ist. Sind solche nicht vorhanden, zerfällt also jede ganze Funktion höheren Grades in Linearfaktoren, so ist der Körper \(\mathfrak K\) keiner algebraischen Erweiterung mehr fähig und soll deshalb \emph{algebraisch abgeschlossen} heißen. Die Existenz solcher Körper wurde zuerst durch den Fundamentalsatz der Algebra erwiesen, welcher aussagt, daß der Körper der komplexen Zahlen algebraisch abgeschlossen ist.

\NFolio{10}{199}\emph{Absolut algebraische Elemente und Körper.} --- Wenn ein Element \(\alpha\) eines Körpers \(\mathfrak K\) in bezug auf einen Teilkörper \(\mathfrak K_1\) algebraisch ist, so ist es natürlich auch in bezug auf jeden Körper zwischen \(\mathfrak K_1\) und \(\mathfrak K\) algebraisch. Ist daher \(\alpha\) in bezug auf den in \(\mathfrak K\) enthaltenen Primkörper algebraisch, so ist \(\alpha\) in bezug auf jeden Teilkörper algebraisch. Ein solches Element \(\alpha\) soll deshalb \emph{absolut algebraisch} genannt werden. Ebenso nennen wir einen Körper \emph{absolut algebraisch}, wenn er schon in bezug auf seinen Primkörper algebraisch ist oder, was dasselbe besagt, wenn alle seine Elemente absolut algebraisch sind.

\emph{Endliche Erweiterungen.} --- Ist \(\mathfrak K\) Teilkörper von \(\mathfrak L\), so sagen wir: \(\mathfrak L\) ist \emph{in bezug auf \(\mathfrak K\) endlich und vom Grade \(n\)} --- in Zeichen
\[ [\mathfrak L:\mathfrak K]=n \]
 ---, wenn man in \(\mathfrak L\) \(n\) in bezug auf \(\mathfrak K\) linear unabhängige Elemente angeben kann, während jedes System von mehr als \(n\) Elementen aus \(\mathfrak L\) in bezug auf \(\mathfrak K\) linear abhängig ist.

1. \emph{Jede endliche Erweiterung eines Körpers ist algebraisch.}

Denn, wenn \([\mathfrak L:\mathfrak K]=n\) und \(\alpha\) ein Element von \(\mathfrak L\) ist, so sind die Elemente \(\varepsilon,\alpha,\alpha^2,\ldots \alpha^n\) in bezug auf \(\mathfrak K\) linear abhängig, d. h. \(\alpha\) ist in bezug auf \(\mathfrak K\) algebraisch. Es gibt aber auch \emph{unendliche} (nicht-endliche) algebraische Erweiterungen, z. B. die Erweiterung des Körpers der rationalen Zahlen zum Körper aller algebraischen Zahlen. --- Man sieht sofort, daß jeder Körper \(\mathfrak K\) in bezug auf sich selbst endlich, und zwar vom Grade 1 ist, während jede wirkliche endliche Erweiterung einen Grad \(>1\) hat.

\emph{Basis einer endlichen Erweiterung.} --- Ist der Körper \(\mathfrak L\) in bezug auf seinen Teilkörper \(\mathfrak K\) endlich, \([\mathfrak L:\mathfrak K]=n\), sind die Elemente \(\alpha_1,\ldots \alpha_n\) aus \(\mathfrak L\) in bezug auf \(\mathfrak K\) linear unabhängig und ist \(\beta\) irgendein Element aus \(\mathfrak L\), so besteht zwischen \(\alpha_1,\ldots \alpha_n\) und \(\beta\) eine lineare homogene Relation mit Koeffizienten aus \(\mathfrak K\), der man, weil der Koeffizient von \(\beta\) ungleich 0 ist, die Form
\[\beta=c_1\alpha_1+\cdots+c_n\alpha_n \tag{1.}\]
geben kann. Diese Darstellung ist nur auf eine Weise möglich, weil aus zwei Gleichungen für \(\beta\) von dieser Form durch Subtraktion eine lineare homogene Relation zwischen \(\alpha_1,\ldots \alpha_n\) folgen würde. --- Nehmen wir jetzt andererseits an, daß \(\alpha_1,\ldots \alpha_n\) Elemente irgendeines Erweiterungskörpers \NFolio{10}{200}\(\mathfrak L\) von \(\mathfrak K\) sind. Weiß man dann, daß jedes Element \(\beta\) von \(\mathfrak L\) sich \emph{höchstens} auf eine Weise in der Form (1.) darstellen läßt, so gilt dies auch für \(\beta=0\); und der Ausdruck \(c_1\alpha_1+\cdots+c_n\alpha_n\) ist also nur dann gleich 0, wenn alle Koeffizienten 0 sind. Daher ist die Erweiterung \(\mathfrak L\), wenn überhaupt endlich, \emph{wenigstens} vom Grade \(n\). Weiß man hingegen, daß jedes Element \(\beta\) von \(\mathfrak L\) sich \emph{wenigstens} auf eine Weise in der Form (1.) darstellen läßt, so erhält man für irgendwelche \(n+1\) Elemente \(\beta_0,\beta_1,\ldots \beta_n\) Darstellungen von der Form
\[ \beta_i=c_{i1}\alpha_1+\cdots+c_{in}\alpha_n\qquad (i=0,\ldots n) \]
und kann daher nach dem in § 1 angeführten Satz über lineare homogene Gleichungen \(n+1\) Elemente \(d_0,\ldots d_n\), die nicht alle 0 sind, in \(\mathfrak K\) so bestimmen, daß \(d_0\beta_0+\cdots+d_n\beta_n=0\) wird. Die Erweiterung \(\mathfrak L\) ist also endlich und \emph{höchstens} vom Grade \(n\). --- Soll demnach die Darstellung (1.) für alle Elemente von \(\mathfrak L\) und für jedes nur auf eine Weise möglich sein, so muß \([\mathfrak L:\mathfrak K]=n\) und das System \(\alpha_1,\ldots \alpha_n\) linear unabhängig sein. Aus diesem Grunde wird ein System von \(n\) linear unabhängigen Elementen eines Erweiterungskörpers \(n\)-ten Grades auch als \emph{Basis} dieses Körpers (in bezug auf den Grundkörper) bezeichnet. --- Bilden die Elemente \(\alpha_1,\ldots \alpha_n\) eine Basis für den Erweiterungskörper \(\mathfrak L\) und sind \(\beta_1,\ldots \beta_n\) irgendwelche Elemente aus \(\mathfrak L\), deren Darstellung in der Form (1.)
\[ \beta_i=c_{i1}\alpha_1+\cdots+c_{in}\alpha_n\qquad (i=1,\ldots n) \]
sein möge, so zeigt man in bekannter Weise, daß die Elemente \(\beta_1,\ldots \beta_n\) dann und nur dann eine Basis für \(\mathfrak L\) bilden, wenn die Determinante \(|c_{ik}|\) von Null verschieden ist.

Im Anschluß hieran leiten wir einige einfache Sätze über endliche Erweiterungen ab:

2. \emph{Ist \(\mathfrak L\) eine Erweiterung von \(\mathfrak K\), \(\mathfrak M\) eine solche von \(\mathfrak L\), so ist \(\mathfrak M\) dann und nur dann in bezug auf \(\mathfrak K\) endlich, wenn \(\mathfrak L\) in bezug auf \(\mathfrak K\), \(\mathfrak M\) in bezug auf \(\mathfrak L\) endlich ist; und es ist in diesem Falle}
\[ [\mathfrak M:\mathfrak K]=[\mathfrak L:\mathfrak K]\cdot[\mathfrak M:\mathfrak L]. \]

Ist nämlich \([\mathfrak M:\mathfrak K]=\nu\), so besteht zwischen \(\nu+1\) Elementen aus \(\mathfrak M\) eine lineare homogene Relation mit Koeffizienten, die \(\mathfrak K\), also auch \(\mathfrak L\) angehören\NFolio{10}{201}. Es ist also \(\mathfrak M\) in bezug auf \(\mathfrak L\) endlich. Ebenso besteht zwischen \(\nu+1\) Elementen aus \(\mathfrak L\), da diese zu \(\mathfrak M\) gehören, eine lineare homogene Relation mit Koeffizienten aus \(\mathfrak K\), d. h. \(\mathfrak L\) ist endlich in bezug auf \(\mathfrak K\). Setzen wir andererseits voraus, daß
\[ [\mathfrak L:\mathfrak K]=m, \qquad [\mathfrak M:\mathfrak L]=n \]
ist, und wählen wir eine Basis \(\alpha_1,\ldots \alpha_m\) von \(\mathfrak L\) in bezug auf \(\mathfrak K\) und eine Basis \(\beta_1,\ldots \beta_n\) von \(\mathfrak M\) in bezug auf \(\mathfrak L\). Dann sind die \(m\cdot n\) Elemente \(\alpha_i\cdot\beta_k\) \((i=1,\ldots m;\ k=1,\ldots n)\) in bezug auf \(\mathfrak K\) linear unabhängig. Denn aus einer Relation \(\sum_{i,k}c_{ik}\alpha_i\beta_k=0\), in welcher die Koeffizienten \(c_{ik}\) dem Körper \(\mathfrak K\) angehören, folgt, wenn
\[\sum_{i=1}^m c_{ik}\alpha_i=\gamma_k\qquad (k=1,\ldots n) \tag{2.}\]
gesetzt wird, \(\sum_{k=1}^n\gamma_k\beta_k=0\). Da die Koeffizienten \(\gamma_k\) zu \(\mathfrak L\) gehören und die Elemente \(\beta_k\) eine Basis von \(\mathfrak M\) bilden, so muß \(\gamma_1=0,\ldots \gamma_n=0\) sein. Dann aber folgt aus (2.), daß alle \(m\cdot n\) Koeffizienten \(c_{ik}\) gleich 0 sein müssen, womit die lineare Unabhängigkeit der Elemente \(\alpha_i\beta_k\) erwiesen ist. Ist ferner \(\tau\) irgendein Element aus \(\mathfrak M\), so erhält man
\[ \tau=\sigma_1\beta_1+\cdots+\sigma_n\beta_n, \]
wo die Koeffizienten \(\sigma_k\) zu \(\mathfrak L\) gehören,
\[ \sigma_k=a_{1k}\alpha_1+\cdots+a_{mk}\alpha_m, \]
wo die Koeffizienten \(a_{ik}\) Elemente aus \(\mathfrak K\) sind, und hieraus
\[ \tau=\sum_{i,k}a_{ik}\alpha_i\beta_k, \]
d. h. jedes Element von \(\mathfrak M\) ist durch die \(m\cdot n\) in bezug auf \(\mathfrak K\) linear unabhängigen Elemente \(\alpha_i\beta_k\) mit Koeffizienten aus \(\mathfrak K\) linear und homogen ausdrückbar; es ist also
\[ [\mathfrak M:\mathfrak K]=m\cdot n. \]

3. \emph{Sind \(\mathfrak L\) und \(\mathfrak M\) endliche Erweiterungen gleichen Grades von \(\mathfrak K\) und ist \(\mathfrak L\) in \(\mathfrak M\) enthalten, so ist \(\mathfrak L\) mit \(\mathfrak M\) identisch.}

\NFolio{10}{202}Denn nach 2. ist \([\mathfrak M:\mathfrak L]=1\), also \(\mathfrak L=\mathfrak M\).

4. \emph{Ist \(\mathfrak K(j)\) eine einfache algebraische Erweiterung von \(\mathfrak K\), so ist}
\[ [\mathfrak K(j):\mathfrak K]=[j:\mathfrak K]. \]

Denn, wenn \([j:\mathfrak K]=n\) ist, so ist, wie im vorigen Paragraphen gezeigt wurde, jedes Element von \(\mathfrak K(j)\) auf eine und nur eine Weise in der Form
\[ c_0+c_1j+\cdots+c_{n-1}j^{n-1} \]
mit Koeffizienten aus \(\mathfrak K\) darstellbar; die Elemente \(\varepsilon,j,\ldots j^{n-1}\) bilden also eine Basis von \(\mathfrak K(j)\) in bezug auf \(\mathfrak K\).

5. \emph{Ist der Körper \(\mathfrak L\) in bezug auf seinen Teilkörper \(\mathfrak K\) endlich und vom Grade \(n\), so ist der Grad jedes Elementes von \(\mathfrak L\) (in bezug auf \(\mathfrak K\)) ein Teiler von \(n\), die Erweiterung \(\mathfrak L\) ist dann und nur dann einfach, wenn Elemente vom Grade \(n\) vorkommen; und zwar sind dann diese Elemente primitiv, alle andern imprimitiv.}

Ist nämlich \(j\) irgendein Element von \(\mathfrak L\), so ist nach 2. und 4.
\[ n=[\mathfrak L:\mathfrak K]=[\mathfrak L:\mathfrak K(j)]\cdot[j:\mathfrak K], \]
also \([j:\mathfrak K]\) Teiler von \(n\). Soll ferner \(j\) \Example{60}primitives Element von \(\mathfrak L\), d. h. \(\mathfrak L=\mathfrak K(j)\) sein, so ist notwendig und hinreichend, daß \([\mathfrak L:\mathfrak K(j)]=1\), also \([j:\mathfrak K]=n\) wird.

6. \emph{Eine Erweiterung ist dann und nur dann endlich, wenn sie durch Adjunktion einer endlichen Anzahl (relativ) algebraischer Elemente erhalten werden kann.}

Ist nämlich \(\mathfrak L=\mathfrak K_0(j_1,j_2,\ldots j_\nu)\), wo die Elemente \(j_1,j_2,\ldots j_\nu\) in bezug auf \(\mathfrak K_0\) algebraisch sind, und setzt man
\[ \mathfrak K_0(j_1)=\mathfrak K_1, \quad \mathfrak K_1(j_2)=\mathfrak K_2, \ldots \quad \mathfrak K_{\nu-1}(j_\nu)=\mathfrak K_\nu=\mathfrak L, \]
so ist jedes Element \(j_k\) algebraisch in bezug auf den zwischen \(\mathfrak K_0\) und \(\mathfrak L\) gelegenen Körper \(\mathfrak K_{k-1}\), daher \(\mathfrak K_k\) eine einfache algebraische und somit endliche Erweiterung von \(\mathfrak K_{k-1}\). Mithin ist nach 2. auch \(\mathfrak K_\nu=\mathfrak L\) eine endliche Erweiterung von \(\mathfrak K_0\). --- Wird umgekehrt \(\mathfrak L\) als endliche Erweiterung von \(\mathfrak K_0\) vorausgesetzt: \([\mathfrak L:\mathfrak K_0]=n\), und bezeichnet \(j_1\) ein nicht zu \(\mathfrak K_0\) gehöriges Element von \(\mathfrak L\), ferner, falls \(\mathfrak K_1=\mathfrak K_0(j_1)\) noch nicht gleich \(\mathfrak L\) ist, \(j_2\) ein nicht \NFolio{10}{203}zu \(\mathfrak K_1\) gehöriges Element von \(\mathfrak L\), falls \(\mathfrak K_2=\mathfrak K_1(j_2)\) noch nicht gleich \(\mathfrak L\) ist, \(j_3\) ein nicht zu \(\mathfrak K_2\) gehöriges Element von \(\mathfrak L\) usf., so bilden die Grade \([\mathfrak K_1:\mathfrak K_0]\), \([\mathfrak K_2:\mathfrak K_0],\ldots\) eine beständig zunehmende, \(n\) nicht überschreitende Folge, welche so lange fortgesetzt werden kann, als die Zahl \(n\) noch nicht erreicht ist. Daher wird nach einer endlichen Anzahl \(\nu\) von Schritten die Zahl \(n\) erreicht, und es ist alsdann \(\mathfrak K_0(j_1,j_2,\ldots j_\nu)=\mathfrak K_\nu=\mathfrak L\).

An diese Sätze schließen sich einige weitere, die sich auf \emph{beliebige} algebraische Erweiterungen beziehen:

7. \emph{Wird der Körper \(\mathfrak L=\mathfrak K(\mathfrak S)\) aus seinem Teilkörper \(\mathfrak K\) durch Adjunktion eines Systems \(\mathfrak S\) erhalten, dessen sämtliche Elemente in bezug auf \(\mathfrak K\) algebraisch sind, so ist \(\mathfrak L\) in bezug auf \(\mathfrak K\) algebraisch.}

Ist nämlich \(\mathfrak S\) ein endliches System, so ist nach 6. \(\mathfrak L\) in bezug auf \(\mathfrak K\) endlich, also algebraisch. Ist aber \(\mathfrak S\) unendlich, so ist doch (§ 2, 3.) jedes Element \(\alpha\) von \(\mathfrak L\) in einem Körper enthalten, der aus \(\mathfrak K\) durch Adjunktion eines endlichen Teilsystems von \(\mathfrak S\) hervorgeht, daher, wie im vorigen Falle, algebraisch in bezug auf \(\mathfrak K\).

8. \emph{Diejenigen Elemente eines Körpers \(\mathfrak L\), welche in bezug auf einen Teilkörper \(\mathfrak K\) algebraisch sind, bilden einen Körper zwischen \(\mathfrak K\) und \(\mathfrak L\); insbesondere bilden also die absolut algebraischen Elemente von \(\mathfrak L\) einen Körper.}

Ist nämlich \(\mathfrak S\) das System aller in bezug auf \(\mathfrak K\) algebraischer Elemente von \(\mathfrak L\), so enthält der zwischen \(\mathfrak K\) und \(\mathfrak L\) gelegene Körper \(\mathfrak K(\mathfrak S)\) nur Elemente, die in bezug auf \(\mathfrak K\) algebraisch sind (Satz 7.), woraus \(\mathfrak S=\mathfrak K(\mathfrak S)\) folgt.

9. \emph{Liegt der Körper \(\mathfrak L\) zwischen den Körpern \(\mathfrak K\) und \(\mathfrak M\) und ist \(\mathfrak L\) in bezug auf \(\mathfrak K\), \(\mathfrak M\) in bezug auf \(\mathfrak L\) algebraisch, so ist \(\mathfrak M\) algebraisch in bezug auf \(\mathfrak K\).}

Es sei nämlich \(\beta\) ein beliebiges Element von \(\mathfrak M\). Ist dann \([\beta:\mathfrak L]=n\), so hat man eine Gleichung
\[\alpha_0+\alpha_1\beta+\cdots+\alpha_{n-1}\beta^{n-1}+\beta^n=0, \tag{3.}\]
wo \(\alpha_0,\alpha_1,\ldots \alpha_{n-1}\) Elemente von \(\mathfrak L\) sind. Diese Elemente sind in bezug auf \(\mathfrak K\) algebraisch, also ist der Körper \(\mathfrak K'=\mathfrak K(\alpha_0,\alpha_1,\ldots \alpha_{n-1})\) nach 6. endlich in bezug auf \(\mathfrak K\). Ferner ist nach Gleichung (3.) das Element \(\beta\) in bezug auf \(\mathfrak K'\) algebraisch, also \(\mathfrak K'(\beta)\) endlich in bezug auf \(\mathfrak K'\). Mithin ist nach 2. \(\mathfrak K'(\beta)\) endlich in bezug auf \(\mathfrak K\), also \(\beta\) algebraisch in bezug auf \(\mathfrak K\), womit Satz 9. bewiesen ist.

\NFolio{10}{204}\section*{§ 8. Zerlegung einer beliebigen ganzen Funktion in Linearfaktoren. Normalkörper und Normalfunktionen.}

In § 6 wurde gezeigt, daß jede in einem Körper irreduzible ganze Funktion in einem geeigneten Erweiterungskörper eine Nullstelle besitzt. Im Anschluß daran kann nun die weitergehende Aufgabe behandelt werden, \emph{einen Körper so zu erweitern, daß eine beliebig gegebene Funktion aus dem ursprünglichen Körper im Erweiterungskörper vollständig, d. h. in Linearfaktoren zerfällt}.

Es sei also jetzt \(f(x)\) eine beliebige ganze Funktion in einem Körper \(\mathfrak K_0\), \(n\) der Grad von \(f(x)\), \(m_0\) die Anzahl der in \(\mathfrak K_0\) irreduziblen Faktoren von \(f(x)\). Dann ist \(m_0\leq n\) und nur dann gleich \(n\), wenn \(f(x)\) in \(\mathfrak K_0\) vollständig zerfällt. Nehmen wir an, es sei \(m_0<n\). Dann besitzt \(f(x)\) einen irreduziblen Faktor \(g_1(x)\), dessen Grad \(>1\) ist. Wir erweitern \(\mathfrak K_0\) durch Adjunktion eines Elementes \(j_1\), für welches \(g_1(j_1)=0\) wird (§ 6). Da in dem Körper \(\mathfrak K_1=\mathfrak K_0(j_1)\) die Funktion \(g_1(x)\) nicht mehr irreduzibel ist, so ist die Anzahl \(m_1\) der in \(\mathfrak K_1\) irreduziblen Faktoren von \(f(x)>m_0\); wir haben also \(m_0<m_1\leq n\). Ist \(m_1<n\), so sei \(g_2(x)\) ein irreduzibler, nicht linearer Faktor von \(f(x)\) innerhalb \(\mathfrak K_1\). Wir adjungieren eine Nullstelle \(j_2\) von \(g_2(x)\), setzen \(\mathfrak K_1(j_2)=\mathfrak K_2\) und bezeichnen mit \(m_2\) die Anzahl der irreduziblen Faktoren von \(f(x)\) in \(\mathfrak K_2\), so daß \(m_0<m_1<m_2\leq n\) wird. In dieser Weise fahren wir fort, bis wir zu einem Körper \(\mathfrak K_\nu\) gelangen, für welchen \(m_\nu=n\) wird, in welchem also \(f(x)\) in Linearfaktoren zerfällt. Der Körper \(\mathfrak K_\nu\) stellt dann eine endliche Erweiterung von \(\mathfrak K_0\) dar. --- Es seien \(j_1,\ldots j_\nu\) die nacheinander adjungierten Elemente, \(\mathfrak K_r=\mathfrak K_{r-1}(j_r)\) \((r=1,\ldots \nu)\) die nacheinander entstehenden Körper, und es sei \(g_r(x)\) der in \(\mathfrak K_{r-1}\) irreduzible Faktor von \(f(x)\) mit der Nullstelle \(j_r\). Wir können sagen, daß die Erweiterung \(\mathfrak K_\nu\) zur vollständigen Zerfällung von \(f(x)\) \emph{gerade hinreicht}. Das soll heißen: daß nicht schon ein von \(\mathfrak K_\nu\) verschiedener Körper zwischen \(\mathfrak K_0\) und \(\mathfrak K_\nu\) hierfür ausreicht, und dies geht daraus hervor, daß die adjungierten Elemente \(j_1,\ldots j_\nu\) sämtlich Nullstellen von \(f(x)\) sind, also in jedem Teilkörper von \(\mathfrak K_\nu\), der die Zerlegung leistet, vorkommen müssen.

Es sei jetzt \(\overline{\mathfrak K}_0\) ein zu \(\mathfrak K_0\) isomorpher Körper, und es bezeichne \(\pi_0\) eine isomorphe Beziehung zwischen \(\mathfrak K_0\) und \(\overline{\mathfrak K}_0\). Durch \(\pi_0\) wird dann auch \NFolio{10}{205}jeder ganzen Funktion \(g(x)\) aus \(\mathfrak K_0\) eine bestimmte Funktion \(\overline g(x)\) aus \(\overline{\mathfrak K}_0\) zugewiesen, die man erhält, wenn man die Koeffizienten von \(g(x)\) durch die ihnen in \(\overline{\mathfrak K}_0\) entsprechenden Elemente ersetzt. Die so erhaltene Beziehung zwischen \(\mathfrak K_0[x]\) und \(\overline{\mathfrak K}_0[x]\) ist dann offenbar auch isomorph. Sind daher \(\overline f(x)\) und \(\overline{g}_1(x)\) die den oben vorkommenden Funktionen \(f(x)\) und \(g_1(x)\) zugeordneten Funktionen aus \(\overline{\mathfrak K}_0\), so zerfällt \(\overline f(x)\) in \(\overline{\mathfrak K}_0\) in \(m_0\) irreduzible Faktoren, und \(\overline{g}_1(x)\) ist einer von ihnen. Es sei nun \(\mathfrak L\) irgendein Erweiterungskörper von \(\overline{\mathfrak K}_0\), innerhalb dessen \(\overline f(x)\) vollständig zerfällt. Dann ist die Erweiterung \(\mathfrak L\) zur vollständigen Zerfällung von \(\overline f(x)\) entweder gerade hinreichend oder nicht; in jedem Falle hat ein bestimmter Körper \(\mathfrak M\) zwischen \(\overline{\mathfrak K}_0\) und \(\mathfrak L\), derjenige nämlich, welchen man erhält, indem man die Nullstellen von \(\overline f(x)\) innerhalb \(\mathfrak L\) zu \(\overline{\mathfrak K}_0\) adjungiert, diese Eigenschaft. Da \(\overline f(x)\) in \(\mathfrak M\) vollständig zerfällt, so besitzt der Faktor \(\overline{g}_1(x)\) von \(\overline f(x)\) in \(\mathfrak M\) Nullstellen. Es sei \(\overline j_1\) eine solche, und es bezeichne \(r\) den Grad von \(g_1(x)\) und \(\overline{g}_1(x)\). Durch die isomorphe Beziehung, welche zwischen \(\mathfrak K_0[x]\) und \(\overline{\mathfrak K}_0[x]\) besteht, werden die Funktionen \(g_1(x)\) und \(\overline{g}_1(x)\) einander zugeordnet und daher die zu diesen Funktionen als Moduln gehörigen Restklassenkörper isomorph aufeinander bezogen. Diese Restklassenkörper aber stehen zu den Körpern \(\mathfrak K_0(j_1)=\mathfrak K_1\) und \(\overline{\mathfrak K}_0(\overline j_1)=\overline{\mathfrak K}_1\) in isomorpher Beziehung, und es resultiert so eine isomorphe Beziehung \(\pi_1\) zwischen \(\mathfrak K_1\) und \(\overline{\mathfrak K}_1\), durch welche jedem Element von \(\mathfrak K_1\), das man sich in der Form
\[ a_0+a_1j+\cdots+a_{r-1}j^{r-1}\Sic{10-4} \]
mit Koeffizienten \(a\) aus \(\mathfrak K_0\) geschrieben denkt, dasjenige Element
\[ \overline a_0+\overline a_1\overline j+\cdots+\overline a_{r-1}\overline j^{r-1}\Sic{10-5} \]
von \(\overline{\mathfrak K}_1\) zugeordnet wird, welches man erhält, indem man \(a_k\) \((k=0,\ldots,r-1)\) durch das in der Beziehung \(\pi_0\) entsprechende Element \(\overline a_k\) aus \(\overline{\mathfrak K}_0\) ersetzt. Die Beziehung \(\pi_0\) ist in der Beziehung \(\pi_1\) enthalten, indem \(\pi_1\) die Elemente der Körper \(\mathfrak K_0\) und \(\overline{\mathfrak K}_0\) in derselben Weise einander zuordnet wie \(\pi_0\). Nach alledem können wir sagen: Zwischen \(\mathfrak K_1\) und \(\overline{\mathfrak K}_1\) besteht ein Isomorphismus \(\pi_1\), durch welchen der Funktion \(f(x)\) aus \(\mathfrak K_1\) die Funktion \(\overline f(x)\) aus \(\overline{\mathfrak K}_1\) zugewiesen wird; der Körper \(\mathfrak M\) stellt eine Erweiterung von \(\overline{\mathfrak K}_1\) dar, welche zur vollständigen Zerfällung von \(\overline f(x)\) gerade hinreicht. Wir \NFolio{10}{206}können daher auf \(\mathfrak K_1,\overline{\mathfrak K}_1,\pi_1,f(x),\overline f(x)\) dieselbe Schlußweise anwenden wie soeben auf \(\mathfrak K_0,\overline{\mathfrak K}_0,\pi_0,f(x),\overline f(x)\). Fahren wir in dieser Weise fort, so gelangen wir zu einer Reihe von Körpern
\[ \overline{\mathfrak K}_0,\overline{\mathfrak K}_1,\ldots \overline{\mathfrak K}_\nu \]
mit folgenden Eigenschaften: Jeder vorhergehende Körper ist in dem folgenden, und alle sind in \(\mathfrak M\) enthalten. Zwischen \(\mathfrak K_r\) und \(\overline{\mathfrak K}_r\) \((r=0,\ldots \nu)\) besteht eine isomorphe Beziehung \(\pi_r\), welche die Beziehung \(\pi_0\) umfaßt, also die Funktionen \(f(x)\) und \(\overline f(x)\) einander zuordnet. Da nun \(f(x)\) in \(\mathfrak K_\nu\) in Linearfaktoren zerfällt, so gilt dasselbe für \(\overline f(x)\) in \(\overline{\mathfrak K}_\nu\); und da \(\overline{\mathfrak K}_\nu\) zwischen \(\overline{\mathfrak K}_0\) und \(\mathfrak M\) liegt und \(\mathfrak M\) eine zur vollständigen Zerfällung von \(\overline f(x)\) gerade hinreichende Erweiterung von \(\overline{\mathfrak K}_0\) sein sollte, so ist \(\overline{\mathfrak K}_\nu=\mathfrak M\), und wir haben den Satz:

1. \emph{Sind \(\mathfrak K_0\) und \(\overline{\mathfrak K}_0\) isomorphe Körper, bezeichnet \(\pi_0\) eine isomorphe Beziehung zwischen ihnen, welche der ganzen Funktion \(f(x)\) aus \(\mathfrak K_0\) die ganze Funktion \(\overline f(x)\) aus \(\overline{\mathfrak K}_0\) zuweist, und sind \(\mathfrak N\) und \(\overline{\mathfrak N}\) Erweiterungen von \(\mathfrak K_0\) bzw. \(\overline{\mathfrak K}_0\), welche zur vollständigen Zerfällung von \(f(x)\) bzw. \(\overline f(x)\) gerade hinreichen, so gibt es eine isomorphe Beziehung \(\pi'\) zwischen \(\mathfrak N\) und \(\overline{\mathfrak N}\), welche die Beziehung \(\pi_0\) mit umfaßt.}

Die Voraussetzungen des Satzes 1. sind erfüllt, wenn \(\overline{\mathfrak K}_0=\mathfrak K_0\) genommen und unter \(\pi_0\) die Beziehung verstanden wird, welche jedes Element von \(\mathfrak K_0\) sich selbst entsprechen läßt. Dann wird \(\overline f(x)=f(x)\), und die Beziehung \(\pi'\) läßt ebenfalls jedes Element von \(\mathfrak K_0\) ungeändert; d. h. \(\mathfrak N\) und \(\overline{\mathfrak N}\) sind äquivalente Erweiterungen. Somit haben wir folgendes Ergebnis:

2. \emph{Zu jeder ganzen Funktion \(f(x)\) eines Körpers \(\mathfrak K_0\) gehört eine und im wesentlichen nur eine Erweiterung dieses Körpers, welche zur vollständigen Zerfällung von \(f(x)\) gerade hinreicht.}

Hierauf beruht es, daß alle für uns in Betracht kommenden Sätze über Wurzeln von Gleichungen unabhängig sind von der Art, wie wir den Grundkörper erweitern, um die Gleichungen aufzulösen. Um dies noch etwas näher auszuführen, so sei
\[ f(x)=(x-\omega_1)(x-\omega_2)\cdots(x-\omega_n) \]
die Zerlegung einer Funktion \(f(x)\) eines Körpers \(\mathfrak K_0\) in einem Erweiterungskörper \NFolio{10}{207}\(\mathfrak L\). Dann stellt der zwischen \(\mathfrak K_0\) und \(\mathfrak L\) gelegene Körper \(\mathfrak N=\mathfrak K_0(\omega_1,\ldots \omega_n)\) eine für diese Zerlegung gerade hinreichende Erweiterung dar. Hat man eine zweite Zerlegung von \(f(x)\) in einem andern Erweiterungskörper \(\mathfrak L'\), und ist \(\overline{\mathfrak N}\) der Körper, welcher durch Adjunktion der in \(\mathfrak L'\) auftretenden Nullstellen von \(f(x)\) aus \(\mathfrak K_0\) gewonnen wird, so hat man eine isomorphe Beziehung \(\pi'\) zwischen \(\mathfrak N\) und \(\overline{\mathfrak N}\), welche alle Elemente von \(\mathfrak K_0\) ungeändert läßt, und die Zerlegung von \(f(x)\) in \(\mathfrak L'\) wird
\[ f(x)=(x-\overline\omega_1)(x-\overline\omega_2)\cdots(x-\overline\omega_n), \]
wo \(\omega_i\) und \(\overline\omega_i\) \((i=1,\ldots n)\) einander im Isomorphismus \(\pi'\) entsprechen. Haben wir also eine rationale Verbindung von \(\omega_1,\ldots \omega_n\) mit Koeffizienten aus \(\mathfrak K_0\), also ein Element von \(\mathfrak N\), so erhalten wir das entsprechende Element aus \(\overline{\mathfrak N}\), indem wir jedes \(\omega_i\) durch \(\overline\omega_i\) ersetzen. Insbesondere ergibt sich, daß wenn gewisse der Wurzeln \(\omega_i\) gleich sind, auch die entsprechenden Wurzeln \(\overline\omega_i\) gleich sein müssen. Wir können also von der \emph{Anzahl der einfachen, doppelten, dreifachen, \ldots\ Wurzeln} einer Gleichung sprechen, ohne den Erweiterungskörper anzugeben. Die Bestimmung dieser Anzahlen wird später (§ 10) durchgeführt werden.

\emph{Normale Erweiterungen.} --- Die Erweiterungen eines Körpers \(\mathfrak K_0\), welche zur vollständigen Zerlegung einer Funktion \(f(x)\) gerade ausreichen, gehören zu der besonderen Art der \emph{normalen} Erweiterungen. Ein Erweiterungskörper \(\mathfrak N\) von \(\mathfrak K_0\) heißt \emph{normal in bezug auf \(\mathfrak K_0\)}, wenn er in bezug auf \(\mathfrak K_0\) algebraisch ist und wenn außerdem jede ganze Funktion \(f(x)\) aus \(\mathfrak K_0\), welche in \(\mathfrak K_0\) irreduzibel ist, in \(\mathfrak N\) aber eine Nullstelle besitzt, in \(\mathfrak N\) in Linearfaktoren zerfällt. Offenbar ist jede zu einer normalen Erweiterung äquivalente Erweiterung ebenfalls normal. --- Wir leiten einige einfache die Normalkörper betreffende Sätze ab:

3. \emph{Ist der Körper \(\mathfrak N\) normal in bezug auf seinen Teilkörper \(\mathfrak K_0\), so ist er auch normal in bezug auf jeden Körper \(\mathfrak K_1\) zwischen \(\mathfrak K_0\) und \(\mathfrak N\).}

Zunächst nämlich ist \(\mathfrak N\) in bezug auf \(\mathfrak K_1\) algebraisch. Ist nun \(\varphi(x)\) eine irreduzible ganze Funktion aus \(\mathfrak K_1\) und hat \(\varphi(x)\) in \(\mathfrak N\) eine Nullstelle \(j\), so ist \(j\) auch Nullstelle einer irreduziblen Funktion \(f(x)\) des Körpers \(\mathfrak K_0\), und da \(\mathfrak N\) in bezug auf \(\mathfrak K_0\) normal ist, so zerfällt \(f(x)\) in \(\mathfrak N\) in Linearfaktoren. Da aber \(f(x)\) auch Funktion im Körper \(\mathfrak K_1\) ist und mit der irreduziblen Funktion \(\varphi(x)\) dieses Körpers die Nullstelle \(j\) gemein hat, \NFolio{10}{208}so ist \(\varphi(x)\) ein Faktor von \(f(x)\); mithin zerfällt auch \(\varphi(x)\) in \(\mathfrak N\) in Linearfaktoren. Damit ist die Behauptung erwiesen.

\emph{Normale Funktionen.} --- Eine ganze Funktion \(f(x)\) eines Körpers \(\mathfrak K_0\) soll \emph{normal in \(\mathfrak K_0\)} heißen, wenn sie in \(\mathfrak K_0\) irreduzibel ist und außerdem die Erweiterung \(\mathfrak K_0(j)\), welche durch Adjunktion einer Nullstelle \(j\) von \(f(x)\) erhalten wird, normal ist. --- Ist \(f(x)\) in \(\mathfrak K_0\) normal, so zerfällt \(f(x)\) in dem durch Adjunktion einer Nullstelle \(j\) von \(f(x)\) erhaltenen Körper \(\mathfrak K_0(j)\) in Linearfaktoren. Dies geht unmittelbar aus der Definition der normalen Erweiterungen und Funktionen hervor. Es gilt aber auch umgekehrt:

4. \emph{Wenn eine in einem Körper \(\mathfrak K_0\) irreduzible Funktion \(f(x)\) in dem durch Adjunktion einer Nullstelle \(j\) entstehenden Körper \(\mathfrak K_0(j)\) vollständig zerfällt, so ist sie in bezug auf \(\mathfrak K_0\) normal.}

Ist nämlich \(g(x)\) eine irreduzible Funktion aus \(\mathfrak K_0\), und besitzt \(g(x)\) in \(\mathfrak K_0(j)\) eine Nullstelle \(\alpha\), so können wir \(\alpha=\varphi(j)\) setzen, wo \(\varphi(x)\) eine ganze Funktion aus \(\mathfrak K_0\) bezeichnet. Ist nun
\[ f(x)=(x-j)(x-j_1)\cdots(x-j_{n-1}) \]
die vorausgesetzte Zerlegung von \(f(x)\) in \(\mathfrak K_0(j)\), so schließt man in bekannter Weise, daß die Koeffizienten der Funktion
\[ h(x)=(x-\varphi(j))(x-\varphi(j_1))\cdots(x-\varphi(j_{n-1})) \]
symmetrische Funktionen von \(j,j_1,\ldots j_{n-1}\), also Elemente aus \(\mathfrak K_0\) werden. \(h(x)\) ist also eine Funktion in \(\mathfrak K_0\), welche mit der in \(\mathfrak K_0\) irreduziblen Funktion \(g(x)\) den Faktor \(x-\varphi(j)\) gemein hat, also durch \(g(x)\) teilbar ist. Da \(h(x)\) in \(\mathfrak K_0(j)\) vollständig zerfällt, so gilt dasselbe für \(g(x)\), d. h. für jede in \(\mathfrak K_0\) irreduzible Funktion, welche in \(\mathfrak K_0(j)\) eine Nullstelle besitzt. \(\mathfrak K_0(j)\) ist also eine \Example{56}normale Erweiterung von \(\mathfrak K_0\), mithin \(f(x)\) normal in \(\mathfrak K_0\).

5. \emph{Ist \(f(x)\) eine normale Funktion des Körpers \(\mathfrak K_0\), \(\mathfrak L\) irgendeine Erweiterung von \(\mathfrak K_0\), so ist jeder in \(\mathfrak L\) irreduzible Faktor von \(f(x)\) in \(\mathfrak L\) normal.}

Ist nämlich \(g(x)\) ein solcher Faktor und wird \(\mathfrak L\) durch Adjunktion einer Nullstelle \(j\) von \(g(x)\) erweitert, so enthält \(\mathfrak L(j)\) den Körper \(\mathfrak K_0(j)\), und es ist \(j\) Nullstelle von \(f(x)\). Da die Funktion \(f(x)\) in \(\mathfrak K_0\) normal ist, so zerfällt sie in \(\mathfrak K_0(j)\), also auch in \(\mathfrak L(j)\) in Linearfaktoren. Da im Körper \(\mathfrak L\) \(g(x)\) ein Faktor von \(f(x)\) ist, so zerfällt auch \(g(x)\) in \(\mathfrak L(j)\) in Linearfaktoren, also ist \(g(x)\) nach Satz 4. in \(\mathfrak L\) normal, w. z. b. w.

\NFolio{10}{209}6. \emph{Eine Erweiterung \(\mathfrak N\) eines Körpers \(\mathfrak K_0\), welche gerade ausreicht, eine Funktion \(f(x)\) aus \(\mathfrak K_0\) vollständig zu zerfällen, ist normal.}

Ist nämlich
\[ f(x)=(x-j_1)(x-j_2) \cdots(x-j_n) \]
die Zerlegung von \(f(x)\) in \(\mathfrak N\), \(g(x)\) eine irreduzible Funktion des Körpers \(\mathfrak K_0\), welche in \(\mathfrak N\) eine Nullstelle \(\beta\) hat, so läßt sich \(\beta\) in der Form
\[ \beta=\psi(j_1,j_2,\ldots j_n) \]
darstellen, wo \(\psi(x_1,x_2,\ldots x_n)\) eine ganze Funktion aus \(\mathfrak K_0\) bezeichnet. Durch die \(n!\) Vertauschungen der Elemente \(j_1,j_2,\ldots j_n\) gehen aus \(\beta\) \(n!\) Elemente des Körpers \(\mathfrak N\) hervor, die \(\beta,\beta_1,\ldots \beta_{n!-1}\) heißen mögen. Die Funktion
\[ \varphi(x)=(x-\beta)(x-\beta_1)\cdots(x-\beta_{n!-1}) \]
ist im Körper \(\mathfrak K_0\) enthalten, da ihre Koeffizienten symmetrische Funktionen von \(j_1,j_2,\ldots j_n\) mit Koeffizienten aus \(\mathfrak K_0\) sind; sie hat mit der in \(\mathfrak K_0\) irreduziblen Funktion \(g(x)\) den Faktor \(x-\beta\) gemein, ist also durch \(g(x)\) teilbar. Da \(\varphi(x)\) in \(\mathfrak N\) vollständig zerfällt, so zerfällt auch \(g(x)\) in \(\mathfrak N\) vollständig. Damit sind aber die Bedingungen für die normale Erweiterung erfüllt.

In den Sätzen 1., 2., 6. dieses Paragraphen kann an die Stelle einer einzelnen Funktion \(f(x)\) des Körpers \(\mathfrak K_0\) natürlich auch ein System \(S\), bestehend aus einer \emph{endlichen} Anzahl von Funktionen dieses Körpers, gesetzt werden. Besteht nämlich das System \(S\) aus den Funktionen
\[ \varphi_1(x),\ \varphi_2(x),\ldots \varphi_m(x) \]
und wird
\[ f(x)=\varphi_1(x)\cdot\varphi_2(x)\cdots\varphi_m(x) \]
gesetzt, so ist klar, daß in einem Erweiterungskörper \(\mathfrak L\) von \(\mathfrak K_0\) die sämtlichen Funktionen des Systems \(S\) dann und nur dann vollständig zerfallen, wenn die Funktion \(f(x)\) in \(\mathfrak L\) vollständig zerfällt.

\section*{§ 9. Differenzierung.}

Zur Bestimmung der Anzahl der Nullstellen von bestimmter Vielfachheit ziehen wir die Ableitungen der Funktionen in Betracht. Die \NFolio{10}{210}\emph{Ableitung} oder den \emph{Differentialquotienten} \(\frac{d}{dx}f(x)=f'(x)\) einer ganzen Funktion
\[ f(x)=a_0+a_1x+\cdots+a_nx^n \]
einer Unbestimmten \(x\) nach dieser Unbestimmten definieren wir rein formal als den Ausdruck
\[ a_1+2a_2x+\cdots+na_nx^{n-1}, \]
so daß \(f'(x)\) in jedem Körper \(\mathfrak K\) als Funktion auftritt, in welchem \(f(x)\) vorkommt. Aus dieser Definition ergibt sich, wenn
\[ g(x)=b_0+b_1x+\cdots+b_mx^m \]
eine zweite Funktion aus \(\mathfrak K\) ist, unmittelbar
\[ \frac{d}{dx}(f(x)\pm g(x))=\frac{d}{dx}f(x)\pm\frac{d}{dx}g(x). \]
Ferner wird
\[ \begin{aligned} \frac{d}{dx}(f(x)\cdot g(x)) &=\frac{d}{dx}\sum a_qb_rx^{q+r} =\sum(q+r)a_qb_rx^{q+r-1}\\ &=\sum a_qx^q\cdot r b_rx^{r-1}+\sum q a_qx^{q-1}b_rx^r =f(x)\frac{d}{dx}g(x)+\frac{d}{dx}f(x)\cdot g(x), \end{aligned} \]
also
\[ \frac{d}{dx}(f(x)\cdot g(x))=f(x)\cdot g'(x)+f'(x)\cdot g(x). \]

Es sei jetzt \(R(x)\) eine rationale Funktion von \(x\). Wir können dieselbe auf verschiedene Weise als Quotienten ganzer Funktionen darstellen
\[ R(x)=\frac{u}{v}=\frac{u_1}{v_1}. \]
Dann ist aber
\[uv_1=vu_1. \tag{1.}\]
Bildet man auf beiden Seiten die Ableitung, so erhält man
\[ u v_1'+u'v_1=v u_1'+v'u_1, \]
also
\[u'v_1-vu_1'=v'u_1-uv_1'. \tag{2.}\]
\NFolio{10}{211}Multipliziert man diese Gleichung mit \(vv_1\), so erhält man
\[v_1^2vu'-v^2v_1u_1'=vv_1(v'u_1-uv_1'). \tag{3.}\]
Multipliziert man Gleichung (1.) mit \(vv_1'+v'v_1\), so erhält man
\[ vv_1uv_1'+v_1^2uv'=vv_1v'u_1+v^2u_1v_1', \]
also
\[v_1^2uv'-v^2u_1v_1'=vv_1(v'u_1-uv_1'). \tag{4.}\]
Aus (3.) und (4.) folgt
\[ (vu'-uv')v_1^2=(v_1u_1'-u_1v_1')v^2, \]
also
\[\frac{vu'-uv'}{v^2}=\frac{v_1u_1'-u_1v_1'}{v_1^2}. \tag{5.}\]
Hiernach sind wir berechtigt, unter der Ableitung einer rationalen Funktion \(R(x)=\frac{u}{v}\) den Ausdruck \(\frac{vu'-uv'}{v^2}\) zu verstehen, weil diese Definition, wie Gleichung (5.) zeigt, von der speziellen Darstellung von \(R(x)\) unabhängig ist, und weil sie im Falle, daß \(R(x)\) gleich einer ganzen Funktion \(u\) ist (die man in der Form \(\frac{u}{\varepsilon}\) schreiben kann), mit der früher gegebenen Definition übereinstimmt. Durch direkte Ausrechnung ergibt sich dann sofort, daß für irgend zwei rationale Funktionen \(u,v\) die Gesetze gelten:
\[\frac{d}{dx}(u\pm v)=u'\pm v', \tag{6.}\]
\[\frac{d}{dx}(uv)=uv'+u'v, \tag{7.}\]
\[\frac{d}{dx}\left(\frac{u}{v}\right)=\frac{vu'-uv'}{v^2}. \tag{8.}\]
Aus (7.) folgt weiter
\[ \frac{d}{dx}u^n=nu^{n-1}u', \]
daraus, wenn \(\lambda(u)=a_0+a_1u+\cdots+a_nu^n\) eine ganze Funktion von \(u\) (im \NFolio{10}{212}Körper \(\mathfrak K\)) ist,
\[ \frac{d}{dx}\lambda(u)=(a_1+2a_2u+\cdots+na_nu^{n-1})u'=\frac{d}{du}\lambda(u)\cdot\frac{du}{dx}. \]
Die Anwendung dieser Gleichung ergibt, wenn \(\mu(x)\) ebenfalls eine ganze Funktion bezeichnet:
\[ \frac{d}{dx}\frac{\lambda(u)}{\mu(u)}= \frac{\mu(u)\frac{d}{du}\lambda(u)-\lambda(u)\frac{d}{du}\mu(u)}{(\mu(u))^2}\,\frac{du}{dx} =\frac{d}{du}\frac{\lambda(u)}{\mu(u)}\cdot\frac{du}{dx}. \]
Mit andern Worten: Ist \(v\) eine rationale Funktion von \(u\), \(u\) eine rationale Funktion von \(x\), so ist
\[ \frac{dv}{dx}=\frac{dv}{du}\cdot\frac{du}{dx}. \]
Der Begriff Differentialquotient läßt sich auch noch weiter ausdehnen, doch soll hierauf nicht eingegangen werden.

\section*{§ 10. Die Vielfachheit der Nullstellen einer ganzen Funktion.}

Bei den bisher behandelten Fragen ist die Charakteristik des Körpers von keiner Bedeutung gewesen; in den folgenden Untersuchungen treffen wir aber auf wesentliche Unterschiede zwischen den Körpern von der Charakteristik 0 und denen von Primzahlcharakteristik. Dies zeigt sich zunächst bei der Frage, unter welchen Umständen die Ableitung einer rationalen Funktion verschwindet.

Es liege ein Körper \(\mathfrak K\) vor, und es sei
\[ f(x)=a_0+a_1x+\cdots+a_nx^n \]
eine ganze Funktion der Unbestimmten \(x\) in \(\mathfrak K\). Dann ist
\[ f'(x)=a_1+2a_2x+\cdots+na_nx^{n-1}, \]
so daß für den Fall der Charakteristik 0 \(f'(x)\) nur dann verschwindet, wenn \(a_1=0,\ a_2=0,\ldots a_n=0\) ist, \(f(x)\) also \(x\) nicht enthält. Ist aber die Charakteristik von \(\mathfrak K\) eine Primzahl \(p\), so ist der in \(f'(x)\) auftretende Koeffizient \(q\cdot a_q\) gleich 0, wenn \(a_q=0\) oder \(q\) durch \(p\) teilbar ist (§ 4, 4.); daher verschwindet \NFolio{10}{213}\(f'(x)\) dann und nur dann, wenn in \(f(x)\) nur Potenzen von \(x\), deren Exponent durch \(p\) teilbar ist, wirklich vorkommen --- mit andern Worten, wenn \(f(x)\) ganze Funktion von \(x^p\) ist. --- Haben wir eine rationale Funktion in \(\mathfrak K\), die wir als Quotienten zweier ganzen Funktionen in der reduzierten Form \(\frac{u}{v}\) darstellen, so wird ihre Ableitung \(\frac{vu'-uv'}{v^2}\), also nur dann gleich 0, wenn \(vu'=uv'\) ist. Da \(u\) und \(v\) teilerfremd sind, so kann diese Gleichung nur bestehen, wenn \(v\) in \(v'\), \(u\) in \(u'\) aufgeht (§ 5, 3.). Das ist aber, da die Grade von \(u'\) und \(v'\) bez. kleiner sind als die Grade von \(u\) und \(v\), nur möglich, wenn \(u'=0\), \(v'=0\) ist, wenn also \(u\) und \(v\) von \(x\) frei oder, im Falle der Charakteristik \(p\), Funktionen von \(x^p\) sind. Es gilt also der Satz:

1. \emph{Für das Verschwinden der Ableitung einer rationalen Funktion \(R(x)\) ist notwendig und hinreichend, daß \(R(x)\) von \(x\) frei bezw. rationale Funktion von \(x^p\) ist, je nachdem die Charakteristik 0 oder \(p\) ist.}

Es sei jetzt \(f(x)\) eine ganze Funktion in einem Körper \(\mathfrak K\). Innerhalb eines geeigneten Erweiterungskörpers zerfällt \(f(x)\) in Linearfaktoren, und wenn \(x-\alpha\) ein \(r\)-facher Faktor ist \((r>0)\), so hat man
\[f(x)=(x-\alpha)^rg(x), \tag{1.}\]
wo \(g(x)\) den Faktor \(x-\alpha\) nicht mehr enthält. Aus (1.) folgt
\[f'(x)=(x-\alpha)^{r-1}(r\varepsilon g(x)+(x-\alpha)g'(x)), \tag{2.}\]
woraus zu ersehen, daß die Ableitung \(f'(x)\) den Faktor \(x-\alpha\) wenigstens \((r-1)\)-mal enthält, und daß sie ihn genau \((r-1)\)-mal enthält, wenn \(r\varepsilon\ne0\) ist. Wenn aber \(\mathfrak K\) die Charakteristik \(p\) hat und \(r\) durch \(p\) teilbar ist, so wird \(r\varepsilon=0\), und \(f'(x)=(x-\alpha)^rg'(x)\) ist durch \((x-\alpha)^r\) teilbar. Also gilt der Satz:

2. \emph{Besitzt \(f(x)\) einen \(r\)-fachen Linearfaktor \((r\geq1)\), so hat die Ableitung \(f'(x)\) diesen Faktor wenigstens \((r-1)\)-mal; sie hat ihn wenigstens \(r\)-mal, falls der Körper \(\mathfrak K\), zu welchem \(f(x)\) gehört, die Charakteristik \(p\) hat und \(r\) durch die Primzahl \(p\) teilbar ist, sonst genau \((r-1)\)-mal.} (Wenn die Ableitung verschwindet, so ist sie durch jede noch so hohe Potenz von \(x-\alpha\) teilbar, enthält also in diesem Sinne den Faktor \(x-\alpha\) unendlich oft).

Aus 2. folgt leicht für Körper beliebiger Charakteristik:

\NFolio{10}{214}3. \emph{Hat \(f(x)\) nur einfache Faktoren, so ist der größte gemeinsame Teiler
\[(f(x),f'(x))\]
von \(f(x)\) und \(f'(x)\) gleich \(\varepsilon\), sonst wenigstens vom ersten Grade.}

Es sei
\[f(x)=(x-\alpha_1)^{r_1}\cdot(x-\alpha_2)^{r_2}\cdots(x-\alpha_\nu)^{r_\nu}, \tag{3.}\]
wo die Nullstellen \(\alpha_i\) voneinander verschieden und die Exponenten \(r_i>0\) sein sollen. Ist die Charakteristik gleich \(p\) und \(f(x)\) die \(p\)-te Potenz einer ganzen Funktion (des ursprünglichen oder eines Erweiterungskörpers), so sind alle Exponenten \(r_i\) durch \(p\) teilbar. Daher enthält nach 2. \(f'(x)\) jeden Faktor \(x-\alpha_i\) wenigstens so oft als \(f(x)\), ist also durch \(f(x)\) teilbar. Da aber der Grad von \(f'(x)\) kleiner als der Grad von \(f(x)\) ist, so ist dies nur möglich, wenn \(f'(x)=0\) ist. Dies folgt auch unmittelbar daraus, daß man aus einer Gleichung von der Form \(f(x)=[\varphi(x)]^p\) durch Differenzieren \(f'(x)=p[\varphi(x)]^{p-1}\cdot\varphi'(x)\), also im Falle der Charakteristik \(p\), \(f'(x)=0\) erhält. Daraus folgt aber, daß \(f(x)\) eine ganze Funktion von \(x^p\) ist. Wird umgekehrt \(f(x)\) als ganze Funktion von \(x^p\) vorausgesetzt, so verschwindet \(f'(x)\), und aus 2. folgt, daß alle Exponenten \(r_i\) durch \(p\) teilbar sind. Es gilt also:

4. \emph{Ist im Falle der Charakteristik \(p\) \(f(x)\) ganze Funktion von \(x^p\), so ist \(f(x)\) die \(p\)-te Potenz einer ganzen Funktion und umgekehrt.}

Wir können dieses Resultat noch auf anderem Wege herleiten: Sind \(a\) und \(b\) irgend zwei Elemente eines Körpers \(\mathfrak K\) von der Charakteristik \(p\), so ergibt die binomische Entwicklung
\[ (a+b)^p=a^p+b^p, \]
weil alle andern Glieder der Entwicklung einen durch \(p\) teilbaren Zahlenkoeffizienten haben, also verschwinden. Erhebt man die vorstehende Gleichung zur \(p\)-ten Potenz, so erhält man
\[ (a+b)^{p^2}=(a^p+a^p)^p\Sic{10-6}=a^{p^2}+b^{p^2} \]
und, so fortfahrend, allgemein
\[(a+b)^{p^f}=a^{p^f}+b^{p^f} \tag{4.}\]
für jede natürliche Zahl \(f\). Ebenso gilt
\NFolio{10}{215}\[(a-b)^{p^f}=a^{p^f}-b^{p^f}. \tag{5.}\]
Dies folgt für ungerades \(p\) durch dieselbe Entwickelung. Ist aber \(p=2\), so wird \(2b=0\), \(2b^{p^f}=0\), also \(-b=b\), \(-b^{p^f}=b^{p^f}\), und die Formeln (4.) und (5.) werden identisch. Aus (4.) folgt unmittelbar
\[(a_1+a_2+\cdots+a_n)^{p^f}=a_1^{p^f}+a_2^{p^f}+\cdots+a_n^{p^f}. \tag{4'.}\]
Wir können diese Gleichung auch auf ganze Funktionen einer Unbestimmten \(x\) im Körper \(\mathfrak K\) anwenden, da diese dem Körper \(\mathfrak K(x)\) angehören, welcher ja auch die Charakteristik \(p\) hat (§ 4, 3.). Dann sieht man sofort, daß die \(p^f\)-te Potenz einer solchen Funktion eine ganze Funktion von \(x^{p^f}\) ist. Ist umgekehrt \(f(x)\) eine ganze Funktion von \(x^{p^f}\):
\[ f(x)=c_0+c_1x^{p^f}+c_2x^{2p^f}+\cdots+c_nx^{np^f} \]
und erweitern wir den Körper \(\mathfrak K\) zu einem Körper \(\mathfrak L\), innerhalb dessen die Funktionen \(x^{p^f}-c_0\), \(x^{p^f}-c_1\), ..., \(x^{p^f}-c_n\) in Linearfaktoren zerfallen, so kann man in \(\mathfrak L\) die Elemente \(\gamma_0,\gamma_1,\ldots \gamma_n\) so bestimmen, daß \(\gamma_k^{p^f}=c_k\) wird. Dann folgt aber
\[ f(x)=(\gamma_0+\gamma_1x+\gamma_2x^2+\cdots+\gamma_nx^n)^{p^f}. \]
Damit ist Satz 4. wiederum, nur in etwas allgemeinerer Fassung bewiesen:

4\textsuperscript{a}. \emph{Ist im Falle der Charakteristik \(p\) \(f(x)\) ganze Funktion von \(x^{p^f}\), so ist \(f(x)\) \(p^f\)-te Potenz einer ganzen Funktion von \(x\), und umgekehrt.}

Es sei \(F(x)\) eine ganze Funktion der Unbestimmten \(x\) in einem Körper \(\mathfrak K\) beliebiger Charakteristik, der Koeffizient der höchsten Potenz von \(x\) sei gleich \(\varepsilon\), und es stelle
\[F(x)=(x-\alpha_1)^{r_1}\cdots(x-\alpha_\nu)^{r_\nu} \tag{6.}\]
die Zerlegung von \(F(x)\) in einem geeigneten Erweiterungskörper dar (\(\alpha_1,\ldots \alpha_\nu\) als verschieden vorausgesetzt). Wir bezeichnen mit \(f_m(x)\) für jede natürliche Zahl \(m\) das Produkt derjenigen einfach genommenen Linearfaktoren von \(F(x)\), welche in \(F(x)\) \(m\)-fach auftreten. Sind keine solchen vorhanden, so ist \(f_m(x)=\varepsilon\) zu setzen. Hiernach ist
\[F(x)=f_1(x)\cdot(f_2(x))^2\cdot(f_3(x))^3\cdots. \tag{7.}\]
Wir wollen nun folgende Sätze beweisen:

\NFolio{10}{216}5. \emph{Ist die Charakteristik von \(\mathfrak K\) gleich 0, so gehört jede der Funktionen \(f_m(x)\) dem Körper \(\mathfrak K\) an und kann rational ermittelt werden.}

6. \emph{Ist die Charakteristik von \(\mathfrak K\) gleich \(p\), \(m\) durch \(p\) nicht teilbar, so gehört \(f_m(x)\) dem Körper \(\mathfrak K\) an und kann rational ermittelt werden.}

7. \emph{Ist die Charakteristik von \(\mathfrak K\) gleich \(p\), \(\pi=p^f\) die höchste in \(m\) enthaltene Potenz von \(p\), so gehört \((f_m(x))^\pi\) dem Körper \(\mathfrak K\) an und kann rational ermittelt werden.}

Bezeichnet nämlich \(F'(x)\) die Ableitung von \(F(x)\) nach \(x\), so folgt aus 2., daß die zum Körper \(\mathfrak K\) gehörige Funktion
\[ \varphi(x)=\frac{F(x)}{(F(x),F'(x))} \]
im Falle der Charakteristik 0 gleich dem Produkt \emph{aller}, im Falle der Charakteristik \(p\) gleich dem Produkt \emph{derjenigen} einfach genommenen Linearfaktoren \(x-\alpha_k\) ist, für welche der Exponent \(r_k\) in Gleichung (6.) durch \(p\) nicht teilbar ist. Betrachten wir jetzt den Ausdruck
\[ \chi_m(x)=\frac{((\varphi(x))^m,F(x))}{((\varphi(x))^{m-1},F(x))}\qquad (m\geq1). \]
Derselbe ist eine ganze aus Faktoren \(x-\alpha_k\) zusammengesetzte Funktion und kann im Falle der Charakteristik \(p\) nur solche Faktoren \(x-\alpha_k\) enthalten, für welche \(r_k\) durch \(p\) nicht teilbar ist. Setzen wir dies im Falle der Charakteristik \(p\) bezüglich \(r_k\) voraus, so enthält für \(r_k<m\) sowohl der Zähler als der Nenner des Ausdrucks \(\chi_m(x)\) den Faktor \(x-\alpha_k\) genau \(r_k\)-mal. Ist \(r_k\geq m\), so ist \(x-\alpha_k\) im Zähler \(m\)-mal, im Nenner \((m-1)\)-mal enthalten. \(\chi_m(x)\) stellt daher das Produkt derjenigen Linearfaktoren \(x-\alpha_k\) dar, für welche \(r_k\geq m\) und im Falle der Charakteristik \(p\) durch \(p\) nicht teilbar ist. Hieraus ergibt sich, daß
\[ \frac{\chi_m(x)}{\chi_{m+1}(x)}=f_m(x) \]
wird, sofern nicht die Charakteristik gleich \(p\) und \(m\) durch \(p\) teilbar ist.

Damit sind die Sätze 5. und 6. bewiesen. Satz 7. fällt im Falle \(f=0\) mit Satz 6. zusammen. Wir beweisen Satz 7. durch Induktion, indem wir annehmen, er sei für jedes \(m\) bewiesen, welches die Primzahl \(p\) weniger als \(f\)-mal als Faktor enthält. Dann sind diejenigen Faktoren \NFolio{10}{217}\((f_m(x))^m\), in welchen \(m\) durch \(\pi=p^f\) nicht teilbar ist, als dem Körper \(\mathfrak K\) angehörig erwiesen und ermittelt zu betrachten. Dividieren wir daher auf beiden Seiten von (7.) durch diese Faktoren, so erhalten wir eine Gleichung von der Form
\[\Phi(x)=(f_\pi(x))^\pi\cdot(f_{2\pi}(x))^{2\pi}\cdots, \tag{8.}\]
wo \(\Phi(x)\) eine bekannte Funktion aus \(\mathfrak K\) ist. Es sei
\[\Phi(x)=(x-\beta_1)^{\varrho_1\pi}\cdot(x-\beta_2)^{\varrho_2\pi}\cdots(x-\beta_\lambda)^{\varrho_\lambda\pi} \tag{9.}\]
die Zerlegung von \(\Phi(x)\) in Potenzen verschiedener Linearfaktoren und \(m=\mu\cdot\pi\), wo \(\mu\) den Faktor \(p\) nicht mehr enthält. Die Funktionen \((f_{k\pi}(x))^\pi\) sind ganze Funktionen von \(x^\pi\) (Satz 4\textsuperscript{a}.), dasselbe gilt also für \(\Phi(x)\). Setzen wir jetzt
\[ x^\pi=y, \quad \beta_l^\pi=\gamma_l, \quad (f_{k\pi}(x))^\pi=g_k(y), \quad \Phi(x)=G(y), \]
so gehen die Gleichungen (8.), (9.) über in
\[G(y)=g_1(y)\cdot(g_2(y))^2\cdot(g_3(y))^3\cdots, \tag{10.}\]
\[G(y)=(y-\gamma_1)^{\varrho_1}\cdot(y-\gamma_2)^{\varrho_2}\cdots(y-\gamma_\lambda)^{\varrho_\lambda}, \tag{11.}\]
wobei \(G(y)\) eine bekannte Funktion aus \(\mathfrak K\) ist. Die Nullstellen \(\gamma_1,\gamma_2,\ldots \gamma_\lambda\) sind verschieden; denn aus \(\gamma_k=\gamma_l\) würde folgen
\[ 0=\gamma_k-\gamma_l=\beta_k^\pi-\beta_l^\pi=(\beta_k-\beta_l)^\pi, \]
\[ 0=\beta_k-\beta_l,\qquad \beta_k=\beta_l, \]
während \(\beta_1,\beta_2,\ldots \beta_\lambda\) als verschieden vorausgesetzt wurden. \(g_\mu(y)\) ist das Produkt derjenigen einfach genommenen in bezug auf \(y\) linearen Faktoren \(y-\gamma_l\), für welche \(\varrho_l=\mu\) ist. Da nach Voraussetzung \(\mu\) durch \(p\) nicht teilbar ist, so ist nach 6. \(g_\mu(y)\) Funktion in \(\mathfrak K\) und rational zu ermitteln. Setzen wir in \(g_\mu(y)\) für \(y\) wieder \(x^\pi\) ein, so erhalten wir, da \(m=\mu\pi\),
\[ g_\mu(y)=(f_m(x))^\pi, \]
womit 7. bewiesen ist.

Hiernach ist in allen Fällen \((f_m(x))^m\) Funktion in \(\mathfrak K\) und rational zu ermitteln. Dividieren wir den Grad dieser Funktion durch \(m\), so haben wir die Anzahl der \(m\)-fachen Nullstellen der Funktion \(F(x)\).

\NFolio{10}{218}\section*{§ 11. Vollkommene und unvollkommene Körper.}

In § 7 wurde gezeigt, daß eine Reihe von Sätzen der Galoisschen Theorie in jedem Körper gelten. Soll aber diese Theorie in einem Körper \(\mathfrak K\) in allen ihren Grundzügen unverändert bestehen, so bedarf es noch des Satzes, daß eine in \(\mathfrak K\) irreduzible ganze Funktion nur einfache Nullstellen haben kann. Dieser Satz besteht jedoch nicht in voller Allgemeinheit, und wir werden so zu einer Unterscheidung genötigt, der wir durch die folgende Definition Ausdruck geben:

\emph{Ein Körper \(\mathfrak K\) soll \emph{vollkommen} heißen, wenn jede ganze Funktion \(f(x)\) aus \(\mathfrak K\), welche (in einem geeigneten Erweiterungskörper) mehrfache Nullstellen besitzt, in \(\mathfrak K\) reduzibel ist; dagegen \emph{\Example{84}unvollkommen}, wenn es in \(\mathfrak K\) irreduzible Funktionen mit mehrfachen Nullstellen gibt.}

Wir erhalten die einfachen Kriterien:

1. \emph{Jeder Körper von der Charakteristik 0 ist vollkommen.}

2. \emph{Unter den Körpern, deren Charakteristik eine Primzahl \(p\) ist, gibt es vollkommene und unvollkommene; ein solcher Körper ist vollkommen, wenn sich in ihm die Ausziehung der \(p\)-ten Wurzel (die sich hier als eindeutige Operation erweist) ausnahmslos ausführen läßt, sonst unvollkommen.}

Zum Beweise bemerken wir zunächst, daß es in einem Körper \(\mathfrak K\) von der Charakteristik \(p\) nie mehr als eine \(p\)-te und daher auch nie mehr als eine \(p^f\)-te Wurzel aus einem Element \(\gamma\) geben kann. Denn wenn für zwei Elemente \(\alpha,\beta\) \(\alpha^p=\beta^p=\gamma\) wird, so folgt (vergl. S. 217, Z. 17--19) \(0=\alpha^p-\beta^p=(\alpha-\beta)^p\), daher \(\alpha-\beta=0\), \(\alpha=\beta\). Hieran kann auch keine Erweiterung von \(\mathfrak K\) etwas ändern, da ja die Charakteristik \(p\) bleibt. Die Funktion \(x^{p^f}-\gamma\) ist daher in \(\mathfrak K\) bezw. in einem Erweiterungskörper, in welchem sie vollständig zerfällt, \(p^f\)-te Potenz eines Linearfaktors:
\[ x^{p^f}-\gamma=(x-\delta)^{p^f}, \]
was übrigens auch aus § 10, 4\textsuperscript{a}. folgt. Der Primkörper \(\mathfrak P_p\) (§ 4) liefert das einfachste Beispiel eines Körpers, in welchem die Ausziehung der \(p\)-ten Wurzel unbeschränkt ausführbar ist. Denn nach dem Fermatschen Satze gilt für jedes Element von \(\mathfrak P_p\) die Gleichung \(a^p=a\), also auch \(\sqrt[p]{a}=a\). Es sei jetzt \(\mathfrak K\) irgendein Körper von der Charakteristik \(p\); wir erweitern \NFolio{10}{219}ihn durch Adjunktion eines transzendenten Elementes \(u\) zu \(\mathfrak L=\mathfrak K(u)\). Ist \(\alpha\) ein Element von \(\mathfrak L\), so ist \(\alpha\) entweder Element von \(\mathfrak K\), und dann gilt dasselbe von \(\alpha^p\), oder \(\alpha\) gehört nicht zu \(\mathfrak K\); dann hat \(\alpha\) als rationale Funktion von \(u\) betrachtet einen bestimmten Grad \(>0\), und der Grad von \(\alpha^p\) ist dann das \(p\)-fache dieses Grades (§ 5, 6.). In keinem Falle kann \(\alpha^p=u\) sein, das Element \(u\) des Körpers \(\mathfrak L\) besitzt also in \(\mathfrak L\) keine \(p\)-te Wurzel. --- Es sei nun wieder \(\mathfrak K\) irgendein Körper von der Charakteristik \(p\), \(\gamma\) irgendein Element von \(\mathfrak K\), dann hat man für die Funktion \(x^{p^f}-\gamma\) entweder in \(\mathfrak K\) selbst oder in einem Erweiterungskörper die Zerlegung
\[x^{p^f}-\gamma=(x-\delta)^{p^f}. \tag{1.}\]
Zerlegt man also \(x^{p^f}-\gamma\) in \(\mathfrak K\) selbst in irreduzible Faktoren, so sind alle diese Faktoren Potenzen von \(x-\delta\), und alle müssen denselben Exponenten haben, weil sonst ein Faktor mit größerem Exponenten durch den mit kleinerem teilbar, also nicht irreduzibel wäre. Der in \(\mathfrak K\) irreduzible Faktor hat daher die Form
\[(x-\delta)^{p^r}=x^{p^r}-\delta^{p^r}, \tag{2.}\]
wo \(0\leq r\leq f\) ist. Der Fall \(r=0\) tritt dann ein, wenn \(\delta\), d. h. die \(p^f\)-te Wurzel aus \(\gamma\), dem Körper \(\mathfrak K\) angehört. Ist aber die \(p\)-te (also auch die \(p^f\)-te) Wurzel aus \(\gamma\) in \(\mathfrak K\) nicht vorhanden, so ist \(r>0\), und dann ist \(x^{p^r}-\delta^{p^r}\) eine in \(\mathfrak K\) irreduzible Funktion mit \(p^r>1\) gleichen Nullstellen. Der Körper \(\mathfrak K\) ist also unvollkommen.

Nehmen wir jetzt an, es habe \(\mathfrak K\) entweder die Charakteristik 0, oder es habe \(\mathfrak K\) die Charakteristik \(p\), es sei aber zu jedem Element von \(\mathfrak K\) die \(p\)-te Wurzel in \(\mathfrak K\) selbst enthalten. Ist dann \(f(x)\) eine ganze Funktion \(n\)-ten Grades in \(\mathfrak K\), welche mehrfache Nullstellen besitzt, so ist
\[ (f(x),f'(x)) \]
wenigstens vom Grade 1. Ist \(f'(x)\) von 0 verschieden, so ist der Grad von \((f(x),f'(x))\) wie der von \(f'(x)\) kleiner als \(n\), \(f(x)\) ist also reduzibel. Ist aber \(f'(x)=0\), was nur vorkommen kann, wenn die Charakteristik eine Primzahl \(p\) ist, so ist \(f(x)\) ganze Funktion von \(x^p\):
\[ f(x)=a_0+a_1x^p+\cdots+a_\nu x^{\nu p}\quad(\nu p=n), \]
\NFolio{10}{220}und daraus folgt
\[ f(x)=\bigl(\sqrt[p]{a_0}+\sqrt[p]{a_1}x+\cdots+\sqrt[p]{a_\nu}x^\nu\bigr)^p, \]
wo nach unserer Voraussetzung die Elemente \(\sqrt[p]{a_0},\sqrt[p]{a_1},\ldots \sqrt[p]{a_\nu}\) dem Körper \(\mathfrak K\) angehören; also ist auch in diesem Falle \(f(x)\) in \(\mathfrak K\) reduzibel. --- Damit sind die Sätze 1. und 2. bewiesen.

Aus den Sätzen der gewöhnlichen Galoisschen Theorie, welche nicht ausnahmslos in allen Körpern gelten, heben wir zwei hervor, die, wie später gezeigt werden wird, im engsten Zusammenhange miteinander stehen und als \emph{Satz der primitiven Elemente} und \emph{Satz der Zwischenkörper} bezeichnet werden mögen. Der erste sagt aus, \emph{daß jede endliche Erweiterung einfach ist}, der zweite, \emph{daß zwischen einem Körper \(\mathfrak K\) und einer endlichen Erweiterung \(\mathfrak L\) desselben immer nur endlich viele Körper liegen.} Ausnahmslos giltig ist, wie leicht zu sehen, die Umkehrung des letztgenannten Satzes:

3. \emph{Liegen zwischen einem Körper \(\mathfrak K\) und seinem Erweiterungskörper \(\mathfrak L\) nur endlich viele Körper, so ist \(\mathfrak L\) in bezug auf \(\mathfrak K\) endlich.}

Zunächst nämlich kann \(\mathfrak L\) kein Element \(x\) enthalten, das in bezug auf \(\mathfrak K\) transzendent ist; denn andernfalls hätte man unendlich viele Körper
\[ \mathfrak K(x),\ \mathfrak K(x^2),\ \mathfrak K(x^3),\ldots \mathfrak K(x^n),\ldots, \]
die alle, wie sofort (z. B. aus § 5, 6.) zu ersehen, voneinander verschieden sind und zwischen \(\mathfrak K\) und \(\mathfrak L\) liegen. Nach § 2, 3. gehört jedes Element von \(\mathfrak L\) einem Körper \(\mathfrak K_i\) zwischen \(\mathfrak K\) und \(\mathfrak L\) an, der aus \(\mathfrak K\) durch Adjunktion eines Systems \(\mathfrak S_i\) von endlich vielen Elementen hervorgeht. Diese Körper sind aber der Voraussetzung gemäß nur in endlicher Zahl vorhanden. Bezeichnen wir sie mit \(\mathfrak K_1,\mathfrak K_2,\ldots \mathfrak K_n\), mit \(\mathfrak S_i\) \((i=1,\ldots n)\) ein endliches System von Elementen, für welches \(\mathfrak K(\mathfrak S_i)=\mathfrak K_i\) wird, mit \(\mathfrak S\) das endliche System, welches alle Elemente der Systeme \(\mathfrak S_i\) umfaßt, so enthält \(\mathfrak K(\mathfrak S)\) alle Körper \(\mathfrak K_i\), es wird also \(\mathfrak K(\mathfrak S)=\mathfrak L\). Da ferner die Elemente von \(\mathfrak S\) nur in endlicher Zahl vorhanden und, wie wir sahen, in bezug auf \(\mathfrak K\) algebraisch sind, so ist (§ 7, 6.) \(\mathfrak K(\mathfrak S)=\mathfrak L\) in bezug auf \(\mathfrak K\) endlich.

Der Satz der primitiven Elemente in der gewöhnlichen Galoisschen Theorie beruht auf dem für alle Körper giltigen Satze:

4. \emph{Geht der Körper \(\mathfrak L\) aus seinem Teilkörper \(\mathfrak K\) durch Adjunktion von endlich vielen Elementen \(\alpha,\beta,\gamma,\ldots\) hervor, deren jedes in \(\mathfrak K\) einer Gleichung \NFolio{10}{221}mit nur einfachen Wurzeln genügt, so ist \(\mathfrak L\) in bezug auf \(\mathfrak K\) einfach und kann aus \(\mathfrak K\) auch durch Adjunktion eines Elementes erhalten werden, welches ebenfalls in \(\mathfrak K\) einer Gleichung mit nur einfachen Wurzeln genügt.}

Es ist natürlich nur nötig, den Beweis für den Fall zu führen, daß \(\mathfrak L\) aus \(\mathfrak K\) zunächst durch Adjunktion zweier Elemente \(\alpha,\beta\) abgeleitet ist; durch Wiederholung derselben Schlußweise ergibt sich dann dasselbe Resultat für jede beliebige endliche Anzahl. --- \emph{Wir führen den Beweis hier unter der Voraussetzung, daß \(\mathfrak K\) unendlich viele Elemente enthält; für den Fall eines Körpers von endlich vielen Elementen wird sich unten} (§ 15, 9.) \emph{ein anderer Beweis ergeben.} --- Es seien also jetzt \(f(x)\) und \(g(x)\) ganze Funktionen aus \(\mathfrak K\), welche für \(x=\alpha\) bzw. \(x=\beta\) verschwinden und in einem geeigneten Erweiterungskörper \(\mathfrak M\) in lauter verschiedene Linearfaktoren zerfallen. Die Zerlegungen seien
\[ f(x)=(x-\alpha_1)(x-\alpha_2)\cdots(x-\alpha_m), \]
\[ g(x)=(x-\beta_1)(x-\beta_2)\cdots(x-\beta_n), \]
wobei \(\alpha_1\) und \(\beta_1\) für \(\alpha\) und \(\beta\) gesetzt ist. Unserer Voraussetzung gemäß sind die Elemente \(\alpha_1,\alpha_2,\ldots \alpha_m\) alle voneinander verschieden, ebenso \(\beta_1,\beta_2,\ldots \beta_n\). Ist \(\mu\) irgendein Element aus \(\mathfrak K\), so ist \(\alpha+\mu\beta\) ein Element aus \(\mathfrak K(\alpha,\beta)=\mathfrak L\). Betrachten wir nun die \(m\cdot n\) Elemente \(\alpha_i+\mu\beta_k\). Wenn zwei derselben \(\alpha_i+\mu\beta_k\) und \(\alpha_r+\mu\beta_s\) einander gleich sind, ohne daß zugleich \(i=r\), \(k=s\) ist, so ist \(\beta_k\ne\beta_s\), da sonst \(k=s\), \(\alpha_i=\alpha_r\), \(i=r\) folgen würde. Man erhält also in diesem Falle
\[\mu=\frac{\alpha_r-\alpha_i}{\beta_k-\beta_s}. \tag{3.}\]
Da nun aber in dieser Form nur eine endliche Anzahl von Elementen dargestellt wird, \(\mathfrak K\) aber unendlich viele enthält, so können und wollen wir aus \(\mathfrak K\) ein Element \(\mu\) auswählen, welches nicht die Form (3.) hat, und halten dieses im folgenden fest. Nunmehr sei \(\delta=\delta_1\) ein beliebiges Element aus \(\mathfrak K(\alpha,\beta)\), also eine ganze Funktion \(\chi(\alpha,\beta)=\chi(\alpha_1,\beta_1)\) von \(\alpha\) und \(\beta\) mit Koeffizienten aus \(\mathfrak K\). Wir bezeichnen mit
\[ \gamma_1,\gamma_2,\ldots \gamma_{mn}, \qquad \delta_1,\delta_2,\ldots \delta_{mn} \]
\NFolio{10}{222}diejenigen Elemente von \(\mathfrak M\), welche aus
\[ \gamma=\gamma_1=\alpha+\mu\beta, \qquad \delta=\delta_1=\chi(\alpha,\beta) \]
hervorgehen, wenn für \(\alpha,\beta\) alle möglichen Kombinationen \(\alpha_i,\beta_k\) gesetzt werden, und bilden die Funktion
\[ h(x)=(x-\gamma_1)(x-\gamma_2)\cdots(x-\gamma_{mn}). \]
Da nach dem vorstehenden die Elemente \(\gamma_1,\gamma_2,\ldots \gamma_{mn}\) sämtlich verschieden sind, so sind
\[ \frac{h(x)}{x-\gamma_1},\quad \frac{h(x)}{x-\gamma_2},\quad \ldots \quad \frac{h(x)}{x-\gamma_{mn}} \]
ganze Funktionen von \(x\), deren erste für \(x=\gamma_1\) den von 0 verschiedenen Wert \(h'(\gamma_1)\) annimmt (wenn \(h'(x)\) die Ableitung von \(h(x)\) bezeichnet), während die andern für \(x=\gamma_1\) verschwinden. Die Funktion \(h(x)\) ist symmetrisch in \(\alpha_1,\ldots \alpha_m\) und in \(\beta_1,\ldots \beta_n\), also Funktion in \(\mathfrak K\); daher ist auch \(h'(x)\) Funktion in \(\mathfrak K\). Endlich ist auch die Funktion
\[\varphi(x)=\frac{h(x)}{x-\gamma_1}\delta_1+\frac{h(x)}{x-\gamma_2}\delta_2+\cdots+\frac{h(x)}{x-\gamma_{mn}}\delta_{mn} \tag{4.}\]
symmetrisch in \(\alpha_1,\ldots \alpha_m\) und in \(\beta_1,\ldots \beta_n\), also Funktion in \(\mathfrak K\). Setzt man in (4.) \(x=\gamma_1=\gamma\), so erhält man
\[ \varphi(\gamma)=h'(\gamma)\cdot\delta, \qquad \delta=\frac{\varphi(\gamma)}{h'(\gamma)}, \]
woraus zu ersehen, daß \(\delta\) dem Körper \(\mathfrak K(\gamma)\) angehört. Da \(\gamma\) dem Körper \(\mathfrak K(\alpha,\beta)\) angehört, \(\delta\) ein beliebiges Element von \(\mathfrak K(\alpha,\beta)\) ist, so folgt
\[ \mathfrak K(\alpha,\beta)=\mathfrak K(\gamma). \]
Ferner hat die Gleichung \(h(x)=0\), welcher \(\gamma\) im Körper \(\mathfrak K\) genügt, lauter einfache Wurzeln; somit ist 4. bewiesen.

Ist \(\mathfrak K\) ein vollkommener Körper, so haben die in \(\mathfrak K\) irreduziblen Gleichungen, welche durch \(\alpha\) und \(\beta\) befriedigt werden, nur einfache Nullstellen; die von \(\alpha\) und \(\beta\) bei Satz 4. gemachten Voraussetzungen treffen also hier stets zu. Daraus folgt nach § 7, 6.:

\NFolio{10}{223}5. \emph{Jede endliche Erweiterung eines vollkommenen Körpers ist einfach.}

Um nun zu zeigen, daß weder der Satz der primitiven Elemente noch der Satz der Zwischenkörper uneingeschränkte Gültigkeit haben, beweisen wir gleich hier den folgenden Satz, den wir später bei den eingehenderen Untersuchungen über diesen Gegenstand brauchen werden:

6. \emph{Ist \(\mathfrak K\) ein Körper von der Charakteristik \(p\), \(\mathfrak L\) eine Erweiterung von \(\mathfrak K\), ist die \(p\)-te Potenz jedes Elementes von \(\mathfrak L\) in \(\mathfrak K\) enthalten, aber \([\mathfrak L:\mathfrak K]>p\) (sofern \(\mathfrak L\) in bezug auf \(\mathfrak K\) überhaupt endlich ist), so ist \(\mathfrak L\) keine einfache Erweiterung, und es liegen zwischen \(\mathfrak K\) und \(\mathfrak L\) unendlich viele Körper.}

Beweis: Die erste Behauptung leuchtet unmittelbar ein; denn der Grad eines primitiven Elementes müßte gleich \([\mathfrak L:\mathfrak K]>p\) sein, während doch aus der Voraussetzung folgt, daß jedes Element von \(\mathfrak L\) einer Gleichung vom Grade \(p\) in \(\mathfrak K\) genügt. --- Was die zweite Behauptung anlangt, so folgt aus der Voraussetzung zunächst, daß \(\mathfrak K\) ein unvollkommener Körper ist; denn sonst würden die Elemente von \(\mathfrak L\), die ja \(p\)-te Wurzeln aus Elementen von \(\mathfrak K\) sind, sämtlich zu \(\mathfrak K\) gehören, es wäre also \([\mathfrak L:\mathfrak K]=1\). Daraus folgt weiter, daß \(\mathfrak K\) unendlich viele Elemente enthält, weil alle Körper mit nur endlich vielen Elementen vollkommen sind (s. § 12, 2.). Es sei nun \(\alpha\) irgendein in \(\mathfrak L\), aber nicht in \(\mathfrak K\) enthaltenes Element. Dann ist \(\alpha\) Nullstelle der Funktion \(x^p-\alpha^p\) des Körpers \(\mathfrak K\), welche in diesem Körper irreduzibel ist. \(\mathfrak K(\alpha)\) ist ein Körper zwischen \(\mathfrak K\) und \(\mathfrak L\) und von \(\mathfrak L\) verschieden, weil \([\mathfrak K(\alpha):\mathfrak K]=p\) ist. Es sei \(\beta\) ein zu \(\mathfrak L\) aber nicht zu \(\mathfrak K(\alpha)\) gehöriges Element; dann ist auch \([\mathfrak K(\beta):\mathfrak K]=p\), und \(\mathfrak K(\alpha)\) und \(\mathfrak K(\beta)\) sind verschieden. Sind nun \(\mu_1,\mu_2,\ldots,\mu_k,\ldots\) unendlich viele voneinander und von 0 verschiedene Elemente aus \(\mathfrak K\), so gehören alle Elemente \(\omega_k=\alpha+\mu_k\beta\) dem Körper \(\mathfrak L\), aber keines dem Körper \(\mathfrak K\) an. Denn gehörte \(\omega_k\) zu \(\mathfrak K\), so gehörte \(\alpha=\omega_k-\mu_k\beta\) zu \(\mathfrak K(\beta)\), was nicht der Fall sein kann, weil \(\alpha\) und \(\beta\) in bezug auf \(\mathfrak K\) von gleichem Grade und \(\mathfrak K(\alpha)\) und \(\mathfrak K(\beta)\) verschieden sind. Die Körper \(\mathfrak K(\omega_k)\) liegen alle zwischen \(\mathfrak K\) und \(\mathfrak L\), sind in bezug auf \(\mathfrak K\) vom Grade \(p\) und sämtlich voneinander verschieden. Denn aus \(\mathfrak K(\omega_k)=\mathfrak K(\omega_l)\) würde folgen, daß
\[ \alpha=\frac{\mu_l\omega_k-\mu_k\omega_l}{\mu_l-\mu_k}\quad\text{und}\quad \beta=\frac{\omega_l-\omega_k}{\mu_l-\mu_k} \]
dem Körper \(\mathfrak K(\omega_k)=\mathfrak K(\omega_l)\) angehörten, also in bezug auf \(\mathfrak K\) primitive Elemente \NFolio{10}{224}dieses Körpers wären. Dann aber wäre \(\mathfrak K(\alpha)=\mathfrak K(\omega_k)=\mathfrak K(\beta)\), während doch \(\mathfrak K(\alpha)\) und \(\mathfrak K(\beta)\) bereits als verschieden nachgewiesen wurden. Es liegen also unendlich viele Körper \(\mathfrak K(\omega_k)\) zwischen \(\mathfrak K\) und \(\mathfrak L\). Damit ist 6. vollständig bewiesen.

Es läßt sich nun leicht nachweisen, daß die Voraussetzungen des Satzes 6. durch endliche Erweiterungen realisierbar sind. Zu diesem Zweck adjungieren wir einem beliebigen Körper \(\mathfrak M\) von der Charakteristik \(p\) zwei transzendente Elemente \(t,u\) und betrachten neben dem Körper \(\mathfrak L=\mathfrak M(t,u)\) noch die Körper \(\mathfrak K=\mathfrak M(t^p,u^p)\), \(\mathfrak K'=\mathfrak M(t,u^p)\). Dann kommt weder \(t\) in \(\mathfrak K\) noch \(u\) in \(\mathfrak K'\) vor, und es wird daher die Funktion \(x^p-t^p\) in \(\mathfrak K\), die Funktion \(x^p-u^p\) in \(\mathfrak K'\) irreduzibel, woraus
\[ [\mathfrak L:\mathfrak K]=[\mathfrak K':\mathfrak K]\cdot[\mathfrak L:\mathfrak K']=[t:\mathfrak K]\cdot[u:\mathfrak K']=p^2 \]
folgt. Ist andererseits \(v\) irgendein Element aus \(\mathfrak L=\mathfrak M(t,u)\) und stellen wir dasselbe in der Form \(v=\frac{v_1}{v_2}\) dar, wo \(v_1\) und \(v_2\) dem Integritätsbereich \(\mathfrak M[t,u]\) angehören, so stellen sich \(v_1\) und \(v_2\) als Summen von Gliedern von der Form \(ct^mu^n\) dar, wo \(c\) Element von \(\mathfrak M\) ist. Dann werden aber \(v_1^p,v_2^p\) Summen aus Gliedern von der Form \(c^pt^{mp}u^{np}\) (§ 10, (4'.)), gehören also dem Integritätsbereich \(\mathfrak M[t^p,u^p]\) an. Daher ist \(v^p=\frac{v_1^p}{v_2^p}\) Element des Körpers \(\mathfrak K=\mathfrak M(t^p,u^p)\) und somit die Erweiterung \(\mathfrak L\) des Körpers \(\mathfrak K\), obgleich endlich, doch nicht einfach, und es liegen unendlich viele Körper zwischen \(\mathfrak K\) und \(\mathfrak L\).

\section*{§ 12. Unvollkommene Körper: Kleinster enthaltender und größter enthaltener vollkommener Körper. --- Wurzelkörper.}

Ist \(\mathfrak K\) ein Körper von der Charakteristik \(p\) und sind \(a\) und \(b\) Elemente von \(\mathfrak K\), so gelten die Gleichungen
\[\left\{\begin{array}{ll} a^p+b^p=(a+b)^p, & a^p-b^p=(a-b)^p,\\[0.3em] a^p\cdot b^p=(a\cdot b)^p, & a^p:b^p=(a:b)^p. \end{array}\right. \tag{1.}\]
Aus diesen Gleichungen lesen wir folgendes Resultat ab:

\NFolio{10}{225}1. \emph{Die \(p\)-ten Potenzen aller Elemente eines Körpers \(\mathfrak K\) von der Charakteristik \(p\) bilden einen Körper \(\mathfrak K^p\). Ist der Körper \(\mathfrak K\) vollkommen, so ist \(\mathfrak K^p\) mit \(\mathfrak K\) identisch, sonst nur ein Teil von \(\mathfrak K\) (§ 11, 2.). Man erhält eine isomorphe Beziehung zwischen \(\mathfrak K\) und \(\mathfrak K^p\), indem man jedem Element von \(\mathfrak K\) seine \(p\)-te Potenz zuordnet.}

Da die isomorphe Beziehung zwischen \(\mathfrak K\) und \(\mathfrak K^p\) eine ein-eindeutige ist, so muß, wenn \(\mathfrak K\) nur endlich viele Elemente besitzt, \(\mathfrak K^p=\mathfrak K\) sein. Also:

2. \emph{Jeder Körper, der nur endlich viele Elemente besitzt, ist vollkommen.}

Wir bilden, von einem Körper \(\mathfrak K\) mit der Charakteristik \(p\) ausgehend, die unendliche Körperfolge
\[ \mathfrak K=\mathfrak K^{p^0},\ \mathfrak K^p,\ \mathfrak K^{p^2},\ldots \mathfrak K^{p^f},\ldots, \]
in welcher allgemein \(\mathfrak K^{p^f}\) den Körper bezeichnet, welcher aus den \(p\)-ten Potenzen der Elemente von \(\mathfrak K^{p^{f-1}}\), also den \(p^f\)-ten Potenzen der Elemente von \(\mathfrak K\) besteht. Alle diese Körper sind isomorph, daher entweder alle vollkommen oder alle unvollkommen; im ersten Fall ist \(\mathfrak K=\mathfrak K^p=\mathfrak K^{p^2}=\cdots\), im zweiten, hier allein interessierenden, ist jeder folgende Körper nur ein Teil des vorhergehenden. Wir können diese Folge auch nach der entgegengesetzten Richtung fortsetzen. Dann haben wir zunächst den Körper \(\mathfrak K\) zu einem solchen Körper \(\mathfrak K^{p^{-1}}\) zu erweitern, daß \(\mathfrak K\) aus den \(p\)-ten Potenzen aller Elemente von \(\mathfrak K^{p^{-1}}\) besteht. Hierzu bemerken wir zunächst, daß jedes Element von \(\mathfrak K\) in der Form \(\sqrt[p]{a}\) geschrieben werden kann, wo \(a\) Element von \(\mathfrak K^p\) ist. Sind nun \(\sqrt[p]{a}\) und \(\sqrt[p]{b}\) irgend zwei Elemente von \(\mathfrak K\), so gilt, wie aus (1.) sofort zu ersehen:
\[ \begin{array}{ll} 1) & \sqrt[p]{a}\text{ ist dann und nur dann gleich }\sqrt[p]{b},\text{ wenn }a=b\text{ ist},\\[0.4em] 2) & \sqrt[p]{a}+\sqrt[p]{b}=\sqrt[p]{a+b},\\[0.4em] 3) & \sqrt[p]{a}\cdot\sqrt[p]{b}=\sqrt[p]{a\cdot b}. \end{array} \]
Wir bilden jetzt ein System \(\mathfrak K^{p^{-1}}\), indem wir zu \(\mathfrak K\) noch alle Symbole von der Form \(\sqrt[p]{a}\) hinzunehmen, in denen \(a\) ein zu \(\mathfrak K\), nicht aber zu \(\mathfrak K^p\) gehöriges Element bezeichnet, ohne jedoch zunächst einem solchen Symbol die Bedeutung \NFolio{10}{226}einer \(p\)-ten Wurzel aus \(a\) beizulegen. Wir setzen ferner fest, daß auch, wenn die Elemente \(a,b\) von \(\mathfrak K\) nicht zu \(\mathfrak K^p\) gehören, oder wenn eines dieser Elemente nicht zu \(\mathfrak K^p\) gehört, für Gleichheit, Summe, Produkt die unter 1), 2), 3) gemachten Angaben gelten sollen. Dadurch haben wir \(\mathfrak K^{p^{-1}}\) zu einem System mit doppelter Komposition gemacht. Aus 1), 2), 3) folgt aber weiter, daß wir eine isomorphe Beziehung zwischen \(\mathfrak K\) und \(\mathfrak K^{p^{-1}}\) erhalten, wenn wir jedem Element \(a\) von \(\mathfrak K\) das Element \(\sqrt[p]{a}\) von \(\mathfrak K^{p^{-1}}\) zuordnen; mithin ist \(\mathfrak K^{p^{-1}}\) wie \(\mathfrak K\) ein Körper. Wenden wir jetzt die in jedem Körper geltenden Rechnungsregeln an, so erhalten wir unter Bezugnahme auf 3):
\[ (\sqrt[p]{a})^p=\sqrt[p]{a^p}. \]
Da nun aber das Element \(a^p\) zu \(\mathfrak K^p\) gehört, so hat \(\sqrt[p]{a^p}\) bereits die Bedeutung einer \(p\)-ten Wurzel aus \(a^p\), und es ist also \(\sqrt[p]{a^p}=a\), daher
\[ (\sqrt[p]{a})^p=a, \]
womit die Bedeutung von \(\sqrt[p]{a}\) als einer \(p\)-ten Wurzel aus \(a\) allgemein nachgewiesen ist und zugleich, daß \(\mathfrak K\) aus den \(p\)-ten Potenzen der Elemente von \(\mathfrak K^{p^{-1}}\) besteht. Wenden wir den Schritt, der uns von \(\mathfrak K\) zu \(\mathfrak K^{p^{-1}}\) führte, wiederholt an, so erhalten wir eine Körperfolge \(\mathfrak K^{p^{-1}},\mathfrak K^{p^{-2}},\ldots\), und es ist somit \(\mathfrak K^{p^n}\) für jedes ganzzahlige \(n\) definiert.

3. \emph{Die sämtlichen Elemente, welche in den zu einem Körper \(\mathfrak K\) von der Charakteristik \(p\) gehörigen Körpern \(\mathfrak K^{p^n}\) auftreten, bilden einen Körper \(\mathfrak C\), ebenso haben die Körper \(\mathfrak K^{p^n}\) als Durchschnitt einen Körper \(\mathfrak D\). Beide Körper \(\mathfrak C\) und \(\mathfrak D\) sind vollkommen, und zwar stellt \(\mathfrak D\) den größten in \(\mathfrak K\) enthaltenen vollkommenen Körper dar, während sich \(\mathfrak C\) als ein kleinster vollkommener Erweiterungskörper von \(\mathfrak K\) erweist.}

Da nämlich von je zweien der Körper \(\mathfrak K^{p^n}\) (\(n\lesseqqgtr 0\)) stets einer in dem andern enthalten ist, so ergibt die Gesamtheit aller in diesen Körpern auftretenden Elemente einen Körper (§ 2, 2.). Ist \(a\) ein Element dieses Körpers \(\mathfrak C\) und kommt \(a\) etwa in \(\mathfrak K^{p^n}\) vor, so gibt es in \(\mathfrak K^{p^{n-1}}\) und mithin in \(\mathfrak C\) eine \(p\)-te Wurzel aus \(a\). Der Körper \(\mathfrak C\) ist also vollkommen. Wenn wir ihn als \emph{kleinsten} vollkommenen Erweiterungskörper von \(\mathfrak K\) bezeichnen, \NFolio{10}{227}so soll dies heißen, daß kein von \(\mathfrak C\) verschiedener Körper zwischen \(\mathfrak K\) und \(\mathfrak C\) vollkommen ist. Ist nämlich \(\mathfrak C'\) ein Körper zwischen \(\mathfrak K\) und \(\mathfrak C\), \(a\) ein nicht in \(\mathfrak C'\) enthaltenes Element von \(\mathfrak C\), \(n\) die kleinste natürliche Zahl derart, daß \(a\) in \(\mathfrak K^{p^{-n}}\) vorkommt, so ist \(a^{p^n}\) Element von \(\mathfrak K\), also auch von \(\mathfrak C'\). Ist nun \(a^{p^m}\) unter den Elementen \(a^p,a^{p^2},a^{p^3},\ldots\) das erste in \(\mathfrak C'\) enthaltene, so besitzt \(a^{p^m}\) in \(\mathfrak C'\) keine \(p\)-te Wurzel, der Körper \(\mathfrak C'\) ist also unvollkommen. --- Ist ferner \(a\) ein Element des Durchschnittskörpers \(\mathfrak D\), \(n\) eine beliebige ganze Zahl, so kommt \(a\) in \(\mathfrak K^{p^{n+1}}\), daher \(\sqrt[p]{a}\) in \(\mathfrak K^{p^n}\), d. h. in jedem Körper der Folge \(\mathfrak K^{p^n}\) und mithin in \(\mathfrak D\) vor. Der Körper \(\mathfrak D\) ist also vollkommen. Ist endlich \(\mathfrak D'\) irgendein vollkommener in \(\mathfrak K\) enthaltener Körper, \(a\) ein beliebiges Element von \(\mathfrak D'\), \(n\) eine beliebig große natürliche Zahl, so besitzt \(a\) in \(\mathfrak D'\) eine \(p^n\)-te Wurzel \(b\). Dann gehört \(b\) zu \(\mathfrak K\), und mithin \(a=b^{p^n}\) zu \(\mathfrak K^{p^n}\) d. h. zu allen Körpern unserer Folge, also zu \(\mathfrak D\). \(\mathfrak D'\) ist also in \(\mathfrak D\) enthalten und \(\mathfrak D\) der größte in \(\mathfrak K\) enthaltene vollkommene Körper.

Es sei \(\mathfrak K\) ein beliebiger Körper von der Charakteristik \(p\), \(a\) ein Element von \(\mathfrak K\). Dasselbe bestimmt eine Folge von Elementen
\[ a,\ a^p,\ a^{p^2},\ldots, \]
in der jedes Element \(p\)-te Wurzel des folgenden ist. Diese Folge können wir, wenn in \(\mathfrak K\) eine \(p\)-te Wurzel aus \(a\) existiert, ohne Erweiterung des Körpers nach der entgegengesetzten Richtung fortsetzen. Entweder existiert für jede noch so große natürliche Zahl \(n\) eine \(p^n\)-te Wurzel aus \(a\), die wir mit \(a^{p^{-n}}\) bezeichnen, oder es gibt eine größte Zahl \(n\) derart, daß \(a^{p^{-n}}\) noch existiert, aber keine \(p\)-te Wurzel mehr besitzt. Im ersten Fall erhalten wir eine nach zwei Richtungen hin sich ins Unendliche erstreckende Elementenfolge, im zweiten hat dieselbe ein Anfangselement. Die vollkommenen Körper sind dadurch charakterisiert, daß sie nur Folgen der ersten Art besitzen. Die Elemente einer Folge \(a^{p^n}\) sind entweder alle voneinander verschieden, oder sie wiederholen sich periodisch, in welchem Falle die Folge natürlich von der ersten Art ist. Es gilt hier der einfache Satz:

4. \emph{Die durch ein Element \(a\) eines Körpers \(\mathfrak K\) von der Charakteristik \(p\) bestimmte Elementenfolge \(a^{p^n}\) ist dann und nur dann periodisch, wenn das \NFolio{10}{228}Element \(a\) absolut algebraisch ist. Die Anzahl der Elemente der Periode ist gleich dem absoluten Grade} (= Grad in bezug auf den Primkörper) \emph{von \(a\), und die Elemente der Periode sind die sämtlichen Wurzeln einer und derselben irreduziblen Gleichung im Primkörper \(\mathfrak P_p\).}

Ist nämlich die zu \(a\) gehörige Elementenfolge periodisch und besteht sie aus \(n\) verschiedenen Elementen, so ist jedes Element seiner \(p^n\)-ten Potenz gleich, also Lösung der Gleichung \(x^{p^n}-x=0\), deren Koeffizienten dem in \(\mathfrak K\) enthaltenen Primkörper \(\mathfrak P_p\) angehören, mithin absolut algebraisch. Ist umgekehrt \(a\) ein absolut algebraisches Element von \(\mathfrak K\) und
\[\varphi(x)=x^m+a_1x^{m-1}+\cdots+a_m=0 \tag{2.}\]
die irreduzible Gleichung des Primkörpers, welche durch \(a\) befriedigt wird, so ist
\[ a^m+a_1a^{m-1}+\cdots+a_m=0. \]
Erhebt man diese Gleichung zur \(p\)-ten Potenz, und bedenkt man, daß jedes Element des Primkörpers seiner \(p\)-ten Potenz gleich ist, so erhält man
\[ a^{pm}+a_1a^{p(m-1)}+\cdots+a_m=0, \]
d. h. die Gleichung (2.) wird auch durch \(a^p\) befriedigt. In gleicher Weise erkennt man, daß die Elemente \(a^{p^2},a^{p^3},\ldots\) Lösungen der Gleichung (2.) sein müssen, daß es also höchstens \(m\) verschiedene unter ihnen gibt. Nehmen wir an, daß es \(n\) verschiedene gibt, also \(a,a^p,a^{p^2},\ldots a^{p^{n-1}}\) verschieden sind, während \(a^{p^n}=a\) wird, so ist \(\varphi(x)\) durch
\[(x-a)(x-a^p)\cdots(x-a^{p^{n-1}})=x^n+b_1x^{n-1}+\cdots+b_n=\psi(x) \tag{3.}\]
teilbar. Erhebt man zur \(p\)-ten Potenz und ersetzt man darauf \(x^p\) durch \(x\) (was statthaft, weil \(x^p\) in bezug auf \(\mathfrak K\) transzendent ist), so erleiden die Faktoren der linken Seite von (3.) nur eine zyklische Permutation. Man erhält daher
\[ \psi(x)=x^n+b_1^px^{n-1}+\cdots+b_n^p \]
und somit \(b_1^p=b_1,\ldots b_n^p=b_n\). Nun wird aber die Gleichung \(x^p=x\) durch die \(p\) Elemente des Primkörpers befriedigt, und da sie nicht mehr als \NFolio{10}{229}\(p\) Lösungen haben kann, so folgt, daß die Koeffizienten von \(\psi(x)\) dem Primkörper angehören. Da aber \(\varphi(x)\) durch \(\psi(x)\) teilbar und im Primkörper irreduzibel ist, so muß \(\varphi(x)=\psi(x)\) sein. Damit ist Satz 4. vollständig bewiesen.

Ist der Körper \(\mathfrak K\) absolut algebraisch, so gehört jedes Element von \(\mathfrak K\) einer periodischen Folge an, besitzt also eine \(p\)-te Wurzel. Wir erhalten so den folgenden Satz, von welchem 2. ein spezieller Fall ist:

5. \emph{Jeder absolut algebraische Körper ist vollkommen.}

\emph{\Example{87}Wurzelelemente und Wurzelkörper.} --- Ist \(\mathfrak K\) ein Körper von der Charakteristik \(p\), \(\mathfrak L\) eine Erweiterung von \(\mathfrak K\), so soll ein Element \(a\) von \(\mathfrak L\) \emph{Wurzelelement in bezug auf \(\mathfrak K\)} heißen, wenn für hinlänglich großes \(n\) \(a^{p^n}\) zu \(\mathfrak K\) gehört. Alsdann bezeichnen wir die kleinste Zahl \(n\geq0\), für welche \(a^{p^n}\) Element von \(\mathfrak K\) wird, als den \emph{Exponenten von \(a\) in bezug auf \(\mathfrak K\)}. Ist derselbe gleich \(f\), so ist, wie leicht zu sehen (s. S. 219), \(x^{p^f}-a^{p^f}=0\) die irreduzible Gleichung in \(\mathfrak K\), welche durch \(a\) befriedigt wird. Den Körper \(\mathfrak L\) nennen wir \emph{Wurzelkörper in bezug auf \(\mathfrak K\)}, wenn alle seine Elemente Wurzelelemente sind. Zu den Wurzelelementen gehören alle Elemente von \(\mathfrak K\) selbst, sie sind durch den Exponenten 0 charakterisiert. Sind \(a\) und \(b\) Wurzelelemente und übertreffen ihre Exponenten die natürliche Zahl \(f\) nicht, so sind \(a^{p^f},b^{p^f}\) Elemente von \(\mathfrak K\), und dasselbe gilt daher für \((a\pm b)^{p^f}=a^{p^f}\pm b^{p^f}\) wie für \((a\cdot b)^{p^f}\) und \(\left(\frac{a}{b}\right)^{p^f}\). Die Elemente \(a\pm b,a\cdot b,\frac{a}{b}\) sind daher auch Wurzelelemente, und ihre Exponenten sind \(\leq f\). Daher bilden diejenigen in \(\mathfrak L\) enthaltenen Wurzelelemente, deren Exponent die Zahl \(f\) nicht überschreitet, einen Körper zwischen \(\mathfrak K\) und \(\mathfrak L\), und dasselbe gilt, wie hieraus sofort folgt, für die Gesamtheit aller in \(\mathfrak L\) enthaltenen Wurzelelemente. Weiter ergibt sich, daß eine Erweiterung \(\mathfrak L\), die durch Adjunktion eines (endlichen oder unendlichen) Systems \(\mathfrak S\) von Wurzelelementen entsteht, einen Wurzelkörper darstellt. Denn der von den Wurzelelementen gebildete Körper ist, da er \(\mathfrak K\) und das System \(\mathfrak S\) enthält, mit dem Körper \(\mathfrak K(\mathfrak S)=\mathfrak L\) identisch. --- Aus den gegebenen Definitionen folgt ferner sofort, daß wenn der Körper \(\mathfrak L\) zwischen \(\mathfrak K\) und \(\mathfrak M\) liegt und \(\mathfrak L\) in bezug auf \(\mathfrak K\), \(\mathfrak M\) in bezug auf \(\mathfrak L\) Wurzelkörper ist, \(\mathfrak M\) auch in bezug auf \(\mathfrak K\) einen Wurzelkörper darstellt. --- Nehmen wir jetzt an, es sei der Erweiterungskörper \(\mathfrak L\) selbst oder allgemeiner irgendein Körper \(\mathfrak T\) zwischen \(\mathfrak K\) und \(\mathfrak L\) vollkommen, und bezeichnen wir \NFolio{10}{230}mit \(\mathfrak C\) den Körper aller in \(\mathfrak L\) enthaltenen Wurzelelemente (in bezug auf \(\mathfrak K\)). Ist dann \(a\) ein Element von \(\mathfrak C\), \(f\) sein Exponent, so gehört \(a^{p^f}\) zu \(\mathfrak K\), also auch zu \(\mathfrak T\). Es muß aber schon \(a\) selbst zu \(\mathfrak T\) gehören; denn bezeichneten wir andernfalls mit \(n\) die kleinste Zahl, für welche \(a^{p^n}\) zu \(\mathfrak T\) gehört, so würde \(a^{p^n}\) innerhalb \(\mathfrak T\) keine \(p\)-te Wurzel haben, während doch \(\mathfrak T\) ein vollkommener Körper sein sollte. Es gehört also \(a\) zu \(\mathfrak T\), und somit ist der Körper \(\mathfrak C\) in \(\mathfrak T\) enthalten. Andererseits ist \(\mathfrak C\) selbst ein vollkommener Körper. Denn wenn \(a\) wieder ein Element von \(\mathfrak C\) und \(f\) seinen Exponenten bezeichnet, so besitzt \(a\) als Element von \(\mathfrak T\) innerhalb dieses vollkommenen Körpers eine \(p\)-te Wurzel \(\sqrt[p]{a}=b\), und es wird \(b^{p^{f+1}}=a^{p^f}\) Element von \(\mathfrak K\). Das Element \(\sqrt[p]{a}\) ist also Wurzelelement, gehört mithin zu \(\mathfrak C\). Somit enthält jeder Erweiterungskörper \(\mathfrak L\) von \(\mathfrak K\), wenn er vollkommen ist, einen \emph{kleinsten} derartigen Körper, und dieser wird von allen in \(\mathfrak L\) enthaltenen Wurzelelementen gebildet. --- Es sei nun \(\mathfrak C\) ein kleinster vollkommener Erweiterungskörper von \(\mathfrak K\) (also ein Wurzelkörper), und es bezeichne \(\mathfrak K_f\) (\(f\geq0\)) den Körper derjenigen Elemente von \(\mathfrak C\), deren Exponent \(\leq f\) ist. Dann ist \(\mathfrak K_0=\mathfrak K\). Ist \(a\) Element von \(\mathfrak K_f\), so kann der Exponent von \(\sqrt[p]{a}\) nicht \(>f+1\) sein, d. h. \(\sqrt[p]{a}\) gehört zu \(\mathfrak K_{f+1}\); gehört \(\sqrt[p]{a}\) zu \(\mathfrak K_{f+1}\), so kann man umgekehrt schließen, daß \(a\) Element von \(\mathfrak K_f\) ist. Es wird also \(\mathfrak K_{f+1}^p=\mathfrak K_f\). Bezeichnet \(\overline{\mathfrak K}\) einen Körper von demselben Typus wie \(\mathfrak K\), \(\pi_0\) eine isomorphe Beziehung zwischen \(\mathfrak K\) und \(\overline{\mathfrak K}\), \(\overline{\mathfrak C}\) einen kleinsten vollkommenen Erweiterungskörper von \(\overline{\mathfrak K}\), \(\overline{\mathfrak K}_f\) den Körper derjenigen Elemente von \(\overline{\mathfrak C}\), deren Exponent in bezug auf \(\overline{\mathfrak K}\) \(\leq f\) ist, so haben wir einerseits zwischen \(\mathfrak K_1\) und \(\mathfrak K=\mathfrak K_0\), andererseits zwischen \(\overline{\mathfrak K}_1\) und \(\overline{\mathfrak K}_0\) eine isomorphe Beziehung, wenn wir jedem Element von \(\mathfrak K_1\) bzw. \(\overline{\mathfrak K}_1\) seine \(p\)-te Potenz zuordnen. Aus diesen beiden Isomorphismen ergibt sich in Verbindung mit \(\pi_0\) eine isomorphe Beziehung \(\pi_1\) zwischen \(\mathfrak K_1\) und \(\overline{\mathfrak K}_1\), welche \(\pi_0\) umfaßt. In gleicher Weise gelangen wir zu einer \(\pi_1\) umfassenden Beziehung \(\pi_2\) zwischen \(\mathfrak K_2\) und \(\overline{\mathfrak K}_2\) u. s. f. Durch die Gesamtheit dieser Isomorphismen \(\pi_0,\pi_1,\pi_2,\ldots\) wird ein Isomorphismus zwischen \(\mathfrak C\) und \(\overline{\mathfrak C}\) hergestellt. Hier können wir wieder \(\mathfrak K\) mit \(\overline{\mathfrak K}\) zusammenfallen lassen und voraussetzen, daß durch \(\pi_0\) jedes Element von \(\mathfrak K\) auf sich selbst bezogen wird. Dann ergibt sich:

\NFolio{10}{231}6. \emph{Jeder unvollkommene Körper läßt sich im wesentlichen nur auf eine Weise zu einem möglichst kleinen vollkommenen Körper erweitern; und es wird so jedem unvollkommenen Typus ein bestimmter vollkommener zugeordnet.}

\section*{§ 13. Unvollkommene Körper: Algebraische Erweiterungen erster Art.}

Es sei \(\mathfrak K\) ein beliebiger Körper. Eine irreduzible Funktion in \(\mathfrak K\) heiße \emph{\Example{85}von der ersten Art}, wenn sie nur einfache Nullstellen besitzt. Ein in bezug auf \(\mathfrak K\) algebraisches Element \(\gamma\) heiße von der ersten Art, wenn die in \(\mathfrak K\) irreduzible Funktion, welche die Nullstelle \(\gamma\) hat, von der ersten Art ist. Eine algebraische Erweiterung heiße von der ersten Art, wenn alle Elemente des Erweiterungskörpers von der ersten Art sind.

Bei vollkommenen Körpern, insbesondere also allen Körpern von der Charakteristik \(0\), gibt es nur Funktionen, algebraische Elemente und algebraische Erweiterungen erster Art.

Es habe der Körper \(\mathfrak K\) die Charakteristik \(p\), und es sei \(g(x)\) eine irreduzible Funktion in \(\mathfrak K\). Wir können dann eine ganze nicht negative Zahl \(f\) so bestimmen, daß \(g(x)\) ganze rationale Funktion von \(x^{p^{f}}\), aber nicht mehr von \(x^{p^{f+1}}\) ist. \(g(x)\) hat dann die Form
\[ g(x)=x^{np^{f}}+a_{1}x^{(n-1)p^{f}}+\cdots +a_{n}, \]
und es kommt wenigstens ein Glied, dessen Exponent nicht durch \(p^{f+1}\) teilbar ist, wirklich vor. Wir bezeichnen die Zahl \(n\) als den \emph{reduzierten Grad}, \(f\) (in Verallgemeinerung einer im vorigen Paragraphen eingeführten Bezeichnung) als den \emph{Exponenten} der irreduziblen Funktion \(g(x)\) und übertragen diese Bezeichnung auch auf die Nullstellen der Funktion.\footnote{Die Bezeichnung „reduzierter Grad“ rechtfertigt sich dadurch, daß, wie mittels der folgenden Sätze leicht gezeigt werden kann, der reduzierte Grad eines Elementes in bezug auf \(\mathfrak K\) gleich dem Grade ist, welchen das Element in bezug auf den kleinsten \(\mathfrak K\) enthaltenden vollkommenen Körper hat.}

Zwei spezielle Fälle sind besonders bemerkenswert. Hat nämlich erstens der reduzierte Grad seinen kleinsten Wert \(1\), so nimmt \(g(x)\) die Form \(x^{p^{f}}-\alpha\) an und hat lauter gleiche Nullstellen; die algebraischen Elemente \NFolio{10}{232}vom reduzierten Grade \(1\) sind also die im vorigen Paragraphen betrachteten Wurzelelemente. Hat zweitens der Exponent \(f\) seinen kleinsten Wert \(0\), so ist \(g(x)\) nicht mehr ganze rationale Funktion von \(x^{p}\), die Ableitung \(g'(x)\) verschwindet nicht, kann also mit \(g(x)\) keinen gemeinsamen Faktor haben, somit hat die Funktion \(g(x)\) lauter einfache Nullstellen, sie ist von erster Art. Dagegen ist im Falle \(f>0\) \(g(x)\) die \(p\)-te Potenz einer andern ganzen Funktion, hat also nur mehrfache Nullstellen. Mit dem Falle \(f=0\) werden wir uns in diesem Paragraphen vorzugsweise beschäftigen.

Wir beweisen nun eine Reihe von Sätzen, die sich auf einen Körper \(\mathfrak K\) von der Charakteristik \(p\) beziehen; ein Teil dieser Sätze ist nur dann von Bedeutung, wenn \(\mathfrak K\) unvollkommen ist.

1. \emph{Ist \(\gamma\) in bezug auf \(\mathfrak K\) algebraisches Element vom Exponenten \(f\), \(f>0\), so ist \(\gamma^{p}\) in bezug auf \(\mathfrak K\) vom Exponenten \(f-1\), und es ist \([\mathfrak K(\gamma):\mathfrak K(\gamma^{p})]=p\).}

Denn wenn \(\gamma\) Nullstelle der irreduziblen Funktion
\[ g(x)=x^{np^{f}}+a_{1}x^{(n-1)p^{f}}+\cdots +a_{n} \tag{1.} \]
ist, so ist \(\gamma^{p}\) Nullstelle von
\[ h(x)=x^{np^{f-1}}+a_{1}x^{(n-1)p^{f-1}}+\cdots +a_{n}. \]
\(h(x)\) ist in \(\mathfrak K\) irreduzibel, weil aus \(h(x)=\varphi(x)\cdot\psi(x)\) folgen würde
\[ g(x)=h(x^{p})=\varphi(x^{p})\cdot\psi(x^{p}), \]
während doch \(g(x)\) irreduzibel ist. Somit ist \(f-1\) der Exponent von \(\gamma^{p}\), und da \([\gamma:\mathfrak K]=n\cdot p^{f}\), \([\gamma^{p}:\mathfrak K]=np^{f-1}\) ist, so folgt \([\mathfrak K(\gamma):\mathfrak K(\gamma^{p})]=p\).

2. \emph{Ist}
\[ \varphi(x)=x^{n}+a_{1}x^{n-1}+\cdots +a_{n} \tag{2.} \]
\emph{eine irreduzible Funktion erster Art in \(\mathfrak K\), so ist auch}
\[ \psi(x)=x^{n}+a_{1}^{p}x^{n-1}+\cdots +a_{n}^{p} \tag{3.} \]
\emph{(allgemeiner \(x^{n}+a_{1}^{p^{f}}x^{n-1}+\cdots +a_{n}^{p^{f}}\)) irreduzibel und von erster Art.}

Beweis: Bezeichnet \(h(x)\) einen zu \(\mathfrak K\) gehörigen Faktor von \(\psi(x)\), dessen Grad größer als \(0\) ist, so ist \(h(x^{p})\) Faktor von \(\psi(x^{p})=(\varphi(x))^{p}\), also, weil \(\varphi(x)\) irreduzibel ist, eine Potenz von \(\varphi(x)\). Wir erhalten so:
\NFolio{10}{233}\[ h(x^{p})=(\varphi(x))^{r}\qquad(0<r\le p). \tag{4.} \]
Nun hat aber der Voraussetzung gemäß \(\varphi(x)\) nur einfache, \((\varphi(x))^{r}\) also nur \(r\)-fache Nullstellen; und da \(h(x^{p})\) die \(p\)-te Potenz einer ganzen Funktion (eines Erweiterungskörpers) ist, also jede Nullstelle wenigstens \(p\)-fach hat, so folgt aus (4.), daß \(r=p\),
\[ h(x^{p})=(\varphi(x))^{p}=\psi(x^{p}), \]
somit
\[ h(x)=\psi(x) \]
ist. \(\psi(x)\) ist also irreduzibel. Da \(\varphi(x)\) wenigstens \emph{eine} Potenz von \(x\), deren Exponent durch \(p\) nicht teilbar ist, wirklich enthält, so folgt aus (2.), (3.) dasselbe für \(\psi(x)\). \(\psi(x)\) ist also von der ersten Art.

3. \emph{Ist}
\[ \varphi(x)=x^{n}+a_{1}x^{n-1}+\cdots +a_{n} \tag{2.} \]
\emph{eine irreduzible Funktion erster Art in \(\mathfrak K\), \(\mathfrak L\) ein Erweiterungskörper von \(\mathfrak K\), welcher die \(p\)-ten Wurzeln aus den Koeffizienten von \(\varphi(x)\) und eine Nullstelle \(\gamma\) von \(\varphi(x)\) enthält, so enthält \(\mathfrak L\) auch die \(p\)-te Wurzel aus \(\gamma\).}

Beweis: \(\mathfrak L\) enthält der Voraussetzung nach die beiden Funktionen
\[ \chi(x)=x^{n}+\sqrt[p]{a_{1}}x^{n-1}+\cdots +\sqrt[p]{a_{n}},\quad x^{p}-\gamma=(x-\sqrt[p]{\gamma})^{p}, \]
also auch ihren größten gemeinsamen Teiler \(t(x)\). Da \(\gamma\) Nullstelle von \(\varphi(x)\) ist, so ist \(\sqrt[p]{\gamma}\) Nullstelle von \(\varphi(x^{p})=(\chi(x))^{p}\), also Nullstelle von \(\chi(x)\), und zwar einfache Nullstelle, weil die Nullstellen von \(\chi(x)\) die \(p\)-ten Wurzeln der Nullstellen von \(\varphi(x)\), also wie diese voneinander verschieden sind. Da \(\sqrt[p]{\gamma}\) die einzige Nullstelle von \(x^{p}-\gamma\) ist, so folgt \(t(x)=x-\sqrt[p]{\gamma}\), und somit ist \(\sqrt[p]{\gamma}\) Element von \(\mathfrak L\).

4. \emph{Jede algebraische Erweiterung eines vollkommenen Körpers ist ein vollkommener Körper.}

Beweis: Es sei \(\mathfrak K\) ein vollkommener Körper von der Charakteristik \(p\) --- denn für die Charakteristik \(0\) versteht sich der Satz von selbst ---, \(\mathfrak L\) eine algebraische Erweiterung von \(\mathfrak K\), \(\gamma\) ein Element aus \(\mathfrak L\), \(\varphi(x)\) die irreduzible Funktion aus \(\mathfrak K\) mit der Nullstelle \(\gamma\). Da \(\mathfrak K\) vollkommen ist, \NFolio{10}{234}ist \(\varphi(x)\) von der ersten Art, und aus demselben Grunde enthält \(\mathfrak K(\gamma)\), wie schon \(\mathfrak K\), die \(p\)-ten Wurzeln aus den Koeffizienten von \(\varphi(x)\), außerdem aber auch \(\gamma\), mithin nach 3. auch \(\sqrt[p]{\gamma}\). Da \(\mathfrak K(\gamma)\) Teilkörper von \(\mathfrak L\) ist, so ist also die \(p\)-te Wurzel jedes Elementes \(\gamma\) von \(\mathfrak L\) in \(\mathfrak L\) enthalten, mithin \(\mathfrak L\) ein vollkommener Körper. --- Die Voraussetzung des Satzes 4. ist erfüllt, wenn \(\mathfrak K\) Primkörper, \(\mathfrak L\) also ein absolut algebraischer Körper ist, womit wieder der Satz § 12, 5. bewiesen ist.

5. \emph{Ist \(\gamma\) in bezug auf \(\mathfrak K\) algebraisch und von der ersten Art, so ist \(\mathfrak K(\gamma^{p})=\mathfrak K(\gamma)\).}

Denn wenn \(\gamma\) Nullstelle der irreduziblen Funktion \(\varphi(x)=x^{n}+a_{1}x^{n-1}+\cdots +a_{n}\) in \(\mathfrak K\) ist, so ist \(\gamma^{p}\) Nullstelle der Funktion \(\psi(x)=x^{n}+a_{1}^{p}x^{n-1}+\cdots +a_{n}^{p}\), welche nach 2. ebenfalls irreduzibel ist. Es ist also \(n=[\gamma:\mathfrak K]=[\gamma^{p}:\mathfrak K]\), woraus das Behauptete folgt. --- Daß umgekehrt aus \(\mathfrak K(\gamma^{p})=\mathfrak K(\gamma)\) geschlossen werden kann, daß \(\gamma\) von der ersten Art ist, besagt bereits Satz 1.

6. \emph{Ist das Element \(\gamma\) in bezug auf \(\mathfrak K\) algebraisch und von der ersten Art, so ist \(\mathfrak K(\gamma)\) eine algebraische Erweiterung erster Art.}

Beweis: Es sei \(\alpha\) ein beliebiges Element von \(\mathfrak K(\gamma)\); setzen wir dann
\[ \left\{\begin{array}{ll} [\mathfrak K(\alpha):\mathfrak K]=m_{1}, & [\mathfrak K(\gamma):\mathfrak K(\alpha)]=m_{2},\\[0.3em] [\mathfrak K(\alpha^{p}):\mathfrak K]=n_{1}, & [\mathfrak K(\gamma):\mathfrak K(\alpha^{p})]=n_{2}, \end{array}\right. \tag{5.} \]
so wird
\[ m_{1}\cdot m_{2}=n_{1}\cdot n_{2}=[\mathfrak K(\gamma):\mathfrak K], \tag{6.} \]
und weil \(\mathfrak K(\alpha^{p})\) Teilkörper von \(\mathfrak K(\alpha)\) ist,
\[ m_{1}\ge n_{1},\quad m_{2}\le n_{2}. \tag{7.} \]
Ist nun \(\chi(x)=x^{m_{2}}+b_{1}x^{m_{2}-1}+\cdots +b_{m_{2}}\) die irreduzible Funktion des Körpers \(\mathfrak K(\alpha)\), welche \(\gamma\) zur Nullstelle hat, so ist \(\gamma^{p}\) Nullstelle von \(x^{m_{2}}+b_{1}^{p}x^{m_{2}-1}+\cdots +b_{m_{2}}^{p}\), und die Koeffizienten dieser Funktion gehören, wie leicht zu sehen, dem Körper \(\mathfrak K(\alpha^{p})\) an. Mithin ist
\[ n_{2}=[\mathfrak K(\gamma):\mathfrak K(\alpha^{p})]=[\mathfrak K(\gamma^{p}):\mathfrak K(\alpha^{p})]\le m_{2}, \]
also wegen (7.), (6.) \(m_{2}=n_{2}\), \(m_{1}=n_{1}\). Die Elemente \(\alpha\) und \(\alpha^{p}\) sind also in bezug auf \(\mathfrak K\) von demselben Grade. Daher ist \(\mathfrak K(\alpha^{p})=\mathfrak K(\alpha)\), also \(\alpha\) ein Element erster Art, w. z. b. w.

\NFolio{10}{235}7. \emph{Jede endliche Erweiterung erster Art ist einfach.}

Denn wenn \(\mathfrak L\) eine endliche Erweiterung erster Art von \(\mathfrak K\) ist, so können wir \(\mathfrak L=\mathfrak K(\mathfrak S)\) setzen, wo \(\mathfrak S\) nur endlich viele Elemente enthält (§ 7, 6.), und da diese alle von der ersten Art sind, so ist \(\mathfrak L\) nach § 11, 4. in bezug auf \(\mathfrak K\) einfach.

8. \emph{Ein Körper \(\mathfrak K(\mathfrak S)\), welcher aus \(\mathfrak K\) durch Adjunktion eines Systems \(\mathfrak S\) von algebraischen Elementen erster Art hervorgeht, ist eine Erweiterung erster Art.}

Ist nämlich \(\mathfrak S\) ein endliches System, so folgt dies aus § 11, 4. und Satz 6. dieses Paragraphen; ist aber \(\mathfrak S\) unendlich, so folgt dasselbe unter Hinzunahme von § 2, 3.

9. \emph{Liegt der Körper \(\mathfrak L\) zwischen \(\mathfrak K\) und \(\mathfrak M\) und ist \(\mathfrak L\) in bezug auf \(\mathfrak K\), \(\mathfrak M\) in bezug auf \(\mathfrak L\) von der ersten Art, so ist \(\mathfrak M\) in bezug auf \(\mathfrak K\) von der ersten Art.}

Beweis: Es sei \(\delta\) ein beliebiges Element von \(\mathfrak M\). Nach § 7, 9. ist \(\delta\) in bezug auf \(\mathfrak K\) algebraisch. Um 9. zu beweisen, haben wir nur zu zeigen, daß \(\delta\) von der ersten Art, also vom Exponenten \(0\) in bezug auf \(\mathfrak K\) ist. Bezeichnen wir den in Rede stehenden Exponenten zunächst mit \(f\), so ist nach 1. \(\delta^{p^{f}}\) in bezug auf \(\mathfrak K\) vom Exponenten \(0\). In bezug auf \(\mathfrak L\) ist \(\delta\) der Voraussetzung nach erster Art, woraus nach 5. \(\mathfrak L(\delta)=\mathfrak L(\delta^{p})=\mathfrak L(\delta^{p^{2}})=\cdots\), also \(\mathfrak L(\delta)=\mathfrak L(\delta^{p^{f}})\) folgt. Den Körper \(\mathfrak L(\delta^{p^{f}})\) erhält man aus \(\mathfrak K\), indem man alle Elemente von \(\mathfrak L\) sowie \(\delta^{p^{f}}\) adjungiert. Da diese Elemente aber sämtlich in bezug auf \(\mathfrak K\) von erster Art sind, so gilt dasselbe nach Satz 8. für alle Elemente des Körpers \(\mathfrak L(\delta^{p^{f}})=\mathfrak L(\delta)\), also auch für \(\delta\), w. z. b. w.

Es sei \(\mathfrak K\) ein beliebiger Körper, \(\mathfrak L\) eine endliche Erweiterung erster Art von \(\mathfrak K\). Dann ist die Erweiterung einfach und irgendein primitives Element \(\alpha\) von \(\mathfrak L\) Nullstelle einer in \(\mathfrak K\) irreduziblen Funktion \(\varphi(x)\) von der ersten Art. Es kann sein, daß \(\varphi(x)\) schon in \(\mathfrak L\) vollständig zerfällt; dann setzen wir \(\mathfrak L=\mathfrak N\). Andernfalls bezeichnen wir mit \(\mathfrak N\) eine Erweiterung von \(\mathfrak L\), welche gerade hinreicht, um \(\varphi(x)\) vollständig zu zerlegen. Dann geht \(\mathfrak N\) aus \(\mathfrak L\), und da \(\mathfrak L=\mathfrak K(\alpha)\), auch aus \(\mathfrak K\) allein durch Adjunktion von Nullstellen der Funktion \(\varphi(x)\) hervor, ist also eine endliche Erweiterung erster Art von \(\mathfrak K\) und überdies in bezug auf \(\mathfrak K\) normal (§ 8, 6.). Ist daher \(j_{1}\) ein primitives Element von \(\mathfrak N\) (in bezug auf \(\mathfrak K\)), \(g(x)\) die irreduzible Funktion aus \(\mathfrak K\) mit der Nullstelle \(j_{1}\), so hat man in \(\mathfrak N\) eine Zerlegung
\NFolio{10}{236}\[ g(x)=(x-j_{1})\cdot(x-j_{2})\cdots (x-j_{n}). \]
Dabei sind die Elemente \(j_{1},j_{2},\ldots ,j_{n}\) voneinander verschieden, und es wird
\[ \mathfrak N=\mathfrak K(j_{1})=\mathfrak K(j_{2})=\cdots =\mathfrak K(j_{n});\quad[\mathfrak N:\mathfrak K]=n. \]
Da \(j_{1},j_{2},\ldots ,j_{n}\) Nullstellen derselben irreduziblen Funktion aus \(\mathfrak K\) sind, so erhält man eine isomorphe Beziehung \(\pi_{k}\) (\(k=1,\ldots ,n\)) von \(\mathfrak N\) in bezug auf sich selbst, bei welcher jedes Element von \(\mathfrak K\) ungeändert bleibt, wenn man in jedem Element von \(\mathfrak N\), das man sich in der Form
\[ c_{0}+c_{1}j_{1}+\cdots +c_{n-1}j_{1}^{n-1} \tag{8.} \]
mit Koeffizienten aus \(\mathfrak K\) geschrieben denkt, \(j_{1}\) durch \(j_{k}\) ersetzt (§ 6). Das System dieser \(n\) Isomorphismen (die \emph{Galoissche Gruppe}) sei mit \(\mathfrak G\) bezeichnet. Es sei nun \(\mathfrak M\) irgend ein Körper zwischen \(\mathfrak K\) und \(\mathfrak N\), \([\mathfrak M:\mathfrak K]=m\), \(\beta=\psi(j_{1})\) ein primitives Element von \(\mathfrak M\), in der Form (8.) dargestellt, \(h(x)\) die irreduzible Funktion aus \(\mathfrak K\) mit der Nullstelle \(\beta\). Da die Isomorphismen \(\pi_{k}\) das Element \(0\) ungeändert lassen und \(\beta=\psi(j_{1})\) in \(\psi(j_{k})\) überführen, so folgt aus \(0=h(\beta)=h(\psi(j_{1}))\), daß auch \(h(\psi(j_{k}))=0\) wird. Die Funktion
\[ f(x)=(x-\psi(j_{1}))\cdot(x-\psi(j_{2}))\cdots (x-\psi(j_{n})) \]
gehört zum Körper \(\mathfrak K\), da ihre Koeffizienten in den Nullstellen \(j_{k}\) von \(g(x)\) symmetrisch sind, und ihre Nullstellen sind nach dem vorangehenden sämtlich Nullstellen der irreduziblen Funktion \(h(x)\). Daher kann \(f(x)\) in \(\mathfrak K\) keinen irreduziblen Faktor außer \(h(x)\) haben, und es wird im Hinblick auf die Grade von \(f(x)\) und \(h(x)\)
\[ f(x)=h(x)^{\frac{n}{m}}. \]
Mithin sind unter den Elementen \(\psi(j_{k})\) genau \(\frac{n}{m}\) gleich \(\beta=\psi(j_{1})\), es gibt also unter den Isomorphismen \(\pi_{k}\) genau \(\frac{n}{m}\), welche das Element \(\beta\) und somit jedes Element von \(\mathfrak K(\beta)=\mathfrak M\) ungeändert lassen. Es sei \(\mathfrak H\) das System dieser \(\frac{n}{m}\) Isomorphismen. --- Ist \(\mathfrak M'\) ein zweiter Körper zwischen \(\mathfrak K\) und \(\mathfrak N\), so gehört zu \(\mathfrak M'\) ein System \(\mathfrak H'\), bestehend aus allen denjenigen Isomorphismen \NFolio{10}{237}\(\pi_{k}\), welche alle Elemente von \(\mathfrak M'\) ungeändert lassen. Nehmen wir an, es sei \(\mathfrak H'\) mit \(\mathfrak H\) identisch. Ist dann \(\delta\) ein Element von \(\mathfrak M'\), so lassen die zu \(\mathfrak H\) gehörigen Isomorphismen alle Elemente von \(\mathfrak M\) sowie \(\delta\), also auch alle Elemente des Körpers \(\mathfrak M(\delta)\) ungeändert. Wird
\[ [\mathfrak M(\delta):\mathfrak M]=\mu \]
gesetzt, so wird \([\mathfrak M(\delta):\mathfrak K]=m\cdot\mu\). Nach dem vorangehenden ist daher die Anzahl der Isomorphismen \(\pi_{k}\), welche alle Elemente von \(\mathfrak M(\delta)\) ungeändert lassen, gleich \(\frac{n}{m\cdot\mu}\), und da zu ihnen alle \(\frac{n}{m}\) Isomorphismen aus \(\mathfrak H\) gehören, so muß \(\mu=1\), \(\mathfrak M(\delta)=\mathfrak M\), also \(\delta\) Element von \(\mathfrak M\) sein. Da \(\delta\) ein beliebiges Element von \(\mathfrak M'\) bezeichnete, so ist hiernach \(\mathfrak M'\) Teil von \(\mathfrak M\) und, da in gleicher Weise das Umgekehrte bewiesen werden kann, \(\mathfrak M=\mathfrak M'\). Da sonach zu verschiedenen Körpern \(\mathfrak M\) zwischen \(\mathfrak K\) und \(\mathfrak N\) verschiedene Teilsysteme \(\mathfrak H\) des Systems \(\mathfrak G\) gehören, die Zahl der Teilsysteme von \(\mathfrak G\) aber endlich ist, so liegen zwischen \(\mathfrak K\) und \(\mathfrak N\), also auch zwischen \(\mathfrak K\) und \(\mathfrak L\) nur endlich viele Körper. D. h.

10. \emph{Zwischen einem Körper \(\mathfrak K\) und einer endlichen Erweiterung \(\mathfrak L\) erster Art liegen nur endlich viele Körper.}

Da ferner bei vollkommenen Körpern alle algebraischen Erweiterungen von der ersten Art sind, so ergibt sich:

11. \emph{Zwischen einem vollkommenen Körper und einer endlichen Erweiterung desselben liegen nur endlich viele Körper.}

\section*{§ 14. Unvollkommene Körper: Beliebige algebraische Erweiterungen, Satz der primitiven Elemente und Satz der Zwischenkörper.}

Die in der Überschrift bezeichneten Sätze gelten zufolge § 11, 5. und § 13, 11. für jeden vollkommenen Körper. Es gibt aber gewisse unvollkommene Körper, in welchen diese Sätze auch noch bestehen. Zur näheren Untersuchung der hiermit zusammenhängenden Fragen müssen wir, nachdem wir in § 12 und § 13 zwei spezielle Arten algebraischer Erweiterungen, nämlich die Wurzelkörper und die Erweiterungen erster Art untersucht haben, jetzt beliebige algebraische Erweiterungen betrachten. Zunächst \NFolio{10}{238}zeigt es sich, daß jede solche Erweiterung sich in bestimmter Weise aus zwei speziellen zusammensetzt:

1. \emph{Ist \(\mathfrak L\) algebraische Erweiterung des unvollkommenen Körpers \(\mathfrak K\), so gibt es zwischen \(\mathfrak K\) und \(\mathfrak L\) einen bestimmten Körper \(\mathfrak L_{0}\) von der Beschaffenheit, daß \(\mathfrak L_{0}\) in bezug auf \(\mathfrak K\) von der ersten Art, \(\mathfrak L\) in bezug auf \(\mathfrak L_{0}\) Wurzelkörper ist. \(\mathfrak L_{0}\) besteht aus allen Elementen von \(\mathfrak L\), welche in bezug auf \(\mathfrak K\) von erster Art sind.}

Bezeichnet nämlich \(\mathfrak L_{0}\) das System aller Elemente erster Art aus \(\mathfrak L\), so enthält der Körper \(\mathfrak K(\mathfrak L_{0})\) nach § 13, 8. nur Elemente erster Art, ist also mit \(\mathfrak L_{0}\) identisch, und \(\mathfrak L_{0}\) ist somit ein Körper zwischen \(\mathfrak K\) und \(\mathfrak L\). Ist ferner \(\delta\) irgendein Element aus \(\mathfrak L\), \(f\) sein Exponent in bezug auf \(\mathfrak K\), so ist \(\delta^{p^{f}}\) von erster Art, also Element von \(\mathfrak L_{0}\), mithin \(\delta\) Wurzelelement von \(\mathfrak L_{0}\). Dieser Körper \(\mathfrak L_{0}\) ist der einzige, welcher die unter 1. geforderten Eigenschaften besitzt. Denn besitzt \(\mathfrak L_{0}'\) diese Eigenschaften, und ist das Element \(\delta\) von \(\mathfrak L\) in bezug auf \(\mathfrak K\) von erster Art, so ist \(\delta\) auch inbezug auf \(\mathfrak L_{0}'\) von erster Art, und da \(\delta\) zugleich Wurzelelement von \(\mathfrak L_{0}'\) sein soll, so muß \(\delta\) selbst dem Körper \(\mathfrak L_{0}'\) angehören. \(\mathfrak L_{0}'\) muß daher alle Elemente erster Art umfassen, also mit \(\mathfrak L_{0}\) identisch sein.

2. \emph{Ist \(\mathfrak L\) algebraische Erweiterung des unvollkommenen Körpers \(\mathfrak K\), \(f\) eine ganze Zahl \(\ge0\), so ist das System \(\mathfrak L_{f}\) derjenigen Elemente von \(\mathfrak L\), deren Exponent \(\le f\) ist, ein Körper (zwischen \(\mathfrak K\) und \(\mathfrak L\)).}

Dies ist zunächst für \(\mathfrak L_{0}\) nach Satz 1. der Fall. Sodann ist die Forderung, daß der Exponent eines Elementes \(a\) von \(\mathfrak L\) \(\le f\) sein soll, gleichwertig mit der Forderung, daß \(a^{p^{f}}\) den Exponenten \(0\) haben, also Element von \(\mathfrak L_{0}\) sein soll. Sind daher \(a\) und \(b\) Elemente aus \(\mathfrak L_{f}\), so sind \(a^{p^{f}}\) und \(b^{p^{f}}\), mithin auch Summe, Differenz, Produkt und Quotient von \(a^{p^{f}}\) und \(b^{p^{f}}\) Elemente von \(\mathfrak L_{0}\). Diese Verbindungen sind aber die \(p^{f}\)-ten Potenzen von \(a+b\), \(a-b\), \(a\cdot b\), \(\frac{a}{b}\). Daher gehören diese vier Elemente wieder dem System \(\mathfrak L_{f}\) an und dieses ist ein Körper.

3. \emph{Adjungiert man einem unvollkommenen Körper \(\mathfrak K\) ein System \(\mathfrak S\) algebraischer Elemente, deren Exponenten die Zahl \(f\) nicht überschreiten, so sind die Exponenten aller Elemente von \(\mathfrak K(\mathfrak S)\) \(\le f\).}

Denn bezeichnet \(\mathfrak S'\) das System aller Elemente von \(\mathfrak K(\mathfrak S)\), deren Exponenten \(\le f\) sind, so ist \(\mathfrak S'\) nach 2. ein Körper, und da in \(\mathfrak S'\) alle Elemente von \(\mathfrak K\) und \(\mathfrak S\) vorkommen, so wird \(\mathfrak S'=\mathfrak K(\mathfrak S)\).

\NFolio{10}{239}\emph{Exponent und reduzierter Grad einer endlichen Erweiterung.} --- Es sei \(\mathfrak L\) eine endliche Erweiterung eines unvollkommenen Körpers \(\mathfrak K\). Dann gibt es eine ganze Zahl \(f\ge0\) derart, daß \(\mathfrak L\) Elemente vom Exponenten \(f\), aber keine von größerem Exponenten enthält. Wir nennen die Zahl \(f\) den \emph{Exponenten von \(\mathfrak L\) (in bezug auf \(\mathfrak K\))}. Ist ferner \(\mathfrak L_{0}\) der Teilkörper von \(\mathfrak L\), welcher von den Elementen erster Art gebildet wird, und ist \([\mathfrak L_{0}:\mathfrak K]=n\), so nennen wir die Zahl \(n\) den \emph{reduzierten Grad von \(\mathfrak L\) (in bezug auf \(\mathfrak K\))}. --- Ist nun \(\delta\) ein Element aus \(\mathfrak L\) vom Exponenten \(f\), so ist von den Potenzen
\[ \delta,\delta^{p},\delta^{p^{2}},\ldots ,\delta^{p^{f}} \]
erst die letzte vom Exponenten \(0\), also Element von \(\mathfrak L_{0}\). Daher wird \([\mathfrak L_{0}(\delta):\mathfrak K]=n\cdot p^{f}\), also \(n\cdot p^{f}\) Teiler von \([\mathfrak L:\mathfrak K]\). Ist ferner \(\eta\) ein beliebiges Element von \(\mathfrak L\), \(n_{1}\) sein reduzierter Grad, \(f_{1}\) sein Exponent, so ist \(f_{1}\le f\), \(\eta^{p^{f_{1}}}\) Element von \(\mathfrak L_{0}\), \(n_{1}\) gleich dem Grade von \(\eta^{p^{f_{1}}}\), also ein Teiler von \(n\). Da \(n_{1}\cdot p^{f_{1}}\) der Grad von \(\eta\) ist, so folgt:

4. \emph{Ist \(\mathfrak L\) eine endliche Erweiterung des unvollkommenen Körpers \(\mathfrak K\), \(n\) ihr reduzierter Grad, \(f\) ihr Exponent, so ist der Grad von \(\mathfrak L\) (in bezug auf \(\mathfrak K\)) ein Vielfaches, der Grad jedes Elementes von \(\mathfrak L\) ein Teiler der Zahl \(n\cdot p^{f}\).}

Ist \(\mathfrak L\) eine einfache Erweiterung, so haben die primitiven Elemente denselben Grad wie \(\mathfrak L\) selbst, dieser Grad muß also nach 4. gleich \(n\cdot p^{f}\) sein, und es stellt alsdann \(f\) den Exponenten, \(n\) den reduzierten Grad eines jeden primitiven Elementes dar.

Es bezeichne wie vorher \(\mathfrak L\) eine endliche, nicht notwendig einfache Erweiterung des unvollkommenen Körpers \(\mathfrak K\), und es mögen \(\mathfrak L_{0}\), \(n\), \(f\) ihre frühere Bedeutung beibehalten. In \(\mathfrak L\) gibt es Elemente vom Exponenten \(f\), ebenso Elemente vom reduzierten Grade \(n\); denn der Körper \(\mathfrak L_{0}\) ist von erster Art, besitzt also primitive Elemente. Der Grad eines solchen Elementes ist \(n\), und da es erster Art ist, so ist \(n\) auch sein reduzierter Grad. Es fragt sich aber, ob man in \(\mathfrak L\) stets ein Element finden kann, welches zugleich vom Exponenten \(f\) und vom reduzierten Grade \(n\) ist. Für die Erkenntnis der Struktur der endlichen Erweiterungen ist es von Wichtigkeit, zu zeigen, daß es stets solche Elemente gibt. Wir wollen also in Ergänzung von 4. jetzt den Satz beweisen:

\NFolio{10}{240}5. \emph{Ist \(\mathfrak L\) eine endliche Erweiterung des unvollkommenen Körpers \(\mathfrak K\), \(n\) ihr reduzierter Grad, \(f\) ihr Exponent, so gibt es in \(\mathfrak L\) Elemente vom Grade \(n\cdot p^{f}\).}

Wir bemerken zunächst, daß der Körper \(\mathfrak K\), weil er unvollkommen ist, unendlich viele Elemente besitzt. In einem solchen Körper \(\mathfrak K\) gilt aber der Satz, daß man in einer von \(0\) verschiedenen ganzen Funktion \(F\) von \(n\) Unbestimmten \(t_{0},t_{1},\ldots ,t_{n-1}\) für diese solche Elemente aus \(\mathfrak K\) setzen kann, daß das entstehende Element von \(\mathfrak K\) ebenfalls \(\ne 0\) ist. Man zeigt dies in bekannter Weise zunächst für \(n=1\), wobei man sich darauf beruft, daß unendlich viele Werte zur Verfügung stehen, die Zahl der Nullstellen aber höchstens gleich dem Grade der Funktion ist; sodann allgemein durch den Schluß von \(n\) auf \(n+1\). --- Von dieser Tatsache machen wir jetzt Gebrauch. Indem wir die früheren Bezeichnungen wieder aufnehmen, wählen wir aus dem Körper \(\mathfrak L_{0}\) ein primitives Element \(\gamma\), aus dem Körper \(\mathfrak L\) ein Element \(\delta\) vom Exponenten \(f\) (falls \(f=0\), irgendein von \(0\) verschiedenes Element \(\delta\)) aus und setzen \(\delta^{p^{f}}=\eta\).

Von den Potenzen
\[ \delta,\delta^{p},\ldots ,\delta^{p^{f}}=\eta \tag{1.} \]
ist dann die letzte die einzige, welche \(\mathfrak L_{0}\) angehört. Die Elemente
\[ \varepsilon,\gamma,\gamma^{2},\ldots ,\gamma^{n-1} \tag{2.} \]
bilden eine Basis von \(\mathfrak L_{0}\), und da \(\gamma\) von erster Art, \(\mathfrak L_{0}=\mathfrak K(\gamma)=\mathfrak K(\gamma^{p})=\mathfrak K(\gamma^{p^{2}})=\cdots =\mathfrak K(\gamma^{p^{f}})\), also \(\gamma^{p^{f}}\) ein primitives Element von \(\mathfrak L_{0}\) und \(\eta\ne 0\) ist, so bilden auch die Elemente
\[ \eta,\ \eta\cdot\gamma^{p^{f}},\ \eta\cdot\gamma^{2p^{f}},\ \ldots \ \eta\cdot\gamma^{(n-1)p^{f}} \tag{3.} \]
eine Basis von \(\mathfrak L_{0}\). Wir führen jetzt \(2n\) Unbestimmte \(t_{0},\ldots ,t_{n-1};u_{0},\ldots ,u_{n-1}\) ein und bilden die beiden Linearformen:
\[ \xi=t_{0}+\gamma t_{1}+\gamma^{2}t_{2}+\cdots +\gamma^{n-1}t_{n-1}, \tag{4.} \]
\[ \zeta=\eta u_{0}+\eta\gamma^{p^{f}}u_{1}+\eta\gamma^{2p^{f}}u_{2}+\cdots +\eta\gamma^{(n-1)p^{f}}u_{n-1}. \tag{5.} \]
Dann stellt \(\xi\) sowohl wie \(\zeta\) jedes Element aus \(\mathfrak L_{0}\) einmal dar, wenn man \NFolio{10}{241}für die \(t\) bzw. \(u\) alle Elemente aus \(\mathfrak K\) setzt. Für jedes ganze nicht negative \(k\) stellt \(\zeta^{k}\) eine ganze homogene Funktion der Unbestimmten \(u\) mit Koeffizienten aus \(\mathfrak L_{0}\) dar. Drücken wir diese Koeffizienten durch die Basis (3.) aus und ordnen wir dann den Ausdruck nach den Elementen dieser Basis, so erhalten wir
\[ \zeta^{k}=\eta A_{k0}+\eta\gamma^{p^{f}}A_{k1}+\cdots +\eta\gamma^{(n-1)p^{f}}A_{k\,n-1}. \tag{6.} \]
Hierin sind die \(A\) ganze homogene Funktionen der \(u\) mit Koeffizienten aus \(\mathfrak K\), und dasselbe gilt für die Determinante
\[ |A_{kl}|\qquad(k,l=0,\ldots n-1). \]
Setzen wir für die Unbestimmten \(u\) irgendwelche Elemente aus \(\mathfrak K\), so wird \(\zeta\) ein Element von \(\mathfrak L_{0}\), \(|A_{kl}|\) ein Element von \(\mathfrak K\) und zwar nur dann gleich \(0\), wenn die Elemente
\[ \varepsilon,\zeta,\zeta^{2},\ldots ,\zeta^{n-1} \]
linear abhängig (in bezug auf \(\mathfrak K\)) werden. Da wir aber die \(u\) so wählen können, daß \(\zeta\) primitiv wird, so ist \(|A_{kl}|\), als Funktion der Unbestimmten \(u\) betrachtet, von \(0\) verschieden. Daher geht \(|A_{kl}|\) in eine von \(0\) verschiedene Funktion \(\Delta\) der Unbestimmten \(t_{0},\ldots ,t_{n-1}\) über, wenn man \(u_{0},\ldots ,u_{n-1}\) durch \(t_{0}^{p^{f}},\ldots ,t_{n-1}^{p^{f}}\) ersetzt. Nach dieser Substitution wird, wie aus (4.), (5.) ersichtlich,
\[ \zeta=\eta\xi^{p^{f}}. \tag{7.} \]
Setzen wir jetzt für \(t_{0},\ldots ,t_{n-1}\) solche Elemente aus \(\mathfrak K\), daß \(\Delta\ne 0\) wird (und nehmen wir im Falle \(n=1\) \(t_{0}\ne 0\) an), so wird \(\zeta=\eta\xi^{p^{f}}\) ein primitives, \(\xi\) ein von \(0\) verschiedenes Element von \(\mathfrak L_{0}\). Das Element \(\delta\cdot\xi\) aus \(\mathfrak L\) hat den Exponenten \(f\); denn da von den Elementen (1.) nur das letzte dem Körper \(\mathfrak L_{0}\) angehört, \(\xi\) aber Element von \(\mathfrak L_{0}\) ist, so ist auch von den Potenzen
\[ \delta\xi,\delta^{p}\xi^{p},\ldots ,\delta^{p^{f}}\xi^{p^{f}}=\eta\xi^{p^{f}} \tag{8.} \]
erst die letzte Element von \(\mathfrak L_{0}\), also von der ersten Art. Ferner haben die Elemente (8.) alle denselben reduzierten Grad, und da \(\eta\xi^{p^{f}}\) primitives \NFolio{10}{242}Element von \(\mathfrak L_{0}\) ist, so ist der reduzierte Grad von \(\delta\xi\) gleich \(n\). Hiernach ist der Grad von \(\delta\xi\) gleich \(n\cdot p^{f}\), und damit ist 5. bewiesen.

Aus 5. und § 7, 5. folgt unmittelbar:

I. \emph{Eine endliche Erweiterung \(\mathfrak L\) eines unvollkommenen Körpers \(\mathfrak K\) ist dann und nur dann einfach, wenn \([\mathfrak L:\mathfrak K]=n\cdot p^{f}\) ist, wo \(n\) den reduzierten Grad, \(f\) den Exponenten von \(\mathfrak L\) bezeichnet.}

Es sei wieder \(\mathfrak L\) eine beliebige endliche Erweiterung des unvollkommenen Körpers \(\mathfrak K\), \(\mathfrak M\) ein Körper zwischen \(\mathfrak K\) und \(\mathfrak L\); \(n\) und \(m\) mögen die reduzierten Grade der Körper \(\mathfrak L\) und \(\mathfrak M\) bezeichnen, \(f\) und \(g\) ihre Exponenten. Dann ist \(g\le f\),
\[ [\mathfrak M:\mathfrak K]\ge mp^{g}. \tag{9.} \]
Es bezeichne ferner für jede ganze nicht negative Zahl \(r\) \(\mathfrak L_{r}\), bezw. \(\mathfrak M_{r}\) den Körper derjenigen Elemente von \(\mathfrak L\) bzw. \(\mathfrak M\), deren Exponenten \(\le r\) sind, so daß
\[ \mathfrak L_{f}=\mathfrak L,\quad\mathfrak M_{g}=\mathfrak M, \]
\[ [\mathfrak L_{0}:\mathfrak K]=n,\quad[\mathfrak M_{0}:\mathfrak K]=m \]
und jeder Körper \(\mathfrak M_{r}\) Teilkörper von \(\mathfrak L_{r}\) wird. \(\mathfrak L_{0}\) ist in bezug auf \(\mathfrak K\), also auch in bezug auf \(\mathfrak M_{0}\) von der ersten Art, mithin einfach. Ein primitives Element \(\gamma\) von \(\mathfrak L_{0}\) ist daher Nullstelle einer irreduziblen Funktion \(\varphi(x)\) aus \(\mathfrak M_{0}\) vom Grade \(\frac{n}{m}\) und von erster Art. Die Funktion \(\varphi(x)\) ist aber auch im Körper \(\mathfrak M=\mathfrak M_{g}\) irreduzibel. Hätte man nämlich in \(\mathfrak M\) eine Zerlegung
\[ \varphi(x)=\chi(x)\cdot\psi(x), \tag{10.} \]
und bezeichnete man mit \(\overline{\varphi}(x)\), \(\overline{\chi}(x)\), \(\overline{\psi}(x)\) diejenigen Funktionen, welche aus \(\varphi(x)\), \(\chi(x)\), \(\psi(x)\) dadurch hervorgehen, daß man jeden Koeffizienten durch seine \(p^{g}\)-te Potenz ersetzt, so würde aus (10.) die Gleichung
\[ \overline{\varphi}(x)=\overline{\chi}(x)\cdot\overline{\psi}(x) \tag{11.} \]
folgen. Da nun der Exponent jedes Elementes von \(\mathfrak M\) \(\le g\), die \(p^{g}\)-te Potenz also in \(\mathfrak M_{0}\) enthalten ist, so würde zufolge (11.) \(\overline{\varphi}(x)\) im Körper \NFolio{10}{243}\(\mathfrak M_{0}\) reduzibel sein. Dies aber widerspricht dem Satze § 13, 2. Somit ist \(\varphi(x)\) auch in \(\mathfrak M\) irreduzibel, mithin \([\gamma:\mathfrak M]=\frac{n}{m}\) und wegen (9.)
\[ [\mathfrak M(\gamma):\mathfrak K]=\frac{n}{m}[\mathfrak M:\mathfrak K]\ge n\cdot p^{g}. \tag{12.} \]
Da \(\mathfrak M\) vom Exponenten \(g\), \(\gamma\) vom Exponenten \(0\) ist, so ist nach 3. \(\mathfrak M(\gamma)\) vom Exponenten \(g\), also Teil des Körpers \(\mathfrak L_{g}\), welcher alle Elemente aus \(\mathfrak L\) umfaßt, deren Exponenten \(\le g\) sind. --- Der Körper \(\mathfrak L\) enthält Elemente vom Exponenten \(f\), daher Elemente eines jeden Exponenten \(\le f\) (§ 13, 1.). Mithin ist von den Körpern
\[ \mathfrak L_{0},\mathfrak L_{1},\ldots ,\mathfrak L_{f}=\mathfrak L \]
jeder vorangehende nur ein Teil des folgenden.

\emph{Nehmen wir nun an, daß \(\mathfrak L\) in bezug auf \(\mathfrak K\) einfach ist.} Dann ist nach I \([\mathfrak L:\mathfrak K]=n\cdot p^{f}\), \([\mathfrak L:\mathfrak L_{0}]=p^{f}\), daher
\[ [\mathfrak L_{r+1}:\mathfrak L_{r}]=p,\qquad(r=0,\ldots f-1) \]
\[ [\mathfrak L_{g}:\mathfrak K]=n\cdot p^{g}. \tag{13.} \]
Da aber \(\mathfrak M(\gamma)\) Teilkörper von \(\mathfrak L_{g}\) ist, so folgt aus (12.), (13.):
\[ \mathfrak M(\gamma)=\mathfrak L_{g},\quad\frac{n}{m}[\mathfrak M:\mathfrak K]=n\cdot p^{g},\quad[\mathfrak M:\mathfrak K]=m\cdot p^{g}. \]
Dies besagt aber nach I, daß \(\mathfrak M\) eine einfache Erweiterung von \(\mathfrak K\) ist. Es besteht also der Satz:

II. \emph{Ist \(\mathfrak L\) eine einfache algebraische}\footnote{Genau dasselbe gilt indessen auch für einfache transzendente Erweiterungen (Satz von Lüroth, s. § 24).} \emph{Erweiterung von \(\mathfrak K\), so ist auch jeder Körper zwischen \(\mathfrak K\) und \(\mathfrak L\) in bezug auf \(\mathfrak K\) einfach.}

Der Körper \(\mathfrak M\) enthält nur solche Elemente von \(\mathfrak L\), deren \(p^{g}\)-te Potenz zu \(\mathfrak M_{0}\) gehört, er muß aber auch alle diese Elemente enthalten. Denn zunächst bilden diese Elemente einen Körper \(\mathfrak M'\) (s. Satz 2.) zwischen \(\mathfrak M\) und \(\mathfrak L\), nach II muß \(\mathfrak M'\) ein primitives Element \(\delta\) enthalten. Da alsdann \(\delta^{p^{g}}\) zu \(\mathfrak M_{0}\) gehört, so ist \([\mathfrak M':\mathfrak K]=[\delta:\mathfrak M_{0}]\cdot[\mathfrak M_{0}:\mathfrak K]\le p^{g}\cdot m\), also \(\mathfrak M'=\mathfrak M\). Jeder \NFolio{10}{244}Körper \(\mathfrak M\) zwischen \(\mathfrak K\) und \(\mathfrak L\) ist somit durch den in ihm enthaltenen Körper \(\mathfrak M_{0}\) seiner Elemente erster Art und seinen Exponenten \(g\) eindeutig bestimmt. Nun ist \(g\le f\), und für \(\mathfrak M_{0}\) kommen, da \(\mathfrak M_{0}\) zwischen \(\mathfrak K\) und \(\mathfrak L_{0}\) liegt und \(\mathfrak L_{0}\) eine Erweiterung erster Art ist, nach § 13, 10. auch nur endlich viele Körper in Betracht, mithin kann es zwischen \(\mathfrak K\) und \(\mathfrak L\) nur endlich viele Körper geben.

\emph{Wir lassen jetzt die Voraussetzung, daß die endliche Erweiterung \(\mathfrak L\) einfach ist, fallen, nehmen aber dafür an, daß die Anzahl der Körper zwischen \(\mathfrak K\) und \(\mathfrak L\) endlich ist.} Da die \(p\)-te Potenz jedes Elementes von \(\mathfrak L_{r}\) (\(0<r\le f\)) zu \(\mathfrak L_{r-1}\) gehört, so kann \([\mathfrak L_{r}:\mathfrak L_{r-1}]\) nicht \(>p\) sein, weil sonst im Widerspruch mit unserer Voraussetzung schon zwischen \(\mathfrak L_{r-1}\) und \(\mathfrak L_{r}\) unendlich viele Körper liegen würden (§ 11, 6.). Da andererseits \(\mathfrak L_{r-1}\) nur ein Teil von \(\mathfrak L_{r}\) ist, so wird \([\mathfrak L_{r}:\mathfrak L_{r-1}]=p\), also
\[ [\mathfrak L:\mathfrak K]=[\mathfrak L_{f}:\mathfrak L_{0}]\cdot[\mathfrak L_{0}:\mathfrak K]=n\cdot p^{f}, \]
was besagt, daß \(\mathfrak L\) in bezug auf \(\mathfrak K\) einfach ist. Damit ist unter Berücksichtigung der früheren Ergebnisse (§ 11, 3., § 11, 5., § 13, 11.) bewiesen:

III. \emph{Damit zwischen einem beliebigen Körper \(\mathfrak K\) und einer Erweiterung \(\mathfrak L\) desselben nur endlich viele Körper liegen, ist notwendig und hinreichend, daß \(\mathfrak L\) in bezug auf \(\mathfrak K\) algebraisch und einfach ist.}

Wir beweisen zum Schluß noch:

IV. \emph{Der Satz der primitiven Elemente und der Satz der Zwischenkörper (§ 11) gelten außer für vollkommene Körper noch für diejenigen unvollkommenen Körper \(\mathfrak K\) von der Charakteristik \(p\), welche in bezug auf \(\mathfrak K^{p}\) endlich und vom Grade \(p\) sind. Für die anderen unvollkommenen Körper gelten sie nicht.}

Nehmen wir nämlich erstens an, daß die angegebenen Sätze für den unvollkommenen Körper \(\mathfrak K\) von der Charakteristik \(p\) gelten, und bilden wir wie in § 12 den Erweiterungskörper \(\mathfrak L=\mathfrak K^{p^{-1}}\), so daß \(\mathfrak L^{p}=\mathfrak K\) wird. Ist dann \(a\) ein nicht zu \(\mathfrak K\) gehöriges, \(b\) ein beliebiges Element von \(\mathfrak L\), so ist \([\mathfrak K(a):\mathfrak K]=p\), aber auch \([\mathfrak K(a,b):\mathfrak K]=p\). Denn wäre \([\mathfrak K(a,b):\mathfrak K]>p\), so würden, weil die \(p\)-ten Potenzen aller Elemente von \(\mathfrak K(a,b)\) zu \(\mathfrak K\) gehören, nach § 11, 6. unendlich viele Körper zwischen \(\mathfrak K\) und \(\mathfrak K(a,b)\) liegen, und die Erweiterung wäre nicht einfach. Da dies gegen unsere Annahme verstößt, so ist \([\mathfrak K(a,b):\mathfrak K]=p=[\mathfrak K(a):\mathfrak K]\), das Element \(b\) gehört also zu \NFolio{10}{245}\(\mathfrak K(a)\), und da \(b\) ein beliebiges Element von \(\mathfrak L\) war, so ist \(\mathfrak L=\mathfrak K(a)\), also \([\mathfrak L:\mathfrak L^{p}]=[\mathfrak K(a):\mathfrak K]=p\), und weil \(\mathfrak L\) zu \(\mathfrak K\) isomorph ist, auch \([\mathfrak K:\mathfrak K^{p}]=p\).

Nehmen wir zweitens an, daß \([\mathfrak K:\mathfrak K^{p}]=p\) ist, und bezeichnen wir mit \(\mathfrak L\) irgendeine endliche Erweiterung von \(\mathfrak K\), mit \(f\) ihren Exponenten, mit \(n\) ihren reduzierten Grad. Hat dann \(\mathfrak L_{r}\) die frühere Bedeutung und lassen wir jedem Element von \(\mathfrak L_{r}\) in \(\mathfrak L_{r}^{p}\) seine \(p\)-te Potenz entsprechen, so erhalten wir eine isomorphe Beziehung zwischen \(\mathfrak L_{r}\) und \(\mathfrak L_{r}^{p}\), in welcher \(\mathfrak K\) auf \(\mathfrak K^{p}\) isomorph abgebildet ist. Hieraus folgt, wie man sofort sieht,
\[ [\mathfrak L_{r}:\mathfrak K]=[\mathfrak L_{r}^{p}:\mathfrak K^{p}] \]
und daraus
\[ [\mathfrak L_{r}:\mathfrak L_{r}^{p}]\cdot[\mathfrak L_{r}:\mathfrak K]=[\mathfrak L_{r}:\mathfrak L_{r}^{p}]\cdot[\mathfrak L_{r}^{p}:\mathfrak K^{p}]=[\mathfrak L_{r}:\mathfrak K^{p}]=[\mathfrak L_{r}:\mathfrak K]\cdot[\mathfrak K:\mathfrak K^{p}]=p[\mathfrak L_{r}:\mathfrak K], \]
also
\[ [\mathfrak L_{r}:\mathfrak L_{r}^{p}]=p. \tag{14.} \]
Es sei nun \(0<r\le f\). Dann ist \(\mathfrak L_{r-1}\) nur ein Teil von \(\mathfrak L_{r}\); andererseits gehört die \(p\)-te Potenz jedes Elementes von \(\mathfrak L_{r}\) zu \(\mathfrak L_{r-1}\), d. h. \(\mathfrak L_{r-1}\) liegt zwischen \(\mathfrak L_{r}^{p}\) und \(\mathfrak L_{r}\), und aus (14.) folgt \(\mathfrak L_{r-1}=\mathfrak L_{r}^{p}\) und somit
\[ [\mathfrak L_{r}:\mathfrak L_{r-1}]=p. \]
Daraus folgt aber weiter
\[ [\mathfrak L:\mathfrak K]=[\mathfrak L_{f}:\mathfrak L_{0}]\cdot[\mathfrak L_{0}:\mathfrak K]=np^{f}. \]
Diese Gleichung drückt aber aus, daß \(\mathfrak L\) in bezug auf \(\mathfrak K\) einfach ist, w. z. b. w.

\section*{§ 15. Endliche Körper.}

Unter einem \emph{endlichen Körper} verstehen wir einen Körper von endlich vielen Elementen. Ist \(\mathfrak K\) ein endlicher Körper, so ist auch der in \(\mathfrak K\) enthaltene Primkörper \(\mathfrak P\) endlich, die Charakteristik von \(\mathfrak K\) also eine Primzahl. Es muß ferner \(\mathfrak K\) in bezug auf seinen Primkörper endlich sein. Hat andererseits \(\mathfrak K\) die Charakteristik \(p\), und ist \(\mathfrak K\) in bezug auf seinen Primkörper \(\mathfrak P_p=\mathfrak P\) endlich, \([\mathfrak K:\mathfrak P]=n\), und bilden die Elemente \(a_1,\ldots a_n\) \NFolio{10}{246}eine Basis von \(\mathfrak K\) in bezug auf \(\mathfrak P\), so wird jedes Element von \(\mathfrak K\) einmal in der Form
\[ c_1a_1+c_2a_2+\cdots+c_na_n \]
dargestellt, wenn man für \(c_1,\ldots c_n\) alle Elemente des Primkörpers setzt. \(\mathfrak K\) besteht also aus \(p^n\) Elementen. Sonach ist die Anzahl der Elemente eines endlichen Körpers stets eine Primzahlpotenz. Ist wiederum eine beliebige Primzahlpotenz \(p^n\) gegeben und nehmen wir mit dem Primkörper \(\mathfrak P_p\) eine Erweiterung vor, die gerade hinreicht, um die Funktion \(x^{p^n}-x\) vollständig zu zerlegen, so ergibt sich folgendes: In dem Erweiterungskörper \(\mathfrak K\) hat die Funktion \(x^{p^n}-x\) \(p^n\) verschiedene Nullstellen, weil ihre Ableitung \(p^n\varepsilon x^{p^n-1}-\varepsilon=-\varepsilon\), also zu \(x^{p^n}-x\) relativ prim ist. Sind ferner \(a\) und \(b\) irgend zwei Nullstellen von \(x^{p^n}-x\), so folgt aus \(a^{p^n}=a\), \(b^{p^n}=b\), daß
\[ (a\pm b)^{p^n}=a^{p^n}\pm b^{p^n}=a\pm b, \]
ebenso \((a\cdot b)^{p^n}=a\cdot b\), \(\left(\frac{a}{b}\right)^{p^n}=\frac{a}{b}\) wird, was besagt, daß die Nullstellen von \(x^{p^n}-x\) einen Körper von \(p^n\) Elementen bilden. Ist andererseits \(\mathfrak K\) ein endlicher Körper von \(p^n\) Elementen, so ist \(p\) seine Charakteristik, \(n\) sein Grad in bezug auf den Primkörper. \(\mathfrak K\) ist absolut algebraisch, und ebenso ist jedes Element \(a\) von \(\mathfrak K\) absolut algebraisch, sein absoluter Grad \(m\) ein Divisor von \(n\). Nach § 12, 4. besteht die Folge
\[ a,\ a^p,\ a^{p^2},\ldots \]
aus einer Periode von \(m\) verschiedenen Elementen; es ist daher für jeden durch \(m\) teilbaren Exponenten \(f\) \(a^{p^f}=a\), also auch \(a^{p^n}=a\). Somit sind die \(p^n\) Elemente von \(\mathfrak K\) die Nullstellen der Funktion \(x^{p^n}-x\), und \(\mathfrak K\) stellt eine Erweiterung des Primkörpers dar, welche gerade hinreicht, die Funktion \(x^{p^n}-x\) vollständig zu zerlegen. Da aber alle Erweiterungen eines Körpers, welche zur vollständigen Zerfällung einer gegebenen Funktion gerade hinreichen, äquivalent sind, so sind alle Körper von \(p^n\) Elementen isomorph. Somit hat sich ergeben:

1. \emph{Die Zahl der Elemente eines endlichen Körpers ist eine Primzahlpotenz, und jede Primzahlpotenz \(p^n\) stellt die Anzahl der Elemente für einen und nur\footnote{Dies wurde wohl zuerst von Moore ausgesprochen und bewiesen (Math. Papers read at the intern. math. congress, Chicago 1893, (New York 1896), pag. 210 ff.).} einen Körpertypus dar; \(p\) ist die Charakteristik, \(n\) der absolute Grad desselben.}

\NFolio{10}{247}Wir wollen diesen Typus mit \(\mathfrak E_{p,n}\) bezeichnen.

Damit in einem Körper \(\mathfrak K\) von der Charakteristik \(p\) ein Körper \(\mathfrak E_{p,n}\) enthalten sei, ist nach dem Vorangehenden notwendig und hinreichend, daß die Funktion \(x^{p^n}-x\) in \(\mathfrak K\) in Linearfaktoren zerfällt. Die \(p^n\) Nullstellen von \(x^{p^n}-x\) bilden dann den Körper. Hieraus folgt zunächst:

2. \emph{Ein Körper kann nicht mehr als \emph{einen} Teilkörper vom Typus \(\mathfrak E_{p,n}\)} (bei gegebenem \(n\)) \emph{enthalten.}

Ist \(d\) ein Teiler von \(n\), so ist \(p^d-1\) Teiler von \(p^n-1\), daher
\[ x^{p^d}-x=x\bigl(x^{p^d-1}-\varepsilon\bigr) \]
Teiler von
\[ x^{p^n}-x=x\bigl(x^{p^n-1}-\varepsilon\bigr). \]
Enthält daher der Körper \(\mathfrak K\) einen Körper \(\mathfrak E_{p,n}\), so zerfällt in \(\mathfrak K\) die Funktion \(x^{p^n}-x\), also auch die Funktion \(x^{p^d}-x\) in Linearfaktoren. Es gilt also der Satz:

3. \emph{Enthält ein Körper \(\mathfrak K\) einen Körper \(\mathfrak E_{p,n}\), so enthält er auch Körper aller Typen \(\mathfrak E_{p,d}\), wo \(d\) einen Teiler von \(n\) bezeichnet.}

Eine weitere Folge von 2. und 3. ist:

4. \emph{Ein Körper \(\mathfrak E_{p,n}\) hat so viele Teilkörper, als die Zahl \(n\) Teiler hat, jeder Teiler von \(n\) bezeichnet den Grad eines Teilkörpers;} ferner:

5. \emph{Enthält der Körper \(\mathfrak K\) einen Körper \(\mathfrak E_{p,n}\), so besteht dieser aus allen denjenigen absolut algebraischen Elementen von \(\mathfrak K\), deren Grad Teiler von \(n\) ist.}

Denn zunächst ist jedes Element von \(\mathfrak E_{p,n}\) absolut algebraisch und sein Grad Teiler von \(n\). Ist andererseits \(a\) ein absolut algebraisches Element von \(\mathfrak K\) und sein Grad \(d\) Teiler von \(n\), so ist der in \(\mathfrak K\) enthaltene Körper \(\mathfrak P_p(a)\) vom Typus \(\mathfrak E_{p,d}\) und, da \(\mathfrak K\) nur \emph{einen} Körper dieses Typus enthält, mit demjenigen identisch, der auch in \(\mathfrak E_{p,n}\) enthalten ist. Also ist \(a\) Element von \(\mathfrak E_{p,n}\).

Es sei \(\mathfrak K\) ein beliebiger Körper von der Charakteristik \(p\); \(a\) und \(b\) seien absolut algebraische Elemente von \(\mathfrak K\), \(m\) und \(n\) ihre Grade, \(m\) relativ prim zu \(n\), \(t\) der Grad von \(a+b\). Dann ist (§ 12, 4.)
\[ a+b=(a+b)^{p^{tn}}=a^{p^{tn}}+b^{p^{tn}}=a^{p^{tn}}+b, \]
also
\[ a=a^{p^{tn}}, \]
woraus folgt, daß \(m\) in \(tn\), also auch in \(t\) aufgeht. Ebenso zeigt man, \NFolio{10}{248}daß \(n\) in \(t\) aufgeht, daß mithin \(t\) durch \(m\cdot n\) teilbar ist. Andererseits ist
\[ (a+b)^{p^{mn}}=a^{p^{mn}}+b^{p^{mn}}=a+b, \]
also \(mn\) durch \(t\) teilbar, mithin \(t=mn\). Dieses Resultat läßt sich sofort auf Summen von mehr als zwei Elementen ausdehnen, und es ergibt sich so:

6. \emph{Sind \(a_1,a_2,\ldots a_\nu\) absolut algebraische Elemente eines Körpers von Primzahlcharakteristik, und sind ihre Grade untereinander relativ prim, so ist der Grad von \(a_1+a_2+\cdots+a_\nu\) gleich dem Produkt dieser Grade.}

Hieraus ziehen wir einige einfache Folgerungen: Stellt
\[n=q_1^{r_1}\cdot q_2^{r_2}\cdots q_\nu^{r_\nu} \tag{1.}\]
die Zerlegung der natürlichen Zahl \(n\) in Potenzen verschiedener Primzahlen dar, so enthält ein Körper vom Typus \(\mathfrak E_{p,n}\) einen Teilkörper \(\mathfrak A\) vom absoluten Grade \(q_i^{r_i}\) \((i=1,\ldots \nu)\), dieser einen Teilkörper \(\mathfrak B\) vom Grade \(q_i^{r_i-1}\). Ist \(a_i\) ein in \(\mathfrak A\) aber nicht in \(\mathfrak B\) enthaltenes Element, so ist der Grad von \(a_i\) Teiler von \(q_i^{r_i}\) aber nach 5. nicht Teiler von \(q_i^{r_i-1}\), mithin gleich \(q_i^{r_i}\). Wir können also dem Körper \(\mathfrak E_{p,n}\) \(\nu\) Elemente \(a_1,a_2,\ldots a_\nu\) von den Graden \(q_1^{r_1},q_2^{r_2},\ldots q_\nu^{r_\nu}\) entnehmen. Das Element \(a_1+a_2+\cdots+a_\nu\) ist dann vom Grade \(n\), also primitiv, und somit ist bewiesen:

7. \emph{Jeder endliche Körper ist in bezug auf seinen Primkörper einfach, und es gibt also in diesem irreduzible Funktionen eines jeden Grades \(n\).}

Es enthalte der Körper \(\mathfrak K\) von der Charakteristik \(p\) die Körper \(\mathfrak E_{p,n_1}\) und \(\mathfrak E_{p,n_2}\), es sei \(n\) das kleinste gemeinsame Vielfache von \(n_1\) und \(n_2\), und Gleichung (1.) stelle die Zerlegung von \(n\) in Primzahlpotenzen dar. Dann geht \(q_i^{r_i}\) \((i=1,\ldots \nu)\) wenigstens in einer der Zahlen \(n_1,n_2\) auf, \(\mathfrak K\) enthält daher einen endlichen Körper vom Grade \(q_i^{r_i}\), also auch ein Element \(a_i\) dieses Grades. Ermitteln wir für \(i=1,\ldots \nu\) je ein solches Element, so ist \(a=a_1+a_2+\cdots+a_\nu\) ein Element, \(\mathfrak P_p(a)\) ein Körper vom absoluten Grade \(n\). Also:

8. \emph{Enthält der Körper \(\mathfrak K\) endliche Körper der (absoluten) Grade \(n_1\), \(n_2\) und ist \(n\) das kleinste gemeinsame Vielfache von \(n_1\) und \(n_2\), so enthält \(\mathfrak K\) auch einen Körper vom Grade \(n\).}

Auf Grund des Satzes 7. können wir die Lücke ausfüllen, welche beim Beweise von § 11, 4. geblieben war, indem der Fall eines endlichen Körpers ausgeschlossen wurde. Wenn wir nämlich einen endlichen Körper \(\mathfrak K\) \NFolio{10}{249}durch Adjunktion von endlich vielen algebraischen Elementen \(\alpha,\beta,\gamma,\ldots\) zu einem Körper \(\mathfrak L\) erweitern, so ist \(\mathfrak L\) in bezug auf \(\mathfrak K\), also auch in bezug auf den Primkörper endlich, mithin ein endlicher Körper. Nach 7. gibt es in \(\mathfrak L\) Elemente \(\xi\) derart, daß \(\mathfrak P_p(\xi)=\mathfrak L\), somit auch \(\mathfrak K(\xi)=\mathfrak L\) wird. \(\mathfrak L\) ist also in bezug auf \(\mathfrak K\) einfach, und da \(\mathfrak K\) ein vollkommener Körper ist, so ist \(\xi\) Nullstelle einer irreduziblen Funktion von \(\mathfrak K\) mit einfachen Nullstellen. Also:

9. \emph{Der Satz § 11, 4. gilt auch für endliche Körper.}

Jedes Element des Körpers \(\mathfrak E_{p,n}\) genügt im Primkörper \(\mathfrak P_p=\mathfrak E_{p,1}\) einer irreduziblen Gleichung \(g(x)=0\), deren Grad ein Teiler von \(n\) ist. Zerlegt man daher die Funktion \(x^{p^n}-x\), deren Nullstellen die sämtlichen Elemente von \(\mathfrak E_{p,n}\) sind, in \(\mathfrak P_p\) in irreduzible Faktoren, so sind diese alle verschieden, und ihre Grade sind Teiler von \(n\). Es muß aber auch umgekehrt jede irreduzible Funktion \(g(x)\) aus \(\mathfrak P_p\), deren Grad \(d\) in \(n\) aufgeht, unter den Faktoren von \(x^{p^n}-x\) enthalten sein. Denn bezeichnet \(\mathfrak L\) eine Erweiterung von \(\mathfrak P_p\), welche zur Zerfällung von \(g(x)\) gerade hinreicht, und ist \(a\) eine Nullstelle von \(g(x)\) in \(\mathfrak L\), so ist \(\mathfrak P_p(a)\) ein Körper \(\mathfrak E_{p,d}\) und enthält nach 5. alle Elemente von \(\mathfrak L\), deren Grad Teiler von \(d\) ist, also auch alle Nullstellen von \(g(x)\). Daraus folgt \(\mathfrak P_p(a)=\mathfrak L\), und die Funktion \(x^{p^d}-x\), welche alle Elemente von \(\mathfrak P_p(a)=\mathfrak E_{p,d}=\mathfrak L\) zu Nullstellen hat, muß durch \(g(x)\) teilbar sein. \(g(x)\) geht daher auch in \(x^{p^n}-x\) auf, und wir erhalten den Satz:

10. \emph{Die Funktion \(x^{p^n}-x\) stellt das Produkt aller irreduziblen Funktionen des Primkörpers \(\mathfrak P_p\) dar, deren Grad Teiler von \(n\) ist.}

\section*{§ 16. Die absolut algebraischen Körper von Primzahlcharakteristik.}

Es sei \(p\) eine beliebige, aber für die folgenden Betrachtungen ein für allemal fest gewählte Primzahl. --- Wir wollen nun die \emph{absolut algebraischen Körper von der Charakteristik \(p\)} betrachten. Zu diesen gehören alle \emph{endlichen} Körper von der Charakteristik \(p\), welche dadurch gekennzeichnet sind, daß sie in bezug auf den Primkörper \(\mathfrak P\) endlich sind. In dem umfassenderen Gebiete aller absolut algebraischen Körper von der Charakteristik \(p\) finden sich nun in der Hauptsache dieselben Gesetze wie in dem engeren Gebiete der endlichen Körper. Um dies deutlicher hervortreten \NFolio{10}{250}zu lassen, bezeichnen wir die sämtlichen Primzahlen in ihrer natürlichen Folge mit \(q_1,q_2,q_3,\ldots\), so daß
\[ q_1=2,\quad q_2=3,\quad q_3=5,\ldots \]
wird. Dann wird jede natürliche Zahl auf eine Weise in der Form
\[\prod_{i=1}^{\infty}q_i^{\varkappa_i} \tag{1.}\]
dargestellt, wo die Exponenten \(\varkappa_i\) ganze nicht negative Zahlen sind, von denen nur eine endliche Anzahl von \(0\) verschieden ist. Wir wollen jetzt allgemeiner alle (symbolischen) Ausdrücke von der Form (1.) betrachten, in denen für jeden Exponenten \(\varkappa_i\) nach Belieben \(0\) oder eine natürliche Zahl oder auch das Zeichen \(\infty\) gesetzt ist, und setzen für diese Ausdrücke, die wir \emph{\(G\)-Zahlen} nennen (\(G=\) Grad), und welche die natürlichen Zahlen mit umfassen, in Übereinstimmung mit den bei natürlichen Zahlen geltenden Gesetzen folgendes fest: \emph{Zwei \(G\)-Zahlen}
\[ m=\prod q_i^{\varkappa_i},\qquad n=\prod q_i^{\lambda_i} \]
\emph{heißen dann und nur dann gleich, wenn für jedes \(i\) \(\varkappa_i=\lambda_i\) ist. \(m\) heißt teilbar durch \(n\), ein Vielfaches von \(n\) u. s. f., wenn für jedes \(i\) \(\lambda_i\le \varkappa_i\) ist.} Dabei gilt \(\infty\) als größer als jeder andere Exponent. Ist \(m\) durch \(n\) teilbar, so bilden wir auch den Quotienten, indem wir festsetzen, daß
\[ \frac{m}{n}=\prod q_i^{\varkappa_i-\lambda_i} \]
sein soll, wobei \(\varkappa_i-\lambda_i\) gleich \(0\) zu setzen ist, wenn \(m=\infty\), \(n=\infty\)\Sic{10-7} ist, gleich \(\infty\), wenn \(\varkappa_i=\infty\), \(\lambda_i\) aber endlich ist. Dann ergibt sich sofort: Alle \(G\)-Zahlen sind durch \(1\) teilbar, und alle gehen in derjenigen \(G\)-Zahl auf, deren sämtliche Exponenten \(\varkappa_i\) gleich \(\infty\) sind. Hat man irgendein System von endlich oder unendlich vielen \(G\)-Zahlen, so besitzen diese stets einen \emph{größten gemeinsamen Teiler \(t\)}, in welchem alle gemeinsamen Teiler aufgehen, und ein \emph{kleinstes gemeinsames Vielfaches \(v\)}, welches in allen gemeinsamen Vielfachen aufgeht. Der Exponent von \(q_i\) in \(t\) ist gleich dem kleinsten Exponenten, welchen \(q_i\) in den gegebenen \(G\)-Zahlen hat, der Exponent von \(q_i\) in \(v\) gleich dem größten dieser Exponenten oder, \NFolio{10}{251}falls ein solcher nicht existiert --- falls nämlich zwar kein Exponent von \(q_i\) gleich \(\infty\) ist, aber jede endliche Zahl von gewissen dieser Exponenten überschritten wird ---, gleich \(\infty\).

Ist \(m\) irgendeine \(G\)-Zahl, so bilden die natürlichen Zahlen, welche in \(m\) aufgehen, ein System \(\mathfrak S\) von folgenden Eigenschaften:

1) \emph{Ist \(n\) eine Zahl aus \(\mathfrak S\), so gehört auch jeder Teiler von \(n\) zu \(\mathfrak S\).}

2) \emph{Sind \(n_1,n_2\) Zahlen aus \(\mathfrak S\), so ist auch ihr kleinstes gemeinsames Vielfaches Zahl aus \(\mathfrak S\).}

Die Zahl \(m\) ist dann in jedem Falle das kleinste gemeinsame Vielfache aller Zahlen aus \(\mathfrak S\), und also ihrerseits durch das System \(\mathfrak S\) völlig bestimmt. Hat man umgekehrt irgendein System \(\mathfrak S\) von natürlichen Zahlen, welches die Eigenschaften 1) und 2) besitzt und ist \(m\) das kleinste gemeinsame Vielfache aller Zahlen aus \(\mathfrak S\), so besteht \(\mathfrak S\) aus den sämtlichen natürlichen Zahlen, welche in \(m\) aufgehen.

Es sei nunmehr \(\mathfrak K\) irgendein absolut algebraischer Körper von der Charakteristik \(p\). Die Grade der in \(\mathfrak K\) enthaltenen endlichen Körper bilden dann ein System \(\mathfrak S\) von natürlichen Zahlen, welches zufolge § 15, 3. und 8. die Eigenschaften 1) und 2) besitzt. Es sei \(m\) das kleinste gemeinsame Vielfache der Zahlen aus \(\mathfrak S\). Ist \(m\) eine natürliche Zahl, so ist \(\mathfrak K\) ein endlicher Körper vom Grade \(m\). Ist umgekehrt \(\mathfrak K\) ein endlicher Körper, so stellt \(m\) den Grad dieses Körpers dar. Wir wollen nun aber auch in den Fällen, wo \(\mathfrak K\) nicht endlich und demgemäß \(m\) keine natürliche Zahl ist, \(m\) als den (absoluten) Grad von \(\mathfrak K\) bezeichnen. Dann gilt also:

1. \emph{Jeder absolut algebraische Körper von der Charakteristik \(p\) hat einen bestimmten Grad, welcher eine \(G\)-Zahl ist.}

Es gelten ferner, wie wir noch zu zeigen haben, die folgenden Sätze:

2. \emph{Es gibt einen absolut algebraischen Körper der Charakteristik \(p\), dessen Grad gleich einer beliebig vorgeschriebenen \(G\)-Zahl ist.}

3. \emph{Alle absolut algebraischen Körper derselben Charakteristik \(p\) und desselben Grades sind isomorph.}

Um zu einem Beweise von 2. zu gelangen, nehmen wir mit den ganzen ganzzahligen mod. \(p\) reduzierten Funktionen eine Numerierung vor. Unter der \emph{Nummer \(\nu\)} einer solchen Funktion
\[f(x)=a_nx^n+a_{n-1}x^{n-1}+\cdots+a_0, \tag{2.}\]
\NFolio{10}{252}in welcher also die Koeffizienten Zahlen aus der Reihe \(0,1,\ldots p-1\) sind, verstehen wir die Zahl \(f(p)\), so daß
\[\nu=a_np^n+a_{n-1}p^{n-1}+\cdots+a_0 \tag{3.}\]
wird. Dann hat nicht nur jede der hier betrachteten Funktionen eine Nummer \(\ge0\), sondern es stellt auch jede ganze Zahl \(\ge0\) die Nummer einer und nur einer dieser Funktionen dar. Denn die Gleichung (3.) ist ja nichts anderes als die Darstellung der Zahl \(\nu\) im System mit der Grundzahl \(p\). Diese Numerierung übertragen wir sodann auf die ganzen Funktionen eines Primkörpers \(\mathfrak P=\mathfrak P_p\), also auf die sämtlichen Elemente von \(\mathfrak P[x]\), die ja auch in der Form (2.) eindeutig dargestellt werden. Dabei hat, wie sofort zu sehen, von zwei Funktionen verschiedenen Grades diejenige von kleinerem Grade auch die kleinere Nummer, und unter den Funktionen gleichen Grades haben diejenigen, bei denen der Koeffizient der höchsten Potenz die Einheit ist, kleinere Nummern als die andern.

Ist \(n\) irgendeine natürliche Zahl, so gibt es, wie wir wissen, in \(\mathfrak P\) irreduzible Funktionen vom Grade \(n\). Unter diesen sei diejenige mit kleinster Nummer durch \(\varphi_n(x)\) bezeichnet. Ist \(d\) ein Divisor von \(n\), so gibt es in einem endlichen Erweiterungskörper \(\mathfrak E_{p,n}\) \(n\) Elemente \(j,j_1,\ldots j_{n-1}\), welche die Gleichung \(\varphi_n(x)=0\), und \(d\) Elemente, welche die Gleichung \(\varphi_d(x)=0\) befriedigen. Die letzteren können als ganze Funktionen von \(j\), deren Grad \(<n\) ist, und deren Koeffizienten zu \(\mathfrak P\) gehören, dargestellt werden. In der Sprache der Kongruenzen können wir dies so ausdrücken: Es gibt in \(\mathfrak P\) \(d\) Funktionen \(\chi_1(x),\ldots \chi_d(x)\), deren Grad \(<n\) ist, und für welche
\[ \varphi_d(\chi_i(x))\equiv0\pmod{\varphi_n(x)} \qquad (i=1,\ldots d) \]
wird. Unter diesen bezeichnen wir diejenige von kleinster Nummer mit \(\psi_{d,n}(x)\). Dann können wir sagen: Wenn in einem Erweiterungskörper von \(\mathfrak P\) das Element \(j\) Nullstelle von \(\varphi_n(x)\) ist, so ist \(\psi_{d,n}(j)\) Nullstelle von \(\varphi_d(x)\). \(\varphi_n(x)\) und \(\psi_{d,n}(x)\) sind für jede natürliche Zahl \(n\) und jeden Teiler \(d\) von \(n\) wohldefinierte Funktionen aus \(\mathfrak P\), welche sich für jedes gegebene \(n,d\) leicht berechnen lassen. Es sei noch darauf hingewiesen, daß \(\varphi_1(x)=x\), \(\psi_{1,n}(x)=0\) wird, während \(\psi_{d,n}(x)\), sobald \(d>1\) ist, wenigstens vom ersten Grade ist. \(\psi_{n,n}(x)\) wird gleich \(x\) für \(n>1\).

\NFolio{10}{253}Es sei nunmehr irgendeine \(G\)-Zahl
\[ m=\prod q_i^{\varkappa_i} \]
gegeben. Bezeichnen wir für jede natürliche Zahl \(n\) mit \(r_n\) den größten gemeinsamen Teiler von \(n!\) und \(m\), so bilden
\[r_1,r_2,\ldots \tag{4.}\]
eine Folge natürlicher Zahlen, deren jede in den folgenden aufgeht. Eine natürliche Zahl \(n\), die in \(m\) aufgeht, geht, weil in \(n!\), auch in \(r_n\) auf. Eine Zahl, die nicht in \(m\) aufgeht, kann aber auch in keiner der Zahlen (4.) aufgehen. Mithin: Das System \(\mathfrak S\) der natürlichen Teiler von \(m\) ist identisch mit dem System der in Zahlen der Folge (4.) aufgehenden Zahlen. Sehen wir von dem schon erledigten Fall, daß \(m\) endlich d. h. eine natürliche Zahl ist, ab, so werden die Zahlen (4.) über alle Grenzen wachsen. Durch Fortlassen von Elementen aus (4.) können wir bewirken, daß eine unendliche Zahlenfolge zurückbleibt, in welcher schon das erste Element \(>1\) ist und keine zwei einander gleich sind. Diese Zahlenfolge hat noch immer die Eigenschaften, auf die wir uns allein stützen, daß nämlich jede Zahl in den folgenden aufgeht, und daß die und nur die natürlichen Zahlen in Zahlen der Folge aufgehen, welche Divisoren von \(m\) sind.

Wir führen jetzt ein System von Elementen
\[ j_1,j_2,\ldots\ \text{in inf.} \]
ein, indem wir verfügen, daß \(j_n\) Nullstelle der Funktion \(\varphi_{r_n}(x)\) --- für die wir auch \(\overline{\varphi}_n(x)\) schreiben --- sein soll. Dann stellt \(\mathfrak P(j_n)=\mathfrak K_n\) einen endlichen Körper vom Grade \(r_n\) dar. Wir erhalten so ein System von Körpern
\[ \mathfrak K_1,\mathfrak K_2,\ldots, \]
die zunächst nichts miteinander zu tun haben. Ersetzen wir das Funktionszeichen \(\psi_{r_n,r_{n+1}}\) durch \(\overline{\psi}_{n,n+1}\), so stellt \(\overline{\psi}_{n,n+1}(j_{n+1})\) eine Nullstelle von \(\overline{\varphi}_n(x)\) dar, und man hat daher eine eindeutig bestimmte isomorphe Beziehung zwischen \(\mathfrak K_n=\mathfrak P(j_n)\) und dem in \(\mathfrak K_{n+1}=\mathfrak P(j_{n+1})\) enthaltenen Körper \(\mathfrak P(\overline{\psi}_{n,n+1}(j_{n+1}))\), in welcher dem Element \(j_n\) das Element \(\overline{\psi}_{n,n+1}(j_{n+1})\) \NFolio{10}{254}entspricht. Daher dürfen wir, ohne daß dadurch die bisher zwischen den Elementen bestehenden Beziehungen ihre Gültigkeit verlieren, festsetzen, daß \(j_n=\overline{\psi}_{n,n+1}(j_{n+1})\) sein soll. Durch diese Festsetzung, die für jedes \(n\) gelten soll, wird aber jeder Körper der Reihe
\[\mathfrak K_0=\mathfrak P,\ \mathfrak K_1,\ \mathfrak K_2,\ \ldots \tag{5.}\]
Teil des folgenden. Die Gesamtheit aller Elemente, die in diesen Körpern auftreten, stellt einen Körper \(\mathfrak L\) dar, und wir können leicht zeigen, daß dieser Körper die gewünschten Eigenschaften besitzt. Zunächst ist klar, daß \(\mathfrak L\) ein absolut algebraischer Körper von der Charakteristik \(p\) ist, weil dies von allen Körpern aus (5.) gilt. Ist ferner \(n\) eine natürliche Zahl, die in \(m\) aufgeht, so geht \(n\) in \(r_n\) auf, und der Körper \(\mathfrak K_n\), dessen Grad \(r_n\) ist, besitzt einen Teilkörper vom Grade \(n\), welcher auch Teilkörper von \(\mathfrak L\) ist. Geht aber \(n\) nicht in \(m\), also auch in keiner Zahl \(r_\varkappa\) auf, so enthält keiner der Körper \(\mathfrak K_\varkappa\) ein Element vom Grade \(n\); also enthält auch \(\mathfrak L\) kein solches Element, also auch keinen Körper vom Grade \(n\). Daher ist \(m\) der Grad von \(\mathfrak L\).

Wir kommen nun zum Beweise von 3. und nehmen an, daß neben dem eben konstruierten Körper \(\mathfrak L\) ein zweiter \(\mathfrak L'\) gegeben sei, welcher wie \(\mathfrak L\) absolut algebraisch ist, die Charakteristik \(p\) und den Grad \(m\) hat. Dann ist zu zeigen, daß \(\mathfrak L\) und \(\mathfrak L'\) isomorph sind. --- Bei diesem Beweise dürfen wir, wie leicht zu sehen, voraussetzen, daß der Primkörper von \(\mathfrak L'\) mit dem von \(\mathfrak L\) identisch ist. Da jede der Zahlen \(r_n\) im Grade \(m\) von \(\mathfrak L'\) aufgeht, so besitzt der Voraussetzung nach \(\mathfrak L'\) einen endlichen Teilkörper \(\mathfrak K'_n\) vom Grade \(r_n\), und es muß daher die in \(\mathfrak P\) irreduzible Funktion \(\overline{\varphi}_n(x)\), deren Grad \(r_n\) ist, in \(\mathfrak L'\) in Linearfaktoren zerfallen. Wir denken uns nun aus \(\mathfrak L'\) irgendein System von Elementen
\[ i_1,i_2,\ldots\ \text{in inf.} \]
derartig herausgegriffen, daß \(i_n\) Nullstelle von \(\overline{\varphi}(x)\)\Sic{10-8} wird.\footnote{An dieser Stelle wird hier zum ersten Male von dem \emph{Auswahlprinzip} Gebrauch gemacht. \emph{Dasselbe kann beim Beweise des vorliegenden Satzes auf keine Weise vermieden werden.}} Aus diesem System wollen wir nun ein zweites solches
\[ j'_1,j'_2,\ldots\ \text{in inf.} \]
\NFolio{10}{255}in eindeutig bestimmter Weise ableiten. Zu diesem Zweck setzen wir fest, daß \(j'_1=i_1\) sein soll, und geben eine Methode an, nach welcher \(j'_{n+1}\) bestimmt wird, wenn die Elemente \(j'_1,\ldots j'_n\) bereits bestimmt sind. Nun ist \(i_{n+1}\) Nullstelle der in \(\mathfrak P\) irreduziblen Funktion \(\overline{\varphi}_{n+1}(x)\); es stellt daher auch jede Potenz \(i_{n+1}^{p^f}\) eine Nullstelle von \(\overline{\varphi}_{n+1}(x)\) dar, und man erhält jede Nullstelle einmal, wenn man dem Exponenten \(f\) die Werte \(0,1,\ldots (r_{n+1}-1)\) erteilt. Ferner folgt aus \(\overline{\varphi}_{n+1}(i_{n+1})=0\), daß \(\overline{\psi}_{n,n+1}(i_{n+1})\) Nullstelle von \(\overline{\varphi}_n(x)\) ist. Durch
\[\bigl(\overline{\psi}_{n,n+1}(i_{n+1})\bigr)^{p^f} \tag{6.}\]
wird jede Nullstelle von \(\overline{\varphi}_n(x)\), also auch \(j'_n\), einmal dargestellt, wenn für \(f\) die Zahlen \(0,1,\ldots (r_n-1)\) gesetzt werden. Es sei \(\nu\) diejenige unter diesen Zahlen, für welche der Ausdruck (6.) gleich \(j'_n\) wird. Dann wollen wir festsetzen, daß \(j'_{n+1}=i_{n+1}^{p^\nu}\) sein soll. Da \(\overline{\psi}_{n,n+1}(x)\) Funktion im Primkörper ist, so wird
\[ j'_n=\bigl(\overline{\psi}_{n,n+1}(i_{n+1})\bigr)^{p^\nu} =\overline{\psi}_{n,n+1}(i_{n+1}^{p^\nu}) =\overline{\psi}_{n,n+1}(j'_{n+1}), \]
und wir haben also für jedes \(n\) die Gleichungen
\[\overline{\varphi}_n(j'_n)=0,\qquad j'_n=\overline{\psi}_{n,n+1}(j'_{n+1}). \tag{7.}\]
Von den Körpern der Reihe
\[\mathfrak P,\quad \mathfrak K'_1=\mathfrak P(j'_1),\quad \mathfrak K'_2=\mathfrak P(j'_2),\ldots \tag{8.}\]
ist jeder im nächsten enthalten, und alle sind Teilkörper von \(\mathfrak L'\). Es kommt aber auch jedes Element aus \(\mathfrak L'\) in Körpern dieser Reihe vor. Denn der Grad eines Elementes von \(\mathfrak L'\) ist Teiler von \(m\), also Teiler einer Zahl \(r_n\), und der Körper \(\mathfrak K'_n\), dessen Grad \(r_n\) ist, umfaßt (§ 15, 5.) alle Elemente von \(\mathfrak L'\), deren Grad in \(r_n\) aufgeht. Da nun das Element \(j_n\) von \(\mathfrak K_n\) und das Element \(j'_n\) von \(\mathfrak K'_n\) Nullstellen derselben irreduziblen Funktion \(\overline{\varphi}_n(x)\) aus \(\mathfrak P\) sind, so existiert eine bestimmte isomorphe Beziehung \(\pi_n\) zwischen \(\mathfrak K_n=\mathfrak P(j_n)\) und \(\mathfrak K'_n=\mathfrak P(j'_n)\), in welcher die Elemente \(j_n\) und \(j'_n\) einander entsprechen. Aus
\[ j_n=\overline{\psi}_{n,n+1}(j_{n+1}),\qquad j'_n=\overline{\psi}_{n,n+1}(j'_{n+1}) \]
\NFolio{10}{256}folgt ferner, daß die Beziehung \(\pi_{n+1}\) die Beziehung \(\pi_n\) umfaßt. Daraus ergibt sich aber sofort, daß durch die Isomorphismen
\[ \pi_1,\pi_2,\ldots \]
eine ein-eindeutige und zwar isomorphe Beziehung zwischen \(\mathfrak L\) und \(\mathfrak L'\) hergestellt wird. Damit ist Satz 3. bewiesen.

Wir wollen jetzt, auch wenn \(m\) eine unendliche \(G\)-Zahl ist, mit \(\mathfrak E_{p,m}\) einen absolut algebraischen Körper von der Charakteristik \(p\) und vom Grade \(m\) bezeichnen. Der Grad \(m\) wurde erklärt als das kleinste gemeinsame Vielfache der Grade der endlichen in \(\mathfrak E_{p,m}\) enthaltenen Körper oder, was dasselbe besagt, der Grade der Elemente von \(\mathfrak E_{p,m}\); und das System dieser Grade ist identisch mit dem System der in \(m\) aufgehenden natürlichen Zahlen. Auf Grund hiervon zeigt man leicht:

4. \emph{Adjungiert man dem Primkörper \(\mathfrak P_p\) ein System \(\mathfrak S\) von algebraischen Elementen, so entsteht ein absolut algebraischer Körper \(\mathfrak E_{p,m}\), dessen Grad \(m\) gleich dem kleinsten gemeinsamen Vielfachen der Grade der Elemente von \(\mathfrak S\) ist.}

Es sei nämlich \(m'\) dieses kleinste gemeinsame Vielfache. Dann ist \(m\) als kleinstes gemeinsames Vielfaches der Grade \emph{aller} Elemente von \(\mathfrak E_{p,m}\) durch \(m'\) teilbar. Ist nun zunächst \(\mathfrak S\) ein endliches System, so ist \(\mathfrak E_{p,m}=\mathfrak P_p(\mathfrak S)\) ein endlicher Körper und enthält einen Körper \(\mathfrak E_{p,m'}\). Diesem gehören aber alle Elemente von \(\mathfrak E_{p,m}\) an, deren Grad in \(m'\) aufgeht. Da hierzu alle Elemente von \(\mathfrak S\) gehören, so wird \(\mathfrak E_{p,m'}=\mathfrak E_{p,m}\), also \(m'=m\). --- Ist das System \(\mathfrak S\) unendlich, \(\alpha\) ein Element von \(\mathfrak E_{p,m}\), \(n\) sein Grad, so kann man ein endliches Teilsystem \(\mathfrak S'\) von \(\mathfrak S\) derart bestimmen, daß \(\alpha\) in dem endlichen Körper \(\mathfrak P_p(\mathfrak S')\) enthalten ist. \(n\) geht dann in dem Grade von \(\mathfrak P_p(\mathfrak S')\) auf, und dieser ist nach dem vorangehenden gleich dem kleinsten gemeinsamen Vielfachen der Grade der Elemente von \(\mathfrak S'\), also Divisor von \(m'\). Somit geht \(n\) in \(m'\) auf, und \(m'\) ist also das kleinste gemeinsame Vielfache nicht nur der Grade der Elemente von \(\mathfrak S\), sondern aller Elemente von \(\mathfrak E_{p,m}\). Also ist wieder \(m'=m\).

Enthält ein Körper \(\mathfrak K\) einen Körper \(\mathfrak E_{p,m}\) und geht die natürliche Zahl \(n\) in \(m\) auf, so enthält \(\mathfrak E_{p,m}\) einen endlichen Körper \(\mathfrak E_{p,n}\) und dieser alle in \(\mathfrak K\) vorkommenden Elemente vom Grade \(n\) (§ 15, 5.). Andererseits muß der Grad jedes Elementes von \(\mathfrak E_{p,m}\) in \(m\) aufgehen. \(\mathfrak E_{p,m}\) besteht also \NFolio{10}{257}aus allen absolut algebraischen Elementen von \(\mathfrak K\), deren Grad in \(m\) aufgeht. Dies ist der Satz § 15, 5. in seiner Ausdehnung auf alle absolut algebraischen Körper von Primzahlcharakteristik. Aus ihm ergibt sich sofort, daß auch die Sätze 2., 3., 4., 8. des § 15 allgemein im Bereiche der absolut algebraischen Körper von Primzahlcharakteristik bestehen.

Es seien \(m\) und \(m'\) zwei \(G\)-Zahlen, \(m\) teilbar durch \(m'\). Dann enthält ein Körper \(\mathfrak E_{p,m}\) einen Körper \(\mathfrak E_{p,m'}\). Es sei nun \(\alpha\) ein Element von \(\mathfrak E_{p,m}\), \(n\) sein absoluter Grad. Der absolute Grad des Körpers \(\mathfrak E_{p,m'}(\alpha)\) ist dann nach 4. gleich dem kleinsten gemeinsamen Vielfachen \(v\) von \(m'\) und \(n\). Ist nun \(m'\) endlich, so wird \(v=[\mathfrak E_{p,m'}(\alpha):\mathfrak P]=[\alpha:\mathfrak E_{p,m'}]\cdot m'\), \([\alpha:\mathfrak E_{p,m'}]=\frac{v}{m'}\), oder schließlich
\[[\alpha:\mathfrak E_{p,m'}]=\frac{n}{(n,m')}, \tag{9.}\]
wo wieder \((n,m')\) den größten gemeinsamen Teiler von \(n\) und \(m'\) bezeichnet. Dieselbe Gleichung gilt aber auch, wenn \(m'\) keine natürliche Zahl ist. Denn bezeichnet in diesem Falle \(\nu\) irgendeine in \(m'\) aufgehende natürliche Zahl, so enthält \(\mathfrak E_{p,m'}\) einen Teilkörper \(\mathfrak E_{p,\nu}\), und man hat zufolge (9.)
\[ [\alpha:\mathfrak E_{p,m'}]\le [\alpha:\mathfrak E_{p,\nu}] =\frac{n}{(n,\nu)}. \]
Andererseits kann \(\nu\) so gewählt werden, daß \([\alpha:\mathfrak E_{p,m'}]=\frac{n}{(n,\nu)}\) wird. Denn die irreduzible Funktion \(f(x)\) aus \(\mathfrak E_{p,m'}\), welche \(\alpha\) zur Nullstelle hat, gehört einem \emph{endlichen} Körper an, demjenigen nämlich, welcher aus \(\mathfrak P\) durch Adjunktion der Koeffizienten von \(f(x)\) hervorgeht. Ist \(\nu\) der Grad dieses Körpers, so wird \([\alpha:\mathfrak E_{p,m'}]=[\alpha:\mathfrak E_{p,\nu}]=\frac{n}{(n,\nu)}\). Daher ist \([\alpha:\mathfrak E_{p,m'}]\) gleich dem Minimum des Ausdrucks \(\frac{n}{(n,\nu)}\), und dieses tritt dann ein, wenn \((n,\nu)\) sein Maximum erreicht. Dieses kann, da \(\nu\) Teiler von \(m'\) sein soll, nicht \(>(n,m')\) sein, aber dieser Wert wird auch erreicht, nämlich für \(\nu=(n,m')\). Daher gilt die Gleichung (9.) allgemein.

Wir betrachten jetzt die Körper \(\mathfrak E_{p,k}\) zwischen \(\mathfrak E_{p,m'}\) und \(\mathfrak E_{p,m}\). Jede \(G\)-Zahl \(k\), die Vielfaches von \(m'\) und Teiler von \(m\) ist, stellt den Grad eines solchen Körpers dar. Ist derselbe in bezug auf \(\mathfrak E_{p,m'}\) endlich, so ist er auch einfach (§ 11, 5.; § 12, 5.). Ist alsdann \(\alpha\) ein in bezug \NFolio{10}{258}auf \(\mathfrak E_{p,m'}\) primitives Element von \(\mathfrak E_{p,k}\), \(n\) sein absoluter Grad, so ist nach dem vorangehenden
\[ [\mathfrak E_{p,k}:\mathfrak E_{p,m'}]=\frac{n}{(n,m')}. \]
Werden alle in bezug auf \(\mathfrak E_{p,m'}\) endlichen Körper \(\mathfrak E_{p,k}\) in Betracht gezogen, so kann \(n\) jede in \(m\) aufgehende natürliche Zahl sein. Die Gesamtheit aller Zahlen von der Form \(\frac{n}{(n,m')}\) ist aber (wie sich aus der oben gegebenen Definition des Quotienten zweier \(G\)-Zahlen sofort ergibt) identisch mit der Gesamtheit aller natürlichen in \(\frac{m}{m'}\) aufgehenden Zahlen und hat also \(\frac{m}{m'}\) zum kleinsten gemeinsamen Vielfachen. Ist daher \(\mathfrak E_{p,m}\) in bezug auf \(\mathfrak E_{p,m'}\) endlich, so ist \(\frac{m}{m'}\) eine natürliche Zahl, und umgekehrt; und es wird in diesem Falle
\[ [\mathfrak E_{p,m}:\mathfrak E_{p,m'}]=\frac{m}{m'}. \]
Es wird sich deshalb empfehlen, diese Gleichung als Definition des Relativgrades aufzustellen für die Fälle, in denen \(\frac{m}{m'}\) nicht endlich ist. Setzen wir nun für \(k\) alle in \(m\) aufgehenden Vielfachen von \(m'\), so stellt \(\frac{k}{m'}\) alle Divisoren von \(\frac{m}{m'}\), und zwar jeden einmal, dar. Daraus ergibt sich:

5. \emph{Ist \(\mathfrak E_{p,m'}\) Teilkörper von \(\mathfrak E_{p,m}\), so sind die in bezug auf \(\mathfrak E_{p,m'}\) genommenen Grade der Körper zwischen \(\mathfrak E_{p,m'}\) und \(\mathfrak E_{p,m}\) Divisoren von \(\frac{m}{m'}\); jeder Divisor von \(\frac{m}{m'}\) stellt den Relativgrad eines und nur eines solchen Körpers dar.}

Es sei
\[ m=\prod q_i^{\varkappa_i}, \]
\(\varphi(x)\) eine irreduzible Funktion in einem Körper \(\mathfrak E_{p,m}\), \(n\) ihr Grad. Durch Adjunktion einer Nullstelle von \(\varphi(x)\) wird \(\mathfrak E_{p,m}\) zu einem Körper \(\mathfrak E_{p,\mu}\) erweitert, und es ist \(n=\frac{\mu}{m}\). Hieraus folgt, daß \(n\) keinen Primfaktor \(q_i\) enthalten kann, dessen Exponent \(\varkappa_i\) in der Zerlegung von \(m\) gleich \(\infty\) ist. Ist andererseits \(n\) eine natürliche Zahl, welche keinen solchen Primfaktor enthält, so kann man \(\mu\) so bestimmen, daß \(\frac{\mu}{m}=n\) wird. Ein Körper \(\mathfrak E_{p,\mu}\) ist dann in bezug auf seinen Teilkörper \(\mathfrak E_{p,m}\) einfach und jedes primitive Element Nullstelle einer in \(\mathfrak E_{p,m}\) irreduziblen Funktion vom Grade \(n\). Also:

\NFolio{10}{259}6. \emph{In einem Körper \(\mathfrak E_{p,m}\) gibt es irreduzible Funktionen aller und nur der (endlichen) Grade \(n\), welche nur solche Primfaktoren \(q_i\) enthalten, deren Exponent \(\varkappa_i\) in}
\[ m=\prod q_i^{\varkappa_i} \]
\emph{endlich ist.}

Noch eine Bemerkung möge hier Platz finden. Man kann die bisherigen (und ebenso die folgenden) Untersuchungen über algebraische Erweiterungen auch in Kroneckerscher Ausdrucksform mit Hilfe von Modulsystemen darstellen, doch muß man alsdann diesen Begriff dadurch erweitern, daß man auch ganze ganzzahlige Funktionen von unendlich vielen Unbestimmten in den Kreis der Betrachtungen zieht. Als solche Unbestimmte haben wir dann die oben eingeführten Elemente \(j_1,j_2,\ldots\) zu deuten, während \(\varphi_n(x)\) und \(\psi_{d,n}(x)\) als ganze ganzzahlige mod. \(p\) reduzierte Funktionen einer weiteren Unbestimmten \(x\) aufzufassen sind. Es sei nun wieder \(m\) eine beliebige \(G\)-Zahl, \(r_1,r_2,\ldots\) eine zugehörige Folge natürlicher Zahlen von der früher bezeichneten Art, und es werde \(\overline{\varphi}_n\), \(\overline{\psi}_{n,n+1}\) für \(\varphi_{r_n}\), \(\psi_{r_n,r_{n+1}}\) geschrieben. Es bezeichne ferner \(S\) das System aller ganzen ganzzahligen Funktionen der Unbestimmten \(j\) (dies ist natürlich so zu verstehen, daß jedes einzelne Element von \(S\) immer nur eine endliche Anzahl dieser Unbestimmten enthalten soll), \(T\) das Teilsystem von \(S\), welches aus den Funktionen
\[ p;\quad \overline{\varphi}_1(j_1),\quad \overline{\varphi}_2(j_2),\ldots;\quad \overline{\psi}_{1,2}(j_2)-j_1,\quad \overline{\psi}_{2,3}(j_3)-j_2,\ldots \]
besteht. Durch \(T\) wird ein „\emph{Modulsystem \(M\)}“ definiert. Zwei Elemente aus \(S\) heißen kongruent modulo \(M\), wenn ihre Differenz in der Form
\[ A_1B_1+A_2B_2+\cdots+A_\nu B_\nu \]
darstellbar ist, wo \(A_1,A_2,\ldots A_\nu\) Elemente aus \(S\) und \(B_1,B_2,\ldots B_\nu\) Elemente aus \(T\) sind. Nunmehr zerfällt jede ganze ganzzahlige mod. \(p\) reduzierte Funktion von \(x\), deren Grad in \(m\) aufgeht, mod. \(M\) auf eine bestimmte Weise in Linearfaktoren, deren Koeffizienten Elemente aus \(S\) sind, und die Restklassen des Modulsystems \(M\) innerhalb \(S\) bilden einen Körper vom Typus \(\mathfrak E_{p,m}\). Nimmt man
\[ m=\prod q_i^\infty, \]
so zerfällt jede ganze Funktion von \(x\), deren Koeffizienten zu \(S\) gehören, mod. \(M\) in Linearfaktoren (s. § 17.).

\section*{§ 17. Algebraisch abgeschlossene Körper.}

\NFolio{10}{260}In § 8. haben wir die Aufgabe behandelt: \emph{In einem Körper \(\mathfrak K\) ist eine ganze Funktion \(f(x)\) gegeben; gesucht ist ein Erweiterungskörper \(\mathfrak L\), in welchem \(f(x)\) vollständig zerfällt.} Wir können uns nun aber auch die wesentlich weitergehende Aufgabe stellen, \emph{zu dem Körper \(\mathfrak K\) eine solche Erweiterung \(\mathfrak L\) zu finden, in welcher \emph{jede} Funktion aus \(\mathfrak K\) zerfällt.} Der vorangehende Paragraph enthält die Lösung dieses Problems für den Fall des Primkörpers \(\mathfrak P_{p}\). Setzen wir nämlich
\[ m=\prod q_{i}^{\infty},\quad\mathfrak E_{p,m}=\mathfrak A_{p}, \]
so ist \(m\) durch jede natürliche Zahl \(n\) teilbar, und es muß daher in \(\mathfrak A_{p}\) jede irreduzible und also auch jede reduzible Funktion aus \(\mathfrak P_{p}\) vollständig zerfallen.\footnote{Von einem solchen Körper spricht L. E. Dickson (Transactions of the American Math. Soc. 8 (1907), p. 389). Er erklärt ihn aber unkorrekt als Gesamtheit aller Galoisschen Felder, die zur Primzahl \(p\) gehören (Galoissches Feld = endlicher Körper bzw. Typus eines solchen); ein Existenzbeweis wird nicht erbracht.} Aus § 16, 6. ist aber weiter zu ersehen, daß in \(\mathfrak A_{p}\) nur irreduzible Funktionen vom Grade \(1\) existieren. \(\mathfrak A_{p}\) gehört demnach zu jener besonderen Art von Körpern, die wir (§ 7.) als abgeschlossene bezeichnet haben. Diese sind natürlich für die hier berührte Frage von der größten Wichtigkeit, und wir stellen deshalb hier einige einfache auf dieselben bezügliche Sätze zusammen.

1. \emph{Ist \(\mathfrak L\) eine algebraische Erweiterung eines Körpers \(\mathfrak K\) und zerfällt jede ganze Funktion aus \(\mathfrak K\) im Körper \(\mathfrak L\) in Linearfaktoren, so ist \(\mathfrak L\) algebraisch abgeschlossen.}

Es sei nämlich \(\varphi(x)\) eine irreduzible Funktion aus \(\mathfrak L\), \(j\) eine Nullstelle, die \(\varphi(x)\) in \(\mathfrak L\) oder einem Erweiterungskörper von \(\mathfrak L\) besitzt. Dann ist \(\mathfrak L(j)\) algebraisch in bezug auf \(\mathfrak L\), also auch in bezug auf \(\mathfrak K\), und \(j\) Nullstelle einer ganzen Funktion \(f(x)\) aus \(\mathfrak K\). Da diese in \(\mathfrak L\) in Linearfaktoren zerfällt, in \(\mathfrak L(j)\) aber den Linearfaktor \(x-j\) hat, so ist \(j\) Element von \(\mathfrak L\), mithin \(\varphi(x)\) vom Grade \(1\), womit Satz 1. bewiesen ist.

Es sei \(\mathfrak L\) ein algebraisch abgeschlossener Körper, \(\mathfrak K\) ein Teilkörper von \(\mathfrak L\), \(\mathfrak A\) der Körper zwischen \(\mathfrak K\) und \(\mathfrak L\), welcher die in bezug auf \(\mathfrak K\) algebraischen Elemente umfaßt. Eine beliebige Funktion \(\varphi(x)\) aus \(\mathfrak A\) zerfällt \NFolio{10}{261}dann in \(\mathfrak L\) in Linearfaktoren, ihre Nullstellen sind in bezug auf \(\mathfrak A\), also auch in bezug auf \(\mathfrak K\) algebraisch, mithin Elemente von \(\mathfrak A\). Somit zerfällt \(\varphi(x)\) schon in \(\mathfrak A\) vollständig, der Körper \(\mathfrak A\) ist also algebraisch abgeschlossen. --- Ist \(\mathfrak T\) ein Körper zwischen \(\mathfrak K\) und \(\mathfrak L\), \(\alpha\) ein Element aus \(\mathfrak A\), \(\psi(x)\) die irreduzible Funktion aus \(\mathfrak K\) mit der Nullstelle \(\alpha\), so gehört \(\psi(x)\) auch zum Körper \(\mathfrak T\), und wenn \(\mathfrak T\) algebraisch abgeschlossen ist, so zerfällt \(\psi(x)\) in \(\mathfrak T\) in Linearfaktoren, \(\alpha\) ist Element, also \(\mathfrak A\) Teilkörper von \(\mathfrak T\). Somit erweist sich \(\mathfrak A\) als \emph{kleinster} algebraisch abgeschlossener Körper zwischen \(\mathfrak K\) und \(\mathfrak L\), er ist in allen andern solchen Körpern enthalten. Soll \(\mathfrak L\) selbst eine möglichst kleine algebraisch abgeschlossene Erweiterung von \(\mathfrak K\) sein, so muß \(\mathfrak L=\mathfrak A\) sein. Also:

2. \emph{In jeder Erweiterung \(\mathfrak L\) eines Körpers \(\mathfrak K\), die einen algebraisch abgeschlossenen Körper darstellt, ist eine kleinste derartige Erweiterung enthalten; sie ist vor allen andern dadurch ausgezeichnet, daß sie algebraisch ist.}

Nehmen wir in den voranstehenden Betrachtungen für \(\mathfrak K\) den in \(\mathfrak L\) enthaltenen Primkörper \(\mathfrak P\), so wird \(\mathfrak A\) ein absolut algebraischer Körper und besteht aus allen absolut algebraischen Elementen von \(\mathfrak L\). Ist die Charakteristik von \(\mathfrak L\) eine Primzahl \(p\), so hat auch \(\mathfrak A\) diese Charakteristik, ist also ein Körper \(\mathfrak E_{p,m}\). Da jede irreduzible Funktion aus \(\mathfrak P_{p}\) in \(\mathfrak E_{p,m}\) zerfällt, so muß \(m\) durch jede natürliche Zahl teilbar sein, woraus
\[ m=\prod q_{i}^{\infty},\quad\mathfrak E_{p,m}=\mathfrak A_{p} \]
folgt. Also:

3. \emph{In jedem algebraisch abgeschlossenen Körper \(\mathfrak L\) von der Charakteristik \(p\) ist ein Körper vom Typus \(\mathfrak A_{p}\) enthalten; er besteht aus allen absolut algebraischen Elementen von \(\mathfrak L\).}

Analoges gilt für Körper von der Charakteristik \(0\). Indem wir uns zunächst auf bekannte Tatsachen berufen, bemerken wir, daß der Körper aller algebraischen Zahlen algebraisch abgeschlossen ist, und daß er eine algebraische Erweiterung des Körpers der rationalen Zahlen darstellt. Für diesen Typus gebrauchen wir wie früher das Zeichen \(\mathfrak P_{0}\), für jenen führen wir das Zeichen \(\mathfrak A_{0}\) ein. Zum Körper aller algebraischen Zahlen gelangt man gewöhnlich, indem man dieselben als spezielle komplexe Zahlen ansieht. Aber auch ohne die allgemeinen komplexen Zahlen zu Hilfe zu nehmen, kann man, wie von \(\mathfrak P_{p}\) zu \(\mathfrak A_{p}\), so von \(\mathfrak P_{0}\) zu einem absolut algebraischen und \NFolio{10}{262}algebraisch abgeschlossenen Körper gelangen, indem man eine unendliche Folge von Körpern
\[ \mathfrak K_{0}=\mathfrak P_{0},\mathfrak K_{1},\mathfrak K_{2},\ldots \]
definiert, deren jeder einzelne die vorangehenden umfaßt und in bezug auf \(\mathfrak P_{0}\) noch endlich ist, und deren Elemente in ihrer Gesamtheit einen algebraisch abgeschlossenen Körper repräsentieren. Auch hier gelingt mit Benutzung des Auswahlprinzipes der Nachweis, daß \(\mathfrak A_{0}\) der einzige Typus der verlangten Art ist. Daher gilt Satz 3. auch für die Charakteristik \(0\).

Wir gehen auf diese speziellen Untersuchungen nicht weiter ein, werden vielmehr ganz allgemein nachweisen, \emph{daß jeder Körper \(\mathfrak K\) zu einem algebraisch abgeschlossenen Körper erweitert werden kann, und daß die Aufgabe, eine solche Erweiterung zu finden, im wesentlichen nur eine Lösung hat, wenn man noch fordert, daß die Erweiterung möglichst klein, oder} --- was nach 2. auf dasselbe hinauskommt, --- \emph{daß sie algebraisch sein soll.}

\section*{§ 18. Beziehungen zwischen Systemen ganzer Funktionen und Erweiterungskörpern.}

Bei den Untersuchungen dieses Paragraphen denken wir uns einen beliebig gewählten Körper \(\mathfrak K\) zugrunde gelegt. Wir betrachten Systeme ganzer Funktionen einer Unbestimmten \(x\) mit Koeffizienten aus \(\mathfrak K\). Solche Funktionen sind stets gemeint, wenn von Funktionensystemen schlechthin die Rede ist; ebenso beziehen sich Ausdrücke wie „Erweiterungskörper“, „Normalfunktion“ u. s. f. stets auf den Grundkörper \(\mathfrak K\).

Ist \(\mathfrak L\) ein Erweiterungskörper, \(S\) ein System von endlich oder unendlich vielen Funktionen, die in \(\mathfrak L\) vollständig zerfallen, so ist in \(\mathfrak L\) eine bestimmte Erweiterung \(\mathfrak L'\) enthalten, die zur vollständigen Zerlegung der Funktionen aus \(S\) gerade hinreicht. Es wird nämlich \(\mathfrak L'=\mathfrak K(\mathfrak T)\), wo \(\mathfrak T\) das System der Nullstellen bezeichnet, welche die Funktionen des Systems \(S\) innerhalb \(\mathfrak L\) besitzen.

Bezeichnet \(S\) irgendein endliches Funktionensystem, so gibt es (s. d. Schluß von § 8) stets Erweiterungskörper, in denen die Funktionen aus \(S\) vollständig zerfallen. Wir stellen nun die Definition auf:

\emph{Definition 1.} Eine Funktion \(\varphi(x)\) heißt \emph{dem endlichen Funktionensystem \(S\) untergeordnet}, wenn sie in jedem Erweiterungskörper, in welchem die Funktionen aus \(S\) vollständig zerfallen, ebenfalls vollständig zerfällt.

\NFolio{10}{263}Es ergibt sich sogleich:

1. \emph{Die Funktion \(\varphi(x)\) ist dem endlichen System \(S\) untergeordnet, sobald sie in irgendeinem Erweiterungskörper \(\mathfrak L_{1}\), der zur vollständigen Zerfällung des Systems \(S\) gerade hinreicht, ebenfalls zerfällt.}

Denn ist \(\mathfrak L_{2}\) irgendeine zweite Erweiterung, innerhalb deren \(S\) vollständig zerfällt, so enthält \(\mathfrak L_{2}\) eine Erweiterung \(\mathfrak L_{2}'\), welche zur vollständigen Zerfällung von \(S\) gerade hinreicht. Nach § 8, 2. sind \(\mathfrak L_{1}\) und \(\mathfrak L_{2}'\) äquivalente Erweiterungen, und da \(\varphi(x)\) in \(\mathfrak L_{1}\) vollständig zerfällt, so auch in \(\mathfrak L_{2}'\) und mithin in \(\mathfrak L_{2}\).

Es stände nun nichts im Wege, die Definition 1. auch für den Fall gelten zu lassen, daß das System \(S\) aus unendlich vielen Funktionen besteht, wenn schon bewiesen wäre, daß auch in diesem Falle Erweiterungskörper, in denen die Funktionen von \(S\) vollständig zerfallen, existieren. So aber sind wir auf eine andere Definition angewiesen. Zu einer solchen gelangen wir, indem wir von der Bemerkung ausgehen, daß im Falle eines endlichen Systems \(S\) eine Funktion \(\varphi(x)\), welche einem Teilsystem von \(S\) untergeordnet ist, auch \(S\) selbst untergeordnet ist.

\emph{Definition 2.} Eine Funktion \(\varphi(x)\) heißt \emph{dem unendlichen System \(S\) untergeordnet}, wenn sie irgendeinem \emph{endlichen} Teilsystem von \(S\) untergeordnet ist. --- Sind \(S_{1},S_{2}\) irgend zwei Funktionensysteme, so sagen wir, \emph{\(S_{1}\) ist \(S_{2}\) untergeordnet}, wenn jede Funktion aus \(S_{1}\) dem System \(S_{2}\) untergeordnet ist.

Es gilt dann der Satz:

2. \emph{Ist das System \(S_{1}\) dem System \(S_{2}\), dieses dem System \(S_{3}\) untergeordnet, so ist \(S_{1}\) dem System \(S_{3}\) untergeordnet.}

Eine beliebige Funktion \(\varphi(x)\) aus \(S_{1}\) ist nämlich einem endlichen Teilsystem \(S_{2}'\) von \(S_{2}\), dieses einem endlichen Teilsystem \(S_{3}'\) von \(S_{3}\) untergeordnet (Def. 2.). Da \(S_{3}'\) endlich ist, so existieren Erweiterungen, innerhalb deren alle Funktionen von \(S_{3}'\) vollständig zerfallen. In einer jeden solchen Erweiterung zerfallen die Funktionen von \(S_{2}'\), zerfällt also auch \(\varphi(x)\) vollständig (Def. 1.). Mithin ist \(\varphi(x)\) dem System \(S_{3}'\), also auch dem System \(S_{3}\) untergeordnet, womit 2. bewiesen ist.

\emph{Definition 3.} Zwei Funktionensysteme heißen äquivalent, wenn jedes dem andern untergeordnet ist.

Aus den vorangehenden Definitionen und Sätzen ergibt sich sofort, daß jedes Funktionensystem sich selbst äquivalent ist; daß zwei Funktionensysteme\NFolio{10}{264} , die einem dritten äquivalent sind, einander äquivalent sind, daß jedes System von endlich vielen Funktionen dem Produkt dieser Funktionen äquivalent ist.

\emph{Definition 4.} Ein Funktionensystem \(S\) soll \emph{vollständig} heißen, wenn jede \(S\) untergeordnete Funktion zu \(S\) gehört.

Ist \(S\) ein beliebiges System, so muß ein System \(S'\), wenn es vollständig und zu \(S\) äquivalent sein soll, nur solche Funktionen enthalten, die \(S\) untergeordnet sind, diese aber auch alle. Andererseits sieht man sofort, daß das System aller \(S\) untergeordneten Funktionen in der Tat zu \(S\) äquivalent und vollständig ist. Es ist also jedes System \(S\) genau \emph{einem} vollständigen System äquivalent. Das \emph{kleinste} vollständige System wird offenbar von den Funktionen gebildet, die in \(\mathfrak K\) selbst vollständig zerfallen, das \emph{größte} von der Gesamtheit aller Funktionen aus \(\mathfrak K\). Ferner ist evident, daß der Durchschnitt zweier vollständiger Systeme oder auch eines beliebigen Systems von endlich oder unendlich vielen vollständigen Systemen wieder ein vollständiges System ist.

An diese Sätze reihen sich einige andere, welche Beziehungen zwischen Funktionensystemen und zugehörigen Zerlegungskörpern ausdrücken. Zunächst ergibt sich aus den vorangehenden Definitionen und Sätzen ohne weiteres:

3. \emph{Ist \(\mathfrak L\) eine Erweiterung von \(\mathfrak K\), \(S\) ein Funktionensystem, welches in \(\mathfrak L\) vollständig zerfällt, so zerfällt auch jedes \(S\) untergeordnete System \(S'\) in \(\mathfrak L\) vollständig, und wenn \(S\) und \(S'\) äquivalent sind und die Erweiterung \(\mathfrak L\) zur vollständigen Zerfällung von \(S\) gerade hinreicht, so ist sie auch zur vollständigen Zerfällung von \(S'\) gerade hinreichend.}

Dieser Satz zeigt, daß bei den Fragen nach der Existenz und den Eigenschaften solcher Erweiterungen, in denen ein gegebenes Funktionensystem zerfällt, dieses durch irgendein äquivalentes ersetzt werden darf.

Wir beweisen ferner:

4. \emph{Ist die Erweiterung \(\mathfrak N\) gerade hinreichend, um das Funktionensystem \(S\) vollständig zu zerlegen, so ist sie normal, und jede Funktion, die in \(\mathfrak N\) vollständig zerfällt, ist dem System \(S\) untergeordnet.}

Beweis: Es sei \(\mathfrak T\) das System derjenigen Elemente aus \(\mathfrak N\), welche Nullstellen von Funktionen aus \(S\) sind. Dann folgt aus unserer Voraussetzung, daß \(\mathfrak N=\mathfrak K(\mathfrak T)\) ist. Es bezeichne nun \(\varphi(x)\) irgendeine irreduzible \NFolio{10}{265}Funktion aus \(\mathfrak K\), die in \(\mathfrak N\) eine Nullstelle \(\alpha\) besitzt. Dann kann man ein endliches Teilsystem \(\mathfrak T'\) von \(\mathfrak T\) angeben derart, daß \(\alpha\) schon dem Körper \(\mathfrak K(\mathfrak T')\) angehört, und, weil \(\mathfrak T'\) endlich ist, ein endliches Teilsystem \(S'\) von \(S\) derart, daß die Elemente aus \(\mathfrak T'\) Nullstellen von Funktionen aus \(S'\) sind. Bezeichnet \(\mathfrak T''\) das System aller Nullstellen der Funktionen aus \(S'\), so enthält auch der Erweiterungskörper \(\mathfrak N'=\mathfrak K(\mathfrak T'')\) das Element \(\alpha\) und reicht gerade hin, die Funktionen aus \(S'\) vollständig zu zerlegen. Daher ist \(\mathfrak N'\), weil \(S'\) ein endliches System ist, nach § 8, 6. in bezug auf \(\mathfrak K\) normal, und die Funktion \(\varphi(x)\) muß also in \(\mathfrak N'\) und somit in \(\mathfrak N\) vollständig zerfallen. Damit ist aber gezeigt, daß die algebraische Erweiterung \(\mathfrak N=\mathfrak K(\mathfrak T)\) ebenfalls normal ist. Sodann folgt aus dem Umstande, daß \(\varphi(x)\) in dem Körper \(\mathfrak N'\), der zur vollständigen Zerfällung des endlichen Systems \(S'\) gerade hinreicht, ebenfalls zerfällt, daß \(\varphi(x)\) dem System \(S'\) untergeordnet ist (Satz 1.). \(\varphi(x)\) ist demnach auch \(S\) untergeordnet. Ist endlich \(f(x)\) irgendeine in \(\mathfrak N\) vollständig zerfallende Funktion, so ist nach dem vorangehenden jeder irreduzible Faktor von \(f(x)\) dem System \(S\) untergeordnet; daher gilt dasselbe von \(f(x)\) selbst. Damit ist Satz 4. bewiesen. --- Aus demselben geht hervor, daß wenn für ein System \(S\) die Existenz eines Erweiterungskörpers, in welchem \(S\) vollständig zerfällt, einmal feststeht, für dieses System \(S\) die beiden Definitionen 1. und 2. auf dasselbe hinauskommen.

5. \emph{Die Gesamtheit \(S\) aller Funktionen, die in einem Erweiterungskörper \(\mathfrak N\) vollständig zerfallen, stellt ein vollständiges System dar, und wenn die Erweiterung normal ist, so ist sie zur vollständigen Zerfällung von \(S\) gerade hinreichend.}

Eine Funktion \(\varphi(x)\) nämlich, welche \(S\) untergeordnet ist, muß in \(\mathfrak N\) vollständig zerfallen, gehört also zu \(S\), d. h. das System \(S\) ist vollständig. Bezeichnet ferner \(\mathfrak T\) das System der Elemente von \(\mathfrak N\), welche Nullstellen von Funktionen aus \(S\) sind, so reicht die in \(\mathfrak N\) enthaltene Erweiterung \(\mathfrak K(\mathfrak T)\) zur Zerfällung von \(S\) gerade hin. Ist nun \(\mathfrak N\) normal, also auch algebraisch, so ist jedes Element \(\alpha\) aus \(\mathfrak N\) Nullstelle einer in \(\mathfrak K\) irreduziblen Funktion \(\varphi(x)\), die in \(\mathfrak N\) vollständig zerfällt, also zu \(S\) gehört. Daher ist \(\alpha\) Element von \(\mathfrak T\), mithin von \(\mathfrak K(\mathfrak T)\), und es wird \(\mathfrak N=\mathfrak K(\mathfrak T)\), womit 5. bewiesen ist.

Wir schließen diese Untersuchungen mit dem Beweise des Satzes:

\NFolio{10}{266}6. \emph{Jedes Funktionensystem \(S\) ist einem System von Normalfunktionen äquivalent.}

Beweis: (Vgl. § 13, 3.). Es bestehe \(S\) zunächst aus einer einzigen irreduziblen Funktion \(\varphi(x)\), und es bezeichne \(\mathfrak N\) eine Erweiterung, welche zur vollständigen Zerlegung von \(\varphi(x)\) gerade hinreicht. Dann ist \(\mathfrak N\) Normalkörper. Besitzt \(\mathfrak N\) ein primitives Element \(\alpha\), so ist die in \(\mathfrak K\) irreduzible Funktion \(\psi(x)\), welche \(\alpha\) zur Nullstelle hat, normal und mit \(\varphi(x)\) äquivalent. Besitzt \(\mathfrak N\) kein primitives Element, so muß \(\mathfrak K\) ein unvollkommener Körper sein und \(\varphi(x)\) einen Exponenten \(f>0\) haben (§ 13, 7.). Es sei
\[ \varphi(x)=x^{np^{f}}+a_{1}x^{(n-1)p^{f}}+\cdots +a_{n}. \]
Die Funktion \(\varphi(x)\) ist dann in dem Körper \(\mathfrak N\), in dem sie zerfällt, \(p^{f}\)-te Potenz einer andern Funktion
\[ \chi(x)=(x-\gamma_{1})\cdots (x-\gamma_{n})=x^{n}+b_{1}x^{n-1}+\cdots +b_{n}, \]
und aus \(\varphi(x)=(\chi(x))^{p^{f}}\) folgt
\[ a_{k}=b_{k}^{p^{f}}.\qquad(k=1,\ldots n) \]
\(\varphi(x)\) hat die Nullstellen \(\gamma_{1},\gamma_{2},\ldots ,\gamma_{n}\), während die Funktion
\[ \overline{\varphi}(x)=x^{n}+a_{1}x^{n-1}+\cdots +a_{n}, \]
die eine irreduzible Funktion erster Art ist, die Nullstellen \(\gamma_{1}^{p^{f}},\gamma_{2}^{p^{f}},\ldots ,\gamma_{n}^{p^{f}}\) hat. Diese sind voneinander verschieden, dasselbe gilt also auch für \(\gamma_{1},\gamma_{2},\ldots ,\gamma_{n}\). Aus \(a_{k}=b_{k}^{p^{f}}\) folgt \(x^{p^{f}}-a_{k}=(x-b_{k})^{p^{f}}\). Die irreduzible Funktion aus \(\mathfrak K\) mit der Nullstelle \(b_{k}\) hat daher die Form
\[ (x-b_{k})^{p^{f_{k}}}\qquad(0\le f_{k}\le f;\ k=1,\ldots n) \]
und ist Normalfunktion. Der Körper \(\mathfrak N'=\mathfrak K(\gamma_{1}^{p^{f}},\gamma_{2}^{p^{f}},\ldots ,\gamma_{n}^{p^{f}})\), welcher zur vollständigen Zerfällung von \(\overline{\varphi}(x)\) gerade hinreicht, ist normal, in \(\mathfrak N\) enthalten und stellt eine endliche Erweiterung erster Art von \(\mathfrak K\) dar. Daher gibt es in \(\mathfrak N'\) primitive Elemente. Es sei \(\alpha\) ein solches und \(\overline{\psi}(x)\) die irreduzible Funktion aus \(\mathfrak K\) mit der Nullstelle \(\alpha\). Dann ist \(\overline{\psi}(x)\) eine mit \(\overline{\varphi}(x)\) äquivalente Normalfunktion. Das System \(T\) der Normalfunktionen
\[ \overline{\psi}(x),\ (x-b_{1})^{p^{f_{1}}},\ (x-b_{2})^{p^{f_{2}}},\ \ldots \ (x-b_{n})^{p^{f_{n}}} \]
\NFolio{10}{267}geht in ein äquivalentes \(T'\) über, wenn man \(\overline{\psi}(x)\) durch \(\overline{\varphi}(x)\) ersetzt. Alle diese Funktionen zerfallen in \(\mathfrak N\) vollständig, sind also der Funktion \(\varphi(x)\) untergeordnet. Ein Körper \(\mathfrak M\) zwischen \(\mathfrak K\) und \(\mathfrak N\), der zur vollständigen Zerfällung des Systems \(T'\) ausreicht, muß die Elemente \(b_{1},b_{2},\ldots ,b_{n}\), mithin die Funktion \(\chi(x)\), ferner die Nullstellen \(\gamma_{k}^{p^{f}}\) von \(\overline{\varphi}(x)\) und somit die Funktionen \(x^{p^{f}}-\gamma_{k}^{p^{f}}=(x-\gamma_{k})^{p^{f}}\) enthalten. Daher sind auch die Funktionen
\[ (\chi(x),(x-\gamma_{k})^{p^{f}})=x-\gamma_{k} \]
und also auch die Elemente \(\gamma_{k}\) in \(\mathfrak M\) enthalten, und aus \(\mathfrak N=\mathfrak K(\gamma_{1},\gamma_{2},\ldots ,\gamma_{n})\) folgt \(\mathfrak M=\mathfrak N\), daraus die Äquivalenz von \(\varphi(x)\) und \(T'\) und endlich die Äquivalenz von \(\varphi(x)\) und dem Normalfunktionensystem \(T\).

Damit ist Satz 6. für den Fall erledigt, daß \(S\) aus einer einzigen irreduziblen Funktion besteht. Es sei jetzt \(S\) ein beliebiges Funktionensystem, \(S'\) das System aller irreduziblen Faktoren der in \(S\) vorkommenden Funktionen, \(S''\) das System aller \(S'\) untergeordneten Normalfunktionen. Dann ist zunächst \(S\) mit \(S'\) äquivalent und \(S''\) dem System \(S'\) untergeordnet. Da ferner jede Funktion aus \(S'\) nach dem vorangehenden einem System von Normalfunktionen äquivalent ist, und dieses Teilsystem von \(S''\) ist, so ergibt sich die Äquivalenz von \(S'\) und \(S''\), und \(S\) ist dem Normalfunktionensystem \(S''\) äquivalent.

\section*{§ 19. Hilfsbetrachtungen aus der Mengenlehre.}

Nach Satz 5. des vorigen Paragraphen entspricht jeder normalen Erweiterung eines Körpers \(\mathfrak K\) eine Klasse äquivalenter Funktionensysteme, zu deren Zerfällung die Erweiterung gerade hinreicht, und wie sofort zu sehen ist, entspricht jeder äquivalenten Erweiterung dieselbe Systemklasse. Der Nachweis, daß umgekehrt jeder Systemklasse eine und, abgesehen von äquivalenten, nur eine normale Erweiterung entspricht, macht es notwendig, Betrachtungen aus der Mengenlehre mit heranzuziehen, und ist insbesondere ohne Benutzung des Auswahlprinzips nicht vollständig zu führen. Es folge darum hier eine kurze Zusammenstellung einiger Begriffe und Sätze aus der genannten Disziplin, die im folgenden gebraucht werden.

\NFolio{10}{268}1. \emph{Geordnete Mengen.} --- Eine Menge oder ein System von Elementen heißt nach G. Cantor \emph{geordnet}, wenn eine Festsetzung getroffen ist, derzufolge von je zwei verschiedenen Elementen \(a,b\) das eine, etwa \(a\), als das frühere (kleinere), das andere \(b\) als das spätere (größere) gilt; in Zeichen:
\[ a\prec b\ \text{ oder }\ b\succ a. \]
Die Festsetzung muß jedoch eine derartige sein, daß aus \(a\prec b\), \(b\prec c\) allemal \(a\prec c\) folgt.

2. \emph{Schnitt.} --- Werden die Elemente einer geordneten Menge \(M\) derart in zwei Teilmengen \(A,B\) eingeteilt, daß jedes Element von \(M\) einer und nur einer dieser Teilmengen angehört, und daß alle Elemente von \(A\) früher als alle von \(B\) sind, so heißt eine solche Einteilung ein \emph{Schnitt} (Dedekind), die Teilmenge \(A\) wird \emph{\Example{2}Abschnitt}, \(B\) \emph{Rest} genannt (Cantor).

3. \emph{Ordnungstypen.} --- Unter einer \emph{\Example{3}ähnlichen Abbildung} zweier geordneter Mengen \(M\) und \(N\) versteht man eine ein-eindeutige Beziehung zwischen ihren Elementen, bei welcher allemal dem früheren von zwei Elementen aus \(M\) in \(N\) wieder das frühere der beiden zugeordneten Elemente entspricht. Geordnete Mengen, welche eine solche Abbildung zulassen, werden \emph{ähnlich} oder \emph{von gleichem Ordnungstypus} genannt (Cantor).

4. \emph{Wohlgeordnete Mengen.} --- Eine Menge \(M\) heißt \emph{\Example{86}wohlgeordnet} (Cantor), wenn eine Festsetzung getroffen ist, derzufolge von je zwei Elementen \(a,b\) das eine als das frühere, das andere als das spätere gilt, und wenn diese Festsetzung eine solche ist, daß sowohl \(M\) als auch jede Teilmenge von \(M\) ein \emph{erstes} Element d. h. ein solches enthält, welches früher als jedes andere Element der Menge bzw. Teilmenge ist. --- \emph{Jede wohlgeordnete Menge ist zugleich eine geordnete;} denn wenn \(a\prec b\), \(b\prec c\) ist, so kann nicht \(a=c\) sein, weil die Fälle \(a\prec b\), \(b\prec a\) einander ausschließen; es kann auch nicht \(c\prec a\) sein, weil sonst die aus den Elementen \(a,b,c\) bestehende Menge kein erstes Element enthielte; es ist also \(a\prec c\). --- Zu den wohlgeordneten Mengen gehören auch die geordneten endlichen Mengen; sie sind dadurch charakterisiert, daß bei ihnen jede Teilmenge auch ein letztes Element besitzt.

5. \emph{\Example{58}Ordnungszahlen.} --- Die Ordnungstypen wohlgeordneter Mengen werden \emph{Ordnungszahlen} genannt, die Ordnungszahlen endlicher Mengen durch \(1,2,3,\ldots\) bezeichnet. --- \emph{Sind \(M\) und \(N\) wohlgeordnete Mengen, so hat stets einer der drei einander ausschließenden Fälle statt:}

\NFolio{10}{269}a) \emph{\(M\) und \(N\) sind ähnlich; es gibt dann eine und nur eine ähnliche Beziehung zwischen \(M\) und \(N\);}

b) \emph{\(M\) ist einem bestimmten Abschnitt von \(N\) ähnlich;}

c) \emph{\(N\) ist einem bestimmten Abschnitt von \(M\) ähnlich.}

Im ersten Falle haben \(M\) und \(N\) gleiche Ordnungszahl, im zweiten wird die Ordnungszahl von \(M\) \emph{kleiner}, im dritten \emph{größer} als die von \(N\) genannt. Es ist zweckmäßig, auch noch eine Ordnungszahl \(0\) einzuführen, welche als kleinste von allen gilt.

Jedes System von Ordnungszahlen stellt, wenn dieselben nach aufsteigender Größe geordnet werden, eine wohlgeordnete Menge dar, und insbesondere bilden die sämtlichen Ordnungszahlen inkl. \(0\), welche kleiner als eine Ordnungszahl \(\sigma\) sind (\(\sigma>0\)), eine wohlgeordnete Menge, welcher selbst die Ordnungszahl \(\sigma\) zukommt. Hat man daher eine wohlgeordnete Menge von der Ordnungszahl \(\sigma\), so empfiehlt es sich, ihre Elemente durch ein Zeichen mit Index darzustellen:
\[ a_{0},a_{1},a_{2},\ldots a_{\nu},\ldots, \]
wobei der Index \(\nu\) alle Ordnungszahlen \(0\le\nu<\sigma\) durchläuft. Jeder Ordnungszahl \(\nu\) (für \(0<\nu<\sigma\)) entspricht dann ein bestimmter Abschnitt des wohlgeordneten Systems, welcher gerade die Ordnungszahl \(\nu\) hat. Er wird von allen Elementen gebildet, welche \(a_{\nu}\) vorangehen, man nennt ihn deshalb auch den \emph{durch \(a_{\nu}\) bestimmten Abschnitt}. --- Zum Zweck einfacher Darstellung treffen wir folgende Festsetzungen: Ein wohlgeordnetes System von Elementen \(a_{\nu}\) wird mit
\[ \{a_{\nu}\}\ \text{ oder genauer }\ \{a_{\nu}\}\quad(0\le\nu<\sigma) \]
bezeichnet, wo \(\sigma\) die Ordnungszahl des Systems angibt, oder auch mit einem bloßen Buchstaben, etwa \(A\). Im letzten Falle ist unter \(A_{\nu}\) (\(0<\nu<\sigma\)) allemal der durch \(a_{\nu}\) bestimmte Abschnitt von \(A\) zu verstehen, während \(A_{\sigma}=A\) zu setzen ist.

Unter den von \(0\) verschiedenen Ordnungszahlen sind solche \emph{erster} und \emph{zweiter Art} zu unterscheiden. Eine Ordnungszahl \(\alpha\) heißt von der ersten oder zweiten Art, je nachdem eine wohlgeordnete Menge von der Ordnungszahl \(\alpha\) ein letztes Element enthält oder nicht. Da das System aller Ordnungszahlen unter \(\alpha\) selbst die Ordnungszahl \(\alpha\) hat, so gibt es, \NFolio{10}{270}wenn \(\alpha\) von erster Art ist, eine Ordnungszahl \(\beta\), welche \(\alpha\) unmittelbar vorangeht. Wir setzen \(\beta=\alpha-1\), \(\alpha=\beta+1\). Ist \(\alpha\) von der zweiten Art, so gibt es keine unmittelbar vorangehende Ordnungszahl. Diese Ordnungszahlen werden auch Limeszahlen genannt. Der Grund für diese Bezeichnung erhellt aus folgender Überlegung: Es sei \(S\) ein System von Ordnungszahlen von der Beschaffenheit, daß keine größte unter ihnen ist, also jede durch andere Zahlen desselben Systems übertroffen wird (z. B. das System aller endlichen oder aller geraden endlichen Ordnungszahlen). Es bezeichne ferner \(T\) das System aller derjenigen Ordnungszahlen, welche von irgendeiner Ordnungszahl aus \(S\) übertroffen werden. Dann ist evident, daß \(S\) in \(T\) enthalten ist, daß auch \(T\) keine größte Zahl enthält, daß, wenn \(\sigma\) irgendeine Ordnungszahl aus \(T\) ist, auch jede Ordnungszahl \(<\sigma\) zu \(T\) gehört. Dem System \(T\) kommt selbst eine Ordnungszahl \(\tau\) zu, die Limeszahl ist. Ist nun \(\sigma>0\) irgendein Element von \(T\), so bilden die Ordnungszahlen, welche \(<\sigma\) sind, einen Abschnitt von \(T\), dessen Ordnungszahl kleiner als die Ordnungszahl von \(T\) ist. D. h. es ist \(\sigma<\tau\). Andererseits muß jede Ordnungszahl \(<\tau\) zu \(T\) gehören. Denn wäre das System \(T\) nur ein Teil des Systems \(T'\) aller Ordnungszahlen \(<\tau\), so würden die zu \(T\) gehörigen Zahlen aus \(T'\) den nicht zu \(T\) gehörigen vorangehen, d. h. \(T\) wäre Abschnitt von \(T'\), und die Ordnungszahl \(\tau\) von \(T\) wäre kleiner als die von \(T'\), während doch \(T'\) als System aller Ordnungszahlen \(<\tau\) die Ordnungszahl \(\tau\) zukommen muß. Es besteht also \(T\) aus allen und nur den Ordnungszahlen \(<\tau\), und der Erklärung von \(T\) zufolge stellt nunmehr \(\tau\) die kleinste Ordnungszahl dar, welche von keiner Ordnungszahl des Systems \(S\) übertroffen wird. Eine solche Zahl existiert also für jedes System von Ordnungszahlen, welches kein Maximum besitzt, und sie wäre nach Analogie des gewöhnlichen Sprachgebrauchs als \emph{obere Grenze von \(S\)} zu bezeichnen. Jede Limeszahl \(\tau\) ist u. a. die obere Grenze aller Ordnungszahlen \(<\tau\).

6. \emph{Die vollständige Induktion und der Wohlordnungssatz.} --- Wenn eine gewisse auf Ordnungszahlen bezügliche Aussage für eine Ordnungszahl \(\alpha\) gilt, für eine andere \(\beta>\alpha\) nicht gilt und \(T\) das System derjenigen Ordnungszahlen zwischen \(\alpha\) und \(\beta\) (einschließlich \(\alpha\) und \(\beta\)) bezeichnet, für welche die Aussage nicht besteht, so hat \(T\) als wohlgeordnete Menge ein erstes Element \(\gamma\), und es ist dann \(\gamma\) die kleinste Ordnungszahl \(>\alpha\), für \NFolio{10}{271}welche die Aussage nicht gilt. Daher besteht im Gebiete der Ordnungszahlen der \emph{Satz von der vollständigen Induktion}: \emph{Gilt irgendein Satz für die Ordnungszahl \(\alpha\) und kann man nachweisen, daß er für die Ordnungszahl \(\beta>\alpha\) gelten muß, sobald er für alle Ordnungszahlen, die \(<\beta\) und \(\ge\alpha\) sind, richtig ist, so gilt der Satz für alle Ordnungszahlen \(\ge\alpha\).} Auf dem Satz von der vollständigen Induktion beruht die Bedeutung der Ordnungszahlen für die Anwendungen. \emph{Ihre ausgedehnte Anwendungsfähigkeit aber wird durch den Satz von Zermelo\footnote{E. Zermelo, Math. Ann. Bd. 59 (1904), S. 514.} erschlossen, demzufolge jede Menge wohlordnungsfähig ist.} Der Satz betrifft natürlich nur die \emph{Existenz} der Wohlordnung, er gibt keine Methode, dieselbe bei jeder beliebig gegebenen Menge wirklich auszuführen.

\section*{§ 20. Die nächsten Anwendungen.}

\emph{Definition 1. Fortschreitende Funktionensysteme.} --- Es sei \(\mathfrak K_0\) ein beliebiger Körper. Ein wohlgeordnetes System \(S=\{f_\nu(x)\}\) ganzer Funktionen aus \(\mathfrak K_0\) soll ein \emph{fortschreitendes (in bezug auf \(\mathfrak K_0\))} heißen, wenn \(f_0(x)\) in \(\mathfrak K_0\) nicht vollständig zerfällt und von den übrigen Funktionen \(f_\nu(x)\) keine dem durch sie bestimmten Abschnitt von \(S\) untergeordnet (§ 18) ist.

1. \emph{Ist \(S\) ein wohlgeordnetes System ganzer Funktionen aus \(\mathfrak K_0\), die nicht sämtlich in \(\mathfrak K_0\) vollständig zerfallen, so enthält \(S\) ein fortschreitendes Teilsystem \(S'\), welches zu \(S\) äquivalent ist.}

Bilden wir nämlich ein Teilsystem \(S'\) von \(S\) in der Weise, daß wir die erste Funktion \(f_0(x)\) dann in \(S'\) aufnehmen, wenn sie in \(\mathfrak K_0\) nicht vollständig zerfällt, jede andere Funktion dann, wenn sie dem durch sie bestimmten Abschnitt von \(S\) nicht untergeordnet ist, so ist zunächst klar, daß die erste in \(\mathfrak K_0\) nicht vollständig zerfallende Funktion aus \(S\) zu \(S'\) gehört, ferner daß das System \(S'\) fortschreitend und dem System \(S\) untergeordnet ist. Es ist also nur noch zu zeigen, daß jede Funktion aus \(S=\{f_\nu(x)\}\) dem System \(S'\) untergeordnet ist. Dies ist zunächst bei \(f_0(x)\) der Fall, da \(f_0(x)\) entweder in \(\mathfrak K_0\) vollständig zerfällt oder zu \(S'\) gehört. Um dasselbe für jede andere Funktion \(f_\nu(x)\) zu zeigen, wenden wir die vollständige Induktion an. Dann ist als bewiesen zu erachten, daß der durch \(f_\nu(x)\) bestimmte Abschnitt von \(S\) dem System \(S'\) untergeordnet ist. Ist \NFolio{10}{272}\(f_\nu(x)\) diesem Abschnitt untergeordnet, so ist \(f_\nu(x)\) auch \(S'\) untergeordnet; ist aber \(f_\nu(x)\) dem bezeichneten Abschnitt nicht untergeordnet, so gehört \(f_\nu(x)\) zu \(S'\), ist also ebenfalls diesem System untergeordnet.

\emph{Definition 2. Fortschreitende Systeme von Elementen eines Erweiterungskörpers.} --- Es sei \(\mathfrak K_0\) ein beliebiger Körper, \(\mathfrak L\) irgendeine Erweiterung von \(\mathfrak K_0\), \(\mathfrak S=\{a_\nu\}\) ein wohlgeordnetes System von Elementen aus \(\mathfrak L\). Das System \(\mathfrak S\) soll ein \emph{fortschreitendes} heißen, wenn weder \(a_0\) dem Körper \(\mathfrak K_0\), noch eins der übrigen Elemente \(a_\nu\) dem Körper angehört, welcher aus \(\mathfrak K_0\) durch Adjunktion des durch \(a_\nu\) bestimmten Abschnittes hervorgeht. --- Es gilt der Satz:

2. \emph{Ist \(\mathfrak S=\{a_\nu\}\) ein wohlgeordnetes System von Elementen eines Erweiterungskörpers \(\mathfrak L\) von \(\mathfrak K_0\) und gehören nicht alle Elemente aus \(\mathfrak S\) zu \(\mathfrak K_0\), so enthält \(\mathfrak S\) ein fortschreitendes Teilsystem \(\mathfrak S'\), für welches \(\mathfrak K(\mathfrak S')=\mathfrak K(\mathfrak S)\)\Sic{10-9} wird. Man kann \(\mathfrak S'\) in der Weise bilden, daß man das Element \(a_0\) in \(\mathfrak S'\) aufnimmt, wenn es nicht zu \(\mathfrak K_0\) gehört, jedes andere Element \(a_\nu\) dann, wenn es nicht dem Körper angehört, der aus \(\mathfrak K_0\) durch Adjunktion des durch \(a_\nu\) bestimmten Abschnittes von \(\mathfrak S\) hervorgeht.}

Der Beweis ist dem des Satzes 1. ganz analog, kann also übergangen werden. Da \(\mathfrak L\) selbst durch Adjunktion eines Systems \(\mathfrak S\) erhalten werden kann und dieses wohlordnungsfähig ist, so folgt noch:

3. \emph{Jede Erweiterung eines Körpers kann durch Adjunktion eines fortschreitenden Systems erhalten werden.}

\emph{Definition 3. Wohlgeordnete Körper.} --- Die Elemente eines Körpers \(\mathfrak K_0\) können wir uns in eine wohlgeordnete Folge \(\{c_\nu\}\) \((0\leq \nu<\sigma)\) gebracht denken. Bei dieser Anordnung kommt dann dem Körper \(\mathfrak K_0\) eine bestimmte Ordnungszahl \(\sigma\) zu. \emph{Wir wollen jedoch noch ausdrücklich die Festsetzung treffen, daß wenn von einem wohlgeordneten Körper \(\mathfrak K_0=\{c_\nu\}\) die Rede ist, stets \(c_0=0\), \(c_1=\varepsilon\) sein soll.} Haben zwei wohlgeordnete Körper dieselbe Ordnungszahl, so besteht zwischen ihnen eine einzige wohlbestimmte ähnliche Beziehung (§ 19, 5.). Ist dieselbe zugleich eine isomorphe, so nennen wir die Körper \emph{ähnlich-isomorph}.

4. \emph{Ist \(\{\mathfrak K_\mu\}\) \((0\leq \mu<\sigma)\) eine wohlgeordnete Folge wohlgeordneter Körper, \(\sigma\) Limeszahl und ist von je zwei Körpern dieser Folge der frühere allemal einem Abschnitt des späteren ähnlich-isomorph, so gibt es wohlgeordnete Körper \(\mathfrak L\) von der Beschaffenheit, daß jeder Körper \(\mathfrak K_\mu\) einem Abschnitt von \(\mathfrak L\) ähnlich-isomorph ist und daß zu jedem Element von \(\mathfrak L\) ein Abschnitt angegeben \NFolio{10}{273}werden kann, welcher dieses Element enthält und einem Körper \(\mathfrak K_\mu\) ähnlich-isomorph ist. Alle Körper \(\mathfrak L\), welche die bezeichneten Eigenschaften haben, sind einander ähnlich-isomorph.}

Beweis. Es habe der Körper \(\mathfrak K_\mu\) der Folge \(\{\mathfrak K_\mu\}\) die Ordnungszahl \(\tau_\mu\), seine Elemente seien in ihrer wohlgeordneten Folge mit \(c_{\mu\nu}\) \((0\leq \nu<\tau_\mu)\) bezeichnet. Aus unseren Voraussetzungen folgt, daß die Zahlen \(\tau_\mu\) mit \(\mu\) wachsen und daß keine größte unter ihnen ist. Wir bezeichnen mit \(\tau\) die obere Grenze der Zahlen \(\tau_\mu\) (§ 19, 5.):
\[ \tau=\lim_{\mu=\sigma}\tau_\mu \]
und nehmen ein wohlgeordnetes System \(\mathfrak L=\{c_\lambda\}\) \((0\leq\lambda<\tau)\), für welches wir Addition und Multiplikation in der folgenden Weise festsetzen: Sind \(c_\lambda\), \(c_\rho\) \((\lambda\leq\rho)\) irgend zwei Elemente aus \(\mathfrak L\), so folgt aus \(\rho<\tau\), daß es unter den Ordnungszahlen \(\tau_\mu\) der Körper \(\mathfrak K_\mu\) solche gibt, die \(>\rho\) sind. Unter diesen sei \(\tau_{\mu'}\) die kleinste. Der Körper \(\mathfrak K_{\mu'}=\{c_{\mu'\nu}\}\) \((0\leq\nu<\tau_{\mu'})\) enthält dann zwei Elemente \(c_{\mu'\lambda}\), \(c_{\mu'\rho}\) sowie ihre Summe und ihr Produkt. Ist
\begin{equation*} \tag{1.} c_{\mu'\lambda}+c_{\mu'\rho}=c_{\mu'\alpha},\qquad c_{\mu'\lambda}\cdot c_{\mu'\rho}=c_{\mu'\beta}, \end{equation*}
so ist \(\alpha<\tau_{\mu'}<\tau\), \(\beta<\tau_{\mu'}<\tau\); das System \(\mathfrak L\) enthält daher zwei Elemente \(c_\alpha\), \(c_\beta\). \emph{Wir setzen fest, daß}
\begin{equation*} \tag{2.} c_\lambda+c_\rho=c_\rho+c_\lambda=c_\alpha,\qquad c_\lambda\cdot c_\rho=c_\rho\cdot c_\lambda=c_\beta \end{equation*}
\emph{sein soll}, wodurch \(\mathfrak L\) ein System mit doppelter Komposition wird.

Ist nun \(\mathfrak K_\mu\) irgendein Körper der Folge \(\{\mathfrak K_\mu\}\), so folgt aus \(\tau_\mu<\tau\), daß \(\mathfrak L\) einen Abschnitt \(\mathfrak L_\mu\) von der Ordnungszahl \(\tau_\mu\) besitzt. In der ähnlichen Beziehung \(\pi_\mu\) zwischen \(\mathfrak K_\mu\) und \(\mathfrak L_\mu\) entsprechen einander die Elemente \(c_{\mu\lambda}\) und \(c_\lambda\) \((0\leq\lambda<\tau_\mu)\). Sind nun \(c_\lambda\) und \(c_\rho\) \((\lambda\leq\rho)\) irgend zwei Elemente von \(\mathfrak L_\mu\) und wird ihre Summe und ihr Produkt durch die Gleichungen (2.) angegeben, so ist \(\rho<\tau_\mu\) und daher, wenn wieder \(\tau_{\mu'}\) die kleinste Zahl aus der Folge \(\{\tau_\mu\}\) ist, welche \(\rho\) übertrifft,
\begin{equation*} \tag{3.} \tau_{\mu'}\leq\tau_\mu,\qquad \mu'\leq\mu . \end{equation*}
Aus den für die Kompositionen in \(\mathfrak L\) getroffenen Festsetzungen ergibt sich, daß die Gleichungen (2.) die Gleichungen (1.) nach sich ziehen. Aus \NFolio{10}{274}(3.) folgt, daß \(\mathfrak K_{\mu'}\) entweder mit \(\mathfrak K_\mu\) identisch oder einem Abschnitt von \(\mathfrak K_\mu\) ähnlich-isomorph ist. In beiden Fällen folgt aus (1.)
\begin{equation*} \tag{4.} c_{\mu\lambda}+c_{\mu\rho}=c_{\mu\alpha},\qquad c_{\mu\lambda}\cdot c_{\mu\rho}=c_{\mu\beta}. \end{equation*}
Da die Elemente \(c_{\mu\alpha}\), \(c_{\mu\beta}\) wieder dem Körper \(\mathfrak K_\mu\) angehören, so ist \(\alpha<\tau_\mu\), \(\beta<\tau_\mu\), die Elemente \(c_\alpha\), \(c_\beta\) gehören also wieder dem Abschnitt \(\mathfrak L_\mu\) von \(\mathfrak L\) an. Ferner zeigt die Vergleichung von (2.) und (4.), daß die ähnliche Beziehung \(\pi_\mu\) zwischen \(\mathfrak K_\mu\) und \(\mathfrak L_\mu\) eine isomorphe ist. \(\mathfrak L_\mu\) stellt also einen zu \(\mathfrak K_\mu\) ähnlich-isomorphen Körper dar. Da für jedes Element \(c_\lambda\) von \(\mathfrak L\) \(\tau_\mu>\lambda\) bestimmbar ist, so kommt jedes Element von \(\mathfrak L\) in einem Körper \(\mathfrak L_\mu\) vor, und da von je zweien dieser Körper einer den andern enthält, so ist \(\mathfrak L\) selbst ein Körper. Derselbe entspricht, wie sich zeigte, den Bedingungen des Satzes 4.

Ist \(\mathfrak L'=\{c'_\lambda\}\) ebenfalls ein Körper, welcher diesen Bedingungen entspricht, \(\tau'\) seine Ordnungszahl, \(\mathfrak L'_{\mu}\) der zu \(\mathfrak K_\mu\) ähnlich-isomorphe Abschnitt, so ist die Ordnungszahl von \(\mathfrak L'_{\mu}\) gleich \(\tau_\mu\), also \(\tau_\mu<\tau'\). Ist andererseits \(\lambda\) irgendeine Ordnungszahl \(<\tau'\), so enthält \(\mathfrak L'\) ein Element \(c'_\lambda\); dieses kommt in einem Abschnitt \(\mathfrak L'_\mu\) vor, es ist also \(\lambda<\tau_\mu\). Mithin ist \(\tau'=\lim_{\mu=\sigma}\tau_\mu=\tau\), und es besteht zwischen \(\mathfrak L\) und \(\mathfrak L'\) eine ähnliche Beziehung \(\pi\), welche jedem Element \(c_\lambda\) von \(\mathfrak L\) das Element \(c'_\lambda\) von \(\mathfrak L'\) zuweist. Bestehen nun für irgend zwei Elemente \(c_\lambda\), \(c_\rho\) \((\lambda\leq\rho)\) von \(\mathfrak L\) die Kompositionsgleichungen (2.) und bestimmt man \(\mu\) so groß, daß \(\tau_\mu>\rho\) wird, so enthält der Körper \(\mathfrak L_\mu\) die Elemente \(c_\lambda\), \(c_\rho\), also auch \(c_\alpha\) und \(c_\beta\). Die Körper \(\mathfrak L_\mu\) und \(\mathfrak L'_\mu\) sind zu \(\mathfrak K_\mu\), also auch zueinander ähnlich-isomorph. Durch die ähnliche Beziehung zwischen \(\mathfrak L_\mu\) und \(\mathfrak L_{\mu'}\)\Sic{10-10} werden aber den Elementen \(c_\lambda\), \(c_\rho\), \(c_\alpha\), \(c_\beta\) von \(\mathfrak L_\mu\) die Elemente \(c'_\lambda\), \(c'_\rho\), \(c'_\alpha\), \(c'_\beta\) von \(\mathfrak L'_\mu\) zugeordnet. Da diese Beziehung zugleich isomorph ist, so folgt
\[ c'_\lambda+c'_\rho=c'_\alpha,\qquad c'_\lambda\cdot c'_\rho=c'_\beta, \]
also erweist sich auch die ähnliche Beziehung \(\pi\), welche zwischen \(\mathfrak L\) und \(\mathfrak L'\) besteht, als eine isomorphe, womit (4.) vollständig bewiesen ist.

\emph{Definition 4. Wohlordnung der ganzen Funktionen in einem wohlgeordneten Körper.} --- Ist \(\mathfrak K_0=\{c_\nu\}\) \((c_0=0, c_1=\varepsilon)\) ein wohlgeordneter Körper und sind \(g(x)\) und \(h(x)\) zwei voneinander verschiedene ganze Funktionen aus \(\mathfrak K_0\), so denken wir uns diese in Form unendlicher Reihen
\NFolio{10}{275}\[ g(x)=c_{\mu_0}+c_{\mu_1}x+c_{\mu_2}x^2+\cdots, \]
\[ h(x)=c_{\nu_0}+c_{\nu_1}x+c_{\nu_2}x^2+\cdots \]
geschrieben. Dann wird, sobald die natürliche Zahl \(n\) einen gewissen Wert überschreitet,
\[ c_{\mu_n}=c_{\nu_n}=0=c_0,\qquad \mu_n=\nu_n=0 \]
sein. \emph{Ist \(k\) \((\geq0)\) die größte Zahl, für welche \(\mu_k\ne\nu_k\) ist, so sagen wir im Falle \(\mu_k<\nu_k\), daß die Funktion \(g(x)\) innerhalb \(\mathfrak K_0\) der Funktion \(h(x)\) vorangeht.} Durch diese Festsetzung wird das System der ganzen Funktionen aus \(\mathfrak K_0\) in ein wohlgeordnetes verwandelt. Ist nämlich \(S\) ein beliebiges System ganzer Funktionen aus \(\mathfrak K_0\), so werden, weil \(c_0=0\) ist, in \(S\) die Funktionen kleinsten Grades den andern vorangehen. Ist \(n\) dieser Grad, \(S_n\) das Teilsystem von \(S\), welches die Funktionen \(n\)-ten Grades umfaßt, \(S_{n-1}\) das System der Funktionen aus \(S_n\), in denen der Koeffizient \(c_\nu\) von \(x^n\) einen möglichst kleinen Index \(\nu\) hat, \(S_{n-2}\) das System derjenigen Funktionen aus \(S_{n-1}\), in denen der Koeffizient von \(x^{n-1}\) einen möglichst kleinen Index hat u. s. f., endlich \(f(x)\) diejenige Funktion aus \(S_0\), in welcher das von \(x\) freie Glied einen möglichst kleinen Index hat, so ist \(f(x)\) die erste Funktion aus \(S\). Mit der Existenz einer ersten Funktion innerhalb jedes Funktionensystems \(S\) ist aber die behauptete Wohlordnung bewiesen.

\emph{Definition 5. Primitive Wohlordnung.} --- Es sei \(\mathfrak K_0=\{c_\nu\}\) ein wohlgeordneter Körper, \(\mathfrak K_1\) eine einfache algebraische Erweiterung \(n\)-ten Grades \((n>1)\) von \(\mathfrak K_0\), \(j\) ein primitives Element von \(\mathfrak K_1\). Jedes Element von \(\mathfrak K_1\) wird dann eindeutig in der Form \(g(j)\) dargestellt, wenn \(g(x)\) jede beliebige ganze Funktion aus \(\mathfrak K_0\), deren Grad \(<n\) ist, bezeichnet. Setzen wir für irgend zwei Elemente \(g(j)\) und \(h(j)\) fest, daß \(g(j)\) als das frühere gilt, falls die Funktion \(g(x)\) innerhalb \(\mathfrak K_0\) der Funktion \(h(x)\) vorangeht, so ist nach den letzten Ausführungen klar, daß dadurch \(\mathfrak K_1\) zu einem wohlgeordneten Körper gemacht wird. Aus \(c_0=0\) folgt, daß der wohlgeordnete Körper \(\mathfrak K_0\) einen Abschnitt des wohlgeordneten Körpers \(\mathfrak K_1\) darstellt; aus \(c_1=\varepsilon\), daß \(j\) das erste auf den Abschnitt \(\mathfrak K_0\) folgende Element ist. Wir sagen: \(\mathfrak K_1\) \emph{ist in bezug auf \(\mathfrak K_0\) primitiv geordnet} und nennen \(j\) das \emph{Hauptelement} der primitiven Wohlordnung. --- Es besteht dann der Satz:

5. \emph{Ist \(\mathfrak K_1\) eine einfache algebraische Erweiterung eines wohlgeordneten Körpers \(\mathfrak K_0\), \(j\) ein primitives Element, so kann \(\mathfrak K_1\) auf eine und nur eine \NFolio{10}{276}Weise so primitiv in bezug auf auf\Sic{10-11} \(\mathfrak K_0\) geordnet werden, daß \(j\) Hauptelement wird. \(\mathfrak K_0\) ist dann der durch \(j\) bestimmte Abschnitt von \(\mathfrak K_1\).}

\emph{Definition 6. Reguläre Wohlordnung.} --- Es sei \(\mathfrak K_0\) ein wohlgeordneter Körper, \(\mathfrak L\) eine beliebige algebraische Erweiterung von \(\mathfrak K_0\). Wir wollen annehmen, daß auch \(\mathfrak L\) wohlgeordnet sei, und daß diese Wohlordnung die im folgenden beschriebenen Eigenschaften besitze: Sowohl der Körper \(\mathfrak K_0\) als auch jeder Körper, der aus \(\mathfrak K_0\) durch Adjunktion eines Abschnittes von \(\mathfrak L\) hervorgeht, soll, sofern er nicht alle Elemente von \(\mathfrak L\) umfaßt, ein \emph{Abschnitt} von \(\mathfrak L\) sein. Die so erhaltenen Abschnitte von \(\mathfrak L\) --- es sind dies offenbar alle diejenigen \(\mathfrak K_0\) enthaltenden Abschnitte, welche zugleich Körper sind --- mögen \emph{Hauptabschnitte} heißen; das auf einen Hauptabschnitt unmittelbar folgende Element nennen wir (\emph{das zugehörige}) \emph{Hauptelement}. Die Hauptelemente bilden eine (wohlgeordnete) Teilmenge \(\mathfrak J=\{j_\nu\}\) \((0\leq\nu<\sigma)\) von \(\mathfrak L\). \(\mathfrak K_0\) ist der durch \(j_0\) bestimmte Hauptabschnitt; wir wollen allgemein mit \(\mathfrak K_\nu\) \((0\leq\nu<\sigma)\) den durch \(j_\nu\) bestimmten Hauptabschnitt, mit \(\mathfrak K_\sigma\) den Körper \(\mathfrak L\) selbst bezeichnen. --- Aus den bisherigen Voraussetzungen folgt, daß jeder Körper \(\mathfrak K_\nu(j_\nu)\) \((0\leq\nu<\sigma)\) ebenfalls einen Hauptabschnitt darstellt (bzw. gleich \(\mathfrak K_\sigma=\mathfrak L\) ist). Wir machen nun die weitere Voraussetzung, daß sich \(\mathfrak K_\nu(j_\nu)\) als in bezug auf \(\mathfrak K_\nu\) primitiv geordnet erweist. Dabei wird also \(j_\nu\) als Hauptelement der primitiven Ordnung erscheinen. --- Besitzt der wohlgeordnete Körper \(\mathfrak L\) alle diese Eigenschaften, so nennen wir ihn \emph{in bezug auf \(\mathfrak K_0\) regulär geordnet}. --- Die primitive Wohlordnung stellt hiernach den einfachsten Fall der regulären dar, charakterisiert durch \(\sigma=1\).

Aus den vorstehenden Erklärungen ergeben sich einige Tatsachen unmittelbar, die wir deshalb ohne Beweis verzeichnen, nämlich:

6. \emph{Ist der Körper \(\mathfrak L=\mathfrak K_\sigma\) in bezug auf \(\mathfrak K_0\) regulär geordnet und stellt \(\mathfrak K_\nu\) \((0<\nu<\sigma)\) einen Hauptabschnitt dar, so ist sowohl \(\mathfrak K_\nu\) in bezug auf \(\mathfrak K_0\) als auch \(\mathfrak L\) in bezug auf \(\mathfrak K_\nu\) regulär geordnet. Ist hierbei \(\mathfrak J=\{j_\mu\}\) \((0\leq\mu<\sigma)\) das System der Hauptelemente von \(\mathfrak L\) in bezug auf \(\mathfrak K_0\), \(\mathfrak J'\) der durch \(j_\nu\) bestimmte Abschnitt von \(\mathfrak J\), \(\mathfrak J''\) der zugehörige Rest, so stellt \(\mathfrak J'\) das System der Hauptelemente von \(\mathfrak K_\nu\) in bezug auf \(\mathfrak K_0\), \(\mathfrak J''\) das System der Hauptelemente von \(\mathfrak L\) in bezug auf \(\mathfrak K_\nu\) dar.}

7. \emph{Ist \(\mathfrak L\) in bezug auf \(\mathfrak K_0\), \(\mathfrak M\) in bezug auf \(\mathfrak L\) regulär geordnet, so ist \(\mathfrak M\) in bezug auf \(\mathfrak K_0\) regulär geordnet und \(\mathfrak L\) ein Hauptabschnitt von \(\mathfrak M\).}

\NFolio{10}{277}Behalten wir die Bezeichnungen aus Def. 6. bei und verstehen wir unter \(\mathfrak L'\) irgendeinen Körper zwischen \(\mathfrak K_0\) und \(\mathfrak L\). Es sei \(\mathfrak L'\) von \(\mathfrak L\) verschieden, \(a\) das erste nicht zu \(\mathfrak L'\) gehörige Element von \(\mathfrak L\), \(\mathfrak A\) der durch \(a\) bestimmte Abschnitt von \(\mathfrak L\). Dann enthält \(\mathfrak L'\) den Körper \(\mathfrak K_0(\mathfrak A)\), welcher zufolge Def. 6. Hauptabschnitt von \(\mathfrak L\) ist. Da aber \(\mathfrak K_0(\mathfrak A)\) den Abschnitt \(\mathfrak A\), nicht aber das auf diesen folgende Element \(a\) enthält, so muß \(a\) Hauptelement sein. Soll daher \(\mathfrak L'\) alle Hauptelemente enthalten, so muß \(\mathfrak L'=\mathfrak L\) sein, und somit folgt \(\mathfrak K_0(\mathfrak J)=\mathfrak L\). Bezeichnen wir ferner mit \(\mathfrak J_\nu\) \((0<\nu<\sigma)\) den durch das Hauptelement \(j_\nu\) bestimmten Abschnitt von \(\mathfrak J\) und setzen wir \(\mathfrak L'=\mathfrak K_0(\mathfrak J_\nu)\), so ist \(\mathfrak L'\) Teil von \(\mathfrak K_\nu\), da \(\mathfrak K_\nu\) das System \(\mathfrak J_\nu\) enthält. Da ferner \(j_\nu\) in \(\mathfrak K_\nu\), also auch in \(\mathfrak L'\) nicht vorkommt und das erste in \(\mathfrak L'\) nicht enthaltene Element \(a\) von \(\mathfrak L\) Hauptelement sein muß, so folgt \(a=j_\nu\), \(\mathfrak L'=\mathfrak K_\nu=\mathfrak K_0(\mathfrak J_\nu)\). Unter Berücksichtigung von Def. 2. ergibt sich somit:

8. \emph{Ist der Körper \(\mathfrak L\) in bezug auf \(\mathfrak K_0\) regulär geordnet, so bilden die Hauptelemente ein fortschreitendes System \(\mathfrak J\), es ist \(\mathfrak L=\mathfrak K_0(\mathfrak J)\), und der durch das Hauptelement \(j_\nu\) bestimmte Hauptabschnitt von \(\mathfrak L\) wird aus \(\mathfrak K_0\) durch Adjunktion des durch \(j_\nu\) bestimmten Abschnittes von \(\mathfrak J\) erhalten.}

Es sei unter Beibehaltung der bisherigen Bezeichnung \(a\) irgendein Element von \(\mathfrak L\), \(\mathfrak K_\nu\) \((0\leq\nu\leq\sigma)\) der erste \(a\) enthaltende Hauptabschnitt von \(\mathfrak L\), bzw., wenn kein solcher vorhanden, der Körper \(\mathfrak L=\mathfrak K_\sigma\) selbst. Ist \(\nu>0\), so folgt aus \(\mathfrak K_\nu=\mathfrak K_0(\mathfrak J_\nu)\), daß es ein endliches Teilsystem \(\mathfrak S\) von \(\mathfrak J_\nu\) geben muß derart, daß das Element \(a\) auch in \(\mathfrak K_0(\mathfrak S)\) vorkommt. Ist \(j_\mu\) das letzte Element von \(\mathfrak S\), so ist \(\mu<\nu\). Es kann ferner keine Ordnungszahl \(\rho\) geben, für welche \(\mu<\rho<\nu\) wird. Andernfalls wäre \(\mathfrak S\) Teil von \(\mathfrak J_\rho\) und \(a\) ein Element von \(\mathfrak K_0(\mathfrak J_\rho)=\mathfrak K_\rho\) gegen die über \(\mathfrak K_\nu\) gemachte Annahme. Mithin ist \(\nu=\mu+1\), und wir haben den Satz:

9. \emph{Ist \(\{\mathfrak K_\nu\}\) \((0\leq\nu<\sigma)\) das System der Hauptabschnitte des in bezug auf \(\mathfrak K_0\) regulär geordneten Körpers \(\mathfrak L=\mathfrak K_\sigma\) und \(\mathfrak K_\nu\) der erste Körper aus der Folge \(\{\mathfrak K_\nu\}\) \((0\leq\nu\leq\sigma)\), welcher ein beliebig gegebenes Element \(a\) aus \(\mathfrak L\) enthält, so kann \(\nu\) nicht Limeszahl sein.}

Hieraus ergibt sich leicht:

10. \emph{Die reguläre Wohlordnung eines Körpers \(\mathfrak L\) ist durch die Wohlordnung des Grundkörpers \(\mathfrak K_0\) und das wohlgeordnete System \(\mathfrak J=\mathfrak J_\sigma=\{j_\nu\}\) \((0\leq\nu<\sigma)\) der Hauptelemente vollständig bestimmt.}

\NFolio{10}{278}Nehmen wir nämlich an, wir hätten zwei verschiedene reguläre Wohlordnungen von \(\mathfrak L\). Bezeichnen wir diese mit \(\mathfrak L'=\{c'_\lambda\}\) und \(\mathfrak L''=\{c''_\lambda\}\), mit \(\mathfrak K'_\nu\), \(\mathfrak K''_\nu\) \((0\leq\nu<\sigma)\) ihre Hauptabschnitte, welche den Abschnitten \(\mathfrak J_\nu\) des Systems \(\mathfrak J\) entsprechen, und setzen wir \(\mathfrak L'=\mathfrak K'_\sigma\), \(\mathfrak L''=\mathfrak K''_\sigma\). Dann sind die Körper \(\mathfrak K'_\nu\), \(\mathfrak K''_\nu\), wenn man von der Reihenfolge der Elemente absieht, natürlich identisch, nämlich gleich \(\mathfrak K_0(\mathfrak J_\nu)\). Drückt man aber durch das Gleichheitszeichen auch Übereinstimmung in der Anordnung aus, so ist jedenfalls \(\mathfrak K'_\sigma\ne\mathfrak K''_\sigma\), während \(\mathfrak K'_0=\mathfrak K_0=\mathfrak K''_0\) ist. Es sei nun \(c'_\lambda\) das erste Element aus \(\mathfrak L'\), welches innerhalb \(\mathfrak L''\) nicht mehr denselben Index hat, \(\mathfrak K'_\nu\) der erste Körper der Folge \(\{\mathfrak K'_\nu\}\) \((0<\nu\leq\sigma)\), welcher das Element \(c'_\lambda\) enthält. Dann ist \(\nu>0\), und \(\nu\) ist nach 9. keine Limeszahl. Es wird \(\mathfrak K'_\nu\ne\mathfrak K''_\nu\), hingegen \(\mathfrak K'_{\nu-1}=\mathfrak K''_{\nu-1}\). Da aber nach den Vorschriften der regulären Wohlordnung \(\mathfrak K'_\nu=\mathfrak K'_{\nu-1}(j_{\nu-1})\) in bezug auf \(\mathfrak K'_{\nu-1}\), \(\mathfrak K''_\nu=\mathfrak K''_{\nu-1}(j_{\nu-1})\) in bezug auf \(\mathfrak K''_{\nu-1}=\mathfrak K'_{\nu-1}\) primitiv geordnet sein muß und in beiden Fällen \(j_{\nu-1}\) Hauptelement ist, so folgt aus 5. \(\mathfrak K'_\nu=\mathfrak K''_\nu\), und wir erhalten einen Widerspruch. Somit ist 10. bewiesen.

11. \emph{Ist \(\mathfrak L\) eine algebraische Erweiterung des wohlgeordneten Körpers \(\mathfrak K_0\), \(\mathfrak J=\mathfrak J_\sigma=\{j_\nu\}\) \((0\leq\nu<\sigma)\) ein fortschreitendes System von Elementen aus \(\mathfrak L\), \(\mathfrak K_0(\mathfrak J)=\mathfrak L\), so gibt es eine und nur eine reguläre Wohlordnung von \(\mathfrak L\) in bezug auf \(\mathfrak K_0\) mit \(\mathfrak J\) als Hauptelementensystem.}

Daß es nicht mehr als eine Wohlordnung der bezeichneten Art geben kann, besagt schon Satz 10. Daß es überhaupt eine gibt, drückt im Falle \(\sigma=1\) der Satz 5. aus. Für \(\sigma>1\) führen wir den Beweis durch Induktion. --- Ist \(\sigma\) keine Limeszahl, so ordnen wir zunächst den Körper \(\mathfrak K_{\sigma-1}=\mathfrak K_0(\mathfrak J_{\sigma-1})\) in bezug auf \(\mathfrak K_0\) regulär und so, daß \(\mathfrak J_{\sigma-1}\) das System der Hauptelemente wird; sodann ordnen wir \(\mathfrak L=\mathfrak K_0(\mathfrak J)=\mathfrak K_{\sigma-1}(j_{\sigma-1})\) in bezug auf \(\mathfrak K_{\sigma-1}\) primitiv, mit \(j_{\sigma-1}\) als Hauptelement. Der so geordnete Körper \(\mathfrak L\) genügt dann nach 6., 7. den Bedingungen der Aufgabe. --- Ist \(\sigma\) Limeszahl, so haben wir zunächst für jedes \(\nu<\sigma\) einen Körper \(\mathfrak K_\nu=\mathfrak K_0(\mathfrak J_\nu)\), der in bezug auf \(\mathfrak K_0\) regulär geordnet ist und das Hauptelementensystem \(\mathfrak J_\nu\) hat. Ist \(\mu<\nu<\sigma\), so tritt der Körper \(\mathfrak K_0(\mathfrak J_\mu)\) als Hauptabschnitt von \(\mathfrak K_\nu\) auf, ist nach 6., 7. in bezug auf \(\mathfrak K_0\) regulär geordnet und hat das Hauptelementensystem \(\mathfrak J_\mu\). Nach 10. stimmt der genannte Abschnitt auch in der Reihenfolge der Elemente mit \(\mathfrak K_\mu\) überein. Von den Körpern der Folge \(\{\mathfrak K_\nu\}\) \((0\leq\nu<\sigma)\) ist also jeder Abschnitt aller späteren. Hieraus, und weil \NFolio{10}{279}die Folge \(\{\mathfrak K_\nu\}\) keinen letzten Körper enthält, ist sofort zu ersehen, daß diese Körper in ihrer Gesamtheit einen wohlgeordneten Körper \(\mathfrak L'\) konstituieren, von dem sie sämtlich Abschnitte sind. Da \(\mathfrak J\) kein letztes Element enthält, so kommt jedes Element von \(\mathfrak J\) in einem Abschnitt \(\mathfrak J_\nu\), also in einem Körper \(\mathfrak K_\nu\), mithin in \(\mathfrak L'\) vor; \(\mathfrak L'\) umfaßt daher alle Elemente von \(\mathfrak K_0(\mathfrak J)=\mathfrak L\), stellt also eine Wohlordnung des Körpers \(\mathfrak L\) dar. Ist \(\mathfrak A\) irgendein Abschnitt von \(\mathfrak L'\), \(a\) das auf diesen Abschnitt folgende Element von \(\mathfrak L'\), \(\mathfrak K_\nu\) ein \(a\) enthaltender Körper aus der Folge \(\{\mathfrak K_\nu\}\), so ist \(\mathfrak K_0(\mathfrak A)\) Hauptabschnitt von \(\mathfrak K_\nu\), also ein Körper \(\mathfrak K_\mu\) \((\mu<\nu)\). Durch Adjunktion eines Abschnittes von \(\mathfrak L'\) geht also aus \(\mathfrak K_0\) immer wieder ein Abschnitt von \(\mathfrak L'\) hervor, und die so erhaltenen Abschnitte sind die Körper der Folge \(\{\mathfrak K_\nu\}\) \((0\leq\nu<\sigma)\). Diese bilden also die einzigen Hauptabschnitte von \(\mathfrak L'\), die Elemente aus \(\mathfrak J\), da sie auf diese Abschnitte folgen, die Hauptelemente. Da keins von ihnen letztes ist, so ist \(\mathfrak K_\nu(j_\nu)\) allemal wieder Körper der Folge \(\{\mathfrak K_\nu\}\) \((0\leq\nu<\sigma)\), als solcher in bezug auf \(\mathfrak K_0\) regulär, also in bezug auf \(\mathfrak K_\nu\) primitiv geordnet. Somit stellt \(\mathfrak L'\) eine reguläre Wohlordnung von \(\mathfrak L\) in bezug auf \(\mathfrak K_0\) dar, mit \(\mathfrak J\) als Hauptelementensystem.

Aus 11. ergibt sich in Verbindung mit 3.:

12. \emph{Jede algebraische Erweiterung eines wohlgeordneten Körpers kann in bezug auf diesen regulär geordnet werden.}

\section*{§ 21. Der Fundamentalsatz der algebraischen Erweiterungen.}

\emph{Definition 1. Hauptfunktionen und Hauptfaktoren der regulären Wohlordnung.} --- Es sei \(\mathfrak N=\mathfrak K_\sigma\) eine algebraische Erweiterung des wohlgeordneten Körpers \(\mathfrak K_0\) und in bezug auf \(\mathfrak K_0\) regulär geordnet, \(\mathfrak J=\mathfrak J_\sigma=\{j_\nu\}\) \((0\leq\nu<\sigma)\) das System der Hauptelemente, \(\mathfrak K_\nu\) bzw. \(\mathfrak J_\nu\) der durch \(j_\nu\) bestimmte Hauptabschnitt von \(\mathfrak N\) bzw. Abschnitt von \(\mathfrak J\). Das Element \(j_\nu\) ist Nullstelle einer bestimmten irreduziblen Funktion \(f_\nu(x)\) aus \(\mathfrak K_0\) (mit \(\varepsilon\) als Koeffizient der höchsten Potenz), ebenso Nullstelle einer bestimmten irreduziblen Funktion \(\varphi_\nu(x)\) des Körpers \(\mathfrak K_\nu\), welche gleich \(f_\nu(x)\) sein kann und für \(\nu=0\) stets gleich \(f_\nu(x)\), in jedem Falle aber ein Faktor von \(f_\nu(x)\) ist. Wir gelangen so zu zwei Funktionensystemen
\[ F_\sigma=F=\{f_\nu(x)\},\qquad \Phi_\sigma=\Phi=\{\varphi_\nu(x)\}\qquad (0\leq \nu<\sigma). \]
\NFolio{10}{280}Wir nennen die Funktionen \(f_\nu(x)\) \emph{Hauptfunktionen}, die Funktionen \(\varphi_\nu(x)\) \emph{Hauptfaktoren der regulären Wohlordnung} und bezeichnen den durch \(f_\nu(x)\) bzw. \(\varphi_\nu(x)\) (\(\nu\geq1\)) bestimmten Abschnitt von \(F\) bzw. \(\Phi\) mit \(F_\nu\) bzw. \(\Phi_\nu\).\footnote{Um Mißverständnisse zu vermeiden, weisen wir noch darauf hin, daß den Funktionen \(f_\nu(x)\) innerhalb \(F\) eine bestimmte (durch den Index bezeichnete) Reihenfolge zukommt, die natürlich nichts mit der Reihenfolge zu tun hat, welche den Funktionen auf Grund von § 20, Def. 4. in \(\mathfrak K_0\) erteilt wurde.} --- Unter Bezugnahme auf diese Bezeichnung ergibt sich nun leicht:

1. \emph{Sind sämtliche Hauptfunktionen normal} (in bezug auf \(\mathfrak K_0\)), \emph{so ist der regulär geordnete Körper \(\mathfrak N=\mathfrak K_\sigma\) selbst normal. Er ist gerade hinreichend groß, um das System \(F\) der Hauptfunktionen vollständig zu zerfällen; ebenso ist jeder Hauptabschnitt \(\mathfrak K_\nu\) normal und reicht zur Zerfällung von \(F_\nu\) gerade hin. Das System \(F\) ist fortschreitend.}

Da nämlich jede der Normalfunktionen \(f_\rho(x)\) \((0\leq \rho<\nu)\) aus \(F_\nu\) \((0<\nu\leq\sigma)\) im Körper \(\mathfrak K_\nu=\mathfrak K_0(\mathfrak J_\nu)\) eine Nullstelle \(j_\rho\) besitzt, so muß sie in \(\mathfrak K_\nu\) vollständig zerfallen, und da der Körper \(\mathfrak K_\nu\) aus \(\mathfrak K_0\) nur durch Adjunktion von Nullstellen der Funktionen aus \(F_\nu\) hervorgeht, so reicht er zur Zerfällung von \(F_\nu\) gerade hin, ist also normal. Da ferner im Falle \(\nu<\sigma\) \(\mathfrak K_\nu\) das Element \(j_\nu\) nicht mehr enthält, die Funktion \(f_\nu(x)\) in \(\mathfrak K_\nu\) also nicht vollständig zerfällt, so ist \(F\) ein fortschreitendes System.

\emph{Definition 2. Normale Wohlordnung.} --- Es bezeichne \(\mathfrak N\) eine normale Erweiterung des wohlgeordneten Körpers \(\mathfrak K_0\); \(\mathfrak N\) sei in bezug auf \(\mathfrak K_0\) regulär geordnet, die Hauptfunktionen seien sämtlich normal. Verwenden wir die Buchstaben in derselben Bedeutung wie vorher, so ist \(j_\nu\) \((0\leq\nu<\sigma)\) Nullstelle der irreduziblen Funktion \(\varphi_\nu(x)\) aus \(\mathfrak K_\nu\) und \(\varphi_\nu(x)\) Faktor der in \(\mathfrak K_0\) irreduziblen Funktion \(f_\nu(x)\). Da \(\mathfrak K_\nu\) ein wohlgeordneter Körper ist, so kommt auf Grund von Def. 4., § 20 auch den Funktionen innerhalb \(\mathfrak K_\nu\) eine bestimmte Anordnung zu. Dies gilt also auch von den irreduziblen Faktoren, welche \(f_\nu(x)\) innerhalb \(\mathfrak K_\nu\) besitzt. Wir wollen nun annehmen, daß jede Funktion \(\varphi_\nu(x)\), sofern sie nicht einziger irreduzibler Faktor von \(f_\nu(x)\) innerhalb \(\mathfrak K_\nu\) ist, den übrigen irreduziblen Faktoren von \(f_\nu(x)\) innerhalb \(\mathfrak K_\nu\) vorangeht. Ist diese Voraussetzung erfüllt, so sagen wir: \(\mathfrak N\) \emph{ist in bezug auf \(\mathfrak K_0\) normal geordnet.} Die normale Wohlordnung ist also ein spezieller Fall der regulären.

\NFolio{10}{281}\emph{Definition 3. Ausgezeichnete Nullstellen der Hauptfunktionen, die zu einer normalen Wohlordnung gehören.} --- Es sei \(\mathfrak N\) eine normale und normal geordnete Erweiterung des wohlgeordneten Körpers \(\mathfrak K_0\), und es mögen die bisher gebrauchten Zeichen ihre Bedeutung beibehalten. Da die Hauptfunktion \(f_\nu(x)\) in bezug auf \(\mathfrak K_0\) normal ist, so kann der Körper \(\mathfrak K_\nu(j_\nu)\) erhalten werden, indem man \(\mathfrak K_\nu\) irgendeine Nullstelle von \(f_\nu(x)\) adjungiert. Alle diese Nullstellen sind primitive Elemente des Körpers \(\mathfrak K_\nu(j_\nu)\) in bezug auf \(\mathfrak K_\nu\), ihr Grad ist gleich dem Grade des Hauptfaktors \(\varphi_\nu(x)\), welcher jedenfalls größer als 1 ist. Im Falle unvollkommener Körper brauchen die Nullstellen von \(\varphi_\nu(x)\) nicht alle verschieden zu sein. Nehmen wir also an, \(\varphi_\nu(x)\) habe \(r\) verschiedene Nullstellen \(j_\nu,j_\nu',\ldots j_\nu^{(r-1)}\) und sei vom Grade \(n\), so ist \(n\geq r\geq1\), \(n>1\). Ist nun \(i_\nu\) irgendeine Nullstelle von \(f_\nu(x)\) (im Körper \(\mathfrak N\)), so erhalten wir sämtliche Elemente des Körpers \(\mathfrak K_\nu(j_\nu)\), indem wir in sämtlichen ganzen Funktionen \(g(x)\) aus \(\mathfrak K_\nu\), deren Grad kleiner als \(n\) ist, \(x\) durch \(i_\nu\) ersetzen. Unter diesen Funktionen gibt es also \(r\), welche für \(x=i_\nu\) in Nullstellen von \(\varphi_\nu(x)\) übergehen. Diesen \(r\) Funktionen kommt nach Def. 4., § 20 innerhalb \(\mathfrak K_\nu\) eine bestimmte Reihenfolge zu. Ist \(\psi(x)\) die erste unter ihnen und ist \(\psi(i_\nu)=j_\nu\), so nennen wir \(i_\nu\) eine \emph{ausgezeichnete Nullstelle von \(f_\nu(x)\).} (Diese Bezeichnung gebrauchen wir auch, wenn \(r=1\) ist, was nur bei unvollkommenen Körpern vorkommen kann.) Es gilt der Satz:

2. \emph{Das Hauptelement \(j_\nu\) ist ausgezeichnete Nullstelle von \(f_\nu(x)\), und unter den Nullstellen des Hauptfaktors \(\varphi_\nu(x)\) gibt es sonst keine ausgezeichnete.}

Da nämlich die Nullstellen \(j_\nu,j_\nu',\ldots j_\nu^{(r-1)}\) von \(\varphi_\nu(x)\) in \(\mathfrak K_\nu\) nicht vorkommen, so sind die \(r\) Funktionen aus \(\mathfrak K_\nu\), welche für \(x=i_\nu\) in diese Nullstellen übergehen, alle wenigstens vom Grade 1. Aus dem Umstande, daß der wohlgeordnete Körper \(\mathfrak K_\nu\) mit den Elementen \(0,\varepsilon\) beginnt, folgt, daß unter allen Funktionen aus \(\mathfrak K_\nu\), deren Grad \(\geq1\) ist, \(x\) die erste ist. Wählen wir also für \(i_\nu\) eine der Nullstellen von \(\varphi_\nu(x)\), so ist \(x\) die erste Funktion aus \(\mathfrak K_\nu\), welche für \(x=i_\nu\) in eine Nullstelle von \(\varphi_\nu(x)\) übergeht. Diese ist aber dann und nur dann gleich \(j_\nu\), wenn wir \(i_\nu=j_\nu\) wählen, womit die Behauptung erwiesen ist. --- Aus 2. ergibt sich noch:

3. \emph{Im Falle \(\varphi_\nu(x)=f_\nu(x)\), also jedenfalls für \(\nu=0\), ist \(j_\nu\) die einzige ausgezeichnete Nullstelle von \(f_\nu(x)\).}

Nunmehr beweisen wir:

\NFolio{10}{282}4. \emph{Ist \(\mathfrak N=\mathfrak K_0(\overline{\mathfrak J})\) normale Erweiterung des wohlgeordneten Körpers \(\mathfrak K_0\), ist jedes Element \(i_\nu\) des Systems \(\overline{\mathfrak J}_\sigma=\overline{\mathfrak J}=\{i_\nu\}\) \((0\leq\nu<\sigma)\) Nullstelle einer Normalfunktion \(f_\nu(x)\) aus \(\mathfrak K_0\) und ist das Funktionensystem \(F_\sigma=F=\{f_\nu(x)\}\) ein fortschreitendes (oder, was hier dasselbe besagt: ist das System \(\overline{\mathfrak J}\) ein fortschreitendes), so kann der Körper \(\mathfrak N\) auf eine und nur eine Weise in bezug auf \(\mathfrak K_0\) derartig normal geordnet werden, daß \(F\) das System der Hauptfunktionen darstellt und die Elemente \(i_\nu\) ausgezeichnete Nullstellen der zugehörigen Hauptfunktionen \(f_\nu(x)\) werden.}

Wir zeigen zunächst, daß es nicht zwei verschiedene Normalordnungen der bezeichneten Art geben kann. Nehmen wir an, es lägen zwei solche Normalordnungen \(\mathfrak N'\) und \(\mathfrak N''\) des Körpers \(\mathfrak N\) vor. Wir bezeichnen mit \(\mathfrak J_\sigma'=\mathfrak J'=\{j_\nu'\}\), \(\{\mathfrak K_\nu'\}\), \(\Phi_\sigma'=\Phi'=\{\varphi_\nu'(x)\}\) die Systeme der Hauptelemente, Hauptabschnitte, Hauptfaktoren von \(\mathfrak N'\), mit \(\mathfrak J_\sigma''=\mathfrak J''=\{j_\nu''\}\), \(\{\mathfrak K_\nu''\}\), \(\Phi_\sigma''=\Phi''=\{\varphi_\nu''(x)\}\) die entsprechenden Systeme für \(\mathfrak N''\). Mit \(\overline{\mathfrak J}_\nu\), \(F_\nu\), \(\mathfrak J_\nu'\), \(\mathfrak J_\nu''\), \(\Phi_\nu'\), \(\Phi_\nu''\) seien die durch \(i_\nu\), \(f_\nu(x)\) u. s. f. bestimmten Abschnitte von \(\overline{\mathfrak J}\), \(F\) u. s. f. bezeichnet. Dann stellen \(\mathfrak K_\nu'\), \(\mathfrak K_\nu''\) zwei Normalordnungen desselben Körpers \(\mathfrak K_0(\overline{\mathfrak J}_\nu)=\mathfrak K_0(\mathfrak J_\nu')=\mathfrak K_0(\mathfrak J_\nu'')\) dar, welcher zur Zerfällung des Systems \(F_\nu\) gerade ausreicht. Da \(i_0\) ausgezeichnetes Element von \(f_0(x)\) sein soll, so ist nach 3. \(j_0'=i_0=j_0''\). Wenn die Gleichung \(j_\nu'=j_\nu''\) nicht für jeden Index besteht, so nehmen wir den kleinsten, für welchen \(j_\nu'\neq j_\nu''\) ist. Dann ist \(\mathfrak J_\nu'=\mathfrak J_\nu''\), und da \(\mathfrak J_\nu'\) und \(\mathfrak J_\nu''\) die Systeme der Hauptelemente der in bezug auf \(\mathfrak K_0\) regulär geordneten Körper \(\mathfrak K_\nu'\), \(\mathfrak K_\nu''\) darstellen, so ist (auch unter Berücksichtigung der Anordnung) \(\mathfrak K_\nu'=\mathfrak K_\nu''\) (§ 20, 10.). Hieraus folgt weiter \(\varphi_\nu'(x)=\varphi_\nu''(x)\), weil \(\varphi_\nu'(x)\) bzw. \(\varphi_\nu''(x)\) den ersten irreduziblen Faktor von \(f'_\nu(x)\)\Sic{10-12} innerhalb \(\mathfrak K_\nu'=\mathfrak K_\nu''\) darstellt. Ist ferner innerhalb \(\mathfrak K_\nu'=\mathfrak K_\nu''\) \(\psi(x)\) die erste Funktion, welche für \(x=i_\nu\) Nullstelle von \(\varphi_\nu'(x)=\varphi_\nu''(x)\) wird, so erhalten wir, weil \(i_\nu\) ausgezeichnete Nullstelle von \(f_\nu(x)\) sein soll, \(j_\nu=\psi(i_\nu)=j_\nu''\)\Sic{10-13}, im Widerspruch mit der Annahme \(j_\nu'\neq j_\nu''\). Mithin ist \(\mathfrak J'=\mathfrak J''\), und daraus folgt nach § 20, 10. \(\mathfrak N'=\mathfrak N''\).

Wir haben jetzt zu zeigen, daß eine Normalordnung der verlangten Art existiert. --- Für \(\sigma=1\) erhalten wir dieselbe, indem wir \(\mathfrak N\) in bezug auf \(\mathfrak K_0\) primitiv mit \(i_0\) als Hauptelement ordnen. Für \(\sigma>1\) ist der Beweis durch Induktion zu führen. Ist \(\sigma\) keine Limeszahl, so bezeichne \(\mathfrak K_{\sigma-1}\) diejenige Normalordnung des Körpers \(\mathfrak K_0(\overline{\mathfrak J}_{\sigma-1})\), für welche \(F_{\sigma-1}\) das System der Hauptfunktionen darstellt und jedes Element \(i_\nu\) \((\nu<\sigma-1)\) \NFolio{10}{283}ausgezeichnete Nullstelle von \(f_\nu(x)\) wird. Ist dann innerhalb des wohlgeordneten Körpers \(\mathfrak K_{\sigma-1}\) \(\varphi_{\sigma-1}(x)\) der erste irreduzible Faktor von \(f_{\sigma-1}(x)\), \(\psi(x)\) die erste Funktion, welche für \(x=i_{\sigma-1}\) zu einer Nullstelle von \(\varphi_{\sigma-1}(x)\) wird, so setzen wir \(\psi(i_{\sigma-1})=j_{\sigma-1}\) und ordnen \(\mathfrak N\) primitiv in bezug auf \(\mathfrak K_{\sigma-1}\) mit \(j_{\sigma-1}\) als Hauptelement. Dann hat man, wie sofort ersichtlich, die verlangte Normalordnung. --- Ist \(\sigma\) Limeszahl, so stelle für jedes \(\nu<\sigma\) \(\mathfrak K_\nu\) diejenige Normalordnung des Körpers \(\mathfrak K_0(\overline{\mathfrak J}_\nu)\) dar, für welche \(F_\nu\) das System der Hauptfunktionen ist, während jedes Element \(i_\mu\) \((\mu<\nu)\) ausgezeichnete Nullstelle von \(f_\mu(x)\) wird. Dann zeigt eine einfache Überlegung, daß jeder Körper der Folge \(\{\mathfrak K_\nu\}\) \((0\leq\nu<\sigma)\) Abschnitt aller späteren ist, und daß die Gesamtheit der in diesen Körpern auftretenden Elemente eine Wohlordnung von \(\mathfrak N\) liefert, die allen Bedingungen der Aufgabe entspricht.

5. \emph{Sind \(\mathfrak K_0\) und \(\overline{\mathfrak K}_0\) ähnlich-isomorphe Körper, ist \(\mathfrak N=\mathfrak K_\sigma\) eine normale und normal geordnete Erweiterung von \(\mathfrak K_0\), \(\overline{\mathfrak N}=\overline{\mathfrak K}_\sigma\) eine ebensolche von \(\overline{\mathfrak K}_0\), sind \(F=\{f_\nu(x)\}\), \(\overline F=\{\overline f_\nu(x)\}\) \((0\leq\nu<\sigma)\) die zugehörigen Systeme der Hauptfunktionen und werden durch die zwischen \(\mathfrak K_0\) und \(\overline{\mathfrak K}_0\) bestehende ähnlich-isomorphe Beziehung \(\pi_0\) die Funktionen \(f_\nu(x)\) und \(\overline f_\nu(x)\) einander zugeordnet, so sind \(\mathfrak N\) und \(\overline{\mathfrak N}\) ähnlich-isomorph.}

Beweis durch Induktion: Ist \(\sigma=1\), \(n\) der Grad von \(f_0(x)\) und \(\overline f_0(x)\) und sind \(j_0\), \(\overline j_0\) die Hauptelemente, so erhält man alle Elemente von \(\mathfrak N\) bzw. \(\overline{\mathfrak N}\), indem man in allen Funktionen \(g(x)\), \(\overline g(x)\) aus \(\mathfrak K_0\) bzw. \(\overline{\mathfrak K}_0\), deren Grad kleiner als \(n\) ist, \(x\) durch \(j_0\) bzw. \(\overline j_0\) ersetzt. Den Funktionen \(g(x)\) kommt in \(\mathfrak K_0\), den Funktionen \(\overline g(x)\) in \(\overline{\mathfrak K}_0\) eine bestimmte Reihenfolge zu, und aus dem Umstande, daß \(\pi_0\) eine ähnliche Beziehung zwischen \(\mathfrak K_0\) und \(\overline{\mathfrak K}_0\) darstellt, ergibt sich sofort, daß auch die durch \(\pi_0\) vermittelte Beziehung zwischen den Funktionen aus \(\mathfrak K_0\) und \(\overline{\mathfrak K}_0\) eine ähnliche ist. Weiter folgt aus § 20, Def. 5., daß wir eine ähnliche \(\pi_0\) umfassende Beziehung \(\pi_1\) zwischen \(\mathfrak N=\mathfrak K_0(j_0)\) und \(\overline{\mathfrak N}=\overline{\mathfrak K}_0(\overline j_0)\) erhalten, wenn wir jedem Element \(g(j_0)\) aus \(\mathfrak N\) das Element \(\overline g(\overline j_0)\) aus \(\overline{\mathfrak N}\) entsprechen lassen, wobei \(\overline g(x)\) die der Funktion \(g(x)\) aus \(\mathfrak K_0\) in der Beziehung \(\pi_0\) entsprechende Funktion aus \(\overline{\mathfrak K}_0\) bezeichnet. Da ferner \(\pi_0\) einen Isomorphismus darstellt, so folgt, wie bei § 8, 1., daß auch die Beziehung \(\pi_1\) zugleich isomorph ist. --- Ist \(\sigma>1\) und bezeichnen wir mit \(\mathfrak K_\nu\), \(\overline{\mathfrak K}_\nu\) \((\nu<\sigma)\) die Hauptabschnitte von \(\mathfrak N\) bzw. \(\overline{\mathfrak N}\), so stellen \(\mathfrak K_\nu\) und \(\overline{\mathfrak K}_\nu\) normale und normal geordnete \NFolio{10}{284}Erweiterungen von \(\mathfrak K_0\) und \(\overline{\mathfrak K}_0\) dar, deren Hauptfunktionen durch \(\pi_0\) ineinander übergeführt werden, und wir dürfen als erwiesen ansehen, daß \(\mathfrak K_\nu\) und \(\overline{\mathfrak K}_\nu\) ähnlich-isomorph sind, d. h. daß die einzige zwischen \(\mathfrak K_\nu\) und \(\overline{\mathfrak K}_\nu\) bestehende ähnliche Beziehung \(\pi_\nu\) zugleich isomorph ist. Ist \(\mu<\nu<\sigma\), so sind \(\mathfrak K_\mu\) und \(\overline{\mathfrak K}_\mu\) ähnliche Abschnitte von \(\mathfrak K_\nu\) bzw. \(\overline{\mathfrak K}_\nu\), werden also durch \(\pi_\nu\) ebenso wie durch \(\pi_\mu\) ähnlich aufeinander abgebildet. Die Beziehung \(\pi_\mu\) bildet also einen Teil von \(\pi_\nu\). Daraus folgt, wenn \(\sigma\) Limeszahl, also jedes Element von \(\mathfrak N\) bzw. \(\overline{\mathfrak N}\) in einem Körper \(\mathfrak K_\nu\) bzw. \(\overline{\mathfrak K}_\nu\) vorkommt, daß durch die Beziehungen \(\pi_\nu\) eine ein-eindeutige Abbildung \(\pi_\sigma\) von \(\mathfrak N\) auf \(\overline{\mathfrak N}\) hergestellt wird. Eine einfache Überlegung zeigt, daß die Abbildung \(\pi_\sigma\) eine ähnliche ist, weil dies bei den Abbildungen \(\pi_\nu\) der Fall ist; ebenso, daß \(\pi_\sigma\) ein Isomorphismus ist, weil die Beziehungen \(\pi_\nu\) Isomorphismen darstellen. --- Ist \(\sigma\) keine Limeszahl, so hat man zunächst zwischen \(\mathfrak K_{\sigma-1}\) und \(\overline{\mathfrak K}_{\sigma-1}\) die ähnlich-isomorphe Beziehung \(\pi_{\sigma-1}\), welche \(\pi_0\) umfaßt, also die Hauptfunktionen \(f_{\sigma-1}(x)\) und \(\overline f_{\sigma-1}(x)\) einander zuordnet. Es wird ferner durch \(\pi_{\sigma-1}\) der Hauptfaktor \(\varphi_{\sigma-1}(x)\) als erster Faktor von \(f_{\sigma-1}(x)\) innerhalb \(\mathfrak K_{\sigma-1}\) in den ersten Faktor von \(\overline f_{\sigma-1}(x)\) innerhalb \(\overline{\mathfrak K}_{\sigma-1}\), d. i. \(\overline\varphi_{\sigma-1}(x)\) verwandelt. Die Körper \(\mathfrak N\) und \(\overline{\mathfrak N}\) erweisen sich als normale und normal geordnete Erweiterungen von \(\mathfrak K_{\sigma-1}\) und \(\overline{\mathfrak K}_{\sigma-1}\) mit nur je einer Hauptfunktion \(\varphi_{\sigma-1}(x)\) bzw. \(\overline\varphi_{\sigma-1}(x)\). Da \(\mathfrak K_{\sigma-1}\) und \(\overline{\mathfrak K}_{\sigma-1}\) durch \(\pi_{\sigma-1}\) ähnlich-isomorph aufeinander abgebildet werden und \(\pi_{\sigma-1}\) zugleich die Hauptfunktionen ineinander überführt, so folgt das Bestehen der ähnlich-isomorphen Beziehung zwischen \(\mathfrak N\) und \(\overline{\mathfrak N}\) wie im Falle \(\sigma=1\).

Lassen wir in Satz 5. \(\mathfrak K_0\) und \(\overline{\mathfrak K}_0\) zu einem und demselben wohlgeordneten Körper zusammenfallen, so ergibt sich:

6. \emph{Sind \(\mathfrak N\) und \(\overline{\mathfrak N}\) normale und normal geordnete Erweiterungen des wohlgeordneten Körpers \(\mathfrak K_0\) und gehört zu beiden dasselbe System \(\{f_\nu(x)\}\) von Hauptfunktionen, so sind \(\mathfrak N\) und \(\overline{\mathfrak N}\) ähnlich-isomorph.}

7. \emph{Ist \(\mathfrak K_0\) ein wohlgeordneter Körper, \(F=F_\sigma=\{f_\nu(x)\}\) \((0\leq\nu<\sigma)\) ein fortschreitendes System von Normalfunktionen aus \(\mathfrak K_0\), so gibt es normale und normal geordnete Erweiterungen von \(\mathfrak K_0\) mit dem Hauptfunktionensystem \(F\).}

Beweis durch Induktion: Im Falle \(\sigma=1\) können wir nach § 8, 1. eine Erweiterung \(\mathfrak N\) bestimmen, welche zur Zerfällung von \(f_0(x)\) gerade \NFolio{10}{285}hinreicht. \(\mathfrak N\) ist normal, und da auch \(f_0(x)\) normal ist, so wird \(\mathfrak N=\mathfrak K_0(j_0)\), wenn \(j_0\) irgendeine Nullstelle von \(f_0(x)\) in \(\mathfrak N\) ist. Ordnen wir \(\mathfrak N\) in bezug auf \(\mathfrak K_0\) primitiv und so, daß \(j_0\) Hauptelement wird, so ist sofort zu sehen, daß \(\mathfrak N\) den Bedingungen des Satzes entspricht. --- Ist \(\sigma>1\) und keine Limeszahl, so bezeichne \(\mathfrak K_{\sigma-1}\) eine normale und normal geordnete Erweiterung von \(\mathfrak K_0\) mit dem Hauptfunktionensystem \(F_{\sigma-1}=\{f_\nu(x)\}\) \((0\leq\nu<\sigma-1)\). Von den irreduziblen Faktoren, welche die Normalfunktion \(f_{\sigma-1}(x)\) im wohlgeordneten Körper \(\mathfrak K_{\sigma-1}\) besitzt, sei \(\varphi_{\sigma-1}(x)\) die erste. Ihr Grad muß, da \(\mathfrak K_{\sigma-1}\) zur Zerfällung von \(F_{\sigma-1}\) gerade hinreicht (Satz 1.) und das Normalfunktionensystem \(F\) fortschreitet, größer als 1 sein. Erweitert man \(\mathfrak K_{\sigma-1}\) durch Adjunktion einer Nullstelle \(j_{\sigma-1}\) von \(\varphi_{\sigma-1}(x)\) zu einem Körper \(\mathfrak N\) und ordnet man diesen primitiv in bezug auf \(\mathfrak K_{\sigma-1}\) mit \(j_{\sigma-1}\) als Hauptelement, so entspricht \(\mathfrak N\) offenbar den Bedingungen des Satzes 7. --- Ist \(\sigma\) Limeszahl, so bezeichne \(\mathfrak K_\nu'\) \((0<\nu<\sigma)\) eine normale und normal geordnete Erweiterung von \(\mathfrak K_0\) mit dem Hauptfunktionensystem \(F_\nu=\{f_\lambda(x)\}\) \((0\leq\lambda<\nu)\). Ist \(\mu<\nu\), so besitzt \(\mathfrak K_\nu'\) einen Hauptabschnitt, der in bezug auf \(\mathfrak K_0\) normal und normal geordnet ist und das Hauptfunktionensystem \(F_\mu\) hat. Nach 6. muß dieser Abschnitt zu \(\mathfrak K_\mu'\) ähnlich-isomorph sein. Somit ergibt sich: \emph{Von den Körpern der Folge \(\mathfrak K_0,\{\mathfrak K_\nu'\}\) \((0<\nu<\sigma)\) ist jeder einem Abschnitt jedes späteren ähnlich-isomorph.} Mithin gibt es (§ 20, 4.) einen wohlgeordneten Körper \(\overline{\mathfrak N}\) von der Beschaffenheit, daß \(\mathfrak K_0\) einem Abschnitt \(\overline{\mathfrak K}_0\) und jeder Körper \(\mathfrak K_\nu'\) \((0<\nu<\sigma)\) einem Abschnitt \(\overline{\mathfrak K}_\nu\) von \(\overline{\mathfrak N}\) ähnlich-isomorph ist, und daß jedes Element aus \(\overline{\mathfrak N}\) in Abschnitten \(\overline{\mathfrak K}_\nu\) vorkommt. Aus dem Umstande, daß zwischen \(\mathfrak K_0\) und \(\overline{\mathfrak K}_0\) eine ähnlich-isomorphe Beziehung besteht, folgt, daß man einen zu \(\overline{\mathfrak N}\) ähnlich-isomorphen Körper \(\mathfrak N\) erhält, der zugleich Erweiterungskörper von \(\mathfrak K_0\) ist, wenn man den Abschnitt \(\overline{\mathfrak K}_0\) von \(\overline{\mathfrak N}\) durch das wohlgeordnete System \(\mathfrak K_0\) ersetzt und verfügt, daß jede Kompositionsgleichung \((a+b=c,\ a\cdot b=d)\) aus \(\overline{\mathfrak N}\) zu einer Kompositionsgleichung aus \(\mathfrak N\) werden soll, falls für die in ihr eventuell auftretenden Elemente von \(\overline{\mathfrak K}_0\) die entsprechenden von \(\mathfrak K_0\) substituiert werden. Durch diese Substitution geht jeder Abschnitt \(\overline{\mathfrak K}_\nu\) von \(\overline{\mathfrak N}\) in einen zu ihm, also auch zu \(\mathfrak K_\nu'\) ähnlich-isomorphen Abschnitt \(\mathfrak K_\nu\) von \(\mathfrak N\) über, und jedes Element von \(\mathfrak N\) kommt in solchen Abschnitten \(\mathfrak K_\nu\) vor. Durch die ähnlich-isomorphe Beziehung \(\pi_\nu\) zwischen \(\mathfrak K_\nu'\) und \(\mathfrak K_\nu\) werden alle Ordnungsbeziehungen und Gleichungen des einen Körpers in richtige Ordnungsbeziehungen und Gleichungen \NFolio{10}{286}des andern übergeführt. Da ferner durch \(\pi_\nu\) die Elemente von \(\mathfrak K_0\), also auch die Funktionen des Systems \(F\) nicht alteriert werden, so stellt \(\mathfrak K_\nu\) wie \(\mathfrak K_\nu'\) eine normale und normal geordnete Erweiterung von \(\mathfrak K_0\) mit \(F_\nu\) als Hauptfunktionensystem dar. Aus dem Umstande, daß der Körper \(\mathfrak N\) sich aus den Elementen der Körperfolge \(\{\mathfrak K_\nu\}\) zusammensetzt, und daß jeder Körper dieser Folge Abschnitt aller späteren und Abschnitt von \(\mathfrak N\) ist, ist aber sofort zu ersehen, daß auch \(\mathfrak N\) selbst in bezug auf \(\mathfrak K_0\) normal geordnet ist, und daß \(F\) das zugehörige System von Hauptfunktionen darstellt.

Aus dem bisherigen ergibt sich nun leicht der fundamentale Satz:

8. \emph{Ist \(\mathfrak K_0\) ein beliebiger Körper, \(S\) ein beliebiges System ganzer Funktionen in \(\mathfrak K_0\), so gibt es eine und im wesentlichen nur eine Erweiterung von \(\mathfrak K_0\), welche gerade hinreichend groß ist, um alle Funktionen des Systems \(S\) in Linearfaktoren zu zerfällen.}

Beweis: Bei der hier behandelten Frage kann das System \(S\) durch irgendein äquivalentes System ersetzt werden (§ 18, 3.), und es darf daher angenommen werden, daß \(S\) nur Normalfunktionen enthält (§ 18, 6.). Ferner können wir uns das System \(S\) wohlgeordnet denken und, falls es nicht fortschreitend ist, durch ein äquivalentes fortschreitendes Teilsystem ersetzen (§ 20, 1.). Demnach dürfen wir von vornherein annehmen, daß ein fortschreitendes System von Normalfunktionen \(F=\{f_\nu(x)\}\) vorliegt. Ferner ist es gestattet, den Körper \(\mathfrak K_0\) wohlgeordnet vorauszusetzen. Dann aber gibt es nach 7. eine normale und normal geordnete Erweiterung \(\mathfrak N\) von \(\mathfrak K_0\) mit \(F\) als Hauptfunktionensystem, und diese ist nach 1. zur vollständigen Zerfällung von \(F\) gerade hinreichend. --- Nehmen wir nun an, daß noch eine zweite Erweiterung \(\overline{\mathfrak N}\) von \(\mathfrak K_0\) vorliegt, welche zur vollständigen Zerfällung von \(F\) gerade hinreicht. Dann haben wir die Äquivalenz der Erweiterungen \(\mathfrak N\) und \(\overline{\mathfrak N}\) nachzuweisen. \emph{Zu diesem Zwecke machen wir vom Auswahlprinzip Gebrauch.} Wir denken uns nämlich aus den Nullstellen, welche die Funktionen \(f_\nu(x)\) in \(\overline{\mathfrak N}\) besitzen, je eine herausgegriffen, so daß wir ein System \(\overline{\mathfrak J}=\{i_\nu\}\) haben, wo \(i_\nu\) Nullstelle von \(f_\nu(x)\) ist. Da es sich um Normalfunktionen handelt, wird \(\overline{\mathfrak N}=\mathfrak K_0(\overline{\mathfrak J})\). Nach 4. kann \(\overline{\mathfrak N}\) in bezug auf \(\mathfrak K_0\) normal so geordnet werden, daß \(F\) das System der Hauptfunktionen wird (und daß die Elemente \(i_\nu\) ausgezeichnete Nullstellen\NFolio{10}{287}  der Hauptfunktionen werden. Dies letztere ist jetzt von keiner Bedeutung mehr, aber ohne diesen Teil konnte der Satz 4. nicht bewiesen werden). Somit sind \(\mathfrak N\) und \(\overline{\mathfrak N}\) normale und normal geordnete Erweiterungen von \(\mathfrak K_0\) mit demselben System von Hauptfunktionen, und es besteht zwischen ihnen eine ähnlich-isomorphe Beziehung \(\pi\) (Satz 6.). Da durch diese jedes Element des gemeinsamen Abschnitts \(\mathfrak K_0\) sich selbst zugeordnet wird, so sind die Erweiterungen \(\mathfrak N\) und \(\overline{\mathfrak N}\) äquivalent.

Aus 8. folgt weiter durch Spezialisierung:

9. \emph{Jeder Körper läßt sich, und zwar im wesentlichen nur auf eine Art, algebraisch zu einem algebraisch abgeschlossenen Körper erweitern. --- Jedem beliebigen Körpertypus entspricht auf diese Weise ein bestimmter abgeschlossener.}

Verstehen wir nämlich unter \(S\) das System \emph{aller} ganzen Funktionen aus \(\mathfrak K_0\), so ist ein Erweiterungskörper von \(\mathfrak K_0\) dann und nur dann algebraisch abgeschlossen und in bezug auf \(\mathfrak K_0\) algebraisch, wenn er zur Zerfällung von \(S\) gerade hinreicht. Hieraus folgt nach 8. der erste Teil von 9. --- Es sei nun irgendein Körpertypus gegeben, es seien \(\mathfrak K_0\) und \(\mathfrak K_0'\) zwei Körper dieses Typus und \(\mathfrak L\) und \(\mathfrak L'\) algebraische und algebraisch abgeschlossene Erweiterungen von \(\mathfrak K_0\) und \(\mathfrak K_0'\). Dann ist zu zeigen, daß \(\mathfrak L\) und \(\mathfrak L'\) von gleichem Typus sind. Zu diesem Zweck führen wir ein System \(\mathfrak S\) von neuen Elementen ein, die wir den nicht zu \(\mathfrak K_0'\) gehörigen Elementen von \(\mathfrak L'\) eindeutig zuordnen. Diese Zuordnung gibt zusammen mit einem Isomorphismus \(\pi_0\) zwischen \(\mathfrak K_0\) und \(\mathfrak K_0'\) eine Abbildung \(\pi_1\) zwischen \(\mathfrak L'\) und \(\overline{\mathfrak L}=\mathfrak K_0+\mathfrak S\). Verfügen wir, daß durch \(\pi_1\) jede Kompositionsgleichung \(a'+b'=c'\), \(a'\cdot b'=d'\) aus \(\mathfrak L'\), auch wenn die Elemente \(a'\), \(b'\) nicht beide zu \(\mathfrak K_0'\) gehören, in eine Kompositionsgleichung aus \(\overline{\mathfrak L}\) übergehen soll, so wird \(\overline{\mathfrak L}\) ein zu \(\mathfrak L'\) isomorpher, mithin algebraisch abgeschlossener Körper und stellt eine algebraische Erweiterung von \(\mathfrak K_0\) dar. \(\mathfrak L\) und \(\overline{\mathfrak L}\) sind daher nach dem ersten bereits bewiesenen Teil von 9. äquivalente Erweiterungen von \(\mathfrak K_0\), und wir haben eine isomorphe Beziehung \(\overline\pi_1\) zwischen \(\mathfrak L\) und \(\overline{\mathfrak L}\), welche die Elemente von \(\mathfrak K_0\) ungeändert läßt. Aus \(\overline\pi_1\) und \(\pi_1\) resultiert die nachzuweisende isomorphe Beziehung zwischen \(\mathfrak L\) und \(\mathfrak L'\). Dieselbe stellt sich als eine Erweiterung des zwischen \(\mathfrak K_0\) und \(\mathfrak K_0'\) bestehenden Isomorphismus \(\pi_0\) dar.

\section*{§ 22. Transzendente Erweiterungen. Algebraische Abhängigkeit zwischen Elementen eines Erweiterungskörpers.}

\NFolio{10}{288}\emph{Jede nicht algebraische Erweiterung eines Körpers nennen wir transzendent.} --- Den folgenden Untersuchungen, welche uns zu einer übersichtlichen Einteilung aller Körper führen sollen, legen wir einen Körper \(\mathfrak K\) zugrunde und beziehen auf diesen Ausdrücke wie „Erweiterungskörper“, „transzendent“ u. s. f., sofern nichts anderes bemerkt ist. Ist \(\mathfrak S\) ein System von Elementen eines Erweiterungskörpers \(\mathfrak L\), \(a\) ein Element aus \(\mathfrak L\), so nennen wir \(a\) \emph{\Example{5}algebraisch abhängig von \(\mathfrak S\)} (\emph{in bezug auf \(\mathfrak K\)}), wenn \(a\) in bezug auf den Körper \(\mathfrak K(\mathfrak S)\) algebraisch ist; ein Elementensystem \(\mathfrak S'\) nennen wir algebraisch abhängig von \(\mathfrak S\), wenn jedes Element aus \(\mathfrak S'\) von \(\mathfrak S\) algebraisch abhängt.

1. \emph{Hängt das Element \(a\) vom System \(\mathfrak S\) algebraisch ab, so gibt es ein endliches Teilsystem \(\mathfrak S'\) von \(\mathfrak S\), von welchem \(a\) algebraisch abhängt.}

Denn aus unserer Voraussetzung folgt, daß \(a\) Nullstelle einer ganzen Funktion \(\varphi(x)\) des Körpers \(\mathfrak K(\mathfrak S)\) ist. Da \(\varphi(x)\) nur endlich viele Koeffizienten hat, so gibt es ein endliches Teilsystem \(\mathfrak S'\) von \(\mathfrak S\) derart, daß diese Koeffizienten schon in \(\mathfrak K(\mathfrak S')\) vorkommen. Dann hängt aber \(a\) von \(\mathfrak S'\) algebraisch ab.

2. \emph{Hängt \(\mathfrak S_3\) von \(\mathfrak S_2\), \(\mathfrak S_2\) von \(\mathfrak S_1\) algebraisch ab, so ist \(\mathfrak S_3\) algebraisch abhängig von \(\mathfrak S_1\).}

Setzen wir nämlich \(\mathfrak K(\mathfrak S_1)=\mathfrak K_1\), \(\mathfrak K(\mathfrak S_2)=\mathfrak K_2\), so folgt aus unserer Voraussetzung, daß \(\mathfrak K_1(\mathfrak S_2)\) in bezug auf \(\mathfrak K_1\), \(\mathfrak K_2(\mathfrak S_3)\) in bezug auf \(\mathfrak K_2\) algebraisch ist (§ 7, 7.). Da \(\mathfrak K_2\) Teilkörper von \(\mathfrak K_1(\mathfrak S_2)\) ist, so sind die Elemente von \(\mathfrak K_2(\mathfrak S_3)\) in bezug auf \(\mathfrak K_1(\mathfrak S_2)\), also auch in bezug auf \(\mathfrak K_1=\mathfrak K(\mathfrak S_1)\) algebraisch (§ 7, 9.). Mithin sind die Elemente von \(\mathfrak S_3\) in bezug auf \(\mathfrak K(\mathfrak S_1)\) algebraisch, w. z. b. w.

Nennen wir daher zwei Systeme \(\mathfrak S_1,\mathfrak S_2\) \emph{algebraisch äquivalent} (\emph{in bezug auf \(\mathfrak K\)}) oder kurz \emph{äquivalent}, wenn jedes vom andern algebraisch abhängt, so sind zwei Systeme, die einem dritten äquivalent sind, auch untereinander äquivalent u. s. f.

Wir nennen ein System \(\mathfrak S\) von Elementen eines Erweiterungskörpers \emph{algebraisch reduzibel} (\emph{in bezug auf \(\mathfrak K\)}) oder kurz \emph{reduzibel}, wenn es einem echten Teil von sich selbst äquivalent ist oder aus einem einzigen, in \NFolio{10}{289}bezug auf \(\mathfrak K\) algebraischen Element besteht; andernfalls nennen wir \(\mathfrak S\) (\emph{algebraisch}) \emph{irreduzibel}. Aus dieser Erklärung ist sofort zu sehen, daß in einem reduziblen System, welches mehr als ein Element enthält, wenigstens \emph{ein} Element vorkommt, das von dem System der übrigen Elemente algebraisch abhängt. Hieraus ergibt sich in Verbindung mit 1. unmittelbar:

3. \emph{Jedes Teilsystem eines \Example{41}irreduziblen Systems ist irreduzibel.}

4. \emph{Jedes reduzible System enthält ein endliches reduzibles Teilsystem.}

\emph{Rein transzendente Erweiterungen.} --- Eine Erweiterung eines Körpers nennen wir \emph{rein transzendent}, wenn sie durch Adjunktion eines irreduziblen Systems \(\mathfrak S\) erhalten werden kann. Besteht \(\mathfrak S\) nur aus endlich vielen Elementen \(x_1,x_2,\ldots x_n\), so haben wir es mit einer solchen Erweiterung zu tun, wie wir sie am Schluß von § 5 betrachtet haben: Der Körper \(\mathfrak K(\mathfrak S)\) besteht aus den rationalen Funktionen der Transzendenten oder Unbestimmten \(x_1,x_2,\ldots x_n\) mit Koeffizienten aus \(\mathfrak K\). Ist das System \(\mathfrak S\) unendlich, so besteht \(\mathfrak K(\mathfrak S)\) aus den Elementen aller Körper \(\mathfrak K(\mathfrak S')\), worin \(\mathfrak S'\) jedes endliche Teilsystem von \(\mathfrak S\) bezeichnet. Die allgemeinste rein transzendente Erweiterung wird daher erhalten, indem man ein beliebiges System \(\mathfrak S\) von unendlich vielen „Unbestimmten“ einführt. Jedes endliche Teilsystem \(\mathfrak S'\) von \(\mathfrak S\) liefert dann eine Erweiterung \(\mathfrak K(\mathfrak S')\) der früher betrachteten Art, und die Gesamtheit aller Körper \(\mathfrak K(\mathfrak S')\) konstituiert einen Körper (§ 2, 2.), der aus \(\mathfrak K\) durch Adjunktion des irreduziblen Systems \(\mathfrak S\) hervorgeht. --- Hat man zwei Erweiterungen \(\mathfrak K(\mathfrak S_1)\), \(\mathfrak K(\mathfrak S_2)\), sind \(\mathfrak S_1\) und \(\mathfrak S_2\) irreduzible Systeme, und ist die endliche oder unendlich große Anzahl ihrer Elemente (Kardinalzahl, \Example{52}Mächtigkeit) gleich, d. h. kann man zwischen ihren Elementen eine ein-eindeutige Beziehung \(\varphi\) herstellen, so gibt es einen bestimmten Isomorphismus \(\pi\) zwischen \(\mathfrak K(\mathfrak S_1)\) und \(\mathfrak K(\mathfrak S_2)\), durch welchen jedes Element von \(\mathfrak K\) sich selbst zugeordnet wird und die Elemente von \(\mathfrak S_1\) und \(\mathfrak S_2\) aufeinander in derselben Weise wie durch \(\varphi\) bezogen werden. Dies wurde für den Fall endlicher Systeme in § 5 gezeigt, folgt aber daraus auf Grund einer einfachen Überlegung sofort für unendliche Systeme. Also:

5. \emph{Zwei rein transzendente Erweiterungen \(\mathfrak K(\mathfrak S_1)\), \(\mathfrak K(\mathfrak S_2)\) eines Körpers \(\mathfrak K\), bei denen die irreduziblen Systeme \(\mathfrak S_1\), \(\mathfrak S_2\) gleich viele Elemente enthalten, sind äquivalent.}

6. \emph{Wird ein irreduzibles System \(\mathfrak S\) durch Hinzufügung eines Elementes \(a\) reduzibel, so ist \(a\) von \(\mathfrak S\) algebraisch abhängig.}

\NFolio{10}{290}Das reduzible System \(\mathfrak S+a\) enthält nämlich ein endliches reduzibles System \(\mathfrak T\). \(a\) muß in \(\mathfrak T\) vorkommen, weil sonst \(\mathfrak T\) Teil von \(\mathfrak S\), also irreduzibel wäre. Es sei \(\mathfrak T=\mathfrak T'+a\), und es bestehe \(\mathfrak T'\) aus den Elementen \(x_1,x_2,\ldots x_n\). Da \(\mathfrak T'\) irreduzibel ist, so ist jeder Körper der Folge
\[ \mathfrak K, \quad \mathfrak K_1=\mathfrak K(x_1), \quad \mathfrak K_2=\mathfrak K_1(x_2), \quad \ldots \quad \mathfrak K_n=\mathfrak K_{n-1}(x_n)=\mathfrak K(\mathfrak T') \]
in bezug auf den vorangehenden transzendent. Wäre auch \(\mathfrak K_n(a)\) in bezug auf \(\mathfrak K_n\) transzendent, so wäre (§ 5, 9.) jedes Element aus \(\mathfrak T\) von dem System der übrigen Elemente algebraisch unabhängig, \(\mathfrak T\) wäre irreduzibel. Da dies nicht der Fall ist, so ist \(a\) in bezug auf \(\mathfrak K_n=\mathfrak K(\mathfrak T')\) algebraisch, also von \(\mathfrak T'\) und somit auch von \(\mathfrak S\) algebraisch abhängig.

7. \emph{Ist \(\mathfrak S\) ein (in bezug auf \(\mathfrak K\)) irreduzibles System, das Element \(a\) in bezug auf \(\mathfrak K\) transzendent, aber von \(\mathfrak S\) algebraisch abhängig, so enthält \(\mathfrak S\) ein bestimmtes endliches Teilsystem \(\mathfrak T\) von folgender Beschaffenheit: \(a\) ist von \(\mathfrak T\) algebraisch abhängig; jedes Teilsystem von \(\mathfrak S\), von welchem \(a\) algebraisch abhängt, enthält das System \(\mathfrak T\); wird irgendein Element aus \(\mathfrak T\) durch \(a\) ersetzt, so geht \(\mathfrak S\) in ein äquivalentes irreduzibles System über; keinem der übrigen Elemente von \(\mathfrak S\) kommt diese Eigenschaft zu.}

Beweis: Es bezeichne \(\mathfrak S'\) irgendein Teilsystem von \(\mathfrak S\), von welchem \(a\) algebraisch abhängt (das System \(\mathfrak S\) selbst nicht ausgeschlossen). Dann besitzt \(\mathfrak S'\) endliche Teilsysteme, von denen \(a\) algebraisch abhängt. Es sei \(\mathfrak T\) ein solches mit möglichst wenig Elementen. Die Elemente von \(\mathfrak T\) seien \(\alpha_1,\alpha_2,\ldots \alpha_m\), und es werde mit \(\mathfrak T_i\) \((i=1,\ldots m)\) das System bezeichnet, welches nach Fortlassung von \(\alpha_i\) aus \(\mathfrak T\) zurückbleibt (im Falle \(m=1\) das leere System). Da \(a\) vom System \(\mathfrak T\) algebraisch abhängig, von jedem der Systeme \(\mathfrak T_i\) algebraisch unabhängig ist, so ist das System \(\mathfrak T+a\) reduzibel, während die Systeme \(\mathfrak T_i+a\) irreduzibel sind (Satz 6.). Dies gilt auch im Falle \(m=1\), weil \(a\) in bezug auf \(\mathfrak K\) transzendent ist. Da das irreduzible System \(\mathfrak T_i+a\) durch Hinzufügung von \(\alpha_i\) in das reduzible \(\mathfrak T+a\) übergeht, so hängt \(\alpha_i\) von \(\mathfrak T_i+a\) algebraisch ab, und die Systeme \(\mathfrak T_i+a\) und \(\mathfrak T+a\) sind äquivalent. Ebenso sind \(\mathfrak T\) und \(\mathfrak T+a\) äquivalent. Somit sehen wir: \emph{Die \(m+1\) Systeme \(\mathfrak T_i+a\), \(\mathfrak T\) sind \(\mathfrak T+a\), also auch einander äquivalent.}

Wir wollen nun zeigen, daß jedes Teilsystem \(\mathfrak S''\) von \(\mathfrak S\), von dem \(a\) algebraisch abhängt, das System \(\mathfrak T\) enthalten muß. Zu diesem Zweck bezeichnen wir mit \(\mathfrak U\) ein endliches aus möglichst wenig Elementen bestehendes \NFolio{10}{291}Teilsystem von \(\mathfrak S''\), von welchem \(a\) algebraisch abhängt, und weisen die Identität von \(\mathfrak U\) und \(\mathfrak T\) nach. Es bestehe \(\mathfrak U\) aus den Elementen \(\beta_1,\ldots \beta_n\), und es bezeichne \(\mathfrak U_i\) \((i=1,\ldots n)\) das nach Fortlassung von \(\beta_i\) aus \(\mathfrak U\) zurückbleibende System. Dann sind die Systeme \(\mathfrak U_i+a\) und \(\mathfrak U\) irreduzibel und einander sowie dem reduziblen System \(\mathfrak U+a\) äquivalent. --- Wegen ihrer Eigenschaft als kleinste Systeme, von denen \(a\) algebraisch abhängt, kann keins der Systeme \(\mathfrak T\), \(\mathfrak U\) ein echter Teil des andern sein. Wären sie also verschieden, so dürften wir annehmen, daß \(\alpha_1\) nicht in \(\mathfrak U\), \(\beta_1\) nicht in \(\mathfrak T\) vorkommt. Es sei nun \(\mathfrak V\) dasjenige Teilsystem von \(\mathfrak S\), welches alle Elemente von \(\mathfrak T\) und alle von \(\mathfrak U\), aber sonst kein Element enthält. Da \(\mathfrak T_1+a\) mit dem in \(\mathfrak V\) enthaltenen System \(\mathfrak T\) äquivalent ist, so erhält man aus \(\mathfrak V\) ein zu \(\mathfrak V\) äquivalentes System \(\mathfrak V'\), wenn man \(\alpha_1\) durch \(a\) ersetzt. \(\mathfrak V'\) enthält das System \(\mathfrak U+a\), und da dieses \(\mathfrak U\) äquivalent ist, so erhält man ein \(\mathfrak V'\) äquivalentes System \(\mathfrak V''\), wenn man aus \(\mathfrak V'\) das Element \(a\) fortläßt. Hiernach würde \(\mathfrak V\) einem echten Teil \(\mathfrak V''\) von sich äquivalent, also reduzibel sein. Das ist aber nicht möglich, weil \(\mathfrak V\) Teil des irreduziblen Systems \(\mathfrak S\) ist.

\emph{Es muß also in der Tat \(\mathfrak T\) in jedem Teilsystem von \(\mathfrak S\) enthalten sein, von welchem \(a\) algebraisch abhängt.} Bezeichnet daher \(\mathfrak S_i\) \((i=1,\ldots m)\) das System, welches nach Fortlassung von \(\alpha_i\) aus \(\mathfrak S\) zurückbleibt, so ist \(a\) von dem irreduziblen System \(\mathfrak S_i\) algebraisch unabhängig, das System \(\mathfrak S_i+a\) also ebenfalls irreduzibel. \(\mathfrak S_i+a\) geht aber aus \(\mathfrak S\) hervor, indem man \(\alpha_i\) durch \(a\) oder, was auf dasselbe hinauskommt, \(\mathfrak T=\mathfrak T_i+\alpha_i\) durch das äquivalente System \(\mathfrak T_i+a\) ersetzt. Es sind daher \(\mathfrak S\) und \(\mathfrak S_i+a\) äquivalente Systeme. Also: \emph{Man erhält ein irreduzibles und \(\mathfrak S\) äquivalentes System, wenn man eins der Elemente von \(\mathfrak T\) durch \(a\) ersetzt.} --- Ist hingegen \(\gamma\) ein nicht in \(\mathfrak T\) vorkommendes Element von \(\mathfrak S\), nach dessen Fortlassung \(\mathfrak S'\) zurückbleibt, so enthält \(\mathfrak S'\) das System \(\mathfrak T\), \(a\) hängt also von \(\mathfrak S'\) algebraisch ab, und das System \(\mathfrak S'+a\), welches aus \(\mathfrak S\) hervorgeht, wenn \(\gamma\) durch \(a\) ersetzt wird, ist also reduzibel. Es ist dem System \(\mathfrak S'\) äquivalent, und da dieses als echter Teil des irreduziblen Systems \(\mathfrak S\) nicht \(\mathfrak S\) äquivalent sein kann, so ist auch \(\mathfrak S'+a\) nicht \(\mathfrak S\) äquivalent. Damit ist der Beweis von 7. in allen Teilen erbracht.

8. \emph{Es seien \(\mathfrak U\) und \(\mathfrak V\) endliche irreduzible Systeme von \(m\) bzw. \(n\) Elementen; es sei \(n\leq m\) und \(\mathfrak V\) algebraisch abhängig von \(\mathfrak U\). Dann sind im \NFolio{10}{292}Falle \(m=n\) die Systeme \(\mathfrak U\) und \(\mathfrak V\) äquivalent, im Falle \(n<m\) aber ist \(\mathfrak U\) einem irreduziblen System äquivalent, welches aus \(\mathfrak V\) und \(m-n\) Elementen aus \(\mathfrak U\) besteht.}

Es seien nämlich \(u_1,\ldots u_m\) die Elemente von \(\mathfrak U\), \(v_1,\ldots v_n\) die von \(\mathfrak V\). Da \(v_1\) in bezug auf \(\mathfrak K\) transzendent ist und von \(\mathfrak U\) algebraisch abhängt, so gibt es nach 7. in \(\mathfrak U\) wenigstens ein Element, nach dessen Ersatz durch \(v_1\) aus \(\mathfrak U\) ein zu \(\mathfrak U\) äquivalentes, irreduzibles System hervorgeht. Damit ist die Behauptung für den Fall \(n=1\) erwiesen. Für \(n>1\) ist der Beweis durch die vollständige Induktion zu führen. Da das System \(\mathfrak V'\), welches aus den Elementen \(v_1,\ldots v_{n-1}\) besteht, irreduzibel ist und von \(\mathfrak U\) algebraisch abhängt, so ist als bewiesen zu erachten, daß \(\mathfrak U\) einem irreduziblen System \(\mathfrak U'\) äquivalent ist, welches aus \(\mathfrak V'\) und \(m-n+1\) Elementen aus \(\mathfrak U\) besteht. \(v_n\) hängt von \(\mathfrak U'\), nicht aber von \(\mathfrak V'\) algebraisch ab. Ist daher \(\mathfrak T\) das kleinste Teilsystem von \(\mathfrak U'\), von welchem \(v_n\) algebraisch abhängt, so enthält \(\mathfrak T\) wenigstens eines der \(m-n+1\) Elemente aus \(\mathfrak U\). Ersetzen wir ein solches durch \(v_n\), so wird aus \(\mathfrak U'\) ein irreduzibles, \(\mathfrak U\) äquivalentes System, welches aus \(\mathfrak V\) und \(m-n\) Elementen von \(\mathfrak U\) besteht. Im Falle \(m=n\) sind also \(\mathfrak U\) und \(\mathfrak V\) äquivalent.

Wir ersehen daraus auch, daß ein irreduzibles, von \(\mathfrak U\) algebraisch abhängiges System \(\mathfrak V\) nicht mehr als \(m\) Elemente enthalten kann. Andernfalls würde ein echter aus \(m\) Elementen bestehender Teil \(\mathfrak V'\) von \(\mathfrak V\) nach dem eben Bewiesenen mit \(\mathfrak U\) äquivalent sein. Es wäre \(\mathfrak V\) von \(\mathfrak V'\) algebraisch abhängig, also reduzibel. Also:

9. \emph{Ein irreduzibles System \(\mathfrak V\), welches von einem endlichen System \(\mathfrak U\) algebraisch abhängt, kann nicht mehr Elemente enthalten als dieses; im Falle gleicher Elementenzahl sind beide Systeme äquivalent.}

\section*{§ 23. Der Transzendenzgrad und die Einteilung der Körper in Klassen.}

In den folgenden Betrachtungen, in denen wir uns wie bisher auf einen Grundkörper \(\mathfrak K\) beziehen, kommt wieder der Wohlordnungssatz zur Anwendung.

1. \emph{Jedes System \(\mathfrak S\), dessen Elemente nicht sämtlich in bezug auf \(\mathfrak K\) algebraisch sind, ist einem irreduziblen Teilsystem äquivalent.}

\NFolio{10}{293}Beweis: Enthält \(\mathfrak S\) algebraische Elemente, so bleibt nach Fortlassung derselben ein \(\mathfrak S\) äquivalentes System zurück, mit welchem wir weiter operieren können. Wir dürfen daher von vornherein annehmen, daß jedes Element von \(\mathfrak S\) in bezug auf \(\mathfrak K\) transzendent ist. Ist nun zunächst \(\mathfrak S\) endlich, \(\mathfrak T\) ein \(\mathfrak S\) äquivalentes Teilsystem von möglichst wenig Elementen, so ist \(\mathfrak T\) offenbar auch irreduzibel. --- Ist das System \(\mathfrak S\) unendlich, so denken wir es uns wohlgeordnet --- \(\mathfrak S=\{a_\nu\}\) --- und bezeichnen mit \(\mathfrak S_\nu\) den durch \(a_\nu\) bestimmten Abschnitt. Lassen wir aus \(\mathfrak S\) jedes Element \(a_\nu\) \((\nu>0)\) fort, welches von dem zugehörigen Abschnitt \(\mathfrak S_\nu\) algebraisch abhängt, so bleibt ein System \(\mathfrak S'\) zurück, welches irreduzibel und mit \(\mathfrak S\) äquivalent ist. Zunächst nämlich ist \(a_0\), weil zu \(\mathfrak S'\) gehörig, von \(\mathfrak S'\) algebraisch abhängig. Wird ferner als schon bewiesen angenommen, daß die Elemente des Abschnitts \(\mathfrak S_\nu\) von \(\mathfrak S'\) algebraisch abhängen, so gilt dasselbe für \(a_\nu\), weil \(a_\nu\) entweder von \(\mathfrak S_\nu\) algebraisch abhängt oder zu \(\mathfrak S'\) gehört. Daraus ergibt sich die Äquivalenz von \(\mathfrak S\) und \(\mathfrak S'\). Wäre \(\mathfrak S'\) reduzibel und \(\mathfrak T\) ein endliches reduzibles Teilsystem von \(\mathfrak S'\) mit möglichst wenig Elementen, \(a_\nu\) das letzte Element von \(\mathfrak T\), so wäre \(a_\nu\), weil in bezug auf \(\mathfrak K\) transzendent, nicht einziges Element von \(\mathfrak T\), und das System \(\mathfrak T'\), welches nach Fortlassung von \(a_\nu\) aus \(\mathfrak T\) zurückbleibt und Teil von \(\mathfrak S_\nu\) ist, wäre irreduzibel. Mithin wäre (§ 22, 6.) \(a_\nu\) von \(\mathfrak T'\), also auch von \(\mathfrak S_\nu\) algebraisch abhängig. Dann aber gehörte \(a_\nu\) nicht zu \(\mathfrak S'\), und wir erhielten einen Widerspruch. Es ist also \(\mathfrak S'\) irreduzibel und damit Satz 1. bewiesen.

Es bezeichne nun \(\mathfrak L=\mathfrak K(\mathfrak S)\) eine beliebige transzendente Erweiterung von \(\mathfrak K\). Dann ist \(\mathfrak S\) einem irreduziblen System \(\mathfrak S'\) äquivalent, und es sind also die Elemente von \(\mathfrak S\) in bezug auf \(\mathfrak K(\mathfrak S')\) algebraisch. Daher stellt \(\mathfrak K(\mathfrak S)\) eine algebraische Erweiterung von \(\mathfrak K(\mathfrak S')\), \(\mathfrak K(\mathfrak S')\) eine rein transzendente von \(\mathfrak K\) dar, und wir erhalten den Satz:

2. \emph{Jede transzendente Erweiterung eines Körpers kann in eine rein transzendente und eine darauffolgende algebraische zerlegt werden.}

Natürlich kann eine solche Zerlegung auf unendlich viele Weisen geschehen. Nehmen wir an, es seien \(\mathfrak S_1\) und \(\mathfrak S_2\) zwei irreduzible Systeme aus \(\mathfrak L\), von denen alle Elemente aus \(\mathfrak L\) algebraisch abhängen; dann sind \(\mathfrak S_1\) und \(\mathfrak S_2\) äquivalent. Für den Fall, daß eins dieser Systeme endlich ist, wurde oben gezeigt, daß auch das andere endlich ist und ebensoviele Elemente enthält (§ 22, 9.). Wir werden zeigen, daß auch im Falle unendlicher\NFolio{10}{294}  Systeme die Kardinalzahlen übereinstimmen, also (§ 22, 5.) \(\mathfrak K(\mathfrak S_1)\) und \(\mathfrak K(\mathfrak S_2)\) äquivalente Erweiterungen von \(\mathfrak K\) sind. Zu diesem Zweck führen wir zunächst einige Bezeichnungen ein.

Ist \(\{c_\mu\}\) \((0\leq\mu<\tau)\) eine wohlgeordnete Folge von Elementen eines Erweiterungskörpers, \(\tau\) Limeszahl und sind von einem bestimmten \(\mu\) an alle Elemente \(c_\mu\) einander gleich, etwa gleich \(a\), so sagen wir: \emph{die Folge hat einen Grenzwert, dieser ist gleich \(a\);} in Zeichen
\[ \lim_{\mu=\tau} c_\mu=a. \]
--- Es liege eine wohlgeordnete Doppelfolge vor: \(\{c_{\mu\nu}\}\) \((0\leq\mu<\tau,\ 0\leq\nu<\sigma)\), die wir uns nach Zeilen und Kolonnen geordnet denken, und es seien die Zeilen mit \(\mathfrak W_\mu\) bezeichnet, so daß \(\mathfrak W_\mu=\{c_{\mu\nu}\}\) \((0\leq\nu<\sigma)\) ist. Ist \(\tau\) Limeszahl und hat jede Kolonne einen Grenzwert
\[ \lim_{\mu=\tau}c_{\mu\nu}=c'_{\nu}\qquad(0\leq\nu<\sigma), \]
so sagen wir: \emph{die Folge \(\{\mathfrak W_\mu\}\) hat den Grenzwert \(\mathfrak W'=\{c'_{\nu}\}\).}

Es seien \(\mathfrak U\) und \(\mathfrak V=\{v_\mu\}\) \((0\leq\mu<\tau)\) zwei irreduzible in beliebiger Weise wohlgeordnete Systeme, es hänge \(\mathfrak V\) von \(\mathfrak U\) algebraisch ab, und es bezeichne \(v_\mu\) ein beliebiges Element von \(\mathfrak V\), \(\mathfrak V_\mu\) den durch \(v_\mu\) bestimmten Abschnitt von \(\mathfrak V\). \(\mathfrak U\) enthält (§ 22, 7.) ein bestimmtes kleinstes Teilsystem \(\mathfrak T\), von dem \(v_\mu\) algebraisch abhängt. \(\mathfrak T\) kann wohl Elemente enthalten, die in \(\mathfrak V_\mu\) vorkommen, enthält aber sicher auch Elemente, die in \(\mathfrak V_\mu\) nicht vorkommen. Ersetzen wir das letzte von diesen durch \(v_\mu\), so geht \(\mathfrak U\) in ein irreduzibles mit \(\mathfrak U\) äquivalentes System von derselben Ordnungszahl über. \emph{Für dieses durch \(\mathfrak U\), \(\mathfrak V\) und \(\mu\) vollkommen bestimmte System führen wir das Zeichen \(\vartheta_\mu(\mathfrak U,\mathfrak V)\) ein.}

Es seien nun \(\mathfrak U=\{u_\nu\}\) \((0\leq\nu<\sigma)\) und \(\mathfrak V=\{v_\mu\}\) \((0\leq\mu<\tau)\) irreduzible wohlgeordnete Systeme, es hänge \(\mathfrak V\) von \(\mathfrak U\) algebraisch ab, und es liege eine Doppelfolge \(\{c_{\mu\nu}\}\) \((0\leq\mu\leq\tau,\ 0\leq\nu<\sigma)\)\footnote{Man beachte an dieser Stelle das Gleichheitszeichen vor \(\tau\).} vor, deren Zeilen wir mit \(\mathfrak W_\mu\) bezeichnen. Wir wollen annehmen, daß folgende Beziehungen bestehen:

\NFolio{10}{295}1) Jede Zeile \(\mathfrak W_\mu=\{c_{\mu\nu}\}\) \((0\leq\nu<\sigma)\) stelle ein irreduzibles System dar und sei \(\mathfrak U\) äquivalent, so daß \(\mathfrak V\) von jedem System \(\mathfrak W_\mu\) algebraisch abhängt.

2) Es sei \(\mathfrak W_0=\mathfrak U\), also \(c_{0\nu}=u_\nu\) \((0\leq\nu<\sigma)\).

3) Ist \(0<\mu\leq\tau\), \(\mu\) keine Limeszahl, so sei \(\mathfrak W_\mu=\vartheta_{\mu-1}(\mathfrak W_{\mu-1},\mathfrak V)\).

4) Ist \(0<\mu\leq\tau\), \(\mu\) Limeszahl, so habe die Folge \(\{\mathfrak W_\lambda\}\) \((0\leq\lambda<\mu)\) einen Limes, und dieser sei gleich \(\mathfrak W_\mu\).

Sind diese Bedingungen erfüllt, so sagen wir: \emph{die Systemfolge \(\{\mathfrak W_\mu\}\)} \((0\leq\mu\leq\tau)\) --- oder auch: \emph{die Doppelfolge \(\{c_{\mu\nu}\}\)} --- \emph{gehört zu dem Systempaar \(\mathfrak U,\mathfrak V\).} Voraussetzung für diese Ausdrucksweise ist also stets, daß \(\mathfrak U\) und \(\mathfrak V\) wohlgeordnete irreduzible Systeme sind und daß \(\mathfrak V\) von \(\mathfrak U\) algebraisch abhängt.

Durch die Bedingungen 1) bis 4) erscheint jede Zeile durch die vorangehenden bestimmt, und da \(\mathfrak W_0=\mathfrak U\) sein soll, ergibt sich zunächst:

a) \emph{Zu einem Systempaar \(\mathfrak U,\mathfrak V\) kann nicht mehr als eine Systemfolge gehören.} Ferner ergibt sich aus unseren Bedingungen unmittelbar:

b) Gehört zu dem Systempaar \(\mathfrak U,\mathfrak V\) die Systemfolge \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\tau)\) und ist \(0<\rho<\tau\), \(\mathfrak V_\rho\) der durch \(v_\rho\) bestimmte Abschnitt von \(\mathfrak V\), so gehört zu dem Systempaar \(\mathfrak U,\mathfrak V_\rho\) die Systemfolge \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\rho)\).

Wir greifen nun, unter der Voraussetzung, daß zu \(\mathfrak U,\mathfrak V\) die Systemfolge \(\{\mathfrak W_\mu\}\) gehört, aus der Doppelfolge \(\{c_{\mu\nu}\}\) eine Kolonne \(\{c_{\mu\nu}\}\) \((0\leq\mu\leq\tau)\) heraus. Wenn nicht alle Elemente der Kolonne gleich dem Anfangselement \(c_{0\nu}=u_\nu\) sind, so sei \(c_{\rho\nu}\) das erste von \(u_\nu\) verschiedene. Dann kann \(\rho\) keine Limeszahl sein, weil andernfalls nach 4) \(c_{\rho\nu}\) den Limes von \(\{c_{\mu\nu}\}\) \((0\leq\mu<\rho)\) darstellt, also vorangehenden Elementen der Kolonne gleich ist. Da \(\rho\) nicht Limeszahl ist, so ist nach 3) \(\mathfrak W_\rho=\vartheta_{\rho-1}(\mathfrak W_{\rho-1},\mathfrak V)\), und es geht \(\mathfrak W\)\Sic{10-14} aus \(\mathfrak W_{\rho-1}\) hervor, indem ein gewisses Element von \(\mathfrak W_{\rho-1}\) durch \(v_{\rho-1}\) ersetzt wird. Da nun \(c_{\rho\nu}\) von \(c_{\rho-1,\nu}\) verschieden ist, so muß \(c_{\rho\nu}=v_{\rho-1}\) sein. Dann ist aber für jedes \(\mu>\rho\) \(c_{\mu\nu}=v_{\rho-1}\). Denn verstehen wir andernfalls unter \(\mu\) die kleinste Ordnungszahl \(>\rho\), für welche \(c_{\mu\nu}\neq v_{\rho-1}\) ist, so folgt wie vorher, daß \(\mu\) keine Limeszahl ist und \(\mathfrak W_\mu\) aus \(\mathfrak W_{\mu-1}\) hervorgeht, indem \(c_{\mu-1,\nu}=v_{\rho-1}\) durch \(c_{\mu\nu}=v_{\mu-1}\) ersetzt wird. Nach der Erklärung des Zeichens \(\vartheta\) geht aber \(\vartheta_{\mu-1}(\mathfrak W_{\mu-1},\mathfrak V)\) aus \(\mathfrak W_{\mu-1}\) hervor, indem ein gewisses Element von \(\mathfrak W_{\mu-1}\), welches \emph{nicht} dem durch \(v_{\mu-1}\) bestimmten Abschnitt von \(\mathfrak V\) angehört, durch \(v_{\mu-1}\) ersetzt wird. Das Element \(v_{\rho-1}\) gehört aber diesem Abschnitt an. Daraus folgt:

\NFolio{10}{296}c) Gehört zu dem Systempaar \(\mathfrak U,\mathfrak V\) die Systemfolge \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\tau)\), wo \(\mathfrak W_\mu=\{c_{\mu\nu}\}\) ist, so sind in einer Kolonne \(\{c_{\mu\nu}\}\) \((0\leq\mu\leq\tau)\) entweder alle Elemente gleich \(u_\nu\), oder es existiert eine Ordnungszahl \(\rho\), \(0<\rho\leq\tau\), die nicht Limeszahl ist, derart daß \(c_{\mu\nu}=u_\nu\) für \(\mu<\rho\), \(c_{\mu\nu}=v_{\rho-1}\) für \(\mu\geq\rho\) ist.

Greifen wir unter denselben Voraussetzungen aus \(\mathfrak V\) ein beliebiges Element \(v_{\rho-1}\) heraus, so kommt dieses nach 3) in \(\mathfrak W_\rho\) vor, ist etwa gleich \(c_{\rho\nu}\), und da es, wenn \(\mu\) die Ordnungszahlen \(>\rho\) durchläuft, wie wir sahen, durch kein \(v_{\mu-1}\) ersetzt werden kann, so kommt \(v_{\rho-1}\) in jedem System \(\mathfrak W_\mu\) vor, dessen Index \(\mu\geq\rho\) ist. Also:

d) Gehört zu dem Systempaar \(\mathfrak U,\mathfrak V=\{v_\mu\}\) \((0\leq\mu<\tau)\) die Systemfolge \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\tau)\) und bezeichnet \(\mathfrak V_\mu\) \((0<\mu<\tau)\) den durch \(v_\mu\) bestimmten Abschnitt, während \(\mathfrak V=\mathfrak V_\tau\) gesetzt wird, so enthält \(\mathfrak W_\mu\) \((0<\mu\leq\tau)\) alle Elemente von \(\mathfrak V_\mu\) (natürlich nicht notwendig in derselben Reihenfolge wie \(\mathfrak V_\mu\)).

Wir behaupten nun:

e) \emph{Zu jedem Paar \(\mathfrak U,\mathfrak V\) irreduzibler wohlgeordneter Systeme, deren zweites vom ersten algebraisch abhängt, gehört eine Systemfolge.}

Wir setzen wie vorher \(\mathfrak U=\{u_\nu\}\) \((0\leq\nu<\sigma)\), \(\mathfrak V=\mathfrak V_\tau=\{v_\mu\}\) \((0\leq\mu<\tau)\) und bezeichnen mit \(\mathfrak V_\mu\) den durch \(v_\mu\) bestimmten Abschnitt von \(\mathfrak V\). Im Falle \(\tau=1\) erhalten wir die verlangte Systemfolge offenbar, indem wir \(\mathfrak W_0=\mathfrak U\), \(\mathfrak W_1=\vartheta_0(\mathfrak U,\mathfrak V)\) setzen. Für \(\tau>1\) ist e) durch Induktion zu beweisen. --- Ist \(\tau\) keine Limeszahl, so gehört zunächst zu dem Systempaar \(\mathfrak U,\mathfrak V_{\tau-1}\) eine Systemfolge \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\tau-1)\), und wenn wir \(\vartheta_{\tau-1}(\mathfrak W_{\tau-1},\mathfrak V)=\mathfrak W_\tau\) setzen, so ergibt sich sofort, daß die Systemfolge \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\tau)\) allen Bedingungen 1) bis 4) entspricht, also zu \(\mathfrak U,\mathfrak V\) gehört. --- Es sei \(\tau\) Limeszahl. Ist dann \(0<\lambda\leq\rho<\tau\), so gehört zu dem Paar \(\mathfrak U,\mathfrak V_\rho\) eine, und nach a) nur eine Systemfolge \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\rho)\), und aus b) folgt, daß die Teilfolge \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\lambda)\) zu \(\mathfrak U,\mathfrak V_\lambda\) gehört. Mithin existiert für jedes \(\mu<\tau\) ein eindeutig bestimmtes System \(\mathfrak W_\mu\) derart, daß der bis zu einem \(\mathfrak W_\rho\) (einschließlich) reichende Abschnitt der Folge \(\{\mathfrak W_\mu\}\) \((0\leq\mu<\tau)\) die zu \(\mathfrak U,\mathfrak V_\rho\) gehörige Systemfolge darstellt. Wir setzen \(\mathfrak W_\mu=\{c_{\mu\nu}\}\) \((0\leq\nu<\sigma)\) und betrachten eine Kolonne \(\{c_{\mu\nu}\}\) \((0\leq\mu<\tau)\). Sind nicht alle Elemente gleich \(u_\nu\) und ist \(c_{\rho\nu}\) das erste von \(u_\nu\) verschiedene, so sind alle auf \(c_{\rho\nu}\) folgenden Elemente der Kolonne gleich \(c_{\rho\nu}\), weil die Annahme \(c_{0\nu}\neq c_{\rho\nu}\), \(c_{\rho\nu}\neq c_{\varkappa\nu}\), \(\rho<\varkappa\) nach c) mit der Tatsache, daß die Folge \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\varkappa)\) zu \NFolio{10}{297}\(\mathfrak U,\mathfrak V_\varkappa\) gehört, unvereinbar ist. Daher besitzt jede Kolonne, und mithin auch die Folge \(\{\mathfrak W_\mu\}\) \((0\leq\mu<\tau)\) einen Limes. Wir setzen
\[ \lim_{\mu=\tau}\mathfrak W_\mu=\mathfrak W_\tau, \qquad \mathfrak W_\tau=\{c_{\tau\nu}\}\quad(0\leq\nu<\sigma) \]
und behaupten, daß die Systemfolge \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\tau)\) zu \(\mathfrak U,\mathfrak V\) gehört. --- Um dies zu beweisen, haben wir zweierlei zu zeigen, nämlich:

f) \(\mathfrak W_\tau\) ist irreduzibel,

g) \(\mathfrak W_\tau\) ist mit \(\mathfrak W_0=\mathfrak U\) äquivalent.

Wäre das System \(\mathfrak W_\tau\) reduzibel, so enthielte es ein endliches reduzibles Teilsystem \(\mathfrak T\). Jedes Element von \(\mathfrak T\) ist als Grenzwert seiner Kolonne vorangehenden Elementen dieser Kolonne gleich, und da \(\mathfrak T\) nur endlich viele Elemente enthält, kann man \(\rho<\tau\) so bestimmen, daß alle Elemente von \(\mathfrak T\) schon in \(\mathfrak W_\rho\) vorkommen. Hiernach wäre \(\mathfrak W_\rho\) reduzibel, was dem Umstand, daß die Systemfolge \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\rho)\) zu \(\mathfrak U,\mathfrak V_\rho\) gehört, widerspricht. Damit ist f) bewiesen. --- Ein beliebiges Element aus \(\mathfrak V\) kann durch \(v_{\rho-1}\) bezeichnet werden, wo \(\rho<\tau\) ist. \(v_{\rho-1}\) kommt in \(\mathfrak W_\rho\) vor, ist etwa gleich \(c_{\rho\nu}\), und es ist alsdann in \(\{c_{\mu\nu}\}\) \((0\leq\mu<\tau)\) für jedes \(\mu\geq\rho\) \(c_{\mu\nu}=v_{\rho-1}\), daher auch \(c_{\tau\nu}=\lim_{\mu=\tau}c_{\mu\nu}=v_{\rho-1}\). \(\mathfrak W_\tau\) enthält also alle Elemente aus \(\mathfrak V\). Da ferner jedes Element aus \(\mathfrak W_\tau\) schon in einem System \(\mathfrak W_\rho\) \((\rho<\tau)\) vorkommt und \(\mathfrak W_\rho\) mit \(\mathfrak W_0\) äquivalent ist, so hängt \(\mathfrak W_\tau\) von \(\mathfrak W_0\) algebraisch ab, und wir haben, um g) zu beweisen, noch zu zeigen, daß auch \(\mathfrak W_0\) von \(\mathfrak W_\tau\) algebraisch abhängt. Zu diesem Zweck führen wir einen allgemeineren Nachweis. Wir bezeichnen mit \(\mathfrak W_{\mu\nu}\) \((0\leq\mu\leq\tau,\ 0<\nu<\sigma)\) den durch \(c_{\mu\nu}\) bestimmten Abschnitt von \(\mathfrak W_\mu\) und setzen \(\mathfrak W_\mu=\mathfrak W_{\mu\sigma}\). Wir bezeichnen ferner mit \(\mathfrak W'_{\mu\nu}\) \((0<\mu\leq\tau,\ 0<\nu\leq\sigma)\) dasjenige Teilsystem von \(\mathfrak W_\mu\), welches alle Elemente von \(\mathfrak W_{\mu\nu}\), alle Elemente von \(\mathfrak V_\mu\), sonst aber kein Element enthält, und setzen \(\mathfrak W'_{0\nu}=\mathfrak W_{0\nu}\) \((0<\nu\leq\sigma)\). Nunmehr behaupten wir:

h) Jedes System \(\mathfrak W'_{\mu\nu}\) \((0\leq\mu\leq\tau,\ 0<\nu\leq\sigma)\) ist von jedem System \(\mathfrak W'_{\rho\nu}\) \((\mu\leq\rho\leq\tau)\) algebraisch abhängig.

In dieser Behauptung ist, nämlich wenn wir \(\mu=0\), \(\nu=\sigma\), \(\rho=\tau\) wählen, auch die Behauptung enthalten, daß \(\mathfrak W_0\) von \(\mathfrak W_\tau\) algebraisch abhängt. Mit h) ist also g) und somit e) bewiesen. Sollte nun die Behauptung h) nicht für jedes System \(\mathfrak W'_{\mu\nu}\) zutreffen, so wählen wir aus \NFolio{10}{298}den Systemen, für welche sie nicht zutrifft, ein solches aus, dessen zweiter Index \(\nu\) möglichst klein ist. Wir suchen sodann zu diesem \(\mathfrak W'_{\mu\nu}\) dasjenige \(\mathfrak W'_{\rho\nu}\) mit kleinstem Index \(\rho>\mu\), von welchem \(\mathfrak W'_{\mu\nu}\) nicht algebraisch abhängt. Es sei nun \(a\) ein Element aus \(\mathfrak W'_{\mu\nu}\), welches von \(\mathfrak W'_{\rho\nu}\) nicht algebraisch abhängt. Dann gehört \(a\) nicht zu \(\mathfrak W'_{\rho\nu}\), also auch nicht zu \(\mathfrak V_\rho\), also auch nicht zu \(\mathfrak V_\mu\), mithin zu \(\mathfrak W_{\mu\nu}\). Es muß ferner \(a\) letztes Element von \(\mathfrak W_{\mu\nu}\) sein. Sonst gehörte \(a\) einem Abschnitt \(\mathfrak W_{\mu\lambda}\) von \(\mathfrak W_{\mu\nu}\), also auch dem System \(\mathfrak W'_{\mu\lambda}\) an; da dieses wegen der Minimumseigenschaft von \(\nu\) von \(\mathfrak W'_{\rho\lambda}\) algebraisch abhängt und \(\mathfrak W'_{\rho\lambda}\) Teil von \(\mathfrak W'_{\rho\nu}\) ist, so hinge \(a\) von \(\mathfrak W'_{\rho\nu}\) algebraisch ab. Mithin ist \(a\) letztes Element von \(\mathfrak W_{\mu\nu}\), also \(\nu\) keine Limeszahl, und es wird
\[ a=c_{\mu,\nu-1},\qquad \mathfrak W_{\mu\nu}=\mathfrak W_{\mu,\nu-1}+c_{\mu,\nu-1}, \]
und, da \(a\) nicht zu \(\mathfrak V_\mu\) gehört,
\[ \mathfrak W'_{\mu\nu}=\mathfrak W'_{\mu,\nu-1}+c_{\mu,\nu-1}, \]
(wobei im Falle \(\nu=1\) sowohl \(\mathfrak W_{\mu,\nu-1}\) wie \(\mathfrak W'_{\mu,\nu-1}\) das leere System bezeichnet). Lassen wir \(\lambda\) alle Zahlen, die \(\geq\mu\) und \(<\rho\) sind, durchlaufen, so ist wegen der Minimumseigenschaft von \(\rho\) \(\mathfrak W'_{\mu\nu}\) von jedem System \(\mathfrak W'_{\lambda\nu}\) algebraisch abhängig, und es darf daher keins dieser Systeme von \(\mathfrak W'_{\rho\nu}\) algebraisch abhängen. Nun gehören aber bis auf \(c_{\lambda,\nu-1}\) alle Elemente aus \(\mathfrak W'_{\lambda\nu}\) zu \(\mathfrak W'_{\lambda,\nu-1}\), hängen also von \(\mathfrak W'_{\rho,\nu-1}\) und somit von \(\mathfrak W'_{\rho\nu}\) algebraisch ab. Somit darf \(c_{\lambda,\nu-1}\) von \(\mathfrak W'_{\rho\nu}\) nicht algebraisch abhängen. Es müssen also die Elemente \(c_{\lambda,\nu-1}\) von dem in \(\mathfrak W'_{\rho\nu}\) enthaltenen Element \(c_{\rho,\nu-1}\) verschieden sein. Daraus folgt, daß \(\rho\) keine Limeszahl und
\[c_{\rho-1,\nu-1}=u_{\nu-1},\qquad c_{\rho,\nu-1}=v_{\rho-1}, \qquad \mathfrak W_\rho=\vartheta_{\rho-1}(\mathfrak W_{\rho-1},\mathfrak V) \tag{1.}\]
ist. Es bezeichne \(\mathfrak T\) das kleinste Teilsystem von \(\mathfrak W_{\rho-1}\), von welchem \(v_{\rho-1}\) algebraisch abhängt. Nach der Erklärung des Zeichens \(\vartheta_{\rho-1}\) geht \(\mathfrak W_\rho\) aus \(\mathfrak W_{\rho-1}\) dadurch hervor, daß das letzte der nicht zu \(\mathfrak V_{\rho-1}\) gehörigen Elemente von \(\mathfrak T\) durch \(v_{\rho-1}\) ersetzt wird. Zufolge (1.) muß \(c_{\rho-1,\nu-1}=u_{\nu-1}\) dieses letzte Element sein; das besagt aber, daß jedes Element von \(\mathfrak T\) entweder zu \(\mathfrak W_{\rho-1,\nu}\) oder zu \(\mathfrak V_{\rho-1}\) gehört. Bezeichnet daher \(\mathfrak T'\) das System, in welches \(\mathfrak T\) durch die Substitution von \(v_{\rho-1}\) für \(u_{\nu-1}\) übergeht, so gehört jedes Element von \(\mathfrak T'\) entweder zu \(\mathfrak W_{\rho,\nu}\) oder zu \(\mathfrak V_{\rho-1}\); \(\mathfrak T'\) ist also Teil von \(\mathfrak W'_{\rho\nu}\). Andererseits ist \(\mathfrak T'\) zu \(\mathfrak T\) äquivalent, und das in \(\mathfrak T\) enthaltene \NFolio{10}{299}Element \(a=u_{\nu-1}=c_{\rho-1,\nu-1}\) hängt also von \(\mathfrak W'_{\rho\nu}\) algebraisch ab. Da dies im Widerspruch mit dem vorangehenden steht, so ist die Behauptung h) für alle Systeme \(\mathfrak W'_{\mu\nu}\) richtig und somit e) bewiesen.

Was für unsern Zweck von Interesse ist, ist lediglich die Tatsache, daß das System \(\mathfrak V\) als Teil von \(\mathfrak W_\tau\) in der zwischen \(\mathfrak U=\mathfrak W_0\) und \(\mathfrak W_\tau\) bestehenden ähnlichen Beziehung auf einen Teil von \(\mathfrak U\) ein-eindeutig abgebildet wird. Sind die Systeme \(\mathfrak U\) und \(\mathfrak V\) äquivalent, so ergibt sich in gleicher Weise die Möglichkeit einer ein-eindeutigen Abbildung von \(\mathfrak U\) auf einen Teil von \(\mathfrak V\). Daraus folgt aber nach einem bekannten Satz von Bernstein, daß auch eine ein-eindeutige Beziehung zwischen \(\mathfrak U\) und \(\mathfrak V\) möglich ist und somit:

3. \emph{Äquivalente irreduzible Systeme haben dieselbe Kardinalzahl.}

Wird eine transzendente Erweiterung \(\mathfrak L\) eines Körpers \(\mathfrak K\) durch Einschiebung eines Körpers \(\mathfrak K(\mathfrak S)\) in eine rein transzendente und eine algebraische zerlegt, so erhält man aus dieser einen Zerlegung alle möglichen, indem man das irreduzible System \(\mathfrak S\) durch alle möglichen äquivalenten irreduziblen Systeme ersetzt. Die Kardinalzahl von \(\mathfrak S\) ist daher durch \(\mathfrak K\) und \(\mathfrak L\) völlig bestimmt; wir nennen sie den \emph{\Example{76}Transzendenzgrad der Erweiterung} oder \emph{Transzendenzgrad von \(\mathfrak L\) in bezug auf \(\mathfrak K\)}. Algebraischen Erweiterungen schreiben wir den Transzendenzgrad 0 zu.

Es sei \(\mathfrak L\) ein Körper zwischen \(\mathfrak K\) und \(\mathfrak M\), \(\mathfrak S\) ein in bezug auf \(\mathfrak K\) irreduzibles System von Elementen aus \(\mathfrak L\), \(\mathfrak T\) ein in bezug auf \(\mathfrak L\) irreduzibles System von Elementen aus \(\mathfrak M\). \(\mathfrak L\) sei in bezug auf \(\mathfrak K(\mathfrak S)\), \(\mathfrak M\) in bezug auf \(\mathfrak L(\mathfrak T)\) algebraisch, so daß die Kardinalzahlen \(s\) und \(t\) von \(\mathfrak S\) und \(\mathfrak T\) die Transzendenzgrade von \(\mathfrak L\) in bezug auf \(\mathfrak K\) und von \(\mathfrak M\) in bezug auf \(\mathfrak L\) darstellen. --- In bezug auf \(\mathfrak K(\mathfrak S+\mathfrak T)\) sind dann alle Elemente von \(\mathfrak L\) und alle von \(\mathfrak T\) algebraisch. Durch Adjunktion aller dieser Elemente zu \(\mathfrak K(\mathfrak S+\mathfrak T)\) erhält man aber den Körper \(\mathfrak L(\mathfrak T)\), der also in bezug auf \(\mathfrak K(\mathfrak S+\mathfrak T)\) algebraisch ist. Da ebenso \(\mathfrak M\) in bezug auf \(\mathfrak L(\mathfrak T)\) algebraisch ist, so stellt \(\mathfrak M\) eine algebraische Erweiterung von \(\mathfrak K(\mathfrak S+\mathfrak T)\) dar. --- Wir betrachten ein beliebiges endliches Teilsystem von \(\mathfrak S+\mathfrak T\) und stellen es in der Form \(\mathfrak S'+\mathfrak T'\) dar, wo \(\mathfrak S'\) Teil von \(\mathfrak S\), \(\mathfrak T'\) Teil von \(\mathfrak T\) ist. \(\mathfrak S'\) ist in bezug auf \(\mathfrak K\), \(\mathfrak T'\) in bezug auf \(\mathfrak L\), also auch in bezug auf \(\mathfrak K(\mathfrak S')\) irreduzibel. Besteht daher \(\mathfrak S'\) aus den Elementen \(x_1,\ldots x_m\), \(\mathfrak T'\) aus den Elementen \(y_1,\ldots y_n\), so ist von den Elementen \(x_1,\ldots x_m,y_1,\ldots y_n\) jedes \NFolio{10}{300}in bezug auf den Körper, der durch Adjunktion der vorangehenden zu \(\mathfrak K\) entsteht, transzendent, und es hängt daher in bezug auf \(\mathfrak K\) keins dieser Elemente von dem System der übrigen algebraisch ab. In bezug auf \(\mathfrak K\) ist also das System \(\mathfrak S'+\mathfrak T'\) irreduzibel, und da es ein beliebiges endliches Teilsystem von \(\mathfrak S+\mathfrak T\) darstellt, so ist auch \(\mathfrak S+\mathfrak T\) in bezug auf \(\mathfrak K\) irreduzibel (§ 22, 4.). Die Kardinalzahl von \(\mathfrak S+\mathfrak T\) wird durch \(s+t\) bezeichnet, so daß also der Satz gilt:

4. \emph{Eine Erweiterung, die sich aus zwei sukzessiven Erweiterungen von den Transzendenzgraden \(s\) und \(t\) zusammensetzt, hat den Transzendenzgrad \(s+t\).}

Man sieht sofort, daß dies auch gilt, wenn \(s\) oder \(t\) gleich 0 ist.

Unter dem \emph{absoluten Transzendenzgrad} eines Körpers \(\mathfrak K\) verstehen wir seinen Transzendenzgrad in bezug auf den Primkörper und fassen zu einer Klasse \(K_{c,t}\) alle diejenigen Körper (oder Körpertypen) zusammen, welche dieselbe Charakteristik \(c\) und denselben absoluten Transzendenzgrad \(t\) haben. \(c\) kann 0 oder eine beliebige Primzahl, \(t\) 0 oder eine natürliche Zahl oder eine beliebige transfinite Kardinalzahl sein. In jeder Klasse \(K_{c,t}\) haben wir zwei bemerkenswerte Typen. Nimmt man nämlich mit einem Primkörper \(\mathfrak P_c\) eine rein transzendente Erweiterung vom Transzendenzgrad \(t\) vor, so gelangt man zu einem wohlbestimmten Typus (§ 22, 5.), welcher der Klasse \(K_{c,t}\) angehört und mit \(\mathfrak R_{c,t}\) bezeichnet werden möge. Zu diesem gehört ferner nach § 21, 9. ein bestimmter algebraisch abgeschlossener Typus --- er heiße \(\mathfrak A_{c,t}\) ---, welcher aus \(\mathfrak R_{c,t}\) durch algebraische Erweiterung hervorgeht, daher ebenfalls zur Klasse \(K_{c,t}\) gehört.

5. \emph{Wird ein Körper \(\mathfrak R'_{c,t}\) vom Typus \(\mathfrak R_{c,t}\) algebraisch zu einem algebraisch abgeschlossenen Körper \(\mathfrak A'_{c,t}\) erweitert, so gehören alle Körper zwischen \(\mathfrak R'_{c,t}\) und \(\mathfrak A'_{c,t}\) der Klasse \(K_{c,t}\) an. Es wird aber auch jeder Typus der Klasse \(K_{c,t}\) wenigstens durch einen Körper zwischen \(\mathfrak R'_{c,t}\) und \(\mathfrak A'_{c,t}\) vertreten.}

Daß alle Körper zwischen \(\mathfrak R'_{c,t}\) und \(\mathfrak A'_{c,t}\) der Klasse \(K_{c,t}\) angehören, folgt daraus, daß sie in bezug auf \(\mathfrak R'_{c,t}\) algebraisch sind und \(\mathfrak R'_{c,t}\) dieser Klasse angehört. Sodann ergibt sich aus unseren Voraussetzungen, daß \(\mathfrak A'_{c,t}\) vom Typus \(\mathfrak A_{c,t}\) ist. Es sei jetzt \(\mathfrak K\) ein beliebiger Körper der Klasse \(K_{c,t}\), \(\overline{\mathfrak P}_c\) der in \(\mathfrak K\) enthaltene Primkörper. Aus \(\mathfrak K\) können wir ein in bezug auf \(\overline{\mathfrak P}_c\) irreduzibles System \(\mathfrak S\) so herausgreifen, daß \(\mathfrak K\) in bezug auf \(\overline{\mathfrak R}_{c,t}=\overline{\mathfrak P}_c(\mathfrak S)\) algebraisch ist. Erweitern wir \(\mathfrak K\) algebraisch zu einem algebraisch abgeschlossenen Körper \(\overline{\mathfrak A}_{c,t}\), so ist dieser auch in bezug auf \(\overline{\mathfrak R}_{c,t}\) algebraisch. \NFolio{10}{301}Aus der Zugehörigkeit von \(\mathfrak K\) zu \(K_{c,t}\) folgt, daß \(\mathfrak S\) die Kardinalzahl \(t\) hat, \(\overline{\mathfrak R}_{c,t}\) vom Typus \(\mathfrak R_{c,t}\), \(\overline{\mathfrak A}_{c,t}\) vom Typus \(\mathfrak A_{c,t}\) ist. Ferner ergibt sich (vgl. d. Bew. von § 21, 9.), daß \(\overline{\mathfrak A}_{c,t}\) auf \(\mathfrak A'_{c,t}\) so isomorph abgebildet werden kann, daß \(\overline{\mathfrak R}_{c,t}\) in \(\mathfrak R'_{c,t}\) übergeht. Dabei wird \(\mathfrak K\) auf einen Körper zwischen \(\mathfrak R'_{c,t}\) und \(\mathfrak A'_{c,t}\) isomorph bezogen; der Typus von \(\mathfrak K\) ist also unter diesen Körpern vertreten. --- Ist \(\mathfrak K\) selbst algebraisch abgeschlossen, so wird \(\mathfrak K=\overline{\mathfrak A}_{c,t}\) vom Typus \(\mathfrak A_{c,t}\). Mithin:

6. \emph{Der Typus \(\mathfrak A_{c,t}\) ist der einzige algebraisch abgeschlossene der Klasse \(K_{c,t}\).}

\section*{§ 24. Zusätzliche Bemerkungen verschiedenen Inhalts.}

\emph{Die Kardinalzahl} (Mächtigkeit, Zahl der Elemente) \emph{eines Körpers.} --- Aus dem Wohlordnungssatz ergibt sich leicht, daß auch die Kardinalzahlen eine wohlgeordnete Folge bilden, daß die Summe und das Produkt zweier Kardinalzahlen, von denen wenigstens eine transfinit ist, der größeren gleich ist, daß das System aller endlichen Teilmengen einer unendlichen Menge \(M\) dieselbe Mächtigkeit wie \(M\) hat. Hieraus schließt man weiter, daß die Zahl der ganzen Funktionen einer Unbestimmten \(x\) in einem unendlichen Körper nicht größer als die Zahl der Elemente des Körpers ist und daß dasselbe für die Nullstellen dieser Funktionen gilt. Durch algebraische Erweiterung eines unendlichen Körpers wird also die Mächtigkeit nicht erhöht. Eine weitere einfache Folgerung aus den angeführten Sätzen ist die, daß im Falle \(t\geq\aleph_0\) (wo \(\aleph_0\) die kleinste transfinite Kardinalzahl, die Mächtigkeit der abzählbaren Mengen, bezeichnet) der Körper \(\mathfrak R_{c,t}\) und daher jeder Körper der Klasse \(K_{c,t}\) die Kardinalzahl \(t\) hat, während im Falle eines endlichen \(t\) ein Körper der Klasse \(K_{c,t}\), falls er nicht endlich ist (was nur für \(c=p\), \(t=0\) der Fall sein kann), \(\aleph_0\) Elemente besitzt. --- Bei einem Körper, dessen Elemente nicht abzählbar sind, stimmt also die Kardinalzahl mit dem absoluten Transzendenzgrade überein. Da das Kontinuum nicht abzählbar ist, so schließt man (§ 23, 6.), daß alle algebraisch abgeschlossenen Körper von der Mächtigkeit des Kontinuums und der Charakteristik 0 einander isomorph sind. Zu diesen Körpern gehören: der Körper der komplexen Zahlen, der Körper aller algebraischen Funktionen einer oder mehrerer Veränderlicher u. a.

\NFolio{10}{302}\emph{Der Lürothsche Satz.} --- Dem Satz II des § 14 tritt der folgende zur Seite:

\emph{Ist \(\mathfrak K(x)\) eine einfache transzendente Erweiterung von \(\mathfrak K\), so ist auch jeder Körper zwischen \(\mathfrak K\) und \(\mathfrak K(x)\) in bezug auf \(\mathfrak K\) einfach.}

Wir können diesen Satz auch so formulieren: \emph{Ist \(\mathfrak L\) eine rein transzendente Erweiterung von \(\mathfrak K\), der Transzendenzgrad 1, so stellt auch jeder Körper zwischen \(\mathfrak K\) und \(\mathfrak L\) eine rein transzendente Erweiterung von \(\mathfrak K\) dar.} --- Die naheliegende Frage, ob derselbe Satz für jede rein transzendente Erweiterung gilt, hat eine Erledigung noch nicht gefunden.

Um zu einem Beweise des Lürothschen Satzes zu gelangen, führen wir neben \(x\) eine neue Unbestimmte \(t\) ein und betrachten die ganzen Funktionen von \(t\) mit Koeffizienten aus \(\mathfrak K(x)\). Zu jeder solchen Funktion \(g(t)\) gehört eine aus ihr durch Multiplikation mit einem Faktor aus \(\mathfrak K(x)\) hervorgehende, \emph{in bezug auf \(x\) primitive} Funktion
\[ \overline g(t)=\varphi_0(x)t^n+\varphi_1(x)t^{n-1}+\cdots+\varphi_n(x), \]
welche sich dadurch auszeichnet, daß ihre Koeffizienten ganze Funktionen von \(x\) sind, die nicht alle einen gemeinsamen Teiler haben. Diese Funktion ist bis auf einen Faktor aus \(\mathfrak K\) bestimmt; will man haben, daß sie vollständig bestimmt ist, so kann man noch verfügen, daß in \(\varphi_0(x)\) der Koeffizient der höchsten Potenz \(\varepsilon\) sein soll. --- Man zeigt in bekannter Weise, daß das Produkt zweier primitiver Funktionen wieder primitiv ist, und daraus folgt sofort, daß man aus einer Gleichung von der Form \(f(t)=g(t)\cdot h(t)\), wo \(f(t),g(t),h(t)\) ganze Funktionen von \(t\) mit Koeffizienten aus \(\mathfrak K(x)\) sind, wieder zu einer richtigen Gleichung gelangt, wenn man diese Funktionen durch die zugehörigen primitiven ersetzt.

Es sei \(\frac{\varphi(t)}{\psi(t)}\) eine rationale Funktion von \(t\) mit Koeffizienten aus \(\mathfrak K\) in reduzierter Form, \(m\) ihr Grad \((>0)\), \(y\) ein in bezug auf \(\mathfrak K(t)\) transzendentes Element. Dann ist die Funktion
\[ \varphi(t)-y\cdot\psi(t) \]
vom Grade \(m\) in \(t\), sie ist in \(y\) primitiv und, wie sogleich gezeigt werden soll, im Körper \(\mathfrak K(y)\) irreduzibel. Hätte man nämlich eine Zerlegung
\[ \varphi(t)-y\cdot\psi(t)=g(t)\cdot h(t), \]
\NFolio{10}{303}so würde sich beim Übergange zu den in \(y\) primitiven Funktionen die linke Seite nicht ändern; wir können also gleich \(g(t)\) und \(h(t)\) als primitiv voraussetzen. Es müßte dann eine dieser Funktionen, etwa \(g(t)\), von \(y\) frei, die andere in \(y\) vom ersten Grade sein. Dann erkennt man aber, indem man nach Potenzen von \(y\) ordnet, daß \(g(t)\) in \(\varphi(t)\) und \(\psi(t)\) aufgehen müßte, während doch \(\varphi(t)\) und \(\psi(t)\) als teilerfremd vorausgesetzt wurden. --- Setzen wir \(y=\frac{\varphi(x)}{\psi(x)}\), so wird \(\mathfrak K(y)\) ein Körper zwischen \(\mathfrak K\) und \(\mathfrak K(x)\) und \(x\) Nullstelle der Funktion \(\varphi(t)-y\cdot\psi(t)\), welche vom Grade \(m\) und in \(\mathfrak K(y)\) irreduzibel ist; mithin ist \([\mathfrak K(x):\mathfrak K(y)]=m\), d. h. der Grad von \(\mathfrak K(x)\) in bezug auf \(\mathfrak K(y)\) ist gleich dem Grade von \(y\) als rationale Funktion von \(x\). --- Wir zeigen jetzt, daß die Funktion
\[ \psi(x)\cdot(\varphi(t)-y\cdot\psi(t))=\varphi(t)\psi(x)-\psi(t)\varphi(x) \]
als ganze Funktion von \(t\) in \(x\) primitiv ist. Zu diesem Zwecke setzen wir
\[ \varphi(x)=a_0+a_1x+\cdots,\qquad \psi(x)=b_0+b_1x+\cdots, \]
so daß
\[ \varphi(t)\psi(x)-\psi(t)\varphi(x)=(a_0\psi(x)-b_0\varphi(x))+(a_1\psi(x)-b_1\varphi(x))t+\cdots \]
wird. Hätten nun alle Koeffizienten \(\gamma_i=a_i\psi(x)-b_i\varphi(x)\) einen gemeinsamen Faktor \(\chi(x)\), so würde dieser auch in allen Ausdrücken
\[ \gamma_i b_k-\gamma_k b_i=(a_i b_k-a_k b_i)\psi(x), \qquad \gamma_i a_k-\gamma_k a_i=(a_i b_k-a_k b_i)\varphi(x) \]
und somit, weil wir (da \(m>0\)) \(i\) und \(k\) so wählen können, daß \(a_i b_k-a_k b_i\neq0\) wird, auch in \(\varphi(x)\) und \(\psi(x)\) aufgehen, was der Annahme, daß \(\varphi(x)\) und \(\psi(x)\) teilerfremd sind, widerstreitet. Wenn daher \(\varphi(t)\psi(x)-\psi(t)\varphi(x)\) im Integritätsbereich \(\mathfrak K[t,x]\) in zwei Faktoren zerfällt, so kann keiner von ihnen Funktion von \(x\) allein sein. Genau so ist zu zeigen, daß keiner der beiden Faktoren Funktion von \(t\) allein sein kann.

Es sei jetzt \(\mathfrak M\) ein beliebiger, von \(\mathfrak K\) verschiedener Körper zwischen \(\mathfrak K\) und \(\mathfrak K(x)\). Dann ist \(\mathfrak K(x)\) in bezug auf \(\mathfrak M\) endlich; denn wenn \(y\) ein nicht in \(\mathfrak K\) enthaltenes Element von \(\mathfrak M\) ist, so ist, wie wir sahen, \(\mathfrak K(x)\) in bezug auf \(\mathfrak K(y)\) endlich, und \(\mathfrak M\) liegt zwischen \(\mathfrak K(y)\) und \(\mathfrak K(x)\). Es sei
\[[\mathfrak K(x):\mathfrak M]=n. \tag{1.}\]
Dann ist \(x\) Nullstelle einer irreduziblen Funktion \(n\)-ten Grades aus \(\mathfrak M\)
\NFolio{10}{304}\[ g(t)=t^n+u_1t^{n-1}+\cdots+u_n, \]
deren Koeffizienten, da \(x\) in bezug auf \(\mathfrak K\) transzendent ist, nicht alle in \(\mathfrak K\) vorkommen können. Es sei in reduzierter Form \(y=\frac{\varphi(x)}{\psi(x)}\) einer der Koeffizienten von \(g(t)\), die nicht in \(\mathfrak K\) vorkommen, \(m\) sein Grad in \(x\). Dann liegt \(\mathfrak M\) zwischen \(\mathfrak K(y)\) und \(\mathfrak K(x)\), und wir erhalten \([\mathfrak K(x):\mathfrak K(y)]=m\), also wegen (1.)
\[[\mathfrak M:\mathfrak K(y)]=\frac{m}{n},\qquad m\geq n. \tag{2.}\]
Zu \(g(t)\) gehört eine in \(x\) primitive Funktion
\[ \overline g(t)=\varphi_0(x)t^n+\varphi_1(x)t^{n-1}+\cdots+\varphi_n(x), \]
wo \(\frac{\varphi_k(x)}{\varphi_0(x)}=u_k\) \((k=1,\ldots n)\) ist. Da unter den Funktionen \(u_k\) auch \(y\) vorkommt, so ist \(\overline g(t)\) in \(x\) wenigstens vom Grade \(m\). --- Nun ist \(x\) Nullstelle der zum Körper \(\mathfrak M\) gehörigen Funktion \(\varphi(t)-y\psi(t)\); diese muß also durch die in \(\mathfrak M\) irreduzible Funktion \(g(t)\) teilbar sein. Wir erhalten also
\[ \varphi(t)-\frac{\varphi(x)}{\psi(x)}\cdot\psi(t)=g(t)\cdot h(t), \]
und wenn wir zu den zugehörigen, in \(x\) primitiven Funktionen übergehen,
\[\varphi(t)\psi(x)-\psi(t)\varphi(x)=\overline g(t)\,\overline h(t). \tag{3.}\]
Die linke Seite von (3.) ist in \(x\) vom Grade \(m\), \(\overline g(t)\) ist, wie wir sahen, in \(x\) \emph{wenigstens} vom Grade \(m\); aus (3.) folgt also jetzt, daß \(\overline g(t)\) in \(x\) \emph{genau} vom Grade \(m\) und \(\overline h(t)\) von \(x\) frei sein muß. Da ferner gezeigt wurde, daß \(\varphi(t)\psi(x)-\psi(t)\varphi(x)\) keinen Faktor haben kann, der eine Funktion von \(t\) allein ist, so kann \(\overline h(t)\) auch \(t\) nicht enthalten, und wir erhalten, indem wir auf beiden Seiten von (3.) die Grade in \(t\) vergleichen,
\[ m=n \]
und daraus nach (2.)
\[ \mathfrak M=\mathfrak K(y). \]
Damit ist der Lürothsche Satz bewiesen.

Dieser „rationale“ Beweis des Satzes hat den Vorzug, daß er ohne jede Einschränkung für alle Körper \(\mathfrak K\) gilt, während in der gewöhnlich gegebenen Beweisform die Voraussetzungen enthalten sind, daß der Körper \(\mathfrak K\) \NFolio{10}{305}vollkommen ist und unendlich viele Elemente besitzt. Diese Beweisform erfordert im Falle eines unvollkommenen Körpers umständliche Modifikationen, bei endlichen Körpern versagt sie ganz.

\emph{Die algebraisch abgeschlossenen Erweiterungen.} --- Mit dem Nachweis der Existenz einer algebraisch abgeschlossenen Erweiterung, die zu einem gegebenen Körper \(\mathfrak K\) gehört, ist noch keine Methode gewonnen, um eine solche Erweiterung wirklich herzustellen. Schon für die Anordnung der Elemente eines Körpers \(\mathfrak K\) zu einem wohlgeordneten System, auf welche in jenem Beweise Bezug genommen ist, fehlt naturgemäß jede allgemeine Methode. Es ist jedoch keineswegs die Herstellung einer algebraisch abgeschlossenen Erweiterung an eine bereits ausgeführte Wohlordnung von \(\mathfrak K\) gebunden. Dafür zwei Beispiele. In beiden ist der Grundkörper von der Mächtigkeit des Kontinuums, von der, wie bekannt, noch nicht einmal festgestellt werden konnte, ob sie gleich \(\aleph_1\), der zweiten transfiniten Kardinalzahl ist. Von dieser Mächtigkeit sind u. a. der Körper der reellen oder der komplexen Zahlen, der Körper der rationalen Funktionen einer Veränderlichen \(z\) mit komplexen Koeffizienten, sodann auch der von K. Hensel eingeführte Körper \(K(p)\) der sog. \(p\)-adischen Zahlen.\footnote{Theorie der algebraischen Zahlen I (Leipzig und Berlin 1908).}

Im Falle \(\mathfrak K=K(p)\) gelangt man auf Grund verschiedener Untersuchungen, die Hensel in dem zitierten Werke und in einer unlängst in diesem Journal erschienenen Abhandlung\footnote{Bd. 136 (1909), S. 183.} durchgeführt hat, zum Ziel. Wesentlich ist hier der Nachweis, daß jede ganze Funktion \(f(x)\) aus \(K(p)\) in einem Körper vollständig zerfällt, der aus \(K(p)\) durch Adjunktion einer Nullstelle einer Funktion \(g(x)\) hervorgeht, die in \(K(p)\) irreduzibel ist und deren Koeffizienten gewöhnliche ganze Zahlen sind. Damit ist nachgewiesen, daß das System aller ganzen Funktionen aus \(K(p)\) dem System \(S\) der ganzen ganzzahligen Funktionen äquivalent ist. Während nun das erstgenannte System von der Mächtigkeit des Kontinuums ist, ist das System \(S\) abzählbar und kann also in eine einfache Reihe geordnet werden. Hat man sich für irgendeine Anordnung entschieden und bezeichnet man die so geordneten Funktionen mit \(f_n(x)\), wo \(n\) die natürlichen Zahlen durchläuft, so kann man nach den Henselschen Methoden die erste Funktion aus \(S\), welche dem System
\NFolio{10}{306}\[ f_1(x),f_2(x),\ldots,f_n(x) \]
äquivalent, in \(K(p)\) irreduzibel und überdies normal ist, durch ein endliches Verfahren berechnen. Wird dieselbe mit \(\varphi_n(x)\) bezeichnet, so hat man ein System von Normalfunktionen
\[ \varphi_1(x),\varphi_2(x),\ldots,\varphi_n(x),\ldots, \]
bei welchem jeder Abschnitt der folgenden Funktion untergeordnet ist. Führt man ein System von Symbolen \(j_n\) ein, mit der Verfügung, daß \(j_n\) Nullstelle von \(\varphi_n(x)\) sein soll, so erhält man ein System von Erweiterungen des Körpers \(\mathfrak K=K(p)\):
\[\mathfrak K_1=\mathfrak K(j_1),\ldots,\mathfrak K_n=\mathfrak K(j_n),\ldots. \tag{4.}\]
Bezeichnet \(r_n\) den Grad von \(\varphi_n(x)\), so ist jedes Element von \(\mathfrak K_n\) in der Form \(g(j_n)\) darstellbar, wo \(g(x)\) eine ganze Funktion aus \(K(p)\) und ihr Grad kleiner als \(r_n\) ist. \(r_{n-1}\) der Elemente von \(\mathfrak K_n\) sind Nullstellen von \(\varphi_{n-1}(x)\). Will man nun haben, daß jeder Körper der Folge (4.) Teil des folgenden sein soll, so daß, wie in dem in § 16 behandelten Falle, diese Körper in ihrer Gesamtheit den gesuchten algebraisch abgeschlossenen Körper konstituieren, so muß man noch eine Verfügung treffen, nach welcher zu entscheiden ist, welche der in \(\mathfrak K_n\) enthaltenen Nullstellen von \(\varphi_{n-1}(x)\) gleich \(j_{n-1}\) sein soll. Nun ist es zwar bisher nicht gelungen, \(K(p)\) oder irgendein System von der Mächtigkeit des Kontinuums als wohlgeordnetes System darzustellen, dagegen kann \(K(p)\) sehr leicht als geordnetes System dargestellt werden.\footnote{Hensel, Neue Grundlagen der Arithmetik. Dieses Journal Bd. 127. S. 52, 53.} Auf Grund einer solchen Ordnung von \(K(p)\) erhält man eine Anordnung der ganzen Funktionen aus \(K(p)\), indem man vorschreibt, daß die Funktion \(g(x)=a_0+a_1x+\cdots\) der Funktion \(h(x)=b_0+b_1x+\cdots\) vorangehen soll, wenn im Falle \(a_k=b_k\) \((k<n)\), \(a_n\neq b_n\) das Element \(a_n\) früher als \(b_n\) ist. Sodann kann man festsetzen, daß wenn \(g(x)\) die erste Funktion aus \(K(p)\) ist, welche für \(x=j_n\) in eine Nullstelle von \(\varphi_{n-1}(x)\) übergeht, \(g(j_n)=j_{n-1}\) sein soll. --- Damit ist die Aufgabe gelöst.

Wir betrachten an zweiter Stelle den Körper \(\mathfrak K=\mathfrak C(z)\), der aus dem Körper \(\mathfrak C\) der komplexen Zahlen durch Adjunktion eines transzendenten Elementes \(z\) hervorgeht (Körper der rationalen Funktionen einer Veränderlichen). Hier ist das System aller ganzen Funktionen einer Unbestimmten \NFolio{10}{307}\(x\) in \(\mathfrak K\) nicht mehr einem abzählbaren System äquivalent, doch gelingt hier die Herstellung einer algebraisch abgeschlossenen Erweiterung von \(\mathfrak K\) (ohne Auswahlprinzip) leicht mit den Hilfsmitteln der Analysis. Es sei nämlich \(\mathfrak A\) das System aller für hinlänglich kleine Werte von \(r\) konvergenter Reihen von der Form
\[ \sum_{k=q}^{+\infty} a_k r^{\frac{k}{n}}\left(\cos\frac{k}{n}\varphi+i\sin\frac{k}{n}\varphi\right), \]
wo \(r\) eine positive, \(\varphi\) eine reelle Veränderliche, \(n\) irgendeine natürliche, \(q\) irgendeine ganze Zahl bezeichnet, \(r^{\frac{k}{n}}\) stets positiv zu nehmen ist und die Koeffizienten \(a_k\), deren Index \(k\) alle ganzen Zahlen von \(q\) an aufwärts durchläuft, beliebige komplexe Zahlen sind. Jede solche Reihe stellt in ihrem Konvergenzbereich eine eindeutige Funktion von \(r\) und \(\varphi\) dar. Zwei Reihen gelten als dasselbe Element von \(\mathfrak A\), wenn sie für alle Wertepaare \(r,\varphi\) ihres Konvergenzbereiches nach demselben Werte konvergieren. Zu zwei Elementen \(\alpha,\beta\) aus \(\mathfrak A\) gehören, wie man in bekannter Weise zeigt, zwei weitere \(\gamma,\delta\) derart, daß innerhalb des gemeinsamen Konvergenzgebietes zwischen \(\alpha,\beta,\gamma,\delta\) als Funktionen von \(r\) und \(\varphi\) die Beziehungen
\[\alpha+\beta=\gamma,\qquad \alpha\cdot\beta=\delta \tag{5.}\]
bestehen. Lassen wir die Gleichungen (5.) als Kompositionsgleichungen für \(\mathfrak A\) gelten, so wird \(\mathfrak A\) ein System mit doppelter Komposition, welches sich leicht als ein algebraisch abgeschlossener Körper erweist. Jedem Element \(R(z)\) von \(\mathfrak K=\mathfrak C(z)\) entspricht in \(\mathfrak A\) ein Element \(\alpha\) derart, daß für hinlänglich kleine Werte von \(r\) \(R(r(\cos\varphi+i\sin\varphi))\) gleich \(\alpha\) wird. Der Körper \(\mathfrak K\) wird so auf einen Teilkörper \(\mathfrak K'\) von \(\mathfrak A\) isomorph abgebildet, und da \(\mathfrak A\) algebraisch abgeschlossen ist, so bilden die in bezug auf \(\mathfrak K'\) algebraischen Elemente von \(\mathfrak A\) einen Körper \(\mathfrak A'\), der algebraisch abgeschlossen und in bezug auf \(\mathfrak K'\) algebraisch ist.

\emph{Isomorphe Abbildung eines Körpers auf einen Teilkörper.} --- Ist \(\mathfrak L\) eine algebraische Erweiterung des Körpers \(\mathfrak K\), \(\mathfrak L'\) ein Körper zwischen \(\mathfrak K\) und \(\mathfrak L\) und von \(\mathfrak L\) verschieden, \(\alpha\) ein nicht in \(\mathfrak L'\) enthaltenes Element von \(\mathfrak L\), \(\varphi(x)\) die irreduzible Funktion aus \(\mathfrak K\) mit der Nullstelle \(\alpha\), so ist die Anzahl der irreduziblen Faktoren von \(\varphi(x)\) im Körper \(\mathfrak L\) größer als im Körper \(\mathfrak L'\), \(\mathfrak L\) und \(\mathfrak L'\) sind daher nicht äquivalente Erweiterungen. Ist \(\mathfrak K\) Primkörper, so können \(\mathfrak L\) und \(\mathfrak L'\) nicht isomorph sein, weil bei einer isomorphen\NFolio{10}{308}  Beziehung zwischen \(\mathfrak L\) und \(\mathfrak L'\) jedes Element des Primkörpers unverändert bliebe, \(\mathfrak L\) und \(\mathfrak L'\) also äquivalente Erweiterungen von \(\mathfrak K\) darstellten. Damit ist bewiesen:

1. \emph{Ein absolut algebraischer Körper ist keinem echten Teil von sich isomorph.}

Da jeder Teilkörper eines absolut algebraischen Körpers wieder absolut algebraisch ist, so gilt

2. \emph{Zwei Teilkörper eines absolut algebraischen Körpers, von denen der eine echter Teil des andern ist, können nicht isomorph sein.}

Die durch 2. bezeichnete Eigenschaft ist für die absolut algebraischen Körper charakteristisch; denn wenn der Körper \(\mathfrak L\) nicht absolut algebraisch und \(x\) ein in bezug auf seinen Primkörper \(\mathfrak P\) transzendentes Element ist, so ist \(\mathfrak P(x^2)\) echter Teil von \(\mathfrak P(x)\), aber beide Körper sind isomorph. Dagegen drückt 1. keine charakteristische Eigenschaft absolut algebraischer Körper aus; denn man sieht sehr leicht, daß z. B. ein Körper vom Typus \(\mathfrak A_{c,t}\), wo \(t\) endlich ist, keinem echten Teil von sich isomorph sein kann.

Unter den Körpern, welche einem echten Teil von sich isomorph sind, haben wir zwei Arten zu unterscheiden. Ein Repräsentant der ersten Art ist der Körper \(\mathfrak R_{c,1}\). Derselbe besitzt unendlich viele Teilkörper, die aber bis auf den Primkörper nach dem Lürothschen Satze alle vom Typus \(\mathfrak R_{c,1}\) sind. Ein zwischen einem Körper \(\mathfrak R_{c,1}\) und einem isomorphen Teilkörper gelegener Körper ist also stets wieder \(\mathfrak R_{c,1}\) isomorph. Von anderer Art ist der Körper \(\mathfrak A_{c,t}\) bei unendlichem \(t\). Durch Adjunktion eines transzendenten Elementes \(x\) geht aus \(\mathfrak A_{c,t}\) ein Körper \(\mathfrak A_{c,t}(x)\) hervor, der wieder den Transzendenzgrad \(t\) hat, aber offenbar nicht algebraisch abgeschlossen, also nicht vom Typus \(\mathfrak A_{c,t}\) ist. Erweitern wir aber \(\mathfrak A_{c,t}(x)\) algebraisch zu einem algebraisch abgeschlossenen Körper, so ist dieser wieder vom Typus \(\mathfrak A_{c,t}\). Hier liegt also zwischen zwei isomorphen Körpern ein nicht isomorpher. Jedesmal, wenn ein solcher Fall vorliegt, haben wir zwei Körper \(\mathfrak K_1,\mathfrak K_2\) verschiedener Typen, von denen jeder einem Teil des andern isomorph ist. Durch die Teilkörper von \(\mathfrak K_1\) werden also dieselben Typen repräsentiert wie durch die Teilkörper von \(\mathfrak K_2\).

\section*{Inhaltsübersicht.}

\TocR{}{\NFolio{10}{309}Einleitung}{167}
\TocH{I. Grundlagen}
\TocR{§ 1.}{Systeme mit doppelter Komposition. Isomorphismus. Körper}{172}
\TocR{§ 2.}{Teilkörper, Erweiterung, Adjunktion}{174}
\TocR{§ 3.}{Integritätsbereiche}{177}
\TocR{§ 4.}{Primkörper. Charakteristik}{179}
\TocR{§ 5.}{Äquivalente Erweiterungen. Einfache Erweiterungen. Transzendente und algebraische Elemente. Adjunktion eines transzendenten Elementes. Ganze und rationale Funktionen}{182}
\TocR{§ 6.}{Adjunktion eines algebraischen Elementes}{192}
\TocH{II. Algebraische Erweiterungen}
\TocR{§ 7.}{Grundlagen der algebraischen Erweiterungen}{198}
\TocR{§ 8.}{Zerlegung einer beliebigen ganzen Funktion in Linearfaktoren. Normalkörper und Normalfunktionen}{204}
\TocR{§ 9.}{Differenzierung}{209}
\TocR{§ 10.}{Die Vielfachheit der Nullstellen einer ganzen Funktion}{212}
\TocR{§ 11.}{Vollkommene und unvollkommene Körper}{218}
\TocR{§ 12.}{Unvollkommene Körper: Kleinster enthaltender und größter enthaltener vollkommener Körper. --- Wurzelkörper}{224}
\TocR{§ 13.}{Unvollkommene Körper: Algebraische Erweiterungen erster Art}{231}
\TocR{§ 14.}{Unvollkommene Körper: Beliebige algebraische Erweiterungen, Satz der primitiven Elemente und Satz der Zwischenkörper}{237}
\TocR{§ 15.}{Endliche Körper}{245}
\TocH{III. Unendliche algebraische Erweiterungen}
\TocR{§ 16.}{Die absolut algebraischen Körper von Primzahlcharakteristik}{249}
\TocR{§ 17.}{Algebraisch abgeschlossene Körper}{260}
\TocR{§ 18.}{Beziehungen zwischen Systemen ganzer Funktionen und Erweiterungskörpern}{262}
\TocR{§ 19.}{Hilfsbetrachtungen aus der Mengenlehre}{267}
\TocR{§ 20.}{Die nächsten Anwendungen}{271}
\TocR{§ 21.}{Der Fundamentalsatz der algebraischen Erweiterungen}{279}
\TocH{IV. Transzendente Erweiterungen}
\TocR{§ 22.}{Transzendente Erweiterungen. Algebraische Abhängigkeit zwischen Elementen eines Erweiterungskörpers}{288}
\TocR{§ 23.}{Der Transzendenzgrad und die Einteilung der Körper in Klassen}{292}
\TocR{§ 24.}{Zusätzliche Bemerkungen verschiedenen Inhalts}{301}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{11}{1912}{\texorpdfstring{Rechteckige Systeme und Moduln in algebraischen Zahlkörpern. I}{Rechteckige Systeme und Moduln in algebraischen Zahlkörpern. I}}
\PaperTitle{Rechteckige Systeme und Moduln in algebraischen Zahlkörpern. I}\SourceLine{Mathematische Annalen 71 (1912), 328--354}
\begin{center} Von Ernst Steinitz in Breslau. \end{center}

\section*{Einleitung.}

\NFolio{11}{328}1. Den folgenden Untersuchungen denken wir uns einen beliebigen (endlichen) algebraischen Zahlkörper \(\mathfrak K\) zugrunde gelegt. Wir betrachten ausschließlich Zahlen und Ideale aus \(\mathfrak K\), und zwar, wofern nicht ausdrücklich anderes bemerkt wird, ganze Zahlen und ganze Ideale.

2. Hat man zwei rechteckige Systeme \(A=(a_{ik})\), \(B=(b_{ik})\) von ganzen Zahlen aus \(\mathfrak K\), und ist die Anzahl der Kolonnen von \(A\) gleich der Anzahl der Zeilen von \(B\), so geht aus ihnen durch „Multiplikation“ ein neues Rechteck \(C=(c_{ik})\) hervor, wo
\[ c_{ik}=\sum_l a_{il}b_{lk} \]
ist. \(C\) hat so viele Zeilen wie \(A\) und so viele Kolonnen wie \(B\). Für diese Art der Multiplikation besteht das assoziative, aber nicht notwendig das kommutative Gesetz. Besteht zwischen zwei Rechtecken \(A,B\) eine Relation von der Form
\[ B=PAQ, \]
so heißt \(B\) „teilbar durch \(A\)“. Ist zugleich \(A\) durch \(B\) teilbar, so heißen \(A\) und \(B\) „äquivalent“.

3. Wir behandeln die Frage nach den Bedingungen für die Äquivalenz zweier Systeme \(A,B\) und --- in einem zweiten Artikel --- die weitergehende nach den Bedingungen für die Teilbarkeit von \(B\) durch \(A\). Ist \(\mathfrak K\) der Körper der rationalen Zahlen, so ist die Beantwortung dieser Fragen bekannt. Im Falle eines beliebigen algebraischen Körpers sind die schließlichen Ergebnisse dieselben, sofern man sich auf quadratische Systeme von nicht verschwindender Determinante beschränkt. Die Herleitung erfordert aber noch andere Hilfsmittel als die, welche im Falle des natürlichen Rationalitätsbereichs zum Ziele führen. Gibt man die Beschränkung auf quadratische Systeme auf, oder läßt man quadratische Systeme von der Determinante \(0\) zu, so modifizieren sich auch die Resultate.

\NFolio{11}{329}4. Spezielle Fälle der Teilbarkeit und Äquivalenz sind die „Links- (bzw. Rechts-) Teilbarkeit“ und die „Links- (bzw. Rechts-) Äquivalenz“. \(B\) heißt links (rechts) teilbar durch \(A\), wenn eine Relation \(B=PA\) (bzw. \(B=AQ\)) besteht; die Systeme \(A\) und \(B\) heißen links- (bzw. rechts-) äquivalent, wenn jedes durch das andere links bzw. rechts teilbar ist.

\section*{§ 1. Vorbemerkungen.}

5. Wir stellen zunächst einige bekannte Tatsachen aus der Idealtheorie zusammen, um zugleich verschiedene der fernerhin gebrauchten Bezeichnungen zu erläutern. Die von \(0\) verschiedenen Ideale des Körpers \(\mathfrak K\) zerfallen in endlich viele Klassen, deren Anzahl \(h\) sein möge. Die Klasse, zu welcher das Produkt zweier Ideale \(\mathfrak a,\mathfrak b\) gehört (\(\operatorname{Kl.}\mathfrak a\cdot\mathfrak b\)), ist durch die Klassen, zu denen \(\mathfrak a\) und \(\mathfrak b\) gehören, bestimmt und wird deshalb das „Produkt“ dieser Klassen genannt; in Zeichen
\[\operatorname{Kl.}\mathfrak a\cdot\mathfrak b=\operatorname{Kl.}\mathfrak a\cdot\operatorname{Kl.}\mathfrak b. \tag{1}\]
Die \(h\) Klassen bilden eine Gruppe und zwar eine kommutative, sodaß auch der Quotient zweier Klassen eindeutig bestimmt ist. Die Einheit in dieser Gruppe wird durch die „Hauptklasse“ dargestellt, welche die von den Zahlen aus \(\mathfrak K\) repräsentierten Ideale, die „Hauptideale“, umfaßt. In die \(h\) Klassen reihen sich auch die \Example{29}gebrochenen Ideale aus \(\mathfrak K\) ein derart, daß auch bei dieser Ausdehnung die Gleichung (1) gültig bleibt.

6. Irgend \(n\) ganze Ideale \(\mathfrak a_1,\cdots,\mathfrak a_n\) haben einen „größten gemeinsamen Teiler“ \(\mathfrak t\), in dem jeder gemeinsame Teiler aufgeht; wir bezeichnen ihn durch
\[ (\mathfrak a_1,\mathfrak a_2,\cdots,\mathfrak a_n). \]
Das Vorkommen von Nullen ist nicht ausgeschlossen; sind alle Ideale \(\mathfrak a_i\) gleich \(0\), so ist auch \(\mathfrak t=0\) zu setzen. Unter dem größten gemeinsamen Teiler von \(n\) Zahlen \(a_1,\cdots,a_n\) ist der größte gemeinsame Teiler \(\mathfrak t\) der durch die Zahlen repräsentierten Hauptideale zu verstehen. In der Form
\[ a_1x_1+a_2x_2+\cdots+a_nx_n \]
werden alle und nur die durch \(\mathfrak t\) teilbaren Zahlen dargestellt. Ist \((\mathfrak a_1,\mathfrak a_2,\cdots,\mathfrak a_n)=\mathfrak t\), so sind die Ideale \(\frac{\mathfrak a_i}{\mathfrak t}\) teilerfremd. Von dieser Bemerkung ausgehend gelangt man zu einer Ausdehnung des Begriffs „größter gemeinsamer Teiler“ auf gebrochene Ideale. Denn auch wenn solche unter den \(\mathfrak a_i\) vorkommen, existiert ein bestimmtes Ideal \(\mathfrak t\), für welches die Ideale \(\frac{\mathfrak a_1}{\mathfrak t},\cdots,\frac{\mathfrak a_n}{\mathfrak t}\) ganz und teilerfremd ausfallen. \(\mathfrak t\) ist in diesem Falle stets gebrochen. Für ganze oder gebrochene Ideale gilt die Formel \NFolio{11}{330}\[(\mathfrak a_1\mathfrak q,\mathfrak a_2\mathfrak q,\cdots,\mathfrak a_n\mathfrak q) =(\mathfrak a_1,\mathfrak a_2,\cdots,\mathfrak a_n)\mathfrak q, \tag{2}\]
sowie die allgemeinere
\[\begin{aligned} &(\mathfrak a_1,\cdots,\mathfrak a_n)\cdot(\mathfrak b_1,\cdots,\mathfrak b_m)\\ &\quad=(\mathfrak a_1\mathfrak b_1,\mathfrak a_1\mathfrak b_2,\cdots, \mathfrak a_1\mathfrak b_m,\cdots, \mathfrak a_n\mathfrak b_1,\cdots,\mathfrak a_n\mathfrak b_m). \end{aligned} \tag{3}\]
Bei Beschränkung auf ganze Ideale ist noch zu bemerken: Auch ein System \(\mathfrak S\) von unendlich vielen Idealen besitzt einen größten gemeinsamen Teiler \(\mathfrak t\), und man kann ein endliches Teilsystem von \(\mathfrak S\) angeben, welches auch den größten gemeinsamen Teiler \(\mathfrak t\) hat. \(\mathfrak t\) ist \(0\), wenn alle Ideale aus \(\mathfrak S\) gleich \(0\) sind. Ist andernfalls \(\mathfrak a\ne0\) ein Ideal aus \(\mathfrak S\), sind \(\mathfrak p_1,\cdots,\mathfrak p_l\) die verschiedenen Primfaktoren von \(\mathfrak a\), und bezeichnet \(\mathfrak a_i\ (i=1,\cdots,l)\) ein Ideal aus \(\mathfrak S\), welches \(\mathfrak p_i\) zu möglichst niedriger Potenz enthält, so wird \(\mathfrak t=(\mathfrak a,\mathfrak a_1,\cdots,\mathfrak a_l)\).

7. Es seien \(\mathfrak p_1,\cdots,\mathfrak p_l\) \(l\) verschiedene Primideale, \(e_1,\cdots,e_l\) ganze rationale, nicht negative Zahlen. Bestimmt man \(l\) ganze Zahlen \(x_1,\cdots,x_l\) aus \(\mathfrak K\) so, daß \(x_i\) durch \(\mathfrak p_i^{e_i}\), aber nicht durch \(\mathfrak p_i^{e_i+1}\) teilbar ist, ferner \(x\) den Kongruenzen
\[ x\equiv x_i\pmod{\mathfrak p_i^{e_i+1}} \qquad(i=1,\cdots,l) \]
gemäß, so enthält \(x\) oder auch das durch \(x\) repräsentierte Hauptideal \(\mathfrak x\) jedes der Primideale \(\mathfrak p_i\) genau \(e_i\) mal. Sind ferner \(\varkappa,\varkappa'\) zwei reziproke \Example{37}Idealklassen, ist \(\mathfrak b\) ein Ideal aus \(\varkappa'\), \(\mathfrak y\) ein Hauptideal, welches jedes der Primideale \(\mathfrak p_i\), sowie jedes in \(\mathfrak b\) aufgehende Primideal ebenso oft enthält wie \(\mathfrak b\), so ist \(\mathfrak y\) von der Form \(\mathfrak y=\mathfrak a\cdot\mathfrak b\), wo \(\mathfrak a\) ein ganzes, durch \(\mathfrak p_1,\cdots,\mathfrak p_l\) nicht teilbares Ideal aus \(\varkappa\) bezeichnet. Das Ideal \(\mathfrak a\cdot\mathfrak x\) gehört ebenfalls zur Klasse \(\varkappa\) und enthält jedes Primideal \(\mathfrak p_i\) genau \(e_i\) mal. Es gibt also in jeder Klasse Ideale, die gegebene Primideale zu genau vorgeschriebener Potenz enthalten, insbesondere also auch Ideale, die durch ein gegebenes Ideal \(\mathfrak a\ (\ne0)\) teilbar oder zu \(\mathfrak a\) relativ prim sind.

8. Es seien \(a_1,\cdots,a_n\) ganze oder gebrochene Zahlen aus \(\mathfrak K\), aber nicht sämtlich gleich \(0\), es sei
\[ (a_1,a_2,\cdots,a_n)=\mathfrak t, \]
und es bezeichne \(c\) jede von \(0\) verschiedene ganze oder gebrochene Zahl aus \(\mathfrak K\). Dann bezeichnet das durch \(c\) bestimmte Hauptideal \(\mathfrak c\) jedes ganze oder gebrochene Ideal der Hauptklasse, das System
\[ a_1c,a_2c,\cdots,a_nc \]
jedes zu \(a_1,a_2,\cdots,a_n\) proportionale System und das Ideal
\[ (a_1c,a_2c,\cdots,a_nc)=\mathfrak t\mathfrak c \]
jedes ganze oder gebrochene Ideal der durch \(\mathfrak t\) bestimmten Idealklasse. \(\mathfrak t\mathfrak c\) fällt dann und nur dann ganz aus, wenn die \(n\) Zahlen \(a_1c,\cdots,a_nc\) sämtlich ganz sind. Da es in jeder Klasse Ideale gibt, die zu einem gegebenen\NFolio{11}{331}, von \(0\) verschiedenen Ideal \(\mathfrak a\) teilerfremd sind (Nr. 7), so kann zu jedem System \(a_1,\cdots,a_n\) ein proportionales ganzzahliges angegeben werden, dessen Elemente nicht sämtlich mit \(\mathfrak a\) einen Teiler gemein haben.

\section*{§ 2. Elementarteiler, Zeilen- und Kolonnenklasse.}

9. Ist \(A\) ein rechteckiges System von ganzen Zahlen aus \(\mathfrak K\), so heißt der größte gemeinsame Teiler \(\mathfrak d_k\) der Unterdeterminanten \(k^{\text{ten}}\) Grades „\(k^{\text{ter}}\) \Example{14}Determinantenteiler von \(A\)“. Für jede ganze Zahl \(k\), die größer ist als die Anzahl der Zeilen oder Kolonnen von \(A\), soll \(\mathfrak d_k=0\) gesetzt werden. Aus dem Laplaceschen Determinantensatz ergibt sich, daß \(\mathfrak d_k\) in \(\mathfrak d_{k+1}\) aufgeht. Ist \(\mathfrak d_{r+1}\) der erste verschwindende Determinantenteiler, so bezeichnet \(r\) den „\Example{63}Rang des Rechtecks \(A\)“ („\(\operatorname{Rg.}A\)“). Die ganzen Ideale
\[ \mathfrak e_1=\mathfrak d_1, \quad \mathfrak e_2=\frac{\mathfrak d_2}{\mathfrak d_1}, \quad\cdots,\quad \mathfrak e_r=\frac{\mathfrak d_r}{\mathfrak d_{r-1}}, \quad \mathfrak e_{r+1}=0,\quad \mathfrak e_{r+2}=0,\cdots \]
heißen die „\Example{23}Elementarteiler von \(A\)“.

10. Ist \(B\) teilbar durch \(A\),
\[ B=PAQ, \]
so ist, wie das allgemeine Multiplikationstheorem der Determinanten sofort zeigt, jeder Determinantenteiler von \(B\) durch den entsprechenden von \(A\) teilbar. Daraus folgt weiter:

\emph{Äquivalente rechteckige Systeme stimmen in den Determinantenteilern, also auch in den Elementarteilern überein.} (Erste Äquivalenzbedingung.)

11. Es sei \(A=(a_{ik})\) ein ganzzahliges rechteckiges System aus \(\mathfrak K\) von \(m\) Zeilen und \(n\) Kolonnen, sein Rang \(r\geq1\). Aus den Determinanten \(r^{\text{ten}}\) Grades, die man \(A\) entnehmen kann, bilden wir ein rechteckiges System \(A'=(a'_{ik})\) von \(m'=\binom mr\) Zeilen und \(n'=\binom nr\) Kolonnen derart, daß jede Zeile (Kolonne) von \(A'\) die Determinanten aus \(r\) festen Zeilen (Kolonnen) von \(A\) enthält. Im Falle \(r=m=n\) besteht \(A'\) aus einem einzigen Element, im Falle \(r=m\) aus einer einzigen Zeile, im Falle \(r=n\) aus einer einzigen Kolonne; in jedem Falle aber ist, wie aus den Elementen der Determinantentheorie bekannt, der Rang von \(A'\) gleich \(1\). Es sind also die Zeilen von \(A'\) (soweit sie nicht aus lauter Nullen bestehen, was nicht bei allen Zeilen der Fall sein kann) untereinander proportional; und es gehören deshalb die größten gemeinsamen Teiler, die man aus den Elementen der einzelnen Zeilen von \(A'\) bilden kann, einer und derselben Idealklasse \(\varkappa\) an (Nr. 8). Ebenso gehören die größten gemeinsamen Teiler \NFolio{11}{332}der Elemente der einzelnen Kolonnen zu einer Idealklasse \(\varkappa'\). Wir nennen \(\varkappa\) und \(\varkappa'\) die „Zeilen- (Kolonnen-) Klasse“ von \(A\); in Zeichen
\[\varkappa=\operatorname{Zkl.}A,\qquad \varkappa'=\operatorname{Kkl.}A. \tag{4}\]

12. Es sei \(a'_{pq}\) irgend ein von \(0\) verschiedenes Element aus \(A'\), und es stelle \(a'_{pq}=u\cdot v\) eine Zerlegung von \(a'_{pq}\) in zwei ganze oder gebrochene Zahlen aus \(\mathfrak K\) dar. Dann gibt es \(m'+n'\) ganze oder gebrochene Zahlen \(u_1,\cdots,u_{m'};v_1,\cdots,v_{n'}\), welche den Bedingungen
\[ u_p=u,\qquad v_q=v,\qquad u_iv_k=a'_{ik} \qquad(i=1,\cdots,m';\ k=1,\cdots,n') \]
genügen. Die Elemente einer jeden Zeile von \(A'\) sind dem System \(v_1,\cdots,v_{n'}\), diejenigen einer Kolonne dem System \(u_1,\cdots,u_{m'}\) proportional. Setzt man also
\[ (u_1,\cdots,u_{m'})=\mathfrak u,\qquad (v_1,\cdots,v_{n'})=\mathfrak v, \]
so wird
\[\operatorname{Kl.}\mathfrak u=\varkappa',\qquad \operatorname{Kl.}\mathfrak v=\varkappa. \tag{5}\]
Nun ist aber
\[ \mathfrak u\cdot\mathfrak v =(u_1,\cdots,u_{m'})(v_1,\cdots,v_{n'}) \]
gleich dem größten gemeinsamen Teiler der \(m'\cdot n'\) Zahlen \(u_iv_k=a'_{ik}\), d. h. gleich dem \(r^{\text{ten}}\) Determinantenteiler \(\mathfrak d_r\) von \(A\). Aus \(\mathfrak u\cdot\mathfrak v=\mathfrak d_r\) und den Gleichungen (4), (5) erhalten wir den Satz:

\emph{Ist \(\mathfrak d_r\) der \(r^{\text{te}}\) Determinantenteiler eines rechteckigen Systems \(A\) vom Range \(r\) (\(r\geq1\)), so ist}
\[ \operatorname{Zkl.}A\cdot\operatorname{Kkl.}A=\operatorname{Kl.}\mathfrak d_r. \]

13. Es sei jetzt \(B=(b_{ik})\) ein durch \(A\) links teilbares rechteckiges System:
\[ B=PA,\qquad P=(p_{ik}) \qquad(i=1,\cdots,l;\ k=1,\cdots,m). \]
\(\operatorname{Rg.}B\) kann nicht \(>r\) sein; wir wollen \(\operatorname{Rg.}B=r\) voraussetzen. Aus den Determinanten \(r^{\text{ten}}\) Grades von \(P\) bilden wir ein rechteckiges System \(P'=(p'_{i\lambda})\) von \(l'=\binom lr\) Zeilen und \(m'\) Kolonnen. Das Rechteck \(B=PA\) hat \(l\) Zeilen und \(n\) Kolonnen, die den \(l\) Zeilen von \(P\) und den \(n\) Kolonnen von \(A\) entsprechen. Verstehen wir jetzt unter \(b'_{ik}\) diejenige Determinante \(r^{\text{ten}}\) Grades aus \(B\), deren \(r\) Zeilen den in \(p'_{i1},\cdots,p'_{im'}\) auftretenden Zeilen von \(P\) und deren \(r\) Kolonnen den in \(a'_{1k},\cdots,a'_{m'k}\) auftretenden \(r\) Kolonnen von \(A\) entsprechen, so wird nach dem allgemeinen Multiplikationstheorem der Determinanten
\[ b'_{ik}=\sum_{\lambda=1}^{m'}p'_{i\lambda}a'_{\lambda k} =v_k\sum_{\lambda=1}^{m'}p'_{i\lambda}u_\lambda. \]
Dies zeigt, daß die Zeilen des Rechtecks \(B'=(b'_{ik})\) dem System \(v_1,\cdots,v_{n'}\) proportional sind. Mithin ist
\[ \operatorname{Zkl.}B=\operatorname{Kl.}(v_1,\cdots,v_{n'})=\operatorname{Kl.}\mathfrak v=\operatorname{Zkl.}A. \]
\NFolio{11}{333}D. h.: \emph{Haben die Rechtecke \(A\) und \(B=PA\) gleichen Rang, so haben sie dieselbe Zeilenklasse.}

Ganz ebenso gilt natürlich: \emph{Haben die Rechtecke \(A\) und \(AQ\) gleichen Rang, so haben sie dieselbe \Example{45}Kolonnenklasse.}

14. Es seien jetzt \(A\) und \(B=PAQ\) äquivalente rechteckige Systeme, ihr Rang \(r\geq1\). Dann sind ihre Determinantenteiler gleich; und da jeder Determinantenteiler von \(PA\) durch den entsprechenden von \(A\) teilbar sein und in dem entsprechenden von \(B=(PA)Q\) aufgehen muß, so hat auch \(PA\) dieselben Determinantenteiler wie \(A\) und \(B\). Es sei \(\mathfrak d_r\) der \(r^{\text{te}}\) Determinantenteiler von \(A,PA,B\). Dann ist (Nr. 13)
\[ \operatorname{Zkl.}A=\operatorname{Zkl.}PA,\qquad \operatorname{Kkl.}PA=\operatorname{Kkl.}B, \]
nach Nr. 12
\[ \operatorname{Kl.}\mathfrak d_r=\operatorname{Zkl.}A\cdot\operatorname{Kkl.}A =\operatorname{Zkl.}PA\cdot\operatorname{Kkl.}PA =\operatorname{Zkl.}B\cdot\operatorname{Kkl.}B, \]
daher
\[ \operatorname{Zkl.}A=\operatorname{Zkl.}B,\qquad \operatorname{Kkl.}A=\operatorname{Kkl.}B, \]
also:

\emph{Äquivalente rechteckige Systeme haben dieselbe Zeilenklasse und dieselbe Kolonnenklasse.} (Zweite Äquivalenzbedingung.)

\section*{§ 3. Linearformen, Gleichungen und Kongruenzen.}

15. Es seien \(m\) Linearformen
\[\begin{aligned} y_1&=a_{11}x_1+\cdots+a_{1n}x_n,\\ &\ \vdots\hspace{8em}\vdots\\ y_m&=a_{m1}x_1+\cdots+a_{mn}x_n \end{aligned} \tag{6}\]
mit ganzzahligen Koeffizienten aus \(\mathfrak K\) gegeben; es sei \(\mathfrak t\) der größte gemeinsame Teiler aller Koeffizienten \(a_{ik}\). Setzen wir für die Unbestimmten \(x\) ganze Zahlen aus \(\mathfrak K\), die sämtlich durch ein gegebenes Ideal \(\mathfrak u\) teilbar sind, so werden alle \(y_i\) durch \(\mathfrak t\mathfrak u\) teilbar. Wir wollen jetzt beweisen:

\emph{Ist der Rang des Koeffizientensystems \(A=(a_{ik})\geq2\), so kann man für die Unbestimmten \(x\) solche durch \(\mathfrak u\) teilbare Zahlen setzen, daß}
\[ (y_1,y_2,\cdots,y_m)=\mathfrak t\mathfrak u \]
\emph{wird.}

\emph{Beweis.} Da der Fall \(\mathfrak u=0\) als bedeutungslos ausgeschlossen werden kann, so enthält \(\mathfrak t\mathfrak u\) nur endlich viele Primfaktoren. Es sei
\[\mathfrak p_1,\mathfrak p_2,\cdots,\mathfrak p_l \tag{7}\]
ein System von \(l\) verschiedenen Primidealen, unter denen aber jedenfalls alle in \(\mathfrak t\mathfrak u\) aufgehenden Primfaktoren enthalten sein sollen. Es bezeichne \NFolio{11}{334}für \(i=1,\cdots,l\) \(\mathfrak p_i^{e_i}\) die höchste in \(\mathfrak t\), \(\mathfrak p_i^{f_i}\) die höchste in \(\mathfrak u\) enthaltene Potenz von \(\mathfrak p_i\). Dann ist jeder Koeffizient \(a_{ik}\) durch \(\mathfrak p_1^{e_1}\) teilbar, aber es gibt auch wenigstens einen Koeffizienten, der nicht durch \(\mathfrak p_1^{e_1+1}\) teilbar ist. Ist dies bei \(a_{pq}\) der Fall, und wählen wir \(n\) Zahlen \(\xi_{11},\xi_{12},\cdots,\xi_{1n}\) so, daß \(\xi_{1q}\) den Faktor \(\mathfrak p_1\) genau \(f_1\) mal enthält, während die übrigen Zahlen \(\xi_{1k}\) durch \(\mathfrak p_1^{f_1+1}\) teilbar sind, so werden für \(x_1=\xi_{11},\cdots,x_n=\xi_{1n}\) die zugehörigen Werte von \(y_1,\cdots,y_m\) alle den Faktor \(\mathfrak p_1^{e_1+f_1}\) enthalten, \(y_p\) aber wird nicht durch \(\mathfrak p_1^{e_1+f_1+1}\) teilbar sein; es wird also der größte gemeinsame Teiler \((y_1,\cdots,y_m)\) dieser Werte den Primfaktor \(\mathfrak p_1\) genau \(e_1+f_1\) mal enthalten. In gleicher Weise lassen sich für \(i=1,\cdots,l\) je \(n\) durch \(\mathfrak p_i^{f_i}\) teilbare Zahlen \(\xi_{i1},\cdots,\xi_{in}\) so bestimmen, daß \((y_1,\cdots,y_m)\) für \(x_1=\xi_{i1},\cdots,x_n=\xi_{in}\) den Faktor \(\mathfrak p_i\) genau \(e_i+f_i\) mal enthält. Bestimmt man sodann \(n\) Zahlen \(\xi_1,\cdots,\xi_n\), welche den Kongruenzen
\[\xi_k\equiv\xi_{ik}\pmod{\mathfrak p_i^{f_i+1}} \qquad(i=1,\cdots,l;\ k=1,\cdots,n) \tag{8}\]
genügen, setzt man \(x_1=\xi_1,\cdots,x_n=\xi_n\), und bezeichnet man die zugehörigen Werte der \(y_i\) mit
\[\eta_i=\sum_{k=1}^{n}a_{ik}\xi_k \qquad(i=1,\cdots,m), \tag{9}\]
so sind alle \(x\) durch \(\mathfrak u\) teilbar und \((\eta_1,\cdots,\eta_m)\) enthält jedes Primideal \(\mathfrak p_i\) genau \(e_i+f_i\) mal, d. h. ebenso oft wie \(\mathfrak t\mathfrak u\). Es wird also
\[(\eta_1,\eta_2,\cdots,\eta_m)=\mathfrak t\mathfrak u\mathfrak r, \tag{10}\]
wo \(\mathfrak r\) ein ganzes Ideal ist, welches keinen der Primfaktoren (7) enthält.

Nunmehr machen wir von der Voraussetzung Gebrauch, daß der Rang des Koeffizientensystems \(A=(a_{ik})\geq2\) ist. Da die Reihenfolge sowohl der Linearformen \(y\) wie der Unbestimmten \(x\) belanglos ist, so dürfen wir
\[ d=a_{11}a_{22}-a_{12}a_{21} \]
von \(0\) verschieden annehmen. Ferner dürfen wir voraussetzen, daß die in \(d\) aufgehenden Primfaktoren unter den Primidealen (7) vorkommen. Aus \(d\ne0\) folgt noch, daß eine der Zahlen \(a_{21},a_{22}\) von \(0\) verschieden sein muß, und daß man daher bei der Wahl der nur an die Kongruenzen (8) gebundenen Zahlen \(\xi_k\) so verfügen kann, daß \(\eta_2\ne0\) wird. Dies setzen wir nun voraus. \(\eta_2\) kann außer den Primidealen (7) noch andere \(\mathfrak q_1,\mathfrak q_2,\cdots\) in endlicher Anzahl enthalten. Bezeichnet jetzt \(\mu\) eine durch
\[ \mathfrak v=\mathfrak p_1^{f_1+1}\cdot\mathfrak p_2^{f_2+1}\cdots \mathfrak p_l^{f_l+1} =\mathfrak u\cdot\mathfrak p_1\cdot\mathfrak p_2\cdots\mathfrak p_l \]
teilbare, durch die Primfaktoren \(\mathfrak q_1,\mathfrak q_2,\cdots\) aber nicht teilbare Zahl, so enthält sowohl \((\mu,\eta_2)\) als auch \((\mu d,\eta_2)\) nur Primfaktoren aus der Reihe (7). Man kann daher eine ganze Zahl \(\alpha\) so bestimmen, daß \((\eta_1+\alpha\cdot\mu d,\eta_2)\) auch keine anderen als diese Primfaktoren enthält. Aus \(a_{11}a_{22}-a_{12}a_{21}=d\) ergibt sich nun aber, daß durch die Gleichungen \NFolio{11}{335}\[a_{11}\sigma+a_{12}\tau=\alpha d,\qquad a_{21}\sigma+a_{22}\tau=0 \tag{11}\]
\(\sigma\) und \(\tau\) als ganze Zahlen bestimmt werden. Ersetzt man nun \(\xi_1\) durch \(\xi'_1=\xi_1+\sigma\mu\), \(\xi_2\) durch \(\xi'_2=\xi_2+\tau\mu\), so genügen \(\xi'_1\) und \(\xi'_2\) wie vorher \(\xi_1\) und \(\xi_2\) den Kongruenzen (8). Das Wertsystem
\[ x_1=\xi'_1,\quad x_2=\xi'_2,\quad x_3=\xi_3,\cdots,\quad x_n=\xi_n \]
besteht aus lauter durch \(\mathfrak u\) teilbaren Zahlen, und für das zugehörige Wertsystem \(y_1,y_2,\cdots,y_m\) erhalten wir, wie vorher für die \(\eta\), eine Relation von der Form
\[ (y_1,y_2,\cdots,y_m)=\mathfrak t\mathfrak u\mathfrak r', \]
wo \(\mathfrak r'\) keinen der Primfaktoren (7) enthält. Nun wird aber nach (11)
\[ y_1=\eta_1+a_{11}\sigma\mu+a_{12}\tau\mu =\eta_1+\alpha\mu d,\qquad y_2=\eta_2+a_{21}\sigma\mu+a_{22}\tau\mu=\eta_2, \]
und da, wie wir sahen, \((y_1,y_2)=(\eta_1+\alpha\mu d,\eta_2)\) keinen Primfaktor außerhalb der Reihe (7) besitzt, so wird \(\mathfrak r'=1\), also
\[ (y_1,y_2,\cdots,y_m)=\mathfrak t\mathfrak u. \]
Damit ist der Beweis geführt.

Der Fall \(\mathfrak u=1\) liefert den Satz, daß man den Unbestimmten in den Linearformen (6), sofern das Koeffizientensystem wenigstens vom Range \(2\) ist, solche Werte erteilen kann, daß der größte gemeinsame Teiler der Werte, welche die Linearformen annehmen, mit dem größten gemeinsamen Teiler der Koeffizienten übereinstimmt.

16. Der Satz der vorigen Nummer gestattet mannigfache Anwendungen, zu deren Ableitung wir jetzt übergehen. --- Es liege ein Rechteck
\[ A=(a_{ik})\qquad(i=1,\cdots,m;\ k=1,\cdots,n) \]
vor; es sei \(m\leq n-2\), \(\operatorname{Rg.}A=m\), also der \(m^{\text{te}}\) Determinantenteiler \(\mathfrak d\) von \(A\) von \(0\) verschieden. Wird \(A\) durch Hinzufügung einer neuen Zeile von \(n\) Unbestimmten \(x_1,\cdots,x_n\) zu einem Rechteck \(A'\) erweitert, so sind die Determinanten \((m+1)^{\text{ten}}\) Grades aus \(A'\) Linearformen der Unbestimmten \(x\), deren Koeffizientensystem aus den Determinanten \(m^{\text{ten}}\) Grades von \(A\) besteht und wenigstens vom Range \(2\) ist. Denn wenn \(\delta\) eine von \(0\) verschiedene Determinante \(m^{\text{ten}}\) Grades aus \(A\) ist, so kann man wegen \(m\leq n-2\) zwei verschiedene Determinanten \(\delta_1,\delta_2\) \((m+1)^{\text{ten}}\) Grades aus \(A'\) angeben, welche \(\delta\) als Unterdeterminante enthalten. Die Linearformen \(\delta_1,\delta_2\) sind dann, wie man leicht sieht, linear unabhängig. Aus dem Satze der vorigen Nummer ergibt sich daher sofort:

\emph{Ein Rechteck aus \(n\) Kolonnen und \(m\leq n-2\) Zeilen, dessen \(m^{\text{ter}}\) Determinantenteiler \(\mathfrak d\) ist, kann durch Hinzufügung einer weiteren Zeile, deren sämtliche Elemente durch ein vorgeschriebenes Ideal \(\mathfrak u\) teilbar sind, zu einem Rechteck erweitert werden, welches den \((m+1)^{\text{ten}}\) Determinantenteiler \(\mathfrak d\cdot\mathfrak u\) hat.}

\NFolio{11}{336}Werden die Elemente der neuen Zeile keiner Bedingung unterworfen, so kann man derart über sie verfügen, daß der \((m+1)^{\text{te}}\) Determinantenteiler des neuen Rechtecks wiederum \(\mathfrak d\) ist. Dieser Prozeß kann wiederholt werden, bis die Zahl der Zeilen \(n-1\) geworden ist. Im Falle \(\mathfrak d=1\) ergibt dann das Hinzufügen einer \(n^{\text{ten}}\) Zeile von \(n\) Unbestimmten \(x_1,\cdots,x_n\) eine Linearform mit teilerfremden Koeffizienten, der man durch passende Wahl der \(x\) den Wert \(1\) verleihen kann. Dies ergibt den Satz:

\emph{Ein Rechteck \(A\) von \(n\) Kolonnen und \(m<n\) Zeilen, dessen Unterdeterminanten \(m^{\text{ten}}\) Grades teilerfremd sind (insbesondere also eine Zeile aus teilerfremden Elementen), kann durch Hinzufügung weiterer Zeilen zu einem quadratischen System von der Determinante \(1\) ergänzt werden.}

17. Es seien \(m\) Linearformen von \(n\) Unbestimmten gegeben
\[y_i=\sum_{k=1}^{n}a_{ik}x_k \qquad(i=1,\cdots,m). \tag{12}\]
Dann gilt der Satz:

\emph{Ist der Rang des Koeffizientensystems \((a_{ik})\) in den Linearformen (12) \(\leq n-2\), so lassen sich die Gleichungen}
\[ y_i=0\qquad(i=1,\cdots,m) \]
\emph{durch teilerfremde Zahlen befriedigen.}

\emph{Beweis.} Aus den Elementen der Determinantentheorie ist bekannt, daß man zwei linear unabhängige Lösungen \(\alpha_1,\cdots,\alpha_n\) und \(\beta_1,\cdots,\beta_n\) angeben kann, deren Elemente sich rational durch die Koeffizienten ausdrücken lassen und, da es nur auf ihre Verhältnisse ankommt, als ganze Zahlen aus \(\mathfrak K\) angenommen werden können. Ist
\[ (\alpha_1,\cdots,\alpha_n)=\mathfrak t,\qquad (\beta_1,\cdots,\beta_n)=\mathfrak u, \]
so kann man ein zu \(\beta_1,\cdots,\beta_n\) proportionales System angeben, dessen größter gemeinsamer Teiler zu \(\mathfrak t\) relativ prim ist (Nr. 8). Wir dürfen daher \(\mathfrak t\) und \(\mathfrak u\) von vornherein relativ prim annehmen. Dann ist das Koeffizientensystem in den Linearformen
\[ \alpha_k\xi+\beta_k\eta\qquad(k=1,\cdots,n) \]
vom Range \(2\), der größte gemeinsame Teiler der \(2n\) Koeffizienten \(\alpha_k,\beta_k\) ist \(1\), und man kann daher nach dem Satz in Nr. 15 \(\xi\) und \(\eta\) so wählen, daß die \(n\) Zahlen \(\alpha_k\xi+\beta_k\eta\) teilerfremd ausfallen. Diese Zahlen stellen aber eine Lösung der Gleichungen \(y_i=0\) dar. Damit ist unser Satz bewiesen.

18. \emph{Ist der Rang des Koeffizientensystems \((a_{ik})\) in den Linearformen (12) \(\leq n-1\), \(\mathfrak m\) ein von Null verschiedenes Ideal, so sind die Kongruenzen}
\[y_i\equiv0\pmod{\mathfrak m}\qquad(i=1,\cdots,m) \tag{13}\]
\emph{in teilerfremden Zahlen lösbar.}

\NFolio{11}{337}\emph{Beweis.} Zunächst haben die Gleichungen
\[ y_i=0\qquad(i=1,\cdots,m) \]
eine Lösung in ganzen Zahlen \(\alpha_1,\cdots,\alpha_n\), die nicht sämtlich verschwinden, und es darf \((\alpha_1,\cdots,\alpha_n)=\mathfrak t\) relativ prim zu \(\mathfrak m\) angenommen werden, da unter den proportionalen Systemen, die ja sämtlich die Gleichung befriedigen, solche vorkommen, deren größter gemeinsamer Teiler relativ prim zu \(\mathfrak m\) ist (Nr. 8). Wenn wir nur eine Lösung der Kongruenzen (13) haben wollen, so dürfen wir die \(\alpha\) durch mod. \(\mathfrak m\) kongruente Zahlen ersetzen; der größte gemeinsame Teiler bleibt dann stets relativ prim zu \(\mathfrak m\). Wählen wir nun eine von \(0\) verschiedene zu \(\alpha_1\) kongruente Zahl \(\alpha'_1\) und eine zu \(\alpha_2\) kongruente Zahl \(\alpha'_2\), welche durch keinen in \(\alpha'_1\) und nicht zugleich in \(\mathfrak m\) aufgehenden Primfaktor teilbar ist, so wird
\[ (\alpha'_1,\alpha'_2,\alpha_3,\cdots,\alpha_n)=1, \]
und die Zahlen \(\alpha'_1,\alpha'_2,\alpha_3,\cdots,\alpha_n\) befriedigen die Kongruenzen (13).

19. \emph{Ist \(\mathfrak e_n\) der \(n^{\text{te}}\) Elementarteiler des Koeffizientensystems \((a_{ik})\) in den Linearformen (12), so besteht jede Lösung der Kongruenzen}
\[y_i\equiv0\pmod{\mathfrak m}\qquad(i=1,\cdots,m) \tag{13}\]
\emph{aus Zahlen, die durch \(\frac{\mathfrak m}{(\mathfrak m,\mathfrak e_n)}\) teilbar sind.}

\emph{Beweis.} Im Falle \(\mathfrak e_n=0\) wird \(\frac{\mathfrak m}{(\mathfrak m,\mathfrak e_n)}=1\) und der Satz trivial; wir setzen also jetzt \(\mathfrak e_n\ne0\), mithin \(m\geq n\) voraus. Es sei nun \(\mathfrak d_n\) der \(n^{\text{te}}\), \(\mathfrak d_{n-1}\) der \((n-1)^{\text{te}}\) Determinantenteiler des Koeffizientensystems \((a_{ik})\), also
\[ \mathfrak e_n=\frac{\mathfrak d_n}{\mathfrak d_{n-1}}, \]
ferner \(x_1=\xi_1,\cdots,x_n=\xi_n\) ein Lösungssystem der Kongruenzen (13), sodaß die Zahlen
\[\eta_i=\sum_{k=1}^{n}a_{ik}\xi_k \qquad(i=1,\cdots,m) \tag{14}\]
sämtlich durch \(\mathfrak m\) teilbar sind. Aus den \(m\) Gleichungen (14) lassen sich \(\binom mn\) Systeme von je \(n\) Gleichungen herausgreifen. Unter ihnen seien \(l\), bei denen die Determinante der Koeffizienten \(a_{ik}\) von \(0\) verschieden ist. Diese Systeme seien mit \(S_1,\cdots,S_l\), die zugehörigen Determinanten mit \(d_1,\cdots,d_l\) bezeichnet. Dann ist
\[ (d_1,\cdots,d_l)=\mathfrak d_n; \]
das durch \(d_q\ (q=1,\cdots,l)\) repräsentierte Hauptideal hat also die Form \(\mathfrak u_q\mathfrak d_n\), wobei
\[(\mathfrak u_1,\cdots,\mathfrak u_l)=1 \tag{15}\]
wird. Wir greifen aus den Systemen \(S\) ein beliebiges \(S_q\), aus den Zahlen \(\xi_1,\cdots,\xi_n\) eine beliebige \(\xi\) heraus. Aus dem Gleichungssystem \(S_q\) gewinnen \NFolio{11}{338}wir für \(\xi\) einen Ausdruck in Form eines Bruches, dessen Nenner \(d_q\) ist, während der Zähler eine Linearform der (durch \(\mathfrak m\) teilbaren Größen) \(\eta\) darstellt, deren Koeffizienten Determinanten \((n-1)^{\text{ten}}\) Grades aus dem Koeffizientensystem \((a_{ik})\), mithin durch \(\mathfrak d_{n-1}\) teilbar sind. Das durch \(\xi\) repräsentierte Hauptideal \(\mathfrak x\) hat also die Form
\[ \mathfrak x =\frac{\mathfrak t_q\mathfrak d_{n-1}\mathfrak m} {\mathfrak u_q\mathfrak d_n} =\frac{\mathfrak t_q}{\mathfrak u_q}\cdot \frac{\mathfrak m}{\mathfrak e_n}. \]
Den \(l\) Systemen \(S_q\) entsprechend erhalten wir \(l\) solche Darstellungen von \(\mathfrak x\). Stellt nun \(\frac{\mathfrak t}{\mathfrak u}\) die reduzierte Form des Quotienten \(\frac{\mathfrak t_q}{\mathfrak u_q}\ (q=1,\cdots,l)\) dar, so geht \(\mathfrak u\) in \(\mathfrak u_1,\cdots,\mathfrak u_l\) auf, und aus (15) folgt \(\mathfrak u=1\),
\[\mathfrak x=\mathfrak t\cdot\frac{\mathfrak m}{\mathfrak e_n}. \tag{16}\]
Hieraus folgt weiter (unter Benutzung der Formel (2))
\[ \mathfrak x =\left[\frac{\mathfrak t}{\mathfrak e_n}(\mathfrak m,\mathfrak e_n)\right] \cdot\frac{\mathfrak m}{(\mathfrak m,\mathfrak e_n)} =\left(\frac{\mathfrak t}{\mathfrak e_n}\cdot\mathfrak m,\mathfrak t\right) \frac{\mathfrak m}{(\mathfrak m,\mathfrak e_n)} =(\mathfrak x,\mathfrak t)\frac{\mathfrak m}{(\mathfrak m,\mathfrak e_n)} \]
oder, wenn das ganze Ideal \((\mathfrak x,\mathfrak t)=\mathfrak f\) gesetzt wird,
\[ \mathfrak x=\mathfrak f\cdot\frac{\mathfrak m}{(\mathfrak m,\mathfrak e_n)}. \]
Es ist also \(\xi\) durch \(\frac{\mathfrak m}{(\mathfrak m,\mathfrak e_n)}\) teilbar; w. z. b. w.

20. \emph{Damit die homogenen linearen Kongruenzen}
\[ y_i=\sum_{k=1}^{n}a_{ik}x_k\equiv0\pmod{\mathfrak m} \qquad(i=1,\cdots,m;\ \mathfrak m\ne0) \]
\emph{in teilerfremden Zahlen lösbar seien, ist notwendig und hinreichend, daß \(\mathfrak m\) in dem \(n^{\text{ten}}\) Elementarteiler \(\mathfrak e_n\) des Koeffizientensystems \((a_{ik})\) aufgeht.}

\emph{Beweis.} Die Bedingung ist notwendig. Denn nach dem Satze der vorigen Nummer sind die Elemente einer jeden Lösung durch \(\frac{\mathfrak m}{(\mathfrak m,\mathfrak e_n)}\) teilbar, können also nur dann teilerfremd sein, wenn
\[ \frac{\mathfrak m}{(\mathfrak m,\mathfrak e_n)}=1,\qquad (\mathfrak m,\mathfrak e_n)=\mathfrak m, \]
d. h. \(\mathfrak m\) Teiler von \(\mathfrak e_n\) ist. --- Der Nachweis, daß die Bedingungen hinreichend sind, ist für den Fall \(\mathfrak e_n=0\) schon in Nr. 18 enthalten. Wir setzen also jetzt \(\mathfrak e_n\ne0\) voraus und haben dann nur zu zeigen, daß die Kongruenzen
\[ y_i\equiv0\pmod{\mathfrak e_n}\qquad(i=1,\cdots,m) \]
in teilerfremden Zahlen lösbar sind; denn dieselben Kongruenzen bestehen dann auch für jeden in \(\mathfrak e_n\) aufgehenden Modul. Sei nun
\[ \mathfrak e_n=\mathfrak p_1^{r_1}\cdot\mathfrak p_2^{r_2}\cdots\mathfrak p_l^{r_l} \]
\NFolio{11}{339}die Zerlegung von \(\mathfrak e_n\) in Potenzen verschiedener Primideale, so zeigen wir zunächst, daß die Kongruenzen \(y_i\equiv0\) für die einzelnen Potenzen \(\mathfrak p_1^{r_1},\cdots,\mathfrak p_l^{r_l}\) in teilerfremden Zahlen lösbar sind. Um dies etwa für \(\mathfrak p_1^{r_1}\) durchzuführen, bezeichnen wir mit \(\mathfrak d_{n-1}\) und \(\mathfrak d_n\) den \((n-1)^{\text{ten}}\) und den \(n^{\text{ten}}\) Determinantenteiler von \((a_{ik})\), mit \(\mathfrak p_1^{f_{n-1}}\) und \(\mathfrak p_1^{f_n}\) die höchste in \(\mathfrak d_{n-1}\) bzw. \(\mathfrak d_n\) enthaltene Potenz von \(\mathfrak p_1\), sodaß \(\mathfrak e_n=\frac{\mathfrak d_n}{\mathfrak d_{n-1}}\), \(r_1=f_n-f_{n-1}\) wird. Die Linearformen \(y\) und die Unbestimmten \(x\) denken wir uns so angeordnet, daß die Determinante
\[\left| \begin{array}{ccc} a_{11}&\cdots&a_{1,n-1}\\ \vdots&&\vdots\\ a_{n-1,1}&\cdots&a_{n-1,n-1} \end{array} \right| \tag{17}\]
den Primfaktor \(\mathfrak p_1\) nur \(f_{n-1}\) mal enthält, und lösen, was nach Nr. 18 möglich ist, zunächst die ersten \(n-1\) Kongruenzen
\[ y_i\equiv0\pmod{\mathfrak p_1^{r_1}} \qquad(i=1,\cdots,n-1) \]
in teilerfremden Zahlen \(\xi_{11},\cdots,\xi_{1n}\). Dann werden, wenn wir
\[\sum_{k=1}^{n}a_{ik}\xi_{1k}=\eta_i \qquad(i=1,\cdots,m) \tag{18}\]
setzen, \(\eta_1,\cdots,\eta_{n-1}\) durch \(\mathfrak p_1^{r_1}\) teilbar sein. Bezeichnet \(\nu\) eine der Zahlen \(n,n+1,\cdots,m\) und \(\Delta\) die Determinante
\[ \Delta= \left| \begin{array}{cccc} a_{11}&\cdots&a_{1,n-1}&\eta_1\\ \vdots&&\vdots&\vdots\\ a_{n-1,1}&\cdots&a_{n-1,n-1}&\eta_{n-1}\\ a_{\nu1}&\cdots&a_{\nu,n-1}&\eta_\nu \end{array} \right|, \]
so ergibt sich aus (18)
\[\Delta=\xi_{1n} \left| \begin{array}{ccc} a_{11}&\cdots&a_{1n}\\ \vdots&&\vdots\\ a_{n-1,1}&\cdots&a_{n-1,n}\\ a_{\nu1}&\cdots&a_{\nu n} \end{array} \right| \equiv0\pmod{\mathfrak p_1^{f_n}}. \tag{19}\]
Andererseits erhält man, wenn man \(\Delta\) nach den \(\eta\) ordnet,
\[\Delta=\delta_1\eta_1+\cdots+\delta_{n-1}\eta_{n-1}+\delta_\nu\eta_\nu. \tag{20}\]
Nun ist
\[\delta_1\eta_1+\cdots+\delta_{n-1}\eta_{n-1} \equiv0\pmod{\mathfrak p_1^{f_n}}, \tag{21}\]
weil \(\delta_1,\cdots,\delta_{n-1}\) als Unterdeterminanten \((n-1)^{\text{ter}}\) Ordnung aus \((a_{ik})\) durch \(\mathfrak p_1^{f_{n-1}}\) teilbar sind, während \(\eta_1,\cdots,\eta_{n-1}\) den Faktor \(\mathfrak p_1^{r_1}\) enthalten.

Aus (19), (20), (21) folgt
\[ \delta_\nu\eta_\nu\equiv0\pmod{\mathfrak p_1^{f_n}}, \]
\NFolio{11}{340}und da \(\delta_\nu\) die Determinante (17) darstellt, den Faktor \(\mathfrak p_1\) also genau \(f_{n-1}\) mal enthält, so ist \(\eta_\nu\) durch \(\mathfrak p_1^{r_1}\) teilbar. Da dies für \(\nu=n,\cdots,m\) gilt, so ergeben die Gleichungen (18) die Kongruenzen
\[ \sum_k a_{ik}\xi_{1k}\equiv0\pmod{\mathfrak p_1^{r_1}} \qquad(i=1,\cdots,m). \]
Bezeichnet in gleicher Weise \(\xi_{q1},\cdots,\xi_{qn}\) ein teilerfremdes Lösungssystem der Kongruenzen
\[ y_i\equiv0\pmod{\mathfrak p_q^{r_q}} \qquad(q=1,\cdots,l), \]
und bestimmt man \(\xi_1,\cdots,\xi_n\) nach den Kongruenzen
\[ \xi_k\equiv\xi_{qk}\pmod{\mathfrak p_q^{r_q}} \qquad(k=1,\cdots,n;\ q=1,\cdots,l), \]
so stellen \(\xi_1,\cdots,\xi_n\) eine Lösung der Kongruenzen
\[ y_i\equiv0\pmod{\mathfrak e_n} \qquad(i=1,\cdots,m) \]
dar, und es wird \((\xi_1,\cdots,\xi_n)\) relativ prim zu \(\mathfrak e_n\). Da man aber \(\xi_1,\cdots,\xi_n\) durch mod. \(\mathfrak e_n\) kongruente Zahlen ersetzen darf, so kann man (vgl. S. 337, Z. 7--14) auch so verfügen, daß \((\xi_1,\cdots,\xi_n)=1\) wird.\footnote{Bei diesem Schluß ist \(n>1\) vorausgesetzt. Für \(n=1\) ergibt sich aber die Richtigkeit des Satzes unmittelbar, da alsdann \(x=1\) den Bedingungen der Aufgabe entspricht.}

21. \emph{Damit das System der Gleichungen}
\[\sum_{k=1}^{n}a_{ik}x_k=c_i \qquad(i=1,\cdots,m) \tag{22}\]
\emph{in ganzen Zahlen lösbar sei, ist notwendig und hinreichend, daß das Koeffizientensystem \(A=(a_{ik})\) und dasjenige System \(A'\), welches man aus \(A\) durch Hinzufügung von \(c_1,\cdots,c_m\) als letzte Kolonne erhält, denselben Rang \(r\) und denselben \(r^{\text{ten}}\) Determinantenteiler \(\mathfrak d\) haben.}

\emph{Beweis.} Wenn \(\xi_1,\cdots,\xi_n\) ein ganzzahliges Lösungssystem der Gleichungen (22) bilden, so ist, wie die elementare Determinantentheorie zeigt, jede Unterdeterminante \(r^{\text{ten}}\) Grades aus \(A'\), welche die letzte Kolonne enthält, eine Linearform der \(\xi\) mit Determinanten \(r^{\text{ten}}\) Grades aus \(A\) als Koeffizienten; sie ist also durch \(\mathfrak d\) teilbar. Daraus ergibt sich, daß beim Übergange von \(A\) zu \(A'\) der \(r^{\text{te}}\) Determinantenteiler (ebenso jeder andere) erhalten bleibt. In ähnlicher Weise zeigt sich, daß der Rang keine Erhöhung erfährt. Die Bedingungen des Satzes sind also notwendig.

Nehmen wir nun an, die Bedingungen des Satzes seien erfüllt und \(\delta\) eine von Null verschiedene Unterdeterminante \(r^{\text{ten}}\) Grades aus \(A\). Denken wir uns die Gleichungen und Unbekannten so geordnet, daß
\[ \left| \begin{array}{ccc} a_{11}&\cdots&a_{1r}\\ \vdots&&\vdots\\ a_{r1}&\cdots&a_{rr} \end{array} \right|=\delta \]
\NFolio{11}{341}wird. Dann haben die Gleichungen
\[ \sum_{k=1}^{r}a_{ik}x_k=\delta c_i \qquad(i=1,\cdots,r) \]
ein ganzzahliges Lösungssystem \(\xi_1,\cdots,\xi_r\). Da aber \(r\) der Rang des ganzen Koeffizientensystems ist, so gelten die Gleichungen
\[ \sum_{k=1}^{r}a_{ik}\xi_k=\delta c_i \]
oder, wenn wir \(\xi_{r+1}=\xi_{r+2}=\cdots=\xi_n=0\) setzen, die Gleichungen
\[\sum_{k=1}^{n}a_{ik}\xi_k=\delta c_i \tag{23}\]
für \(i=1,\cdots,m\).

Es seien nun \(\mathfrak p_1,\mathfrak p_2,\cdots,\mathfrak p_l\) die in \(\delta\) enthaltenen Primfaktoren, \(\mathfrak p_q\) einer von ihnen, \(\delta_q\) eine Unterdeterminante \(r^{\text{ten}}\) Grades aus \(A\), welche den Primfaktor \(\mathfrak p_q\) ebenso oft enthält wie \(\mathfrak d\); es sei ferner \(\mathfrak d_q=\mathfrak r_q\cdot\mathfrak d\) das durch \(\delta_q\) repräsentierte Hauptideal, also \(\mathfrak r_q\) durch \(\mathfrak p_q\) nicht teilbar; endlich sei \(\mu_q\) eine durch \(\mathfrak r_q\) teilbare, durch \(\mathfrak p_q\) nicht teilbare Zahl. Nehmen wir wieder, um die Darstellung zu vereinfachen, Gleichungen und Unbekannte so geordnet an, daß
\[ \left| \begin{array}{ccc} a_{11}&\cdots&a_{1r}\\ \vdots&&\vdots\\ a_{r1}&\cdots&a_{rr} \end{array} \right|=\delta_q \]
wird, so werden die Lösungen der Gleichungen
\[ \sum_{k=1}^{r}a_{ik}x_k=\mu_qc_i \qquad(i=1,\cdots,r) \]
ganzzahlig, und wenn wir die übrigen Unbekannten \(=0\) setzen, so erhalten wir Gleichungen von der Form
\[\sum_{k=1}^{n}a_{ik}\xi_{qk}=\mu_qc_i \qquad(i=1,\cdots,m). \tag{24}\]
Solche Gleichungen können wir für jeden der Primfaktoren \(\mathfrak p_1,\cdots,\mathfrak p_l\) herstellen. Die Zahlen \(\delta,\mu_1,\cdots,\mu_l\) sind dann teilerfremd, und wenn wir \(\alpha,\beta_1,\cdots,\beta_l\) so bestimmen, daß
\[\alpha\delta+\beta_1\mu_1+\cdots+\beta_l\mu_l=1 \tag{25}\]
wird, und
\[\alpha\xi_k+\beta_1\xi_{1k}+\cdots+\beta_l\xi_{lk}=\bar\xi_k \qquad(k=1,\cdots,n) \tag{26}\]
\NFolio{11}{342}setzen, so folgt aus (23), (24), (25), (26)
\[\sum_{k=1}^{n}a_{ik}\bar\xi_k=c_i \qquad(i=1,\cdots,m), \tag{27}\]
womit unser Satz bewiesen ist.

\section*{§ 4. Moduln.}

22. Fortan verstehen wir unter dem „Grade eines Rechtecks“ die Anzahl seiner Kolonnen. Dies soll auch insbesondere dann gelten, wenn das Rechteck nur aus einer Zeile besteht, deren Grad somit gleich der Zahl ihrer Elemente zu setzen ist. Zur Bezeichnung von Zeilen verwenden wir kleine griechische Buchstaben. Die Gleichung \(\sigma=0\) besagt, daß alle Elemente von \(\sigma\) gleich Null sind. Faktor einer Zeile \(\sigma\) heißt jedes Ideal, welches in allen Elementen von \(\sigma\) aufgeht; der größte gemeinsame Teiler dieser Elemente wird als der größte Faktor von \(\sigma\) bezeichnet. Unter \(a\cdot\sigma\) ist die Zeile zu verstehen, deren Elemente aus denen von \(\sigma\) durch Multiplikation mit der Zahl \(a\) hervorgehen; \(\sigma+\tau,\ \sigma-\tau\) (wo \(\sigma\) und \(\tau\) Zeilen gleichen Grades sind) bezeichnen die Zeilen, welche aus \(\sigma\) und \(\tau\) durch gliedweise Addition bzw. Subtraktion entstehen. --- Besteht zwischen den (ganzzahligen) Zeilen \(\sigma,\sigma_1,\sigma_2,\cdots,\sigma_n\)\Sic{11-1} eine Beziehung von der Form
\[ \sigma=a_1\sigma_1+\cdots+a_m\sigma_m, \]
mit ganzen Koeffizienten \(a\), so heißt \(\sigma\) „komponierbar aus \(\sigma_1,\cdots,\sigma_m\)“.

23. Moduln. --- Ein System \(\mathfrak S\) von (ganzzahligen) Zeilen \(n^{\text{ten}}\) Grades heißt ein „Modul vom Grade \(n\)“, wenn es folgende Eigenschaften hat:

1) Gehört \(\sigma\) zu \(\mathfrak S\), so auch jede Zeile \(a\sigma\), wo \(a\) eine beliebige ganze Zahl aus \(\mathfrak K\) bezeichnet,

2) Gehören \(\sigma\) und \(\tau\) zu \(\mathfrak S\), so auch \(\sigma+\tau\).

Zur Bezeichnung von Moduln verwenden wir große deutsche Buchstaben; ein unten beigefügter Index gibt den Grad des Moduls an. Die Zeile \(\sigma=0\) bildet für sich einen Modul, den „Modul 0“.

Zwei Zeilen \(\sigma,\tau\) heißen kongruent nach einem Modul \(\mathfrak A_n\), in Zeichen
\[ \sigma\equiv\tau\operatorname{mod.}\mathfrak A_n, \]
wenn \(\sigma-\tau\) dem Modul angehört. Der Modul \(\mathfrak A_n\) heißt teilbar durch den Modul \(\mathfrak B_n\) (\(\mathfrak B_n\) ein Teiler oder Divisor von \(\mathfrak A_n\), \(\mathfrak A_n\) ein Vielfaches von \(\mathfrak B_n\)), wenn alle Zeilen aus \(\mathfrak A_n\) auch in \(\mathfrak B_n\) enthalten sind. Eine Kongruenz, welche für einen Modul \(\mathfrak A_n\) besteht, besteht auch für jeden Divisor von \(\mathfrak A_n\).

\NFolio{11}{343}24. Rang, Determinantenteiler, Elementarteiler eines Moduls. --- Es liege ein Modul \(\mathfrak A_n\) vor. Wir betrachten alle Rechtecke \(A\), die sich aus Zeilen von \(\mathfrak A_n\) zusammensetzen. Gibt es unter ihnen solche vom Range \(r\), aber keine vom Range \(r+1\), so heißt \(r\) der Rang des Moduls (\(\operatorname{Rg.}\mathfrak A_n\)). --- Es sei \(k\) irgend eine natürliche Zahl. Die \(k^{\text{ten}}\) Determinantenteiler aller Rechtecke \(A\) haben einen größten gemeinsamen Teiler \(\mathfrak d_k\), den wir als den \(k^{\text{ten}}\) Determinantenteiler von \(\mathfrak A_n\) bezeichnen. Wir sehen sofort, daß \(\mathfrak d_k\) in \(\mathfrak d_{k+1}\) aufgeht, und daß im Falle \(\operatorname{Rg.}\mathfrak A_n=r\) die ersten \(r\) Determinantenteiler \(\ne0\), die übrigen \(=0\) sind. Im Anschluß hieran definieren wir auch den Begriff „Elementarteiler“ für Moduln wie oben (Nr. 9) für rechteckige Systeme.

25. Basis eines Moduls. --- Sind \(\sigma_1,\sigma_2,\cdots,\sigma_m\) Zeilen vom Grade \(n\), so stellt die Gesamtheit aller aus \(\sigma_1,\sigma_2,\cdots,\sigma_m\) komponierbaren Zeilen offenbar einen Modul vom Grade \(n\) dar. Es läßt sich aber auch leicht zeigen, daß die sämtlichen Zeilen irgend eines Moduls \(\mathfrak A_n\) aus einer endlichen Anzahl unter ihnen komponierbar sind. Es sei nämlich \(\operatorname{Rg.}\mathfrak A_n=r\), \(\mathfrak d_r\) der \(r^{\text{te}}\) Determinantenteiler. Dann können wir aus den Rechtecken \(A\), die sich aus Zeilen von \(\mathfrak A_n\) zusammensetzen ein \(r\)-zeiliges \(A_0\) herausgreifen, dessen \(r^{\text{ter}}\) Determinantenteiler \(\mathfrak d_{0r}\) von Null verschieden ist. Sind \(\mathfrak p_1,\cdots,\mathfrak p_l\) die verschiedenen Primfaktoren von \(\mathfrak d_{0r}\), so können wir, wie aus der Definition der Determinantenteiler bei Moduln hervorgeht, \(l\) aus je \(r\) Zeilen von \(\mathfrak A_n\) zusammengesetzte Rechtecke \(A_1,\cdots,A_l\) so bestimmen, daß der \(r^{\text{te}}\) Determinantenteiler \(\mathfrak d_{qr}\) von \(A_q\) \((q=1,\cdots,l)\) den Primfaktor \(\mathfrak p_q\) ebenso oft enthält, wie er in \(\mathfrak d_r\) enthalten ist. Dann wird
\[ (\mathfrak d_{0r},\mathfrak d_{1r},\cdots,\mathfrak d_{lr})=\mathfrak d_r, \]
und das aus den \((l+1)\cdot r\) Zeilen von \(A_0,A_1,\cdots,A_r\)\Sic{11-2} zusammengesetzte Rechteck hat \(\mathfrak d_r\) zum \(r^{\text{ten}}\) Determinantenteiler. Es sei nun
\[ A=(a_{ik}) \qquad(i=1,\cdots,m;\ k=1,\cdots,n) \]
irgend ein Rechteck, dessen Zeilen, die wir auch mit \(\sigma_1,\cdots,\sigma_m\) bezeichnen, dem Modul \(\mathfrak A_n\) angehören, und dessen \(r^{\text{ter}}\) Determinantenteiler \(\mathfrak d_r\) ist. Erweitern wir dasselbe durch Hinzufügung einer beliebigen Zeile \(\sigma\) aus \(\mathfrak A_n\), die aus den Elementen \(c_1,\cdots,c_n\) bestehen möge, zu einem Rechteck \(A'\), so kann weder der Rang \(r\) noch der \(r^{\text{te}}\) Determinantenteiler eine Änderung erfahren. Nach dem Satze in Nr. 21 sind also die Gleichungen
\[ \sum_{i=1}^{m}a_{ik}x_i=c_k \qquad(k=1,\cdots,n) \]
in ganzen Zahlen \(a_1,\cdots,a_m\) lösbar, und wir erhalten die Gleichung
\[ \sigma=a_1\sigma_1+\cdots+a_m\sigma_m, \]
\NFolio{11}{344}welche aussagt, daß jede Zeile des Moduls \(\mathfrak A_n\) aus \(\sigma_1,\cdots,\sigma_m\) komponierbar ist.

Wir nennen nun jedes System von \(m\) Zeilen \(\sigma_1,\cdots,\sigma_m\) eines Moduls \(\mathfrak A_n\), aus dem sich alle Zeilen komponieren lassen, ebenso auch das aus \(\sigma_1,\cdots,\sigma_m\) gebildete Reckteck\Sic{11-3} \(A\) eine „Basis des Moduls \(\mathfrak A_n\)“, in Zeichen
\[ \mathfrak A_n=\operatorname{Md.}(\sigma_1,\cdots,\sigma_m)=\operatorname{Md.}A. \]
Die Basis heißt irreduzibel, wenn es keine andere von weniger Zeilen gibt.

26. Es seien \(\mathfrak A_n=\operatorname{Md.}A\), \(\mathfrak B_n=\operatorname{Md.}B\) zwei Moduln vom Grade \(n\). Damit \(\mathfrak B_n\) durch \(\mathfrak A_n\) teilbar sei, ist offenbar notwendig und hinreichend, daß die Zeilen von \(B\) aus denen von \(A\) komponiert werden können oder, anders ausgedrückt, daß eine Gleichung von der Form
\[ B=PA \]
besteht, \(B\) also links teilbar durch \(A\) ist. Daraus folgt weiter, daß für das Bestehen der Gleichung
\[ \operatorname{Md.}B=\operatorname{Md.}A \]
die Linksäquivalenz von \(A\) und \(B\) die notwendige und hinreichende Bedingung ist.

Ist \(C\) ein aus \(k\) Zeilen von \(\mathfrak A_n\) gebildetes Rechteck, so hat man eine Gleichung \(C=PA\), der \(k^{\text{te}}\) Determinantenteiler von \(A\) geht also in dem \(k^{\text{ten}}\) von \(C\) auf. Hieraus und aus der Definition der Determinantenteiler für Moduln ergibt sich sofort, daß die Basis \(A\) dieselben Determinantenteiler, also auch dieselben Elementarteiler hat wie der Modul \(\mathfrak A_n\).

Da alle Basen eines Moduls \(\mathfrak A_n\) äquivalent sind, also dieselbe Zeilenklasse und dieselbe Kolonnenklasse haben (Nr. 14), so kann man diese Begriffe auch auf den Modul \(\mathfrak A_n\) übertragen. Von diesen beiden Klassen bevorzugen wir die letztere, die wir auch kurz als die „Klasse des Moduls“ bezeichnen: \(\operatorname{Kkl.}\mathfrak A_n=\operatorname{Kl.}\mathfrak A_n\). Die Moduln zerfallen hiernach in ebensoviele Klassen wie die Ideale des Körpers \(\mathfrak K\).

27. Es sei \(A=(a_{ik})\) ein Rechteck aus \(m\) Zeilen \(\sigma_1,\cdots,\sigma_m\) vom Grade \(n\), \(\operatorname{Rg.}A=r\), \(\operatorname{Md.}A=\mathfrak A\), \(a_1,\cdots,a_m\) ein System teilerfremder Zahlen, und es werde
\[a_1\sigma_1+\cdots+a_m\sigma_m=\sigma \tag{28}\]
gesetzt. Dann kann man ein quadratisches System \(P\) vom Grade \(m\) bilden, dessen Determinante \(1\) ist und dessen erste Zeile aus den Elementen \(a_1,\cdots,a_m\) besteht (Nr. 16). Das zu \(P\) reziproke System \(P^{-1}\) ist dann ebenfalls ganzzahlig; die Systeme \(B=PA\) und \(A=P^{-1}B\) sind daher links-äquivalent. Mithin stellt \(B=PA\) wie \(A\) eine \(m\)-zeilige Basis von \(\mathfrak A\) dar, und zwar ist \(\sigma\) die erste Zeile dieser Basis. Kann man die teilerfremden Zahlen \(a_1,\cdots,a_m\) so bestimmen, daß \(\sigma=0\) wird, so erhält man aus \(B\) eine \((m-1)\)-zeilige Basis von \(\mathfrak A\), indem man die Zeile \(\sigma=0\) \NFolio{11}{345}fortläßt. Die Basis \(\sigma_1,\cdots,\sigma_m\) ist also in diesem Falle reduzibel. Nun besagt aber der Satz aus Nr. 17, daß man im Falle \(r\leq m-2\) die Gleichungen
\[ \sum_{i=1}^{m}a_{ik}x_i=0 \qquad(k=1,\cdots,n) \]
oder, was dasselbe besagt, die Gleichung
\[ x_1\sigma_1+\cdots+x_m\sigma_m=0 \]
durch teilerfremde Zahlen befriedigen kann. Eine irreduzible Basis eines Moduls vom Range \(r\) kann also nicht mehr als \(r+1\) Zeilen enthalten. Da sie offenbar auch nicht aus weniger als \(r\) Zeilen bestehen kann, so bleibt nur die Frage offen, in welchen Fällen sie aus \(r\), in welchen aus \(r+1\) Zeilen besteht.

Um diese Frage zu entscheiden, betrachten wir zunächst einen (von \(0\) verschiedenen) Modul \(\mathfrak A\) vom Range \(r\) mit einer \(r\)-zeiligen Basis \(A\). Bilden wir wie in Nr. 11 aus den Determinanten \(r^{\text{ten}}\) Grades aus \(A\) das rechteckige System \(A'\), so besteht dieses aus einer einzigen Zeile, jede Kolonne aus einem einzigen Element. Der größte gemeinsame Teiler der Elemente einer Kolonne ist also ein Hauptideal, d. h. die Klasse (Kolonnenklasse) von \(\mathfrak A\) ist die Hauptklasse. Betrachten wir andererseits einen Modul \(\mathfrak A\) vom Range \(r\), von dem wir voraussetzen, daß er zur Hauptklasse gehört, und bezeichnen wir mit \(A=(a_{ik})\) eine aus den Zeilen \(\sigma_1,\cdots,\sigma_r,\sigma_{r+1}\) bestehende Basis von \(\mathfrak A\). Ist dann \(c_1,\cdots,c_{r+1}\) eine nicht aus lauter Nullen bestehende Kolonne des Rechtecks \(A'\) der Determinanten \(r^{\text{ten}}\) Grades von \(A\), so wird
\[c_1\sigma_1+\cdots+c_{r+1}\sigma_{r+1}=0 \tag{29}\]
und
\[(c_1,c_2,\cdots,c_{r+1}) \tag{30}\]
ein Hauptideal, welches durch eine ganze Zahl \(a\) repräsentiert werden kann. Die Zahlen \(c'_k=\frac{c_k}{a}\) \((k=1,\cdots,r+1)\) sind ganz und teilerfremd, und es wird
\[ c'_1\sigma_1+\cdots+c'_{r+1}\sigma_{r+1}=0. \]
Mithin ist die Basis \(\sigma_1,\cdots,\sigma_{r+1}\) reduzibel und der Modul \(\mathfrak A\) besitzt eine \(r\)-zeilige Basis.

Wir erhalten also den Satz:

\emph{Eine irreduzible Basis eines Moduls \(\mathfrak A\) vom Range \(r\) besteht aus \(r\) Zeilen, wenn \(\mathfrak A\) der Hauptklasse angehört, sonst aus \(r+1\) Zeilen.}

\section*{§ 5. Die Äquivalenzbedingungen.}

\NFolio{11}{346}28. In § 2 haben wir zwei für die Äquivalenz rechteckiger Systeme notwendige Bedingungen aufgestellt. Jetzt wird es sich darum handeln, zu zeigen, daß beide Bedingungen zusammen für die Äquivalenz auch hinreichend sind. Der Nachweis beruht darauf, daß sich für die Basis eines Moduls eine gewisse Normalform aufstellen läßt, die zwar nicht eindeutig fixiert, aber durch einfache Merkmale charakterisiert ist.

Um die Darstellung im folgenden zu erleichtern, stellen wir die für die Herleitung der Normalform wichtigsten Ergebnisse aus den vorangehenden Untersuchungen hier noch einmal, in zum Teil veränderter Form zusammen.

Es sei
\[ A=(a_{ik}) \qquad(i=1,\cdots,m;\ k=1,\cdots,n) \]
ein rechteckiges System von \(m\) Zeilen \(\sigma_1,\cdots,\sigma_m\) und \(n\) Kolonnen, es sei \(\operatorname{Md.}A=\mathfrak A\), \(\operatorname{Rg.}A=r\geq1\), \(\mathfrak d_r\) der \(r^{\text{te}}\) Determinantenteiler, \(\mathfrak e_r\) der \(r^{\text{te}}\) Elementarteiler von \(A\), und es bezeichne \(\sigma'\) jede Zeile von der Form
\[ \sigma'=c_1\sigma_1+\cdots+c_m\sigma_m, \]
wo die Koeffizienten \(c\) der Bedingung
\[(c_1,\cdots,c_m)=1 \tag{31}\]
unterworfen, sonst aber beliebig sind. Dann gelten die nachstehenden Sätze:

a) Der Modul \(\mathfrak A\) besitzt eine Basis, welche aus einer beliebig vorgeschriebenen Zeile von der Form \(\sigma'\) und noch \(m-1\) Zeilen besteht (Nr. 27).

b) Ist \(m\geq r+1\), \(\mathfrak m\) ein beliebiges von \(0\) verschiedenes Ideal, so gibt es Zeilen von der Form \(\sigma'\), die den Faktor \(\mathfrak m\) enthalten (Nr. 18).

c) Ist \(m=r\), so ist der größte Faktor \(\mathfrak t\) einer Zeile \(\sigma'\) ein Teiler von \(\mathfrak e_r\), und es gibt Zeilen \(\sigma'\), für welche \(\mathfrak t=\mathfrak e_r\) wird (Nr. 20).

d) Eine Zeile \(\sigma\) vom Grade \(n\) gehört dann und nur dann dem Modul \(\mathfrak A\) an, wenn das Rechteck, welches aus \(A\) durch Hinzunahme der Zeile \(\sigma\) entsteht, den Rang \(r\) und den \(r^{\text{ten}}\) Determinantenteiler \(\mathfrak d_r\) hat (Nr. 21).

e) Ein aus Zeilen des Moduls \(\mathfrak A\) zusammengesetztes Rechteck \(B\) stellt dann und nur dann eine Basis von \(\mathfrak A\) dar, wenn (\(\operatorname{Rg.}B=r\) und) der \(r^{\text{te}}\) Determinantenteiler von \(B\) gleich \(\mathfrak d_r\) ist (Nr. 25).

29. Moduln der Hauptklasse. --- Es sei \(\mathfrak A=\mathfrak M^{(r)}\) ein Modul vom Range \(r\geq1\), welcher der Hauptklasse angehört, also eine Basis \(A=(a_{ik})\) von \(r\) Zeilen
\[\sigma_1,\sigma_2,\cdots,\sigma_r \tag{32}\]
\NFolio{11}{347}besitzt (Nr. 27), und es bezeichne \(\mathfrak e_r\) den \(r^{\text{ten}}\) Elementarteiler von \(\mathfrak M^{(r)}\). Aus den Sätzen a) und c) der vorigen Nummer folgt, daß wir die Basis so annehmen können, daß der größte Faktor von \(\sigma_r\) gleich \(\mathfrak e_r\) wird. Wir machen nun diese Voraussetzung und setzen
\[ \operatorname{Md.}(\sigma_1,\cdots,\sigma_{r-1})=\mathfrak M^{(r-1)}. \]
Es ist klar, daß man aus der Basis (32) des Moduls \(\mathfrak A=\mathfrak M^{(r)}\) wieder eine Basis dieses Moduls erhält, wenn man \(\sigma_1,\cdots,\sigma_{r-1}\) durch irgend eine Basis des Moduls \(\mathfrak M^{(r-1)}\) ersetzt. Bezeichnet nun \(\mathfrak e_{r-1}\) den \((r-1)^{\text{ten}}\) Elementarteiler von \(\mathfrak M^{(r-1)}\), so schließen wir wie vorher, daß \(\mathfrak M^{(r-1)}\) eine Basis von \(r-1\) Zeilen besitzt, deren letzte \(\mathfrak e_{r-1}\) als größten Faktor enthält. Die Basis (32) kann daher so angenommen werden, daß \(\mathfrak e_r\) und \(\mathfrak e_{r-1}\) den größten Faktor von \(\sigma_r\) bzw. \(\sigma_{r-1}\) darstellen. Indem wir diese Schlußweise fortsetzen, gelangen wir zu folgendem Resultat:

Der Modul \(\mathfrak A=\mathfrak M^{(r)}\) besitzt eine Basis
\[ \sigma_1,\sigma_2,\cdots,\sigma_r \]
von der Beschaffenheit, daß der größte Faktor \(\mathfrak e_k\) von \(\sigma_k\) \((k=1,\cdots,r)\) gleich dem \(k^{\text{ten}}\) Elementarteiler des Moduls
\[ \mathfrak M^{(k)}=\operatorname{Md.}(\sigma_1,\cdots,\sigma_k) \]
ist.

Eine solche Basis setzen wir nun voraus. Sind dann \(c_1,\cdots,c_k\) \((k=1,\cdots,r)\) teilerfremde Zahlen, so ist (Nr. 28, c)) der größte Faktor von
\[\sigma'=c_1\sigma_1+\cdots+c_k\sigma_k \tag{33}\]
ein Teiler von \(\mathfrak e_k\). Ist nun aber \(k>1\), und wird \(c_{k-1}=1\) gesetzt, während die übrigen Koeffizienten in (33) gleich \(0\) angenommen werden, so ist \(\sigma'=\sigma_{k-1}\), hat also \(\mathfrak e_{k-1}\) als größten Faktor. Somit ergibt sich:
\[ \mathfrak e_{k-1}\text{ geht in }\mathfrak e_k\text{ auf} \qquad(k=2,\cdots,r). \]

Wir bezeichnen nun mit \(A_k\) das aus den Zeilen \(\sigma_1,\cdots,\sigma_k\) gebildete Rechteck, mit \(\mathfrak d_k\) seinen \(k^{\text{ten}}\) und, falls \(k>1\), mit \(\mathfrak d'_{k-1}\) seinen \((k-1)^{\text{ten}}\) Determinantenteiler. Dann wird
\[\mathfrak d_1=\mathfrak e_1, \qquad \mathfrak d_k=\mathfrak d''_{k-1}\cdot\mathfrak e_k.\Sic{11-4} \tag{34}\]
Da in dem Rechteck \(A_k\) \((k>1)\) die letzte Zeile den Faktor \(\mathfrak e_k\), die aus den \(k-1\) ersten Zeilen gebildeten Determinanten \((k-1)^{\text{ten}}\) Grades den Faktor \(\mathfrak d_{k-1}\) enthalten, so folgt, daß \(\mathfrak d_k\) durch \(\mathfrak d_{k-1}\cdot\mathfrak e_k\) mithin (wegen (34)) \(\mathfrak d'_{k-1}\) durch \(\mathfrak d_{k-1}\) teilbar ist. Andererseits stellt \(\mathfrak d_{k-1}\) den größten gemeinsamen Teiler der Determinanten \((k-1)^{\text{ten}}\) Grades aus \(A_{k-1}\) dar, während \(\mathfrak d'_{k-1}\) dieselbe Bedeutung für das \(A_{k-1}\) umfassende Rechteck \(A_k\) hat. Es muß also \(\mathfrak d_{k-1}\) durch \(\mathfrak d'_{k-1}\) teilbar sein. Mithin wird
\[ \mathfrak d'_{k-1}=\mathfrak d_{k-1}, \qquad \mathfrak d_k=\mathfrak d_{k-1}\cdot\mathfrak e_k, \]
\NFolio{11}{348}also
\[\mathfrak d_k=\mathfrak e_1\cdot\mathfrak e_2\cdots\mathfrak e_k \qquad(k=1,\cdots,r). \tag{35}\]
Aus dem Umstande, daß \(\mathfrak e_{k-1}\) in \(\mathfrak e_k\) aufgeht, folgt, daß irgend ein Produkt von \(k\) Faktoren aus der Reihe
\[ \mathfrak e_1,\mathfrak e_2,\cdots,\mathfrak e_r \]
durch \(\mathfrak d_k\) teilbar ist und daß daher auch jede Determinante \(k^{\text{ten}}\) Grades aus \(A=A_r\) den Faktor \(\mathfrak d_k\) enthält. Da andererseits \(\mathfrak d_k\) schon für die Determinanten \(k^{\text{ten}}\) Grades aus \(A_k\) den größten gemeinsamen Teiler darstellt, so ist \(\mathfrak d_k\) der \(k^{\text{te}}\) Determinantenteiler, \(\mathfrak e_k\) der \(k^{\text{te}}\) Elementarteiler des Rechtecks \(A\) oder auch des Moduls \(\mathfrak A\). Die Ergebnisse dieses Abschnittes können wir nun in dem Satze zusammenfassen:

\emph{Ein Modul \(\mathfrak A\) der Hauptklasse vom Range \(r\) besitzt eine Basis \(\sigma_1,\cdots,\sigma_r\) von der Beschaffenheit, daß die größten Faktoren dieser Zeilen gleich den Elementarteilern \(\mathfrak e_1,\cdots,\mathfrak e_r\) des Moduls sind. Von diesen geht jeder in dem folgenden auf.}

30. Normale Basis eines beliebigen Moduls. --- Es sei jetzt \(\mathfrak A\) ein beliebiger Modul vom Range \(r\) (\(\geq1\)); seine Determinanten- und Elementarteiler seien \(\mathfrak d_k\) und \(\mathfrak e_k\) \((k=1,2,\cdots)\). \(\mathfrak A\) besitzt eine Basis von \(r+1\) Zeilen \(\sigma_1,\cdots,\sigma_r,\sigma_{r+1}\), und aus Nr. 28, a) und b) folgt, daß wir dieselbe so annehmen können, daß die Elemente von \(\sigma_{r+1}\) durch ein vorgeschriebenes Ideal \(\mathfrak m\) (\(\ne0\)) teilbar sind. Wir nehmen an, daß \(\sigma_{r+1}\) den Faktor \(2\mathfrak d_r^2\) enthält. Bezeichnen wir nun mit \(A_k\) \((k=1,\cdots,r+1)\) das aus den Zeilen \(\sigma_1,\cdots,\sigma_k\) gebildete Rechteck, mit \(\mathfrak d'_k\) den \(k^{\text{ten}}\) Determinantenteiler von \(A_r\), so ist \(\mathfrak d'_k\) durch \(\mathfrak d_k\) teilbar und \(\mathfrak d_k\) der größte gemeinsame Teiler von \(\mathfrak d'_k\) und denjenigen Determinanten \(k^{\text{ten}}\) Grades aus \(A_{r+1}\), in welchen Elemente von \(\sigma_{r+1}\) auftreten. Da aber diese alle durch \(2\mathfrak d_r^2\) teilbar sind, also jeden Primfaktor von \(2\mathfrak d_r\) oder \(2\mathfrak d_k\) in einer höheren Potenz enthalten als \(\mathfrak d_k\) (\(k\leq r\) vorausgesetzt), so muß \(\mathfrak d_k\) jeden dieser Primfaktoren genau so oft enthalten wie \(\mathfrak d'_k\). Es wird daher
\[ \mathfrak d'_k=\mathfrak d_k\cdot\mathfrak q_k, \]
wo \(\mathfrak q_k\) relativ prim zu \(2\mathfrak d_r\) ist. Ist \(k<r\), so treten bei der Bildung jeder Determinante \((k+1)^{\text{ten}}\) Grades aus \(A_{r+1}\) wenigstens \(k\) Zeilen aus \(A_r\) auf. Alle diese Determinanten enthalten daher den Faktor \(\mathfrak d'_k=\mathfrak d_k\cdot\mathfrak q_k\), welcher demnach auch in \(\mathfrak d_{k+1}\) aufgehen muß. Da aber \(\mathfrak q_k\) zu \(\mathfrak d_{k+1}\) relativ prim ist, so folgt \(\mathfrak q_k=1\). Das Rechteck \(A_r\) hat also die Determinantenteiler
\[ \mathfrak d_1,\cdots,\mathfrak d_{r-1},\mathfrak d_r\cdot\mathfrak q_r, \]
die Elementarteiler
\[\mathfrak e_1,\cdots,\mathfrak e_{r-1},\mathfrak e_r\cdot\mathfrak q_r. \tag{36}\]
Nun ist \(\operatorname{Md.}A_r\) ein Modul vom Range \(r\) mit einer \(r\)-zeiligen Basis, also ein Modul der Hauptklasse. Nach den Ergebnissen der vorigen Nummer \NFolio{11}{349}geht also von den Idealen (36) jedes im folgenden auf; und da \(\mathfrak q_r\) zu \(\mathfrak e_{r-1}\) relativ prim ist, so geht \(\mathfrak e_{r-1}\) auch in \(\mathfrak e_r\) auf. Nun sind \(\mathfrak e_1,\cdots,\mathfrak e_r\) die Elementarteiler des beliebig angenommenen Moduls \(\mathfrak A\) und jedes Rechteck die Basis eines Moduls, welcher dieselben Elementarteiler wie das Reckteck\Sic{11-5} besitzt. Mithin gilt ganz allgemein der Satz:

\emph{Die Elementarteiler}
\[ \mathfrak e_1,\mathfrak e_2,\cdots \]
\emph{eines Rechtecks oder Moduls bilden ein System von Idealen, deren jedes im folgenden aufgeht.}

31. (Fortsetzung.) Wir nehmen jetzt mit der Basis \(\sigma_1,\cdots,\sigma_r,\sigma_{r+1}\) des in der vorigen Nummer behandelten Moduls eine Umformung vor, indem wir zunächst \(\sigma_1,\cdots,\sigma_r\) durch eine andere \(r\)-zeilige Basis des Moduls \(\operatorname{Md.}(\sigma_1,\cdots,\sigma_r)\) ersetzen. Da dieser Modul der Hauptklasse angehört und die Elementarteiler \(\mathfrak e_1,\cdots,\mathfrak e_{r-1},\mathfrak e_r\cdot\mathfrak q\) besitzt (wo \(\mathfrak q\) für \(\mathfrak q_r\) gesetzt ist), so können wir die \(r\) Zeilen der neuen Basis nach Nr. 29 so wählen, daß ihre größten Faktoren eben diese Elementarteiler werden. Wir bezeichnen dann diese Zeilen wieder mit \(\sigma_1,\cdots,\sigma_r\), mit \(A_r\) das aus ihnen gebildete Rechteck, mit \(A_{r+1}\) dasjenige Rechteck, welches aus \(A_r\) durch Hinzufügung von \(\sigma_{r+1}\) als letzter Zeile hervorgeht, sodaß \(\mathfrak A=\operatorname{Md.}A_{r+1}\) wird. Ist \(\mathfrak q'\) ein Ideal aus derselben Klasse wie \(\mathfrak q\) und relativ prim zu \(\mathfrak q\), so gibt es eine zu \(\sigma_r\) proportionale Zeile \(\sigma'_r\) mit dem größten Faktor \(\mathfrak e_r\cdot\mathfrak q'\). Erweitern wir \(A_{r+1}\) durch Hinzufügung der Zeile \(\sigma'_r\) zu einem Rechteck \(A_{r+2}\), so folgt aus der Proportionalität von \(\sigma_r\) und \(\sigma'_r\), daß
\[ \operatorname{Rg.}A_{r+2}=\operatorname{Rg.}A_{r+1}=r \]
ist. Da ferner die \(r+2\) Zeilen von \(A_{r+2}\) die Faktoren
\[ \mathfrak e_1,\cdots,\mathfrak e_{r-1}, \mathfrak e_r\cdot\mathfrak q,\mathfrak d_r^2, \mathfrak e_r\mathfrak q' \]
besitzen und das Produkt von irgend \(r\) dieser Faktoren durch \(\mathfrak e_1\cdot\mathfrak e_2\cdots\mathfrak e_r=\mathfrak d_r\) teilbar ist, so hat \(A_{r+2}\) wie \(A_{r+1}\) den \(r^{\text{ten}}\) Determinantenteiler \(\mathfrak d_r\). Daraus folgt (Nr. 28, d)), daß die Zeile \(\sigma'_r\) dem Modul \(\mathfrak A\) angehört. Wir betrachten jetzt das aus den \(r+1\) Zeilen
\[ \sigma_1,\sigma_2,\cdots,\sigma_r,\sigma'_r \]
gebildete Rechteck \(A'_{r+1}\). Unter seinen Determinanten sind zu unterscheiden: 1) diejenigen, in denen sowohl \(\sigma_r\) als \(\sigma'_r\) auftritt --- sie verschwinden sämtlich ---, 2) die aus den Zeilen \(\sigma_1,\cdots,\sigma_r\) gebildeten mit dem größten gemeinsamen Teiler \(\mathfrak d_r\cdot\mathfrak q\), 3) die aus den Zeilen \(\sigma_1,\cdots,\sigma_{r-1},\sigma'_r\) gebildeten, deren größter gemeinsamer Teiler offenbar \(\mathfrak d_r\cdot\mathfrak q'\) ist. Hieraus ergibt sich, daß das Rechteck \(A'_{r+1}\) den Rang \(r\) hat, und daß sein \(r^{\text{ter}}\) Determinantenteiler gleich
\[ (\mathfrak d_r\cdot\mathfrak q,\mathfrak d_r\cdot\mathfrak q') =\mathfrak d_r(\mathfrak q,\mathfrak q')=\mathfrak d_r \]
\NFolio{11}{350}wird. Daraus folgt aber (Nr. 28, e)), daß die Zeilen
\[ \sigma_1,\sigma_2,\cdots,\sigma_r,\sigma'_r \]
eine Basis von \(\mathfrak A\) bilden, und wir erhalten den Satz:

\emph{Jeder Modul \(\mathfrak A\) vom Range \(r\) mit den Elementarteilern \(\mathfrak e_1,\cdots,\mathfrak e_r\) besitzt eine Basis von \(r+1\) Zeilen}
\[ \sigma_1,\sigma_2,\cdots,\sigma_r,\sigma'_r \]
\emph{mit folgenden Eigenschaften:}

1) \emph{Die Zeilen \(\sigma_1,\cdots,\sigma_{r-1}\) haben als größte Faktoren die Elementarteiler \(\mathfrak e_1,\cdots,\mathfrak e_{r-1}\);}

2) \emph{Die Zeilen \(\sigma_r\) und \(\sigma'_r\) sind proportional, und der größte gemeinsame Teiler ihrer \(2n\) Elemente ist \(\mathfrak e_r\).}

Eine solche Basis bezeichnen wir im folgenden als eine „normale“.

32. Es sei wieder \(\mathfrak A\) ein Modul vom Range \(r\geq1\), \(A\) eine Basis von \(\mathfrak A\), bestehend aus den Zeilen \(\sigma_1,\cdots,\sigma_r,\sigma_{r+1}\). Dann kann man \(r+1\) Zahlen \(c_1,\cdots,c_{r+1}\) angeben, die nicht alle \(=0\) sind, und für welche
\[c_1\sigma_1+\cdots+c_{r+1}\sigma_{r+1}=0 \tag{37}\]
wird. Die Zahlen \(c\) sind ihren Verhältnissen nach bestimmt. Bildet man das Rechteck der Determinanten \(r^{\text{ten}}\) Grades aus \(A\), so sind die nicht verschwindenden Kolonnen dem System \(c_1,\cdots,c_{r+1}\) proportional, die Klasse \(\varkappa\) des größten gemeinsamen Teilers
\[ \mathfrak t=(c_1,\cdots,c_{r+1}) \]
dieser Zahlen ist also zugleich die (Kolonnen-) Klasse von \(\mathfrak A\). Ist die Basis \(A\) eine normale, so sind die beiden letzten Zeilen, die wir wieder mit \(\sigma_r,\sigma'_r\) bezeichnen, proportional, und die Relation (37) nimmt die einfache Gestalt
\[c_r\sigma_r+c'_r\sigma'_r=0 \tag{38}\]
an, sodaß
\[\operatorname{Kl.}\mathfrak A=\operatorname{Kl.}(c_r,c'_r) \tag{39}\]
wird. Ist \(\mathfrak e_r\) der \(r^{\text{te}}\) Determinantenteiler\Sic{11-7} von \(\mathfrak A\), also der größte gemeinsame Teiler der \(2n\) Elemente von \(\sigma_r\) und \(\sigma'_r\), und sind \(\tau,\tau'\) zwei zu \(\sigma_r\) proportionale Zeilen, für welche ebenfalls der größte gemeinsame Teiler der \(2n\) Elemente \(=\mathfrak e_r\) wird, so wird
\[\operatorname{Md.}(\sigma_r,\sigma'_r)=\operatorname{Md.}(\tau,\tau'). \tag{40}\]
Dies folgt aus Nr. 28, d), wenn man bedenkt, daß beide Moduln vom Range \(1\) sind, \(\mathfrak e_1\)\Sic{11-6} zum ersten Determinantenteiler haben, und daß auch das aus \(\sigma_r,\sigma'_r,\tau,\tau'\) gebildete Rechteck den Rang \(1\) und \(\mathfrak e_r\) zum ersten Determinantenteiler hat. Aus (40) folgt, daß man eine Normalbasis von \(\mathfrak A\) erhält, indem man \(\sigma_r,\sigma'_r\) durch \(\tau,\tau'\) ersetzt.

\NFolio{11}{351}Sind \(\mathfrak e_r\cdot\mathfrak q\) und \(\mathfrak e_r\cdot\mathfrak q'\) die größten Faktoren von \(\sigma_r\) und \(\sigma'_r\), so ist
\[(\mathfrak q,\mathfrak q')=1, \tag{41}\]
und die Ideale \(\mathfrak q,\mathfrak q'\) gehören derselben Klasse \(\lambda\) an. Sind \(\mathfrak c_r\) und \(\mathfrak c'_r\) die durch \(c_r\) und \(c'_r\) repräsentierten Hauptideale, so sind \(\mathfrak e_r\cdot\mathfrak q\cdot\mathfrak c_r\) und \(\mathfrak e_r\cdot\mathfrak q'\cdot\mathfrak c'_r\) die größten Faktoren in \(c_r\sigma_r\) und \(c'_r\sigma'_r\), und aus (38) folgt:
\[ \mathfrak e_r\cdot\mathfrak q\cdot\mathfrak c_r =\mathfrak e_r\cdot\mathfrak q'\cdot\mathfrak c'_r, \qquad \mathfrak q\cdot\mathfrak c_r=\mathfrak q'\cdot\mathfrak c'_r. \]
Hieraus und aus (41) ergibt sich weiter
\[ \mathfrak c_r =\mathfrak c_r\cdot(\mathfrak q,\mathfrak q') =(\mathfrak q\mathfrak c_r,\mathfrak q'\mathfrak c_r) =(\mathfrak q'\mathfrak c'_r,\mathfrak q'\mathfrak c_r) =\mathfrak q'(\mathfrak c_r,\mathfrak c'_r), \]
\[ \operatorname{Kl.}\mathfrak c_r =\operatorname{Kl.}(\mathfrak c_r,\mathfrak c'_r)\cdot \operatorname{Kl.}\mathfrak q' =\varkappa\cdot\lambda \]
und, da \(\mathfrak c_r\) Hauptideal ist,
\[ \operatorname{Kl.}\mathfrak q=\lambda=\frac{1}{\varkappa}, \]
oder
\[\operatorname{Kl.}\mathfrak A=\operatorname{Kl.}\frac{1}{\mathfrak q}. \tag{42}\]

Es seien nun \(c\) und \(c'\) irgend zwei Zahlen, deren größter gemeinsamer Teiler \(\mathfrak u\) der Klasse \(\varkappa\) angehört (und die wir, auch wenn \(\varkappa\) die Hauptklasse ist, als von \(0\) verschieden annehmen wollen), \(\mathfrak c,\mathfrak c'\) die durch \(c,c'\) repräsentierten Hauptideale. Setzt man dann
\[ \mathfrak t=\frac{\mathfrak c'}{\mathfrak u}, \qquad \mathfrak t'=\frac{\mathfrak c}{\mathfrak u}, \]
so sind \(\mathfrak t,\mathfrak t'\) ganze Ideale aus der Klasse \(\frac{1}{\varkappa}\), zu welcher auch \(\mathfrak q,\mathfrak q'\) gehören, und es ist \((\mathfrak t,\mathfrak t')=1\). Man kann daher zwei zu \(\sigma_r\) proportionale Systeme \(\tau,\tau'\) mit den größten Faktoren \(\mathfrak e_r\cdot\mathfrak t,\mathfrak e_r\cdot\mathfrak t'\) bestimmen. Die Systeme \(c\tau\) und \(c'\tau'\) haben dann beide den größten Faktor \(\mathfrak e_r\cdot\frac{\mathfrak c\mathfrak c'}{\mathfrak u}\), sind also nur um eine Einheit als Faktor verschieden. Da aber die Systeme \(\tau,\tau'\) überhaupt nur bis auf einen Einheitsfaktor bestimmt sind, so kann man so verfügen, daß \(c\tau=-c'\tau'\), also
\[ c\tau+c'\tau'=0 \]
wird. \(\sigma_1,\cdots,\sigma_{r-1},\tau,\tau'\) stellen dabei eine normale Basis von \(\mathfrak A\) dar. Wir erhalten so den Satz:

\emph{Ist \(\mathfrak A\) ein Modul vom Range \(r\), ist \(\operatorname{Kl.}\mathfrak A=\varkappa\), und sind \(c,c'\) irgend zwei Zahlen, deren größter gemeinsamer Teiler der Klasse \(\varkappa\) angehört, so läßt sich eine normale Basis}
\[ \sigma_1,\cdots,\sigma_r,\sigma'_r \]
\emph{von \(\mathfrak A\) so bestimmen, daß}
\[ c\sigma_r+c'\sigma'_r=0 \]
\emph{wird.}

33. Der Äquivalenzsatz. --- Die letzten Resultate führen uns nun unmittelbar zum Beweise des Satzes:

\NFolio{11}{352}\emph{Für die Äquivalenz zweier rechteckiger Systeme \(A\) und \(B\) ist notwendig und hinreichend, daß sie in ihren Elementarteilern, in ihrer Zeilen- und ihrer Kolonnenklasse übereinstimmen.}\footnote{Die Rechtecke vom Range \(0\) gehören zu keiner Zeilen- oder Kolonnenklasse. Man sieht sofort, daß alle diese Rechtecke, deren sämtliche Elemente, Elementarteiler, Determinantenteiler verschwinden, untereinander äquivalent sind. Sie können daher im folgenden außer Acht gelassen werden.}

\emph{Beweis.} Daß die angegebenen Bedingungen notwendig sind, wurde schon in Nr. 10 und Nr. 14 nachgewiesen. Im übrigen sehen wir, daß die Bedingungen nicht unabhängig sind; es folgt aus Nr. 12, daß Rechtecke, welche in den Elementarteilern und der Kolonnenklasse (bzw. Zeilenklasse) übereinstimmen, auch dieselbe Zeilenklasse (bzw. Kolonnenklasse) haben müssen.

Es seien jetzt \(A\) und \(B\) zwei Rechtecke (gleichen oder verschiedenen Grades) vom Range \(r\geq1\) mit den Elementarteilern \(\mathfrak e_1,\mathfrak e_2,\cdots\) und den Determinantenteilern \(\mathfrak d_1,\mathfrak d_2,\cdots\), ihre Kolonnenklasse sei \(\varkappa\). Dann ist die Äquivalenz von \(A\) und \(B\) nachzuweisen. Zu diesem Zweck bestimmen wir zwei von \(0\) verschiedene Zahlen \(c,c'\), deren größter gemeinsamer Teiler der Klasse \(\varkappa\) angehört (Nr. 7), ferner eine normale Basis
\[ \sigma_1,\cdots,\sigma_r,\sigma'_r \]
von \(\mathfrak A=\operatorname{Md.}A\) und eine normale Basis
\[ \tau_1,\cdots,\tau_r,\tau'_r \]
von \(\mathfrak B=\operatorname{Md.}B\) so, daß
\[c\sigma_r+c'\sigma'_r=0, \qquad c\tau_r+c'\tau'_r=0\Sic{11-9} \tag{42}\]
wird (Nr. 32). Es seien
\[ \begin{aligned} A'&=(a_{ik}) &&(i=1,\cdots,r+1;\ k=1,\cdots,n),\\ B'&=(b_{ik}) &&(i=1,\cdots,r+1;\ k=1,\cdots,n') \end{aligned} \]
die aus den Zeilen \(\sigma\) bzw. \(\tau\) zusammengesetzten Rechtecke. Dann sind \(A'\) und \(A\) links-äquivalent, ebenso \(B'\) und \(B\), und wir haben nur noch die Äquivalenz von \(A'\) und \(B'\) zu erweisen. Wenn wir das Rechteck \(A'\) durch Hinzunahme einer Kolonne \(b_{1q},\cdots,b_{r+1,q}\) von \(B\)\Sic{11-8} zu einem Rechteck \(A'_q\) erweitern, so folgt aus (42), daß auch in \(A'_q\) die beiden letzten Zeilen proportional sind. Es ist also \(\operatorname{Rg.}A'_q=r\). Ferner enthalten die Zeilen von \(A'_q\) die Faktoren
\[ \mathfrak e_1,\mathfrak e_2,\cdots,\mathfrak e_r,\mathfrak e_r, \]
und es werden alle Determinanten \(r^{\text{ten}}\) Grades aus \(A'_q\) durch \(\mathfrak d_r=\mathfrak e_1\cdot\mathfrak e_2\cdots\mathfrak e_r\) teilbar. Daher erfährt auch der \(r^{\text{te}}\) Determinantenteiler \(\mathfrak d_r\) beim Übergange von \(A'\) zu \(A'_q\) keine Veränderung. Daraus folgt (Nr. 21), daß die Gleichungen \NFolio{11}{353}\[ \sum_{k=1}^{n}a_{ik}x_k=b_{iq} \qquad(i=1,\cdots,r+1) \]
in ganzen Zahlen \(p_{1q},\cdots,p_{nq}\) lösbar sind. Dies gilt für alle \(n'\) Kolonnen von \(B'\) und liefert \((r+1)n'\) Gleichungen
\[\sum_{k=1}^{n}a_{ik}p_{kq}=b_{iq} \qquad(i=1,\cdots,r+1;\ q=1,\cdots,n'). \tag{43}\]
Setzen wir
\[ P=(p_{ik}) \qquad(i=1,\cdots,n;\ k=1,\cdots,n'), \]
so werden die Gleichungen (43) in eine Gleichung
\[ A'P=B' \]
zusammengefaßt. Ebenso läßt sich das Bestehen einer Gleichung
\[ B'Q=A' \]
nachweisen. Die Rechtecke \(A'\) und \(B'\) sind also rechts-äquivalent, und damit ist unser Satz bewiesen.

34. Die Elementarteiler
\[ \mathfrak e_1,\mathfrak e_2,\cdots \]
eines Rechtecks oder Moduls bilden, wie gezeigt wurde, eine Folge von Idealen, deren jedes im folgenden aufgeht, und von denen nur eine endliche Anzahl von \(0\) verschieden ist. Umgekehrt stellt jede Folge von Idealen mit den angegebenen Eigenschaften das Elementarteilersystem von Moduln (oder Rechtecken) und zwar von Moduln jeder Klasse dar und soll deshalb kurz „Elementarteilersystem“ genannt werden.

Es seien nämlich
\[ \mathfrak e_1,\mathfrak e_2,\cdots,\mathfrak e_r \]
\(r\) von \(0\) verschiedene Ideale, ein jedes Teiler des folgenden, \(\varkappa\) eine beliebige Idealklasse, \(\mathfrak q,\mathfrak q'\) zwei Ideale aus der zu \(\varkappa\) reziproken Klasse, \((\mathfrak q,\mathfrak q')=1\), und es werde \(\mathfrak e_1\cdot\mathfrak e_2\cdots\mathfrak e_k=\mathfrak d_k\) gesetzt \((k=1,\cdots,r)\). Ist dann \(n\) eine natürliche Zahl \(>r\), so können wir (Nr. 16) ein Rechteck \(n^{\text{ten}}\) Grades \(A_r\) von \(r\) Zeilen \(\sigma_1,\cdots,\sigma_r\) so herstellen, daß diese Zeilen die Faktoren
\[\mathfrak e_1,\cdots,\mathfrak e_{r-1},\mathfrak e_r\cdot\mathfrak q \tag{44}\]
enthalten und das aus den ersten \(k\) Zeilen gebildete Rechteck \(A_k\), \(k<r\), den \(k^{\text{ten}}\) Determinantenteiler \(\mathfrak d_k\) hat, falls\Sic{11-10} der \(r^{\text{te}}\) Determinantenteiler von \(A_r\) aber gleich \(\mathfrak d_r\cdot\mathfrak q\) wird. Dann sieht man sofort, daß die unter (44) angegebenen Ideale die Elementarteiler von \(A_r\) und zugleich die größten Faktoren der einzelnen Zeilen von \(A_r\) werden. Da \(\mathfrak q,\mathfrak q'\) Ideale aus derselben Klasse sind, so läßt sich eine zu \(\sigma_r\) proportionale Zeile \(\sigma'_r\) mit dem \NFolio{11}{354}größten Faktor \(\mathfrak e_r\cdot\mathfrak q'\) bestimmen. Das Rechteck \(A_{r+1}\), welches aus den Zeilen \(\sigma_1,\cdots,\sigma_r,\sigma'_r\) besteht, hat dann die Elementarteiler
\[ \mathfrak e_1,\cdots,\mathfrak e_r, \]
und dasselbe gilt für den Modul \(\mathfrak A=\operatorname{Md.}A_{r+1}\). Aus dem Umstande, daß \(\mathfrak q,\mathfrak q'\) der Klasse \(\frac{1}{\varkappa}\) angehören, folgt nach den Ergebnissen von Nr. 32
\[ \operatorname{Kl.}\mathfrak A=\varkappa. \]

Will man einen Modul \(r^{\text{ten}}\) Grades und Ranges mit den Elementarteilern \(\mathfrak e_1,\cdots,\mathfrak e_r\) haben, so darf man die Klasse natürlich nicht vorschreiben; denn da die Zeilenklasse eines solchen Moduls offenbar die Hauptklasse ist, so muß seine (Kolonnen-) Klasse \(=\operatorname{Kl.}\mathfrak d_r\) werden. Moduln dieser Klasse lassen sich aber auch konstruieren. Wenn man nämlich (nach Nr. 16) ein Rechteck \(A'\) aus \(r\) Zeilen vom Grade \(r+1\) so bildet, daß diese Zeilen die Faktoren \(\mathfrak e_1,\cdots,\mathfrak e_r\) haben, und daß \(\mathfrak d_r\) der \(r^{\text{te}}\) Determinantenteiler wird, so hat \(A'\) die Elementarteiler \(\mathfrak e_1,\cdots,\mathfrak e_r\), und dasselbe gilt für das Rechteck \(A\), welches aus \(A'\) durch Vertauschung von Zeilen und Kolonnen hervorgeht, sowie für den Modul \(r^{\text{ten}}\) Grades \(\mathfrak A=\operatorname{Md.}A\).

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{12}{1912}{\texorpdfstring{Rechteckige Systeme und Moduln in algebraischen Zahlkörpern. II}{Rechteckige Systeme und Moduln in algebraischen Zahlkörpern. II}}
\PaperTitle{Rechteckige Systeme und Moduln in algebraischen Zahlkörpern. II\footnote{Fortsetzung der Arbeit gleichen Titels in Math. Ann. 71, S. 328--354.}}\SourceLine{Mathematische Annalen 72 (1912), 297--345}
\begin{center} Von Ernst Steinitz in Breslau. \end{center}

\section*{§ 6. Grundmoduln.}

\NFolio{12}{297}35. Kleinstes gemeinsames Vielfaches und größter gemeinsamer Teiler. --- Es bezeichne \(S\) ein System von endlich- oder unendlichvielen Moduln desselben Grades \(n\). Diejenigen Zeilen, welche in jedem dieser Moduln vorkommen --- und es gibt wenigstens eine solche Zeile, die Zeile 0 --- bilden dann einen Modul \(\mathfrak B\), wie aus der Definition der Moduln (Nr. 23) unmittelbar hervorgeht. \(\mathfrak B\) ist ein gemeinsames Vielfaches aller Moduln aus \(S\), und zwar das \emph{\Example{44}kleinste gemeinsame Vielfache}; denn jedes gemeinsame Vielfache \(\mathfrak B'\) der Moduln aus \(S\) muß, da es nur solche Zeilen enthalten darf, die in allen Moduln aus \(S\) und also auch in \(\mathfrak B\) auftreten, ein Vielfaches von \(\mathfrak B\) sein. Die Moduln des Systems \(S\) besitzen wenigstens \emph{einen} gemeinsamen Teiler, nämlich den „Einheitsmodul \(\mathfrak E_n\)“, welcher alle Zeilen \(n^{\text{ten}}\) Grades umfaßt, also in allen Moduln \(n^{\text{ten}}\) Grades aufgeht. Es sei nun \(S'\) das System aller gemeinsamen Teiler der Moduln aus \(S\), \(\mathfrak T\) das kleinste gemeinsame Vielfache der Moduln aus \(S'\). Dann besitzt \(\mathfrak T\) nicht nur die Eigenschaft, durch alle gemeinsamen Teiler der Moduln aus \(S\) teilbar zu sein, sondern \(\mathfrak T\) selbst gehört zu den gemeinsamen Teilern. Denn, wenn \(\mathfrak A\) irgend ein Modul aus \(S\) ist, so ist \(\mathfrak A\) gemeinsames Vielfaches aller Moduln aus \(S'\), also durch das kleinste gemeinsame Vielfache \(\mathfrak T\) dieser Moduln teilbar. Wir werden daher \(\mathfrak T\) als den \emph{\Example{34}größten gemeinsamen Teiler} der Moduln des Systems \(S\) bezeichnen.

Besteht \(S\) aus endlichvielen Moduln \(\mathfrak A^{(1)}\), \(\mathfrak A^{(2)},\cdots,\mathfrak A^{(k)}\), so bezeichnen wir den größten gemeinsamen Teiler mit
\[ (\mathfrak A^{(1)},\mathfrak A^{(2)},\cdots,\mathfrak A^{(k)}). \]
Ist \(\mathfrak A^{(i)}=\operatorname{Md.}A_i \ (i=1,2,\cdots,k)\), so erhält man, wie sofort zu sehen, eine Basis des größten gemeinsamen Teilers, indem man die Zeilen der Rechtecke \NFolio{12}{298}\(A_i\) zu einem Rechteck zusammenfügt. Jede Zeile dieses Moduls kann in der Form \(\alpha_1+\alpha_2+\cdots+\alpha_k\) dargestellt werden, wo \(\alpha_i\) (\(i=1,\cdots,k\)) dem Modul \(\mathfrak A^{(i)}\) entnommen ist.

Hat man zwei Moduln \(\mathfrak A\) und \(\mathfrak B\), so ist die Gleichung
\[ (\mathfrak A,\mathfrak B)=\mathfrak A \]
offenbar der Ausdruck dafür, daß \(\mathfrak A\) in \(\mathfrak B\) aufgeht. Stellt \(A\) eine Basis von \(\mathfrak A\), \(B\) eine Basis von \(\mathfrak B\) dar, und ist \(r\) der Rang, \(\mathfrak d_r\) der \(r^{\text{te}}\) Determinantenteiler von \(A\), so folgt aus Nr. 21 bzw. Nr. 28d), daß \(\mathfrak B\) dann und nur dann durch \(\mathfrak A\) teilbar ist, wenn auch das aus allen Zeilen von \(A\) und \(B\) gebildete Rechteck den Rang \(r\) und den \(r^{\text{ten}}\) Determinantenteiler \(\mathfrak d_r\) hat. Sind diese Bedingungen erfüllt, und ist auch \(\operatorname{Rg.}\mathfrak B=r\), \(\mathfrak d_r\) der \(r^{\text{te}}\) Determinantenteiler von \(\mathfrak B\), so ist ebenso \(\mathfrak A\) durch \(\mathfrak B\) teilbar, also \(\mathfrak A=\mathfrak B\). Es gilt also der Satz:

\emph{Haben die Moduln \(\mathfrak A\), \(\mathfrak B\) denselben Rang \(r\) und denselben \(r^{\text{ten}}\) Determinantenteiler, und ist \(\mathfrak B\) durch \(\mathfrak A\) teilbar, so ist \(\mathfrak A=\mathfrak B\).}

Fügt man zur Basis eines Moduls \(\mathfrak M\) noch weitere Zeilen \(\sigma_1,\sigma_2,\cdots,\sigma_k\) hinzu, so hat man eine Basis des Moduls \(\mathfrak M'\), der den größten gemeinsamen Teiler von \(\mathfrak M\) und \(\operatorname{Md.}(\sigma_1,\sigma_2,\cdots,\sigma_k)\) darstellt. Wir setzen:
\[ \mathfrak M'=(\mathfrak M,\sigma_1,\sigma_2,\cdots,\sigma_k). \]
Offenbar erfährt dieser Modul keine Veränderung, wenn man die Zeilen \(\sigma_i\) (\(i=1,\cdots,k\)) durch modulo \(\mathfrak M\) kongruente Zeilen ersetzt.

36. Grundmoduln. --- Es sei \(C\) ein Rechteck \(n^{\text{ten}}\) Grades, \(r^{\text{ten}}\) Ranges, bestehend aus \(m\) Zeilen \(\sigma_1,\cdots,\sigma_m\) von ganzen oder gebrochenen Zahlen aus \(\mathfrak K\). Es sei \(\Sigma\) das System aller Zeilen \(\sigma\) von der Form
\[ \sigma=c_1 \sigma_1+\cdots+c_m \sigma_m,\]
wobei aber für die Koeffizienten \(c\) beliebige ganze oder gebrochene Zahlen aus \(\mathfrak K\) zugelassen werden. Aus den Elementen der Determinantentheorie ist bekannt, daß eine Zeile dann und nur dann dem System \(\Sigma\) angehört, wenn man sie zu dem Rechteck \(C\) hinzufügen kann, ohne seinen Rang zu erhöhen. Aus den Zeilen des Systems \(\Sigma\) lassen sich unendlichviele Rechtecke \(A\) vom Range \(r\) bilden, und wie durch \(C\), so ist auch durch jedes solche Rechteck \(A\) das ganze System \(\Sigma\) bestimmt. Ist das Rechteck \(A\) ganzzahlig, so stellt es eine Basis eines (ganzzahligen) Moduls \(\mathfrak A\) vom Range \(r\) dar. Wir erhalten so ein System \(S\) von unendlichvielen Moduln \(r^{\text{ten}}\) Ranges. Durch jeden Modul \(\mathfrak A\) aus \(S\) ist das System \(\Sigma\) und somit auch \(S\) bestimmt. Damit der Modul \(r^{\text{ten}}\) Ranges \(\mathfrak B\) dem durch \(\mathfrak A\) bestimmten System angehöre, ist notwendig und hinreichend, daß \(\operatorname{Rg.}(\mathfrak A,\mathfrak B)=r\), also \(=\operatorname{Rg.}\mathfrak A\) ist. Unter allen diesen Moduln ist einer, welcher alle ganzzahligen Zeilen aus \(\Sigma\) umfaßt und daher in allen Moduln aus \(S\) aufgeht. Wir nennen ihn den zu \(S\) oder auch zu jedem Modul \NFolio{12}{299}aus \(S\) gehörigen \emph{Grundmodul}, wie wir auch umgekehrt von jedem Modul aus \(S\) sagen, daß er zu eben diesem Grundmodul gehört. Ist \(\mathfrak A\) ein beliebiger Modul, so soll hinfort unter \(\overline{\mathfrak A}\) stets der zugehörige Grundmodul zu verstehen sein. Nach dem Vorangehenden ist dann die Gleichung \(\overline{\mathfrak A}=\overline{\mathfrak B}\) äquivalent den Gleichungen \(\operatorname{Rg.}\mathfrak A=\operatorname{Rg.}\mathfrak B=\operatorname{Rg.}(\mathfrak A,\mathfrak B)\). Ferner ist zu ersehen, daß der zu \(\mathfrak A\) gehörige Grundmodul sich durch irgend eine der folgenden Eigenschaften charakterisieren läßt:

a) \(\overline{\mathfrak A}\) besteht aus allen (ganzzahligen) Zeilen \(\sigma\), die der Bedingung \(\operatorname{Rg.}(\mathfrak A,\sigma)=\operatorname{Rg.}\mathfrak A\) genügen,

b) \(\overline{\mathfrak A}\) besteht aus allen ganzzahligen Zeilen, die sich aus einer Basis von \(\mathfrak A\) mittels ganzer oder gebrochener Koeffizienten komponieren lassen.

Beachtet man ferner, daß jedes gebrochene Koeffizientensystem einem ganzzahligen proportional ist, so folgt aus b):

c) \(\overline{\mathfrak A}\) besteht aus der Zeile 0 und allen Zeilen, die zu irgend einer Zeile aus \(\mathfrak A\) proportional sind.

Ist \(\mathfrak A\) Grundmodul, so ist \(\overline{\mathfrak A}=\mathfrak A\). Aus a), b), c) folgt daher, daß zur Charakterisierung eines Grundmoduls \(\mathfrak A\) jede der folgenden Eigenschaften herbeigezogen werden kann:

1) daß jede der Bedingung \(\operatorname{Rg.}(\mathfrak A,\sigma)=\operatorname{Rg.}\mathfrak A\) genügende Zeile zu \(\mathfrak A\) gehört,

2) daß jede aus einer Basis von \(\mathfrak A\) mittels gebrochener Zahlen komponierbare (ganzzahlige) Zeile auch mittels ganzer Zahlen komponiert werden kann,

3) daß jede zu irgend einer Zeile von \(\mathfrak A\) proportionale Zeile selbst zu \(\mathfrak A\) gehört.

Ist \(\mathfrak e_r\) der \(r^{\text{te}}\) Elementarteiler eines Moduls \(\mathfrak A\) vom Range \(r\) und \(\sigma_1,\cdots,\sigma_r,\sigma'_r\) eine normale Basis von \(\mathfrak A\), so ist, weil \(\sigma_1,\cdots,\sigma_r\) linear unabhängig sind, jede zu \(\sigma_r\) proportionale Zeile aus \(\mathfrak A\) in der Form \(c_r \sigma_r+c'_r \sigma'_r\) darstellbar, besitzt also den Faktor \(\mathfrak e_r\). Soll daher \(\mathfrak A\) Grundmodul sein, so muß zufolge 3) \(\mathfrak e_r=1\) sein. Wird andererseits \(\mathfrak e_r\), also auch der \(r^{\text{te}}\) Determinantenteiler \(=1\) vorausgesetzt, so gehört jede der Bedingung \(\operatorname{Rg.}(\mathfrak A,\sigma)=\operatorname{Rg.}\mathfrak A\) genügende Zeile \(\sigma\) zu \(\mathfrak A\), weil durch Hinzufügung von \(\sigma\) zu einer Basis von \(\mathfrak A\) der \(r^{\text{te}}\) Determinantenteiler nicht verändert werden kann. \(\mathfrak A\) ist also Grundmodul. Somit ergibt sich:

4) Ein Modul ist dann und nur dann Grundmodul, wenn er keinen von 0 und 1 verschiedenen Elementarteiler besitzt.

Es seien \(\mathfrak A\) und \(\mathfrak B\) Moduln gleichen Ranges, \(\mathfrak A\) teilbar durch \(\mathfrak B\), also \((\mathfrak A,\mathfrak B)=\mathfrak B\). Dann folgt aus \(\operatorname{Rg.}(\mathfrak A,\mathfrak B)=\operatorname{Rg.}\mathfrak A=\operatorname{Rg.}\mathfrak B\), daß
\NFolio{12}{300}\[\overline{\mathfrak A}=\overline{\mathfrak B} \tag{45}\]
ist. Wird daher \(\mathfrak B\) als Grundmodul vorausgesetzt, so folgt \(\mathfrak B=\overline{\mathfrak A}\), d. h.

\emph{\(\overline{\mathfrak A}\) ist der einzige Grundmodul \(r^{\text{ten}}\) Ranges, der in \(\mathfrak A\) aufgeht.}

Wird hingegen \(\mathfrak A\) als Grundmodul vorausgesetzt, so wird zufolge (45) \(\mathfrak A=\overline{\mathfrak B}\); und da \(\mathfrak A\) durch \(\mathfrak B\), \(\mathfrak B\) durch \(\overline{\mathfrak B}\) teilbar ist, so ergibt sich \(\mathfrak A=\mathfrak B\). Dies besagt:

5) Ein Grundmodul ist dadurch charakterisiert, daß er außer sich selbst keinen Teiler gleichen Ranges besitzt.

Ist \(\overline{\mathfrak A}\) ein Grundmodul, \(\mathfrak m\) ein Ideal, so bezeichnen wir mit \(\mathfrak m\cdot\overline{\mathfrak A}\) den Modul, welcher alle Zeilen aus \(\overline{\mathfrak A}\) umfaßt, die \(\mathfrak m\) als Faktor enthalten. Ist \(\mathfrak m=0\), so ist unter \(\mathfrak m\cdot\overline{\mathfrak A}\) der Modul 0 zu verstehen; anderenfalls ist \(\mathfrak m\cdot\overline{\mathfrak A}\) ein zum Grundmodul \(\overline{\mathfrak A}\) gehöriger Modul.

37. Grundmoduln vom Range 1. --- Ein Grundmodul vom Range 1 besteht aus allen zu einer von 0 verschiedenen Zeile \(\sigma\) proportionalen Zeilen und der Zeile 0. Wir bezeichnen ihn mit \(\overline{\sigma}\). Ist \(\mathfrak A\) ein Modul vom Range 1, \(\mathfrak e_1\) sein erster Elementarteiler, \(\sigma\ne0\) irgend eine Zeile aus \(\mathfrak A\), so wird \(\overline{\mathfrak A}=\overline{\sigma}\); jede Zeile aus \(\mathfrak A\) gehört dem Grundmodul \(\overline{\sigma}\) an und hat den Faktor \(\mathfrak e_1\). Es gehört aber auch jede Zeile \(\tau\) aus \(\overline{\sigma}\), welche den Faktor \(\mathfrak e_1\) enthält, zu \(\mathfrak A\), weil für eine solche Zeile \(\operatorname{Rg.}(\mathfrak A,\tau)=1=\operatorname{Rg.}\mathfrak A\) und der erste Determinantenteiler von \((\mathfrak A,\tau)\) gleich \(\mathfrak e_1\) wird. Nach der am Ende von Nr. 36 eingeführten Schreibweise haben wir \(\mathfrak A=\mathfrak e_1\overline{\sigma}\) zu setzen. Wir erhalten so eine eindeutige Beziehung zwischen den sämtlichen von 0 verschiedenen Idealen \(\mathfrak e\) und den sämtlichen zu demselben Grundmodul \(\overline{\sigma}\) gehörigen Moduln \(\mathfrak e\overline{\sigma}\). Offenbar gilt hier die Relation
\[(\mathfrak a\overline{\sigma},\mathfrak b\overline{\sigma})=(\mathfrak a,\mathfrak b)\cdot\overline{\sigma}. \tag{46}\]

38. Es seien \(\sigma_1,\cdots,\sigma_r\) \(r\) linear unabhängige Zeilen vom Grade \(n\), es bezeichne (für \(i=1,\cdots,r\)) \(\mathfrak q_i\) den größten Faktor von \(\sigma_i\), \(\sigma'_i\) eine zu \(\sigma_i\) proportionale Zeile, \(\mathfrak q'_i\) den größten Faktor von \(\sigma'_i\), und es werde
\[(\mathfrak q_i,\mathfrak q'_i)=\mathfrak a_i \tag{47}\]
gesetzt. Dann wird
\[\operatorname{Md.}(\sigma_i,\sigma'_i)=\mathfrak a_i\overline{\sigma}_i. \tag{48}\]
Der \(r^{\text{te}}\) Determinantenteiler des Moduls \(\operatorname{Md.}(\sigma_1,\cdots,\sigma_r)\) ist durch \(\mathfrak q_1\cdot\mathfrak q_2\cdots \mathfrak q_r\) teilbar. Setzen wir ihn gleich \(\mathfrak q_1\cdot\mathfrak q_2\cdots \mathfrak q_r\cdot\mathfrak d\), so ist der \(r^{\text{te}}\) Determinantenteiler eines jeden der \(2^r\) Rechtecke, zu deren Bildung man aus jedem Paare \(\sigma_i,\sigma'_i\) eine Zeile auswählt, offenbar gleich dem Produkt aus \(\mathfrak d\) und den größten Faktoren der Zeilen dieses Rechtecks. Der größte gemeinsame Teiler der so erhaltenen \(2^r\) Produkte ist (nach Gleichung (2))
\[ (\mathfrak q_1,\mathfrak q'_1)\cdot(\mathfrak q_2,\mathfrak q'_2)\cdots(\mathfrak q_r,\mathfrak q'_r)\cdot\mathfrak d=\mathfrak a_1\cdot\mathfrak a_2\cdots \mathfrak a_r\cdot\mathfrak d, \] \NFolio{12}{301}und dies ist also auch der \(r^{\text{te}}\) Determinantenteiler des Moduls
\[\mathfrak M=\operatorname{Md.}(\sigma_1,\sigma'_1,\sigma_2,\sigma'_2,\cdots,\sigma_r,\sigma'_r). \tag{49}\]
Dieser Modul stellt nach (48) den größten gemeinsamen Teiler der Moduln \(\mathfrak a_i \overline{\sigma}_i\) dar; es ist also
\[\mathfrak M=(\mathfrak a_1 \overline{\sigma}_1,\mathfrak a_2 \overline{\sigma}_2,\cdots,\mathfrak a_r \overline{\sigma}_r). \tag{50}\]
Betrachten wir nur die Zeilen \(\sigma_i\) als gegeben, so können wir die proportionalen Zeilen \(\sigma'_i\) so wählen, daß alle \(\mathfrak a_i\) gleich 1 werden. Dann wird \(\mathfrak M=(\overline{\sigma}_1,\overline{\sigma}_2,\cdots,\overline{\sigma}_r)\) und hat \(\mathfrak d\) zum \(r^{\text{ten}}\) Determinantenteiler. Soll \(\mathfrak M\) Grundmodul sein, so ist notwendig und hinreichend, daß \(\mathfrak d=1\), daß also der \(r^{\text{te}}\) Determinantenteiler von \(\operatorname{Md.}(\sigma_1,\sigma_2,\cdots,\sigma_r)\) gleich \(\mathfrak q_1\cdot\mathfrak q_2 \cdots \mathfrak q_r\) wird. Dies gibt den Satz:

a) \emph{Ist \(\mathfrak A=\operatorname{Md.}(\sigma_1,\cdots,\sigma_r)\) ein Modul vom Range \(r\), so stellt}
\[ (\overline{\sigma}_1,\cdots,\overline{\sigma}_r) \]
\emph{dann und nur dann einen Grundmodul dar, wenn der \(r^{\text{te}}\) Determinantenteiler von \(\mathfrak A\) gleich dem Produkt aus den größten Faktoren der Zeilen \(\sigma_1,\cdots,\sigma_r\) ist; und zwar ist in diesem Falle \((\overline{\sigma}_1,\cdots,\overline{\sigma}_r)\) der zu \(\mathfrak A\) gehörige Grundmodul \(\overline{\mathfrak A}\).}

(Das letztere folgt nach Nr. 36 daraus, daß der bezeichnete Grundmodul in \(\mathfrak A\) aufgeht und von gleichem Range wie \(\mathfrak A\) ist.) Ist die Voraussetzung \(\mathfrak d=1\) erfüllt, so ergibt sich aus bekannten Determinantensätzen, daß der \(s^{\text{te}}\) Determinantenteiler eines aus \(s\) der Zeilen \(\sigma_1,\cdots,\sigma_r\) gebildeten Rechtecks wieder gleich dem Produkt der größten Faktoren dieser \(s\) Zeilen wird. Daraus folgt:

b) \emph{Ist \((\overline{\sigma}_1,\cdots,\overline{\sigma}_r)\) ein Grundmodul vom Range \(r\), so ergeben irgend welche \(s\) der Moduln \(\overline{\sigma}_i\) als größten gemeinsamen Teiler einen Grundmodul vom Range \(s\).}

39. Wir behalten die Bezeichnungen der vorigen Nr. bei, setzen weiter voraus, daß \(\mathfrak d=1\) oder, was dasselbe besagt, daß \((\overline{\sigma}_1,\cdots,\overline{\sigma}_r)\) Grundmodul ist, lassen aber die Voraussetzung, daß die Ideale \(\mathfrak a_i\) in Gleichung (47) gleich 1 sein sollen, fallen. Der unter (49) und (50) bezeichnete Modul hat dann den \(r^{\text{ten}}\) Determinantenteiler \(\mathfrak a_1\cdot\mathfrak a_2 \cdots \mathfrak a_r\). Es ergibt sich also:

a) \emph{Ist \((\overline{\sigma}_1,\cdots,\overline{\sigma}_r)\) ein Grundmodul vom Range \(r\), so hat der Modul}
\[ \mathfrak A=(\mathfrak a_1 \overline{\sigma}_1,\cdots,\mathfrak a_r \overline{\sigma}_r) \]
\emph{den \(r^{\text{ten}}\) Determinantenteiler \(\mathfrak a_1\cdot\mathfrak a_2 \cdots \mathfrak a_r\), und es wird, falls alle \(\mathfrak a_i\ne0\) sind,}
\[ \overline{\mathfrak A}=(\overline{\sigma}_1,\cdots,\overline{\sigma}_r). \]
Hieraus und aus Nr. 38b) folgt weiter:

b) \emph{Sind \(\mathfrak e_1,\cdots,\mathfrak e_r\) \(r\) Ideale, deren jedes im folgenden aufgeht, und ist \((\overline{\sigma}_1,\cdots,\overline{\sigma}_r)\) ein Grundmodul vom Range \(r\), so hat der Modul \((\mathfrak e_1 \overline{\sigma}_1,\cdots,\mathfrak e_r \overline{\sigma}_r)\) die Elementarteiler \(\mathfrak e_1,\cdots,\mathfrak e_r\).}

\NFolio{12}{302}Dies gilt natürlich auch dann, wenn nicht alle \(\mathfrak e_k\ne0\) sind. Es gilt aber auch

c) \emph{Ist \(\mathfrak A\) ein Modul vom Range \(r\) mit den Elementarteilern \(\mathfrak e_1,\cdots,\mathfrak e_r\), so läßt sich \(\mathfrak A\) in der Form}
\[ \mathfrak A=(\mathfrak e_1 \overline{\sigma}_1,\cdots,\mathfrak e_r \overline{\sigma}_r) \]
\emph{darstellen, wobei}
\[ \overline{\mathfrak A}=(\overline{\sigma}_1,\cdots,\overline{\sigma}_r) \]
\emph{wird.}

Ist nämlich \(\sigma_1,\cdots,\sigma_r,\sigma'_r\) eine normale Basis von \(\mathfrak A\), so sind (Nr. 29, 30, 31) die Zeilen \(\sigma_1,\cdots,\sigma_r\) linear unabhängig, und der \(r^{\text{te}}\) Determinantenteiler des aus ihnen gebildeten Rechtecks ist gleich dem Produkt ihrer größten Faktoren. Der Modul \((\overline{\sigma}_1,\cdots,\overline{\sigma}_r)\) ist also ein Grundmodul vom Range \(r\) und, da er Teiler von \(\mathfrak A\) ist, \(=\overline{\mathfrak A}\). Ferner wird
\[ \operatorname{Md.}(\sigma_r,\sigma'_r)=\mathfrak e_r \overline{\sigma}_r,\quad \operatorname{Md.}(\sigma_i)=\mathfrak e_i \overline{\sigma}_i \quad (i=1,\cdots,r-1),\]
also \(\mathfrak A=(\mathfrak e_1 \overline{\sigma}_1,\cdots,\mathfrak e_r \overline{\sigma}_r)\). Bei dieser von der Normalbasis ausgehenden Darstellung von \(\mathfrak A\) gehören die Moduln \(\mathfrak e_1 \overline{\sigma}_1,\cdots,\mathfrak e_{r-1} \overline{\sigma}_{r-1}\), da sie eine einzeilige Basis besitzen, zur Hauptklasse, während \(\mathfrak e_r \overline{\sigma}_r\) zur selben Klasse wie \(\mathfrak A\) gehört. Ganz allgemein aber können wir zeigen:

d) \emph{Bei jeder Darstellung des Moduls \(\mathfrak A\) in der unter c) angegebenen Form besteht die Beziehung:}
\[ \operatorname{Kl.}\mathfrak A=\prod_{i=1}^r \operatorname{Kl.}\mathfrak e_i \overline{\sigma}_i. \]
Ist nämlich \(\mathfrak B\) irgend ein zum Grundmodul \(\overline{\mathfrak A}\) gehöriger Modul, also \(\overline{\mathfrak B}=\overline{\mathfrak A}\), und ist \(\overline{\mathfrak A}=\operatorname{Md.}A\), \(\mathfrak B=\operatorname{Md.}B\), so besteht eine Relation von der Form \(B=PA\), und da \(\operatorname{Rg.}B=\operatorname{Rg.}A\) ist, so haben \(\overline{\mathfrak A}\) und \(\mathfrak B\) dieselbe Zeilenklasse (Nr. 13). Somit ergibt sich zunächst:

e) \emph{Alle Moduln, die zu demselben Grundmodul gehören, haben dieselbe Zeilenklasse,} und hieraus in Verbindung mit dem Satz in Nr. 12:

f) \emph{Die (Kolonnen-)Klassen zweier Moduln vom Range \(r\), die zu demselben Grundmodul gehören, verhalten sich wie die Klassen ihrer \(r^{\text{ten}}\) Determinantenteiler.}

Einen zum Grundmodul \(\overline{\mathfrak A}\) gehörigen Modul \(\mathfrak B\) erhalten wir nun, indem wir aus jedem der Moduln \(\overline{\sigma}_i \ (i=1,\cdots,r)\) eine von \(0\) verschiedene Zeile \(\sigma'_i\) herausgreifen und
\[ \mathfrak B=\operatorname{Md.}(\sigma'_1,\cdots,\sigma'_r) \]
setzen. Ist \(\mathfrak b_i\) der größte Faktor von \(\sigma'_i\), so folgt aus Nr. 38, a), daß der \(r^{\text{te}}\) Determinantenteiler von \(\mathfrak B\) gleich \(\mathfrak b_1\cdot\mathfrak b_2 \cdots \mathfrak b_r\) wird. Nach Satz f) ist daher
\NFolio{12}{303}\[\frac{\operatorname{Kl.}\mathfrak A}{\operatorname{Kl.}\mathfrak B}=\operatorname{Kl.}\frac{\mathfrak e_1\cdot\mathfrak e_2 \cdots \mathfrak e_r}{\mathfrak b_1\cdot\mathfrak b_2 \cdots \mathfrak b_r}=\prod_{i=1}^r \operatorname{Kl.}\frac{\mathfrak e_i}{\mathfrak b_i}. \tag{51}\]
Es wird ferner \(\operatorname{Md.}(\sigma'_i)=\mathfrak b_i \overline{\sigma}_i\), und dieser Modul gehört ebenso wie \(\mathfrak e_i \overline{\sigma}_i\) zum Grundmodul \(\overline{\sigma}_i\), woraus
\[ \frac{\operatorname{Kl.}\mathfrak e_i \overline{\sigma}_i}{\operatorname{Kl.}\mathfrak b_i \overline{\sigma}_i}=\operatorname{Kl.}\frac{\mathfrak e_i}{\mathfrak b_i},\]
also nach (51)
\[ \frac{\operatorname{Kl.}\mathfrak A}{\operatorname{Kl.}\mathfrak B}=\prod_{i=1}^r \frac{\operatorname{Kl.}\mathfrak e_i \overline{\sigma}_i}{\operatorname{Kl.}\mathfrak b_i \overline{\sigma}_i} \]
folgt. Da aber \(\mathfrak B\) eine Basis von nur \(r\) Zeilen, jeder der Moduln \(\mathfrak b_i \overline{\sigma}_i\) eine Basis von nur einer Zeile besitzt, so gehören alle diese Moduln der Hauptklasse an (Nr. 27). Die letzte Gleichung geht daher über in
\[\operatorname{Kl.}\mathfrak A=\prod_{i=1}^r \operatorname{Kl.}\mathfrak e_i \overline{\sigma}_i, \tag{52}\]
womit d) bewiesen ist.

40. Der einzige Grundmodul vom Grade und Range \(n\) ist der alle Zeilen \(n^{\text{ten}}\) Grades umfassende Einheitsmodul \(\mathfrak E_n\). Wird derselbe in der Form
\[ \mathfrak E_n=(\overline{\sigma}_1,\cdots,\overline{\sigma}_n) \]
dargestellt, und wird mit \(\sigma_i\) (\(i=1,\cdots,n\)) eine von 0 verschiedene Zeile aus \(\overline{\sigma}_i\), mit \(\mathfrak q_i\) ihr größter Faktor bezeichnet, so ist (Nr. 38, a)) \(\mathfrak q_1\cdot\mathfrak q_2 \cdots \mathfrak q_n\) der \(n^{\text{te}}\) Determinantenteiler des von \(\sigma_1,\sigma_2,\cdots,\sigma_n\) gebildeten quadratischen Systems, also das Hauptideal, welches durch die Determinante dieses Systems repräsentiert wird.

Denken wir uns andererseits \(n\) von 0 verschiedene Ideale \(\mathfrak q_1,\cdots,\mathfrak q_n\) gegeben, so können wir zunächst nach dem in Nr. 16 angegebenen Verfahren \(n-1\) Zeilen \(n^{\text{ten}}\) Grades \(\sigma_1,\cdots,\sigma_{n-1}\) mit den größten Faktoren \(\mathfrak q_1,\cdots,\mathfrak q_{n-1}\) so bestimmen, daß der \((n-1)^{\text{te}}\) Determinantenteiler des aus diesen Zeilen gebildeten Rechtecks gleich \(\mathfrak q_1\cdot\mathfrak q_2 \cdots \mathfrak q_{n-1}\) wird. Fügen wir noch eine \(n^{\text{te}}\) Zeile \(\sigma_n\) hinzu, bestehend aus \(n\) Variabeln \(x_1,\cdots,x_n\), so nimmt die Determinante des so entstandenen Quadrats die Form
\[c_1 x_1+\cdots+c_n x_n \tag{53}\]
an, und es wird
\[ (c_1,\cdots,c_n)=\mathfrak q_1\cdot\mathfrak q_2 \cdots \mathfrak q_{n-1}. \]
Lassen wir für \(x_1,\cdots,x_n\) nur Zahlen zu, die durch \(\mathfrak q_n\) teilbar sind, so wird in der Form \(c_i x_i\) jede durch \(c_i\mathfrak q_n\), mithin in der Form (53) jede durch
\[ (c_1\mathfrak q_n,\cdots,c_n\mathfrak q_n)=\mathfrak q_1\cdot\mathfrak q_2 \cdots \mathfrak q_n \]
teilbare Zahl dargestellt. Ist nun \(\mathfrak q_1\cdot\mathfrak q_2 \cdots \mathfrak q_n\) ein Hauptideal und \(d\) eine \NFolio{12}{304}Zahl, welche dieses Hauptideal repräsentiert, so können wir \(\sigma_n\) so bestimmen, daß die Determinante den Wert \(d\) annimmt, also \(\mathfrak q_1 \cdots \mathfrak q_n\) der \(n^{\text{te}}\) Determinantenteiler des quadratischen Systems wird. Nach Nr. 38, a) wird dann \((\overline{\sigma}_1,\cdots,\overline{\sigma}_n)=\mathfrak E_n\). Also:

\emph{Ist das Produkt der \(n\) Ideale \(\mathfrak q_1,\cdots,\mathfrak q_n\) ein Hauptideal, so kann man \(n\) Zeilen \(\sigma_1,\cdots,\sigma_n\) mit den größten Faktoren \(\mathfrak q_1,\cdots,\mathfrak q_n\) so bestimmen, daß}
\[ (\overline{\sigma}_1,\cdots,\overline{\sigma}_n)=\mathfrak E_n \]
\emph{wird.}

Es sei \(\overline{\mathfrak A}=(\overline{\sigma},\cdots,\overline{\sigma}_r)\)\Sic{12-1} ein Grundmodul vom Grade \(n\) und Range \(r\), \(r<n\). Entnimmt man den Moduln \(\overline{\sigma}_1,\cdots,\overline{\sigma}_r\) die von \(0\) verschiedenen Zeilen \(\sigma_1,\cdots,\sigma_r\), und sind \(\mathfrak q_1,\cdots,\mathfrak q_r\) die größten in \(\sigma_1,\cdots,\sigma_r\) enthaltenen Faktoren, so ist \(\mathfrak q_1\cdot\mathfrak q_2 \cdots \mathfrak q_r\) der \(r^{\text{te}}\) Determinantenteiler des Rechtecks aus den Zeilen \(\sigma_1,\cdots,\sigma_r\). Wählt man dann \(n-r\) weitere Ideale \(\mathfrak q_{r+1},\cdots,\mathfrak q_n\), so, daß \(\mathfrak q_1\cdot\mathfrak q_2 \cdots \mathfrak q_n\) ein Hauptideal wird, so kann man \(n-r\) Zeilen \(\sigma_{r+1},\cdots,\sigma_n\) mit den größten Faktoren \(\mathfrak q_{r+1},\cdots,\mathfrak q_n\) so bestimmen, daß \((\overline{\sigma}_1,\cdots,\overline{\sigma}_n)=\mathfrak E_n\) wird. Dann ist \(\overline{\mathfrak B}=(\overline{\sigma}_{r+1},\cdots,\overline{\sigma}_n)\) ein Grundmodul vom Range \(n-r\) und \((\overline{\mathfrak A},\overline{\mathfrak B})=\mathfrak E_n\). \emph{Es lassen sich} also \emph{zu jedem Grundmodul \(\overline{\mathfrak A}\) vom Grade \(n\) und Range \(r\) Grundmoduln \(\mathfrak B\)\Sic{12-2} vom Grade \(n\) und Range \(n-r\) so angeben, daß \((\overline{\mathfrak A},\overline{\mathfrak B})=\mathfrak E_n\) wird.} Wir fügen hinzu: \emph{Die Klassen der Moduln \(\overline{\mathfrak A}\), \(\overline{\mathfrak B}\) sind stets zueinander reziprok.} Denn setzen wir
\[ \overline{\mathfrak A}=(\overline{\sigma}_1,\cdots,\overline{\sigma}_r),\qquad \overline{\mathfrak B}=(\overline{\sigma}_{r+1},\cdots,\overline{\sigma}_n),\]
so folgt aus Nr. 39, d)
\[ \operatorname{Kl.}\overline{\mathfrak A}\cdot\operatorname{Kl.}\overline{\mathfrak B}=\prod_{i=1}^n \operatorname{Kl.}\overline{\sigma}_i=\operatorname{Kl.}(\overline{\sigma}_1,\cdots,\overline{\sigma}_n)=\operatorname{Kl.}\mathfrak E_n. \]
Das ist aber die Hauptklasse.

41. \emph{Ein Modul vom Grade \(n\) mit den Elementarteilern \(\mathfrak e_k\) kann stets in der Form}
\[\mathfrak A=(\mathfrak e_1 \overline{\sigma}_1,\cdots,\mathfrak e_n \overline{\sigma}_n) \tag{54}\]
\emph{so dargestellt werden, daß \((\overline{\sigma}_1,\cdots,\overline{\sigma}_n)=\mathfrak E_n\) wird.}

Ist nämlich \(\operatorname{Rg.}\mathfrak A=r\), so können wir zunächst (Nr. 39, c))
\[\mathfrak A=(\mathfrak e_1 \overline{\sigma}_1,\cdots,\mathfrak e_r \overline{\sigma}_r) \tag{55}\]
setzen, wo \((\overline{\sigma}_1,\cdots,\overline{\sigma}_r)=\overline{\mathfrak A}\) ist. Im Falle \(r=n\) ist nun \(\overline{\mathfrak A}=\mathfrak E_n\). Ist aber \(r<n\), so können wir einen Grundmodul \(\overline{\mathfrak B}=(\overline{\sigma}_{r+1},\cdots,\overline{\sigma}_n)\) vom Range \(n-r\) so bestimmen, daß
\[ (\overline{\mathfrak A},\overline{\mathfrak B})=(\overline{\sigma}_1,\cdots,\overline{\sigma}_n)=\mathfrak E_n \]
wird. Da nun \(\mathfrak e_{r+1}=\mathfrak e_{r+2}=\cdots=0\) ist, so können wir die Gleichung (55) auch in der Form (54) schreiben.

\NFolio{12}{305}Es sei nun \(\mathfrak m\) irgend ein von \(0\) verschiedenes Ideal. Dann sind die \(n\) ersten Elementarteiler des Moduls
\[ (\mathfrak m\overline{\sigma}_1,\mathfrak m\overline{\sigma}_2,\cdots,\mathfrak m\overline{\sigma}_n) \]
gleich \(\mathfrak m\), jede Zeile dieses Moduls enthält den Faktor \(\mathfrak m\), es umfaßt aber, wie aus Nr. 28d) folgt, dieser Modul auch alle Zeilen \(n^{\text{ten}}\) Grades, die den Faktor \(\mathfrak m\) enthalten. Es ist also
\[ (\mathfrak m\overline{\sigma}_1,\mathfrak m\overline{\sigma}_2,\cdots,\mathfrak m\overline{\sigma}_n)=\mathfrak m\mathfrak E_n. \]
Berücksichtigt man daher die (auch im Falle \(\mathfrak e_i=0\) gültige) Gleichung
\[ (\mathfrak e_i\overline{\sigma}_i,\mathfrak m\overline{\sigma}_i)=(\mathfrak e_i,\mathfrak m)\cdot\overline{\sigma}_i,\]
so folgt
\[ (\mathfrak A,\mathfrak m\mathfrak E_n)=((\mathfrak e_1,\mathfrak m)\overline{\sigma}_1,(\mathfrak e_2,\mathfrak m)\overline{\sigma}_2,\cdots,(\mathfrak e_n,\mathfrak m)\overline{\sigma}_n). \]
Somit ist gezeigt:

\emph{Hat der Modul \(n^{\text{ten}}\) Grades \(\mathfrak A\) die Elementarteiler \(\mathfrak e_k\), so hat \((\mathfrak A,\mathfrak m\mathfrak E_n)\) die Elementarteiler \((\mathfrak e_k,\mathfrak m)\) (\(k=1,\cdots,n\)).}

42. Relativbasis. --- Die Begriffe \emph{Basis} und \emph{Rang eines Moduls} lassen eine sehr einfache Verallgemeinerung zu. Sind \(\mathfrak A\) und \(\mathfrak M\) Moduln von gleichem Grade, so sagen wir, daß die zu \(\mathfrak A\) gehörigen Zeilen
\[\alpha,\cdots,\alpha_m\Sic{12-3} \tag{56}\]
eine \emph{(Relativ-)Basis von} „\(\mathfrak A|\mathfrak M\)“ --- zu lesen: „\(\mathfrak A\) in bezug auf \(\mathfrak M\)“ --- bilden, wenn für jede Zeile \(\alpha\) aus \(\mathfrak A\) eine Kongruenz von der Form
\[ \alpha\equiv c_1\alpha_1+\cdots+c_m\alpha_m \quad\operatorname{mod.}\mathfrak M \]
besteht, oder, was offenbar dasselbe besagt, wenn \(\mathfrak A\) durch den Modul
\[\mathfrak A'=(\mathfrak M,\alpha_1,\cdots,\alpha_m) \tag{57}\]
teilbar ist. Da nun in jedem Falle \(\mathfrak A'\) Teiler von \(\mathfrak M\) ist, so wird, wenn (56) eine Basis von \(\mathfrak A|\mathfrak M\) darstellt, auch \((\mathfrak A,\mathfrak M)\) durch \(\mathfrak A'\) teilbar sein. Gleichung (57) läßt aber erkennen, daß \(\mathfrak A'\) durch \((\mathfrak A,\mathfrak M)\) teilbar ist. Somit findet die Angabe, daß die zu \(\mathfrak A\) gehörigen Zeilen \(\alpha_1,\cdots,\alpha_m\) eine Basis von \(\mathfrak A|\mathfrak M\) darstellen, ihren genauen Ausdruck in der Gleichung
\[(\mathfrak M,\alpha_1,\cdots,\alpha_m)=(\mathfrak A,\mathfrak M). \tag{58}\]

Setzen wir wieder \(\alpha_1,\cdots,\alpha_m\) als Basis von \(\mathfrak A|\mathfrak M\) voraus. Diese Zeilen gehören dann auch dem Modul \((\mathfrak A,\mathfrak M)\) an, und es wird, da \((\mathfrak A,\mathfrak M)\) Teiler von \(\mathfrak M\) ist,
\[ (\mathfrak M,\alpha_1,\cdots,\alpha_m)=(\mathfrak A,\mathfrak M)=((\mathfrak A,\mathfrak M),\mathfrak M),\]
was besagt, daß die Zeilen \(\alpha_1,\cdots,\alpha_m\) auch eine Basis von \((\mathfrak A,\mathfrak M)|\mathfrak M\) bilden. Ist andererseits \(\alpha'_1,\cdots,\alpha'_m\) irgend eine Basis von \((\mathfrak A,\mathfrak M)|\mathfrak M\), also
\[(\mathfrak M,\alpha'_1,\cdots,\alpha'_m)=(\mathfrak A,\mathfrak M), \tag{59}\] \NFolio{12}{306}so kann jede der Zeilen \(\alpha'_i\) in der Form \(\alpha'_i=\alpha_i+\mu_i\) geschrieben werden, wo \(\alpha_i\) zu \(\mathfrak A\), \(\mu_i\) zu \(\mathfrak M\) gehört. Es ist dann \(\alpha_i\equiv\alpha'_i\quad\operatorname{mod.}\mathfrak M\), und es wird
\[ (\mathfrak M,\alpha_1,\cdots,\alpha_m)=(\mathfrak M,\alpha'_1,\cdots,\alpha'_m)=(\mathfrak A,\mathfrak M),\]
d. h. die Zeilen \(\alpha_1,\cdots,\alpha_m\) bilden eine Basis von \(\mathfrak A|\mathfrak M\).

Für manche Untersuchungen ist von Interesse die Minimalzahl von Zeilen eines Moduls \(\mathfrak A\), die man einem Modul \(\mathfrak M\) adjungieren muß, um zu \((\mathfrak A,\mathfrak M)\) zu gelangen. Diese Zahl ist 0, wenn \(\mathfrak A\) durch \(\mathfrak M\) teilbar ist, anderenfalls gibt sie an, wie viele Zeilen eine Basis von \(\mathfrak A|\mathfrak M\) wenigstens enthalten muß. Nach den obigen Ausführungen ist klar, daß diese Minimalzahl keine Änderung erfährt, wenn man den Modul \(\mathfrak M\)\Sic{12-17} durch \((\mathfrak A,\mathfrak M)\) ersetzt.

43. Relativrang. --- Was wir soeben als Basis von \(\mathfrak A|\mathfrak M\) definiert haben, ist eine Basis von \(\mathfrak A\) im gewöhnlichen Sinne, wenn wir für \(\mathfrak M\) den Modul 0 nehmen. In ähnlicher Weise definieren wir nun den Begriff \emph{(Relativ-)Rang von} \(\mathfrak A|\mathfrak M\) so, daß er sich im Falle \(\mathfrak M=0\) mit dem gewöhnlichen Rangbegriff deckt. Wir setzen nämlich
\[ \operatorname{Rg.}\mathfrak A|\mathfrak M=r,\]
wenn \(r\) die kleinste Zahl von der Beschaffenheit ist, daß zwischen irgend \(r+1\) Zeilen \(\alpha_1,\cdots,\alpha_{r+1}\) aus \(\mathfrak A\) allemal eine Kongruenz
\[c_1\alpha_1+\cdots+c_{r+1}\alpha_{r+1}\equiv0\quad\operatorname{mod.}\mathfrak M \tag{60}\]
besteht, in der nicht alle Koeffizienten verschwinden. Für jeden Teiler \(\mathfrak T\) von \(\mathfrak A\) gilt offenbar die Ungleichung
\[ \operatorname{Rg.}\mathfrak T|\mathfrak M\geq\operatorname{Rg.}\mathfrak A|\mathfrak M,\]
so also auch für \(\mathfrak T=(\mathfrak A,\mathfrak M)\). Ist andererseits \(\operatorname{Rg.}\mathfrak A|\mathfrak M=r\), und sind \(\alpha'_1,\cdots,\alpha'_{r+1}\) Zeilen aus \((\mathfrak A,\mathfrak M)\), so kann man innerhalb \(\mathfrak A\) die Zeilen \(\alpha_1,\cdots,\alpha_{r+1}\) so bestimmen, daß
\[\alpha_i\equiv\alpha'_i\quad\operatorname{mod.}\mathfrak M\qquad(i=1,\cdots,r+1) \tag{61}\]
wird. Nun besteht zwischen \(\alpha_1,\cdots,\alpha_{r+1}\) eine Relation von der Form (60), und diese bleibt zufolge (61) richtig, wenn man \(\alpha_i\) durch \(\alpha'_i\) ersetzt. Mithin kann \(\operatorname{Rg.}(\mathfrak A,\mathfrak M)|\mathfrak M\) auch nicht \(>r\) sein, und es ist also
\[\operatorname{Rg.}\mathfrak A|\mathfrak M=\operatorname{Rg.}(\mathfrak A,\mathfrak M)|\mathfrak M. \tag{62}\]

Es sei \(\mathfrak A\) ein Teiler von \(\mathfrak M\), \(\operatorname{Rg.}\mathfrak A|\mathfrak M=r\), \(\operatorname{Rg.}\mathfrak M=s\). Nehmen wir \(r>0\), \(s>0\) an. Dann können wir \(r\) Zeilen \(\alpha_1,\cdots,\alpha_r\) aus \(\mathfrak A\) und \(s\) Zeilen \(\mu_1,\cdots,\mu_s\) aus \(\mathfrak M\) so bestimmen, daß zwischen den Zeilen \(\alpha\) keine lineare Kongruenz modulo \(\mathfrak M\), zwischen den Zeilen \(\mu\) keine lineare Gleichung besteht. Dann besteht auch zwischen den \(r+s\) Zeilen \(\alpha_1,\cdots,\alpha_r\), \(\mu_1,\cdots,\mu_s\), die sämtlich zu \(\mathfrak A\) gehören, keine lineare Gleichung. Denn aus einer solchen Gleichung
\[c_1\alpha_1+\cdots+c_r\alpha_r+c_{r+1}\mu_1+\cdots+c_{r+s}\mu_s=0 \tag{63}\] \NFolio{12}{307}würde zunächst die Kongruenz
\[ c_1 \alpha_1+\cdots+c_r \alpha_r\equiv0 \quad\operatorname{mod.}\mathfrak M,\]
aus dieser
\[ c_1=c_2=\cdots=c_r=0,\]
hieraus und aus (63)
\[ c_{r+1} \mu_1+\cdots+c_{r+s} \mu_s=0 \]
und damit
\[ c_{r+1}=c_{r+2}=\cdots=c_{r+s}=0 \]
folgen. Hiermit ist gezeigt, daß
\[\operatorname{Rg.}\mathfrak A\geq r+s \tag{64}\]
ist. Ist ferner \(\alpha\) eine beliebige Zeile aus \(\mathfrak A\), so besteht, da \(\operatorname{Rg.}\mathfrak A|\mathfrak M=r\) ist, zwischen \(\alpha,\alpha_1,\cdots,\alpha_{r+1}\)\Sic{12-4} eine lineare Kongruenz mod. \(\mathfrak M\), die wir in der Form
\[c \alpha\equiv q_1 \alpha_1+\cdots+q_r \alpha_r \quad\operatorname{mod.}\mathfrak M \tag{65}\]
schreiben können. Hier kann \(c\) nicht 0 sein, weil sonst auch die Koeffizienten auf der rechten Seite sämtlich verschwinden müßten. Setzen wir
\[c \alpha=q_1 \alpha_1+\cdots+q_r \alpha_r+\mu, \tag{66}\]
so gehört \(\mu\) dem Modul \(\mathfrak M\) an, und es besteht zwischen \(\mu\), \(\mu_1,\cdots,\mu_s\) eine lineare Gleichung
\[c' \mu=c_{r+1} \mu_1+\cdots+c_{r+s} \mu_s, \tag{67}\]
in der wiederum \(c'\ne0\) ist. Aus (65), (66), (67) folgt, wenn wir
\[ c' q_i=c_i \qquad (i=1,\cdots,r) \]
setzen,
\[c c' \alpha=c_1 \alpha_1+\cdots+c_r \alpha_r+c_{r+1} \mu_1+\cdots+c_{r+s} \mu_s, \tag{68}\]
und diese Gleichung zeigt, daß jede Zeile des Moduls \(\mathfrak A\) sich mittels ganzer oder gebrochener Zahlen aus \(\alpha_1,\cdots,\alpha_r\), \(\mu_1,\cdots,\mu_s\) komponieren läßt. Mithin ist \(\operatorname{Rg.}\mathfrak A\leq r+s\), also zufolge (64)
\[ \operatorname{Rg.}\mathfrak A=r+s=\operatorname{Rg.}\mathfrak A|\mathfrak M+\operatorname{Rg.}\mathfrak M. \]
Man sieht sofort, daß diese Beweismethode auch anwendbar ist, wenn \(r\) oder \(s\) gleich 0 ist. Die Gleichung \(\operatorname{Rg.}\mathfrak A=\operatorname{Rg.}\mathfrak A|\mathfrak M+\operatorname{Rg.}\mathfrak M\) gilt also stets, wenn \(\mathfrak A\) Teiler von \(\mathfrak M\) ist. Sind \(\mathfrak A\) und \(\mathfrak M\) beliebige Moduln gleichen Grades, so ist doch \((\mathfrak A,\mathfrak M)\) Teiler von \(\mathfrak M\), also wird unter Benutzung von (62)
\[ \operatorname{Rg.}(\mathfrak A,\mathfrak M)=\operatorname{Rg.}(\mathfrak A,\mathfrak M)|\mathfrak M+\operatorname{Rg.}\mathfrak M=\operatorname{Rg.}\mathfrak A|\mathfrak M+\operatorname{Rg.}\mathfrak M \]
oder
\[\operatorname{Rg.}\mathfrak A|\mathfrak M=\operatorname{Rg.}(\mathfrak A,\mathfrak M)-\operatorname{Rg.}\mathfrak M. \tag{69}\]

Es seien wieder \(\mathfrak A\) und \(\mathfrak M\) beliebige Moduln gleichen Grades, und es werde \((\mathfrak A,\mathfrak M)=\mathfrak T\) gesetzt. Jede dem Grundmodul \(\overline{\mathfrak A}\) angehörige Zeile ist aus den Zeilen einer Basis von \(\mathfrak A\) und, da \(\mathfrak T\) Teiler von \(\mathfrak A\) ist, auch aus \NFolio{12}{308}den Zeilen einer Basis von \(\mathfrak T\) mittels ganzer oder gebrochener Koeffizienten komponierbar, gehört also auch \(\overline{\mathfrak T}\) an. Somit ist \(\overline{\mathfrak A}\) und aus gleichem Grund \(\overline{\mathfrak M}\) durch \(\overline{\mathfrak T}\) teilbar, daher \(\overline{\mathfrak T}\) Teiler von \((\overline{\mathfrak A},\overline{\mathfrak M})\),
\[ \operatorname{Rg.}\overline{\mathfrak T}\geq\operatorname{Rg.}(\overline{\mathfrak A},\overline{\mathfrak M}) \]
und, da \((\overline{\mathfrak A},\overline{\mathfrak M})\) Teiler von \((\mathfrak A,\mathfrak M)\) ist,
\[ \operatorname{Rg.}(\overline{\mathfrak A},\overline{\mathfrak M})\geq\operatorname{Rg.}(\mathfrak A,\mathfrak M). \]
Da \((\mathfrak A,\mathfrak M)=\mathfrak T\), \(\operatorname{Rg.}\mathfrak T=\operatorname{Rg.}\overline{\mathfrak T}\) ist, so ergibt sich
\[ \operatorname{Rg.}(\overline{\mathfrak A},\overline{\mathfrak M})\geq\operatorname{Rg.}(\mathfrak A,\mathfrak M)=\operatorname{Rg.}\mathfrak T=\operatorname{Rg.}\overline{\mathfrak T}\geq\operatorname{Rg.}(\overline{\mathfrak A},\overline{\mathfrak M}),\]
also
\[ \operatorname{Rg.}(\mathfrak A,\mathfrak M)=\operatorname{Rg.}(\overline{\mathfrak A},\overline{\mathfrak M}). \]
Hieraus und aus (69) folgt weiter
\[ \operatorname{Rg.}\mathfrak A|\mathfrak M=\operatorname{Rg.}(\mathfrak A,\mathfrak M)-\operatorname{Rg.}\mathfrak M=\operatorname{Rg.}(\overline{\mathfrak A},\overline{\mathfrak M})- \operatorname{Rg.}\overline{\mathfrak M}=\operatorname{Rg.}\overline{\mathfrak A}|\overline{\mathfrak M}, \]
also
\[\operatorname{Rg.}\mathfrak A|\mathfrak M=\operatorname{Rg.}\overline{\mathfrak A}|\overline{\mathfrak M}. \tag{70}\]
Diese Gleichung zeigt, daß der Relativrang \(\operatorname{Rg.}\mathfrak A|\mathfrak M\) keine Änderung erfährt, wenn man jeden der Moduln \(\mathfrak A,\mathfrak M\) durch einen zu demselben Grundmodul gehörigen Modul ersetzt.

Eine Gleichung von der Form
\[ \operatorname{Rg.}\mathfrak A|\mathfrak M=0 \]
drückt aus, daß für jede Zeile \(\alpha\) aus \(\mathfrak A\) eine Kongruenz
\[ c\alpha\equiv0\quad\operatorname{mod.}\mathfrak M\qquad(c\ne0) \]
besteht. Diese Kongruenz besagt aber, da \(\alpha\) und \(c\alpha\) proportionale Zeilen sind, daß \(\alpha\) dem Modul \(\overline{\mathfrak M}\) angehören muß (Nr. 36c)). Somit stellt die Gleichung \(\operatorname{Rg.}\mathfrak A|\mathfrak M=0\), ebenso wie \((\mathfrak A,\overline{\mathfrak M})=\overline{\mathfrak M}\), die Bedingung dafür dar, daß \(\mathfrak A\) Vielfaches von \(\overline{\mathfrak M}\) ist. Aus der allgemein gültigen Gleichung \(\operatorname{Rg.}(\mathfrak A|\mathfrak M)=\operatorname{Rg.}(\overline{\mathfrak A}|\mathfrak M)\)\Sic{12-5} folgt, daß dann auch \(\overline{\mathfrak A}\) durch \(\overline{\mathfrak M}\) teilbar ist.

\section*{§ 7. Die Teilbarkeitsbedingungen.}

44. In Nr. 27 wurde gezeigt, daß ein Modul vom Range \(r\) stets eine Basis von \(r+1\) Zeilen besitzt. Gehört der Modul der Hauptklasse an, so besteht eine irreduzible Basis sogar nur aus \(r\) Zeilen, und man kann daher bei der Bildung einer \((r+1)\)-zeiligen Basis eine Zeile innerhalb des Moduls ganz willkürlich annehmen. Wir wollen nun allgemein zeigen:

\NFolio{12}{309}\emph{Bei der Bildung einer \((r+1)\)-zeiligen Basis eines Moduls \(\mathfrak A\) vom Range \(r\) kann \emph{eine Zeile} innerhalb \(\mathfrak A\) willkürlich gewählt werden; nur muß sie, falls \(\mathfrak A\) nicht der Hauptklasse angehört, von \(0\) verschieden angenommen werden.}

Daß die letzte Einschränkung notwendig ist, ist klar. Denn wenn eine Zeile der Basis \(0\) ist, so ist die Basis reduzibel; andererseits aber ist eine \((r+1)\)-zeilige Basis eines nicht der Hauptklasse angehörigen Moduls vom Range \(r\) irreduzibel. Es sei nun
\[ \alpha_1,\cdots,\alpha_{r+1} \]
eine Basis von \(\mathfrak A\), \(\alpha\ne0\) eine Zeile aus \(\mathfrak A\). Dann besteht eine Gleichung von der Form
\[\alpha=a_1 \alpha_1+\cdots+a_{r+1} \alpha_{r+1}, \tag{71}\]
ferner eine Gleichung
\[0=b_1 \alpha_1+\cdots+b_{r+1} \alpha_{r+1}, \tag{72}\]
in der nicht alle Koeffizienten \(b\) verschwinden. Diese Koeffizienten können, da sie nur ihren Verhältnissen nach in Betracht kommen, so angenommen werden, daß ihr größter gemeinsamer Teiler zum größten gemeinsamen Teiler der Koeffizienten \(a\) in (71) relativ prim ist. Dann ist das Koeffizientensystem in den Linearformen
\[ a_1 x+b_1 y,\cdots,a_{r+1} x+b_{r+1} y \]
teilerfremd, sein Rang (weil \(\alpha\ne0\) ist) gleich \(2\), und man kann daher (Nr. 15) für \(x,y\) solche Werte \(x_0,y_0\) setzen, daß die Zahlen
\[c_1=a_1 x_0+b_1 y_0,\cdots,c_{r+1}=a_{r+1} x_0+b_{r+1} y_0 \tag{73}\]
teilerfremd sind. Daraus folgt (Nr. 28a)), daß \(\mathfrak A\) eine Basis besitzt, welche aus \(c_1 \alpha_1+\cdots+c_{r+1} \alpha_{r+1}\) und noch \(r\) Zeilen \(\beta_1,\cdots,\beta_r\) aus \(\mathfrak A\) besteht. Nach (71), (72), (73) wird aber
\[ c_1 \alpha_1+\cdots+c_{r+1} \alpha_{r+1}=x_0 \alpha,\]
und da somit die Zeilen
\[ x_0 \alpha,\beta_1,\cdots,\beta_r \]
eine Basis von \(\mathfrak A\) darstellen, so gilt dasselbe für die Zeilen
\[ \alpha,\beta_1,\cdots,\beta_r. \]

45. Stufe eines Moduls in bezug auf einen andern. --- Die Bezeichnung
\[ \operatorname{St.}\mathfrak A|\mathfrak M \]
(\emph{Stufe von} \(\mathfrak A|\mathfrak M\)) verwenden wir nur, wenn
\[ \operatorname{Rg.}\mathfrak A|\mathfrak M=0,\]
also \(\mathfrak A\) durch \(\overline{\mathfrak M}\) teilbar ist (Nr. 43). Wir verstehen dann unter \(\operatorname{St.}\mathfrak A|\mathfrak M\) die Minimalzahl von Zeilen, die man \(\mathfrak M\) adjungieren muß, um \((\mathfrak A,\mathfrak M)\) zu erhalten. Nach (62) folgt aus der Voraussetzung \(\operatorname{Rg.}\mathfrak A|\mathfrak M=0\), daß auch \NFolio{12}{310}\(\operatorname{Rg.}(\mathfrak A,\mathfrak M)|\mathfrak M=0\) ist; und nach den letzten Ausführungen in Nr. 42 bleibt die hier mit \(\operatorname{St.}\mathfrak A|\mathfrak M\) bezeichnete Zahl ungeändert, wenn man \(\mathfrak A\) durch \((\mathfrak A,\mathfrak M)\) ersetzt. Es ist also
\[\operatorname{St.}\mathfrak A|\mathfrak M=\operatorname{St.}(\mathfrak A,\mathfrak M)|\mathfrak M. \tag{74}\]
Ist \(\operatorname{St.}\mathfrak A|\mathfrak M=0\), so ist \(\mathfrak A\) durch \(\mathfrak M\) teilbar, und umgekehrt.

Es gilt allgemein
\[\operatorname{St.}\mathfrak A|\mathfrak M\leq\operatorname{Rg.}\mathfrak A. \tag{75}\]
Setzen wir nämlich \(\operatorname{Rg.}\mathfrak A=r\), so ist im Falle \(r=0\) auch \(\mathfrak A=0\), also durch \(\mathfrak M\) teilbar, mithin auch \(\operatorname{St.}\mathfrak A|\mathfrak M=0\). Es sei nun \(r>0\), \(\alpha\) eine von \(0\) verschiedene Zeile aus \(\mathfrak A\). \(\alpha\) gehört, da der Grundmodul \(\overline{\mathfrak M}\) als Teiler von \(\mathfrak A\) vorausgesetzt ist, auch \(\overline{\mathfrak M}\) an. Man kann daher eine Zahl \(c\ne0\) so bestimmen, daß \(c\alpha\) zu \(\mathfrak M\) gehört, ferner eine Basis von \(\mathfrak A\), bestehend aus \(c\alpha\) und noch \(r\) Zeilen \(\alpha_1,\cdots,\alpha_r\) (Nr. 44). Dann wird aber
\[ (\mathfrak M,c\alpha)=\mathfrak M,\qquad (\mathfrak M,\alpha_1,\cdots,\alpha_r)=(\mathfrak M,c\alpha,\alpha_1,\cdots,\alpha_r)=(\mathfrak M,\mathfrak A),\]
und die Minimalzahl von Zeilen, durch deren Adjunktion zu \(\mathfrak M\) man \((\mathfrak M,\mathfrak A)\) erhalten kann, ist also \(\leq r\); w. z. b. w.

46. Es sei \(\operatorname{Rg.}\mathfrak A|\mathfrak M=0\), \(\operatorname{Rg.}\mathfrak B|\mathfrak M=0\). Dann beweisen wir:

\emph{Ist \(\mathfrak A\) Teiler von \(\mathfrak B\), so ist}
\[\operatorname{St.}\mathfrak B|\mathfrak M\leq\operatorname{St.}\mathfrak A|\mathfrak M. \tag{76}\]
Das ist selbstverständlich im Falle \(\operatorname{St.}\mathfrak B|\mathfrak M=0\); wir nehmen also jetzt \(\operatorname{St.}\mathfrak B|\mathfrak M>0\) an. Dann ist \(\mathfrak M\) nicht Teiler von \(\mathfrak B\), also auch nicht Teiler von \(\mathfrak A\), mithin \(\operatorname{St.}\mathfrak A|\mathfrak M>0\). Setzen wir nun
\[\begin{cases} \operatorname{St.}\mathfrak A|\mathfrak M=s,& \operatorname{St.}\mathfrak B|\mathfrak M=t,\\ (\mathfrak A,\mathfrak M)=\mathfrak A',& (\mathfrak B,\mathfrak M)=\mathfrak B',\end{cases} \tag{77}\]
so wird
\[\begin{cases} \operatorname{Rg.}\mathfrak A'|\mathfrak M=0,& \operatorname{Rg.}\mathfrak B'|\mathfrak M=0,\\ \operatorname{St.}\mathfrak A'|\mathfrak M=s,& \operatorname{St.}\mathfrak B'|\mathfrak M=t \end{cases} \tag{78}\]
und \(\mathfrak A'\) Teiler von \(\mathfrak B'\). Es sei nun (Nr. 42)
\[ \alpha_1,\cdots,\alpha_s \]
eine Basis von \(\mathfrak A'|\mathfrak M\),
\[ \beta'_1,\cdots,\beta'_t \]
eine Basis von \(\mathfrak B'|\mathfrak M\). Dann bestehen, da die Zeilen \(\beta'_1,\cdots,\beta'_t\) auch dem Modul \(\mathfrak A'\) angehören, \(t\) Kongruenzen
\[ \beta'_i\equiv\sum_{k=1}^sc_{ik}\alpha_k\quad\operatorname{mod.}\mathfrak M \qquad(i=1,\cdots,t); \]
und wenn wir
\[\sum_{k=1}^sc_{ik}\alpha_k=\beta_i \qquad(i=1,\cdots,t) \tag{79}\]

\NFolio{12}{311}setzen, so folgt aus den Kongruenzen \(\beta_i\equiv\beta'_i \quad\operatorname{mod.}\mathfrak M\) und dem Umstande, daß \(\mathfrak B'\) Teiler von \(\mathfrak M\) ist, daß auch die Zeilen
\[ \beta_1,\cdots,\beta_t \]
dem Modul \(\mathfrak B'\) angehören, und daß sie eine Basis von \(\mathfrak B'|\mathfrak M\) bilden. Setzen wir daher
\[ \operatorname{Md.}(\beta_1,\cdots,\beta_t)=\mathfrak B'',\]
so wird
\[\quad (\mathfrak M,\mathfrak B'')=(\mathfrak M,\beta_1,\cdots,\beta_t)=\mathfrak B', \tag{80}\]
und es ist \(\mathfrak B''\) durch \(\mathfrak B'\), somit auch durch \(\overline{\mathfrak M}\) teilbar. Aus (80), (78) folgt weiter
\[ \operatorname{St.}\mathfrak B''|\mathfrak M=\operatorname{St.}\mathfrak B'|\mathfrak M=t,\]
also wegen (75)
\[ t\leq\operatorname{Rg.}\mathfrak B''. \]
Da nun aber die Basiszeilen \(\beta_1,\cdots,\beta_t\) von \(\mathfrak B''\) nach (79) aus den \(s\) Zeilen \(\alpha_1,\cdots,\alpha_s\) komponierbar sind, so kann \(\operatorname{Rg.}\mathfrak B''\) nicht \(>s\) sein, und wir erhalten
\[ t\leq s,\]
w. z. b. w.

47. Es sei \(\mathfrak A\) ein Modul vom Grade \(n\), \(\mathfrak m\) ein von \(0\) verschiedenes Ideal. Dann ist \(n=\operatorname{Rg.}\mathfrak m \mathfrak E_n=\operatorname{Rg.}(\mathfrak A,\mathfrak m \mathfrak E_n)\), also nach (69) \(\operatorname{Rg.}\mathfrak A|\mathfrak m \mathfrak E_n=0\). Wir wollen jetzt die Zahl \(s=\operatorname{St.}\mathfrak A|\mathfrak m \mathfrak E_n\) bestimmen. Zu diesem Zweck bezeichnen wir mit \(\mathfrak e_k\) (\(k=1,\cdots\)) die Elementarteiler von \(\mathfrak A\), mit \(r\) die Anzahl derjenigen unter ihnen, die nicht durch \(\mathfrak m\) teilbar sind, stellen \(\mathfrak A\) in der Form
\[ \mathfrak A=(\mathfrak e_1 \overline{\sigma}_1,\cdots,\mathfrak e_n \overline{\sigma}_n) \]
so dar, daß \((\overline{\sigma}_1,\cdots,\overline{\sigma}_n)=\mathfrak E_n\) wird und setzen
\[ (\mathfrak A,\mathfrak m \mathfrak E_n)=\mathfrak A',\quad (\mathfrak e_k,\mathfrak m)=\mathfrak e'_k \qquad (k=1,\cdots,n). \]
Dann ist \(\mathfrak A'=(\mathfrak e'_1 \overline{\sigma}_1,\cdots,\mathfrak e'_n \overline{\sigma}_n)\) und hat die Elementarteiler \(\mathfrak e'_k\). Ist \(r=0\), also schon \(\mathfrak e_1\) durch \(\mathfrak m\) teilbar, so wird \(\mathfrak A'=\mathfrak m \mathfrak E_n\), \(\mathfrak A\) ein Vielfaches von \(\mathfrak m \mathfrak E_n\), also \(s=\operatorname{St.}\mathfrak A|\mathfrak m \mathfrak E_n=0\). Ist aber \(r>0\), so sind die ersten \(r\) Elementarteiler von \(\mathfrak A'\) echte Teiler von \(\mathfrak m\), die folgenden \(n-r\) gleich \(\mathfrak m\). Setzt man in diesem Falle
\[ (\mathfrak e'_1 \overline{\sigma}_1,\cdots,\mathfrak e'_r \overline{\sigma}_r)=\mathfrak A'',\]
so wird \(\operatorname{Rg.}\mathfrak A''=r\), \((\mathfrak A'',\mathfrak m \mathfrak E_n)=\mathfrak A'=(\mathfrak A,\mathfrak m \mathfrak E_n)\), mithin nach (74), (75)
\[ s=\operatorname{St.}\mathfrak A|\mathfrak m \mathfrak E_n=\operatorname{St.}\mathfrak A''|\mathfrak m \mathfrak E_n\leq\operatorname{Rg.}\mathfrak A''=r,\]
also \(s\leq r\).

Ist andererseits \(\alpha_1,\cdots,\alpha_s\) eine Basis von \(\mathfrak A|\mathfrak m \mathfrak E_n\), und wird
\[ \operatorname{Md.}(\alpha_1,\cdots,\alpha_s)=\mathfrak A''' \]
gesetzt, so folgt \((\mathfrak A''',\mathfrak m \mathfrak E_n)=(\mathfrak A,\mathfrak m \mathfrak E_n)=\mathfrak A'\). Nun ist aber \(\operatorname{Rg.}\mathfrak A'''\leq s\), von den Elementarteilern von \(\mathfrak A'''\) sind also höchstens \(s\) von \(0\) verschieden, \NFolio{12}{312}mithin von den Elementarteilern von \(\mathfrak A'=(\mathfrak A''',\mathfrak m\mathfrak E_n)\) höchstens \(s\) echte Teiler von \(\mathfrak m\). Da aber die Anzahl dieser Elementarteiler gleich \(r\) ist, so folgt jetzt \(r\leq s\). Somit ist \(s=r\), d. h.

\emph{Es ist \(\operatorname{St.}\mathfrak A|\mathfrak m\mathfrak E_n\) gleich der Anzahl der nicht durch \(\mathfrak m\) teilbaren Elementarteiler von \(\mathfrak A\).}

48. Es seien \(\mathfrak A,\mathfrak B\) Moduln vom Grade \(n\), \(\mathfrak A\) Teiler von \(\mathfrak B\). Es habe \(\mathfrak A\) die Elementarteiler \(\mathfrak a_k\), \(\mathfrak B\) die Elementarteiler \(\mathfrak b_k\) (\(k=1,\cdots\)). Dann ist \(\operatorname{Rg.}\mathfrak B\leq\operatorname{Rg.}\mathfrak A\) und mithin, wenn \(\mathfrak a_k=0\) ist, auch \(\mathfrak b_k=0\). Ist \(\mathfrak a_k\ne0\), so hat man (Nr. 46)
\[\operatorname{St.}\mathfrak B|\mathfrak a_k\mathfrak E_n\leq\operatorname{St.}\mathfrak A|\mathfrak a_k\mathfrak E_n. \tag{81}\]
Da nun von den Elementarteilern von \(\mathfrak A\) höchstens die \(k-1\) ersten nicht durch \(\mathfrak a_k\) teilbar sind, so ist nach Nr. 47 \(\operatorname{St.}\mathfrak A|\mathfrak a_k\mathfrak E_n\leq k-1\), und somit nach (81) die Anzahl der Elementarteiler von \(\mathfrak B\), welche nicht durch \(\mathfrak a_k\) teilbar sind, ebenfalls höchstens \(k-1\). Mithin ist \(\mathfrak b_k\) durch \(\mathfrak a_k\) teilbar. Also:

\emph{Ist der Modul \(\mathfrak B\) durch den Modul \(\mathfrak A\) teilbar, so ist jeder Elementarteiler von \(\mathfrak B\) durch den entsprechenden von \(\mathfrak A\) teilbar.}

49. \emph{Die Teilbarkeitsbedingungen.}

\emph{Für die Teilbarkeit des Rechtecks \(B\) durch das Rechteck \(A\) ist notwendig, daß jeder Elementarteiler von \(B\) durch den entsprechenden von \(\mathfrak A\) teilbar ist. Diese Bedingung ist auch hinreichend, falls \(\operatorname{Rg.}A\ne\operatorname{Rg.}B\), also \(\operatorname{Rg.}A>\operatorname{Rg.}B\) ist. Ist aber \(\operatorname{Rg.}A=\operatorname{Rg.}B=r\), so kommt noch eine Bedingung als notwendig und hinreichend hinzu: Es muß, wenn \(\mathfrak d_r\) und \(\mathfrak d'_r\) die \(r^{\text{ten}}\) Determinantenteiler von \(A\) und \(B\) bezeichnen, das (ganze) Ideal \(\mathfrak d'_r:\mathfrak d_r\) (wenigstens) \emph{einen} Teiler besitzen, welcher der Klasse \(\operatorname{Kkl.}B:\operatorname{Kkl.}A\) angehört.}

\emph{Beweis für die Notwendigkeit der angegebenen Bedingungen.} Es wird \(B\) als durch \(A\) teilbar, also das Bestehen einer Gleichung
\[B=PAQ \tag{82}\]
vorausgesetzt. Bezeichnen wir allgemein das aus einem Rechteck durch Vertauschung von Zeilen und Kolonnen hervorgehende Rechteck durch einen Stern, so folgt aus (82)
\[ B^*=Q^*(PA)^*. \]

Es ist \(\operatorname{Md.}PA\) durch \(\operatorname{Md.}A\), \(\operatorname{Md.}B^*\) durch \(\operatorname{Md.}(PA)^*\) und daher jeder Elementarteiler von \(PA\) durch den entsprechenden von \(A\), jeder Elementarteiler von \(B^*\) durch den entsprechenden von \((PA)^*\) teilbar. Da nun \(B^*\) dieselben Elementarteiler wie \(B\), \((PA)^*\) dieselben wie \(PA\) hat, so folgt: \emph{Jeder Elementarteiler von \(B\) ist durch den entsprechenden von \(A\) teilbar.}

\NFolio{12}{313}Es ist ferner
\[ \operatorname{Rg.}A\geq\operatorname{Rg.}PA\geq\operatorname{Rg.}B. \]
Setzen wir also jetzt \(\operatorname{Rg.}A=\operatorname{Rg.}B=r\) voraus, so wird auch \(\operatorname{Rg.}PA=r\). Daraus folgt
\[\operatorname{Zkl.}A=\operatorname{Zkl.}PA,\qquad \operatorname{Kkl.}PA=\operatorname{Kkl.}B. \tag{83}\]
Werden die \(r^{\text{ten}}\) Determinantenteiler von \(A\), \(PA\), \(B\) mit \(\mathfrak d\), \(\mathfrak d''\), \(\mathfrak d'\) bezeichnet, so ist \(\mathfrak d'\) durch \(\mathfrak d''\), \(\mathfrak d''\) durch \(\mathfrak d\) teilbar, \(\frac{\mathfrak d''}{\mathfrak d}\) ein Teiler von \(\frac{\mathfrak d'}{\mathfrak d}\), und es wird (Nr. 12)
\[\begin{aligned} \operatorname{Zkl.}A\cdot\operatorname{Kkl.}A&=\operatorname{Kl.}\mathfrak d,\\ \operatorname{Zkl.}PA\cdot\operatorname{Kkl.}PA&=\operatorname{Kl.}\mathfrak d'',\\ \operatorname{Zkl.}B\cdot\operatorname{Kkl.}B&=\operatorname{Kl.}\mathfrak d'. \end{aligned} \tag{84}\]
Aus (83), (84) folgt
\[ \operatorname{Kl.}\frac{\mathfrak d''}{\mathfrak d}=\operatorname{Kkl.}B : \operatorname{Kkl.}A,\]
d. h. \(\frac{\mathfrak d'}{\mathfrak d}\) besitzt innerhalb der Klasse \(\operatorname{Kkl.}B : \operatorname{Kkl.}A\) den Teiler \(\frac{\mathfrak d''}{\mathfrak d}\). Damit ist gezeigt, daß die angegebenen Bedingungen notwendig sind.

\emph{Beweis, daß die angegebenen Bedingungen hinreichend sind.}

Es seien \(\mathfrak a_k\), \(\mathfrak d_k\) die Elementar- und Determinantenteiler von \(A\), \(\mathfrak b_k\), \(\mathfrak d'_k\) die Elementar- und Determinantenteiler von \(B\) (\(k=1,2,\cdots\)). Es sei ferner
\[ \operatorname{Rg.}A=r,\quad \operatorname{Rg.}B=r',\]
\[ \operatorname{Kkl.}A=\varkappa,\quad \operatorname{Kkl.}B=\varkappa'. \]
Jetzt wird vorausgesetzt, daß \(\mathfrak a_k\) in \(\mathfrak b_k\) aufgeht, woraus zunächst folgt, daß \(r\geq r'\) und \(\frac{\mathfrak d'_r}{\mathfrak d_r}\) ein ganzes Ideal ist. Es wird ferner vorausgesetzt, daß entweder \(r>r'\) ist, oder daß \(r=r'\) ist und \(\frac{\mathfrak d'_r}{\mathfrak d_r}\) innerhalb der Klasse \(\varkappa' : \varkappa\) einen Teiler besitzt. Unter diesen Voraussetzungen ist nachzuweisen, daß \(B\) durch \(A\) teilbar ist.

\emph{Erster Fall:} \(r>r'\).

Wir wählen \(r\) Ideale \(\mathfrak q_1,\cdots,\mathfrak q_r\) so aus, daß
\[\operatorname{Kl.}\mathfrak q_1\cdot\mathfrak q_2\cdots\mathfrak q_{r'}=\operatorname{Kl.}\mathfrak d'_r:\varkappa',\Sic{12-6}\qquad \operatorname{Kl.}\mathfrak q_1\cdot\mathfrak q_2\cdots\mathfrak q_r=\operatorname{Kl.}\mathfrak d_r:\varkappa \tag{85}\]
wird. Sodann nehmen wir eine natürliche Zahl \(n>r\) und \(r\) Zeilen \(n^{\text{ten}}\) Grades \(\sigma_1,\cdots,\sigma_r\) so an, daß \(\mathfrak q_k\) der größte Faktor von \(\sigma_k\) (\(k=1,\cdots,r\)) und \(\mathfrak q_1\cdot \mathfrak q_2 \cdots \mathfrak q_r\) der \(r^{\text{te}}\) Determinantenteiler des aus den Zeilen \(\sigma_1,\cdots,\sigma_r\) gebildeten Rechtecks wird. Dann gehören die Moduln
\[ \mathfrak M=\operatorname{Md.}(\sigma_1,\cdots,\sigma_r),\quad \mathfrak N=\operatorname{Md.}(\sigma_1,\cdots,\sigma_{r'}) \]
der Hauptklasse an, und es ist (Nr. 38)
\[ \overline{\mathfrak M}=\operatorname{Md.}\Sic{12-7}(\overline{\sigma}_1,\cdots,\overline{\sigma}_r),\quad \overline{\mathfrak N}=(\overline{\sigma}_1,\cdots,\overline{\sigma}_{r'}),\]
\[ \mathfrak M=\operatorname{Md.}\Sic{12-7}(\mathfrak q_1\overline{\sigma}_1,\cdots,\mathfrak q_r\overline{\sigma}_r),\quad \mathfrak N=(\mathfrak q_1\overline{\sigma}_1,\cdots,\mathfrak q_{r'}\overline{\sigma}_{r'}). \] \NFolio{12}{314}Setzen wir jetzt
\[\mathfrak A'=(\mathfrak a_1\overline{\sigma}_1,\cdots,\mathfrak a_r\overline{\sigma}_r),\quad \mathfrak B'=(\mathfrak b_1\overline{\sigma}_1,\cdots,\mathfrak b_{r'}\overline{\sigma}_{r'}), \tag{86}\]
und bezeichnen wir mit \(A'\) eine Basis von \(\mathfrak A'\), mit \(B'\) eine Basis von \(\mathfrak B'\), so findet (Nr. 39b)) zwischen \(A\) und \(A'\) sowie zwischen \(B\) und \(B'\) Übereinstimmung in den Elementarteilern statt. Es wird ferner (Nr. 39a)) \(\overline{\mathfrak A'}=\overline{\mathfrak M}\), \(\overline{\mathfrak B'}=\overline{\mathfrak N}\), daher (Nr. 39f) und Gl. (85))
\[ \operatorname{Kkl.}A'=\operatorname{Kl.}\mathfrak A'=\operatorname{Kl.}\mathfrak A':\operatorname{Kl.}\mathfrak M=\operatorname{Kl.}\mathfrak d_r:\operatorname{Kl.}\mathfrak q_1\cdot\mathfrak q_2\cdots\mathfrak q_r=\varkappa=\operatorname{Kkl.}A \]
und ebenso \(\operatorname{Kkl.}B'=\varkappa'=\operatorname{Kkl.}B\). Da somit zwischen \(A\) und \(A'\) sowie zwischen \(B\) und \(B'\) auch Übereinstimmung in der Kolonnenklasse stattfindet, so ist \(A\) mit \(A'\), \(B\) mit \(B'\) äquivalent, und da, wie die Gleichungen (86) erkennen lassen, \(\mathfrak B'=\operatorname{Md.}B'\) durch \(\mathfrak A'=\operatorname{Md.}A'\) und mithin \(B'\) durch \(A'\) teilbar ist, so ist \(B\) teilbar durch \(A\), w. z. b. w.

\emph{Zweiter Fall.}

Es sei jetzt \(r=r'\), \(\mathfrak t\) ein Teiler von \(\frac{\mathfrak d'_r}{\mathfrak d_r}\), \(\operatorname{Kl.}\mathfrak t=\frac{\varkappa'}{\varkappa}\).

Wir bezeichnen mit \(S\) jedes System von \(r\) Idealen
\[ \mathfrak c_1,\cdots,\mathfrak c_r, \]
welches folgenden Bedingungen genügt:

1. \(\mathfrak c_k\) (\(k=1,\cdots,r\)) ist durch \(\mathfrak a_k\) teilbar und geht in \(\mathfrak b_k\) auf,

2. \(\mathfrak c_k\) (\(k=1,\cdots,r-1\)) geht in \(\mathfrak c_{k+1}\) auf,

3. \(\mathfrak c_1\cdot \mathfrak c_2 \cdots \mathfrak c_r\) geht in \(\mathfrak d_r\cdot \mathfrak t\) auf.

Diesen Bedingungen wird genügt, wenn man \(\mathfrak c_1=\mathfrak a_1,\mathfrak c_2=\mathfrak a_2,\cdots,\mathfrak c_r=\mathfrak a_r\) setzt; es existieren also solche Systeme \(S\). Hat man nun irgend ein System \(S\), und ist das Produkt \(\mathfrak c_1\cdot \mathfrak c_2 \cdots \mathfrak c_r\) ein \emph{echter} Teiler von \(\mathfrak d_r\cdot \mathfrak t\), \(\mathfrak p\) ein Primideal, welches in \(\mathfrak d_r\cdot \mathfrak t\) öfter als in jenem Produkt enthalten ist, so geht \(\mathfrak p\) wenigstens in einem der Quotienten \(\frac{\mathfrak b_1}{\mathfrak c_1},\cdots,\frac{\mathfrak b_r}{\mathfrak c_r}\) auf. Ist dann \(\frac{\mathfrak b_m}{\mathfrak c_m}\) der letzte durch \(\mathfrak p\) teilbare unter diesen Quotienten, so erhält man, wie leicht zu sehen, aus dem vorliegenden System \(S\) ein neues, indem man \(\mathfrak c_m\) durch \(\mathfrak c_m\cdot \mathfrak p\) ersetzt. Ist auch in diesem neuen System \(S\) das Produkt ein echter Teiler von \(\mathfrak d_r\cdot \mathfrak t\), so kann man das Verfahren wiederholen. Man gelangt so schließlich zu einem System von \(r\) Idealen, welche den Bedingungen 1., 2. und der Gleichung
\[ \mathfrak c_1\cdot \mathfrak c_2 \cdots \mathfrak c_r=\mathfrak d_r\cdot \mathfrak t \]
genügen.

Wir stellen jetzt die beiden Moduln \(\mathfrak A=\operatorname{Md.}A\) und \(\mathfrak B=\operatorname{Md.}B^*\) in der Form
\[ \mathfrak A=(\mathfrak a_1\overline{\sigma}_1,\cdots,\mathfrak a_r\overline{\sigma}_r),\quad \mathfrak B=(\mathfrak b_1\overline{\tau}_1,\cdots,\mathfrak b_r\overline{\tau}_r) \]
dar, setzen
\[ \mathfrak C=(\mathfrak c_1\overline{\sigma}_1,\cdots,\mathfrak c_r\overline{\sigma}_r),\quad \mathfrak D=(\mathfrak c_1\overline{\tau}_1,\cdots,\mathfrak c_r\overline{\tau}_r) \] \NFolio{12}{315}und bezeichnen mit \(C\) eine Basis von \(\mathfrak C\), mit \(D\) eine Basis von \(\mathfrak D\). Dann ist \(\mathfrak C\) Vielfaches von \(\mathfrak A\), \(\mathfrak D\) Teiler von \(\mathfrak B\), also \(C\) durch \(A\), \(B^*\) durch \(D\) und mithin \(B\) durch \(D^*\) teilbar. Es bestehen ferner die Beziehungen
\[ \operatorname{Kl.}\mathfrak A=\operatorname{Kkl.}A=\varkappa,\qquad \operatorname{Zkl.}\mathfrak B=\operatorname{Zkl.}B^*=\operatorname{Kkl.}B=\varkappa',\]
\[ \overline{\mathfrak C}=\overline{\mathfrak A}=(\overline{\sigma},\cdots,\overline{\sigma}_r)\Sic{12-8},\qquad \overline{\mathfrak D}=\overline{\mathfrak B}=(\overline{\tau}_1,\cdots,\overline{\tau}_r). \]
Nach Nr. 39e) und f) wird daher
\[ \operatorname{Kkl.}C=\operatorname{Kl.}\mathfrak C=\operatorname{Kl.}\mathfrak A\cdot\frac{\operatorname{Kl.}\mathfrak C}{\operatorname{Kl.}\mathfrak A}=\varkappa\cdot\operatorname{Kl.}\frac{\mathfrak c_1\cdots\mathfrak c_r} {\mathfrak a_1\cdots\mathfrak a_r}=\varkappa\cdot\operatorname{Kl.}\frac{\mathfrak d_r\mathfrak t}{\mathfrak d_r}=\varkappa\cdot\operatorname{Kl.}\mathfrak t=\varkappa',\]
\[ \operatorname{Kkl.}D^*=\operatorname{Zkl.}D=\operatorname{Zkl.}\mathfrak D=\operatorname{Zkl.}\mathfrak B=\operatorname{Zkl.}B^*=\operatorname{Kkl.}B=\varkappa'. \]
Die Rechtecke \(C\) und \(D^*\) stimmen also in der Kolonnenklasse \(\varkappa'\) und in ihren Elementarteilern \(\mathfrak c_1,\cdots,\mathfrak c_r,0,0,\cdots\) überein, sie sind daher äquivalent; und da \(B\) durch \(D^*\), \(C\) durch \(A\) teilbar ist, so folgt: \(B\) ist teilbar durch \(A\), w. z. b. w.

\section*{§ 8. Ideale Systeme.}

50. Ideale Systeme. --- In Nr. 22 wurde die Addition zweier Zeilen \(n^{\text{ten}}\) Grades und die Multiplikation einer Zeile mit einer Zahl definiert. Auf Grund der dortigen Festsetzungen konstituieren die sämtlichen Zeilen \(n^{\text{ten}}\) Grades ein System \(\mathfrak S\) mit zwei Kompositionsarten, deren charakteristische Merkmale wir hier noch einmal zusammenstellen:

1. Irgend zwei gleiche oder verschiedene Elemente \(\alpha,\beta\) aus \(\mathfrak S\) bestimmen allemal wieder ein Element aus \(\mathfrak S\), das mit \(\alpha+\beta\) bezeichnet und die „Summe von \(\alpha\) und \(\beta\)“ genannt wird. Für diese Addition gelten das assoziative und das kommutative Gesetz. Es existiert ferner zu jedem Paare \(\alpha,\beta\) aus \(\mathfrak S\) ein und nur ein Element \(\gamma\) in \(\mathfrak S\), welches der Bedingung \(\beta+\gamma=\alpha\) genügt. Für \(\gamma\) wird auch \(\alpha-\beta\) geschrieben.

2. Irgend ein Element \(\alpha\) aus \(\mathfrak S\) bestimmt in Verbindung mit irgend einer ganzen Zahl \(a\) aus \(\mathfrak K\) ein Element aus \(\mathfrak S\), das mit \(a\cdot\alpha\) bezeichnet und das „Produkt von \(a\) und \(\alpha\)“ genannt wird. Dabei gelten die allgemeinen Gleichungen
\[ 1\cdot\alpha=\alpha,\qquad a\cdot(b\cdot\alpha)=(a\cdot b)\cdot\alpha,\]
\[ a\cdot(\alpha+\beta)=a\cdot\alpha+a\cdot\beta,\qquad (a+b)\cdot\alpha=a\cdot\alpha+b\cdot\alpha,\]
wo die griechischen Buchstaben Elemente aus \(\mathfrak S\), die lateinischen, wie auch stets im folgenden, ganze Zahlen aus \(\mathfrak K\) bezeichnen.

Wir nennen fortan „\emph{ideales (zum Körper \(\mathfrak K\) gehöriges) System}“ jedes System, für dessen Elemente zwei Kompositionsarten (Addition, Multiplikation mit einer ganzen Zahl aus \(\mathfrak K\)) festgesetzt sind, welche die unter 1. und 2. angegebenen Merkmale besitzen.

\NFolio{12}{316}Aus 1. folgt für jedes ideale System \(\mathfrak J\) die Existenz eines Elementes „0“, für welches die allgemeine Gleichung \(\alpha+0=0\)\Sic{12-9} gilt. Besteht \(\mathfrak J\) nur aus dem Element 0, so schreiben wir auch \(\mathfrak J=0\).

Aus Nr. 23 ist ersichtlich, daß jeder Modul ein ideales System ist, und daß die Moduln \(n^{\text{ten}}\) Grades die einzigen idealen Systeme sind, die man aus den Zeilen \(n^{\text{ten}}\) Grades bilden kann (sofern man die in Nr. 22 gegebenen Kompositionsregeln zugrunde legt). Im Falle \(n=1\) treten an die Stelle der Zeilen die einzelnen ganzen Zahlen aus \(\mathfrak K\); ein System ganzer Zahlen aus \(\mathfrak K\) ist in unserem Sinne ein ideales System, wenn es in dem gebräuchlichen Dedekindschen Sinne ein Ideal konstituiert.

51. Isomorphismus. --- Zwei ideale Systeme \(\mathfrak J\), \(\mathfrak J_1\) sollen „\emph{isomorph}“ oder „\emph{von gleichem Typus}“ heißen, wenn eine eineindeutige Beziehung zwischen ihnen möglich ist, welche die beiden Forderungen erfüllt:

1. Entsprechen den Elementen \(\alpha\), \(\beta\) aus \(\mathfrak J\) die Elemente \(\alpha_1\), \(\beta_1\) aus \(\mathfrak J_1\), so sollen auch \(\alpha+\beta\) und \(\alpha_1+\beta_1\) einander zugeordnet sein.

2. Sind \(\alpha\), \(\alpha_1\) entsprechende Elemente aus \(\mathfrak J\) und \(\mathfrak J_1\), und ist \(a\) eine beliebige ganze Zahl aus \(\mathfrak K\), so sollen auch \(a\cdot\alpha\) und \(a\cdot\alpha_1\) einander entsprechen.

In den vorangehenden Paragraphen haben wir eine Reihe auf Moduln bezüglicher Begriffe und Bezeichnungen eingeführt, deren Erklärung sich naturgemäß so gestalten läßt, daß sie für beliebige ideale Systeme eine Bedeutung hat. Insbesondere handelt es sich dabei um solche Eigenschaften eines idealen Systems, die dem Typus des Systems an sich zukommen, d. h. sich nicht ändern, wenn das System durch ein isomorphes ersetzt wird.

52. Ideale Teilsysteme. --- Ein Teilsystem \(\mathfrak T\) eines idealen Systems \(\mathfrak J\) kann wieder ein ideales System sein. Es ist hierfür erforderlich aber auch hinreichend, daß jedes „Vielfache“ \(a\cdot\alpha\) eines Elementes \(\alpha\) aus \(\mathfrak T\) (wo \(a\) irgend eine ganze Zahl aus \(\mathfrak K\) bezeichnet) und ebenso jede Summe von zwei Elementen aus \(\mathfrak T\) wiederum zu \(\mathfrak T\) gehört. Das System \(\mathfrak J\) rechnen wir mit zu seinen Teilsystemen. Ist \(\mathfrak J\) ein Modul, so sind die idealen Teilsysteme identisch mit den Vielfachen des Moduls. Durch eine isomorphe Beziehung zwischen zwei idealen Systemen wird zugleich jedes ideale Teilsystem des einen auf ein ideales Teilsystem des andern isomorph bezogen.

Bezeichnet \(S\) ein System von endlich- oder unendlichvielen idealen Systemen, die alle Teilsysteme eines und desselben idealen Systems \(\mathfrak J\) sind, so stellt das System \(\mathfrak B\) aller den Systemen aus \(S\) gemeinsamen Elemente wieder ein ideales System dar. Sind die idealen Systeme aus \(S\) Moduln \(n^{\text{ten}}\) Grades, also Teilsysteme von \(\mathfrak E_n\), so ist \(\mathfrak B\) ihr kleinstes gemeinsames Vielfaches. Ist \(\mathfrak S\) ein ideales oder nicht ideales Teilsystem des idealen \NFolio{12}{317}Systems \(\mathfrak J\), \(S\) das System aller derjenigen idealen Teilsysteme von \(\mathfrak J\), welche \(\mathfrak S\) als Teilsystem enthalten, \(\mathfrak T\) das System derjenigen Elemente, die allen Systemen aus \(S\) gemein sind, so stellt \(\mathfrak T\) das kleinste \(\mathfrak S\) enthaltende ideale Teilsystem von \(\mathfrak J\) dar. Besteht \(\mathfrak S\) aus endlichvielen Elementen
\[ \alpha_1,\cdots,\alpha_m,\]
so muß \(\mathfrak T\) alle Elemente von der Form
\[c_1 \alpha_1+\cdots+c_m \alpha_m \tag{87}\]
enthalten, wo für \(c_1,\cdots,c_m\) alle ganzen Zahlen aus \(\mathfrak K\) zu setzen sind. Andererseits bilden, wie man sofort sieht, die sämtlichen Elemente von der Form (87) ein ideales System, woraus folgt, daß \(\mathfrak T\) mit diesen Elementen auch erschöpft ist. Ist \(\mathfrak J\), also auch \(\mathfrak T\), ein Modul, so stellen \(\alpha_1,\cdots,\alpha_m\) eine Basis von \(\mathfrak J\) dann und nur dann dar, wenn \(\mathfrak T\) mit \(\mathfrak J\) identisch ist. Wir werden daher in Verallgemeinerung unserer früheren Definition (Nr. 25) ein Teilsystem \(\mathfrak S\) eines idealen Systems \(\mathfrak J\) dann als eine Basis von \(\mathfrak J\) bezeichnen, wenn es kein ideales Teilsystem von \(\mathfrak J\) außer \(\mathfrak J\) selbst gibt, das alle Elemente von \(\mathfrak S\) enthält. Enthält das ideale System \(\mathfrak J\) die idealen Teilsysteme \(\mathfrak A^{(1)},\cdots,\mathfrak A^{(k)}\), und bezeichnet \(\mathfrak T\) das System aller Elemente von der Form
\[ \alpha_1+\cdots+\alpha_k,\]
wo \(\alpha_i\) (\(i=1,\cdots,k\)) jedes Element aus \(\mathfrak A^{(i)}\) bedeutet, so überzeugt man sich sofort, daß \(\mathfrak T\) selbst ein ideales System ist, daß \(\mathfrak A^{(1)},\cdots,\mathfrak A^{(k)}\) Teilsysteme von \(\mathfrak T\) sind, und daß jedes ideale Teilsystem von \(\mathfrak J\), welches \(\mathfrak A^{(1)},\cdots,\mathfrak A^{(k)}\) enthält, auch \(\mathfrak T\) enthalten muß. \(\mathfrak T\) ist also das kleinste \(\mathfrak A^{(1)},\cdots,\mathfrak A^{(k)}\) enthaltende ideale Teilsystem von \(\mathfrak J\). Wir setzen
\[ \mathfrak T=(\mathfrak A^{(1)},\cdots,\mathfrak A^{(k)}),\]
wie wir dies für den Fall, daß \(\mathfrak A^{(1)},\cdots,\mathfrak A^{(k)}\) Moduln gleichen Grades sind, \(\mathfrak T\) also ihren größten gemeinsamen Teiler vorstellt, schon in Nr. 35 getan haben.

Ist \(\mathfrak J\) ein ideales System, \(\mathfrak m\) ein Ideal, so verstehen wir unter \(\mathfrak m\cdot\mathfrak J\) das kleinste ideale Teilsystem von \(\mathfrak J\), welches alle Elemente von der Form \(m \alpha\) enthält, wo für \(\alpha\) jedes Element aus \(\mathfrak J\), für \(m\) jede durch \(\mathfrak m\) teilbare Zahl zu setzen ist. Diese Bezeichnung haben wir schon früher (Nr. 36) für den speziellen Fall, daß \(\mathfrak J\) einen Grundmodul vorstellt, eingeführt. Man erkennt leicht, daß die jetzt gegebene allgemeine Definition mit der früheren im Einklang ist.

53. Kongruenzen und Restklassensysteme. --- Es sei \(\mathfrak M\) ein ideales Teilsystem des idealen Systems \(\mathfrak J\). Dann nennen wir in Übereinstimmung mit Nr. 23 zwei Elemente \(\alpha,\beta\) aus \(\mathfrak J\) „\emph{kongruent modulo \(\mathfrak M\)}“, wenn ihre Differenz dem System \(\mathfrak M\) angehört. Alle einem Elemente kongruenten \NFolio{12}{318}Elemente sind auch untereinander kongruent. Hieraus ergibt sich die Möglichkeit, die Elemente von \(\mathfrak J\) zu Klassen kongruenter Elemente sog. „\emph{Restklassen}“ zusammenzufassen. Man überzeugt sich dann leicht von der Richtigkeit der folgenden Behauptungen:

1) Durchläuft \(\alpha\) alle Elemente einer Restklasse \(\Alpha\), \(\beta\) alle Elemente einer Restklasse \(\Beta\), so gehört \(\alpha+\beta\) beständig einer und derselben Restklasse an;

2) Durchläuft \(\alpha\) alle Elemente einer Restklasse \(\Alpha\), und bezeichnet \(a\) eine feste Zahl, so gehört \(a\cdot\alpha\) beständig einer und derselben Restklasse an.

Wir bezeichnen im ersten Falle die von \(\alpha+\beta\) durchlaufene Restklasse mit \(\Alpha+\Beta\), im zweiten die von \(a\cdot\alpha\) durchlaufene mit \(a\cdot\Alpha\).

Nachdem wir so für das System der Restklassen die Addition und die Multiplikation mit einer Zahl festgesetzt haben, erkennen wir:

3) Das System der mod. \(\mathfrak M\) genommenen Restklassen des idealen Systems \(\mathfrak J\) ist selbst ein ideales System.

Wir bezeichnen dieses ideale System mit \(\mathfrak J|\mathfrak M\).

Es sei weiter \(\mathfrak A\) ein ideales Teilsystem von \(\mathfrak J\); dann bilden diejenigen mod. \(\mathfrak M\) genommenen Restklassen, welche Elemente aus \(\mathfrak A\) enthalten, ein Teilsystem von \(\mathfrak J|\mathfrak M\) und zwar, wie man sofort sieht, ein ideales. Wir bezeichnen dasselbe mit \(\mathfrak A|\mathfrak M\). Ist \(\mathfrak B\) ein ideales System, welches in \(\mathfrak J\) enthalten ist und \(\mathfrak A\) enthält, so ist \(\mathfrak A|\mathfrak M\) Teilsystem von \(\mathfrak B|\mathfrak M\). Dies trifft z. B. zu, wenn wir \(\mathfrak B=(\mathfrak A,\mathfrak M)\) nehmen. Da aber jedes Element von \((\mathfrak A,\mathfrak M)\) auf die Form \(\alpha+\mu\) gebracht werden kann, wo \(\alpha\) zu \(\mathfrak A\), \(\mu\) zu \(\mathfrak M\) gehört, und somit einer Restklasse angehört, welche auch das Element \(\alpha\) aus \(\mathfrak A\) enthält, so wird \((\mathfrak A,\mathfrak M)|\mathfrak M\) mit \(\mathfrak A|\mathfrak M\) identisch.

54. Durch die letzten Festsetzungen hat das Symbol \(\mathfrak A|\mathfrak M\), welches früher bei Moduln nur in den Verbindungen „Basis von \(\mathfrak A|\mathfrak M\)“, „\(\operatorname{Rg.}\mathfrak A|\mathfrak M\)“ und „\(\operatorname{St.}\mathfrak A|\mathfrak M\)“ vorgekommen war, eine selbständige Bedeutung erhalten, und zwar in allen Fällen, in denen \(\mathfrak A\) und \(\mathfrak M\) ideale Teilsysteme desselben idealen Systems \(\mathfrak J\) sind.

Bezeichnet man mit \(R(\sigma)\) die modulo \(\mathfrak M\) genommene Restklasse, zu welcher das Element \(\sigma\) aus \(\mathfrak J\) gehört, so kann statt einer Kongruenz von der Form
\[ c_1 \sigma_1+\cdots+c_m \sigma_m\equiv0 \quad\operatorname{mod.}\mathfrak M \]
auch die Gleichung
\[ c_1 R(\sigma_1)+\cdots+c_m R(\sigma_m)=0 \]
geschrieben werden, und umgekehrt. Sind \(\alpha_1,\cdots,\alpha_m\) Elemente von \(\mathfrak A\), also \(R(\alpha_1),\cdots,R(\alpha_m)\) Elemente von \(\mathfrak A|\mathfrak M\), und besteht für jedes Element \(\alpha\) aus \(\mathfrak A\) eine Kongruenz
\[ \alpha\equiv c_1 \alpha_1+\cdots+c_m \alpha_m \quad\operatorname{mod.}\mathfrak M, \] \NFolio{12}{319}so besteht für jedes Element \(R(\alpha)\) aus \(\mathfrak A|\mathfrak M\) eine Gleichung
\[ R(\alpha)=c_1 R(\alpha_1)+\cdots+c_m R(\alpha_m). \]
Für den Fall, daß es sich um Moduln handelt, haben wir in Nr. 42 \(\alpha_1,\cdots,\alpha_m\) als eine Basis von \(\mathfrak A|\mathfrak M\) bezeichnet, während nach der allgemeinen in Nr. 52 gegebenen Definition nicht das System \(\alpha_1,\cdots,\alpha_m\) sondern das System \(R(\alpha_1),\cdots,R(\alpha_m)\) als Basis von \(\mathfrak A|\mathfrak M\) anzusehen ist. Abgesehen von dieser geringfügigen Modifikation aber finden sich beide Erklärungen in Übereinstimmung.

Um ferner den Rangbegriff im Einklang mit den früheren Erklärungen (Nr. 24 und Nr. 43) auf beliebige ideale Systeme auszudehnen, setzen wir fest, daß \(\operatorname{Rg.}\mathfrak J=r\) die kleinste Zahl von der Beschaffenheit bezeichnen soll, daß für irgend welche \(r+1\) Elemente \(\alpha_1,\cdots,\alpha_{r+1}\) aus \(\mathfrak J\) allemal eine Gleichung
\[ c_1 \alpha_1+\cdots+c_{r+1} \alpha_{r+1}=0 \]
besteht, in der nicht alle Koeffizienten verschwinden. Doch ist hierbei zu bemerken, daß eine solche Zahl nicht immer existiert; es kann sein, daß man in \(\mathfrak J\) Elemente in beliebig großer Anzahl angeben kann, zwischen denen keine Gleichung stattfindet. Dann nennen wir \(\mathfrak J\) ein ideales System von unendlichem Range.

Endlich ist für ideale Systeme vom Range 0 der Begriff der Stufe in Übereinstimmung mit Nr. 45 zu definieren. Dies geschieht, indem wir \(\operatorname{St.}\mathfrak J=s\) setzen, falls das ideale System \(\mathfrak J\), dessen Rang = 0 vorausgesetzt ist, eine Basis von \(s\), aber keine von weniger als \(s\) Elementen besitzt. Dabei ist aber der Fall, daß \(\mathfrak J=0\) ist (d. h. nur aus dem Element 0 besteht) auszunehmen. In diesem Falle ist auch \(\operatorname{St.}\mathfrak J=0\) zu setzen. Existiert keine Basis von endlichvielen Elementen, so werde \(\mathfrak J\) als ein \emph{System von unendlicher Basis} bezeichnet.

55. Ordnung eines Elementes. --- Es liege ein ideales System \(\mathfrak J\) vor. Ist dann \(\alpha\) ein Element aus \(\mathfrak J\), und wird die Gleichung \(x\cdot\alpha=0\) durch \(a\) und \(b\) befriedigt, so folgt \((a+b)\alpha=a\alpha+b\alpha=0+0=0\); es ist also auch \(a+b\) eine Lösung der Gleichung \(x\cdot\alpha=0\). Ebenso folgt für jedes \(c\) \((ca)\cdot\alpha=c\cdot(a\alpha)=c\cdot0=0\). Hieraus ist zu ersehen, daß die Lösungen der Gleichung \(x\cdot\alpha=0\) ein Ideal \(\mathfrak a\) konstituieren. \(\mathfrak a\) soll die „\emph{Ordnung}“ des Elementes \(\alpha\) heißen. Die Ordnung ist 0, wenn die Gleichung \(x\cdot\alpha=0\) nur durch \(x=0\) befriedigt wird. Das Element 0 ist das einzige von der Ordnung 1.

Hat \(\alpha\) die Ordnung 0, und ist \(c\) von 0 verschieden, so ist
\[ x\cdot(c\alpha)=(xc)\cdot\alpha \]
nur 0 für \(xc=0\), d. h. für \(x=0\); \(c\alpha\) hat also auch die Ordnung 0. Nehmen wir aber an, die Ordnung von \(\alpha\) sei \(\mathfrak a\ne0\) und \(c\) beliebig. Dann \NFolio{12}{320}ist für das Bestehen der Gleichung \(x\cdot(c\alpha)=0\) notwendig und hinreichend, daß \(xc\) durch \(\mathfrak a\), also \(x\) durch \(\frac{\mathfrak a}{(c,\mathfrak a)}\) teilbar ist. Wir sehen also:

a) \emph{Ist die Ordnung \(\mathfrak a\) des Elementes \(\alpha\) von \(0\) verschieden, so ist die Ordnung von \(c\alpha\) gleich \(\frac{\mathfrak a}{(c,\mathfrak a)}\), also ein Teiler von \(\mathfrak a\), und somit ebenfalls von \(0\) verschieden.}

Sind die Ordnungen \(\mathfrak a,\mathfrak b\) zweier Elemente \(\alpha,\beta\) von \(0\) verschieden, und bezeichnet \(\mathfrak c\) das kleinste gemeinsame Vielfache von \(\mathfrak a\) und \(\mathfrak b\), \(c\) irgend eine durch \(\mathfrak c\) teilbare Zahl, so wird \(c\alpha=0\), \(c\beta=0\), also auch \(c\cdot(\alpha+\beta)=0\). Daraus folgt aber, daß die Ordnung von \(\alpha+\beta\) ein Teiler von \(\mathfrak c\) ist. Ist ferner \(x\) irgend eine Lösung der Gleichung \(x\cdot(\alpha+\beta)=0\), so folgt aus \(x\alpha=-x\beta\), daß \(x\alpha\) und \(x\beta\) gleiche Ordnung haben. Nach a) geht aber die Ordnung von \(x\alpha\) in \(\mathfrak a\), die von \(x\beta\) in \(\mathfrak b\) auf. Werden daher jetzt \(\mathfrak a\) und \(\mathfrak b\) als teilerfremd vorausgesetzt, so haben \(x\alpha\) und \(x\beta\) die Ordnung \(1\), d. h. es ist \(x\alpha=0\), \(x\beta=0\), und mithin ist \(x\) durch \(\mathfrak a\) und \(\mathfrak b\) und somit durch \(\mathfrak c=\mathfrak a\mathfrak b\) teilbar. Dies besagt aber, daß die Ordnung von \(\alpha+\beta\) durch \(\mathfrak c\) teilbar ist, und da sie oben als Teiler von \(\mathfrak c\) erwiesen wurde, so muß sie \(=\mathfrak c\) sein. Also:

b) \emph{Sind die Ordnungen \(\mathfrak a,\mathfrak b\) von \(\alpha\) und \(\beta\) von \(0\) verschieden, und ist \(\mathfrak c\) das kleinste gemeinsame Vielfache von \(\mathfrak a\) und \(\mathfrak b\), so ist die Ordnung von \(\alpha+\beta\) ein Teiler von \(\mathfrak c\), also ebenfalls von \(0\) verschieden. Die Ordnung von \(\alpha+\beta\) ist \(\mathfrak a\cdot\mathfrak b\), wenn \(\mathfrak a\) und \(\mathfrak b\) relativ prim sind.}

Natürlich kann man diesen Satz durch mehrmalige Anwendung seiner selbst auf Summen von beliebig vielen Elementen ausdehnen.

Ist die Ordnung \(\mathfrak a\) eines Elementes \(\alpha\) von \(0\) verschieden, \(\mathfrak p\) ein beliebiges Primideal, \(\mathfrak p^e\) \((e\geq0)\) die höchste in \(\mathfrak a\) enthaltene Potenz von \(\mathfrak p\), \(\mathfrak a=\mathfrak p^e\cdot\mathfrak b\), also \(\mathfrak p^e\) zu \(\mathfrak b\) relativ prim, so haben die Kongruenzen
\[x\equiv1\pmod{\mathfrak p^e},\qquad x\equiv0\pmod{\mathfrak b} \tag{88}\]
genau eine gemeinsame Lösung modulo \(\mathfrak a\). Bezeichnen also \(x=c\), \(x=c'\) Lösungen von (88), so ist \((c-c')\cdot\alpha=0\), \(c\alpha=c'\alpha\). Durch \(\alpha\) und das Primideal \(\mathfrak p\) wird also eindeutig ein Element \(c\alpha\) bestimmt, wenn wir verfügen, daß \(c\) den Kongruenzen (88) genügen soll. Wir bezeichnen dieses Element mit \(\alpha_{\mathfrak p}\). Aus \((c,\mathfrak p^e)=1\), \((c,\mathfrak b)=\mathfrak b\) folgt \((c,\mathfrak a)=\mathfrak b\), und es ist daher nach a)
\[ \frac{\mathfrak a}{(c,\mathfrak a)}=\frac{\mathfrak a}{\mathfrak b}=\mathfrak p^e \]
die Ordnung von \(\alpha_{\mathfrak p}\).

Geht \(\mathfrak p\) in \(\mathfrak a\) nicht auf, so wird \(\mathfrak p^e=1\), also \(\alpha_{\mathfrak p}=0\). Daraus folgt, daß der unter der Form einer unendlichen Summe geschriebene Ausdruck
\[ \sum_{\mathfrak p}\alpha_{\mathfrak p},\] \NFolio{12}{321}worin \(\mathfrak p\) alle Primideale durchlaufen soll, tatsächlich nur eine endliche Summe darstellt. Es wird, wenn
\[ \mathfrak a=\mathfrak p_1^{e_1}\cdot\mathfrak p_2^{e_2}\cdots\mathfrak p_l^{e_l} \]
die Zerlegung von \(\mathfrak a\) in Potenzen verschiedener Primfaktoren angibt,
\[\sum_{\mathfrak p}\alpha_{\mathfrak p}=\sum_{i=1}^l\alpha_{\mathfrak p_i}. \tag{89}\]
Dabei können wir
\[\alpha_{\mathfrak p_i}=c_i\alpha \tag{90}\]
setzen, wo \(c_i\) den Kongruenzen
\[c_i\equiv1\pmod{\mathfrak p_i^{e_i}},\qquad c_i\equiv0\pmod{\mathfrak p_k^{e_k}} \quad(i,k=1,\cdots,l;\ i\ne k) \tag{91}\]
genügt. Aus (89), (90), (91) folgt:
\[ \sum_{\mathfrak p}\alpha_{\mathfrak p}=\left(\sum_{i=1}^lc_i\right)\cdot\alpha,\qquad \sum_{i=1}^lc_i\equiv c_k\equiv1\pmod{\mathfrak p_k^{e_k}} \quad(k=1,\cdots,l),\]
hieraus
\[ \sum_{i=1}^lc_i\equiv1\pmod{\mathfrak a},\qquad \left(\sum_{i=1}^lc_i\right)\cdot\alpha=\alpha,\]
also
\[ \sum_{\mathfrak p}\alpha_{\mathfrak p}=\alpha. \]
Wir nennen ein Element \emph{primär}, wenn seine Ordnung eine Primidealpotenz ist, und die Elemente \(\alpha_{\mathfrak p}\) die \emph{primären Komponenten} von \(\alpha\). Dann können wir die letzten Ergebnisse so aussprechen:

c) \emph{Jedes Element \(\alpha\) von nicht verschwindender Ordnung ist gleich der Summe seiner primären Komponenten \(\alpha_{\mathfrak p}\). Die Ordnung von \(\alpha_{\mathfrak p}\) ist gleich der höchsten in der Ordnung von \(\alpha\) aufgehenden Potenz von \(\mathfrak p\).}

56. Aus den idealen Systemen sind zwei ausgezeichnete Gattungen hervorzuheben, die in einem gewissen Gegensatz zueinander stehen:

1) \emph{Die Systeme vom Range \(0\);} sie sind dadurch charakterisiert, daß keines ihrer Elemente die Ordnung \(0\) hat;

2) \emph{diejenigen Systeme, bei denen mit Ausnahme des Elementes \(0\) jedes Element die Ordnung \(0\) hat.}

Ein System, das nur aus dem Nullelement besteht, ist beiden Gattungen zuzurechnen.

Aus Nr. 55, a) und b) folgt unmittelbar:

a) \emph{Diejenigen Elemente eines idealen Systems \(\mathfrak J\), deren Ordnung \(\ne0\) ist, bilden ein ideales Teilsystem von \(\mathfrak J\).}

Wir wollen dieses ausgezeichnete Teilsystem stets durch Beifügung eines Striches, in unserem Falle also durch \(\mathfrak J'\) bezeichnen.

\NFolio{12}{322}Betrachten wir jetzt das ideale System \(\mathfrak J|\mathfrak J'\). Irgend ein Element aus \(\mathfrak J|\mathfrak J'\) kann in der Form \(R(\alpha)\) geschrieben werden, wo \(\alpha\) ein Element aus \(\mathfrak J\) und \(R(\alpha)\) die zugehörige Restklasse mod. \(\mathfrak J'\) bedeutet. Ist \(R(\alpha)\ne0\), so gehört \(\alpha\) nicht zu \(\mathfrak J'\), hat also die Ordnung 0. Daher hat für \(c\ne0\) auch \(c\alpha\) die Ordnung 0 (Nr. 55), ist also auch kein Element von \(\mathfrak J'\). Daraus folgt \(cR(\alpha)=R(c\alpha)\ne0\). Damit ist gezeigt, daß die Gleichung \(x\cdot R(\alpha)=0\) nur die Lösung \(x=0\) besitzt, d. h. daß \(R(\alpha)\) die Ordnung 0 hat. Also:

b) \emph{In \(\mathfrak J|\mathfrak J'\) hat jedes von 0 verschiedene Element die Ordnung 0.}

Es sind demnach \(\mathfrak J'\) und \(\mathfrak J|\mathfrak J'\) Systeme der unter 1) und 2) gekennzeichneten Gattungen.

Ein ideales System heiße \emph{primär}, wenn die Ordnungen aller seiner Elemente Potenzen eines und desselben Primideals \(\mathfrak p\) sind. Aus Nr. 55, a), b) folgt, daß diejenigen Elemente von \(\mathfrak J\) oder --- was auf dasselbe hinauskommt --- von \(\mathfrak J'\), deren Ordnung eine Potenz eines gegebenen Primideals \(\mathfrak p\) ist, ein ideales System bilden. Wir bezeichnen es mit \(\mathfrak J'_{\mathfrak p}\) und nennen es eine \emph{primäre Komponente von \(\mathfrak J'\)}. Ist \(\alpha\) Element von \(\mathfrak J'\), so ist \(\alpha_{\mathfrak p}\) Element von \(\mathfrak J'_{\mathfrak p}\), und die Gleichung \(\alpha=\sum_{\mathfrak p}\alpha_{\mathfrak p}\) zeigt, daß man jedes Element von \(\mathfrak J'\) als eine Summe darstellen kann, deren einzelne Glieder den einzelnen Komponenten \(\mathfrak J'_{\mathfrak p}\) angehören. Eine solche Darstellung ist nur auf eine Weise möglich. Wenn wir nämlich aus \(\mathfrak J'\) irgend welche \(l\) Elemente \(\gamma_1,\cdots,\gamma_l\) herausgreifen, welche \(l\) verschiedenen Komponenten \(\mathfrak J_{\mathfrak p_1},\cdots,\mathfrak J_{\mathfrak p_l}\)\Sic{12-10} angehören, und
\[\gamma_1+\cdots+\gamma_l=\alpha \tag{92}\]
setzen, so folgt aus Nr. 55, b), daß in der Ordnung von \(\alpha\) keine anderen Primfaktoren als \(\mathfrak p_1,\cdots,\mathfrak p_l\) aufgehen können, also
\[\alpha=\sum_{\mathfrak p}\alpha_{\mathfrak p}=\sum_{i=1}^l\alpha_{\mathfrak p_i} \tag{93}\]
wird. Aus (92), (93) folgt
\[ \sum_{i=1}^l(\gamma_i-\alpha_{\mathfrak p_i})=0,\]
und da die Elemente \(\gamma_1-\alpha_{\mathfrak p_1},\cdots,\gamma_l-\alpha_{\mathfrak p_l}\) zu \(\mathfrak J'_{\mathfrak p_1},\cdots,\mathfrak J'_{\mathfrak p_l}\) gehören, ihre Ordnungen also untereinander relativ prim sind, so folgt aus Nr. 55, b), daß die Ordnung ihrer Summe gleich dem Produkt ihrer Ordnungen ist. Nun ist aber die Summe gleich 0, ihre Ordnung 1, und somit ist auch die Ordnung von \(\gamma_i-\alpha_{\mathfrak p_i}\) (\(i=1,\cdots,l\)) gleich 1, also \(\gamma_i=\alpha_{\mathfrak p_i}\).

57. Addition von Typen idealer Systeme. --- Wenn wir bei der Behandlung eines idealen Systems \(\mathfrak J\) ausdrücken wollen, daß es nur auf dessen Typus ankommt, daß es also statthaft ist, \(\mathfrak J\) durch irgend ein \NFolio{12}{323}isomorphes System (Nr. 51) zu ersetzen, so bedienen wir uns bisweilen des Zeichens \([\mathfrak J]\) (zu lesen: „Typus von \(\mathfrak J\)“). Eine Gleichung von der Form
\[ [\mathfrak J]=[\mathfrak J_1] \]
soll also nur ein anderer Ausdruck dafür sein, daß \(\mathfrak J\) und \(\mathfrak J_1\) isomorph sind.

Es seien \(\mathfrak J,\mathfrak J_1\) ideale Systeme, \(\mathfrak A,\mathfrak B,\mathfrak C\) ideale Teilsysteme von \(\mathfrak J\), \(\mathfrak A_1,\mathfrak B_1,\mathfrak C_1\) ideale Teilsysteme von \(\mathfrak J_1\). Es sei jedes Element \(\sigma\) aus \(\mathfrak J\) auf eine und nur eine Weise in der Form
\[\sigma=\alpha+\beta+\gamma, \tag{94}\]
jedes Element \(\sigma_1\) aus \(\mathfrak J_1\) auf eine und nur eine Weise in der Form
\[ \sigma_1=\alpha_1+\beta_1+\gamma_1 \]
darstellbar, wo \(\alpha\) irgend ein Element aus \(\mathfrak A\) ist, ebenso \(\beta,\gamma,\alpha_1,\beta_1,\gamma_1\) beliebige Elemente aus \(\mathfrak B\) bzw. \(\mathfrak C,\mathfrak A_1,\mathfrak B_1,\mathfrak C_1\) bedeuten. Endlich sei
\[ [\mathfrak A]=[\mathfrak A_1],\qquad [\mathfrak B]=[\mathfrak B_1],\qquad [\mathfrak C]=[\mathfrak C_1]. \]
Betrachten wir jetzt irgend eine bestimmte isomorphe Beziehung zwischen \(\mathfrak A\) und \(\mathfrak A_1\), ebenso eine isomorphe Beziehung zwischen \(\mathfrak B\) und \(\mathfrak B_1\), endlich eine solche zwischen \(\mathfrak C\) und \(\mathfrak C_1\), und ordnen wir jedem Element \(\sigma\) aus \(\mathfrak J\) dasjenige Element \(\sigma_1\) aus \(\mathfrak J_1\) zu, das wir erhalten, indem wir, von der Darstellung von \(\sigma\) in der Form (94) ausgehend, \(\alpha,\beta,\gamma\) durch die ihnen in den drei isomorphen Beziehungen entsprechenden Elemente ersetzen, so haben wir damit eine Beziehung zwischen \(\mathfrak J\) und \(\mathfrak J_1\) geschaffen, die man sofort als eine isomorphe erkennt. Es ist also
\[ [\mathfrak J]=[\mathfrak J_1]. \]
Dies zeigt, daß wenn ein ideales System \(\mathfrak J\) zu den idealen Teilsystemen \(\mathfrak A,\mathfrak B,\mathfrak C\) in der oben angegebenen Beziehung steht, \([\mathfrak J]\) durch \([\mathfrak A],[\mathfrak B],[\mathfrak C]\) allein eindeutig bestimmt ist. Wir drücken dies aus, indem wir
\[ [\mathfrak J]=[\mathfrak A]+[\mathfrak B]+[\mathfrak C] \]
setzen.

Diese Addition kann mit beliebigen Typen vorgenommen werden. Es seien nämlich \([\mathfrak A],[\mathfrak B],[\mathfrak C]\) drei beliebige Typen, also \(\mathfrak A,\mathfrak B,\mathfrak C\) drei beliebige ideale Systeme, die nicht Teile eines und desselben Systems zu sein brauchen. Dann betrachten wir alle dreielementigen Zeilen von der Form
\[ \alpha,\beta,\gamma,\]
wo \(\alpha,\beta,\gamma\) Elemente aus \(\mathfrak A\) bzw. \(\mathfrak B,\mathfrak C\) sind. Wir definieren für diese die „Addition“ und die „Multiplikation mit einer Zahl“ ebenso wie in Nr. 22 für Zeilen, deren Elemente Zahlen sind. Die Zeilen \(\alpha,\beta,\gamma\) bilden dann ein ideales System \(\mathfrak J\), diejenigen unter ihnen, in denen das zweite und dritte Element \(0\) ist, ein ideales, zu \(\mathfrak A\) isomorphes Teilsystem \(\mathfrak A_1\) von \(\mathfrak J\). Zwei andere zu \(\mathfrak B\) und \(\mathfrak C\) isomorphe Teilsysteme \(\mathfrak B_1,\mathfrak C_1\) werden von den Zeilen \NFolio{12}{324}gebildet, in denen das erste und dritte bzw. das erste und zweite Element \(0\) ist. Jedes Element aus \(\mathfrak J\) ist auf eine und nur eine Weise als Summe dreier Elemente darstellbar, die den Teilsystemen \(\mathfrak A_1,\mathfrak B_1,\mathfrak C_1\) angehören. Daraus folgt aber
\[ [\mathfrak J]=[\mathfrak A_1]+[\mathfrak B_1]+[\mathfrak C_1]=[\mathfrak A]+[\mathfrak B]+[\mathfrak C]. \]

Natürlich kann diese Addition mit jeder beliebigen endlichen Anzahl von Typen vorgenommen werden und erweist sich als eine assoziative und kommutative Operation. Bezeichnet \([0]\) den Typus der nur aus dem Nullelement bestehenden Systeme, so gilt offenbar identisch
\[ [\mathfrak J]=[\mathfrak J]+[0]. \]

58. Ideale Systeme mit endlicher Basis. --- In der Folge beschränken wir uns auf die Untersuchung von idealen Systemen, die eine Basis von nur endlichvielen Elementen besitzen. Solche Systeme allein kommen für die Modultheorie in Betracht, und sie sollen hier im Zusammenhange mit dieser Theorie betrachtet werden, obgleich auch eine unabhängige Behandlung leicht durchführbar wäre. Jeder Modul stellt ein ideales System mit endlicher Basis dar. Allgemeiner: jedes System \(\mathfrak A|\mathfrak M\), wo \(\mathfrak A\) und \(\mathfrak M\) Moduln (gleichen Grades) sind, besitzt eine endliche Basis. Insbesondere gilt dies also für das System aller Restklassen eines Moduls \(n^{\text{ten}}\) Grades \(\mathfrak M\), also für \(\mathfrak E_n|\mathfrak M\). Dies ist besonders wichtig; denn es gilt umgekehrt: Jedes ideale System \(\mathfrak J\) mit endlicher Basis ist dem Restklassensystem eines Moduls isomorph, oder genauer:

\emph{Besitzt das ideale System \(\mathfrak J\) eine Basis von \(n\) Elementen}
\[\alpha_1,\cdots,\alpha_n, \tag{95}\]
\emph{so kann man einen Modul \(\mathfrak M\) vom Grade \(n\) angeben, dessen Restklassensystem zu \(\mathfrak J\) isomorph ist.}

Da nämlich (95) eine Basis von \(\mathfrak J\) ist, so ist jedes Element aus \(\mathfrak J\) in der Form
\[ x_1\alpha_1+\cdots+x_n\alpha_n \]
darstellbar, wo \(x_1,\cdots,x_n\) beliebige ganze Zahlen aus \(\mathfrak K\) sind. Wir setzen nun, wenn \(\sigma\) eine Zeile \(n^{\text{ten}}\) Grades ist, die aus den Zahlen \(x_1,\cdots,x_n\) besteht,
\[ x_1\alpha_1+\cdots+x_n\alpha_n=\psi(\sigma),\]
und ordnen so jeder Zeile \(\sigma\) vom Grade \(n\) ein Element \(\psi(\sigma)\) aus \(\mathfrak J\) zu. Dann gelten, wenn \(\sigma,\tau\) Zeilen \(n^{\text{ten}}\) Grades sind, die allgemeinen Gleichungen
\[ \psi(\sigma)\pm\psi(\tau)=\psi(\sigma\pm\tau),\qquad c\cdot\psi(\sigma)=\psi(c\sigma),\]
und hieraus ergibt sich sofort:

1) Diejenigen Zeilen \(\sigma\), für welche \(\psi(\sigma)=0\) wird, bilden einen Modul \(\mathfrak M\) vom Grade \(n\),

\NFolio{12}{325}2) Die Gleichung \(\psi(\sigma)=\psi(\tau)\) besteht dann und nur dann, wenn \(\sigma\) und \(\tau\) derselben Restklasse mod. \(\mathfrak M\) angehören,

3) Die hierdurch gegebene isomorphe\Sic{12-11} Beziehung zwischen dem Restklassensystem \(\mathfrak E_n|\mathfrak M\) des Moduls \(\mathfrak M\) und dem idealen System \(\mathfrak J\) ist eine isomorphe.

Damit ist unser Satz bewiesen. Weiter sehen wir:

4) Durchläuft \(\sigma\) alle Zeilen eines Moduls \(\mathfrak A\) vom Grade \(n\), so durchläuft \(\psi(\sigma)\) ein ideales Teilsystem \(\mathfrak T\) von \(\mathfrak J\). Durch die vorliegende Beziehung erscheint \(\mathfrak T\) auf \(\mathfrak A|\mathfrak M=(\mathfrak A,\mathfrak M)|\mathfrak M\) isomorph abgebildet. Der Modul \((\mathfrak A,\mathfrak M)\), der ein Teiler von \(\mathfrak M\) ist, umfaßt alle Zeilen \(\sigma\), für welche \(\psi(\sigma)\) ein Element von \(\mathfrak T\) ist.

5) Geht man umgekehrt von irgend einem idealen Teilsystem \(\mathfrak T\) von \(\mathfrak J\) aus, so bilden die Zeilen \(\sigma\), für welche \(\psi(\sigma)\) Element von \(\mathfrak T\) wird, einen Modul, der Teiler von \(\mathfrak M\) ist.

6) So findet eine ein-eindeutige Beziehung zwischen den idealen Teilsystemen \(\mathfrak T\) von \(\mathfrak J\) und den Teilern \(\mathfrak A\) von \(\mathfrak M\) statt. Entsprechen \(\mathfrak T\) und \(\mathfrak A\) einander, so ist \(\mathfrak T\) zu \(\mathfrak A|\mathfrak M\) isomorph. Sind \(\sigma\), \(\tau\) Zeilen \(n^{\text{ten}}\) Grades, so findet die Kongruenz \(\psi(\sigma)\equiv\psi(\tau)\quad\operatorname{mod.}\mathfrak T\) dann und nur dann statt, wenn \(\sigma\equiv\tau\quad\operatorname{mod.}\mathfrak A\) ist. Die so erhaltene eindeutige Beziehung zwischen \(\mathfrak J|\mathfrak T\) und \(\mathfrak E_n|\mathfrak A\) ist wieder eine isomorphe.

7) Da \(\mathfrak E_n\), \(\mathfrak A\), \(\mathfrak M\) Moduln sind, also die Systeme \(\mathfrak E_n|\mathfrak A\), \(\mathfrak A|\mathfrak M\) eine endliche Basis besitzen, so sind auch die zu ihnen isomorphen Systeme \(\mathfrak J|\mathfrak T\) und \(\mathfrak T\) solche mit endlicher Basis.

59. Fortsetzung. Endliche ideale Systeme und Systeme vom Modultypus. --- Wenn wir das einem Teiler \(\mathfrak A\) von \(\mathfrak M\) entsprechende Teilsystem von \(\mathfrak J\) mit \(\psi(\mathfrak A)\) bezeichnen, so ist
\[\psi(\mathfrak E_n)=\mathfrak J,\ \psi(\mathfrak M)=0. \tag{96}\]
Unter den Teilern von \(\mathfrak M\) ist der zu \(\mathfrak M\) gehörige Grundmodul \(\overline{\mathfrak M}\), unter den idealen Teilsystemen von \(\mathfrak J\) das alle Elemente von nicht verschwindender Ordnung umfassende System \(\mathfrak J'\) ausgezeichnet. Eine Zeile \(\sigma\) gehört (Nr. 36) dann und nur dann zu \(\overline{\mathfrak M}\), wenn man \(c\ne0\) so bestimmen kann, daß \(c\sigma\) Element von \(\mathfrak M\) also \(c\psi(\sigma)=\psi(c\sigma)=0\) wird. Dies ist aber auch die Bedingung dafür, daß die Ordnung von \(\psi(\sigma)\) von 0 verschieden, oder \(\psi(\sigma)\) Element von \(\mathfrak J'\) ist. Somit ergibt sich
\[\psi(\overline{\mathfrak M})=\mathfrak J', \tag{97}\]
und es ist daher (Nr. 58, 6)) \(\mathfrak J'\) zu \(\overline{\mathfrak M}|\mathfrak M\), \(\mathfrak J|\mathfrak J'\) zu \(\mathfrak E_n|\overline{\mathfrak M}\) isomorph, oder
\[[\mathfrak J']=[\overline{\mathfrak M}|\mathfrak M],\ [\mathfrak J|\mathfrak J']=[\mathfrak E_n|\overline{\mathfrak M}]. \tag{98}\]

Das System \(\mathfrak J'\) ist vom Range 0, und wenn \(\mathfrak J\) selbst vom Range 0 ist, so ist \(\mathfrak J=\mathfrak J'\). Diese Gleichung ist nach (96), (97) mit der Bedingung \NFolio{12}{326}\(\overline{\mathfrak M}=\mathfrak E_n\) äquivalent, und diese wiederum ist dann und nur dann erfüllt, wenn \(\operatorname{Rg.}\mathfrak M=n\) ist. Da nun \(\mathfrak J\) zu \(\mathfrak E_n|\mathfrak M\) isomorph ist, so sehen wir: \emph{Die Systeme mit endlicher Basis vom Range 0 sind dadurch charakterisiert, daß sie den Restklassensystemen solcher Moduln isomorph sind, die im Range und Grade übereinstimmen. --- Eine andere charakteristische Eigenschaft dieser Systeme ist die, daß sie endlich sind,} d. h. überhaupt nur endlichviele Elemente besitzen. Wenn nämlich die Basiselemente von \(\mathfrak J\) die von 0 verschiedenen Ordnungen \(\mathfrak a_1,\cdots,\mathfrak a_n\) haben, so nimmt \(x_i\alpha_i\) \((i=1,\cdots,n)\), wenn \(x_i\) alle Zahlen durchläuft, nur so viele verschiedene Werte an als es mod. \(\mathfrak a_i\) verschiedene Reste gibt. Diese Anzahl ist endlich und wird durch \(\operatorname{Nm.}\mathfrak a_i\) (Norm von \(\mathfrak a_i\)) dargestellt. Die Anzahl aller Elemente von \(\mathfrak J\) ist also \(\leq\prod_{i=1}^n \operatorname{Nm.}\mathfrak a_i=\operatorname{Nm.}(\mathfrak a_1\cdot\mathfrak a_2 \cdots \mathfrak a_n)\). Wird umgekehrt \(\mathfrak J\) als endliches System vorausgesetzt, so ist klar, daß \(\mathfrak J\) eine endliche Basis besitzt, und daß \(\operatorname{Rg.}\mathfrak J=0\) ist, weil anderenfalls \(\mathfrak J\) ein Element \(\alpha\) von der Ordnung 0 enthielte und dann \(x\alpha\), wenn \(x\) alle Zahlen durchläuft, unendlichviele verschiedene Elemente darstellte.

Wir wollen jetzt \(\mathfrak J\ne\mathfrak J'\) annehmen und \(\operatorname{Rg.}\mathfrak M=r\) setzen. Dann ist \(r<n\), \(\operatorname{Rg.}\overline{\mathfrak M}=r\), und wir können einen Grundmodul \(\overline{\mathfrak N}\) vom Grade \(n\) und Range \(n - r\) so bestimmen, daß
\[(\overline{\mathfrak M},\overline{\mathfrak N})=\mathfrak E_n \tag{99}\]
ist (Nr. 40). Aus \(r\) linear unabhängigen Zeilen \(\mu_1,\cdots,\mu_r\) von \(\overline{\mathfrak M}\) läßt sich jede Zeile von \(\overline{\mathfrak M}\), aus \(n - r\) linear unabhängigen Zeilen \(\nu_1,\cdots,\nu_{n-r}\) von \(\overline{\mathfrak N}\) jede Zeile von \(\overline{\mathfrak N}\) mittels ganzer oder gebrochener Koeffizienten komponieren. Aus (99) folgt, daß sich jede Zeile vom Grade \(n\) in der Form
\[\sigma=\mu+\nu \tag{100}\]
darstellen läßt, wo \(\mu\) zu \(\overline{\mathfrak M}\), \(\nu\) zu \(\overline{\mathfrak N}\) gehört. Daher kann \(\sigma\) auch aus den \(n\) Zeilen \(\mu_1,\cdots,\mu_r,\nu_1,\cdots,\nu_{n-r}\) mittels ganzer oder gebrochener Zahlen komponiert werden. Diese Zeilen sind also linear unabhängig, und eine Gleichung von der Form
\[ a_1\mu_1+\cdots+a_r\mu_r+b_1\nu_1+\cdots+b_{n-r}\nu_{n-r}=0 \]
ist also nur möglich für \(a_1=a_2=\cdots=a_r=b_1=\cdots=b_{n-r}=0\). Da nun \(\mu\) von der Form \(a_1\mu_1+\cdots+a_r\mu_r\), \(\nu\) von der Form \(b_1\nu_1+\cdots+b_{n-r}\nu_{n-r}\) (mit ganzen oder gebrochenen Koeffizienten) ist, so kann \(\mu+\nu\) nur dann \(=0\) sein, wenn \(\mu=0\), \(\nu=0\) ist. Daher ist die Darstellung einer Zeile \(\sigma\) in der Form (100) auch nur auf eine Weise möglich. Hieraus folgt, daß jede Zeile \(\sigma\) vom Grade \(n\) einer und nur einer Zeile des Moduls \(\overline{\mathfrak N}\) modulo \(\overline{\mathfrak M}\) kongruent ist, nämlich derjenigen Zeile \(\nu\), die man bei der \NFolio{12}{327}Darstellung von \(\sigma\) in der Form (100) erhält. Bezeichnet also \(R(\sigma)\) die mod. \(\overline{\mathfrak M}\) genommene Restklasse, zu welcher \(\sigma\) gehört, so durchläuft \(R(\nu)\) alle diese Restklassen und zwar jede einmal, wenn \(\nu\) alle Zeilen des Moduls \(\overline{\mathfrak N}\) durchläuft. Aus den allgemeinen Gleichungen
\[ R(\nu_1)+R(\nu_2)=R(\nu_1+\nu_2),\quad cR(\nu)=R(c\nu) \]
folgt weiter, daß wir eine isomorphe Beziehung zwischen \(\overline{\mathfrak N}\) und \(\mathfrak E_n|\overline{\mathfrak M}\) erhalten, wenn wir jeder Zeile \(\nu\) aus \(\overline{\mathfrak N}\) die Restklasse \(R(\nu)\) zuordnen. Somit ist \([\overline{\mathfrak N}]=[\mathfrak E_n|\overline{\mathfrak M}]\) oder nach (98)
\[[\overline{\mathfrak N}]=[\mathfrak J|\mathfrak J']. \tag{101}\]
Es durchläuft ferner \(\psi(\nu)\) alle Elemente eines idealen Teilsystems \(\mathfrak T\) von \(\mathfrak J\), wenn \(\nu\) alle Zeilen von \(\overline{\mathfrak N}\) durchläuft. Auch hier wird jedes Element aus \(\mathfrak T\) nur einmal erhalten, weil zwei verschiedene Zeilen aus \(\overline{\mathfrak N}\) mod. \(\overline{\mathfrak M}\), also a fortiori mod. \(\mathfrak M\) inkongruent sind. Ordnen wir jeder Zeile \(\nu\) das Element \(\psi(\nu)\) zu, so haben wir eine isomorphe Beziehung zwischen \(\overline{\mathfrak N}\) und \(\mathfrak T\); es ist also
\[[\overline{\mathfrak N}]=[\mathfrak T]. \tag{102}\]
Wird eine beliebige Zeile \(\sigma\) vom Grade \(n\) in der Form (100) dargestellt, so folgt
\[\psi(\sigma)=\psi(\mu)+\psi(\nu), \tag{103}\]
und hier stellt \(\psi(\sigma)\) irgend ein Element von \(\mathfrak J\) vor, während \(\psi(\mu)\) zu \(\mathfrak J'\), \(\psi(\nu)\) zu \(\mathfrak T\) gehört. Da die Elemente von \(\overline{\mathfrak N}\) Zeilen sind, die Ordnung einer Zeile aber 0 ist, sofern die Zeile nicht selbst 0 ist, so haben auch in dem isomorphen System \(\mathfrak T\) alle von 0 verschiedenen Elemente die Ordnung 0. Da andererseits kein Element von \(\mathfrak J'\) die Ordnung 0 hat, so haben \(\mathfrak J'\) und \(\mathfrak T\) nur das Element 0 gemein. Daraus folgt, daß die in (103) gegebene Zerlegung eines beliebigen Elementes aus \(\mathfrak J\) in ein Element aus \(\mathfrak J'\) und ein Element aus \(\mathfrak T\) eindeutig ist; und somit ist
\[ [\mathfrak J]=[\mathfrak J']+[\mathfrak T],\]
oder nach (101), (102)
\[[\mathfrak J]=[\mathfrak J']+[\mathfrak J|\mathfrak J']. \tag{104}\]
Diese Gleichung gilt auch in dem bisher ausgeschlossenen Falle \(\mathfrak J=\mathfrak J'\), da alsdann \(\mathfrak J|\mathfrak J'=0\) wird. Auch die vorangehenden Gleichungen bleiben richtig, wenn man in diesem Falle \(\overline{\mathfrak N}=0\) setzt.

Betrachten wir jetzt den besonderen Fall, daß in \(\mathfrak J\) alle von 0 verschiedenen Elemente die Ordnung 0 haben. Die Bedingung hierfür kann in der Form \(\mathfrak J'=0\) oder zufolge (96), (97) in der Form \(\mathfrak M=\overline{\mathfrak M}\) geschrieben werden. Diese Gleichung stellt aber die Bedingung dafür dar, \NFolio{12}{328}daß \(\mathfrak M\) ein Grundmodul ist. \emph{Somit sind die hier betrachteten Systeme dadurch charakterisiert, daß sie zu den Restklassensystemen von Grundmoduln isomorph sind. --- Sie sind aber auch dadurch charakterisiert, daß sie zu Moduln selbst isomorph sind.} Denn zunächst ist, worauf bereits hingewiesen wurde, in jedem zu einem Modul isomorphen System \(0\) das einzige Element von nicht verschwindender Ordnung. Wenn andererseits \(\mathfrak J\) außer \(0\) nur Elemente von der Ordnung \(0\) besitzt, so wird \(\mathfrak J'=0\), daher \([\mathfrak J|\mathfrak J']=[\mathfrak J]\), und aus (101) folgt \([\mathfrak J]=[\overline{\mathfrak N}]\), d. h. \(\mathfrak J\) ist zu dem Modul \(\overline{\mathfrak N}\) isomorph. Wir bezeichnen deshalb solche Systeme als \emph{Systeme von Modultypus}.

Kehren wir zu dem allgemeinen Falle zurück, so zeigt doch die Gleichung (101), daß \([\mathfrak J|\mathfrak J']\) einen Modultypus darstellt, und die Gleichung (104) lehrt, \emph{daß jeder Typus \([\mathfrak J]\) mit endlicher Basis in einem\Sic{12-12} endlichen Typus,} nämlich \([\mathfrak J']\), \emph{und einen Modultypus,} nämlich \([\mathfrak J|\mathfrak J']\), \emph{zerlegbar ist.}

Wir zeigen, daß \emph{eine solche Zerlegung nur auf eine Weise möglich} ist. Denken wir uns zunächst eine beliebige Zerlegung
\[ [\mathfrak J]=\Alpha+\Beta \]
vorliegend. Dann besitzt \(\mathfrak J\) zwei ideale Teilsysteme \(\mathfrak A,\mathfrak B\) von der Beschaffenheit, daß
\[ [\mathfrak A]=\Alpha,\qquad[\mathfrak B]=\Beta \]
ist, und daß jedes Element \(\gamma\) aus \(\mathfrak J\) auf eine und nur eine Weise in der Form
\[\gamma=\alpha+\beta \tag{105}\]
so darstellbar ist, daß \(\alpha\) zu \(\mathfrak A\), \(\beta\) zu \(\mathfrak B\) gehört. Daraus ersieht man, daß jedes Element \(\gamma\) aus \(\mathfrak J\) einem und nur einem Element aus \(\mathfrak B\) mod. \(\mathfrak A\) kongruent ist, und weiter, daß man eine isomorphe Beziehung zwischen \(\mathfrak B\) und \(\mathfrak J|\mathfrak A\) erhält, wenn man jedem Element aus \(\mathfrak B\) die durch dieses Element mod. \(\mathfrak A\) repräsentierte Restklasse zuordnet. Es ist also
\[ [\mathfrak J|\mathfrak A]=[\mathfrak B]=\Beta. \]
Nehmen wir jetzt an, daß \(\Alpha\) einen endlichen, \(\Beta\) einen Modultypus darstellt. Dann ist jedes Element aus \(\mathfrak A\), da seine Ordnung \(\ne0\) ist, in \(\mathfrak J'\) enthalten. Ist andererseits \(\gamma\) irgend ein Element aus \(\mathfrak J'\), so stellen wir \(\gamma\) in der Form (105) dar. Dann sind die Ordnungen von \(\alpha\) und \(\gamma\) von \(0\) verschieden, dasselbe gilt also auch für die Ordnung von \(\beta=\gamma-\alpha\); und und\Sic{12-13} da \(\mathfrak B\) von Modultypus ist, so folgt \(\beta=0\), \(\gamma=\alpha\), und daraus \(\mathfrak A=\mathfrak J'\),
\[ \Alpha=[\mathfrak A]=[\mathfrak J'],\qquad \Beta=[\mathfrak J|\mathfrak A]=[\mathfrak J|\mathfrak J'],\]
d. h. die Gleichung (104) stellt die einzige mögliche Zerlegung von \([\mathfrak J]\) in einen endlichen Typus und einen Modultypus dar.

\NFolio{12}{329}Endlich bemerken wir, daß, wie aus der allgemeinen Definition für die Addition von Typen sofort hervorgeht, die Summen von Typen mit endlicher Basis stets wieder Typen mit endlicher Basis sind. Aus alledem ersieht man, daß man, um jeden Typus mit endlicher Basis genau einmal zu erhalten, alle Summen aus je einem endlichen Typus und einem Modultypus zu bilden hat.

60. Zerlegung endlicher Typen in primäre. --- Die Aufstellung aller Typen mit endlicher Basis ist nach den letzten Ergebnissen geleistet, wenn sie für endliche Typen und Modultypen durchgeführt ist. Wir gehen deshalb nacheinander auf diese beiden Arten idealer Systeme ein.

Sind \(\Alpha\) und \(\Beta\) endliche Typen, und bezeichnet \(a\) bzw. \(b\) die Anzahl der Elemente eines Systems vom Typus \(\Alpha\) bzw. \(\Beta\), so ist nach der für die Addition von Typen gegebenen Definition ohne Weiteres klar, daß ein System vom Typus \(\Alpha+\Beta\) \(a\cdot b\) Elemente besitzt. Sodann folgt aus Nr. 55a), b), daß man durch Addition primärer endlicher Typen, die zu demselben Primideal \(\mathfrak p\) gehören, wieder einen primären zu \(\mathfrak p\) gehörigen Typus erhält. Aus den weiteren Ergebnissen in Nr. 55 und 56 folgt, daß für den endlichen Typus \(\mathfrak J\) die Zerlegung
\[ [\mathfrak J]=\sum_{\mathfrak p}[\mathfrak J_{\mathfrak p}] \]
gilt, wo rechts nur endlichviele Summanden von \([0]\) verschieden sind, und daß diese Gleichung die einzig mögliche Zerlegung von \([\mathfrak J]\) in primäre zu verschiedenen Primidealen gehörige Typen darstellt.

61. Zerlegung endlicher Typen in einstufige. --- Ist \(\mathfrak A\) ein endliches System, \(\operatorname{St.}\mathfrak A=1\), \(\alpha\) eine Basis von \(\mathfrak A\), \(\mathfrak a\) die Ordnung von \(\alpha\), und bezeichnet \(R(c)\) die Restklasse, zu welcher die Zahl \(c\) mod. \(\mathfrak a\) gehört, so ist \(c_1 \alpha=c_2 \alpha\), falls \(R(c_1)=R(c_2)\) ist, und umgekehrt. Aus
\[ R(c_1)+R(c_2)=R(c_1+c_2),\quad c_1 R(c_2)=R(c_1\cdot c_2) \]
folgt, daß \(\mathfrak A\) zum System der mod. \(\mathfrak a\) genommenen Restklassen isomorph ist. Die Ordnung eines jeden Elementes von \(\mathfrak A\) ist ein Teiler von \(\mathfrak a\) und jedes Element, dessen Ordnung \(=\mathfrak a\) ist, stellt eine Basis von \(\mathfrak A\) dar. Setzen wir also \([\mathfrak A]=T_{\mathfrak a}\), so entspricht jedem von 0 und 1 verschiedenen Ideal \(\mathfrak a\) ein bestimmter einstufiger Typus \(T_{\mathfrak a}\), und wenn die Ideale \(\mathfrak a\), \(\mathfrak b\) verschieden sind, so sind auch \(T_{\mathfrak a}\), \(T_{\mathfrak b}\) verschiedene Typen. (Der Typus \(T_1\) des mod. 1 genommenen Restklassensystems ist \(=[0]\) und darum \(\operatorname{St.}T_1=0\).) Wir nennen \(\mathfrak a\) die Ordnung von \(T_{\mathfrak a}\).

Sind \(\mathfrak p_1,\mathfrak p_2,\cdots,\mathfrak p_l\) die verschiedenen in \(\mathfrak a\) aufgehenden Primideale, ist \(\mathfrak a=\mathfrak p_1^{e_1}\cdot\mathfrak p_2^{e_2} \cdots \mathfrak p_l^{e_l}\), und stellt \(\alpha\) eine Basis des einstufigen Systems \(\mathfrak A\) vom Typus \(T_{\mathfrak a}\) vor, so ergibt sich aus Nr. 55 und 56: Die primäre Komponente \(\alpha_{\mathfrak p_i}\) hat die Ordnung \(\mathfrak p_i^{e_i}\), es stellt
\NFolio{12}{330}\[ c\alpha=\sum_{i=1}^l c\alpha_{\mathfrak p_i} \]
die Zerlegung von \(c\alpha\) in primäre Komponenten dar, und es ist daher \(\alpha_{\mathfrak p_i}\) eine Basis von \(\mathfrak A_{\mathfrak p_i}\), somit \([\mathfrak A_{\mathfrak p_i}]=T_{\mathfrak p_i^{e_i}}\) und
\[ T_{\mathfrak a}=T_{\mathfrak p_1^{e_1}}+\cdots+T_{\mathfrak p_l^{e_l}}. \]

Es sei jetzt \(\mathfrak J\) irgend ein endliches ideales System, \(\alpha'_1,\cdots,\alpha'_n\) eine Basis von \(\mathfrak J\). Setzen wir wieder
\[ x_1\alpha'_1+\cdots+x_n\alpha'_n=\psi(\sigma),\]
wenn \(\sigma\) die aus den Zahlen \(x_1,\cdots,x_n\) bestehende Zeile bezeichnet, so ist \(\mathfrak J\) isomorph zum Restklassensystem des Moduls \(\mathfrak M\), der von den der Gleichung \(\psi(\sigma)=0\) genügenden Zeilen gebildet wird. Da \(\mathfrak J\) ein endliches System ist, wird \(\operatorname{Rg.}\mathfrak M=n\). Die ersten \(n\) Elementarteiler \(\mathfrak e_1,\cdots,\mathfrak e_n\) von \(\mathfrak M\) sind also \(\ne0\). Wir stellen nun \(\mathfrak M\) in der Form
\[ \mathfrak M=(\mathfrak e_1\overline{\sigma}_1,\cdots,\mathfrak e_n\overline{\sigma}_n) \]
dar und setzen
\[ \mathfrak e_k=\mathfrak a_{n+1-k},\quad \overline{\sigma}_k=\overline{\tau}_{n+1-k} \qquad (k=1,\cdots,n),\]
sodaß \(\mathfrak a_k\) durch \(\mathfrak a_{k+1}\) teilbar ist und
\[\mathfrak M=(\mathfrak a_1\overline{\tau}_1,\cdots,\mathfrak a_n\overline{\tau}_n), \tag{106}\]
\[\mathfrak E_n=(\overline{\tau}_1,\cdots,\overline{\tau}_n) \tag{107}\]
wird. Aus (107) folgt, daß jede Zeile \(\tau\) vom Grade \(n\) in der Form
\[\tau=\tau_1+\cdots+\tau_n \tag{108}\]
so darstellbar ist, daß \(\tau_i\) dem Modul \(\overline{\tau}_i\) angehört. Eine solche Darstellung ist nur auf eine Weise möglich, da sonst \(\tau_1+\cdots+\tau_n\) gleich \(0\) sein könnte, ohne daß alle \(\tau_i\) verschwinden. Das aber ist nicht möglich, weil die von \(0\) verschiedenen \(\tau_i\) linear unabhängig sind (Nr. 38), ihre Summe also nicht \(0\) sein kann. Aus (106) folgt, daß jede Zeile \(\tau\) aus \(\mathfrak M\) durch Addition von \(n\) Zeilen gebildet werden kann, die den Moduln \(\mathfrak a_1\overline{\tau}_1,\cdots,\mathfrak a_n\overline{\tau}_n\) entnommen sind. Dies ist zugleich die einzige Darstellung von \(\tau\) in der Form (108). Wird daher eine beliebige Zeile \(\tau\) in der Form (108) geschrieben, so ist für die Zugehörigkeit von \(\tau\) zu \(\mathfrak M\) notwendig und hinreichend, daß \(\tau_i\) (\(i=1,\cdots,n\)) den Faktor \(\mathfrak a_i\) enthält. Durchläuft \(\tau_i\) alle Zeilen aus \(\overline{\tau}_i\), so durchläuft \(\psi(\tau_i)\) alle Elemente eines idealen Teilsystems \(\mathfrak A_i\) von \(\mathfrak J\). Aus (108) folgt
\[ \psi(\tau)=\psi(\tau_1)+\cdots+\psi(\tau_n) \]
d. h. jedes Element \(\alpha\) aus \(\mathfrak J\) läßt sich in der Form
\[\alpha=\alpha''_1+\cdots+\alpha''_n \tag{109}\] \NFolio{12}{331}schreiben, wo \(\alpha''_i\) (\(i=1,\cdots,n\)) Element von \(\mathfrak A_i\) ist. Bedeutet \(\tau_i\) eine beliebige Zeile aus \(\overline{\tau}_i\), also \(\psi(\tau_i)\) ein beliebiges Element aus \(\mathfrak A_i\), so ist
\[ \psi(\tau_1)+\cdots+\psi(\tau_n) \]
nur dann 0, wenn die durch (108) gegebene Zeile \(\tau\) zu \(\mathfrak M\) gehört. Dann gehört aber jede Zeile \(\tau_i\) (\(i=1,\cdots,n\)) dem Modul \(\mathfrak a_i\overline{\tau}_i\), also auch \(\mathfrak M\) an, und es wird
\[ \psi(\tau_1)=0,\cdots,\psi(\tau_n)=0. \]
Die Darstellung von \(\alpha\) in der Form (109) ist daher eindeutig und mithin
\[[\mathfrak J]=[\mathfrak A_1]+\cdots+[\mathfrak A_n]. \tag{110}\]

Wir wählen jetzt aus jedem Modul \(\overline{\tau}_i\) eine Zeile \(\tau'_i\) aus, deren größter Faktor \(\mathfrak q_i\) zu \(\mathfrak a_i\) relativ prim ist, und setzen \(\psi(\tau'_i)=\alpha_i\). Dann wird \(c\alpha_i=\psi(c\tau'_i)\) also dann und nur dann \(=0\), wenn \(c\) durch \(\mathfrak a_i\) teilbar ist. Das Element \(\alpha_i\) hat demnach die Ordnung \(\mathfrak a_i\). Nehmen wir jetzt eine durch \(\mathfrak q_i\) teilbare, zu \(\mathfrak a_i\) teilerfremde Zahl \(a\) und sodann eine Zahl \(b\), welche der Kongruenz \(ab\equiv1\quad\operatorname{mod.}\mathfrak a_i\) genügt, so besteht, wenn \(\tau_i\) irgend eine Zeile aus \(\overline{\tau}_i\), also \(\psi(\tau_i)\) irgend ein Element aus \(\mathfrak A_i\) bezeichnet, eine Gleichung \(a\cdot b \tau_i=c \tau'_i\) (mit ganzzahligem \(c\)), und es folgt
\[ \psi(\tau_i)=\psi(\tau_i)+\psi((ab-1)\tau_i)=\psi(ab\tau_i)=\psi(c\tau'_i)=c\psi(\tau'_i)=c\alpha_i. \]
Dies zeigt, daß das Element \(\alpha_i\) eine Basis von \(\mathfrak A_i\) bildet, und somit ist \([\mathfrak A_i]=T_{\mathfrak a_i}\) und nach (110)
\[ [\mathfrak J]=T_{\mathfrak a_1}+\cdots+T_{\mathfrak a_n},\]
oder, wenn \(s\) die Anzahl derjenigen unter den Idealen \(\mathfrak a_i\) bezeichnet, die \(\ne1\) sind,
\[[\mathfrak J]=T_{\mathfrak a_1}+\cdots+T_{\mathfrak a_s}. \tag{111}\]

Die Elemente \(\alpha_1,\cdots,\alpha_s\) bilden eine Basis von \(\mathfrak J\), und der Ausdruck
\[\alpha=a_1\alpha_1+\cdots+a_s\alpha_s \tag{112}\]
stellt jedes Element \(\alpha\) aus \(\mathfrak J\) genau einmal dar, wenn man jeden Koeffizienten \(a_i\) ein Restsystem mod. \(\mathfrak a_i\) durchlaufen läßt. Die Bedingung \(c\alpha=0\) ist erfüllt, wenn für \(i=1,\cdots,s\) \(c\cdot a_i\) durch \(\mathfrak a_i\), also \(c\) durch \(\frac{\mathfrak a_i}{(a_i,\mathfrak a_i)}\) teilbar ist. Die Ordnung des durch (112) gegebenen Elementes \(\alpha\) ist also das kleinste gemeinsame Vielfache der \(s\) Ideale \(\frac{\mathfrak a_i}{(a_i,\mathfrak a_i)}\). Soll die Ordnung ein Teiler eines gegebenen Ideals \(\mathfrak m\) sein, so ist notwendig und hinreichend, daß \(\mathfrak m\) durch \(\frac{\mathfrak a_i}{(a_i,\mathfrak a_i)}\) (\(i=1,\cdots,s\)) oder, da \(\frac{\mathfrak a_i}{(a_i,\mathfrak a_i)}\) Teiler von \(\mathfrak a_i\) ist, daß \((\mathfrak m,\mathfrak a_i)\) durch \(\frac{\mathfrak a_i}{(a_i,\mathfrak a_i)}\) teilbar ist. Aus
\[ (\mathfrak m,\mathfrak a_i):\frac{\mathfrak a_i}{(a_i,\mathfrak a_i)}=(a_i,\mathfrak a_i):\frac{\mathfrak a_i}{(\mathfrak m,\mathfrak a_i)} \] \NFolio{12}{332}und weil \(\mathfrak a_i\) durch \(\frac{\mathfrak a_i}{(\mathfrak m,\mathfrak a_i)}\) teilbar ist, folgt: \emph{Die Ordnung von \(\alpha\) ist ein Teiler von \(\mathfrak m\), wenn für \(i=1,\cdots,s\) \(a_i\) durch \(\frac{\mathfrak a_i}{(\mathfrak m,\mathfrak a_i)}\) teilbar ist.} Nun kommt \(a_i\) nur mod. \(\mathfrak a_i\) in Betracht; und wenn \(t\) eine Zahl bedeutet, die mit \(\mathfrak a_i\) den größten gemeinsamen Teiler \(\mathfrak t=\frac{\mathfrak a_i}{(\mathfrak m,\mathfrak a_i)}\) hat, so durchläuft \(xt\) alle durch \(\mathfrak t\) teilbaren inkongruenten Reste einmal, wenn \(x\) ein Restsystem mod. \(\frac{\mathfrak a_i}{\mathfrak t}\) durchläuft. Die Anzahl dieser Reste ist also
\[=\operatorname{Nm.}\frac{\mathfrak a_i}{\mathfrak t}=\operatorname{Nm.}(\mathfrak m,\mathfrak a_i),\]
und somit die Anzahl aller Elemente von \(\mathfrak J\), deren Ordnung in \(\mathfrak m\) aufgeht,
\[ \operatorname{Nm.}((\mathfrak m,\mathfrak a_1)\cdot(\mathfrak m,\mathfrak a_2) \cdots (\mathfrak m,\mathfrak a_s)). \]

Die Gleichung (111) zeigt die Möglichkeit der Zerlegung eines beliebigen endlichen Typus \([\mathfrak J]\) in eine Reihe einstufiger Typen, von deren Ordnungen \(\mathfrak a_1,\cdots,\mathfrak a_s\) jede durch die folgende teilbar ist. Obgleich nun die Teilsysteme \(\mathfrak A_i\) selbst, auf welche diese Zerlegung sich gründet, keineswegs, wie etwa die primären Komponenten, innerhalb \(\mathfrak J\) eindeutig bestimmt sind, ist doch die hier beschriebene Art der Zerlegung des Typus \([\mathfrak J]\) eine völlig bestimmte. Nehmen wir nämlich an, es läge noch eine zweite Zerlegung
\[ [\mathfrak J]=T_{\mathfrak b_1}+\cdots+T_{\mathfrak b_{s'}} \]
vor, wo wieder \(\mathfrak b_k\) durch \(\mathfrak b_{k+1}\) teilbar ist, so werden wir, von dieser Zerlegung ausgehend, für die Anzahl der Elemente mit einer in \(\mathfrak m\) aufgehenden Ordnung den Ausdruck
\[ \operatorname{Nm.}((\mathfrak m,\mathfrak b_1)\cdot(\mathfrak m,\mathfrak b_2) \cdots (\mathfrak m,\mathfrak b_{s'})) \]
erhalten. Hiernach muß für jedes Ideal \(\mathfrak m\) die Gleichung
\[\operatorname{Nm.}((\mathfrak m,\mathfrak a_1)\cdots(\mathfrak m,\mathfrak a_s))=\operatorname{Nm.}((\mathfrak m,\mathfrak b_1)\cdots(\mathfrak m,\mathfrak b_{s'})) \tag{113}\]
bestehen. Setzen wir fest, daß \(\mathfrak a_i=1\) sein soll für jede natürliche Zahl \(i>s\), ebenso \(\mathfrak b_i=1\) für \(i>s'\), und nehmen wir für \(n\) eine den Bedingungen \(n\geq s\), \(n\geq s'\) genügende Zahl, so können wir der Gleichung (113) die Form
\[\operatorname{Nm.}((\mathfrak m,\mathfrak a_1)\cdots(\mathfrak m,\mathfrak a_n))=\operatorname{Nm.}((\mathfrak m,\mathfrak b_1)\cdots(\mathfrak m,\mathfrak b_n)) \tag{114}\]
geben. Setzt man in (114) für \(\mathfrak m\) ein durch \(\mathfrak a_1\) und \(\mathfrak b_1\) teilbares Ideal, so erhält man
\[\operatorname{Nm.}(\mathfrak a_1\cdot\mathfrak a_2\cdots\mathfrak a_n)=\operatorname{Nm.}(\mathfrak b_1\cdot\mathfrak b_2\cdots\mathfrak b_n). \tag{115}\]
Dies ist die Anzahl aller Elemente von \(\mathfrak J\), da die Ordnung eines jeden Elementes in \(\mathfrak a_1\) aufgeht. Setzt man \(\mathfrak m=\mathfrak a_1\), so ergibt sich aus (114)
\[ \operatorname{Nm.}(\mathfrak a_1 \cdots \mathfrak a_n)=\operatorname{Nm.}((\mathfrak a_1,\mathfrak b_1)\cdot(\mathfrak a_1,\mathfrak b_2) \cdots (\mathfrak a_1,\mathfrak b_n)) \] \NFolio{12}{333}also wegen (115)
\[\operatorname{Nm.}(\mathfrak b_1\cdot\mathfrak b_2\cdots\mathfrak b_n)=\operatorname{Nm.}((\mathfrak a_1,\mathfrak b_1)\cdot(\mathfrak a_1,\mathfrak b_2)\cdots(\mathfrak a_1,\mathfrak b_n)). \tag{116}\]
Nun ist aber das Ideal \((\mathfrak a_1,\mathfrak b_1)\cdot(\mathfrak a_1,\mathfrak b_2)\cdots(\mathfrak a_1,\mathfrak b_n)\) ein Teiler des Ideals \(\mathfrak b_1\cdot\mathfrak b_2\cdots\mathfrak b_n\) und nur dann gleich diesem Ideal, wenn \(\mathfrak b_1\) in \(\mathfrak a_1\) aufgeht. Nur in diesem Falle können die Normen beider Ideale gleich sein. Aus (116) folgt also, daß \(\mathfrak b_1\) in \(\mathfrak a_1\) aufgeht. Da man in gleicher Weise zeigen kann, daß \(\mathfrak a_1\) in \(\mathfrak b_1\) aufgeht, so folgt \(\mathfrak a_1=\mathfrak b_1\) und hieraus und aus (114)
\[ \operatorname{Nm.}((\mathfrak m,\mathfrak a_2)\cdot(\mathfrak m,\mathfrak a_3)\cdots(\mathfrak m,\mathfrak a_n))=\operatorname{Nm.}((\mathfrak m,\mathfrak b_2)\cdot(\mathfrak m,\mathfrak b_3)\cdots(\mathfrak m,\mathfrak b_n)) \]
für jedes Ideal \(\mathfrak m\). Indem man mit dieser Gleichung wie mit (114) verfährt, erhält man nacheinander \(\mathfrak a_2=\mathfrak b_2\), \(\mathfrak a_3=\mathfrak b_3\) usf. Damit ist die Identität beider Zerlegungen erwiesen.

Die Ideale \(\mathfrak a_1,\mathfrak a_2,\cdots\) in inf., von denen jedoch nur \(s\) von \(1\) verschieden sind, sollen die \emph{Invarianten} von \(\mathfrak J\) heißen. \emph{Die Übereinstimmung in den Invarianten ist die notwendige und hinreichende Bedingung für den Isomorphismus endlicher idealer Systeme.}

Das System \(\mathfrak J\) besitzt eine Basis von \(s\) Elementen \(\alpha_1,\cdots,\alpha_s\), aber keine von weniger Elementen. Denn die Basis \(\alpha'_1,\cdots,\alpha'_n\), von der wir ausgingen, war eine beliebige, und es hat sich \(s\leq n\) ergeben. Also ist \(\operatorname{St.}\mathfrak J=s\).

Somit sind wir zu folgendem Resultat gelangt:

\emph{Jeder endliche} (von \(0\) verschiedene) \emph{Typus \([\mathfrak J]\) läßt sich auf eine und nur auf eine Weise als eine Summe einstufiger Typen darstellen, von deren Ordnungen eine jede durch die folgende teilbar ist. Die Anzahl der Summanden (die Anzahl der von \(1\) verschiedenen Invarianten) ist gleich der Stufe von \([\mathfrak J]\).}

Wir können hinzufügen:

\emph{Ist \(\mathfrak M\) ein Modul vom Grade und Range \(n\), so ist das System der von \(0\) und \(1\) verschiedenen Elementarteiler von \(\mathfrak M\) identisch mit dem System der von \(1\) verschiedenen Invarianten von \(\mathfrak E_n|\mathfrak M\).}

62. Fortsetzung. Die Invarianten eines idealen Teilsystems. --- Es seien \(s\) Ideale \(\mathfrak n_1,\cdots,\mathfrak n_s\) gegeben. Wenn wir dann von der Gleichung (112) ausgehend, jeden Koeffizienten \(a_i\) nur die durch \(\mathfrak n_i\) teilbaren Zahlen durchlaufen lassen, so durchläuft \(a_i\alpha_i\) ein ideales Teilsystem \(\mathfrak B_i\) von \(\mathfrak A_i\) und \(\alpha\) ein ideales Teilsystem \(\mathfrak T\) von \(\mathfrak J\), und es wird
\[ [\mathfrak T]=[\mathfrak B_1]+\cdots+[\mathfrak B_s]. \]
Die Ordnung des Elementes \(a_i\alpha_i\) aus \(\mathfrak B_i\) ist \(\frac{\mathfrak a_i}{(a_i,\mathfrak a_i)}\), also ein Teiler von \(\frac{\mathfrak a_i}{(\mathfrak n_i,\mathfrak a_i)}\). Wählen wir aus der zu \(\operatorname{Kl.}\mathfrak n_i\) reziproken Klasse ein zu \(\mathfrak a_i\) teilerfremdes Ideal \(\mathfrak q_i\) aus, und nehmen wir für \(a_i\) eine das Hauptideal \(\mathfrak n_i\mathfrak q_i\) repräsentierende Zahl, so wird \((a_i,\mathfrak a_i)=(\mathfrak n_i,\mathfrak a_i)\), und das Element \(\beta_i=a_i\alpha_i\) \NFolio{12}{334}hat dann genau die Ordnung \(\frac{\mathfrak a_i}{(\mathfrak n_i,\mathfrak a_i)}\). Setzen wir \(\frac{\mathfrak a_i}{(\mathfrak n_i,\mathfrak a_i)}=\mathfrak b_i\), so besteht das einstufige System \(\mathfrak B'_i\) mit der Basis \(\beta_i\) aus \(\operatorname{Nm.}\mathfrak b_i\) Elementen. \(\mathfrak B'_i\) ist Teilsystem von \(\mathfrak B_i\). Nun stellt aber \(\operatorname{Nm.}\mathfrak b_i=\operatorname{Nm.}(\mathfrak b_i,\mathfrak a_i)\), wie oben gezeigt wurde, die Anzahl aller Elemente \(c\alpha_i\) (bei beliebigem \(c\)) dar, deren Ordnung in \(\mathfrak b_i\) aufgeht; und da dies für die Elemente von \(\mathfrak B_i\) zutrifft, so kann \(\mathfrak B_i\) auch nicht mehr als \(\operatorname{Nm.}\mathfrak b_i\) Elemente enthalten. Es ist also \(\mathfrak B_i=\mathfrak B'_i\), \([\mathfrak B_i]=T_{\mathfrak b_i}\) und
\[[\mathfrak T]=T_{\mathfrak b_1}+\cdots+T_{\mathfrak b_s}. \tag{117}\]

Wenn jedes der Ideale \(\mathfrak b_i\) durch das folgende teilbar ist, so stellen sie die Invarianten von \(\mathfrak T\) dar. Nun kann man aber das Ideal \(\mathfrak n_i\) so wählen, daß \(\mathfrak b_i=\frac{\mathfrak a_i}{(\mathfrak n_i,\mathfrak a_i)}\) ein beliebiger Teiler von \(\mathfrak a_i\) wird. Daraus ergibt sich:

a) \emph{Liegt eine Reihe von Idealen}
\[ \mathfrak b_1,\mathfrak b_2,\cdots \]
\emph{vor derart, daß allgemein \(\mathfrak b_i\) durch \(\mathfrak b_{i+1}\) teilbar ist und in der \(i^{\text{ten}}\) Invariante \(\mathfrak a_i\) von \(\mathfrak J\) aufgeht, so stellt diese Reihe das Invariantensystem für wenigstens ein ideales Teilsystem von \(\mathfrak J\) dar.}

Es gilt aber auch umgekehrt, wie weiter unten gezeigt wird:

b) \emph{Die Invarianten eines jeden idealen Teilsystems von \(\mathfrak J\) gehen in den entsprechenden Invarianten von \(\mathfrak J\) auf.}

Betrachten wir jetzt den besonderen Fall, daß die Ideale \(\mathfrak n_i\) alle einander gleich, etwa \(=\mathfrak n\), sind. Da in diesem Falle die Quotienten
\[ \mathfrak b_i:\mathfrak b_{i+1}=\frac{\mathfrak a_i}{(\mathfrak n,\mathfrak a_i)}:\frac{\mathfrak a_{i+1}}{(\mathfrak n,\mathfrak a_{i+1})}=\frac{(\mathfrak n,\mathfrak a_{i+1})\cdot\mathfrak a_i}{(\mathfrak n,\mathfrak a_i)\cdot\mathfrak a_{i+1}}=\frac{(\mathfrak n\mathfrak a_i,\mathfrak a_i\mathfrak a_{i+1})}{(\mathfrak n\mathfrak a_{i+1},\mathfrak a_i\mathfrak a_{i+1})} \]
ganz sind, so stellen die Ideale \(\mathfrak b_i=\frac{\mathfrak a_i}{(\mathfrak n,\mathfrak a_i)}\) die Invarianten desjenigen idealen Teilsystems \(\mathfrak T\) dar, dessen Elemente wir erhalten, wenn wir in
\[ a_1\alpha_1+\cdots+a_s\alpha_s \]
die Koeffizienten \(a_i\) auf die durch \(\mathfrak n\) teilbaren Zahlen beschränken. Bezeichnen wir wieder mit \(\mathfrak q\) ein zu \(\mathfrak n\) teilerfremdes Ideal aus der zu \(\operatorname{Kl.}\mathfrak n\) reziproken Klasse, mit \(a\) eine das Hauptideal \(\mathfrak q\mathfrak n\) repräsentierende Zahl, so ist \(a\alpha_i\) eine Basis des oben mit \(\mathfrak B_i\) bezeichneten Teilsystems und
\[ a\alpha_1,\cdots,a\alpha_s \]
eine Basis von \(\mathfrak T\). Mithin durchläuft \(a\sigma\) alle Elemente von \(\mathfrak T\), wenn \(\sigma\) alle Elemente von \(\mathfrak J\) durchläuft. Jedes Element von \(\mathfrak T\) kann also in der Form \(c\sigma\) geschrieben werden, wo \(\sigma\) Element aus \(\mathfrak J\) und \(c\) durch \(\mathfrak n\) teilbar ist. Da aber offenbar auch umgekehrt jedes solche Element \(c\sigma\) zu \(\mathfrak T\) gehört, so ist \(\mathfrak T=\mathfrak n\cdot\mathfrak J\) (nach der in Nr. 52 eingeführten Schreibweise). Wir können also den Satz formulieren:

\NFolio{12}{335}c) \emph{Hat das ideale System \(\mathfrak J\) die Invarianten \(\mathfrak a_i\), so hat \(\mathfrak n\mathfrak J\) die Invarianten \(\frac{\mathfrak a_i}{(\mathfrak n,\mathfrak a_i)}\) (\(i=1,2,\cdots\)).}

Soll \(\operatorname{St.}(\mathfrak n\mathfrak J)\) kleiner sein als eine gegebene natürliche Zahl \(k\), so muß die \(k^{\text{te}}\) Invariante von \(\mathfrak n\mathfrak J\) gleich 1 also \(\mathfrak n\) durch \(\mathfrak a_k\) teilbar sein. So ergibt sich der Satz

d) \emph{Die Gleichung \(\operatorname{St.}(\mathfrak n\mathfrak J)<k\) ist dann und nur dann erfüllt, wenn \(\mathfrak n\) durch die \(k^{\text{te}}\) Invariante von \(\mathfrak J\) teilbar ist.}

Die \(k^{\text{te}}\) Invariante von \(\mathfrak J\) kann also als „das kleinste der Bedingung \(\operatorname{St.}(\mathfrak n\mathfrak J)<k\) genügende Ideal“ bezeichnet werden.

Es sei jetzt \(\mathfrak T\) irgend ein ideales Teilsystem von \(\mathfrak J\). Wird \(\mathfrak J\) auf das Restklassensystem \(\mathfrak E_n|\mathfrak M\) eines Moduls \(\mathfrak M\) isomorph abgebildet, so existiert ein Teiler \(\mathfrak A\) von \(\mathfrak M\) derart, daß \(\mathfrak T\) zu \(\mathfrak A|\mathfrak M\) isomorph ist. Daher wird \(\operatorname{St.}\mathfrak J=\operatorname{St.}\mathfrak E_n|\mathfrak M\), \(\operatorname{St.}\mathfrak T=\operatorname{St.}\mathfrak A|\mathfrak M\). Da aber \(\mathfrak E_n\) Teiler von \(\mathfrak A\) ist, so ist (Nr. 46) \(\operatorname{St.}\mathfrak A|\mathfrak M\leq\operatorname{St.}\mathfrak E_n|\mathfrak M\), also \(\operatorname{St.}\mathfrak T\leq\operatorname{St.}\mathfrak J\). Für jedes Ideal \(\mathfrak n\) ist nun offenbar \(\mathfrak n\mathfrak T\) Teilsystem von \(\mathfrak n\mathfrak J\), also \(\operatorname{St.}\mathfrak n\mathfrak T\leq\operatorname{St.}\mathfrak n\mathfrak J\). Setzen wir jetzt \(\mathfrak n=\mathfrak a_k\), so ist nach dem Satze d) \(\operatorname{St.}\mathfrak a_k\mathfrak J<k\), also auch \(\operatorname{St.}\mathfrak a_k\mathfrak T<k\) und mithin nach demselben Satze \(\mathfrak a_k\) durch die \(k^{\text{te}}\) Invariante von \(\mathfrak T\) teilbar. Damit ist b) bewiesen.

63. Zerlegung eines endlichen Typus in irreduzible Typen. --- Ein (von [0] verschiedener) Typus heißt irreduzibel oder unzerlegbar, wenn er nicht als Summe zweier von [0] verschiedener Typen darstellbar ist.

Ist der endliche Typus \([\mathfrak J]\) in \(\Alpha+\Beta\) zerlegbar, so hat sowohl \(\Alpha\) als auch \(\Beta\) weniger Elemente als \([\mathfrak J]\). Die fortgesetzte Zerlegung eines endlichen Typus muß daher schließlich auf irreduzible Typen führen. Da jeder nicht-primäre Typus in primäre, jeder mehrstufige in einstufige Typen zerlegbar ist, so muß ein irreduzibler Typus einstufig und primär sein. Wird ein primärer Typus \([\mathfrak J_{\mathfrak p}]\) irgendwie als Summe einstufiger Typen dargestellt, so sind die Ordnungen dieser Typen Potenzen eines und desselben Primideals, können also so angeordnet werden, daß jede durch die folgende teilbar ist. Daraus folgt (Nr. 61), daß diese Darstellung nur auf eine Weise möglich ist, und daß die Anzahl der Summanden gleich der Stufe von \([\mathfrak J_{\mathfrak p}]\) ist. Ein einstufiger primärer Typus ist daher stets irreduzibel. Ist ein beliebiger endlicher Typus \([\mathfrak J]\) irgendwie in irreduzible Typen zerlegt, und werden sodann die irreduziblen Typen, deren Ordnungen Potenzen desselben Primideals \(\mathfrak p\) sind, wieder zu je einer Summe vereinigt, so hat man die primären Komponenten \([\mathfrak J_{\mathfrak p}]\) von \([\mathfrak J]\). Da nun die primären Komponenten \([\mathfrak J_{\mathfrak p}]\) durch \([\mathfrak J]\) eindeutig bestimmt sind und jeder primäre Typus nur auf eine Weise in einstufige, also irreduzible Typen zerlegbar ist, so ist auch die Zerlegung eines beliebigen endlichen Typus in irreduzible eine eindeutig bestimmte. Sind \(\mathfrak a_1,\mathfrak a_2,\cdots\) die Invarianten \NFolio{12}{336}von \([\mathfrak J]\), und bezeichnet \(\mathfrak a_{i,\mathfrak p}\) die höchste in \(\mathfrak a_i\) enthaltene Potenz des Primideals \(\mathfrak p\), so erhält man die Zerlegung in der Form
\[ [\mathfrak J]=\sum_{i,\mathfrak p} T_{\mathfrak a_{i,\mathfrak p}},\]
wo die Summe über alle natürlichen Zahlen \(i\) und alle Primideale \(\mathfrak p\) zu erstrecken ist, für welche \(\mathfrak a_{i,\mathfrak p}\ne1\) ist.

Wir formulieren noch einmal das Resultat: \emph{Unter den endlichen Typen sind die einstufigen primären und nur diese irreduzibel. Jeder endliche Typus ist auf eine und nur eine Weise als Summe irreduzibler Typen darstellbar.}

64. Die Modultypen. --- Die Frage nach den verschiedenen Modultypen erledigt sich durch den Satz:

\emph{Für den Isomorphismus zweier Moduln (gleichen oder verschiedenen Grades) ist die Übereinstimmung in Rang und Klasse die notwendige und hinreichende Bedingung.}

Es seien nämlich \(\mathfrak A\) und \(\mathfrak B\) zwei Moduln, \(\operatorname{Rg.}\mathfrak A=r\), \(\operatorname{Kl.}\mathfrak A=\varkappa\). Es seien ferner \(c,c'\) zwei Zahlen, deren größter gemeinsamer Teiler der Klasse \(\varkappa\) angehört, und es sei \(\sigma_1,\cdots,\sigma_r,\sigma'_r\) eine normale Basis von \(\mathfrak A\), so gewählt, daß \(c\sigma_r+c'\sigma'_r=0\) ist (Nr. 32). Diese Gleichung ist dann die einzige zwischen \(\sigma_1,\cdots,\sigma_r,\sigma'_r\) bestehende Relation.

Wird nun erstens ein Isomorphismus zwischen \(\mathfrak A\) und \(\mathfrak B\) vorausgesetzt, und sind \(\tau_1,\cdots,\tau_r,\tau'_r\) die Zeilen aus \(\mathfrak B\), welche den Zeilen \(\sigma_1,\cdots,\sigma_r,\sigma'_r\) aus \(\mathfrak A\) entsprechen, so sind die Zeilen
\[x_1\sigma_1+\cdots+x_r\sigma_r+x'_r\sigma'_r, \tag{118}\]
\[x_1\tau_1+\cdots+x_r\tau_r+x'_r\tau'_r \tag{119}\]
einander zugeordnet. Da in der Form (118) jede Zeile aus \(\mathfrak A\) erscheint, stellt (119) jede Zeile aus \(\mathfrak B\) dar; \(\tau_1,\cdots,\tau_r,\tau'_r\) ist also eine Basis von \(\mathfrak B\). Da ferner der Zeile 0 des einen Moduls die Zeile 0 des andern entspricht, so ist \(c\tau_r+c'\tau'_r=0\) die einzige zwischen \(\tau_1,\cdots,\tau_r,\tau'_r\) bestehende Relation. Somit ist
\[ \operatorname{Rg.}\mathfrak B=r=\operatorname{Rg.}\mathfrak A,\quad \operatorname{Kl.}\mathfrak B=\operatorname{Kl.}(c,c')=\varkappa=\operatorname{Kl.}\mathfrak A. \]

Gehen wir zweitens von der Voraussetzung
\[ \operatorname{Rg.}\mathfrak B=\operatorname{Rg.}\mathfrak A=r,\quad \operatorname{Kl.}\mathfrak B=\operatorname{Kl.}\mathfrak A=\varkappa\]
aus, so können wir eine (normale) Basis \(\tau_1,\cdots,\tau_r,\tau'_r\) von \(\mathfrak B\) so bestimmen, daß \(c\tau_r+c'\tau'_r\) die einzige zwischen \(\tau_1,\cdots,\tau_r,\tau'_r\) bestehende Relation ist. Dann sind die Bedingungen für die Gleichung
\[ x_1\tau_1+\cdots+x_r\tau_r+x'_r\tau'_r=y_1\tau_1+\cdots+y_r\tau_r+y'_r\tau'_r \]
dieselben wie für die Gleichung
\[ x_1\sigma_1+\cdots+x_r\sigma_r+x'_r\sigma'_r=y_1\sigma_1+\cdots+y_r\sigma_r+y'_r\sigma'_r,\] \NFolio{12}{337}nämlich
\[ x_1=y_1,\cdots,x_{r-1}=y_{r-1},\quad c'(x_r - y_r)=c(x'_r - y'_r). \]
Wir erhalten daher eine eindeutige Zuordnung zwischen den Zeilen von \(\mathfrak A\) und denen von \(\mathfrak B\), wenn wir die durch (118), (119) bezeichneten Zeilen einander entsprechen lassen, und es ist sofort zu sehen, daß diese Zuordnung einen Isomorphismus darstellt.

Somit entspricht jeder natürlichen Zahl \(r\) als Rang und jeder Idealklasse \(\varkappa\) ein bestimmter Modultypus. Wir wollen ihn mit \(U_{r,\varkappa}\), im Falle \(r=1\) auch durch \(U_\varkappa\) bezeichnen.

Es seien \(\mathfrak a_1,\cdots,\mathfrak a_r\) \(r\) beliebige von 0 verschiedene Ideale, \(\sigma_1,\cdots,\sigma_r\) \(r\) Zeilen vom Grade \(r\), die eine Basis von \(\mathfrak E_r\) bilden, also
\[ \mathfrak E_r=\operatorname{Md.}(\sigma_1,\cdots,\sigma_r)=(\overline{\sigma}_1,\cdots,\overline{\sigma}_r). \]
Wird
\[ (\mathfrak a_1 \overline{\sigma}_1,\cdots,\mathfrak a_r \overline{\sigma}_r)=\mathfrak M,\quad \operatorname{Kl.}\mathfrak a_i=\varkappa_i \qquad (i=1,\cdots,r) \]
gesetzt, so ist \(\operatorname{Rg.}\mathfrak M=r\), und jede Zeile aus \(\mathfrak M\) kann auf eine und nur eine Weise als eine Summe \(\sigma'_1+\cdots+\sigma'_r\) dargestellt werden, in der \(\sigma'_i\) (\(i=1,\cdots,r\)) dem Modul \(\mathfrak a_i \overline{\sigma}_i\) entnommen ist. Daraus folgt
\[[\mathfrak a_1 \overline{\sigma}_1]+\cdots+[\mathfrak a_r \overline{\sigma}_r]=[\mathfrak M]. \tag{120}\]
Da sowohl \(\overline{\mathfrak M}=\mathfrak E_r\) als auch die zu den Moduln ersten Ranges \(\mathfrak a_i \overline{\sigma}_i\) gehörigen Grundmoduln \(\overline{\sigma}_i\) der Hauptklasse angehören, so ergibt sich (Nr. 39f))
\[ \operatorname{Kl.}\mathfrak a_i\overline{\sigma}_i=\operatorname{Kl.}\mathfrak a_i=\varkappa_i,\quad \operatorname{Kl.}\mathfrak M=\operatorname{Kl.}(\mathfrak a_1\cdot\mathfrak a_2 \cdots \mathfrak a_r)=\varkappa_1\cdot \varkappa_2 \cdots \varkappa_r,\]
\[ [\mathfrak a_i \overline{\sigma}_i]=U_{\varkappa_i},\quad [\mathfrak M]=U_{r,\varkappa_1\cdot \varkappa_2 \cdots \varkappa_r},\]
also nach (120)
\[U_{\varkappa_1}+U_{\varkappa_2}+\cdots+U_{\varkappa_r}=U_{r,\varkappa_1\cdot \varkappa_2 \cdots \varkappa_r}. \tag{121}\]

Aus dieser Gleichung ersieht man folgendes:

\emph{Unter den Modultypen sind die vom Range 1 und nur diese irreduzibel. Jeder Modultypus vom Range \(r\) ist die Summe von \(r\) irreduziblen Modultypen, von denen \(r-1\) willkürlich wählbar sind, während der letzte durch die übrigen bestimmt ist. Für die Addition beliebiger Modultypen gilt die Formel}
\[ U_{r,\varkappa}+U_{r',\varkappa'}=U_{r+r',\varkappa\cdot \varkappa'}. \]

Jedes ideale Teilsystem eines idealen Systems vom Typus \(U_{r,\varkappa}\) repräsentiert einen Modultypus, dessen Rang \(\leq r\) ist. Es werden aber auch umgekehrt durch diese Teilsysteme alle Modultypen, deren Rang \(\leq r\) ist, vertreten. Es sei nämlich \(r'\leq r\), \(\varkappa'\) eine beliebige Klasse, \(\mathfrak a\) ein Ideal aus der Klasse \(\varkappa\), \(\mathfrak a'\) ein durch \(\mathfrak a\) teilbares Ideal aus der Klasse \(\varkappa'\). Werden dann wieder die Zeilen \(\sigma_1,\cdots,\sigma_r\) so gewählt, daß \(\operatorname{Md.}(\sigma_1,\cdots,\sigma_r)=\mathfrak E_r\) ist, und wird
\[ (\overline{\sigma}_1,\cdots,\overline{\sigma}_{r-1},\mathfrak a \overline{\sigma}_r)=\mathfrak M,\quad (\overline{\sigma}_1,\cdots,\overline{\sigma}_{r'-1},\mathfrak a'\overline{\sigma}_{r'})=\mathfrak N \] \NFolio{12}{338}gesetzt, so ist \(\mathfrak N\) ein ideales Teilsystem von \(\mathfrak M\) und
\[ [\mathfrak M]=U_{r,\varkappa},\qquad[\mathfrak N]=U_{r',\varkappa'}. \]

65. Beliebige Typen mit endlicher Basis. --- Es sei \(\mathfrak J\) ein beliebiges ideales System mit endlicher Basis, \(\mathfrak J'\) das System derjenigen Elemente aus \(\mathfrak J\), deren Ordnung \(\ne0\) ist, \(\operatorname{Rg.}\mathfrak J=r\), \(\operatorname{St.}\mathfrak J'=s\), \(\mathfrak M\) ein Modul, dessen Restklassensystem zu \(\mathfrak J\) isomorph ist, \(n\) der Grad von \(\mathfrak M\). Dann ist (Nr. 59, 43)
\[ [\mathfrak J]=[\mathfrak J|\mathfrak J']+[\mathfrak J'],\]
\[ [\mathfrak J]=[\mathfrak E_n|\mathfrak M],\qquad [\mathfrak J|\mathfrak J']=[\mathfrak E_n|\overline{\mathfrak M}],\qquad [\mathfrak J']=[\overline{\mathfrak M}|\mathfrak M],\]
\[ r=\operatorname{Rg.}\mathfrak J=\operatorname{Rg.}\mathfrak E_n|\mathfrak M=\operatorname{Rg.}\mathfrak E_n|\overline{\mathfrak M}=\operatorname{Rg.}\mathfrak J|\mathfrak J'=\operatorname{Rg.}\mathfrak E_n-\operatorname{Rg.}\mathfrak M=n-\operatorname{Rg.}\mathfrak M,\]
\[ \operatorname{Rg.}\mathfrak M=n-r. \]
Von den Elementarteilern \(\mathfrak e_k\) des Moduls \(\mathfrak M\) sind also die ersten \(n-r\) von \(0\) verschieden, und wir können, wenn
\[ \mathfrak a_k=\mathfrak e_{n-r+1-k}\quad(k=1,\cdots,n-r),\qquad \mathfrak a_k=1\quad(k>n-r) \]
gesetzt wird, \(\mathfrak M\) in der Form
\[ \mathfrak M=(\mathfrak a_1\overline{\sigma}_1,\cdots,\mathfrak a_{n-r}\overline{\sigma}_{n-r}) \]
so darstellen, daß \(\overline{\mathfrak M}=(\overline{\sigma}_1,\cdots,\overline{\sigma}_{n-r})\) wird. Dann folgt wie in Nr. 61
\[ [\mathfrak J']=[\overline{\mathfrak M}|\mathfrak M]=[\overline{\sigma}_1|\mathfrak a_1\overline{\sigma}_1]+\cdots+[\overline{\sigma}_{n-r}|\mathfrak a_{n-r}\overline{\sigma}_{n-r}]=T_{\mathfrak a_1}+\cdots+T_{\mathfrak a_{n-r}}. \]
Die Ideale \(\mathfrak a_k\) sind die Invarianten von \(\mathfrak J'\), und da \(\operatorname{St.}\mathfrak J'=s\) ist, also die ersten \(s\) Invarianten \(\ne1\) sind, so folgt \(n-r\geq s\) oder
\[n\geq r+s. \tag{122}\]
Setzen wir \(\operatorname{Kl.}[\mathfrak J|\mathfrak J']=\varkappa\), \(\mathfrak a_1\cdot\mathfrak a_2\cdots\mathfrak a_s=\mathfrak d\), und bezeichnen wir mit \(\overline{\mathfrak N}\) einen Grundmodul vom Range \(r\) und vom Grade \(n\), der so gewählt ist, daß \((\overline{\mathfrak M},\overline{\mathfrak N})=\mathfrak E_n\) wird, so ist (Nr. 39f), 40, 59)
\[ \operatorname{Kl.}\overline{\mathfrak M}=\operatorname{Kl.}\mathfrak M: \operatorname{Kl.}\mathfrak d,\qquad \operatorname{Kl.}\overline{\mathfrak M}\cdot\operatorname{Kl.}\overline{\mathfrak N}=1,\qquad \operatorname{Kl.}\overline{\mathfrak N}=\operatorname{Kl.}\mathfrak J|\mathfrak J'=\varkappa,\]
also
\[\operatorname{Kl.}\mathfrak M=\frac{\operatorname{Kl.}\mathfrak d}{\varkappa}. \tag{123}\]
Der Modultypus \([\mathfrak J|\mathfrak J']\) ist durch seine Klasse \(\varkappa\) und seinen Rang \(r\) bestimmt, der endliche Typus \(\mathfrak J'\) durch seine Invarianten \(\mathfrak a_k\). Als Bestimmungselemente von \([\mathfrak J]=[\mathfrak E_n|\mathfrak M]\) erhalten wir daher
\[ \varkappa;\ r;\ \mathfrak a_1,\mathfrak a_2,\cdots. \]
Nun sind die Ideale \(\mathfrak a_k\) die Elementarteiler von \(\mathfrak M\) (von Einsen und Nullen abgesehen), \(r\) ist \(=n-\operatorname{Rg.}\mathfrak M=\operatorname{Grad}\mathfrak M-\operatorname{Rg.}\mathfrak M\), und statt \(\varkappa\) kann zufolge der Gleichung (123), in welcher \(\mathfrak d\) das Produkt der von \(0\) verschiedenen Elementarteiler von \(\mathfrak M\) bezeichnet, \(\operatorname{Kl.}\mathfrak M\) als Bestimmungselement eintreten. Somit ergibt sich:

\NFolio{12}{339}\emph{Damit die Restklassensysteme zweier Moduln \(\mathfrak M_1,\mathfrak M_2\) isomorph sind, ist notwendig und hinreichend,}

\emph{1. daß beide Moduln dieselben Elementarteiler haben, abgesehen von solchen, die sich auf 1 reduzieren,}

\emph{2. daß die Differenz zwischen Grad und Rang für beide Moduln gleich groß ist,}

\emph{3. daß beide Moduln zu derselben Klasse gehören.}

Bei Gleichheit von Rang und Grad erübrigt sich die Angabe der dritten Bedingung, da diese alsdann stets erfüllt ist, wenn es die erste ist. \emph{Für Moduln gleichen Grades ist Übereinstimmung in Elementarteilern und Klasse die notwendige und hinreichende Bedingung für den Isomorphismus der Restklassensysteme.}

Jeder Basis von \(\mathfrak J\) entspricht ein bestimmter Modul, dessen Restklassensystem zu \(\mathfrak J\) isomorph und dessen Grad gleich der Anzahl der Basiselemente ist (Nr. 58). Aus (122) folgt daher, daß eine Basis von \(\mathfrak J\) nicht weniger als \(r+s\) Elemente enthalten kann. Im Falle \(s=0\) ist \([\mathfrak J]\) Modultypus, und für diesen Fall wurde in Nr. 27 gezeigt, daß eine irreduzible Basis \(r (=r+s)\) oder \(r+1\) Elemente besitzt, je nachdem \(\mathfrak J\) zur Hauptklasse gehört oder nicht. Wir wollen zeigen, \emph{daß im Falle \(s>0\) eine irreduzible Basis stets nur \(r+s\) Elemente enthält.} Im Falle \(r=0\) ergibt sich dies unmittelbar aus der Definition des Stufenbegriffs. Setzen wir also \(r>0\) voraus. Dann können wir (Nr. 59) ein zu \(\mathfrak J|\mathfrak J'\) isomorphes Teilsystem \(\mathfrak T\) von \(\mathfrak J\) so bestimmen, daß jedes Element aus \(\mathfrak J\) als Summe eines Elementes aus \(\mathfrak J'\) und eines Elementes aus \(\mathfrak T\) darstellbar ist. \(\mathfrak J'\) hat eine Basis aus \(s\) Elementen
\[ \alpha_1,\cdots,\alpha_s, \]
deren Ordnungen \(\mathfrak a_1,\cdots,\mathfrak a_s\) die Invarianten von \(\mathfrak J'\) sind. Aus
\[ \operatorname{Rg.}\mathfrak T=\operatorname{Rg.}\mathfrak J|\mathfrak J'=r,\quad \operatorname{Kl.}\mathfrak T=\operatorname{Kl.}\mathfrak J|\mathfrak J'=\varkappa\]
folgt ferner (Nr. 32), daß wir nach Annahme zweier Zahlen \(c,c'\), deren erste zu \(\mathfrak a_1\) teilerfremd ist, und deren größter gemeinsamer Teiler der Klasse \(\varkappa\) angehört eine Basis von \(\mathfrak T\)
\[ \tau_1,\tau_2,\cdots,\tau_r,\tau'_r, \]
so bestimmen können, daß
\[ c \tau_r+c' \tau'_r=0 \]
wird. Die \(r+s+1\) Elemente
\[\tau_1,\cdots,\tau_r,\tau'_r,\alpha_1,\cdots,\alpha_s \tag{124}\]
bilden dann eine Basis von \(\mathfrak J\). Hat man nun irgend ein Element von der Form
\[q\tau_r+q'\tau'_r+m\alpha_1, \tag{125}\] \NFolio{12}{340}wo \(q,q',m\) beliebige ganze Zahlen aus \(\mathfrak K\) sind, und bezeichnet \(l\) irgend eine Lösung der Kongruenz
\[ cx\equiv q - m \pmod{\mathfrak a_1},\]
so ist \((cl - q+m)\alpha_1=0\), also
\[ \begin{aligned} q\tau_r+q'\tau'_r+m\alpha_1 &=q\tau_r+q'\tau'_r+(q-cl)\alpha_1\\ &=(q-cl)(\tau_r+\alpha_1)+cl\tau_r+q'\tau'_r\\ &=(q-cl)(\tau_r+\alpha_1)+l(c\tau_r+c'\tau'_r)+(q'-c'l)\tau'_r\\ &=(q-cl)(\tau_r+\alpha_1)+(q'-c'l)\tau'_r; \end{aligned} \]
d. h. ein Element von der Form (125) ist auch in der Form
\[ a(\tau_r+\alpha_1)+b\tau'_r \]
darstellbar. Man erhält also aus (124) eine Basis von \(r+s\) Elementen, indem man die beiden Elemente \(\tau_r\) und \(\alpha_1\) durch das eine Element \(\tau_r+\alpha_1\) ersetzt.

\section*{§ 9. Ergänzungen.}

66. Unimodulare Systeme und Äquivalenz. --- Als unimodulares System bezeichnen wir jedes quadratische System, dessen Elemente ganze Zahlen aus \(\mathfrak K\) sind, und dessen Determinante eine Einheit ist. Die unimodularen Systeme eines Grades \(m\) reproduzieren sich durch Multiplikation. Das zu einem unimodularen System \(E\) reziproke System \(E^{-1}\) ist wieder unimodular.

Ist \(A\) ein \(m\)-zeiliges Rechteck vom Grade \(n\), \(E\) irgend ein unimodulares System vom Grade \(m\), und wird \(EA=B\) gesetzt, so folgt \(E^{-1}B=A\); \(A\) und \(B\) sind also linksäquivalent. Die zu \(A\) linksäquivalenten Rechtecke von der Form \(EA\) haben, wie \(A\), \(m\) Zeilen. Wir wollen zeigen, daß umgekehrt jedes \(m\)-zeilige zu \(A\) linksäquivalente Rechteck in der Form \(EA\) darstellbar ist, also den Satz beweisen:

I. \emph{Sind \(A\) und \(B\) linksäquivalente Rechtecke von gleich vielen Zeilen, so besteht eine Relation}
\[ B=EA,\]
\emph{wo \(E\) unimodular ist.}

Wir bezeichnen mit \(n\) den Grad, mit \(r\) den Rang, mit \(m\) die Anzahl der Zeilen der Rechtecke \(A,B\), sodaß \(m\geq r\) ist. Aus unserer Voraussetzung folgt zunächst das Bestehen einer Relation
\[B=SA, \tag{126}\]
wo \(S\) ein quadratisches System vom Grade \(m\) ist. Aus dieser folgt, wenn mit \(\mathfrak d_r\) der \(r^{\text{te}}\) Determinantenteiler von \(A\) und \(B\), mit \(\mathfrak d\) das durch die Determinante von \(S\) repräsentierte Hauptideal bezeichnet wird,
\[ \mathfrak d_r\Sic{12-14}=\mathfrak d\cdot\mathfrak d_r. \]
Ist daher \(m=r\), so ergibt sich \(\mathfrak d_r\ne0\), \(\mathfrak d=1\); d. h. \(S\) ist unimodular.

\NFolio{12}{341}Es sei jetzt \(m>r\). Dann wollen wir den folgenden Satz beweisen, der den Satz I. enthält:

II. \emph{Sind \(A\) und \(B\) linksäquivalente \(m\)-zeilige Rechtecke vom Range \(r\), und ist \(m>r\), \(g\) eine beliebige ganze Zahl aus \(\mathfrak K\), so besteht eine Relation}
\[ B=GA,\]
\emph{in welcher die Determinante von \(G\) gleich \(g\) ist.}

Wir gehen beim Beweise von der Gleichung (126) aus und geben dieser Gleichung, indem wir die Zeilen der Rechtecke \(A,B,S\) mit
\[ \alpha_i,\beta_i,\sigma_i \qquad (i=1,\cdots,m) \]
bezeichnen, die Form
\[\beta_i=\sigma_i A \qquad (i=1,\cdots,m). \tag{127}\]
Hierbei sind die Produkte \(\sigma_i A\) nach der allgemeinen Definition der Multiplikation rechteckiger Systeme zu verstehen, wenn Zeilen als einzeilige Recktecke\Sic{12-15} aufgefaßt werden.

Es sei zunächst \(m=r+1\). Dann besteht zwischen den Zeilen \(\alpha_1,\cdots,\alpha_m\) eine Relation, die wir in der Form
\[\tau A=0 \tag{128}\]
schreiben können, und die sämtlichen dieser Gleichung genügenden Zeilen \(\tau\) bilden einen Grundmodul \(\overline{\tau}\) vom Grade \(m=r+1\) und vom Range 1. Ist \(\varrho\) irgend eine Zeile vom Grade \(m\), so gehört \(\varrho A\) dem Modul \(\operatorname{Md.}A=\operatorname{Md.}B\) an. Man hat daher eine Gleichung
\[ \varrho A=c_1\beta_1+\cdots+c_m\beta_m=(c_1\sigma_1+\cdots+c_m\sigma_m)A,\]
aus welcher folgt, daß \(\varrho-c_1\sigma_1-\cdots-c_m\sigma_m\) dem Modul \(\overline{\tau}\) angehört. Da hiernach \(\varrho\) aus den Basiszeilen von \(\operatorname{Md.}S\) und aus Zeilen des Moduls \(\overline{\tau}\) komponierbar ist, so folgt
\[ (\operatorname{Md.}S,\overline{\tau})=\mathfrak E_m \]
oder, wenn die (proportionalen) Zeilen \(\tau,\tau'\) eine Basis von \(\tau\)\Sic{12-16} bilden und mit \(T\) das aus \(\sigma_1,\cdots,\sigma_m,\tau,\tau'\) gebildete Rechteck bezeichnet wird,
\[\operatorname{Md.}T=\mathfrak E_m. \tag{129}\]

Es mögen die Zeilen \(\sigma_i\) (\(i=1,\cdots,m\)), \(\tau,\tau'\) aus den Zahlen
\[ c_{ik},\,t_k,\,t'_k \qquad (k=1,\cdots,m) \]
bestehen, es sei \(\overline{c}_{ik}\) die Adjunkte von \(c_{ik}\) im quadratischen System \(S=(c_{ik})\), \(d\) die Determinante dieses Systems, und es werde
\[\sum_k \overline{c}_{ik} t_k=u_i,\quad \sum_k \overline{c}_{ik} t'_k=u'_i \qquad (i,k=1,\cdots,m) \tag{130}\] \NFolio{12}{342}gesetzt. Dann stellen die Zahlen
\[ d,u_1,\cdots,u_m,u'_1,\cdots,u'_m \]
die Determinanten \(m^{\text{ten}}\) Grades dar, welche man dem Rechteck \(T\) entnehmen kann, abgesehen von solchen Determinanten, welche die beiden proportionalen Zeilen \(\tau,\tau'\) enthalten, also verschwinden. Aus (129) folgt daher
\[(d,u_1,\cdots,u_m,u'_1,\cdots,u'_m)=1. \tag{131}\]
Ferner ergibt sich aus (130)
\[ \sum_i u_i c_{il}=\sum_{ik} c_{il} \overline{c}_{ik} t_k=d\cdot t_l,\quad \sum_i u'_i c_{il}=\sum_{ik} c_{il} \overline{c}_{ik} t'_k=d\cdot t'_l \quad (i,k,l=1,\cdots,m),\]
und hieraus, da die \(2m\) Zahlen \(t_1,\cdots,t_m,t'_1,\cdots,t'_m\) keinen gemeinsamen Faktor haben, daß jeder gemeinsame Faktor der \(2m\) Zahlen \(u_1,\cdots,u_m,u'_1,\cdots,u'_m\) notwendig auch in \(d\) enthalten sein muß. Aus (131) folgt daher, daß auch
\[ (u_1,\cdots,u_m,u'_1,\cdots,u'_m)=1 \]
sein muß. Hiernach können wir \(2m\) ganze Zahlen \(q_1,\cdots,q_m,q'_1,\cdots,q'_m\) so bestimmen, daß
\[ d+q_1 u_1+\cdots+q_m u_m+q'_1 u'_1+\cdots+q'_m u'_m=g \]
wird, wo \(g\) die in Satz II bezeichnete Zahl ist. Zufolge (130) ist \(q_i u_i+q'_i u'_i\) die Determinante des quadratischen Systems, welches man aus \(S=(c_{ik})\) erhält, wenn man die \(i^{\text{te}}\) Zeile \(\sigma_i\) durch \(\tau_i=q_i \tau+q'_i \tau'\) ersetzt, und mithin ist \(g\) die Determinante des quadratischen Systems \(G\), dessen Zeilen
\[ \sigma_1+\tau_1,\cdots,\sigma_m+\tau_m \]
sind. Nun ist aber
\[ (\sigma_i+\tau_i) A=\sigma_i A+\tau_i A=\sigma_i A=\beta_i,\]
also
\[ GA=B. \]
Damit ist unser Satz für den Fall \(m=r+1\) bewiesen.

Es sei jetzt \(m>r+1\). Die Zeilen \(\tau\), welche der Gleichung \(\tau A=0\) genügen, bilden dann einen Modul vom Grade \(m\) und vom Range \(m - r\geq2\), und zwar wieder einen Grundmodul, weil jede zu einer solchen Zeile proportionale Zeile wieder die Gleichung \(\tau A=0\) erfüllt. Ist daher \(\tau_1,\cdots,\tau_{m-r},\tau'_{m-r}\) eine normale Basis dieses Moduls, so ist in dem von den \(m - r - 1\) Zeilen \(\tau_1,\cdots,\tau_{m-r-1}\) gebildeten Rechteck der \((m - r - 1)^{\text{te}}\) Determinantenteiler \(=1\). Man kann daher ein quadratisches System \(E\) vom Grade \(m\) bilden, dessen \(m - r - 1\) letzte Zeilen \(\tau_1,\cdots,\tau_{m-r-1}\) sind, und dessen Determinante 1 ist. Dann bestehen in \(EA\) die letzten \(m - r - 1\) Zeilen aus Nullen. Ebenso kann man ein quadratisches System \(\overline{E}\) von der \NFolio{12}{343}Determinante \(1\) so bestimmen, daß in \(\overline E B\) die letzten \(m-r-1\) Zeilen aus Nullen bestehen. Setzt man dann
\[EA=C,\qquad \overline E B=D, \tag{132}\]
und bezeichnet man mit \(C',D'\) diejenigen Rechtecke, welche aus den ersten \(r+1\) Zeilen von \(C\) bzw. \(D\) bestehen, so ist
\[ \operatorname{Md.}C'=\operatorname{Md.}C=\operatorname{Md.}A=\operatorname{Md.}B=\operatorname{Md.}D=\operatorname{Md.}D'. \]
\(C'\) und \(D'\) sind also linksäquivalente Rechtecke; und da ihr Rang \(r\), die Anzahl ihrer Zeilen aber \(r+1\) ist, so läßt sich, wie bereits bewiesen, ein quadratisches System
\[ G'=(q_{ik})\qquad(i,k=1,\cdots,r+1) \]
von der Determinante \(g\) so bestimmen, daß
\[G'C'=D' \tag{133}\]
wird. Wir ergänzen jetzt \(G'\) zu einem quadratischen System
\[ G=(q_{ik})\qquad(i,k=1,\cdots,m) \]
vom Grade \(m\) in der Weise, daß alle hinzukommenden Elemente außerhalb der Diagonale \(=0\), in der Diagonale \(=1\) sind. Dann folgt aus (133)
\[ GC=D,\]
also nach (132)
\[ (\overline E^{-1}GE)A=B,\]
wobei \(\overline E^{-1}GE\) die Determinante \(g\) hat. Damit ist Satz II, also auch Satz I allgemein bewiesen.

Analoge Sätze bestehen für die Rechtsäquivalenz. Sind \(A\) und \(B\) irgend zwei äquivalente Rechtecke, so besteht eine Gleichung
\[ B=PAQ,\]
und es sind \(A\) und \(PA\) links-, \(B\) und \(PA\) rechtsäquivalent. Haben \(A\) und \(B\) gleichviele Zeilen und gleichviele Kolonnen, so werden \(P\) und \(Q\) quadratisch und können dem Vorangehenden zufolge unimodular angenommen werden.

67. Erweiterungen. --- Der in der vorliegenden Arbeit behandelte Gegenstand kann in verschiedener Weise erweitert werden. So liegt es nahe, die Beschränkung auf \emph{endliche} algebraische Körper aufzuheben, also für \(\mathfrak K\) irgend einen von algebraischen Zahlen konstituierten Körper zu wählen. Die für die Äquivalenz und Teilbarkeit rechteckiger Systeme geltenden Bedingungen sind dann genau dieselben wie im Bereich endlicher Körper. Nur die in Nr. 23 gegebene Definition des Modulbegriffs bedarf einer Einschränkung. Diese Definition läuft darauf hinaus, daß der Modul \(n^{\text{ten}}\) Grades als ein ideales Teilsystem des Systems aller Zeilen \(n^{\text{ten}}\) \NFolio{12}{344}Grades erklärt wird. In Nr. 25 wird dann gezeigt, daß jeder Modul eine endliche Basis besitzt. Dieser Satz würde aber nicht mehr gelten müssen, wenn \(\mathfrak K\) nicht endlich ist, und es wird hier notwendig, die Forderung einer endlichen Basis in die Definition des Moduls aufzunehmen. (Es ergibt sich dann wieder, daß ein Modul vom Range \(r\) eine Basis aus \(r+1\) Zeilen besitzt). Entsprechend hat man als Ideal (Modul ersten Grades) jedes ideale Teilsystem des Systems aller ganzen Zahlen aus \(\mathfrak K\) anzusehen, welches eine endliche Basis hat. Die Einteilung der Ideale in Idealklassen erfolgt nach demselben Prinzip wie bei endlichen Körpern, und der einzige Unterschied ist der, daß die Anzahl der Klassen nicht endlich zu sein braucht. Daß die für die Teilbarkeit eines Rechtecks \(B\) durch ein Rechteck \(A\), bzw. für die Äquivalenz von \(A\) und \(B\) angegebenen Bedingungen auch für den Fall eines nicht endlichen Körpers erfüllt sein müssen, ergibt sich genau wie im Falle des endlichen Körpers. Will man zeigen, daß die Bedingungen hinreichend sind, so hat man nur zu beachten, daß sich stets ein \emph{endlicher} (alle Elemente der Rechtecke \(A,B\) enthaltender) Teilkörper \(\mathfrak K'\) angeben läßt, in welchem diese Bedingungen erfüllt sind, wenn sie es in \(\mathfrak K\) sind. Ist \(\mathfrak K\) der Körper aller algebraischen Zahlen, so ist die Zahl der Idealklassen 1; in allen solchen Fällen ist für die Teilbarkeit von \(B\) durch \(A\) notwendig und hinreichend, daß jeder Elementarteiler von \(B\) durch den entsprechenden von \(A\) teilbar ist.

68. Ältere Literatur. --- Die ältesten Untersuchungen, welche sich auf die Teilbarkeit rechteckiger Systeme beziehen, liegen 50 Jahre zurück. In einer Arbeit von Stephen Smith vom Jahre 1861 (On Systems of Linear Indeterminate Equations and Congruences, London Philos. Trans. 151, S. 293--326) finden sich zuerst die Begriffe (nicht die Namen) Determinanten- und Elementarteiler bei rechteckigen Systemen mit ganzzahligen Elementen des natürlichen Rationalitätsbereichs. Auch der Nachweis, daß jeder Elementarteiler im folgenden aufgeht, wird schon in dieser Arbeit gegeben. 1873 zeigte Smith (Proc. London Math. Soc. 4, S. 236ff.), daß für die Äquivalenz rechteckiger Systeme die Übereinstimmung in den Elementarteilern nicht nur notwendig sondern auch hinreichend ist. Die Frage nach den Teilbarkeitsbedingungen wurde aber erst von Frobenius vollständig erledigt (J. f. Math. 88 (1879), S. 96).

Die hier in dem Abschnitt über ideale Systeme ausgeführten Untersuchungen sind für den Fall des natürlichen Rationalitätsbereiches von der Theorie der Gruppen von vertauschbaren Elementen nur formal verschieden. Diese Theorie wurde von Kronecker und von Frobenius und Stickelberger (J. f. Math. 86 (1878), S. 217) entwickelt, die auch den Zusammenhang mit der Modultheorie aufdeckten. Die der Gruppentheorie entlehnte Bezeichnung „Isomorphismus“ findet sich auch in meiner Arbeit \NFolio{12}{345}„Zur Theorie der Moduln“ (Math. Ann. 52 (1898), S. 1), wo sie etwas anders als in der vorliegenden Arbeit verwandt wird. Es sind nämlich dort zwei Moduln isomorph genannt, wenn (nach der hier eingeführten Bezeichnungsweise) die Systeme ihrer Restklassen isomorph sind.

Im Gebiete algebraischer Körper sind diese Untersuchungen hier wohl zuerst durchgeführt. Daß eine solche Ausdehnung auch für andere Fragen von Interesse ist, zeigen die neuen wichtigen Untersuchungen von I. Schur zur Theorie der linearen Substitutionsgruppen (Math. Ann. 71, S. 355), bei welchen die Ergebnisse des ersten Teiles dieser Arbeit benutzt werden.

Breslau, den 10. Dezember 1911.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{13}{1913}{\texorpdfstring{Bedingt konvergente Reihen und konvexe Systeme I}{Bedingt konvergente Reihen und konvexe Systeme I}}
\PaperTitle{Bedingt konvergente Reihen und konvexe Systeme.}\SourceLine{Journal für die reine und angewandte Mathematik 143 (1913), 128--175} \begin{center} \NFolio{13}{128}Von Herrn Ernst Steinitz in Breslau. \end{center}

\section*{Einleitung.}

Cauchy hat zuerst bemerkt, daß die Konvergenz gewisser Reihen von der Anordnung ihrer Glieder abhängig ist, und hat damit diejenige Erscheinung entdeckt, die man heute als \emph{bedingte Konvergenz} zu bezeichnen pflegt. Dirichlet zeigte, daß jede absolut konvergente Reihe unbedingt konvergiert und bei jeder Anordnung dieselbe Summe ergibt. Er erkannte ferner, daß bei gewissen nicht absolut konvergenten Reihen durch Umstellung der Glieder eine konvergente Reihe mit anderer Summe erzielt werden kann. Diese beiden Bemerkungen wurden durch die Untersuchungen Riemanns ergänzt, welcher erstens die völlige Äquivalenz von absoluter und unbedingter Konvergenz dartat und zweitens bewies, daß eine \Example{8}bedingt konvergente Reihe reeller Zahlen zu einer konvergenten Reihe mit beliebig vorgeschriebener (reeller) Summe umgeordnet werden kann, oder, wie wir es ausdrücken wollen, daß der „Summenbereich“ einer solchen Reihe alle reellen Zahlen umfaßt.

Es liegt nahe, die Frage nach dem Summenbereich im komplexen Gebiete aufzuwerfen. Hier treten uns sofort zwei verschiedene Typen bedingt konvergenter Reihen entgegen. Bezeichnet \(g\) eine Gerade in der komplexen Zahlenebene, \(\alpha\) einen Punkt auf \(g\), \(\omega\ne0\) einen Punkt auf der durch den Nullpunkt gezogenen Parallelen, endlich
\[ a_1+a_2+\cdots+a_n+\cdots \]
eine bedingt konvergente reelle Reihe, so folgt aus dem Riemannschen Satze sofort, daß die komplexe Reihe
\[ \alpha+a_1\omega+a_2\omega+\cdots+a_n\omega+\cdots \]
\NFolio{13}{129}jeden komplexen Wert von der Form \(\alpha+r\omega\) haben kann, unter \(r\) jede reelle Zahl verstanden; d. h. \emph{der Summenbereich der Reihe ist die Gerade \(g\)}. Ist ferner
\[ b_1+b_2+\cdots+b_n+\cdots \]
irgendeine zweite reelle bedingt konvergente Reihe, so kann
\[ b_1 i+b_2 i+\cdots+b_n i+\cdots \]
jeden rein imaginären Wert erhalten, und der Summenbereich der aus den Zahlen
\[ a_1,b_1 i,a_2,b_2 i,\ldots a_n,b_n i,\ldots \]
gebildeten Reihe umfaßt \emph{die ganze Ebene}.

Nun entsteht aber die Frage, ob mit den beiden hier durch Beispiele aufgewiesenen Typen alle Typen bedingt konvergenter komplexer Reihen erschöpft sind. Dies ist in der Tat der Fall, d. h. \emph{der Summenbereich einer bedingt konvergenten komplexen Reihe ist entweder eine Gerade oder die ganze Ebene}. Bei Ausdehnung der Untersuchung auf komplexe Zahlen mit \(n\) Einheiten, die man in üblicher Weise als Punkte eines \(n\)-dimensionalen Raumes deutet, ergibt sich das analoge Resultat: \emph{Der Summenbereich einer bedingt konvergenten Reihe ist stets eine lineare Mannigfaltigkeit}.

Zu diesem Ergebnis bin ich vor sieben Jahren gelangt und habe es damals Herrn E. Landau mitgeteilt, der mich bald darauf auf eine damals gerade erschienene Arbeit von P. Lévy\footnote{Sur les séries semi-convergentes, Nouv. ann. d. Math. 64, 4. Sér. 5 (1905).} hinwies, in welcher derselbe Gegenstand behandelt ist. Nach einem flüchtigen Blick in diese Arbeit, welche einen dem meinigen verwandten, aber einfacheren Gedankengang verfolgt, glaubte ich von einer Publikation absehen zu sollen. In enger Beziehung zu meiner Behandlung des Reihenproblems steht aber mein Aufsatz: „Über diejenigen konvexen Polyeder mit \(n\) Grenzflächen, welche nicht durch \(n-4\) ebene Schnitte aus einem Tetraeder abgeleitet werden können“,\footnote{Arch. d. Math. und Phys., III. Reihe, XIV, p. 1 (1907).} den ich ein Jahr darauf publizierte. Die Theorie der konvexen Punktmengen hat sich in neuerer Zeit überhaupt mehr und mehr als ein wichtiges Hilfsmittel für Untersuchungen in den verschiedensten Gebieten der Mathematik bewährt. Es erschien mir daher angebracht, ihre Grundlagen im Zusammenhange darzustellen.\footnote{In neuerer Zeit hat C. Carathéodory in der Arbeit „Über den Variabilitätsbereich der Fourierschen Konstanten von positiven harmonischen Funktionen“, Rend. del Circ. mat. di Palermo XXXII (1911) eine kurze und übersichtliche Darstellung der grundlegenden Sätze über konvexe Punktmengen gegeben, soweit er ihrer für seine Zwecke bedarf. Ich möchte schon hier darauf hinweisen, daß ich den Begriff konvex etwas anders fasse als Minkowski und Carathéodory, indem ich ihn nicht auf abgeschlossene und ganz im Endlichen liegende Punktmengen beschränke. Dies ist für die Behandlung des Reihenproblems wesentlich.} \NFolio{13}{130}Dies soll hier geschehen. Wenn ich in Verbindung damit nun doch das Reihenproblem behandle, so geht die Anregung hierzu auf Herrn Landau zurück, der in neueren Lehrbüchern der Analysis bezüglich der komplexen Reihen geradezu falsche Angaben fand, sich auch bei der Durchsicht der Lévyschen Arbeit von ihrer Richtigkeit nicht überzeugen konnte. Das hat mich veranlaßt, diese Arbeit nochmals aufs genaueste durchzustudieren. Sie ist sehr knapp, ja sprunghaft gehalten und im Ausdruck oft unklar. Wer die Lösung nicht bereits kennt, wird stellenweise kaum erraten können, was gemeint ist. Kennt man die Lösung, so überzeugt man sich leicht, daß die Gesichtspunkte, in deren Auffindung die hauptsächlichen Schwierigkeiten der Aufgabe liegen, soweit sie sich auf die gewöhnlichen komplexen Zahlen bezieht, wirklich gefunden sind. Daß die Ausführungen im einzelnen richtig sind, wenn sie auch zur vollständigen Erledigung der Aufgabe nicht ausreichen, das zu konstatieren, ist aber auch dann noch recht mühsam. So sehr es zu mißbilligen ist, wenn Publikationen in so mangelhafter Form erfolgen, daß zu ihrem Verständnis noch ausführliche Kommentare notwendig sind, es muß zugegeben werden, daß Herr Lévy den angegebenen Satz für Reihen mit gewöhnlichen komplexen Zahlen in der zitierten Arbeit zum großen Teil bewiesen hat. Anders steht es mit dem Satze für die allgemeinen komplexen Zahlen, da hier nur Resultate angegeben werden. Damit soll nicht gesagt sein, daß Herr Lévy nicht auch für den allgemeinen Fall einen Beweis gefunden hat, noch weniger, daß er ihn nicht habe finden können. Aber man kann nicht sagen, daß dieser Beweis in seiner Arbeit enthalten ist, da hierzu ergänzende Untersuchungen im \(n\)-dimensionalen Raume notwendig werden, die nur im Falle \(n=2\) noch trivial sind. Um dies im einzelnen darzulegen, habe ich im Abschnitt V der vorliegenden Arbeit den allgemeinen Beweis im wesentlichen in der Form \NFolio{13}{131}gegeben, wie ich ihn ursprünglich fand, und dabei genau ausgeführt, welche für den Beweis wesentlichen Punkte sich auch bei Herrn Lévy finden und welche bei ihm fehlen. In Abschnitt IV ist ein auf ganz anderer Grundlage ruhender Beweis mitgeteilt, den ich erst vor einigen Jahren fand. Er hat den Vorzug, das Problem direkter anzugreifen, ist bei beliebigem \(n\) auch kürzer. Hier wird auch eine einfache geometrische Deutung für den Punkt, der die Summe einer unbedingt konvergenten Reihe, und allgemeiner für die lineare Mannigfaltigkeit, die den Summenbereich einer bedingt konvergenten Reihe darstellt, gegeben. Die Grundlagen der \(n\)-dimensionalen Geometrie, welche hier überall gebraucht werden, hätten als bekannt vorausgesetzt werden können. Ich habe es aber vorgezogen, sie nochmals abzuleiten. Dabei kommt natürlich alles auf die Form der Darstellung an. Ich glaube, daß die hier gewählte ihre Vorzüge besitzt und darum nicht überflüssig erscheinen wird.

\section*{I. Lineare Mannigfaltigkeiten.}

§ 1. Wir betrachten nebeneinander zwei Zahlsysteme:

1) den Körper \(R\) der reellen Zahlen,

2) ein aus \(R\) abgeleitetes System \(\mathrm P_n=\mathrm P\) von komplexen Zahlen mit \(n\) Einheiten \(\varepsilon_1,\varepsilon_2,\ldots \varepsilon_n\), d. h. ein System, für welches folgende Festsetzungen gelten:

\emph{Jedes Element aus \(\mathrm P\) ist ein Ausdruck von der Form}
\[ \gamma=c_1\varepsilon_1+c_2\varepsilon_2+\cdots+c_n\varepsilon_n, \]
\emph{wo \(c_1,c_2,\ldots c_n\) beliebige reelle Zahlen sind. Sind}
\[ \alpha=a_1\varepsilon_1+\cdots+a_n\varepsilon_n, \qquad \beta=b_1\varepsilon_1+\cdots+b_n\varepsilon_n \]
\emph{irgend zwei komplexe Zahlen, so soll nur dann \(\alpha=\beta\) sein, wenn \(a_1=b_1,\ldots a_n=b_n\) ist. Es ist ferner}
\[ \alpha+\beta=(a_1+b_1)\varepsilon_1+\cdots+(a_n+b_n)\varepsilon_n, \qquad \alpha-\beta=(a_1-b_1)\varepsilon_1+\cdots+(a_n-b_n)\varepsilon_n \]
\emph{und, wenn \(c\) eine beliebige reelle Zahl bedeutet,}
\[ c\alpha=(ca_1)\varepsilon_1+\cdots+(ca_n)\varepsilon_n \]
\emph{zu setzen.}

In der Folge bezeichnen wir stets mit kleinen lateinischen Buchstaben reelle, mit kleinen griechischen Buchstaben komplexe Zahlen; große lateinische und griechische Buchstaben bezeichnen Systeme reeller bzw. komplexer Zahlen. Die beiden Zahlenarten werden als vollkommen verschieden \NFolio{13}{132}betrachtet; es soll also nicht \(R\) als Teilsystem von \(\mathrm P\) angesehen werden. Doch bezeichnen wir mit 0 sowohl die reelle Zahl als auch die komplexe Zahl \(c_1\varepsilon_1+\cdots+c_n\varepsilon_n\), deren sämtliche Koeffizienten \(c\) gleich 0 sind. Da wir die komplexen Zahlen auch als Punkte eines \(n\)-dimensionalen Raumes deuten, nennen wir die Koeffizienten \(c\) einer komplexen Zahl \(\gamma\) auch \emph{Koordinaten von \(\gamma\)}. \(p\) komplexe Zahlen \(\gamma_1,\ldots \gamma_p\) heißen \emph{linear abhängig}, wenn eine lineare Relation \(c_1\gamma_1+\cdots+c_p\gamma_p=0\) existiert, in der nicht alle Koeffizienten \(c\) verschwinden; andernfalls heißen sie \emph{\Example{51}linear unabhängig}. Besteht zwischen den komplexen Zahlen \(\gamma,\gamma_1,\ldots \gamma_p\) eine Beziehung von der Form \(\gamma=c_1\gamma_1+\cdots+c_p\gamma_p\), so heißt \(\gamma\) \emph{komponierbar aus} \(\gamma_1,\ldots \gamma_p\).

§ 2. \emph{Moduln.} --- Ein System \(\mathrm M\) von komplexen Zahlen heiße ein \emph{Modul}, wenn es den beiden Forderungen genügt:

a) Ist \(\alpha\) ein Element aus \(\mathrm M\), \(c\) eine beliebige reelle Zahl, so gehört allemal auch \(c\alpha\) zu \(\mathrm M\).

b) Sind \(\alpha,\beta\) Elemente aus \(\mathrm M\), so gehört auch \(\alpha+\beta\) zu \(\mathrm M\).

Aus dieser Definition erhellt sofort:

\emph{Jeder Modul enthält das Element \(0\), und dieses bildet für sich einen Modul.}

\emph{Hat man ein System von endlich- oder unendlichvielen Moduln, so stellt die Gesamtheit der komplexen Zahlen, die allen diesen Moduln gemeinsam sind, wieder einen Modul dar}. --- Dieser soll als \emph{Durchschnitt} der gegebenen Moduln bezeichnet werden.

Ist \(\mathrm A\) ein beliebiges System komplexer Zahlen und \(\Delta\) der Durchschnitt aller Moduln, welche \(\mathrm A\) enthalten (und es gibt wenigstens einen solchen Modul, nämlich das System \(\mathrm P\) aller komplexen Zahlen), so ist \(\Delta\) ebenfalls ein \(\mathrm A\) enthaltender Modul und kann demnach als der \emph{kleinste \(\mathrm A\) enthaltende Modul} bezeichnet werden. \emph{Es gibt} also \emph{zu jedem System \(\mathrm A\) von komplexen Zahlen einen kleinsten \(\mathrm A\) enthaltenden Modul} --- er sei mit \(\mathit{Md.}\mathrm A\) bezeichnet --- \emph{welcher in allen \(\mathrm A\) enthaltenden Moduln enthalten ist}. Das System \(\mathrm A\) wird auch eine \emph{Basis von} \(\mathit{Md.}\mathrm A\) genannt.

\emph{Ist \(\mathrm A\) ein endliches System, bestehend aus den Zahlen}
\[ \alpha_1,\ldots \alpha_p, \]
\emph{so besteht \(\mathit{Md.}\mathrm A\) aus allen aus \(\alpha_1,\ldots \alpha_p\) komponierbaren Zahlen}. Denn aus der Moduldefinition folgt sofort, daß jeder \(\mathrm A\) enthaltende Modul auch \NFolio{13}{133}alle aus \(\mathrm A\) komponierbaren Zahlen enthalten muß, und daß die Gesamtheit dieser Zahlen selbst einen Modul darstellt.

Bleiben wir dabei, daß \(\mathrm A\) aus den Zahlen \(\alpha_1,\ldots \alpha_p\) besteht, und nehmen wir an, daß in \(\mathrm M=\mathit{Md.}\mathrm A\) \(r\) linear unabhängige Zahlen \(\beta_1,\ldots \beta_r\) vorkommen. Sei \(k\ge0\) die Anzahl derjenigen unter den Zahlen \(\beta\), welche auch in \(\mathrm A\) enthalten sind. Ist dann \(k<r\), so sei etwa \(\beta_r\) nicht in \(\mathrm A\) enthalten. Stellen wir jetzt \(\beta_r\) in der Form
\[\beta_r=c_1\alpha_1+\cdots+c_p\alpha_p \tag{1.}\]
dar, und lassen wir auf der rechten Seite alle Glieder, die den Koeffizienten 0 haben, fort, so muß wenigstens ein \(\alpha_i\) zurückbleiben, welches von \(\beta_1,\ldots \beta_r\) verschieden ist, da sonst zwischen den \(\beta\) eine lineare Relation bestände. Dann aber können wir die Gleichung (1.) nach \(\alpha_i\) auflösen, und es folgt, wenn \(\mathrm A'\) das System bezeichnet, welches aus \(\mathrm A\) dadurch hervorgeht, daß \(\alpha_i\) durch \(\beta_r\) ersetzt wird, \(\mathit{Md.}\mathrm A'=\mathit{Md.}\mathrm A=\mathrm M\). \(\mathrm A'\) ist eine Basis von \(\mathrm M\), welche wieder \(p\) Zahlen, und zwar \(k+1\) von den Zahlen \(\beta_1,\ldots \beta_r\) enthält. Ist \(k+1<r\), so können wir dieselbe Schlußweise wiederholen. Somit ergibt sich schließlich:

\emph{Besitzt der Modul \(\mathrm M\) eine Basis von \(p\) Zahlen, und enthält er \(r\) linear unabhängige Zahlen \(\beta_1,\ldots \beta_r\), so besitzt er auch eine Basis von \(p\) Zahlen, unter denen die Zahlen \(\beta_1,\ldots \beta_r\) sämtlich vorkommen.}

Hieraus folgt weiter:

\emph{In einem Modul, der eine Basis von \(p\) Zahlen besitzt, können nicht mehr als \(p\) linear unabhängige Zahlen vorkommen}, und --- da das System \(\mathrm P\) aller komplexen Zahlen die Basis \(\varepsilon_1,\ldots \varepsilon_n\) hat ---

\emph{Es gibt nicht mehr als \(n\) linear unabhängige komplexe Zahlen.}

Die Höchstzahl linear unabhängiger Elemente, die man einem Modul entnehmen kann, wird als \emph{Rang} oder \emph{Dimension des Moduls} bezeichnet. Hiernach hat \(\mathrm P\) die Dimension \(n\), während die Zahl 0 den einzigen Modul von der Dimension 0 darstellt.

Ist \(\mathrm M\) ein Modul von der Dimension \(r>0\), so kann nach dem Vorangehenden eine Basis von \(\mathrm M\) nicht weniger als \(r\) Elemente enthalten. Soll ein System \(\mathrm A\) von \(r\) Zahlen eine Basis von \(\mathrm M\) sein, so dürfen diese nicht linear abhängig sein; denn sonst könnte man eine von ihnen aus den andern komponieren und daher die Basis \(\mathrm A\) durch Fortlassen dieser Zahl reduzieren. Besteht aber \(\mathrm A\) aus \(r\) linear unabhängigen Zahlen \(\alpha_1,\ldots \alpha_r\), \NFolio{13}{134}und ist \(\alpha\) ein beliebiges Element aus \(\mathrm M\), so besteht, da \(r\) die Dimension von \(\mathrm M\) ist, eine Relation zwischen \(\alpha,\alpha_1,\ldots \alpha_r\), in welcher der Koeffizient von \(\alpha\) nicht verschwinden kann. \(\alpha\) ist also aus \(\alpha_1,\ldots \alpha_r\) komponierbar, mithin \(\mathit{Md.}\mathrm A=\mathrm M\). Somit ergibt sich:

\emph{Ist \(\mathrm M\) ein Modul von der Dimension \(r>0\), so bilden \(r\) Zahlen \(\alpha_1,\ldots \alpha_r\) aus \(\mathrm M\) dann und nur dann eine Basis von \(\mathrm M\), wenn sie linear unabhängig sind}. Wir können, wie sofort zu sehen, hinzusetzen, \emph{daß im letzteren Falle jede Zahl aus \(\mathrm M\) nur auf eine Weise in der Form \(c_1\alpha_1\cdots+c_r\alpha_r\)\Sic{13-1} darstellbar ist}.

Weiter folgt: \emph{Wenn von zwei Moduln \(\mathrm M\) und \(\mathrm N\) von gleicher Dimension \(r\) der eine \(\mathrm M\) den andern \(\mathrm N\) enthält, so sind sie identisch}. Denn eine Basis aus \(r\) Elementen von \(\mathrm N\) ist nach dem vorhergehenden Satze zugleich eine Basis von \(\mathrm M\). --- \emph{Das System \(\mathrm P\) aller komplexen Zahlen ist daher der einzige Modul von der Dimension \(n\)}. ---

Sind \(\mathrm A,\mathrm B\) zwei beliebige Moduln, ist \(\Delta\) ihr Durchschnitt, \(\Gamma\) der kleinste (der Durchschnitt) aller \(\mathrm A\) und \(\mathrm B\) enthaltenden Moduln, so besteht zwischen den Dimensionen \(a,b,c,d\) von \(\mathrm A,\mathrm B,\Gamma,\Delta\) die Beziehung
\[ a+b=c+d. \]
Denn wenn \(\delta_1,\ldots \delta_d\) eine Basis von \(\Delta\) bilden, so kann man durch Hinzunahme von \(a-d\) Zahlen \(\alpha_1,\ldots \alpha_{a-d}\) aus \(\mathrm A\), bzw. von \(b-d\) Zahlen \(\beta_1,\ldots \beta_{b-d}\) aus \(\mathrm B\) eine Basis von \(\mathrm A\) bzw. \(\mathrm B\) erhalten. Dann stellen die \(a+b-d\) Zahlen \(\delta_1,\ldots \delta_d,\alpha_1,\ldots \alpha_{a-d},\beta_1,\ldots \beta_{b-d}\), wie man leicht sieht, eine irreduzible Basis von \(\Gamma\) dar.

§ 3. \emph{Lineare Transformationen.}

Definition. Sind \(\alpha=a_1\varepsilon_1+\cdots+a_n\varepsilon_n\), \(\beta=b_1\varepsilon_1+\cdots+b_n\varepsilon_n\) irgend zwei komplexe Zahlen, so bezeichnen wir mit \(\alpha\beta\) die reelle Zahl \(a_1b_1+\cdots+a_nb_n\) (\emph{Graßmanns inneres Produkt}).

Es gelten die Identitäten
\begin{align} \alpha\beta&=\beta\alpha,\quad c(\alpha\beta)=(c\alpha)\beta,\quad c(\alpha+\beta)=c\alpha+c\beta,\quad (\alpha+\beta)\gamma=\alpha\gamma+\beta\gamma,\tag{2.}\\ \xi&=(\varepsilon_1\xi)\varepsilon_1+\cdots+(\varepsilon_n\xi)\varepsilon_n.\tag{3.} \end{align}

Definition. Die komplexe Veränderliche \(\eta=\varphi(\xi)\) heiße eine \emph{lineare (homogene) Funktion der Veränderlichen \(\xi\)}, wenn \(\varphi(\xi)\) für jedes \(\xi\) eindeutig definiert ist und die Gleichungen
\[ \varphi(c\xi)=c\varphi(\xi),\qquad \varphi(\xi_1+\xi_2)=\varphi(\xi_1)+\varphi(\xi_2) \]
bei beliebigen \(c,\xi,\xi_1,\xi_2\) bestehen.

Es seien \(\alpha_1,\ldots \alpha_n\) \(n\) feste linear unabhängige komplexe Zahlen, \NFolio{13}{135}so daß der Ausdruck \(c_1\alpha_1+\cdots+c_n\alpha_n\) jeden komplexen Wert einmal annimmt, wenn die Koordinaten \(c\) die reellen Zahlen durchlaufen. Setzt man dann, unter \(\beta_1,\ldots \beta_n\) beliebige feste komplexe Zahlen verstehend,
\[ \xi=c_1\alpha_1+\cdots+c_n\alpha_n, \qquad \varphi(\xi)=c_1\beta_1+\cdots+c_n\beta_n, \]
so folgt aus der Definition der linearen Funktionen unmittelbar, daß \(\varphi(\xi)\) eine lineare Funktion von \(\xi\) ist, und zwar die einzige, welche an den Stellen \(\alpha_1,\ldots \alpha_n\) die Werte \(\beta_1,\ldots \beta_n\) annimmt. \emph{Man kann} also \emph{eine lineare Funktion \(\varphi(\xi)\) bestimmen, indem man ihre Werte an \(n\) linear unabhängigen Stellen vorschreibt}. Damit \(\varphi(\xi)\) jedes komplexen Wertes fähig ist --- oder auch, damit \(\varphi(\xi)\) nur für \(\xi=0\) verschwindet ---, ist notwendig und hinreichend, daß die Zahlen \(\beta_1,\ldots \beta_n\) linear unabhängig sind. In diesem Falle wird auch umgekehrt \(\xi\) eine (eindeutige) lineare Funktion von \(\varphi(\xi)\). Man spricht dann von einer \emph{linearen (homogenen) Transformation} \(\varphi\), durch welche jedem \(\xi\) ein \(\eta=\varphi(\xi)\) eindeutig umkehrbar zugeordnet wird.

Ebenfalls als unmittelbare Folgerung aus der Definition der linearen Funktion \(\varphi(\xi)\) ergibt sich: \emph{Die Summe von linearen Funktionen ist eine lineare Funktion. Ist \(\varphi(\xi)\) eine lineare Funktion von \(\xi\), so auch \(c\cdot\varphi(\xi)\). Eine lineare Funktion von einer linearen Funktion von \(\xi\) ist eine lineare Funktion von \(\xi\). --- \((\alpha\xi)\cdot\beta\), wo \(\alpha,\beta\) beliebige Konstanten sind, stellt eine lineare Funktion von \(\xi\) dar. Durchläuft \(\xi\) einen \(r\)-dimensionalen Modul mit der Basis \(\alpha_1,\ldots \alpha_r\), so durchläuft \(\varphi(\xi)\) alle Zahlen des Moduls mit der Basis \(\varphi(\alpha_1),\ldots \varphi(\alpha_r)\), also eines Moduls, dessen Dimension \(\le r\) ist. Im Falle einer linearen Transformation müssen beide Moduln von gleicher Dimension sein.}

Es sei jetzt \(\mathrm M\) ein beliebiger Modul, und es mögen die Zahlen \(\alpha_1,\ldots \alpha_r\) eine Basis von \(\mathrm M\) bilden. Dann konstituieren die Zahlen \(\xi\), welche den \(r\) Gleichungen
\[ \alpha_1\xi=0,\ldots \alpha_r\xi=0 \]
genügen, einen zweiten Modul \(\mathrm N\), und wenn \(\alpha\) eine beliebige Zahl aus \(\mathrm M\) ist, so wird auch die Gleichung \(\alpha\xi=0\) durch jede Zahl aus \(\mathrm N\) befriedigt. Hieraus folgt, daß der Modul \(\mathrm N\) durch den Modul \(\mathrm M\) eindeutig bestimmt ist. Wir nennen \(\mathrm N\) den \emph{zu \(\mathrm M\) komplementären Modul}. Besteht \(\mathrm M\) nur aus der Zahl 0, so umfaßt \(\mathrm N\) alle komplexen Zahlen; umfaßt \(\mathrm M\) alle komplexen Zahlen, so besteht \(\mathrm N\), wie aus der Identität (3.) hervorgeht, nur aus der Zahl 0. Nehmen wir an, daß \(\mathrm M\) die Dimension \(r\) habe, daß \(0<r<n\) \NFolio{13}{136}sei, und daß die Zahlen \(\alpha_1,\ldots \alpha_r\) eine Basis von \(\mathrm M\) bilden, und wählen wir noch \(n-r\) Zahlen \(\alpha_{r+1},\ldots \alpha_n\) so, daß die Zahlen \(\alpha_1,\ldots \alpha_n\) linear unabhängig sind. Dann ist jede komplexe Zahl \(\gamma\) aus \(\alpha_1,\ldots \alpha_n\) komponierbar, und da im Falle \(\xi\ne0\) \(\gamma\xi\) nicht für jedes \(\gamma\) gleich 0 wird, so muß in diesem Falle auch wenigstens eine der Zahlen \(\alpha_1\xi,\ldots \alpha_n\xi\) von 0 verschieden sein. Setzt man also
\[ \eta=\varphi(\xi)=(\alpha_1\xi)\varepsilon_1+\cdots+(\alpha_n\xi)\varepsilon_n, \]
so ist \(\eta\) eine lineare Funktion von \(\xi\), die nur für \(\xi=0\) verschwindet, somit jeden Wert genau einmal annimmt. Da nun die Gleichungen
\[ \alpha_1\xi=0,\ldots \alpha_r\xi=0 \]
für die Zahlen \(\xi\) aus \(\mathrm N\) und nur für diese bestehen, so beschreibt \(\eta\), wenn \(\xi\) den Modul \(\mathrm N\) durchläuft, den \((n-r)\)-dimensionalen Modul mit der Basis \(\varepsilon_{r+1},\ldots \varepsilon_n\). Daher ist auch \(\mathrm N\) von der Dimension \(n-r\). Der zu \(\mathrm N\) komplementäre Modul \(\mathrm M'\) muß hiernach von der Dimension \(n-(n-r)=r\), und, da er offenbar alle Elemente des \(r\)-dimensionalen Moduls \(\mathrm M\) enthält, mit \(\mathrm M\) identisch sein. \emph{Die sämtlichen Moduln gruppieren sich also zu Paaren komplementärer Moduln. Von den beiden Moduln eines solchen Paares besteht jeder aus den Zahlen, die mit jeder Zahl des anderen Moduls multipliziert 0 ergeben. Die Summe der Dimensionen zweier komplementärer Moduln ist \(n\).}

§ 4. \emph{Lineare Mannigfaltigkeiten.}

Definition: Es sei \(\delta\) eine komplexe Zahl, \(\mathrm A\) ein System komplexer Zahlen. Dann bezeichnen wir mit \(\mathrm A+\delta\) bzw. \(\mathrm A-\delta\) das System aller Zahlen \(\alpha+\delta\) bzw. \(\alpha-\delta\), wo \(\alpha\) jede Zahl aus \(\mathrm A\) bedeutet. Die Systeme \(\mathrm A\) und \(\mathrm A+\delta\) (oder \(\mathrm A-\delta\)) heißen \emph{parallel}. --- Es ist hiernach klar, daß zwei Systeme, die zu einem dritten parallel sind, auch zueinander parallel sein müssen.

Definition. Ist \(\mathrm M\) ein Modul, so heißen zwei Zahlen \(\alpha,\beta\) \emph{modulo \(\mathrm M\) kongruent} --- in Zeichen
\[ \alpha\equiv\beta\quad\operatorname{mod.}\mathrm M \]
---, wenn die Differenz \(\beta-\alpha\) dem Modul \(\mathrm M\) angehört.

Es ergeben sich aus der Moduldefinition sofort die Sätze: \emph{Aus \(\alpha\equiv\beta\quad\operatorname{mod.}\mathrm M\) folgt \(\beta\equiv\alpha\quad\operatorname{mod.}\mathrm M\) und \(c\alpha\equiv c\beta\quad\operatorname{mod.}\mathrm M\) für beliebiges \(c\). Aus \(\alpha\equiv\beta\quad\operatorname{mod.}\mathrm M\), \(\gamma\equiv\delta\quad\operatorname{mod.}\mathrm M\) folgt \(\alpha+\gamma\equiv\beta+\delta\quad\operatorname{mod.}\mathrm M\). Jede Zahl ist sich selbst kongruent, und zwei Zahlen, die einer dritten \(\quad\operatorname{mod.}\mathrm M\) kongruent sind, sind auch einander \(\quad\operatorname{mod.}\mathrm M\) kongruent.}

\NFolio{13}{137}Hieraus ergibt sich die Möglichkeit, die komplexen Zahlen mod. \(\mathrm M\) zu \emph{Restklassen}, d. h. zu Systemen kongruenter Zahlen zusammenzufassen. Eine solche Klasse ist, wenn \(\mathrm M\) gegeben ist, durch irgendeines ihrer Elemente bestimmt; sie fällt mit \(\mathrm M\) zusammen, wenn sie die Zahl 0 enthält, und wird durch \(\mathrm M+\alpha\) dargestellt, wenn sie die Zahl \(\alpha\) enthält.

Definition: Unter einer \emph{linearen Mannigfaltigkeit} ist ein System komplexer Zahlen zu verstehen, das einem Modul \(\mathrm M\) parallel ist, oder --- was nach dem Vorangehenden auf dasselbe hinauskommt --- ein System komplexer Zahlen, die eine Restklasse eines Moduls \(\mathrm M\) konstituieren.

Indem wir für „komplexe Zahl“ auch „Punkt“ sagen, können wir die letzten Sätze in geometrischer Form auch so aussprechen:

\emph{Zwei parallele lineare Mannigfaltigkeiten fallen zusammen, wenn sie einen Punkt gemein haben. Durch einen gegebenen Punkt läßt sich zu einer gegebenen linearen Mannigfaltigkeit genau eine parallele legen. Unter den zu einer linearen Mannigfaltigkeit parallelen Mannigfaltigkeiten befindet sich ein Modul, nämlich die durch den Punkt \(0\) gehende Mannigfaltigkeit}.\footnote{Wir verwenden die Bezeichnung parallel nur bei Mannigfaltigkeiten gleicher Dimensionenzahl.}

Unter der \emph{Dimension einer linearen Mannigfaltigkeit} ist die Dimension des zugehörigen parallelen Moduls zu verstehen. Hiernach gibt es lineare Mannigfaltigkeiten von \(0,1,2,\ldots n\) Dimensionen. Die 0-dimensionalen Mannigfaltigkeiten sind die einzelnen Punkte, während die Gesamtheit \(\mathrm P\) aller Punkte die einzige \(n\)-dimensionale Mannigfaltigkeit darstellt. Als \emph{Geraden} und \emph{Ebenen} bezeichnen wir im folgenden die 1- und \((n-1)\)-dimensionalen linearen Mannigfaltigkeiten.

\emph{Wenn ein System von endlich- oder unendlichvielen linearen Mannigfaltigkeiten \(\Lambda\) wenigstens einen gemeinsamen Punkt \(\alpha_0\) hat, so ist der Durchschnitt dieser Mannigfaltigkeiten wieder eine lineare Mannigfaltigkeit}. Denn wenn man jede Mannigfaltigkeit \(\Lambda\) des Systems durch den parallelen Modul \(\Lambda-\alpha_0\) ersetzt, so haben die so erhaltenen Moduln als Durchschnitt einen Modul \(\mathrm M\), und \(\mathrm M+\alpha_0\) ist alsdann der Durchschnitt des Systems linearer Mannigfaltigkeiten. --- Bezeichnen wir, unter \(\mathrm A\) eine beliebige Punktmenge (= Menge komplexer Zahlen) verstehend, mit \(\mathit{Ln.}\mathrm A\) den Durchschnitt aller \(\mathrm A\) enthaltenden linearen Mannigfaltigkeiten, also die \NFolio{13}{138}\emph{kleinste} unter diesen Mannigfaltigkeiten, so gilt offenbar die Identität
\[ \mathit{Ln.}(\mathrm A-\alpha_0)=\mathit{Ln.}\mathrm A-\alpha_0 \]
oder
\[ \mathit{Ln.}\mathrm A=\mathit{Ln.}(\mathrm A-\alpha_0)+\alpha_0. \]
Ist \(\alpha_0\) Element von \(\mathrm A\), so wird \(\mathit{Ln.}(\mathrm A-\alpha_0)\) ein Modul und \(\mathrm A-\alpha_0\) --- oder auch das System, welches zurückbleibt, wenn wir aus \(\mathrm A-\alpha_0\) die 0 fortlassen --- eine Basis dieses Moduls. Besteht daher \(\mathrm A\) aus den Punkten \(\alpha_0,\alpha_1,\ldots \alpha_r\), so umfaßt \(\mathit{Ln.}(\mathrm A-\alpha_0)=\mathit{Md.}(\mathrm A-\alpha_0)\) alle Punkte
\[ c_1(\alpha_1-\alpha_0)+\cdots+c_r(\alpha_r-\alpha_0) \]
mit beliebigen Koeffizienten \(c\), \(\mathit{Ln.}\mathrm A\) alle Punkte
\[ \alpha_0+c_1(\alpha_1-\alpha_0)+\cdots+c_r(\alpha_r-\alpha_0)=c_0\alpha_0+c_1\alpha_1+\cdots+c_r\alpha_r, \]
wo \(c_0\) für \(1-c_1-\cdots-c_r\) gesetzt ist. \(\mathit{Ln.}\mathrm A\) hat wie \(\mathit{Ln.}(\mathrm A-\alpha_0)=\mathit{Md.}(\mathrm A-\alpha_0)\) höchstens die Dimension \(r\). \emph{Die kleinste lineare Mannigfaltigkeit \(\Lambda\), welche \(r+1\) gegebene Punkte \(\alpha_0,\alpha_1,\ldots \alpha_r\) enthält (oder „verbindet“), besteht also aus allen Punkten}
\[ c_0\alpha_0+c_1\alpha_1+\cdots+c_r\alpha_r, \]
\emph{wo die Koeffizienten \(c\) nur an die Bedingung}
\[ c_0+c_1+\cdots+c_r=1 \]
\emph{gebunden sind, und ist höchstens von der Dimension \(r\)}. --- \emph{Andererseits läßt sich jede \(r\)-dimensionale lineare Mannigfaltigkeit \(\Lambda\) als kleinste \(r+1\) Punkte \(\alpha_0,\alpha_1,\ldots \alpha_r\) verbindende lineare Mannigfaltigkeit darstellen}. Es ist dazu, nachdem \(\alpha_0\) in \(\Lambda\) willkürlich angenommen ist, notwendig und hinreichend, \(\alpha_1,\ldots \alpha_r\) so zu wählen, daß die Differenzen \(\alpha_1-\alpha_0,\ldots \alpha_r-\alpha_0\) dem Modul \(\Lambda-\alpha_0\) angehören und linear unabhängig sind, also eine Basis dieses Moduls bilden. Ist dies der Fall, so wird durch \(\alpha_0+c_1(\alpha_1-\alpha_0)+\cdots+c_r(\alpha_r-\alpha_0)\) jeder Punkt von \(\Lambda\) einmal dargestellt. Nun spricht sich die Bedingung der Unabhängigkeit von \(\alpha_1-\alpha_0,\ldots \alpha_r-\alpha_0\) darin aus, daß die Gleichung \(a_1(\alpha_1-\alpha_0)+\cdots+a_r(\alpha_r-\alpha_0)=0\) nur für \(a_1=a_2=\cdots=a_r=0\) besteht. Setzt man also \(1-c_1-\cdots-c_r=c_0\), \(-a_1-\cdots-a_r=a_0\), so daß
\begin{align*} \alpha_0+c_1(\alpha_1-\alpha_0)+\cdots+c_r(\alpha_r-\alpha_0)&=c_0\alpha_0+c_1\alpha_1+\cdots+c_r\alpha_r,\\ a_1(\alpha_1-\alpha_0)+\cdots+a_r(\alpha_r-\alpha_0)&=a_0\alpha_0+a_1\alpha_1+\cdots+a_r\alpha_r, \end{align*}
wird, so ergibt sich: \emph{\(r+1\) Punkte \(\alpha_0,\alpha_1,\ldots \alpha_r\) einer \(r\)-dimensionalen linearen Mannigfaltigkeit \(\Lambda\) bestimmen diese Mannigfaltigkeit dann und nur dann, wenn keine Relation \(a_0\alpha_0+\cdots+a_r\alpha_r=0\) besteht, in welcher die Summe der Koeffizienten \(a\) gleich \(0\) ist, ohne daß diese Koeffizienten sämtlich verschwinden.} \NFolio{13}{139}\emph{In diesem Falle wird jeder Punkt von \(\Lambda\) genau einmal in der Form \(c_0\alpha_0+\cdots+c_r\alpha_r\) dargestellt, wenn man die Koeffizienten \(c\) der Bedingung \(c_0+\cdots+c_r=1\) unterwirft.}

Ist die Dimension \(r\) einer linearen Mannigfaltigkeit \(\Lambda\) kleiner als \(n\), \(\alpha_0\) ein Punkt von \(\Lambda\), \(\mathrm M\) der zu \(\Lambda\) parallele Modul, \(\mathrm N\) der zu \(\mathrm M\) komplementäre Modul (dessen Dimension gleich \(n-r\) ist), \(\beta_1,\ldots \beta_{n-r}\) eine Basis von \(\mathrm N\), so besteht \(\Lambda\) aus allen Punkten \(\xi\), für welche \(\xi-\alpha_0\) zu \(\mathrm M\) gehört, \(\mathrm M\) aus allen Punkten \(\xi-\alpha_0\), für welche
\[ \beta_i(\xi-\alpha_0)=0 \qquad (i=1,\ldots n-r) \]
wird. Setzen wir also \(\beta_i\alpha_0=c_i\) \((i=1,\ldots n-r)\), so sehen wir, \emph{daß sich die Punkte einer \(r\)-dimensionalen Mannigfaltigkeit \((r<n)\) als die simultanen Lösungen von \(n-r\) Gleichungen}
\[ \beta_i\xi=c_i \qquad (i=1,\ldots n-r) \]
\emph{ergeben, wo \(\beta_1,\ldots \beta_{n-r}\) linear unabhängig sind}. Geometrisch gesprochen: \emph{die \(r\)-dimensionale Mannigfaltigkeit stellt sich als Durchschnitt von \(n-r\) Ebenen dar}. Geht man umgekehrt von \(n-r\) Gleichungen
\[\beta_i\xi=c_i \qquad (i=1,\ldots n-r) \tag{4.}\]
aus, wo \(\beta_1,\ldots \beta_{n-r}\) linear unabhängig sind, also die Basis eines \((n-r)\)-dimensionalen Moduls \(\mathrm N\) darstellen, und wählt man, falls \(r>0\) ist, \(r\) Zahlen \(\beta_{n-r+1},\ldots \beta_n\) so, daß auch die \(n\) Zahlen \(\beta_1,\ldots \beta_n\) linear unabhängig sind, so durchläuft
\[ \varphi(\xi)=(\beta_1\xi)\varepsilon_1+\cdots+(\beta_n\xi)\varepsilon_n \]
mit \(\xi\) alle komplexen Zahlen. Dies zeigt, daß die Gleichungen (4.) lösbar sind. Ist nun \(\xi=\alpha_0\) eine Lösung, so kann man den Gleichungen wieder die Form
\[ \beta_i(\xi-\alpha_0)=0 \qquad (i=1,\ldots n-r) \]
geben und sieht hieraus, daß die Gesamtheit ihrer Lösungen die \(r\)-dimensionale lineare Mannigfaltigkeit \(\mathrm M+\alpha_0\) erfüllt, wo \(\mathrm M\) den zu \(\mathrm N\) komplementären Modul bezeichnet. Hält man die \(\beta_i\) fest, während man die \(c_i\) variiert, so bleibt \(\mathrm M\) fest, während für \(\alpha_0\) jeder vorgeschriebene Wert eintreten kann (indem man \(c_i=\beta_i\alpha_0\) nimmt), und man erhält also alle zu \(\mathrm M\) parallelen Mannigfaltigkeiten und nur diese.

Es sei noch der folgende aus früheren Sätzen sich fast unmittelbar ergebende Satz erwähnt, der sich auch als Definition linearer Mannigfaltigkeiten eignet. \emph{Eine Punktmenge \(\Lambda\) ist eine lineare Mannigfaltigkeit, wenn \NFolio{13}{140}sie die Forderung erfüllt: Sind \(\alpha\) und \(\beta\) irgend zwei (gleiche oder verschiedene) Punkte aus \(\Lambda\), \(a,b\) zwei reelle Zahlen, deren Summe \(1\) ist, so ist auch stets \(a\alpha+b\beta\) in \(\Lambda\) enthalten.}

§ 5. \emph{Einführung metrischer Begriffe.} --- Bei der Ableitung aller bisherigen Sätze ist die eine Voraussetzung, die wir in § 1 machten, daß nämlich \(R\) der Körper der reellen Zahlen sei, überflüssig. Man überzeugt sich leicht, daß alles Bisherige unverändert bestehen bleibt, wenn das zugrunde gelegte System \(R\), dessen Elemente weiterhin mit kleinen lateinischen Buchstaben bezeichnet wurden, ein \emph{Körper} ist in dem allgemeinen Sinne, wie dieser Begriff in neueren Arbeiten gebraucht wird.\footnote{S. insbesondere H. Weber, Math. Ann. 43, S. 521; E. Steinitz, dieses Journal 137, S. 167.} Erst im folgenden werden spezielle Eigenschaften des Körpers der \emph{reellen} Zahlen benutzt.

Ist \(\alpha\) eine beliebige Zahl, so ist \(\alpha\alpha\), wofür wir auch \(\alpha^2\) schreiben, \(\geq 0\) und nur dann \(=0\), wenn \(\alpha=0\) ist. Der absolute Wert von \(\sqrt{\alpha^2}\) heißt \emph{absoluter Wert von \(\alpha\)} und wird mit \(|\alpha|\) bezeichnet. Der absolute Wert einer Differenz \(|\alpha-\beta|=|\beta-\alpha|\) heißt \emph{Abstand} oder \emph{Entfernung der Punkte \(\alpha,\beta\)}. --- Es ist \(|c\alpha|=|c|\cdot|\alpha|\).

Ist \(\alpha\ne0\), so ist \(\frac{\alpha}{|\alpha|}\) eine Zahl vom absoluten Werte 1. Von diesen Zahlen sagen wir, daß sie \emph{Richtungen} repräsentieren. Die durch eine Zahl \(\alpha\) vom absoluten Werte 1 repräsentierte Richtung wird \emph{Richtung \(\alpha\)} genannt. Die Richtungen \(\alpha\) und \(-\alpha\) heißen \emph{entgegengesetzt}. Sind \(\alpha\) und \(\beta\) zwei verschiedene Punkte, so heißt die Richtung \(\frac{\beta-\alpha}{|\beta-\alpha|}\) \emph{Richtung von \(\alpha\) nach \(\beta\)}; sie ist der Richtung von \(\beta\) nach \(\alpha\) entgegengesetzt. Ist \(\Lambda\) eine \(r\)-dimensionale Mannigfaltigkeit, \(r>0\), so heißen die Richtungen zwischen den Punkten von \(\Lambda\) die \emph{Richtungen von \(\Lambda\)}. Ist \(\mathrm M\) der zu \(\Lambda\) parallele Modul, so werden die Richtungen von \(\Lambda\) durch die in \(\mathrm M\) enthaltenen Zahlen vom absoluten Werte 1 repräsentiert. Hieraus folgt sofort, daß sich parallele lineare Mannigfaltigkeiten als solche mit demselben Richtungssystem charakterisieren lassen, und daß in einer Geraden nur zwei entgegengesetzte Richtungen vorkommen.

Die durch den Punkt \(\alpha\) gehende Gerade mit den Richtungen \(\delta,-\delta\) \NFolio{13}{141}besteht aus allen Punkten \(\alpha+c\delta\). Ein von \(\alpha\) verschiedener Punkt der Geraden liegt von \(\alpha\) aus in der Richtung \(\delta\) oder \(-\delta\), je nachdem \(c\) positiv oder negativ ist. Der Punkt \(\alpha\) gibt so Anlaß, die Gerade in zwei Punktmengen einzuteilen, die \emph{Halbgeraden} oder \emph{Strahlen} genannt werden sollen. Den Punkt \(\alpha\) rechnen wir jedem dieser \emph{Gegenstrahlen} zu und bezeichnen ihn als ihren \emph{Ursprung}. \emph{Ein Strahl ist durch seinen Ursprung und seine Richtung bestimmt}. --- Wenn in einer Punktfolge \(\alpha_1,\alpha_2,\ldots \alpha_p\) die Richtung von jedem Punkte \(\alpha_i\) zum nächsten \(\alpha_{i+1}\) die nämliche \(\delta\) ist, so ist, wie sich sofort ergibt, \(\delta\) auch die Richtung von \(\alpha_1\) nach \(\alpha_p\). Unter drei verschiedenen Punkten \(\alpha,\beta,\gamma\) einer Geraden ist deshalb stets einer dadurch ausgezeichnet, daß er zwischen den beiden andern, d.~h. so liegt, daß die Richtungen von ihm nach den beiden andern Punkten entgegengesetzt sind. Man hat, wenn wieder \(\delta,-\delta\) die Richtungen der Geraden sind, zwei Gleichungen
\[ \alpha=\gamma+a\delta, \qquad \beta=\gamma+b\delta, \]
aus denen
\[ \gamma={b\over b-a}\alpha+{a\over a-b}\beta \]
folgt. Setzen wir \(\frac{b}{b-a}=a'\), \(\frac{a}{a-b}=b'\), so ist \(\gamma=a'\alpha+b'\beta\), und \(a'+b'=1\). \(\gamma\) liegt zwischen \(\alpha\) und \(\beta\), wenn \(a\) und \(b\) verschiedenes Vorzeichen haben, wenn also \(a'>0\), \(b'>0\) ist. --- Zu den zwischen \(\alpha\) und \(\beta\) gelegenen Punkten wollen wir auch immer \(\alpha\) und \(\beta\) selbst rechnen und, wenn \(\alpha=\beta\) ist, den Punkt \(\alpha=\beta\) als zwischen \(\alpha\) und \(\beta\) gelegen ansehen. Dann gilt allgemein: \emph{Zwischen \(\alpha\) und \(\beta\) gelegen sind die Punkte \(\gamma\) von der Form \(\gamma=a'\alpha+b'\beta\), wo \(a'+b'=1\), \(a'\geq0\), \(b'\geq0\) ist}.

Aus der Identität \((\alpha\pm\beta)^2=\alpha^2+\beta^2\pm2\alpha\beta\) folgt, falls \(\alpha\) und \(\beta\) Richtungen sind,
\[ (\alpha\pm\beta)^2=2(1\pm\alpha\beta); \]
und da \((\alpha\pm\beta)^2\geq0\) und nur dann \(=0\) ist, wenn \(\alpha\pm\beta=0\) ist, so ergibt sich: \emph{Für zwei Richtungen \(\alpha,\beta\) ist \(|\alpha\beta|\leq1\); die Gleichungen \(\alpha\beta=1\), \(\alpha\beta=-1\) finden nur im Falle \(\alpha=\beta\) bzw. \(\alpha=-\beta\) statt}. Der \(\geq0\) und \(\leq\pi\) genommene Wert von \(\operatorname{arc\,cos}\alpha\beta\) heißt der \emph{Winkel zwischen den Richtungen \(\alpha\) und \(\beta\)} \((\sphericalangle(\alpha,\beta))\). Es ist also
\[ \sphericalangle(\alpha,\beta)= {\pi\over2}-{\alpha\beta\over1}-{1\over2}{(\alpha\beta)^3\over3}-{1\over2}\cdot{3\over4}{(\alpha\beta)^5\over5}-\cdots . \]

\NFolio{13}{142}Sind \(\alpha,\beta\) beliebig aber \(\ne0\), so sind \(\frac{\alpha}{|\alpha|}\), \(\frac{\beta}{|\beta|}\) Richtungen; mithin ist \(\frac{\alpha}{|\alpha|}\cdot\frac{\beta}{|\beta|}\leq1\), also
\[ \alpha\beta\leq|\alpha|\cdot|\beta|, \]
wobei das Gleichheitszeichen nur im Falle \(\frac{\alpha}{|\alpha|}=\frac{\beta}{|\beta|}\) gilt. Ist eine der Zahlen \(\alpha,\beta\) gleich 0, so wird \(\alpha\beta=|\alpha|\cdot|\beta|=0\). Die Ungleichung \(\alpha\beta\leq |\alpha|\cdot|\beta|\) (ebenso \(|\alpha\beta|\leq |\alpha|\cdot|\beta|\)) gilt also ohne Einschränkung. Daraus folgt weiter
\begin{align*} |\alpha+\beta| &=\sqrt{(\alpha+\beta)^2} =\sqrt{\alpha^2+\beta^2+2\alpha\beta} \leq \sqrt{|\alpha|^2+|\beta|^2+2|\alpha||\beta|} =|\alpha|+|\beta|,\\ |\alpha+\beta|&\leq |\alpha|+|\beta|, \end{align*}
wobei das Gleichheitszeichen nur gilt, wenn eine der Zahlen \(\alpha,\beta\) gleich 0 ist, oder wenn die Richtungen \(\frac{\alpha}{|\alpha|}\) und \(\frac{\beta}{|\beta|}\) gleich sind. --- Für drei Punkte \(\alpha,\beta,\gamma\) gilt daher
\[ |\alpha-\beta|+|\beta-\gamma|\geq |\alpha-\gamma|; \]
und hier gilt das Gleichheitszeichen nur wenn \(\beta\) zwischen \(\alpha\) und \(\gamma\) liegt. Im Dreieck ist daher die Summe zweier Seiten größer als die dritte.

Ein System von Richtungen heiße \emph{orthogonal}, wenn es entweder aus einer einzigen Richtung besteht, oder wenn je zwei Richtungen des Systems den Winkel \(\frac{\pi}{2}\) einschließen. --- Bilden \(\alpha_1,\ldots \alpha_r\) ein System orthogonaler Richtungen, so folgt aus \(\alpha_i^2=1\), \(\alpha_i\alpha_k=0\) \((i\ne k)\), für beliebige Koeffizienten \(c\) die Gleichung
\[ (c_1\alpha_1+\cdots+c_r\alpha_r)^2=c_1^2+\cdots+c_r^2, \]
welche zeigt, \emph{daß die Elemente eines Systems orthogonaler Richtungen linear unabhängig sind}. --- Die Einheiten \(\varepsilon_1,\ldots \varepsilon_n\) stellen ein System orthogonaler Richtungen dar.

Es sei \(\mathrm M\) ein \(r\)-dimensionaler Modul, \(r>0\). Ist dann \(\alpha\ne0\) eine Zahl aus \(\mathrm M\), so gehört auch die Richtung \(\frac{\alpha}{|\alpha|}\) dem Modul \(\mathrm M\) an. Ein orthogonales in \(\mathrm M\) enthaltenes System von Richtungen kann nicht mehr als \(r\) Elemente enthalten, da es in \(\mathrm M\) nicht mehr als \(r\) linear unabhängige Zahlen gibt. Hat man andererseits \(k\) orthogonale Richtungen \(\alpha_1,\ldots \alpha_k\) in \(\mathrm M\), und ist \(k<r\), so kann man in \(\mathrm M\) eine nicht aus \(\alpha_1,\ldots \alpha_k\) komponierbare Zahl \(\beta\) angeben. Sind dann \(c_1,\ldots c_k\) zunächst beliebig gewählt, \NFolio{13}{143}und wird \(\beta'=\beta-(c_1\alpha_1+\cdots+c_k\alpha_k)\) gesetzt, so ist \(\beta'\ne0\) und \(\alpha_{k+1}=\frac{\beta'}{|\beta'|}\) eine in \(\mathrm M\) enthaltene Richtung. Nun wird aber
\[ \alpha_{k+1}\cdot\alpha_i={\beta'\alpha_i\over |\beta'|}={\beta\alpha_i-c_i\over |\beta'|}\qquad (i=1,\ldots k). \]
Wählt man also \(c_i=\beta\alpha_i\) \((i=1,\ldots k)\), so wird \(\alpha_{k+1}\alpha_i=0\), und es ist \(\alpha_1,\ldots \alpha_k,\alpha_{k+1}\) ein in \(\mathrm M\) enthaltenes System orthogonaler Richtungen. Hieraus folgt, \emph{daß man in einem \(r\)-dimensionalen Modul \(\mathrm M\) \(r\) orthogonale Richtungen finden kann}, und genauer, \emph{daß, wenn man schon ein System von \(k\) solchen Richtungen hat, man dasselbe zu einem solchen von \(r\) Richtungen innerhalb \(\mathrm M\) vervollständigen kann}. Dieses System \(\alpha_1,\ldots \alpha_r\) stellt dann eine Basis von \(\mathrm M\) dar. Da der Modul aller Zahlen \(n\)-dimensional ist, so kann man im Falle \(r<n\) noch \(n-r\) (nicht in \(\mathrm M\) vorkommende) Richtungen \(\alpha_{r+1},\ldots \alpha_n\) so hinzufügen, daß das System \(\alpha_1,\ldots \alpha_n\) orthogonal ist. \(\alpha_{r+1},\ldots \alpha_n\) bilden dann die Basis eines \((n-r)\)-dimensionalen Moduls \(\mathrm N\), und aus \(\alpha_i\alpha_k=0\) \((i\ne k)\) folgt, daß die Moduln \(\mathrm M\) und \(\mathrm N\) zueinander komplementär sind, daß also jede Richtung aus \(\mathrm M\) zu jeder Richtung aus \(\mathrm N\) orthogonal ist. Es umfaßt aber auch jeder der Moduln \(\mathrm M,\mathrm N\) alle Richtungen, die zu jeder Richtung des andern orthogonal sind. --- Jede komplexe Zahl \(\gamma\) läßt sich auf genau eine Weise in der Form
\[ \gamma=c_1\alpha_1+\cdots+c_n\alpha_n=(c_1\alpha_1+\cdots+c_r\alpha_r)+(c_{r+1}\alpha_{r+1}+\cdots+c_n\alpha_n), \]
also auf genau eine Weise in der Form \(\gamma=\mu+\nu\) so darstellen, daß \(\mu\) zu \(\mathrm M\), \(\nu\) zu \(\mathrm N\) gehört.

Es sei jetzt \(\Lambda\) eine zu \(\mathrm M\), \(\Lambda^*\) eine zu \(\mathrm N\) parallele Mannigfaltigkeit, also etwa
\[ \Lambda=\mathrm M+\alpha, \qquad \Lambda^*=\mathrm N+\beta. \]
Stellt man dann \(\alpha\) und \(\beta\) in der Form
\[ \alpha=\mu_1+\nu_1, \qquad \beta=\mu_2+\nu_2 \]
so dar, daß \(\mu_1,\mu_2\) zu \(\mathrm M\), \(\nu_1,\nu_2\) zu \(\mathrm N\) gehören, und setzt man \(\mu_2+\nu_1=\gamma\), so ist \(\mathrm M+\mu_1=\mathrm M=\mathrm M+\mu_2\), \(\mathrm N+\nu_2=\mathrm N=\mathrm N+\nu_1\), daher
\[ \Lambda=\mathrm M+\gamma, \qquad \Lambda^*=\mathrm N+\gamma, \]
und mithin \(\gamma\) gemeinsamer Punkt von \(\Lambda\) und \(\Lambda^*\). Ist ferner \(\lambda\) irgendein Punkt aus \(\Lambda\), \(\lambda^*\) irgendein Punkt aus \(\Lambda^*\), so gehört \(\lambda-\gamma\) dem Modul \(\mathrm M\), \(\lambda^*-\gamma\) dem komplementären Modul \(\mathrm N\) an, und es wird das Quadrat des Abstandes der Punkte \(\lambda,\lambda^*\)
\[ (\lambda^*-\lambda)^2=[(\lambda^*-\gamma)-(\lambda-\gamma)]^2=(\lambda^*-\gamma)^2+(\lambda-\gamma)^2. \]
\NFolio{13}{144}Im Falle \(\lambda=\lambda^*\) muß also \(\lambda=\lambda^*=\gamma\) sein, d.~h. \emph{\(\gamma\) ist der einzige gemeinsame Punkt von \(\Lambda\) und \(\Lambda^*\)}. Ferner zeigt unsere Gleichung, wenn man \(\lambda^*\) festhält und \(\lambda\) innerhalb \(\Lambda\) variieren läßt, daß \(\gamma\) dem Punkte \(\lambda^*\) näher ist als jeder andere Punkt von \(\Lambda\). Ist \(\lambda^*\) von \(\gamma\) verschieden, so ist die Verbindungsgerade von \(\lambda^*\) und \(\gamma\) zugleich die einzige Gerade durch \(\lambda^*\), welche \(\Lambda\) schneidet und zu \(\Lambda\) (d.~h. zu allen Richtungen von \(\Lambda\)) senkrecht ist. Denn wenn \(\xi\) der Schnittpunkt einer solchen Geraden mit \(\Lambda\) ist, so muß \(\xi-\lambda^*\) zu \(\mathrm N\), also \(\xi\) zu \(\mathrm N+\lambda^*=\Lambda^*\) gehören, woraus \(\xi=\gamma\) folgt. Somit ist gezeigt: \emph{Ist \(\Lambda\) eine lineare Mannigfaltigkeit (ihre Dimension \(r>0\) und \(<n\)), so geht durch jeden Punkt \(\lambda^*\) außerhalb \(\Lambda\) genau eine \(\Lambda\) schneidende und zu \(\Lambda\) senkrechte Gerade. Ihr Schnittpunkt \(\gamma\) mit \(\Lambda\) ist der \(\lambda^*\) zunächst gelegene Punkt von \(\Lambda\)}. --- Der Abstand \(|\lambda^*-\gamma|\) heißt \emph{Abstand des Punktes \(\lambda^*\) von der Mannigfaltigkeit \(\Lambda\)}.

Ist \(\Lambda\), also auch der zu \(\Lambda\) parallele Modul \(\mathrm M\), eine Ebene, so wird der zu \(\mathrm M\) komplementäre Modul \(\mathrm N\) eine Gerade. Sind \(\alpha,-\alpha\) die Richtungen dieser Geraden, so wird \(\Lambda\) von allen Punkten \(\xi\) erfüllt, die einer gewissen Gleichung von der Form
\[ \alpha\xi=c \]
genügen. Jeder Punkt \(\lambda^*\) außerhalb \(\Lambda\) liegt auf einer bestimmten \emph{Normalen} von \(\Lambda\), d.~h. auf einem Strahl (einer Halbgeraden), der zu \(\Lambda\) senkrecht ist und dessen Ursprung \(\gamma\) in \(\Lambda\) liegt. Die Richtung \(\frac{\lambda^*-\gamma}{|\lambda^*-\gamma|}\) dieser Normalen ist \(\alpha\) oder \(-\alpha\), je nachdem \(\alpha\cdot\frac{\lambda^*-\gamma}{|\lambda^*-\gamma|}=\frac{\alpha\lambda^*-c}{|\lambda^*-\gamma|}\) positiv oder negativ ist. (In jedem Falle ist \(1=\alpha^2=\frac{|\alpha\lambda^*-c|}{|\lambda^*-\gamma|}\), also \(|\alpha\lambda^*-c|\) der Abstand des Punktes \(\lambda^*\) von der Ebene \(\Lambda\).) Der Ebene \(\Lambda\) entspricht also eine Einteilung der ganzen Punktmenge außerhalb \(\Lambda\) in zwei Gebiete, die \emph{beiden Seiten von \(\Lambda\)}, welche den beiden zu \(\Lambda\) senkrechten Richtungen \(\alpha,-\alpha\) zugeordnet sind. Die „\emph{\(\alpha\)-Seite}“ wird von den Punkten \(\lambda^*\) erfüllt, für welche \(\alpha\lambda^*>c\) ist.

\section*{II. Grenzwerte.}

§ 6. \emph{Schranken einer Punktmenge.}

Ist \(A\) eine Menge reeller Zahlen, so heißt \(m\) eine \emph{obere (untere) Schranke} von \(A\), wenn alle Zahlen aus \(A\leq m\) (bzw. \(\geq m\)) sind. Eine \NFolio{13}{145}Zahlenmenge \(A\), die eine obere (untere) Schranke besitzt, heißt \emph{nach oben (unten) beschränkt}. Die Menge \(A\) ist \emph{absolut beschränkt}, d.~h. die absoluten Werte ihrer Elemente liegen unter einer festen Größe, wenn sie nach oben und unten beschränkt ist. Ist \(A\) nach oben (unten) beschränkt, so gibt es unter allen oberen (unteren) Schranken eine kleinste (größte), die \emph{obere (untere) Grenze} genannt wird.

Wir führen an dieser Stelle einige Bezeichnungen ein, die wir zum Teil erst späterhin verwenden. Es sei \(a\) eine reelle, \(\alpha\) eine komplexe Zahl, \(B\) eine reelle, \(\mathrm B\) eine komplexe Zahlenmenge (Punktmenge), und es bedeute \(b\) jede Zahl aus \(B\), \(\beta\) jede Zahl aus \(\mathrm B\). Dann verstehen wir unter \(aB\) bzw. \(\alpha\mathrm B\) bzw. \(|\mathrm B|\) das von den reellen Zahlen \(ab\) bzw. \(\alpha\beta\) bzw. \(|\beta|\), unter \(a\mathrm B\) bzw. \(B\alpha\) das von den komplexen Zahlen \(a\beta\) bzw. \(b\alpha\) gebildete System.

Eine Ebene \(\Lambda\) mit den Normalenrichtungen \(\alpha,-\alpha\), welche erfüllt wird von allen Punkten \(\xi\), die der Gleichung \(\alpha\xi=c\) genügen, soll eine \emph{Schranke einer Punktmenge \(\mathrm Z\) in Richtung \(\alpha\)} heißen, wenn kein Punkt von \(\mathrm Z\) auf der \(\alpha\)-Seite von \(\Lambda\) liegt, wenn also \(c\) obere Schranke von \(\alpha \mathrm Z\) ist. Die Punktmenge \(\mathrm Z\) heiße \emph{in Richtung \(\alpha\) beschränkt}, wenn sie nach der Richtung \(\alpha\) eine Schranke besitzt, wenn also die reelle Zahlenmenge \(\alpha \mathrm Z\) nach oben beschränkt ist. Ist dann \(g\) die obere Grenze von \(\alpha \mathrm Z\), so heißt die Ebene mit der Gleichung \(\alpha\xi=g\) die \emph{Grenz-} oder \emph{\Example{74}Stützebene von \(\mathrm Z\) in Richtung \(\alpha\)}. Sie gehört mit zu den Schranken in Richtung \(\alpha\) und ist unter ihnen dadurch ausgezeichnet, daß sie entweder Punkte aus \(\mathrm Z\) enthält, oder daß doch diese Punkte ihr beliebig nahe kommen.

Aus den identisch geltenden Gleichungen und Ungleichungen
\[ |(c\gamma)\zeta|=|c|\cdot|\gamma\zeta|, \qquad |(\gamma_1+\gamma_2)\zeta|\leq |\gamma_1\zeta|+|\gamma_2\zeta| \]
(und der Moduldefinition in Nr.~2) folgt, daß diejenigen komplexen Zahlen \(\gamma\), für welche \(\gamma \mathrm Z\) absolut beschränkt ist, einen Modul bilden. --- Von besonderer Wichtigkeit für die Theorie der Reihen von komplexen Zahlen sind gewisse Punktmengen, die wir \emph{symmetrisch ausgedehnt} nennen wollen. Die Punktmenge \(\mathrm Z\) soll symmetrisch ausgedehnt heißen, wenn sie sich jedem Paare entgegengesetzter Richtungen \(\alpha,-\alpha\) gegenüber in der Beziehung gleichartig verhält, daß sie entweder nach beiden Richtungen beschränkt oder nach beiden unbeschränkt ist. --- Es sei \(\mathrm Z\) eine symmetrisch ausgedehnte Punktmenge, \(\gamma\ne0\). Ist dann \(\gamma \mathrm Z\) nach oben beschränkt, so \NFolio{13}{146}ist \(\mathrm Z\) in Richtung \(\frac{\gamma}{|\gamma|}\), also auch in der entgegengesetzten Richtung beschränkt. Daher ist \(-\gamma \mathrm Z\) nach oben, mithin \(\gamma \mathrm Z\) nach unten beschränkt. \(\gamma \mathrm Z\) ist also absolut beschränkt. Da nun die komplexen Zahlen \(\gamma\), für welche \(\gamma \mathrm Z\) absolut beschränkt ist, in jedem Falle einen Modul bilden, so können wir dasselbe hier für die Zahlen \(\gamma\) behaupten, für welche \(\gamma \mathrm Z\) nach oben beschränkt ist. Dieser Modul \(\mathrm M\) enthält dann alle Richtungen und nur solche Richtungen, nach denen \(\mathrm Z\) beschränkt ist.

Es kann natürlich auch sein, daß \(\mathrm Z\) nach keiner Richtung beschränkt, oder, wie wir sagen wollen, \emph{total unbeschränkt} ist. Dann reduziert sich der Modul \(\mathrm M\) auf 0. --- Ist die Dimension von \(\mathrm M\) gleich \(r\), so soll \(\mathrm Z\) eine \emph{symmetrisch ausgedehnte Punktmenge \((n-r)\)-ter Klasse} (oder von der Klasse \(n-r\)) heißen. Die \(n\)-te Klasse umfaßt dann die total unbeschränkten Punktmengen, die 0-te Klasse diejenigen, welche nach allen Richtungen beschränkt sind. Die letzteren sind nichts anderes als die absolut beschränkten Punktmengen. Denn, wenn \(\mathrm Z\) absolut beschränkt, \(m\) die obere Grenze von \(|\mathrm Z|\) ist, so folgt aus der allgemeinen Ungleichung (§ 5) \(\alpha\zeta\leq|\alpha||\zeta|\), wenn \(\alpha\) eine Richtung, \(\zeta\) eine Zahl aus \(\mathrm Z\) darstellt, \(\alpha\zeta\leq |\zeta|\leq m\), d.~h. \(\mathrm Z\) ist nach jeder Richtung beschränkt. Wird andererseits \(\mathrm Z\) als nach jeder Richtung beschränkt vorausgesetzt, so ergibt sich, wenn wir diese Voraussetzung auf die Richtungen \(\varepsilon_1,\ldots \varepsilon_n\) und die entgegengesetzten anwenden, daß \(|\varepsilon_1\zeta|,\ldots |\varepsilon_n\zeta|\) unter einem festen Wert \(m\) bleiben, und aus der Identität
\[ \zeta=(\varepsilon_1\zeta)\varepsilon_1+\cdots+(\varepsilon_n\zeta)\varepsilon_n \]
folgt
\[ |\zeta|\leq |(\varepsilon_1\zeta)\varepsilon_1|+\cdots+|(\varepsilon_n\zeta)\varepsilon_n|=|\varepsilon_1\zeta|+\cdots+|\varepsilon_n\zeta|\leq nm, \]
d.~h. \(\mathrm Z\) ist absolut beschränkt. --- Jede lineare \(r\)-dimensionale Mannigfaltigkeit ist, wie man sofort sieht, eine symmetrisch ausgedehnte Punktmenge von der Klasse \(r\); der oben mit \(\mathrm M\) bezeichnete Modul, welcher die Richtungen umfaßt, nach denen \(\Lambda\) beschränkt ist, ist zu dem zu \(\Lambda\) parallelen Modul komplementär.

§ 7. \emph{Abgeschlossene Punktmengen.}

\emph{\Example{78}Umgebung} eines Punktes \(\alpha\) heiße jede Menge aller Punkte, deren Abstand von \(\alpha\) einen gegebenen positiven Wert \(m\) nicht überschreitet. --- \emph{Häufungsstelle} einer Punktmenge \(\mathrm Z\) heißt ein (zu \(\mathrm Z\) gehöriger oder nicht \NFolio{13}{147}gehöriger) Punkt \(\alpha\), wenn in jeder noch so kleinen Umgebung von \(\alpha\) wenigstens ein von \(\alpha\) verschiedener Punkt aus \(\mathrm Z\) liegt. --- Eine Punktmenge \(\mathrm Z\) heißt (nach G. Cantor) \emph{abgeschlossen}, wenn sie keine Häufungsstellen oder nur solche besitzt, die selbst Punkte von \(\mathrm Z\) sind.

Wir bemerken noch ausdrücklich: So wie wir hier weder unendlich große (reelle oder komplexe) Zahlen noch unendlich ferne Punkte einführen, so kennen wir auch keine unendlich fernen Häufungsstellen. Wir werden daher beispielsweise von der Menge aller Punkte mit ganzzahligen Koordinaten sagen, daß sie keine Häufungsstelle besitzt, und sie demgemäß als abgeschlossen betrachten, wenn es auch bei anderen Untersuchungen zweckmäßig sein kann, die Definitionen so zu fassen, daß solche Mengen nicht als abgeschlossen gelten.\footnote{Erst in Abschnitt VII, wo wir die Verhältnisse im projektiven Raum betrachten, werden die für diesen zweckmäßigen Definitionen eingeführt werden.}

Jede lineare Mannigfaltigkeit \(\Lambda\) ist eine abgeschlossene Punktmenge, da jeder Punkt außerhalb \(\Lambda\) einen kürzesten Abstand von \(\Lambda\) hat (§ 5), also nicht Häufungsstelle von \(\Lambda\) ist. Ist ferner ein Punkt \(\alpha\) und eine positive Zahl \(m\) gegeben, so konstituieren sowohl die der Bedingung \(|\xi-\alpha|\leq m\), als auch die der Bedingung \(|\xi-\alpha|\geq m\) genügenden Punkte \(\xi\) eine abgeschlossene Punktmenge.

Wenn ein System von endlich- oder unendlichvielen abgeschlossenen Punktmengen \(\Pi\) wenigstens einen gemeinsamen Punkt hat, so ist der Durchschnitt \(\Delta\) des Systems wieder eine abgeschlossene Punktmenge. Denn eine Häufungsstelle von \(\Delta\) ist auch Häufungsstelle einer jeden der Mengen \(\Pi\), also Punkt jeder dieser Mengen und somit Punkt von \(\Delta\). --- Zu jeder Punktmenge \(\mathrm Z\) gehört eine kleinste \(\mathrm Z\) enthaltende abgeschlossene Punktmenge, nämlich der Durchschnitt aller \(\mathrm Z\) enthaltenden abgeschlossenen Punktmengen. Wir kennzeichnen diese Punktmenge weiterhin durch einen beigefügten Strich. \(\mathrm Z'\) muß alle Punkte von \(\mathrm Z\), ebenso alle Häufungsstellen von \(\mathrm Z\) enthalten. Ist andererseits ein Punkt \(\alpha\) weder Punkt noch Häufungsstelle von \(\mathrm Z\), so kann man \(m>0\) so wählen, daß für jeden Punkt \(\zeta\) aus \(\mathrm Z\) \(|\zeta-\alpha|\geq m\) wird. Die sämtlichen Punkte \(\xi\), welche der Bedingung \(|\xi-\alpha|\geq m\) genügen, bilden dann eine abgeschlossene Punktmenge, welche \(\mathrm Z\), nicht aber den Punkt \(\alpha\) enthält. \(\alpha\) kann daher nicht dem \NFolio{13}{148}Durchnitt\Sic{13-2} \(\mathrm Z'\) aller \(\mathrm Z\) enthaltenden abgeschlossenen Punktmengen angehören. \(\mathrm Z'\) besteht also aus allen Punkten und Häufungsstellen von \(\mathrm Z\).

§ 8. \emph{Konvergenz.}

Es liege eine komplexe Zahlenfolge
\[ \gamma_0,\gamma_1,\ldots \gamma_p,\ldots \]
vor. --- Aus \(|\gamma(\xi_1+\xi_2)|\leq |\gamma\xi_1|+|\gamma\xi_2|\) und \(|\gamma(c\xi)|=|c|\cdot|\gamma\xi|\) folgt, daß diejenigen Zahlen, für welche die reelle Folge
\[ \gamma_0\xi,\gamma_1\xi,\ldots \gamma_p\xi,\ldots \]
den Grenzwert 0 hat, einen Modul erfüllen. Wenn daher für \(n\) linear unabhängige Werte \(\xi\) \(\lim_{p=\infty}\gamma_p\xi=0\) ist, so besteht diese Gleichung für jedes \(\xi\). In diesem Falle schreibt man \(\lim_{p=\infty}\gamma_p=0\). Die Gleichung \(\lim_{p=\infty}\gamma_p=0\) besagt demnach, daß die \(n\) Koordinatenfolgen \(\gamma_0\varepsilon_i,\gamma_1\varepsilon_i,\ldots\) \((i=1,\ldots n)\) den Grenzwert 0 haben. Aus
\[|\gamma_p\varepsilon_i|\leq |\gamma_p|\leq |\gamma_p\varepsilon_1|+\cdots+|\gamma_p\varepsilon_n| \qquad (i=1,\ldots n;\ p=0,1,\ldots) \tag{1.}\]
folgt ferner, daß die Gleichung \(\lim_{p=\infty}\gamma_p=0\) mit der Gleichung \(\lim_{p=\infty}|\gamma_p|=0\) äquivalent ist.

Die Angabe \(\lim_{p=\infty}\gamma_p=\gamma\) wird als gleichbedeutend mit \(\lim_{p=\infty}(\gamma_p-\gamma)=0\) erklärt. Sie ist auch gleichbedeutend mit der Angabe, daß die Koordinatenfolgen \(\gamma_0\varepsilon_i,\gamma_1\varepsilon_i,\ldots\) \((i=1,\ldots n)\) die Koordinaten von \(\gamma\) zu Grenzwerten haben, oder daß für jedes \(\xi\) \(\lim_{p=\infty}\gamma_p\xi=\gamma\xi\) ist.

Liegen zwei komplexe Zahlenfolgen \(\alpha_0,\alpha_1,\ldots\); \(\beta_0,\beta_1,\ldots\) und eine reelle \(c_0,c_1, \ldots\) vor, welche Grenzwerte besitzen, so ergibt sich aus den bekannten Sätzen über reelle Zahlenfolgen ohne weiteres:
\[ \lim_{p=\infty}(\alpha_p\pm\beta_p)=\lim_{p=\infty}\alpha_p\pm\lim_{p=\infty}\beta_p, \qquad \lim_{p=\infty}(c_p\alpha_p)=\lim_{p=\infty}c\Sic{13-3}\cdot\lim_{p=\infty}\alpha_p, \]
\[ \lim_{p=\infty}(\alpha_p\beta_p)=\lim_{p=\infty}\alpha_p\cdot\lim_{p=\infty}\beta_p \]
und für jede lineare Funktion \(\varphi(\xi)\)
\[ \lim_{p=\infty}\varphi(\alpha_p)=\varphi\!\bigl(\lim_{p=\infty}\alpha_p\bigr). \]

Ist \(\gamma_0,\gamma_1,\ldots\) eine beliebige Folge komplexer Zahlen, und besitzt die reelle Folge \(\gamma_0\xi,\gamma_1\xi,\ldots\) für \(\xi=\xi_1\) und \(\xi=\xi_2\) Grenzwerte, so folgt aus \(\lim_{p=\infty}\gamma_p(\xi_1+\xi_2)=\lim_{p=\infty}\gamma_p\xi_1+\lim_{p=\infty}\gamma_p\xi_2\) und \(\lim_{p=\infty}\gamma_p(c\xi_1)=c\lim_{p=\infty}\gamma_p\xi_1\): Diejenigen Zahlen \(\xi\), für welche die Folge \(\gamma_0\xi,\gamma_1\xi,\ldots\) einen Grenzwert besitzt, erfüllen \NFolio{13}{149}einen Modul \(\mathrm M\). Ist \(r\) der Rang von \(\mathrm M\), so gibt es eine bestimmte \((n-r)\)-dimensionale Mannigfaltigkeit \(\Lambda\) von der Beschaffenheit, daß für jede Zahl \(\gamma\) aus \(\Lambda\) und jede Zahl \(\xi\) aus \(\mathrm M\) die Gleichung \(\lim_{p=\infty}\gamma_p\xi=\gamma\xi\) besteht. Ist nämlich \(r=0\), so kann \(\xi\) nur den Wert 0 haben, und die Gleichung \(\lim_{p=\infty}\gamma_p\xi=\gamma\xi\) besteht für jeden Wert von \(\gamma\). Ist \(r>0\), \(\alpha_1,\ldots \alpha_r\) eine Basis von \(\mathrm M\), und wird \(\lim_{p=\infty}\gamma_p\alpha_i=c_i\) \((i=1,\ldots r)\) gesetzt, so fordert die Gleichung \(\lim_{p=\infty}\gamma_p\xi=\gamma\xi\), daß \(\gamma\) den \(r\) Gleichungen \(\gamma\alpha_i=c_i\) \((i=1,\ldots r)\) genügt. Durch diese Gleichungen wird aber eine \((n-r)\)-dimensionale Mannigfaltigkeit \(\Lambda\) definiert. Ist andererseits \(\gamma\) irgendein Element dieser Mannigfaltigkeit, \(\xi\) eine Zahl aus \(\mathrm M\), so hat \(\xi\) die Form \(\xi=a_1\alpha_1+\cdots+a_r\alpha_r\), und es wird
\begin{align*} \lim_{p=\infty}\gamma_p\xi &=\lim_{p=\infty}a_1\gamma_p\alpha_1+\cdots+\lim_{p=\infty}a_r\gamma_p\alpha_r =a_1\lim_{p=\infty}(\gamma_p\alpha_1)+\cdots+a_r\lim_{p=\infty}(\gamma_p\alpha_r)\\ &=a_1c_1+\cdots+a_rc_r=a_1\gamma\alpha_1+\cdots+a_r\gamma\alpha_r=\gamma\xi. \end{align*}

Wird \(\gamma_0+\gamma_1+\cdots+\gamma_p=\sigma_p\) gesetzt \((p=0,1,\ldots)\), so heißt die Reihe
\[ \gamma_0+\gamma_1+\cdots+\gamma_p+\cdots \]
konvergent, wenn die Folge \(\sigma_0,\sigma_1,\ldots \sigma_p, \ldots\) einen Grenzwert \(\sigma\) besitzt; \(\sigma\) heißt die Summe der Reihe. Die Forderung der Konvergenz der komplexen Reihe ist gleichbedeutend mit der Forderung, daß die reelle Reihe \(\gamma_0\xi+\gamma_1\xi+ \cdots\) für jedes \(\xi\) konvergiert, oder daß die \(n\) Koordinatenreihen \(\gamma_0\varepsilon_i+\gamma_1\varepsilon_i+ \cdots\) \((i=1,\ldots n)\) konvergieren sollen. Die Summen dieser Reihen sind dann die Koordinaten \(\sigma\varepsilon_i\) der Summe \(\sigma\) der komplexen Reihe. --- In jedem Falle bilden die Zahlen \(\xi\), für welche die Reihe \(\gamma_0\xi+\gamma_1\xi+ \cdots\) konvergiert, einen Modul \(\mathrm M\), und für jede Zahl \(\xi\) dieses Moduls ist \(\gamma_0\xi+\gamma_1\xi+ \cdots=\sigma\xi\), wo \(\sigma\) innerhalb einer bestimmten linearen Mannigfaltigkeit \(\Lambda\) beliebig wählbar ist, deren Dimension \(n-r\) ist, wenn \(r\) die Dimension von \(\mathrm M\) bezeichnet.

Damit die komplexe Reihe \(\gamma_0+\gamma_1+\cdots\) unbedingt, d.~h. bei jeder Anordnung ihrer Glieder konvergiert, ist notwendig und hinreichend, daß die \(n\) Koordinatenreihen unbedingt, also absolut konvergieren. Die Reihe hat dann bei jeder Anordnung ihrer Glieder auch dieselbe Summe. Aus den Ungleichungen (1.) folgt, daß als notwendige und hinreichende Bedingung für die unbedingte Konvergenz der Reihe auch die Konvergenz von \(|\gamma_0|+|\gamma_1|+ \cdots\), also die absolute Konvergenz angegeben werden kann.

\section*{III. Konvexe Punktmengen.}

\NFolio{13}{150}§ 9. Eine Punktmenge \(\mathrm Z\) soll \emph{konvex} heißen, wenn sie die Forderung erfüllt: Sind \(\alpha\) und \(\beta\) Punkte aus \(\mathrm Z\), so gehört auch jeder Punkt zwischen \(\alpha\) und \(\beta\) der Menge \(\mathrm Z\) an.

\(\alpha\) und \(\beta\) sollen hierbei nicht notwendig verschieden sein. Wir betrachten demgemäß auch einen einzelnen Punkt als eine konvexe Punktmenge.

1. \emph{Der Durchschnitt \(\Delta\) eines Systems von endlich- oder unendlichvielen konvexen Punktmengen \(\Pi\)} (die wenigstens einen gemeinsamen Punkt besitzen) \emph{ist eine konvexe Punktmenge.}

Denn, wenn \(\alpha\) und \(\beta\) zu \(\Delta\) gehören, so gehören sie auch zu jeder Menge \(\Pi\). Daher ist auch jeder Punkt zwischen \(\alpha\) und \(\beta\) Punkt einer jeden Menge \(\Pi\), also Punkt von \(\Delta\). --- Jede Punktmenge ist in einer konvexen Punktmenge, nämlich in dem System \(\mathrm P\) aller Punkte enthalten. Aus 1. ergibt sich jetzt sofort:

2. \emph{Zu jeder Punktmenge \(\mathrm Z\) gibt es eine kleinste \(\mathrm Z\) enthaltende konvexe Punktmenge, nämlich den Durchschnitt aller \(\mathrm Z\) enthaltenden konvexen Punktmengen.}

Wir bezeichnen diese Punktmenge weiterhin durch einen übergesetzten Strich, im vorliegenden Falle also mit \(\overline{\mathrm Z}\).

3. \emph{Ist die Punktmenge \(\mathrm Z\) konvex, so ist auch \(\mathrm Z'\)} (die kleinste \(\mathrm Z\) enthaltende abgeschlossene Punktmenge, § 7) \emph{konvex.}

Es seien nämlich \(\alpha\) und \(\beta\) Punkte aus \(\mathrm Z'\), \(\gamma\) ein Punkt zwischen \(\alpha\) und \(\beta\). \(\alpha\) und \(\beta\) sind Punkte oder Häufungsstellen von \(\mathrm Z\). Ist daher eine beliebig kleine positive Zahl \(d\) gegeben, so gibt es in \(\mathrm Z\) zwei Punkte \(\alpha_1,\beta_1\) (die eventuell mit \(\alpha,\beta\) zusammenfallen können), für welche
\[|\alpha_1-\alpha|<d, \qquad |\beta_1-\beta|<d \tag{1.}\]
wird. Da \(\gamma\) zwischen \(\alpha\) und \(\beta\) liegt, hat man eine Gleichung
\[\gamma=c\alpha+(1-c)\beta. \qquad (0\leq c\leq1) \tag{2.}\]
Wegen der Konvexität von \(\mathrm Z\) gehört dann der zwischen \(\alpha_1\) und \(\beta_1\) gelegene Punkt
\[\gamma_1=c\alpha_1+(1-c)\beta_1 \tag{3.}\]
zu \(\mathrm Z\). Aus (1.), (2.), (3.) folgt
\[ |\gamma_1-\gamma|=|c(\alpha_1-\alpha)+(1-c)(\beta_1-\beta)| \leq c|\alpha_1-\alpha|+(1-c)|\beta_1-\beta|\leq cd+(1-c)d=d. \]
Dies zeigt, daß in jeder Umgebung von \(\gamma\) ein Punkt \(\gamma_1\) von \(\mathrm Z\) liegt, daß \NFolio{13}{151}also \(\gamma\) Punkt oder Häufungsstelle von \(\mathrm Z\), somit Punkt von \(\mathrm Z'\) sein muß. \(\mathrm Z'\) ist also konvex.

Es sei \(\mathrm Z\) eine beliebige Punktmenge. Soll eine \(\mathrm Z\) enthaltende Punktmenge \(\Pi\) konvex und abgeschlossen sein, so muß sie \(\overline{\mathrm Z}\) und daher auch die kleinste \(\overline{\mathrm Z}\) enthaltende abgeschlossene Punktmenge \((\overline{\mathrm Z})'\), die wir kurz mit \(\overline{\mathrm Z}'\) bezeichnen, enthalten. Da aber nach 3. \(\overline{\mathrm Z}'\) auch konvex ist, so folgt:

4. \emph{\(\overline{\mathrm Z}'=(\overline{\mathrm Z})'\) ist die kleinste von allen} (der Durchschnitt aller) \emph{\(\mathrm Z\) enthaltenden zugleich konvexen und abgeschlossenen Punktmengen.}

Die linearen Mannigfaltigkeiten sind Beispiele für konvexe, abgeschlossene Punktmengen. Bezeichnet ferner \(\alpha\) eine Richtung, so ist das System \(\mathrm A\) aller Punkte \(\xi\), welche der Bedingung \(\alpha\xi\leq c\) genügen, also der „\Example{35}Halbraum“, welcher alle Punkte \(\xi\) der Ebene \(\alpha\xi=c\) und alle auf der \((-\alpha)\)-Seite dieser Ebene gelegenen Punkte umfaßt, konvex und abgeschlossen. Sind nämlich \(\xi_1,\xi_2\) Punkte aus \(\mathrm A\), und ist \(\xi\) ein Punkt zwischen \(\xi_1\) und \(\xi_2\), so hat man
\[ \alpha\xi_1\leq c, \quad \alpha\xi_2\leq c, \quad \xi=a\xi_1+(1-a)\xi_2, \qquad (0\leq a\leq1) \]
daher
\[ \alpha\xi=a\alpha\xi_1+(1-a)\alpha\xi_2\leq ac+(1-a)c=c. \]
\(\xi\) gehört also zu \(\mathrm A\), und \(\mathrm A\) ist konvex. Ist ferner \(\beta\) ein nicht zu \(\mathrm A\) gehöriger Punkt, \(\alpha\beta=c_1\), so folgt \(c_1>c\) und für jeden Punkt \(\xi\) aus \(\mathrm A\)
\[ |\beta-\xi|=|\alpha|\,|\beta-\xi|\geq \alpha(\beta-\xi)=\alpha\beta-\alpha\xi\geq c_1-c. \]
Mithin ist \(\beta\) keine Häufungsstelle von \(\mathrm A\). \(\mathrm A\) ist also abgeschlossen.

Es sei \(\mathrm Z\) eine konvexe Punktmenge, die jedoch nicht alle Punkte des Raumes umfassen soll. Ist dann \(\alpha\) ein nicht zu \(\mathrm Z\) gehöriger Punkt, \(a>0\), \(b>0\), so liegt \(\alpha\) zwischen \(\alpha+a\varepsilon_1\) und \(\alpha-b\varepsilon_1\), und es können daher diese Punkte nicht beide zugleich der Menge \(\mathrm Z\) angehören. Man kann daher aus den beiden Zahlen \(\varepsilon_1,-\varepsilon_1\) eine --- wir nennen sie \(\varepsilon_1'\) --- so auswählen, daß das System der Punkte \(\alpha+c_1\varepsilon_1'\) \((c_1>0)\) keinen Punkt aus \(\mathrm A\)\Sic{13-4} enthält. --- Es sei jetzt \(k\) eine der Zahlen \(1,2,\ldots n\). Nehmen wir an, es sei möglich, aus jedem der \(k\) Paare \(\varepsilon_1,-\varepsilon_1; \ldots; \varepsilon_k,-\varepsilon_k\) eine Zahl \(\varepsilon_1',\ldots \varepsilon_k'\) so auszuwählen, daß die Menge \(\Delta_k\) aller Punkte
\[ \alpha+c_1\varepsilon_1'+\cdots+c_k\varepsilon_k' \qquad (c_1>0,\ldots c_k>0) \]
keinen Punkt mit \(\mathrm Z\) gemein hat --- eine Voraussetzung, die, wie wir sahen, \NFolio{13}{152}für \(k=1\) sicher erfüllt ist. Ist dann \(k<n\), und betrachtet man zwei Punkte
\[ \gamma=\alpha+c_1\varepsilon_1'+\cdots+c_k\varepsilon_k'+a\varepsilon_{k+1}, \]
\[ \delta=\alpha+d_1\varepsilon_1'+\cdots+d_k\varepsilon_k'-b\varepsilon_{k+1}, \]
wo \(a,b\) und alle Koeffizienten \(c_i,d_i\) positiv sind, so gehört der zwischen \(\gamma\) und \(\delta\) gelegene Punkt
\[ {b\over a+b}\gamma+{a\over a+b}\delta =\alpha+{bc_1+ad_1\over a+b}\varepsilon_1'+\cdots+{bc_k+ad_k\over a+b}\varepsilon_k' \]
der Menge \(\Delta_k\), also nicht der Menge \(\mathrm Z\) an, und es muß daher wenigstens einer der Punkte \(\gamma,\delta\) außerhalb \(\mathrm Z\) liegen. Man kann daher die Zahl \(\varepsilon_{k+1}'\) aus den beiden Zahlen \(\varepsilon_{k+1},-\varepsilon_{k+1}\) so auswählen, daß das System \(\Delta_{k+1}\) aller Punkte
\[ \alpha+c_1\varepsilon_1'+\cdots+c_{k+1}\varepsilon_{k+1}' \qquad (c_1>0,\ldots c_{k+1}>0) \]
keinen Punkt aus \(\mathrm Z\) enthält. Dieser Schluß von \(k\) auf \(k+1\) zeigt uns, daß Systeme, welche den über \(\Delta_k\) gemachten Voraussetzungen entsprechen, für jeden der Werte \(k=1,\ldots n\) existieren. --- Betrachten wir jetzt ein System \(\Delta_n\) und irgendeinen festen Punkt
\[ \omega=\alpha+c_1\varepsilon_1'+\cdots+c_n\varepsilon_n' \qquad (c_1>0,\ldots c_n>0) \]
aus \(\Delta_n\). \(c_p\) sei der kleinste der Koeffizienten \(c_1,\ldots c_n\). Da \(\varepsilon_1',\ldots \varepsilon_n'\) linear unabhängig sind, hat man für jeden Punkt \(\zeta\) aus \(\mathrm Z\) eine Darstellung
\[ \zeta=\alpha+a_1\varepsilon_1'+\cdots+a_n\varepsilon_n', \]
wobei nicht alle Koeffizienten \(a\) positiv sein können. Es sei etwa \(a_i\leq0\). Dann folgt
\[ |\zeta-\omega|\geq c_i-a_i\geq c_i\geq c_p. \]
Diese Ungleichung zeigt, daß kein Punkt aus \(\Delta_n\) Häufungsstelle von \(\mathrm Z\) ist. \(\Delta_n\) hat also auch mit \(\mathrm Z'\) keinen Punkt gemein. --- Der Zweck dieser Ausführungen war lediglich der Nachweis des Satzes:

5. \emph{Wenn eine konvexe Punktmenge \(\mathrm Z\) nicht alle Punkte enthält, so enthält auch \(\mathrm Z'\) nicht alle Punkte.}

§ 10. \emph{Analytische Darstellung der kleinsten eine Punktmenge \(\mathrm Z\) enthaltenden konvexen Punktmenge.} --- Es lasse sich die von 0 verschiedene Zahl \(\gamma\) aus den Zahlen \(\alpha_1,\ldots \alpha_p\) mittels positiver Koeffizienten komponieren; es bestehe also eine Gleichung
\[\gamma=a_1\alpha_1+ \cdots+a_p\alpha_p. \qquad (a_1>0,\ldots a_p>0) \tag{4.}\]
Wenn die Zahlen \(\alpha\) nicht linear unabhängig sind, also einem Modul von weniger als \(p\) Dimensionen angehören, so hat man eine Relation
\[0=b_1\alpha_1+\cdots+b_p\alpha_p, \tag{5.}\]
\NFolio{13}{153}in der nicht alle Koeffizienten \(b\) verschwinden. Ist dann \(c'\) der größte unter den Werten \(\frac{|b_1|}{a_1},\ldots \frac{|b_p|}{a_p}\), und etwa \(\frac{|b_i|}{a_i}=c'\), so werde \(c=c'\) oder \(c=-c'\) gesetzt, je nachdem \(b_i\) positiv oder negativ ist. Es ist dann
\[ \left|{b_k\over c}\right|={|b_k|\over c'}=a_k {|b_k|\over a_k}\cdot {1\over c'}\leq a_k, \quad a_k-{b_k\over c}\geq0, \qquad (k=1,\ldots p) \]
\[ a_i-{b_i\over c}=a_i-{|b_i|\over c'}=0, \]
also in der aus (4.) und (5.) folgenden Relation
\[\gamma=\left(a_1-{b_1\over c}\right)\alpha_1+ \cdots+ \left(a_p-{b_p\over c}\right)\alpha_p \tag{6.}\]
kein Koeffizient negativ, wenigstens einer gleich 0 und, da \(\gamma\ne0\) ist, wenigstens einer positiv. Läßt man aus (6.) die Glieder mit verschwindenden Koeffizienten fort, so hat man eine Darstellung von \(\gamma\) von derselben Art wie unter (4.), nur daß nicht mehr alle Zahlen \(\alpha\) vorkommen. Da eine solche Reduktion möglich ist, so lange die zurückbleibenden Zahlen \(\alpha\) linear abhängig sind, so folgt:

1. \emph{Ist die von 0 verschiedene Zahl \(\gamma\) aus den Zahlen \(\alpha_1,\ldots \alpha_p\) mittels positiver Koeffizienten komponierbar, so kann man aus den Zahlen \(\alpha_1,\ldots \alpha_p\) \(n\) oder weniger als \(n\) (falls diese Zahlen einem Modul von der Dimension \(r\) angehören, \(r\) oder weniger als \(r\)) solche auswählen, daß auch aus diesen \(\gamma\) mittels positiver Koffizienten\Sic{13-5} komponierbar ist.}

Wenn die \(p+1\) Punkte \(\alpha_0,\ldots \alpha_p\) einer \(r\)-dimensionalen Mannigfaltigkeit \(\Lambda\) angehören, so gehören die Differenzen \(\alpha_1-\alpha_0,\ldots \alpha_p-\alpha_0\) dem zu \(\Lambda\) parallelen Modul an. Ist \(p>r\), so sind die Differenzen linear abhängig, und man hat eine Relation
\[ b_1(\alpha_1-\alpha_0)+ \cdots+b_p(\alpha_p-\alpha_0)=0 \]
oder
\[b_0\alpha_0+\cdots+b_p\alpha_p=0, \tag{7.}\]
wo
\[b_0+\cdots+b_p=0 \tag{8.}\]
ist, ohne daß sämtliche Koeffizienten \(b\) verschwinden. Ist jetzt \(\gamma\) (\(\gamma=0\) nicht ausgeschlossen) in der Form
\[\gamma=a_0\alpha_0+ \cdots+a_p\alpha_p \tag{9.}\]
so darstellbar, daß die Koeffizienten \(a\) positiv sind und ihre Summe
\[a_0+ \cdots+a_p=1 \tag{10.}\]
ist, so folgt
\[\gamma=\left(a_0-{b_0\over c}\right)\alpha_0+ \cdots+ \left(a_p-{b_p\over c}\right)\alpha_p \tag{11.}\]
\NFolio{13}{154}für beliebiges \(c\ne0\), und es ist zufolge (8.), (10.) die Summe der Koeffizienten auf der rechten Seite von (11.) gleich 1. Wählt man wieder \(c\) so, daß \(|c|\) gleich der größten unter den Zahlen \(\frac{|b_0|}{a_0},\ldots \frac{|b_p|}{a_p}\) ist und das Vorzeichen von \(c\) mit dem Vorzeichen einer der Zahlen \(b_i\) übereinstimmt, für welche \(\frac{|b_i|}{a_i}=|c|\) ist, so ist in (11.) kein Koeffizient negativ, aber wenigstens einer 0 und wenigstens einer positiv. Indem man in (11.) die Glieder mit verschwindenden Koeffizienten fortläßt und, falls noch mehr als \(r+1\) zurückbleiben, das Verfahren wiederholt, erhält man den Satz:

2. \emph{Läßt sich \(\gamma\) aus \(\alpha_0,\ldots \alpha_p\) mittels positiver Koeffizienten, deren Summe 1 ist, komponieren, so kann man aus den Punkten \(\alpha\) \(n+1\) oder weniger als \(n+1\) (falls die Punkte \(\alpha\) einer \(r\)-dimensionalen Mannigfaltigkeit angehören, \(r+1\) oder weniger als \(r+1\)) solche auswählen, daß sich schon aus diesen \(\gamma\) mittels positiver Koeffizienten, deren Summe 1 ist, komponieren läßt.}

3. \emph{Die kleinste die Punkte \(\alpha_0,\ldots \alpha_p\) enthaltende konvexe Punktmenge besteht aus allen Punkten \(\gamma\) von der Form}
\[\gamma=a_0\alpha_0+ \cdots+a_p\alpha_p \qquad (a_0\geq0,\ldots a_p\geq0; a_0+ \cdots+a_p=1). \tag{12.}\]
\emph{Beweis.} Bezeichnen wir mit \(\mathrm A\) das System der \(p+1\) Punkte \(\alpha_0,\ldots \alpha_p\), mit \(\mathrm B\) das System aller Punkte \(\gamma\) von der Form (12.), so handelt es sich um den Beweis der Gleichung \(\overline{\mathrm A}=\mathrm B\). --- Es seien zunächst
\[ \gamma=a_0\alpha_0+ \cdots+a_p\alpha_p \quad (a_0\geq0,\ldots a_p\geq0; a_0+ \cdots+a_p=1), \]
\[ \gamma'=a'_0\alpha_0+ \cdots+a'_p\alpha_p \quad (a'_0\geq0,\ldots a'_p\geq0; a'_0+ \cdots+a'_p=1) \]
irgend zwei Punkte aus \(\mathrm B\), \(\delta\) ein Punkt zwischen \(\gamma\) und \(\gamma'\). Dann hat man
\[ \delta=c\gamma+c'\gamma' \qquad (c\geq0, c'\geq0; c+c'=1) \]
oder, wenn man \(ca_i+c'a_i'=d_i\) \((i=0,\ldots p)\) setzt,
\[ \delta=d_0\alpha_0+ \cdots+d_p\alpha_p \quad (d_0\geq0,\ldots d_p\geq0; d_0+ \cdots+d_p=1); \]
\(\delta\) ist also ein Punkt von \(\mathrm B\), und somit \(\mathrm B\) eine konvexe Punktmenge. Indem man in (12.) einen Koeffizienten gleich 1, die übrigen gleich 0 nimmt, sieht man, daß \(\mathrm B\) das System \(\mathrm A\), also auch \(\overline{\mathrm A}\) enthält. --- Wenn man andererseits irgendein Element \(\gamma\) aus \(\mathrm B\) in der Form (12.) darstellt und die Glieder mit verschwindenden Koeffizienten fortläßt, so hat man eine Gleichung
\[ \gamma=b_0\beta_0+ \cdots+b_k\beta_k \qquad (b_0>0,\ldots b_k>0, b_0+ \cdots+b_k=1), \]
\NFolio{13}{155}wo die Punkte \(\beta\) sämtlich in \(\mathrm A\), also auch in \(\overline{\mathrm A}\) enthalten sind. Setzt man
\[ b_0+ \cdots+b_i=s_i, \qquad {b_0\beta_0+ \cdots+b_i\beta_i\over b_0+ \cdots+b_i}=\gamma_i, \qquad (i=0,\ldots k), \]
so ist für \(i=0,\ldots k-1\), \(0<s_i<1\), \(s_k=1\), \(\gamma_0=\beta_0\), \(\gamma_k=\gamma\):
\[ \gamma_{i+1}={s_i\over s_{i+1}}\gamma_i+{b_{i+1}\over s_{i+1}}\beta_{i+1}, \qquad (i=0,\ldots k-1) \]
also \(\gamma_{i+1}\) zwischen \(\gamma_i\) und \(\beta_{i+1}\) gelegen. Man schließt hieraus sukzessive, daß die Punkte \(\gamma_1,\ldots \gamma_k=\gamma\) zu \(\overline{\mathrm A}\) gehören müssen. Also ist jeder Punkt \(\gamma\) aus \(\mathrm B\) auch in \(\overline{\mathrm A}\) enthalten, und es folgt \(\mathrm B=\overline{\mathrm A}\).

Eine konvexe Punktmenge \(\mathrm Z\) heiße \emph{\(r\)-dimensional}, wenn die kleinste lineare Mannigfaltigkeit \(\mathit{Ln.} \mathrm Z\), in welcher \(\mathrm Z\) enthalten ist, die Dimension \(r\) hat.

Es sei jetzt \(\mathrm Z\) eine beliebige endliche oder unendliche Punktmenge, \(r\) die Dimension von \(\overline{\mathrm Z}\), und es werde mit \(\mathrm A\) jedes Teilsystem von \(\mathrm Z\) bezeichnet, das nicht mehr als \(r+1\) Punkte enthält. \(\Gamma\) sei das System aller derjenigen Punkte, welche wenigstens in einer der zu den Systemen \(\mathrm A\) gehörigen kleinsten konvexen Punktmengen \(\overline{\mathrm A}\) vorkommen. Dann ist \(\mathrm Z\) in \(\Gamma\), \(\Gamma\) in \(\overline{\mathrm Z}\) enthalten. --- Sind \(\gamma_1,\gamma_2\) zwei Punkte aus \(\Gamma\), so gibt es unter den Systemen \(\mathrm A\) zwei solche \(\mathrm A_1,\mathrm A_2\), daß \(\gamma_1\) in \(\overline{\mathrm A}_1\), \(\gamma_2\) in \(\overline{\mathrm A}_2\) vorkommt. Das System \(\mathrm B\) aller der Punkte, die zu \(\mathrm A_1\) oder \(\mathrm A_2\) gehören, umfaßt endlichviele, nämlich höchstens \(2r+2\) Punkte. Das konvexe System \(\overline{\mathrm B}\) enthält \(\gamma_1\) und \(\gamma_2\), also auch jeden zwischen \(\gamma_1\) und \(\gamma_2\) gelegenen Punkt \(\gamma\). Jeder solche Punkt \(\gamma\) ist, wie die Anwendung der Sätze 3. und 2. ergibt, aus \(r+1\) oder weniger als \(r+1\) Punkten des Systems \(\mathrm B\) mittels positiver Koeffizienten komponierbar, deren Summe 1 ist. Da \(\mathrm B\) Teilsystem von \(\mathrm Z\) ist, jedes aus \(r+1\) oder weniger Punkten von \(\mathrm B\) bestehende System also ein System \(\mathrm A\) repräsentiert, so ist \(\gamma\) Punkt eines Systems \(\overline{\mathrm A}\) und gehört also zu \(\Gamma\). Daraus folgt, daß \(\Gamma\) konvex ist; und da \(\mathrm Z\) in \(\Gamma\) enthalten ist, muß auch \(\overline{\mathrm Z}\) in \(\Gamma\) enthalten sein. Daraus folgt \(\Gamma=\overline{\mathrm Z}\), und wir erhalten den Satz:

4. \emph{Ist \(\mathrm Z\) eine beliebige endliche oder unendliche Punktmenge, \(r\) die Dimension von \(\overline{\mathrm Z}\), so läßt sich zu jedem Punkte \(\zeta\) aus \(\overline{\mathrm Z}\) eine aus nicht mehr als \(r+1\) Punkten (in jedem Falle also eine aus nicht mehr als \(n+1\) Punkten) bestehende Teilmenge \(\mathrm A\) von \(\mathrm Z\) so bestimmen, daß \(\zeta\) in \(\overline{\mathrm A}\) enthalten ist.}

\NFolio{13}{156}§ 11. \emph{Die kleinste, eine Punktmenge \(\mathrm Z\) enthaltende konvexe und abgeschlossene Punktmenge \(\overline{\mathrm Z}'\).}

Im folgenden machen wir von einem aus den Elementen der Theorie der reellen Funktionen von \(n\) reellen Veränderlichen bekannten Satz Anwendung: \emph{Ist \(\mathrm Z\) eine abgeschlossene Punktmenge, \(\gamma\) ein nicht zu \(\mathrm Z\) gehöriger Punkt, so gibt es wenigstens einen Punkt \(\zeta\) in \(\mathrm Z\), für welchen der Abstand \(|\zeta-\gamma|\) ein Minimum wird.} --- Ist \(\mathrm Z\) überdies konvex, so können wir hinzufügen, daß es \emph{nur einen} solchen Punkt geben kann. Denn wenn für zwei verschiedene Punkte \(\zeta_1,\zeta_2\) aus \(\mathrm Z\)
\[ |\zeta_1-\gamma|=|\zeta_2-\gamma|=d \]
wird, so können \(\zeta_1\) und \(\zeta_2\) von \(\gamma\) aus nicht in derselben Richtung liegen, und es wird
\[ d={d\over2}+{d\over2}=\left|{\zeta_1-\gamma\over2}\right|+ \left|{\zeta_2-\gamma\over2}\right|> \left|{\zeta_1-\gamma\over2}+{\zeta_2-\gamma\over2}\right| =\left|{\zeta_1+\zeta_2\over2}-\gamma\right|; \]
d. h. der zwischen \(\zeta_1\) und \(\zeta_2\) gelegene und darum zu \(\mathrm Z\) gehörige Punkt \(\tfrac12(\zeta_1+\zeta_2)\) liegt näher zu \(\gamma\) als die Punkte \(\zeta_1,\zeta_2\).

Es sei \(\mathrm Z\) eine konvexe, abgeschlossene, aber nicht alle Punkte umfassende Menge, \(\gamma\) ein nicht zu \(\mathrm Z\) gehöriger Punkt, \(\beta\) der \(\gamma\) am nächsten gelegene Punkt von \(\mathrm Z\), \(d\) der Abstand der Punkte \(\beta\) und \(\gamma\), \(\alpha\) die Richtung von \(\beta\) nach \(\gamma\), und es werde \(\alpha\beta=c\) gesetzt. Dann ist
\[\gamma=\beta+d\alpha,\qquad \alpha\beta=c, \qquad \alpha\gamma=c+d,\qquad d>0. \tag{13.}\]
Die Punkte \(\xi\), welche der Ungleichung
\[\alpha\xi\leq c \tag{14.}\]
genügen, erfüllen einen Halbraum, welcher die Ebene \(\Lambda\) mit der Gleichung \(\alpha\xi=c\) und alle auf der \((-\alpha)\)-Seite dieser Ebene gelegenen Punkte umfaßt. Der Punkt \(\beta\) liegt in \(\Lambda\), der Punkt \(\gamma\) auf der \(\alpha\)-Seite von \(\Lambda\). Ist \(\zeta\) ein beliebiger Punkt aus \(\mathrm Z\), \(p\) eine beliebige positive Zahl \(<1\), so gehört auch der zwischen \(\beta\) und \(\zeta\) gelegene Punkt
\[\eta=p\zeta+(1-p)\beta=\beta-p(\beta-\zeta) \tag{15.}\]
zu \(\mathrm Z\), und man erhält aus (13.) und (15.) wegen der Minimumseigenschaft der Zahl \(d\)
\[ \begin{split} d^2\leq(\gamma-\eta)^2 &= (d\alpha+p(\beta-\zeta))^2 \\ &= d^2+p(2d\alpha(\beta-\zeta)+p(\beta-\zeta)^2) \\ &= d^2+p(2d(c-\alpha\zeta)+p(\beta-\zeta)^2), \end{split} \]
also
\[ 2d(c-\alpha\zeta)+p(\beta-\zeta)^2\geq0. \]
Dies ist aber, da die positive Zahl \(p\) beliebig klein angenommen werden kann, nur möglich, wenn \(c-\alpha\zeta\geq0\), also \(\xi=\zeta\) der Ungleichung (14.) \NFolio{13}{157}genügt. Damit ist gezeigt, daß die Punktmenge \(\mathrm Z\) ganz dem durch (14.) definierten Halbraum angehört, und daß \(\Lambda\) Stützebene von \(\mathrm Z\) in Richtung \(\alpha\) ist. Da \(\gamma\) dem genannten Halbraum nicht angehört, haben wir den Satz:

1. \emph{Ist \(\mathrm Z\) eine konvexe abgeschlossene Punktmenge, \(\gamma\) ein nicht zu \(\mathrm Z\) gehöriger Punkt, so gibt es einen Halbraum, welcher die Punktmenge \(\mathrm Z\), aber nicht den Punkt \(\gamma\) enthält.}

Es bezeichne jetzt \(\mathrm Z\) eine beliebige Punktmenge. Ist \(\mathrm Z\), also auch \(\overline{\mathrm Z}'\), total unbeschränkt und somit in keinem Halbraum enthalten, so muß nach Satz 1. \(\overline{\mathrm Z}'\) alle Punkte des Raumes umfassen. Nach § 9, Satz 5., gilt dann dasselbe schon für \(\overline{\mathrm Z}\). --- Ist aber \(\mathrm Z\) nicht total unbeschränkt, so gibt es \(\mathrm Z\) enthaltende Halbräume. Jeder solche Halbraum muß, da er konvex und abgeschlossen ist, auch \(\overline{\mathrm Z}'\) enthalten. Ist andererseits \(\xi\) ein allen diesen Halbräumen gemeinsamer Punkt, so muß \(\xi\) auch zu \(\overline{\mathrm Z}'\) gehören, weil es sonst nach Satz 1. einen \(\overline{\mathrm Z}'\) enthaltenden Halbraum gäbe, der \(\xi\) nicht enthielte. Somit ergeben sich die beiden Sätze:

2. \emph{Ist \(\mathrm Z\) eine total unbeschränkte Punktmenge, so umfaßt \(\overline{\mathrm Z}'\), also auch \(\overline{\mathrm Z}\) alle Punkte des Raumes}

und

3. \emph{Ist die Punktmenge \(\mathrm Z\) nicht total unbeschränkt, so ist \(\overline{\mathrm Z}'\) der Durchschnitt aller \(\mathrm Z\) enthaltenden Halbräume.}

Anmerkung: Betrachten wir Schranken und Stützebenen als „orientierte“ Ebenen, deren Normale einen bestimmten Richtungssinn erhalten hat, so können wir dem letzten Resultat die folgende Fassung geben: \(\overline{\mathrm Z}'\) \emph{ist die größte Punktmenge, welche dieselben Schranken (oder Stützebenen) besitzt wie \(\mathrm Z\).}

\section*{IV. Konvergente Reihen.}

§ 12. \emph{Vorbemerkungen.} --- Wenn man bei einer unendlichen Folge reeller oder komplexer Zahlen von der Anordnung der Elemente abstrahiert, so bleibt eine abzählbare Zahlenmenge übrig, die sich noch auf unendlichviele andere Arten zu einer Zahlenfolge anordnen läßt. Dabei ist natürlich nicht außer acht zu lassen, daß die abzählbare Menge, von welcher hier die Rede ist, noch nicht bestimmt ist, wenn von jeder Zahl feststeht, ob sie in der Menge vertreten ist oder nicht; vielmehr muß auch feststehen, wie oft dies der Fall ist. Bei den Untersuchungen über Zahlenfolgen \NFolio{13}{158}hat man zu unterscheiden zwischen solchen Eigenschaften, welche durch die Anordnung der Elemente bedingt sind, und solchen, die von der Anordnung unabhängig sind, also der abzählbaren Menge an sich anhaften. Bei den Eigenschaften der zweiten Kategorie kann man die Forderung stellen, sie von vornherein in einer solchen Form einzuführen bzw. nachzuweisen, daß die Unabhängigkeit von der Anordnung unmittelbar zutage tritt.

Bei der Erklärung des Grenzwertes einer Zahlenfolge wird zumeist auf die Anordnung Bezug genommen. Indessen, daß die Folge einen Grenzwert besitzt, besagt nichts anderes, als daß eine Zahl, eben dieser Grenzwert, existiert, von dem sich höchstens endlichviele Glieder der Folge (absolut) um mehr als eine gegebene positive Größe \(p\) unterscheiden, wie klein auch \(p\) angenommen werde; und es ist hiernach klar, daß es sich hier um eine Eigenschaft der Folge handelt, die jeder Umordnung gegenüber invariant ist. Die Bezeichnungen \emph{fundamental} für Zahlenfolgen mit Grenzwert und \emph{elementar} speziell für Zahlenfolgen mit dem Grenzwert 0, welche Heine gebraucht, können wir demgemäß auf die abzählbaren Systeme übertragen, welche von den Gliedern der Folge konstituiert werden.

Bei der allgemeinen Definition der Konvergenz (bzw. Summe) einer unendlichen Reihe
\[\gamma_0+\gamma_1+\cdots+\gamma_p+\cdots \tag{1.}\]
ist die Bezugnahme auf die Anordnung der Glieder nicht zu vermeiden, wie sich nachträglich aus dem Beweise des Vorkommens bedingter Konvergenz ergibt. Wird mit \(\Gamma\) das System der Glieder der Reihe (1.), mit \(\Sigma\) das System der Zahlen
\[ \sigma_p=\gamma_0+\gamma_1+\cdots+\gamma_p\qquad (p=0,1,\ldots) \]
bezeichnet, so ist für die Frage, ob die Reihe (1.) konvergiert, ob also die Folge \(\sigma_0,\sigma_1,\ldots \sigma_p,\ldots\) einen Grenzwert besitzt, das System \(\Sigma\) an sich entscheidend, d. h. die Reihenfolge seiner Elemente ohne Bedeutung, doch das System \(\Sigma\) selbst ist durch die Anordnung der Elemente von \(\Gamma\) bedingt. Zu einem von dieser Anordnung unabhängigen System werden wir aber geführt, wenn wir gleichzeitig die Elemente aller der verschiedenen Systeme \(\Sigma\) betrachten, die den verschiedenen Anordnungen von \(\Gamma\) zu einer unendlichen Reihe entsprechen. Alle diese Elemente haben das gemein, daß sie Summen \NFolio{13}{159}von endlichvielen Elementen aus \(\Gamma\) darstellen. Eine solche Summe, also die Summe eines jeden endlichen Teilsystems von \(\Gamma\), nennen wir eine \emph{Partialsumme} von \(\Gamma\), und wir bezeichnen mit \(\Gamma_*\) das System aller Partialsummen von \(\Gamma\). Dabei rechnen wir zu den endlichen Teilsystemen auch das leere System und dementsprechend zu den Partialsummen auch stets die Zahl 0. Auch für den Fall, daß \(\Gamma\) selbst ein endliches System ist, werden wir diese Bezeichnungen verwenden; ist in diesem Falle \(k\) die Anzahl der Elemente von \(\Gamma\), so besteht \(\Gamma_*\) aus \(2^k\) Elementen, die natürlich numerisch nicht verschieden zu sein brauchen.

Das System \(\Gamma_*\) der Partialsummen eines abzählbaren Systems \(\Gamma\) spielt in den folgenden Untersuchungen, die sich auf die Gesamtheit aller Reihen, zu denen sich das System \(\Gamma\) anordnen läßt, beziehen, eine wesentliche Rolle. Die wichtigsten hier auftretenden Begriffe sind die (unbedingte und bedingte) \emph{Summierbarkeit} und der \emph{Summenbereich}. Wir nennen eine abzählbare Zahlenmenge \emph{summierbar}, wenn wenigstens eine der Reihen, zu denen sie sich anordnen läßt, konvergiert. Wir nennen eine summierbare Zahlenmenge \emph{unbedingt} oder \emph{bedingt summierbar}, je nachdem alle oder nicht alle aus ihr gebildeten Reihen konvergieren. Wir nennen \emph{Summenbereich} einer summierbaren Zahlenmenge die Gesamtheit aller derjenigen Zahlen, die sich als Summe einer aus den (sämtlichen) Zahlen der gegebenen Menge gebildeten Reihe darstellen lassen.

§ 13. \emph{Unbedingte Summierbarkeit.}

Ist \(C\) ein abzählbares System reeller, nicht negativer Zahlen,
\[c_0+c_1+\cdots+c_p+\cdots \tag{2.}\]
eine aus allen Elementen von \(C\) gebildete Reihe, und wird
\[c_0+c_1+\cdots+c_p=s_p \tag{3.}\]
gesetzt, so stellen die Summen \(s_p\) Elemente des Systems \(C_*\) der Partialsummen dar. Hat man ferner irgendeine Partialsumme \(t\), so haben die in dieselbe eingehenden Elemente aus \(C\) innerhalb der Reihe (2.) bestimmte Indizes, von denen, da es sich um eine endliche Anzahl handelt, einer der größte ist. Ist \(k\) dieser größte Index, so enthält \(s_k\) alle Summanden aus \(t\), und es wird \(s_k\geq t\). Daraus folgt, daß das System \(C_*\) aller Partialsummen und das System der Partialsummen \(s_p\) entweder beide nach oben unbeschränkt sind oder beide dieselbe obere Grenze haben. Im ersten Fall \NFolio{13}{160}kann kein \(\lim_{p=\infty}s_p\) existieren, während im zweiten \(\lim_{p=\infty}s_p\) existiert und gleich dieser oberen Grenze ist. Das besagt, da die Anordnung der Elemente der Reihe (2.) willkürlich war:

\emph{Ein abzählbares System \(C\) reeller, nicht negativer Zahlen ist entweder überhaupt nicht summierbar oder unbedingt summierbar, je nachdem das System \(C_*\) der Partialsummen (nach oben) unbeschränkt oder beschränkt ist. Im zweiten Fall ist der Summenbereich von \(C\) eine einzige Zahl, nämlich die obere Grenze von \(C_*\).}

Ist \(C\) ein abzählbares System reeller Zahlen und \(C_*\) nicht absolut beschränkt, so müssen entweder die positiven oder die negativen Zahlen aus \(C\) ein System bilden, dessen Partialsummen nach oben bzw. unten nicht beschränkt sind. Man zeigt dann in bekannter Weise, daß die Elemente aus \(C\) zu einer divergenten Reihe angeordnet werden können, daß also \(C\) nicht unbedingt summierbar ist. --- Es sei jetzt \(C_*\) absolut beschränkt, \(s'\) die obere, \(s''\) die untere Grenze von \(C_*\),
\[ c_0+c_1+\cdots+c_p+\cdots \]
eine beliebige aus den Elementen von \(C\) gebildete Reihe, und es habe wieder \(s_p\) die unter (3.) angegebene Bedeutung. Wird dann mit \(s'_p\) die Summe der positiven, mit \(s''_p\) die Summe der negativen Elemente aus \(s_p\) bezeichnet, wobei, wenn solche Elemente fehlen, die betreffende Summe gleich 0 zu setzen ist, so ist
\begin{align} s_p&=s'_p+s''_p, \qquad (p=0,1,\ldots), \tag{4.}\\ 0\leq s'_0\leq s'_1\leq\cdots,\qquad 0\geq s''_0\geq s''_1\geq\cdots . \tag{5.} \end{align}

Ist \(t\) irgendeine Partialsumme von \(C\), so kann man \(p\) so wählen, daß alle in \(t\) eingehenden Elemente aus \(C\) auch in \(s_p\) auftreten. Dann aber ist \(s'_p\geq t\geq s''_p\). Hieraus, und weil jedes \(s'_p\) und jedes \(s''_p\) eine Partialsumme darstellt, folgt, daß die obere Grenze von \(C_*\) zugleich obere Grenze aller \(s'_p\), die untere Grenze von \(C_*\) untere Grenze aller \(s''_p\) wird. Unter Berücksichtigung von (4.) und (5.) erhält man also \(\lim_{p=\infty}s'_p=s'\), \(\lim_{p=\infty}s''_p=s''\) und daraus
\[ \lim_{p=\infty}s_p=s'+s''. \]
Das besagt: \emph{Für die unbedingte Summierbarkeit eines Systems \(C\) von reellen Zahlen ist notwendig und hinreichend, daß das System \(C_*\) der Partialsummen absolut beschränkt ist. Der Summenbereich von \(C\) besteht dann aus einer einzigen Zahl, nämlich aus der Summe der oberen und unteren Grenze von \(C_*\).}

\NFolio{13}{161}Wir betrachten nun ein abzählbares System \(\Gamma\) von komplexen Zahlen und eine aus den sämtlichen Zahlen von \(\Gamma\) gebildete Reihe
\[\gamma_0+\gamma_1+\cdots+\gamma_p+\cdots . \tag{6.}\]

Ist dann \(\xi\) eine beliebige komplexe Zahl, so konstituieren die Glieder der Reihe
\[\gamma_0\xi+\gamma_1\xi+\cdots+\gamma_p\xi+\cdots \tag{7.}\]
das reelle System \(\xi\Gamma\). Die Reihe (6.) ist konvergent, wenn die Reihe (7.) für jedes \(\xi\) konvergiert; sie ist unbedingt konvergent, wenn die Reihe (7.) für jedes \(\xi\) unbedingt konvergiert. Anders ausgedrückt: Damit das System \(\Gamma\) unbedingt summierbar ist, ist notwendig und hinreichend, daß für jeden Wert von \(\xi\) das reelle System \(\xi\Gamma\) unbedingt summierbar ist. Dazu ist aber erforderlich, daß das System der Partialsummen von \(\xi\Gamma\) d. i. \(\xi\Gamma_*\) für jeden Wert von \(\xi\) absolut beschränkt ist, und das ist dann und nur dann der Fall, wenn \(\Gamma_*\) selbst absolut beschränkt ist (§ 6).

Wir setzen jetzt \(\Gamma_*\) als absolut beschränkt voraus, bezeichnen für jedes \(\xi\) mit \(g(\xi)\) die obere Grenze von \(\xi\Gamma_*\) und setzen
\[g(\xi)-g(-\xi)=h(\xi), \tag{8.}\]
\[h(\varepsilon_1)\varepsilon_1+\cdots+h(\varepsilon_n)\varepsilon_n=\sigma, \tag{9.}\]
so daß \(\sigma\) eine durch das System \(\Gamma\) an sich vollständig bestimmte Zahl ist. Nun ist \(h(\xi)\) die Summe der oberen und unteren Grenze von \(\xi\Gamma_*\); man erhält daher als Summe der unbedingt konvergenten Reihe (7.)
\[\gamma_0\xi+\gamma_1\xi+\cdots+\gamma_p\xi+\cdots=h(\xi). \tag{10.}\]
Aus (10.) folgt weiter
\[ (\gamma_0\varepsilon_i)\varepsilon_i+(\gamma_1\varepsilon_i)\varepsilon_i+\cdots+(\gamma_p\varepsilon_i)\varepsilon_i+\cdots=h(\varepsilon_i)\varepsilon_i,\qquad(i=1,\ldots n) \]
hieraus unter Benutzung der Identität \((\gamma\varepsilon_1)\varepsilon_1+\cdots+(\gamma\varepsilon_n)\varepsilon_n=\gamma\) und der Gleichung (9.)
\[ \gamma_0+\gamma_1+\cdots+\gamma_p+\cdots=\sigma \]
und unter Berücksichtigung von (10.)
\[h(\xi)=\sigma\xi. \tag{11.}\]

Die Zahl \(\sigma\), die sich als Summe des beliebig angeordneten Systems \(\Gamma\) ergibt, hat eine einfache geometrische Bedeutung, die aus der Betrachtung der kleinsten die Punktmenge \(2\Gamma_*\) enthaltenden konvexen und abgeschlossenen Punktmenge \(2\overline{\Gamma}'_*\) hervorgeht. Diese Menge wird nach § 11, Satz 3. von den Punkten gebildet, die allen \(2\Gamma_*\) enthaltenden Halbräumen \NFolio{13}{162}gemein sind. Nun wird ein Halbraum von allen Punkten \(\xi\) erfüllt, die einer Ungleichung von der Form
\[\delta\xi\leq c \tag{12.}\]
genügen, wo \(\delta\) eine Richtung oder auch eine beliebige von 0 verschiedene komplexe Zahl bezeichnet. Da nun die obere Grenze von \(2\delta\Gamma_*\) durch \(2g(\delta)\) gegeben wird, so enthält der durch (12.) dargestellte Halbraum die Punktmenge \(2\Gamma_*\) dann, wenn \(c\geq2g(\delta)\) ist. Ein Punkt \(\eta\) gehört daher dann und nur dann der Menge \(2\overline{\Gamma}'_*\) an, wenn für jeden Wert von \(\delta\)
\[\delta\eta\leq2g(\delta) \tag{13.}\]
ist. Setzen wir \(\eta-\sigma=\xi\), so wird mit Benutzung der Gleichungen (8.), (11.)
\[ \delta\eta=\delta\sigma+\delta\xi=\delta\xi+h(\delta)=\delta\xi+g(\delta)-g(-\delta), \]
und die Ungleichung (13.) geht über in
\[\delta\xi\leq g(\delta)+g(-\delta). \tag{14.}\]
Diese Ungleichung muß also für jeden Wert von \(\delta\) bestehen, wenn der Punkt \(\eta=\sigma+\xi\) der Menge \(2\overline{\Gamma}'_*\) angehören soll. Stellen wir die Bedingung dafür auf, daß der Punkt \(\sigma-\xi\) der Menge \(2\overline{\Gamma}'_*\) angehört, so haben wir in (14.) \(-\xi\) an die Stelle von \(\xi\) zu setzen. Da \(\delta\) jeden beliebigen Wert haben kann, so dürfen wir überdies \(-\delta\) an Stelle von \(\delta\) schreiben. Dann erhalten wir aber genau wieder die Bedingung (14.). Wenn also von zwei Punkten \(\sigma+\xi\), \(\sigma-\xi\), d. h. von zwei Punkten, deren Verbindungsstrecke den Punkt \(\sigma\) zum Mittelpunkt hat, der eine der Punktmenge \(2\overline{\Gamma}'_*\) angehört, so gehört auch der andere dieser Punktmenge an. Dies besagt aber nichts anderes, als daß \(\sigma\) Mittelpunkt von \(2\overline{\Gamma}'_*\) ist.

Ebenso ist natürlich \(\frac\sigma2\) Mittelpunkt von \(\overline{\Gamma}'_*\). Da zu den Partialsummen von \(\Gamma\) auch die Zahl 0 gehört, so ist \(\frac\sigma2-\frac\sigma2\) und darum auch \(\frac\sigma2+\frac\sigma2=\sigma\) in \(\overline{\Gamma}'_*\) enthalten. Als Mittelpunkt der konvexen Punktmenge \(2\overline{\Gamma}'_*\) gehört der Punkt \(\sigma\) natürlich auch dieser an. Einen zweiten Mittelpunkt kann \(2\overline{\Gamma}'_*\) nicht haben. Denn wäre \(\sigma'=\sigma+\tau\) ein solcher, \(k\) eine ganze Zahl, so würde, falls \(\sigma+k\tau\) Punkt von \(2\overline{\Gamma}'_*\) wäre (was für \(k=0\), \(k=1\) zuträfe), auch \(\sigma-k\tau=\sigma'-(k+1)\tau\) und darum auch \(\sigma'+(k+1)\tau=\sigma+(k+2)\tau\) Punkt von \(2\overline{\Gamma}'_*\) sein. Es würde also \(2\overline{\Gamma}'_*\) alle Punkte \(\sigma+k\tau\) mit ganzzahligem \(k\) (wegen der Konvexität auch alle Punkte \(\sigma+k\tau\) \NFolio{13}{163}mit reellem \(k\), also die Punkte der Verbindungsgeraden von \(\sigma\) und \(\sigma'\)) enthalten. Dies ist aber nicht möglich, weil die Punktmenge \(2\overline{\Gamma}'_*\) absolut beschränkt ist. Wir erhalten also folgendes Resultat:

\emph{Für die unbedingte Summierbarkeit eines Systems \(\Gamma\) von komplexen Zahlen ist notwendig und hinreichend, daß das System \(\Gamma_*\) der Partialsummen absolut beschränkt ist. Ist diese Bedingung erfüllt, so besteht der Summenbereich von \(\Gamma\) aus einer einzigen Zahl \(\sigma\). \(\sigma\) ist (einziger) Mittelpunkt der kleinsten das System \(2\Gamma_*\) enthaltenden konvexen und abgeschlossenen Punktmenge \(2\overline{\Gamma}'_*\).}\footnote{Im Falle \(n=2\), also bei den gemeinen komplexen Zahlen, ist der Umfang des Flächenstückes \(\overline{\Gamma}'_*\) gleich der doppelten Summe der absoluten Werte der Zahlen aus \(\Gamma\).}

§ 14. \emph{Summierbarkeit und Summenbereich.}

Die Frage nach der Summierbarkeit und dem Summenbereich einer abzählbaren Menge \(\Gamma\) von komplexen Zahlen findet ihre vollständige Beantwortung in dem folgenden Satze:

A) \emph{Damit das abzählbare System \(\Gamma\) summierbar ist, ist notwendig und hinreichend, daß \(\Gamma\) elementar und das System \(\Gamma_*\) der Partialsummen symmetrisch ausgedehnt ist. Ist diese Bedingung erfüllt, und ist \(r\) die Klasse von \(\Gamma_*\), so besitzt die Punktmenge \(2\overline{\Gamma}'_*\) (ebenso wie \(\overline{\Gamma}'_*\)) Mittelpunkte, die insgesamt eine \(r\)-dimensionale lineare Mannigfaltigkeit erfüllen. Diese Mannigfaltigkeit stellt den Summenbereich von \(\Gamma\) dar.}

Zunächst ist leicht zu sehen, daß die in Satz A) für die Summierbarkeit angegebenen Bedingungen notwendig sind. Denn wenn das System \(\Gamma\) summierbar und
\[\gamma_0+\gamma_1+\cdots+\gamma_p+\cdots \tag{15.}\]
eine aus den sämtlichen Elementen von \(\Gamma\) gebildete konvergente Reihe ist, so folgt in bekannter Weise, daß \(\lim_{p=\infty}\gamma_p=0\), also \(\Gamma\) ein elementares System (§ 12) ist. Ferner ergibt sich die Konvergenz der reellen Reihe
\[\gamma_0\xi+\gamma_1\xi+\cdots+\gamma_p\xi+\cdots \tag{16.}\]
für jedes \(\xi\). Diese Konvergenz könnte nicht stattfinden, wenn man bei der Zerlegung der Reihe (16.) in ihren positiven und negativen Bestandteil eine konvergente und eine divergente Reihe erhielte oder, was offenbar dasselbe besagt, wenn das System \(\xi\Gamma_*\) der Partialsummen nach der einen \NFolio{13}{164}Seite beschränkt, nach der andern unbeschränkt wäre. Wählt man für \(\xi\) eine Zahl vom absoluten Werte 1, so ist damit gezeigt, daß \(\Gamma_*\) nach den beiden Richtungen \(\xi,-\xi\) beschränkt oder nach beiden unbeschränkt ist. \(\Gamma_*\) ist also ein System von symmetrischer Ausdehnung.

Nehmen wir jetzt an, \(\Gamma\) erfülle die beiden als für die Summierbarkeit notwendig erwiesenen Bedingungen, und bezeichnen wir mit \(r\) die Klasse des symmetrisch ausgedehnten Systems \(\Gamma_*\), mit \(\mathrm M\) das System der Zahlen \(\xi\), für welche \(\xi\Gamma_*\) beschränkt ist. Dann ist \(\mathrm M\) ein Modul von der Dimension \(n-r\), der zu \(\mathrm M\) komplementäre Modul \(\mathrm N\) hat die Dimension \(r\).

Ist \(r=0\), so ist \(\Gamma_*\) absolut beschränkt. Für diesen Fall haben wir im vorigen Paragraphen gezeigt, daß \(\Gamma\) summierbar, der Summenbereich von \(\Gamma\) ein einziger Punkt (also eine 0-dimensionale Mannigfaltigkeit) und dieser zugleich einziger Mittelpunkt von \(2\overline{\Gamma}'_*\) ist. Damit ist aber die Richtigkeit des Satzes A) für den Fall \(r=0\) erwiesen.

Ist \(r=n\), so ist \(\Gamma_*\) total unbeschränkt; daher umfaßt \(\overline{\Gamma}'_*\), ebenso \(2\overline{\Gamma}'_*\) alle Punkte des Raumes (§ 11, Satz 2). Dann ist aber auch jeder Raumpunkt Mittelpunkt von \(2\overline{\Gamma}'_*\); die Mittelpunkte erfüllen eine \(n\)-dimensionale lineare Mannigfaltigkeit. Was noch zu beweisen übrig bleibt, ist die Behauptung:

B) Ist \(\Gamma\) elementar, \(\Gamma_*\) total unbeschränkt, so kann jede Zahl als Summe einer aus den sämtlichen Elementen von \(\Gamma\) gebildeten Reihe dargestellt werden.

Wir wollen jetzt \(0<r<n\) annehmen.

Die beiden komplementären Moduln \(\mathrm M,\mathrm N\) haben nur die Zahl 0 gemein, und jede Zahl \(\xi\) läßt sich, und zwar auf eine einzige Weise als Summe zweier Zahlen darstellen, von denen die eine zu \(\mathrm M\), die andere zu \(\mathrm N\) gehört (§ 5). Wir nennen diese beiden Summanden die \(\mu\)- und die \(\nu\)-Komponente von \(\xi\) und bezeichnen sie mit \(\xi_\mu\) und \(\xi_\nu\), so daß die Gleichung
\[ \xi=\xi_\mu+\xi_\nu \]
identisch besteht. Für beliebige Zahlen \(\xi,\eta\) gelten ferner die Identitäten
\[\xi_\mu\eta_\nu=0,\quad \xi\eta=\xi_\mu\eta_\mu+\xi_\nu\eta_\nu. \tag{17.}\]
Speziell hat man \(\xi^2=(\xi_\mu)^2+(\xi_\nu)^2\) und darum
\[|\xi|\geq|\xi_\mu|,\quad |\xi|\geq|\xi_\nu|. \tag{18.}\]

Nimmt man mit jeder Zahl aus \(\Gamma\) die Zerlegung in ihre beiden Komponenten vor, und bezeichnet man mit \(\Gamma_\mu=\mathrm A\) das System der \(\mu\)-, \NFolio{13}{165}mit \(\Gamma_\nu=\mathrm B\) das System der \(\nu\)-Komponenten, so stellen \(\mathrm A_*\) und \(\mathrm B_*\) die Systeme der \(\mu\)- bzw. \(\nu\)-Komponenten von \(\Gamma_*\) dar. Bedeutet \(\delta\) irgendeine komplexe Zahl, also \(\delta_\mu\) eine Zahl aus \(\mathrm M\), so ergibt sich aus (17.), daß \(\delta_\mu\Gamma\) mit \(\delta_\mu\mathrm A\) identisch ist, und in gleicher Weise ergeben sich die weiteren hier aufgeführten Identitäten:
\[\begin{aligned} \delta\mathrm A&=\delta_\mu\mathrm A=\delta_\mu\Gamma,&\quad \delta\mathrm B&=\delta_\nu\mathrm B=\delta_\nu\Gamma,\\ \delta\mathrm A_*&=\delta_\mu\mathrm A_*=\delta_\mu\Gamma_*,&\quad \delta\mathrm B_*&=\delta_\nu\mathrm B_*=\delta_\nu\Gamma_*. \end{aligned} \tag{19.}\]
Aus den allgemeinen Ungleichungen (18.), und weil das System \(\Gamma\) als elementar vorausgesetzt wurde, folgt, daß auch \(\mathrm A\) und \(\mathrm B\) elementare Systeme sind. Wir wissen ferner, daß das System \(\xi\Gamma_*\) beschränkt ist oder nicht, je nachdem \(\xi\) dem Modul \(\mathrm M\) angehört oder nicht. Aus den Identitäten (19.) ist daher zu ersehen, daß das System \(\delta\mathrm A_*\) bei beliebiger Wahl von \(\delta\) beschränkt ist, das System \(\delta\mathrm B_*=\delta_\nu\mathrm B_*\) aber nur dann, wenn \(\delta\) zu \(\mathrm M\) gehört, also \(\delta_\nu=0\) ist. \(\mathrm A_*\) ist deshalb absolut beschränkt, und es folgt, daß \(\mathrm A\) unbedingt summierbar ist und, zu einer Reihe angeordnet, stets dieselbe Summe \(\sigma\) liefert, wobei der Punkt \(\sigma=\sigma_\mu\) einziger Mittelpunkt von \(2\overline{\mathrm A}'_*\) ist (§ 13.). --- Bezeichnen wir mit \(g(\delta)\) die obere Grenze von \(\delta\mathrm A_*\), so zeigt (19.), daß
\[g(\delta)=g(\delta_\mu) \tag{20.}\]
und gleich der oberen Grenze von \(\delta_\mu\Gamma_*\) ist.

Die Punkte \(\xi\), welche einer Ungleichung von der Form
\[ \delta\xi\leq c\qquad(\delta\ne0) \]
genügen, erfüllen einen Halbraum. Soll dieser Halbraum die Punktmenge \(2\Gamma_*\) enthalten, so muß \(\delta\) dem Modul \(\mathrm M\) angehören und \(c\geq2g(\delta)\) sein. Da die kleinste \(2\Gamma_*\) enthaltende konvexe und abgeschlossene Punktmenge \(2\overline{\Gamma}'_*\) der Durchschnitt aller \(2\Gamma_*\) enthaltenden Halbräume ist, so folgt, daß der Punkt \(\xi\) der Punktmenge \(2\overline{\Gamma}'_*\) angehört, wenn die Bedingung
\[\delta_\mu\xi\leq2g(\delta) \tag{21.}\]
für jeden Wert von \(\delta\) erfüllt ist. Aus \(\delta_\mu\xi=\delta_\mu\xi_\mu\) ergibt sich weiter: \(\xi\) ist dann und nur dann Punkt von \(2\overline{\Gamma}'_*\), wenn \(\xi_\mu\) dieser Menge angehört. --- Soll ein Punkt \(\xi\) dem Durchschnitt von \(2\overline{\Gamma}'_*\) mit dem Modul \(\mathrm M\) angehören, so muß neben der Ungleichung (21.) noch die Gleichung \(\xi=\xi_\mu\) bestehen. Dann aber ist \(\delta_\mu\xi=\delta_\mu\xi+\delta_\nu\xi=\delta\xi\), und (21.) geht über in
\[\delta\xi\leq2g(\delta). \tag{22.}\]
Ist andererseits diese Ungleichung für jeden Wert \(\delta\) erfüllt, so folgt aus \NFolio{13}{166}ihr und (20.) (indem man \(\delta_\mu\) für \(\delta\) setzt) zunächst wieder die Ungleichung (21.). Weiter aber folgt aus (22.), wenn man \(\xi_\nu\) für \(\delta\) einsetzt und beachtet, daß das System \(\xi_\nu\mathrm A_*\) nur aus Nullen besteht und demgemäß \(g(\xi_\nu)=0\) ist,
\[ \xi_\nu^2=\xi_\nu\xi\leq2g(\xi_\nu)=0, \]
also \(\xi_\nu=0\), \(\xi=\xi_\mu\). Die Bedingung (22.) ist daher gleichwertig mit den beiden Bedingungen \(\delta_\mu\xi\leq2g(\delta)\), \(\xi=\xi_\mu\). Zu der Ungleichung (22.) wird man aber auch sofort geführt, wenn man die Bedingung dafür sucht, daß \(\xi\) der Punktmenge \(2\overline{\mathrm A}'_*\) angehören soll. Es stellt also \(2\overline{\mathrm A}'_*\) den Durchschnitt von \(2\overline{\Gamma}'_*\) und \(\mathrm M\) dar, und wir können jetzt sagen: \(\xi\) ist dann und nur dann Punkt von \(2\overline{\Gamma}'_*\), wenn \(\xi_\mu\) Punkt von \(2\overline{\mathrm A}'_*\) ist.

Ein Punkt \(\omega\) ist Mittelpunkt von \(2\overline{\Gamma}'_*\), wenn für beliebiges \(\xi\) die Punkte \(\omega+\xi\), \(\omega-\xi\) beide zu \(2\overline{\Gamma}'_*\) gehören oder nicht gehören. Diese Forderung ist nach den letzten Ergebnissen gleichwertig mit der Forderung, daß die Punkte \(\omega_\mu+\xi_\mu\), \(\omega_\mu-\xi_\mu\) beide zu \(2\overline{\mathrm A}'_*\) gehören oder nicht gehören müssen. Dies ist wiederum der Ausdruck dafür, daß \(\omega_\mu\) Mittelpunkt von \(2\overline{\mathrm A}'_*\) also gleich \(\sigma\) sein muß. Daraus folgt, daß die Mittelpunkte von \(2\overline{\Gamma}'_*\) die \(r\)-dimensionale Mannigfaltigkeit \(\sigma+\mathrm N\) konstituieren.

Wird das System \(\Gamma\) zu einer Reihe
\[\gamma_0+\gamma_1+\cdots+\gamma_p+\cdots \tag{23.}\]
angeordnet, und werden mit \(\alpha_p,\beta_p\) die Komponenten von \(\gamma_p\) bezeichnet, so ist die Reihe
\[ \alpha_0+\alpha_1+\cdots+\alpha_p+\cdots \]
konvergent, ihre Summe gleich \(\sigma\). Die Reihe (23.) konvergiert also, wenn die Reihe
\[\beta_0+\beta_1+\cdots+\beta_p+\cdots \tag{24.}\]
konvergent ist. Die Glieder dieser Reihe konstituieren das dem Modul \(\mathrm N\) angehörige System \(\mathrm B\). Falls also die Reihe (24.) konvergiert, ist ihre Summe eine Zahl aus \(\mathrm N\), die Summe der Reihe (23.) gehört also der linearen Mannigfaltigkeit \(\sigma+\mathrm N\) an. Nun läßt sich aber der Modul \(\mathrm N\) als ein System komplexer Zahlen mit \(r\) Einheiten \(\varepsilon'_1,\ldots \varepsilon'_r\) ansehen. Man braucht nämlich für \(\varepsilon'_1,\ldots \varepsilon'_r\) nur irgendein System orthogonaler Richtungen aus \(\mathrm N\) auszuwählen; dann läßt sich jede Zahl aus \(\mathrm N\) auf eine Weise in der Form \(c_1\varepsilon'_1+\cdots+c_r\varepsilon'_r\) darstellen, und es gelten für das Operieren mit diesen Zahlen alle die Regeln, welche wir in § 1 und § 3 (Definition \NFolio{13}{167}des Produktes \(\alpha\beta\) und des absoluten Wertes) für das Operieren mit den Zahlen von der Form \(c_1\varepsilon_1+\cdots+c_n\varepsilon_n\) festgesetzt hatten. Für jede von 0 verschiedene Zahl \(\delta_\nu\) aus \(\mathrm N\) ist, wie gezeigt wurde, das System \(\delta_\nu\mathrm B_*\) unbeschränkt.

Wir können also sagen, daß das System \(\mathrm B_*\), innerhalb \(\mathrm N\) betrachtet, total unbeschränkt ist. Da ferner das System \(\mathrm B\) elementar ist, so folgt --- sofern die Behauptung B) richtig ist ---, daß sich \(\mathrm B\) zu einer konvergenten Reihe anordnen läßt, deren Summe einen innerhalb \(\mathrm N\) willkürlich vorgeschriebenen Wert hat. Damit wäre aber gezeigt, daß der Summenbereich von \(\Gamma\) die ganze Mannigfaltigkeit \(\sigma+\mathrm N\) umfaßt. Wir sehen also, daß wir, um den Beweis des Satzes A) vollständig zu erledigen, nur noch den Beweis für die Behauptung B) zu erbringen haben. Dieser Beweis ist freilich der einzige schwierigere Punkt in diesen Untersuchungen. Wir müssen demselben eine Reihe von Hilfssätzen vorausschicken.

§ 15. \emph{Hilfssätze zum Beweise der Behauptung B).}

1. \emph{Läßt sich die Zahl \(\gamma\) aus den Zahlen \(\alpha_1,\ldots \alpha_p\) mit Koeffizienten komponieren, die zwischen 0 und 1 liegen, besteht also eine Gleichung von der Form}
\[\gamma=a_1\alpha_1+\cdots+a_p\alpha_p\quad(0\leq a_1\leq1,\ldots 0\leq a_p\leq1), \tag{25.}\]
\emph{so gibt es unter den Gleichungen dieser Art auch solche, in denen nicht mehr als \(n\) Koeffizienten einen von 0 und 1 verschiedenen Wert haben.}

\emph{Beweis:} Wenn in der vorgelegten Gleichung (25.) mehr als \(n\) Zahlen \(\alpha\) einen von 0 und 1 verschiedenen Koeffizienten haben, so kann man aus diesen Zahlen \(\alpha\) \(n+1\) oder weniger als \(n+1\) solche auswählen, zwischen denen eine lineare Relation mit nicht verschwindenden Koeffizienten besteht. Ohne Beschränkung der Allgemeinheit dürfen wir annehmen, daß die ersten \(r\) \((r\leq n+1)\) Zahlen \(\alpha\) diese Eigenschaft haben, daß also
\[ 0<a_1<1,\ldots 0<a_r<1\quad(1\leq r\leq n+1) \]
ist und eine Gleichung
\[b_1\alpha_1+\cdots+b_r\alpha_r=0\quad(b_1\ne0,\ldots b_r\ne0) \tag{26.}\]
besteht. Aus (25.), (26.) folgt für beliebiges \(x\)
\[\gamma=(a_1-b_1x)\alpha_1+\cdots+(a_r-b_rx)\alpha_r+a_{r+1}\alpha_{r+1}+\cdots+a_p\alpha_p. \tag{27.}\]
Der Koeffizient \(a_i-b_ix\) \((i=1,\ldots r)\) liegt zwischen 0 und 1, wenn \(x\) zwischen \(\frac{a_i}{b_i}\) und \(\frac{a_i-1}{b_i}\) liegt. Diese beiden Zahlen sind \(\ne0\) und haben verschiedenes \NFolio{13}{168}Vorzeichen. Bezeichnen wir die positive mit \(c_i\), die negative mit \(-d_i\), mit \(c\) bzw. \(d\) die kleinste der Zahlen \(c_i\) bzw. \(d_i\) \((i=1,\ldots r)\), und setzen wir \(x=c\) oder \(x=-d\), so liegen in (27.) die Koeffizienten von \(\alpha_1,\ldots \alpha_p\) sämtlich zwischen 0 und 1, von den Koeffizienten der Zahlen \(\alpha_1,\ldots \alpha_r\) ist aber wenigstens einer gleich 0 oder gleich 1. Die Anzahl der von 0 und 1 verschiedenen Koeffizienten ist also in (27.) sicher kleiner als in (25.). Ist sie noch immer größer als \(n\), so können wir den Schluß wiederholen und gelangen so zum Beweise unseres Satzes.

2. \emph{Besteht zwischen den Zahlen \(\alpha_1,\ldots \alpha_p\) eine Gleichung}
\[a_1\alpha_1+\cdots+a_p\alpha_p=0, \tag{28.}\]
\emph{in welcher die \(p\) Koeffizienten den beiden Bedingungen genügen:}
\Li{1)}{\emph{sie liegen alle zwischen 0 und 1 (die Grenzen eingeschlossen),}}
\Li{2)}{\emph{nicht mehr als \(2n\) von ihnen sind von 1 verschieden}\footnote{Ist \(p\leq2n\), so existiert eine solche Gleichung immer, da wir den Fall, daß in (28.) alle Koeffizienten verschwinden, nicht ausschließen wollen.},}
\noindent \emph{so ist es möglich, aus den Zahlen \(\alpha_1,\ldots \alpha_p\) eine solche auszuscheiden, daß zwischen den zurückbleibenden wieder eine Gleichung besteht, deren \(p-1\) Koeffizienten den Bedingungen} 1) \emph{und} 2) \emph{genügen.}

\emph{Beweis.} Wir bezeichnen mit \(k\) die Anzahl derjenigen Koeffizienten in (28.), die von 0 und 1 verschieden sind. Der Bedingung 2) gemäß ist \(k\leq2n\). Falls \(k>n\) ist, nehmen wir wieder unbeschadet der Allgemeinheit an, daß die ersten \(k\) Koeffizienten von 0 und 1 verschieden sind. Setzen wir
\[\gamma=a_1\alpha_1+\cdots+a_k\alpha_k, \tag{29.}\]
so folgt aus Satz 1., daß auch eine Gleichung
\[\gamma=a'_1\alpha_1+\cdots+a'_k\alpha_k \tag{30.}\]
besteht, in welcher alle Koeffizienten \(a'\) zwischen 0 und 1 liegen und höchstens \(n\) unter ihnen von 0 und 1 verschieden sind. Aus (28.), (29.), (30.) folgt die Gleichung
\[ a'_1\alpha_1+\cdots+a'_k\alpha_k+a_{k+1}\alpha_{k+1}+\cdots+a_p\alpha_p=0, \]
deren \(p\) Koeffizienten wieder die Bedingungen 1) und 2) erfüllen, überdies aber noch die folgende:
\Li{3)}{\emph{nicht mehr als \(n\) von ihnen sind von 0 und 1 verschieden.}}

Wir können daher bei der Fortsetzung unseres Beweises annehmen, daß die \(p\) Koeffizienten in (28.) den Bedingungen 1), 2), 3) genügen. \NFolio{13}{169}Wenn nun ein Koeffizient \(a_i\) verschwindet, so stellt die Gleichung (28.) selbst, wenn wir das Glied mit \(\alpha_i\) streichen, die Gleichung zwischen den übrigen Zahlen \(\alpha\) dar, deren Existenz unser Satz 2. behauptet. --- Wir brauchen uns also nur noch mit dem Fall zu beschäftigen, daß in (28.) alle Koeffizienten positiv sind. Aus 3) folgt jetzt, daß höchstens \(n\) Koeffizienten von 1 verschieden sind. Dividieren wir Gleichung (28.) durch \(a_1+\cdots+a_p\), so sehen wir, daß sich die Zahl 0 aus den Zahlen \(\alpha_1,\ldots \alpha_p\) mittels positiver Koeffizienten von der Summe 1 komponieren läßt. Dann aber folgt (§ 10, Satz 2.), daß man unter den Zahlen \(\alpha\) \(n+1\) oder weniger als \(n+1\) solche finden kann, aus denen sich die 0 mittels positiver Koeffizienten komponieren läßt. Wir denken uns diese Zahlen \(\alpha\) wieder an den Anfang gestellt, haben dann also eine Gleichung von der Form
\[ b_1\alpha_1+\cdots+b_r\alpha_r=0\quad(b_1>0,\ldots b_r>0;\ 1\leq r\leq n+1). \]
Aus dieser und (28.) folgt
\[(a_1-b_1x)\alpha_1+\cdots+(a_r-b_rx)\alpha_r+a_{r+1}\alpha_{r+1}+\cdots+a_p\alpha_p=0 \tag{31.}\]
bei beliebigem \(x\). Von den Koeffizienten in (28.) sind höchstens \(n\), von den Koeffizienten in (31.) also höchstens \(2n+1\) von 1 verschieden. Nehmen wir für \(x\) die kleinste der Zahlen \(\frac{a_1}{b_1},\ldots \frac{a_r}{b_r}\), so liegen in (31.) alle Koeffizienten zwischen 0 und 1, und wenigstens einer von ihnen, etwa der von \(\alpha_i\), ist 0. Lassen wir jetzt in (31.) das Glied mit \(\alpha_i\) fort, so haben wir eine Gleichung zwischen den übrigen Zahlen \(\alpha\), welche den Bedingungen 1) und 2) genügt. --- Damit ist Satz 2. bewiesen.

3. \emph{Bezeichnet \(\mathrm A\) ein System von \(p\) Zahlen \(\alpha_1,\ldots \alpha_p\), so besteht \(\overline{\mathrm A}_*\) aus allen Zahlen, die sich aus \(\alpha_1,\ldots \alpha_p\) mittels Koeffizienten komponieren lassen, die zwischen 0 und 1 liegen.}\footnote{Die geometrische Deutung des Satzes ist die, daß man \(\overline{\mathrm A}_*\) als Projektion eines \(p\)-dimensionalen Parallelepipeds auffassen kann, wobei die Elemente von \(\mathrm A_*\) die Projektionen der Ecken werden.}

\emph{Beweis:} Wir bezeichnen mit \(\Gamma\) das System aller Zahlen von der Form
\[ \gamma=c_1\alpha_1+\cdots+c_p\alpha_p\qquad(0\leq c_1\leq1,\ldots 0\leq c_p\leq1); \]
unsere Aufgabe ist dann der Nachweis der Identität \(\Gamma=\overline{\mathrm A}_*\). --- Zunächst erkennt man, daß \(\overline{\mathrm A}_*\) in \(\Gamma\) enthalten ist, weil, wie man sofort sieht, jede Partialsumme aus \(\mathrm A\) zu \(\Gamma\) gehört und \(\Gamma\) konvex ist. Denn wenn \NFolio{13}{170}\[ \begin{aligned} \gamma&=c_1\alpha_1+\cdots+c_p\alpha_p\quad(0\leq c_1\leq1,\ldots 0\leq c_p\leq1),\\ \gamma'&=c'_1\alpha_1+\cdots+c'_p\alpha_p\quad(0\leq c'_1\leq1,\ldots 0\leq c'_p\leq1) \end{aligned} \]
Punkte aus \(\Gamma\) sind und \(\delta\) zwischen \(\gamma\) und \(\gamma'\) liegt, so hat man
\[ \delta=a\gamma+(1-a)\gamma'\quad(0\leq a\leq1), \]
also
\[ \delta=(ac_1+(1-a)c'_1)\alpha_1+\cdots+(ac_p+(1-a)c'_p)\alpha_p, \]
wobei
\[ 0\leq(ac_i+(1-a)c'_i)\leq a+(1-a)=1\qquad(i=1,\ldots p) \]
ist. \(\delta\) ist also Punkt von \(\Gamma\). --- Es bleibt noch zu zeigen, daß \(\overline{\mathrm A}_*\) alle Punkte aus \(\Gamma\) enthält. Diesen Nachweis führen wir durch Induktion. Im Falle \(p=1\) besteht \(\mathrm A_*\) aus den beiden Punkten 0 und \(\alpha_1\), \(\overline{\mathrm A}_*\) also aus den zwischen 0 und \(\alpha_1\) gelegenen Punkten, d. h. aus allen Punkten \(c_1\alpha_1\) \((0\leq c_1\leq1)\), wie es unser Satz behauptet. Ist \(p>1\), so bezeichnen wir mit \(\mathrm B\) das aus den Punkten \(\alpha_1,\ldots \alpha_{p-1}\) bestehende System. Dann ist als erwiesen anzusehen, daß \(\overline{\mathrm B}_*\) alle Punkte \(\gamma'\) von der Form
\[ \gamma'=c_1\alpha_1+\cdots+c_{p-1}\alpha_{p-1}\quad(0\leq c_1\leq1,\ldots 0\leq c_{p-1}\leq1) \]
umfaßt. Das System \(\mathrm A_*\) besteht aus den Punkten der beiden Systeme \(\mathrm B_*\) und \(\mathrm B_*+\alpha_p\); in \(\overline{\mathrm A}_*\) sind daher alle Punkte von \(\overline{\mathrm B}_*\), ebenso alle Punkte der kleinsten konvexen \(\mathrm B_*+\alpha_p\) enthaltenden Punktmenge, d. i. \(\overline{\mathrm B}_*+\alpha_p\), enthalten. Ist nun
\[ \gamma=c_1\alpha_1+\cdots+c_p\alpha_p\quad(0\leq c_1\leq1,\ldots 0\leq c_p\leq1) \]
irgendein Punkt von \(\Gamma\), so gehört
\[ \gamma'=c_1\alpha_1+\cdots+c_{p-1}\alpha_{p-1} \]
dem System \(\overline{\mathrm B}_*\), \(\gamma'+\alpha_p\) dem System \(\overline{\mathrm B}_*+\alpha_p\) an. Beide Punkte sind demnach in \(\overline{\mathrm A}_*\) enthalten, und da \(\overline{\mathrm A}_*\) konvex ist, so ist auch der zwischen \(\gamma'\) und \(\gamma'+\alpha_p\) gelegene Punkt \((1-c_p)\gamma'+c_p(\gamma'+\alpha_p)=\gamma'+c_p\alpha_p=\gamma\) Punkt von \(\overline{\mathrm A}_*\). Damit ist Satz 3 bewiesen.

I. \emph{Ist \(\mathrm A\) ein endliches oder unendliches System komplexer Zahlen, deren absolute Werte die positive Zahl \(m\) nicht überschreiten, so gibt es zu jeder Zahl \(\gamma\) aus \(\overline{\mathrm A}_*\) wenigstens eine Zahl \(\sigma\) aus \(\mathrm A_*\), für welche}
\[ |\gamma-\sigma|\leq nm \]
\emph{wird.}\footnote{Man kann noch weitergehen und die angegebene Zahl \(nm\) durch \(\frac12\sqrt n\cdot m\) ersetzen. Dies ist die kleinste Zahl, für welche der obige Satz noch allgemein richtig ist.}

\NFolio{13}{171}\emph{Beweis:} Es sei \(\gamma\) eine Zahl aus \(\overline{\mathrm A}_*\). Dann kann man (§ 10, Satz 4.) ein System \(\Gamma\) von \(n+1\) oder weniger als \(n+1\) Zahlen aus \(\mathrm A_*\) finden derart, daß \(\gamma\) der Punktmenge \(\overline{\Gamma}\) angehört. Jedes Element aus \(\Gamma\) ist eine Summe von endlichvielen Elementen aus \(\mathrm A\). Daher gibt es ein endliches Teilsystem \(\mathrm B\) von \(\mathrm A\) derart, daß \(\mathrm B_*\) alle Elemente aus \(\Gamma\) enthält. \(\gamma\) gehört dann der Punktmenge \(\overline{\mathrm B}_*\) an. Es bestehe \(\mathrm B\) aus den Zahlen \(\alpha_1,\ldots \alpha_p\). Dann ist nach Satz 3. \(\gamma\) in der Form
\[\gamma=c_1\alpha_1+\cdots+c_p\alpha_p\qquad(0\leq c_1\leq1,\ldots 0\leq c_p\leq1) \tag{32.}\]
darstellbar, und nach Satz 1. dürfen wir voraussetzen, daß unter den Koeffizienten \(c\) in (32.) nicht mehr als \(n\) von 0 und 1 verschieden sind. Setzen wir jetzt
\[ \gamma=\sigma+\tau, \]
wo \(\sigma\) diejenigen Glieder aus (32.), deren Koeffizient 0 oder 1 ist, \(\tau\) die übrigen umfaßt, so stellt \(\sigma\) eine Partialsumme des Systems \(\mathrm A\) dar, \(\tau\) besteht aus höchstens \(n\) Gliedern \(c_i\alpha_i\); und da \(|\alpha_i|\leq m\), \(0<c_i<1\) ist, folgt \(|\tau|\leq nm\), also
\[ |\gamma-\sigma|\leq nm, \]
w. z. b. w.

4. \emph{Hat man eine endliche Anzahl komplexer Zahlen, deren absolute Werte \(\leq m\) sind und deren Summe 0 ist, so lassen dieselben eine solche Anordnung}
\[ \alpha_1,\ldots \alpha_p \]
\emph{zu, daß die absoluten Werte der Zahlen}
\[\alpha_1+\alpha_2+\cdots+\alpha_k=\sigma_k\qquad(k=1,\ldots p) \tag{33.}\]
\emph{sämtlich \(\leq2nm\) sind.}

\emph{Beweis:} Nach Voraussetzung besteht zwischen den gegebenen Zahlen, deren Anzahl \(p\) sein möge, eine lineare Relation, in welcher alle Koeffizienten gleich 1 sind, also den Bedingungen 1) und 2) des Satzes 2. entsprechen. Nach diesem Satze können wir daher aus den gegebenen Zahlen nacheinander erst eine Zahl --- sie heiße \(\alpha_p\) ---, dann eine zweite Zahl --- sie heiße \(\alpha_{p-1}\) --- usf. fortlassen in der Weise, daß jedesmal zwischen den noch übrigen Zahlen \(\alpha_1,\ldots \alpha_k\) wieder eine Relation besteht, deren Koeffizienten den Bedingungen 1) und 2) genügen. Ziehen wir diese zwischen \(\alpha_1,\ldots \alpha_k\) bestehende Relation von der Gleichung (33.) ab, so erhalten wir rechts \(\sigma_k\), während auf der linken Seite höchstens \(2n\) Glieder (mit nicht verschwindenden Koeffizienten) übrig bleiben. Jedes dieser \NFolio{13}{172}Glieder hat die Form \(c_i\alpha_i\), wo \(0<c_i\leq1\), \(|\alpha_i|\leq m\) ist. Hieraus folgt \(|\sigma_k|\leq2nm\), wie behauptet wurde.

Hat man ein System \(\mathrm A\) von \(p\) Zahlen, deren absolute Werte \(\leq m\) sind, und hat ihre Summe \(\sigma\) einen absoluten Wert \(\leq qm\), wo \(q\) eine natürliche Zahl bedeutet, so erhält man, indem man noch \(q\)-mal die Zahl \(-\frac\sigma q\) hinzunimmt, ein System \(\mathrm B\), dessen Zahlen absolut wieder \(\leq m\) sind und die Summe 0 haben. Die Zahlen von \(\mathrm B\) kann man nach Satz 4. zu einer solchen Folge
\[\beta_1,\ldots \beta_{p+q} \tag{34.}\]
anordnen, daß die absoluten Werte der Summen
\[\beta_1+\cdots+\beta_r\qquad(r=1,\ldots p+q) \tag{35.}\]
\(\leq2nm\) sind. Läßt man aus der Folge (34.) wieder die \(q\) Zahlen \(-\frac\sigma q\) fort, so bleibt das System \(\mathrm A\) in einer solchen Anordnung
\[ \alpha_1,\ldots \alpha_p \]
zurück, daß jede Summe
\[\alpha_1+\cdots+\alpha_k\qquad(k=1,\ldots p) \tag{36.}\]
aus einer Summe (35.) durch Fortlassung von höchstens \(q\) Zahlen \(-\frac\sigma q\) erhalten werden kann. Daraus folgt, daß die absoluten Werte der Summen (36.) die Zahl \(2nm+q\left|\frac\sigma q\right|\), also auch die Zahl \((2n+q)m\) nicht überschreiten können, und wir erhalten den Satz:

II. \emph{Hat man eine endliche Anzahl komplexer Zahlen, deren absolute Werte \(\leq m\) sind, und hat ihre Summe \(\sigma\) einen absoluten Wert \(\leq qm\), wo \(q\) eine ganze nicht negative Zahl bedeutet}\footnote{Man sieht leicht, daß die Beschränkung auf einen ganzzahligen Wert nicht nötig ist.}, \emph{so lassen die gegebenen Zahlen eine solche Anordnung}
\[ \alpha_1,\ldots \alpha_p \]
\emph{zu, daß die absoluten Werte der Summen}
\[ \sigma_k=\alpha_1+\cdots+\alpha_k\qquad(k=1,\ldots p) \]
\emph{sämtlich \(\leq(2n+q)m\) sind.}

§ 16. \emph{Beweis der Behauptung B).}

Auf Grund der Sätze I, II des vorigen Paragraphen ist der Beweis für die Behauptung B) leicht zu erbringen. Es sei also jetzt \(\Gamma\) ein elementares\NFolio{13}{173} abzählbares System komplexer Zahlen, \(\Gamma_*\) total unbeschränkt. Dann ist zu zeigen, daß sich \(\Gamma\) zu einer konvergenten Reihe von beliebig vorgeschriebener Summe anordnen läßt.

Zunächst ist klar, daß, wenn man aus \(\Gamma\) endlichviele Elemente fortläßt, die Partialsummen des zurückbleibenden Systems \(\mathrm B\) noch immer total unbeschränkt sind. Daraus folgt, daß \(\overline{\mathrm B}_*\) alle Punkte des Raumes umfaßt, und hieraus, wenn \(\sigma\) einen beliebigen Punkt, \(g\) die obere Grenze der absoluten Werte der Zahlen aus \(\mathrm B\) bedeutet, daß es eine Partialsumme \(\pi\) des Systems \(\mathrm B\) gibt, welche der Bedingung \(|\sigma-\pi|\leq ng\) genügt (§ 15, I). Von dieser Partialsumme \(\pi\) können wir überdies verlangen, daß sie ein gegebenes Element \(\beta\) aus \(\mathrm B\) (als Summanden) enthält. Denn wir können ja aus den übrigen Elementen von \(\mathrm B\) eine Partialsumme \(\pi'\) herausgreifen, welche der Bedingung \(|(\sigma-\beta)-\pi'|\leq ng\) genügt. Dann besitzt die Partialsumme \(\pi=\beta+\pi'\) die verlangten Eigenschaften.

Wir denken uns nun eine beliebige Anordnung
\[\gamma_0,\gamma_1,\ldots \gamma_p,\ldots \tag{37.}\]
des Systems \(\Gamma\) zugrunde gelegt und wollen aus dieser eine bestimmte neue Anordnung herleiten, bei welcher die Summe nach einem vorgeschriebenen Wert \(\sigma\) konvergiert. Zu diesem Zweck nehmen wir mit den Partialsummen eine Numerierung vor. (Das leere System lassen wir beiseite.) Als Nummer einer Partialsumme \(\pi\) bezeichnen wir die natürliche Zahl, welche wir erhalten, wenn wir jeden Summanden \(\gamma_k\) durch \(2^k\) ersetzen. Da jede natürliche Zahl sich auf eine Weise im dyadischen System schreiben, d. h. als Summe verschiedener Potenzen von 2 mit ganzen, nicht negativen Exponenten darstellen läßt, so ist jede natürliche Zahl Nummer einer bestimmten Partialsumme. Auf diese Anordnung der Partialsummen nehmen wir im folgenden Bezug.

Bezeichnen wir mit \(g_k\) (\(k=0,1,\ldots\) in inf.) die obere Grenze der Zahlenmenge
\[ |\gamma_k|,|\gamma_{k+1}|,\ldots |\gamma_{k+p}|,\ldots, \]
so ist
\[g_k>0,\ g_k\geq g_{k+1},\qquad(k=0,1,\ldots) \tag{38.}\]
\[\lim_{k=\infty}g_k=0, \tag{39.}\]
und es gibt unter den Partialsummen \(\pi\), die \(\gamma_0\) enthalten, solche, welche der Bedingung \(|\pi-\sigma|\leq ng_0\) genügen. Die erste Partialsumme, welche \NFolio{13}{174}diese Eigenschaft besitzt, sei mit \(\pi_0\) bezeichnet, mit \(\Gamma_1\) das System, welches zurückbleibt, wenn aus \(\Gamma\) die in \(\pi_0\) eintretenden Elemente fortgelassen werden. Die obere Grenze der absoluten Werte der Elemente von \(\Gamma_1\) ist dann \(\leq g_1\). Wir können daher aus \(\Gamma_1\) eine Partialsumme \(\pi\) herausgreifen, welche das erste Element von \(\Gamma_1\) enthält und der Bedingung \(|\pi_0+\pi-\sigma|\leq ng_1\) genügt. Es sei \(\pi_1\) die erste solche Partialsumme, \(\Gamma_2\) das System, welches zurückbleibt, wenn wir aus \(\Gamma_1\) die Elemente von \(\pi_1\) entfernen, \(\pi_2\) die erste Partialsumme aus \(\Gamma_2\), welche das erste Element von \(\Gamma_2\) enthält und der Bedingung \(|\pi_0+\pi_1+\pi_2-\sigma|\leq ng_2\) genügt usf. Wir erhalten so eine Folge von Partialsummen
\[ \pi_0,\pi_1,\pi_2,\ldots \]
von der Beschaffenheit, daß jedes Element aus \(\Gamma\) in einer und nur einer dieser Partialsummen auftritt und daß
\[|\pi_0+\pi_1+\cdots+\pi_k-\sigma|\leq ng_k\qquad(k=0,1,\ldots) \tag{40.}\]
ist. Aus \(\pi_k=(\pi_0+\pi_1+\cdots+\pi_k-\sigma)-(\pi_0+\pi_1+\cdots+\pi_{k-1}-\sigma)\) und (40.) folgt
\[\pi_k\Sic{13-6}\leq n(g_k+g_{k-1})\leq2ng_{k-1}.\qquad(k=1,2,\ldots) \tag{41.}\]

Es sei \(p_k\) die Anzahl der Summanden, aus denen sich \(\pi_k\) zusammensetzt. Ist dann \(k\geq1\), so folgt aus (41.) und § 15, II, da die in \(\pi_k\) enthaltenen Elemente \(\gamma\) absolut \(\leq g_k\leq g_{k-1}\) sind, daß man diesen Elementen eine solche Anordnung
\[\gamma_{k1},\gamma_{k2},\ldots \gamma_{kp_k} \tag{42.}\]
geben kann, daß die Ungleichungen
\[|\gamma_{k1}+\gamma_{k2}+\cdots+\gamma_{kl}|\leq4ng_{k-1}\qquad(l=1,\ldots p_k) \tag{43.}\]
bestehen. Natürlich kann es mehrere Anordnungen dieser Art geben. Um eine bestimmte zu fixieren, denken wir uns die \(p_k!\) Permutationen der Elemente aus \(\pi_k\) lexikographisch angeordnet, wobei die Anordnung (37.) die Rolle des Alphabets spielen soll, und nehmen an, daß die unter (42.) angegebene Permutation die erste ist, welche den Bedingungen (43.) genügt. Die Elemente von \(\pi_0\) nehmen wir in der Anordnung an, die sie in (37.) haben. So erhalten wir eine bestimmte Anordnung der Elemente von \(\Gamma\) zu einer unendlichen Reihe
\[\gamma_{01}+\cdots+\gamma_{0p_0}+\gamma_{11}+\cdots+\gamma_{1p_1}+\cdots+\gamma_{k1}+\cdots+\gamma_{kp_k}+\cdots. \tag{44.}\]
Bezeichnet \(\sigma_{kl}\) die Summe des mit dem Gliede \(\gamma_{kl}\) schließenden Abschnitts dieser Reihe, so folgt aus (40.), (43.), falls \(k\geq1\) ist, \NFolio{13}{175}\[ |\sigma_{kl}-\sigma|\leq5ng_{k-1}, \]
und hieraus und aus (39.) ergibt sich, daß die Reihe (44.) konvergiert und die Summe \(\sigma\) hat.

Hiermit ist nun auch der Satz A) vollständig bewiesen, und wir sehen, daß der Summenbereich eines Systems komplexer Zahlen immer eine lineare Mannigfaltigkeit sein muß. --- Um zu zeigen, daß jede lineare Mannigfaltigkeit als Summenbereich auftreten kann, braucht man die vorangehenden Entwicklungen nicht; vielmehr ergibt sich dies leicht aus dem Riemannschen Satze, nach welchem ein reelles abzählbares und elementares System, dessen Partialsummen nach oben und unten unbeschränkt sind, das ganze reelle Gebiet zum Summenbereich hat. Es bezeichne nämlich \(C\) ein solches System, \(A\) irgendein unbedingt summierbares System von der Summe 1. Ist dann eine beliebige Mannigfaltigkeit \(\Lambda\) gegeben, so kann man \(\Lambda=\sigma+\mathrm N\) setzen, wo \(\mathrm N\) der zu \(\Lambda\) parallele Modul ist und \(\sigma\) dem zu \(\mathrm N\) komplementären Modul angehört. Ist \(r\) die Dimension von \(\mathrm N\), und stellen die \(r\) orthogonalen Richtungen \(\varepsilon'_1,\ldots \varepsilon'_r\) eine Basis von \(\mathrm N\) dar, so zeigt eine einfache Überlegung, daß die \(r+1\) komplexen Zahlsysteme \(A\sigma,C\varepsilon'_1,\ldots C\varepsilon'_r\) insgesamt ein abzählbares System \(\Gamma\) konstituieren, welches summierbar ist und die Mannigfaltigkeit \(\sigma+\mathrm N=\Lambda\) zum Summenbereich hat.

\begin{center} (Fortsetzung folgt.) \end{center}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{14}{1914}{\texorpdfstring{Bedingt konvergente Reihen und konvexe Systeme II}{Bedingt konvergente Reihen und konvexe Systeme II}}
\PaperTitle{Bedingt konvergente Reihen und konvexe Systeme.}\SourceLine{Journal für die reine und angewandte Mathematik 144 (1914), 1--40} \begin{center} \NFolio{14}{1}Von Herrn E. Steinitz in Breslau.\\ (Fortsetzung.)\footnote{S. Bd. 143, S. 128--175.} \end{center}

\section*{V. Konvexe Strahlsysteme.}

§ 17. \emph{\Example{73}Strahlsysteme.}

Unter einem Strahlsystem verstehen wir zunächst ein System von Strahlen (Halbgeraden § 5) mit demselben Ursprung \(\omega\), der auch \emph{Ursprung des Strahlsystems} heißen soll, sodann aber auch die Menge der auf den Strahlen eines solchen Systems gelegenen Punkte. In diesem Sinne sprechen wir von „konvexen“, „abgeschlossenen“ Strahlsystemen u. dergl. Auch ein einzelner Punkt \(\omega\) soll als Strahlsystem mit dem Ursprung \(\omega\) gelten.

Schreiben wir das System in der Form \(\omega+\mathrm A\), so bezeichnet \(\mathrm A\) ein Strahlsystem vom Ursprung 0; aus ihm geht \(\omega+\mathrm A\) durch Parallelverschiebung hervor. Bei der Behandlung solcher Eigenschaften von Strahlsystemen, die, wie Konvexität und Abgeschlossenheit, durch Parallelverschiebung nicht verloren gehen, kann man daher ohne Beschränkung der Allgemeinheit ein Strahlsystem vom Ursprung 0 der Betrachtung zugrunde legen. --- Ein solches System \(\mathrm A\) ist dadurch charakterisiert, daß es den Nullpunkt enthält und für jedes positive \(c\) der Bedingung \(c\mathrm A=\mathrm A\) genügt. Ein Strahl aus \(\mathrm A\) ist durch Angabe eines von 0 verschiedenen Punktes \(\alpha\) --- insbesondere durch seine Richtung --- bestimmt, er wird deswegen manchmal kurz „Strahl \(\alpha\)“ genannt werden.

Die Identität \NFolio{14}{2}\[((\beta\gamma)\alpha+(\gamma\alpha)\beta-(\alpha\beta)\gamma)^2 =(\beta\gamma)^2\alpha^2+(\gamma\alpha)^2\beta^2+(\alpha\beta)^2\gamma^2-2(\beta\gamma)(\gamma\alpha)(\alpha\beta), \tag{1.}\]
welche sich durch direkte Ausrechnung ergibt, zeigt, daß die durch die Gleichung
\[h(\alpha,\beta,\gamma)=((\beta\gamma)\alpha+(\gamma\alpha)\beta-(\alpha\beta)\gamma)^2 \tag{2.}\]
definierte Funktion \(h(\alpha,\beta,\gamma)\) in bezug auf \(\alpha,\beta,\gamma\) symmetrisch ist. Ist \(\gamma\) aus \(\alpha\) und \(\beta\) komponierbar
\[ \gamma=p\alpha+q\beta, \]
so folgt
\[ \begin{aligned} (\beta\gamma)\alpha+(\gamma\alpha)\beta-(\alpha\beta)\gamma &=(p\alpha\beta+q\beta^2)\alpha+(p\alpha^2+q\alpha\beta)\beta-(\alpha\beta)(p\alpha+q\beta)\\ &=q\beta^2\alpha+p\alpha^2\beta, \end{aligned} \]
\[ \begin{aligned} h(\alpha,\beta,\gamma)&=(q\beta^2\alpha+p\alpha^2\beta)^2\\ &=q^2\alpha^2\beta^2\beta^2+2pq\alpha^2\beta^2(\alpha\beta)+p^2\alpha^2\alpha^2\beta^2\\ &=\alpha^2\beta^2(p\alpha+q\beta)^2, \end{aligned} \]
also
\[ h(\alpha,\beta,\gamma)=\alpha^2\beta^2\gamma^2, \]
und die Symmetrie dieser Gleichung läßt erkennen, daß sie immer bestehen muß, wenn eine der Zahlen \(\alpha,\beta,\gamma\) aus den beiden andern komponierbar ist, d. h. wenn \(\alpha,\beta,\gamma\) linear abhängig sind. --- Setzen wir jetzt \(\alpha,\beta,\gamma\) als linear unabhängig voraus, bezeichnen wir mit \(\mathrm M\) den Modul mit der Basis \(\alpha,\beta\), mit \(\mathrm N\) den komplementären Modul, und zerlegen wir \(\gamma\) so in \(\gamma_1+\gamma_2\), daß \(\gamma_1\) zu \(\mathrm M\), \(\gamma_2\) zu \(\mathrm N\) gehört. Dann ist
\[ \begin{gathered} \alpha\gamma_2=0,\quad \beta\gamma_2=0,\quad \gamma_1\gamma_2=0,\quad \gamma_2\ne0,\quad \gamma_2^2>0,\\ \beta\gamma=\beta\gamma_1,\quad \alpha\gamma=\alpha\gamma_1,\quad \gamma^2=\gamma_1^2+\gamma_2^2 \end{gathered} \]
und, weil \(\alpha,\beta,\gamma_1\) linear abhängig sind,
\[ h(\alpha,\beta,\gamma_1)=\alpha^2\beta^2\gamma_1^2. \]
Daher wird
\[ (\beta\gamma)\alpha+(\gamma\alpha)\beta-(\alpha\beta)\gamma =((\beta\gamma_1)\alpha+(\gamma_1\alpha)\beta-(\alpha\beta)\gamma_1)-(\alpha\beta)\gamma_2, \]
und wenn wir quadrieren, erhalten wir
\[ \begin{aligned} h(\alpha,\beta,\gamma)&=h(\alpha,\beta,\gamma_1)+(\alpha\beta)^2\gamma_2^2\\ &=\alpha^2\beta^2\gamma_1^2+(\alpha\beta)^2\gamma_2^2\\ &=\alpha^2\beta^2\gamma^2-\alpha^2\beta^2\gamma_2^2+(\alpha\beta)^2\gamma_2^2\\ &=\alpha^2\beta^2\gamma^2+((\alpha\beta)^2-\alpha^2\beta^2)\gamma_2^2. \end{aligned} \]
Da \(\gamma_2^2>0\), \((\alpha\beta)^2<\alpha^2\beta^2\) ist (§ 5), so folgt in diesem Falle \(h(\alpha,\beta,\gamma)<\alpha^2\beta^2\gamma^2\). Es ergibt sich also folgendes Resultat: \emph{Es ist}
\[(\beta\gamma)^2\alpha^2+(\gamma\alpha)^2\beta^2+(\alpha\beta)^2\gamma^2-2(\beta\gamma)(\gamma\alpha)(\alpha\beta)\leq \alpha^2\beta^2\gamma^2, \tag{3.}\]
\emph{wobei das Gleichheitszeichen dann und nur dann gilt, wenn \(\alpha,\beta,\gamma\) linear abhängig sind.}

Sind \(\alpha,\beta,\gamma\) Richtungen, und setzen wir \(\angle(\beta,\gamma)=a\), \(\angle(\gamma,\alpha)=b\), \(\angle(\alpha,\beta)=c\), so nimmt (3.) die Form an \NFolio{14}{3}\[ \cos^2 a+\cos^2 b+\cos^2 c-2\cos a\cdot\cos b\cdot\cos c\leq 1. \]
Hieraus folgt weiter
\[ \begin{aligned} \cos^2 c&\leq 1-\cos^2 a-\cos^2 b+2\cos a\cos b\cos c\\ &=\sin^2 a\sin^2 b-\cos^2 a\cos^2 b+2\cos a\cos b\cos c \end{aligned} \]
oder
\[ (\cos a\cos b-\cos c)^2\leq \sin^2 a\sin^2 b, \]
und, da \(\sin a\geq0\), \(\sin b\geq0\) ist,
\[ -\sin a\sin b\leq \cos a\cos b-\cos c\leq \sin a\sin b. \]
Indem wir noch überall \(\cos a\cos b\) abziehen und die Vorzeichen umkehren, erhalten wir
\[\cos(a-b)\geq \cos c\geq \cos(a+b), \tag{4.}\]
und aus dem Vorangehenden erhellt, daß \(\cos c\) dann eine der beiden Grenzen \(\cos(a-b)\), \(\cos(a+b)\) erreicht, wenn die drei Richtungen linear abhängig sind. Da \(a,b,c\) zwischen 0 und \(\pi\) liegen, so besagt \(\cos(a-b)\geq\cos c\), daß \(a\leq b+c\), \(b\leq a+c\) ist; \(\cos c\geq\cos(a+b)\) drückt aus, daß \(c<a+b\)\Sic{14-1}, \(c\leq 2\pi-(a+b)\) ist. In Worten:

\emph{Von den Winkeln, welche drei Richtungen miteinander bilden, kann keiner größer als die Summe der beiden andern sein, und ihre Summe kann \(2\pi\) nicht überschreiten. Der Fall, daß ein Winkel gleich der Summe der beiden andern ist, oder daß die Summe der drei Winkel \(2\pi\) beträgt, kann nur eintreten, wenn \(\alpha,\beta,\gamma\) linear abhängig sind; und dann tritt auch immer einer dieser Fälle ein.}

Betrachten wir nun den Fall linearer Abhängigkeit genauer. --- Ist \(\alpha=\beta\), so wird \(c=0\), \(a=b\); ist \(\alpha=-\beta\), so wird \(\alpha\beta=-1\), \(\alpha\gamma=-\beta\gamma\), also \(\cos b=-\cos a\), daher \(a+b=\pi\), \(c=\pi\). Sehen wir jetzt von den Fällen zweier gleicher oder entgegengesetzter Richtungen ab, so sind in der zwischen \(\alpha,\beta,\gamma\) bestehenden Relation
\[p\alpha+q\beta+r\gamma=0 \tag{5.}\]
die Koeffizienten von 0 verschieden und ihren Verhältnissen nach bestimmt. Durch Multiplikation von (5.) mit \(\alpha\) bzw. \(\gamma\) erhält man
\[ p+q\cos c+r\cos b=0, \qquad p\cos b+q\cos a+r=0 \]
und daraus durch Elimination von \(r\)
\[ \begin{aligned} \frac{p}{q} &=\frac{\cos a\cdot\cos b-\cos c}{\sin^2 b}\\ &=\frac{\sin a\cdot\sin b+\cos(a+b)-\cos c}{\sin^2 b}\\ &=\frac{-\sin a\sin b+\cos(a-b)-\cos c}{\sin^2 b}, \end{aligned} \]
also, da \(\cos c\) gleich einer der in (4.) angegebenen Grenzen \(\cos(a+b)\), \NFolio{14}{4}\(\cos(a-b)\) sein muß, \(\frac{p}{q}=\pm\frac{\sin a}{\sin b}\); und ebenso \(\frac{p}{r}=\pm\frac{\sin a}{\sin c}\). Haben \(p,q,r\) gleiches Vorzeichen, so kann man der Gleichung (5.) die Form
\[ \sin a\cdot\alpha+\sin b\cdot\beta+\sin c\cdot\gamma=0 \]
geben. In diesem Falle muß \(\cos c=\cos(a+b)\), ebenso \(\cos a=\cos(b+c)\), \(\cos b=\cos(c+a)\) sein, was nur möglich ist, wenn \(a+b+c=2\pi\) ist. --- Hat \(r\) ein anderes Vorzeichen wie \(p\) und \(q\), so hat man
\[ \sin c\cdot\gamma=\sin a\cdot\alpha+\sin b\cdot\beta, \]
es ist \(\cos c=\cos(a+b)\), aber \(\cos a=\cos(b-c)\), \(\cos b=\cos(a-c)\) und daher \(c=a+b\). \(\gamma\) ist in diesem Falle aus \(\alpha\) und \(\beta\) mittels positiver Zahlen komponierbar; jeder Punkt des Strahls \(\gamma\) liegt deshalb zwischen Punkten der Strahlen \(\alpha\) und \(\beta\). Wir sagen daher auch, daß der Strahl \(\gamma\) zwischen den Strahlen \(\alpha\) und \(\beta\) liegt.

Hiernach kann die Konvexität bei Strahlsystemen auch so erklärt werden: Ein Strahlsystem \(\mathrm A\) heißt konvex, wenn jeder zwischen zwei Strahlen von \(\mathrm A\) gelegene Strahl selbst zu \(\mathrm A\) gehört.

Ist \(\mathrm A\) eine beliebige Punktmenge, \(c\) eine reelle Zahl, und wird \(c\mathrm A=\mathrm B\) gesetzt, so gelten, wie sofort zu sehen, die Gleichungen \(c\mathrm A'=\mathrm B'\), \(c\overline{\mathrm A}=\overline{\mathrm B}\). Ist nun \(\mathrm A\) ein Strahlsystem vom Ursprung 0, \(c>0\), so wird \(c\mathrm A=\mathrm A\), daher \(c\mathrm A'=\mathrm A'\), \(c\overline{\mathrm A}=\overline{\mathrm A}\), und mithin sind auch \(\mathrm A'\) und \(\overline{\mathrm A}\) Strahlsysteme mit dem Ursprung 0. Daraus folgt allgemeiner: \emph{Ist \(\mathrm A\) ein Strahlsystem vom Ursprung \(\omega\), so gilt dasselbe für \(\mathrm A'\) und \(\overline{\mathrm A}\).}

Ist \(\mathrm A\) ein Strahlsystem vom Ursprung 0 (welches aber nicht nur aus dem Punkt 0 besteht), \(\gamma\ne0\) ein Punkt aus \(\mathrm A'\), und durchläuft \(\alpha\) die von 0 verschiedenen Zahlen aus \(\mathrm A\), so folgt aus \(|\gamma|\alpha-|\alpha|\gamma=(|\gamma|-|\alpha|)\alpha+|\alpha|(\alpha-\gamma)\), daß \(\bigl||\gamma|\alpha-|\alpha|\gamma\bigr|\leq2|\alpha|\,|\alpha-\gamma|\), also
\[ \left|\frac{|\gamma|}{|\alpha|}\alpha-\gamma\right|\leq2|\alpha-\gamma| \]
ist. Da nun \(|\alpha-\gamma|\) beliebig klein sein kann, so gilt dasselbe für \(\left|\frac{|\gamma|}{|\alpha|}\alpha-\gamma\right|\), und da \(\frac{|\gamma|}{|\alpha|}\alpha\) zu \(\mathrm A\) gehört und den absoluten Wert \(|\gamma|\) hat, so ergibt sich das Resultat:

\emph{Liegen in jeder Umgebung eines Punktes \(\gamma\) Punkte des Strahlsystems \(\mathrm A\), so liegen in jeder Umgebung von \(\gamma\) auch solche Punkte von \(\mathrm A\), die vom Ursprung des Strahlsystems denselben Abstand haben wie \(\gamma\).}

\NFolio{14}{5}Es sei \(\mathrm A\) ein Strahlsystem vom Ursprung 0, \(\mathrm A_1\) das System der Richtungen seiner Strahlen, also der Durchschnitt von \(\mathrm A\) mit der Einheitskugel (= Menge aller Punkte vom absoluten Werte 1). Da diese eine abgeschlossene Punktmenge darstellt, so muß, wenn \(\mathrm A\) abgeschlossen ist, auch \(\mathrm A_1\) abgeschlossen sein. Wird andererseits \(\mathrm A_1\) als abgeschlossen vorausgesetzt, und ist \(\gamma\ne0\) irgendein Punkt aus \(\mathrm A'\), so gehört auch die Richtung \(\frac{\gamma}{|\gamma|}\) zu \(\mathrm A'\). Nach dem zuletzt bewiesenen Satze muß es daher in jeder Umgebung von \(\frac{\gamma}{|\gamma|}\) auch Punkte aus \(\mathrm A_1\) geben. \(\frac{\gamma}{|\gamma|}\) gehört demnach selbst zu \(\mathrm A_1\), also auch zu \(\mathrm A\), und mithin gehört auch \(\gamma\) zu \(\mathrm A\). Da dies letzte auch im Falle \(\gamma=0\) gilt, so ist \(\mathrm A\) abgeschlossen. \emph{Ein Strahlsystem ist} also \emph{dann und nur dann abgeschlossen, wenn das System seiner Richtungen abgeschlossen ist.} --- Aus den für zwei Richtungen \(\alpha,\beta\) geltenden Gleichungen
\[ (\alpha-\beta)^2=2(1-\alpha\beta)=2(1-\cos(\alpha,\beta))=4\sin^2\frac{(\alpha,\beta)}{2}, \]
\[ |\alpha-\beta|=2\sin\frac{(\alpha,\beta)}{2}, \]
deren letzte zeigt, daß \(|\alpha-\beta|\) und \(\angle(\alpha,\beta)\) einander gegenseitig eindeutig bestimmen, und daß jede dieser Größen zugleich mit der andern unendlich klein wird, folgt: \emph{Ein System von Richtungen ist dann und nur dann abgeschlossen, wenn jede Richtung, deren Winkel mit den Richtungen des Systems die Null zur unteren Grenze haben, selbst dem System angehört.}

Es sei \(\Gamma\) eine beliebige Punktmenge, \(\omega\) ein beliebiger Punkt. Das System \(\omega+\mathrm A\) derjenigen von \(\omega\) ausgehenden Strahlen, die wenigstens \emph{einen} von \(\omega\) verschiedenen Punkt aus \(\Gamma\) enthalten (wenn keine solchen Strahlen existieren, der Punkt \(\omega\) allein) kann als \emph{das kleinste \(\Gamma\) enthaltende Strahlsystem vom Ursprung \(\omega\)} bezeichnet werden. Nehmen wir an, daß \(\Gamma\) absolut beschränkt und abgeschlossen ist und daß \(\omega\) dem System \(\Gamma\) nicht angehört, und betrachten wir, unter \(\alpha\) eine in dem Strahlsystem \(\mathrm A\) nicht vorkommende Richtung verstehend, die beiden reellen, nicht negativen und stetigen Funktionen \(|\xi-\omega|\) und
\[ \varphi(\xi)=\bigl|(\xi-\omega)-|\xi-\omega|\alpha\bigr|. \]
Lassen wir die Variable \(\xi\) nur die Zahlenmenge \(\Gamma\) durchlaufen, so sind nach einem bekannten Satze beide Funktionen beschränkt und erreichen ihre obere und untere Grenze. Es sei \(g_1\) die obere Grenze von \(|\xi-\omega|\), \(g_2\) die untere von \(\varphi(\xi)\). \(g_1\) ist positiv, ebenso aber \(g_2\). Denn \(\frac{\xi-\omega}{|\xi-\omega|}\) stellt die \NFolio{14}{6}Richtung des durch \(\xi\) gehenden Strahles aus \(\omega+\mathrm A\) dar, ist also von \(\alpha\) verschieden, und mithin kann \(\varphi(\xi)\) nicht 0 werden. Jetzt folgt, daß
\[ \left|\frac{\xi-\omega}{|\xi-\omega|}-\alpha\right| \]
den positiven Wert \(\frac{g_2}{g_1}\) nicht unterschreitet, also der Winkel zwischen \(\alpha\) und den Richtungen der Strahlen von \(\omega+\mathrm A\) oberhalb einer positiven Grenze bleibt. Das Strahlsystem \(\omega+\mathrm A\) ist also abgeschlossen, und wir erhalten den Satz:

\emph{Ist \(\Gamma\) eine absolut beschränkte und abgeschlossene Punktmenge, \(\omega\) ein nicht zu \(\Gamma\) gehöriger Punkt, so ist das kleinste \(\Gamma\) enthaltende Strahlsystem vom Ursprung \(\omega\) abgeschlossen.}

§ 18. \emph{Strahlsysteme verschiedener Stufen.}

Es kann der Fall eintreten, daß eine und dieselbe Punktmenge sich auf mehrfache Weise als ein Strahlsystem auffassen läßt. So ist z. B. jede lineare Mannigfaltigkeit \(\Lambda\) ein Strahlsystem, als dessen Ursprung jeder Punkt von \(\Lambda\) angesehen werden kann. --- Ist \(\mathrm B\) ein Strahlsystem, als dessen Ursprung jeder der beiden Punkte \(\omega_1,\omega_2\) gelten kann, und setzt man
\[ \mathrm B=\omega_1+\mathrm A_1=\omega_2+\mathrm A_2, \]
so gilt für \(a>0\)
\[ (\omega_1-\omega_2)+\mathrm A_1=\mathrm A_2=a\mathrm A_2=a[(\omega_1-\omega_2)+\mathrm A_1]=a(\omega_1-\omega_2)+a\mathrm A_1=a(\omega_1-\omega_2)+\mathrm A_1, \]
also, wenn \(b\) ebenfalls \(>0\) ist,
\[ a(\omega_1-\omega_2)+\mathrm A_1=b(\omega_1-\omega_2)+\mathrm A_1 \]
oder, wenn \(a-b=c\), \((1-c)\omega_1+c\omega_2=\omega_3\) gesetzt wird,
\[\mathrm B=\omega_1+\mathrm A_1=\omega_1-c(\omega_1-\omega_2)+\mathrm A_1=\omega_3+\mathrm A_1. \tag{6.}\]
Somit kann auch \(\omega_3\) als Ursprung von \(\mathrm B\) gelten; und da \(c\) jede reelle Zahl, \(\omega_3\) jeden Punkt der Verbindungsgeraden von \(\omega_1\) und \(\omega_2\) repräsentieren kann, so folgt: \emph{Diejenigen Punkte, welche als Ursprung eines Strahlsystems \(\mathrm B\) gelten können, bilden eine lineare Mannigfaltigkeit \(\Lambda\).}

Wir nennen \(\Lambda\) den \emph{totalen Ursprung} von \(\mathrm B\), während wir als „\emph{Ursprung}“ schlechthin jeden Punkt aus \(\Lambda\), ebenso jede in \(\Lambda\) enthaltene lineare Mannigfaltigkeit bezeichnen. Unter der \emph{Stufe} eines Strahlsystems verstehen wir die Dimension seines totalen Ursprungs. Die gewöhnlichen Strahlsysteme sind also von der 0-ten Stufe.

Aus (6.) folgt, wenn wir \(c=1\) setzen,
\[ \omega_2+\mathrm A_1=\omega_1+\mathrm A_1=\mathrm B=\omega_2+\mathrm A_2, \qquad \mathrm A_1=\mathrm A_2, \qquad \mathrm B=(\omega_2-\omega_1)+\mathrm B. \]
\NFolio{14}{7}Dies zeigt, daß ein Strahlsystem \(\mathrm B\) bei jeder Parallelverschiebung, die einen Ursprungspunkt an die Stelle eines andern versetzt, in sich übergeht und daß das System der Richtungen der Strahlen von \(\mathrm B\) unabhängig davon ist, auf welchen Ursprungspunkt man sich bezieht.

Wir können die Strahlsysteme höherer Stufe noch etwas anders auffassen. --- Eine lineare Mannigfaltigkeit \(\Lambda\) von \(r<n\) Dimensionen, die als Verbindung von \(r+1\) Punkten \(\alpha_1,\ldots \alpha_{r+1}\) erhalten wird, und ein Punkt \(\alpha_0\) außerhalb \(\Lambda\) bestimmen eine lineare Mannigfaltigkeit \(\mathrm A\) von \(r+1\) Dimensionen. In der Form
\[ c_0\alpha_0+c_1\alpha_1+\cdots+c_{r+1}\alpha_{r+1} \]
mit der Bedingung \(c_0+c_1+\cdots+c_{r+1}=1\) werden die Punkte von \(\mathrm A\), jeder einmal, dargestellt. Den drei Möglichkeiten \(c_0>0\), \(c_0=0\), \(c_0<0\) entsprechend, zerfällt \(\mathrm A\) in drei Systeme \(\mathrm A_+\), \(\Lambda\), \(\mathrm A_-\). Diese Einteilung ist nur von \(\Lambda\) nicht aber von der speziellen Wahl der Punkte \(\alpha\) abhängig, da jede Strecke, die einen Punkt aus \(\mathrm A_+\) mit einem aus \(\mathrm A_-\) verbindet, einen Punkt aus \(\Lambda\) enthält, während die Systeme \(\mathrm A_+\) und \(\mathrm A_-\) konvex sind. Das \(\mathrm A_+\) und \(\Lambda\) umfassende System \(\mathrm A_+'\) (ebenso \(\mathrm A_-'\)) bezeichnen wir als (lineare) \((r+1)\)-dimensionale Halbmannigfaltigkeit vom Ursprung \(\Lambda\). Sie ist durch \(\Lambda\) und einen nicht auf \(\Lambda\) gelegenen Punkt (etwa \(\alpha_0\)) bestimmt. Wie man sogleich sieht, ist \(\mathrm A_+'\) ein Strahlsystem vom (totalen) Ursprung \(\Lambda\), und zwar das kleinste derartige \(\alpha_0\) enthaltende System. Jedes Strahlsystem vom Ursprung \(\Lambda\) kann demnach auch als ein System von \((r+1)\)-dimensionalen Halbmannigfaltigkeiten dieses Ursprungs angesehen werden.

Es seien \(\mathrm M_1,\mathrm M_2\) zwei komplementäre Moduln (§ 3), und es möge, wenn \(\xi\) eine beliebige komplexe Zahl ist, \(\xi=\xi_1+\xi_2\) die Zerlegung von \(\xi\) in die beiden zu \(\mathrm M_1\) bezw. \(\mathrm M_2\) gehörigen „Komponenten“ darstellen. Durchläuft dann \(\eta_1\) den Modul \(\mathrm M_1\), so folgt aus \(\xi_2\eta_1=0\), \(\xi_2\xi_1=0\):
\[ (\xi-\eta_1)^2=(\xi_2+(\xi_1-\eta_1))^2=\xi_2^2+(\xi_1-\eta_1)^2, \]
und hieraus weiter, daß \(|\xi-\eta_1|\) für \(\eta_1=\xi_1\) ein Minimum wird, daß also \(\xi_1\) die Projektion von \(\xi\) auf \(\mathrm M_1\), ebenso \(\xi_2\) die Projektion von \(\xi\) auf \(\mathrm M_2\) ist (§ 5). --- Hat man eine Gleichung \(\gamma=p\alpha+q\beta\), so folgt, da \(p\alpha_1+q\beta_1\) zu \(\mathrm M_1\), \(p\alpha_2+q\beta_2\) zu \(\mathrm M_2\) gehört und die Summe beider Zahlen \(=\gamma\) ist,
\[ \gamma_1=p\alpha_1+q\beta_1, \qquad \gamma_2=p\alpha_2+q\beta_2. \]
Dies zeigt unter anderem, daß die Projektion einer Geraden eine Gerade \NFolio{14}{8}oder ein Punkt, mithin die Projektion einer linearen Mannigfaltigkeit eine lineare Mannigfaltigkeit ist. Ferner sieht man, daß die Projektion einer Strecke eine Strecke höchstens gleicher Länge oder ein Punkt wird, und daß daher jede konvexe Punktmenge sich wieder als konvexe Punktmenge projiziert. --- Jeder in \(\mathrm M_1\) enthaltenen Punktmenge \(\Gamma_1\) können wir eine (\(\Gamma_1\) enthaltende) Punktmenge zuordnen, die aus allen Punkten besteht, deren Projektion auf \(\mathrm M_1\) der Menge \(\Gamma_1\) angehört. Wir wollen die \(\Gamma_1\) in dieser Weise zugeordnete Menge mit \(\Gamma_1+\mathrm M_2\) bezeichnen, weil sie aus allen Punkten von der Form \(\gamma_1+\mu_2\) besteht, wo \(\gamma_1\) Element von \(\Gamma_1\), \(\mu_2\) Element von \(\mathrm M_2\) ist. Sind \(\alpha_1,\beta_1\) zwei verschiedene Punkte aus \(\mathrm M_1\), so haben \(\alpha_1+\mathrm M_2\) und \(\beta_1+\mathrm M_2\) keinen gemeinsamen Punkt. Ist \(\xi=\xi_1+\xi_2\) ein beliebiger Punkt, \(\eta=\alpha_1+\eta_2\) ein variabler Punkt aus \(\alpha_1+\mathrm M_2\), so folgt, da \((\xi-\eta)^2=(\xi_1-\alpha_1)^2+(\xi_2-\eta_2)^2\) für \(\eta_2=\xi_2\) sein Minimum \((\xi_1-\alpha_1)^2\) annimmt, daß \(|\xi_1-\alpha_1|\) den Abstand des Punktes \(\xi\) von \(\alpha_1+\mathrm M_2\) darstellt. Liegen also in jeder Umgebung von \(\xi_1\) Punkte aus \(\Gamma_1\), so liegen in jeder Umgebung von \(\xi\) Punkte aus \(\Gamma_1+\mathrm M_2\), und umgekehrt. Da ferner \(\xi_1\) dann und nur dann zu \(\Gamma_1\) gehört, wenn \(\xi\) zu \(\Gamma_1+\mathrm M_2\) gehört, so sind die Punktmengen \(\Gamma_1\) und \(\Gamma_1+\mathrm M_2\) entweder beide abgeschlossen oder beide nicht abgeschlossen. Ist \(\Gamma_1+\mathrm M_2\) konvex, so muß auch \(\Gamma_1\) als Projektion von \(\Gamma_1+\mathrm M_2\) konvex sein. Auch hier gilt, wie sofort zu sehen, die Umkehrung. --- Ist \(\Gamma_1\) ein in \(\mathrm M_1\) gelegener Strahl mit dem Ursprung \(\omega_1\), so ist \(\Gamma_1+\mathrm M_2\) eine Halbmannigfaltigkeit mit dem (totalen) Ursprung \(\omega_1+\mathrm M_2\), und umgekehrt. --- Ist \(\Gamma\) eine zunächst beliebige Punktmenge, \(\Gamma_1\) die Projektion von \(\Gamma\) auf \(\mathrm M_1\), \(\xi_1\) ein Punkt von \(\mathrm M_1\), und liegen in jeder Umgebung von \(\xi_1\) Punkte aus \(\Gamma_1\), so gibt es in \(\Gamma\) Punkte, deren Abstand von \(\xi_1+\mathrm M_2\) unter jeder vorgeschriebenen Größe liegt. Wird nun \(\Gamma\) als abgeschlossen und absolut beschränkt vorausgesetzt, so muß nach einem bekannten Satze auch wenigstens ein Punkt aus \(\Gamma\) in \(\xi_1+\mathrm M_2\) liegen, mithin \(\xi_1\) zu \(\Gamma_1\) gehören. Also ist auch \(\Gamma_1\) abgeschlossen. D. h. \emph{die Projektion einer abgeschlossenen und absolut beschränkten Punktmenge ist abgeschlossen} (und natürlich auch absolut beschränkt). --- Behalten wir die Voraussetzungen bei, und verstehen wir unter \(\omega_1\) einen nicht zu \(\Gamma_1\) gehörigen Punkt aus \(\mathrm M_1\), also unter \(\omega_1+\mathrm M_2\) irgendeine zu \(\mathrm M_2\) parallele Mannigfaltigkeit, die keinen Punkt von \(\Gamma\) enthält, und bezeichnen wir mit \(\omega_1+\mathrm A_1\) das kleinste \(\Gamma_1\) enthaltende Strahlsystem vom Ursprung \(\omega_1\), so ist nach dem letzten Satze in § 17 \(\omega_1+\mathrm A_1\) abgeschlossen. Somit ist auch \(\omega_1+\mathrm A_1+\mathrm M_2\) \NFolio{14}{9}abgeschlossen. Nun besteht aber \(\omega_1+\mathrm A_1+\mathrm M_2\) aus allen den Halbmannigfaltigkeiten vom Ursprung \(\omega_1+\mathrm M_2\), die Punkte aus \(\Gamma\) enthalten, ist also das kleinste \(\Gamma\) enthaltende Strahlsystem dieses Ursprungs. Somit ergibt sich der allgemeinere Satz: \emph{Ist \(\Gamma\) eine abgeschlossene und absolut beschränkte Punktmenge, \(\Lambda(=\omega_1+\mathrm M_2)\) eine lineare Mannigfaltigkeit, die keinen Punkt aus \(\Gamma\) enthält, so ist auch das kleinste \(\Gamma\) enthaltende Strahlsystem vom Ursprung \(\Lambda\) abgeschlossen.}

§ 19. \emph{Konvexe Strahlsysteme.}

1. \emph{Ist \(\Gamma\) eine beliebige Punktmenge, \(g\) eine beliebige reelle Zahl, so ist die Menge \(\mathrm A\) aller Punkte \(\alpha\), für welche \(g\) eine obere Schranke von \(\alpha\Gamma\) ist, konvex und abgeschlossen.}

Durch eine Ungleichung von der Form \(\gamma\xi\leq g\) wird nämlich ein Halbraum definiert, und \(\mathrm A\) ist offenbar der Durchschnitt aller der Halbräume, die den verschiedenen Zahlen \(\gamma\) aus \(\Gamma\) entsprechen.

2. \emph{Ist \(\Gamma\) eine beliebige Punktmenge, so ist das System \(\mathrm A\) aller Punkte \(\alpha\), für welche \(\alpha\Gamma\) nach oben beschränkt ist, ein konvexes Strahlsystem mit dem Ursprung 0.}

Ein konvexes Strahlsystem vom Ursprung 0 läßt sich nämlich offenbar charakterisieren als eine Punktmenge \(\mathrm M\) von der Beschaffenheit, daß, wenn \(\mu_1,\mu_2\) zwei (gleiche oder verschiedene) Elemente aus \(\mathrm M\) und \(c_1,c_2\) nicht negative Zahlen sind, allemal auch \(c_1\mu_1+c_2\mu_2\) zu \(\mathrm M\) gehört. Sind nun \(\alpha_1,\alpha_2\) Elemente des in unserem Satze erwähnten Systems \(\mathrm A\), und bezeichnet \(g\) eine obere Schranke von \(\alpha_1\Gamma\) und \(\alpha_2\Gamma\), so ist \((c_1+c_2)g\) eine obere Schranke von \((c_1\alpha_1+c_2\alpha_2)\Gamma\), woraus das Behauptete folgt. --- Ist \(\alpha\) Element von \(\mathrm A\) und \(g\) obere Grenze von \(\alpha\Gamma\), so ist \(\Gamma\) in dem durch die Ungleichung \(\alpha\xi\leq g\) definierten Halbraum enthalten, und da dieser konvex und abgeschlossen ist, so enthält er auch \(\overline{\Gamma}'\). \(g\) ist daher zugleich obere Grenze von \(\alpha\overline{\Gamma}'\). --- Ist ferner \(c>0\), so ist \(cg\) die obere Grenze von \(\alpha(c\overline{\Gamma})\). Wird nun \(\Gamma\) selbst als Strahlsystem vom Ursprung 0 vorausgesetzt, so ist \(c\Gamma=\Gamma\), also \(cg=g\), \(g=0\). \(\xi\Gamma\) ist also entweder nach oben unbeschränkt oder hat die obere Grenze 0. Daraus folgt nach dem ersten Satze dieses Paragraphen, daß das System \(\mathrm A\) der Punkte \(\alpha\), für welche \(\alpha\Gamma\) nach oben beschränkt ist, abgeschlossen sein muß. Somit ist der erste Teil des folgenden Satzes bewiesen:

\NFolio{14}{10}3. \emph{Ist \(\Gamma\) ein Strahlsystem vom Ursprung 0, so ist das System \(\mathrm A\) aller Punkte \(\alpha\), für welche \(\alpha\Gamma\) nach oben beschränkt ist, ein abgeschlossenes konvexes Strahlsystem mit dem Ursprung 0. Ist \(\Gamma\) auch abgeschlossen und konvex, so besteht umgekehrt \(\Gamma\) aus allen Punkten \(\gamma\), für welche \(\gamma \mathrm A\) nach oben beschränkt ist.}

Um den zweiten Teil zu beweisen, beachten wir, daß für irgend zwei Punkte \(\alpha,\gamma\) aus \(\mathrm A\) und \(\Gamma\) \(\alpha\gamma\leq0\) sein muß, da 0 die obere Grenze von \(\alpha\Gamma\) ist. Hieraus folgt aber, daß für jedes \(\gamma\) aus \(\Gamma\) \(\gamma \mathrm A\) nach oben beschränkt ist. Ist andererseits \(\gamma_1\) irgendeine Zahl, für welche \(\gamma_1 \mathrm A\) nach oben beschränkt ist, also (da \(\mathrm A\) Strahlsystem vom Ursprung 0 ist) die 0 zur oberen Grenze hat, und stellt die Ungleichung \(\delta\xi\leq c\) irgendeinen \(\Gamma\) enthaltenden Halbraum dar, so ist \(c\geq0\), \(\delta\Gamma\) nach oben beschränkt, daher \(\delta\) Element aus \(\mathrm A\), \(\gamma_1\delta\leq0\leq c\), also auch \(\gamma_1\) Punkt dieses Halbraums. Mithin gehört \(\gamma_1\) (§ 11,3.) dem System \(\overline{\Gamma}'=\Gamma\) an. --- Wir nennen \(\mathrm A\) und \(\Gamma\) \emph{komplementäre Strahlsysteme} (eine Bezeichnung, die wir nur bei abgeschlossenen konvexen Strahlsystemen mit dem Ursprung 0 gebrauchen). Von zwei komplementären Strahlsystemen enthält, dem Vorangehenden zufolge, jedes die Zahlen, die mit jeder Zahl des anderen multipliziert einen nicht positiven Wert ergeben. Oder geometrisch ausgedrückt: jedes enthält alle die Strahlen (vom Ursprung 0), die mit jedem Strahl des anderen einen rechten oder stumpfen Winkel bilden. --- Die früher (§ 3) eingeführten komplementären Moduln sind auch komplementäre Strahlsysteme.

Der beim Beweise von 3. bemerkte Umstand, daß, wenn das Strahlsystem \(\Gamma\) vom Ursprung 0 in Richtung \(\alpha\) beschränkt ist, die obere Grenze von \(\alpha\Gamma\) 0 sein muß, zeigt, daß \(\alpha\xi=0\) die Gleichung der Stützebene in dieser Richtung ist, also jede Stützebene durch den Ursprung 0 von \(\Gamma\) hindurchgeht. Daraus ergibt sich allgemein:

4. \emph{Jede Stützebene eines Strahlsystems geht durch seinen (totalen) Ursprung.}

Wir zeigen jetzt:

5. \emph{Ist in einem konvexen Strahlsystem \(\mathrm A\) eine lineare Mannigfaltigkeit \(\mathrm M\) enthalten, die durch einen Ursprungspunkt \(\omega\) von \(\mathrm A\) hindurchgeht, so ist die ganze Mannigfaltigkeit \(\mathrm M\) Ursprung von \(\mathrm A\).}

Beim Beweise können wir unbeschadet der Allgemeinheit \(\omega=0\) annehmen, so daß \(\mathrm M\) ein Modul, \(\mathrm A\) ein konvexes Strahlsystem vom Ursprung 0 \NFolio{14}{11}ist. Nach der oben (S. 9, Z. 18) gegebenen Charakterisierung eines solchen Strahlsystems müssen, wenn \(\mu\), also auch \(-\mu\) zu \(\mathrm M\), \(\alpha\) zu \(\mathrm A\) gehört, auch die Punkte \(\mu+\alpha\) und \(-\mu+\alpha\) in \(\mathrm A\) enthalten sein. Hiernach sind die Punktmengen \(\mu+\mathrm A\) und \(-\mu+\mathrm A\) in \(\mathrm A\) enthalten, und da \(-\mu+\mathrm A\) Teil von \(\mathrm A\) ist, so ist \(\mathrm A=\mu+(-\mu+\mathrm A)\) Teil von \(\mu+\mathrm A\). Daraus folgt \(\mu+\mathrm A=\mathrm A\), und diese Gleichung zeigt, daß \(\mu\), d. h. jeder Punkt von \(\mathrm M\), als Ursprung von \(\mathrm A\) anzusehen ist.

Es sei \(\mathrm B\) das kleinste Strahlsystem vom Ursprung 0, welches eine gegebene Punktmenge \(\mathrm A\) enthält. Sind \(\beta_1,\beta_2\) zwei Punkte aus \(\mathrm B\), \(p_1,p_2\) zwei beliebige positive Zahlen, so kann man \(\beta_1=c_1\alpha_1\), \(\beta_2=c_2\alpha_2\) setzen, wo \(c_1>0\), \(c_2>0\) und \(\alpha_1,\alpha_2\) Punkte aus \(\mathrm A\) sind. Ist \(\mathrm A\) konvex, so ist auch
\[ \frac{p_1c_1\alpha_1+p_2c_2\alpha_2}{p_1c_1+p_2c_2} \]
in \(\mathrm A\), mithin \(p_1c_1\alpha_1+p_2c_2\alpha_2=p_1\beta_1+p_2\beta_2\) in \(\mathrm B\) enthalten. Dies zeigt, daß in diesem Falle auch \(\mathrm B\) konvex ist. Also:

6. \emph{Ist \(\mathrm A\) eine konvexe Punktmenge, so ist das kleinste \(\mathrm A\) enthaltende Strahlsystem \(\mathrm B\) vom Ursprung \(\omega\) ebenfalls konvex.}

\emph{Zusatz:} Ist statt eines Punktes \(\omega\) eine lineare Mannigfaltigkeit \(\omega+\mathrm M\) (\(\mathrm M\) ein Modul) gegeben, so ergibt sich dasselbe Resultat. Denn wenn man in diesem Fall unter \(\mathrm B\) das kleinste \(\mathrm A\) enthaltende Strahlsystem vom Ursprung \(\omega+\mathrm M\) versteht und mit \(\mathrm A_1,\mathrm B_1,\omega_1\) die Projektionen von \(\mathrm A,\mathrm B,\omega\) auf den zu \(\mathrm M\) komplementären Modul \(\mathrm N\) bezeichnet, so ist (§ 18) \(\mathrm A_1\) konvex, \(\mathrm B_1\) das kleinste \(\mathrm A_1\) enthaltende Strahlsystem vom Ursprung \(\omega_1\), also nach 6. konvex, und daher ist auch \(\mathrm B\) konvex (§ 18).

Es seien \(\mathrm A,\mathrm B\) und \(\mathrm M,\mathrm N\) zwei Paare komplementärer Strahlsysteme (also 0 Ursprungspunkt). Ist \(\mathrm M\) in \(\mathrm A\) enthalten, so ergibt sich aus der Erklärung der komplementären Systeme sofort, daß \(\mathrm B\) in \(\mathrm N\) enthalten sein muß. Ist, wie wir jetzt voraussetzen wollen, \(\mathrm M\) der totale Ursprung von \(\mathrm A\), also ein Modul, und zwar nach Satz 5. der größte in \(\mathrm A\) enthaltene Modul, so ist \(\mathrm N\) der kleinste \(\mathrm B\) enthaltende Modul und, da \(\mathrm B\) den Nullpunkt enthält, überhaupt die kleinste \(\mathrm B\) enthaltende lineare Mannigfaltigkeit. Wird mit \(s\) die Stufe von \(\mathrm A\), mit \(r\) die Dimension von \(\mathrm B\) bezeichnet, so stellen \(s\) und \(r\) zugleich die Dimensionen der Moduln \(\mathrm M\) und \(\mathrm N\) dar, und da diese komplementär sind, so ist \(r+s=n\). --- Wenn \(\mathrm A\) nicht den ganzen Raum umfaßt, ist \(s<n\), \(r>0\), und wir können aus \(\mathrm B\) \(r\) linear unabhängige Zahlen \(\beta_1,\ldots \beta_r\) herausgreifen. Diese stellen dann eine Basis des Moduls \(\mathrm N\) dar, und die Gleichungen \NFolio{14}{12}\[ \beta_i\xi=0\qquad (i=1,\ldots r) \]
haben also nur die Zahlen des Moduls \(\mathrm M\) zu gemeinsamen Lösungen. Da ferner für jedes Element \(\alpha\) aus \(\mathrm A\)
\[ \beta_i\alpha\leq0\qquad (i=1,\ldots r) \]
ist, so ist
\[ (\beta_1+\beta_2+\cdots+\beta_r)\alpha\leq0 \]
und nur dann gleich 0, wenn \(\alpha\) dem Modul \(\mathrm M\) angehört. Die durch die Gleichung
\[ (\beta_1+\beta_2+\cdots+\beta_r)\xi=0 \]
definierte Ebene ist daher Stützebene von \(\mathrm A\) und hat mit \(\mathrm A\) nur die Punkte von \(\mathrm M\) gemein. --- Wir formulieren diese Resultate in den beiden folgenden Sätzen:

7. \emph{Sind \(\mathrm A\) und \(\mathrm B\) komplementäre Strahlsysteme, und bezeichnet \(s\) die Stufe von \(\mathrm A\), \(r\) die Dimension von \(\mathrm B\), so ist \(r+s=n\).}

8. \emph{Ein konvexes, abgeschlossenes, nicht den ganzen Raum umfassendes Strahlsytem\Sic{14-2} \(\mathrm A\) besitzt Stützebenen, die mit \(\mathrm A\) nur die Punkte des totalen Ursprungs gemein haben.}

Wir wollen solche Stützebenen als „äußere Stützebenen“ bezeichnen. (Diese Bezeichnung wird nur bei konvexen abgeschlossenen Strahlsystemen gebraucht werden).

Ein konvexes Strahlsystem mit dem Ursprung 0 enthält jeden Punkt, der sich aus zwei oder allgemeiner aus endlichvielen seiner Punkte mittels nicht negativer Koeffizienten komponieren läßt. Ist nun \(\mathrm A\) eine beliebige Punktmenge und \(\mathrm B\) das System aller Punkte, die sich aus je endlichvielen Punkten von \(\mathrm A\) mit nicht negativen Zahlen komponieren lassen, so muß ein konvexes \(\mathrm A\) enthaltendes Strahlsystem vom Ursprung 0 auch \(\mathrm B\) enthalten. Andererseits besitzt \(\mathrm B\) selbst die charakteristischen Eigenschaften eines solchen Systems. Dies besagt:

9. \emph{Ist \(\mathrm A\) eine beliebige Punktmenge, so besteht das kleinste konvexe \(\mathrm A\) enthaltende Strahlsystem vom Ursprung 0 aus den Punkten, die aus je endlichvielen Punkten von \(\mathrm A\) mit nicht negativen Koeffizienten komponierbar sind.}

Zufolge § 10,1. braucht man zur Darstellung jedes einzelnen Punktes dieses Systems nicht mehr als \(n\) Punkte aus \(\mathrm A\) zu verwenden.

§ 20. \emph{Allseitige Strahlsysteme.}

Legt man durch den Ursprung \(\omega\) eines Strahlsystems \(\mathrm A\) eine beliebige Ebene \(\Lambda\), so wird, falls \(\mathrm A\) total unbeschränkt ist, stets auf jeder Seite von \(\Lambda\) \NFolio{14}{13}wenigstens ein Strahl aus \(\mathrm A\) liegen. Ist hingegen \(\mathrm A\) nicht total unbeschränkt, so kann man \(\Lambda\) als Stützebene wählen; dann ist die eine Seite von \(\Lambda\) von Strahlen frei. Aus diesem Grunde bezeichnen wir die total unbeschränkten Strahlsysteme auch als \emph{allseitige} Strahlsysteme\footnote{Vgl. meine in der Einleitung zitierte Arbeit, Arch. f. Math. u. Phys., III. Reihe, 14. S. 7.}. Ein Strahlsystem, das ein allseitiges Teilsystem enthält, ist natürlich selbst allseitig. Wenn ein allseitiges Strahlsystem \(\mathrm A\) kein kleineres allseitiges System als Teil enthält, wenn also durch die Weglassung eines einzigen, wie auch immer gewählten Strahles aus \(\mathrm A\) die Allseitigkeit aufgehoben wird, so nennen wir \(\mathrm A\) irreduzibel\footnote{A. a. O., S. 9.}.

Wir beweisen:

1. \emph{Damit ein Strahlsystem \(\mathrm A\) vom Ursprung 0 allseitig sei, ist notwendig und hinreichend, daß man ihm eine endliche Anzahl von Strahlen}
\[\alpha_1,\alpha_2,\ldots \alpha_m \tag{7.}\]
\emph{entnehmen kann, unter denen sich \(n\) linear unabhängige befinden und zwischen denen eine lineare Relation mit lauter positiven Koeffizienten besteht. Die Anzahl \(m\) kann dabei \(\leq 2n\) angenommen werden.}

Wir zeigen zunächst, daß die angegebenen Bedingungen hinreichend sind. Zu diesem Zweck bezeichnen wir mit \(\mathrm B\) das angenommene System der Strahlen (7.). \(\overline{\mathrm B}\) ist dann ein konvexes Strahlsystem vom Ursprung 0, das die Zahlen (7.) und daher auch alle aus ihnen mittels positiver Koeffizienten komponierbaren Zahlen enthält. Ist nun \(\gamma\) eine beliebige Zahl, so hat man, da unter den Zahlen (7.) \(n\) linear unabhängige vorkommen, zunächst eine Gleichung
\[\gamma=c_1\alpha_1+\cdots+c_m\alpha_m, \tag{8.}\]
in der auch negative Koeffizienten vorkommen können. Da aber nach unserer Voraussetzung eine Gleichung
\[ 0=a_1\alpha_1+\cdots+a_m\alpha_m \]
mit lauter positiven Koeffizienten besteht, so erhalten wir, wenn wir diese Gleichung mit einer hinreichend großen positiven Zahl multipliziert zu (8.) addieren, eine neue Darstellung von \(\gamma\) mit lauter positiven Koeffizienten. \(\gamma\) ist also in \(\overline{\mathrm B}\) enthalten, und \(\overline{\mathrm B}\) umfaßt den ganzen Raum. Daraus folgt, \NFolio{14}{14}daß \(\mathrm B\) total unbeschränkt (§ 11), also allseitig ist. Daher ist auch das \(\mathrm B\) enthaltende Strahlsystem \(\mathrm A\) allseitig.

Setzen wir andererseits \(\mathrm A\) als allseitiges Strahlsystem voraus, so umfaßt \(\overline{\mathrm A}\) alle Punkte. Da nicht alle Strahlen von \(\mathrm A\) in einer Ebene liegen, so kann man unter ihnen \(n\) linear unabhängige
\[ \alpha_1,\ldots \alpha_n \]
finden. Bildet man mittels positiver Koeffizienten \(a\) eine Zahl
\[\delta=a_1\alpha_1+\cdots+a_n\alpha_n, \tag{9.}\]
so ist \(\delta\ne0\), \(-\delta\), wie jede Zahl, in \(\overline{\mathrm A}\) enthalten und daher nach § 10,4. aus nicht mehr als \(n+1\), nach § 10,1. sogar aus \(r\leq n\) Zahlen
\[ \alpha_{n+1},\ldots \alpha_{n+r} \]
des Systems \(\mathrm A\), die natürlich \(\ne0\) angenommen werden können, mittels positiver Koeffizienten komponierbar. Man hat also eine Gleichung
\[-\delta=a_{n+1}\alpha_{n+1}+\cdots+a_{n+r}\alpha_{n+r}\qquad(a_{n+1}>0,\ldots a_{n+r}>0), \tag{10.}\]
und erhält aus (9.) und (10.) die zu beweisende Relation
\[ a_1\alpha_1+\cdots+a_{n+r}\alpha_{n+r}=0\qquad(a_1>0,\ldots a_{n+r}>0) \]
zwischen den Strahlen \(\alpha_1,\ldots \alpha_{n+r}\). Da hierbei \(n+r\leq2n\) ist, so ist auch gezeigt, daß die in unserem Satze mit \(m\) bezeichnete Zahl \(\leq2n\) angenommen werden kann. Damit ist Satz 1. bewiesen. --- Da die Strahlen \(\alpha_1,\ldots \alpha_{n+r}\) nach diesem Satze selbst schon ein allseitiges System bilden, in jedem allseitigen System also ein solches von nicht mehr als \(2n\) Strahlen enthalten ist, so kann ein irreduzibles allseitiges System aus höchstens \(2n\) Strahlen bestehen. Daß es mindestens \(n+1\) Strahlen enthalten muß, folgt daraus, daß aus \(n\) Zahlen, wenn keine negativen Koeffizienten zugelassen werden, nicht alle Zahlen komponierbar sind, also \(n\) Strahlen kein allseitiges System bilden können. Ein allseitiges System von \(n+1\) Strahlen ist daher notwendig irreduzibel. Man sieht auch sofort, wie man ein solches System konstruieren kann: Man wähle \(\alpha_1,\ldots \alpha_n\) linear unabhängig und \(n+1\) beliebige positive Zahlen \(a_0,a_1,\ldots a_n\), bestimme sodann \(\alpha_0\) aus der Gleichung
\[ a_0\alpha_0+a_1\alpha_1+\cdots+a_n\alpha_n=0; \]
dann ist das System der \(n+1\) Strahlen \(\alpha_0,\alpha_1,\ldots \alpha_n\) allseitig. --- Ein irreduzibles allseitiges Strahlsystem von \(2n\) Elementen wird von \(n\) Gegenstrahlenpaaren \NFolio{14}{15}\[ \begin{array}{llll} \alpha_1,&\alpha_2,&\ldots&\alpha_n,\\ \beta_1=-\alpha_1,&\beta_2=-\alpha_2,&\ldots&\beta_n=-\alpha_n \end{array} \]
gebildet, vorausgesetzt, daß sie nicht alle in einer Ebene liegen. Denn unter dieser Voraussetzung sind \(\alpha_1,\ldots \alpha_n\) linear unabhängig und, da
\[ \alpha_1+\cdots+\alpha_n+\beta_1+\cdots+\beta_n=0 \]
ist, ist das System nach Satz 1. allseitig. Läßt man aber einen Strahl fort, so liegt sein Gegenstrahl auf der einen Seite der Ebene \(\Lambda\), die man durch die übrigen Strahlen legen kann, während auf der anderen Seite von \(\Lambda\) jetzt kein Strahl mehr gelegen ist. Das System der \(2n\) Strahlen ist also irreduzibel.

Wir fassen diese Ergebnisse noch einmal in dem Satze zusammen:

2. \emph{In jedem allseitigen Strahlsystem (auch in jedem, das unendlich viele Strahlen enthält) ist wenigstens \emph{ein} irreduzibles enthalten. Ein solches besteht aus wenigstens \(n+1\) und höchstens \(2n\) Strahlen; und es gibt irreduzible allseitige Strahlsysteme aus \(n+1\) und solche aus \(2n\) Strahlen.}

Wir fügen noch den folgenden Satz hinzu:

3. \emph{Wenn ein allseitiges Strahlsystem \(\Gamma\) kein (irreduzibles) allseitiges Strahlsystem von weniger als \(2n\) Elementen enthält, so besteht es aus \(n\) Paaren von Gegenstrahlen.}

\emph{Beweis:} Es erfülle das Strahlsystem \(\Gamma\) die Voraussetzungen des Satzes 3. und habe den Nullpunkt zum Ursprung. Nach Satz 2. ist dann in \(\Gamma\) ein irreduzibles allseitiges aus \(2n\) Strahlen bestehendes Strahlsystem \(\mathrm A\) enthalten. Wir bezeichnen mit \(\alpha_1,\ldots \alpha_n\) \(n\) linear unabhängige Strahlen aus \(\mathrm A\), die übrigen mit \(\alpha_{n+1},\ldots \alpha_{2n}\) und setzen \(-\alpha_{n+k}=\beta_k\) \((k=1,\ldots n)\). Wir bezeichnen ferner mit \(\mathrm A_1\) bzw. \(\mathrm B_1\) die Menge aller Punkte
\[ c_1\alpha_1+\cdots+c_n\alpha_n\quad\hbox{bzw.}\quad c_1\beta_1+\cdots+c_n\beta_n \]
mit positiven (nicht verschwindenden) Koeffizienten \(c\). Die Punktmengen \(\mathrm A_1\) und \(\mathrm B_1\) sind konvex, und \(\mathrm A_1\) ist \(n\)-dimensional. Es sei jetzt
\[\gamma=c_1\alpha_1+\cdots+c_n\alpha_n \tag{11.}\]
ein beliebiger Punkt aus \(\mathrm A_1\). \(\gamma\) ist \(\ne0\) und, da \(\mathrm A\) allseitig ist, so läßt sich \(-\gamma\) aus \(n\) oder weniger als \(n\) von den Zahlen \(\alpha_1,\ldots \alpha_{2n}\) mittels positiver Koeffizienten komponieren. Wir haben also eine Gleichung
\[-\gamma=c_{n+1}\gamma_1+\cdots+c_{n+r}\gamma_r\qquad(c_{n+1}>0,\ldots c_{n+r}>0), \tag{12.}\]
wobei die Zahlen \(\gamma_1,\ldots \gamma_r\) unter den Zahlen \(\alpha_1,\ldots \alpha_{2n}\) vorkommen und \(r\leq n\) ist. Aus (11.), (12.) folgt \NFolio{14}{16}\[ c_1\alpha_1+\cdots+c_n\alpha_n+c_{n+1}\gamma_1+\cdots+c_{n+r}\gamma_r=0 \]
und hieraus nach Satz 1., daß die Strahlen \(\alpha_1,\ldots \alpha_n,\gamma_1,\ldots \gamma_r\) ein allseitiges System bilden. Da dieses aber Teil des irreduziblen Systems \(\mathrm A\) ist, so muß es mit \(\mathrm A\) identisch sein. Wir erhalten also \(r=n\) und dürfen, da über die Reihenfolge der Elemente noch nicht verfügt wurde,
\[ \gamma_1=\alpha_{n+1}=-\beta_1,\ldots \gamma_n=\alpha_{2n}=-\beta_n \]
annehmen. Gleichung (12.) geht jetzt über in
\[ \gamma=c_{n+1}\beta_1+ \cdots+c_{2n}\beta_n, \]
und dies zeigt, daß \(\gamma\) der Punktmenge \(\mathrm B_1\) angehört. Somit ist \(\mathrm A_1\) Teil von \(\mathrm B_1\), daher auch \(\mathrm B_1\) \(n\)-dimensional, und wir können jetzt in genau derselben Weise zeigen, daß \(\mathrm B_1\) in \(\mathrm A_1\) enthalten, also \(\mathrm A_1=\mathrm B_1\) ist.

Jede beliebige Zahl \(\gamma\) läßt sich in der Form
\[ \gamma=a_1\alpha_1+\cdots+a_n\alpha_n, \]
ebenso in der Form
\[ \gamma=b_1\beta_1+\cdots+b_n\beta_n \]
darstellen, wenn die Koeffizienten keiner Beschränkung unterworfen werden. Beide Darstellungen sind eindeutig bestimmt. Wenn in der einen die Koeffizienten sämtlich positiv ausfallen, so gehört \(\gamma\) zu \(\mathrm A_1=\mathrm B_1\), und die Koeffizienten in der andern Darstellung sind ebenfalls sämtlich positiv. --- Es sei jetzt
\[ \gamma'=a'_1\alpha_1+\cdots+a'_n\alpha_n=b'_1\beta_1+\cdots+b'_n\beta_n \]
eine beliebige Zahl aus \(\mathrm A_1=\mathrm B_1\), also \(a'_i>0\), \(b'_i>0\) \((i=1,\ldots n)\),
\[ \gamma=a_1\alpha_1+\cdots+a_n\alpha_n=b_1\beta_1+\cdots+b_n\beta_n \]
eine ganz beliebige Zahl. Dann ergibt sich für jedes \(x\)
\[ \gamma'+x\gamma=(a'_1+xa_1)\alpha_1+ \cdots+(a'_n+xa_n)\alpha_n=(b'_1+xb_1)\beta_1+ \cdots+(b'_n+xb_n)\beta_n. \]
Ist ein Koeffizient \(b_i\) negativ, so wird für großes positives \(x\) auch \(b'_i+xb_i<0\), und es können also nicht alle Koeffizienten \(a'_k+xa_k\) positiv sein. Aus \(a'_k+xa_k\leq0\) folgt aber \(a_k<0\); d. h. es muß auch ein negativer Koeffizient \(a_k\) vorkommen. Betrachten wir jetzt eine Zahl
\[\gamma_1=a_1\alpha_1+\cdots+a_k\alpha_k=b_1\beta_1+ \cdots+b_n\beta_n, \tag{13.}\]
wo \(a_1>0,\ldots a_k>0\), \(a_{k+1}=0,\ldots a_n=0\), so kann kein Koeffizient \(b\) negativ ausfallen. Das gilt auch, wenn wir die Zahlen \(\alpha_1,\ldots \alpha_k\) selbst in der Form
\[\alpha_i=c_{i1}\beta_1+ \cdots+c_{in}\beta_n\qquad(i=1,\ldots k) \tag{14.}\]
darstellen. Die Zahlen \(\alpha_1,\ldots \alpha_k\) sind linear unabhängig; daher müssen in den Gleichungen (14.) insgesamt wenigstens \(k\) Zahlen \(\beta\) wirklich (d. h. \NFolio{14}{17}mit nicht verschwindenden, also positiven Koeffizienten) auftreten. Da wir nun Gleichung (13.) aus den Gleichungen (14.) erhalten können, indem wir diese mit den positiven Zahlen \(a_1,\ldots a_k\) multiplizieren und addieren, so muß in (13.) die Anzahl \(l\) der positiven Koeffizienten \(b_i\) größer oder gleich \(k\) sein. Da sich in gleicher Weise \(k\geq l\) nachweisen läßt, so muß \(k=l\) sein. Dies, auf den Fall \(k=1\) angewandt, zeigt, daß jede der Zahlen \(\alpha_i\) mit einer der Zahlen \(\beta_i\) bis auf einen positiven Faktor übereinstimmt. Die Strahlen \(\alpha_1,\ldots \alpha_n\) sind also bis auf die Reihenfolge mit den Strahlen \(\beta_1=-\alpha_{n+1},\ldots \beta_n=-\alpha_{2n}\) identisch, und damit ist gezeigt, daß sich das System \(\mathrm A\) aus \(n\) Paaren von Gegenstrahlen zusammensetzt.

Es sei jetzt \(\delta\) irgendein nicht zu \(\mathrm A\) gehöriger Strahl vom Ursprung 0,
\[ \delta=a_1\alpha_1+\cdots+a_n\alpha_n. \]
Dann ist die Anzahl \(k\) der nicht verschwindenden Koeffizienten \(a\) größer oder gleich 2. Wir wollen \(a_1\ne0,\ldots a_k\ne0\) annehmen, was unbeschadet der Allgemeinheit zulässig ist, ferner \(|a_i|=c_i\) \((i=1,\ldots k)\) und \(\alpha_i=\gamma_i\) oder \(=-\gamma_i\) \((i=1,\ldots n)\) setzen, je nachdem \(a_i\geq0\) oder \(<0\) ist. Dann ergibt sich
\[ \delta=c_1\gamma_1+\cdots+c_k\gamma_k. \]
Hier sind die Koeffizienten \(c_1,\ldots c_k\) sämtlich \(>0\) und
\[ \gamma_1,\ldots \gamma_n, -\gamma_1,\ldots -\gamma_n \]
sind in neuer Bezeichnung wieder die \(2n\) Strahlen von \(\mathrm A\). Wählen wir, falls \(k<n\) ist, noch \(n-k\) beliebige positive Zahlen \(c_{k+1},\ldots c_n\), so wird
\[ \delta+c_{k+1}\gamma_{k+1}+ \cdots+c_n\gamma_n+c_1\cdot(-\gamma_1)+ \cdots+c_n\cdot(-\gamma_n)=0, \]
und aus dieser Gleichung folgt nach Satz 1., daß die \(2n-k+1\) Strahlen
\[ \delta, \gamma_{k+1},\ldots \gamma_n, -\gamma_1,\ldots -\gamma_n \]
ein allseitiges Strahlsystem bilden. Bis auf \(\delta\) gehören alle diese Strahlen zu \(\mathrm A\), also auch zu \(\Gamma\). Gehörte auch \(\delta\) zu \(\Gamma\), so enthielte \(\Gamma\) ein allseitiges Strahlsystem von \(2n-k+1\) d. h. von weniger als \(2n\) Elementen. Da dies gegen die Voraussetzung ist, so ist hiermit gezeigt, daß ein nicht in \(\mathrm A\) enthaltener Strahl \(\delta\) auch nicht zu \(\Gamma\) gehören kann. Mithin ist \(\Gamma=\mathrm A\), und damit ist Satz 3. bewiesen\footnote{Eine synthetische Ableitung aller irreduziblen Strahlsysteme in den Fällen \(n=2\) und \(n=3\) s. a. a. O., S. 9--17.}.

§ 21. \emph{Relativ allseitige Strahlsysteme.}

Ein Strahlsystem \(\mathrm A\) mit dem Ursprung \(\omega\) soll \emph{relativ allseitig} heißen, wenn wenigstens eine durch \(\omega\) gehende lineare (mindestens eindimensionale\NFolio{14}{18}) Mannigfaltigkeit \(\Lambda\) von solcher Art existiert, daß zu jeder Seite einer jeden durch \(\omega\) gehenden, aber \(\Lambda\) nicht enthaltenden Ebene wenigstens ein in \(\Lambda\) enthaltener Strahl des Systems \(\mathrm A\) liegt. Wollen wir es genauer bezeichnen, so sagen wir, daß \(\mathrm A\) \emph{innerhalb \(\Lambda\) allseitig} ist. Jedes allseitige Strahlsystem gilt auch als relativ allseitig; denn die \(\Lambda\) auferlegten Bedingungen sind bei einem solchen System erfüllt, wenn man für \(\Lambda\) den ganzen Raum nimmt. --- Relativ allseitig ist insbesondere jedes Strahlsystem, das zwei Gegenstrahlen enthält. --- Ist \(\omega_1+\mathrm A\) ein Strahlsystem höherer Stufe, und sind \(\omega_1\) und \(\omega_2\) Ursprungspunkte, so ist \(\omega_1+\mathrm A=\omega_2+\mathrm A\) (§ 18.), woraus zu ersehen ist, daß es für die Entscheidung der Frage, ob ein Strahlsystem relativ allseitig ist oder nicht, gleichgültig ist, welchen Ursprungspunkt man zugrunde legt.

Wenn das Strahlsystem \(\mathrm A\) innerhalb der \(r\)-dimensionalen Mannigfaltigkeit \(\Lambda\) allseitig ist, so ist auch derjenige Teil \(\mathrm B\) von \(\mathrm A\), der in die Mannigfaltigkeit \(\Lambda\) fällt, innerhalb \(\Lambda\) allseitig. Eine durch den Ursprung \(\omega\) gehende, \(\Lambda\) nicht enthaltende Ebene \(\mathrm M\) schneidet \(\Lambda\) in einer linearen Mannigfaltigkeit \(\mathrm M_1\) von \(r-1\) Dimensionen; ebenso kann jede in \(\Lambda\) gelegene durch \(\omega\) gehende \((r-1)\)-dimensionale Mannigfaltigkeit \(\mathrm M_1\) als Schnitt von \(\Lambda\) und einer Ebene \(\mathrm M\) erhalten werden. Zwei Punkte oder zwei von \(\omega\) ausgehende Strahlen, die \(\Lambda\) angehören, liegen zu verschiedenen Seiten von \(\mathrm M_1\), wenn sie zu verschiedenen Seiten von \(\mathrm M\) liegen, und umgekehrt. Für das in \(\Lambda\) gelegene und innerhalb \(\Lambda\) allseitige Strahlsystem \(\mathrm B\) müssen daher die Sätze gelten, die im vorigen Paragraphen für allseitige Strahlsysteme bewiesen wurden; nur ist der Raum \(\mathrm P\) überall durch \(\Lambda\) und \(n\) durch \(r\) zu ersetzen. Insbesondere gilt also die Gleichung \(\overline{\mathrm B}=\Lambda\). Ferner müssen --- wenn wir wieder 0 als Ursprung annehmen --- in \(\mathrm B\) endlichviele Strahlen \(\beta_1,\ldots \beta_m\) existieren, unter denen wenigstens \(r\) linear unabhängig sind, und zwischen denen eine Relation \(c_1\beta_1+ \cdots+c_m\beta_m=0\) mit lauter positiven Koeffizienten besteht. Damit ist zugleich die Notwendigkeit der im folgenden Satze angegebenen Bedingung dargetan:

1. \emph{Damit ein Strahlsystem \(\mathrm A\) vom Ursprung 0 relativ allseitig sei, ist notwendig und hinreichend, daß \(\mathrm A\) ein endliches System von Strahlen}
\[ \alpha_1,\alpha_2,\ldots \alpha_m \]
\emph{enthält, zwischen denen eine Relation \(c_1\alpha_1+ \cdots+c_m\alpha_m=0\) mit lauter positiven Koeffizienten besteht.}

\NFolio{14}{19}Zufolge § 10,2. kann man noch vorschreiben, daß \(m\leq n+1\) sein soll. --- Um zu zeigen, daß die angegebene Bedingung hinreichend ist, nehmen wir an, es befinden sich unter den Zahlen \(\alpha_1,\alpha_2,\ldots \alpha_m\) \(r\) und nicht mehr linear unabhängige. Die Zahlen \(\alpha_1,\ldots \alpha_m\) bilden dann die Basis eines \(r\)-dimensionalen Moduls \(\mathrm M\), und es folgt genau wie beim Beweise des Satzes § 20,1., daß sich jede Zahl dieses Moduls aus \(\alpha_1,\ldots \alpha_m\) mittels positiver Koeffizienten komponieren läßt, daß daher die Strahlen \(\alpha_1,\ldots \alpha_m\) ein innerhalb \(\mathrm M\) allseitiges System bilden, mithin \(\mathrm A\) relativ einseitig\Sic{14-3} ist.

Wenn ein Strahlsytem\Sic{14-4} \(\mathrm A\) innerhalb einer (durch seinen Ursprung gehenden) linearen Mannigfaltigkeit \(\Lambda\) allseitig ist, so kann eine durch den Ursprung gehende, \(\Lambda\) nicht enthaltende Ebene nicht Stützebene von \(\mathrm A\) sein. Da ferner die durch \(\Lambda\) gehenden Ebenen Strahlen aus \(\mathrm A\) enthalten, so folgt: \emph{Ein relativ allseitiges Strahlsystem besitzt keine von Strahlen freie Stützebene.} Es ist nun von Wichtigkeit, daß bei Beschränkung auf \emph{abgeschlossene} Strahlsysteme auch die Umkehrung gilt:

2. \emph{Wenn ein abgeschlossenes Strahlsystem \(\mathrm A\) keine von Strahlen freie Stützebene besitzt, so ist es relativ allseitig.}

\emph{Beweis:} Wenn \(\mathrm A\) keine Stützebene besitzt, so ist \(\mathrm A\) allseitig. Es ist also nur der Fall zu erörtern, daß Stützebenen wohl existieren, aber in jeder Stützebene wenigstens ein Strahl aus \(\mathrm A\) liegt. Wir nehmen 0 als Ursprung von \(\mathrm A\) an und bezeichnen mit \(\mathrm A_0\) den Durchschnitt von \(\mathrm A\) mit der Einheitskugel (das System der Richtungen der Strahlen von \(\mathrm A\)). \(\mathrm A_0\) ist absolut beschränkt und, wie \(\mathrm A\), abgeschlossen. --- Wir betrachten jetzt Systeme von (endlichvielen) Zahlen in bestimmter Anordnung
\[\beta_1,\beta_2,\ldots \beta_r, \tag{15.}\]
die den folgenden Bedingungen genügen:
\Li{1)}{\emph{die Zahlen \(\beta_1,\ldots \beta_r\) sind linear unabhängig;}}
\Li{2)}{\emph{es gibt in \(\mathrm A_0\) wenigstens eine Zahl \(\alpha\), für welche die Produkte}
\[\beta_1\alpha,\ldots \beta_r\alpha \tag{16.}\]
\emph{sämtlich verschwinden;}}
\Li{3)}{\emph{wenn es in \(\mathrm A_0\) Zahlen \(\alpha\) gibt, für welche die Produkte (16.) nicht sämtlich verschwinden, so hat für jede solche Zahl \(\alpha\) das erste nicht verschwindende Produkt einen negativen Wert.}}

\NFolio{14}{20}Man sieht zunächst, daß es Systeme dieser Art wirklich gibt. Denn wenn \(\beta_1\) eine Richtung bezeichnet, nach welcher \(\mathrm A\) beschränkt ist, so ist \(\beta_1\xi=0\) die Gleichung der Stützebene in Richtung \(\beta_1\), für jede Zahl \(\alpha\) aus \(\mathrm A_0\) wird \(\beta_1\alpha\leq0\), und es wird \(\beta_1\alpha=0\), wenn man für \(\alpha\) die Richtung eines in die Stützebene fallenden Strahles einsetzt. Die Zahl \(\beta_1\) bildet also für sich ein den Bedingungen 1), 2), 3) genügendes System. --- Man sieht ferner, daß die Anzahl \(r\) der Elemente eines solchen Systems \(<n\) sein muß, weil für \(r=n\) die Bedingungen 1), 2) nicht miteinander verträglich sind. --- Es stelle jetzt (15.) irgendein den Bedingungen 1), 2), 3) genügendes System dar, es bezeichne \(\mathrm A_k\) \((k=1,\ldots r)\) das System derjenigen Zahlen aus \(\mathrm A_0\), welche den Gleichungen
\[ \beta_1\xi=0, \beta_2\xi=0,\ldots \beta_k\xi=0 \]
genügen, \(\delta\) irgendeine aus \(\beta_1, \beta_2,\ldots \beta_k\) nicht komponierbare Zahl. Die Systeme \(\mathrm A_k\) sind als Durchschnitte abgeschlossener Punktmengen selbst abgeschlossen und als Teile des absolut beschränkten Systems \(\mathrm A_0\) selbst absolut beschränkt. Wenn daher die komplexe Veränderliche \(\xi\) eines der Systeme \(\mathrm A_k\) \((k=0,1,\ldots r)\) durchläuft, so ist die stetige Funktion \(\delta\xi\) beschränkt und erreicht ihre obere Grenze. Wird die obere Grenze von \(\delta \mathrm A_k\) mit \(g_k\) bezeichnet, so ist
\[ g_0\geq g_1\geq \cdots \geq g_r, \]
da jedes System in der Reihe \(\mathrm A_0,\mathrm A_1,\ldots \mathrm A_r\) das folgende enthält. --- Unser nächstes Ziel ist nun, zu beweisen, daß \(g_r\geq0\) sein muß. Wir führen diesen Beweis durch Induktion, nehmen also an, daß entweder \(r=1\) ist, oder daß \(r>1\) und der Beweis für jedes den Bedingungen 1), 2), 3) genügende System von weniger als \(r\) Zahlen bereits geführt ist. Ferner verfahren wir indirekt; wir nehmen also an, es wäre \(g_r<0\), etwa
\[ g_r=-2p, \qquad p>0. \]
Wir bezeichnen dann mit \(\Gamma\) das System aller derjenigen Zahlen aus \(\mathrm A_{r-1}\), welche der Bedingung \(\delta\xi\geq-p\) genügen. Das System \(\Gamma\) kann leer ausgehen; wenn es aber nicht leer ist, so stellt es (als Durchschnitt des durch die Ungleichung \(\delta\xi\geq-p\) definierten Halbraums mit \(\mathrm A_{r-1}\)) eine abgeschlossene und absolut beschränkte Punktmenge dar, die keinen Punkt mit \(\mathrm A_r\) gemein hat. Für jede Zahl \(\xi\) aus \(\Gamma\) wird (im Falle \(r>1\)), da sie zu \(\mathrm A_{r-1}\), nicht aber zu \(\mathrm A_r\) gehört,
\[ \beta_1\xi=0,\ldots \beta_{r-1}\xi=0, \]
\NFolio{14}{21}dagegen \(\beta_r\xi\ne0\) und darum nach 3)
\[ \beta_r\xi<0. \]
Dies letzte gilt auch im Falle \(r=1\). Hieraus, und weil \(\Gamma\) abgeschlossen und absolut beschränkt ist, folgt, daß \(\beta_r\Gamma\) eine negative obere Grenze hat. Wir bezeichnen sie mit \(-h\); ferner mit \(q\) eine Zahl, die, wenn \(m\) die obere Grenze von \(\delta\Gamma\) ist, der Bedingung \(q>\frac{|m|}{h}\), wenn \(\Gamma\) leer ist, der Bedingung \(q\geq0\) genügen soll, im übrigen aber willkürlich zu wählen ist. Betrachten wir nun den Ausdruck
\[ (\delta+q\beta_r)\xi, \]
worin wir \(\xi\) die Menge \(\mathrm A_{r-1}\) durchlaufen lassen. Dann ist (im Falle \(r>1\)) \(\beta_1\xi=0,\ldots \beta_{r-1}\xi=0\), also zufolge der Bedingung 3) stets \(\beta_r\xi\leq0\). Dies gilt wiederum auch im Falle \(r=1\). Ist ferner \(\xi\) Element von \(\Gamma\), so ist \(\delta\xi\leq m\leq |m|\), \(\beta_r\xi\leq -h\)
\[ (\delta+q\beta_r)\xi\leq |m|-qh<|m|-\frac{|m|}{h}h=0, \]
also \((\delta+q\beta_r)\xi<0\). Ist \(\xi\) kein Element von \(\Gamma\), so ist \(\delta\xi<-p\), \(\beta_r\xi\leq0\), also ebenfalls \((\delta+q\beta_r)\xi<0\). Somit hat, wenn wir
\[ \delta+q\beta_r=\delta' \]
setzen, \(\delta'\mathrm A_{r-1}\) eine negative obere Grenze. Im Falle \(r=1\) ist das unmöglich, da sonst die Gleichung \(\delta'\xi=0\) eine Stützebene von \(\mathrm A\) darstellen würde, die keinen Strahl enthielte. Somit ist die behauptete Ungleichung \(g_r\geq0\) für den Fall \(r=1\) bewiesen. Ist aber \(r>1\), so stellen die Zahlen
\[ \beta_1,\ldots \beta_{r-1} \]
ein System dar, welches ebenfalls den Bedingungen 1), 2), 3) genügt. Dann aber kann, da \(\delta'=\delta+q\beta_r\) nicht aus \(\beta_1,\ldots \beta_r\), also a fortiori nicht aus \(\beta_1,\ldots \beta_{r-1}\) komponierbar ist, \(\delta'\mathrm A_{r-1}\) keine negative obere Grenze haben, weil unsere Behauptung für den Fall \(r-1\) als bewiesen anzusehen ist. Damit ist die Ungleichung \(g_r\geq0\) bewiesen.

Ist \(g_r=0\), so nimmt \(\delta\xi\), wenn \(\xi\) das System \(\mathrm A_r\), also alle diejenigen Zahlen aus \(\mathrm A_0\) durchläuft, für welche \(\beta_1\xi,\ldots \beta_r\xi\) verschwinden, wenigstens einmal den Wert 0 aber niemals einen positiven Wert an. Hieraus, und weil \(\beta_1,\ldots \beta_r,\delta\) linear unabhängig sind, folgt, daß diese \(r+1\) Zahlen ebenfalls den Bedingungen 1), 2), 3) genügen. --- Wir wollen aber jetzt annehmen, daß das System \(\beta_1,\ldots \beta_r\) schon ein solches mit möglichst vielen Elementen sei. Dann muß also \(g_r>0\) sein. Bezeichnet \NFolio{14}{22}jetzt \(\mathrm M\) den Modul mit der Basis \(\beta_1,\ldots \beta_r\), \(\mathrm N\) den zu \(\mathrm M\) komplementären Modul, \(\Lambda\) eine Ebene durch den Nullpunkt, die den Modul \(\mathrm N\) nicht enthält, so wird \(\Lambda\) durch eine Gleichung \(\delta\xi=0\) dargestellt, wo \(\delta\) (also auch \(-\delta\)) nicht aus \(\beta_1,\ldots \beta_r\) komponierbar ist. Es gibt daher in \(\mathrm A_r\) ein Element \(\alpha_1\), für welches \(\delta\alpha_1>0\) ist, ebenso ein Element \(\alpha_2\), für welches \(-\delta\alpha_2>0\) ist. Nun ist \(\mathrm A_r\) der Durchschnitt von \(\mathrm A_0\) und \(\mathrm N\); \(\alpha_1\) und \(\alpha_2\) sind also die Richtungen zweier in \(\mathrm N\) gelegener Strahlen aus \(\mathrm A\), und diese Strahlen liegen zu beiden Seiten der Ebene \(\Lambda\). Mithin ist \(\mathrm A\) innerhalb \(\mathrm N\) allseitig, also ein relativ allseitiges Strahlsystem. --- Somit ist Satz 2. bewiesen.

Es sei \(\mathrm A\) eine beliebige Punktmenge, \(\omega\) ein nicht zu \(\mathrm A\) gehöriger Punkt. Wir setzen \(\mathrm A=\omega+\mathrm A_1\) und bezeichnen mit \(\mathrm B=\omega+\mathrm B_1\) das kleinste \(\mathrm A\) enthaltende Strahlsystem vom Ursprung \(\omega\). Dann ist \(\mathrm B_1\) das kleinste \(\mathrm A_1\) enthaltende Strahlsystem vom Ursprung 0, und die Strahlen dieses Systems werden durch die Zahlen von \(\mathrm A_1\) (unter denen keine 0 ist) bezeichnet. Eine zwischen Zahlen \(\alpha_1,\ldots \alpha_m\) aus \(\mathrm A_1\) bestehende Gleichung
\[ c_1\alpha_1+ \cdots+c_m\alpha_m=0 \]
mit positiven Koeffizienten würde der Ausdruck dafür sein, daß \(\mathrm B_1\), also auch \(\mathrm B\) relativ allseitig ist (Satz 1.), sie stellte aber, da wir ja die Summe der Koeffizienten \(=1\) machen können, die Bedingung dafür dar, daß 0 zu \(\overline{\mathrm A}_1\), also \(\omega\) zu \(\overline{\mathrm A}\) gehört. So folgt:

3. \emph{Die kleinste eine Punktmenge \(\mathrm A\) enthaltende konvexe Punktmenge \(\overline{\mathrm A}\) besteht aus allen Punkten von \(\mathrm A\) und denjenigen Punkten \(\omega\), für welche das kleinste \(\mathrm A\) enthaltende Strahlsystem vom Ursprung \(\omega\) relativ allseitig ist.}

Es sei jetzt \(\omega\) ein nicht zu \(\overline{\mathrm A}\) gehöriger Punkt, also das kleinste \(\mathrm A\) enthaltende Strahlsystem \(\mathrm B\) vom Ursprung \(\omega\) nicht relativ allseitig. Setzen wir jetzt \(\mathrm A\) als abgeschlossen und absolut beschränkt voraus, so ist \(\mathrm B\) abgeschlossen (§ 17), und man kann (Satz 2.) durch \(\omega\) eine Stützebene \(\Lambda\) von \(\mathrm B\) legen, die keinen Strahl von \(\mathrm B\), also keinen Punkt von \(\mathrm A\) enthält. Ist \(\alpha\) ein Punkt aus \(\mathrm A\), dessen Abstand von \(\Lambda\) ein Minimum wird, so begrenzt die durch \(\alpha\) gehende zu \(\Lambda\) parallele Ebene einen Halbraum, der \(\mathrm A\), also auch \(\overline{\mathrm A}\), nicht aber \(\omega\) enthält. \(\omega\) gehört also auch nicht zu \(\overline{\mathrm A}'\), und es wird also \(\overline{\mathrm A}=\overline{\mathrm A}'\). Mithin:

4. \emph{Ist \(\mathrm A\) eine abgeschlossene und absolut beschränkte Punktmenge, so ist auch \(\overline{\mathrm A}\) abgeschlossen.}

In ähnlicher Weise zeigen wir:

5. \emph{Ist \(\mathrm A\) ein abgeschlossenes Strahlsystem und nicht relativ allseitig, so ist auch \(\overline{\mathrm A}\) abgeschlossen.}

\NFolio{14}{23}Beim Beweise nehmen wir 0 als Ursprung von \(\mathrm A\) an und legen durch 0 eine Stützebene \(\Lambda\), die keinen Strahl aus \(\mathrm A\) also auch keinen Punkt des Systems \(\mathrm A_0\) enthält, das die Richtungen der Strahlen von \(\mathrm A\) umfaßt. \(\mathrm A_0\) ist abgeschlossen und absolut beschränkt; dasselbe gilt von \(\overline{\mathrm A}_0\). Ist \(\alpha\) ein Punkt aus \(\mathrm A_0\), dessen Abstand von \(\Lambda\) ein Minimum ist, so schließen wir, wie beim vorigen Beweise, daß die durch \(\alpha\) gehende zu \(\Lambda\) parallele Ebene einen Halbraum begrenzt, der \(\mathrm A_0\), also auch \(\overline{\mathrm A}_0\), aber nicht den Nullpunkt enthält. Hiernach ist das kleinste \(\overline{\mathrm A}_0\) enthaltende Strahlsystem \(\mathrm B\) vom Ursprung 0 abgeschlossen und konvex. \(\mathrm B\) enthält \(\mathrm A_0\), also auch \(\mathrm A\) und \(\overline{\mathrm A}\). Andererseits muß jedes konvexe \(\mathrm A\) enthaltende Strahlsystem auch \(\mathrm A_0\), also auch \(\overline{\mathrm A}_0\), also auch \(\mathrm B\) enthalten. Somit ist \(\mathrm B\) in \(\overline{\mathrm A}\) enthalten, und es wird daher \(\mathrm B=\overline{\mathrm A}\). Da \(\mathrm B\) abgeschlossen ist, ist 5. bewiesen.

Um zu zeigen, daß in Satz 4. die Worte „und absolut beschränkt“ nicht fortgelassen werden dürfen, (falls \(n>1\)), betrachten wir eine abgeschlossene, aber nicht absolut beschränkte Punktmenge \(\mathrm A\), die aus einer Ebene \(\Lambda\) und einem Punkt \(\omega\) außerhalb \(\Lambda\) besteht. Ist \(\Lambda_1\) die Parallelebene zu \(\Lambda\) durch \(\omega\), so besteht \(\overline{\mathrm A}'\) aus \(\Lambda\), \(\Lambda_1\) und allen Punkten zwischen diesen Ebenen, \(\overline{\mathrm A}\) aber enthält von den Punkten der Ebene \(\Lambda_1\) nur den Punkt \(\omega\), ist also nicht abgeschlossen.

Daß ebensowenig in Satz 5. der Zusatz „und nicht relativ allseitig“ entbehrt werden kann (falls \(n\geq3\) ist), zeigt das folgende Beispiel, dessen geometrische Deutung und genauere Durchrechnung wir dem Leser überlassen. Es seien \(\alpha\) und \(\beta\) zwei zueinander senkrechte Richtungen. Die Punkte \(\xi\), welche wenigstens einer der beiden Ungleichungen
\[ (\alpha+\beta)\xi\geq |\xi|, \qquad (\alpha-\beta)\xi\geq |\xi| \]
genügen, konstituieren ein abgeschlossenes Strahlsystem \(\Gamma\), das aber relativ allseitig ist. Diejenigen Punkte \(\xi\), welche der Gleichung \(\alpha\xi=0\) genügen, aber nicht von der Form \(c\beta\) sind, gehören dann der Punktmenge \(\overline{\Gamma}'\), nicht aber \(\overline{\Gamma}\) an. \(\overline{\Gamma}\) ist also nicht abgeschlossen.

§ 22. \emph{Reihen von entschiedener Divergenz.}

Wir wenden uns jetzt wieder Untersuchungen über Reihen zu und werden dabei Gelegenheit haben, die zuletzt hergeleiteten Resultate anzuwenden. In der Folge bedienen wir uns großer Buchstaben vielfach zur Bezeichnung von Reihen, bei denen auf die Anordnung der Glieder wohl zu achten ist. Kleine Buchstaben bedeuten wie früher einzelne Zahlen.

\NFolio{14}{24}Bedeuten \(A\) und \(B\) zwei Reihen, so soll durch \(A+B\) bzw. \(A-B\) die Reihe bezeichnet werden, die man erhält, indem man die entsprechenden Glieder von \(A\) und \(B\) addiert bzw. subtrahiert; \(pA\) bedeutet die aus \(A\) durch Multiplikation aller Glieder mit \(p\) hervorgehende Reihe. --- Zwei Reihen \(A\), \(B\) sollen \emph{äquivalent} heißen, wenn die Reihe \(A-B\) konvergiert; \emph{eigentlich äquivalent}, wenn \(A-B\) \emph{unbedingt} konvergiert. Man sieht sofort, daß diese Äquivalenzbegriffe die Bedingungen erfüllen, unter denen allein man die Bezeichnung „äquivalent“ einzuführen pflegt. D. h. die Beziehung der (eigentlichen) Äquivalenz ist eine wechselseitige, und wenn zwei Reihen einer dritten (eigentlich) äquivalent sind, so sind sie einander (eigentlich) äquivalent. --- Das Bisherige soll in gleicher Weise für reelle wie für komplexe Reihen und Zahlen gelten. Fortan aber wollen wir wieder in der Bezeichnung Reelles und Komplexes durch lateinische und griechische Buchstaben unterscheiden.

Wir betrachten zunächst eine reelle Reihe \(C\)
\[ c_0+c_1+ \cdots \]
und setzen
\[ c_0+c_1+ \cdots+c_k=s_k\qquad(k=0,1, \ldots). \]
Läßt sich zu jedem reellen \(p\) ein Index \(n\) so bestimmen, daß für \(k>n\) stets \(s_k>p\) (bzw. stets \(s_k<p\)) ist, so wird gesagt, daß die Reihe \(C\) \emph{nach \(+\infty\)} (bzw. \emph{nach \(-\infty\)}) \emph{divergiert}. Wenn \(C\) nach \(+\infty\) bzw. \(-\infty\) divergiert, so gilt dasselbe für jede äquivalente Reihe. Wenn die positiven (negativen) Glieder der Reihe \(C\) eine divergente Reihe bilden, so läßt sich aus ihr in bekannter Weise durch Umordnen der Glieder eine Reihe herstellen, die nach \(+\infty\) (bzw. \(-\infty\)) divergiert. Soll daher \(C\) \emph{unbedingt}, d. h. auch nach jeder Umordnung der Glieder nach \(+\infty\) divergieren, so ist notwendig und hinreichend, daß die positiven Glieder von \(C\) eine divergente, die negativen (falls solche existieren) eine konvergente Reihe bilden. Wenn \(C\) unbedingt nach \(+\infty\) divergiert, so gilt dasselbe für jede zu \(C\) eigentlich äquivalente Reihe.

Eine divergente reelle Reihe ohne negative Glieder soll kurz \emph{positive divergente Reihe} heißen. Eine solche Reihe divergiert unbedingt nach \(+\infty\), ebenso jede zu ihr eigentlich äquivalente Reihe. Wenn andererseits eine Reihe \(C\) unbedingt nach \(+\infty\) divergiert, so ist sie zu der positiven divergenten Reihe, die man erhält, indem man alle negativen Glieder von \(C\) durch Nullen ersetzt, eigentlich äquivalent.

\NFolio{14}{25}Wir sagen, daß die Reihe \(C\) \emph{entschieden nach \(+\infty\) divergiert}, wenn sie einer positiven divergenten Reihe (eigentlich oder uneigentlich) äquivalent ist. Jede Reihe die unbedingt nach \(+\infty\) divergiert, divergiert auch entschieden nach \(+\infty\). Ein Beispiel für die Nichtumkehrbarkeit dieses Satzes ist die Reihe
\[ \frac32-\frac14+\frac36-\frac18+\frac3{10}-\frac1{12}+\cdots. \]
Sie ist der Reihe
\[ \frac12+\frac14+\frac16+\frac18+\frac1{10}+\frac1{12}+\cdots \]
(uneigentlich) äquivalent und hat einen divergenten negativen Bestandteil, divergiert also entschieden aber nicht unbedingt nach \(+\infty\).

Ist die mit \(C\) bezeichnete Reihe
\[ c_1+c_2+\cdots \]
positiv und divergent, \(p\) eine positive Zahl, \(k\) der kleinste Index, für den
\[ s_k=c_1+c_2+\cdots+c_k>p \]
wird, und bezeichnet \(D\) die Reihe
\[ c_1+c_2+\cdots+c_{k-1}+(p-s_{k-1})+0+0+0+\cdots, \]
wobei im Falle \(k=1\) \(s_{k-1}=0\) zu setzen ist, so ist \(C\) zu den positiven Reihen \(C_1=C-D\) und \(C_2=C+D\) äquivalent, und die konvergenten Reihen \(C-C_1\) und \(C-C_2\) haben die Zahlen \(p\) und \(-p\) zur Summe. Man kann daher zu jeder entschieden nach \(+\infty\) divergenten Reihe \(C\) eine solche äquivalente positive Reihe \(C_1\) finden, daß \(C-C_1\) eine beliebig vorgeschriebene Summe hat.

Wir kommen jetzt zu komplexen Reihen. Eine Reihe \(\Gamma\) soll \emph{entschieden divergent in Richtung \(\alpha\)} heißen, wenn sie einer Reihe von der Form \(C\alpha\) äquivalent ist, wo \(C\) entschieden nach \(+\infty\) divergiert. Man hat in diesem Falle eine Gleichung
\[\Gamma=C\alpha+\mathrm B, \tag{17.}\]
wo \(\mathrm B\) konvergiert. Durch Multiplikation mit einer Richtung \(\delta\) erhalten wir aus (17.) die Gleichung \(\Gamma\delta=C\alpha\delta+\mathrm B\delta\), welche zeigt, daß die reelle Reihe \(\Gamma\delta\) zu \(C\alpha\delta\) äquivalent ist, also entschieden nach \(+\infty\) divergiert, wenn \(\angle(\alpha,\delta)<\frac\pi2\) ist, entschieden nach \(-\infty\) divergiert, wenn \(\angle(\alpha,\delta)>\frac\pi2\) ist, und konvergiert, wenn \(\angle(\alpha,\delta)=\frac\pi2\) ist. Da eine Richtung durch diejenigen Richtungen, mit denen sie spitze Winkel bildet, eindeutig bestimmt ist, so folgt hieraus auch, daß eine und dieselbe Reihe nicht nach zwei \NFolio{14}{26}verschiedenen Richtungen entschieden divergieren kann. --- Aus (17.) ergibt sich speziell durch Multiplikation mit \(\alpha\)
\[\Gamma\alpha=C+\mathrm B\alpha, \tag{18.}\]
und wenn man nochmals mit \(\alpha\) multipliziert, \((\Gamma\alpha)\alpha=C\alpha+(\mathrm B\alpha)\alpha\), also wegen (17.)
\[\Gamma-(\Gamma\alpha)\alpha=\mathrm B-(\mathrm B\alpha)\alpha. \tag{19.}\]
Da die Reihen \(\mathrm B\), \(\mathrm B\alpha\), \((\mathrm B\alpha)\alpha\) konvergieren, so drückt (18.) aus, daß \(\Gamma\alpha\) mit \(C\) äquivalent ist, also entschieden nach \(+\infty\) divergiert, während (19.) zeigt, daß \(\Gamma-(\Gamma\alpha)\alpha\) konvergiert. Andererseits gilt für jede Reihe \(\Gamma\), wenn \(\Gamma\alpha=C\), \(\Gamma-(\Gamma\alpha)\alpha=\mathrm B\) gesetzt wird, die Gleichung
\[ \Gamma=C\alpha+\mathrm B. \]
\emph{Es ist also, damit \(\Gamma\) in Richtung \(\alpha\) entschieden divergiert, notwendig und hinreichend, daß \(\Gamma\alpha\) entschieden nach \(+\infty\) divergiert und \(\Gamma-(\Gamma\alpha)\alpha\) konvergiert.}

Es sei \(\Gamma\) eine in Richtung \(\alpha\) entschieden divergente Reihe. Hat man dann zwei Gleichungen \(\Gamma=C\alpha+\mathrm B\), \(\Gamma=C_1\alpha+\mathrm B_1\), wo \(C\), \(C_1\) entschieden nach \(+\infty\) divergieren, \(\mathrm B,\mathrm B_1\) konvergieren, so sind \(C,C_1\) mit \(\Gamma\alpha\), also auch miteinander äquivalent. Bezeichnen \(\beta,\beta_1\) und \(r\) die Summen der konvergenten Reihen \(\mathrm B,\mathrm B_1\) und \(C-C_1\), so folgt aus \(\mathrm B_1=\mathrm B+(C-C_1)\alpha\) die Gleichung \(\beta_1=\beta+r\alpha\). Ist andererseits die Darstellung \(\Gamma=C\alpha+\mathrm B\) und eine reelle Zahl \(r\) gegeben, so kann man, wie oben gezeigt wurde, eine zu \(C\) äquivalente Reihe \(C_1\), von der man noch fordern kann, daß sie positiv sein soll, so finden, daß die Reihe \(C-C_1\) die Summe \(r\) hat. Setzt man dann \(\mathrm B+(C-C_1)\alpha=\mathrm B_1\), so wird \(\Gamma=C_1\alpha+\mathrm B_1\) und \(\beta+r\alpha\) die Summe der Reihe \(\mathrm B_1\). Durchläuft \(r\) die reellen Zahlen, so beschreibt \(\beta+r\alpha\) eine Gerade, deren eine Richtung \(\alpha\) ist. \emph{Zu einer in Richtung \(\alpha\) entschieden divergenten Reihe \(\Gamma\) gehört also eine bestimmte Gerade dieser Richtung. Die Punkte dieser Geraden stellen die Summen derjenigen Reihen \(\mathrm B\) dar, die man erhält, wenn man \(\Gamma\) in der Form \(\Gamma=C\alpha+\mathrm B\) schreibt, wo \(C\) eine positive divergente (oder auch eine entschieden nach \(+\infty\) divergierende), \(\mathrm B\) eine konvergente Reihe bedeutet.}

Wenn nicht nur die Reihe \(\Gamma\) selbst, sondern auch jede aus ihr durch Umstellung hervorgehende Reihe in Richtung \(\alpha\) entschieden divergiert, so sagen wir: \(\Gamma\) \emph{divergiert unbedingt entschieden in Richtung \(\alpha\)}. Hierfür ist, wie aus dem Vorangehenden erhellt, notwendig und hinreichend, \NFolio{14}{27}daß \(C_1=\Gamma\alpha\) bei jeder Anordnung entschieden nach \(+\infty\), mithin unbedingt nach \(+\infty\) divergiert, und daß \(\mathrm B_1=\Gamma-(\Gamma\alpha)\alpha\) bei jeder Anordnung, also unbedingt konvergiert. Zu \(C_1\) läßt sich aber eine eigentlich äquivalente positive divergente Reihe \(C\) finden. Wir erhalten also als eine notwendige aber, wie man sofort sieht, auch hinreichende Bedingung für die unbedingt entschiedene Divergenz der Reihe \(\Gamma\) in Richtung \(\alpha\) das Bestehen einer Gleichung von der Form \(\Gamma=C\alpha+\mathrm B\), wo \(C\) eine positive divergente, \(\mathrm B\) eine unbedingt konvergente Reihe bezeichnet.

\emph{Anmerkung.} Im Vorangehenden wurde der Begriff der entschiedenen Divergenz nach einer Richtung \(\alpha\) eingeführt, während von Divergenz nach der Richtung \(\alpha\) schlechthin nicht die Rede war. Wollte man diesen Begriff einführen, so wäre es naturgemäß, ihn so zu fassen: „Die Reihe
\[ \gamma_0+\gamma_1+\cdots \]
divergiert in Richtung \(\alpha\), wenn die absoluten Werte der Summen
\[ \sigma_k=\gamma_0+\cdots+\gamma_k \]
mit wachsendem \(k\) nach \(+\infty\) divergieren und außerdem die Beziehung
\[ \lim_{k=\infty}\frac{\sigma_k}{|\sigma_k|}=\alpha \]
besteht.“ Man überzeugt sich leicht, daß die nach der früheren Definition in Richtung \(\alpha\) entschieden divergenten Reihen dieser Bedingung genügen. Als unbedingt in Richtung \(\alpha\) divergent würde dann eine Reihe zu bezeichnen sein, die bei jeder Anordnung der Glieder in Richtung \(\alpha\) divergiert. Während aber im reellen Gebiete der Satz gilt, daß jede Reihe, die unbedingt nach \(+\infty\) divergiert auch entschieden nach \(+\infty\) divergiert, braucht eine komplexe unbedingt in Richtung \(\alpha\) divergente Reihe nicht entschieden in Richtung \(\alpha\) zu divergieren, wie die Reihe
\[ (\alpha+\beta)+\left(\frac{\alpha}{\sqrt2}+\frac{\beta}{2}\right)+\left(\frac{\alpha}{\sqrt3}+\frac{\beta}{3}\right)+\cdots \]
zeigt, wo \(\beta\) eine von \(\pm\alpha\) verschiedene Richtung bezeichnet.

§ 23. \emph{Ineinanderschieben von Reihen.}

Die sämtlichen Glieder zweier Reihen \(A,B\) können auf mannigfache Weise zu einer einzigen Reihe \(C\) angeordnet werden. Geschieht dies in der Weise, daß man aus der Reihe \(C\), indem man alle zu \(B\) bzw. alle zu \(A\) gehörigen Glieder streicht, wieder die Reihe \(A\) bzw. \(B\) in ihrer ursprünglichen Anordnung erhält, so sagen wir: „\(C\) ist aus \(A\) und \(B\) durch \emph{Ineinanderschieben}\NFolio{14}{28} entstanden“. Entsprechend ist das Ineinanderschieben von mehr als zwei Reihen zu verstehen.

Ist \(C\) durch Ineinanderschieben zweier (unbedingt) konvergenter Reihen \(A\) und \(B\) entstanden, so ist, wie man sofort sieht, auch \(C\) (unbedingt) konvergent, und zwischen den Summen \(a,b,c\) der Reihen \(A,B,C\) besteht die Beziehung \(c=a+b\). Daraus folgt weiter: Ist \(C\) aus \(A\) und \(B\) durch Ineinanderschieben gebildet, und ersetzt man in \(C\) die Glieder von \(A\) und \(B\) durch die entsprechenden Glieder zweier Reihen \(A_1,B_1\), von denen \(A_1\) zu \(A\), \(B_1\) zu \(B\) (eigentlich) äquivalent ist, so geht auch \(C\) in eine (eigentlich) äquivalente Reihe über. --- Dies gilt im komplexen Gebiet wie im reellen.

Im folgenden betrachten wir ausschließlich Reihen, deren Glieder nach 0 konvergieren. Diese Eigenschaft bleibt beim Ineinanderschieben von Reihen und beim Ersetzen durch äquivalente erhalten.

Es seien mit \(A,B,C\) drei reelle Reihen
\[ a_0+a_1+\cdots,\qquad b_0+b_1+\cdots,\qquad c_0+c_1+\cdots \]
bezeichnet, welche den Bedingungen \(\lim_{k=\infty}a_k=\lim_{k=\infty}b_k=\lim_{k=\infty}c_k=0\) genügen, und es werde \(A\) als positiv divergent, \(B\) als negativ divergent vorausgesetzt. Dann zeigt man durch eine einfache Modifikation des Riemannschen Verfahrens, daß man \(A,B,C\) zu einer konvergenten Reihe mit vorgeschriebener Summe \(s\) ineinanderschieben kann: Man beginne mit \(c_0\), lasse, je nachdem \(c_0\leq s\) oder \(>s\) ist, erst eine Gruppe von Gliedern \(a\) folgen, bis die Summe \(>s\) geworden ist, dann eine Gruppe von Gliedern \(b\), bis die Summe wieder \(<s\) ist, oder umgekehrt. Nun nehme man \(c_1\), darauf, je nachdem der erhaltene Wert \(\leq s\) oder \(>s\) ist, erst eine Gruppe von Gliedern \(a\), dann eine Gruppe von Gliedern \(b\), oder umgekehrt, nach demselben Prinzip wie vorher. Dann nehme man \(c_2\) und fahre in gleicher Weise fort. So wird man zu einer eindeutig bestimmten Reihe geführt. Bricht man diese am Ende einer Gruppe aus \(A\) oder \(B\) ab, so ist die Abweichung von \(s\) höchstens gleich dem letzten Gliede; bricht man inmitten einer Gruppe aus \(A\) oder \(B\) ab, und gehört das letzte dieser Gruppe vorangehende Glied zu \(B\) bzw. \(A\), so ist die Abweichung höchstens gleich diesem Gliede; bricht man endlich inmitten einer Gruppe aus \(A\) oder \(B\) ab, der ein Glied \(c\) unmittelbar vorangeht, oder direkt hinter einem Gliede \(c\), \NFolio{14}{29}so ist die Abweichung höchstens gleich dem absoluten Werte von \(c\) vermehrt um den absoluten Wert des \(c\) vorangehenden Gliedes. Hieraus folgt, daß die konstruierte Reihe nach \(s\) konvergiert. --- Dasselbe können wir erreichen, wenn die Reihen \(A\) und \(B\) nicht als positiv bzw. negativ divergent, sondern nur als entschieden nach \(+\infty\) bzw. \(-\infty\) divergierend vorausgesetzt werden. Denn alsdann kann man eine positive zu \(A\) äquivalente Reihe \(A_1\) und eine negative zu \(B\) äquivalente Reihe \(B_1\) so wählen, daß die Summen der Reihen \(A-A_1\) und \(B-B_1\) gleich 0 werden. Schiebt man die Reihen \(A_1,B_1,C\) nach dem beschriebenen Verfahren zu einer Reihe mit der Summe \(s\) zusammen, und ersetzt man in dieser Reihe die Elemente aus \(A_1\) und \(B_1\) durch die entsprechenden aus \(A\) und \(B\), so hat man das gewünschte Resultat. Es gilt also:

1. \emph{Sind \(A,B,C\) reelle Reihen, deren Glieder nach 0 konvergieren, und divergiert \(A\) entschieden nach \(+\infty\), \(B\) entschieden nach \(-\infty\), so kann man durch Ineinanderschieben der drei Reihen eine konvergente Reihe mit beliebig vorgeschriebener Summe \(s\) erhalten.}

Wir beweisen jetzt:

2. \emph{Sind \(A_1,\ldots A_k\) positive divergente Reihen, deren Glieder nach 0 konvergieren, \(\alpha_1,\ldots \alpha_k\) beliebige komplexe Zahlen, \(\gamma\) eine Zahl, die sich aus \(\alpha_1,\ldots \alpha_k\) mittels positiver Koeffizienten komponieren läßt, endlich \(\mathrm A_1,\ldots \mathrm A_k\) Reihen, die den Reihen \(A_1\alpha_1,\ldots A_k\alpha_k\) äquivalent sind, so kann man aus \(\mathrm A_1,\ldots \mathrm A_k\) durch Ineinanderschieben eine Reihe \(\Gamma\) bilden, die einer Reihe von der Form \(C\gamma\) äquivalent ist, wo \(C\) wiederum positiv und divergent ist.}

Es genügt, den Satz für den speziellen Fall \(k=2\) zu beweisen, da man offenbar durch wiederholte Anwendung des speziellen Satzes den allgemeinen für beliebiges \(k\) erhält. Ferner braucht der Satz nur für den Fall, daß die Reihen \(\mathrm A_i\) mit den Reihen \(A_i\alpha_i\) \((i=1,\ldots k)\) identisch sind, bewiesen zu werden, da alsdann sofort folgt, daß derselbe Satz auch gilt, wenn statt der Identität nur Äquivalenz besteht. --- Es seien also jetzt \(\alpha,\beta,\gamma\) drei komplexe Zahlen, zwischen denen eine Gleichung
\[ \gamma=p\alpha+q\beta\qquad(p>0,\ q>0) \]
besteht, \(\mathrm A\) und \(\mathrm B\) zwei komplexe Reihen von der Form
\[ \mathrm A=A\alpha,\qquad \mathrm B=B\beta, \]
wo \(A\) und \(B\) positive divergente Reihen sind, deren Glieder nach 0 konvergieren. Dann kommt es darauf an, aus \(\mathrm A\) und \(\mathrm B\) durch Ineinanderschieben \NFolio{14}{30}eine Reihe \(\Gamma\) zu bilden, die einer Reihe von der Form \(C\gamma\) äquivalent ist, wo \(C\) wieder eine positive divergente Reihe bezeichnet. Wir setzen
\[ p\alpha-q\beta=\delta,\quad \frac1{2p}=k,\quad \frac1{2q}=l. \]
Dann wird
\[ \alpha=k\gamma+k\delta,\quad \beta=l\gamma-l\delta,\quad \mathrm A=kA\gamma+kA\delta,\quad \mathrm B=lB\gamma-lB\delta. \]
Jede aus \(\mathrm A\) und \(\mathrm B\) durch Ineinanderschieben gebildete Reihe hat die Form
\[ \Gamma=P\gamma+Q\delta, \]
wo \(P\) aus \(kA\) und \(lB\), \(Q\) aus \(kA\) und \(-lB\) durch Ineinanderschieben entstanden sind. Da \(kA\) und \(lB\) positive divergente Reihen sind, so hat \(P\) in jedem Falle dieselbe Eigenschaft, und da die Reihenglieder nach 0 konvergieren, so kann man das Ineinanderschieben so gestalten, daß \(Q\) konvergent ausfällt. Dann aber ist \(\Gamma\) zu \(P\gamma\) äquivalent und somit unser Satz bewiesen.

Nehmen wir an, daß die in Satz 2. bezeichneten Zahlen \(\alpha_1,\ldots \alpha_k,\gamma\) Richtungen sind, so können wir ihn folgendermaßen aussprechen:

2a. \emph{Wenn die Reihen \(\mathrm A_1,\ldots \mathrm A_k\), deren Glieder nach 0 konvergieren, bzw. nach den Richtungen \(\alpha_1,\ldots \alpha_k\) entschieden divergieren, und die Richtung \(\gamma\) aus den Richtungen \(\alpha_1,\ldots \alpha_k\) mittels positiver Koeffizienten komponierbar ist, so lassen sich die Reihen zu einer Reihe ineinanderschieben, die in Richtung \(\gamma\) entschieden divergiert.}

§ 24. \emph{Hauptstrahlen einer Zahlenmenge.}

Den folgenden Betrachtungen legen wir ein elementares abzählbares System \(\Gamma\) von komplexen Zahlen zugrunde.

Ist \(\alpha\) eine Richtung, \(x\) ein reeller Wert zwischen 0 und \(\pi\) (die Grenzen eingeschlossen), so bezeichne \(f(\alpha,x)\) die Summe der absoluten Werte derjenigen (von 0 verschiedenen) Zahlen \(\gamma\) aus \(\Gamma\), für welche \(\angle(\alpha,\gamma)\leq x\) ist\footnote{Das Symbol \(\angle(\alpha,\gamma)\) bezeichne, wenn \(\alpha,\gamma\) beliebige Zahlen \(\ne0\) sind, den Winkel zwischen den Richtungen \(\frac{\alpha}{|\alpha|}\) und \(\frac{\gamma}{|\gamma|}\).}. Enthält \(\Gamma\) keine solche Zahlen, so ist \(f(\alpha,x)=0\) zu setzen; haben die genannten absoluten Werte keine endliche Summe, so schreiben wir \(f(\alpha,x)=\infty\). \(f(\alpha,\pi)\) ist die Summe der absoluten Werte aller Zahlen aus \(\Gamma\). Schließen wir also jetzt den Fall der absoluten \NFolio{14}{31}Summierbarkeit aus, so ist \(f(\alpha,\pi)=\infty\). Mit \(g(\alpha)\) bezeichnen wir die größte Zahl \(x\) des Intervalles von 0 bis \(\pi\), für welche \(f(\alpha,x)\) noch endlich, oder die kleinste, für welche \(f(\alpha,x)\) unendlich ist. Diejenigen Richtungen \(\alpha\), für welche \(g(\alpha)=0\) ist, sollen \emph{Hauptrichtungen}, die durch sie bestimmten Strahlen vom Ursprung 0 \emph{Hauptstrahlen} der Zahlenmenge \(\Gamma\) heißen.

Ist \(u\) der Winkel zweier Richtungen \(\alpha,\beta\), \(x\) eine Zahl zwischen 0 und \(\pi-u\), so genügt jede Zahl \(\gamma\), für welche \(\angle(\beta,\gamma)\leq x\) ist, auch der Ungleichung \(\angle(\alpha,\gamma)\leq u+x\) (§ 17). Daraus folgt \(f(\alpha,u+x)\geq f(\beta,x)\) und hieraus \(g(\alpha)\leq g(\beta)+u\). Ebenso ist \(g(\beta)\leq g(\alpha)+u\), also
\[ |g(\alpha)-g(\beta)|\leq \angle(\alpha,\beta). \]
Dies zeigt, daß \(g(\xi)\) eine stetige Funktion der Richtung \(\xi\) ist.

Es sei \(\mathrm A\) ein abgeschlossenes Strahlsystem vom Ursprung 0, \(\mathrm A_0\) das System der Richtungen seiner Strahlen. Nehmen wir an, daß \(\mathrm A\) keinen Hauptstrahl von \(\Gamma\), also \(\mathrm A_0\) keine Nullstelle von \(g(\xi)\) besitzt. Dann hat die stetige Funktion \(g(\xi)\) innerhalb der abgeschlossenen und absolut beschränkten Punktmenge \(\mathrm A_0\) ein positives Minimum \(p\). \(\mathrm A_0\) ist in dem „\(n\)-dimensionalen Würfel“ enthalten, der die Punkte umfaßt, deren absolute Koordinaten den Wert 1 nicht übersteigen, also von den \(2n\) Ebenen mit den Gleichungen \(\varepsilon_i\xi=\pm1\) \((i=1,\ldots n)\) begrenzt wird. Nehmen wir, unter \(m\) eine natürliche Zahl verstehend, noch die \(n(2m-1)\) Ebenen mit den Gleichungen
\[ \varepsilon_i\xi=\frac{k}{m}\qquad(i=1,\ldots n;\ k=-m+1,-m+2,\ldots 0,\ldots m-2,m-1) \]
hinzu, so wird durch sie der Würfel in \((2m)^n\) Teilwürfel zerlegt. Dabei mögen Punkte, die auf der Grenze mehrerer Würfel liegen, zu allen diesen Würfeln gerechnet werden. Gehören \(\alpha\) und \(\beta\) demselben Teilwürfel an, so übersteigen die absoluten Koordinaten von \(\alpha-\beta\) den Wert \(\frac1m\) nicht; der Abstand \(|\alpha-\beta|\) ist also \(\leq\frac{\sqrt n}{m}\). Wählen wir aus denjenigen Teilwürfeln, welche Punkte aus \(\mathrm A_0\) enthalten, je einen solchen Punkt aus, so haben wir eine endliche Anzahl von Punkten \(\alpha_1,\ldots \alpha_s\) aus \(\mathrm A_0\) von der Beschaffenheit, daß für jeden Punkt \(\alpha\) aus \(\mathrm A_0\) wenigstens einer der Abstände
\[ |\alpha-\alpha_i|\qquad(i=1,\ldots s) \]
\(\leq\frac{\sqrt n}{m}\) ausfällt. Nun ist \(|\alpha-\alpha_i|=2\sin\frac{(\alpha,\alpha_i)}{2}\). Es ist also \(i\) so wählbar, daß \NFolio{14}{32}\[ \frac{\angle(\alpha,\alpha_i)}{2}\leq\operatorname{arc\,sin}\frac{\sqrt n}{2m} \]
wird. Dabei ist der arcus zwischen 0 und \(\frac\pi2\) zu nehmen. Wählen wir \(m\) so groß, daß \(\operatorname{arc\,sin}\frac{\sqrt n}{2m}<\frac p2\) wird, so folgt, wenn wir \(2\operatorname{arc\,sin}\frac{\sqrt n}{2m}=p'\) setzen,
\[ \angle(\alpha,\alpha_i)\leq p'<p. \]
Der absolute Wert einer jeden dem Strahlsystem \(\mathrm A\) angehörigen Zahl aus \(\Gamma\) tritt daher wenigstens in einem der Ausdrücke
\[ f(\alpha_1,p'),\ldots f(\alpha_s,p') \]
als Summand auf. Alle diese Summen sind endlich, da ja die Werte \(g(\alpha_1),\ldots g(\alpha_s)\) sämtlich \(\geq p\) also \(>p'\) sind. Somit erhalten wir den Satz:

1. \emph{Enthält ein abgeschlossenes Strahlsystem \(\mathrm A\) vom Ursprung 0 keinen Hauptstrahl der Zahlenmenge \(\Gamma\), so hat die Summe der absoluten Werte aller derjenigen Zahlen aus \(\Gamma\), welche \(\mathrm A\) angehören, einen endlichen Wert.}

Daraus folgt, da \(\Gamma\) nicht unbedingt summierbar ist, die Existenz wenigstens eines Hauptstrahls. Da die Hauptrichtungen die Nullstellen der stetigen Funktion \(g(\xi)\) darstellen, so konstituieren sie, ebenso wie die Hauptstrahlen, ein abgeschlossenes System. Lassen wir daher, unter \(\alpha\) eine feste, unter \(\xi\) eine variable Richtung verstehend, diese die Hauptrichtungen durchlaufen, so hat die stetige Funktion \(\angle(\alpha,\xi)\) ein Minimum \(w\). Genügt dann die reelle Zahl \(x\) der Ungleichung \(0\leq x<w\), so enthält das abgeschlossene durch die Ungleichung \(\angle(\alpha,\xi)\leq x\) definierte System von Richtungen keine Hauptrichtung, und es ist \(f(\alpha,x)\) endlich. Ist aber \(w<x\leq\pi\) und \(\beta\) ein Hauptstrahl, der mit \(\alpha\) den Winkel \(w\) bildet, so ist die Summe \(f(\beta,x-w)\) ein Teil der Summe \(f(\alpha,x)\). Es ist \(f(\beta,x-w)=\infty\), also auch \(f(\alpha,x)=\infty\). Mithin ergibt sich \(g(\alpha)=w\), d. h.

2. \emph{\(g(\alpha)\) ist gleich dem kleinsten unter den Winkeln, welche die Richtung \(\alpha\) mit den Hauptrichtungen bildet.}

Wir bezeichnen, wie früher, mit \(\Gamma_*\) das System der Partialsummen von \(\Gamma\). Ist für eine Richtung \(\alpha\) das reelle System \(\alpha\Gamma_*\) nach oben beschränkt, so ist seine obere Grenze gleich der Summe der positiven Elemente aus \(\alpha\Gamma\); ist \(\alpha\Gamma_*\) nach oben unbeschränkt, so ist jene Summe divergent. Wir nennen deshalb die Richtung (bzw. den Strahl) \(\alpha\) im \NFolio{14}{33}ersten Fall Konvergenzrichtung (Konvergenzstrahl), im zweiten Divergenzrichtung (Divergenzstrahl) von \(\Gamma\).

3. \emph{Ist \(g(\alpha)<\frac\pi2\), so ist \(\alpha\) Divergenzrichtung, ist \(g(\alpha)>\frac\pi2\), so ist \(\alpha\) Konvergenzrichtung.}

Ist nämlich \(g(\alpha)=u<\frac\pi2\), \(\beta\) eine der Bedingung \(\angle(\alpha,\beta)=u\) genügende Hauptrichtung, \(v\) eine positive Zahl \(<\frac\pi2-u\), und bezeichnet \(\delta\) jede von 0 verschiedene und der Bedingung \(\angle(\beta,\delta)\leq v\) genügende Zahl aus \(\Gamma\), so ist \(\sum |\delta|=f(\beta,v)=\infty\), \(\angle(\alpha,\delta)\leq u+v<\frac\pi2\), \(\alpha\delta=|\delta|\cos(\alpha,\delta)\geq |\delta|\cos(u+v)>0\),
\[ \sum\alpha\delta\geq \cos(u+v)\sum |\delta|=\infty. \]
Ist dagegen \(g(\alpha)>\frac\pi2\), und bezeichnet \(\delta\) jede der Bedingung \(\angle(\alpha,\delta)\leq\frac\pi2\) oder, was dasselbe besagt, jede der Bedingung \(\alpha\delta\geq0\) genügende Zahl aus \(\Gamma\), so folgt aus \(\alpha\delta\leq|\delta|\), daß \(\sum\alpha\delta\leq\sum|\delta|=f(\alpha,\frac\pi2)\), mithin endlich ist.

Nehmen wir an, daß eine aus den Elementen des Systems \(\Gamma\) gebildete Reihe unbedingt entschieden in Richtung \(\alpha\) divergiert. Bezeichnen wir dann für den Augenblick diese Reihe selbst mit \(\Gamma\), und wenden wir die in § 22 eingeführte Symbolik an, so haben wir eine Gleichung
\[ \Gamma=C\alpha+\mathrm B, \]
wo \(C\) unbedingt nach \(+\infty\) divergiert, \(\mathrm B\) unbedingt konvergiert. Da die positiven Glieder von \(C\) eine divergente, die negativen eine konvergente Reihe bilden und \(\mathrm B\xi\) für jedes \(\xi\) unbedingt konvergiert, so ergeben die positiven Glieder in \(\Gamma\xi=C\alpha\xi+\mathrm B\xi\) dann und nur dann eine divergente Reihe, wenn \(\alpha\xi>0\) ist. Die Konvergenzstrahlen des Systems \(\Gamma\) erfüllen also den durch die Ungleichung \(\alpha\xi\leq0\) definierten Halbraum. --- Nehmen wir umgekehrt jetzt an, daß die Konvergenzstrahlen des Systems \(\Gamma\) den Halbraum \(\alpha\xi\leq0\) erfüllen. Bezeichnen wir dann eine aus den Elementen dieses Systems gebildete Reihe wieder mit \(\Gamma\), und setzen wir \(\Gamma\alpha=C\), \(\Gamma-C\alpha=\mathrm B\), so wird, da \(\alpha\) Divergenz-, \(-\alpha\) Konvergenzrichtung ist, \(C=\Gamma\alpha\) unbedingt nach \(+\infty\) divergieren. Ferner wird für jede der Bedingung \(\alpha\eta=0\) genügende Zahl \(\eta\), da die Strahlen \(\eta\), \(-\eta\) beide Konvergenzstrahlen sind, \(\Gamma\eta\) unbedingt konvergent. Ist nun \(\xi\) eine beliebige Zahl, \NFolio{14}{34}und setzt man \(\alpha\xi=c\), \(\xi-c\alpha=\eta\), so wird \(\alpha\eta=\alpha\xi-c=0\); also ist \(\mathrm B\xi=(\Gamma-C\alpha)(c\alpha+\eta)=c(\Gamma\alpha-C)+\Gamma\eta-C\alpha\eta=\Gamma\eta\) für jedes \(\xi\) unbedingt konvergent, also \(\mathrm B\) selbst unbedingt konvergent, mithin \(\Gamma=C\alpha+\mathrm B\) in Richtung \(\alpha\) unbedingt entschieden divergent. Also:

4. \emph{Damit die aus den Elementen von \(\Gamma\) gebildeten Reihen unbedingt entschieden in Richtung \(\alpha\) divergieren, ist notwendig und hinreichend, daß die Konvergenzstrahlen von \(\Gamma\) den Halbraum \(\alpha\xi\leq0\) konstituieren.}

Da nach den Sätzen 2. und 3. jede Richtung, die mit einer Hauptrichtung einen spitzen Winkel bildet, Divergenzrichtung ist, und da \(\alpha\) die einzige Richtung ist, die mit keiner der Ungleichung \(\alpha\xi\leq0\) genügenden Richtung einen spitzen Winkel bildet, so können wir Satz 4. auch so formulieren:

4a. \emph{Damit die aus den Elementen von \(\Gamma\) gebildeten Reihen unbedingt entschieden in Richtung \(\alpha\) divergieren, ist notwendig und hinreichend, daß \(\alpha\) einzige Hauptrichtung ist und die zu \(\alpha\) senkrechten Richtungen sämtlich Konvergenzrichtungen sind.}

Es sei wieder \(\Gamma\) ein abzählbares elementares System, \(\alpha\) eine Hauptrichtung von \(\Gamma\). Lassen wir aus \(\Gamma\) alle Elemente \(\gamma\) fort, für welche \(\angle(\alpha,\gamma)\) oberhalb einer festen positiven Zahl liegt, so ist \(\alpha\) auch noch Hauptrichtung des zurückbleibenden Systems. Dasselbe ist der Fall, wenn wir alle die Elemente fortlassen, deren absoluter Wert oberhalb einer festen positiven Zahl liegt, da es nur endlichviele solche Elemente gibt. Wir denken uns nun das System \(\Gamma\) (unter Weglassung der Nullen) zu einer unendlichen Folge
\[\gamma_0,\gamma_1,\ldots \tag{20.}\]
angeordnet und bezeichnen mit
\[c_0+c_1+\cdots+c_k+\cdots \tag{21.}\]
eine konvergente Reihe positiver monoton abnehmender Zahlen, deren erste \(c_0\) schon \(<1\) sein soll. Wir lassen jetzt von den Elementen der Folge (20.) alle diejenigen \(\gamma\) fort, für welche \(|\gamma|>c_0\) oder \(\angle(\alpha,\gamma)>\operatorname{arc\,sin} c_0\) (der arcus zwischen 0 und \(\frac\pi2\) genommen) ist. Von der zurückbleibenden Folge \(\Gamma_0\) nehmen wir, unter Wahrung der Reihenfolge so viele Glieder bis die Summe ihrer absoluten Werte zum erstenmal 1 überschreitet. Die so erhaltene Gruppe von Elementen sei mit \(\Delta_0\) bezeichnet. Lassen wir sie sowie alle Glieder \(\gamma\), für welche \(|\gamma|>c_1\) oder \(\angle(\alpha,\gamma)>\operatorname{arc\,sin} c_1\) ist, aus \(\Gamma_0\) fort, \NFolio{14}{35}so bleibt eine Folge \(\Gamma_1\) zurück. Dieser entnehmen wir nun wieder so viele Glieder, bis die Summe ihrer absoluten Werte \(>1\) ist (Gruppe \(\Delta_1\)), und gelangen, indem wir noch die Elemente \(\gamma\), für welche \(|\gamma|>c_2\) oder \(\angle(\alpha,\gamma)>\operatorname{arc\,sin} c_2\) ist, fortlassen, zu einer Folge \(\Gamma_2\), u. s. f. Die nach diesem Verfahren erhaltenen endlichen Folgen \(\Delta_0,\Delta_1,\Delta_2,\ldots\) reihen wir zu einer unendlichen Folge \(\Delta\) aneinander. In jeder Teilfolge ist die Summe der absoluten Werte \(>1\) und \(<2\), nämlich \(\leq1+c_k\) in \(\Delta_k\). Durchläuft \(\delta\) alle Zahlen von \(\Delta\), so wird \(\sum|\delta|=\infty\). Nun gelten für jedes \(\delta\ne0\) die Gleichungen
\[\alpha\delta=|\delta|\cos(\alpha,\delta),\quad (\alpha\delta)^2=\delta^2\cos^2(\alpha,\delta), \tag{22.}\]
\[ \begin{aligned} (\delta-(\alpha\delta)\alpha)^2&=\delta^2+(\alpha\delta)^2-2(\alpha\delta)^2=\delta^2-(\alpha\delta)^2\\ &=\delta^2(1-\cos^2(\alpha,\delta))=\delta^2\sin^2(\alpha,\delta), \end{aligned} \]
\[|\delta-(\alpha\delta)\alpha|=|\delta|\sin(\alpha,\delta). \tag{23.}\]
Da \(c_0<1\), \(\operatorname{arc\,sin} c_0<\frac\pi2\), also \(\cos(\operatorname{arc\,sin} c_0)=p\) ein positiver Wert ist und für jedes Element \(\delta\) aus \(\Delta\) \((\alpha,\delta)\leq\operatorname{arc\,sin} c_0\), \(\cos(\alpha,\delta)\geq p\), \(\alpha\delta=|\delta|\cos(\alpha,\delta)\geq p|\delta|\) wird, so folgt aus \(\sum|\delta|=\infty\), daß auch
\[\sum\alpha\delta=\infty \tag{24.}\]
wird. Ferner wird für jedes Element \(\delta\) aus \(\Delta_k\) \((\alpha,\delta)\leq\operatorname{arc\,sin} c_k\), \(\sin(\alpha,\delta)\leq c_k\), also nach (23.) \(|\delta-(\alpha\delta)\alpha|\leq|\delta|c_k\), mithin, wenn \(\sum_k\) die Summation über die Elemente von \(\Delta_k\) ausdrückt, \(\sum_k|\delta-(\alpha\delta)\alpha|\leq c_k\sum_k|\delta|\leq2c_k\) und, wenn \(s\) die Summe der konvergenten Reihe (21.) darstellt,
\[\sum|\delta-(\alpha\delta)\alpha|\leq2s. \tag{25.}\]
Verstehen wir jetzt unter \(\Delta\) auch die aus den Gliedern der Folge \(\Delta\) gebildete Reihe und setzen wir \(\Delta\alpha=D\), \(\Delta-D\alpha=\mathrm B\), so ist \(D\) eine positive, zufolge (24.) divergente Reihe, während die Reihe \(\mathrm B\), wie (25.) zeigt, unbedingt konvergiert. Die Reihe \(\Delta=D\alpha+\mathrm B\), deren Glieder ein Teilsystem von \(\Gamma\) bilden, ist also in Richtung \(\alpha\) unbedingt entschieden divergent. --- Wenn andererseits die Existenz eines solchen Teilsystems \(\Delta\) vorausgesetzt wird, so folgt umgekehrt, daß \(\alpha\) Hauptrichtung von \(\Gamma\) sein muß, weil ja alsdann nach Satz 4a. \(\alpha\) (einzige) Hauptrichtung des Teilsystems \(\Delta\) ist. --- Wir bleiben bei unseren Voraussetzungen stehen und kommen noch einmal auf die Gleichung \(\Delta=D\alpha+\mathrm B\) zurück. Da man die Glieder der positiven divergenten Reihe \(D\) offenbar auf zwei Reihen so verteilen kann, daß jede dieser Reihen divergiert, und da bei jeder Verteilung der Glieder der unbedingt konvergenten Reihe \(\mathrm B\) auf zwei Reihen diese beiden \NFolio{14}{36}ebenfalls unbedingt konvergieren, so läßt sich das System \(\Delta\) in zwei Teilsysteme \(\Delta_1,\Delta_2\) so zerlegen, daß jede der beiden Reihen \(\Delta_1,\Delta_2\) in Richtung \(\alpha\) unbedingt entschieden divergiert. Es sei nun \(\Delta_3\) das System, welches zurückbleibt, wenn man aus \(\Gamma\) die Elemente von \(\Delta\) fortläßt, \(\Gamma_1\) das System, welches aus der Vereinigung von \(\Delta_2\) und \(\Delta_3\) hervorgeht. Da \(\Delta_1\) und \(\Delta_2\) dieselbe (einzige) Hauptrichtung \(\alpha\) und dieselben Divergenzrichtungen (die Richtungen, welche mit \(\alpha\) einen spitzen Winkel bilden) haben und \(\Delta_2\) Teil von \(\Gamma_1\) ist, so ist \(\alpha\) auch Hauptrichtung von \(\Gamma_1\) und die Divergenzrichtungen von \(\Delta_1\) sind auch Divergenzrichtungen von \(\Gamma_1\). Das zugrunde gelegte System \(\Gamma\) zerfällt in \(\Gamma_1\) und \(\Delta_1\); eine Richtung \(\delta\) ist daher dann aber auch nur dann Haupt- bzw. Divergenzrichtung von \(\Gamma\), wenn sie wenigstens in einem der Systeme \(\Gamma_1,\Delta_1\) und mithin in \(\Gamma_1\) als Haupt- bzw. Divergenzrichtung auftritt. --- Wir fassen diese Resultate noch einmal zusammen:

5. \emph{Die Richtung \(\alpha\) ist dann und nur dann Hauptrichtung von \(\Gamma\), wenn ein Teilsystem von \(\Gamma\) existiert, dessen Elemente die Glieder einer unbedingt entschieden in Richtung \(\alpha\) divergenten Reihe bilden. Unter den Teilsystemen dieser Art gibt es dann stets solche, nach deren Weglassung aus \(\Gamma\) das zurückbleibende System \(\Gamma_1\) noch immer dieselben Haupt- und Divergenzstrahlen wie \(\Gamma\) selbst besitzt.}

§ 25. \emph{Zweiter Beweis des Theorems B im Kapitel IV.}

Wir können dieses Theorem so formulieren:

\emph{Wenn das abzählbare elementare System \(\Gamma\) nur Divergenzrichtungen besitzt, so läßt es sich zu einer konvergenten Reihe von beliebig vorgeschriebener Summe \(\sigma\) anordnen.}

Für \(n=1\) ist das Theorem mit dem Riemannschen, die reellen Reihen betreffenden Satze erledigt. Den allgemeinen Satz beweisen wir jetzt mittels vollständiger Induktion. --- Wir nehmen an, das System \(\Gamma\) erfülle die Voraussetzung unseres Satzes, und bezeichnen mit \(\mathrm A\) das System der Hauptstrahlen. Hat \(\mathrm A\) in Richtung \(\delta\) eine Stützebene, so ist für jede Hauptrichtung \(\alpha\) \(\delta\alpha\leq0\), mithin \(g(\delta)\geq\frac\pi2\) (§ 24,2.). Da aber \(\delta\) Divergenzrichtung ist, so kann \(g(\delta)\) nicht \(>\frac\pi2\) sein (§ 24,3.). Es \NFolio{14}{37}ist also \(g(\delta)=\frac\pi2\), und es gibt somit wenigstens einen zu \(\delta\) senkrechten Hauptstrahl, d. h. es liegt wenigstens ein Hauptstrahl in der Stützebene. Hiernach besitzt das abgeschlossene System \(\mathrm A\) entweder keine, oder doch keine strahlenfreie Stützebene. Daraus folgt (§ 21,2.): \(\mathrm A\) \emph{ist relativ allseitig.} Es gibt daher \(m\) \((2\leq m\leq n+1)\) Hauptstrahlen \(\alpha_0,\alpha_1,\ldots \alpha_{m-1}\), zwischen denen eine Gleichung
\[c_0\alpha_0+c_1\alpha_1+\cdots+c_{m-1}\alpha_{m-1}=0\qquad(c_0>0,\ldots c_{m-1}>0) \tag{26.}\]
mit positiven Koeffizienten \(c\) besteht (§ 21,1.). Die mehrmalige Anwendung des Satzes § 24,5. zeigt, daß man die Zahlenmenge \(\Gamma\) in \(m+1\) Teilsysteme \(\mathrm A_0,\mathrm A_1,\ldots \mathrm A_{m-1},\Gamma_0\) so zerlegen kann, daß die Elemente eines jeden der Teilsysteme \(\mathrm A_k\) \((k=0,\ldots m-1)\) die Glieder einer Reihe sind, die unbedingt entschieden in Richtung \(\alpha_k\) divergiert, während für \(\Gamma_0\) jede Richtung Divergenzrichtung ist. Diese Reihen bezeichnen wir wieder mit \(\mathrm A_0,\mathrm A_1,\ldots \mathrm A_{m-1}\). Da nach (26.) die Richtung \(-\alpha_0\) aus den Richtungen \(\alpha_1,\ldots \alpha_{m-1}\) mittels positiver Koeffizienten komponierbar ist, so können wir (§ 23,2a.) aus den Reihen \(\mathrm A_1,\ldots \mathrm A_{m-1}\) durch Ineinanderschieben eine Reihe \(\mathrm B_0\) erhalten, die in Richtung \(-\alpha_0\) entschieden (wenn auch nicht unbedingt entschieden) divergiert. Hiernach erhalten wir für \(\mathrm A_0\) und \(\mathrm B_0\) zwei Gleichungen
\[\mathrm A_0=A_0\alpha_0+\Delta_1,\qquad \mathrm B_0=-B_0\alpha_0+\Delta_2, \tag{27.}\]
wo \(A_0\) und \(B_0\) entschieden nach \(+\infty\) divergieren, \(\Delta_1,\Delta_2\) konvergente Reihen sind, deren Summen \(\delta_1\) und \(\delta_2\) sein mögen. --- Aus den Gliedern des Systems \(\Gamma_0\) bilden wir, zunächst mit beliebiger Anordnung, eine Reihe \(\Gamma_0\) und setzen
\[\Gamma_0\alpha_0=C_0,\quad \Gamma_0-C_0\alpha_0=\Delta_3, \tag{28.}\]
\[\sigma-\delta_1-\delta_2=\tau,\quad \tau\alpha_0=t,\quad \tau-t\alpha_0=\delta_3, \tag{29.}\]
wobei \(\sigma\) die in dem Theorem bezeichnete Zahl bedeuten soll. Aus (28.), (29.) folgt \(\Delta_3\alpha_0=\Gamma_0\alpha_0-C_0=0\), \(\delta_3\alpha_0=\tau\alpha_0-t=0\); und dies besagt, daß \(\delta_3\) und die Elemente von \(\Delta_3\) dem durch die Gleichung \(\alpha_0\xi=0\) definierten Modul \(\mathrm M\), also einem Zahlsystem angehören, auf welches die Gesetze komplexer Zahlen mit \(n-1\) Einheiten Anwendung finden. Für jede Zahl \(\xi\ne0\) dieses Moduls wird aber \(\Delta_3\xi=\Gamma_0\xi-C_0\alpha_0\xi=\Gamma_0\xi\). Da nun das System \(\Gamma_0\) nur Divergenzrichtungen besitzt, so bilden in \(\Delta_3\xi=\Gamma_0\xi\) die positiven (wie auch die negativen) Glieder eine divergente Reihe. Dies zeigt, daß für das zu \(\mathrm M\) gehörige System \(\Delta_3\) jede Richtung des Moduls \(\mathrm M\) Divergenzrichtung\NFolio{14}{38} ist. Da das System \(\Delta_3\) überdies elementar ist und unser Theorem für den Fall \(n-1\) als bewiesen gilt, so folgt, daß wir die Reihe \(\Delta_3\) so anordnen können, daß sie konvergiert und ihre Summe ein innerhalb des Moduls \(\mathrm M\) willkürlich vorgeschriebener Wert ist. Nun können wir jede Anordnung von \(\Delta_3\) durch entsprechende Anordnung von \(\Gamma_0\) erreichen, und diese denken wir uns jetzt so ausgeführt, daß die Reihe \(\Delta_3\) nach dem Werte \(\delta_3\) konvergiert. Die Glieder der drei Reihen \(\mathrm A_0,\mathrm B_0\) und
\[ \Gamma_0=C_0\alpha_0+\Delta_3 \]
konstituieren das System \(\Gamma\). Nach § 23,1. können wir durch Ineinanderschieben der drei Reihen \(A_0,B_0,C_0\) eine konvergente Reihe mit beliebig vorgeschriebener Summe \(s\) erhalten; durch Ineinanderschieben der drei Reihen \(\Delta_1,\Delta_2,\Delta_3\) erhält man stets eine konvergente Reihe von der Summe \(\delta_1+\delta_2+\delta_3\). Aus \(\mathrm A_0,\mathrm B_0,\Gamma_0\) kann man also durch Ineinanderschieben eine konvergente Reihe von der Summe \(s\alpha_0+\delta_1+\delta_2+\delta_3\) erhalten, wo \(s\) beliebig ist. Nimmt man für \(s\) den in (29.) erklärten Wert \(t\), so erhält man \(t\alpha_0+\delta_1+\delta_2+\delta_3=\sigma\). --- Damit ist das Theorem bewiesen.

Es ist bereits in der Einleitung erwähnt worden, daß für den Fall \(n=2\) eine Bearbeitung des Reihenproblems von P. Lévy vorliegt. Hier mögen nun die Resultate dieser Arbeit im einzelnen dargelegt werden. Der Verfasser geht von einer Reihe \(\Gamma\) aus, von der nur vorausgesetzt wird, daß ihre Glieder nach 0 konvergieren, und zeigt zunächst, daß in dem speziellen Falle, wo sich diese Reihe in drei Teilreihen von der Form \(A\alpha,B\beta,C\gamma\) zerlegen läßt, wo \(A,B,C\) positive divergente Reihen, \(\alpha,\beta,\gamma\) drei ein allseitiges System bildende Strahlen bezeichnen, durch Ineinanderschieben dieser Reihen eine konvergente Reihe von beliebig vorgeschriebener Summe erhalten werden kann\footnote{Die Terminologie ist bei Lévy eine ganz andere. Wir haben oben alles in unsere Ausdrucksweise übersetzt.}. Eine spätere Bemerkung zeigt, daß dasselbe gilt, wenn die drei Teilreihen die allgemeinere Form \(A\alpha+\Delta_1\), \(B\beta+\Delta_2\), \(C\gamma+\Delta_3\) haben, wo \(\Delta_1,\Delta_2,\Delta_3\) konvergieren. Auf diesen Fall soll der allgemeine zurückgeführt werden. Zu diesem Zweck wird der Begriff der Hauptrichtung (point d'indétermination) eingeführt. Es wird bemerkt, daß, abgesehen von dem Falle der unbedingten Konvergenz, Hauptstrahlen existieren müssen, daß sie ein abgeschlossenes System bilden, \NFolio{14}{39}und daß, wenn Konvergenz möglich sein soll, die Hauptstrahlen nicht sämtlich innerhalb eines Winkels \(<\pi\) liegen können (woraus man übrigens sogleich entnehmen kann, daß unter den Hauptstrahlen ein Gegenpaar oder ein allseitiges Tripel vorkommen muß). Es wird ferner gezeigt, daß, wenn das in einem Winkel \(w<\pi\) gelegene Teilsystem von \(\Gamma\) zwei Hauptstrahlen \(\alpha,\beta\) besitzt, dieses Teilsystem zu einer Reihe von der Form \(C\gamma+\Delta\) angeordnet werden kann, wo \(\gamma\) eine beliebige von \(\alpha\) und \(\beta\) verschiedene Richtung zwischen \(\alpha\) und \(\beta\), \(C\) eine positive divergente, \(\Delta\) eine konvergente Reihe bezeichnet. Wenn weiterhin gesagt wird: „En général on pourra diviser le circle\Sic{14-5} en trois arcs et opérer la même réduction, en choisissant les trois directions \(O_x,O_y,O_z\) comme il a été dit plus haut. On sera alors ramené au cas particulier déjà étudié“, so ist offenbar der gewöhnliche Fall gemeint, daß unter den Hauptstrahlen ein allseitiges Tripel \(\alpha,\beta,\gamma\) vorkommt. Der Teilung der Ebene in die drei Winkelgebiete \((\beta,\gamma)\), \((\gamma,\alpha)\), \((\alpha,\beta)\) entspricht dann eine Zerfällung von \(\Gamma\) in drei Teilsysteme \(\mathrm A_0,\mathrm B_0,\Gamma_0\), wobei die auf den Strahlen \(\alpha,\beta,\gamma\) gelegenen Zahlen zunächst nach Belieben dem einen oder andern angrenzenden Gebiete zugerechnet werden mögen. Ist jeder der Strahlen \(\alpha,\beta,\gamma\) Hauptstrahl für jedes der in den beiden angrenzenden Gebieten gelegenen Teilsysteme, so lassen sich diese nach dem vorher bewiesenen Satze in der Form
\[ \mathrm A_0=-A\alpha+\Delta_1,\quad \mathrm B_0=-B\beta+\Delta_2,\quad \Gamma\Sic{14-6}=-C\gamma+\Delta_3 \]
darstellen, und die in der zitierten Stelle ausgesprochene Behauptung trifft also zu. Ist beispielsweise \(\gamma\) nur Häufungsstrahl für \(\mathrm A_0\) nicht für \(\mathrm B_0\), so kann man zwar nicht unmittelbar so verfahren, aber eine geringfügige Modifikation führt auch hier zum Ziele. Ist nämlich \(\gamma'\) ein Strahl zwischen \(\beta\) und \(\gamma\), der mit \(\gamma\) einen kleinen Winkel \((<\pi-(\alpha,\gamma))\) bildet, so kann man die zwischen \(\gamma\) und \(\gamma'\) gelegenen Zahlen von \(\mathrm A_0\) so in zwei Teilsysteme \(\mathrm T_1,\mathrm T_2\) verteilen, daß in jedem von ihnen die Summe der absoluten Werte unendlich groß wird. Wenn man nun das eine dieser Systeme, etwa \(\mathrm T_1\) aus \(\mathrm A_0\) fortnimmt und \(\mathrm B_0\) überweist, so wird jedes der beiden Systeme \(\mathrm A_0,\mathrm B_0\) zwischen \(\gamma\) und \(\gamma'\) einen Hauptstrahl haben. Eventuell hat man bei \(\alpha\) und \(\beta\) dasselbe Austauschverfahren vorzunehmen. Dann kann man mit \(\mathrm A_0,\mathrm B_0,\Gamma_0\) wie im ersten Falle verfahren.

Der Fall, daß als Hauptstrahlen zwei Gegenpaare auftreten, wird nicht erwähnt; er läßt sich aber ganz ähnlich behandeln. Für den Fall, daß \NFolio{14}{40}zwei Gegenstrahlen als Hauptstrahlen auftreten und (wenigstens) die eine der von ihnen begrenzten Halbebenen keinen weiteren Hauptstrahl enthält, wird ein Satz bewiesen, der aber zur Erledigung dieses Falles nicht ausreicht\footnote{Auch in einer neuen, noch nicht gedruckten Arbeit von W. Threlfall, die mir im März dieses Jahres (1913) vorgelegen hat, wird das Problem im Gebiete der gewöhnlichen komplexen Zahlen bis auf diesen Fall richtig behandelt. In ganz besonders einfacher Weise wird im ersten Teil der Arbeit gezeigt, daß jede bedingt konvergente Reihe zu einer konvergenten Reihe mit anderer Summe umgeordnet werden kann.}. Hier gelangt man zum Ziel, wenn man noch den Satz 5. des vorigen Paragraphen benutzt. Dieser Satz dient auch bei der Behandlung des allgemeinen Problems hauptsächlich zur Erledigung der Fälle, wo die Hauptstrahlen kein allseitiges System bilden.

Was die in § 23 abgeleiteten Reihensätze anbelangt, so macht es keinen wesentlichen Unterschied, ob man den Fall \(n=2\) oder den allgemeinen behandelt. Anders aber steht es mit den Sätzen, die sich auf das System der Hauptstrahlen beziehen. Vor allem kommt es darauf an, dieses System als relativ allseitig nachzuweisen, und dazu war außer den Sätzen des vorigen Paragraphen noch insbesondere die Herbeiziehung des Satzes 2. aus § 21 notwendig. Das Fehlen der auf das System der Hauptstrahlen bezüglichen Sätze in der Lévyschen Arbeit ist der Hauptgrund, weswegen ich den allgemeinen Fall dort nicht als erledigt ansehe und auch noch lange nicht als erledigt ansehen würde, wenn die Behandlung des Falles \(n=2\) lückenlos durchgeführt wäre.

\begin{center} (Schluß folgt.) \end{center}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{15}{1916}{\texorpdfstring{Bedingt konvergente Reihen und konvexe Systeme III}{Bedingt konvergente Reihen und konvexe Systeme III}}
\PaperTitle{Bedingt konvergente Reihen und konvexe Systeme.}\SourceLine{Journal für die reine und angewandte Mathematik 146 (1916), 1--52} \begin{center} \NFolio{15}{1}Von Herrn E. Steinitz in Breslau.\\ (Schluß.)\footnote{S. Bd. 143, S. 128--175 und Bd. 144, S. 1--40.} \end{center}

\section*{VI. Konvexe Körper.}

§ 26. \emph{Innere Punkte und Begrenzung.}

Unter einer \emph{\(r\)-dimensionalen Umgebung} oder genauer \emph{sphärischen} Umgebung eines Punktes \(\alpha\) verstehen wir die Menge aller Punkte, die einer durch \(\alpha\) gehenden \(r\)-dimensionalen linearen Mannigfaltigkeit angehören, und deren Abstand von \(\alpha\) einen festen positiven Wert nicht überschreitet. Wird die Dimension nicht angegeben, so ist eine \(n\)-dimensionale Umgebung gemeint.

Ist \(\mathrm A\) eine Punktmenge, \(r\geq1\) die Dimension von \(\mathit{Ln.}\mathrm A\) (§ 4), die wir auch kurz als Dimension von \(\mathrm A\) bezeichnen, so soll ein Punkt \(\alpha\) \emph{innerer Punkt} von \(\mathrm A\) heißen, wenn eine \(r\)-dimensionale Umgebung von \(\alpha\) existiert, deren sämtliche Punkte \(\mathrm A\) angehören. --- Ist \(p\) der Radius dieser Umgebung, so ist jeder ihrer Punkte \(\xi\), für den \(|\xi-\alpha|<p\) ist, ebenfalls innerer Punkt. Ist daher \(\mathrm B\) das System der inneren Punkte von \(\mathrm A\), so ist jeder Punkt von \(\mathrm B\) auch \emph{innerer} Punkt von \(\mathrm B\). Die Punktmenge \(\mathrm B\) enthält also nur innere Punkte.

Ist \(\mathrm A\) ein System von \(r+1\) Punkten \(\alpha_0,\alpha_1,\ldots \alpha_r\), die keiner linearen Mannigfaltigkeit von weniger als \(r\) Dimensionen angehören, so soll das \(r\)-dimensionale konvexe System \(\overline{\mathrm A}\) ein \(r\)-dimensionales \emph{\Example{70}Simplex} heißen\footnote{P. Schoute, Mehrdimensionale Geometrie II (Sammlung Schubert), S. 1.}.

\NFolio{15}{2}Bezeichnet \(\mathrm A_i\) \((i=0,1,\ldots r)\) das System, welches nach Weglassung von \(\alpha_i\) aus \(\mathrm A\) zurückbleibt, \(\Lambda\) bzw. \(\Lambda_i\) die durch \(\mathrm A\) bzw. \(\mathrm A_i\) bestimmte lineare Mannigfaltigkeit von \(r\) bzw. \(r-1\) Dimensionen, so wird in der Form
\[\gamma=c_0 \alpha_0+\cdots+c_r \alpha_r\qquad(c_0+\cdots+c_r=1) \tag{1.}\]
jeder Punkt von \(\Lambda\) einmal dargestellt. Schreibt man \(c_i=0\) vor, so erhält man die Mannigfaltigkeit \(\Lambda_i\). Durch diese wird \(\Lambda\) in zwei Halbmannigfaltigkeiten eingeteilt, von denen diejenige \(\Delta_i\), welche \(\alpha_i\) enthält, durch die Vorschrift \(c_i\geq0\) erhalten wird. Das Simplex \(\overline{\mathrm A}\) ist der Durchschnitt der \(r+1\) Halbmannigfaltigkeiten \(\Delta_i\). Liegt ein Punkt \(\gamma\) des Simplexes auf \(\Lambda_i\), so liegen in jeder Umgebung von \(\gamma\) Punkte aus \(\Lambda\), die nicht zu \(\Delta_i\), also nicht zu \(\overline{\mathrm A}\) gehören. Ist aber \(\gamma_0\), wie wir jetzt annehmen wollen, ein Punkt von \(\overline{\mathrm A}\), der keiner der Mannigfaltigkeiten \(\Lambda_i\) (keinem der Simplexe \(\overline{\mathrm A}_i\)) angehört, ein Punkt also, bei dessen Darstellung in der Form (1.) alle Koeffizienten \(c\) positiv ausfallen, und ist \(p\) der kleinste der \(r+1\) Abstände des Punktes \(\gamma\)\Sic{15-1} von \(\Lambda_i\) \((i=0,\ldots r)\), so gehört die in \(\Lambda\) gelegene Umgebung \(|\xi-\gamma_0|\leq p\) zu \(\overline{\mathrm A}\); \(\gamma_0\) ist also innerer Punkt von \(\overline{\mathrm A}\). Ist andererseits \(q\) der größte der Abstände \(|\alpha_i-\gamma_0|\) \((i=0,1,\ldots r)\), so ist \(\overline{\mathrm A}\) in der in \(\Lambda\) gelegenen sphärischen Umgebung von \(\gamma_0\) enthalten, welche durch die Ungleichung \(|\xi-\gamma_0|\leq q\) definiert wird. Bezeichnen wir diese beiden Umgebungen mit \(\mathrm T_1\) und \(\mathrm T_2\), mit \(m\) eine positive Zahl, mit \(\gamma_1\) einen Punkt von \(\Lambda\), mit \(\Sigma\) die in \(\Lambda\) gelegene Umgebung von \(\gamma_1\) mit dem Radius \(m\), so wird \(\Sigma\) durch jede der beiden Gleichungen
\[\Sigma=\gamma_1+\frac{m}{p}\cdot(-\gamma_0+\mathrm T_1), \quad \Sigma=\gamma_1+\frac{m}{q}\cdot(-\gamma_0+\mathrm T_2) \tag{2.}\]
dargestellt. Die Punktmengen
\[ \mathrm B_1=\gamma_1+\frac{m}{p}\cdot(-\gamma_0+\overline{\mathrm A}), \quad \mathrm B_2=\gamma_1+\frac{m}{q}\cdot(-\gamma_0+\overline{\mathrm A}) \]
stellen in \(\Lambda\) gelegene \(r\)-dimensionale (zu \(\overline{\mathrm A}\) ähnliche) Simplexe dar, für welche \(\gamma_1\) innerer Punkt ist. Da \(\mathrm T_1\) in \(\overline{\mathrm A}\), \(\overline{\mathrm A}\) in \(\mathrm T_2\) enthalten ist, so folgt: \(\mathrm B_2\) ist in \(\Sigma\), \(\Sigma\) in \(\mathrm B_1\) enthalten. Man kann also zu jeder sphärischen Umgebung eines Punktes \(\gamma_1\) zwei Simplexe von gleicher Dimension bestimmen, von denen das eine die Umgebung enthält, das andere in ihr enthalten ist, und die beide \(\gamma_1\) als inneren Punkt haben.

Hiernach kann man in folgender Weise zu einer nicht metrischen Erklärung des Begriffes „innerer Punkt“ gelangen. Man geht von der \NFolio{15}{3}oben gegebenen Definition des \(r\)-dimensionalen Simplexes \(\overline{\mathrm A}\) aus, bezeichnet zunächst speziell als inneren Punkt des Simplexes \(\overline{\mathrm A}\) jeden solchen, der \(\overline{\mathrm A}\), aber keinem der Simplexe \(\overline{\mathrm A}_i\) \((i=0,\ldots r)\), angehört. Sodann erklärt man allgemein als inneren Punkt einer \(r\)-dimensionalen Punktmenge \(\Gamma\) jeden Punkt, der innerer Punkt eines in \(\Gamma\) enthaltenen \(r\)-dimensionalen Simplexes ist. --- Ebenso kann man den Begriff „absolut beschränkt“ nichtmetrisch so fassen: \emph{Die Punktmenge \(\Gamma\) heißt absolut beschränkt, wenn sie einem Simplex angehört.} --- Eine Punktmenge \(\Gamma\), die nur \emph{einen} Punkt enthält, mag als 0-dimensionaler Simplex gelten, dieser Punkt jedoch nicht als innerer angesehen werden. --- Bezeichnen wir als \emph{einfache \(r\)-dimensionale Umgebung} eines Punktes \(\gamma\) jedes \(r\)-dimensionale Simplex, welches \(\gamma\) als inneren Punkt hat, so ist es für die Anwendungen, die wir bisher von dem Begriff Umgebung gemacht haben, gleichgültig, ob wir eine sphärische oder einfache meinen, weil in jeder sphärischen eine einfache, in jeder einfachen eine sphärische enthalten ist. Deuten wir den bei der Definition des Häufungspunktes vorkommenden Ausdruck \emph{Umgebung} im Sinne von \emph{einfache Umgebung}, so ist auch der Häufungspunkt nichtmetrisch definiert.

1. \emph{Jede konvexe Punktmenge \(\Gamma\), die mehr als einen Punkt enthält, besitzt innere Punkte.}

Denn, wenn die Punktmenge \(\Gamma\) \(r\)-dimensional ist, so kann man ihr ein System \(\mathrm A\) von \(r+1\) Punkten entnehmen, die keiner Mannigfaltigkeit von weniger als \(r\) Dimensionen angehören. Das \(r\)-dimensionale Simplex \(\overline{\mathrm A}\) ist dann in \(\Gamma\) enthalten und besitzt innere Punkte; diese sind auch innere Punkte von \(\Gamma\).

Es sei \(\alpha\) ein beliebiger, \(\beta\) ein innerer Punkt einer konvexen Punktmenge \(\mathrm A\). Gehört dann jeder der Ungleichung \(|\xi-\beta|\leq p\) \((p>0)\) genügende Punkt \(\xi\) aus \(\mathit{Ln.}\mathrm A\) zu \(\mathrm A\), ist \(\gamma=(1-c)\alpha+c\beta\) ein von \(\alpha\) verschiedener Punkt zwischen \(\alpha\) und \(\beta\), also \(0<c\leq1\), \(\delta\) ein Punkt aus \(\mathit{Ln.}\mathrm A\), dessen Abstand von \(\gamma\) nicht größer als \(cp\) ist, und wird \(\beta'\) durch die Gleichung \(\delta=(1-c)\alpha+c\beta'\) bestimmt, so liegt \(\delta\) zwischen \(\alpha\) und \(\beta'\), und es wird \(|\beta'-\beta|=\frac{|\delta-\gamma|}{c}\leq p\). Daher gehört \(\beta'\) und, wegen der Konvexität von \(\mathrm A\), auch \(\delta\) zu \(\mathrm A\). Dies besagt:

2. \emph{Zwischen zwei Punkten einer konvexen Punktmenge, von denen wenigstens einer ein innerer ist, liegen lauter innere Punkte.}

\NFolio{15}{4}Die nicht-inneren Punkte einer konvexen Punktmenge \(\mathrm A\) werden \emph{Begrenzungspunkte} genannt; ihre Gesamtheit heißt \emph{Begrenzung} und, wenn \(\mathrm A\) abgeschlossen und \(n\)-dimensional ist, auch \emph{Oberfläche} von \(\mathrm A\). Aus 2. folgt, daß ein von einem inneren Punkte ausgehender Strahl nicht mehr als einen, eine Gerade, die durch einen inneren Punkt geht, nicht mehr als zwei Begrenzungspunkte enthalten kann.

Eine Strecke, die einen Punkt \(\alpha\) einer Punktmenge \(\mathrm A\) mit einem nicht zu \(\mathrm A\) gehörigen Punkt \(\beta\) verbindet, muß wenigstens einen solchen Punkt \(\gamma\) enthalten, daß in jeder Umgebung von \(\gamma\) auf der Strecke Punkte von \(\mathrm A\) liegen und solche, die nicht zu \(\mathrm A\) gehören. Ist \(\mathrm A\) abgeschlossen, so gehört \(\gamma\) zu \(\mathrm A\) und gehört also, wenn \(\mathrm A\) konvex ist und die Strecke in \(\mathit{Ln.}\mathrm A\) liegt, der Begrenzung an. Die Streckenpunkte zwischen \(\alpha\) und \(\gamma\) liegen dann in, die andern außerhalb \(\mathrm A\).

Es sei \(\mathrm A\) wieder eine beliebige Punktmenge, \(\omega\) ein Punkt in \(\mathit{Ln.}\mathrm A\), \(\mathrm B\) das kleinste \(\mathrm A\) enthaltende Strahlsystem vom Ursprung \(\omega\). \(\overline{\mathrm B}\) ist dann ebenfalls ein Strahlsystem vom Ursprung \(\omega\) und enthält \(\overline{\mathrm A}\); und zwar ist \(\overline{\mathrm B}\) das kleinste derartige Strahlsystem; denn dieses enthält \(\mathrm A\), also \(\mathrm B\), und da es konvex sein muß (§ 19, 6.), auch \(\overline{\mathrm B}\). \(\overline{\mathrm B}\) besteht demnach aus allen Strahlen des Punktes \(\omega\), die wenigstens einen von \(\omega\) verschiedenen Punkt aus \(\overline{\mathrm A}\) enthalten. Ist \(\mathrm B\) innerhalb \(\mathit{Ln.}\mathrm A\) allseitig, so wird \(\overline{\mathrm B}=\mathit{Ln.}\mathrm A\). Nimmt man in diesem Falle, wenn \(r\) die Dimension von \(\mathit{Ln.}\mathrm A\) bezeichnet, \(r+1\) Punkte \(\omega+\alpha_0,\ldots \omega+\alpha_r\) so in \(\mathit{Ln.}\mathrm A\) an, daß \(\omega\) innerer Punkt des von ihnen bestimmten \(r\)-dimensionalen Simplexes ist, so besteht eine Gleichung
\[\omega=c_0(\omega+\alpha_0)+\cdots+c_r(\omega+\alpha_r)\quad(c_0+\cdots+c_r=1,\ c_0>0,\ldots c_r>0). \tag{3.}\]
Wählt man dann auf den durch die Punkte \(\omega+\alpha_i\) gehenden Strahlen des Ursprungs \(\omega\) die Punkte \(\omega+c_0'\alpha_0,\ldots \omega+c_r'\alpha_r\) innerhalb \(\overline{\mathrm A}\) und \(\ne\omega\), und setzt man
\[ \frac{c_0}{c_0'}+\cdots+\frac{c_r}{c_r'}=s, \]
so gehört das durch die Punkte \(\omega+c_i'\alpha_i\) bestimmte Simplex \(\mathrm T\) zu \(\overline{\mathrm A}\), und aus (3.) folgt \(c_0\alpha_0+\cdots+c_r\alpha_r=0\) und weiter
\[ \omega=\frac{c_0}{s c'_0} (\omega+c'_0 \alpha_0)+\cdots+\frac{c_r}{s c'_r} (\omega+c'_r \alpha_r). \]
Diese Gleichung zeigt, daß \(\omega\) innerer Punkt von \(\mathrm T\), also auch von \(\overline{\mathrm A}\) ist. Geht man umgekehrt davon aus, \(\omega\) als inneren Punkt von \(\overline{\mathrm A}\) vorauszusetzen, so folgt unmittelbar \(\overline{\mathrm B}=\mathit{Ln.}\mathrm A\) und hieraus, daß \(\mathrm B\) innerhalb \(\mathit{Ln.}\mathrm A\) \NFolio{15}{5}allseitig ist. --- Setzen wir \(\mathrm A\) konvex voraus, so wird \(\overline{\mathrm A}=\mathrm A\), \(\overline{\mathrm B}=\mathrm B\). Ist \(\omega\) nicht innerer Punkt von \(\mathrm A\), so erfüllt, wie wir sahen, das konvexe Strahlsystem \(\mathrm B\) nicht die ganze Mannigfaltigkeit \(\mathit{Ln.}\mathrm A\). Also ist auch das Strahlsystem \(\mathrm B'\) nur ein echter Teil von \(\mathit{Ln.}\mathrm A\). Ein in \(\mathit{Ln.}\mathrm A\) gelegener Strahl des Ursprungs \(\omega\), der nicht zu \(\mathrm B'\) gehört, enthält aber außer \(\omega\) keinen Punkt von \(\mathrm B'\), also, da \(\mathrm A\) Teil von \(\mathrm B\) und somit \(\mathrm A'\) Teil von \(\mathrm B'\) ist, auch keinen Punkt von \(\mathrm A'\). \(\omega\) kann also in diesem Falle auch nicht innerer Punkt von \(\mathrm A'\) sein. --- Wir fassen diese Ergebnisse in den folgenden Sätzen zusammen.

3. \emph{Ist \(\mathrm A\) eine beliebige Punktmenge, so ist ein Punkt \(\omega\) aus \(\mathit{Ln.}\mathrm A\) dann und nur dann innerer Punkt von \(\overline{\mathrm A}\), wenn das kleinste \(\mathrm A\) enthaltende Strahlsystem vom Ursprunge \(\omega\) innerhalb \(\mathit{Ln.}\mathrm A\) allseitig ist.}

4. \emph{Ist \(\mathrm A\) eine konvexe Punktmenge, so ist jeder innere Punkt von \(\mathrm A'\) auch innerer Punkt von \(\mathrm A\).}

Ist \(\mathrm A\) eine konvexe Punktmenge, die mehr als einen Punkt enthält, \(\mathrm B\) das System der inneren Punkte (Satz 1.), so ist \(\mathrm B\) konvex (Satz 2.). Jeder Punkt \(\alpha\) von \(\mathrm A\) gehört zu \(\mathrm B'\), weil auf der Verbindungsstrecke von \(\alpha\) mit einem Punkte aus \(\mathrm B\), mit eventueller Ausnahme von \(\alpha\) selbst, nur Punkte aus \(\mathrm B\) liegen. \(\mathrm B'\) enthält also \(\mathrm A\), mithin auch \(\mathrm A'\). Da aber \(\mathrm B\) Teil von \(\mathrm A\) ist, so ist \(\mathrm B'\) Teil von \(\mathrm A'\), und es ergibt sich \(\mathrm B'\) = \(\mathrm A'\).

Es sei \(\mathrm A\) wieder eine konvexe Punktmenge, \(r\) ihre Dimension, und es werde \(\mathit{Ln.}\mathrm A=\Lambda\) gesetzt. Wir projizieren auf eine lineare Mannigfaltigkeit \(\mathrm M\) und erhalten als Projektion von \(\Lambda\) eine lineare Mannigfaltigkeit \(\Lambda_1\), als Projektion von \(\mathrm A\) eine konvexe Punktmenge \(\mathrm A_1\). Es sei \(\omega\) ein innerer Punkt von \(\mathrm A\), \(\omega_1\) seine Projektion. Wenn sich \(\Lambda_1\) nicht auf einen Punkt reduziert, so können wir von \(\omega_1\) aus innerhalb \(\Lambda_1\) Strahlen ziehen. Jeder solche Strahl ist die Projektion wenigstens eines in \(\Lambda\) gelegenen Strahles des Ursprungs \(\omega\). Nehmen wir auf diesem innerhalb \(\mathrm A\) einen von \(\omega\) verschiedenen Punkt \(\eta\) an, so ist seine Projektion \(\eta_1\ne\omega_1\) und liegt in \(\mathrm A_1\) sowie auf dem durch \(\omega_1\) gezogenen Strahle. Da dieser innerhalb \(\Lambda_1\) beliebig war, so ist das kleinste \(\mathrm A_1\) enthaltende Strahlsystem des Ursprungs \(\omega_1\) innerhalb \(\Lambda_1\) allseitig, \(\omega_1\) ein innerer Punkt von \(\mathrm A_1\). Dieses Resultat muß auch noch gelten, wenn wir unter Beibehaltung der übrigen Annahmen die Konvexität von \(\mathrm A\) aufgeben. Denn alsdann ist doch der innere Punkt \(\omega\) auch innerer Punkt eines konvexen \(r\)-dimensionalen Teils von \(\mathrm A\), nämlich \NFolio{15}{6}einer gewissen sphärischen oder einfachen Umgebung. --- Führen wir jetzt wieder die Annahme der Konvexität von \(\mathrm A\) ein, und bezeichnen wir mit \(\mathrm B\) das System der inneren Punkte von \(\mathrm A\), mit \(\mathrm B_1\) seine Projektion. \(\mathrm B_1\) ist wie \(\mathrm B\) konvex und enthält, wie soeben gezeigt, nur innere Punkte von \(\mathrm A_1\). \(\mathrm B_1\) enthält aber auch alle inneren Punkte von \(\mathrm A_1\). Ist nämlich \(\alpha_1\) zunächst ein beliebiger Punkt von \(\mathrm A_1\), so ist \(\alpha_1\) Projektion eines Punktes \(\alpha\) von \(\mathrm A\), \(\alpha\) Häufungspunkt von \(\mathrm B\) und daher (weil beim Projizieren nie eine Verlängerung der Strecken eintritt) \(\alpha_1\) Häufungspunkt von \(\mathrm B_1\). \(\mathrm A_1\) ist also Teil von \(\mathrm B_1'\). Jeder innere Punkt von \(\mathrm A_1\) ist also innerer Punkt von \(\mathrm B_1'\) und daher (Satz 4.) auch (innerer) Punkt von \(\mathrm B_1\), d. h. Projektion eines inneren Punktes von \(\mathrm A\). Also:

5. \emph{Wenn die Projektion einer Punktmenge \(\mathrm A\) auf eine lineare Mannigfaltigkeit \(\mathrm M\) sich nicht auf einen einzigen Punkt reduziert, so ist die Projektion jedes inneren Punktes von \(\mathrm A\) ein innerer Punkt der Projektion. Ist \(\mathrm A\) konvex, so ist auch jeder innere Punkt der Projektion Projektion wenigstens eines inneren Punktes von \(\mathrm A\).}

Es sei \(\mathrm A\) eine \(r\)-dimensionale konvexe und abgeschlossene Punktmenge, \(\Lambda=\mathit{Ln.}\mathrm A\), \(\omega\) ein innerer Punkt von \(\mathrm A\). Wir setzen \(\Lambda=\omega+\mathrm M\). Ein in \(\Lambda\) gelegener Strahl vom Ursprung \(\omega\) liegt entweder ganz in \(\mathrm A\), oder ein bestimmtes Stück dieses Strahles gehört \(\mathrm A\) an. Die Länge dieses Stückes bezeichnen wir mit \(l(\alpha)\), wenn \(\alpha\) die Richtung des Strahles ist. \(l(\alpha)\) bleibt oberhalb einer festen positiven Größe und ist eventuell \(=\infty\) zu setzen. Wir definieren ferner eine Funktion \(f(\xi)\) für alle Zahlen \(\xi\) des Moduls \(\mathrm M\) durch die Gleichungen
\[ f(0)=0, \quad f(\xi)=|\xi|:l\left(\frac{\xi}{|\xi|}\right) \qquad (\xi\ne0), \]
wobei im Fall \(l\left(\frac{\xi}{|\xi|}\right)=\infty\) \(f(\xi)=0\) zu setzen ist\footnote{Vgl. H. Minkowski, Geometrie der Zahlen, § 4.}. Hiernach ist für \(c>0\) \(f(c\xi)=cf(\xi)\), \(\lim_{\xi=0} f(\xi)=0\), und die Ungleichung \(f(\xi)\leq1\) drückt aus, daß der Punkt \(\omega+\xi\) zu \(\mathrm A\) gehört, die Ungleichung \(f(\xi)<1\), daß er innerer Punkt von \(\mathrm A\) ist. Ist \(f(\gamma)>0\), \(f(\delta)>0\), und wird \(f(\gamma)=c\), \(f(\delta)=d\), \(\gamma=c\gamma'\), \(\delta=d\delta'\) gesetzt, so ergibt sich \(f(\gamma')=1\), \(f(\delta')=1\). Daher gehören die Punkte \(\omega+\gamma'\), \(\omega+\delta'\), ebenso der zwischen ihnen gelegene Punkt \NFolio{15}{7}\(\omega+\frac{c\gamma'+d\delta'}{c+d}=\omega+\frac{\gamma+\delta}{c+d}\) zu \(\mathrm A\), und es folgt \(f\left(\frac{\gamma+\delta}{c+d}\right)\leq1\), \(f(\gamma+\delta)\leq c+d=f(\gamma)+f(\delta)\),
\[f(\gamma+\delta)\leq f(\gamma)+f(\delta). \tag{4.}\]
Um zu zeigen, daß diese Ungleichung auch in den vorher ausgeschlossenen Fällen \(f(\gamma)=0\), \(f(\delta)=0\) gilt, bezeichnen wir mit \(c_1\) und \(d_1\) irgend zwei den Ungleichungen \(c_1>f(\gamma)\), \(d_1>f(\delta)\) genügende Zahlen, so daß \(c_1+d_1\) jede Zahl oberhalb \(f(\gamma)+f(\delta)\) sein kann, und setzen \(\gamma=c_1 \gamma_1\), \(\delta=d_1 \delta_1\). Dann ist \(f(\gamma_1)<1\), \(f(\delta_1)<1\); \(\omega+\gamma_1\), \(\omega+\delta_1\), \(\omega+\frac{c_1 \gamma_1+d_1 \delta_1}{c_1+d_1}=\omega+\frac{\gamma+\delta}{c_1+d_1}\) sind innere Punkte von \(\mathrm A\); es wird \(f(\gamma+\delta)<c_1+d_1\). D. h. jede Zahl die \(>f(\gamma)+f(\delta)\) ist, ist auch \(>f(\gamma+\delta)\), woraus wieder (4.) folgt. Setzt man in (4.) \(\gamma+\delta=\beta\), so erhält man \(f(\beta)-f(\gamma)\leq f(\beta-\gamma)\), ebenso \(f(\gamma)-f(\beta)\leq f(\gamma-\beta)\), woraus in Verbindung mit \(\lim_{\xi=0} f(\xi)=0\) folgt, daß die Funktion \(f(\xi)\) in ihrem ganzen Verlaufe stetig ist. --- Da für jede Richtung \(\alpha\) aus \(\mathrm M\) \(f(\alpha)=1 : l(\alpha)\), \(l(\alpha)=1 : f(\alpha)\) wird, so ist auch die Funktion \(l(\alpha)\) stetig, soweit sie endlich ist. Ist daher die Funktion \(l(\alpha)\) überall endlich, so ist sie auch beschränkt. D. h. eine konvexe Punktmenge, die keinen Halbstrahl enthält, ist absolut beschränkt. ---

Es sei \(\omega\) ein Punkt einer konvexen abgeschlossenen Punktmenge \(\mathrm A\), \(\omega+\mathrm B\) das System derjenigen Strahlen des Ursprungs \(\omega\), die ganz in \(\mathrm A\) liegen, \(\Gamma\) das System aller Punkte \(\gamma\), für welche \(\gamma\mathrm A\) nach oben beschränkt ist. Dann ist \(\Gamma\) ein konvexes Strahlsystem vom Ursprung 0 (§ 19, 2.), ebenso \(\Gamma'\). Für jede Zahl \(\gamma\) aus \(\Gamma\) ist \(\gamma\mathrm A\), und da \(\omega+\mathrm B\) Teil von \(\mathrm A\) ist, auch \(\gamma(\omega+\mathrm B)\) und deshalb auch \(\gamma \mathrm B\) nach oben beschränkt. Da \(\mathrm B\) Strahlsystem vom Ursprung 0 ist, so ist 0 die obere Grenze von \(\gamma \mathrm B\) (§ 19). Für jedes Zahlenpaar \(\beta\), \(\gamma\) aus \(\mathrm B\), \(\Gamma\) ist daher \(\beta \gamma\leq0\). Mithin ist 0 obere Schranke von \(\beta \Gamma\), und da \(\Gamma\) ein Strahlsystem vom Ursprung 0 ist, auch obere \emph{Grenze} von \(\beta \Gamma\), ebenso von \(\beta \Gamma'\). Wird andererseits von einer Zahl \(\beta\) vorausgesetzt, daß \(\beta \Gamma'\) die 0 zur oberen Grenze hat, und stellt die Ungleichung \(\gamma \xi\leq g\) irgendeinen \(\mathrm A\) enthaltenden Halbraum dar, so gehört \(\gamma\) zu \(\Gamma\), und es wird daher für \(p>0\)
\[ \gamma(\omega+p\beta)\leq\gamma \omega\leq g. \]
Der Punkt \(\omega+p\beta\) gehört demnach zu jedem \(\mathrm A\) enthaltenden Halbraum, also zu \(\mathrm A\) selbst. \(\beta\) ist daher Punkt von \(\mathrm B\). Somit sind \(\mathrm B\) und \(\Gamma'\) komplementäre\NFolio{15}{8} Strahlsysteme. Hieraus ist auch zu sehen, daß das Strahlsystem \(\mathrm B\) konvex, abgeschlossen und unabhängig davon ist, welcher Punkt \(\omega\) in \(\mathrm A\) gewählt wurde. Somit ist gezeigt:

6. \emph{Ist \(\mathrm A\) eine konvexe abgeschlossene Punktmenge, \(\Gamma\) das System aller Punkte \(\gamma\), für welche \(\gamma\mathrm A\) nach oben beschränkt ist, also ein konvexes Strahlsystem vom Ursprung 0, \(\mathrm B\) das zu \(\Gamma'\) komplementäre Strahlsystem, \(\omega\) ein beliebiger Punkt aus \(\mathrm A\), so besteht \(\omega+\mathrm B\) aus allen den Strahlen des Ursprungs \(\omega\), die ganz in \(\mathrm A\) liegen.}

7. \emph{Durch jeden Punkt \(\omega\) auf der Oberfläche einer \(n\)-dimensionalen konvexen abgeschlossenen Punktmenge \(\mathrm A\) geht wenigstens eine Stützebene.}

Denn das kleinste \(\mathrm A\) enthaltende Strahlsystem \(\mathrm B\) vom Ursprung \(\omega\) ist nicht allseitig (Satz 3.), besitzt also Stützebenen. Diese gehen durch \(\omega\) und sind Stützebenen von \(\mathrm A\). --- Aus der S. 253\Sic{15-2} Zeile 7 ff. gemachten Bemerkung folgt:

8. \emph{Eine konvexe abgeschlossene Punktmenge ohne Begrenzung ist eine lineare Mannigfaltigkeit.} ---

9. \emph{Ist \(\Phi\) die Begrenzung einer konvexen abgeschlossenen Punktmenge \(\mathrm A\), und \(\mathrm A\) keine Halbmannigfaltigkeit, so ist \(\overline{\Phi}=\mathrm A\).}

Beim Beweise dürfen wir ohne Beeinträchtigung der Allgemeinheit annehmen, daß \(\mathrm A\) \(n\)-dimensional ist. Dann folgt, da \(\mathrm A\) kein Halbraum ist, daß \(\mathrm A\) wenigstens nach zwei Richtungen \(\alpha\), \(\beta\) beschränkt ist (§ 11, 3.). Man kann dann eine dritte Richtung \(\gamma\) so bestimmen, daß \(\alpha\gamma>0\), \(\beta\gamma<0\) ist. Sind nun \(\alpha\xi=a\), \(\beta\xi=b\) die Gleichungen der Stützebene in den Richtungen \(\alpha\), \(\beta\), so wird für einen inneren Punkt \(\omega\) von \(\mathrm A\) \(\omega\alpha<a\), \(\omega\beta<b\). Durchläuft \(x\) die positiven Zahlen, so werden die Ausdrücke \((\omega+x\gamma)\alpha\), \((\omega-x\gamma)\beta\) schließlich die Werte \(a\) bzw. \(b\) übersteigen. Dies besagt, daß auf der Geraden durch \(\omega\) mit den Richtungen \(\pm \gamma\) zu beiden Seiten von \(\omega\) äußere Punkte, also auch Punkte der Begrenzung \(\Phi\) liegen. Daher gehört \(\omega\) zu \(\overline{\Phi}\), womit 9. bewiesen ist.

Es sei \(\mathrm A\) eine konvexe, abgeschlossene, \(n\)-dimensionale, nicht den ganzen Raum erfüllende Punktmenge. --- Ist \(\mathrm A\) nur nach einer Richtung beschränkt, so ist \(\mathrm A\) ein Halbraum, man kann also auf der Oberfläche von jedem Punkte zu jedem andern auf geradlinigem Wege gelangen. Ist \(\mathrm A\) nach zwei entgegengesetzten Richtungen \(\alpha,-\alpha\) beschränkt, so besteht \(\mathrm A\) aus allen Punkten \(\xi\), welche einer Ungleichung von der Form \NFolio{15}{9}\(a\leq\alpha \xi\leq b\) genügen. Die Oberfläche besteht aus den beiden Parallelebenen \(\alpha \xi=a\), \(\alpha \xi=b\), also aus zwei getrennten Stücken. Wir wollen zeigen, daß in allen andern Fällen die Oberfläche kontinuierlich verläuft, d. h., daß man auf ihr von jedem Punkte zu jedem anderen auf einem kontinuierlichen Wege gelangen kann. --- Zu diesem Zweck betrachten wir zwei Oberflächenpunkte und bezeichnen mit \(\omega\) den Mittelpunkt, mit \(\pm \alpha\) die Richtung, mit \(2a\) die Länge ihrer Verbindungsstrecke, mit \(\Lambda\) die Gerade, in welcher sie liegt. Wenn die Verbindungsstrecke ganz auf der Oberfläche liegt, so stellt sie selbst einen Weg der verlangten Art dar. Von diesem Falle sehen wir jetzt ab. Die Verbindungsstrecke enthält dann außer den Oberflächenpunkten \(\omega \pm a\alpha\) nur noch innere Punkte. --- Es seien \(\mathrm T_1\), \(\mathrm T_2\) Stützebenen durch \(\omega+a\alpha\) bzw. \(\omega-a\alpha\). Diese können nicht beide vollständig in \(\mathrm A\) liegen; sonst müßten sie parallel sein (weil eine konvexe Punktmenge, die zwei nicht parallele Ebenen enthält, notwendig den ganzen Raum umfaßt), und \(\mathrm A\) würde aus den Punkten zwischen ihnen bestehen. Da wir dies ausgeschlossen haben, so wird wenigstens die eine der Stützebenen \(\mathrm T_1\), \(\mathrm T_2\), etwa \(\mathrm T_1\) Punkte enthalten, die nicht zu \(\mathrm A\) gehören. Es sei dann \(\Lambda_1\) eine durch \(\omega+a\alpha\) gehende, in \(\mathrm T_1\), aber nicht vollständig in \(\mathrm A\) gelegene Gerade, \(\mathrm N\) die lineare zweidimensionale Mannigfaltigkeit, welche \(\Lambda\) und \(\Lambda_1\) verbindet, \(\mathrm A_1\) der Durchschnitt von \(\mathrm A\) und \(\mathrm N\). \(\mathrm A_1\) liegt ganz in der einen der beiden Halbmannigfaltigkeiten, in welche \(\mathrm N\) durch \(\Lambda_1\) geteilt wird. Wenn es also in \(\mathrm N\) Strahlen des Ursprungs \(\omega+a\alpha\) gibt, die ganz in \(\mathrm A\) liegen, so müssen sie eben dieser Halbmannigfaltigkeit angehören; sie bilden ferner ein konvexes System (Satz 6.). Zwei Strahlen \(\Sigma_1\) und \(\Sigma_2\) dieses Systems, das wir \((\omega+a\alpha)+\Sigma\) nennen wollen, können nicht in die Gerade \(\Lambda_1\) fallen, da diese nicht ganz in \(\mathrm A\) liegt. Es kann auch der in \(\Lambda\) gelegene und durch \(\omega\) gehende Strahl des Ursprungs \(\omega+a\alpha\), da von ihm nur ein endliches Stück \(\mathrm A\) angehört, nicht zwischen \(\Sigma_1\) und \(\Sigma_2\) liegen. Daher liegt das ganze System \((\omega+a\alpha)+\Sigma\) auf einer Seite der Geraden \(\Lambda\) und dasselbe gilt von dem System \(\omega+\Sigma\), welches die ganz in \(\mathrm A\) gelegenen Strahlen von \(\mathrm N\) mit dem Ursprung \(\omega\) umfaßt. Von den beiden Halbmannigfaltigkeiten, in welche \(\mathrm N\) durch \(\Lambda\) zerlegt wird, hat daher wenigstens die eine, \(\mathrm N_1\), nur eine absolut beschränkte Punktmenge mit \(\mathrm A\) gemein. Ist \(\beta\) die Richtung des in \(\mathrm N_1\) gelegenen zu \(\Lambda\) senkrechten Strahles, \(x\) eine Veränderliche, die das Intervall 0 bis \(\pi\) durchläuft, und wird \NFolio{15}{10}\[ \cos x\cdot\alpha+\sin x\cdot\beta=\xi \]
gesetzt, so wird
\[ \xi^2=1, \quad \beta \xi=\sin x\geq0. \]
\(\xi\) stellt also die Richtung eines Strahls vom Ursprung \(\omega\) dar, der ganz in \(\mathrm N_1\) liegt, von dem also nur ein endliches Stück, das wir \(l(\xi)\) nennen wollen, zu \(\mathrm A\) gehört. \(l(\xi)\) ist eine stetige Funktion von \(\xi\), also auch von \(x\). Ebenso ist
\[ \omega+l(\xi)\cdot\xi \]
eine stetige Funktion von \(x\). Dieser Ausdruck stellt aber den Schnittpunkt des Strahls mit der Oberfläche dar. Für \(x=0\) und \(x=\pi\) erhalten wir die beiden gegebenen Oberflächenpunkte \(\omega+a\alpha\), \(\omega-a\alpha\). Der variable Punkt \(\omega+l(\xi)\cdot\xi\) beschreibt also eine stetige in \(\mathrm N\) liegende Linie, die ganz auf der Oberfläche verläuft und die beiden gegebenen Punkte verbindet. Wir geben diesem Resultat die folgende Fassung:

10. \emph{Abgesehen von denjenigen Fällen, wo die Begrenzung einer abgeschlossenen konvexen Punktmenge in zwei parallele Mannigfaltigkeiten zerfällt, besteht die Begrenzung aus \emph{einem} Stück. Je zwei ihrer Punkte lassen sich durch eine stetige ganz der Begrenzung angehörige und in einer zweidimensionalen linearen Mannigfaltigkeit gelegene Linie verbinden.}

§ 27. \emph{Konvexe Körper.}

Unter einem \Example{46}konvexen \(r\)-dimensionalen Körper verstehen wir eine \(r\)-dimensionale, konvexe, abgeschlossene und absolut beschränkte Punktmenge. Wird die Dimension nicht angegeben, so ist stets ein \(n\)-dimensionaler Körper gemeint. --- In bezug auf einen konvexen Körper \(\mathrm K\) zerfallen die Punkte des Raumes in drei Arten: \emph{innere Punkte}, \emph{Oberflächenpunkte} und \emph{äußere}, d. h. \(\mathrm K\) nicht angehörige. Ebenso sind drei Arten linearer Mannigfaltigkeiten zu unterscheiden: 1) solche, die innere Punkte enthalten und (vom ganzen Raum \(\mathrm P\) abgesehen) \emph{schneidende} heißen sollen, 2) solche, die keinen inneren, aber wenigstens einen Oberflächenpunkt enthalten, 3) solche, die nur äußere Punkte enthalten, und die wir darum \emph{äußere} Mannigfaltigkeiten nennen. --- Wenn eine Ebene \(\Lambda\) den Körper \(\mathrm K\) schneidet, also einen inneren Punkt \(\alpha\) enthält, so gehört eine gewisse (\(n\)-dimensionale) Umgebung von \(\alpha\) dem Körper \(\mathrm K\) an, und es liegen daher zu beiden Seiten von \(\Lambda\) Punkte von \(\mathrm K\). Umgekehrt: Wenn zu beiden Seiten einer Ebene \(\Lambda\) Punkte aus \(\mathrm K\) liegen, so schneidet \(\Lambda\) den Körper. Denn da in jeder Umgebung eines Punktes von \(\mathrm K\) auch \NFolio{15}{11}innere Punkte von \(\mathrm K\) liegen, so gibt es unter der gemachten Annahme zwei innere Punkte \(\alpha\), \(\beta\) zu beiden Seiten von \(\Lambda\). Die Verbindungsstrecke von \(\alpha\) und \(\beta\) schneidet dann \(\Lambda\) in einem inneren Punkte. Ist \(\Lambda\) eine äußere Ebene, so muß für den Abstand der Punkte des Körpers von der Ebene \(\Lambda\) eine positive untere Grenze existieren, \(\Lambda\) ist also nicht Stützebene. Eine Ebene gehört also dann und nur dann der unter 2) genannten Kategorie an, wenn sie Stützebene ist. Wir wollen jetzt auch die Mannigfaltigkeiten von weniger als \(n-1\) Dimensionen, die dem Falle 2) entsprechen, als \emph{stützende} bezeichnen. --- Zu den schneidenden Mannigfaltigkeiten rechnen wir auch die inneren Punkte, zu den stützenden die Oberflächenpunkte.

Über die Beziehungen der Mannigfaltigkeiten der verschiedenen Arten untereinander gilt zunächst:

1. \emph{Ist \(\Lambda_r\) eine lineare \(r\)-dimensionale Mannigfaltigkeit \((r\geq1)\) und \(s<r\), so gibt es unter den in \(\Lambda_r\) enthaltenen linearen Mannigfaltigkeiten von \(s\) Dimensionen,}
\Li{a)}{\emph{wenn \(\Lambda_r\) äußere Mannigfaltigkeit ist, nur äußere,}}
\Li{b)}{\emph{wenn \(\Lambda_r\) den Körper stützt, äußere und stützende,}}
\Li{c)}{\emph{wenn \(\Lambda_r\) den Körper schneidet, äußere, stützende und schneidende.}}

\emph{Beweis:} Die Behauptung a) versteht sich von selbst; ebenso ist klar, daß \(\Lambda_r\) im Falle b) keine schneidenden Mannigfaltigkeiten enthalten kann, und daß es unter den in \(\Lambda_r\) enthaltenen Mannigfaltigkeiten von \(s\) Dimensionen im Falle b) stützende, im Falle c) schneidende gibt. Ist ferner \(\alpha\) die Richtung einer in \(\Lambda_r\) liegenden Geraden, \(\mathrm N\) eine äußere Schranke von \(\mathrm K\) nach der Richtung \(\alpha\), so wird \(\Lambda_r\) von der Ebene \(\mathrm N\) in einer äußeren \((r-1)\)-dimensionalen Mannigfaltigkeit geschnitten, und in dieser ist eine ebensolche von \(s\) Dimensionen enthalten. Äußere \(s\)-dimensionale Mannigfaltigkeiten sind also stets vorhanden. Endlich enthält \(\Lambda_r\) im Falle c) innere und äußere, also auch Oberflächenpunkte. Eine durch einen solchen gehende Stützebene schneidet \(\Lambda_r\) in einer stützenden \((r-1)\)-dimensionalen Mannigfaltigkeit, die eine ebensolche von \(s\) Dimensionen enthält.

Dem Satze 1. steht der folgende dual gegenüber:

2. \emph{Ist \(\Lambda_r\) eine lineare \(r\)-dimensionale Mannigfaltigkeit, \(0\leq r<n-1\) und \(n>s>r\), so gibt es unter den durch \(\Lambda_r\) gehenden linearen Mannigfaltigkeiten von \(s\) Dimensionen, \NFolio{15}{12}}
\Li{a)}{\emph{wenn \(\Lambda_r\) den Körper schneidet, nur schneidende,}}
\Li{b)}{\emph{wenn \(\Lambda_r\) den Körper stützt, schneidende und stützende,}}
\Li{c)}{\emph{wenn \(\Lambda_r\) äußere Mannigfaltigkeit ist, schneidende, stützende und äußere.}}

Hier leuchtet unmittelbar die Richtigkeit der Behauptung a) ein, ferner, daß in jedem Falle schneidende \(s\)-dimensionale Mannigfaltigkeiten durch \(\Lambda_r\) gehen und daß im Falle b) durch \(\Lambda_r\) keine äußeren Mannigfaltigkeiten gehen können. Es bleibt noch übrig, im Falle b) stützende, im Falle c) stützende und äußere \(s\)-dimensionale Mannigfaltigkeiten durch \(\Lambda_r\) nachzuweisen. Hierzu ist nur der Nachweis stützender bzw. äußerer Ebenen durch \(\Lambda_r\) zu führen. Denn haben wir durch \(\Lambda_r\) eine äußere Ebene \(\Lambda_{n-1}\), so ist jede durch \(\Lambda_r\) gehende in \(\Lambda_{n-1}\) gelegene Mannigfaltigkeit auch eine äußere; haben wir durch \(\Lambda_r\) eine Stützebene \(\Lambda_{n-1}\), und ist \(\omega\) ein \(\Lambda_{n-1}\) und \(\mathrm K\) gemeinsamer Punkt, so ist jede \(\Lambda_r\) und \(\omega\) enthaltende und in \(\Lambda_{n-1}\) gelegene Mannigfaltigkeit auch eine stützende. --- Ist nun \(r=0\), also \(\Lambda_r\) ein Punkt \(\omega\), so ist dieser im Falle b) auf der Oberfläche gelegen, und es gibt durch \(\omega\) wenigstens eine Stützebene. Im Falle c) ist \(\omega\) äußerer Punkt, und es gibt einen Punkt \(\alpha\) des Körpers \(\mathrm K\), dessen Abstand \(|\alpha-\omega|\) ein Minimum ist. Die Ebene \(\mathrm N\), welche durch \(\omega\) geht und auf der Verbindungsgeraden von \(\omega\) und \(\alpha\) senkrecht steht, ist dann eine äußere. --- Den Fall \(r>0\) führen wir auf den Fall \(r=0\) zurück, indem wir auf \(\Lambda_r\) einen Punkt \(\omega\) annehmen, der im Falle b) der Oberfläche angehören soll, \(\Lambda_r=\omega+\mathrm M\) setzen und auf den zu \(\mathrm M\) komplementären Modul \(\mathrm M_1\) projizieren. Die Projektion \(\mathrm K_1\) von \(\mathrm K\) ist dann ein konvexer \((n-r)\)-dimensionaler Körper, die Projektion von \(\Lambda_r\) ein Punkt \(\omega_1\); und jeder Raumpunkt, dessen Projektion \(\omega_1\) ist, liegt in \(\Lambda_r\). Nach § 26, 5. können wir daher schließen, daß im Falle b) \(\omega_1\) der Begrenzung von \(\mathrm K_1\) angehört, während im Falle c) \(\omega_1\) äußerer Punkt von \(\mathrm K_1\) ist. Indem wir die für \(r=0\) erhaltenen Resultate anwenden, schließen wir, daß es unter den durch \(\omega_1\) gehenden und in \(\mathrm M_1\) gelegenen \((n-r-1)\)-dimensionalen Mannigfaltigkeiten im Falle b) solche, die \(\mathrm K_1\) stützen, im Falle c) äußere gibt. Diese Mannigfaltigkeiten sind aber die Projektionen von Ebenen, die durch \(\Lambda_r\) gehen und in bezug auf \(\mathrm K\) stützende bzw. äußere sind. --- Es sei \(\mathrm B\) das kleinste \(\mathrm K\) enthaltende Strahlsystem vom Ursprung \(\Lambda_r\) \((r\geq0)\). \(\mathrm B\) ist konvex und, wenn \(\Lambda_r\) äußere Mannigfaltigkeit ist, auch \NFolio{15}{13}abgeschlossen (§ 18). Ist in diesem Falle \(\mathrm N\) eine durch \(\Lambda_r\) gehende in bezug auf \(\mathrm K\) äußere Ebene, so liegt \(\mathrm B\) ganz in dem von \(\mathrm N\) begrenzten Halbraum, dem auch \(\mathrm K\) angehört. \(\mathrm B\) besteht aus allen Halbmannigfaltigkeiten des Ursprungs \(\Lambda_r\), welche Punkte von \(\mathrm K\) enthalten. Da \(\mathrm N\) keine solchen Punkte enthält, so hat \(\mathrm N\) mit \(\mathrm B\) nur die Punkte von \(\Lambda_r\) gemein, und da \(\mathrm N\) jeden Ursprungspunkt von \(\mathrm B\) enthalten muß, so ist \(\Lambda_r\) der totale Ursprung von \(\mathrm B\). Ist ferner \(\beta\) ein nicht in \(\Lambda_r\) gelegener Oberflächenpunkt von \(\mathrm B\), \(\mathrm N_1\) eine durch \(\beta\) gehende Stützebene von \(\mathrm B\), so enthält \(\mathrm N_1\) auch Punkte von \(\mathrm K\), stellt also eine durch \(\Lambda_r\) gehende Stützebene von \(\mathrm K\) dar. Damit ist der Rest des Satzes 2. erledigt. --- Da im Falle b) durch \(\Lambda_r\) eine Stützebene gelegt werden kann, so ist auch in diesem Falle das Strahlsystem \(\mathrm B\), ebenso wie \(\mathrm B'\) in einem Halbraum enthalten. Im Falle a) aber kann \(\mathrm B\) keine Stützebene besitzen, da diese durch \(\Lambda_r\) gehen und auch für \(\mathrm K\) Schranke sein müßte, während doch in diesem Falle jede Ebene durch \(\Lambda_r\) den Körper schneidet. Das konvexe System \(\mathrm B\) erfüllt also hier den ganzen Raum \(\mathrm P\). Somit ergibt sich:

3. \emph{Das kleinste, einen konvexen Körper enthaltende Strahlsystem \(\mathrm B\) vom Ursprung \(\Lambda\) ist dann und nur dann \(=\mathrm P\), wenn \(\Lambda\) den Körper schneidet. Ist die Mannigfaltigkeit \(\Lambda\) eine äußere, so stellt sie den totalen Ursprung von \(\mathrm B\) dar.}

Die Stützmannigfaltigkeiten \(\Lambda\) des konvexen Körpers \(\mathrm K\) teilen wir nach „\emph{Ordnung}“ und „\emph{Klasse}“ ein. Die Ordnung \(r\) bezeichnet die Dimension des Durchschnitts von \(\Lambda\) und \(\mathrm K\), die Klasse wird \(=k\) gesetzt, wenn die Stufe des kleinsten abgeschlossenen, \(\mathrm K\) enthaltenden Strahlsystems vom Ursprung \(\Lambda\) durch \(n-1-k\) gegeben wird. Beispielsweise sind bei der Kugel Ordnung und Klasse aller Stützmannigfaltigkeiten \(=0\). Bei einem Polyeder im dreidimensionalen Raum hat man Stützgeraden 0-ter und erster, Stützebenen 0-ter, erster und zweiter Ordnung. Mannigfaltigkeiten zweiter Klasse sind die Ecken, erster Klasse die übrigen auf den Kanten gelegenen Punkte, sowie die Geraden, in denen die Kanten liegen. Bei einem Kreiskegel ist 2 die Ordnung der Grundfläche und die Klasse der Spitze. Die Mantellinien und die in der Ebene des Grundkreises gelegenen und diesen schneidenden Geraden haben die Ordnung 1, die Klasse 0; die Tangenten des Grundkreises und die Geraden, welche mit dem Kegel nur die Spitze gemein haben, haben die Ordnung 0 und die Klasse 1.

\NFolio{15}{14}§ 28. \emph{Relativ innere Punkte, relativ schneidende Mannigfaltigkeiten.}

Auch in bezug auf einen \(r\)-dimensionalen Körper \(\mathrm K_r\) können wir die sämtlichen linearen Mannigfaltigkeiten \(\Lambda\) des \(n\)-dimensionalen Raumes in drei Arten: äußere, d. h. keinen Punkt von \(\mathrm K_r\) enthaltende, stützende und schneidende einteilen. Dabei bezeichnen wir aber --- in Übereinstimmung mit der früher für Stützebenen gegebenen Definition --- die Mannigfaltigkeit \(\Lambda\) nur dann als schneidend, wenn sie innere Punkte enthält, ohne doch den Körper \(\mathrm K_r\) ganz in sich aufzunehmen. Ist also \(\mathrm K_r\) ganz in \(\Lambda\) enthalten, so soll \(\Lambda\) als Stützmannigfaltigkeit gelten.

In dem Körper \(\mathrm K_r\) sind konvexe Teilkörper (gleicher oder geringerer Dimension) enthalten. Wir sagen, daß die lineare Mannigfaltigkeit \(\Lambda\) den Körper \(\mathrm K_r\) \emph{relativ schneidet}, wenn sie einen konvexen Teilkörper von \(\mathrm K_r\) schneidet. Zu den relativ schneidenden Mannigfaltigkeiten rechnen wir auch die \emph{relativ inneren Punkte}, d. h. diejenigen, welche innere Punkte eines konvexen Teilkörpers sind. Diejenigen Stützmannigfaltigkeiten (Oberflächenpunkte), welche nicht relativ schneiden (keine relativ inneren Punkte sind), bezeichnen wir als \emph{wesentliche Stützmannigfaltigkeiten}.

\emph{Beispiel:} Beim konvexen Polyeder des dreidimensionalen Raumes sind die wesentlichen Stützmannigfaltigkeiten: die Ecken, diejenigen durch eine Ecke gehenden Geraden, welche sonst keinen Punkt mit dem Körper gemein haben, die Geraden, in denen die Kanten liegen, alle Stützebenen sowie der ganze Raum.

Wir beweisen jetzt:

1. \emph{In bezug auf den \(r\)-dimensionalen Körper \(\mathrm K_r\) ist die lineare Mannigfaltigkeit \(\Lambda\) dann und nur dann eine relativ schneidende, wenn von \(\mathrm K_r\) nach Weglassung aller in \(\Lambda\) gelegener Punkte eine nicht konvexe Punktmenge zurückbleibt.}

Es sei nämlich \(\Sigma\) das (eventuell leere) System der Punkte, welche zu \(\mathrm K_r\) nicht aber zu \(\Lambda\) gehören. Wenn \(\Lambda\) den Körper relativ schneidet, so enthält \(\Lambda\) einen Punkt \(\alpha\) von \(\mathrm K_r\), von dem eine gewisse, etwa \(r_1\)-dimensionale Umgebung zu \(\mathrm K_r\) gehört, ohne ganz in \(\Lambda\) zu liegen. In dieser Umgebung kann man durch \(\alpha\) eine Strecke ziehen, die in \(\mathrm K_r\) liegt und mit \(\Lambda\) nur den Punkt \(\alpha\) gemein hat. Sind \(\beta,\gamma\) zwei Punkte dieser Strecke zu beiden Seiten von \(\alpha\), so gehören \(\beta\) und \(\gamma\) zu \(\Sigma\), während \(\alpha\) nicht zu \(\Sigma\) gehört. \(\Sigma\) ist also nicht konvex. Wird andererseits \(\Sigma\) als nicht konvex \NFolio{15}{15}vorausgesetzt, so kann man in \(\Sigma\) zwei Punkte \(\beta,\gamma\) finden, deren Verbindungsstrecke einen nicht zu \(\Sigma\) gehörigen Punkt \(\alpha\) enthält. Die Strecke stellt dann einen eindimensionalen Teilkörper von \(\mathrm K_r\) dar, welcher in \(\alpha\) von \(\Lambda\) geschnitten wird; \(\Lambda\) ist also bezüglich \(\mathrm K_r\) relativ schneidend.

Es bezeichne wieder \(\mathrm K_r\) einen \(r\)-dimensionalen konvexen Körper. \(\omega\) sei relativ innerer Punkt „\emph{\(p\)-ten Grades}“ (\(p>0\)), d. h. innerer Punkt eines \(p\)-dimensionalen Teilkörpers \(\mathrm K_p\), aber keines Teilkörpers von mehr als \(p\) Dimensionen. Ist \(\gamma\) ein beliebiger Punkt der durch \(\mathrm K_p\) bestimmten linearen \(p\)-dimensionalen Mannigfaltigkeit \(\Lambda_p=\mathit{Ln.}\mathrm K_p\), und sind \(\alpha,\beta\) zwei Punkte einer durch \(\gamma\) gehenden, nicht in \(\Lambda_p\) gelegenen Geraden zu beiden Seiten des Punktes \(\gamma\), so wird durch \(\Lambda_p\) und diese Gerade eine lineare \((p+1)\)-dimensionale Mannigfaltigkeit \(\Lambda_{p+1}\) bestimmt, welche durch \(\Lambda_p\) in zwei Halbmannigfaltigkeiten, die eine \(\alpha\), die andere \(\beta\) enthaltend, geteilt wird. Das Strahlsystem des Ursprungs \(\omega\), welches aus den sämtlichen in \(\Lambda_p\) gelegenen und den beiden durch \(\alpha\) bzw. \(\beta\) gehenden Strahlen dieses Ursprungs besteht, ist innerhalb \(\Lambda_{p+1}\) allseitig. Würden die Punkte \(\alpha\) und \(\beta\) beide zu \(\mathrm K_r\) gehören, so läge auf jedem Strahl des genannten Systems ein von \(\omega\) verschiedener Punkt dieses Körpers und \(\omega\) wäre innerer Punkt eines in \(\Lambda_{p+1}\) gelegenen \((p+1)\)-dimensionalen Teilkörpers. Da dies gegen die Voraussetzung ist, so kann eine eindimensionale und daher auch eine mehrdimensionale Umgebung eines Punktes \(\gamma\) aus \(\Lambda_p\) nur dann dem Körper \(\mathrm K_r\) angehören, wenn sie ganz in \(\Lambda_p\) liegt. Damit ist auch (indem wir dies Ergebnis für den Fall \(\gamma=\omega\) anwenden) gezeigt, daß \(\Lambda_p\) durch \(\omega\) eindeutig bestimmt ist, und daß in \(\Lambda_p\) kein relativ innerer Punkt von höherem als \(p\)-tem Grade liegen kann. Verstehen wir jetzt unter \(\mathrm K_p\) den konvexen \(p\)-dimensionalen Teilkörper, der den Durchschnitt von \(\mathrm K_r\) und \(\Lambda_p\) darstellt, und ziehen wir durch \(\omega\) in \(\Lambda_p\) eine Gerade, so enthält diese zwei Punkte \(\alpha_1,\beta_1\) der Begrenzung von \(\mathrm K_p\). \(\alpha_1\) und \(\beta_1\) sind Häufungspunkte nicht zu \(\mathrm K_r\) gehöriger Punkte aus \(\Lambda_p\), also, wenn überhaupt relativ innere Punkte, so höchstens vom Grade \(p-1\). \(\omega\) liegt demnach zwischen zwei Punkten \(\alpha_1,\beta_1\), deren jeder entweder wesentlicher Begrenzungspunkt von \(\mathrm K_r\) oder relativ innerer Punkt kleineren als \(p\)-ten Grades ist. Ist daher \(\mathrm K_0\) das System der wesentlichen Begrenzungspunkte von \(\mathrm K_r\), so wird \(\overline{\mathrm K}_0=\mathrm K_r\). Da ferner nach Weglassung eines wesentlichen Begrenzungspunktes von \(\mathrm K_r\) eine konvexe Punktmenge zurückbleibt (Satz 1.), so erhalten wir den Satz:

\NFolio{15}{16}2. \emph{Ist \(\mathrm K_0\) das System der wesentlichen Begrenzungspunkte eines konvexen (\(r\)-dimensionalen) Körpers \(\mathrm K\), so ist \(\overline{\mathrm K}_0=\mathrm K\). Eine Punktmenge \(\mathrm A\) genügt dann und nur dann der Bedingung \(\overline{\mathrm A}=\mathrm K\), wenn sie in \(\mathrm K\) enthalten ist und \(\mathrm K_0\) enthält.}

§ 29. \emph{Tangenten eines konvexen Körpers.}

Es sei \(\mathrm K\) ein \(n\)-dimensionaler konvexer Körper. Eine lineare Mannigfaltigkeit \(\Lambda\) soll eine \emph{relativ äußere} in bezug auf \(\mathrm K\) heißen, wenn es ein konvexes, abgeschlossenes und \(\mathrm K\) enthaltendes Strahlsystem \(\mathrm A\) von der Beschaffenheit gibt, daß \(\Lambda\) mit \(\mathrm A\) entweder keinen Punkt oder nur Ursprungspunkte gemein hat, ohne jedoch ganz dem totalen Ursprung anzugehören.

Es sei \(\Lambda\) eine relativ äußere Mannigfaltigkeit und \(\mathrm A\) ein Strahlsystem der eben bezeichneten Art. \(\mathrm A\) kann dann keinen inneren Punkt von \(\mathrm K\) zum Ursprung haben, sonst wäre \(\mathrm A=\mathrm P\). Es wäre dann \(\mathrm P\) der totale Ursprung von \(\mathrm A\), und also \(\Lambda\) in diesem enthalten, gegen die Voraussetzung. Da ferner jeder Punkt von \(\mathrm K\) auch \(\mathrm A\) angehört, jeder gemeinsame Punkt von \(\mathrm A\) und \(\Lambda\) aber Ursprung von \(\mathrm A\) ist, so kann \(\Lambda\) überhaupt keinen inneren Punkt von \(\mathrm K\) enthalten. Eine schneidende Mannigfaltigkeit kann also keine relativ äußere sein. --- Dagegen ist jede äußere Mannigfaltigkeit \(\Lambda\) auch eine relativ äußere. Denn wir können in diesem Falle durch \(\Lambda\) eine äußere Ebene \(\mathrm M\) und zu dieser eine Parallelebene \(\mathrm N\) so legen, daß \(\mathrm M\) von \(\mathrm K\) durch \(\mathrm N\) getrennt wird. Der von \(\mathrm N\) begrenzte \(\mathrm K\) enthaltende Halbraum stellt dann ein konvexes, abgeschlossenes, \(\mathrm K\) enthaltendes Strahlsystem dar, das mit \(\Lambda\) keinen Punkt gemein hat.

Was nun aber die Stützen von \(\mathrm K\) anlangt, so können unter diesen relativ äußere und nicht relativ äußere vorkommen. Die nicht relativ äußeren Stützen eines konvexen Körpers \(\mathrm K\) nennen wir \emph{Tangenten} von \(\mathrm K\), und die folgenden Betrachtungen werden diese Bezeichnung rechtfertigen.

1. \emph{Jeder Oberflächenpunkt \(\omega\) eines konvexen Körpers \(\mathrm K\) gehört zu den Tangenten.}

Denn nach den früher gegebenen Definitionen ist \(\omega\) den Stützen beizuzählen. Ferner gehört \(\omega\) jedem Strahlsystem \(\mathrm A\) an, welches \(\mathrm K\) enthält, ist also entweder im Ursprung von \(\mathrm A\) enthalten oder hat mit \(\mathrm A\) einen Punkt, nämlich \(\omega\), gemein, der nicht dem Ursprung angehört. \(\omega\) ist also keine relativ äußere Mannigfaltigkeit.

\NFolio{15}{17}2. \emph{Der ganze Raum \(\mathrm P\) gehört zu den Tangenten.}

Denn er ist Stütze von \(\mathrm K\). Ferner muß ein \(\mathrm K\) enthaltendes Strahlsystem \(\mathrm A\), wenn es nur Ursprungspunkte mit \(\mathrm P\) gemein hat, ganz aus solchen Punkten bestehen und, da es innere Punkte von \(\mathrm K\) enthält, mit \(\mathrm P\) identisch sein. Dann ist aber \(\mathrm P\) auch Ursprung von \(\mathrm A\), also im Ursprung von \(\mathrm A\) enthalten, mithin keine relativ äußere Mannigfaltigkeit.

3. \emph{Durch jede \(r\)-dimensionale Tangente \(\Lambda_r\) (\(0\leq r<n\)) von \(\mathrm K\) lassen sich \((r+1)\)-dimensionale Tangenten legen. Ist \(r\leq n-2\) und \(\mathrm B\) das kleinste konvexe und abgeschlossene \(\mathrm K\) enthaltende Strahlsystem vom Ursprung \(\Lambda_r\), so sind die durch \(\Lambda_r\) gehenden \((r+1)\)-dimensionalen Tangenten von \(\mathrm K\) identisch mit denjenigen \((r+1)\)-dimensionalen Mannigfaltigkeiten, welche außer \(\Lambda_r\) noch wenigstens einen Oberflächenpunkt von \(\mathrm B\) enthalten.}

\emph{Beweis:} Im Falle \(r=n-1\) ist die einzige durch \(\Lambda_r\) gehende \((r+1)\)-dimensionale Mannigfaltigkeit \(\mathrm P\) eine Tangente (Satz 2.). Nehmen wir nun \(r<n-1\) an. Das in unserem Satze mit \(\mathrm B\) bezeichnete Strahlsystem erfüllt nicht den ganzen Raum und ist abgeschlossen und \(n\)-dimensional, besitzt also eine Oberfläche \(\Phi\). Ist \(\mathrm B\) Halbraum, so ist \(\Phi\) eine Ebene, anderenfalls wird \(\overline{\Phi}=\mathrm B\); in keinem Falle kann \(\Phi\) in \(\Lambda_r\) enthalten sein. Es gibt also Oberflächenpunkte von \(\mathrm B\) auch außerhalb \(\Lambda_r\). Ist \(\mathrm K_1\) das System der inneren Punkte von \(\mathrm K\), \(\mathrm B_1\) das kleinste \(\mathrm K_1\) enthaltende Strahlsystem vom Ursprung \(\Lambda_r\), so ist \(\mathrm K'_1=\mathrm K\). Wie man nacheinander ersieht, enthält \(\mathrm B\) die Punktmengen \(\mathrm K,\mathrm K_1,\mathrm B_1,\mathrm B'_1\), während andererseits \(\mathrm K'_1=\mathrm K\) und daher auch \(\mathrm B\) in \(\mathrm B'_1\) enthalten sein muß. Es wird also \(\mathrm B'_1=\mathrm B\). Daraus folgt (§ 26, 4.), daß jeder innere Punkt von \(\mathrm B\) zu \(\mathrm B_1\) gehört. Nun besteht aber \(\mathrm B_1\) aus denjenigen Halbmannigfaltigkeiten des Ursprungs \(\Lambda_r\), welche innere Punkte von \(\mathrm K\) enthalten. Bezeichnen wir also jetzt mit \(\Lambda_{r+1}\) eine durch \(\Lambda_r\) gehende lineare Mannigfaltigkeit von \(r+1\) Dimensionen, so wird diese, wenn sie innere Punkte von \(\mathrm B\) enthält, auch innere Punkte von \(\mathrm K\) enthalten, also nicht Tangente sein. Hat die Mannigfaltigkeit \(\Lambda_{r+1}\) mit \(\mathrm B\) nur die Punkte von \(\Lambda_r\) gemein, so ist sie eine relativ äußere, also ebenfalls keine Tangente. Wenn wir von diesen beiden Fällen absehen, so muß \(\Lambda_{r+1}\) einen nicht in \(\Lambda_r\) gelegenen Punkt der Oberfläche von \(\mathrm B\) enthalten. --- Wir wollen jetzt annehmen, daß \(\Lambda_{r+1}\) in der Tat einen solchen Oberflächenpunkt \(\omega\) enthält, und nachweisen, daß alsdann \(\Lambda_{r+1}\) Tangente von \(\mathrm K\) ist. Zu diesem Zweck betrachten wir zunächst einen von \(\omega\) verschiedenen\NFolio{15}{18} Punkt \(\eta\) in \(\Lambda_{r+1}\) und nehmen auf der Verbindungsgeraden von \(\omega\) und \(\eta\) den Punkt \(\zeta\) so an, daß \(\omega\) zwischen \(\eta\) und \(\zeta\) liegt und \(\zeta\) der durch \(\omega\) bestimmten Halbmannigfaltigkeit des Ursprungs \(\Lambda_r\) angehört. Dann gehört \(\zeta\) zu \(\mathrm B\). \(\eta\) kann nicht innerer Punkt von \(\mathrm B\) sein, da sonst auch \(\omega\) innerer Punkt wäre (§ 26, 2.), also besitzt \(\Lambda_{r+1}\) keinen inneren Punkt von \(\mathrm B\) oder \(\mathrm K\). Wir haben noch zu zeigen, daß \(\Lambda_{r+1}\) keine relativ äußere Mannigfaltigkeit ist. Dazu betrachten wir ein konvexes, abgeschlossenes, \(\mathrm K\) enthaltendes Strahlsystem \(\mathrm A\) und nehmen an, daß \(\Lambda_{r+1}\) mit \(\mathrm A\) nur Ursprungspunkte gemein hat. Dann hat auch die Mannigfaltigkeit \(\Lambda_r\) mit \(\mathrm A\) nur solche Punkte gemein und muß, da sie keine relativ äußere ist, ganz dem Ursprung von \(\mathrm A\) angehören. Da nun \(\mathrm B\) das kleinste abgeschlossene und \(\mathrm K\) enthaltende Strahlsystem vom Ursprung \(\Lambda_r\) ist, so ist \(\mathrm B\) Teil von \(\mathrm A\). \(\mathrm A\) hat demnach mit \(\Lambda_{r+1}\) alle Punkte von \(\Lambda_r\) sowie \(\omega\) gemein. Alle diese Punkte gehören daher nach unserer Annahme dem totalen Ursprung von \(\mathrm A\) an, und daher ist auch die durch \(\Lambda_r\) und \(\omega\) bestimmte lineare Mannigfaltigkeit \(\Lambda_{r+1}\) ganz in diesem Ursprung enthalten (§ 18). Damit ist der geforderte Nachweis erbracht und Satz 3. bewiesen.

4. \emph{Sind \(\Lambda_r,\Lambda_s\) Tangenten des konvexen Körpers \(\mathrm K\), \(r\) und \(s\) ihre Dimensionen, ist \(s\geq r+2\) und \(\Lambda_r\) in \(\Lambda_s\) gelegen, so gibt es Tangenten \(\Lambda_{r+1}\) von \(r+1\) Dimensionen, die durch \(\Lambda_r\) gehen und in \(\Lambda_s\) liegen.}

Denn, wenn \(\mathrm B\) das kleinste abgeschlossene \(\mathrm K\) enthaltende Strahlsystem vom Ursprung \(\Lambda_r\) ist, so kann die Mannigfaltigkeit \(\Lambda_s\) keinen inneren Punkt von \(\mathrm B\) enthalten; sie muß ferner, da sie keine relativ äußere ist, mit \(\mathrm B\) einen Punkt \(\omega\) gemein haben, der nicht in \(\Lambda_r\) liegt. \(\omega\) und \(\Lambda_r\) bestimmen dann eine \((r+1)\)-dimensionale Mannigfaltigkeit \(\Lambda_{r+1}\), die in \(\Lambda_s\) liegt und nach Satz 3. Tangente von \(\mathrm K\) ist.

Aus den Sätzen 1. bis 4. folgt, wenn man noch berücksichtigt, daß jede Tangente wenigstens einen Oberflächenpunkt enthält: Durch eine (In einer) \(r\)-dimensionale(n) Tangente gehen (liegen) Tangenten aller Dimensionen \(>r\) (\(<r\)).

\emph{Beispiele.} 1) Tangenten einer Kugel \(\mathrm K\) sind diejenigen Geraden und Ebenen, die mit \(\mathrm K\) genau einen Punkt gemein haben.

2) Bei einem Kreiskegel treten als Tangentialebenen auf: die Ebene des Grundkreises und diejenigen Ebenen, die mit dem Kegel eine und nur eine Mantellinie gemein haben. Tangierende Geraden sind diejenigen, \NFolio{15}{19}welche in einer Tangentialebene liegen und mit dem Kegel mindestens einen von der Spitze verschiedenen Punkt gemein haben.

3) Es sei \(\mathrm K_1\) eine Kugel, \(\Lambda\) eine Ebene, die \(\mathrm K_1\) schneidet, aber nicht durch den Mittelpunkt geht, \(\mathrm K_2\) das Spiegelbild von \(\mathrm K_1\) an der Ebene \(\Lambda\), \(\mathrm K\) der Durchschnitt von \(\mathrm K_1\) und \(\mathrm K_2\). --- Hier sind Tangenten von \(\mathrm K\) die Tangenten von \(\mathrm K_1\) und \(\mathrm K_2\), soweit sie einen Punkt von \(\mathrm K\) enthalten. Es gehen also durch jeden Punkt des Kreises, in dem sich die Oberflächen von \(\mathrm K_1\) und \(\mathrm K_2\) schneiden, zwei Tangentialebenen von \(\mathrm K\), während durch jeden anderen Oberflächenpunkt von \(\mathrm K\) eine geht.

Ist \(\mathrm K_r\) ein konvexer Körper von \(r\) Dimensionen, \(\Lambda_r=\mathit{Ln.}\mathrm K_r\), so sind die Begriffe „relativ äußere Mannigfaltigkeit“ und „Tangente“, soweit es sich um Mannigfaltigkeiten in \(\Lambda_r\) handelt, genau wie im Falle \(r=n\) zu definieren. Eine beliebige lineare Mannigfaltigkeit \(\Lambda\) heißt relativ äußere bzw. Tangente, wenn ihr Durchschnitt mit \(\Lambda_r\) relativ äußere Mannigfaltigkeit bzw. Tangente ist.

Es sei \(\mathrm K\) ein konvexer \(n\)-dimensionaler Körper, \(\omega\) ein innerer Punkt. Da auf jeder Verbindungsstrecke von \(\omega\) mit einem äußeren Punkte ein Oberflächenpunkt liegt und durch diesen wenigstens eine Tangentialebene geht, so besteht \(\mathrm K\) aus allen Punkten, die von \(\omega\) durch keine Tangentialebene getrennt werden. --- Wir betrachten jetzt den Fall, daß die Anzahl der Tangentialebenen endlich ist. \(\gamma\) sei ein Oberflächenpunkt, \(\Sigma_1\) das System der durch \(\gamma\) gehenden, \(\Sigma_2\) das der übrigen Tangentialebenen, \(d\) der kürzeste der Abstände des Punktes \(\gamma\) von den Ebenen aus \(\Sigma_2\). Wenn die Ebenen des Systems \(\Sigma_1\) nicht nur den Punkt \(\gamma\), also wenigstens eine durch \(\gamma\) gehende Gerade gemein haben, so tragen wir auf einer solchen Geraden von \(\gamma\) aus nach beiden Seiten ein Stück \(<d\) ab und gelangen so zu zwei Punkten \(\alpha,\beta\). \(\gamma\) wird von keinem der Punkte \(\alpha,\beta,\omega\) durch eine Ebene aus \(\Sigma_2\) getrennt. Die von \(\omega\) nach \(\alpha\) und \(\beta\) gehenden Strecken werden daher von keiner der Ebenen aus \(\Sigma_2\) geschnitten; und da sie die Ebenen aus \(\Sigma_1\) sämtlich erst in den Endpunkten \(\alpha,\beta\) schneiden, so gehören diese Endpunkte dem Körper an, und der zwischen \(\alpha\) und \(\beta\) gelegene Punkt \(\gamma\) ist also ein relativ innerer. Geht man umgekehrt davon aus, \(\gamma\) als einen relativ inneren Oberflächenpunkt vorauszusetzen, so gibt es eine zu \(\mathrm K\) gehörige Umgebung von \(\gamma\); und da diese von keiner der Ebenen aus \(\Sigma_1\) geschnitten werden kann, so muß sie ganz allen diesen \NFolio{15}{20}Ebenen angehören. Damit \(\gamma\) ein wesentlicher Oberflächenpunkt sei, ist also notwendig und hinreichend, daß er durch die durch ihn gehenden Tangentialebenen eindeutig bestimmt ist. Daraus folgt, daß auch nur endlichviele wesentliche Punkte vorhanden sind. --- Wir gehen jetzt von der Voraussetzung aus, daß nur endlichviele wesentliche Oberflächenpunkte existieren. Es sei dann \(\Lambda\) eine Stützebene, \(\mathrm K_1\) das System der in \(\Lambda\) gelegenen, \(\mathrm K_2\) das der übrigen wesentlichen Punkte. \(\overline{\mathrm K}_1\) ist in \(\Lambda\) enthalten, während \(\overline{\mathrm K}_2\) keinen Punkt mit \(\Lambda\) gemein hat. Daher ist \(\mathrm K\) weder \(=\overline{\mathrm K}_1\) noch \(=\overline{\mathrm K}_2\), woraus nach § 28, 2. folgt, daß keins der Systeme \(\mathrm K_1,\mathrm K_2\) leer ist. Es sei \(\Lambda_1=\mathit{Ln.}\mathrm K_1\), \(\mathrm B\) das kleinste \(\overline{\mathrm K}_2\) enthaltende Strahlsystem vom Ursprung \(\Lambda_1\). \(\mathrm B\) ist konvex und abgeschlossen (§ 21, 4., § 18) und enthält \(\mathrm K_1\) und \(\mathrm K_2\), also auch \(\mathrm K\). \(\mathrm B\) besteht aus allen Halbmannigfaltigkeiten des Ursprungs \(\Lambda_1\), die Punkte von \(\overline{\mathrm K}_2\) enthalten. Da \(\Lambda\) keinen solchen Punkt enthält, so hat \(\Lambda\) mit \(\mathrm B\) nur die Punkte des Ursprungs \(\Lambda_1\) gemein. Ist daher \(\Lambda_1\) nur ein echter Teil von \(\Lambda\), so ist \(\Lambda\) eine relativ äußere Stützebene. Ist ferner \(\mathrm A\) irgend ein konvexes abgeschlossenes und \(\mathrm K\) enthaltendes Strahlsystem, welches mit \(\Lambda\) nur Ursprungspunkte gemein hat, so muß, da zu den gemeinsamen Punkten auch die Punkte aus \(\mathrm K_1\) gehören, auch die durch \(\mathrm K_1\) bestimmte lineare Mannigfaltigkeit \(\Lambda_1\) dem Ursprung von \(\mathrm A\) angehören. Im Falle \(\Lambda_1=\Lambda\) gehört daher \(\Lambda\) dem totalen Ursprung jedes solchen Strahlsystems an, ist also Tangentialebene. Eine Stützebene ist also dann und nur dann Tangentialebene, wenn sie als kleinste lineare Mannigfaltigkeit der in ihr gelegenen wesentlichen Punkte von \(\mathrm K\) bestimmt ist. Daraus folgt, daß die Anzahl der Tangentialebenen endlich ist. Somit sehen wir:

5. \emph{Die konvexen Körper mit endlichvielen wesentlichen Punkten sind identisch mit denen, die endlichviele Tangentialebenen haben.}

Diese Körper heißen \emph{konvexe Polyeder}. Die wesentlichen Punkte des Polyeders heißen seine Ecken, die Tangentialebenen kurz Polyederebenen.

Es sei \(\mathrm K\) ein konvexes \(n\)-dimensionales Polyeder, \(\Lambda\) eine Ebene des Polyeders, \(\mathrm K_1\) das System der in \(\Lambda\) liegenden Ecken, \(\mathrm K_2\) das System aller nicht in \(\Lambda\) gelegenen Punkte von \(\mathrm K\). \(\overline{\mathrm K}_1\) und \(\mathrm K_2\) sind konvexe Punktmengen; und dasselbe gilt von der aus \(\overline{\mathrm K}_1\) und \(\mathrm K_2\) zusammen gebildeten Punktmenge, weil jeder Punkt einer Strecke, die einen Punkt \(\alpha\) aus \(\overline{\mathrm K}_1\) mit einem \NFolio{15}{21}Punkt \(\beta\) aus \(\mathrm K_2\) verbindet, zu \(\mathrm K\) also, von \(\alpha\) selbst abgesehen, zu \(\mathrm K_2\) gehört. Diese aus \(\overline{\mathrm K}_1\) und \(\mathrm K_2\) zusammengesetzte konvexe Punktmenge enthält alle Ecken von \(\mathrm K\), ist also mit \(\mathrm K\) identisch. \(\overline{\mathrm K}_1\) stellt daher das System aller in \(\Lambda\) gelegenen Punkte von \(\mathrm K\) dar und wird auch \emph{Polyederfläche} genannt. Da die Ebene \(\Lambda\) durch die Punkte aus \(\mathrm K_1\) eindeutig bestimmt ist und jeder Punkt aus \(\mathrm K_1\), wie sofort zu sehen, auch in bezug auf \(\overline{\mathrm K}_1\) wesentlich ist, so ist die Polyederfläche \(\overline{\mathrm K}_1\) als ein \((n-1)\)-dimensionales konvexes Polyeder mit dem Eckensystem \(\mathrm K_1\) anzusehen. Da durch jeden Oberflächenpunkt eines konvexen Körpers wenigstens \emph{eine} Tangentialebene geht, und bei den konvexen Polyedern die Tangentialebenen mit den Polyederebenen identisch sind, so gehört jeder Oberflächenpunkt wenigstens \emph{einer} Polyederfläche an. Ist er innerer Punkt einer Polyederfläche, so ist er relativ innerer Punkt vom Grade \(n-1\), sonst von geringerem Grade. Weil ferner durch einen relativ inneren Punkt vom Grade \(p\) die \(p\)-dimensionale Mannigfaltigkeit, in welcher eine \(p\)-dimensionale zum Körper gehörige Umgebung des Punktes liegt, eindeutig bestimmt ist, so kann ein innerer Punkt einer Polyederfläche auf keiner zweiten liegen. Die Polyederflächen heißen auch die \((n-1)\)-dimensionalen \emph{Grenzgebilde} des konvexen Polyeders \(\mathrm K\). Da jede von ihnen ein \((n-1)\)-dimensionales konvexes Polyeder darstellt, so wird ihre Begrenzung von einer endlichen Anzahl \((n-2)\)-dimensionaler Grenzgebilde zusammengesetzt. Auf diese Weise gelangt man zu einer endlichen Anzahl von Grenzgebilden der Dimensionen \(n-1,n-2,\ldots 1,0\), wobei sich ohne weiteres ergibt, daß jeder relativ innere Punkt \(k\)-ten Grades von \(\mathrm K\) innerer Punkt eines bestimmten \(k\)-dimensionalen Grenzgebildes ist. Die Grenzgebilde von der Dimension 0 sind die Ecken des Polyeders. --- Die (\(k\)-dimensionalen) linearen Mannigfaltigkeiten, in denen die (\(k\)-dimensionalen) Grenzgebilde liegen, lassen sich in verschiedener Weise charakterisieren: z. B. als diejenigen Mannigfaltigkeiten, bei denen die Ordnung (§ 27) gleich der Dimension ist, und zugleich Klasse und Dimension sich zu \(n-1\) ergänzen; oder auch als diejenigen Mannigfaltigkeiten, die zugleich wesentlich und tangierend sind. Der einfache Beweis für diese Angaben möge übergangen werden. Weiter gehen wir auf die Theorie der konvexen Polyeder nicht ein; es sollte hier nur kurz die Stellung gekennzeichnet werden, die sie unter den allgemeinen konvexen Körpern einnehmen.

\NFolio{15}{22}\section*{VII. Die konvexen Gebilde der projektiven Geometrie.}

§ 30. \emph{Grundbegriffe der projektiven Geometrie.}

In der Geometrie des dreidimensionalen projektiven Raumes pflegt man neben dem Punkt noch Gerade und Ebene als \emph{Elemente} einzuführen, welche Elemente wohl von den in ihnen gelegenen Punktmengen unterschieden werden, die wir bisher mit diesen Namen bezeichneten. In der mehrdimensionalen projektiven Geometrie hat man eine entsprechend größere Anzahl verschiedenartiger Elemente, die wir als Elemente von verschiedenem „\emph{Index}“ unterscheiden wollen, derart, daß „Element vom Index 1“ mit „Punkt“, „Element vom Index 2“ mit „Gerade“ gleichbedeutend ist, usf. Zur analytischen Behandlung verwenden wir wieder das System \(\mathrm P\) komplexer Zahlen mit \(n\) Einheiten \(\varepsilon_1,\ldots \varepsilon_n\), das uns aber jetzt zur Darstellung der Geometrie eines projektiven Raumes von \(n-1\) Dimensionen dient. Jedem Modul, dessen Rang \(r\geq1\) ist, entspricht ein Element vom Index \(r\), das wir ebenso wie den Modul bezeichnen, und umgekehrt. Das Element \(\mathrm A\) liegt in dem Element \(\mathrm B\) (\(\mathrm B\) geht durch \(\mathrm A\)), wenn der Modul \(\mathrm A\) im Modul \(\mathrm B\) enthalten ist. Dem aus der Zahl 0 allein bestehenden Modul, den wir auch mit 0 bezeichnen, entspricht kein Element. Einen Punkt bezeichnen wir auch durch eine komplexe von 0 verschiedene Zahl, welche die Basis des zugehörigen Moduls repräsentiert und demnach nur bis auf einen reellen Faktor bestimmt ist.

Der Durchschnitt zweier Moduln \(\mathrm A,\mathrm B\) soll mit \((\mathrm A,\mathrm B)\), der kleinste \(\mathrm A\) und \(\mathrm B\) enthaltende Modul mit \([\mathrm A,\mathrm B]\) bezeichnet werden. Zwischen den Rängen \(a,b,c,d\) der Moduln \(\mathrm A,\mathrm B,\Gamma=[\mathrm A,\mathrm B]\), \(\Delta=(\mathrm A,\mathrm B)\) besteht die Beziehung
\[ a+b=c+d \]
(§ 2). Ist \(a>0,b>0\), also auch \(c>0\), so heißt das Element \(\Gamma\) die \emph{Verbindung} (das Verbindungselement) der Elemente \(\mathrm A\) und \(\mathrm B\). Ist auch \(d>0\), so heißt das Element \(\Delta\) der \emph{Schnitt} von \(\mathrm A\) und \(\mathrm B\). Im Falle \(d=0\) haben \(\mathrm A\) und \(\mathrm B\) keinen Punkt gemein.

Ist der Modul \(\mathrm A\) im Modul \(\Gamma\) enthalten, so bezeichnen wir mit \(\{\mathrm A,\Gamma\}\) das System der zwischen \(\mathrm A\) und \(\Gamma\) gelegenen, d. h. \(\mathrm A\) enthaltenden und in \(\Gamma\) enthaltenen Moduln oder auch der zugehörigen Elemente; ferner, wenn \(a\geq0\) der Rang von \(\mathrm A\), \(c=a+r+1\) der Rang von \(\Gamma\), \(r\geq1\) ist, mit \NFolio{15}{23}\(\{\mathrm A,\Gamma\}_1\) und \(\{\mathrm A,\Gamma\}_2\) das System der durch \(\mathrm A\) gehenden\footnote{Die Worte „der durch \(\mathrm A\) gehenden“ haben natürlich nur einen Sinn, wenn \(a>0\) ist, im Falle \(a=0\) sind sie einfach zu streichen. Dies gilt auch fernerhin, wo wir es nicht mehr ausdrücklich bemerken werden. \(\{0,\Gamma\}_1\) bedeutet also das System der in \(\Gamma\) gelegenen Punkte, \(\{0,\Gamma\}_2\) das System der in \(\Gamma\) gelegenen Elemente vom Index \(r\), wenn \(r+1\) der Index von \(\Gamma\) ist.} und in \(\Gamma\) gelegenen Elemente vom Index \(a+1\) bzw. \(c-1\). \(\{\mathrm A,\Gamma\}_1\) und \(\{\mathrm A,\Gamma\}_2\) heißen \emph{\(r\)-dimensionale lineare (projektive) Systeme erster} bzw. \emph{zweiter Art}. Für \(r=1\) werden beide Systeme identisch, fällt also die Unterscheidung zweier Arten von Systemen fort. --- Als Beispiel nehmen wir den dreidimensionalen Raum (\(n=4\)). Hier gibt es drei eindimensionale lineare Systeme: Punktreihe (\(a=0,c=2\)), Geradenbüschel (\(a=1,c=3\)), Ebenenbüschel (\(a=2,c=4\)); ferner zwei zweidimensionale Systeme erster Art: System der Punkte einer Ebene (\(a=0,c=3\)), Geradenbündel (\(a=1,c=4\)); zwei zweidimensionale Systeme zweiter Art: System der Geraden einer Ebene (\(a=0,c=3\)), Ebenenbündel (\(a=1,c=4\)); endlich, dem Falle \(a=0,c=4\) entsprechend, ein dreidimensionales System erster und eins zweiter Art: das System aller Punkte bzw. aller Ebenen des Raumes.

Bestehen zwischen den Moduln \(\mathrm A,\mathrm B,\Gamma,\Delta\) die Relationen
\[[\mathrm A,\mathrm B]=\Gamma,\qquad (\mathrm A,\mathrm B)=\Delta, \tag{1.}\]
so lassen sich die beiden Systeme \(\{\mathrm A,\Gamma\}\) und \(\{\Delta,\mathrm B\}\) in eine sehr einfache eineindeutige Beziehung zu einander setzen. Ist nämlich \(\mathrm M\) ein Modul aus \(\{\mathrm A,\Gamma\}\), und wird
\[(\mathrm M,\mathrm B)=\mathrm N,\qquad [\mathrm N,\mathrm A]=\mathrm M_1 \tag{2.}\]
gesetzt, so ergibt sich sofort, daß \(\mathrm N\) dem System \(\{\Delta,\mathrm B\}\) angehört, und hieraus wieder, daß \(\mathrm M_1\) im System \(\{\mathrm A,\Gamma\}\) vorkommt. Zufolge der ersten Gleichung (2.) ist \(\mathrm N\), und der Voraussetzung nach auch \(\mathrm A\) in \(\mathrm M\) enthalten. Die zweite Gleichung (2.) zeigt jetzt, daß auch \(\mathrm M_1\) Teil von \(\mathrm M\) sein muß. Ferner ergeben sich ohne weiteres die Gleichungen
\[[\mathrm M,\mathrm B]=\Gamma,\qquad (\mathrm N,\mathrm A)=\Delta. \tag{3.}\]
Aus (1.), (2.), (3.) folgt, wenn mit \(a,b,c,d,m,n,m_1\) die Ränge der Moduln \(\mathrm A,\mathrm B,\Gamma,\Delta,\mathrm M,\mathrm N,\mathrm M_1\) bezeichnet werden,
\[ \begin{gathered} a+b=c+d,\qquad m+b=c+n,\qquad n+a=m_1+d,\\ m_1-n=a-d=c-b=m-n,\qquad m_1=m \end{gathered} \]
also, da \(\mathrm M_1\) Teil von \(\mathrm M\) ist, \(\mathrm M_1=\mathrm M\). Die Gleichungen \NFolio{15}{24}\[ (\mathrm M,\mathrm B)=\mathrm N,\qquad [\mathrm N,\mathrm A]=\mathrm M \]
zeigen, daß zwischen \(\{\mathrm A,\Gamma\}\) und \(\{\Delta,\mathrm B\}\) eine eindeutige Korrespondenz besteht, bei welcher jedes Element \(\mathrm N\) (bzw. \(\mathrm M\)) des zweiten (ersten) Systems aus dem entsprechenden \(\mathrm M\) (\(\mathrm N\)) des ersten (zweiten) erhalten wird, indem man dieses mit \(\mathrm B\) (\(\mathrm A\)) zum Schnitt bringt (verbindet). Die Differenz \(m-n\) bleibt, während \(\mathrm M\) und \(\mathrm N\) die Systeme durchlaufen, konstant \(=a-d=c-b\). Die Korrespondenz heißt \emph{Perspektivität}; sie geht, wenn \(\mathrm A\) in \(\mathrm B\) enthalten ist, in die identische Transformation des Systems \(\{\mathrm A,\mathrm B\}\) über.

Zur Darstellung der Lehre von den Kollineationen und Korrelationen brauchen wir einige Sätze über lineare Funktionen (§ 3). Durch eine solche Funktion \(\varphi(\xi)\) werden die Zahlen eines Moduls \(\Gamma\) in Zahlen übergeführt, die wieder einen Modul \(\Gamma_1\) bilden. Wir setzen \(\Gamma_1=\varphi(\Gamma)\). Sind \(\mathrm A,\mathrm B\) beliebige Moduln, so stellt \(\alpha+\beta\), wenn man für \(\alpha\) jede Zahl aus \(\mathrm A\), für \(\beta\) jede Zahl aus \(\mathrm B\) setzt, nur Zahlen des Moduls \([\mathrm A,\mathrm B]\) und jede Zahl dieses Moduls wenigstens einmal dar. \(\varphi(\alpha)\), \(\varphi(\beta)\), \(\varphi(\alpha)+\varphi(\beta)\), \(\varphi(\alpha+\beta)\) durchlaufen also die Moduln \(\varphi(\mathrm A)\), \(\varphi(\mathrm B)\), \([\varphi(\mathrm A),\varphi(\mathrm B)]\), \(\varphi([\mathrm A,\mathrm B])\). Da aber \(\varphi(\alpha+\beta)=\varphi(\alpha)+\varphi(\beta)\) ist, so folgt
\[ \varphi([\mathrm A,\mathrm B])=[\varphi(\mathrm A),\varphi(\mathrm B)]. \]
Ist \(\Gamma\) ein Modul vom Range \(c\), \(c_1\) der Rang des Moduls \(\Gamma_1=\varphi(\Gamma)\), so ist \(c\geq c_1\). Andererseits kann man, wenn zwei Moduln \(\Gamma,\Gamma_1\) mit den Rängen \(c,c_1<c\) gegeben sind, stets lineare Funktionen finden, die \(\Gamma\) in \(\Gamma_1\) überführen. Denn wenn \(\gamma_1,\ldots \gamma_c\) eine Basis von \(\Gamma\), \(\gamma'_1,\ldots \gamma'_c\) eine Basis von \(\Gamma_1\) ist, so kann man, da eine lineare Funktion an \(n\) linear unabhängigen Stellen willkürlich vorgeschrieben werden darf, verfügen, daß \(\varphi(\gamma_i)=\gamma'_i\) werden soll. Dann aber wird \(\varphi(\Gamma)=\Gamma_1\). Im Falle \(c=c_1\) ist die durch \(\varphi(\xi)\) vermittelte Abbildung von \(\Gamma\) auf \(\Gamma_1\) eindeutig umkehrbar, und auch diese Umkehrung wird durch eine lineare Funktion vermittelt. \(\varphi(\xi)\) verschwindet in diesem Falle innerhalb \(\Gamma\) nur an der Stelle \(\xi=0\). Ist aber \(c_1<c\), so besteht zwischen \(\gamma'_1,\ldots \gamma'_c\) eine lineare Relation \(a_1\gamma'_1+\cdots+a_c\gamma'_c=0\); es wird
\[ 0=a_1\gamma'_1+\cdots+a_c\gamma'_c=\varphi(a_1\gamma_1+\cdots+a_c\gamma_c),\qquad a_1\gamma_1+\cdots+a_c\gamma_c\ne0; \]
\(\varphi(\xi)\) besitzt also in \(\Gamma\) von 0 verschiedene Nullstellen. In jedem Falle werden diese Nullstellen einen Modul \(\Delta\) bilden. Ist \(d\) der Rang von \(\Delta\), so kann man eine Basis von \(\Delta\) durch Hinzufügen von \(c-d\) Zahlen zu einer \NFolio{15}{25}Basis von \(\Gamma\) ergänzen. Diese \(c-d\) Zahlen bilden dann die Basis eines Moduls \(\mathrm Z\) vom Range \(c-d\), für welchen die Relationen
\[ [\Delta,\mathrm Z]=\Gamma,\qquad (\Delta,\mathrm Z)=0 \]
gelten. Da \(\Delta\) alle Nullstellen umfaßt, die \(\varphi(\xi)\) in \(\Gamma\) besitzt, so zeigt die zweite dieser Relationen, daß \(\varphi(\xi)\) in \(\mathrm Z\) nur an der Stelle \(\xi=0\) verschwindet, also \(\varphi(\mathrm Z)\) denselben Rang wie \(\mathrm Z\), d. i. \(c-d\), hat. Zufolge der ersten Relation wird
\[ \Gamma_1=\varphi(\Gamma)=\varphi([\Delta,\mathrm Z])=[\varphi(\Delta),\varphi(\mathrm Z)]=[0,\varphi(\mathrm Z)]=\varphi(\mathrm Z). \]
Also ist \(c-d\) der Rang von \(\Gamma_1\). D. h. \emph{die Rangdifferenz von \(\Gamma\) und \(\varphi(\Gamma)\) ist gleich dem Range des Moduls, den die in \(\Gamma\) liegenden Nullstellen von \(\varphi(\xi)\) bilden.}

Es sei \(\Gamma\) ein beliebiger Modul, \(\varphi(\xi)\) eine lineare Funktion, die wir uns zunächst nur für die Zahlen des Moduls \(\Gamma\) definiert denken, \(\Delta\) der von den Nullstellen von \(\varphi(\xi)\) gebildete Modul. Ist \(\mathrm A\) ein Teilmodul von \(\Gamma\), so stellt \((\Delta,\mathrm A)\) das System der in \(\mathrm A\) enthaltenen Nullstellen von \(\varphi(\xi)\) dar. Die Rangdifferenz zwischen \(\Gamma\) und \(\varphi(\Gamma)\) ist gleich dem Range von \(\Delta\), die zwischen \(\mathrm A\) und \(\varphi(\mathrm A)\) gleich dem Range von \((\Delta,\mathrm A)\), also höchstens und nur dann gleich jener Rangdifferenz, wenn \(\mathrm A\) den Modul \(\Delta\) enthält, also dem System \(\{\Delta,\Gamma\}\) angehört. Ist \(\mathrm A_1\) ein Teilmodul von \(\Gamma_1=\varphi(\Gamma)\), so konstituieren die Zahlen \(\xi\) aus \(\Gamma\), für welche \(\varphi(\xi)\) zu \(\mathrm A_1\) gehört, wiederum einen Modul \(\mathrm A\) aus dem System \(\{\Delta,\Gamma\}\). Da \(\varphi(\xi)\) auch jeden Wert aus \(\mathrm A_1\) wirklich annimmt, wird \(\varphi(\mathrm A)=\mathrm A_1\). Andererseits enthält jeder Modul \(\mathrm A\) des Systems \(\{\Delta,\Gamma\}\) auch stets alle die Zahlen \(\xi\), für die \(\varphi(\xi)\) zu \(\varphi(\mathrm A)\) gehört. Denn zu jeder solchen Zahl \(\xi\) muß es in \(\mathrm A\) eine Zahl \(\alpha\) geben, für welche \(\varphi(\xi)=\varphi(\alpha)\) wird. Daraus folgt aber \(\varphi(\xi-\alpha)=\varphi(\xi)-\varphi(\alpha)=0\), und somit \(\xi=\alpha+\delta\), wo \(\delta\) eine Zahl aus \(\Delta\) bezeichnet. Da aber \(\mathrm A\) den Modul \(\Delta\) enthält, so ist \(\xi\) selbst eine Zahl aus \(\mathrm A\). --- Die Funktion \(\varphi(\xi)\) vermittelt also eine eindeutig umkehrbare Korrespondenz zwischen den Moduln der Systeme \(\{\Delta,\Gamma\}\) und \(\{0,\varphi(\Gamma)\}\). Ist \(\mathrm A\) irgend ein Modul (Element) aus \(\{\Delta,\Gamma\}\), so werden bei dieser Korrespondenz die beiden Systeme \(\{\mathrm A,\Gamma\}\) und \(\{\varphi(\mathrm A),\varphi(\Gamma)\}\) aufeinander eindeutig abgebildet. Diese Abbildung wird \emph{Kollineation} genannt. --- \emph{Damit eine lineare Funktion \(\varphi\) eine Kollineation zwischen den Systemen \(\{\mathrm A,\Gamma\}\) und \(\{\varphi(\mathrm A),\varphi(\Gamma)\}\) vermittele, ist} demnach \emph{notwendig und hinreichend, daß alle in \(\Gamma\) vorkommenden Nullstellen von \(\varphi(\xi)\) auch in \(\mathrm A\) enthalten sind, oder auch, daß die Rangdifferenz zwischen \NFolio{15}{26}\(\Gamma\) und \(\varphi(\Gamma)\) gleich der zwischen \(\mathrm A\) und \(\varphi(\mathrm A)\) ist. Während \(\mathrm M\) das System \(\{\mathrm A,\Gamma\}\) durchläuft, bleibt die Rangdifferenz zwischen \(\mathrm M\) und \(\varphi(\mathrm M)\) konstant.} --- Sind \(c,c_1\) die Ränge der Moduln \(\Gamma,\Gamma_1=\varphi(\Gamma)\), ist \(c<n\) und \(\mathrm P_1\) ein \(\Gamma_1\) enthaltender Modul vom Range \(c_1+n-c\), so kann man eine Basis von \(\Gamma\) durch Hinzufügung von \(n-c\) unabhängigen Zahlen \(\gamma_1,\ldots \gamma_{n-c}\) zu einer Basis des Systems \(\mathrm P\) aller komplexen Zahlen, eine Basis von \(\Gamma_1\) durch Hinzufügung von \(n-c\) unabhängigen Zahlen \(\gamma'_1,\ldots \gamma'_{n-c}\) zu einer Basis von \(\mathrm P_1\) erweitern. Sodann kann man die bisher nur innerhalb \(\Gamma\) definierte Funktion \(\varphi\) als lineare Funktion über das ganze System \(\mathrm P\) ausdehnen, indem man verfügt, daß \(\varphi(\gamma_i)=\gamma'_i\) \((i=1,\ldots n-c)\) sein soll. Durch \(\varphi(\xi)\) wird dann das System \(\{\Delta,\mathrm P\}\) auf das System \(\{0,\mathrm P_1\}\) kollinear abgebildet. \emph{Man kann} also \emph{jede Kollineation als Teil einer Kollineation betrachten, die zwischen zwei Systemen von der Form \(\{\Delta,\mathrm P\}\) und \(\{0,\mathrm P_1\}\) besteht.}

Sind \(\mathrm B,\mathrm B_1\) Moduln gleichen Ranges \(r+1\), so lassen sich \(\{0,\mathrm B\}\) und \(\{0,\mathrm B_1\}\) kollinear aufeinander beziehen. Um eine bestimmte Kollineation zu erhalten, kann man noch \(r+2\) in \(\mathrm B\) gelegenen Punkten \(\beta_0,\beta_1,\ldots \beta_{r+1}\), deren je \(r+1\) linear unabhängig sind, \(r+2\) ebensolche Punkte \(\beta'_0,\beta'_1,\ldots \beta'_{r+1}\) aus \(\mathrm B_1\) willkürlich zuordnen. Zwischen \(\beta_0,\ldots \beta_{r+1}\) besteht nämlich eine lineare Relation mit lauter nicht verschwindenden Koeffizienten, die wir, da die Zahlen \(\beta\) bei der Bezeichnung der Punkte nur bis auf einen reellen Faktor bestimmt sind, in der Form \(\beta_0+\beta_1+\cdots+\beta_{r+1}=0\) annehmen dürfen. Ebenso dürfen wir annehmen, daß die einzige zwischen den Zahlen \(\beta'\) bestehende Relation die Form \(\beta'_0+\beta'_1+\cdots+\beta'_{r+1}=0\) hat. Soll die lineare Funktion \(\varphi(\xi)\) die Punkte \(\beta_i\) in die entsprechenden \(\beta'_i\) überführen, so müssen \(r+2\) Gleichungen von der Form \(\varphi(\beta_i)=c_i\beta'_i\) bestehen. Dann wird aber
\[ 0=\varphi(\beta_0+\beta_1+\cdots+\beta_{r+1})=c_0\beta_0\Sic{15-3}+c_1\beta_1+\cdots+c_{r+1}\beta_{r+1}. \]
Es muß deshalb \(c_0=c_1=\cdots=c_{r+1}\) sein. Bezeichnet nun \(\psi(\xi)\) die innerhalb des Moduls \(\mathrm B\) eindeutig bestimmte Funktion, welche den \(r+1\) Bedingungen \(\psi(\beta_1)=\beta'_1,\ldots \psi(\beta_{r+1})=\beta'_{r+1}\) genügt, so wird auch \(\psi(\beta_0)=\beta'_0\). Die gesuchte Funktion \(\varphi(\xi)\) muß die Form \(\varphi(\xi)=c\psi(\xi)\) haben, ist also bis auf den Faktor \(c\) bestimmt. Da aber für jeden Modul \(\mathrm M\) \(c\mathrm M=\mathrm M\) wird, so ergeben die verschiedenen Funktionen \(c\psi(\xi)\) alle dieselbe Kollineation.

Bestehen zwischen den Moduln \(\mathrm A,\mathrm B,\Gamma,\Delta\) die Beziehungen \NFolio{15}{27}\[ (\mathrm A,\mathrm B)=\Delta,\qquad [\mathrm A,\mathrm B]=\Gamma, \]
und bestimmt man den Modul \(\mathrm Z\) so, daß
\[ (\Delta,\mathrm Z)=0,\qquad [\Delta,\mathrm Z]=\mathrm B \]
wird, so ist das System \(\{\mathrm A,\Gamma\}\) zu \(\{\Delta,\mathrm B\}\), dieses zu \(\{0,\mathrm Z\}\) perspektiv. Sind \(\mathrm M,\mathrm N,\Sigma\) entsprechende Moduln der Systeme \(\{\mathrm A,\Gamma\}\), \(\{\Delta,\mathrm B\}\), \(\{0,\mathrm Z\}\), so bestehen die Gleichungen
\[ \mathrm N=(\mathrm M,\mathrm B),\qquad \mathrm M=[\mathrm N,\mathrm A],\qquad \Sigma=(\mathrm N,\mathrm Z),\qquad \mathrm N=[\Sigma,\Delta]. \]
\(\mathrm Z\) ist in \(\mathrm B\), also \((\mathrm M,\mathrm Z)\) in \((\mathrm M,\mathrm B)=\mathrm N\), mithin auch in \((\mathrm N,\mathrm Z)=\Sigma\) enthalten. Da aber \(\mathrm N\) in \(\mathrm M\) enthalten ist, so folgt
\[(\mathrm M,\mathrm Z)=\Sigma. \tag{4.}\]
\([\Sigma,\mathrm A]\) enthält \([\Sigma,\Delta]=\mathrm N\), also auch \([\mathrm N,\mathrm A]=\mathrm M\). Da aber \(\mathrm N\) den Modul \(\Sigma\) enthält, so folgt
\[[\Sigma,\mathrm A]=\mathrm M. \tag{5.}\]
Für \(\mathrm M=\mathrm A\) wird \(\Sigma=0\), für \(\mathrm M=\Gamma\) wird \(\Sigma=\mathrm Z\). Die Gleichungen (4.), (5.) ergeben in diesen Fällen
\[ (\mathrm A,\mathrm Z)=0,\qquad [\mathrm A,\mathrm Z]=\Gamma. \]
Diese Gleichungen zeigen, daß man eine aus linear unabhängigen Zahlen bestehende Basis von \(\Gamma\) erhält, wenn man jedem der Moduln \(\mathrm A,\mathrm Z\) eine solche Basis entnimmt und diese Basen vereinigt. Da eine lineare Funktion \(\varphi(\xi)\) an linear unabhängigen Stellen willkürlich vorgeschrieben werden darf, so kann man \(\varphi\) so wählen, daß \(\varphi(\mathrm A)=\Delta\) und für jede Zahl \(\xi\) aus \(\mathrm Z\) \(\varphi(\xi)=\xi\) wird. Dann folgt
\[ \varphi(\mathrm M)=\varphi([\Sigma,\mathrm A])=[\varphi(\Sigma),\varphi(\mathrm A)]=[\Sigma,\Delta]=\mathrm N. \]
Die Gleichung \(\varphi(\mathrm M)=\mathrm N\) zeigt: \emph{Jede perspektive Beziehung ist eine kollineare.}

Wir betrachten jetzt zwei Systeme \(\{\mathrm A,\Gamma\}\)\footnote{Diese Bezeichnung enthält schon die Voraussetzung, daß \(\mathrm A\) Teilmodul des Moduls \(\Gamma\) ist.} und \(\{\mathrm A_1,\Gamma_1\}\), bezeichnen mit \(a,c,a_1,c_1\) die Ränge der Moduln \(\mathrm A,\Gamma,\mathrm A_1,\Gamma_1\) und setzen die Differenzen \(c-a,c_1-a_1\) als gleich voraus. Wir erhalten ein zu \(\{\mathrm A,\Gamma\}\) perspektives System \(\{0,\mathrm B\}\) und ein zu \(\{\mathrm A_1,\Gamma_1\}\) perspektives \(\{0,\mathrm B_1\}\), wenn wir \(\mathrm B\) und \(\mathrm B_1\) so wählen, daß
\[ (\mathrm A,\mathrm B)=0,\quad [\mathrm A,\mathrm B]=\Gamma,\quad (\mathrm A_1,\mathrm B_1)=0,\quad [\mathrm A_1,\mathrm B_1]=\Gamma_1 \]
wird. \(\mathrm B\) und \(\mathrm B_1\) sind dann von demselben Range \(c-a=c_1-a_1\), die Systeme \(\{0,\mathrm B\}\), \(\{0,\mathrm B_1\}\) kollinear aufeinander beziehbar. --- Es liege eine solche \NFolio{15}{28}Kollineation vor. Bei ihrer analytischen Darstellung haben wir die Wahl, ob wir eine \(\mathrm B\) in \(\mathrm B_1\) oder eine \(\mathrm B_1\) in \(\mathrm B\) überführende Funktion benutzen wollen. Unter der Annahme \(a\geq a_1\) entscheiden wir uns für die erste Darstellungsform. Die Funktion \(\varphi(\xi)\), welche die Abbildung vermittelt, braucht zunächst nur für die Zahlen \(\xi\) aus \(\mathrm B\) definiert zu sein. Wir dehnen dann den Definitionsbereich von \(\varphi(\xi)\) über den ganzen Modul \(\Gamma\) aus und verfügen, daß \(\varphi(\mathrm A)=\mathrm A_1\) werden soll, was in Anbetracht der Relationen \((\mathrm A,\mathrm B)=0\), \(a\geq a_1\) möglich ist. In der Kollineation entspricht jedem Modul \(\mathrm N\) aus \(\{0,\mathrm B\}\) der Modul \(\mathrm N_1=\varphi(\mathrm N)\) aus \(\{0,\mathrm B_1\}\), in den beiden Perspektivitäten aber entsprechen \(\mathrm N\) und \(\mathrm N_1\) die Moduln \(\mathrm M=[\mathrm N,\mathrm A]\), \(\mathrm M_1=[\mathrm N_1,\mathrm A_1]\), und wir erhalten eine umkehrbar eindeutige Abbildung der Systeme \(\{\mathrm A,\Gamma\}\) und \(\{\mathrm A_1,\Gamma_1\}\). Diese ist wieder eine kollineare; denn sie wird durch die Funktion \(\varphi(\xi)\) vermittelt, da ja
\[ \varphi(\mathrm M)=\varphi([\mathrm N,\mathrm A])=[\varphi(\mathrm N),\varphi(\mathrm A)]=[\mathrm N_1,\mathrm A_1]=\mathrm M_1 \]
ist. --- Wir wollen jetzt zeigen, daß umgekehrt durch eine kollineare Abbildung der beiden Systeme \(\{\mathrm A,\Gamma\}\), \(\{\mathrm A_1,\Gamma_1\}\) auch die beiden zu ihnen perspektiven Systeme \(\{0,\mathrm B\}\), \(\{0,\mathrm B_1\}\) kollinear aufeinander bezogen sind. Im vorliegenden Falle ist eine lineare Funktion \(\varphi(\xi)\) gegeben, die \(\mathrm A\) und \(\Gamma\) in \(\mathrm A_1\) und \(\Gamma_1\) überführt; zu erweisen ist die Existenz einer linearen Funktion \(\psi(\xi)\), die \(\{0,\mathrm B\}\) kollinear und so auf \(\{0,\mathrm B_1\}\) abbildet, daß die zu entsprechenden Moduln \(\mathrm N\) und \(\psi(\mathrm N)\) dieser Systeme in den Perspektivitäten gehörigen Moduln \([\mathrm N,\mathrm A]\) und \([\psi(\mathrm N),\mathrm A_1]\) einander in der durch \(\varphi(\xi)\) vermittelten Kollineation zwischen \(\{\mathrm A,\Gamma\}\) und \(\{\mathrm A_1,\Gamma_1\}\) zugeordnet sind. Da \(\varphi([\mathrm N,\mathrm A])=[\varphi(\mathrm N),\varphi(\mathrm A)]=[\varphi(\mathrm N),\mathrm A_1]\) ist, so lautet die \(\psi(\xi)\) auferlegte Forderung: \emph{Es soll}
\[ [\varphi(\mathrm N),\mathrm A_1]=[\psi(\mathrm N),\mathrm A_1] \]
\emph{sein für jeden Teilmodul \(\mathrm N\) von \(\mathrm B\)}. Setzt man \(\varphi(\mathrm B)=\mathrm B_2\), so wird \(\Gamma_1=\varphi(\Gamma)=\varphi([\mathrm A,\mathrm B])=[\mathrm A_1,\mathrm B_2]\). Wird also mit \(b_2\) der Rang von \(\mathrm B_2\), mit \(d_1\) der Rang von \((\mathrm A_1,\mathrm B_2)\) bezeichnet, so ist \(b_2=c_1-a_1+d_1=c-a+d_1\). Nun kann der Rang \(b_2\) von \(\mathrm B_2=\varphi(\mathrm B)\) nicht größer als der Rang \(c-a\) von \(\mathrm B\) und \(d_1\) nicht \(<0\) sein. Mithin ist \(d_1=0\), \(b_2=c-a\), \((\mathrm A_1,\mathrm B_2)=0\). Die Gleichungen
\[ (\mathrm A_1,\mathrm B_1)=0,\quad [\mathrm A_1,\mathrm B_1]=\Gamma_1,\quad (\mathrm A_1,\mathrm B_2)=0,\quad [\mathrm A_1,\mathrm B_2]=\Gamma_1 \]
zeigen, daß sich jede Zahl aus \(\Gamma_1\), mithin auch jede Zahl aus \(\mathrm B_2\) auf eine und nur eine Weise in der Form \(\alpha_1+\beta_1\), ebenso jede Zahl aus \(\mathrm B_1\) auf \NFolio{15}{29}eine und nur eine Weise in der Form \(\alpha_1+\beta_2\) darstellen läßt, wenn verlangt wird, daß \(\alpha_1,\beta_1,\beta_2\) bzw. den Moduln \(\mathrm A_1,\mathrm B_1,\mathrm B_2\) angehören sollen. Das besagt, daß die Zahlen der Moduln \(\mathrm B_1,\mathrm B_2\) einander eineindeutig in der Weise entsprechen, daß zugeordnete Zahlen einander mod. \(\mathrm A_1\) kongruent sind. Wird die einer Zahl \(\xi\) aus \(\mathrm B_2\) kongruente Zahl aus \(\mathrm B_1\) mit \(\chi(\xi)\) bezeichnet, so ist, wie sofort zu sehen, \(\chi(\xi)\) (innerhalb \(\mathrm B_2\)) eine lineare Funktion von \(\xi\). Daher stellt \(\psi(\xi)=\chi(\varphi(\xi))\), wenn \(\xi\) den Modul \(\mathrm B\) durchläuft, eine lineare Funktion dar, durch welche \(\{0,\mathrm B\}\) kollinear auf \(\{0,\mathrm B_1\}\) abgebildet wird. Ist \(\mathrm N\) ein Teilmodul von \(\mathrm B\), so sind die Zahlen des Moduls \(\varphi(\mathrm N)\) denen des Moduls \(\psi(\mathrm N)\) mod. \(\mathrm A_1\) kongruent. Daraus folgt, daß \(\psi(\mathrm N)\) in \([\varphi(\mathrm N),\mathrm A_1]\) und ebenso \(\varphi(\mathrm N)\) in \([\psi(\mathrm N),\mathrm A_1]\) enthalten ist. Mithin wird \([\varphi(\mathrm N),\mathrm A_1]=[\psi(\mathrm N),\mathrm A_1]\). Die Funktion \(\psi(\xi)\) erfüllt also die gestellte Forderung.

Jetzt erkennt man sofort, \emph{daß} ganz allgemein \emph{zwei zu einem dritten System kollineare Systeme auch zueinander kollinear sind.} Sind nämlich erstens \(\{\mathrm A,\Gamma\}\) und \(\{\mathrm A_1,\Gamma_1\}\), zweitens \(\{\mathrm A_1,\Gamma_1\}\) und \(\{\mathrm A_2,\Gamma_2\}\) zueinander kollinear, und bestimmt man drei Systeme \(\{0,\mathrm B\}\), \(\{0,\mathrm B_1\}\), \(\{0,\mathrm B_2\}\), die bzw. zu \(\{\mathrm A,\Gamma\}\), \(\{\mathrm A_1,\Gamma_1\}\), \(\{\mathrm A_2,\Gamma_2\}\) perspektiv sind, so erhält man eine Kollineation zwischen \(\{0,\mathrm B\}\) und \(\{0,\mathrm B_1\}\) und eine zwischen \(\{0,\mathrm B_1\}\) und \(\{0,\mathrm B_2\}\). Die erste dieser Kollineationen kann durch eine \(\mathrm B\) in \(\mathrm B_1\) überführende Funktion \(\psi(\xi)\), die zweite durch eine \(\mathrm B_1\) in \(\mathrm B_2\) überführende Funktion \(\psi_1(\xi)\) vermittelt werden. Es resultiert eine durch die Funktion \(\psi_1(\psi(\xi))\) vermittelte Kollineation zwischen \(\{0,\mathrm B\}\) und \(\{0,\mathrm B_2\}\), und daher ist auch die dieser entsprechende Korrespondenz zwischen \(\{\mathrm A,\Gamma\}\) und \(\{\mathrm A_2,\Gamma_2\}\), die mit der aus den beiden gegebenen Kollineationen resultierenden Korrespondenz identisch ist, eine kollineare.

Um nun auch die sogenannten \emph{Korrelationen} zu erhalten, führen wir die Begriffe der „\emph{konjugierten Funktionen}“ und „\emph{polaren Elemente}“ ein. Als die zu einer (im ganzen komplexen Gebiete \(\mathrm P\) definierten) linearen Funktion \(\varphi(\xi)\) konjugierte Funktion bezeichnen wir die lineare Funktion
\[ \psi(\xi)=(\varphi(\varepsilon_1)\cdot\xi)\cdot\varepsilon_1+\cdots+(\varphi(\varepsilon_n)\cdot\xi)\varepsilon_n. \]
Aus dieser Gleichung folgt \(\psi(\xi)\varepsilon_i=\varphi(\varepsilon_i)\xi\) und für eine beliebige komplexe Zahl \(\eta=c_1\varepsilon_1+\cdots+c_n\varepsilon_n\)
\[ \psi(\xi)\cdot\eta=c_1\psi(\xi)\varepsilon_1+\cdots+c_n\psi(\xi)\varepsilon_n=(c_1\varphi(\varepsilon_1)+\cdots+c_n\varphi(\varepsilon_n))\xi=\varphi(\eta)\cdot\xi, \]
\[\psi(\xi)\eta=\varphi(\eta)\xi. \tag{6.}\]
\NFolio{15}{30}Wenn man hier \(\xi,\varepsilon_i\) an die Stelle von \(\eta,\xi\) setzt, mit \(\varepsilon_i\) multipliziert und summiert, so erhält man (unter Benutzung der Identität § 3, (3.)) die Gleichung
\[ (\psi(\varepsilon_1)\xi)\varepsilon_1+\cdots+(\psi(\varepsilon_n)\xi)\varepsilon_n=(\varphi(\xi)\varepsilon_1)\varepsilon_1+\cdots+(\varphi(\xi)\varepsilon_n)\varepsilon_n=\varphi(\xi), \]
welche zeigt, daß \(\varphi(\xi)\) die zu \(\psi(\xi)\) konjugierte Funktion ist. --- \emph{Polare Elemente} nennen wir solche, die komplementären Moduln (§ 3) entsprechen. Das zu einem Element \(\mathrm A\) polare Element (bzw. den zu \(\mathrm A\) komplementären Modul) bezeichnen wir im folgenden mit \(\mathrm A^*\). Aus den Sätzen über komplementäre Moduln ergibt sich: Die Indizes polarer Elemente ergänzen sich zu \(n\). Liegt \(\mathrm A\) in \(\Gamma\), so geht \(\mathrm A^*\) durch \(\Gamma^*\). Die zu den Elementen eines Systems \(\{\mathrm A,\Gamma\}\) polaren Elemente bilden das „polare System“ \(\{\Gamma^*,\mathrm A^*\}\).

Es seien \(\varphi(\xi),\psi(\xi)\) zwei konjugierte lineare Funktionen; es werde \(\varphi(\mathrm P)=\Sigma\), \(\psi(\mathrm P)=\mathrm T\) gesetzt (\(\mathrm P={}\)System aller komplexen Zahlen) und mit \(m\) der Rang des von den Nullstellen von \(\varphi(\xi)\) gebildeten Moduls bezeichnet. Dann ist \(n-m\) der Rang von \(\Sigma\). Ist \(\delta\) Nullstelle von \(\varphi(\xi)\), so hat man für jedes \(\xi\) (nach (6.))
\[ 0=\varphi(\delta)\xi=\psi(\xi)\delta. \]
Da \(\psi(\xi)\) jede Zahl aus \(\mathrm T\) sein kann, so gehört \(\delta\) dem Modul \(\mathrm T^*\) an. Nimmt man andererseits an, daß \(\delta\) zu \(\mathrm T^*\) gehört, so wird für jedes \(\xi\)
\[ 0=\psi(\xi)\delta=\varphi(\delta)\xi, \]
also \(\varphi(\delta)=0\). Somit wird \(\mathrm T^*\) von den Nullstellen der Funktion \(\varphi(\xi)\), ebenso \(\Sigma^*\) von den Nullstellen der Funktion \(\psi(\xi)\) gebildet. Die Ränge der Moduln \(\mathrm T^*,\Sigma^*,\Sigma\) sind \(m,m,n-m\). Durch \(\varphi(\xi)\) wird das System \(\{\mathrm T^*,\mathrm P\}\) auf das System \(\{0,\Sigma\}\), durch \(\psi(\xi)\) \(\{\Sigma^*,\mathrm P\}\) auf \(\{0,\mathrm T\}\) kollinear abgebildet. Bei diesen Abbildungen erfährt jeder Modul eine Rangerniedrigung um \(m\). --- Es sei \(\mathrm A\) ein Modul aus dem System \(\{\mathrm T^*,\mathrm P\}\), \(a\) sein Rang. Dann gehört \(\mathrm A_1=\varphi(\mathrm A)\) dem System \(\{0,\Sigma\}\), \(\mathrm A_1^*\) dem zu diesem polaren System \(\{\Sigma^*,\mathrm P\}\), mithin \(\psi(\mathrm A_1^*)\) dem System \(\{0,\mathrm T\}\) an. Die Rangzahlen der Moduln \(\mathrm A_1,\mathrm A_1^*,\psi(\mathrm A_1^*)\) sind \(a-m,n-a+m,n-a\). Ist \(\alpha_1^*\) eine Zahl aus \(\mathrm A_1^*\), so wird für jede Zahl \(\alpha\) aus \(\mathrm A\)
\[ 0=\varphi(\alpha)\cdot\alpha_1^*=\psi(\alpha_1^*)\cdot\alpha. \]
Mithin gehört \(\psi(\alpha_1^*)\) dem Modul \(\mathrm A^*\) an, und \(\psi(\mathrm A_1^*)\) ist also ein Teil dieses Moduls. Da aber beide Moduln denselben Rang \(n-a\) haben, so ist \(\psi(\mathrm A_1^*)=\mathrm A^*\). Ist \(\Gamma\) ein zweiter Modul aus \(\{\mathrm T^*,\mathrm P\}\), und wird \(\varphi(\Gamma)=\Gamma_1\) gesetzt\NFolio{15}{31}, so folgt \(\psi(\Gamma_1^*)=\Gamma^*\). Nehmen wir an, daß \(\Gamma\) den Modul \(\mathrm A\) enthält, so werden durch \(\varphi(\xi)\) die Systeme \(\{\mathrm A,\Gamma\}\) und \(\{\mathrm A_1,\Gamma_1\}\), durch \(\psi(\xi)\) die zu ihnen polaren Systeme \(\{\Gamma_1^*,\mathrm A_1^*\}\) und \(\{\Gamma^*,\mathrm A^*\}\), kollinear aufeinander bezogen, und zwar so, daß man aus einem zugeordneten Paar der ersten Systeme ein solches der zweiten erhält, indem man die beiden Elemente durch ihre polaren ersetzt. Nun ist die Kollineation zwischen \(\{\mathrm A,\Gamma\}\) und \(\{\mathrm A_1,\Gamma_1\}\) durchaus allgemeiner Natur; denn es wurde oben gezeigt, daß sich jede Kollineation als Teil einer Kollineation, die zwischen zwei Systemen von der Form \(\{\Delta,\mathrm P\}\) und \(\{0,\Sigma\}\) besteht, auffassen läßt. Es gilt also der Satz: \emph{Wenn man in einer Kollineation jedes Elementenpaar durch das polare Paar ersetzt, so erhält man wieder eine Kollineation.}

Es seien zwei Systeme \(\{\mathrm A,\Gamma\}\), \(\{\mathrm A_1,\Gamma_1\}\) eindeutig aufeinander abgebildet. Man erhält dann eine eindeutige Beziehung zwischen \(\{\Gamma^*,\mathrm A^*\}\) und \(\{\mathrm A_1,\Gamma_1\}\) und eine eindeutige Beziehung zwischen \(\{\mathrm A,\Gamma\}\) und \(\{\Gamma_1^*,\mathrm A_1^*\}\), wenn man in jedem Paare \(\mathrm M,\mathrm M_1\) entsprechender Elemente aus \(\{\mathrm A,\Gamma\}\) und \(\{\mathrm A_1,\Gamma_1\}\) nur das erste bzw. nur das zweite durch das polare Element ersetzt. Ist eine dieser beiden Beziehungen eine Kollineation, so ist es nach dem zuletzt bewiesenen Satze die andere auch. Die eindeutige Beziehung zwischen \(\{\mathrm A,\Gamma\}\) und \(\{\mathrm A_1,\Gamma_1\}\) heißt in diesem Falle \emph{Korrelation}. Kollineation und Korrelation führen den gemeinsamen Namen \emph{Projektivität}. Nun ergibt sich auch sofort, \emph{daß zwei Systeme, die zu einem dritten projektiv sind, auch zueinander projektiv sind}, und \emph{daß unter diesen drei Projektivitäten entweder keine oder zwei Korrelationen sind.} Ferner erhellt, daß für die Möglichkeit einer Projektivität zwischen zwei Systemen \(\{\mathrm A,\Gamma\}\), \(\{\mathrm A_1,\Gamma_1\}\) die Gleichheit der Rangdifferenzen zwischen \(\Gamma\) und \(\mathrm A\) und zwischen \(\Gamma_1\) und \(\mathrm A_1\) notwendig und hinreichend ist, und daß, wenn diese Bedingung erfüllt ist, sowohl kollineare als auch korrelative Abbildung möglich ist. Ist die Rangdifferenz \(=r+1\geq2\), so werden im Falle der Kollineation die beiden linearen Systeme \(\{\mathrm A,\Gamma\}_1\) und \(\{\mathrm A_1,\Gamma_1\}_1\), ebenso die beiden Systeme \(\{\mathrm A,\Gamma\}_2\) und \(\{\mathrm A_1,\Gamma_1\}_2\), im Falle einer Korrelation die Systeme \(\{\mathrm A,\Gamma\}_1\) und \(\{\mathrm A_1,\Gamma_1\}_2\), ebenso die Systeme \(\{\mathrm A,\Gamma\}_2\) und \(\{\mathrm A_1,\Gamma_1\}_1\) eindeutig aufeinander abgebildet. Auch diese Abbildungen linearer Systeme heißen Kollineationen bzw. Korrelationen oder gemeinsam Projektivitäten. Für die Möglichkeit projektiver Beziehung zweier linearer Systeme ist die Gleichheit ihrer Dimensionen notwendig und hinreichend. Es ergibt sich auch jetzt sofort (nachdem es oben für \NFolio{15}{32}einen bestimmten Fall bewiesen wurde) ganz allgemein, daß man eine projektive Beziehung zwischen zwei \(r\)-dimensionalen linearen Systemen festsetzen kann, indem man \(r+2\) zugeordnete Paare willkürlich vorschreibt, mit der einzigen Einschränkung, daß in dem einen wie in dem andern System je \(r+1\) von den \(r+2\) Elementen unabhängig sein müssen, d. h. keinem linearen System von weniger als \(r\) Dimensionen angehören dürfen. Die projektive Beziehung ist kollinear, wenn beide Systeme von gleicher (erster bzw. zweiter) Art sind, korrelativ, wenn sie von verschiedener Art sind. Bei den eindimensionalen Systemen, bei denen zwischen den beiden Arten kein Unterschied besteht, wird auch die Unterscheidung von Kollineationen und Korrelationen hinfällig. Es bezeichne nämlich \(\mathrm M\) den Modul vom Range 2 mit der Basis \(\varepsilon_1,\varepsilon_2\). Dann vermittelt die Funktion \(\varphi(\xi)=(\varepsilon_2\xi)\cdot\varepsilon_1 -(\varepsilon_1\xi)\cdot\varepsilon_2\) eine Kollineation zwischen den eindimensionalen linearen Systemen \(\{\mathrm M^*,\mathrm P\}_1\;(=\{\mathrm M^*,\mathrm P\}_2)\) und \(\{0,\mathrm M\}_1\;(=\{0,\mathrm M\}_2)\). Nun wird aber für beliebiges \(\xi\) \(\varphi(\xi)\cdot\xi=0\), woraus hervorgeht, daß je zwei zugeordnete Elemente polar sind, die Abbildung also auch als Korrelation gelten kann. Daraus folgt leicht zunächst, daß jede projektive Beziehung zwischen \(\{0,\mathrm M\}_1\) und einem beliebigen eindimensionalen System, sodann daß auch jede projektive Beziehung zwischen zwei beliebigen eindimensionalen Systemen zugleich kollinear und korrelativ ist.

§ 31. \emph{Abgeschlossene und konvexe Punktmengen im projektiven Raum.}

Es bezeichne \(\mathrm A\) eine Menge komplexer Zahlen mit den folgenden Eigenschaften:
\Li{a)}{Sind \(\alpha_1,\alpha_2\) Zahlen aus \(\mathrm A\), so gehört auch jede Zahl \(c_1\alpha_1+c_2\alpha_2\) mit nicht negativen Koeffizienten \(c\) zu \(\mathrm A\),}
\Li{b)}{es gibt wenigstens eine komplexe Zahl \(\gamma\), für welche alle Produkte \(\gamma\alpha\), in denen \(\alpha\) eine von 0 verschiedene Zahl aus \(\mathrm A\) bezeichnet, positiv ausfallen.}

Die Zahlenmenge \(-\mathrm A\) hat dann auch die Eigenschaften a) und b), und sie stellt dieselbe Punktmenge im projektiven Raume dar wie \(\mathrm A\). Es gilt aber auch:

\Sic{15-4}\emph{Wenn zwei Zahlenmengen \(\mathrm A,\mathrm B\) die Eigenschaften} a) \emph{und} b) \emph{haben, und wenn sie dieselbe Punktmenge im projektiven Raum bezeichnen, so ist \(\mathrm A=+\mathrm B\) oder \(=-\mathrm B\).} Zunächst nämlich muß \(\mathrm B\), wenn \(\alpha_1\ne0\) irgend eine \NFolio{15}{33}Zahl aus \(\mathrm A\) ist, entweder alle Zahlen \(c\alpha_1\) oder alle Zahlen \(-c\alpha_1\) enthalten, wenn unter \(c\) jede positive Zahl verstanden wird. Im ersten Fall ist \(\alpha_1\) in \(\mathrm B\), im zweiten in \(-\mathrm B\) enthalten. Nehmen wir den ersten Fall an. Dann enthalten \(\mathrm A\) und \(\mathrm B\) alle Zahlen \(c\alpha_1\) (\(c>0\)), aber zufolge der Eigenschaft b) keine der Zahlen \(-c\alpha_1\). Ist nun \(\alpha_2\) irgend eine von \(\alpha_1\) unabhängige Zahl aus \(\mathrm A\), und wird \(\gamma\) so gewählt, daß \(\gamma\alpha\) für jedes von 0 verschiedene \(\alpha\) aus \(\mathrm A\) positiv ausfällt, so wird, wenn man \(\gamma\alpha_2=c_1\), \(\gamma\alpha_1=c_2\) setzt,
\[ c_1\alpha_1-c_2\alpha_2\ne0,\qquad \gamma(c_1\alpha_1-c_2\alpha_2)=0,\qquad \gamma(c_2\alpha_2-c_1\alpha_1)=0. \]
Also kann keine der beiden Zahlen \(c_1\alpha_1-c_2\alpha_2\), \(c_2\alpha_2-c_1\alpha_1\) zu \(\mathrm A\), also auch keine zu \(\mathrm B\) gehören. Das würde aber zufolge a) bei \(c_1\alpha_1-c_2\alpha_2\) der Fall sein, wenn \(-\alpha_2\) in \(\mathrm B\) vorkäme. Also muß \(\alpha_2\) zu \(\mathrm B\) gehören. So ergibt sich \(\mathrm B=\mathrm A\). Falls \(\alpha_1\) zu \(-\mathrm B\) gehört, erhält man ebenso \(-\mathrm B=\mathrm A\).

Unter der Voraussetzung, daß die Zahlen \(\alpha_1,\ldots \alpha_r\) linear unabhängig sind, sei mit \(T(\alpha_1,\ldots \alpha_r)\) das System \(\mathrm A\) aller Zahlen
\[c_1\alpha_1+\cdots+c_r\alpha_r \qquad(c_1\geq0,\ldots c_r\geq0) \tag{7.}\]
verstanden, die sich aus \(\alpha_1,\ldots \alpha_r\) mit nicht negativen Zahlen komponieren lassen. Das System \(\mathrm A\) besitzt die Eigenschaft a) und, da es wegen der Unabhängigkeit der Zahlen \(\alpha_i\) wenigstens eine den Gleichungen \(\alpha_i\gamma=1\) (\(i=1,\ldots r\)) genügende Zahl gibt, und für eine solche die Funktion \(\gamma\xi\), während \(\xi\) die von 0 verschiedenen Zahlen aus \(\mathrm A\) durchläuft, stets positiv ist, auch die Eigenschaft b). Ein System \(T(\alpha_1,\ldots \alpha_r)\) ändert sich nicht, wenn man die Zahlen \(\alpha_i\) vertauscht oder mit positiven Faktoren multipliziert. Ist \(\tau\) eine (feste) Zahl aus \(\mathrm A\), die nicht die Form \(c_i\alpha_i\) hat, bei deren Darstellung in der Form (7.) also wenigstens zwei Koeffizienten positiv werden, so läßt sich \(\tau\) aus zwei linear unabhängigen Zahlen des Systems \(\mathrm A\) mittels positiver Zahlen komponieren. Läßt man daher alle Zahlen von der Form \(c\tau\) (\(c>0\)) aus \(\mathrm A\) fort, so hat das zurückbleibende System nicht mehr die Eigenschaft a). Dagegen behält es diese Eigenschaft, wenn man, unter \(i\) eine der Zahlen \(1,\ldots r\) verstehend, aus \(\mathrm A\) alle Zahlen \(c\alpha_i\) (\(c>0\)) streicht. Die Zahlen von der Form \(c_i\alpha_i\) (\(i=1,\ldots r\)) sind daher vor den andern ausgezeichnet, und ein System \(T(\beta_1,\ldots \beta_r)\) kann also auch nur dann mit \(T(\alpha_1,\ldots \alpha_r)\) identisch sein, wenn die Zahlen \(\beta_i\), von der Reihenfolge und von positiven Faktoren abgesehen, mit den Zahlen \(\alpha_i\) übereinstimmen. Das System der Punkte, welche durch die Zahlen von \(T(\alpha_1,\ldots \alpha_r)\) bezeichnet werden, heißt ein \emph{Simplex}, und zwar \NFolio{15}{34}ein \((r-1)\)-dimensionales, indem allgemein unter einer \((r-1)\)-dimensionalen Punktmenge \(\mathrm A\) eine solche verstanden werden soll, für welche der kleinste die zugehörigen Zahlen enthaltende Modul \((\mathit{Md.}\mathrm A)\) vom Range \(r\) ist. --- Ist \(r>1\), so heißen diejenigen Punkte des Simplexes, welche durch Zahlen von der Form (7.) mit lauter positiven Koeffizienten bezeichnet werden, also keinem der durch \(r-1\) von den Zahlen \(\alpha_i\) bestimmten Simplexe angehören, \emph{innere Punkte}, die andern \emph{Begrenzungspunkte} des Simplexes. Die Systeme \(\mathrm A=T(\alpha_1,\ldots \alpha_r)\) und \(-\mathrm A\) bezeichnen beide dasselbe Simplex, und dies sind nach Satz 1. die beiden einzigen dieses Simplex bezeichnenden Zahlsysteme mit den Eigenschaften a) und b). Das \((r-1)\)-dimensionale Simplex hat seine „Ecken“ \(\alpha_1,\ldots \alpha_r\) noch mit \(2^{r-1}-1\) andern Simplexen gemein, die den verschiedenen Vorzeichenkombinationen von \(\pm\alpha_1,\ldots \pm\alpha_r\) entsprechen, von denen je zwei, die durch Umkehrung aller Vorzeichen auseinander hervorgehn, dasselbe Simplex liefern. Die \(2^{r-1}\) Simplexe füllen das lineare System der in \(\mathit{Md.}\mathrm A\) gelegenen Punkte lückenlos aus und haben keine inneren Punkte gemein.

\emph{\(r\)-dimensionale Umgebung} eines Punktes \(\alpha\) heißt jedes \(r\)-dimensionale Simplex, für welches \(\alpha\) innerer Punkt ist. \emph{Innerer Punkt} einer beliebigen \(r\)-dimensionalen Punktmenge \(\mathrm A\) heißt ein Punkt \(\alpha\), wenn er innerer Punkt eines ganz zu \(\mathrm A\) gehörigen \(r\)-dimensionalen Simplexes ist. \emph{Häufungsstelle} einer Punktmenge \(\mathrm A\) heißt ein Punkt \(\alpha\), wenn in jeder \((n-1)\)-dimensionalen Umgebung von \(\alpha\) Punkte \(\ne\alpha\) liegen, die zu \(\mathrm A\) gehören. Eine Punktmenge \(\mathrm A\) heißt \emph{abgeschlossen}, wenn kein zu \(\mathrm A\) nicht gehöriger Punkt Häufungsstelle von \(\mathrm A\) ist.

Ein eindimensionales Simplex heißt \emph{Strecke}. Zwei Punkte \(\alpha,\beta\) bestimmen zwei Strecken, die zusammen die ganze durch \(\alpha,\beta\) bestimmte Gerade erfüllen. Eine Punktmenge \(\mathrm A\) heißt \emph{konvex}, wenn von den beiden durch zwei Punkte von \(\mathrm A\) bestimmten Strecken jedesmal die eine ganz zu \(\mathrm A\) gehört \emph{und wenigstens eine äußere Ebene} (Ebene \(=\) Element vom Index \(n-1\)) \emph{existiert}, d. h. eine solche, die keinen Punkt von \(\mathrm A\) enthält. (Dieser einschränkende Zusatz ist nötig, sonst würden Punktmengen wie die auf einer Seite einer hyperbolisch gekrümmten Fläche zweiter Ordnung, die von den sonst als konvex bezeichneten Mengen ganz verschieden sind, mit zu diesen gerechnet werden.) Ist \(\Lambda\) äußere Ebene einer konvexen Punktmenge \(\mathrm A\), so muß von den beiden durch zwei Punkte von \(\mathrm A\) \NFolio{15}{35}bestimmten Strecken die eine zu \(\mathrm A\) gehören, die andere \(\Lambda\) schneiden. Der Durchschnitt konvexer Punktmengen, die eine gemeinsame äußere Ebene haben, ist eine konvexe Punktmenge. Dies braucht aber nicht mehr der Fall zu sein, wenn keine gemeinsame äußere Ebene existiert. So besteht z. B. der Durchschnitt der beiden durch zwei Punkte bestimmten Strecken aus eben diesen beiden Punkten, ist also nicht konvex. Natürlich wird auch der Begriff der kleinsten enthaltenden \emph{konvexen} Punktmenge im allgemeinen illusorisch, während der Satz vom Durchschnitt \emph{abgeschlossener} Punktmengen und der Begriff der kleinsten enthaltenden \emph{abgeschlossenen} Punktmenge in der projektiven Geometrie wie in der Euclidischen gelten.

Eine kollineare Beziehung zwischen zwei linearen \(r\)-dimensionalen Punktmannigfaltigkeiten \(\{0,\mathrm M\}_1\) kann stets durch eine eindeutig umkehrbare lineare Funktion \(\varphi(\xi)\) vermittelt werden. Eine solche führt aber jedes Zahlensystem \(T(\alpha_1,\ldots \alpha_r)\) in ein ebensolches System über. Daraus folgt, daß die im Vorstehenden erklärten Begriffe „Simplex“, „Umgebung“, „innerer Punkt“, „Häufungsstelle“, „abgeschlossene“ bzw. „konvexe Punktmenge“ sich solchen Kollineationen gegenüber invariant verhalten. \emph{Dies ermöglicht die Übertragung dieser Begriffe auf beliebige projektive lineare Systeme.} So kann eine (\(r\)-dimensionale) Teilmenge eines (\(r\)-dimensionalen) linearen Systems \(\{\mathrm A,\Gamma\}_1\) oder \(\{\mathrm A,\Gamma\}_2\) als Simplex bezeichnet oder konvex oder abgeschlossen genannt werden, wenn ihre kollineare oder korrelative Abbildung auf eine (\(r\)-dimensionale) lineare Punktmenge ein Simplex bzw. eine konvexe oder abgeschlossene Punktmenge ergibt.

Wir betrachten jetzt nebeneinander einen Euclidischen Raum \(\mathfrak E\) von \(n\) und einen projektiven Raum \(\mathfrak P\) von \(n-1\) Dimensionen. Dasselbe System \(\mathrm P\) komplexer Zahlen mit \(n\) Einheiten \(\varepsilon_1,\ldots \varepsilon_n\) dient zur Darstellung der Geometrien beider Räume. Ein Modul vom Range \(r>0\) bezeichnet in \(\mathfrak P\) ein Element vom Index \(r\), in \(\mathfrak E\) eine \(r\)-dimensionale den Nullpunkt enthaltende lineare Mannigfaltigkeit, sodaß diese linearen Mannigfaltigkeiten von \(\mathfrak E\) mit den Elementen von \(\mathfrak P\) in eindeutiger Beziehung stehen. Insbesondere entspricht jeder Ebene von \(\mathfrak P\) eine durch 0 gehende Ebene in \(\mathfrak E\), jedem Punkte \(\alpha\) von \(\mathfrak P\) eine durch 0 gehende Gerade in \(\mathfrak E\). Diese zerfällt in zwei Gegenstrahlen \(\alpha,-\alpha\) mit dem Ursprung 0. Als Bild einer Punktmenge von \(\mathfrak P\) erhält man also in \(\mathfrak E\) ein aus Gegenstrahlenpaaren zusammengesetztes Strahlsystem mit dem Ursprung 0. Bringt \NFolio{15}{36}man die Strahlen mit der durch die Gleichung \(\xi^2=1\) gegebenen Oberfläche der Einheitskugel zum Schnitt, so erhält man eine Abbildung des Punktraumes \(\mathfrak P\) auf diese Fläche, bei welcher jedem Punkte \(\alpha\) von \(\mathfrak P\) die beiden Gegenpunkte \(\pm\frac{\alpha}{|\alpha|}\) der Kugelfläche entsprechen.

Ist \(\mathrm A\) eine Punktmenge in \(\mathfrak E\), \(\alpha\) ein Punkt aus \(\mathrm A\), \(c\ne0\), so ergibt sich sofort, daß, wenn \(\alpha\) innerer Punkt von \(\mathrm A\) ist, \(c\alpha\) innerer Punkt von \(c\mathrm A\) sein muß, und umgekehrt. Ist nun \(\mathrm A\) ein Strahlsystem vom Ursprung 0, \(c>0\), so wird \(c\mathrm A=\mathrm A\), und da der Punkt \(c\alpha\) den Strahl \(\alpha\) durchläuft, wenn \(c\) durch alle positiven Zahlen geht, so besteht ein Strahl eines Strahlsystems entweder aus lauter inneren Punkten (vom Ursprung abgesehen) oder er gehört ganz der Begrenzung an, sodaß man \emph{innere} und \emph{Begrenzungsstrahlen} unterscheiden kann. Besteht das Strahlsystem \(\mathrm A\) aus lauter Paaren von Gegenstrahlen, so besteht die Gleichung \(c\mathrm A=\mathrm A\) auch für negatives \(c\), zwei Gegenstrahlen sind entweder beide innere oder beide Begrenzungsstrahlen. Nehmen wir diesen Fall an, bezeichnen wir mit \(\alpha_0\) einen inneren Strahl von \(\mathrm A\) und zugleich einen Punkt dieses Strahles, mit \(r\) den Rang von \(\mathit{Md.}\mathrm A\), mit \(p\) den Radius einer sphärischen, \(r\)-dimensionalen, ganz in \(\mathrm A\) gelegenen Umgebung von \(\alpha_0\); wählen wir sodann in \(\mathit{Md.}\mathrm A\) die Zahlen \(\alpha_1,\ldots \alpha_r\) so, daß \(\alpha_0,\alpha_1,\ldots \alpha_{r-1}\) eine Basis von \(\mathrm A\) bilden und \(\alpha_0+\alpha_1+\cdots+\alpha_{r-1}+\alpha_r=0\) wird, ferner eine positive Zahl \(c\), die kleiner als die kleinste der Zahlen \(\frac{p}{|\alpha_i|}\) \((i=1,\ldots r)\) ist. Dann bilden die \(r\) Zahlen \(\alpha_i'=\alpha_0-c\alpha_i\) \((i=1,\ldots r)\) eine Basis von \(\mathit{Md.}\mathrm A\), die Punkte \(\alpha_i'\) und also auch alle Punkte
\[ c_1\alpha_1'+\cdots+c_r\alpha_r' \qquad (c_1\geq0,\ldots c_r\geq0,\ c_1+\cdots+c_r=1) \]
gehören der sphärischen Umgebung von \(\alpha_0\) und somit \(\mathrm A\) an, und es wird
\[ \alpha_1'+\cdots+\alpha_r'=r\alpha_0-c(\alpha_1+\cdots+\alpha_r)=(r+c)\alpha_0. \]
Es läßt sich also der Strahl \(\alpha_0\) aus den \(r\) unabhängigen Strahlen \(\alpha_1',\ldots \alpha_r'\) mittels positiver Koeffizienten komponieren, und alle aus \(\alpha_1',\ldots \alpha_r'\) mittels nicht negativer Koeffizienten komponierbaren Strahlen oder, anders ausgedrückt, alle durch die Zahlen aus \(T(\alpha_1',\ldots \alpha_r')\) bezeichneten Strahlen gehören zu \(\mathrm A\). Wenn umgekehrt der Strahl \(\alpha_0\) aus den unabhängigen Strahlen \(\alpha_1',\ldots \alpha_r'\) positiv komponierbar ist und die durch die Zahlen aus \(T(\alpha_1',\ldots \alpha_r')\) bezeichneten Strahlen sämtlich zu \(\mathrm A\) gehören, so ist \(\alpha_0\) innerer Strahl von \(\mathrm A\). Denn in diesem Fall stellt \(\mathit{Md.}\mathrm A\) die kleinste durch die \NFolio{15}{37}\(r+1\) Punkte \(0,\alpha_1',\ldots \alpha_r'\) bestimmte lineare Mannigfaltigkeit dar und diese Punkte sind die Ecken eines ganz in \(\mathrm A\) gelegenen \(r\)-dimensionalen Simplexes. Da nun eine Gleichung \(\alpha_0=c_1\alpha_1'+\cdots+c_r\alpha_r'\) mit positiven Koeffizienten besteht, der wir, indem wir \(c_1+\cdots+c_r=s\) setzen, die Form
\[ \frac{\alpha_0}{2s}=\frac12\cdot0+\frac{c_1}{2s}\alpha_1'+\cdots+\frac{c_r}{2s}\alpha_r' \]
geben können, bei welcher rechts die Koeffizientensumme gleich 1 ist, so ist \(\frac{\alpha_0}{2s}\) innerer Punkt des Simplexes, der Strahl \(\alpha_0\) innerer Strahl von \(\mathrm A\). Die Bedingung für einen inneren Strahl \(\alpha_0\) des Strahlsystems \(\mathrm A\) ist aber dieselbe wie die Bedingung dafür, daß der Punkt \(\alpha_0\) des projektiven Raumes innerer Punkt der durch die Zahlenmenge \(\mathrm A\) dargestellten Punktmenge sei. Bei der Abbildung von \(\mathfrak P\) auf \(\mathfrak E\) werden also inneren Punkten innere Strahlen zugeordnet und umgekehrt.

Es sei wieder \(\mathrm A\) eine Zahlenmenge, die in \(\mathfrak E\) ein aus Gegenstrahlenpaaren zusammengesetztes Strahlsystem, in \(\mathfrak P\) eine Punktmenge darstellt. Zu einem Punkt \(\alpha\) in \(\mathfrak P\), der nicht Häufungsstelle von \(\mathrm A\) ist, gehört eine \((n-1)\)-dimensionale Umgebung, die mit \(\mathrm A\) höchstens den Punkt \(\alpha\) gemein hat. Dieser Umgebung entspricht in \(\mathfrak E\) ein \(n\)-dimensionales Strahlsystem, das mit dem Strahlsystem \(\mathrm A\) höchstens die Strahlen \(\pm\alpha\) gemein hat und für welches diese Strahlen innere sind. Zu jedem von 0 verschiedenen Punkte dieser Strahlen gehört also eine \(n\)-dimensionale Umgebung, die, mit eventueller Ausnahme der in den Strahlen \(\pm\alpha\) gelegenen Punkte, keinen Punkt mit \(\mathrm A\) gemein hat. Die Strahlen \(\pm\alpha\) sind also auch nicht Häufungsstrahlen von \(\mathrm A\). Ist umgekehrt in \(\mathfrak E\) der Strahl \(\alpha\) nicht Häufungsstrahl von \(\mathrm A\), so gehört zu einem Punkt \(\alpha\) dieses Strahles eine \(n\)-dimensionale Umgebung, die mit \(\mathrm A\) höchstens Punkte des Strahls \(\alpha\) gemein hat. Dasselbe gilt dann auch von dem kleinsten diese Umgebung enthaltenden Strahlsystem vom Ursprung 0. Diesem entspricht in \(\mathfrak P\) eine Punktmenge, die mit der Punktmenge \(\mathrm A\) höchstens \(\alpha\) gemein hat und \(\alpha\) im Innern enthält. \(\alpha\) ist also kein Häufungspunkt von \(\mathrm A\). Hieraus folgt weiter, daß bei der Abbildung von \(\mathfrak P\) auf \(\mathfrak E\) abgeschlossenen Punktmengen abgeschlossene Strahlsysteme entsprechen und umgekehrt. --- Da die linearen Mannigfaltigkeiten von \(\mathfrak E\) als abgeschlossene Strahlsysteme aufgefaßt werden können, gehören auch die linearen projektiven Punktmengen und allgemeiner die linearen projektiven Systeme zu den abgeschlossenen.

\NFolio{15}{38}Es bezeichne \(\mathrm A\) eine konvexe Punktmenge des projektiven Raumes und zugleich die Menge aller zugehörigen Zahlen (einschließlich 0). Ist \(\gamma\xi=0\) die Gleichung für die Punkte einer äußeren Ebene, so hat die Funktion \(\gamma\xi\) innerhalb \(\mathrm A\) nur die Nullstelle 0, und wenn wir mit \(\mathrm A_0\) das System der Zahlen \(\xi\) aus \(\mathrm A\) bezeichnen, für welche \(\gamma\xi\geq0\) ist, so setzt sich \(\mathrm A\) aus den Zahlenmengen \(\mathrm A_0\) und \(-\mathrm A_0\) zusammen, die nur die 0 gemein haben. Sind \(\alpha_1,\alpha_2\) zwei linear unabhängige Zahlen aus \(\mathrm A_0\), so stellen \(c_1\alpha_1+c_2\alpha_2\) und \(c_1\alpha_1-c_2\alpha_2\), wenn \(c_1,c_2\) alle positiven Zahlen durchlaufen, die zwei durch \(\alpha_1\) und \(\alpha_2\) bestimmten Strecken dar, von denen die eine die äußere Ebene schneiden, die andere der konvexen Punktmenge angehören muß. Da \(\gamma(c_1\alpha_1+c_2\alpha_2)\) stets positiv ist, so kann die Strecke \(c_1\alpha_1+c_2\alpha_2\) die Ebene \(\gamma\xi=0\) nicht schneiden, sie liegt also ganz in \(\mathrm A\), und die Zahlen \(c_1\alpha_1+c_2\alpha_2\) gehören alle zu \(\mathrm A_0\). Das Zahlsystem \(\mathrm A_0\) besitzt also, ebenso wie \(-\mathrm A_0\), die Eigenschaften a) und b), und nach Satz 1. sind dies die einzigen Zahlenmengen mit diesen Eigenschaften, welche die gegebene Punktmenge darstellen. Daraus ist ersichtlich, daß die Einteilung in \(\mathrm A_0\) und \(-\mathrm A_0\) von der Wahl der äußeren Ebene unabhängig ist. --- Deuten wir nun \(\mathrm A_0\) im Euclidischen Raum. Die Eigenschaft a) ist der genaue Ausdruck dafür, daß \(\mathrm A_0\) ein konvexes Strahlsystem vom Ursprung 0 darstellt, während b) besagt, daß dieses Strahlsystem Stützebenen besitzt, mit denen es nur den Punkt 0 gemein hat. Geht man umgekehrt von einem solchen Strahlsystem \(\mathrm A_0\) aus, so besitzt die Zahlenmenge \(\mathrm A_0\) die Eigenschaften a) und b) und stellt, wie sofort zu sehen, in \(\mathfrak P\) eine konvexe Punktmenge dar, zu welcher nur die Zahlen aus \(\mathrm A_0\) und \(-\mathrm A_0\) gehören. Bezeichnet in \(\mathfrak E\) \(\Lambda\) eine Stützebene des konvexen Strahlsystems \(\mathrm A_0\), die mit \(\mathrm A_0\) nur den Punkt 0 gemein hat, so liegt, von diesem Punkte abgesehen, \(\mathrm A_0\) ganz auf der einen, \(-\mathrm A_0\) ganz auf der andern Seite von \(\Lambda\). Daher kann ein Punkt von \(-\mathrm A_0\) auch nicht Häufungsstelle von \(\mathrm A_0\) sein. Ist nun das aus \(\mathrm A_0\) und \(-\mathrm A_0\) zusammengesetzte Strahlsystem \(\mathrm A\) abgeschlossen und \(\alpha\ (\ne0)\) Häufungspunkt von \(\mathrm A_0\), so ist \(\alpha\) Häufungspunkt, also auch Punkt von \(\mathrm A\) und muß, weil seine Zugehörigkeit zu \(-\mathrm A_0\) ausgeschlossen ist, \(\mathrm A_0\) angehören. Mithin ist auch \(\mathrm A_0\) abgeschlossen. Umgekehrt folgt aus der Abgeschlossenheit von \(\mathrm A_0\) sofort die von \(-\mathrm A_0\) und von \(\mathrm A\). Das Strahlsystem \(\mathrm A\) ist aber dann und nur dann abgeschlossen, wenn in \(\mathfrak P\) die Punktmenge \(\mathrm A\) abgeschlossen ist. Nach den Sätzen 4. und 8. in § 19 fallen die konvexen abgeschlossenen Strahlsysteme\NFolio{15}{39}, welche Stützebenen besitzen, mit denen sie nur einen Punkt gemein haben, zusammen mit den konvexen abgeschlossenen Strahlsystemen der Stufe 0. Wir sehen also, \emph{daß jedem abgeschlossenen konvexen Strahlsystem 0-ter Stufe \(\mathrm A_0\) (mit dem Ursprung 0) aus \(\mathfrak E\) in \(\mathfrak P\) eine konvexe Punktmenge zugeordnet ist, und umgekehrt jeder solchen Punktmenge zwei entgegengesetzte konvexe und abgeschlossene Strahlsysteme \(\mathrm A_0,-\mathrm A_0\) von der 0-ten Stufe entsprechen.} Die konvexen abgeschlossenen Punktmengen aus \(\mathfrak P\) bezeichnen wir auch als \emph{konvexe Körper}. Ist ein solcher Körper von der Dimension \(n-1\), so hat das zugeordnete Strahlsystem \(\mathrm A_0\) die Dimension \(n\), und das zu \(\mathrm A_0\) komplementäre Strahlsystem \(\mathrm B_0\) ist ebenfalls von der Stufe 0 und der Dimension \(n\) (§ 19, 7.). Zugleich sind auch \(-\mathrm A_0\) und \(-\mathrm B_0\) komplementäre Systeme. Dem paarweisen Auftreten von konvexen abgeschlossenen Strahlsystemen von der Stufe 0 und der Dimension \(n\) entspricht in \(\mathfrak P\) ein paarweises Auftreten der \((n-1)\)-dimensionalen konvexen Körper. Wir wollen zwei in dieser Weise zusammengehörige Körper \emph{konjugiert} nennen\footnote{Die Beziehung der konjugierten Körper drückt natürlich ebensowenig wie die der polaren Elemente eine rein projektive Eigenschaft aus. Sie kann bei einer Kollineation verloren gehen. Dies hängt damit zusammen, daß zum Zweck einer bequemeren rechnerischen Darstellung das System der Einheiten \(\varepsilon_i\) (bei der Einführung der Multiplikation komplexer Zahlen) vor andern Systemen linear unabhängiger Zahlen ausgezeichnet wurde.}.

Es mögen \(\mathrm A\) und \(\mathrm B\) zwei konjugierte \((n-1)\)-dimensionale konvexe Körper aus \(\mathfrak P\) und zugleich die Systeme der sämtlichen zugehörigen Zahlen bezeichnen. \(\mathrm A_0,-\mathrm A_0,\mathrm B_0,-\mathrm B_0\) seien die entsprechenden konvexen Strahlsysteme in \(\mathfrak E\) und die zugehörigen Zahlsysteme. Dabei sollen \(\mathrm A_0\) und \(\mathrm B_0\) komplementär sein. Ein innerer Punkt von \(\mathrm A\) in \(\mathfrak P\) kann durch eine Zahl \(\alpha\) bezeichnet werden, die zugleich einen Innenstrahl von \(\mathrm A_0\) darstellt. Man kann dann in \(\mathrm A_0\) \(n\) unabhängige Strahlen \(\alpha_1,\ldots \alpha_n\) so wählen, daß
\[ \alpha=\alpha_1+\alpha_2+\cdots+\alpha_n \]
wird. Für jeden Strahl \(\beta\) aus \(\mathrm B\) erhält man dann
\[ \alpha\beta=\alpha_1\beta+\cdots+\alpha_n\beta<0, \]
weil keins der Produkte \(\alpha_i\beta\) positiv ist und nicht alle \(=0\) sein können. Die Gleichung \(\alpha\xi=0\) hat daher in \(\mathrm B_0\), also auch in \(\mathrm B\) (von 0 abgesehen) keine Lösung. Da die Lösungen dieser Gleichung in \(\mathfrak P\) die Punkte der zu \(\alpha\) polaren Ebene darstellen, so ist die Polarebene eines inneren Punktes des Körpers \(\mathrm A\) \NFolio{15}{40}äußere Ebene für den Körper \(\mathrm B\). Bezeichnet \(\alpha\) einen beliebigen Oberflächenstrahl von \(\mathrm A_0\), also auch einen beliebigen Oberflächenpunkt des konvexen Körpers \(\mathrm A\), so wird für jeden Innenstrahl \(\beta\) von \(\mathrm B_0\) \(\alpha\beta<0\), da man hier \(\alpha\beta=\alpha\beta_1+\cdots+\alpha\beta_n\) setzen kann, wo \(\beta_1,\ldots \beta_n\) unabhängige Strahlen aus \(\mathrm B\) sind. Dagegen muß wenigstens für \emph{einen} Oberflächenstrahl \(\beta\) von \(\mathrm B\) \(\alpha\beta=0\) werden. Bezeichnet nämlich \(\gamma\xi=0\) die Gleichung einer durch \(\alpha\) gehenden Stützebene von \(\mathrm A_0\), und ist \(\gamma\) so gewählt, daß die Strahlen aus \(\mathrm A_0\) auf der \(-\gamma\)-Seite der Ebene liegen, so gilt \(\gamma\alpha=0\), und es ist, wenn \(\xi\) die Strahlen aus \(\mathrm A_0\) durchläuft, stets \(\gamma\xi\leq0\), was besagt, daß \(\gamma\) dem Strahlsystem \(\mathrm B\) angehört. Wir können also \(\gamma=\beta\) setzen und erhalten dann \(\alpha\beta=0\). Dies zeigt, daß in \(\mathfrak P\) die Polarebene eines Oberflächenpunktes von \(\mathrm A\) Stützebene von \(\mathrm B\) ist. Bezeichnet endlich \(\alpha\) in \(\mathfrak P\) einen Punkt außerhalb des Körpers \(\mathrm A\), so gehört in \(\mathfrak E\) keiner der Strahlen \(\alpha,-\alpha\) zu \(\mathrm A_0\), und es wird daher, wenn \(\xi\) \(\mathrm B_0\) durchläuft, sowohl \(\alpha\xi\) wie \(-\alpha\xi\) positive Werte annehmen können. Es liegen daher zu beiden Seiten der durch \(\alpha\xi=0\) definierten Ebene Strahlen von \(\mathrm B_0\), die Ebene ist eine schneidende, und da den in ihr gelegenen Innenstrahlen von \(\mathrm B_0\) in \(\mathfrak P\) innere Punkte von \(\mathrm B\) entsprechen, so folgt: Die Polarebene eines außerhalb des Körpers \(\mathrm A\) gelegenen Punktes schneidet den Körper \(\mathrm B\).

Da sich jede Korrelation, die den ganzen projektiven Raum \(\mathfrak P\), also das System \(\{0,\mathrm P\}\) betrifft, aus einer Kollineation und derjenigen Korrelation zusammensetzen läßt, welche die polaren Elemente vertauscht, so ergibt sich, \emph{daß durch eine beliebige Korrelation die Systeme der inneren, äußeren und Oberflächenpunkte eines konvexen \((n-1)\)-dimensionalen Körpers \(\mathrm A\) in die Systeme der äußeren, schneidenden und stützenden Ebenen eines ebensolchen Körpers \(\mathrm B\) übergeführt werden. Zugleich gehen die äußeren, schneidenden und stützenden Ebenen von \(\mathrm A\) in die inneren, äußeren und Oberflächenpunkte desselben Körpers \(\mathrm B\) über.} Denn eine Stützebene von \(\mathrm A\) muß, da sie keinen innern, aber wenigstens einen Oberflächenpunkt von \(\mathrm A\) enthält, in einen solchen Punkt übergehen, der in keiner äußeren, aber wenigstens in einer stützenden Ebene von \(\mathrm B\) liegt, d. h. in einen Oberflächenpunkt von \(\mathrm B\). --- Nach unserer oben gegebenen Definition konvexer Teilsysteme in einem beliebigen linearen projektiven System ist \emph{ein konvexes \((n-1)\)-dimensionales System im projektiven Ebenenraum \(\{0,\mathrm P\}_2\)}, wie jetzt ersichtlich, \emph{nichts anderes als das System der (stützenden und äußeren) Schranken eines konvexen\NFolio{15}{41} \((n-1)\)-dimensionalen Körpers.} Ebenso ergibt sich als konvexes \(r\)-dimensionales Teilsystem in einem linearen System \(\{0,\mathrm B\}_2\) das System derjenigen \(\{0,\mathrm B\}_2\) angehörigen Elemente, welche Schranken eines in \(\{0,\mathrm B\}_1\) enthaltenen konvexen \(r\)-dimensionalen Körpers sind. Was endlich die allgemeineren Systeme \(\{\mathrm A,\Gamma\}\) betrifft, so ergibt sich aus der Möglichkeit, sie auf Systeme \(\{0,\mathrm B\}\) perspektiv zu beziehen, und aus dem Umstande, daß dabei konvexen und abgeschlossenen Systemen ebensolche Systeme entsprechen, die folgende allgemeine Konstruktion konvexer abgeschlossener Teilsysteme von \(\{\mathrm A,\Gamma\}_1\) und \(\{\mathrm A,\Gamma\}_2\): Man nehme ein zu \(\{\mathrm A,\Gamma\}\) perspektives System \(\{0,\mathrm B\}\) und in \(\{0,\mathrm B\}_1\) einen konvexen Körper an und verbinde die Punkte dieses Körpers, sowie diejenigen Elemente aus \(\{0,\mathrm B\}_2\), welche Stützen des Körpers sind, mit \(\mathrm A\).

Sind \(\alpha_1,\ldots \alpha_n\) linear unabhängige Zahlen, so gilt dasselbe für die durch die Gleichungen
\[ \alpha_i\beta_k=0\ \text{für }i\ne k,\qquad \alpha_i\beta_i=-1 \qquad(i,k=1,\ldots n) \]
definierten Zahlen \(\beta_1,\ldots \beta_n\). Wird \(\mathrm A_0=T(\alpha_1,\ldots \alpha_n)\), \(\mathrm B_0=T(\beta_1,\ldots \beta_n)\) gesetzt, so ist für jedes Zahlenpaar \(\alpha,\beta\) aus \(\mathrm A_0\) und \(\mathrm B_0\) \(\alpha\beta\leq0\). Ist ferner \(\gamma\) eine solche Zahl, daß \(\gamma\xi\), wenn \(\xi\) das System \(\mathrm B_0\) durchläuft, stets \(\leq0\) wird, so ergibt sich, wenn
\[ \gamma=c_1\alpha_1+\cdots+c_n\alpha_n \]
gesetzt wird,
\[ c_i=-(c_1\alpha_1+\cdots+c_n\alpha_n)\beta_i=-\gamma\beta_i\geq0. \]
Daraus folgt, daß \(\gamma\) zu \(\mathrm A_0\) gehört. \(\mathrm A_0,\mathrm B_0\) stellen daher in \(\mathfrak E\) komplementäre Strahlsysteme, in \(\mathfrak P\) konjugierte Simplexe dar. Der zu einem \((n-1)\)-dimensionalen Simplex konjugierte Körper ist also wieder ein solches Simplex. Hieraus ergibt sich weiter, daß ein Simplex innerhalb \(\{0,\mathrm P\}_2\) aus allen Ebenen besteht, die mit einem Punktsimplex keinen inneren Punkt gemein haben.

Sind in \(\mathfrak E\) \(\mathrm A\) und \(\mathrm B\) zwei abgeschlossene Punktmengen ohne gemeinsame Punkte, und ist wenigstens die eine, \(\mathrm A\), absolut beschränkt, so bleibt der Abstand zweier Punkte \(\xi,\eta\), welche diese Mengen durchlaufen, oberhalb einer festen positiven Zahl. Denn zunächst hat jeder Punkt \(\xi\) der Menge \(\mathrm A\) von \(\mathrm B\) einen kleinsten positiven Abstand \(f(\xi)\); \(f(\xi)\) aber ist eine stetige Funktion, die innerhalb der abgeschlossenen und absolut beschränkten Punktmenge \(\mathrm A\) ein Minimum erreicht, welches demnach auch positiv ist. \NFolio{15}{42}In der projektiven Geometrie, wo die metrischen Begriffe fehlen, kann als Äquivalent für den angeführten Satz der folgende gelten:

\emph{Sind im projektiven Raum \(\mathrm A\) und \(\mathrm B\) zwei abgeschlossene Punktmengen ohne gemeinsame Punkte, so kann man eine \emph{endliche} Anzahl \((n-1)\)-dimensionaler Simplexe \(\Sigma_1,\Sigma_2,\ldots \mathrm T_1,\mathrm T_2,\ldots\) so bestimmen, daß}
\Li{1)}{\emph{jeder Punkt aus \(\mathrm A\) wenigstens in einem Simplex \(\Sigma\), jeder aus \(\mathrm B\) wenigstens in einem Simplex \(\mathrm T\) enthalten ist, und}}
\Li{2)}{\emph{kein Simplex \(\Sigma\) mit einem Simplex \(\mathrm T\) einen Punkt gemein hat.}}

Wir bemerken noch folgendes: Das in der zweiten Forderung ausgesprochene Verbot gemeinsamer Punkte bezieht sich natürlich auch auf die Oberflächenpunkte der Simplexe. Was die erste Forderung betrifft, so ist es gleichgiltig, ob man verlangt, daß jeder Punkt aus \(\mathrm A\) bzw. \(\mathrm B\) \emph{innerer} Punkt eines Simplexes \(\Sigma\) bzw. \(\mathrm T\) sein soll, oder ob man auch die Lage auf der Oberfläche gelten läßt. Entscheidet man sich für das zweite, so darf man dafür die weitere Forderung stellen, daß auch die Simplexe desselben Systems \(\Sigma\) oder \(\mathrm T\) nicht übereinander greifen, d. h. höchstens Oberflächenpunkte gemein haben sollen. --- Beim Beweise bedienen wir uns der Abbildung des Punktraumes \(\mathfrak P\) auf die Oberfläche \(\xi^2=1\) der Einheitskugel in \(\mathfrak E\), bei welcher jedem Punkt \(\alpha\) von \(\mathfrak P\) in \(\mathfrak E\) das Punktepaar \(\pm\frac{\alpha}{|\alpha|}\) zugeordnet ist. Den Punktmengen \(\mathrm A,\mathrm B\) aus \(\mathfrak P\) entsprechen auf der Kugelfläche zwei abgeschlossene Punktmengen \(\mathrm A_1,\mathrm B_1\) ohne gemeinsame Punkte. Da \(\mathrm A_1,\mathrm B_1\) auch absolut beschränkt sind, so kann man \(p>0\) so wählen, daß jeder Punkt aus \(\mathrm A_1\) von jedem Punkte aus \(\mathrm B_1\) einen Abstand \(\geq p\) hat. Wir wählen nun ein System \(\Gamma\) von \emph{endlichvielen} Punkten auf der Kugelfläche \(\xi^2=1\) so aus, das\Sic{15-5} jeder Punkt dieser Fläche vom nächsten Punkt aus \(\Gamma\) einen Abstand \(\leq\frac p8\) hat. Dies können wir zum Beispiel dadurch erreichen, daß wir, wie in § 24, einen der Kugel umbeschriebenen Würfel durch \(n\) Systeme von Parallelebenen in \((2m)^n\) kongruente Teilwürfel zerlegen und aus jedem Teilwürfel, der im Innern oder auf der Begrenzung Punkte der Kugelfläche enthält, einen solchen für das System \(\Gamma\) auswählen. Wird \(m>\frac{8\sqrt n}{p}\) angenommen, so ist der Abstand zweier Punkte desselben Teilwürfels stets \(<\frac p8\), und das System \(\Gamma\) hat die verlangten \NFolio{15}{43}Eigenschaften. Da diese nicht verloren gehen, wenn wir noch endlichviele Punkte der Fläche \(\xi^2=1\) hinzunehmen, so dürfen wir voraussetzen, daß der Gegenpunkt \(-\gamma\) eines jeden Punktes \(\gamma\) aus \(\Gamma\) wieder zu \(\Gamma\) gehört (also \(\Gamma=-\Gamma\) ist) und daß \(\mathit{Md.}\Gamma=\mathrm P\) ist. Wir bezeichnen jetzt die Punkte aus \(\Gamma\) mit \(\pm\gamma_1,\pm\gamma_2,\ldots\), wobei \(\gamma_1,\ldots \gamma_n\) linear unabhängig sein sollen. Wenn man mit den Punktepaaren \(\pm\gamma_i\) auf der Kugelfläche Verrückungen vornimmt, durch welche die Paare in neue \(\pm\delta_i\) übergehen, doch so, daß die Verrückungen \(|\delta_i-\gamma_i|\) sämtlich \(<\frac p8\) sind, so erhält man ein neues System \(\Delta\), und es wird jetzt der Abstand eines beliebigen Punktes der Fläche vom nächsten Punkt aus \(\Delta\) kleiner als \(\frac p4\) sein. Wir wollen nun das neue System so bestimmen, daß je \(n+1\) seiner Punkte keiner Ebene zugleich angehören, sofern sich nicht ein Gegenpunktepaar unter ihnen findet. Dies ist leicht zu erreichen. Wir setzen zunächst \(\delta_1=\gamma_1,\ldots \delta_n=\gamma_n\). Nehmen wir weiter an, es wären \(\delta_1,\ldots \delta_k\) \((k\geq n)\) bereits so bestimmt, daß das System der \(2k\) Punkte \(\pm\delta_1,\ldots \pm\delta_k\) den angegebenen Bedingungen genügt, und daß es sich jetzt um die Bestimmung von \(\delta_{k+1}\) handelt. Greifen wir aus den Punkten \(\pm\delta_1,\ldots \pm\delta_k\) \(n\) solche heraus, unter denen sich kein Gegenpunktepaar befindet, so bestimmen diese eine Ebene \(\Lambda\). Wir erhalten eine endliche Anzahl (nämlich \(m=2^n\binom{k}{n}\)) solche Ebenen \(\Lambda\), die paarweise in gleichem Abstand vom Nullpunkt und zueinander parallel gelegen sind. Ist \(\gamma_{k+1}\) in keiner dieser Ebenen gelegen, so dürfen wir \(\delta_{k+1}=\gamma_{k+1}\) wählen. Ist andernfalls \(q\) die Anzahl der Ebenen \(\Lambda\), die \(\gamma_{k+1}\) enthalten, \(d\) der kleinste Abstand des Punktes \(\gamma_{k+1}\) von den übrigen Ebenen \(\Lambda\), \(x\) eine positive Zahl, die beliebig klein, jedenfalls aber \(<\frac d2\) ist, \(\alpha(\xi-\gamma_{k+1})=0\) die Gleichung einer den Punkt \(\gamma_{k+1}\) enthaltenden Ebene \(\Lambda\), wobei \(\alpha^2=1\), \(\alpha\gamma_{k+1}\leq0\) angenommen werden darf, \(\eta\) eine Zahl, die den Gleichungen \(\eta^2=1\), \(\gamma_{k+1}\eta=0\) und, falls \(\alpha\ne-\gamma_{k+1}\) und mithin von \(\gamma_{k+1}\) linear unabhängig ist, der Ungleichung \(\alpha\eta>0\) genügt, und wird \(\xi=\gamma_{k+1}\cos x+\eta\sin x\) gesetzt, so folgt
\[ \xi^2=\cos^2x+\sin^2x=1, \]
\[ |\xi-\gamma_{k+1}|=|\gamma_{k+1}(\cos x-1)+\eta\sin x|\leq1-\cos x+\sin x<2x<d, \]
\[ \alpha(\xi-\gamma_{k+1})=\alpha\gamma_{k+1}(\cos x-1)+\alpha\eta\sin x>0. \]
\(\xi\) ist also ein Punkt der Kugelfläche, der (weil \(x\) beliebig klein ist) einer \NFolio{15}{44}beliebig kleinen Umgebung von \(\gamma_{k+1}\) angehört und höchstens auf \(q-1\) Ebenen \(\Lambda\) liegt. Daher kann man auf der Kugelfläche den Punkt \(\delta_{k+1}\) auch so bestimmen, daß \(|\delta_{k+1}-\gamma_{k+1}|<\frac{p}{8}\) wird und \(\delta_{k+1}\) auf \emph{keiner} Ebene \(\Lambda\) liegt. Das System \(\Delta\) kann also den angegebenen Bedingungen gemäß gewählt werden und soll nun so angenommen werden. --- Aus \(\Delta=-\Delta\) folgt \(\overline{\Delta}=-\overline{\Delta}\). \(\overline{\Delta}\) ist ein konvexes, \(n\)-dimensionales, ganz in der Einheitskugel \(\xi^2\leq1\) enthaltenes Polyeder, das den Nullpunkt im Innern enthält, da die \(2n\) Strahlen \(\pm\delta_1,\ldots \pm\delta_n\) ein allseitiges System bilden. Ist \(\delta\) ein Punkt aus \(\Delta\), so stellt die Gleichung \(\delta\xi=1\) die durch \(\delta\) gehende Tangentialebene der Kugel dar, da für die Punkte \(\xi\) der Kugel \(\delta\xi=|\xi|\cos(\delta,\xi)\leq1\) ist und nur für \(\xi=\delta\) der Wert 1 erreicht wird. \(\delta\) ist also wesentlicher Punkt (§ 28), mithin Ecke des Polyeders, und \(\Delta\) das System der sämtlichen Ecken. Eine Polyederebene kann, da der Nullpunkt innerer Punkt ist, kein Punktpaar \(\pm\delta_i\) und daher, zufolge der Bedingung, die bei der Wahl der Punkte \(\delta_i\) zu beachten war, nicht mehr als \(n\) Ecken \(\delta_i\) enthalten. Da sie aber durch die in ihr gelegenen Ecken eindeutig bestimmt ist, so enthält sie genau \(n\) Ecken. Die diese Ecken bezeichnenden Zahlen sind linear unabhängig. Wir betrachten eine beliebige Polyederebene; die in ihr gelegenen Ecken sollen wieder \(\delta_1,\ldots \delta_n\) heißen. Die in der Ebene gelegene Polyederfläche besteht aus den Punkten
\[ c_1\delta_1+\cdots+c_n\delta_n \qquad (c_1\geq0,\ldots c_n\geq0;\ c_1+\cdots+c_n=1), \]
stellt also ein \((n-1)\)-dimensionales Simplex dar. Die nach den Punkten der Fläche gehenden Strahlen des Ursprungs 0 bilden ein Strahlsystem, das durch die Zahlenmenge \(\Delta_0=T(\delta_1,\ldots \delta_n)\) bezeichnet wird, die andererseits in \(\mathfrak P\) ein \((n-1)\)-dimensionales Simplex darstellt. Dabei entspricht jedem inneren Punkt der Fläche ein innerer Strahl des Strahlsystems und diesem in \(\mathfrak P\) ein innerer Punkt des Simplexes und umgekehrt. Der Gegenfläche mit den Ecken \(-\delta_1,\ldots -\delta_n\) entspricht das Strahlsystem \(-\Delta_0\), welches in \(\mathfrak P\) dasselbe Simplex bezeichnet. Jedem nicht zu \(\Delta_0\) oder \(-\Delta_0\) gehörigen Punkt in \(\mathfrak E\) entspricht in \(\mathfrak P\) ein Punkt außerhalb des Simplexes. Da jeder Strahl in \(\mathfrak E\) die Oberfäche\Sic{15-6} des Polyeders in einem Punkte schneidet, und dieser wenigstens \emph{einer} Polyederfläche angehört, da ferner jeder Punkt im Innern einer Polyederfläche auf keiner andern liegt, so erfüllen die den Flächenpaaren des Polyeders in \(\mathfrak P\) entsprechenden Simplexe den ganzen \NFolio{15}{45}projektiven Raum und haben keine inneren Punkte gemein. --- Es sei \(\alpha\) die Richtung, \(c\) die Länge des Lotes vom Nullpunkt auf die Polyederebene \(\Lambda\), welche die Ecken \(\delta_1,\ldots \delta_n\) enthält. Dann ist \(0<c<1\), \(c\alpha\) der Fußpunkt des Lotes, \(\alpha\xi=c\) die Gleichung der Ebene \(\Lambda\), und die Ungleichung \(\alpha\xi\leq c\) stellt den Halbraum dar, welcher das Polyeder enthält. Für eine Polyederecke \(\delta\) erhält man
\[\alpha\delta\leq c,\qquad (\delta-\alpha)^2\geq2(1-c), \tag{8.}\]
wobei die Gleichheitszeichen für die in \(\Lambda\) liegenden Ecken gelten. Für die Punkte \(\xi\), in denen das Strahlsystem \(\Delta_0\) die Kugelfläche schneidet, erhält man dagegen
\[\alpha\xi\geq c,\qquad (\xi-\alpha)^2\leq2(1-c), \tag{9.}\]
wobei die Gleichheitszeichen wieder nur für die in \(\Lambda\) gelegenen Ecken gelten. Denn die Strahlen nach den Punkten \(\xi\) schneiden die Ebene \(\Lambda\) zwischen 0 und \(\xi\). Da der Abstand des Punktes \(\alpha\) vom nächsten Punkt aus \(\Delta\) kleiner als \(\frac{p}{4}\) ist, so folgt aus (8.) \(\sqrt{2-2c}<\frac{p}{4}\), aus (9.) \(|\xi-\alpha|<\frac{p}{4}\), und hieraus für zwei Punkte \(\xi_1,\xi_2\) des Durchschnitts von \(\Delta_0\) mit der Kugelfläche
\[ |\xi_2-\xi_1|<\frac{p}{2}. \]
Betrachten wir jetzt in \(\mathfrak P\) noch ein zweites von den Simplexen, in welche \(\mathfrak P\) eingeteilt wurde. Wenn dieses mit dem durch \(\Delta_0\) bezeichneten einen Punkt gemein hat, so entsprechen ihm in \(\mathfrak E\) zwei konvexe Strahlsysteme \(\pm\Delta_1\), von denen das eine, etwa \(\Delta_1\), mit \(\Delta_0\) einen Strahl gemein hat. Ist dann \(\xi'\) der Schnittpunkt dieses Strahles mit der Kugelfläche, so folgt für zwei Punkte \(\xi_0\) und \(\xi_1\), in denen die Fläche von einem Strahl aus \(\Delta_0\) bzw. \(\Delta_1\) geschnitten wird,
\[ |\xi_0-\xi'|<\frac{p}{2},\qquad |\xi_1-\xi'|<\frac{p}{2},\qquad |\xi_1-\xi_0|<p. \]
Durch die letzte Ungleichung wird der Fall ausgeschlossen, daß einer der Punkte \(\xi_0,\xi_1\) zu \(\mathrm A_1\), der andere zu \(\mathrm B_1\) gehört, und damit die Möglichkeit, daß von den beiden Simplexen in \(\mathfrak P\) das eine einen Punkt aus \(\mathrm A\), das andere einen Punkt aus \(\mathrm B\) enthält. \emph{Wir haben also eine Einteilung des Raumes \(\mathfrak P\) in endlichviele Simplexe, bei denen zwei Simplexe, von denen das eine Punkte aus \(\mathrm A\), das andere Punkte aus \(\mathrm B\) enthält, keinen gemeinsamen Punkt haben.} Damit ist unser Satz bewiesen. --- Hat man in \(\mathfrak P\) ein System von endlichvielen Simplexen ohne gemeinsame Punkte, so werden \NFolio{15}{46}in \(\mathfrak E\) die entsprechenden Stücke der Kugelfläche einen positiven Minimalabstand haben. Hieraus ergibt sich leicht die Möglichkeit, die Simplexe zu solchen zu vergrößern, die die ursprünglichen ganz im Innern enthalten und auch keine gemeinsamen Punkte haben. Daher wird es auch möglich, die in unserem Satze mit \(\Sigma,\mathrm T\) bezeichneten Simplexe so zu wählen, daß jeder Punkt aus \(\mathrm A\) bzw. \(\mathrm B\) im \emph{Innern} wenigstens eines der Simplexe \(\Sigma\) bzw. \(\mathrm T\) liegt, wobei aber natürlich ein Übereinandergreifen der Simplexe desselben Systems im allgemeinen unvermeidlich ist.

§ 32. \emph{Der projektive Raum als Erweiterung des Euclidischen.}

Die Erweiterung des Euclidischen \(n\)-dimensionalen Raumes \(\mathfrak E_n\) zum projektiven \(n\)-dimensionalen Raum \(\mathfrak P_n\), durch Einführung \emph{uneigentlicher Elemente}, läßt sich rechnerisch so darstellen. Man erweitert das komplexe System \(\mathrm P=\mathrm P_n\) von \(n\) Einheiten, dessen Zahlen die Punkte von \(\mathfrak E_n\) bezeichneten, durch Hinzunahme einer neuen unabhängigen Einheit \(\varepsilon_0\) zu einem System \(\mathrm P_{n+1}\). Ein Punkt aus \(\mathfrak E_n\), der bisher durch die Zahl \(\xi\) bezeichnet wurde, wird jetzt durch den Modul mit der Basis \(\varepsilon_0+\xi\) dargestellt. Man erhält so gerade alle die Moduln vom Range 1, die nicht in dem Modul \(\mathrm P_n\) enthalten sind. Die in \(\mathrm P_n\) enthaltenen Moduln vom Range 1 repräsentieren die „uneigentlichen“ Punkte. Sie stellen insgesamt einen projektiven Punktraum \(\mathfrak P_{n-1}\) von \(n-1\) Dimensionen dar, der \(\mathfrak E_n\) hinzugefügt den Raum \(\mathfrak P_n\) ergibt und in diesem die Rolle einer Ebene (der uneigentlichen Ebene) spielt. --- Eine lineare \(r\)-dimensionale Mannigfaltigkeit \(\Lambda\) aus \(\mathfrak E_n\) wird durch \(r+1\) Punkte bestimmt. Die ihnen früher beigeordneten Zahlen \(\alpha_0,\alpha_1,\ldots \alpha_r\) waren der Einschränkung unterworfen, durch keine lineare Relation \(a_0\alpha_0+\cdots+a_r\alpha_r=0\) mit verschwindender Koeffizientensumme verbunden zu sein, und die Zahlen
\[ c_0\alpha_0+\cdots+c_r\alpha_r \qquad (c_0+\cdots+c_r=1) \]
gaben die Punkte von \(\Lambda\). Die einschränkende Bedingung für die Zahlen \(\alpha_0,\ldots \alpha_r\) läßt sich jetzt so ausdrücken: es müssen die Zahlen \(\varepsilon_0+\alpha_0,\ldots \varepsilon_0+\alpha_r\) linear unabhängig sein. Der Modul \(\mathrm M\), welchen diese Zahlen alsdann bestimmen, bezeichnet in \(\mathfrak P_n\) ein Element vom Index \(r+1\), und die in diesem gelegene Punktmenge ist, soweit sie \(\mathfrak E_n\) angehört, mit \(\Lambda\) identisch. Die übrigen, in \(\mathfrak P_{n-1}\) gelegenen Punkte konstituieren eine lineare projektive \NFolio{15}{47}Mannigfaltigkeit von \(r-1\) Dimensionen. Den linearen Mannigfaltigkeiten \(\Lambda\) von \(\mathfrak E_n\) entsprechen alle Elemente \(\mathrm M\) von \(\mathfrak P_n\) mit Ausnahme der in \(\mathfrak P_{n-1}\) gelegenen, welche uneigentliche heißen. Die zwei parallelen Mannigfaltigkeiten entsprechenden Elemente von \(\mathfrak P_n\) sind, wie leicht zu sehen, solche, welche dieselben uneigentlichen Punkte enthalten.

Ein Vergleich der für die Begriffe der Euclidischen und projektiven Geometrie gegebenen Definitionen läßt folgendes erkennen. Eine ganz in \(\mathfrak E_n\) enthaltene Punktmenge \(\mathrm A\), die, als Punktmenge von \(\mathfrak E_n\) betrachtet, ein Simplex bzw. eine konvexe Menge ist, ist auch, in \(\mathfrak P_n\) betrachtet, Simplex bzw. konvex, und umgekehrt. Ebenso wird ein in \(\mathfrak E_n\) gelegener Punkt, der in \(\mathfrak E_n\) als Häufungsstelle von \(\mathrm A\) gilt, auch in \(\mathfrak P_n\) als solche gelten und umgekehrt. Daraus folgt weiter, daß eine ganz in \(\mathfrak E_n\) gelegene Punktmenge, die als Punktmenge in \(\mathfrak P_n\) abgeschlossen ist, auch in \(\mathfrak E_n\) als abgeschlossen gilt. Umgekehrt ist aber, wenn \(\mathrm A\) in \(\mathfrak E_n\) als abgeschlossen vorausgesetzt wird, damit nur ausgedrückt, daß nicht zu \(\mathrm A\) gehörige Häufungspunkte in \(\mathfrak E_n\) nicht existieren. Damit \(\mathrm A\) auch in \(\mathfrak P_n\) als abgeschlossen gelte, ist noch erforderlich, daß \(\mathrm A\) auch außerhalb \(\mathfrak E_n\), d. h. in \(\mathfrak P_{n-1}\) keinen Häufungspunkt hat. Es ergibt sich leicht: \emph{Eine ganz in \(\mathfrak E_n\) gelegene, daselbst abgeschlossene Punktmenge \(\mathrm A\) ist dann und nur dann auch in \(\mathfrak P_n\) abgeschlossen, wenn sie absolut beschränkt ist.} Denn wenn \(\mathrm A\) in \(\mathfrak P_n\) abgeschlossen ist, so kann man, da auch die Menge aller Punkte in \(\mathfrak P_{n-1}\) abgeschlossen ist und der Voraussetzung nach mit \(\mathrm A\) keinen Punkt gemein hat, \(\mathrm A\) in eine endliche Anzahl von Simplexen einschließen, die keinen Punkt von \(\mathfrak P_{n-1}\) enthalten (§ 31), also ganz in \(\mathfrak E_n\) liegen. Da die Anzahl der Ecken dieser Simplexe endlich ist, so läßt sich um den Nullpunkt eine Kugel beschreiben, welche die Ecken der Simplexe, diese selbst und somit \(\mathrm A\) einschließt. \(\mathrm A\) ist also absolut beschränkt. Setzt man umgekehrt \(\mathrm A\) als absolut beschränkt voraus, so kann man \(\mathrm A\) in ein ganz in \(\mathfrak E_n\) gelegenes Simplex \(\Sigma\) einschließen. Da dieses auch in \(\mathfrak P_n\) Simplex und mithin abgeschlossen ist und keinen Punkt mit \(\mathfrak P_{n-1}\) gemein hat, so kann ein Punkt von \(\mathfrak P_{n-1}\) nicht Häufungspunkt von \(\Sigma\) und a fortiori nicht Häufungspunkt von \(\mathrm A\) sein. \(\mathrm A\) ist also auch, in \(\mathfrak P_n\) betrachtet, abgeschlossen. --- Damit ist auch gezeigt, daß eine ganz in \(\mathfrak E_n\) gelegene Punktmenge, die in einem der Räume \(\mathfrak E_n,\mathfrak P_n\) einen konvexen Körper darstellt, auch im andern ein solcher ist.

\NFolio{15}{48}Um die Ausdrucksweise zu erleichtern, werden wir im folgenden in der Bezeichnung keinen Unterschied machen zwischen einer linearen Mannigfaltigkeit \(\Lambda\) aus \(\mathfrak E_n\) und dem projektiven Raumelement, welches die Punkte aus \(\Lambda\) und keine anderen Punkte aus \(\mathfrak E_n\) enthält. --- Wir betrachten in \(\mathfrak E_n\) ein konvexes, abgeschlossenes Strahlsystem \(\Sigma_1\) von der Dimension \(n\) und der Stufe \(s\leq n-2\). Es sei \(\mathrm A\) der totale Ursprung von \(\Sigma_1\), \(\Sigma\) das System derjenigen Elemente aus \(\{\mathrm A,\mathfrak P_n\}_1\), in denen die \((s+1)\)-dimensionalen Halbmannigfaltigkeiten liegen, aus denen sich das Strahlsystem \(\Sigma_1\) zusammensetzt, \(\mathrm T\) das System der Stützebenen von \(\Sigma_1\). Ist \(\Lambda\) eine äußere Stützebene von \(\Sigma_1\), d. h. eine solche, die mit \(\Sigma_1\) nur den Ursprung \(\mathrm A\) gemein hat (§ 19), \(\mathrm B_1\) eine \((n-1-s)\)-dimensionale lineare in \(\Lambda\) gelegene Mannigfaltigkeit, die mit \(\mathrm A\) einen und nur einen eigentlichen Punkt gemein hat, \(\mathrm B\) eine zu \(\mathrm B_1\) parallele Mannigfaltigkeit, die in demselben von \(\Lambda\) begrenzten Halbraum liegt wie das Strahlsystem \(\Sigma_1\), so ist \([\mathrm A,\mathrm B_1]=\Lambda\), \([\mathrm A,\mathrm B]=\mathfrak P_n\), \((\mathrm A,\mathrm B)=0\), und es besteht zwischen \(\{\mathrm A,\mathfrak P_n\}\) und \(\{0,\mathrm B\}\) eine perspektive Beziehung. Jedes Element aus \(\{\mathrm A,\mathfrak P_n\}_1\) schneidet \(\mathrm B\) in einem Punkte, und insbesondere schneidet jedes zu \(\Sigma\) gehörige Element \(\mathrm B\) in einem zu \(\Sigma_1\) gehörigen Punkte, der ein eigentlicher ist, weil die Verbindung von \(\mathrm A\) mit einem uneigentlichen Punkte von \(\mathrm B\) (oder \(\mathrm B_1\)) ganz in \(\Lambda\) liegt, also außerhalb \(\mathrm A\) keinen Punkt von \(\Sigma_1\) enthält. Diese eigentlichen Punkte bilden einen konvexen Körper \(\Sigma_0\) von \(n-1-s\) Dimensionen. Ebenso gehört jedes Element aus \(\mathrm T\) (jede Stützebene von \(\Sigma_1\)) zu \(\{\mathrm A,\mathfrak P_n\}_2\) und schneidet \(\mathrm B\)\Sic{15-7} einer \((n-2-s)\)-dimensionalen Schranke von \(\Sigma_0\), wobei die äußeren Stützebenen von \(\Sigma_1\) den äußeren Schranken von \(\Sigma_0\) entsprechen. Nachdem in § 30 die Begriffe konvex und abgeschlossen für beliebige lineare Systeme eingeführt worden sind, können wir sagen, daß \(\Sigma\) und \(\mathrm T\) konvexe abgeschlossene \((n-1-s)\)-dimensionale Teilsysteme der (\((n-1-s)\)-dimensionalen) Systeme \(\{\mathrm A,\mathfrak P_n\}_1\) und \(\{\mathrm A,\mathfrak P_n\}_2\) sind. Ein Element \(\mathrm M\) aus \(\{\mathrm A,\mathfrak P_n\}\), das mit \(\Sigma_1\) nur die Punkte des totalen Ursprungs \(\mathrm A\) gemein hat, also kein Element aus \(\Sigma\) enthält, schneidet \(\mathrm B\) in einem Element, das mit dem konvexen Körper \(\Sigma_0\) keinen Punkt gemein hat, durch welches sich also eine äußere Schranke von \(\Sigma_0\) legen läßt (§ 27, 2). Die dieser äußeren Schranke entsprechende äußere Stützebene von \(\Sigma_1\) geht durch \(\mathrm M\). Wir können dieses Resultat so formulieren: \emph{Durch eine durch den totalen Ursprung von \(\Sigma_1\) gehende lineare Mannigfaltigkeit, die mit \(\Sigma_1\) nur die Ursprungspunkte\NFolio{15}{49} gemein hat, läßt sich stets eine äußere Stützebene von \(\Sigma_1\) legen.} Durch eine Korrelation des ganzen projektiven Raumes wird \(\mathrm T\) in einen konvexen Körper, \(\Sigma\) in das System der (\((n-2-s)\)-dimensionalen) Schranken dieses Körpers verwandelt. Die innern Punkte des Körpers entsprechen dabei denjenigen Ebenen von \(\mathrm T\), welche in bezug auf \(\Sigma_1\) äußere Schranken hießen, in bezug auf \(\mathrm T\) selbst aber als \emph{innere} Elemente zu bezeichnen sind. --- Man sieht leicht, daß man jedes konvexe abgeschlossene Teilsystem \(\Sigma\) bzw. \(\mathrm T\) eines Systems \(\{\mathrm A,\mathfrak P_n\}_1\) oder \(\{\mathrm A,\mathfrak P_n\}_2\), worin \(\mathrm A\) ein eigentliches Element bedeutet (zweimal) erhalten kann, indem man in der hier beschriebenen Weise von einem \(n\)-dimensionalen konvexen und abgeschlossenen Strahlsystem \(\Sigma_1\) ausgeht. Man erhält \(\Sigma_1\), wenn man von der Menge aller in den Elementen von \(\Sigma\) enthaltenen Punkte die uneigentlichen fort läßt und ebenso diejenigen, welche auf der einen Seite einer inneren Ebene aus \(\mathrm T\) liegen, oder, noch einfacher, als Durchschnitt aller Halbräume, die von den Ebenen aus \(\mathrm T\) begrenzt werden und einen auf keiner dieser Ebenen gelegenen Punkt gemein haben. --- In genau derselben Beziehung stehen die \(r\)-dimensionalen konvexen abgeschlossenen Strahlsysteme zu den konvexen abgeschlossenen Teilen der Systeme von der Form \(\{\mathrm A,\Gamma\}_1\), \(\{\mathrm A,\Gamma\}_2\), in denen \(\Gamma\) ein Element vom Index \(r+1\) bezeichnet.

Nun läßt sich auch leicht für die Dualität verschiedener, bei der Behandlung konvexer Körper auftretender Begriffe der Nachweis vollständig führen. Durch eine Korrelation in \(\mathfrak P_n\) wird, wie oben gezeigt wurde, einem \(n\)-dimensionalen Körper \(\mathrm A\) ein zweiter \(\mathrm B\) in der Weise zugeordnet, daß die inneren, äußeren und Oberflächenpunkte des einen, den äußeren, schneidenden und stützenden Ebenen des andern wechselweise entsprechen. Hieraus und aus den Sätzen § 27, 1. und 2. folgt sofort, daß allgemein jedem Stützelement von \(\mathrm A\) ein Stützelement von \(\mathrm B\) entspricht, während jedem bezüglich \(\mathrm A\) äußeren Element ein \(\mathrm B\) schneidendes, jedem \(\mathrm A\) schneidenden Element ein bezüglich \(\mathrm B\) äußeres zugeordnet ist. --- Es sei \(\Lambda\) ein Element, das \(\mathrm A\) nicht schneidet. Dann gehen durch \(\Lambda\) Schranken (Schranke = stützende oder äußere Ebene) von \(\mathrm A\). Das von ihnen konstituierte System \(\mathrm T\) ist abgeschlossen und konvex; denn es wird durch die Korrelation in die Punktmenge übergeführt, welche das \(\Lambda\) entsprechende Element \(\Lambda_1\) mit \(\mathrm B\) gemein hat; und diese ist abgeschlossen und konvex. Nehmen wir an, daß \(\mathrm A\) ganz in \(\mathfrak E_n\) liegt und \(\Lambda\) eigentliches Element ist, und bezeichnen \NFolio{15}{50}wir mit \(\Sigma_1\) das kleinste abgeschlossene \(\mathrm A\) enthaltende Strahlsystem vom Ursprung \(\Lambda\). Jede Stützebene von \(\Sigma_1\) ist Schranke von \(\mathrm A\). Es ist aber auch jede durch \(\Lambda\) gehende Schranke von \(\mathrm A\) eine Stützebene von \(\Sigma_1\); denn der von der Schranke begrenzte Halbraum, in welchem \(\mathrm A\) liegt, stellt selbst ein (konvexes) abgeschlossenes Strahlsystem vom Ursprung \(\Lambda\) dar, muß also \(\Sigma_1\) enthalten. \(\mathrm T\) ist also das System der Stützebenen von \(\Sigma_1\). Die Dimension \(k\) von \(\mathrm T\) ist, wie vorhin gezeigt wurde, \(=n-1-s\), wenn \(s\) die Stufe von \(\Sigma_1\) bezeichnet. Im Falle, daß \(\Lambda\) Stützelement ist, wurde aber in § 27 die durch die Gleichung \(k=n-1-s\) gegebene Zahl \(k\) als die Klasse von \(\Lambda\) bezeichnet, so daß also die Klasse eines Stützelementes \(\Lambda\) auch erklärt werden kann als die Dimension des Systems \(\mathrm T\) der durch \(\Lambda\) gehenden Schranken; welche Erklärung auch für den Fall, daß \(\mathrm A\) uneigentliche Punkte enthält und \(\Lambda\) uneigentliches Element ist, gelten soll. Die Zahl \(k\) ist zugleich die Dimension der Punktmenge, die \(\mathrm B\) mit \(\Lambda_1\) gemein hat, also die Ordnung des Stützelementes \(\Lambda_1\) von \(\mathrm B\). So ergibt sich die Dualität von Ordnung und Klasse.

\emph{Ist \(\mathrm K\) ein konvexer \(n\)-dimensionaler Körper, \(\Phi\) das System der Schranken von \(\mathrm K\), \(\mathrm T\) ein konvexes Teilsystem von \(\Phi\), so kann ein inneres Element \(\Gamma\) von \(\mathrm T\) mit \(\mathrm K\) nur solche Punkte gemein haben, die dem Durchschnitt \(\Delta\) aller Ebenen aus \(\mathrm T\) angehören.}

Betrachten wir nämlich eine Korrelation, durch welche ein innerer Punkt von \(\mathrm K\) in die uneigentliche Ebene übergeht, so wird diese für den Körper \(\Theta\), in welchen \(\Phi\) übergeht, äußere Schranke sein, d. h. \(\Theta\) ist ganz in \(\mathfrak E_n\) gelegen. Die Korrelation führe \(\Delta\) in \(\Delta_1\), \(\mathrm T\) in \(\mathrm T_1\), die Ebene \(\Gamma\) in den Punkt \(\gamma\) über. \(\mathrm T_1\) stellt einen in \(\Delta_1\) gelegenen konvexen Teil des Körpers \(\Theta\) und \(\gamma\) einen inneren Punkt von \(\mathrm T_1\) dar. Eine durch \(\gamma\) gehende Ebene enthält entweder alle Punkte von \(\mathrm T_1\); oder diese Punkte liegen zu verschiedenen Seiten der Ebene, und dann schneidet die Ebene den Körper \(\Theta\). Daraus folgt: Ein in \(\Gamma\) gelegener Punkt liegt entweder in allen Ebenen von \(\mathrm T\), gehört also \(\Delta\) an, oder er liegt außerhalb \(\mathrm K\). Damit ist der obige Satz bewiesen.

Wir beweisen jetzt:

\emph{Die in § 29 für den Begriff „relativ äußeres Element“ gegebene Definition ist mit der folgenden äquivalent: Ein Element \(\Lambda\) ist relativ äußeres Element des konvexen Körpers \(\mathrm K\), wenn durch \(\Lambda\) eine Ebene \(\Gamma\) geht, die \NFolio{15}{51}inneres Element eines abgeschlossenen konvexen Teilsystems \(\mathrm T\) des Schrankensystems \(\Phi\) von \(\mathrm K\) ist, und \(\Lambda\) nicht in allen Ebenen von \(\mathrm T\) (im Durchschnitt dieser Ebenen) liegt.}

Beim Beweise werden wir \(\mathrm K\) in \(\mathfrak E_n\) gelegen und \(\Lambda\) als eigentliches Element annehmen, da nur für diesen Fall die frühere Definition gegeben wurde. Zunächst ist klar, daß jedes (im absoluten Sinne) äußere Element \(\Lambda\) auch nach der neuen Definition zu den relativ äußeren gehört. Denn man kann durch \(\Lambda\) eine äußere Schranke \(\Gamma\) legen, in dieser einen Punkt \(\omega\), der, falls \(\Lambda\) ein Punkt ist, von \(\Lambda\) verschieden sein muß, annehmen, und erhält dann als ein System \(\mathrm T\) der verlangten Art das System der durch \(\omega\) gehenden Schranken von \(\mathrm K\). Für dieses ist nämlich \(\omega\) der Durchschnitt und \(\Gamma\) ein inneres Element. --- Es sei jetzt \(\Lambda\) ein Stützelement. Nehmen wir zuerst an, \(\Lambda\) sei nach der alten Definition ein relativ äußeres Element. Dann haben wir ein \(\mathrm K\) enthaltendes konvexes abgeschlossenes Strahlsystem \(\Sigma_1\), mit dem \(\Lambda\) nur Ursprungspunkte gemein hat. \(\Lambda\) ist ferner nicht im totalen Ursprung \(\Lambda_1\) von \(\Sigma_1\) gelegen. Hieraus, und weil \(\Lambda\) kein Punkt ist (§ 29, 1.), folgt, daß die Stufe von \(\Sigma_1\leq n-2\) sein muß. Bezeichnet \(\xi\) einen Punkt, der sich außerhalb \(\Lambda_1\) bewegt, so gehört, falls \(\xi\) in \(\Sigma_1\) liegt, die durch \(\xi\) gehende Halbmannigfaltigkeit \(\Xi\) vom Ursprung \(\Lambda_1\) ganz der Punktmenge \(\Sigma_1\) an. Bewegt sich \(\xi\) in dem Verbindungselement \(\mathrm M=[\Lambda,\Lambda_1]\), so liegen, wie leicht zu sehen, in \(\Xi\) stets Punkte, die zu \(\Lambda\), aber nicht zu \(\Lambda_1\) und mithin auch nicht zu \(\Sigma_1\) gehören. Die durch \(\Lambda_1\) gehende Mannigfaltigkeit \(\mathrm M\) hat also mit \(\Sigma_1\) nur die Punkte des Ursprungs \(\Lambda_1\) gemein. Daher läßt sich, wie früher gezeigt wurde, durch \(\mathrm M\) eine äußere Stützebene \(\Gamma\) von \(\Sigma_1\) legen. Durch \(\Lambda\) geht also eine Ebene \(\Gamma\), die inneres Element des Systems \(\mathrm T\) der Stützebenen von \(\Sigma_1\), also eines konvexen abgeschlossenen Teilsystems von \(\Phi\) ist; und \(\Lambda\) liegt nicht in \(\Lambda_1\), dem Durchschnitt der Ebenen aus \(\mathrm T\). \(\overline{\Lambda}\)\Sic{15-8} ist somit auch nach der neuen Definition ein relativ äußeres Element. --- Nehmen wir jetzt an, \(\Lambda\) sei nach der neuen Definition ein relativ äußeres Element. Wir bezeichnen dann mit \(\Gamma\) eine durch \(\Lambda\) gehende Ebene, die inneres Element eines konvexen Teilsystems \(\mathrm T\) von \(\Phi\) ist, in dessen Durchschnitt \(\Lambda_1\) das Element \(\Lambda\) nicht liegt. Dann müssen nach dem oben bewiesenen Hilfssatz alle Punkte, die \(\Gamma\) mit \(\mathrm K\) gemein hat, in \(\Lambda_1\) liegen. Da \(\Gamma\) das Stützelement \(\Lambda\) enthält, muß es solche Punkte geben; und da \(\mathrm K\) nur eigentliche Punkte enthält, ist \(\Lambda_1\) ein eigentliches Element. \(\mathrm T\) ist konvexer\NFolio{15}{52} abgeschlossener Teil des Systems \(\{\Lambda_1,\mathfrak P_n\}_2\), also das System der Stützebenen eines Strahlsystems \(\Sigma_1\), das man als Durchschnitt aller Halbräume erhalten kann, die von den Ebenen aus \(\mathrm T\) begrenzt werden und einen Punkt \(\omega\), der auf keiner Ebene aus \(\mathrm T\) liegt und sonst willkürlich genommen werden kann, gemein haben. Wählt man \(\omega\) als Punkt von \(\mathrm K\), so ist der ganze Körper \(\mathrm K\) in \(\Sigma_1\) enthalten. \(\Lambda_1\) ist der totale Ursprung von \(\Sigma_1\); er enthält alle Punkte, die \(\Gamma\) mit \(\Sigma_1\) gemein hat, aber nicht das Element \(\Lambda\). Dieses ist also auch nach der früheren Definition ein relativ äußeres.

Soll bei einer Korrelation, welche dem Körper \(\mathrm K\) einen Körper \(\Theta\) zuordnet, also \(\Phi\) in \(\Theta\) überführt, ein Element \(\mathrm N\), das wir als zu \(\Theta\) gehörig betrachten, einem relativ äußeren Element \(\Lambda\) von \(\mathrm K\) entsprechen, so muß die folgende zu der in der neuen Definition relativ äußerer Elemente enthaltenen Bedingung reziproke Bedingung erfüllt sein: Es muß in \(\mathrm N\) ein Punkt \(\gamma\) liegen, der innerer Punkt eines konvexen abgeschlossenen Teils \(\mathrm T_1\) von \(\Theta\) ist, der nicht vollständig in \(\mathrm N\) liegt. Mit anderen Worten: \(\mathrm N\) muß einen konvexen Teil von \(\Theta\) schneiden, also ein relativ schneidendes Element von \(\Theta\) sein. \emph{Somit ergibt sich die Dualität der Begriffe: „relativ schneidendes“ und „relativ äußeres“ Element}, und aus ihr folgt, \emph{daß bei Korrelationen sich die wesentlichen Elemente mit den Tangenten vertauschen.}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{16}{1922}{\texorpdfstring{III A B 12. Polyeder und Raumeinteilungen}{III A B 12. Polyeder und Raumeinteilungen}}
\PaperTitle{III A B 12. Polyeder und Raumeinteilungen.}\SourceLine{Encyklopädie der mathematischen Wissenschaften III 1, 2, Artikel III AB 12, 1--139}

\begin{center} \NFolio{16}{1}Von\\ \textsc{Ernst Steinitz}\\ in Kiel. \end{center}

\section*{Inhaltsübersicht.}

\MidHead{I. Die Polygone.} \STZtoc{1}{Die ebenen Polygone. Historisches.} \STZtoc{2}{Die Art eines ebenen Polygons.} \STZtoc{3}{Der Flächeninhalt ebener Polygone.} \STZtoc{4}{Die Doppelpunkte ebener Polygone.} \STZtoc{5}{Die Formen der Vielecke.} \STZtoc{6}{Die sphärischen Polygone.} \STZtoc{7}{Art und Inhalt sphärischer Polygone.}

\MidHead{II. Die Entwicklung der Polyedertheorie.} \STZtoc{8}{Die Polyeder; allgemeine Definitionen.} \STZtoc{9}{Eulers Begründung einer allgemeinen Polyedertheorie.} \STZtoc{10}{Zur Geschichte des Eulerschen Polyedersatzes.} \STZtoc{11}{Der verallgemeinerte Eulersche Satz. Elemente der Analysis situs.} \STZtoc{12}{Einseitige Polyeder.} \STZtoc{13}{Volumen und Artbestimmung bei Polyedern.} \STZtoc{14}{Legendres Bestimmung der Konstantenzahl eines Polyeders.} \STZtoc{15}{Cauchys Satz über konvexe Polyeder. Bewegliche Polyeder.} \STZtoc{16}{Die isoperimetrischen Probleme.} \STZtoc{16*}{Anwendungen auf die Theorie der ebenen Fachwerke.}

\MidHead{III. Morphologie der Polyeder.} \STZtoc{17}{Schematische Darstellungen der Polyedertypen.} \STZtoc{18}{Konstruktive Ableitung konvexer \((f+1)\)-Flache aus \(f\)-Flachen.} \STZtoc{19}{Dreikants- und Dreiecks- (Trigonal-) Polyeder.} \STZtoc{20}{Anzahlbestimmungen bei Polyedern.} \STZtoc{21}{Das allgemeine Problem der kombinatorischen Aufstellung der Typen konvexer Polyeder.} \STZtoc{22}{Geordnete Komplexe.} \STZtoc{23}{Kantenkomplexe.} \STZtoc{24}{Polyedrische Komplexe.} \STZtoc{25}{Endliche polyedrische Komplexe von vollkommenem Zusammenhange.}

\NFolio{16}{2}\STZtoc{26}{Eulersche Komplexe und Elementarkomplexe.} \STZtoc{27}{Mehrstufiger Isomorphismus, Spaltungsprozesse.} \STZtoc{28}{Polyeder im engeren Sinne.} \STZtoc{29}{Einige Prozesse, durch die aus gegebenen Polyedertypen andere hergeleitet werden.} \STZtoc{30}{Polyeder ohne übergreifende Elemente.} \STZtoc{31}{Eulersche Polyeder ohne übergreifende Elemente. (\(K\)-Polyeder.)} \STZtoc{32}{Kritische Vergleichung der schematischen Darstellungsmethoden der Polyedertypen.} \STZtoc{33}{Realisierung der Polyeder ohne übergreifende Elemente.} \STZtoc{34}{Der Fundamentalsatz der konvexen Typen.} \STZtoc{35}{Einteilung der konvexen Dreikantspolyeder in Stämme und Bereiche.}

\MidHead{IV. Polyeder in mehrdimensionalen Räumen.} \STZtoc{36}{Allgemeine Begriffsbildungen.} \STZtoc{37}{Konvexe Polytope: Elementare und topologische Untersuchungen.} \STZtoc{38}{Konvexe Körper.} \STZtoc{39}{Strahlsysteme.} \STZtoc{40}{Konvexe Polyeder mit gegebenen Normalenrichtungen.} \STZtoc{41}{Polyederscharen.}

\MidHead{V. Die durch Symmetrieeigenschaften ausgezeichneten Polyeder\\ und die Raumeinteilungen.} \STZtoc{42}{Die regulären Polyeder. Allgemeine Übersicht der weiteren Untersuchungen.} \STZtoc{43}{Reguläre Polygone und Polyeder höherer Art.} \STZtoc{44}{Der Symmetriebegriff. Historisches.} \STZtoc{45}{Die endlichen Bewegungsgruppen.} \STZtoc{46}{Die Fundamentalbereiche und die gleicheckigen und gleichflächigen Polyeder und Kugelnetze.} \STZtoc{47}{Möbiussche Netze und kristallographische Gruppen.} \STZtoc{48}{Gruppen aus Isomorphismen.} \STZtoc{49}{Reziproke Beziehungen.} \STZtoc{50}{Die regulären Polytope.} \STZtoc{51}{Die endlichen Bewegungsgruppen im \(R_n\) und die zugehörigen Raumeinteilungen.} \STZtoc{52}{Bewegungsgruppen und Raumeinteilungen bei Euklidischer und hyperbolischer Maßbestimmung.} \STZtoc{53}{Weitere Ausführungen für den Fall des Euklidischen \(R_n\).} \STZtoc{54}{Weitere Ausführungen für den Fall des hyperbolischen \(H_n\).} \STZtoc{55}{Verschiedenartige Untersuchungen.}

\section*{Literatur.}

\MidHead{Lehrbücher.}

Max Brückner, Vielecke und Vielflache. Theorie und Geschichte, Leipzig 1900.

\MidHead{Monographien.}

Simon Lhuilier, De relatione mutua capacitatis et terminorum figurarum, geometrice considerata: seu de maximis et minimis, Varsaviae 1782.

Christian Wiener, Über Vielecke und Vielflache, Leipzig 1864.

\NFolio{16}{3}Edmund Heß, Einleitung in die Lehre von der Kugelteilung, Leipzig 1883.

Viktor Eberhard, Zur Morphologie der Polyeder, Leipzig 1891.

Arthur Schoenflies, Krystallsysteme und Krystallstruktur, Leipzig 1891.

Pieter Henrik Schoute, Mehrdimensionale Geometrie, II. Teil: Die Polytope (Sammlung Schubert), Leipzig 1905.

\section*{I. Die Polygone.}

\textbf{1. Die ebenen Polygone. Historisches.} Nach der elementaren Auffassung ist ein ebenes \emph{Vieleck} oder \emph{Polygon} ein (einfach zusammenhängendes) ebenes Flächenstück, das von geraden Linien begrenzt wird, sein Perimeter also ein gebrochener, geschlossener Streckenzug, dessen einzelne Strecken (Seiten oder Kanten) außer den gemeinsamen Ecken aufeinanderfolgender keinen Punkt gemein haben. Dagegen definiert L. Poinsot\footnote{J. éc. polyt. 10 (1809), p. 16.} das ebene Vieleck als eine Figur, die entsteht, wenn man nach Annahme von \(n\) beliebigen Punkten \(A_1,\ldots,A_n\) in der Ebene jeden mit dem folgenden, den letzten mit dem ersten durch eine Strecke verbindet.\footnote{Um die Ausdrucksweise nicht zu erschweren, soll das Wort \emph{Polygon}, soweit Mißverständnisse ausgeschlossen sind, bald das \emph{Flächenstück}, bald den \emph{Streckenzug} bezeichnen. Ebenso verstehen wir weiterhin unter \emph{Polyeder} sowohl das ebenflächig begrenzte \emph{Raumstück} wie seine \emph{Begrenzung}.} Hiermit deckt sich die Definition des Polygons bei A. F. Möbius als eines Systems von endlich vielen Strecken, deren jede jeden Endpunkt mit einer andern Strecke gemein hat; wobei noch hinzugefügt wird, daß man von jeder Kante kontinuierlich zu jeder andern soll gelangen können, wenn ein Übertritt von einer Kante zur andern nur in einem gemeinsamen Endpunkt statthaft ist.\footnote{Leipz. Ber. 17 (1865), p. 31 = Werke 2, p. 475.} Die Weglassung dieses Zusatzes bedeutet, daß man auch ein System von mehreren (\emph{kontinuierlichen}) Polygonen als ein (\emph{diskontinuierliches}) Polygon gelten läßt.

Der Übergang von der elementaren Auffassung zur allgemeineren hat sich erst in neuerer Zeit vollzogen.\footnote{Einen ausführlichen Bericht über diese Entwicklung gibt S. Günther, Vermischte Untersuchungen zur Geschichte der mathematischen Wissenschaften, Leipzig 1876, Kap. I.} Den ersten Anstoß gab die Beschäftigung mit den \emph{regulären} Polygonen. Durch Verlängerung der Seiten eines gewöhnlichen regulären Vielecks bis zu entsprechenden Schnittpunkten wurde man auf die regulären \emph{Sternpolygone} geführt. Solche finden sich schon in den Schriften des Altertums und Mittelalters verzeichnet, waren aber zunächst wohl mehr künstlerischem als \NFolio{16}{4}mathematischem Interesse entsprungen. Wenn späterhin Campanus, Bradwardinus und andere die Winkelsumme bei gewissen Sternpolygonen richtig bestimmten, so waren sie doch von der modernen Auffassung des Vielecksbegriffs weit entfernt. Dies zeigt sich einmal in der unterschiedslosen Aufzählung kontinuierlicher und diskontinuierlicher Vielecke, sodann in dem Umstande, daß bei der Bezeichnung der Ecken stets die Reihenfolge zugrunde gelegt wird, die sie auf der Peripherie des umbeschriebenen Kreises aufweisen. Erst J. Kepler numeriert die Ecken dem Zuge des Perimeters folgend\footnote{Harmonice mundi 1619.}, und kurze Zeit nach ihm hat A. Girard\footnote{Tables des sinus, tangentes et secantes, selon le raid de 10000 parties avec un traité succinct de la trigonométrie tant des triangles plans que sphériques, A la Haye 1626.} nicht nur den allgemeinen Begriff des Vielecks klar erfaßt, sondern gibt auch eine durchaus konsequente Einteilung der Vielecke gleicher Ordnung (Seitenzahl) nach ihren verschiedenen „\emph{Formen}“. Seine nur flüchtig skizzierten Ideen fanden keine Beachtung; sein Einteilungsprinzip ist bis in die neueste Zeit hinein nicht völlig verstanden worden, wie die in derselben Richtung sich bewegenden Arbeiten neuerer Autoren zeigen, die Girards Standpunkt nicht ganz erreichen.

Unabhängig von Girard fand A. L. F. Meister den allgemeinen Vielecksbegriff wieder. Er zeigte als erster, wie man den Flächeninhalt eines beliebigen Vielecks sinngemäß zu definieren hat.\footnote{Göttingen, Novi Comm. Soc. Reg. Sc. I (1769/70), p. 144.} Auch seine Untersuchungen blieben lange unbeachtet; Möbius, der die Lehre vom Flächeninhalt neu begründete, scheint erst später Meisters Arbeiten kennen gelernt zu haben. Andere Untersuchungen Meisters, die sich auf die Festlegung der Begriffe Innen- und Außenwinkel, auf die Bestimmung der Winkelsumme und eine allgemeine Behandlung der regulären Polygone beziehen, wurden später von L. Poinsot wieder aufgenommen, vor allem aber von Ch. Wiener\footnote{Über Vielecke und Vielflache, Leipzig 1864.} weitergeführt, dem man überhaupt die erste systematische Behandlung der gesamten Grundlagen einer allgemeinen Vieleckslehre verdankt, die er selbst durch eine Reihe von Sätzen, die auch für die Topologie der Kurven von Wichtigkeit sind, bereicherte.

\textbf{2. Die Art eines ebenen Polygons.} Eine Gerade (oder Kurve) wird durch Festsetzung des \emph{positiven Richtungssinnes} eine (Euklidische) Ebene durch Festsetzung des \emph{positiven Drehungssinnes} „\emph{orientiert}“. Bei einer in einer Fläche gelegenen Linie kann man an jeder Stelle zwei \NFolio{16}{5}\emph{Ufer} oder \emph{Seiten} unterscheiden. Handelt es sich um eine orientierte Strecke in einer orientierten Ebene, so gilt dasjenige Ufer als positiv, in welches die Punkte der Strecke bei kleiner Drehung um ihren Anfangspunkt eintreten. Bei einem ebenen Polygon kann man die beiden Ufer nach dem Vorgange von Meister und Möbius durch Färbung oder Schraffierung auseinanderhalten. Bei Beschränkung auf gewöhnliche, d. h. doppelpunktslose Polygone, welche die Ebene in ein endliches und unendliches Gebiet teilen, ist die Unterscheidung beider Ufer als \emph{inneres} und \emph{äußeres} naturgemäß gegeben. Bei beliebigen Polygonen ist aber kein Ufer vor dem andern ausgezeichnet und die Festsetzung, welches Ufer als inneres gelten soll, willkürlich. Oft ist es zweckmäßig, das Polygon erst dann als gegeben zu betrachten, wenn diese Festsetzung getroffen ist. Dann nämlich steht erst fest, welcher von den beiden an einer Ecke gelegenen und sich zu \(2\pi\) ergänzenden Winkel als \emph{Innenwinkel} zu gelten hat. Ein gewöhnliches Polygon, dessen sämtliche Innenwinkel \(<\pi\) (\emph{ausspringend}) sind, ist \emph{konvex im gewöhnlichen Sinne des Wortes}: es wird von keiner Geraden in mehr als zwei Punkten geschnitten. Poinsot dehnt die Bezeichnung \emph{konvex} auf alle \emph{außergewöhnlichen Vielecke mit nur ausspringenden Winkeln} aus.

In einer orientierten Ebene pflegt man den positiven Umlaufssinn und das innere Ufer eines Polygons nicht unabhängig, sondern so festzusetzen, daß das innere Ufer zugleich das positive ist. Diese Annahme ist im folgenden stets zugrunde gelegt. Läßt man eine Gerade in der Ebene sich so bewegen, daß sie nacheinander mit den aufeinanderfolgenden Kanten des Polygons zusammenfällt, indem sie sich beim Übergange von einer Kante zur andern um den gemeinsamen Eckpunkt dreht, so ist der Drehungswinkel an der Ecke nur bis auf ein Vielfaches von \(2\pi\) bestimmt. Der zwischen \(-\pi\) und \(+\pi\) gelegene Wert des Drehwinkels wird \emph{Außenwinkel}\footnote{Ch. Wiener, a. a. O. p. 2. Ein\Sic{16-2} einheitliche Bezeichnung hat sich bisher nicht durchgesetzt. M. Brückner versteht unter Außenwinkel den auf der Außenseite gelegenen Winkel, so daß Außen- und Innenwinkel sich zu \(2\pi\) ergänzen. (Vielecke und Vielflache, Theorie und Geschichte, Leipzig 1900, p. 3, fortan mit „V. u. V.“ zitiert.) Dies ist gewiß eine passendere Deutung des Wortes; doch fehlt alsdann eine Bezeichnung für den Außenwinkel im Sinne Wieners, weshalb wir dessen Terminologie beibehalten.}, der zwischen \(0\) und \(2\pi\) gelegene \emph{Umfangswinkel} genannt. Eine Unbestimmtheit tritt nach dieser Erklärung für den Außenwinkel nur ein, wennn\Sic{16-1} die beiden aufeinanderfolgenden Seiten entgegengesetzt, für den Umfangswinkel, wenn sie gleichgerichtet sind. An jeder Ecke ist \NFolio{16}{6}\[ \text{Innenwinkel}+\text{Außenwinkel}=\pi, \]
dagegen
\[ \text{Innenwinkel}+\text{Umfangswinkel}=\pi\ \text{oder}\ 3\pi, \]
je nachdem diese Winkel (beide) \(<\pi\) oder \(>\pi\) sind. Es werde die Summe der Außenwinkel \(=a\cdot2\pi\), die der Umfangswinkel \(=a'\cdot2\pi\) gesetzt. \(a\) und \(a'\) sind ganze Zahlen, und \(a'-a=q\) gibt die Anzahl der einspringenden Vieleckswinkel an. Die Zahl \(a\) heißt nach Wiener die \emph{Art des Polygons}, während E. Heß unter Art die Zahl \(a'\) versteht.\footnote{Schriften d. Ges. z. Beförd. d. Naturw. in Marburg, Kassel 1874, p. 613. An Heß schließt sich M. Brückner an.} Wir folgen der Bezeichnung Wieners, die sich gleichmäßig bei Polygonen wie bei geschlossenen Kurven verwenden läßt. Wird nämlich die Kurve durch Bewegung eines Punktes \(P=(x,y)\) erzeugt, und sind \(x,y\) Funktionen eines Parameters \(t\) mit stetiger erster Ableitung, so ist die gesamte Drehung der Tangenten- oder Normalenrichtung beim Durchlaufen der geschlossenen Kurve, falls diese keine Spitzen hat (was bei der Punkterzeugung als Ausnahmefall zu betrachten ist), ein Vielfaches von \(2\pi\). Diese als \emph{Totalkrümmung} oder \emph{curvatura integra} bezeichnete Größe ist also das Produkt aus \(2\pi\) und der \emph{Art}. Bei einem \(n\)-Eck kann die Art \(a\) jeden ganzzahligen Wert haben, der absolut \(\leq\frac{n-1}{2}\) ist. Eine Ausnahme macht nur das Dreieck. Hier kann \(a\) nur \(=\pm1\), nicht \(=0\) sein. Der Wert von \(a\) ist, auch dem Vorzeichen nach, völlig bestimmt, wenn die Ebene und das Polygon orientiert sind; es genügt aber auch, daß festgesetzt ist, welches Ufer als inneres angesehen werden soll. Bei Vertauschung der Ufer geht \(a\) in \(-a\) über.

Brückner teilt die \(n\)-Ecke in \emph{Klassen} ein nach den Werten von \(a\) und \(q\) (der Anzahl der einspringenden Winkel). Die ganzen Zahlen \(n\ (\geq3)\), \(a\) und \(q\ (0\leq q\leq n)\) sind nur an die Bedingungen
\[ -\frac q2<a<\frac{n-q}{2}, \]
im Falle \(a=0\) noch an die Bedingung \(1<q<n-1\) gebunden. Die Zahl der Klassen reduziert sich, wenn man von einer Orientierung oder Festsetzung des inneren Ufers absieht, und beträgt \(\frac{n^2-4}{4}\) für gerades, \(\frac{n^2-5}{4}\) für ungerades \(n\).\footnote{Brückner, V. u. V., p. 5.}

\textbf{3. Der Flächeninhalt ebener Polygone.} Der Inhalt eines Dreiecks wird positiv oder negativ gerechnet, je nachdem die endliche Dreiecksfläche auf dem positiven (inneren) oder negativen (äußeren) \NFolio{16}{7}Ufer liegt. Der Inhalt eines beliebigen \(n\)-Ecks \(A_1,A_2,\ldots,A_n\) kann dann als eine Dreieckssumme
\[ A_1A_2\cdots A_n=OA_1A_2+OA_2A_3+\cdots+OA_nA_1 \]
definiert werden, wo \(O\) einen beliebigen Punkt in der Ebene des \(n\)-Ecks bezeichnet. Möbius begründet diese Definition, indem er nicht nur zeigt, daß die angegebene Summe von der Wahl des Punktes \(O\) unabhängig ist, sondern auch, daß bei gewöhnlichen Polygonen die neue Definition des Inhalts sich mit der älteren deckt.\footnote{Möbius setzt dabei als bekannt voraus, daß durch ein gewöhnliches Polygon die Ebene in zwei Gebiete zerlegt wird.} --- Durch ein Polygon \(\mathfrak{P}\) wird die Ebene in eine Anzahl von \emph{Gebieten} (oder \emph{Zellen}) zerlegt, von denen eines sich ins Unendliche erstreckt, die andern endlich sind. Werden die \emph{absoluten} Inhalte der endlichen Zellen mit \(F_1,\ldots,F_n\) bezeichnet, so stellt sich der Flächeninhalt von \(\mathfrak{P}\) in der Form \(\sum c_iF_i\) dar, wo die \(c_i\) ganze Zahlen sind, welche die \emph{Koeffizienten der Zellen} heißen. Projiziert man aus einem im Innern einer Zelle gelegenen Punkte \(O\) das Polygon mittels Halbstrahlen auf einen Kreis um \(O\), so gibt der Koeffizient der Zelle die \emph{Anzahl der im algebraischen Sinne genommenen Kreisüberdeckungen} an. Um die Koeffizienten aller Zellen zu bestimmen, hält man sich besser an folgende Regel von Möbius: \emph{Von zwei Zellen, die längs eines Linienstückes aneinander grenzen, hat die am inneren Ufer gelegene einen um 1 größeren Koeffizienten als die andere; dem unbegrenzten Gebiet kommt der Koeffizient 0 zu.}

Möbius hat noch eine andere Formel für den Inhalt eines Polygons gegeben, die zur obigen reziprok ist. Sind nämlich \(a_1,\ldots,a_n\) die Geraden, in denen die Kanten des \(n\)-Ecks liegen, und ist \(g\) eine beliebige Gerade der Ebene, die nur keiner der Geraden \(a\) parallel ist, so stellt sich das \(n\)-Eck auch als Summe der Dreiecke \(ga_1a_2,ga_2a_3,\ldots,ga_na_1\) dar.

\textbf{4. Die Doppelpunkte ebener Polygone.} Ein nicht gewöhnliches Vieleck besitzt mehrfache Punkte. Um Weitläufigkeiten zu vermeiden, seien solche Fälle, in denen ein Punkt auf mehr als zwei Kanten liegt, im folgenden ausgeschlossen. Damit ist auch ausgeschlossen, daß ein Eckpunkt in einen andern oder in das Innere einer Kante fällt, und es werden neben einfachen Punkten nur doppelte zugelassen. Bei einem Polygon mit \(\delta\) Doppelpunkten ist die Anzahl der endlichen Zellen \(\delta+1\). --- Es sei \(a\;(\gtrless 0)\) die Art des orientierten Polygons \(\mathfrak{P}\). Durch zwei Punkte \(A,B\) des Perimeters wird \(\mathfrak{P}\) in zwei Streckenzüge zerlegt. Fallen \(A\) und \(B\) in einen Doppelpunkt \NFolio{16}{8}zusammen, so hat man eine Zerlegung in zwei Polygone \(\mathfrak{P}_1,\mathfrak{P}_2\), und wenn \(a_1,a_2\) ihre Arten, \(\delta_1,\delta_2\) die Anzahlen ihrer Doppelpunkte bezeichnen, so ist
\[ a=a_1+a_2,\qquad \delta>\delta_1+\delta_2. \]
Der Zerlegungsprozeß kann fortgesetzt werden, bis \(\mathfrak{P}\) in eine Reihe gewöhnlicher Polygone \(\mathfrak{P}',\mathfrak{P}'',\ldots\) aufgelöst ist. Das kann in mannigfacher Weise geschehen. Unter allen möglichen Zerlegungen ist eine bestimmte dadurch ausgezeichnet, daß die Polygone \(\mathfrak{P}',\mathfrak{P}'',\ldots\) einander nur begegnen, ohne sich zu durchschneiden. Man erhält sie, indem man \(\mathfrak{P}\) in allen Teilen in der vorgeschriebenen Richtung durchläuft, aber jedesmal, wenn man zu einem Doppelpunkt kommt, in den andern durch diesen gehenden Zweig einbiegt.\footnote{C. G. J. Jacobi in einer aus seinem Nachlaß veröffentlichten Notiz, J. f. Math. 65 (1866), p. 173. O. Hermes, ebenda, p. 177, dehnt die Regel auf Polygone mit vielfachen Ecken aus.} Wie man aber auch die Zerlegung ausführen mag, immer haben die beiden Zahlen \(r\) und \(s\), welche angeben, wie viele von den Polygonen \(\mathfrak{P}',\mathfrak{P}'',\ldots\) das endliche Gebiet auf dem positiven bzw. negativen Ufer haben, die nämlichen Werte. \(r-s\) ist gleich der Art von \(\mathfrak{P}\).

Im Anschluß hieran ist noch folgendes zu bemerken. Die \emph{Unterscheidbarkeit zweier Drehungssinne oder Umlaufssinne} gewöhnlicher Polygone gründet sich lediglich auf die Axiome der \emph{Verknüpfung} und \emph{Anordnung} und ist von den besonderen \emph{metrischen} Axiomen der Euklidischen Geometrie unabhängig. Dasselbe gilt auf Grund der letzten Angaben für den \emph{Artbegriff}, und es ist also nicht nötig, bei seiner Erklärung besondere, der Euklidischen \emph{Maßgeometrie} eigentümliche Sätze zu benützen, wie es die übliche Definition, von der wir ausgingen, tut.

Die Frage nach den möglichen Werten von \(\delta\) bei vorgeschriebener \emph{absoluter} Art \(a\) beantwortet Wiener\footnote{A. a. O. p. 8.}. Es ergibt sich als notwendige und hinreichende Bedingung: \(\delta-a+1\) \emph{muß gerade und} \(\geq0\), \emph{im Falle} \(a=0\) \emph{aber} \(\geq2\) \emph{sein}. Im Falle \(a\geq2\) darf man noch vorschreiben, daß das Polygon \emph{konvex} sein soll. --- Mit der Frage nach den \emph{möglichen Werten von \(\delta\) bei vorgeschriebener Kantenzahl \(n\)} beschäftigen sich G. Brunel und M. Brückner\footnote{Brunel, Bordeaux Mém. de la soc. d. sc. phys. et math. (4) 4 (1894), p. 273. Beweise nur bei Brückner, V. u. V., p. 10--12.}. \(\delta\) kann natürlich nicht größer sein als die Anzahl der Paare nichtbenachbarter Kanten, d. i. \(\frac{n(n-3)}2\). Ist nun \(n\) ungerade, so kann \(\delta\) jeden der Werte \NFolio{16}{9}\(0,1,\ldots,\frac{n(n-3)}2\) mit Ausnahme von \(\frac{n(n-3)}2-1\) haben. Ist \(n\) gerade, so nimmt \(\delta\) jeden der Werte \(0,1,\ldots,\frac{n(n-4)}2+1\) an. Für die Behauptung, daß die Zahl \(\frac{n(n-4)}2+1\) nicht überschritten werden kann, ist ein Beweis nicht erbracht; doch trifft sie zu.

\textbf{5. Die Formen der Vielecke.} In verschiedener Weise hat man versucht, die Vielecke ihrer „\emph{Form}“ nach einzuteilen. Um ein gemeinsames Grundprinzip für diese Einteilungen zu gewinnen, betrachte man eine \emph{kontinuierliche Verschiebung des \(n\)-Ecks}. Wenn man für die Ecken jede beliebige Lage zuläßt oder höchstens verbietet, daß zwei aufeinanderfolgende Ecken zusammenfallen, so kann man jedes \(n\)-Eck in jedes andere überführen: \emph{Die sämtlichen \(n\)-Ecke bilden ein Kontinuum.} Dieses zerfällt jedoch, wenn man gewisse Sonderfälle ausschließt, und man erhält so verschiedene \emph{Formen} von \(n\)-Ecken, wobei die ausgeschlossenen Fälle den Charakter von \emph{Übergangsformen} annehmen. Als solche Sonderfälle kommen u. a. in Betracht:
\Li{1.}{der Fall, daß in einer Ecke die Richtung sich umkehrt,}
\Li{2.}{daß in einer Ecke die Richtung beibehalten wird,}
\Li{3.}{daß irgendein Punkt des Perimeters zugleich auf mehr als zwei Kanten liegt.}

Schließt man den Fall 1. aus, so erhält man die \emph{Einteilung nach der Art}, wobei diese im \emph{algebraischen} oder \emph{absoluten} Sinne zu nehmen ist, je nachdem man mit \emph{orientierten} oder \emph{nichtorientierten} Polygonen operiert. Die Ausschließung des Falles 2. ergibt bei orientierten Polygonen die \emph{Einteilung nach der Zahl \(a'\)} (\(a'=\) Art im Sinne von Heß. Bei nichtorientierten Polygonen sind die Werte \(a'\) und \(n-a'\) nicht auseinander zu halten). Werden die Fälle 1. und 2. zugleich ausgeschlossen, so sind zwei orientierte \(n\)-Ecke dann ineinander überführbar, wenn sie von gleicher Art sind und sich ihre Ecken unter Wahrung der zyklischen Anordnung und des Umlaufsinnes so aufeinander beziehen lassen, daß je zwei homologe zugleich ein- bzw. ausspringend sind.

Es mögen jetzt die Fälle 1., 2., 3. sämtlich ausgeschlossen sein; von einer Orientierung des \(n\)-Ecks sei abgesehen. Zwei \(n\)-Ecke sollen von gleicher Form heißen, wenn unter den angegebenen Bedingungen das eine in das andere oder dessen Spiegelbild überführbar ist. Alsdann erhält\NFolio{16}{10} man genau die von A. Girard beabsichtigte Einteilung (Nr. 1). Die Anzahlen der verschiedenen Formen für \(n=4,5,6\) sind \(3,11,70\). Die Figuren stellen die verschiedenen Formen der Vier- und Fünfecke dar.

\begin{center} \Fig{16-1} \end{center}

\begin{center} \Fig{16-2} \end{center}

\textbf{6. Die sphärischen Polygone.} Nimmt man auf einer Kugel mit dem Mittelpunkt \(O\) \(n\) beliebige Punkte \(A_1,\ldots,A_n\) an und verbindet sie \emph{zyklisch} durch \emph{Hauptkreisbögen}, wobei bei jeder Verbindung die Wahl zwischen zwei Bögen freisteht, so erhält man ein \emph{sphärisches Polygon}, an dem man wie bei einem ebenen nach Belieben ein inneres und äußeres Ufer unterscheiden und damit die Innenwinkel festsetzen kann. Wird auf der Kugel ein positiver Drehungssinn festgelegt, den man durch einen Punkt und einen ihn umgebenden kleinen Kreis mit Umlaufssinn bezeichnen kann, so können nach Orientierung des Polygons die beiden Ufer auch als positives und negatives unterschieden und die Begriffe \emph{Außen-} und \emph{Umfangswinkel} wie in der Ebene definiert werden (Nr. 2).

Aus dem Mittelpunkt \(O\) wird das sphärische Polygon durch ein \emph{\(n\)-Kant (körperliche Ecke)} projiziert. Will man umgekehrt vom \(n\)-Kant ausgehen, so kann man so verfahren: Durch den Punkt \(O\) legt man \(n\) Geraden \(g_1,\ldots,g_n\) und ihre \(n\) Verbindungsebenen \(\varepsilon_1=\overline{g_1g_2}\), \(\varepsilon_2=\overline{g_2g_3},\ldots,\varepsilon_n=\overline{g_ng_1}\). Um die Ecke vollständig zu bestimmen, hat man dann noch jedes dieser \(2n\) Elemente durch Festsetzung eines Richtungs- bzw. Drehungssinnes zu orientieren. Läßt man eine orientierte Gerade \(g\), die zuerst mit \(g_i\) zusammenfällt, sich in \(\varepsilon_i\) in positivem Sinne drehen, bis sie mit \(g_{i+1}\) zur Deckung kommt, so hat man eine \emph{Seite} des \(n\)-Kants beschrieben. In gleicher Weise erhält man einen Umfangswinkel, wenn man eine orientierte Ebene sich um \(g_{i+1}\) in positivem Sinne von der Lage \(\varepsilon_i\) bis zur Lage \(\varepsilon_{i+1}\) drehen läßt.\footnote{Vgl. die Ausführungen über den Möbiusschen Begriff des sphärischen Dreiecks in III A B 8 (J. Sommer), Nr. 20.}

\NFolio{16}{11}Dabei gelten orientierte Elemente natürlich nur dann als zusammenfallend, wenn auch ihre Orientierungen übereinstimmen, und es wird als positiver Drehungssinn um die Gerade \(g\) derjenige betrachtet, welcher dem positiven Drehungssinn auf der Kugel in dem Punkte entspricht, wo der positive Teil von \(g\) die Kugel schneidet. Dieses Verfahren läßt das hier herrschende \emph{Gesetz der Dualität} deutlich hervortreten. Der \emph{Seite} eines sphärischen Polygons entspricht dualistisch der \emph{Umfangswinkel}. Durch die Orientierung der Kugel ist zugleich der \emph{Raum orientiert}, d. h. es ist jeder Richtung, die durch einen von \(O\) ausgehenden Halbstrahl repräsentiert werde, ein Drehungssinn um diese Richtung, nämlich derjenige, welcher bei dem entsprechenden Kugelpunkt markiert ist, zugeordnet. Es entspricht ferner jeder orientierten Geraden \(g\) durch \(O\) die zu ihr senkrechte Ebene \(\varepsilon\) ebenfalls mit bestimmter Orientierung. Jeder \Example{65}räumlichen Ecke \(E\) wird auf diese Weise eine zweite, ihre \emph{Polarecke \(E'\)}, zugeordnet. Dabei entsprechen den Kanten der einen Ecke die Ebenen der andern, jeder Seite der einen ein ihr gleicher Umfangswinkel der andern.

\textbf{7. Art und Inhalt sphärischer Polygone.} Bezüglich der Begriffe \emph{Art} und \emph{Inhalt} besteht zwischen \emph{Ebene} und \emph{Kugel} ein wesentlicher, auf der \emph{topologischen Verschiedenheit} beider Mannigfaltigkeiten beruhender Unterschied.\footnote{Es wird hierauf genauer eingegangen, weil der Sachverhalt, wie es scheint, nirgends richtig dargestellt ist. Vielmehr sollte es nach allen Angaben scheinen, als ob, ähnlich wie in der Ebene so auch auf der Kugel eine allgemeine und eindeutige (der Kontinuität Rechnung tragende) Festlegung des Artbegriffs möglich wäre. Bei E. Heß finden sich wohl zuerst in den Schriften „Über gleicheckige und gleichkantige Polygone“, Marburg. Ber. 10 (1874), p. 616, und „Über die zugleich gleicheckigen und gleichflächigen Polyeder“, ebenda 11 (1876), p. 13, derartige Angaben; und die Späteren berufen sich auf ihn. Die in seinem Buche „Einleitung in die Lehre von der Kugelteilung“, Leipzig 1883, p. 431, gegebene Definition ist fehlerhaft; auch scheinen ihm selbst schon Bedenken gekommen zu sein (vgl. daselbst p. 434, Z. 4).} Wird ein ebenes Polygon \(\mathfrak{P}\) aus einem Punkte \(O\) außerhalb seiner Ebene durch Halbstrahlen auf die Einheitskugel um \(O\) projiziert, so entsteht ein sphärisches Polygon \(\mathfrak{P}_s\). Es liegt nahe, festzusetzen, daß unter der Art von \(\mathfrak{P}_s\) die Art \(a\) von \(\mathfrak{P}\) zu verstehen ist, und jeder Zelle der durch \(\mathfrak{P}_s\) eingeteilten Kugel den Koeffizienten der entsprechenden ebenen Zelle zu geben. Dann ist auch der Inhalt \(F\) von \(\mathfrak{P}_s\) bestimmt, und es besteht die Beziehung
\[F=w-n\pi+2a\pi, \tag{1}\]
wo \(w\) die Summe der Innenwinkel von \(\mathfrak{P}_s\) bezeichnet. Die Formel (1) besagt, \emph{daß der Inhalt eines sphärischen Polygons gleich seinem sphärischen\NFolio{16}{12} Exzeß ist}. --- Nun sind aber die auf die angegebene Weise entstehenden sphärischen Polygone \emph{spezieller} Natur, nämlich dadurch ausgezeichnet, daß sie ganz innerhalb einer Halbkugelfläche liegen, und die angegebene Definition des Flächeninhalts kommt bei ihnen darauf hinaus, daß man die Möbiussche Zellkoeffizientenregel (Nr. 3) auch für sphärische Polygone gelten läßt, wobei im zweiten Teil statt vom \emph{unbegrenzten} Gebiete vom \emph{mehr als die Halbkugel einnehmenden} Gebiete zu sprechen ist. Da bei einem beliebigen Polygon \(\mathfrak{P}_s\) keine solche ausgezeichnete Zelle zu existieren braucht, so kommt für eine \emph{allgemeine} Behandlung nur der erste Teil der Möbiusschen Regel in Betracht, durch den nur die \emph{Differenzen der Koeffizienten} bestimmt sind, so daß ein Koeffizient noch willkürlich ganzzahlig angenommen werden kann. Hiernach ist der Inhalt \(F\) nur bis auf Vielfache von \(4\pi\) bestimmt. Daß es in der Tat sinngemäß ist, \(F\) als eine unendlich vieldeutige Funktion von \(\mathfrak{P}_s\) anzusehen, ergibt sich daraus, daß die verschiedenen Werte von \(F\) kontinuierlich miteinander zusammenhängen, so daß man, von einem \(\mathfrak{P}_s\) mit bestimmtem Anfangswert von \(F\) ausgehend, \(\mathfrak{P}_s\) und \(F\) kontinuierlich so verändern kann, daß \(\mathfrak{P}_s\) schließlich wieder zur Anfangslage zurückkehrt, während \(F\) sich um ein beliebiges Vielfaches von \(4\pi\) vermehrt hat.

Läßt man die Formel (1) allgemein gelten, so ist die Art \(a\) von \(\mathfrak{P}_s\) bestimmt, sobald man sich für den Wert von \(F\) entschieden hat. Andernfalls kann man nur \emph{Polygone gerader und ungerader Art} unterscheiden. Wenn man \(\mathfrak{P}_s\) und \(F\) sich kontinuierlich ändern läßt, so tritt eine Änderung von \(a\) nur ein, wenn \(\mathfrak{P}_s\) durch eine Lage hindurchgeht, bei welcher an einer Ecke die Richtung sich umkehrt. Alsdann springt der Winkel an der Ecke von \(0\) auf \(2\pi\) oder umgekehrt, und man hat dementsprechend \(a\) um 1 zu vermehren oder zu vermindern.\footnote{Dies gilt natürlich auch für ebene Polygone.}

Man kann nun den Artbegriff noch in der Weise von der Ebene auf die Kugel zu übertragen suchen, daß man gemäß der in Nr. 5 besprochenen Einteilung (s. den mit 1. bezeichneten Fall) durch Ausschließung aller Polygone, die in einer Ecke die Richtung umkehren, das Kontinuum der sphärischen \(n\)-Ecke zum Zerfall bringt und alle Polygone, die zu demselben Teilbereich \(\mathfrak{B}\) gehören, als von gleicher Art betrachtet. Innerhalb eines solchen Teilbereichs \(\mathfrak{B}\) kann allerdings \(F\) eindeutig und stetig definiert werden, und die durch Formel (1) definierte Zahl \(a\) ist alsdann konstant. Für welchen der möglichen „Zweige“ der Funktion \(F\) man sich aber zweckmäßig entscheiden\NFolio{16}{13}, welchen Wert man also \(a\) beilegen soll, bleibt zweifelhaft. Man erhält nämlich nur zwei Teilbereiche \(\mathfrak{B}\) und \(\mathfrak{B}'\), die wie vorher die Einteilung in Polygone von gerader und ungerader Art liefern. --- Auch wenn man das Kontinuum der sphärischen Polygone dadurch zum Zerfall bringt, daß man den Fall 2. in Nr. 5 oder sogar die Fälle 1. und 2. zugleich ausschließt, können in demselben Teilbereich noch Polygone vorkommen, die Zentralprojektionen ebener Polygone sind, welche weder im Werte von \(a\) noch in dem von \(a'\) übereinstimmen. --- Es ist daher nicht möglich, allgemein den Artbegriff bei sphärischen Polygonen im Sinne von Wiener oder Heß eindeutig zu definieren.

Anders steht es, wenn man von vornherein nur bestimmte Gattungen sphärischer Polygone \(\mathfrak{P}_s\) in Betracht zieht. Hier kann es unter Umständen möglich und vorteilhaft sein, den Artbegriff eindeutig zu fixieren. Erwähnt wurde schon der Fall, daß man sich auf solche \(\mathfrak{P}_s\) beschränkt, die ganz im Innern einer Halbkugel liegen (die aber nicht für alle \(\mathfrak{P}_s\) dieselbe zu sein braucht). Hier wird man zweckmäßig die Art gleich der des entsprechenden ebenen Polygons setzen. Ein anderer Fall ist der, daß man nur mit \emph{gewöhnlichen} Polygonen operiert; dann wird \(a=1\) zu setzen sein. In beiden Fällen ist damit auf Grund von (1) auch \(F\) eindeutig definiert.

Von Wichtigkeit werden diese Festsetzungen für die Polyedertheorie, wenn es sich darum handelt, \emph{das räumliche Analagon\Sic{16-3} zum Außenwinkel} zu definieren. Der Außenwinkel gibt die \emph{Drehung der Normale} beim Übergange von einer Seite zur nächsten an und wird deshalb in Anlehnung an die Kurventheorie als (\emph{Total-} oder \emph{Äquivalent-}\footnote{Dieser Ausdruck findet sich bei W. Boy, a. a. O. p. 20.})\emph{Krümmung} der Ecke bezeichnet. Entsprechend gilt als \emph{Krümmung der räumlichen Ecke \(E\)} der \emph{sphärische Inhalt ihrer Polarecke \(E'\)}. Dieser ist aber bei allgemeiner Behandlung des Gegenstandes nur bis auf Vielfache von \(4\pi\) bestimmt. Wir betrachten zwei Fälle, in denen sich die Krümmung eindeutig fixieren läßt.

Es sei die Peripherie von \(E'\) ganz auf einer Seite einer durch den Scheitel \(O\) gehenden Ebene \(\varepsilon\) (das entsprechende sphärische Polygon \(\mathfrak{P}_s\) also ganz im Innern einer Halbkugel) gelegen. Sie schneidet dann aus einer auf dieser Seite gelegenen Parallelebene von \(\varepsilon\) ein ebenes Polygon von bestimmter Art \(a\) aus. Hier wird man, wie oben auseinandergesetzt, \(a\) als Art von \(\mathfrak{P}_s\) betrachten und erhält dann für den Inhalt von \(\mathfrak{P}_s\) oder \(E'\) und somit für die Krümmung von \(E\) den Wert
\[\varkappa=w'-n\pi+2a\pi=2a\pi-s, \tag{2}\]
\NFolio{16}{14}wo \(w'\) die Summe der Innenwinkel von \(\mathfrak{P}_s\) oder \(E'\), \(s\) die Seitensumme von \(E\) angibt. Die Zahl \(a\) bezeichnet man hier nach Heß auch als \emph{Art der Ecke \(E\) (nicht \(E'\))}.\footnote{Vgl. Brückner, V. u. V, Nr. 123.} Aus der über \(E'\) gemachten Voraussetzung ergibt sich für \(E\) die duale Eigenschaft: Die Ecke \(E\) ist \emph{konvex im Sinne von Poinsot} (sie hat nur ausspringende Winkel), und es läßt sich durch \(O\) ein Halbstrahl ziehen, der auf der inneren Seite aller Begrenzungsebenen von \(E\) liegt. Falls auch \(E'\) diese Eigenschaften besitzt (was z. B. bei regulären Ecken eintritt), so sind \(E\) und \(E'\) von gleicher Art.

Der zweite Fall, der hier betrachtet werden soll, ist der einer gewöhnlichen Ecke \(E\). Ist \(E\) überdies konvex, so ist auch \(E'\) eine gewöhnliche konvexe Ecke, und indem man die Art beider Ecken gleich 1 setzt, erhält man für die Krümmung von \(E\) den Wert \(2\pi-s\) (\(s=\) Seitensumme von \(E\)). Ist \(E\) nicht konvex, so kann man, indem man von einer gewöhnlichen konvexen Ecke \(E_1\) ausgeht, kontinuierlich und, ohne das Gebiet der gewöhnlichen Ecken zu verlassen, zu \(E\) gelangen. Es ist dann aber zweckmäßig, den Begriff der Polarecke anders zu fassen wie früher (Nr. 6). Es sei zunächst \(E'_1\) die Polarecke von \(E_1\) im früheren Sinne. Dann läßt man, während \(E_1\) sich kontinuierlich ändert, auch \(E'_1\) sich kontinuierlich und so ändern, daß die Kanten von \(E'_1\) stets senkrecht zu den Seitenflächen von \(E_1\) sind. Ist \(E_1\) in \(E\) übergegangen, so \(E'_1\) in eine Ecke \(E'\), die als Polarecke von \(E\) gelten soll. Ihr sphärischer Inhalt ist ebenfalls so zu bestimmen, daß er durch stetige Änderung aus dem von \(E_1\) hervorgeht. Alsdann wird auch in diesem Falle die Krümmung von \(E\) durch den Ausdruck \(2\pi-s\) dargestellt.

\section*{II. Die Entwicklung der Polyedertheorie.}

\textbf{8. Die Polyeder; allgemeine Definitionen.} Es sei im Raume ein System \(\mathfrak{S}\) von endlich vielen ebenen Polygonen angenommen mit folgenden Eigenschaften:
\Li{1.}{Jedes Polygon hat jede seiner Kanten mit noch einem zweiten Polygon gemein.}
\Li{2.}{Sind \(\alpha,\beta\) zwei Polygone aus \(\mathfrak{S}\), so soll es in \(\mathfrak{S}\) stets eine Reihe von Polygonen \(\alpha_0=\alpha,\alpha_1,\ldots,\alpha_n=\beta\) geben, in der jedes mit dem nächsten \emph{benachbart} ist, d. h. mit ihm wenigstens eine Kante gemein hat.}
\Li{3.}{Die durch eine Ecke \(E\) gehenden Polygone sollen nur einen \NFolio{16}{15}einzigen Zyklus bilden, in dem je zwei benachbarte eine durch \(E\) gehende Kante gemein haben.}

Ein solches System von Polygonen heißt ein \emph{(geschlossenes, kontinuierliches) Polyeder} oder \emph{Vielflach}.\footnote{Diese Definition rührt von Möbius, Leipz. Ber. (1865), p. 31 ff. = Werke 2, p. 476, und Ch. Wiener, V. u. V, p. 16, her. Die Bedingung 2. fehlt bei Wiener, 3. fehlt bei Wiener und Möbius, wird aber von beiden stillschweigend vorausgesetzt. Übrigens soll durch 3. nicht ein zufälliges Zusammenfallen zweier Ecken ausgeschlossen werden (dies geschieht erst durch 5.), nur zählen diese dann als 2 verschiedene Ecken. Natürlich kann man den Begriff Polyeder auch noch weiter fassen, indem man z. B. auch diskontinuierliche Polygone zuläßt oder die Bedingung 3. aufgibt, was auf Zulassung diskontinuierlicher Ecken hinauskommt.} Das Polyeder heißt ein \emph{gewöhnliches} oder \emph{Polyeder ohne Doppelpunkte}, wenn noch folgende Bedingungen erfüllt sind:
\Li{4.}{Die Polygone sind gewöhnliche, ein jedes begrenzt also ein bestimmtes ebenes Flächenstück (Seitenfläche des Polyeders).}
\Li{5.}{a) Ein innerer Punkt einer Seitenfläche gehört keiner andern (weder als innerer noch als Randpunkt) an.\quad b) Ein im Innern einer Kante gelegener Punkt kommt nur in zwei Seitenflächen, nämlich den durch diese Kante gehenden, vor.\quad c) Ein Eckpunkt fällt mit keinem zweiten zusammen.}

Ein \emph{gewöhnliches} Polyeder bildet eine geschlossene Fläche, die den Raum in zwei Gebiete, ein endliches (inneres) und ein unendliches (äußeres), zerlegt.\footnote{S. z. B. N. J. Lennes, Amer. J. 33 (1911), p. 37--62.} Oft wird als (gewöhnliches) Polyeder auch das endliche Raumstück bezeichnet. Zu den gewöhnlichen Polyedern gehören auch die \emph{im engeren Sinne konvexen}.

\textbf{9. Eulers Begründung einer allgemeinen Polyedertheorie.} Während die gewöhnlichen Polygone durch die Anzahl der Kanten topologisch hinlänglich gekennzeichnet sind, genügt die Angabe der Flächenzahl eines gewöhnlichen oder selbst eines konvexen gewöhnlichen\footnote{Im folgenden ist unter einem konvexen Polyeder stets ein gewöhnliches konvexes zu verstehen, wofern nicht der Zusatz „im Sinne von Poinsot“ gemacht ist.} Polyeders, vom Tetraeder abgesehen, nicht, um es topologisch vollständig zu charakterisieren. So geben die Polyeder Anlaß zu topologischen Untersuchungen, die in der ebenen Geometrie ihr Analogon nicht haben. Die Begründung einer allgemeinen Polyedertheorie in diesem Sinne, einer \emph{Morphologie der Polyeder}, erfolgte durch L. Euler in zwei den Jahren 1752/53 angehörigen Abhandlungen.\footnote{Elementa doctrinae solidorum, Novi comm. acad. sc. imp. Petropolitanae 4, p. 109--140, und Demonstratio nonnullarum insignium proprietatum, quibus solida hedris planis inclusa sunt praedita, ebenda, p. 140--160.}

\NFolio{16}{16}Euler geht auf eine \emph{Klassifizierung der Polyeder in verschiedene Arten (species)} aus, bei welcher von metrischen Unterscheidungen abgesehen wird. Was unter \emph{species} zu verstehen ist, wird nicht genauer erklärt; gemeint ist die \emph{Unterscheidung nach der Gruppierung der Begrenzungselemente}, als welche \emph{Flächen (hedrae), Kanten (acies)} und \emph{Ecken (anguli solidi)} ausdrücklich angegeben werden. Es ist also Eulers \emph{species} identisch mit dem Begriff \emph{Gattung} (Steiner) oder \emph{Typus} (Eberhard; s. Nr. 17 u. 22). Da das von den älteren Autoren allein benützte Einteilungsprinzip nach der Anzahl \(f\) der Flächen, schon bei den Pentaedern versagt, die zwei verschiedene \emph{species} (dreiseitiges Prisma, vierseitige Pyramide) aufweisen, wird eine weitere Einteilung der Polyeder gleicher Flächenzahl nach der Anzahl \(e\) der Ecken vorgenommen (Einteilung in \emph{genera}). Auch diese erweist sich sehr bald als ungenügend.\footnote{Das durch die Zahlen \(e=6,\ f=6\) bezeichnete genus ist das erste, welches zwei species enthält.} Es lag nun für Euler nahe, zur weiteren Unterscheidung die Kantenzahl \(k\) herbeizuziehen. Dabei mußte er bald bemerken, daß diese kein weiteres Einteilungsprinzip liefert, sondern durch \(e\) und \(f\) mitbestimmt ist. So wird er zunächst induktiv auf die nach ihm benannte Formel
\[e+f=k+2 \tag{3}\]
geführt, die er bereits in der ersten Abhandlung mitteilt und bei den weiteren Untersuchungen benützt, deren Beweis ihm aber erst später gelingt.

Um eine weitere Unterscheidung der Polyeder zu ermöglichen, führt Euler noch die Anzahlen \(f_3,f_4,\ldots\) der Dreiecke, Vierecke, \ldots\ ein, welche das Polyeder begrenzen, sowie die Anzahlen \(e_p\) seiner \(p\)-seitigen Ecken. Es bestehen die Relationen
\[\left\{ \begin{aligned} e_3+e_4+\cdots&=e\\ f_3+f_4+\cdots&=f \end{aligned} \right. \tag{4}\]
und
\[\left\{ \begin{aligned} 3e_3+4e_4+\cdots&=2k\\ 3f_3+4f_4+\cdots&=2k, \end{aligned} \right. \tag{5}\]
von denen die ersten unmittelbar aus der Definition, die andern aus der Bemerkung fließen, daß jeder der Ausdrücke
\[ \sum pe_p,\qquad \sum pf_p,\qquad 2k \]
die Anzahl der ebenen Winkel des Polyeders bezeichnet. Aus ihnen folgt weiter
\[\text{a) }3e\leq2k,\qquad \text{b) }3f\leq2k. \tag{6}\]
\NFolio{16}{17}Ferner ergibt sich aus ihnen für die Summe \(w\) der ebenen Winkel der Wert
\[w=2(k-f)\pi. \tag{7}\]

Die Herleitung der Relationen (4) bis (7) erfordert nicht die Herbeiziehung von (3).\footnote{Im Gegensatz zu (3) gelten natürlich die Relationen (4) bis (7) für Polyeder von beliebigem Zusammenhange. (4) und (5) werden bisweilen als \emph{Fundamentalgleichungen der Polyedertheorie} bezeichnet.} Dasselbe gilt für die Bemerkung, daß die Anzahl der Flächen (Ecken) von ungerader Kantenzahl stets gerade ist. Indem aber Euler diese Relationen mit (3) in Verbindung bringt, zieht er eine Reihe weiterer Folgerungen. So erhält er die Gleichung
\[w=(2e-4)\pi, \tag{7a}\]
welche zeigt, \emph{daß die Winkelsumme bei Polyedern wie bei ebenen Polygonen durch die Eckenzahl allein bestimmt ist}. Er schätzt diese Tatsache so hoch ein, daß er als erste Einteilung der Polyeder die nach der Eckenzahl empfiehlt.\footnote{Indessen besteht schon im vierdimensionalen Raume das Analogon nicht mehr.} Aus (3) und (6) ergeben sich für \(e\) und \(f\) die Ungleichungen
\begin{align} \text{a) }e&\leq2f-4, & \text{b) }f&\leq2e-4, \tag{8}\\ \text{a) }k&\leq3f-6, & \text{b) }k&\leq3e-6. \tag{9} \end{align}
Wird die Gleichung (3) vorausgesetzt, so sind die Ungleichungen (6a), (8a), (9a) untereinander äquivalent; ebenso (6b), (8b), (9b). Sie zeigen, daß, wenn eine der Zahlen \(e,f,k\) gegeben ist, die beiden andern zwischen bestimmten Grenzen liegen müssen.

Daß jedem so bestimmten Wertsystem \(e,f,k\) wirklich ein Polyedergenus entspricht, hat Euler nicht bewiesen, scheint es aber geglaubt zu haben. In der Tat stellen \emph{die Relationen (3) und (6) nicht nur die notwendigen, sondern} (wenn man noch Ganzzahligkeit voraussetzt) \emph{auch die hinreichenden Bedingungen dafür dar, daß konvexe Polyeder mit \(e\) Ecken, \(f\) Flächen, \(k\) Kanten existieren}.\footnote{E. Steinitz, Arch. Math. Phys. (3) 11 (1906), p. 86.} Will man nur mit den Zahlen \(e\) und \(f\) operieren, so geben die Ungleichungen (8) die notwendigen und hinreichenden Bedingungen. Dieselbe Bedeutung haben die Ungleichungen (6a), (9b) bzw. (6b), (9a) für die Zahlenpaare \(e,k\) und \(f,k\).

Aus den angeführten Beziehungen leitet Euler noch folgende Tatsachen ab: \emph{Es kann kein (konvexes) Polyeder geben, bei dem jede Fläche 6 oder mehr als 6 Seiten hat, oder bei dem durch jede Ecke 6 \NFolio{16}{18}oder mehr Kanten gehen. Es gibt kein Polyeder mit 7 Kanten, während \(k\) jeden andern Wert \(\geq6\) haben kann.}

Dies ist der Inhalt von Eulers erster Abhandlung, die zweite enthält in der Hauptsache den noch rückständigen Beweis für die Gleichung (3) und die ihr äquivalente (7a). Er wird durch Schluß von \(e-1\) auf \(e\) erbracht, indem von dem ursprünglichen Körper ein Teil so fortgeschnitten wird, daß eine Ecke verloren geht und keine hinzukommt, und nun die Änderung der Zahlen \(f,k\) bestimmt wird. Da über das Polyeder keine einschränkenden Voraussetzungen gemacht werden, so bedarf der Beweis natürlich einer Ergänzung. Um ihn ohne zu weitgehende Modifikationen zu vervollständigen, hat man sich auf \emph{konvexe} Polyeder zu beschränken. Man muß dann noch zeigen, daß der Abschneidungsprozeß so ausführbar ist, daß auch das zurückbleibende Polyeder konvex ist.

Die unter (3), (4), (5) angegebenen fünf zwischen den Zahlen \(e,f,k,e_p,f_p\) bestehenden linearen Relationen sind unabhängig. Aus ihnen leiten A. M. Legendre\footnote{Éléments de géométrie, 8. éd. 1809.} und E. Catalan\footnote{J. éc. polyt. 24 (1865), p. 1--71.} noch andere her, die sich einfach interpretieren lassen. Die Elimination von \(e,f,k\) ergibt die beiden Gleichungen
\[3e_3+4e_4+\cdots=3f_3+4f_4+\cdots \tag{10}\]
\[e_3+f_3=8+(e_5+f_5)+2(e_6+f_6)+3(e_7+f_7).\Sic{16-4} \tag{11}\]

Die zweite zeigt, \emph{daß bei einem (konvexen) Polyeder Dreiecke und dreikantige Ecken nicht zugleich fehlen können}, sondern insgesamt wenigstens 8 vorhanden sein müssen. Ähnlich ergeben sich noch die Gleichungen
\[\left\{ \begin{aligned} \text{a) }3e_3+2e_2\Sic{16-5}+e_5 &=12+2f_4+4f_5+6f_6+\cdots\\ &\quad+e_7+2e_8+3e_9+\cdots\\ \text{b) }3f_3+2f_2\Sic{16-6}+f_5 &=12+2e_4+4e_5+6e_6+\cdots\\ &\quad+f_7+2f_8+3f_9+\cdots \end{aligned} \right. \tag{12}\]
und
\[\left\{ \begin{aligned} \text{a) }4e_3+2e_4+f_3 &=20+2f_4+5f_5+8f_6+\cdots\\ &\quad+2e_6+4e_7+\cdots\\ \text{b) }4f_3+2f_4+e_3 &=20+2e_4+5e_5+8e_6+\cdots\\ &\quad+2f_6+4f_7+\cdots \end{aligned} \right. \tag{13}\]
die ebenfalls durch die aus ihnen folgenden, zum Teil schon bei Euler vorkommenden, Ungleichungen \(3e_3+2e_2\Sic{16-7}+e_5\geq12\) usw. von Interesse sind. Bestehen nun auch zwischen den Zahlen \(e,f,k,e_p,f_p\) keine \NFolio{16}{19}weiteren unabhängigen \emph{linearen} Beziehungen, so gehören doch nicht zu jedem positiven Lösungssystem jener Gleichungen auch wirklich Polyeder. Diese Bemerkung veranlaßt Catalan, weitere Bedingungen aufzusuchen. Er findet durch einfache Überlegungen u. a. noch die folgenden:
\[ f_p^2-(p+1)f_p+e\geq0,\qquad f_p^2-2(p+1)f_p+2k\geq0, \]
merkt aber wohl, daß die Aufstellung von Bedingungen, die auch hinreichen, ein schwieriges Problem ist. Erst V. Eberhard gelang es, hier einen wesentlichen Schritt vorwärts zu tun (Nr. 35). Dabei ist noch zu bemerken, daß Catalan sich ausdrücklich auf konvexe Polyeder beschränkt, und daß die angegebenen Ungleichungen bei nicht konvexen, auch wenn sie einfachen Zusammenhangs sind, nicht erfüllt zu sein brauchen.

\textbf{10. Zur Geschichte des Eulerschen Polyedersatzes.} Daß schon R. Descartes etwa hundert Jahre vor Euler die Gleichung (3) gefunden und bewiesen hat, ist bekannt, seitdem im Jahre 1860 Prouhet die Pariser Akademie auf eine lückenhafte Abschrift aufmerksam machte, die Leibniz von Descartes' Manuskript, welches selbst verloren gegangen, genommen hat.\footnote{Vgl. insbesondere R. Baltzer, Berlin. Monatsber. d. Akad. (1861), p. 1043.} Hiernach ist Descartes auf ganz anderem Wege wie Euler zu seiner Entdeckung geführt worden, augenscheinlich ausgehend von dem Bestreben, für die Sätze über die Winkelsumme ebener Figuren Analoga im Raume zu finden. Er bemerkte bereits, daß man als \emph{Krümmung einer} (konvexen) \emph{Ecke} den \emph{sphärischen Inhalt ihrer Polarecke} anzusehen habe, und gewann, indem er die \emph{Totalkrümmung} des ganzen Polyeders, welche eine Vollkugel beträgt, gleich der Summe der Krümmungen der Ecken setzte, die Gleichung (7a). Da nämlich die Krümmung der Ecke, wenn \(s\) ihre Seitensumme bezeichnet, \(2\pi-s\) beträgt (Nr. 7, p. 14), so wird
\[ 4\pi=\sum(2\pi-s)=e\mathbin{\cdot}2\pi-\sum s=e\mathbin{\cdot}2\pi-w. \]
Aus (7a) und der von (3) unabhängigen, für beliebige Polyeder geltenden Gleichung (7) ergibt sich dann (3).

Erst seit der Wiederentdeckung des Satzes (3) durch Euler, nach dem wir ihn, wie üblich, weiterhin benennen, wurde er allgemein bekannt. Die allgemeinen Überlegungen aber, von denen Euler ausgegangen war, der Gedanke der \emph{Charakterisierung der verschiedenen Polyedertypen}, wurden auch zu seiner Zeit nicht beachtet, und es vergingen wieder hundert Jahre, bis sie wieder aufgenommen wurden.

\NFolio{16}{20}Zunächst konzentrierte sich das Interesse lediglich auf den Eulerschen Satz (3), den man sich bemühte, mit einfachen und strengeren Beweisen zu versehen. Denn es konnte nicht unbemerkt bleiben, daß der Satz nicht in voller Allgemeinheit gilt. Hiernach gehen die Bestrebungen in zwei Richtungen. Einmal handelt es sich darum, die Bedingungen für die Gültigkeit genau zu formulieren; zweitens bei Vermeidung besonderer Voraussetzungen die Formel (3) durch eine allgemeinere zu ersetzen. Was den ersten Punkt betrifft, so bedeutete es zwar eine unnötig weitgehende Beschränkung, wenn man nur konvexe Polyeder in Betracht zog. Es war das aber der einfachste Ausweg, solange der Begriff des \emph{Flächenzusammenhanges} nicht klar erfaßt war. Die Voraussetzung der Konvexität wird denn auch in vielen der späteren Beweise, wie bei A. Cauchy, ausdrücklich angegeben. Eine ausführliche und übersichtliche Zusammenstellung der verschiedenen Beweise, die er in vier Klassen einteilt, gibt M. Brückner\footnote{V. u. V., p. 60 ff. Zur ersten Klasse wird der Eulersche Induktionsbeweis gezählt und solche Beweise, die wie dieser eine Zerlegung des Polyederkörpers in einfachere, insbesondere Pyramiden benutzen. Auch das zum Eulerschen Verfahren reziproke durch Schluß von \(f-1\) auf \(f\) (s. Nr. 18) gehört hierher. Der Steinersche Beweis fällt unter die zweite, der von M. Hirsch und Legendre in die dritte Klasse. Auch den Beweis von Descartes wird man hier unterbringen müssen. Die vierte Klasse umfaßt die Beweise, welche, wie der von Cauchy und v. Staudt, direkt mit der Oberfläche operieren.}. Hier seien nur die wichtigsten hervorgehoben.

J. Steiners Beweis geht auf die Berechnung der Winkelsumme \(w\) aus.\footnote{J. f. Math. 1 (1826), p. 364 = Werke 1, p. 97. Ähnlich schon S. A. J. Lhuilier, Gergonne Ann. d. Math. 3 (1812/13), p. 169.} Wird das Polyeder auf eine Ebene projiziert, so erhält man ein von einem Polygon \(\mathfrak{P}\) umgrenztes, doppelt bedecktes Flächenstück. Die Winkelsumme \(w\) erfährt beim Projizieren keine Änderung. Berechnet man sie aber in der Projektion, indem man immer die an einer Ecke gelegenen Winkel zusammenfaßt, so erhält man, wenn \(e',e''\) die Zahl der Ecken im Innern bzw. auf dem Rande bezeichnen:
\[ w=e'\mathbin{\cdot}2\pi+2(e''-2)\pi=2(e-2)\pi, \]
also in Verbindung mit (7) die Gleichung (3).

Meier Hirsch\footnote{Sammlung geometrischer Aufgaben, 2. Teil, Berlin 1807, p. 93.} und A. M. Legendre\footnote{Éleménts\Sic{16-8} de géométrie, 8. ed. 1809, p. 228.} projizieren das Polyeder aus einem inneren Punkte auf eine diesen umgebende \emph{Einheitskugel} und bestimmen in dem so erhaltenen \emph{Kugelnetz} die \emph{Winkelsumme \(w_1\)}. Indem man immer die um eine Ecke herum gelegenen Winkel zusammenfaßt, erhält man \(w_1=e\mathbin{\cdot}2\pi\). Faßt man aber immer die zu \NFolio{16}{21}einem Polygon gehörigen Winkel zusammen, was für ein \(n\)-Eck vom sphärischen Inhalt \(F\) den Wert \(F+n\pi-2\pi\) ergibt, so erhält man
\[ w_1=\sum F+\bigl(\sum n\bigr)\pi-f\mathbin{\cdot}2\pi =4\pi+2k\pi-f\mathbin{\cdot}2\pi =(2+k-f)2\pi \]
und durch Gleichsetzen beider Werte die Formel (3).

A. Cauchy\footnote{J. éc. polyt. 16 (1812), p. 76 ff.} führt den Satz auf den folgenden zurück: \emph{Zwischen den Anzahlen \(e,k,f\) der Ecken, Kanten und Flächenstücke, die man durch Zerlegen eines ebenen Polygons in \(f\) Teilpolygone erhält, besteht die Beziehung}\footnote{Auch Lhuilier beweist a. a. O. diese Formel, und zwar durch Berechnung der Winkelsumme aller Teilpolygone.}
\[ e-k+f=1. \]

Der Beweis wird durch sukzessiven Aufbau des Netzes geführt, indem von einem beliebigen Teilpolygon ausgegangen, an dieses ein zweites gelegt wird usf., wobei der Wert des Ausdruckes \(e-k+f\), der im Anfange \(=1\) ist, sich nicht ändert. Dabei ist darauf zu achten, daß bei jeder Anfügung das erhaltene Netz immer nur \emph{eine} Berandung aufweist. Daß es stets möglich ist, diese Vorschrift zu befolgen, wird nicht bewiesen. Auch in vielen späteren Untersuchungen trifft man dieselbe Lücke. Daß Vorsicht nötig ist, zeigt der Umstand, daß Cauchy auch beim Beweise der analogen Relation für den Raum:
\[ e-k+f-r=1, \]
die für ein in \(r\) \emph{räumliche Zellen} eingeteiltes kugelartiges Polyeder gilt, dieselbe Möglichkeit postuliert, die aber hier nicht immer besteht.

v. Staudt gibt in seiner Geometrie der Lage (1847) § 4 zuerst einen Beweis, der sich direkt auf die Voraussetzung stützt, daß jeder geschlossene Schnitt die Polyederfläche zerstückt. Man denke sich die sämtlichen Kanten in zwei Systeme \(\mathfrak K_1,\mathfrak K_2\) eingeteilt. Die Kanten aus \(\mathfrak K_1\) betrachte man als Verbindungen zwischen den Ecken, die aus \(\mathfrak K_2\) als Verbindungen zwischen den Flächen. Wenn dann das Kantensystem \(\mathfrak K_1\) gerade ausreicht, um alle Ecken miteinander in Zusammenhang zu bringen, so reicht auch \(\mathfrak K_2\) gerade hin, um die Verbindung aller Flächen zu vermitteln; denn für das eine wie für das andere ist notwendig, daß sich aus den Kanten von \(\mathfrak K_1\) noch kein geschlossenes Polygon bilden läßt, dagegen die Hinzunahme einer weiteren Kante zu einem solchen führt. Dann besteht aber \(\mathfrak K_1\) aus \(e-1\), \(\mathfrak K_2\) aus \(f-1\) Kanten, und es wird
\[ k=(e-1)+(f-1)=e+f-2. \]

\textbf{11. Der verallgemeinerte Eulersche Satz. Elemente der Analysis situs.} Die Kritik des Eulerschen Satzes setzt zu Anfang des \NFolio{16}{22}vorigen Jahrhunderts mit S. A. J. Lhuilier ein. Naturgemäß war vorerst die Auffassung eines Polyeders als eines von ebenen Flächenstücken begrenzten \emph{Körpers} vorherrschend. Demgemäß soll auch hier zunächst von einem polyedrischen Körper \(K\) die Rede sein, wobei vorausgesetzt wird, daß die Oberfläche den Bedingungen 1. bis 5. aus Nr. 8 genügt, also ein gewöhnliches Polyeder darstellt. Nennt man einen solchen Körper \emph{kugelartig}, wenn jede in seinem Innern verlaufende geschlossene Linie sich daselbst auf einen Punkt zusammenziehen läßt, so kann man sagen, daß für die kugelartigen Polyeder, und nur für diese der Eulersche Satz (3) gilt. Die Zahl \(c=e-k+f\), welche auch \emph{Charakteristik} genannt wird (III A B 3 (Dehn-Heegaard), p. 195), hat also hier den Wert 2. Es sei nun \(K\) ein beliebiger polyedrischer Körper, \(K_1\) ein kugelartiger. Wenn dann \(K_1\) ein Teil von \(K\) ist und auch die Oberfläche von \(K_1\) im Innern von \(K\) liegt bis auf zwei vollständig getrennt liegende Teile, deren jeder von einem doppelpunktslosen Raumpolygon begrenzt ist und der Oberfläche von \(K\) angehört, so bleibt, wenn man \(K_1\) von \(K\) fortnimmt, ein polyedrischer Körper \(K-K_1\) zurück. Indem man sich \(K_1\) in langgestreckter Form vorstellt, kann man sagen, daß \(K-K_1\) durch Ausführung einer \emph{kanalartigen Durchbohrung} aus \(K\) hervorgeht. \emph{Eine solche Durchbohrung vermindert die Charakteristik um 2.} Läßt sich der Körper \(K\) aus einem kugelartigen Polyeder mittels \(p\) Durchbohrungen ableiten, oder hat er, kurz gesprochen, \(p\) Kanäle, so wird seine Charakteristik \(c=2-2p\). Diese Formel rührt von Lhuilier her.\footnote{Gergonne, Ann. d. Math. 3 (1812/13), p. 169.} Von Wichtigkeit ist, daß man jeden polyedrischen Körper auf diese Weise aus einem kugelartigen herleiten kann. Dies ist zwar auf verschiedene Weise möglich; immer aber wird die Abzählung dieselbe Zahl \(p\) von Kanälen liefern, die ja \(=1-\frac c2\), also durch die von der Entstehung von \(K\) unabhängige Zahl \(c\) gegeben ist.\footnote{Aus diesem Grunde erscheint die von J. B. Listing u. a. an Lhuilier geübte Kritik zum großen Teil unberechtigt. Wegen der Literatur über das hier in Betracht kommende Gebiet sei wieder auf Brückner, V. u. V., p. 62 ff., verwiesen.} Übrigens treten ganz ähnliche Auffassungen wie die Lhuiliers auch in neuerer Zeit wieder auf, und seine Darstellung des Körpers \(K\) als einer „\emph{Kugel mit \(p\) Kanälen}“ ist nicht wesentlich verschieden von der Kleinschen als einer „\emph{Kugel mit \(p\) Henkeln}“.\footnote{Dies tritt besonders deutlich hervor, wenn man den Euklidischen Raum durch Hinzunahme eines unendlich fernen Punktes zu einem geschlossenen macht. Dieser wird durch die Oberfläche von \(K\) in zwei Teile \(K\) und \(\overline K\) zerlegt, die im Sinne der Analysis situs gleichwertig sind. Ist \(K\) kugelartig, so auch \(\overline K\). Das Bohren eines Kanals durch den einen Körper bedeutet das Ansetzen eines Henkels an den andern.} Die Zahl \(p\) heißt das Geschlecht des Polyeders.\footnote{A. Clebsch, J. f. Math. 64 (1865).}

\NFolio{16}{23}Lhuilier gibt noch eine andere Erweiterung der Eulerschen Gleichung an, indem er auch zuläßt, daß die Seitenflächen von \emph{mehreren} einander nicht schneidenden gewöhnlichen Polygonen begrenzt werden. Eine solche Seitenfläche kann man erhalten, indem man aus dem von dem äußeren Polygon begrenzten Flächenstück die von je einem inneren begrenzten ausschneidet. Ist \(l\) die Gesamtzahl der in den sämtlichen Seitenflächen auftretenden „Löcher“, so ist
\[ c=2-2p+l. \]

Es wird auch der Fall betrachtet, daß der Körper \emph{Höhlungen} enthält, und so als allgemeinste Formel \(c=2+2h-2p+l\) angegeben, wo \(h\) die Anzahl der Höhlungen bezeichnet, die stillschweigend kugelartig angenommen sind. Indessen wird dieser Fall einfacher und in allgemeinster Form erledigt, wenn man die Oberfläche in Betracht zieht, die hier \emph{diskontinuierlich} ist. Die Charakteristik der gesamten Oberfläche ist dann gleich der Summe der Charakteristiken der einzelnen Teile, in welche sie zerfällt. --- Im folgenden sollen diskontinuierliche Polyeder und auch diskontinuierliche Flächenpolygone wieder ausgeschlossen sein.

Wird statt des polyedrischen Körpers die Polyederfläche in Betracht gezogen, so ergibt sich als Bedingung für ein Eulersches, d. h. der Gleichung (3) genügendes Polyeder, daß es durch jedes aus seinen Kanten gebildete gewöhnliche (im allgemeinen räumliche) Polygon in zwei Teile zerschnitten wird. Um die Betrachtung nicht unnötig einzuschränken, können wir hier die Bedingung 5. aus Nr. 8 aufgeben; d. h. wir lassen auch außergewöhnliche Polyeder zu, halten aber daran fest, daß die Seitenflächen gewöhnliche Polygone sein sollen. Es sollen ferner neben \emph{geschlossenen} Polyedern auch \emph{berandete} berücksichtigt werden. Dazu haben wir die Bedingung 1. dahin zu modifizieren, daß wir neben Kanten, die zu zwei Flächen gehören (\emph{innere Kanten}), auch solche mit nur einer Fläche (\emph{Randkanten}) zulassen. Dementsprechend ist 3. dahin abzuändern, daß nur verlangt wird, es sollen die zu einer Ecke gehörigen Flächen ein System bilden, innerhalb dessen man von einer zu jeder andern, immer nur zu benachbarten fortschreitend, gelangen kann. Wir haben dann \emph{innere} und \emph{Randecken} zu unterscheiden. Die Randelemente bilden eine Anzahl gewöhnlicher Polygone ohne gemeinsame Punkte (\emph{Randpolygone oder} \NFolio{16}{24}\emph{Ränder}). Die beiden Teile, in die ein Eulersches Polyeder durch ein Polygon zerschnitten wird, sind Polyeder mit \emph{einem} Rand und der Charakteristik 1. Ein solches Polyeder wird auch als \emph{Elementarpolyeder} oder \emph{Elementarfläche} bezeichnet (III A B 3 (Dehn-Heegaard), p. 160) und heißt nach Riemann \emph{einfach zusammenhängend}, weil es durch jeden \emph{Querschnitt} --- worunter hier ein \emph{doppelpunktsloser Streckenzug} verstanden werden soll, \emph{der bis auf seine zum Rande gehörigen Endpunkte im Innern verläuft} --- in zwei Teile zerspalten wird. Ein Polyeder mit \(r\) Rändern kann durch Einfügung von \(r\) Elementarpolyedern in ein geschlossenes verwandelt werden; dabei wächst die Charakteristik um \(r\).

Bezeichnet \(c\) die Charakteristik, \(r\) die Zahl der Ränder eines Polyeders (die natürlich beim geschlossenen \(=0\) zu setzen ist), und wird
\[c=2-g \tag{14}\]
\[g=d+r \tag{15}\]
gesetzt, so sind die ganzen Zahlen \(d\) und \(r\) (also auch \(g\)) stets \(\geq0\). \emph{Es entsprechen} aber auch \emph{jedem Paare ganzer nicht negativer Zahlen \(d,r\) Polyeder.} Wird eine Polyederfläche durch Strecken in eine Anzahl gewöhnlicher Polygone zerlegt oder allgemeiner durch eine Elementarfläche ersetzt, so erfahren die Zahlen \(d,r\) (somit auch \(c,g\)) keine Änderung. Die Zahl \(g\) heißt die \emph{Grundzahl}\footnote{C. Neumann, Theorie der Abelschen Integrale, Leipzig 1865.} des Polyeders oder auch \emph{\Example{88}Zusammenhangszahl}\footnote{F. Klein, Math. Ann. 7 (1874), p. 550. Damit stimmt Riemanns „\emph{Zusammenhang}“ bei berandeten Flächen überein, während er bei geschlossenen um 1 größer ist.}. Sie ist nämlich bei einem berandeten Polyeder \(\geq1\) und nur dann \(=1\), wenn dieses einfach zusammenhängend ist, und wird andernfalls, wenn man das Polyeder durch Ausführung eines nicht zerstückenden Querschnitts in ein neues verwandelt, um 1 vermindert, so daß im ganzen \(g-1\), aber nicht mehr, nicht zerstückende Querschnitte nacheinander ausgeführt werden können.

C. Jordan\footnote{J. f. Math. 66 (1866), p. 86.} teilt die Polyeder nach den Werten von \(d\) und \(r\) in \emph{Klassen} ein, berücksichtigt aber nur \emph{zweiseitige} Polyeder. \(d\) ist dann stets gerade (\(\geq0\)); \(\frac d2=p\) stellt, wenn es sich um ein gewöhnliches geschlossenes Polyeder handelt, die Zahl der Kanäle des Polyederkörpers (s. oben) dar, wird aber auch bei den hier betrachteten berandeten Polyedern als das Geschlecht bezeichnet. \(p\) ist zugleich eine \NFolio{16}{25}obere Schranke für die Anzahl der einander nicht schneidenden doppelpunktslosen ganz im Innern der Fläche verlaufenden Kantenpolygone, längs deren man die Fläche zerschneiden kann, ohne daß sie zerfällt. Damit wirklich \(p\) solche Polygone vorhanden sind, ist es eventuell erforderlich, die ursprünglichen Polyederflächen in kleinere Polygone zu zerlegen. Es ist ferner (eventuell nach einer ebensolchen Umformung) möglich, das Polyeder durch \(p+1\) solche Polygone in zwei Polyeder vom Geschlecht 0 zu zerlegen, deren jedes \(p+1\) Ränder besitzt. Ein solches Polyeder kann aus einem Eulerschen durch Ausschaltung von \(p+1\) getrennt liegenden Elementarflächen erhalten werden und wird von Möbius\footnote{Leipzig. Ber. d. Kgl. sächs. Ges. d. Wiss. 15 (1863), p. 18--57 \(=\) Werke 2, p. 433--471.} als \emph{Grundform \((p+1)\)-ter Klasse} bezeichnet. Möbius geht von diesen Grundformen aus, um aus ihnen die Polyeder der verschiedenen Klassen zusammenzusetzen.

Bei \emph{einseitigen} Polyedern (Nr. 12) kann \(d\) jede natürliche Zahl sein. Berücksichtigt man auch diese Polyeder, so rechnet man zwei Polyeder zu derselben Klasse, wenn sie in den Zahlen \(r\) und \(d\) übereinstimmen und beide einseitig oder beide zweiseitig sind. In allen Klassen, mit Ausnahme der geschlossenen einseitigen, gibt es gewöhnliche (doppelpunktslose) Polyeder. Dagegen sind \emph{geschlossene einseitige Polyeder im Euklidischen Raume ohne Doppelpunkte nicht möglich.} Wohl aber gibt es unter ihnen, und zwar für jeden Wert von \(d=g\), singularitätenfreie, d. h. solche, bei denen nicht nur alle Polygone, sondern auch alle Ecken gewöhnliche sind.\footnote{W. Boy, Über die Curva integra und die Topologie geschlossener Flächen, Diss. Göttingen 1901.} Im projektiven Raume gibt es doppelpunktslose geschlossene einseitige Polyeder für jeden ungeraden, aber für keinen geraden Wert von \(d=g\).

Die Gleichung (14) stellt den verallgemeinerten Eulerschen Satz dar. Aus ihr ergibt sich leicht für den Fall, daß alle Flächen Dreiecke sind, was man durch Zerlegung der ursprünglichen Flächen stets bewirken kann,
\[ f=2e'+e''+2g-4, \]
wo \(e'\) die Anzahl der inneren Ecken, \(e''\) die der Randecken bezeichnet.\footnote{J. K. Becker, Ztschr. Math. Phys. 14 (1869), p. 337.} Zwei Polyeder derselben Klasse lassen sich stets durch Zerlegung in Dreiecke in isomorphe Polyeder (Nr. 22) überführen. Indem man dann je zwei entsprechende Dreiecke affin aufeinander abbildet, hat man eine \emph{eindeutige} und \emph{stetige} Beziehung der beiden Flächen erreicht. \emph{Die Polyeder derselben Klasse sind daher im Sinne der Analysis\NFolio{16}{26} situs äquivalent (homöomorph).} Hierin liegt die Bedeutung der Klasseneinteilung.\footnote{Wegen weiterer Ausführungen s. III A B 3, (Dehn-Heegaard), p. 189--204.}

\textbf{12. Einseitige Polyeder.}

1. \emph{Die Seite.} --- Die Umgebung eines Punktes \(P\) einer Fläche, insbesondere einer Ebene, wird durch die Fläche selbst in zwei Teile zerlegt, welche \emph{die beiden Seiten an der Stelle \(P\)} repräsentieren. In vielen Fällen lassen sich aber längs der ganzen Fläche zwei Seiten unterscheiden; z. B. immer dann, wenn die Fläche den ganzen Raum in zwei Gebiete \(\mathfrak G_1,\mathfrak G_2\) zerlegt, wie es bei einem gewöhnlichen geschlossenen Polyeder, oder bei einer Ebene, oder bei einer Fläche der Fall ist, die sich aus zwei von derselben Geraden ausgehenden Halbebenen zusammensetzt. Jeder kontinuierliche Weg, der auf einer solchen Fläche zwei Punkte \(P,Q\) verbindet, führt dann jede der beiden Seiten an der Stelle \(P\) in eine bestimmte Seite an der Stelle \(Q\) über, worunter die Seite zu verstehen ist, die zu demselben Gebiete \(\mathfrak G_1\) oder \(\mathfrak G_2\) gehört. Sind nun \(\alpha\) und \(\beta\) zwei gewöhnliche ebene Polygonflächen, welche eine Kante \(a\) gemein haben, so wird innerhalb der \(\alpha\) enthaltenden Ebene durch die Gerade \(a\) eine Halbebene \(\alpha'\) begrenzt, welche das an der Kante \(a\) gelegene innere Ufer (aber nicht notwendig die ganze Fläche \(\alpha\)) enthält. In gleicher Weise wird durch \(a\) in der \(\beta\) enthaltenden Ebene eine Halbebene \(\beta'\) definiert. Ein von \(\alpha\) über die Kante \(a\) nach \(\beta\) führender Weg führt dann auch jede der beiden Seiten von \(\alpha\) in eine bestimmte Seite von \(\beta\) über, wobei die Zuordnung der Seiten von \(\alpha\) und \(\beta\) durch die von \(\alpha'\) und \(\beta'\) gegeben sein soll. Durch diese Festsetzungen ist auch erklärt, wie bei einem aus gewöhnlichen Polygonen zusammengesetzten Polyeder \(\mathfrak P\) die \emph{Fortsetzung der Seite längs eines Weges} \(\alpha_0,a_1,\alpha_1,a_2,\ldots,a_n,\alpha_n\) zu verstehen ist, wenn \(\alpha_{i-1},\alpha_i\) Flächen von \(\mathfrak P\) sind, welche durch die Kante \(a_i\) verbunden werden. Ist der Weg geschlossen, also \(\alpha_n=\alpha_0\), so führt der Weg entweder zur Ausgangsseite zurück oder auf die andere Seite von \(\alpha_0\). Führen alle geschlossenen Wege auf \(\mathfrak P\) zur Ausgangsseite zurück, so kann man längs des ganzen Polyeders zwei Seiten unterscheiden; das Polyeder heißt dann \emph{zweiseitig}, andernfalls \emph{einseitig}.

2. \emph{Die Indikatrix.} --- An einem gewöhnlichen oder außergewöhnlichen Polygon sind zwei \emph{Indikatrizen (Umlaufssinne)} unterscheidbar. Ist \(a\) eine Kante des Polygons mit den Ecken \(A,B\), so ist die Indikatrix bestimmt, wenn angegeben wird, ob \(a\) im Sinne \(AB\) oder \(BA\) zu durchlaufen ist. Ist \(\beta\) ein zweites die Kante \(a\) enthaltendes Polygon, so werde festgesetzt, daß ein von \(\alpha\) über \(a\) nach \(\beta\) führender \NFolio{16}{27}Weg die Indikatrix \(AB\) (\(BA\)) von \(\alpha\) in die Indikatrix \(BA\) (\(AB\)) von \(\beta\) überführt (\emph{Kantengesetz von Möbius}). Setzt man in dieser Weise auf einem beliebigen Polyeder die Indikatrix längs eines geschlossenen Weges fort, so gelangt man entweder zur Ausgangsindikatrix oder zur entgegengesetzten. Führen alle geschlossenen Wege zur Ausgangsindikatrix zurück, so kann man für das ganze Polyeder \emph{zwei Indikatrizen} unterscheiden; andernfalls hat man ein \emph{Polyeder mit umkehrbarer Indikatrix}.

3. \emph{Die Beziehung zwischen Seite und Indikatrix im Euklidischen Raum.} --- Bei der Erklärung der Begriffe \emph{Indikatrix} und \emph{Fortsetzung der Indikatrix} wurde lediglich auf die Fläche Bezug genommen, dagegen stellt der Begriff \emph{Seite}, welcher unabhängig von der Indikatrix erklärt wurde, eine \emph{Beziehung der Fläche zum umgebenden Raum} dar. \emph{Zwischen Indikatrix und Seite besteht aber im Euklidischen} (ebenso im \emph{projektiven}) \emph{Raume ein einfacher Zusammenhang}, dem es zuzuschreiben ist, daß beide Begriffe zumeist als im wesentlichen identisch angesehen werden. Indem man einem ebenen Polygon eine Indikatrix erteilt, hat man zugleich seiner Ebene einen bestimmten Drehungssinn zugewiesen. Man kann nun etwa festsetzen: \emph{es soll jedem Drehungssinn der Ebene diejenige Seite zugeordnet werden, von welcher aus betrachtet er mit dem Drehungssinn des Uhrzeigers übereinstimmt}, und kann dann zeigen, daß ein Weg, der eine bestimmte Seite einer Polyederfläche \(\alpha\) mit einer bestimmten Seite einer andern verknüpft, zugleich die den Seiten zugeordneten Indikatrizen ineinander überführt. Dabei beruft man sich aber auf die Anschauung. Der logische Weg ist der umgekehrte. Mittels der Axiome (eines geeigneten Axiomsystems) ist zunächst nachzuweisen, daß für jede Ebene eine solche Zuordnung zwischen den beiden Seiten und den beiden Indikatrizen getroffen werden kann, daß der eben angeführte Satz besteht. Auf Grund dieses Satzes kann man dann überhaupt erst zwei entgegengesetzte Drehungssinne oder \emph{Raumorientierungen (Indikatrizen des Raumes)} unterscheiden. --- Die Beziehung zwischen Seite und Indikatrix zeigt, daß \emph{im Euklidischen Raume} die einseitigen Flächen mit denen von umkehrbarer Indikatrix identisch sind. Dies gilt jedoch nicht für beliebige dreidimensionale Mannigfaltigkeiten. (Weiteres Nr. 36.)

A. F. Möbius erkannte zuerst die Existenz einseitiger Flächen und die Beziehung zwischen Seite und Indikatrix (1858)\footnote{Über die Bestimmung des Inhalts eines Polyeders, Leipz. Verh. d. Kgl. Sächs. Ges. d. Wiss. 17 (1865), p. 31 \(=\) Werke 2, p. 473, und Nachlaß, Werke 2, p. 519. --- P. Stäckel fand Math. Ann. 52 (1899), p. 598, daß auch J. B. Listing 1858 in den (nachgelassenen) Vorarbeiten zum Census räumlicher Komplexe, ebenso in diesem selbst (Gött. 1862, p. 12) solche Flächen erwähnt.}, während \NFolio{16}{28}W. Dyck zuerst auf die Notwendigkeit hinwies, beide Begriffe auseinanderzuhalten.\footnote{„Diese letztere Eigenschaft (die Ein- bzw. Zweiseitigkeit) ist indessen --- wie ich bei anderer Gelegenheit ausführen will --- nur eine Lageneigenschaft der Fläche in unserem dreidimensionalen Raum, und sie kann verloren gehn, sofern wir von dieser Lage absehen.“ Math. Ann. 32 (1888), p. 474, Fußnote.}

Denkt man sich auf die eine Seite einer Fläche eines einseitigen Polyeders \(\mathfrak P\) eine kongruente Fläche aufgelegt, und setzt man diese Belegung von Fläche zu Fläche weitergehend fort, so erhält man ein neues zusammenhängendes Polyeder \(\mathfrak P'\), welches das ursprüngliche überall auf beiden Seiten bedeckt und zweiseitig ist, da man die auf \(\mathfrak P\) aufliegende Seite von der andern unterscheiden kann. \(\mathfrak P'\) hat noch die Eigenschaft, daß seine Punkte paarweise zusammenfallen, ein Umstand, der irrelevant ist, wenn wir nur den Typus ins Auge fassen. \emph{Jedem einseitigen Typus wird so ein bestimmter zweiseitiger von doppelter Zahl der Ecken, Kanten, Flächen und Ränder zugeordnet.} Daraus ist weiter zu ersehen, \emph{daß auch} bei der in Nr. 11 besprochenen Klasseneinteilung der Polyeder \emph{jeder einseitigen Klasse \((d,r)\) eine bestimmte zweiseitige \((d'=2d-2,r'=2r)\) entspricht.}

Beispiele:

1. Verbindet man \(n\) beliebige Raumpunkte \(1,2,\ldots,n\) zyklisch zu einem \emph{Dreiecksband} \(123,\allowbreak\ 234,\allowbreak\ 345,\allowbreak\ldots,\allowbreak\ n-1\,n\,1,\allowbreak\ n\,1\,2\), so ist bei ungeradem \(n\) das Kantengesetz nicht durchweg erfüllbar. Von der Indikatrix \(123\) ausgehend und dem Gesetze folgend, erhält man \(432,\allowbreak\ 345,\allowbreak\ 654,\allowbreak\ldots\) und gelangt schließlich zu \(321\). \emph{Das einseitige Dreiecksband besitzt einen einzigen Rand}
\[ 1\quad3\quad5\quad\ldots\quad n-2\quad n\quad2\quad4\quad\ldots\quad n-1\quad1. \]
Nimmt man noch einen Punkt 0 an und verbindet diesen mit jeder Randkante durch ein Dreieck, so erhält man ein \emph{geschlossenes einseitiges Polyeder}. Der kleinste in Betracht kommende Wert von \(n\) ist 5. Hier hat man ein Polyeder \(\mathfrak P\) mit 10 Dreiecken\footnote{A. F. Möbius, Werke 2, p. 482.}
\[ \begin{array}{ccccc} 123&234&345&451&512\\ 013&035&052&024&041. \end{array} \]

Alle 15 Verbindungsstrecken der 6 Ecken sind Kanten von \(\mathfrak P\). Die 20 verbindenden Dreiecke gruppieren sich zu 10 Gegenpaaren; ein Dreieck aus jedem Paare ist Fläche von \(\mathfrak P\), die übrigen 10 Dreiecke bilden ein Polyeder \(\mathfrak P_1\) von demselben Typus.\footnote{C. Reinhardt, Leipz. Ber. d. Kgl. sächs. Ges. d. Wiss. (1885), p. 114.} An jeder Ecke von \(\mathfrak P\) liegen 5 Dreiecke, die übrigen 5 bilden ein einseitiges Band.

\NFolio{16}{29}Der durch den \emph{Verdoppelungsprozeß} aus \(\mathfrak P\) gewonnene Typus \(\mathfrak P'\) ist der des \emph{regulären Ikosaeders}, wie man erkennt, wenn man bei diesem eine Ecke mit 0, die ihr benachbarten in ihrer zyklischen Folge mit \(1,3,5,2,4\), jede der übrigen mit derselben Ziffer wie die ihr diametral gegenüberliegende bezeichnet.

2. Die 8 Flächen des regulären Oktaeders verteilen sich in zwei Gruppen so, daß benachbarte verschiedenen Gruppen angehören. Läßt man die eine Gruppe fort und fügt man die drei Quadrate, die sich aus den Oktaederecken bilden lassen, hinzu, so hat man ein \emph{einseitiges Heptaeder}.\footnote{C. Reinhardt, a. a. O. p. 107. Wie F. Klein bemerkt, zeigt dieses Polyeder eine gewisse Verwandtschaft mit der Steinerschen Fläche. --- Wegen der folgenden Ausführungen vgl. E. Steinitz, J. f. Math. 130 (1906), p. 281.} Dieses ist isomorph zu der Einteilung, welche in der projektiven Ebene durch die Geraden eines vollständigen Vierseits hervorgerufen wird, und kann so auf die Ebene abgebildet werden, daß die Beziehung in den einzelnen 7 Teilen kollinear wird. Die Doppelbelegung des Heptaeders ist isormoph\Sic{16-9} zum Kubooktaeder, das man aus einem Würfel erhält, indem man seine Ecken bis zu den Kantenmitten abschneidet. Wird die Kante des Kubooktaeders gleich der des Heptaeders angenommen, so sind die entsprechenden Flächen sogar kongruent. Man kann daher das Kubooktaeder, indem man es längs gewisser Kanten aufschneidet, in bestimmter Weise zusammenfaltet und endlich wieder in denselben Punkten zusammenheftet, die vorher durch den Schnitt getrennt wurden, zur Doppelfläche eines Heptaeders umgestalten, ohne Gestalt oder Größe der Einzelflächen zu ändern.

\textbf{13. Volumen- und Artbestimmung bei Polyedern.} Im orientierten Raume können \emph{positive} und \emph{negative Tetraeder} unterschieden werden. Das Tetraeder \(ABCD\) gilt als positiv, wenn die Ecke \(A\) auf derjenigen Seite der Ebene \(BCD\) liegt, die in der Raumorientierung dem durch die Reihenfolge \(BCD\) gekennzeichneten Drehungssinn der Ebene zugeordnet ist und auch die positive Seite der orientierten Ebene heißt. Eine ungerade Permutation von \(ABCD\) kehrt das Vorzeichen um.

Es sei \(\mathfrak P\) ein beliebiges, aus gewöhnlichen oder außergewöhnlichen Polygonen zusammengesetztes Polyeder. Von einer Festsetzung des inneren Ufers bei diesen Polygonen sei zunächst Abstand genommen. \(\mathfrak P\) hat eine bestimmte Charakteristik \(c=e-k+f\) und, wenn wir wie in Nr. 11 auch berandete Polyeder zulassen, auch eine bestimmte Ränderzahl \(r\). Endlich kann auch durch Versuche festgestellt\NFolio{16}{30} werden, ob es möglich ist, jedem Polygon einen solchen Umlaufssinn zu erteilen, daß das Möbiussche Kantengesetz erfüllt ist, oder ob es unerfüllbar ist. Das Polyeder kann daher in eine bestimmte Klasse der in Nr. 11 besprochenen Einteilung eingereiht werden. --- Es sei nun \(\mathfrak P\) geschlossen und das Kantengesetz erfüllbar. Man erteilt dann \(\mathfrak P\) eine bestimmte Indikatrix, indem man einem Polygon eine solche gibt, wonach die Indikatrizen sämtlicher Polygone vermöge des Kantengesetzes mitgegeben sind. Ist \(O\) ein beliebiger Punkt im Raume, \(\alpha\) eine Polyederebene, \(A_1A_2\ldots A_n\) das in \(\alpha\) gelegene Polygon, seiner Indikatrix entsprechend aufgeschrieben, \(P\) ein beliebiger Punkt in \(\alpha\), so haben im orientierten Raume die Tetraeder \(OPA_1A_2, OPA_2A_3,\ldots,OPA_nA_1\) auch dem Vorzeichen nach bestimmte Volumina. Ihre Summe ist von der Wahl von \(P\) unabhängig und werde \(=(O\alpha)\) gesetzt. Ferner ist die über alle Polyederebenen \(\alpha\) erstreckte Summe \(\sum(O\alpha)\) von der Wahl des Punktes \(O\) unabhängig. Sie stellt das Volumen \(V\) des Polyeders \(\mathfrak P\) dar.\footnote{A. F. Möbius, Leipz. Ber. 17 (1865) \(=\) Werke 2, p. 491 ff. Auch hier wie in der Ebene gibt Möbius noch die duale Bestimmungsweise des Inhalts.} Eine Umkehrung der Indikatrix von \(\mathfrak P\) oder der Raumorientierung bewirkt natürlich nur einen Wechsel des Vorzeichens von \(V\).

Es möge jetzt an den Polygonen von \(\mathfrak P\) ein inneres und äußeres Ufer unterschieden und das in dieser Weise näher fixierte Polyeder \(\mathfrak P\) mit \(\overline{\mathfrak P}\) bezeichnet werden. Bei der Allgemeinheit des hier zugrunde gelegten Polyederbegriffs ist die Festsetzung des inneren Ufers bei jedem einzelnen Polygon durchaus willkürlich, so daß aus \(\mathfrak P\) \(2^f\) verschiedene \(\overline{\mathfrak P}\) abgeleitet werden können. Der Inhalt jedes Polygons von \(\overline{\mathfrak P}\) kann nach der Möbiusschen \emph{Koeffizientenregel} (Nr. 3) berechnet werden, die Summe dieser Inhalte ist die \emph{Oberfläche} von \(\overline{\mathfrak P}\). Dies gilt übrigens auch, wenn \(\overline{\mathfrak P}\) berandet ist oder eine umkehrbare Indikatrix hat.\footnote{Es liegt bei diesem allgemeinen Polyederbegriff kein Anlaß vor, die Oberfläche einseitiger Polyeder \(=0\) zu setzen, wenn dies auch beim Volumen, sofern man überhaupt von einem solchen reden will, der Fall ist. --- Die \(2^f\) verschiedenen \(\overline{\mathfrak P}\) haben natürlich im allgemeinen ebensoviele verschiedene Oberflächeninhalte.} Infolge der Festsetzung des inneren Ufers bei den Polygonen von \(\overline{\mathfrak P}\) ist auch die Fortsetzung der Seite beim Übergange von einem Polygon über eine Kante zu einem benachbarten wie in Nr. 12 zu erklären, während dies bei \(\mathfrak P\) noch nicht der Fall ist. Indessen gilt: Wenn bei \(\mathfrak P\) das Möbiussche Kantengesetz erfüllbar ist, so sind alle aus \(\mathfrak P\) ableitbaren \(\overline{\mathfrak P}\) zweiseitig, andernfalls sind sie alle einseitig. Es liege nämlich der erste Fall vor. Ist dann der Raum orientiert,\NFolio{16}{31} und gibt man \(\overline{\mathfrak P}\) eine bestimmte Indikatrix, so hat man nach der Vorschrift in Nr. 2 jede Polygonebene so zu orientieren, daß das innere Ufer ihres Polygons mit dem positiven zusammenfällt. Dann gehen die positiven Seiten der orientierten Polyederebenen bei der Fortsetzung der Seite längs \(\overline{\mathfrak P}\) stets nur ineinander über, sie bilden die positive Seite von \(\overline{\mathfrak P}\), die auch als \emph{innere} gelten soll. Liegt keine Orientierung des Raumes vor, so wird die innere Seite von \(\overline{\mathfrak P}\) definiert, indem sie zunächst für eine beliebige Ebene von \(\overline{\mathfrak P}\) willkürlich gewählt wird. Durch die Polyederebenen wird der Raum in eine Anzahl von endlichen und unendlichen Zellen geteilt. Man kann jeder räumlichen Zelle einen solchen Koeffizienten beilegen, daß die Differenz \(c_1-c_2\) der Koeffizienten zweier Zellen \(Z_1,Z_2\), von denen die erste auf der inneren, die zweite auf der äußeren Seite derselben ebenen Zelle gelegen ist, gleich dem Koeffizienten dieser ebenen Zelle ist und die Koeffizienten der Zellen, die sich ins Unendliche erstrecken, sämtlich 0 werden. Das Volumen \(V\) von \(\overline{\mathfrak P}\) (oder \(\mathfrak P\)) wird dann durch die Summe
\[ \sum c_i\varphi_i \]
dargestellt, wo die \(\varphi_i\) die absoluten Volumina der endlichen Zellen, die \(c_i\) die zugehörigen Koeffizienten bezeichnen.\footnote{M. Brückner, V. u. V., p. 71.} --- An dieser Stelle mögen noch zwei charakteristische Unterschiede zwischen ebener und räumlicher Geometrie erwähnt sein. Während man zwei ebene Polygone gleichen Inhalts stets so in Teilpolygone zerlegen kann, daß die einzelnen Teile paarweise kongruent sind, ist eine entsprechende Zerlegung volumengleicher Polyeder, wie M. Dehn bewiesen hat\footnote{Götting. Nachr. 1900 u. Math. Ann. 55 (1902), p. 465.}, im allgemeinen nicht möglich (III A B 9 (M. Zacharias), Nr. 11). Ein zweiter Unterschied betrifft die gewöhnlichen Polygone und Polyeder. Ein gewöhnliches Polygon, dessen Inhalt positiv angenommen werde, ist stets in positive Dreiecke zerlegbar, deren sämtliche Ecken zugleich Polygonecken sind. Dagegen ist eine analoge Zerlegung eines gewöhnlichen (aber nicht konvexen) Polyeders in positive Tetraeder nicht immer möglich.\Fn{57a}{N. J. Lennes, Americ. J. 33 (1911), p. 37--62.}

An jeder Kante des geschlossenen zweiseitigen Polyeders \(\overline{\mathfrak P}\) bilden die durch die inneren Ufer bestimmten Halbebenen zwei sich zu \(2\pi\) ergänzende Winkel; der an der inneren Seite gelegene heißt \emph{\Example{25}Flächenwinkel} des Polyeders. Sind alle Flächenwinkel \(<\pi\), so heißt das Polyeder \emph{konvex im Sinne von Poinsot}.\Fn{57b}{Bei einem nicht konvexen Polyeder können aber sehr wohl alle ebenen Winkel \(<\pi\) sein.}

\NFolio{16}{32}Die \emph{Krümmung} einer Ecke \(E\) von \(\overline{\mathfrak P}\) ist gleich dem sphärischen Inhalt ihrer Polarecke \(E'\). Dieser wird durch den Ausdruck \(2\mathfrak a\pi-s\) gegeben, wenn \(s\) die Seitensumme der Ecke \(E\), \(\mathfrak a\) ihre Art bezeichnet. Unter der \emph{Art} von \(E\) ist dabei nach Heß die Art des von \(E'\) auf einer Kugel um den Scheitel ausgeschnittenen Polygons verstanden (vgl. Nr. 7). Die \emph{Totalkrümmung} des Polyeders, d. h. die Summe der Krümmungen der Ecken, ist ein Vielfaches der Vollkugel, also von der Form \(A\mathbin{\cdot}4\pi\). Nach Analogie der für die ebene Geometrie eingeführten Bezeichnung heißt die ganze Zahl \(A\) die \emph{Art des Polyeders}. Es ist also
\[ A\mathbin{\cdot}4\pi =\left(\sum_{i=1}^{e}\mathfrak a_i\right)2\pi-\sum_{i=1}^{e}s_i. \]
\(\sum s_i\) ist dabei gleich der Summe \(w\) der ebenen Winkel von \(\overline{\mathfrak P}\); und da die Winkelsumme in einem einzelnen Polygon mit \(n\) Kanten und von der Art \(a\) gleich \((n-2a)\pi\) ist, so ist
\[ w=\left(k-\sum_{i=1}^{f}a_i\right)2\pi, \]
und man erhält die Formel
\[2A=\sum_{i=1}^{e}\mathfrak a_i-k+\sum_{i=1}^{f}a_i, \tag{17}\]
die auch als eine Verallgemeinerung der Eulerschen Formel (3) angesehen werden kann. Die Gleichung (17), in dieser Allgemeinheit zuerst von E. Heß ausgesprochen\footnote{Marburg. Schriften d. Ges. z. Bef. des Naturw. 11 (1876), p. 15; vgl. Ch. Wiener, V. u. V., p. 30; E. Fedorow, Elemente der Gestaltenlehre, Petersburg. Verh. d. k. russ. mineral. Ges. 21 (1885), Kap. 15.}, ist zwar für beliebige Polyeder \(\overline{\mathfrak P}\) gültig; es darf aber nicht vergessen werden, daß sie \emph{nur eine Beziehung zwischen den Arten der Ecken, Flächen und des Polyeders selbst} darstellt, aber keineswegs dazu dient, die Art des Polyeders eindeutig zu bestimmen. Denn die Art jeder einzelnen Ecke ist --- sofern man die Untersuchungen nicht auf spezielle Gattungen von Polyedern beschränken will, bei denen man über die eindeutige Fixierung der Eckenart besondere Abmachungen treffen kann --- nur bis auf Vielfache von 2 bestimmt, so daß man für \(A\) jeden Wert erhalten kann. --- Beschränkt man sich auf Polyeder mit gewöhnlichen Flächen und gewöhnlichen Ecken (\emph{singularitätenfreie} Polyeder), so ist es zweckmäßig (vgl. den letzten Absatz in Nr. 7), alle \(\mathfrak a_i\) gleich 1 zu setzen. Da nun hier auch alle \(a_i\) gleich 1 sind, so wird
\[2A=e-k+f, \tag{17a}\]
\emph{\(A\) gleich der halben Charakteristik}. Stellt \(\overline{\mathfrak P}\) die Doppelbelegung eines \NFolio{16}{33}einseitigen Polyeders \(\overline{\mathfrak P}_1\) (von halb so vielen Ecken, Kanten und Flächen) dar, so liefert jede der beiden mit derselben Ecke von \(\overline{\mathfrak P}_1\) zusammenfallenden Ecken von \(\overline{\mathfrak P}\) denselben Beitrag zur Totalkrümmung. Aus diesem Grunde scheint es gerechtfertigt, mit W. Boy\footnote{A. a. O. p. 36.} die Gleichung (17a) auch für \emph{singularitätenfreie einseitige} Polyeder gelten zu lassen, so daß \(A\) auch die Hälfte einer ungeraden Zahl sein kann.

Ähnlich wie beim Polyeder verhält es sich mit der Artbestimmung bei einem \emph{Kugelnetz}. Hierunter ist ein \emph{System sphärischer Polygone} zu verstehen, welches den Bedingungen 1., 2., 3. in Nr. 8 genügt. Wenn bei dem Netz, wie angenommen werden soll, zwei Indikatrizen unterscheidbar sind, so kann man bei den Polygonen das innere Ufer so festsetzen, daß jedes Ufer einer Netzkante bei einem der beiden zugehörigen Polygone als inneres auftritt. Dabei hat man bei \emph{einem} Polygon die Wahl des Ufers noch frei. Nachdem so die Innenwinkel der Polygone fixiert sind, ergibt sich, daß die Summe der an einer Netzecke liegenden Innenwinkel ein positives Vielfaches von \(2\pi\), etwa \(\mathfrak a\mathbin{\cdot}2\pi\) ist. Die natürliche Zahl \(\mathfrak a\) heißt die \emph{Art der Netzecke}. Während diese hier völlig bestimmt ist, ist die Art \(a\) jedes Polygons nur bis auf Vielfache von 2 bestimmt. Hat man auch hier eine Festsetzung getroffen, so gehört ein Punkt \(P\) der Kugel, wenn er auf keiner Netzkante liegt, bezüglich eines jeden Polygons zu einer Zelle, der ein bestimmter Koeffizient zukommt. Die Summe \(A\) dieser Koeffizienten ist unabhängig von der Wahl des Punktes \(P\); sie gibt an, wie oft das Netz die Kugel überdeckt, und heißt die \emph{Art des Netzes}. Nach dieser Erklärung gilt die Formel (17) auch für Kugelnetze.\footnote{E. Heß, Kugelteilung, Leipzig 1883, p. 432.}

Wird ein geschlossenes zweiseitiges Polyeder \(\overline{\mathfrak P}\) aus einem Punkte \(O\) durch Halbstrahlen auf die Einheitskugel um \(O\) projiziert, so erhält man ein Kugelnetz \(\mathfrak N\). Die Art \emph{dieses} Netzes und die Arten seiner Flächen sind aber hier völlig bestimmt, indem erklärt wird, daß jede Flächenzelle von \(\overline{\mathfrak P}\) in der Projektion ihren Koeffizienten beibehalten oder den entgegengesetzten annehmen soll, je nachdem \(O\) auf der inneren oder äußeren Seite der Zellebene liegt. Es wird dies erreicht, indem man die Art eines jeden Polygons von \(\mathfrak N\) im ersten Falle gleich, im zweiten entgegengesetzt der Art des entsprechenden Polygons von \(\overline{\mathfrak P}\) annimmt und im zweiten Falle auch noch inneres und äußeres Ufer vertauscht. Übrigens ist, wie man leicht sieht, die Art \(A\) des Netzes \(\mathfrak N\) gleich dem Koeffizienten der räumlichen Zelle von \(\overline{\mathfrak P}\), zu welcher das Projektionszentrum \(O\) gehört. Besitzt das \NFolio{16}{34}Polyeder eine Zelle, die auf der inneren Seite aller Ebenen liegt, so liegt es nahe, den Punkt \(O\) in dieser Zelle anzunehmen und unter der Art des Polyeders die Art des so erhaltenen Netzes \(\mathfrak N\) zu verstehen. Dieser Fall tritt z. B. bei den \emph{regulären} Polyedern (Nr. 43) und, noch allgemeiner, bei den \emph{gleichflächigen} (Nr. 46) ein, und es kann hier für \(O\) der Mittelpunkt des Polyeders genommen werden. Ist das Polyeder überdies \emph{konvex im Sinne von Poinsot}, und kann man durch jede Ecke eine solche Ebene legen, daß die Kanten und Flächen der Ecke ganz auf \emph{einer} Seite der Ebene liegen, so fällt diese Artbestimmung von \(\overline{\mathfrak P}\) mit der zuerst besprochenen zusammen, wenn man die Arten der Ecken so festsetzt, wie es in Nr. 7, p. 14, Z. 2 angegeben ist.

\textbf{14. Legendres Bestimmung der Konstantenzahl eines Polyeders.} A. M. Legendre berechnet die Anzahl der Stücke, die zur Bestimmung eines (Eulerschen) Polyeders von gegebenem Typus erforderlich sind.\footnote{Élém. d. Géom., 8 éd. (1809), p. 309.} Da jeder Punkt und jede Ebene durch 3 Zahlen bestimmt wird und die Anzahl der \emph{Inzidenzen}, die zwischen den Ecken und Ebenen eines geschlossenen Polyeders bestehen (die Anzahl der ebenen Winkel) \(=2k\) ist, so ist die Anzahl \(C\) der noch erforderlichen Bestimmungsstücke
\[ C=3e+3f-2k=k+3c. \]
Für ein Eulersches Polyeder wird also \(C=k+6\), für ein zweiseiseitiges\Sic{16-10} Polyeder vom Geschlecht \(p\) gleich \(k+6-6p\). Diese Zahl vermindert sich um 6, wenn das Polyeder nur seiner Gestalt und Größe nach bestimmt, also von der Lage im Raume abgesehen werden soll. Hiernach liegt es nahe, ein Eulersches Polyeder durch Angabe seiner \emph{Kantenlängen} zu bestimmen. Legendre bemerkt wohl, daß die \(k\) Stücke nicht abhängig sein dürfen, daß auch die \(k\) Kantenlängen nicht immer zur Bestimmung ausreichen, wie es z. B. unendlich viele Prismen mit Kanten derselben Länge gibt. Daß aber \emph{die ganze Berechnung nicht stichhaltig} ist und noch die \emph{Unabhängigkeit der Inzidenzbedingungen} zu untersuchen ist, scheint ihm entgangen zu sein. In der Tat gibt es bei den Polyedern höheren Geschlechts Typen, für welche die Berechnung nicht zutrifft, wenn diese auch nur Ausnahmen zu bilden scheinen. Im Bereiche der \emph{konvexen} Polyeder treten indessen, wie sich zeigen läßt, solche Ausnahmen nicht auf (Nr. 34).

Es ist hier noch auf eins hinzuweisen. Faßt man die \(3e\) Koordinaten der Polyederecken als Koordinaten eines Punktes im \(3e\)-dimensionalen Raume \(R_{3e}\) auf, so definieren die Gleichungen, welche die Inzidenzbedingungen zum Ausdruck bringen, im \(R_{3e}\) eine algebraische Mannigfaltigkeit. Diese ist aber im allgemeinen nicht irreduzibel, \NFolio{16}{35}sondern zerfällt in Bestandteile verschiedener Dimensionen. Um die unbrauchbaren Bestandteile auszuscheiden, kann man \emph{eigentliche} und \emph{uneigentliche} Lösungen unterscheiden. Als eigentliche Lösung ist eine solche zu betrachten, welche \(e\) Punkte liefert, die nicht nur voneinander verschieden sind, sondern sich auch so auf \(f\) eindeutig durch sie bestimmte Ebenen verteilen, daß jede dieser Ebenen auch wirklich nur die Punkte enthält, die sie vorgeschriebenermaßen enthalten soll. Die \emph{algebraische Polyedermannigfaltigkeit} besteht dann aus allen eigentlichen und denjenigen uneigentlichen Lösungen, die sich als Grenzfälle eigentlicher ergeben. --- Beispielsweise gibt es nach der Legendreschen Berechnung \(\infty^{18}\) Hexaeder vom Typus des Würfels; und diese Berechnung trifft auch noch zu, wenn man Polyeder zuläßt, deren Flächen einander durchdringen, sofern man nur die eben gemachte Bemerkung beachtet. Wollte man aber jedes System von 8 Punkten gelten lassen, welches den vorgeschriebenen Inzidenzbedingungen genügt, so würde auch jedes System von 8 Punkten einer Ebene zulässig sein. Solcher \emph{scheinbar spezieller} Lösungen gibt es aber sogar \(\infty^{19}\).

Legendre verlangt ferner, man müsse die Bestimmungsstücke so wählen, daß das Polyeder eindeutig bestimmt ist, ohne natürlich anzugeben, wie das anzustellen sei. Die Vermutung, daß eine \emph{allgemeine lineare Konstruktion} für die Polyeder eines gegebenen Typus möglich sei, taucht mehrfach in der Literatur auf; sie erweist sich bei den \emph{konvex realisierbaren Typen} auch als richtig. Faßt man auch dieses Problem analytisch, so kommt es darauf hinaus, nachzuweisen, \emph{daß die Polyedermannigfaltigkeit eine rationale ist}, daß sich also die Koordinaten der Elemente als rationale Funktionen von \(k+6\) Parametern darstellen lassen (s. Nr. 34, p. 81).

\textbf{15. Cauchys Satz über konvexe Polyeder. Bewegliche Polyeder.} In Euklids Elementen werden zwei (isomorph aufeinander bezogene) Polyeder als \emph{kongruent} erklärt, wenn ihre entsprechenden Flächen kongruent sind.\Fn{61a}{Offenbar ist hier ein Zusatz des ursprünglichen Textes fortgelassen.} Diese Definition wurde schon von A. M. Legendre verworfen. Es entstand nun die Frage, ob etwa der Ausspruch: „Zwei Polyeder sind kongruent, wenn ihre entsprechenden Flächen kongruent sind“ bei sinngemäßer Erklärung der Kongruenz (III A B 1 (F. Enriques), Nr. 5) als \emph{Lehrsatz} gelten könne. Daß dies nicht ohne Einschränkung der Fall ist, läßt sich aber, wie Legendre bemerkte, leicht beweisen. Setzt man z. B. auf eine Fläche \(\alpha\) eines Würfels \(\mathfrak W\) eine regelmäßige Pyramide \(\mathfrak P\) auf, deren Höhe kleiner als die Würfelkante \NFolio{16}{36}ist, und bezeichnet man mit \(\mathfrak P'\) ihr Spiegelbild bezüglich \(\alpha\), so sind die Oberflächen der polyedrischen Körper \(\mathfrak W+\mathfrak P\) und \(\mathfrak W-\mathfrak P'\) flächenweise kongruent, ohne daß zwischen den Körpern Kongruenz besteht. Legendre vermutete aber schon, daß der Satz für konvexe Polyeder richtig sein möchte; und auf seine Veranlassung erbrachte A. Cauchy den Beweis durch Vergleichung der Flächenwinkel an entsprechenden Kanten zweier isomorpher konvexer Polyeder \(\mathfrak P,\mathfrak P'\), die er, den Beweis indirekt führend, als \emph{räumlich inkongruent}, aber \emph{flächenweise kongruent} voraussetzt. Legt man einer Kante von \(\mathfrak P\) die Signatur \(+\) oder \(-\) bei, je nachdem der an ihr gelegene Flächenwinkel größer oder kleiner ist als der entsprechende Winkel von \(\mathfrak P'\), während man bei Gleichheit der Winkel die Kante unbezeichnet läßt, so ergibt sich aus den Untersuchungen über die Veränderungen, deren die Flächenwinkel einer konvexen körperlichen Ecke mit fest gegebenen Seiten fähig sind, die folgende Bedingung: Es müssen die von einer Ecke von \(\mathfrak P\) ausgehenden Kanten, falls sie nicht sämtlich unbezeichnet bleiben --- und dieser Ausnahmefall kann wegen der Inkongruenz von \(\mathfrak P\) und \(\mathfrak P'\) nicht bei jeder Ecke eintreten ---, in ihrer zyklischen Folge betrachtet, wenigstens 4 Zeichenwechsel aufweisen. Der weitere Beweis ist rein topologisch, indem gezeigt wird, daß eine diesen Bedingungen genügende Signatur mit den Eulerschen Relationen (3) bis (5) unverträglich ist.\footnote{A. Cauchy, J. éc. polyt. 16 (1812), II. Mém. Der Schluß des Beweises ist bei Cauchy nicht ganz durchgeführt, das Fehlende aber leicht zu ergänzen. Mit dieser topologischen Untersuchung deckt sich, nur ins \emph{Duale} übersetzt, der letzte Teil des Beweises von L. Lindelöfs in Nr. 16 besprochenem Satze.}

Aus Cauchys Beweis ergibt sich leicht, \emph{daß auch eine infinitesimale Verbiegung eines konvexen Polyeders nicht möglich ist}. Dies hat neuerdings M. Dehn\footnote{Math. Ann. 77 (1916), p. 466--473.} auf ganz anderem Wege bewiesen. Wie man leicht sieht, kann man sich bei dieser Frage auf \emph{Trigonalpolyeder} beschränken. Hier bestehen zwischen \(e,f,k\) die Relationen
\[ f=2e-4,\qquad k=3e-6. \]
Hält man nun die Ecken eines Dreiecks fest, so sind die übrigen \(e-3\) Ecken mit ihren \(3e-9\) Koordinaten wegen der sie miteinander und den festgehaltenen Ecken verbindenden \(k-3=3e-9\) starren Kanten ebensovielen Bedingungen unterworfen. Die Verrückbarkeit des Systems hängt daher von dem Verhalten einer \emph{Funktionaldeterminante} \((3e-9)\)-ten Grades ab. Dehn zeigt nun auf Grund topologischer Hilfsbetrachtungen, daß bei einem \emph{konvexen} Polyeder \NFolio{16}{37}diese Determinante nicht verschwinden kann, woraus die Unverrückbarkeit der Ecken folgt.\footnote{Die Vermutung, daß Cauchys Satz allgemein für konvexe Körper gilt, d. h. daß zwei solche Körper, wenn ihre Oberflächen sich eindeutig, stetig und unter Wahrung der Länge des Linienelementes aufeinander beziehen lassen, kongruent sein müssen, wurde neuerdings in vollem Umfange von H. Weyl bestätigt, Zürich. Vierteljahrsschr. d. Nat. Ges. 61 (1916), p. 40--72. Für die Kugel wurde der Beweis von D. Hilbert gegeben, Amer. Math. Soc. Trans. 2 (1901), p. 87. Wegen des Nachweises der Unmöglichkeit infinitesimaler Verbiegung s. III D 6a (A. Voss), Nr. 19. Den allgemeinen Beweis hierfür erbrachte erst W. Blaschke, Gött. Nachr. 1912.}

Nachdem mit Cauchys Satz insbesondere auch die \emph{Unmöglichkeit einer endlichen Deformation} bei konvexen Polyedern mit starren Einzelflächen bewiesen war, lag die Frage nahe, \emph{ob} (in diesem Sinne) \emph{bewegliche unter den nichtkonvexen vorkommen}. Daß dies der Fall ist, zeigte R. Bricard\footnote{Liouville Journ. (5) 3 (1897), p. 113--148.}. Im Zusammenhange hiermit mag noch eine Arbeit von L. Poinsot erwähnt werden, die sich mit Eulerschen Trigonalpolyedern befaßt. Wenn ein solches Polyeder \(\mathfrak P\) drei Ecken \(A,B,C\) hat, die durch Kanten verbunden sind, ohne daß das Dreieck \(ABC\) der Oberfläche angehört, so kann \(\mathfrak P\) in zwei Polyeder \(\mathfrak P_1,\mathfrak P_2\) mit der gemeinsamen Fläche \(ABC\) zerlegt werden und wird deshalb \emph{reduzibel} genannt.\footnote{Note sur la théorie des polyèdres, Paris C. R. 56 (1858), p. 65--79. Poinsot bestimmt die Anzahlen der \emph{irreduziblen} Typen für \(e=4,5,6,7,8,9,10\) und findet die Zahlen \(1,0,1,1,2,4,8\). Die letzte Zahl ist in 10 zu korrigieren; der Irrtum beruht darauf, daß Poinsot drei Polyeder, die in den Zahlen \(e_i\) (Nr. 9) übereinstimmen, nicht unterscheidet.} Sind die Polyeder \(\mathfrak P_1,\mathfrak P_2\) starr, so ist auch \(\mathfrak P\) starr. Die Frage nach der Existenz \emph{beweglicher} (Eulerscher) Polyeder kann daher auf die Untersuchung \emph{irreduzibler Trigonalpolyeder} zurückgeführt werden. Unter diesen weist aber nächst dem Tetraeder der durch das \emph{reguläre Oktaeder} vertretene Typus die kleinste Anzahl von Elementen auf. Diesen Typus hat Bricard vollständig untersucht\footnote{Es handelt sich also um Eulersche, mithin \emph{zweiseitige} Polyeder; die gegenteilige Bemerkung in III D 6a (A. Voss), Anm. 187 ist demnach zu korrigieren. Weitere Literatur: A. Mannheim, Liouville Journ. (5) 3 (1897), p. 149; G. T. Bennett behandelt insbesondere die \emph{infinitesimale} Deformierbarkeit, London Math. Soc. Proc. (2) 10 (1911), p. 309--343.} und nachgewiesen, daß er drei verschiedene Arten beweglicher Polyeder aufweist. Drei beliebige Punkte und ihre Spiegelbilder bezüglich einer beliebigen Geraden bilden die Gegeneckenpaare des Oktaeders der ersten Art. Bei der zweiten Art sind die Ecken zweier Paare symmetrisch zu einer Ebene gelegen, die das dritte Paar enthält. In \NFolio{16}{38}beiden Fällen ist die Deformierbarkeit leicht zu erkennen; schwieriger bei den Oktaedern der dritten Art, die dadurch ausgezeichnet sind, daß an jeder Ecke je zwei gegenüberliegende Winkel gleich oder supplementär sind. Sämtliche hierher gehörige Oktaeder sind \emph{außergewöhnliche}. Ob dies eine Eigenschaft aller beweglichen geschlossenen Polyeder ist, bleibt dahingestellt.

\textbf{16. Die isoperimetrischen Probleme.} Untersuchungen über \emph{Maxima und Minima bei Polygonen und Polyedern}, insbesondere über die \emph{isoperimetrischen Probleme} finden sich schon bei griechischen Mathematikern. In neuerer Zeit wurden durch S. A. J. Lhuilier und nach ihm durch J. Steiner die bedeutsamsten Fortschritte erzielt. In seinem umfangreichen Werke: \emph{De relatione mutua capacitatis et terminorum figurarum, geometrice considerata: seu de maximis et minimis} (Varsaviae 1782) gibt Lhuilier eine historische Einleitung, in der die frühere Literatur von der ältesten Zeit an kritisch besprochen wird.\footnote{Auf dieses Werk weist Steiner wiederholt hin. Trotzdem ist es wohl seit dem Erscheinen von Steiners Schriften nicht oft gelesen worden. In neueren Arbeiten werden, soweit ich sehe, alle Verdienste Lhuiliers Steiner zugeschrieben.} Pappus bewies, \emph{daß unter allen Polygonen von gegebenem Umfang und gegebener Seitenzahl das reguläre den größten Inhalt hat} und daß bei wachsender Seitenzahl der Inhalt des regulären Polygons wächst.\footnote{Die einfache Bemerkung, daß der zweite Satz aus dem ersten folgt, weil das reguläre \(n\)-Eck, indem man eine Seite teilt, auch als irreguläres \((n+1)\)-Eck aufgefaßt werden kann, findet sich merkwürdigerweise erst bei Steiner. Noch Lhuilier gibt einen besonderen Beweis.} Hieraus wurde auch weiter geschlossen, daß der Kreis von allen Figuren gegebenen Umfangs die größte Fläche hat. Später erkannte man (Lhuilier zitiert Moula), daß von allen \(n\)-Ecken mit gegebenen Seiten das dem Kreise einbeschriebene den größten Inhalt hat (\emph{Satz vom Sehnen-\(n\)-Eck}). Lhuilier gibt für alle diese Sätze einfache Beweise, bei denen freilich, wie bei allen früheren und noch bei Steiner die \emph{Existenz des Maximums} vorausgesetzt wird. Da es sich aber um Figuren handelt, die von \emph{endlichvielen} Parametern \emph{stetig} abhängen, so ist diese Lücke leicht auszufüllen. Lhuiliers Methode ist synthetisch. Den Ausgangspunkt bilden die beiden Hilfssätze, daß unter allen Dreiecken, von denen eine Seite und die Summe der beiden andern gegeben ist, das gleichschenklige mit der gegebenen Seite als Basis, unter allen Dreiecken mit zwei gegebenen Seiten aber dasjenige das inhaltsgrößte ist, bei welchem diese Seiten einen rechten Winkel einschließen. Aus dem zweiten Hilfssatz wird gefolgert: \emph{Unter allen \(n\)-Ecken mit \(n-1\) gegebenen Seiten ist dasjenige am größten, bei welchem\NFolio{16}{39} die nicht gegebene Seite Durchmesser eines dem \(n\)-Eck umbeschriebenen Kreises ist}, indem gezeigt wird, daß jedes andere \(n\)-Eck eine Vergrößerung zuläßt. Es folgt der Satz vom Sehnen-\(n\)-Eck\footnote{Die Beweismethode stammt nach Lhuiliers Angabe von Th. Simpson.} und endlich, mittels des ersten Hilfsatzes\Sic{16-11}, der Satz vom regulären \(n\)-Eck.

Ganz eigentümlich ist Lhuilier der \emph{Satz vom Tangenten-\(n\)-Eck: Unter allen konvexen \(n\)-Ecken mit gegebenen Winkeln hat das einem Kreise umbeschriebene die Eigenschaft, bei gegebenem Umfange den größten Inhalt, bzw. bei gegebenem Inhalt den kleinsten Umfang zu besitzen.} Lhuilier beweist ihn durch Rechnung unter Anwendung der vollständigen Induktion (a. a. O., p. 274).

J. Steiner\footnote{J. f. Math. 24 (1842) \(=\) Werke 2, p. 177--308.} vervollständigt Lhuiliers Methoden in der Weise, daß sie auch für \emph{sphärische} Figuren ihre Gültigkeit behalten.\footnote{Bei hyperbolischer Maßbestimmung kann man ganz ähnlich verfahren.} Dies gelingt, indem zunächst die beiden \emph{Hilfssätze} auch für sphärische Dreiecke bewiesen werden, wobei der zweite die folgende Fassung erhält: \emph{Unter allen Dreiecken mit zwei gegebenen Seiten ist dasjenige am größten, dessen umbeschriebener Kreis die dritte zum Durchmesser hat.} Für den \emph{Satz vom Tangenten-\(n\)-Eck} gibt Steiner einen geometrischen Beweis. Handelt es sich um ein \emph{sphärisches} \(n\)-Eck, so ist durch die Winkel der Inhalt bereits bestimmt, und der Satz besagt, \emph{daß für das Tangenten-\(n\)-Eck der Umfang ein Minimum wird}. Voraussetzung für die Gültigkeit der Sätze in der Sphärik ist allemal, daß die gegebenen Stücke so gewählt sind, daß die Figur, deren Extremaleigenschaft behauptet wird, innerhalb einer \emph{Halbkugel} möglich ist. Steiner hat noch eine Reihe weiterer Methoden mit demselben Ziele angegeben, von denen eine, wie die besprochene, auch für sphärische Figuren gilt.

Die Behandlung der \emph{isoperimetrischen Probleme bei Polyedern} bietet große Schwierigkeiten und ist bisher über die ersten Anfänge nicht hinausgekommen. Lhuilier und Steiner beschränken sich auf die Untersuchungen von \emph{Prismen, Pyramiden} und \emph{Doppelpyramiden}. Es werde unter einem \emph{regelmäßigen Prisma} ein senkrechtes mit regulärer Basis, unter einer \emph{regulären Pyramide} eine solche mit regulärer Basis und senkrecht über der Mitte der Basis gelegener Spitze, unter einer \emph{regulären Doppelpyramide} eine solche verstanden, die sich aus zwei kongruenten regelmäßigen Pyramiden mit gemeinsamer Basis zusammensetzt. \emph{Unter allen \(n\)-seitigen Prismen von gegebener Oberfläche hat dasjenige regelmäßige den größten Inhalt, welches einer Kugel umbeschrieben ist}, oder auch: dessen Grundfläche den sechsten Teil der Oberfläche \NFolio{16}{40}beträgt. Der Satz ist leicht auf die ebenen Probleme zurückzuführen und findet sich (nach Lhuiliers Angabe) zuerst bei Tommasinus, wurde aber erst von Lhuilier streng bewiesen. Schwieriger ist die Untersuchung der Pyramiden und Doppelpyramiden. Auch hier ergibt sich, daß die bei gegebener Flächenzahl und Oberfläche inhaltsgrößten unter den regelmäßigen zu finden sind. Da aber in jede regelmäßige Pyramide oder Doppelpyramide eine Kugel einbeschrieben werden kann, muß hier noch ein weiteres Merkmal hinzukommen. Dieses besteht darin, daß das Verhältnis des Radius des dem Grundpolygon einbeschriebenen Kreises zur Höhe des Körpers oder auch der Seitenfläche einen bestimmten Wert hat, der übrigens von der Flächenzahl unabhängig ist (Lhuilier), oder darin, daß das Verhältnis der Basis zur ganzen Oberfläche einen bestimmten Wert hat, nämlich \(1:4\) bei der Pyramide, \(1:2\sqrt{3}\) bei der Doppelpyramide (Steiner), oder endlich darin, \emph{daß die einbeschriebene Kugel die Flächen in ihren Schwerpunkten berührt} (Steiner).

Von Lhuilier rührt auch der erste Ansatz für einen Beweis des Satzes, \emph{daß die Kugel unter allen Körpern gegebener Oberfläche den größten Inhalt besitzt}. Sein Verfahren wurde von Steiner vereinfacht. Die Grundlage bildet ein Satz über Fünfflache mit drei parallelen Kanten von gegebener Länge, die innerhalb ihrer Geraden verschiebbar sind. Der Inhalt eines solchen Fünfflachs ist konstant, seine Begrenzung besteht aus 3 Paralleltrapezen konstanten Inhalts und 2 Dreiecken. Die Summe dieser Dreiecke und mithin die gesamte Oberfläche wird ein Minimum, wenn der Körper eine zu den Parallelkanten senkrechte \emph{Symmetrieebene} besitzt. Hieraus ergibt sich ein Verfahren, einen gegebenen Körper \(\mathfrak K\) unter Beibehaltung des Volumens in einen andern \(\mathfrak K'\) überzuführen, der eine Symmetriebene\Sic{16-12} von vorgeschriebener Stellung besitzt und, falls er nicht zu \(\mathfrak K\) kongruent ist, eine kleinere Oberfläche hat. Ein Körper, der bei vorgeschriebenem Volumen keine Verkleinerung der Oberfläche zuläßt, muß daher Symmetrieebenen von jeder Stellung besitzen, also eine Kugel sein. Daraus wird die Extremaleigenschaft der Kugel geschlossen.\footnote{In dieser Form bei Steiner. Lhuiliers Beweis ist nicht ganz so durchsichtig, aber im Prinzip nicht verschieden. Wie man auf Grund neuerer Methoden von D. Hilbert den fehlenden Beweis für die Existenz des Maximums erbringen kann, hat neuerdings W. Blaschke, Kreis und Kugel, Jahresber. d. D. Math.-Ver. 24 (1915), p. 195--207, gezeigt. Analoge Untersuchungen des Kreises gaben C. Carathéodory und E. Study, Math. Ann. 68 (1910), p. 133--140. Indessen hatte schon 1882 F. Edler elementargeometrisch bewiesen, daß das reguläre \(2^n\)-Eck größer ist als jedes \(n\)-Eck von gleichem Umfange, woraus die Extremaleigenschaft des Kreises sofort folgt, Gött. Nachr. (1882), p. 73--80. Andere Ergänzungen zu Steiners Arbeiten gibt R. Sturm in seinem Buche: Maxima und Minima in der elementaren Geometrie, Leipzig 1910. Vgl. auch die Literaturangaben bei W. Blaschke, a. a. O.}

\NFolio{16}{41}Steiner hat die Untersuchungen Lhuiliers über Pyramiden und Doppelpyramiden in einzelnen Punkten vereinfacht und verschiedene kleinere Rechnungen durch geometrische Betrachtungen ersetzt. Er hat ferner das oben angegebene \emph{Symmetrisierungsverfahren} zu einer sehr wesentlichen Ergänzung benutzt, nämlich um zu zeigen, daß die maximale Doppelpyramide nicht nur unter allen Doppelpyramiden (derselben Flächenzahl), sondern auch \emph{unter allen isomorphen Polyedern} die Maximaleigenschaft besitzt. Beispielsweise ist damit gezeigt, \emph{daß das reguläre Oktaeder unter allen isormorphen\Sic{16-13} Polyedern gleicher Oberfläche den größten Inhalt hat}. Die Untersuchungen über Pyramiden bedürfen einer solchen Ergänzung nicht, da jedes zu einer Pyramide isormophe\Sic{16-14} Polyeder selbst eine Pyramide ist. Anders ist es bei den Prismen. Hier gelangt Steiner zu keinem Resultat, sondern formulierte nur die Aufgabe: zu zeigen, daß das regelmäßige \(n\)-seitige einer Kugel umbeschriebene Prisma unter allen isoperimetrischen Polyedern desselben Typus das größte Volumen besitzt, insbesondere dies für \(n=3\) und \(n=4\) (Würfel) zu beweisen. Es läßt sich jedoch zeigen, daß Steiners Vermutung für \(n\geq 8\) \emph{unrichtig} ist; \emph{im Falle \(n=3\) ist sie richtig}; wie es sich für \(n=4,5,6,7\) verhält, bleibt dahingestellt.

Die Frage nach denjenigen Figuren eines vorgelegten Systems in der Ebene, welche bei gegebenem Umfange \(U\) den größten Inhalt \(F\) oder bei gegebenem Inhalt den größten\Sic{16-15} Umfang haben, kann so formuliert werden: Es sind diejenigen Figuren zu ermitteln, für welche der Ausdruck \(\frac{F}{U^2}\) ein Maximum wird. Dieser Ausdruck ändert sich nicht, wenn die Figur durch eine ähnliche ersetzt wird. Das Analogon für den Raum bildet der Ausdruck \(\frac{V^2}{F^3}\), wo \(V\) das Volumen, \(F\) die Oberfläche bezeichnet. Bei den einem festen Kreise umbeschriebenen Polygonen bzw. den einer festen Kugel umbeschriebenen Polyedern ist der Inhalt dem Umfange bzw. der Oberfläche proportional, woraus folgt, daß bei diesen Figuren der Ausdruck \(\frac{F}{U^2}\) bzw. \(\frac{V^2}{F^3}\) mit abnehmendem Inhalt zunimmt. Daraus ergibt sich, daß für den Kreis und die Kugel selbst diese Ausdrücke größer sind als für jede einem Kreise oder einer Kugel umbeschriebene Figur (Lhuilier). In der Ebene dient nun der Satz vom Tangenten-\(n\)-Eck dazu, die Extremaleigenschaft des Kreises vollständig zu beweisen.

\NFolio{16}{42}Um dasselbe für die Kugel zu erreichen, muß man diesen Satz auf den Raum übertragen, wo er besagt, \emph{daß unter allen \(f\)-Flachen mit vorgeschriebenen Normalenrichtungen das einer Kugel umbeschriebene das Maximum von \(\frac{V^2}{F^3}\) erreicht}. Augenscheinlich hat sich zu dem genannten Zwecke schon Lhuilier um den Beweis dieses Satzes bemüht. Er gelang aber erst L. Lindelöf\footnote{Petersburg Bullet. de l'ac. imp. d. sc. 14 (1870), p. 257 ff.; Math. Ann.\Sic{16-16}}, der freilich, da ihm Lhuiliers Arbeit fremd war, die Nutzanwendung auf die Kugel nicht machte. Lindelöf stellt \(V\) und \(F\) als Funktionen der von einem inneren Punkt auf die Seitenflächen \(F_i\) gefällten Lote \(r_i\) \((i=1,\ldots,f)\) dar und gewinnt für die Differentiale \(dV\) und \(dF\) die Ausdrücke
\[ \begin{aligned} dV&=\sum F_i\,dr_i,\\ dF&=\sum c_{ij}\operatorname{ctg}\frac{\alpha_{ij}}2\,(dr_i+dr_j), \end{aligned} \]
wo die letzte Summe sich über alle Kanten \(c_{ij}\) erstreckt und \(\alpha_{ij}\) den Flächenwinkel an der Kante \(c_{ij}\) bezeichnet (\(c_{ij},r_i\) geben zugleich die Länge von Kante und Lot, \(F_i\) den Inhalt der Fläche an). Für \(V\) und \(F\) ergeben sich hieraus die Gleichungen
\[ 3V=\sum F_i r_i, \]
\[ 2F=\sum c_{ij}\operatorname{ctg}\frac{\alpha_{ij}}2\,(r_i+r_j). \]
Nach der Theorie der relativen Maxima und Minima muß mit \(dF\) auch \(dV\) verschwinden. Man erhält daher
\[ 2F_i=R\sum_j c_{ij}\operatorname{ctg}\frac{\alpha_{ij}}2\qquad(i=1,\ldots,f), \]
wobei sich die Summe über alle Kanten der Fläche \(F_i\) erstreckt und \(R=\frac{3V}{F}\) ist. Eine Umformung der für jede Einzelfläche erhaltenen Bedingungen führt zu der Gleichung
\[ \sum_j\left(\frac1{\varrho_{ij}}-\frac1R\right)h_{ij}=0, \]
wo \(\varrho_{ij}\) den Radius einer Kugel bezeichnet, welche die Fläche \(F_i\) und diejenigen drei Nachbarflächen, die mit \(F_i\) die Kante \(c_{ij}\) oder eine Ecke dieser Kante gemein haben, auf der Innenseite berührt, während \(h_{ij}\) den Abstand eines willkürlichen Punktes der Ebene \(F_i\) von ihren Kanten \(c_{ij}\) bedeutet. Hiernach ist, um den Beweis zu Ende zu führen, noch nötig, zu zeigen, daß alle \(\varrho_{ij}\) gleich \(R\) sind. Dies zeigt Lindelöf, indem er aus der gegenteiligen Annahme einen Widerspruch zu den Relationen (3), (4), (5) herleitet.

\NFolio{16}{43}Lindelöf zeigt noch weiter, \emph{daß ein konvexes \(f\)-Flach, wenn es unter allen Polyedern gleicher Flächenzahl und gleicher Oberfläche ein Maximum des Inhalts haben soll, notwendig einer Kugel so umbeschrieben sein muß, daß die Berührungspunkte mit den Flächenschwerpunkten zusammenfallen.} --- Dieser Beweis ist Mißverständnissen begegnet. So glaubt E. Heß den Zusatz machen zu müssen, daß es sich um den Vergleich von Polyedern desselben Typus handelt.\footnote{Marburger Ber. 1880, p. 55--58.} Das trifft nicht zu.\footnote{Doch muß die angegebene Bedingung auch dann erfüllt sein, wenn das Polyeder \emph{nur dreikantige} Ecken hat und nur unter allen Polyedern gleicher Oberfläche desselben Typus das Maximum des Volumens haben soll.} Vor allem ist zu beachten, daß die angegebene Bedingung nur eine notwendige, aber nicht hinreichende für die Extremaleigenschaft darstellt. Insbesondere kann man also aus Lindelöfs Satz nicht etwa schließen, daß die regulären Polyeder unter allen Polyedern von gleichem Typus und gleicher Oberfläche das größte Volumen haben. Dies steht bisher nur für Tetraeder und Oktaeder fest.

\textbf{16*. Anwendungen auf die Theorie der ebenen Fachwerke.} Die wichtige Rolle, welche die polar\Example{69}reziproken Polyeder in der Theorie der ebenen Fachwerke spielen, ist in IV 5 (Henneberg) ausführlich auseinandergesetzt. Seit dem Abschluß dieses Artikels sind aber, insbesondere durch F. Klein, verschiedene hierher gehörige Fragen diskutiert worden, die sich auf \emph{Polyeder höheren Geschlechtes} und \emph{einseitige Polyeder} beziehen.\Fn{76a}{F. Klein und K. Wieghardt, Arch. Math. Phys. (3) 8 (1905), p. 95; F. Klein, Math. Ann. 67 (1909), p. 433; F. Pfeiffer, Zeitschr. Math. Phys. 58 (1910), p. 262.} Diese sollen hier besprochen werden.

In den Knotenpunkten eines ebenen Fachwerks mögen in seiner Ebene wirkende Kräfte angreifen, die ein Gleichgewichtssystem bilden. Es handelt sich um die Bestimmung der in den einzelnen Stäben im Gleichgewichtsfalle auftretenden Spannungen. Das Fachwerk sei zunächst beliebig, statisch bestimmt oder unbestimmt, so daß die Aufgabe auch unendlich viele Lösungen haben oder unlösbar sein kann. Sind Lösungen vorhanden, so läßt sich ihre Ermittlung auf die Bestimmung der „\emph{Selbstspannungen}“ in einem \emph{erweiterten} Fachwerk zurückführen, das man erhält, wenn man zum System der äußeren Kräfte ein Seilpolygon konstruiert und die Seiten dieses Polygons sowie die zwischen seinen Ecken und den Knotenpunkten des Fachwerks verlaufenden Stücke der Aktionslinien dem Fachwerk als neue Stäbe hinzufügt. Man kann sich deshalb von vornherein auf die Aufgabe der Selbstspannungen beschränken, d. h. nach den Spannungen fragen, \NFolio{16}{44}die möglich sind, wenn keine äußeren Kräfte vorhanden sind. Hier hat man zum mindesten die eine triviale Lösung, daß alle Spannungen verschwinden; und allgemein kann man alle möglichen Spannungssysteme aus einer gewissen Anzahl unabhängiger linear und homogen zusammensetzen (IV 5 (Henneberg), Nr. 31).

Es werde jetzt folgende Annahme gemacht: \emph{Das Fachwerk lasse sich in ein System von Polygonen in der Weise auflösen, daß jeder Stab Seite zweier Polygone ist.} Man erhält dann, indem man sich in jedes dieser Polygone ein ebenes Flächenstück eingespannt denkt, ein (degeneriertes) Polyeder \(P\), dessen sämtliche Flächen in derselben Ebene liegen. Es sei ferner \(P\) \emph{zusammenhängend} in dem Sinne, daß man, von einer Fläche \(\alpha_0\) ausgehend, zu jeder anderen auf einem „Wege“ \(\alpha_0,\alpha_1,\alpha_2,\ldots\) gelangen kann, in dem jede Fläche mit der folgenden benachbart ist. Ebenso sollen die zu einer Ecke gehörigen Flächen immer nur einen einzigen Zyklus bilden. Zwecks Herstellung von \Example{48}Kräfteplänen sei ein Nullsystem, dessen Achse zur Fachwerkebene senkrecht ist, ein für allemal fest gewählt. Wird diese Ebene als \(xy\)-Ebene eines orthogonalen \(xyz\)-Koordinatensystems angenommen, so ist es am einfachsten, das Nullsystem zu wählen, welches jeder Ebene \(z=ax+by+c\) den Punkt \(x=b,\ y=-a,\ z=c\) als Pol zuordnet. --- Wir kommen noch überein, wenn \(\varepsilon,\varepsilon'\) zwei beliebige, aber weder zur \(xy\)-Ebene senkrechte, noch zueinander parallele Ebenen sind, mit \((\varepsilon,\varepsilon')\) die Kraft zu bezeichnen, deren Aktionslinie die Projektion der Schnittgeraden auf die \(xy\)-Ebene ist, während ihre Größe und Richtung durch die Projektion der Strecke gegeben wird, die vom Pol von \(\varepsilon\) zum Pol von \(\varepsilon'\) führt. Um eine beliebige in der \(xy\)-Ebene wirkende Kraft in dieser Weise zu bezeichnen, kann man \(\varepsilon\) noch willkürlich wählen, worauf \(\varepsilon'\) eindeutig bestimmt ist.

Das Polyeder \(P\) sei zunächst \emph{zweiseitig} und werde durch Festsetzung des Umlaufssinnes orientiert. Von den beiden Flächen \(\alpha,\beta\), die zu einer Kante \(AB\) gehören, wird dann die eine --- etwa \(\alpha\) --- in dem zur Ecke \(A\) gehörigen Flächenzyklus der anderen unmittelbar vorangehen. Liegt dann eine bestimmte Selbstspannung vor, so sei mit \(\overline{\alpha\beta}\) die in der Kante \(AB\) herrschende Spannung, und zwar genauer die in \(A\) angreifende Kraft, bezeichnet. (Es ist hier zur Vereinfachung der Bezeichnung angenommen, daß jede Kante durch Angabe ihrer beiden Flächen bestimmt ist, diese also nicht noch eine zweite Kante gemein haben.) \(\overline{\alpha\beta}\) und \(\overline{\beta\alpha}\) bezeichnen hiernach, wie vorher \((\varepsilon\varepsilon')\) und \((\varepsilon'\varepsilon)\), entgegengesetzte Kräfte. Einem auf \(P\) verlaufenden Wege \(\alpha_0,\alpha_1,\ldots,\alpha_n\) entspricht, nachdem die Ebene \(\varepsilon_0\) im Raume willkürlich gewählt ist, eindeutig eine Reihe von Ebenen \(\varepsilon_0,\varepsilon_1,\ldots,\varepsilon_n\), wenn gefordert\NFolio{16}{45} wird, daß allemal \((\varepsilon_i\varepsilon_{i+1})\) dieselbe Kraft darstellen soll wie \(\overline{\alpha_i\alpha_{i+1}}\). Einem \emph{geschlossenen} Wege \(\alpha_0,\alpha_1,\ldots,\alpha_n=\alpha_0\) entspricht aber dann und nur dann auch eine \emph{geschlossene} Reihe von Ebenen \((\varepsilon_n=\varepsilon_0)\), wenn die \(n\) Kräfte \(\overline{\alpha_i\alpha_{i+1}}\) einander aufheben. Dies ist sicher der Fall, wenn \(\alpha_0,\alpha_1,\ldots,\alpha_n=\alpha_0\) den zu einer Ecke \(A\) gehörigen Flächenzyklus bilden. Die entsprechenden Ebenen \(\varepsilon\) bilden dann ein \(n\)-Kant, dessen Scheitel senkrecht über \(A\) liegt. Gehört zu jedem geschlossenen Wege auf \(P\) ein Gleichgewichtssystem von Kräften, so erhält man, nachdem \(\varepsilon_0\) gewählt ist, eine eindeutig umkehrbare Beziehung zwischen den sämtlichen Flächen von \(P\) und ebenso vielen Ebenen \(\varepsilon\) im Raume. Diese bilden ein zu \(P\) \emph{isomorphes} Polyeder, das \(P\) zur Projektion hat. Umgekehrt gehört jedes solche Polyeder zu einer bestimmten Selbstspannung des Fachwerks (wobei, entsprechend der willkürlichen Wahl von \(\varepsilon_0\), \(\infty^3\) Polyeder derselben Spannung entsprechen); den zugehörigen Kräfteplan erhält man, indem man das bezüglich des Nullsystems reziproke Polyeder auf die Fachwerkebene projiziert.

Die im vorangehenden gemachte besondere Annahme, daß die zu jedem beliebigen geschlossenen Wege auf \(P\) gehörigen Kräfte sich aufheben, ist nun, wenn \(P\) vom Geschlecht 0 ist, bei jeder Selbstspannung erfüllt. Ist aber \(P\) von höherem Geschlecht, so können auch noch andere Selbstspannungen auftreten. Liegt eine solche vor, so ist die einer Fläche \(\alpha\) von \(P\) nach dem oben beschriebenen Verfahren zugeordnete Ebene \(\varepsilon\) abhängig von dem Wege, auf welchem man von \(\alpha_0\) nach \(\alpha\) gelangt. Berücksichtigt man alle Wege, so erhält man, von den Ebenen \(\varepsilon\) gebildet, statt eines geschlossenen Polyeders einen \emph{unendlichen polyedrischen Komplex}. Aber auch hier ergibt die Projektion des Komplexes das Polyeder \(P\) und stellt die Projektion des reziproken Komplexes einen zugehörigen Kräfteplan dar. Nur wird im allgemeinen\Fn{76b}{In besonderen Fällen erhält man auch hier einen endlichen geschlossenen Kräfteplan, wenn nämlich zu jedem geschlossenen Wege auf \(P\) ein Kräftesystem gehört, das im Gleichgewicht oder einem Kräftepaar äquivalent ist.} auch der Kräfteplan ein Netz sein, in dem jede Stabspannung periodisch wiederkehrend unendlich oft verzeichnet ist. Dementsprechend läßt das Netz gewisse Parallelverschiebungen in sich zu, während die entsprechende Periodizität des räumlichen Komplexes in gewissen affinen Beziehungen ihren Ausdruck findet.

Wenn das Polyeder \(P\) \emph{einseitig} ist, versagt diese Methode zunächst. Zwar erhält man auch hier, wenn man zu einem zu \(P\) isomorphen und sich in \(P\) projizierenden Polyeder das reziproke bildet \NFolio{16}{46}und projiziert, ein zum Fachwerk reziprokes Diagramm; dieses stellt jedoch jetzt nicht mehr den Kräfteplan einer Selbstspannung dar. Doch kann dieser Fall dadurch auf den früheren zurückgeführt werden, daß man in der in Nr. 12 geschilderten Weise ein Polyeder \(P'\) konstruiert, welches \(P\) allenthalben auf beiden Seiten überdeckt. Der Kantenkomplex von \(P'\) stellt dann ein neues, das ursprüngliche doppelt überdeckendes Fachwerk dar. Für dieses kann, da \(P'\) zweiseitig ist, das Spannungssystem nach der früheren Methode behandelt werden. Aus jeder so gewonnenen Selbstspannung des neuen erhält man eine des ursprünglichen Fachwerks, indem man jedem Stabe die Summe der beiden Spannungen erteilt, die in den beiden auf ihm gelagerten Stäben des neuen Fachwerks herrschen. Es läßt sich zeigen, daß so alle Selbstspannungen des ursprünglichen Fachwerks erhalten werden.

Besonders übersichtlich werden die Lösungen, wenn das Polyeder \(P\) die Charakteristik (Nr. 11) 1 hat, wie in dem von Klein a. a. O. näher ausgeführten Beispiel. Denn alsdann ist das Polyeder \(P'\) vom Geschlecht 0. Man braucht daher nur die zu \(P'\) isomorphen und sich in \(P'\) (oder \(P\)) projizierenden Polyeder zu ermitteln; die zu ihnen reziproken Polyeder liefern projiziert die Kräftepläne aller zum Doppelfachwerk gehörigen Selbstspannungen. Unter diesen zu \(P'\) isomorphen Polyedern gibt es solche, die selbst die Doppelfläche eines einseitigen (zu \(P\) isomorphen) Polyeders darstellen, also paarweise zusammenfallende Ecken, Flächen und Kanten haben. Sie alle liefern für das ursprüngliche Fachwerk nur die Selbstspannung 0, und man kann mit ihrer Hilfe leicht alle die zu \(P\) isomorphen Polyeder auseinander ableiten, welche auf eine und dieselbe Lösung des Spannungsproblems führen. Aus diesen Untersuchungen ergibt sich noch der interessante Satz: \emph{Ist \(P\) ein einseitiges Polyeder, so lassen sich stets zur Doppelfläche von \(P\) isomorphe Polyeder konstruieren, die bezüglich einer Ebene symmetrisch sind, und deren Projektion in die Symmetrieebene mit der Projektion von \(P\) zusammenfällt.}

Bezüglich der hier auseinandergesetzten Methode der Spannungsbestimmungen muß noch ein Umstand hervorgehoben werden. Bei dieser Methode wird das Fachwerk, das geometrisch betrachtet zunächst nur einen Streckenkomplex darstellt, durch Einfügung ebener Blätter zu einem Polyeder ausgestaltet. Dieses Verfahren ergibt sich in den einfacheren Fällen, wenn nämlich keine Überkreuzung von Stäben stattfindet, ganz ungezwungen. Man wird dann die Aufgabe der Flächeneinfügung naturgemäß durch die Forderung präzisieren, daß eines der Blätter das Umrißpolygon ausfülle, alle anderen eben \NFolio{16}{47}dieselbe Fläche einfach und lückenlos überdecken sollen. Eine solche bestimmte Vorschrift fehlt aber in den komplizierteren Fällen, und hier erscheint das ganze Verfahren darum künstlich. In der Tat ist der Zusammenhang zwischen Fachwerk und Polyeder kein so enger, daß man etwa Begriffe wie Geschlecht, Ein- und Zweiseitigkeit auf das Fachwerk an sich übertragen könnte. Denn die Wahl der einzuspannenden Blätter kann im allgemeinen sehr verschieden getroffen werden, und häufig finden sich unter den Polyedern, die in solcher Weise aus demselben Fachwerk hervorgehen, sowohl solche verschiedenen Geschlechtes als auch einseitige und zweiseitige. Es sei in dieser Hinsicht nur an das in Nr. 12 erwähnte einseitige Heptaeder erinnert, das seine Ecken und Kanten mit einem regulären Oktaeder gemein hat, und auf das sterneckige Zwölfflach (Nr. 43) vom Geschlecht 4 verwiesen, welches dieselben Ecken und Kanten hat wie ein reguläres Ikosaeder.

\section*{III. Morphologie der Polyeder.}

\textbf{17. Schematische Darstellungen der Polyedertypen.} Das \emph{Problem der Aufstellung der verschiedenen Typen}, insbesondere \emph{konvexer} Polyeder, von Euler aufgeworfen, wird erst in der Mitte des vorigen Jahrhunderts von Kirkman, Cayley, Möbius, Catalan wieder aufgenommen. Zunächst handelt es sich darum, einen Polyedertypus durch die Art seiner \emph{Bezeichnung} unzweideutig festzulegen. Da die Bemühungen, den \Example{77}Typus durch bloße Angaben von Zahlen, wie \(e,f,k,e_i,k_i\) (Nr. 9) zu charakterisieren, aussichtslos erschienen, so waren andere Methoden aufzusuchen. Die gebräuchlichste Darstellungsform ist die durch \emph{Flächen-} oder \emph{Eckenausdrücke}, die sich bei Kirkman, Cayley und Möbius findet.\footnote{Th. P. Kirkman, Manchester mem. (2) 12 (London 1855), p. 47--70; A. Cayley, ebenda (3) 1 (1862), p. 248--256; A. F. Möbius, Leipz. Ber. 17 (1865) \(=\) Werke 2, p. 478 u. 500.} Das (geschlossene) Polyeder \(\mathfrak P\) habe die Ecken \(A_1,\ldots,A_e\), die Flächen \(\alpha_1,\ldots,\alpha_f\). Die in den Flächen \(\alpha_i\) gelegenen Ecken ordnen sich zyklisch zu einem Polygon. Schreibt man die \(f\) Polygone in der üblichen Weise auf, so hat man den Typus fixiert. Denn jedes zu \(\mathfrak P\) isomorphe Polyeder, aber auch nur ein solches\footnote{Hier und im folgenden wird vorausgesetzt, daß jede Kante sowohl durch ihre beiden Ecken, als auch durch ihre beiden Flächen eindeutig bestimmt ist. Die erste Bedingung ist bei geradlinigen ebenflächigen Polyedern im Euklidischen Raume, wenn ein Zusammenfallen von Kanten nicht zugelassen wird, immer erfüllt. Andernfalls können Ausnahmen eintreten. --- Genaueres über die Bestimmbarkeit des Typus durch Flächen- bzw. Eckenausdrücke s. Nr. 32.}, \NFolio{16}{48}läßt dieselbe Bezeichnung zu. Hat man die Schemata zweier Polyeder, so ist man in der Lage, zu prüfen, ob das eine durch eine Permutation der Buchstaben in das andere überführbar ist, ob also die Polyeder isormoph\Sic{16-17} sind. Häufig wird das Schema in der Form \emph{symbolischer Gleichungen} geschrieben. So stellen die Gleichungen
\[\left\{ \begin{aligned} \alpha_1&=A_1A_2A_3A_4, & \alpha_2&=A_5A_6A_7A_8\\ \alpha_3&=A_1A_4A_6A_5, & \alpha_4&=A_2A_8A_7A_3\\ \alpha_5&=A_3A_7A_6A_4, & \alpha_6&=A_1A_5A_8A_2 \end{aligned} \right. \tag{18}\]
den durch den Würfel repräsentierten Typus dar. Die erste Gleichung besagt, daß die in \(\alpha_1\) gelegenen Ecken das Polygyon\Sic{16-18} \(A_1A_2A_3A_4\) bilden. Die zu dieser Darstellung \emph{reziproke}, welche die zu jeder Ecke gehörigen Flächen in zyklischer Folge gibt, lautet für dasselbe Hexaeder:
\[\left\{ \begin{alignedat}{4} A_1&=\alpha_1\alpha_3\alpha_6,\quad& A_2&=\alpha_1\alpha_6\alpha_4,\quad& A_3&=\alpha_1\alpha_4\alpha_5,\quad& A_4&=\alpha_1\alpha_5\alpha_3,\\ A_5&=\alpha_3\alpha_2\alpha_6,& A_6&=\alpha_2\alpha_3\alpha_5,& A_7&=\alpha_2\alpha_5\alpha_4,& A_8&=\alpha_2\alpha_4\alpha_6. \end{alignedat} \right. \tag{19}\]
Ist das Polyeder zweiseitig, so empfiehlt es sich, beim Aufschreiben der Ecken- oder Flächenzyklen, wie es hier geschehen, das \emph{Kantengesetz} zu berücksichtigen. Eine dritte Form der Darstellung durch \emph{Kantenausdrücke}, welche Cayley gibt, lautet hier:
\[\left\{ \begin{alignedat}{3} A_1A_2&=\alpha_1\alpha_6,\quad& A_1A_4&=\alpha_1\alpha_3,\quad& A_1A_5&=\alpha_3\alpha_6,\\ A_2A_3&=\alpha_1\alpha_4,& A_2A_8&=\alpha_4\alpha_6,& A_3A_4&=\alpha_1\alpha_5,\\ A_3A_7&=\alpha_4\alpha_5,& A_4A_6&=\alpha_3\alpha_5,& A_5A_6&=\alpha_2\alpha_3,\\ A_5A_8&=\alpha_2\alpha_6,& A_6A_7&=\alpha_2\alpha_5,& A_7A_8&=\alpha_2\alpha_4, \end{alignedat} \right. \tag{20}\]
d. h. die \emph{Verbindungskante} \(A_1A_2\) ist mit der \emph{Schnittkante} von \(\alpha_1\) und \(\alpha_6\) identisch usf. Ist eins der drei Schemata gegeben, so kann man die beiden andern daraus ableiten.

Eine andere Methode, die wir als die \emph{Darstellung durch ein rechteckiges Schema} bezeichnen wollen, ist folgende (Kirkman\footnote{London Proceed. (1856), p. 413--418.}, Catalan\footnote{J. éc. polyt. 24 (1865), p. 11 f.}): Es sei \((c_{ij})\) eine \emph{rechteckige Matrix aus Einsen und Nullen}, deren \emph{Zeilen} und \emph{Spalten} den \emph{Flächen} und \emph{Ecken} des Polyeders zugeordnet sind. \(c_{ij}=1\) bedeutet, daß \(\alpha_i\) und \(A_j\) \emph{inzident} sind (\(A_j\) auf \(\alpha_i\) liegt), \(c_{ij}=0\), daß \(\alpha_i\) und \(A_j\) \emph{nicht inzident} sind. Das Schema unseres Hexaeders wird
\[\left\{ \begin{array}{cccccccc} 1&1&1&1&0&0&0&0\\ 0&0&0&0&1&1&1&1\\ 1&0&0&1&1&1&0&0\\ 0&1&1&0&0&0&1&1\\ 0&0&1&1&0&1&1&0\\ 1&1&0&0&1&0&0&1. \end{array} \right. \tag{21}\]

\NFolio{16}{49}Jede Zeile gibt die in einer Fläche gelegenen Ecken an, aber im allgemeinen nicht in ihrer zyklischen Anordnung. Indessen kann man doch diese in vielen Fällen rekonstruieren. Und nur dann ist dieses Schema zur Bezeichnung des Typus brauchbar. So kann man z. B. bei Beschränkung auf konvexe Polyeder aus dem letzten Schema die andern wiedergewinnen. Dann nämlich entspricht jeder quadratischen Untermatrix zweiten Grades, die aus lauter Einsen besteht, eine Kante (wie z. B. in (21) \(\begin{smallmatrix}c_{34}&c_{36}\\c_{54}&c_{56}\end{smallmatrix}\) die Kante \(\alpha_3\alpha_5=A_4A_6\)), so daß man zunächst das Schema (20), also auch die beiden andern herstellen kann. Das rechteckige Schema ist bis auf die Anordnung seiner Zeilen und Spalten bestimmt. Vertauscht man die Zeilen mit den Spalten, so erhält man den \emph{reziproken Typus}.

Existiert auf dem Polyeder ein Kantenpolygon, welches durch jede Ecke genau einmal hindurchgeht, und ordnet man die Ecken \(A_1,A_2,\ldots\) so, wie sie in diesem Polygon aufeinander folgen, so gibt, wie Kirkman bemerkt, jede Zeile des reckteckigen\Sic{16-19} Schemas auch die Ecken des zugehörigen Flächenpolygons in ihrer zyklischen Folge. Ist diese Bemerkung auch nebensächlicher Natur, weil eben ein solches Kantenpolygon (auch bei konvexen Polyedern) nicht immer existiert, so ist doch die Konstatierung eben dieser Tatsache um so wertvoller, schon weil sie manchen vergeblichen Versuchen, das Gegenteil zu beweisen, ein Ende macht. So lassen sich z. B. die Ecken nicht sämtlich ohne Wiederholung in einem geschlossenen Kantenzuge durchlaufen, wenn, wie bei dem in der Figur dargestellten konvexen 10-Flach die Anzahl aller Ecken ungerade, in jeder einzelnen Fläche aber gerade ist. (Kirkman, a. a. O. p. 417.)

\begin{center} \Fig{16-3} \end{center}

\textbf{18. Konstruktive Ableitung konvexer \((f+1)\)-Flache aus \(f\)-Flachen.} Um die verschiedenen Typen konvexer Polyeder sämtlich zu erhalten, verwenden Kirkman, Cayley und Möbius Methoden, die man als \emph{genetische} bezeichnen kann, und die in naher Beziehung zu denjenigen Beweisen des Eulerschen Theorems (3) stehen, die, wie der von Euler selbst gegebene, einen Schluß von \(e\) auf \(e+1\) oder \(f\) auf \(f+1\) benutzen. --- Wird von einem konvexen \(f\)-Flach \(\mathfrak P_f\) mittels einer Ebene \(\alpha\) ein Stück fortgeschnitten, so jedoch, daß keine seiner Flächen vollständig fortfällt, so bleibt ein \((f+1)\)-Flach \(\mathfrak P_{f+1}\) zurück. Liegt anderseits ein konvexes \((f+1)\)-Flach \(\mathfrak P_{f+1}\) vor, und ist \(\alpha\) eine seiner Grenzebenen, so kann zwar (im Euklidischen Raume)\NFolio{16}{50} nicht immer \(\mathfrak P_{f+1}\) aus einem \(f\)-Flach durch Schnitt mit der Ebene \(\alpha\) erzeugt werden, da nach Fortlassung der Ebene \(\alpha\) die übrigen Ebenen keinen endlichen \(\mathfrak P_{f+1}\) enthaltenden Raum einzuschließen brauchen (s. Nr. 39), aber, wenn nicht gerade \(\mathfrak P_{f+1}\) eine Pyramide und \(\alpha\) ihre Grundfläche ist, so gibt es unter den zu \(\mathfrak P_{f+1}\) \emph{kollinearen} und also auch \emph{isomorphen} Polyedern stets solche, die durch einen Schnitt mittels der entsprechenden Ebene \(\alpha'\) aus einem \(f\)-Flach hervorgehn. Es ist daher \emph{jeder \((f+1)\)-flächige Typus aus gewissen \(f\)-flächigen mittels eines ebenen Schnittes ableitbar.} Man kann überdies verfügen, daß die Schnittfläche ein \emph{Dreieck, Viereck} oder \emph{Fünfeck} sein soll, da diese Flächengattungen nicht sämtlich fehlen können (Nr. 9).

\textbf{19. Dreikants- und Dreiecks-(Trigonal-)Polyeder.} Diesen Betrachtungen, die sich auf \emph{beliebige} konvexe Polyeder beziehen, sind nun solche hinzuzufügen, die speziell die \emph{Dreikantspolyeder}, d. h. diejenigen konvexen Polyeder betreffen, bei denen von jeder Ecke 3 Kanten ausgehen. Bei einem solchen Polyeder sind durch jede der Zahlen \(e,f,k\) die beiden andern mitbestimmt; es wird
\[ e=2f-4,\qquad k=3f-6 \]
(dies sind die größten Werte, die \(e\) und \(k\) bei gegebenem \(f\) überhaupt haben können). Sieht man, wie es bei den zuletzt besprochenen Konstruktionen geschah, die Ebenen des Polyeders als die \emph{primären} Elemente, die Kanten und Ecken als die durch sie bestimmten an, so wird man es als einen \emph{speziellen Fall} betrachten, wenn mehr als drei Ebenen eine gemeinsame Ecke haben. Aus diesem Grunde werden in V. Eberhards \emph{Morphologie der Polyeder} (Leipzig 1891), die sich nach einigen einleitenden Bemerkungen ausschließlich mit Dreikantspolyedern befaßt, diese als \emph{allgemein}, alle andern als \emph{singulär} bezeichnet. Als \emph{Grad der Singularität} eines Polyeders wird die Zahl
\[ e_4+2e_5+3e_6+\ldots=2k-3e \]
betrachtet, d. i. die Anzahl der unabhängigen Bedingungen, denen die \(f\) Ebenen unterworfen werden. Werden die Ebenen eines konvexen \(f\)-Flachs im Raume bewegt, so werden sie, solange die Verschiebungen hinlänglich klein sind, nicht aufhören, ein konvexes \(f\)-Flach zu bilden; aber man kann die Verschiebungen, wenn sie auch beliebig klein bleiben sollen, so einrichten, daß keine 4 Ebenen durch einen Punkt gehen. Jedes beliebige konvexe Polyeder kann daher als \emph{Grenzfall von konvexen Dreikantspolyedern} erhalten werden. Ein Dreikantspolyeder aber wird bei kleinen Verschiebungen seiner Ebenen stets ein solches bleiben.

\NFolio{16}{51}Aus diesen Überlegungen ergibt sich nun auch ein Verfahren, welches die Ableitung aller Dreikantspolyeder im Prinzip gestattet. Ist nämlich \(\mathfrak P_{f+1}\) ein solches mit \(f+1\) Flächen, welches aus einem \(f\)-Flach durch Schneiden mittels einer Ebene \(\alpha\) hervorgeht, so darf man nicht nur, wie früher, voraussetzen, daß die Schnittfläche ein 3-, 4- oder 5-Eck ist, sondern auch, daß unter den (3, 4 oder 5) von dem Schnitt betroffenen Ebenen von \(\mathfrak P_f\) keine 4 durch einen Punkt gehen. Andernfalls könnte man durch eine kleine Verschiebung dieser Ebenen den Übelstand beseitigen, ohne den Typus von \(\mathfrak P_{f+1}\) zu ändern. Mit andern Worten: Es darf auch \(\mathfrak P_f\) als Dreikantspolyeder vorausgesetzt werden. Je nachdem die Schnittfläche ein 3-, 4- oder 5-Eck ist, schneidet \(\alpha\) von \(\mathfrak P_f\) eine Ecke oder zwei benachbarte Ecken oder drei aufeinander folgende Ecken einer mindestens vierkantigen Fläche ab.\footnote{V. Eberhard, Morphologie, \S~3; Brückner, V. u. V., p. 84. 85.} Die Figuren erläutern diese Prozesse. Der Typus des entstandenen \(\mathfrak P_{f+1}\) hängt bloß von der Wahl der wegzuschneidenden Ecken ab und kann sofort, etwa durch Aufschreiben der Flächenausdrücke, fixiert werden, wenn \(\mathfrak P_f\) in dieser Weise aufgeschrieben war. Sind alle Typen \(\mathfrak P_f\) bekannt, so erhält man, indem man auf jeden die drei verschiedenen „\emph{Fundamentaloperationen}“ auf alle möglichen Arten anwendet, alle Typen \(\mathfrak P_{f+1}\). Natürlich erhält man zunächst jeden Typus mehrfach; es sind also noch die erhaltenen Schemata auf Isomorphismus zu prüfen.

\begin{center} \Fig{16-4} \end{center}

Ordnet man die Ebenen zweier konvexer \(f\)-Flache \(\mathfrak P_f,\mathfrak P'_f\) \((f>4)\) einander in beliebiger Weise eindeutig zu, so ist es stets möglich, das eine in das andere unter Wahrung des Charakters als konvexes \(f\)-Flach kontinuierlich so überzuführen, daß erstens jede Ebene in die zugeordnete übergeht, zweitens das bewegte Polyeder abgesehen von einer endlichen Anzahl von Momenten ein Dreikantspolyeder ist, \NFolio{16}{52}drittens in diesen Momenten außer \Example{19}dreikantigen Ecken nur eine einzige vierkantige vorkommt. Der Durchgang durch dieses Stadium wird als \emph{Kreuzung} bezeichnet. Nur bei der Kreuzung tritt eine \emph{Änderung im Typus} des Polyeders ein. Ist in diesem Momente \(O\) die vierkantige Ecke, und sind \(\alpha,\beta,\gamma,\delta\) die durch sie gehenden Flächen in ihrer zyklischen Folge, so werden vor der Kreuzung zwei gegenüberliegende Flächen, etwa \(\alpha\) und \(\gamma\), eine Kante \(p=(\alpha,\gamma)\) gemein haben, während \(\beta\) und \(\delta\) nicht benachbart sind und je eine Ecke der Kante \(p\) enthalten. Nach der Kreuzung sind dann \(\beta\) und \(\delta\) benachbart, \(\alpha\) und \(\gamma\) hingegen nicht mehr. --- Eine Kante \(p=(\alpha,\gamma)\) heißt \emph{Kreuzungskante}, wenn die beiden Flächen \(\beta,\delta\), die noch je eine Ecke der Kante \(p\) enthalten, nicht benachbart sind. Es ist nämlich alsdann möglich, durch eine Bewegung der Ebenen eine Kreuzung herbeizuführen, bei welcher die Kante \((\alpha,\gamma)\) ausgeschieden und dafür \((\beta,\delta)\) eingeführt wird, während sonst der Kantenbestand keine Änderung erfährt. Auch hier ist der Typus des durch Kreuzung entstandenen \(\mathfrak P_f\) durch den ursprünglichen Typus und die Wahl der Kreuzungskante bestimmt. \emph{Indem man von einem bestimmten Typus, etwa dem des \((f-2)\)-seitigen Prismas, ausgeht und so lange den Kreuzungsprozeß auf ihn und alle neu entstandenen Typen anwendet, bis keine neuen mehr entstehen, hat man eine zweite Methode, um alle Dreikants-\(f\)-Flache herzuleiten.} Sie hat den Vorzug, daß sie nicht die vorangegangene Ermittlung der \((f+1)\)\Sic{16-41}-Flache voraussetzt.\footnote{Morphologie, p. 21 ff.; Brückner, V. u. V., p. 81 f.}

\begin{center} \Fig{16-5} \end{center}

Eine Kante, die in einem Dreieck auftritt, kann nicht Kreuzungskante sein. Abgesehen vom Tetraeder gibt es kein Dreikantspolyeder ohne Kreuzungskanten und keins, in dem benachbarte Dreiecke vorkommen. Die Zahl der von einer Ecke ausgehenden Kreuzungskanten ist 1, wenn an der Ecke ein Dreieck liegt, sonst 2 oder 3. Für \(f\geq 6\) gibt es Polyeder, deren \emph{sämtliche \(3f-6\) Kanten Kreuzungskanten} sind; z. B. das \((f-2)\)-seitige Prisma. Die Frage nach der \emph{Minimalzahl der Kreuzungskanten} bei gegebenem \(f\) hängt eng zusammen mit der Frage nach der \emph{Minimalzahl der Dreiecke}. Diese beträgt (für \(f>5\)) \NFolio{16}{53}\(\left[\frac{2f-4}{3}\right]\), jene ist \(f-2\), wenn \(f\equiv 2\pmod 3\) ist, in allen andern Fällen beträgt sie \(f-1\).\Fn{82a}{Morphologie, p. 26; Brückner, V. u. V., p. 82. Den Fall \(f\equiv 0\pmod 3\) hat erst Brückner vollständig erledigt. --- Das Zeichen \([x]\) bedeutet die größte ganze Zahl \(\leq x\).}

Bei zwei isomorph aufeinander bezogenen konvexen Polyedern \(\mathfrak P,\mathfrak P'\) kann man \emph{eigentlichen} und \emph{uneigentlichen Isomorphismus} unterscheiden, je nachdem zwei Punkte, die entsprechende Flächen entsprechend umlaufen (von außen betrachtet) denselben oder entgegengesetzten Umlaufssinn zeigen. Für eigentlich isomorphe Dreikantspolyeder hat Eberhard den \emph{Kontinuitätssatz} bewiesen: \emph{Es läßt sich das eine unter ständiger Wahrung des Typus in das andere überführen.} Der Beweis wird durch Induktion geführt.\footnote{Morphologie, p. 26.}

In analoger Weise wie die \emph{Dreikantspolyeder} können die \emph{Dreieckspolyeder} behandelt werden. Die \emph{Fundamentalkonstruktionen}, mittels derer man aus den konvexen Dreieckspolyedern \(\mathfrak P_e\) mit \(e\) Ecken diejenigen mit \(e+1\) Ecken ableitet, bestehen darin, daß man aus \(\mathfrak P_e\) ein Dreieck oder zwei benachbarte oder drei an einer wenigstens vierseitigen Ecke aufeinander folgende ausschaltet und die 3, 4 oder 5 Kanten des so entstandenen Randes mit einer neu einzuführenden Ecke durch Dreiecke verbindet. Diese kann so gewählt werden, daß das entstehende Polyeder wieder konvex ist. Man hat hier noch den Vorteil, daß man im Euklidischen Raume nicht nur alle \emph{Typen} von Trigonalpolyedern, sondern auch alle \emph{Einzelindividuen} vom Tetraeder ausgehend erhalten kann, während dies, wie erwähnt (Nr. 18), bei Dreikantspolyedern nur im projektiven Raume gilt. Die hier beschriebene Erzeugungsweise rührt von Möbius (1858) her, der auch die verschiedenen Typen von Trigonalpolyedern bis zu 8 Ecken ableitete.\footnote{Werke 2, p. 522--538 (aus dem Nachlaß).} Dieselbe Aufgabe löste Cayley (1860)\footnote{Manchester mem. (3) 1 (1862), p. 248--256.}, während Kirkman schon früher (1855) die entsprechende Bestimmung der Dreikantspolyeder, ebenfalls bis \(f=8\), durchführte.\footnote{Manchester mem. (2) 12 (1855), p. 47--70.} Man erhält für \(f=4\) einen Typus (Tetraeder), für \(f=5\) einen (Typus des dreiseitigen Prismas), für \(f=6\) 2 Typen, von denen der eine durch den Würfel repräsentiert wird. Zwei für jedes \(f>6\) verschiedene Typen sind das \((f-2)\)-seitige Prisma und das „Normal-\(f\)-Flach“\footnote{V. Eberhard, J. f. Math. 106 (1890), p. 100.}, das einzige \(f\)-Flach, \NFolio{16}{54}welches zwei \((f-1)\)-Ecke besitzt. Die Figur stellt ein solches für \(f=9\) dar. Für die Gesamtzahl \(\psi(f)\) aller Typen konvexer \(f\)-Flache mit dreikantigen Ecken ergibt sich weiter \(\psi(7)=5,\ \psi(8)=14\). M. Brückner bestimmte ferner die Werte \(\psi(9)=50,\ \psi(10)=233\).\footnote{V. u. V. Die Tafeln II bis V enthalten die Zeichnungen aller Dreikantspolyeder bis \(f=10\).} Diese Resultate dürfen als gesichert gelten. O. Hermes gibt noch weiter an \(\psi(11)=1250,\ \psi(12)=7533\).\footnote{J. f. Math. 120 (1899), p. 59.}

\begin{center} \Fig{16-6} \end{center}

\textbf{20. Anzahlbestimmungen bei Polyedern.} Die zuletzt besprochenen Untersuchungen lassen es nicht zweifelhaft erscheinen, daß die Funktion \(\psi(f)\) bei aller Tendenz, mit \(f\) zu wachsen, doch nach Art \emph{zahlentheoretischer Funktionen} einen ganz unregelmäßigen Verlauf hat, so daß die wiederholt von J. Steiner aufgeworfene Frage nach dem \emph{allgemeinen Bildungsgesetz} von \(\psi(f)\) in dieser Form kaum zu beantworten sein dürfte. Die Frage nach dem \emph{asymptotischen Verlauf} von \(\psi(f)\) ist anscheinend nie in Angriff genommen worden. Mit der Anzahlbestimmung bei einer speziellen Klasse konvexer Dreikantspolyeder der \emph{Grundflache} hat sich Th. P. Kirkman eingehend beschäftigt.\footnote{London Phil. Trans. (1856), p. 399--411. Die Bezeichnung „Grundflach“ rührt von O. Hermes her, Berlin Progr. d. Köllnischen Gymn. 1894 u. 1896.} Es sind dies solche Polyeder, welche unter ihren \(f\) Flächen ein \((f-1)\)-Eck (die \emph{Grundfläche}) besitzen, das also zu sämtlichen übrigen Flächen benachbart ist. Unter diesen müssen sich wenigstens \emph{zwei} Dreiecke befinden. Bezeichnen \(a_1,\ldots,a_{f-1}\) ihre Kantenzahlen in der zyklischen Folge, in der sich die Flächen um die Grundfläche herum gruppieren, und ist etwa \(a_i=3\), so geht das Grund-\(f\)-Flach durch einen dreieckigen Schnitt aus einem Grund-\((f-1)\)-Flach hervor, dessen Zahlenzyklus erhalten wird, indem man \(a_i\) streicht und die beiden benachbarten Zahlen \(a\) um je 1 vermindert. Indem man auf die zyklische Zahlenfolge \(a_1,\ldots,a_{f-1}\) diesen Reduktionsprozeß \((f-4)\)-mal anwendet, muß man schließlich zu dem dem Tetraeder entsprechenden Zyklus \(3,3,3\) gelangen. Hiernach hat man eine Methode, um zu prüfen, ob ein vorgelegter Zahlenzyklus wirklich einem Grundflach entspricht, und erkennt auch leicht, daß er sicher nicht mehr als einem entsprechen kann, wenn isomorphe nicht unterschieden werden.

\NFolio{16}{55}Das Grund-\(f\)-Flach kann gewisse Symmetrieverhältnisse (\emph{Isomorphismen in sich selbst}) aufweisen, die sich darin äußern, daß der Zahlenzyklus \(a_1,\ldots,a_{f-1}\) bei gewissen zyklischen Vertauschungen oder auch bei einer Umkehrung der Reihenfolge ungeändert bleibt. Es zeigt sich, daß nur zyklische Vertauschungen zweiter oder dritter Ordnung möglich sind, und dies führt zu einer Einteilung der Grundflache in 6 Klassen. Die Einteilung erweist sich nützlich für die Aufstellung von \emph{Rekursionsformeln zur Bestimmung der Anzahl der Grund-\(f\)-Flache}. Diese sind aber sehr kompliziert, so daß schon für kleine Werte von \(f\) die Berechnung mühselig wird. Als einfaches Resultat sei nur erwähnt: Die Anzahl der Grund-\(f\)-Flache \((f>6)\) mit 2 Dreiecken ist
\[ 2^{\frac{f-8}{2}}\left(2^{\frac{f-6}{2}}+1\right) \quad\text{oder}\quad 2^{\frac{f-7}{2}}\left(2^{\frac{f-7}{2}}+1\right), \]
je nachdem \(f\) gerade oder ungerade ist. Das Problem der Grund-\(f\)-Flache ist im wesentlichen identisch mit der Aufgabe der Bestimmung der verschiedenen (allomorphen) Zerlegungen eines konvexen ebenen \((f-1)\)-Ecks in Dreiecke durch Diagonalen.\footnote{London Phil. Trans. (1859), p. 145--161.}

\textbf{21. Das allgemeine Problem der kombinatorischen Aufstellung der Typen konvexer Polyeder.} Bei den in Nr. 17 besprochenen schematischen Darstellungen eines Polyeders war dieses als geometrisch gegeben gedacht. Es liegt nahe, die Fragestellung umzukehren, also \emph{von einem gegebenen Schema auszugehen und ein ihm entsprechendes Polyeder zu suchen}. Dies erfordert aber natürlich, vorerst \emph{die Bedingungen zu untersuchen, denen ein Schema genügen muß, um durch ein Polyeder, insbesondere ein konvexes, realisierbar zu sein}. Es sei also etwa eine rechteckige Matrix von Nullen und Einsen gegeben. Wie entscheidet man, ob es ein ihr entsprechendes konvexes Polyeder gibt? Es ist verhältnismäßig leicht, diese Bedingungen aufzustellen, da ihre Notwendigkeit in die Augen springt; aber erst, wenn sie auch als \emph{hinreichend} erwiesen sind, ist man berechtigt, das \emph{Problem der Aufstellung der verschiedenen (konvexen) Polyedertypen}, wie dies öfters geschehen ist, als \emph{ein rein kombinatorisches} zu bezeichnen.\footnote{So z. B. Kirkman, Manchester mem. (2) 12 (1855), p. 70.} Die ersten Erörterungen über die Bedingungen eines Polyederschemas finden sich wohl bei Kirkman. Er bemerkt bezüglich des Schemas der Flächenausdrücke, daß kein Punkt (Punktsymbol) in demselben Ausdruck mehrfach auftreten darf, und daß jedes in einem solchen Ausdruck benachbart auftretende Punktepaar auch noch in einem zweiten als \NFolio{16}{56}benachbartes erscheinen müsse. Aber hieraus folgt noch nicht einmal, daß die zu einer Ecke gehörigen Flächen einen einzigen Zyklus bilden. Cayley fügt hinzu, daß zwei in einem Flächenausdruck nichtbenachbart auftretende Punkte sich nicht in einem zweiten Flächenausdruck zugleich vorfinden dürfen.\footnote{On the Analytic Problem of the Polyhedra. Note zu Kirkmans Arbeit On autopolar Polyedra, Phil. Trans. 1857.} Er glaubte darin eine für alle Polyeder gültige Bedingung zu erkennen. Als er später merkte, daß sie bei einigen Poinsotschen Sternpolyedern nicht erfüllt ist, schränkte er seine frühere Angabe dahin ein, daß sie für \emph{gewöhnliche} Polyeder gelte.\footnote{London, Edinb. and Dublin, Phil. Magaz. 17 (1859).} Aber auch das ist unrichtig, sofern man annimmt --- und nach dem Zusammenhange, in welchem Cayley dies schreibt, ist diese Annahme wohl berechtigt --- daß durch den Zusatz „gewöhnlich“ nur eine Selbstdurchdringung des Polyeders und der Polyederpolygone ausgeschlossen sein soll.\footnote{Auch eine Beschränkung auf Eulersche Polyeder würde nicht genügen (vgl. Nr. 28). Bei konvexen Polyedern ist die Bedingung erfüllt.}

Beschränkt man sich auf \emph{konvexe Dreikantspolyeder} (oder Trigonalpolyeder), so liefern die in Nr. 19 besprochenen Methoden ein, wenn auch sehr umständliches \emph{Verfahren, die Realisierbarkeit eines vorgelegten Schemas, etwa einer rechteckigen Matrix, zu prüfen}. Enthält sie \(f\) Zeilen, so kann man (Nr. 19) die sämtlichen konvexen Dreikantspolyeder mit \(f\) Flächen ableiten. Dann kann man aber auch ihre Schemata aufstellen und prüfen, ob eines von ihnen mit dem vorgelegten übereinstimmt. Für das viel umfassendere Gebiet \emph{aller} konvexen Polyeder ist aber nicht einmal ein \emph{solches} Verfahren aus dem in der Literatur vorliegenden Material zu entnehmen. Die bei der zur Ableitung der \((f+1)\)-Flache aus den \(f\)-Flachen benutzten Methode der Fundamentalkonstruktionen gemachte Beschränkung auf Dreikantspolyeder erweist sich bei näherer Prüfung als \emph{durchaus wesentlich}. Es muß dies betont werden, weil verschiedentlich Methoden angegeben werden, welche die Ableitung aller konvexen Polyedertypen leisten sollen. Sie gehen zumeist darauf aus, das allgemeine Problem auf den speziellen Fall der Dreikantspolyeder zurückzuführen, halten aber einer näheren Prüfung nicht stand. So geht O. Hermes\footnote{J. f. Math. 120 (1899), p. 305 ff.} von der Bemerkung aus, daß man ein konvexes Polyeder \(\mathfrak P\) mit \(r\) mehrkantigen (d. h. mehr als dreikantigen) Ecken \(O_1,\ldots,O_r\) dadurch auf ein Dreikantspolyeder \(\mathfrak P'\) reduzieren kann, daß man \(r\) kleine Pyramiden abschneidet, deren jede eine dieser Ecken zur Spitze hat. In \NFolio{16}{57}\(\mathfrak P'\) sind an Stelle der mehrkantigen \emph{Ecken} ebensoviele mehrkantige \emph{Flächen} \(\omega_1,\ldots,\omega_r\) getreten. Aus \(\mathfrak P'\) gewinnt man wieder \(\mathfrak P\), indem man die Nachbarflächen einer jeden Fläche \(\omega\) bis zu ihrem gemeinsamen Schnittpunkt verlängert. Um aber darauf eine Ableitung aller konvexen Polyeder aus den Dreikantspolyedern zu gründen, genügt es nicht, deren Typen zu kennen, sondern \emph{man muß auch überdies wissen, ob unter den unendlich vielen Repräsentanten eines solchen Typus, der die mehrkantigen Flächen \(\omega_1,\ldots,\omega_r\) besitzt, auch solche existieren, bei welchen die Nachbarflächen einer jeden Fläche \(\omega\) (verlängert) durch einen Punkt gehen}. Dies untersucht Hermes nicht, sondern gibt nur einige Fälle an, in denen solche Repräsentanten offenbar \emph{nicht} existieren, während seine übrigen Angaben darüber, wie man die Nachbarflächen durch Drehung in die gewünschte Lage bringen könne, \emph{unrichtig} sind. --- In anderer Weise sucht M. Brückner die Reduktion auf Dreikantspolyeder durchzuführen.\footnote{V. u. V., p. 82 f.} Er nennt, in Verallgemeinerung des von Eberhard eingeführten Begriffs, eine Kante \(AB\) eines beliebigen konvexen Polyeders \(\mathfrak P\) \emph{Kreuzungskante}, wenn, von den durch \(AB\) gehenden Flächen \(\alpha,\beta\) abgesehen, keine durch \(A\) gehende Fläche mit einer solchen durch \(B\) eine Ecke gemein hat. Nunmehr wird verlangt, \emph{das Polyeder so zu variieren, daß die Kreuzungskante \(AB\) zu einem Punkt zusammenschrumpft}. Durch wiederholte Anwendung dieses Prozesses können in der Tat, wie leicht zu sehen, alle konvexen Polyeder aus denen mit nur dreikantigen Ecken abgeleitet werden. Dasselbe Verfahren findet sich schon 1857 bei Th. P. Kirkman\footnote{Phil. Trans. 1857.}, der die Kreuzungskanten unter der Bezeichnung \emph{edges convanescibles} einführt. Aber weder hier noch bei Brückner ist der Nachweis versucht, daß die verlangte Variation des Polyeders stets durchführbar ist. Indessen hat Kirkman im Zusammenhange mit diesen Untersuchungen einen Satz bewiesen, der bei der Erledigung des hier besprochenen Problems als Hilfssatz verwertbar ist (s. Nr. 31).

\textbf{22. Geordnete Komplexe.} Zur Erledigung der in der letzten Nummer aufgeworfenen Fragen erscheint es geboten, den \emph{geometrischen} Untersuchungen \emph{kombinatorische} voranzuschicken, statt \emph{wirklicher} Polyeder \emph{Schemata} zu behandeln, denen gewisse aus der Betrachtung wirklicher Polyeder abstrahierte \emph{Bedingungen kombinatorischer Art} auferlegt sind, von denen aber auch nichts weiter verlangt wird, als daß sie die einmal fixierten Bedingungen erfüllen. Erst wenn diese Behandlung bis zu einem gewissen Punkte gefördert ist, kann die geometrische\NFolio{16}{58} Untersuchung darüber, ob und wie ein solches Schema \emph{geometrisch realisierbar} ist, mit Erfolg einsetzen. Es stehen diese Vorstudien natürlich in nächster Beziehung zur Analysis situs (in ihrem kombinatorischen Teil); aber diese Disziplin, wie sie gewöhnlich gefaßt wird, nimmt keine Rücksicht darauf, ob die Gebilde \emph{krumm} oder \emph{ebenflächig} sind, während gerade dieses Moment hier wesentlich ist und auch zu \emph{besonderen kombinatorischen Fragestellungen} Anlaß gibt. --- Zunächst wird die Einführung einiger einfacher Begriffe und Bezeichnungen notwendig sein.

Es sei \(\mathfrak C\) ein \emph{System von Elementen} \(\mathfrak a\). Jedem Element \(\mathfrak a\) soll eine der Zahlen 0, 1, 2 zugeordnet sein, welche die \emph{Dimension} des Elementes heißt. Die Elemente der Dimension 0, 1, 2 werden auch (\emph{ideelle}) \emph{Punkte, Linien} und \emph{Flächen} genannt. Punkte werden im allgemeinen durch große lateinische, Linien durch kleine lateinische, Flächen durch kleine griechische Buchstaben bezeichnet, während kleine deutsche Buchstaben verwandt werden, wenn die Dimension dahingestellt bleibt, große deutsche, um Systeme von Elementen zu bezeichnen. Es soll nun ferner für jedes Elementenpaar \(\mathfrak a,\mathfrak b\) eine Festsetzung getroffen sein, der zufolge es entweder als \emph{inzident} --- in Zeichen \((\mathfrak a,\mathfrak b)=1\) oder \((\mathfrak b,\mathfrak a)=1\) --- oder als \emph{nicht-inzident} --- in Zeichen \((\mathfrak a,\mathfrak b)=0,(\mathfrak b,\mathfrak a)=0\) --- gilt. Diese Festsetzung, im übrigen willkürlich, soll nur an die folgenden Bedingungen gebunden sein: 1. Zwei verschiedene Elemente gleicher Dimensionen sind nicht inzident, dagegen ist jedes Element mit sich selbst inzident. 2. Ist eine Fläche \(\alpha\) mit einer Linie \(a\), diese mit einem Punkte \(A\) inzident, so ist auch \(\alpha\) mit \(A\) inzident.

Jedes System \(\mathfrak C\), das den vorstehenden Bedingungen genügt, soll ein \emph{geordneter Komplex} heißen. Statt zu sagen: „der Punkt \(A\) und die Fläche \(\alpha\) sind inzident“, soll es auch statthaft sein zu sagen: „\(A\) liegt auf \(\alpha\)“; und auch sonst werden die geläufigen der Geometrie entlehnten Ausdrücke gebraucht werden. Es sei aber nochmals bemerkt, daß hier die Bezeichnungen \emph{Punkt, Inzidenz} usf. \emph{bloße Namen} sind. Wenn also weiterhin (in Rücksicht auf den Endzweck) bei der Auswahl von Beispielen solche bevorzugt werden, bei denen der geordnete Komplex durch ein System von \emph{wirklichen} Punkten, Linien und Flächen mit entsprechenden \emph{wirklichen} Inzidenzen realisiert ist, so ist doch keineswegs eine solche Realisierbarkeit die Vorbedingung dafür, daß wir die Bezeichnungen geordneter Komplex, Punkt, Inzidenz usw. gebrauchen.

Der geordnete Komplex \(\mathfrak C\) kann \emph{endlich} sein (d. h. aus endlich vielen Elementen bestehen) oder \emph{unendlich}. --- Jeder \emph{Teilkomplex} \(\mathfrak C'\) eines geordneten Komplexes \(\mathfrak C\) ist selbst ein geordneter Komplex.

\NFolio{16}{59}\(\mathfrak C-\mathfrak C'\) bedeutet den Komplex, der von \(\mathfrak C\) zurückbleibt, wenn \(\mathfrak C'\) fortgelassen wird. Statt \(\mathfrak C-\mathfrak C'=\mathfrak B\) wird auch \(\mathfrak C=\mathfrak C'+\mathfrak B\) geschrieben. Eine solche Schreibweise wird nur dann angewandt werden, wenn \(\mathfrak C'\) und \(\mathfrak B\) keine gemeinsamen Elemente haben.

\emph{Isomorphismus, Typus, Reziprozität.} Zwei geordnete Komplexe heißen \emph{isormorph\Sic{16-20}} oder \emph{von gleichem Typus}, wenn sich ihre Elemente in der Weise eineindeutig zuordnen lassen, daß entsprechende Elemente von derselben Dimension sind und inzidenten Elementen stets wieder inzidente entsprechen. Die Zuordnung selbst heißt ein \emph{Isomorphismus}. \emph{Reziprok} heißen zwei geordnete Komplexe \(\mathfrak C\) und \(\mathfrak C'\), wenn eine eineindeutige Beziehung möglich ist, bei der den Punkten, Linien, Flächen des einen die Flächen, Linien, Punkte des andern und inzidenten Elementen stets wieder inzidente entsprechen.

\emph{Zusammenhang.} \(n\) in bestimmter Folge gegebene Elemente \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_n\) eines geordneten Komplexes \(\mathfrak C\) bilden einen \emph{von \(\mathfrak a_1\) nach \(\mathfrak a_n\) führenden Weg}, wenn \(\mathfrak a_i\ (i=1,\ldots,n-1)\) mit \(\mathfrak a_{i+1}\) inzident ist. Zwei Elemente \(\mathfrak a,\mathfrak b\) von \(\mathfrak C\) heißen \emph{(innerhalb \(\mathfrak C\)) miteinander verbunden}, wenn ein von \(\mathfrak a\) nach \(\mathfrak b\) führender Weg existiert. Der Komplex \(\mathfrak C\) heißt \emph{zusammenhängend}, wenn alle Elemente miteinander verbunden sind. Ein nicht zusammenhängender geordneter Komplex \(\mathfrak C\) zerfällt in bestimmter Weise so in zusammenhängende Teilkomplexe, daß zwei zu verschiedenen Teilen gehörige Elemente nicht inzident sind.

Ein geordneter Komplex \(\mathfrak C\), der mindestens ein Element jeder der Dimensionen 0, 1, 2 enthält, soll \emph{vollkommen zusammenhängend} heißen, wenn er zusammenhängend ist und bei jeder Fläche das System der auf ihr liegenden Punkte und Linien, bei jedem Punkte das System der durch ihn gehenden Flächen und Linien zusammenhängend ist. --- Es mögen \(\mathfrak E,\mathfrak K,\mathfrak F\) die Systeme der im geordneten Komplex \(\mathfrak C\) enthaltenen Punkte (Ecken), Linien (Kanten), Flächen bezeichnen. Ist dann \(\mathfrak C=\mathfrak E+\mathfrak K+\mathfrak F\) \emph{vollkommen} zusammenhängend, so folgt, daß jeder der Komplexe \(\mathfrak E+\mathfrak F,\ \mathfrak E+\mathfrak K,\ \mathfrak F+\mathfrak K\) zusammenhängend ist.

\textbf{23. Kantenkomplexe.} Unter \emph{Kanten-} (oder \emph{Strecken-}) \emph{Komplex} wird ein geordneter Komplex ohne Flächen verstanden, bei welchem jede Linie mit \emph{zwei} Punkten inzident ist. Statt \emph{Linie} ist hier die Bezeichnung \emph{Kante}, statt \emph{Punkt Ecke} gebräuchlich. Ein \emph{Polygon} (\emph{Zweieck, Dreieck} usf.) ist ein zusammenhängender, endlicher Kantenkomplex, bei welchem durch jede Ecke zwei Kanten gehen. Gibt man die Bedingung des Zusammenhanges auf, so kann der Komplex in mehrere Polygone zerfallen. Ein zusammenhängender, endlicher Kantenkomplex, bei welchem durch keine Ecke mehr als zwei Kanten gehen, besteht entweder nur aus einer Ecke, oder er ist ein Polygon \NFolio{16}{60}oder er enthält genau zwei Ecken \(A,B\), durch die nur eine Kante geht, während durch jede andere Ecke (falls solche vorhanden) zwei Kanten gehen. In diesem Falle heißt der Komplex ein \emph{einfacher Kantenzug}; die Ecken \(A,B\) heißen \emph{Endpunkte}, alle anderen Elemente \emph{innere Elemente des Zuges}.

Unter den Kanten eines Kantenkomplexes \(\mathfrak C\) sind \emph{Polygonkanten} und \emph{Brücken}, d. h. solche, die in keinem Polygon von \(\mathfrak C\) vorkommen, zu unterscheiden. Ist \(\mathfrak C\) zusammenhängend und \(a\) eine Kante, so zerfällt \(\mathfrak C-a\) in zwei Komplexe oder ist zusammenhängend, je nachdem \(a\) Brücke oder Polygonkante ist. Bei einem zusammenhängenden Komplex \(\mathfrak C\), der kein Polygon enthält, führt die Wegnahme jeder Kante einen Zerfall herbei: der Komplex ist \emph{eben noch zusammenhängend}, er wird auch als \emph{Baum} bezeichnet. Ist er endlich, so ist seine \emph{Charakteristik}\footnote{Als Charakteristik eines endlichen Komplexes gilt die Zahl \(e-k+f\), wo \(e,k,f\) die Anzahlen der Ecken (Punkte), Kanten (Linien), Flächen bedeuten. Diese drei Systeme werden weiterhin stets mit \(\mathfrak E,\mathfrak K,\mathfrak F\) bezeichnet.} \(e-k\) in diesem Falle \(=1\), sonst \(<1\) (vgl. III A B 3 (Dehn-Heegaard), p. 171 ff.).

\textbf{24. Polyedrische Komplexe.} Ein geordneter Komplex soll \emph{polyedrisch} heißen, wenn er folgenden Bedingungen genügt:
\Li{1.}{Jede Kante ist mit zwei Ecken und mit einer oder zwei Flächen inzident.}
\Li{2.}{Zu jedem inzidenten Paare, das aus einer Ecke \(A\) und einer Fläche \(\alpha\) besteht, gibt es genau zwei Kanten \(a,b\) des Komplexes, die sowohl mit \(A\) als mit \(\alpha\) inzident sind.}
\Li{3.}{Isolierte Ecken und Flächen, d. h. solche, die mit keinem andern Element inzident sind, kommen nicht vor.}

Eine Kante eines geordneten Komplexes \(\mathfrak C=\mathfrak E+\mathfrak K+\mathfrak F\) heißt \emph{Randkante}, wenn sie nur mit \emph{einer} Fläche inzident ist. Die auf Randkanten vorkommenden Ecken heißen \emph{Randecken}. Alle andern Elemente, also auch alle Flächen, heißen \emph{innere Elemente} von \(\mathfrak C\). Der polyedrische Komplex \(\mathfrak C\) heißt \emph{geschlossen}, wenn er keine Randelemente besitzt, sonst \emph{berandet}.

Unter einem \emph{Winkel} von \(\mathfrak C\) ist jedes aus einer Ecke \(A\) und einer mit ihr inzidenten Fläche \(\alpha\) bestehende Paar zu verstehen; \(A\) heißt der \emph{Scheitel}, \(\alpha\) die \emph{Fläche} des Winkels; die nach 2. zugehörigen Kanten \(a,b\) heißen seine \emph{Schenkel}. --- \emph{Inzidenztripel} oder \emph{Inzidenzgruppe} bedeutet ein Tripel \(A,a,\alpha\) von miteinander inzidenten Elementen. Als \emph{benachbart} gelten a) die beiden Ecken einer Kante, b) die beiden Flächen einer Kante, c) die beiden Kanten (Schenkel) eines Winkels, d) zwei (verschiedene) Winkel, die (wenigstens) einen Schenkel und \NFolio{16}{61}außerdem entweder den Scheitel oder die Fläche gemein haben, e) zwei (verschiedene) Inzidenzgruppen, die zwei Elemente gemein haben.

Die Ecken und Kanten eines polyedrischen Komplexes bilden einen Kantenkomplex, ebenso die Randelemente. --- Der einfachste polyedrische Komplex besteht aus einer Fläche und einem mit ihr inzidenten Zweieck, der einfachste geschlossene aus zwei Flächen und einem Zweieck, das beiden gemein ist.

\textbf{25. Endliche polyedrische Komplexe von vollkommenem Zusammenhange.} Im folgenden sollen nur \emph{endliche, vollkommen zusammenhängende} (Nr. 22) polyedrische Komplexe\footnote{Es deckt sich dieser Begriff mit dem, was in III A B 3 (Dehn-Heegaard), Nr. 1 als zweidimensionale Mannigfaltigkeit bezeichnet wird.} in Betracht gezogen werden. Von solchen allein ist die Rede, wenn nichts anderes bemerkt wird.

Für einen solchen Komplex
\[ \mathfrak C=\mathfrak E+\mathfrak K+\mathfrak F \]
gelten die Sätze: Die in einer Fläche liegenden Ecken und Kanten konstituieren ein Polygon\footnote{Ein solches Polygon wird zum Unterschiede von andern in \(\mathfrak C\) enthaltenen Polygonen als \emph{Flächenpolygon} bezeichnet.}
\[ A_0a_1A_1a_2\ldots a_nA_n=A_0; \]
die durch eine innere Ecke gehenden Kanten und Flächen ordnen sich zu einem Zyklus
\[ a_0\alpha_1a_1\alpha_2\ldots\alpha_na_n=a_0, \]
ebenso die mit einer inneren Kante inzidenten Ecken und Flächen zu einem Zyklus
\[ A\alpha B\beta A \]
so an, daß immer nur nebeneinander stehende Elemente des Zyklus inzident sind. Bei einer \emph{Rand}ecke oder \emph{Rand}kante tritt an die Stelle der zyklischen Anordnung eine solche in eine einfache Reihe
\[ a_0\alpha_1a_1\alpha_2\ldots\alpha_na_n\qquad\text{bzw.}\qquad A\alpha B. \]
In jedem Falle kann der Zyklus oder die Reihe, zu welcher sich das System \(\mathfrak S\) der mit einem Element \(\mathfrak a\) inzidenten und von \(\mathfrak a\) verschiedenen Elemente anordnet, in zweierlei Sinne durchlaufen werden, oder anders ausgedrückt: es lassen sich bei jedem Element \(\mathfrak a\) zwei \emph{Indikatrizen} unterscheiden. Die Indikatrix ist bestimmt, wenn bei irgend zwei miteinander inzidenten Elementen aus \(\mathfrak S\) angegeben wird, welches als das \emph{vorangehende} gelten soll.

Dies kann man benutzen, um jeder \emph{Inzidenzgruppe} \(Aa\alpha\) eine bestimmte\NFolio{16}{62} \emph{Indikatrix} bei einem jeden der drei Elemente \(A,a,\alpha\) zuzuordnen. Es gehöre \(Aa\alpha\) 1. zu derjenigen Indikatrix von \(A\), bei welcher die Kante \(a\) der Fläche \(\alpha\) vorangeht, 2. zu der Indikatrix von \(a\), bei welcher die Fläche \(\alpha\) der Ecke \(A\) vorangeht, 3. zu der Indikatrix von \(\alpha\), bei welcher die Ecke \(A\) der Kante \(a\) vorangeht. Die Inzidenzgruppen, in denen ein gegebenes Element \(\mathfrak a\) vorkommt, zerfallen, den beiden Indikatrizen von \(\mathfrak a\) entsprechend, in zwei Klassen, und zwar gehören benachbarte Gruppen stets verschiedenen Klassen an. Beim Übergang von einem Element \(\mathfrak a\) zu einem inzidenten \(\mathfrak b\) läßt man auch jede Indikatrix von \(\mathfrak a\) in eine bestimmte von \(\mathfrak b\) übergehen, und zwar so, daß die beiden Indikatrizen von \(\mathfrak a\) und \(\mathfrak b\), welche einer die Elemente \(\mathfrak a,\mathfrak b\) enthaltenden Inzidenzgruppe zugehören, einander zugewiesen werden. Hiernach ergibt sich, wie die Indikatrix längs eines beliebigen Weges \emph{fortzusetzen} ist. Ist es möglich, die sämtlichen Inzidenztripel von \(\mathfrak C\) so in zwei Klassen zu verteilen, daß benachbarte allemal zu verschiedenen Klassen gehören, so kann man für den ganzen Komplex zwei Indikatrizen unterscheiden, andernfalls hat \(\mathfrak C\) eine \emph{umkehrbare} Indikatrix. --- Diese Behandlung der Indikatrix mittels der Inzidenzgruppen leistet natürlich im wesentlichen dasselbe wie das Möbiussche Kantengesetz. Wegen der gleichmäßigen Berücksichtigung der Elemente aller Dimensionen erscheint sie aber besonders geeignet bei Ausdehnung der Untersuchungen auf mehrdimensionale Mannigfaltigkeiten (Nr. 36).

Ist der polyedrische Komplex \(\mathfrak C\) berandet, so besteht das System \(\mathfrak R\) der Randelemente aus einem Polygon oder es zerfällt in mehrere Polygone. Auf Grund der vorangehenden Definitionen lassen sich die in Nr. 11 angegebenen, die Zahlen \(c,r,d,g\) und die \emph{Einteilung der Polyeder nach den Werten \(d,r\) und dem Verhalten der Indikatrix} betreffenden Sätze leicht für polyedrische Komplexe beweisen. Insbesondere gilt:

Ist der polyedrische Komplex \(\mathfrak C\) geschlossen, \(\mathfrak P\) ein beliebiges in \(\mathfrak C\) enthaltenes Polygon, so ist \(\mathfrak C-\mathfrak P\) entweder zusammenhängend oder zerfällt in zwei Komplexe. (Im letzten Fall heißt \(\mathfrak P\) \emph{zerstückend}.) \emph{Enthält \(\mathfrak C\) nur zerstückende Polygone, so erreicht die Charakteristik \(c\) ihren Höchstwert 2.} \(\mathfrak C\) heißt dann ein \emph{Eulerscher Komplex}. --- Ist \(\mathfrak C\) berandet und jeder \emph{Querschnitt} (d. h. einfache Kantenzug, dessen Endpunkte Randelemente, dessen übrige Elemente innere Elemente sind) zerstückend oder überhaupt kein Querschnitt vorhanden, was nur im Falle \(f=1\) eintritt, so ist \(c=1,r=1\); und umgekehrt folgt aus \(c=1,r=1\), daß einer der angegebenen Fälle vorliegt. \(\mathfrak C\) heißt in diesem Falle ein \emph{Elementarkomplex}.

\NFolio{16}{63}\textbf{26. Eulersche Komplexe und Elementarkomplexe.} Ein in einem Eulerschen Komplex \(\mathfrak C\) enthaltenes Polygon \(\mathfrak E\)\Sic{16-21} ist die gemeinsame Berandung zweier in \(\mathfrak C\) enthaltener Elementarkomplexe \(\mathfrak C_1,\mathfrak C_2\), und es ist
\[ \mathfrak C=(\mathfrak C_1-\mathfrak P)+(\mathfrak C_2-\mathfrak P)+\mathfrak P. \]
Insbesondere erhält man aus einem Eulerschen Komplex durch Fortlassen einer Fläche einen elementaren, wie auch umgekehrt ein Elementarkomplex durch Hinzufügung einer mit seinem Rande inzidenten Fläche in einen Eulerschen verwandelt wird. Ist das Flächensystem \(\mathfrak F\) eines Eulerschen Komplexes \(\mathfrak C\) so in zwei Teile \(\mathfrak F=\mathfrak F_1+\mathfrak F_2\) zerlegt, daß man innerhalb jedes einzelnen dieser Teile von einer Fläche ausgehend und immer von Fläche zu Nachbarfläche fortschreitend zu jeder andern gelangen kann, so sind \(\mathfrak F_1\) und \(\mathfrak F_2\) die Flächensysteme zweier in \(\mathfrak C\) enthaltener Elementarkomplexe mit gemeinsamem Rande.

Jedes in einem Elementarkomplex \(\mathfrak C\) enthaltene Polygon \(\mathfrak P\) ist die Berandung eines in \(\mathfrak C\) enthaltenen Elementarkomplexes \(\mathfrak C'\). Sind \(f,f'\) die Anzahlen der Flächen von \(\mathfrak C\) und \(\mathfrak C'\), so kann man stets wenigstens \emph{eine} solche Reihe von Elementarkomplexen
\[ \mathfrak C=\mathfrak C_f,\ \mathfrak C_{f-1},\ \mathfrak C_{f-2},\ldots,\mathfrak C_{f'}=\mathfrak C' \]
angeben, in der jeder folgende ein Teil des vorhergehenden ist und eine Fläche weniger besitzt als dieser.\footnote{Dieser Satz wird in vielen Untersuchungen, auch bei Cauchy und Möbius, stillschweigend vorausgesetzt.}

Als besonders wichtig für die späteren Untersuchungen heben wir noch folgenden Satz hervor: \emph{Ist \(\mathfrak C=\mathfrak E+\mathfrak K+\mathfrak F\) ein Eulerscher Komplex, \(\mathfrak P\) ein in \(\mathfrak C\) enthaltenes Polygon, so ist, damit der Komplex \(\mathfrak E+\mathfrak K-\mathfrak P\) zusammenhängend ist, notwendig (aber nicht hinreichend), daß \(\mathfrak P\) ein Flächenpolygon ist.}

Wenn man die beiden Indikatrizen eines Elementarkomplexes \(\mathfrak C\) als \emph{positiv} und \emph{negativ} unterscheidet, so erhält jedes Polygon \(\mathfrak P\) aus \(\mathfrak C\) als Randpolygon eines bestimmten elementaren Teilkomplexes \(\mathfrak C'\) von \(\mathfrak C\) einen bestimmten positiven Umlaufssinn. Ordnet man nun jeder mit bestimmtem Richtungssinn versehenen Kante einen Zahlwert \(z\), der entgegengesetzten Kante den Wert \(-z\) zu, so entspricht jedem durchlaufenen Kantenzuge, insbesondere jedem positiv durchlaufenen Polygon \(\mathfrak P\) ebenfalls ein bestimmter Wert: die Summe der Werte, die den durchlaufenen Kanten entsprechen. Eine Reihe von Sätzen ergeben sich leicht durch Anwendung dieses Verfahrens. So zwei Sätze von V. Eberhard: Wenn in einem konvexen Dreikantspolyeder (in einem Eulerschen Komplex mit dreikantigen Ecken) die Kantenzahl \NFolio{16}{64}jeder Fläche gerade ist, so lassen sich die Flächen so in drei Klassen verteilen, daß die Flächen an jeder Ecke zu den verschiedenen Klassen gehören. Ist die Kantenzahl jeder Fläche durch 3 teilbar, so können die Kanten so auf drei Klassen 1, 2, 3 verteilt werden, daß die Kanten an jeder Ecke den drei Klassen angehören und, in der Reihenfolge 1, 2, 3 genommen, denselben Umlaufssinn darbieten.\footnote{Morphologie, p. 42 u. 84. Die Sätze sind dort anders formuliert, enthalten auch noch einige andere Angaben, die aber leicht zu verifizieren sind.} Auch die Sätze über \emph{flächenweise kollineare Abbildung von Trigonalpolyedern} gehören in diese Kategorie.\footnote{E. Steinitz, Verh. d. Ges. Deutsch. Nat. u. Ärzte (1904), Nat. Abt., p. 11.}

\textbf{27. Mehrstufiger Isomorphismus, Spaltungsprozesse.} Es seien \(\mathfrak C\) und \(\mathfrak C'\) polyedrische Komplexe. Wenn gesagt wird, daß \(\mathfrak C'\) zu \(\mathfrak C\) \emph{\Example{54}mehrstufig isomorph} ist, so ist damit eine Beziehung von folgender Art gemeint:

\Li{1.}{Jedem Element von \(\mathfrak C'\) entspricht ein Element von \(\mathfrak C\), und zwar jeder Fläche eine Fläche, jeder Kante eine Fläche oder Kante, jeder Ecke eine Fläche, Kante oder Ecke.}

\Li{2.}{Inzidenten Elementen von \(\mathfrak C'\) entsprechen inzidente von \(\mathfrak C\).}

\Li{3.}{Jeder Ecke von \(\mathfrak C\) entspricht eine Ecke von \(\mathfrak C'\), jeder Kante von \(\mathfrak C\) das System der Elemente eines einfachen Streckenzuges von \(\mathfrak C'\) mit Ausnahme der Endpunkte dieses Zuges (also eventuell eine einzige Kante), jeder Fläche von \(\mathfrak C\) das System der inneren Elemente eines Elementarkomplexes von \(\mathfrak C'\) (das auch aus einer einzigen Fläche bestehen kann).}

Der (\emph{holoedrische} oder \emph{einstufige}) Isomorphismus ist ein besonderer Fall des mehrstufigen. --- Aus den angegebenen Bedingungen kann gefolgert werden, daß jedem einfachen Kantenzuge \(\mathfrak Z\) von \(\mathfrak C\) ein einfacher Kantenzug \(\mathfrak Z'\) von \(\mathfrak C'\) entspricht, daß dabei den Endpunkten von \(\mathfrak Z\) die Endpunkte von \(\mathfrak Z'\) zugeordnet sind; daß jedem Polygon von \(\mathfrak C\) ein Polygon von \(\mathfrak C'\), jedem Elementarkomplex \(\mathfrak T\) von \(\mathfrak C\) ein Elementarkomplex \(\mathfrak T'\) von \(\mathfrak C'\) entspricht, wobei das Randpolygon von \(\mathfrak T\) demjenigen von \(\mathfrak T'\) zugeordnet ist. --- Ist der polyedrische Komplex \(\mathfrak C''\) auf \(\mathfrak C'\), dieser auf \(\mathfrak C\) mehrstufig isomorph bezogen, so resultiert eine mehrstufig isomorphe Beziehung von \(\mathfrak C''\) auf \(\mathfrak C\).

In enger Beziehung zum mehrstufigen Isomorphismus stehen die \emph{Spaltungsprozesse}\footnote{In III A B 3 (Dehn-Heegaard), p. 159 werden diese Prozesse unter der Bezeichnung „\emph{interne Transformationen}“ eingeführt.}, deren es zwei Arten gibt.

\Li{1.}{\emph{Kantenspaltung.} Die Kante \(a\) von \(\mathfrak C\) sei mit den Ecken \(A_1,A_2\) und der Fläche \(\alpha\) und, falls sie innere Kante ist, noch mit der \NFolio{16}{65}Fläche \(\beta\) inzident. Die \emph{Spaltung der Kante \(a\) mittels einer neuen Ecke \(A\)} besteht darin, daß sie aus \(\mathfrak C\) ausgeschieden wird, und an ihre Stelle zwei neue Kanten \(a_1,a_2\) und eine neue Ecke \(A\) treten, mit der Maßgabe, daß \(A\) mit \(a_1,a_2,\alpha\) (und \(\beta\)), \(a_1\) und \(a_2\) noch mit \(\alpha\) (und \(\beta\)), ferner \(a_1\) mit \(A_1\), \(a_2\) mit \(A_2\) inzident sein sollen.}

\begin{center} \Fig{16-7} \end{center}

\Li{2.}{\emph{Flächenspaltung.} Es sei \(\alpha\) eine Fläche von \(\mathfrak C\), \(\mathfrak P\) das in \(\alpha\) liegende Polygon, ferner seien \(A,B\) zwei beliebige, aber verschiedene Ecken von \(\mathfrak P\) und \(\mathfrak T_1,\mathfrak T_2\) die beiden Teile, in die \(\mathfrak P-A-B\) zerfällt. Man erhält eine Flächenspaltung, indem man \(\alpha\) fortläßt und eine Kante \(a\) mit zwei durch sie gehenden Flächen \(\alpha_1,\alpha_2\) neu einführt mit der Maßgabe, daß \(a,\alpha_1,\alpha_2\) mit \(A\) und \(B\), außerdem \(\alpha_1\) mit den Elementen von \(\mathfrak T_1\), \(\alpha_2\) mit denen von \(\mathfrak T_2\) inzident sein soll.}

\begin{center} \Fig{16-8} \end{center}

Durch Spaltungen wird ein polyedrischer Komplex \(\mathfrak C\) in einen neuen \(\mathfrak C'\) verwandelt, der zu ihm mehrstufig isomorph ist. Umgekehrt gilt: \emph{Ist \(\mathfrak C'\) mehrstufig isomorph zu \(\mathfrak C\), so kann man durch Spaltungen aus \(\mathfrak C\) einen zu \(\mathfrak C'\) (einstufig) isomorphen Komplex herleiten.} Spaltungsprozesse verändern weder die Charakteristik noch die Ränderzahl, noch das Verhalten der Indikatrix, d. h. diese bleibt umkehrbar oder nichtumkehrbar. Soll es also möglich sein, zwei polyedrische Komplexe \(\mathfrak C_1,\mathfrak C_2\) durch Spaltungen in isomorphe zu verwandeln, so müssen \(\mathfrak C_1\) und \(\mathfrak C_2\) in den genannten drei Invarianten übereinstimmen. \emph{Diese Bedingung ist aber auch hinreichend} (III A B 3 (Dehn-Heegaard), p. 189--196). Vgl. den Schluß von Nr. 11. --- Hieraus ergibt sich leicht, daß jeder polyedrische Komplex so \emph{realisierbar} ist, daß seine Ecken durch wirkliche Punkte, seine Kanten durch wirkliche (im allgemeinen krumme) in den Ecken endigende Linienstücke, seine Flächen durch wirkliche (im allgemeinen krumme) einfach zusammenhängende Flächenstücke \NFolio{16}{66}dargestellt werden, die von den zugehörigen Polygonen berandet sind; wobei es nur im Falle des geschlossenen Komplexes von umkehrbarer Indikatrix (im Euklidischen Raume) unvermeidlich ist, daß die Flächenstücke einander oder sich selbst schneiden.\footnote{Um die Gleichung \(\mathfrak C=\mathfrak E+\mathfrak K+\mathfrak F\) auch vom \emph{geometrischen} Standpunkte zu rechtfertigen, hat man die Endpunkte eines Linien- und die Berandung eines Flächenstücks nicht mit zu diesen zu rechnen.}

\textbf{28. Polyeder im engeren Sinne.} Die Ausführungen der letzten Nummern hätten unter Hinweis auf den Artikel über Analysis situs kürzer gefaßt werden können; es kam aber darauf an, durch etwas eingehendere Darstellung das Weitere gehörig vorzubereiten.

Durch die einem polyedrischen Komplex auferlegten Bedingungen ist es nicht ausgeschlossen, daß zwei verschiedene Winkel (Nr. 24) beide Schenkel gemein haben können. Die Forderung, daß solches nicht vorkomme, ist äquivalent mit der Bestimmung, daß unter den \emph{Flächen}polygonen kein Zweieck und ebenso unter den inneren Ecken keine zweikantige vorkommen soll. Die dieser Bedingung genügenden polyedrischen Komplexe sollen kurz als (\emph{ideelle}) \emph{Polyeder} bezeichnet werden. Auch so ist der Polyederbegriff noch sehr allgemein, und keineswegs können alle unter ihn fallenden Komplexe durch ebenflächige Gebilde realisiert werden. Die folgenden beiden Figuren, deren erste die Teilung der projektiven Ebene durch 3 Geraden, die zweite die Teilung einer Kugel durch 6 Meridiane und die zwischen dem zweiten und dritten und zwischen dem fünften und sechsten liegenden Stücke des Äquators darstellt, repräsentieren in dem angegebenen Sinne Polyeder und zeigen, daß das Vorkommen von Zweiecken nicht überhaupt ausgeschlossen ist; nur als \emph{Flächen}polygone sollen sie nicht auftreten dürfen.

\begin{center} \Fig{16-9}\qquad \Fig{16-10} \end{center}

Je nach der Art der Untersuchung kann man dem Polyeder noch weitere Bedingungen auferlegen. Hier folgen einige der wichtigsten Bedingungen in dualer Gegenüberstellung:

\Li{1 a)}{Zwei Flächen sollen nicht zwei oder mehr als zwei Kanten gemein haben.}
\Li{1 b)}{Zwei Ecken sollen nicht durch zwei oder mehr Kanten verbunden sein.}
\Li{2 a)}{\NFolio{16}{67}Haben zwei Flächen eine Kante \(a\) und eine Ecke \(A\) gemein, so soll \(A\) auf \(a\) liegen.}
\Li{2 b)}{Wenn eine Kante zwei in einer Fläche gelegene Ecken verbindet, so soll sie in der Fläche liegen.}
\Li{3 a)}{Zwei Flächen sollen nicht mehr als zwei Ecken gemein haben.}
\Li{3 b)}{Zwei Ecken sollen nicht mehr als zwei gemeinsame Flächen haben und, wenn sie durch eine Randkante verbunden sind, nur eine.}

Die Bedingungen 1a, 2a, 3a (ebenso 1b, 2b, 3b) sind so geordnet, daß jede folgende die vorangehende mit enthält. Daß sie \emph{mehr} fordert als diese, zeigen die folgenden Figuren. Von ihnen stellt die eine wieder die Teilung der projektiven Ebene durch 3 Geraden dar, alle anderen zeigen Eulersche Polyeder, die in einfachster Weise realisiert sind als Oberflächen von Körpern, die aus einem Tetraeder durch Ansetzen oder Wegnehmen anderer Tetraeder entstanden sind.\footnote{Bei Fig. I ist die Bed. 1a, bei II 1b nicht erfüllt. Die folgenden genügen diesen Bedingungen, dagegen III nicht der Bed. 2a, IV nicht der Bed. 2b. Bei V und VI sind erst die nächsten Bedingungen 3a bzw. 3b nicht erfüllt.}

\begin{center} \Fig{16-11} \end{center}

Von größerer Bedeutung als diese Bedingungen ist eine vierte zu sich selbst duale, welche alle vorangehenden enthält, aber über sie hinausgeht und gewissermaßen die Umkehrung des Satzes darstellt, \NFolio{16}{68}daß die in einer Kante \(a\) liegenden Ecken mit den durch \(a\) gehenden Flächen inzident sind:

4. \emph{Sind die beiden Ecken \(A,B\) mit den beiden Flächen \(\alpha,\beta\) inzident, so soll eine mit \(A,B,\alpha,\beta\) inzidente Kante vorhanden sein.}\footnote{Dies ist in anderer Fassung die Cayleysche Forderung (Nr. 21).}

Die nächste Figur stellt ein Polyeder dar, das aus einem Tetraeder \(ABCD\) durch Fortnahme eines andern \(ABEF\) erhalten wurde, wobei \(E\) und \(F\) den Dreiecksflächen \(ABC\) bzw. \(ABD\) angehören. Das Polyeder erfüllt zwar die vorhergehenden Forderungen, nicht aber die Bedingung 4, da die viereckigen Flächen \(\alpha,\beta\) die beiden Ecken \(A,B\) gemein haben, ohne daß eine zugehörige Kante existiert. Die Flächen \(\alpha,\beta\) (auch die Ecken \(A,B\)) sollen „\emph{übergreifend}“ heißen, eine Bezeichnung, die der Anblick der Figur rechtfertigen mag. Die \emph{Bedingung 4 verlangt} also, \emph{daß übergreifende Elemente nicht vorkommen sollen.}

\begin{center} \Fig{16-12} \end{center}

\emph{Spaltungsprozesse beim Polyeder.} Es handelt sich hier um solche Prozesse, die ein Polyeder (dieses Wort in dem oben definierten Sinne genommen) \(\mathfrak C\) wieder in ein Polyeder verwandeln, und die sich aus den in Nr. 27 besprochenen Kanten- und Flächenspaltungen zusammensetzen. Es werden vier Arten unterschieden:

\Li{1.}{Spaltung einer Fläche \(\alpha\) mittels einer Kante, die zwei nicht aufeinander folgende Ecken der Fläche verbindet.}
\Li{2.}{Es wird die zu \(\alpha\) gehörige Kante \(a\) durch Einführung einer neuen Ecke \(A\) gespalten, darauf \(\alpha\) selbst mittels einer Kante, die \(A\) mit einer der nicht ursprünglich auf \(a\) gelegenen Ecken verbindet.}
\Li{3.}{Zwei verschiedene Kanten von \(\alpha\) werden gespalten, darauf \(\alpha\) selbst durch eine Kante, die die beiden neu eingeführten Ecken verbindet.\footnote{Vgl. Brückner, V. u. V., p. 92.}}

\begin{center} \Fig{16-13} \end{center}

\NFolio{16}{69}Hierzu kommt noch bei berandeten Polyedern:

\Li{4.}{Spaltung einer Randkante.}

Die vier Prozesse werden als \emph{eigentliche} Spaltungen bezeichnet.

\textbf{29. Einige Prozesse, durch die aus gegebenen Polyedertypen andere hergeleitet werden.} \emph{\(\Theta\)-Prozeß.} Ein für sehr viele Anwendungen wichtiges Verfahren, durch welches aus einem geschlossenen polyedrischen Komplex \(\mathfrak C\) ein neuer \(\Theta(\mathfrak C)\) abgeleitet wird, ist in der folgenden Vorschrift enthalten. Es sollen eindeutig umkehrbar zugeordnet sein: jeder Ecke von \(\mathfrak C\) eine Fläche von \(\Theta(\mathfrak C)\), jeder Fläche von \(\mathfrak C\) eine Fläche von \(\Theta(\mathfrak C)\), jeder Kante eine Ecke, jedem Winkel eine Kante. Zwei Elemente verschiedener Dimension von \(\Theta(\mathfrak C)\) sollen inzident sein, wenn die entsprechenden Elemente oder Winkel von \(\mathfrak C\) inzident sind. Dabei gilt ein Winkel als inzident mit seinen Schenkeln, seinem Scheitel, seiner Fläche und mit sich selbst. --- Man kann sich den Prozeß leicht geometrisch veranschaulichen, indem man sich \(\mathfrak C\) geometrisch dargestellt denkt, innerhalb jeder Kante einen Punkt annimmt, die auf je zwei benachbarten Kanten angenommenen Punkte verbindet (wobei ein Schneiden dieser Linien zu vermeiden ist) und sodann die ursprünglichen Kanten beseitigt. Man hat so das Netz des Komplexes \(\Theta(\mathfrak C)\) gezeichnet. Die Anwendbarkeit des \(\Theta\)-Prozesses erfordert nicht einmal, daß \(\mathfrak C\) endlich oder vollkommen zusammenhängend, oder überhaupt nur zusammenhängend ist; man sieht aber sofort, daß, wenn \(\mathfrak C\) eine dieser Eigenschaften besitzt, dasselbe bei \(\Theta(\mathfrak C)\) der Fall ist. Die Ecken von \(\Theta(\mathfrak C)\) sind sämtlich \emph{vierkantig}. Von je zwei benachbarten Flächen von \(\Theta(\mathfrak C)\) entspricht die eine einer Fläche, die andere einer in dieser gelegenen Ecke von \(\mathfrak C\). Benachbarten Ecken bzw. Kanten von \(\Theta(\mathfrak C)\) entsprechen benachbarte Kanten bzw. Winkel von \(\mathfrak C\) (Nr. 24). Sind \(\mathfrak C_1,\mathfrak C_2\) zwei geschlossene polyedrische Komplexe\footnote{Hier und weiterhin soll stets wieder vorausgesetzt sein, daß die Komplexe endlich und vollkommen zusammenhängend sind, obgleich diese Voraussetzung in vielen Fällen entbehrlich ist.}, so sind \(\Theta(\mathfrak C_1)\) und \(\Theta(\mathfrak C_2)\) dann und nur dann \emph{isomorph}, wenn \(\mathfrak C_1\) und \(\mathfrak C_2\) \emph{isomorph oder reziprok} sind. --- Ist \(\mathfrak C\) ein Polyeder (Nr. 28), so auch \(\Theta(\mathfrak C)\). Dieses genügt in jedem Falle den Bedingungen 2a und 3b (aber nicht notwendig 3a) aus Nr. 28 und, wenn \(\mathfrak C\) die Bedingungen 1a und 1b erfüllt, sogar der Bedingung 4. Das Polyeder \(\Theta(\Theta(\mathfrak C))\) ist also sicher von übergreifenden Elementen frei.

In V. Eberhards Morphologie spielen zwei verwandte Prozesse \(\Pi_1,\Pi_2\) eine wichtige Rolle\footnote{p. 180--186.}, die dort zwar nur auf konvexe Dreikantspolyeder angewendet werden, aber allgemein dazu dienen können, \NFolio{16}{70}aus einem geschlossenen polyedrischen Komplex \(\mathfrak C\) zwei neue \(\Pi_1(\mathfrak C),\Pi_2(\mathfrak C)\) abzuleiten. Ist \(Aa\alpha\) irgendeine Inzidenzgruppe von \(\mathfrak C\) (Nr. 24), so bezeichne \(\Pi_1(a\alpha)\) eine Ecke, \(\Pi_1(a)\) eine Kante, \(\Pi_1(A\alpha)\) eine Kante, \(\Pi_1(A)\) eine Fläche, \(\Pi_1(\alpha)\) eine Fläche von \(\Pi_1(\mathfrak C)\). Dabei sollen inzident sein: \(\Pi_1(a\alpha)\) mit \(\Pi_1(a),\Pi_1(A\alpha),\Pi_1(A)\) und \(\Pi_1(\alpha)\); \(\Pi_1(a)\) noch mit \(\Pi_1(A)\); \(\Pi_1(A\alpha)\) noch mit \(\Pi_1(A)\) und \(\Pi_1(\alpha)\). --- Ferner bezeichne \(\Pi_2(A)\) eine Ecke, \(\Pi_2(A\alpha)\) eine Ecke, \(\Pi'_2(A\alpha)\) eine Kante, \(\Pi_2(a\alpha)\) eine Kante, \(\Pi_2(a)\) eine Fläche, \(\Pi_2(\alpha)\) eine Fläche von \(\Pi_2(\mathfrak C)\), wobei inzidieren sollen: \(\Pi_2(A)\) mit \(\Pi'_2(A\alpha)\) und \(\Pi_2(a)\); \(\Pi_2(A\alpha)\) mit \(\Pi'_2(A\alpha),\Pi_2(a\alpha),\Pi_2(\alpha),\Pi_2(a)\); \(\Pi'_2(A\alpha)\) noch mit \(\Pi_2(a)\); \(\Pi_2(a\alpha)\) noch mit \(\Pi_2(a)\) und \(\Pi_2(\alpha)\). Andere Elemente und andere Inzidenzen verschiedener Elemente als solche, die sich in der angegebenen Weise unter Berücksichtigung sämtlicher Inzidenzgruppen von \(\mathfrak C\) ergeben, sollen in \(\Pi_1(\mathfrak C)\) bzw. \(\Pi_2(\mathfrak C)\) nicht vorkommen. --- Um in anschaulicher Weise die Netze von \(\Pi_1(\mathfrak C)\) und \(\Pi_2(\mathfrak C)\) aus dem von \(\mathfrak C\) zu erhalten, denke man sich in jede Fläche \(\alpha\) von \(\mathfrak C\) ein Polygon \(\mathfrak P'\) eingezeichnet von gleicher Kantenzahl wie das Begrenzungspolygon \(\mathfrak P\) von \(\alpha\). Verbindet man in zyklischer Zuordnung je eine Ecke von \(\mathfrak P\) und \(\mathfrak P'\), so hat man nach Weglassung der Kanten von \(\mathfrak P\) das Netz von \(\Pi_2(\mathfrak C)\). Um das Netz von \(\Pi_1(\mathfrak C)\) zu erhalten, hat man die Ecken von \(\mathfrak P'\) den Kanten von \(\mathfrak P\) zyklisch zuzuordnen (man denke sich die Ecke von \(\mathfrak P'\) in der Nähe der zugeordneten Kantenmitte angenommen), so daß jeder Kante von \(\mathfrak C\) ein neues Eckenpaar (je eine Ecke in jeder durch die Kante gehenden Fläche) entspricht. Jedes solche Paar ist zu verbinden. --- Sind \(e,k,f\) die Anzahlen der Ecken, Kanten und Flächen von \(\mathfrak C\), so hat \(\Pi_1(\mathfrak C)\) \(2k\) Ecken, \(3k\) Kanten (nämlich \(k\) Kanten \(\Pi_1(a)\) und \(2k\) Kanten \(\Pi_1(A\alpha)\)), \(e+f\) Flächen; bei \(\Pi_2(\mathfrak C)\) sind die entsprechenden Zahlen \(e+2k,4k,k+f\).

Hat man ein (wirkliches) konvexes Dreikantspolyeder \(\mathfrak C\), so lassen sich die Prozesse \(\Theta,\Pi_1,\Pi_2\) durch Abschneiden gewisser Teile von \(\mathfrak C\) so realisieren, daß auch \(\Theta(\mathfrak C),\Pi_1(\mathfrak C),\Pi_2(\mathfrak C)\) als konvexe Polyeder erscheinen; und zwar werden die beiden letzteren \emph{Dreikants}polyeder, bei denen sich der ursprüngliche Flächenbestand gegenüber \(\mathfrak C\) um lauter sechseckige Flächen vermehrt hat. Ein Polyeder vom Typus \(\Theta(\mathfrak C)\) gewinnt man am einfachsten dadurch, daß man sämtliche Ecken von \(\mathfrak C\) bis zu den Kantenmitten abschneidet.

\textbf{30. Polyeder ohne übergreifende Elemente.} Aus einem Polyeder ohne übergreifende Elemente gehen durch eigentliche Spaltungen (Nr. 28) immer wieder ebensolche Polyeder hervor. Ist nun ein Polyeder \(\mathfrak C'\) auf ein anderes \(\mathfrak C\) mehrstufig isomorph bezogen, so kann es sehr wohl sein, daß in \(\mathfrak C'\) übergreifende Elemente vorkommen, \NFolio{16}{71}während \(\mathfrak C\) keine solchen enthält. Dann kann also der Typus von \(\mathfrak C'\) nicht durch eigentliche Spaltungen aus \(\mathfrak C\) abgeleitet werden. Dagegen gilt für geschlossene Polyeder der für die Realisierbarkeit durch ebenflächige Gebilde wichtige Satz:

\emph{Ist der Polyedertypus \(\mathfrak C'\) zu \(\mathfrak C\) mehrstufig isomorph und frei von übergreifenden Elementen, so kann er durch eigentliche Spaltungen aus \(\mathfrak C\) abgeleitet werden.}

Bei berandeten Polyedern erleidet dieser Satz eine einzige Ausnahme, die als solche leicht erkennbar ist. Sie tritt ein, wenn die Berandung von \(\mathfrak C'\) aus einem Dreieck und \(\mathfrak C\) aus einer einzigen Fläche mit einem Dreieck besteht.

Sind \(\mathfrak C_1=\mathfrak E_1+\mathfrak K_1+\mathfrak F_1\), \(\mathfrak C_2=\mathfrak E_2+\mathfrak K_2+\mathfrak F_2\) zwei Polyeder ohne übergreifende Elemente und besteht zwischen den Teilkomplexen \(\mathfrak E_1+\mathfrak F_1\), \(\mathfrak E_2+\mathfrak F_2\) eine isomorphe Beziehung, so ist diese in einer isomorphen Beziehung der ganzen Komplexe \(\mathfrak C_1\), \(\mathfrak C_2\) enthalten. \emph{Ein solcher Typus ist also durch die zwischen den Ecken und Flächen stattfindenden Inzidenzen völlig bestimmt;} daher ist bei Beschränkung auf Polyeder ohne übergreifende Elemente die \emph{Darstellung durch eine rechteckige Matrix} (Nr. 17) stets ausreichend.

Ein Gegenstück zu dem Satze über Eulersche Komplexe p. 63, Z. 23 bildet der folgende: \emph{Ist \(\mathfrak C=\mathfrak E+\mathfrak K+\mathfrak F\) ein geschlossenes Polyeder ohne übergreifende Elemente, \(\mathfrak P\) ein Flächenpolygon von \(\mathfrak C\), so ist der Kantenkomplex \((\mathfrak E+\mathfrak K)-\mathfrak P\) zusammenhängend.}

\textbf{31. Eulersche Polyeder ohne übergreifende Elemente (\Example{43}\(K\)-Polyeder).} Unter den geschlossenen polyedrischen Komplexen zeichnen sich in Rücksicht auf die \emph{Zusammenhangsverhältnisse im Ganzen} die \emph{Eulerschen} durch besondere Einfachheit aus, während bezüglich des \emph{Verhaltens in der Umgebung eines einzelnen Elementes} die \emph{Polyeder ohne übergreifende Elemente} einen hervorragenden Platz einnehmen. Es sollen jetzt diejenigen Polyeder besprochen werden, welche den beiden genannten Gattungen zugleich angehören: \emph{die Eulerschen Polyeder ohne übergreifende Elemente}. Die kurze Bezeichnung \emph{\(K\)-Polyeder}, die hier für sie gebraucht wird, soll auf die enge Beziehung hinweisen, in der sie zu den (wirklichen) konvexen Polyedern stehn (Nr. 34).

Durch eigentliche Spaltungen gehen aus einem \(K\)-Polyeder immer wieder \(K\)-Polyeder hervor. Andererseits kann aus dem Satze p. 71, Z. 5 leicht gefolgert werden:

I. \emph{Alle \(K\)-Polyeder können aus dem einfachsten unter ihnen, dem (ideellen) Tetraeder, durch eigentliche Spaltungen abgeleitet werden.}

Der zu einem \(K\)-Polyeder reziproke Typus ist wieder ein \(K\)-Polyeder. Th. P. Kirkman hat einen Satz bewiesen, den man so formulieren kann:

\NFolio{16}{72}II. \emph{Alle \(K\)-Polyeder lassen sich durch wiederholte Anwendung der beiden Prozesse}
\Li{1.}{\emph{eigentliche Spaltung erster Art,}}
\Li{2.}{\emph{Übergang zum reziproken Polyeder}}
\noindent \emph{aus den (ideellen) Pyramiden ableiten.}\footnote{On Autopolar Polyhedra, London Phil. Trans. 147 (1857), p. 225. Statt des Übergangs zum reziproken Polyeder kann man auch (wie Kirkman) den zum Spaltungsprozeß erster Art dualen Prozeß einführen. Natürlich operiert Kirkman immer mit wirklichen konvexen Polyedern, es kommen aber nur Eigenschaften des Schemas in Betracht; und nur soweit man seine Untersuchungen auf dieses bezieht, sind die Beweise richtig.}

Wie jeder von übergreifenden Elementen freie Typus, so ist insbesondere der eines \(K\)-Polyeders \(\mathfrak C=\mathfrak E+\mathfrak K+\mathfrak F\) schon bestimmt, wenn der geordnete Komplex \(\mathfrak E+\mathfrak F\) bekannt ist. Bei \(K\)-Polyedern gilt aber dasselbe auch bezüglich jedes der Komplexe \(\mathfrak E+\mathfrak K\) und \(\mathfrak K+\mathfrak F\). Anders ausgedrückt:

III. \emph{Lassen sich die Ecken (oder die Flächen) zweier \(K\)-Polyeder \(\mathfrak C_1\), \(\mathfrak C_2\) eindeutig so zuweisen, daß benachbarten wieder benachbarte entsprechen, so ist diese Zuordnung in einer isomorphen Beziehung zwischen \(\mathfrak C_1\) und \(\mathfrak C_2\) enthalten.}

Hiernach kann die Cayleysche Bezeichnung durch Kantenausdrücke (Nr. 17) bei \(K\)-Polyedern vereinfacht werden; es genügt die Angabe der Kanten mittels ihrer Ecken (\emph{oder} Flächen). Das Schema (20) des Hexaeders kann also durch das einfachere ersetzt werden:
\[12,\ 14,\ 15,\ 23,\ 28,\ 34,\ 37,\ 46,\ 56,\ 58,\ 67,\ 78, \tag{22}\]
wenn zur weiteren Vereinfachung der Schreibweise die Ecken durch die Ziffern \(1,\ldots,8\) bezeichnet werden.

Der Beweis des Satzes III ergibt sich daraus, daß, wenn von einem \(K\)-Polyeder nur der geordnete Komplex \(\mathfrak E+\mathfrak K\) bekannt ist, die fehlenden Flächen leicht rekonstruiert werden können, weil nach den Sätzen in Nr. 26 und Nr. 30 ein in \(\mathfrak E+\mathfrak K\) enthaltenes Polygon \(\mathfrak P\) dann und nur dann Flächenpolygon ist, wenn der Komplex \(\mathfrak E+\mathfrak K-\mathfrak P\) nicht zerfällt.

IV. \emph{Lassen sich die Kanten (oder die Winkel) zweier \(K\)-Polyeder eindeutig so zuordnen, daß benachbarten wieder benachbarte entsprechen, so ist diese Zuordnung in einer isomorphen oder reziproken Beziehung beider Polyeder enthalten.}

\textbf{32. Kritische Vergleichung der schematischen Darstellungsmethoden der Polyedertypen.} Für den Beweis des Satzes III in Nr. 31, aus dem sich die Möglichkeit einer vereinfachten Kantendarstellung\NFolio{16}{73}, wie sie unter (22) für den Würfeltypus ausgeführt ist, für alle \(K\)-Polyeder ergibt, sind die beiden Voraussetzungen, daß das Polyeder ein Eulersches ist und keine übergreifenden Elemente hat, wesentlich. Weder die eine noch die andere Voraussetzung genügt für sich allein, wie die folgenden Beispiele zeigen.

Das in Fig. 14 dargestellte Eulersche Polyeder genügt noch den Bedingungen 3a und 3b in Nr. 28, nicht aber der Bedingung 4. Wenn man die Ecken 5, 6 einander, jede andere sich selbst entsprechen läßt, so sind benachbarten Ecken wieder benachbarte zugeordnet, ohne daß die Zuordnung in einer isomorphen Beziehung des Polyeders in sich enthalten ist. Daß unter denselben Verhältnissen zwei Polyeder überhaupt nicht isomorph zu sein brauchen, zeigen die beiden Eulerschen Polyeder Fig. 15 und 16, bei denen die Komplexe \(\mathfrak E+\mathfrak K\) isomorph sind. Zu diesen Polyedern sind die in Fig. 17 und 18 dargestellten reziprok, lassen also, \emph{ohne isomorph\NFolio{16}{74} zu sein}, eine Beziehung der Flächen zu, bei der benachbarten wieder benachbarte entsprechen. (Die eingeklammerten Ziffern bezeichnen die von vorn gesehen nicht sichtbaren Flächen.)

\begin{center} \Fig{16-14} \end{center}

\begin{center} \Fig{16-15}\qquad \Fig{16-16} \end{center}

\begin{center} \Fig{16-17}\qquad \Fig{16-18} \end{center}

Wenn man in den zwei im ersten Beispiel zu Nr. 12 beschriebenen Möbiusschen 10-Flachen \(\mathfrak P,\mathfrak P_1\), welche dieselben 6 Ecken und 15 Kanten haben, während jedes die Gegenflächen des andern enthält, je zwei zusammenfallende Ecken bzw. Kanten einander zuordnet, so hat man die Systeme \(\mathfrak E+\mathfrak K\) aufeinander isomorph bezogen; ordnet man hingegen je zwei Gegenflächen einander zu, so entsprechen benachbarten Flächen von \(\mathfrak P\) ebensolche von \(\mathfrak P_1\), wodurch man zu einer isomorphen Zuordnung der Systeme \(\mathfrak K+\mathfrak F\) gelangen kann. Aber in keinem von beiden Fällen ist die erlangte Beziehung in einem Isomorphismus von \(\mathfrak P\) und \(\mathfrak P_1\) enthalten. Im zweiten Falle entsprechen den 5 Flächen einer Ecke von \(\mathfrak P\) 5 Flächen von \(\mathfrak P_1\), die ein \emph{einseitiges Band} bilden. Setzt man auf jede dieser 5 Flächen von \(\mathfrak P_1\), ebenso auf die zugeordneten von \(\mathfrak P\) Tetraeder auf, und entfernt man sodann diese Flächen, so erhält man zwei \emph{nichtisomorphe} 20-Flache, bei denen die Systeme \(\mathfrak K+\mathfrak F\) isomorph sind. In diesen Beispielen handelt es sich um Polyeder, die zwar von übergreifenden Elementen frei, aber nicht Eulersche Polyeder sind.

Von den in Nr. 31 unter IV angegebenen Sätzen gilt der auf die Winkel bezügliche für \emph{alle} Eulerschen Polyeder, der auf die Kanten bezügliche für alle diejenigen Eulerschen Polyeder, welche den Bedingungen 1a, 1b genügen. Die Nichtgültigkeit in andern Fällen läßt sich durch Beispiele belegen.

Die Frage, für welche Polyedertypen die \emph{Darstellung durch eine rechteckige Matrix} (Nr. 17) ausreicht, fällt zusammen mit der Frage, in welchem Umfange man aus dem Isomorphismus der Systeme \(\mathfrak E+\mathfrak F\) auf den Isomorphismus der Polyeder selbst schließen kann. Es ist dies bei den Polyedern ohne übergreifende Elemente stets der Fall (Nr. 30), nicht mehr bei allen Polyedern, die noch den Bedingungen 3a, 3b (Nr. 28) genügen. Beispiele hierfür liefern die regulären Sternpolyeder (Nr. 43). Beschränkt man sich aber auf Eulersche Polyeder, so genügt es, noch die Bedingungen 1a, 1b hinzuzunehmen. Ein Beispiel für \emph{nicht-isomorphe Eulersche Polyeder mit isomorphen Systemen \(\mathfrak E+\mathfrak F\)} zeigen die Figuren 19 und 20. Hier ist die Bedingung 1a nicht erfüllt.

Die beiden letzten Polyeder zeigen noch mehr: \emph{daß} nämlich \emph{auch die Darstellung durch Ecken- (bzw. Flächen)-Ausdrücke versagen kann, wenn die Bedingung 1a (bzw. 1b) nicht erfüllt ist} (und zwar auch bei Eulerschen Polyedern). Wenn man nämlich bei diesen Polyedern die \NFolio{16}{75}Flächen, welche die gleichbezifferten Ecken enthalten, mit gleichen Buchstaben bezeichnet, so werden ihre Eckenausdrücke (auch bei Berücksichtigung des Umlaufssinnes) identisch. \emph{Ist} aber \emph{die Bedingung 1a bzw. 1b erfüllt, so ist (wie man sofort sieht) in jedem Falle die Angabe der Ecken- bzw. Flächenausdrücke zur Kennzeichnung des Typus ausreichend.}

\begin{center} \Fig{16-19} \end{center}

\begin{center} \Fig{16-20} \end{center}

Was endlich die \emph{Cayleysche Darstellung durch Kantengleichungen} (Nr. 17, (20)) betrifft, so erkennt man sofort, daß sie stets den Typus vollkommen charakterisiert, da sie alle vorkommenden Inzidenzen zum Ausdruck bringt.

\textbf{33. Realisierung der Polyeder ohne übergreifende Elemente.} Es soll jetzt der Frage nach der \emph{Realisierbarkeit der ideellen Polyeder durch ebenflächige Gebilde} nähergetreten werden, wobei der Einfachheit wegen nur \emph{Polyeder ohne übergreifende Elemente} in Betracht gezogen werden mögen. --- Es bezeichne zunächst
\[ \mathfrak C=\mathfrak E+\mathfrak F \]
einen zusammenhängenden geordneten Komplex von \(e\) Punkten und \(f\) Flächen, bei welchem jede Fläche wenigstens drei Punkte enthält, je zwei Fächen\Sic{16-22} aber nicht mehr als zwei Punkte gemein haben. Die Anzahl der zwischen den Punkten und Flächen statthabenden Inzidenzen sei \(i\). Wählt man auf jeder Fläche, die mehr als drei Punkte enthält, drei Punkte aus und bildet alle Punktquadrupel der Fläche, die diese drei Punkte enthalten, so ist die Gesamtzahl \(q\) aller sich ergebenden Quadrupel
\[ q=i-3f. \]

Gesetzt, es sei gelungen, den Komplex zu realisieren durch ein System von \emph{wirklichen} Punkten und Ebenen, zwischen denen die vorgeschriebenen\NFolio{16}{76} Inzidenzen und \emph{keine andern} stattfinden, und daß von den Punkten einer Ebene keine drei in einer Geraden liegen, so soll gesagt werden: \emph{der geometrische Komplex genügt den Bedingungen \(B\).} Bezieht man den Komplex auf ein Cartesisches Koordinatensystem, und sucht man ihn kontinuierlich so zu variieren, daß die Bedingungen \(B\) weiter erfüllt bleiben, so wird man auf \(q\) Bedingungsgleichungen geführt. Umfaßt eines der Quadrupel die Punkte \(A_l,A_m,A_n,A_p\) mit den Koordinaten \(x_l,y_l,z_l\), usf., so entspricht ihm die Bedingungsgleichung
\[ (l,m,n,p): \begin{vmatrix} x_l&y_l&z_l&1\\ x_m&y_m&z_m&1\\ x_n&y_n&z_n&1\\ x_p&y_p&z_p&1 \end{vmatrix}=0. \]

Diese Gleichungen sind unabhängig, wenn die \(q\) Differentiale \(d(l,m,n,p)\) als Linearformen von \(dx_1,\ldots,dz_e\) linear unabhängig sind. Ist dies für den vorliegenden geometrischen Komplex der Fall, so soll gesagt werden, daß dieser der \emph{Legendreschen Bedingung} genügt. Diese Erklärung ist zulässig, weil sich unter den gemachten Annahmen zeigen läßt, daß sie nicht nur vom Koordinatensystem, sondern auch davon unabhängig ist, welche drei Punkte auf jeder Fläche gewählt wurden.

Es sei jetzt \(\mathfrak C=\mathfrak E+\mathfrak K+\mathfrak F\) ein (ideelles) geschlossenes Polyeder ohne übergreifende Elemente, und es gehe aus ihm das Polyeder \(\mathfrak C'\) durch eigentliche Spaltung (Nr. 28) hervor. Gesetzt nun, es sei möglich, den Komplex \(\mathfrak E+\mathfrak F\) durch ein System von Punkten und Ebenen zu realisieren, welches den Bedingungen \(B\) genügt. Dann lassen wir jeder \emph{ideellen} Kante von \(\mathfrak C\) diejenige \emph{geometrische} Kante (Strecke) entsprechen, welche die den Ecken der ideellen Kante entsprechenden wirklichen Punkte verbindet, und sagen von dem so erhaltenen Komplex \(\overline{\mathfrak C}\) von wirklichen Punkten, Kanten und Ebenen, daß er eine \emph{Realisierung des Polyeders \(\mathfrak C\) darstellt, die den Bedingungen \(B\) genügt}. --- Den Flächenpolygonen von \(\mathfrak C\) entsprechen hierbei wirkliche ebene Polygone. Ein solches Polygon kann mehrfache Punkte haben. Angenommen aber, daß diese Polygone sämtlich \emph{gewöhnliche} sind, so daß jedes in seiner Ebene ein Flächenstück abgrenzt. Dann sagen wir von dem System \(\overline{\mathfrak C}_1\) der geometrischen Punkte, Kanten und Flächenstücke, daß es eine \emph{Realisierung} von \(\mathfrak C\) darstellt, \emph{die die Bedingungen \(B'\) erfüllt}. Wir sagen, daß \emph{die weitergehenden Bedingungen \(B''\)} erfüllt sind, wenn das Polyeder \(\overline{\mathfrak C}_1\) ein gewöhnliches ist (Nr. 8); endlich, daß \emph{die noch weitergehenden Bedingungen \(B'''\) erfüllt sind}, wenn das Polyeder \(\overline{\mathfrak C}_1\) konvex ist.\footnote{Natürlich können die Bedingungen \(B''\) nur erfüllbar sein, wenn die Indikatrix von \(\mathfrak C\) nicht umkehrbar ist, \(B'''\) nur, wenn \(\mathfrak C\) ein \(K\)-Polyeder ist.} --- Nunmehr gilt der Satz:

\NFolio{16}{77}\emph{Wenn ein (ideelles) geschlossenes Polyeder \(\mathfrak C\) ohne übergreifende Elemente so realisierbar ist, daß eines der Bedingungssysteme \(B,B',B'',B'''\) und außerdem noch die Legendresche Bedingung erfüllt wird, so läßt auch jedes aus \(\mathfrak C\) durch eigentliche Spaltungen abgeleitete Polyeder (jedes zu \(\mathfrak C\) mehrstufig isomorphe Polyeder ohne übergreifende Elemente) eine Realisierung zu, welche demselben Bedingungssystem genügt.}

Um die Bedeutung der Legendreschen Bedingung für den vorstehenden Satz hervorzuheben, sei als Beispiel ein Polyeder vom Geschlecht 1 mit 9 Ecken \(1,\ldots,9\) und den Flächenausdrücken
\[ \begin{gathered} 1254,\ 2365,\ 3146,\\ 4587,\ 5698,\ 6479,\\ 7821,\ 8932,\ 9713 \end{gathered} \]
betrachtet, das als gewöhnliches Polyeder darstellbar ist (indem man z. B. auf einer Ringfläche drei Meridiane und drei Parallelkreise annimmt und die Ecken in die Schnittpunkte dieser Kreise legt), aber die Eigentümlichkeit besitzt, daß \emph{die Legendresche Bedingung nicht erfüllbar ist}. Von den 36 Inzidenzen zwischen den Ecken und Flächen ist eine eine Folge der übrigen.\footnote{G. Fontené, Bull. de la Soc. Math. de France 32 (1904), p. 284--296; Nouv. Ann. (4) 4 (1904), p. 433--439.} Wendet man eine eigentliche Spaltung erster oder zweiter Art an, so ist der neue Typus nicht mehr mit 9 bzw. 10 verschiedenen Ecken und 10 verschiedenen Ebenen realisierbar.

\textbf{34. Der \Example{28}Fundamentalsatz der konvexen Typen.} Am wichtigsten ist das Theorem der vorigen Nummer im Falle \(B'''\), wo es in Verbindung mit dem Satz I oder II in Nr. 31 das für die konvexen Typen fundamentale Ergebnis liefert:
\begin{center} \emph{Jedes \(K\)-Polyeder ist als konvexes Polyeder realisierbar.} \end{center}
Daß umgekehrt jedes konvexe Polyeder ein \(K\)-Polyeder repräsentiert, ist evident.

Bei Beschränkung auf \emph{Dreikantspolyeder} gestaltet sich der Beweis dieses Satzes sehr einfach. Hat man nämlich ein \(K\)-Polyeder \(\mathfrak C\) mit \(f\) Flächen, so ist dieses aus einem \(K\)-Polyeder \(\mathfrak C_1\) mit \(f-1\) Flächen durch eine eigentliche Spaltung ableitbar. Nimmt man also den Satz für Polyeder mit \(f-1\) Flächen als bewiesen und demgemäß \(\mathfrak C_1\) durch ein konvexes Polyeder \(\overline{\mathfrak C}_1\) realisiert an, so kann man in der vorgeschriebenen Weise eine Fläche \(\alpha\) von \(\mathfrak C_1\) durch Ziehen einer Strecke \(s\) in zwei Flächen \(\alpha_1,\alpha_2\) spalten. Das entstehende Gebilde genügt nur deshalb nicht den Anforderungen der Aufgabe, weil \(\alpha_1\) und \(\alpha_2\) in dieselbe Ebene fallen. Diesem Übelstande kann nun, wenn \(\alpha_1\) (mit eventueller Ausnahme der in \(s\) liegenden Ecken) nur dreikantige Ecken \NFolio{16}{78}enthält, durch eine kleine Drehung der Ebene von \(\alpha_1\) um \(s\) abgeholfen werden. Kommen aber mehrkantige Ecken vor, so würden diese bei der Drehung zerstört werden. Dann kommt man mit Abänderung einer Ebene nicht aus, und es läßt sich auch nicht eine bestimmte Anzahl von Ebenen angeben, deren Änderung in jedem Falle ausreichte. Daß man aber in jedem Falle durch beliebig kleine Variationen der Polyederelemente zum Ziele gelangt, kann durch Herbeiziehung bekannter Sätze über die \emph{Funktionaldeterminante} (mit deren Hilfe man eben den allgemeinen Satz der vorigen Nr. 35\Sic{16-23} beweist) gezeigt werden.

Die hier besprochene Methode hat den Nachteil, daß sie noch kein Verfahren liefert, um \emph{ein konvexes Polyeder von vorgeschriebenem Typus elementargeometrisch zu konstruieren;} auch läßt sie nicht erkennen, auf welchen \emph{Axiomen} der Fundamentalsatz beruht. Tatsächlich läßt sich dieser Satz lediglich auf Grund der \emph{Verknüpfungs- und Anordnungsaxiome} beweisen; er ist also insbesondere sowohl vom Archimedischen Axiom wie von der Gültigkeit des Fundamentalsatzes der projektiven Geometrie unabhängig. Die topologischen Voruntersuchungen, welche hierfür erforderlich sind, gehen vom Beweise eines Hilfssatzes aus, der eine Verallgemeinerung des Satzes darstellt, daß bei einem Eulerschen Polyeder \(\mathfrak C=\mathfrak E+\mathfrak K+\mathfrak F\) dreikantige Ecken oder Flächen vorkommen müssen (Nr. 9). Der Hilfssatz besagt, daß unter den Elementen eines beliebigen Teilsystems \(\mathfrak E'+\mathfrak F'\) von \(\mathfrak E+\mathfrak F\) mindestens \emph{eine} Ecke oder Fläche vorkommt, die mit nicht mehr als drei Flächen bzw. Ecken aus \(\mathfrak E'+\mathfrak F'\) inzident ist. Auf Grund hiervon können die sämtlichen Elemente von \(\mathfrak E+\mathfrak F\) so numeriert werden
\[ \mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_{e+f}, \]
daß keins dieser Elemente mit mehr als drei vorangehenden inzident ist. Hierdurch wird bewirkt, daß, wenn man zunächst im projektiven Raume in dieser Reihenfolge vorgehend ein System von Punkten und Ebenen konstruieren will, das den vorgeschriebenen Inzidenzbedingungen genügt, man jedenfalls auf keine Unmöglichkeit stößt.

Ein dritter Beweis für den Fundamentalsatz der konvexen Typen, der die \emph{Verknüpfungs- und Anordnungsaxiome des projektiven Raumes} voraussetzt, soll ausführlicher besprochen werden, weil er zu einer besonders einfachen \emph{allgemeinen und linearen Konstruktion eines vorgelegten \(K\)-Typus} führt und noch andere wichtige Folgerungen zuläßt. --- Es sei \(\mathfrak C\) ein \(K\)-Polyeder, das (wenigstens) \emph{eine} dreiseitige Ecke \(D\) besitzt, deren Kanten und Flächen in ihrer zyklischen Folge \(a=DA,\gamma,b=DB,\alpha,c=DC,\beta\) heißen mögen. Die Anzahl der unter den Flächen \(\alpha,\beta,\gamma\) vorkommenden Dreiecke sei \(i(=0,1,2,3)\), wobei im Falle \(i=1\) die Fläche \(\alpha\), im Falle \(i=2\) \(\alpha\) und \(\beta\) dreieckig sein \NFolio{16}{79}mögen. Läßt man aus \(\mathfrak C\) die Elemente \(D,a,b,c\) und ferner die dreieckigen unter den Flächen \(\alpha,\beta,\gamma\) fort, während man jeder mehreckigen noch eine neue Kante gibt, welche die in ihr enthaltenen Ecken aus der Reihe \(A,B,C\) verbinden soll, so hat man ein Polyeder mit einem dreieckigen Rande \(ABC\), welches durch Hinzunahme einer mit dem Rande inzidenten Fläche \(\delta\) wieder in ein \(K\)-Polyeder \(\mathfrak C'\) verwandelt wird. Ist \(\mathfrak C\) als konvexes Polyeder realisiert, so besteht diese Operation, die mit dem Buchstaben \(\omega\) oder genauer \(\omega_i(i=0,1,2,3)\) bezeichnet werden soll, darin, daß man das Tetraeder \(ABCD\) abschneidet. --- Ist umgekehrt \(\mathfrak C'\) als konvexes Polyeder dargestellt, so bestimmen die Ebenen, in welchen die Fläche \(\delta\) und ihre drei Nachbarflächen liegen, im projektiven Raume 8 Tetraeder \(ABCD'\), von denen dasjenige, in welches man aus dem Innern des Polyeders nach Durchstoßung der Fläche \(\delta\) kommt, mit \(\mathfrak T\) bezeichnet sei. Man gelangt dann in allgemeinster Weise von \(\mathfrak C'\) zu \(\mathfrak C\), indem man auf die Fläche \(\delta\) ein in \(\mathfrak T\) enthaltenes Tetraeder \(ABCD\) aufsetzt, wo \(D\) im Falle \(i=0\) in \(D'\), im Falle \(i=1\) als innerer Punkt der Tetraederkante \(D'A\), im Falle \(i=2\) als innerer Punkt des Dreiecks \(ABD'\), im Falle \(i=3\) als innerer Punkt von \(\mathfrak T\) anzunehmen ist.

Der zu \(\omega\) bzw. \(\omega_i\) duale Prozeß werde mit \(\omega'\) bzw. \(\omega_i'\) bezeichnet. Geht aus einem \(K\)-Polyeder durch Anwendung des Prozesses \(\omega_i'\) das Polyeder \(\mathfrak C'\) hervor, so ist hierbei eine dreieckige Fläche \(\delta\) von \(\mathfrak C\) durch eine dreikantige Ecke \(D\) ersetzt worden. Hat man eine allgemeine lineare Konstruktion für konvexe Polyeder vom Typus \(\mathfrak C'\), so gewinnt man sofort eine solche für \(\mathfrak C\). Man braucht nur ein beliebiges konvexes Polyeder vom Typus \(\mathfrak C'\) zu konstruieren und an der Ecke \(D\) ein Tetraeder \(A'B'C'D\) abzuschneiden, wo die Punkte \(A',B',C'\) den von \(D\) ausgehenden Kanten angehören und \(3-i\) von ihnen in den Endpunkt der Kante fallen.

Hiernach ist klar, daß der Fundamentalsatz bewiesen und eine allgemeine lineare Konstruktion für jeden \(K\)-Typus gefunden ist, sobald bewiesen ist:

\emph{Durch Anwendung der Prozesse \(\omega,\omega'\) läßt sich jedes \(K\)-Polyeder auf ein Tetraeder reduzieren.}

Daß \(\omega\)- oder \(\omega'\)-Prozesse stets möglich sind, ergibt sich daraus, daß dreikantige Ecken und Flächen nicht zugleich fehlen können. Man sieht auch, daß eine Operation mit dem Index \(i\) die Kantenzahl um \(i\) vermindert, also im Falle \(i>0\) eine gewisse Reduktion herbeiführt. Aber die Möglichkeit eines Prozesses mit einem Index \(i>0\) erfordert, daß in dem Polyeder \emph{dreikantige Ecken und Flächen in Inzidenz miteinander} vorkommen. Andernfalls ist man auf \(\omega_0\)- und \(\omega_0'\)-Operationen\NFolio{16}{80} angewiesen, und bei diesen bleibt die Kantenzahl ungeändert. Zur vollen Erledigung der vorliegenden Aufgabe hat man demnach noch zu beweisen:

\emph{Kommen in dem \(K\)-Polyeder \(\mathfrak C\) dreikantige Ecken und Flächen in Inzidenz miteinander nicht vor, so kann man doch durch wiederholte Anwendung von \(\omega_0\)- und \(\omega_0'\)-Prozessen aus \(\mathfrak C\) ein solches \(K\)-Polyeder ableiten, in dem sie vorkommen.}

In dem Nachweis dieses Satzes konzentrieren sich freilich alle Schwierigkeiten dieser Untersuchung. Es sind zunächst einige Hilfssätze erforderlich, die sich auf Eulersche Komplexe mit lauter vierkantigen Ecken beziehen. Ist \(\mathfrak C\) ein solcher Komplex und \(\mathfrak C_1\) ein in \(\mathfrak C\) enthaltener Elementarkomplex, so können unter den Randecken von \(\mathfrak C_1\) ein-, zwei- und dreiflächige unterschieden werden. Der Komplex \(\mathfrak C_1\) werde „\emph{Spindel}“ genannt, wenn er zwei einflächige und sonst nur zweiflächige Randecken hat. Die Figur veranschaulicht eine solche Spindel mit den einflächigen Randecken \(A,B\). Es läßt sich zeigen, \emph{daß der Komplex \(\mathfrak C\) Spindeln enthalten muß}. Eine solche Spindel mit \(m\)-Flächen heiße \emph{irreduzibel}, wenn kein echter Teil von ihr eine Spindel ist, sie heiße \emph{minimal} (bezüglich \(\mathfrak C\)), wenn es in \(\mathfrak C\) überhaupt keine Spindel mit weniger als \(m\) Flächen gibt. Wenn \(\mathfrak C\) eine Fläche \(\alpha\) mit einem Zweieck enthält, so stellt dieses System schon eine Spindel dar. Beschränkt man sich aber auf \emph{Polyeder} (im Sinne von Nr. 28), schließt also das Vorkommen von Flächenzweiecken aus, so sind die kleinsten möglichen Spindeln solche, die aus zwei benachbarten Dreiecken bestehen. Es gilt ferner der für den vorliegenden Zweck wichtige Satz:

\begin{center} \Fig{16-21} \end{center}

\emph{Unter den mit Randkanten behafteten Flächen einer irreduziblen Spindel kommen wenigstens zwei Dreiecke vor.}

Ist nun \(\mathfrak C\) ein beliebiges \(K\)-Polyeder, so ist \(\Theta(\mathfrak C)\) (Nr. 29) ein \(K\)-Polyeder mit lauter vierkantigen Ecken. Die Anzahl \(m\) der Flächen einer minimalen Spindel von \(\Theta(\mathfrak C)\) heiße die \emph{Ordnungszahl} von \(\mathfrak C\). Im Falle \(m=2\) entsprechen den beiden Dreiecksflächen einer minimalen Spindel von \(\Theta(\mathfrak C)\) in \(\mathfrak C\) eine dreikantige Fläche und eine mit ihr inzidente dreikantige Ecke, während im Falle \(m>2\) keine Inzidenzen\NFolio{16}{81} von dreikantigen Ecken und Flächen vorkommen. Es kommt also nur noch darauf an, zu zeigen, daß man im Falle \(m>2\) durch einen \(\omega_0\)- oder \(\omega_0'\)-Prozeß eine Erniedrigung der Ordnungszahl herbeiführen kann. \emph{Und in der Tat wird das stets erreicht, wenn man den Prozeß auf eine solche dreikantige Ecke oder Fläche von \(\mathfrak C\) anwendet, der in \(\Theta(\mathfrak C)\) eine am Rande einer minimalen Spindel gelegene Dreiecksfläche entspricht.}

In Verbindung mit diesem Beweise erhält man auch eine Methode, um die \emph{Koordinaten der Polyederelemente als rationale Funktionen von \(k+6\) unabhängigen Parametern} darzustellen. Wenn man von den Pyramiden absieht\footnote{Die Sonderstellung, welche die Pyramiden hier einnehmen, beruht darauf, daß ihre sämtlichen Ecken, Kanten und Flächen durch von der Identität verschiedene Kollineationen in sich selbst übergeführt werden können.}, die durch eine einfache Spezialbehandlung zu erledigen sind, so kann man zweckmäßig so vorgehen, daß man zunächst die zueinander kollinearen Polyeder zu einer Klasse vereinigt. Man kann es dann so einrichten, daß \(k-9\) Parameter die Klasse bestimmen und umgekehrt jeder Klasse ein positives Wertsystem dieser Parameter entspricht, während die übrigen 15 Parameter zur Unterscheidung der Polyeder derselben Klasse dienen.

Im Anschluß hieran ergibt sich endlich auch leicht die Gültigkeit des von V. Eberhard für Dreikantspolyeder bewiesenen \emph{Kontinuitätssatzes} (Nr. 19) für \emph{jeden konvexen Typus}, zunächst im \emph{projektiven}, dann aber auch im \emph{Euklidischen} Raume.

\textbf{35. Einteilung der konvexen Dreikantspolyeder in Stämme und Bereiche.} Wie schon in Nr. 19, sodann auch bei Besprechung der Beweise des Fundamentalsatzes der vorigen Nummer hervorgehoben wurde, zeichnen sich unter den konvexen Polyedern (oder \(K\)-Polyedern) diejenigen mit nur dreikantigen Ecken durch besondere Einfachheit aus, weshalb auch ihre Theorie in manchen Punkten weiter gefördert werden konnte als die allgemeine Theorie der konvexen Polyeder. So hat V. Eberhard die Frage behandelt, \emph{unter welchen Bedingungen sich aus \(f\) ihrer Kantenzahl nach gegebenen Flächen ein konvexes Dreikantspolyeder zusammensetzen läßt}. Bei diesen Polyedern nimmt die Gleichung (12b) in Nr. 9 die Form an
\[3f_3+2f_4+f_5=12+f_7+2f_8+3f_9+\cdots; \tag{23}\]
sie zeigt, daß von den Zahlen \(f_i(i\gtrless6)\) \emph{eine} durch die übrigen mitbestimmt ist. Dagegen können zwei solche Polyeder bei Übereinstimmung in den Zahlen \(f_i(i\gtrless6)\) sich in der Anzahl der sechseckigen Flächen unterscheiden. Anknüpfend an diesen Umstand faßt V. Eberhard\NFolio{16}{82} alle diejenigen konvexen Dreikantspolyeder, welche in den Zahlen \(f_i(i\gtrless6)\) übereinstimmen, zu einem „\emph{Polyederstamm}“, alle diejenigen Stämme, für welche die Zahl
\[m=f_7+2f_8+3f_9+\cdots \tag{24}\]
denselben Wert hat, zu einem „\emph{Bereich}“ \(B_m\) zusammen.\footnote{Morphologie, § 11.} Die Gleichungen (24) und
\[3f_3+2f_4+f_5=12+m \tag{25}\]
zeigen, daß jeder Bereich nur endlich viele Stämme umfaßt. Eberhard hat bewiesen, \emph{daß nicht nur jeder ganzen Zahl \(m\geq0\) ein Bereich, sondern auch jeder Lösung der Gleichung (23) in ganzen nicht negativen Zahlen \(f_i\) ein Polyederstamm wirklich entspricht}, indem er zeigt, wie man aus Polyedern des Bereiches \(B_0\) mittels der Prozesse \(\Pi_1,\Pi_2\) (Nr. 29) und Spaltungen (oder Fundamentalkonstruktionen, Nr. 19) ein Polyeder mit der Bedingung (23) gemäß vorgeschriebenen Zahlen \(f_i(i\gtrless6)\) konstruieren kann.\footnote{Morphologie, § 25--28.} Die Anzahl \(f_6\) der Sechsecke ist dabei im allgemeinen nicht willkürlich.

Es sei \(\mathfrak C=\mathfrak E+\mathfrak K+\mathfrak F\) ein \(K\)-Polyeder mit lauter dreikantigen Ecken; es enthalte \(\mathfrak C\) die zusammenhängenden polyedrischen Teilkomplexe \(\mathfrak C_i\) \((i=1,2,\ldots,q;\ q>1)\), und es komme jede Fläche von \(\mathfrak C\) genau in einem \(\mathfrak C_i\) vor. Die Anzahl \(r_i\) der Randpolygone von \(\mathfrak C_i\) ist dann \(>0\); je zwei Polyeder \(\mathfrak C_i\) haben höchstens Randelemente gemein, und jede Randkante eines \(\mathfrak C_i\) ist noch Randkante eines zweiten. Gesetzt nun, es existiere ein zweites \(K\)-Polyeder \(\mathfrak C'\) mit durchweg dreikantigen Ecken, welches \(q\) zu den Polyedern \(\mathfrak C_i\) bez. isomorphe Teile \(\mathfrak C_i'\) enthält, jedoch so, daß keine zwei von diesen ein Element (inneres oder Randelement) gemein haben. Ist dann \(\mathfrak S\) der Komplex der inneren Elemente der \(\mathfrak C_i'\) \((i=1,\ldots,q)\), so besteht \(\mathfrak C'-\mathfrak S\) aus einem Polyeder oder zerfällt in mehrere Polyeder mit insgesamt \(\sum r_i\) Randpolygonen. Nach Eberhard heißt das Polyeder \(\mathfrak C'\) \emph{durch „Erweiterung“ oder „Einschaltung“ aus \(\mathfrak C\) abgeleitet} oder auch \(\mathfrak C\) \emph{enthaltend}, während \(\mathfrak C\) als \emph{in \(\mathfrak C'\) enthalten} bezeichnet wird. \(\mathfrak C'-\mathfrak S\) wird die \emph{Einschaltungsfläche}, der von den Randelementen der Polyeder \(\mathfrak C_i\) gebildete Streckenkomplex aus \(\mathfrak C\) das \emph{Erweiterungsnetz} genannt. Die Erweiterung kann bei einem konvexen Dreikantspolyeder so realisiert werden, daß der konvexe Körper \(\mathfrak C'\) ein Teil von \(\mathfrak C\), jede innere Ecke eines Teilkomplexes \(\mathfrak C_i'\) mit der entsprechenden von \(\mathfrak C_i\) identisch, jede Fläche oder innere Kante von \(\mathfrak C_i'\) aber mit einem Teil der entsprechenden Fläche oder Kante von \(\mathfrak C_i\) oder der ganzen zusammenfällt. Die Erweiterung \NFolio{16}{83}und das Erweiterungsnetz heißen \emph{elementar}, wenn sich die Einschaltungsfläche aus lauter Sechsecken zusammensetzt.\footnote{Morphologie, § 14.} Besteht das elementare Erweiterungsnetz nur aus einem Polygon, so heißt dieses \emph{Elementarpolygon}. Jedes Polyeder \(\mathfrak C\) läßt Elementarerweiterungen zu. So ergeben z. B. die Prozesse \(\Pi_1\) und \(\Pi_2\) \emph{Elementarerweiterungen, bei denen das Erweiterungsnetz den ganzen Kantenkomplex von \(\mathfrak C\) umfaßt}. Da alle aus \(\mathfrak C\) durch Elementarerweiterung abgeleiteten Polyeder demselben Stamme wie \(\mathfrak C\) angehören, so muß es innerhalb eines jeden Polyederstammes „\emph{irreduzible Polyeder}“ (oder „\emph{Stammpolyeder}“) geben, d. h. solche, die nicht aus andern durch Elementarerweiterung ableitbar sind.

\emph{Die Anzahl der irreduziblen Polyeder eines Stammes ist stets endlich.}\footnote{Morphologie, § 29. Die \emph{Einteilung eines Polyederstammes in Familien}, die den einzelnen \emph{Stammpolyedern} entsprechen sollen, ist jedoch \emph{illusorisch}, weil ein und dasselbe Polyeder aus verschiedenen Stammpolyedern ableitbar sein kann.}

Dieser Satz stellt ein Hauptergebnis der Morphologie dar; sein Beweis erfordert umfangreiche Untersuchungen, insbesondere über die Natur der aus Sechsecken zusammengesetzten Einschaltungsflächen, der sog. \emph{Hexagonoide} (Nr. 55).

\section*{IV. Polyeder in mehrdimensionalen Räumen.}

\textbf{36. Allgemeine Begriffsbildungen.} Die allgemeine Theorie der Polyeder (oder \emph{Polytope}) im \(n\)-dimensionalen Raume \(R_n\) ist noch wenig entwickelt. Was die Definitionen anlangt, so sind hier noch mannigfachere Begriffsbildungen möglich als im \(R_3\). Am einfachsten scheint es, mit einer Verallgemeinerung der in den Nummern 22--24 eingeführten Begriffe zu beginnen.\footnote{Für das Folgende ist zu vgl.: E. Steinitz, Berlin. Math. Ges. 7 (1908), p. 29--49.} Man hat dann unter einem \emph{geordneten \((n-1)\)-dimensionalen Komplex} \(\mathfrak C\) ein System von Elementen \(\mathfrak a\) zu verstehen, deren jedem eine \emph{Dimension} \([\mathfrak a]\) zugeschrieben wird, die gleich \(0,1,2,\ldots,n-1\) sein kann, und unter deren Paaren \emph{inzidente} und \emph{nicht-inzidente} unterschieden werden. Dabei wird man fordern, daß jedes Element mit sich selbst, aber mit keinem andern gleicher Dimension inzident ist, und daß, wenn \(\mathfrak b\) mit \(\mathfrak a\) und \(\mathfrak c\) inzident und \([\mathfrak a]>[\mathfrak b]>[\mathfrak c]\) ist, auch stets \(\mathfrak a\) mit \(\mathfrak c\) inzident sein soll. --- Die Begriffe \emph{Isomorphismus, Typus, Reziprozität, Weg} und \emph{Zusammenhang} sind dann genau wie früher zu erklären. --- \emph{Vollkommen zusammenhängend} wird man einen geordneten Komplex \(\mathfrak C\), der Elemente aller \NFolio{16}{84}Dimensionen \(0,\ldots,n-1\) enthält, nennen, wenn noch folgende Bedingungen erfüllt sind:

1. Ist \([\mathfrak a]\geq2\) (bzw. \([\mathfrak a]\leq n-3\)), so existieren mit \(\mathfrak a\) inzidente Elemente aller Dimensionen \(<[\mathfrak a]\) (bzw. \(>[\mathfrak a]\)); und diese bilden einen zusammenhängenden Komplex. 2. Ist \(\mathfrak a\) mit \(\mathfrak b\) inzident, \([\mathfrak a]\geq[\mathfrak b]+3\), so existieren Elemente aller Dimensionen \(<[\mathfrak a]\) und \(>[\mathfrak b]\), die zugleich mit \(\mathfrak a\) und \(\mathfrak b\) inzident sind, und sie bilden einen zusammenhängenden Komplex. --- Endlich wird man von einem \emph{polyedrischen} Komplex verlangen, daß er Elemente aller Dimensionen \(0,1,\ldots,n-1\) besitzt, daß jedes Element von der Dimension 1 (jede Strecke) mit \emph{zwei} Elementen der Dimension 0 (Ecken), jedes Element von der Dimension \(n-2\) mit 1 oder 2 (wenn der Komplex geschlossen heißen soll, stets mit 2) Elementen der Dimension \(n-1\) inzident ist; endlich, daß zu zwei inzidenten Elementen \(\mathfrak a,\mathfrak b\), für die \([\mathfrak a]=[\mathfrak b]+2\) ist, genau 2 Elemente der Dimension \([\mathfrak b]+1\) gehören, die mit \(\mathfrak a\) und \(\mathfrak b\) zugleich inzident sind. --- Doch soll auch hier wieder der Begriff \emph{polyedrischer Komplex} des weiteren durch die Forderungen der \emph{Endlichkeit} und des \emph{vollkommenen Zusammenhanges} beschränkt werden.

Will man, von der Auffassung eines \emph{gewöhnlichen} Polygons oder Polyeders als eines \emph{Flächen-} oder \emph{Raumstückes} ausgehend, diesen Begriff für den \(R_n\) verallgemeinern, so kann man induktiv vorgehen. Indem man also annimmt, daß das \((n-1)\)-dimensionale gewöhnliche Polyeder bereits definiert ist, erklärt man das \(n\)-dimensionale als ein Stück des \(R_n\), dessen Begrenzung von einer endlichen Anzahl \((n-1)\)-dimensionaler gewöhnlicher Polyeder \(\mathfrak a^{(n-1)}\) gebildet wird; wobei jedoch noch einige ergänzende Bedingungen hinzuzufügen sind. Es wird zu fordern sein, daß diese \((n-1)\)-dimensionalen Polyeder mit ihren Begrenzungsgebilden niederer Dimensionen ein System bilden, das den Bedingungen eines polyedrischen Komplexes von vollkommenem Zusammenhange entspricht, und daß ein Punkt \(P\) des \(R_n\), der in einem \(q\)-dimensionalen Begrenzungselement \(\mathfrak a^{(q)}\), aber in keinem von weniger als \(q\) Dimensionen vorkommt, nur in denjenigen Elementen der Dimensionen \(\geq q\) auftritt, die den Bedingungen des Komplexes \(\mathfrak C\) gemäß mit \(\mathfrak a^{(q)}\) inzident sind.

Den \emph{allgemeinen} Begriff Polyeder, wie er zu Anfang von Nr. 8 für \(n=3\) definiert ist, kann man für beliebiges \(n\) so fassen, daß man darunter ein System von Punkten, Geraden, Ebenen, \(\ldots\) \((n-1)\)-dimensionalen linearen Mannigfaltigkeiten des \(R_n\) versteht, deren Inzidenzbeziehungen denen eines polyedrischen Komplexes \(\mathfrak C\) entsprechen. Unter Hinweis auf die weiter unten gegebene Definition der Indikatrix sei gleich bemerkt, daß bei nicht-umkehrbarer Indikatrix sich \NFolio{16}{85}auch die \emph{Möbiussche Volumendefinition} auf diese allgemeinen Polyeder des \(R_n\) übertragen läßt.

Die Begrenzung oder Oberfläche des gewöhnlichen \(n\)-dimensionalen Polyeders ist eine \((n-1)\)-dimensionale Mannigfaltigkeit \(F\). Versteht man unter dem gewöhnlichen Polyeder nicht mehr das \emph{Raumstück} des \(R_n\), sondern seine \emph{Begrenzung}, so gelangt man zur nächst allgemeineren Polyedergattung, indem man nur an den Forderungen festhält, daß jedes \((n-1)\)-dimensionale Element \(\mathfrak a^{(n-1)}\) ein gewöhnliches Polyeder im bisherigen Sinne sein und mit seinen Grenzelementen kleinerer Dimension zusammen den Forderungen eines polyedrischen Komplexes entsprechen soll. Man kann dann bei einem solchen Polyeder genau wie im Falle \(n=3\) (Nr. 12, 1) an jeder Stelle zwei \emph{Seiten} unterscheiden und die \emph{Fortsetzung der Seite} definieren, woran sich dann die Unterscheidung in \emph{ein-} und \emph{zweiseitige} Polyeder schließt. Den Nachweis für die Zweiteilung des \(R_n\) durch ein gewöhnliches Polyeder erbrachten Lilly Hahn\Fn{120a}{Monatsh. Math. Phys. 25 (1914), p. 303.} und O. Veblen\Fn{120b}{Am. Trans. 14, p. 65.}.

Es macht sich aber (auch bei Beschränkung auf gewöhnliche Polyeder) gegenüber dem Falle \(n=3\) für \(n>3\) ein wesentlicher Unterschied bemerkbar. Während nämlich für \(n=3\) die zur Mannigfaltigkeit \(F\) gehörige Umgebung eines jeden Punktes von \(F\) \emph{kreisartig} ist, d. h. sich auf das Innere eines Kreises eindeutig und stetig abbilden läßt, ist für \(n>3\) nicht für jeden Punkt die Umgebung notwendig \emph{kugelartig}. (Im Falle \(n=4\) können in den Ecken Ausnahmen vorkommen. Vgl. III A B 3 (Dehn-Heegaard), p. 162 u. 183.) Stellt man also die Forderung, daß jeder Punkt von \(F\) eine kugelartige Umgebung haben soll, so wird dadurch der Polyederbegriff wieder eingeengt. Man wird dann zweckmäßig noch fordern, daß auch die Polyederelemente der verschiedenen Dimensionen kugelartig sein sollen.

Eine entsprechende Bemerkung gilt für den \emph{kombinatorischen} Begriff \emph{polyedrischer Komplex}. Seine Bedeutung beruht im Falle \(n=3\) darauf, daß er (zwar nicht durch ein ebenflächiges Polyeder, aber) durch eine zweidimensionale Mannigfaltigkeit \(F\) realisierbar ist, bei der jeder Punkt eine kreisartige Umgebung hat, und wobei jeder Komplexfläche eine\Sic{16-24} kreisartiges Stück von \(F\) entspricht. Analoges gilt für \(n>3\) nicht mehr. Verlangt man daher auch hier eine analoge Realisierbarkeit, so muß man den bisherigen kombinatorischen Bedingungen neue hinzufügen. Indessen ein erschöpfendes Bedingungssystem aufzustellen, ist für \(n>4\) ein noch ungelöstes Problem.\footnote{Für \(n=4\) genügt es, die folgenden Bedingungen hinzuzufügen: Es sollen die mit einem Element der Dimension 3 inzidenten Elemente einen Eulerschen Komplex, die mit einer Ecke inzidenten Elemente einen Komplex bilden, der zu einem Eulerschen oder Elementarkomplex reziprok ist, je nachdem die Ecke innere oder Randecke ist.}

\NFolio{16}{86}Wohl aber lassen sich einzelne Bedingungen leicht formulieren. Zu \emph{einer} solchen wird man durch die Betrachtung der \emph{Inzidenzgruppen} geführt. Hierunter ist jetzt ein System von \(n\) Elementen des polyedrischen Komplexes \(\mathfrak a^{(0)},\mathfrak a^{(1)},\ldots,\mathfrak a^{(n-1)}\) der Dimensionen \(0,1,\ldots,n-1\) zu verstehen, die alle miteinander inzident sind. Zwei solche Gruppen werden \emph{benachbart} genannt, wenn sie \(n-1\) Elemente gemein haben. Es soll nun gefordert werden, daß alle diejenigen Inzidenzgruppen, welche ein festes Element \(\mathfrak a\) enthalten, sich so in zwei Klassen verteilen lassen, daß \emph{benachbarte} stets zu \emph{verschiedenen Klassen} gehören.\footnote{Es ist nur nötig, diese Forderung für die Fälle \([\mathfrak a]=0\) und \([\mathfrak a]=n-1\) zu erheben, da sie dann für alle andern auch erfüllt ist. Im folgenden wird unter einem polyedrischen Komplex stets ein solcher verstanden, der auch der neuen Bedingung genügt.} Diese beiden Klassen heißen die \emph{Indikatrizen von \(\mathfrak C\) an der Stelle \(\mathfrak a\)}. Es läßt sich sodann die \emph{Fortsetzung der Indikatrix} längs eines Weges ganz wie im Falle \(n=3\) definieren. Ob man auf dem \emph{ganzen} Komplex zwei Indikatrizen unterscheiden kann, hängt wieder von der Möglichkeit ab, sämtliche Inzidenzgruppen so auf zwei Klassen zu verteilen, daß benachbarte zu verschiedenen Klassen gehören.

Für viele Untersuchungen sind die bisher den polyedrischen Komplexen auferlegten Bedingungen ausreichend; so z. B. zur allgemeinen Definition des Begriffes \emph{Seite}.\footnote{Die Definitionen von \emph{Seite} und \emph{Fortsetzung der Seite} (l. c.\textsuperscript{120}) sind so gefaßt, daß sie in den Fällen, wo die Komplexe durch Mannigfaltigkeiten realisiert sind, mit der anschauungsgemäßen Vorstellung in Einklang sind. Dabei ist der Begriff Seite als spezieller Fall eines \emph{allgemeineren} eingeführt, der eine Beziehung einer Mannigfaltigkeit von \(\nu\) Dimensionen zu einer sie enthaltenden von \(\nu+p\) Dimensionen ausdrückt. Im Falle \(p=1\) ist dies eben die \emph{Seite}, im Falle \(p=2\) kann sie passend als \emph{Schraubungssinn} bezeichnet werden.} Ist \(\mathfrak C\) ein \((n-1)\)-dimensionaler polyedrischer Komplex, \(\mathfrak C'\) ein \((n-2)\)-dimensionaler polyedrischer Teilkomplex von \(\mathfrak C\), so lassen sich an jeder Stelle (jedem Element) von \(\mathfrak C\)\Sic{16-25} zwei Seiten in bezug auf \(\mathfrak C\) unterscheiden. Längs eines in \(\mathfrak C'\) gelegenen Weges setzt sich die Seite in bestimmter Weise fort. Hat man in \(\mathfrak C'\) einen \emph{geschlossenen} Weg \(w\), so gibt dieser Anlaß, das Verhalten erstens der \emph{Indikatrix von \(\mathfrak C'\)}, zweitens der \emph{Indikatrix von \(\mathfrak C\)}, drittens der \emph{Seite von \(\mathfrak C'\) in bezug auf \(\mathfrak C\)} beim Durchlaufen von \(w\) zu prüfen. In allen drei Fällen handelt es sich um die Frage, ob man zu der Indikatrix bzw. Seite, von der man ausgegangen ist, wieder zurückkehrt oder nicht. Es gilt der Satz, daß die Antwort entweder in allen drei Fällen bejahend oder \NFolio{16}{87}in einem Falle bejahend, in den beiden andern verneinend lautet. Es sind demnach vier Kombinationen möglich, die auch alle wirklich vorkommen. \emph{Dieser Satz regelt die Beziehungen zwischen Seite und Indikatrix.} --- Sind im ganzen Komplex \(\mathfrak C\) zwei Indikatrizen unterscheidbar, so sind die erste und dritte Frage stets in gleichem Sinne zu beantworten. Hierauf beruht es, daß im \emph{Euklidischen} \(n\)-dimensionalen Raume, ebenso \emph{bei ungeradem \(n\) im projektiven} die einseitigen bzw. zweiseitigen Mannigfaltigkeiten mit denen von umkehrbarer bzw. nicht-umkehrbarer Indikatrix identisch sind.

Einige einfache Beispiele mögen das Gesagte erläutern. --- Ein einfaches Beispiel einer bald ein-, bald zweiseitig erscheinenden Mannigfaltigkeit ist die Gerade der projektiven Geometrie. Sie ist \emph{einseitig innerhalb der projektiven Ebene, zweiseitig innerhalb einer geradlinigen Fläche zweiter Ordnung}. --- Nimmt man im \(R_7\) 8 Punkte \(1,\ldots,8\) in allgemeiner Lage an, so konstituieren die 8 Tetraeder
\[ 1234,\ 2345,\ 3456,\ 4567,\ 5678,\ 6781,\ 7813,\ 8132 \]
eine dreidimensionale Mannigfaltigkeit \(\mathfrak M^{(3)}\) mit einer Begrenzung \(\mathfrak M^{(2)}\), die sich aus 16 Dreiecken
\[ \begin{gathered} 124,\ 134,\ 235,\ 245,\ 346,\ 356,\ 457,\ 467,\ 568,\ 578,\\ 671,\ 681,\ 783,\ 713,\ 812,\ 832 \end{gathered} \]
zusammensetzt. Indem man \(\mathfrak M^{(3)}\) innerhalb einer größeren dreidimensionalen Mannigfaltigkeit betrachtet (die auch leicht geschlossen angenommen werden kann), sieht man, daß \(\mathfrak M^{(2)}\) in ihr eine \emph{zweiseitige} Fläche ist, da man die innere, dem Körper \(\mathfrak M^{(3)}\) zugewandte Seite von der äußeren unterscheiden kann. Man kann \(\mathfrak M^{(2)}\) stetig im (\emph{Euklidischen}) \(R_3\) abbilden. Da aber, wie z. B. die zyklische Dreiecksfolge
\[ 352,\ 254,\ 457,\ 875,\ 783,\ 238,\ 325 \]
zeigt, \(\mathfrak M^{(2)}\) eine umkehrbare Indikatrix hat, so wird die Bildfläche \emph{einseitig} sein.

\emph{Alle Mannigfaltigkeiten können zweiseitig erscheinen}\footnote{Ist \(\mathfrak M^{(n-1)}\) eine beliebige \((n-1)\)-dimensionale Mannigfaltigkeit, \(\mathfrak K\) eine Kreislinie, so kann man jede Kombination \((P,Q)\) aus einem Punkte \(P\) von \(\mathfrak K\) und einem Punkte \(Q\) von \(\mathfrak M^{(n-1)}\) als Punkt einer neuen Mannigfaltigkeit \(\mathfrak M^{(n)}\) von \(n\)-Dimensionen auffassen. Hält man einen Punkt \(P=P_0\) fest, während man \(Q\) die \(\mathfrak M^{(n-1)}\) durchlaufen läßt, so beschreibt \((P_0,Q)\) eine in \(\mathfrak M^{(n)}\) gelegene im Sinne der Analysis situs mit \(\mathfrak M^{(n-1)}\) äquivalente Mannigfaltigkeit \(\mathfrak M_1^{(n-1)}\), die \emph{in \(\mathfrak M^{(n)}\) zweiseitig} ist. Den beiden Teilen, in welche eine Umgebung von \(P_0\) auf \(\mathfrak K\) durch \(P_0\) geteilt wird, entsprechen die beiden \emph{Seiten von \(\mathfrak M_1^{(n-1)}\) innerhalb \(\mathfrak M^{(n)}\)}.}, die meisten auch einseitig. Unter den zweidimensionalen sind diejenigen vom Geschlecht\NFolio{16}{88} 0, welche geschlossen sind oder nur einen Rand haben (Eulersche und elementare Komplexe), die einzigen, welche innerhalb \emph{jeder} dreidimensionalen Mannigfaltigkeit zweiseitig erscheinen.

\textbf{37. Konvexe Polytope: Elementare und topologische Untersuchungen.} Wie im \(R_3\), so sind auch im \(R_n\) vorzugsweise die \emph{konvexen} Polyeder behandelt worden. Das einfachste Polytop, das „\emph{Simplex}“ mit \(n+1\) Ecken und ebenso vielen begrenzenden \((n-1)\)-dimensionalen Zellen stellt die Verallgemeinerung des Dreiecks bzw. Tetraeders dar. Dieses sowie einige andere, wie die Verallgemeinerung von Parallelepiped und Prisma, sind vielfach elementar behandelt worden. (S. insbesondere P. H. Schoute, Mehrdimensionale Geometrie II, Leipzig 1905). Das \(n\)-dimensionale konvexe Polytop kann man aus einem außerhalb gelegenen Punkte so auf einen der begrenzenden \(R_{n-1}\) projizieren, daß das in diesem gelegene \((n-1)\)-dimensionale Grenzpolytop durch die Projektionen der übrigen ausgefüllt wird. Auf diese Weise erhält man eine anschauliche Darstellung der vierdimensionalen Polyeder durch ihre Projektionen im \(R_3\).\footnote{So sind die in Nr. 50 erwähnten Schlegelschen Modelle hergestellt.}

Bezeichnet \(a_k\) die Anzahl der \(k\)-dimensionalen Elemente eines \(n\)-dimensionalen konvexen Polyeders, und wird \(a_n=1\) gesetzt, so gilt die Relation
\[\sum_{k=0}^{n}(-1)^k a_k=1, \tag{26}\]
die \emph{Verallgemeinerung der Eulerschen Formel} (3) \emph{für den \(R_n\)}; wohl zuerst von L. Schläfli abgeleitet.\footnote{Theorie der vielfachen Kontinuität, 1850--1852; Schweiz. Naturf. Ges. Denkschr. 1901.}

Im übrigen aber gestaltet sich die Theorie der konvexen Polyeder, was \emph{topologische} Fragen betrifft, schon im \(R_4\) viel schwieriger als im \(R_3\). Einige bemerkenswerte Unterschiede seien hervorgehoben. Während im \(R_2\) und \(R_3\) das Dreieck bzw. Tetraeder allein die Eigenschaft hat, daß alle Kanten bzw. Grenzflächen miteinander benachbart sind, gibt es schon im \(R_4\) konvexe Polyeder mit beliebig großer Anzahl dreidimensionaler Begrenzungszellen, denen dieselbe Eigenschaft zukommt. Diese gehören sämtlich zur Kategorie derjenigen Polytope, bei denen durch jede Ecke nur vier Kanten (und daher auch nur 4 räumliche Grenzzellen) gehen. Über diese hat M. Brückner einige Untersuchungen angestellt, insbesondere hat er die Vierkantspolytope bis zu denen mit 8 Zellen abgeleitet und ihre Projektionen auf den \(R_3\) dargestellt.\footnote{Amsterdam Verh. d. Kon. Akad. (1. Sect.) 10 (1909), Nr. 1.} Zwischen den Anzahlen \(e,k,f,r\) der Ecken, Kanten, \NFolio{16}{89}Flächen und räumlichen Zellen eines Vierkantspolytops bestehen die Relationen
\[ k=2e,\qquad f=e+r. \]
Hiernach erhebt sich die Frage, welche Zahlenpaare \(e,r\) wirklich vorkommen. Es ist klar, daß \(r\geq5\) sein muß. Brückner stellt die Bedingungen auf
\[ 3r-10\leq e\leq\frac{r(r-3)}{2}, \]
deren zweite \(e\leq\frac{r(r-3)}{2}\) sich leicht ergibt, und er zeigt, daß, nachdem \(r\) gewählt ist, \(e\) jeden der beiden Werte \(3r-10\) und \(\frac{r(r-3)}{2}\) annehmen kann.\footnote{Im Falle \(e=\frac{r(r-3)}{2}\) wird \(f=\frac{r(r-1)}{2}\), woraus leicht zu sehen ist, daß alle räumlichen Zellen benachbart sind.} Man kann ferner zeigen, daß \(e\) auch jeden \emph{Zwischenwert} annehmen kann. Für die behauptete Ungleichung \(e\geq3r-10\) ist hingegen ein ausreichender Beweis nicht erbracht, wenn auch manche Überlegungen ihre Richtigkeit wahrscheinlich machen.

\textbf{38. Konvexe Körper.} Im folgenden ist, wenn von einem konvexen Polyeder im \(R_n\) die Rede ist, stets das von Ebenen begrenzte \(n\)-dimensionale \emph{Raumstück} gemeint. Unter einer Ebene im \(R_n\) ist dabei eine \((n-1)\)-dimensionale lineare Mannigfaltigkeit, also eine Punktmenge verstanden, die durch eine lineare Gleichung zwischen den Cartesischen Punktkoordinaten definiert ist. Um die Stellung zu kennzeichnen, welche die \emph{konvexen Polyeder} unter den \emph{konvexen Körpern} einnehmen, sind einige allgemeine Erörterungen notwendig.\footnote{Für das Folgende sind zu vergleichen: H. Minkowski, Theorie der konvexen Körper, insbesondere Begründung ihres Oberflächenbegriffs (Nachlaß), Ges. Abhandl. 2, p. 131--229; ferner Geometrie der Zahlen, Leipzig 1893. --- E. Steinitz, Bedingt konvergente Reihen und konvexe Systeme, J. f. Math. 143 (1913), p. 128--175; 144 (1914), p. 1--40; 146 (1915), p. 1--52. --- C. Carathéodory, Über d. Variabilitätsber. der Fourierschen Konst. usw., Rend. di Palermo 32 (1911).}

Eine Punktmenge \(\mathfrak P\) im (Euklidischen) \(R_n\) heißt \emph{konvex}, wenn die Verbindungsstrecke zweier Punkte von \(\mathfrak P\) allemal vollständig in \(\mathfrak P\) enthalten ist. Ist \(\mathfrak P\) eine beliebige Punktmenge, so gibt es stets \(\mathfrak P\) enthaltende konvexe Punktmengen (z. B. die Gesamtheit aller Punkte des \(R_n\)). Unter diesen gibt es eine \emph{kleinste} \(\overline{\mathfrak P}\); ein Punkt \(A\) gehört dann zu \(\overline{\mathfrak P}\), wenn jede konvexe \(\mathfrak P\) enthaltende Menge auch \(A\) enthält. Ist \(\mathfrak P\) \emph{abgeschlossen} und \emph{beschränkt} (in eine Kugel einschließbar, ganz im Endlichen gelegen), so gilt dasselbe für \(\overline{\mathfrak P}\). Nimmt man ferner an, daß nicht alle Punkte von \(\mathfrak P\) in einer Ebene liegen, so kann man \(\overline{\mathfrak P}\) auch mittels der \emph{Stützebenen} von \(\mathfrak P\) bestimmen. So heißt eine Ebene \(\alpha\), die wenigstens \emph{einen} Punkt von \(\mathfrak P\) enthält und \NFolio{16}{90}alle nicht in ihr gelegenen Punkte von \(\mathfrak P\) auf derselben Seite hat.\footnote{Geom. d. Zahlen, § 8.} Zu einer solchen Ebene \(\alpha\) gehört ein bestimmter \(\mathfrak P\) enthaltender \emph{Halbraum}, der von \(\alpha\) begrenzt wird, und zu dem auch alle Punkte von \(\alpha\) gerechnet werden sollen. \(\overline{\mathfrak P}\) besteht aus allen Punkten, die den sämtlichen zu den Stützebenen von \(\mathfrak P\) gehörigen Halbräumen gemein sind.

Besteht \(\mathfrak P\) aus endlich vielen Punkten, und liegen diese nicht alle in einer Ebene, so ist \(\overline{\mathfrak P}\) ein konvexes \emph{Polyeder}. Jede Ecke von \(\overline{\mathfrak P}\) kommt in \(\mathfrak P\) vor, und anderseits ist ein Punkt aus \(\mathfrak P\) dann Ecke, wenn sich durch ihn eine Stützebene von \(\mathfrak P\) legen läßt, die keinen andern Punkt aus \(\mathfrak P\) enthält. Eine Ebene \(\alpha\) ist \emph{Begrenzungsebene} des Polyeders \(\overline{\mathfrak P}\), wenn sie Stützebene von \(\mathfrak P\) und durch die in ihr liegenden Punkte von \(\mathfrak P\) eindeutig bestimmt ist. Die Ebene \(\alpha\) enthält dann eine \emph{Grenzzelle} von \(\overline{\mathfrak P}\), die ein \((n-1)\)-dimensionales konvexes Polyeder ist. Die \((n-1)\)-dimensionalen Begrenzungszellen ihrerseits werden von \((n-2)\)-dimensionalen konvexen Polyedern begrenzt usw. Man erhält so die \emph{(Begrenzungs-) Elemente der verschiedenen Dimensionen}. Eine \(d\)-dimensionale lineare Mannigfaltigkeit \(\mathfrak M^{(d)}\) enthält ein \(d\)-dimensionales Element, wenn sie durch die in ihr gelegenen Punkte von \(\mathfrak P\) eindeutig bestimmt ist und sich durch sie eine Stützebene legen läßt, die keine andern Punkte von \(\mathfrak P\) als die in \(\mathfrak M^{(d)}\) vorkommenden enthält.

Es werde eine Punktmenge \(\mathfrak P\) \emph{\(d\)-dimensional} genannt, wenn die kleinste \(\mathfrak P\) enthaltende lineare Mannigfaltigkeit \(\mathfrak M(\mathfrak P)\) \(d\)-dimensional ist. Es werde ein Punkt \(P\) von \(\mathfrak P\) \emph{innerer} Punkt von \(\mathfrak P\) genannt, wenn alle Punkte von \(\mathfrak M(\mathfrak P)\), deren Abstand von \(P\) unterhalb einer festen positiven Größe liegt, zu \(\mathfrak P\) gehören. \(P\) heiße \emph{relativ innerer Punkt} von \(\mathfrak P\), wenn er innerer Punkt einer ganz zu \(\mathfrak P\) gehörigen Strecke ist. (Jeder \emph{innere} Punkt ist also auch ein \emph{relativ-innerer}.) Jede konvexe Punktmenge (die mehr als einen Punkt enthält) besitzt innere Punkte.

Als \emph{konvexer Körper des \(R_n\)} wird jede \emph{\(n\)-dimensionale, konvexe, abgeschlossene} und \emph{beschränkte Punktmenge} bezeichnet. Im \emph{projektiven} \(R_n\) bedeutet \emph{konvexer Körper} eine solche Punktmenge, die durch eine Kollineation in einen konvexen Körper des Euklidischen \(R_n\) überführbar ist. Rücksichtlich eines konvexen Körpers \(\mathfrak K\) zerfallen die Punkte des Raumes in drei Klassen: 1. \emph{innere} Punkte von \(\mathfrak K\), 2. \emph{Oberflächen}punkte, 3. \emph{äußere}, d. h. nicht zu \(\mathfrak K\) gehörige. Ebenso zerfallen die Ebenen (sowie alle linearen Mannigfaltigkeiten) in drei \NFolio{16}{91}Klassen: 1. \emph{äußere}, die keinen Punkt von \(\mathfrak K\) enthalten, 2. \emph{stützende}, die wenigstens einen Oberflächenpunkt, aber keinen inneren enthalten, und 3. \emph{schneidende}. Durch jeden Oberflächenpunkt (ebenso durch jede stützende Mannigfaltigkeit) geht wenigstens eine Stützebene. Durch jeden äußeren Punkt (jede äußere Mannigfaltigkeit) gehen Stützebenen und äußere Ebenen. Eine Stützebene \(\eta\) heißt \emph{Tangentialebene}, wenn man durch jede in \(\eta\) gelegene \((n-2)\)-dimensionale lineare Mannigfaltigkeit eine Ebene legen kann, die den Körper schneidet und mit \(\eta\) einen Winkel bildet, der unterhalb einer beliebig vorgeschriebenen positiven Größe liegt.\footnote{Über den allgemeinen Begriff der tangierenden Mannigfaltigkeit s. J. f. Math. 146 (1915), p. 16.} Durch jeden Oberflächenpunkt geht wenigstens eine Tangentialebene. In jeder Stützebene liegt wenigstens ein \emph{extremer}, d. h. nicht-relativ-innerer Punkt von \(\mathfrak K\). Ist \(\mathfrak E\) das System der extremen Punkte von \(\mathfrak K\), \(\mathfrak P\) irgendeine Punktmenge, so ist, damit \(\overline{\mathfrak P}=\mathfrak K\) werde, notwendig und hinreichend, daß \(\mathfrak P\) in \(\mathfrak K\) enthalten ist und \(\mathfrak E\) enthält.

Durch eine Korrelation wird das System der Ebenen, die \(\mathfrak K\) nicht schneiden, in einen konvexen Körper \(\mathfrak K_1\) übergeführt, der ganz im Endlichen liegt, wenn einem innern Punkte von \(\mathfrak K\) die unendlich ferne Ebene zugeordnet ist. Dabei erweisen sich als \emph{dual} die Begriffe: innerer Punkt und äußere Ebene, Oberflächenpunkt und Stützebene, äußerer Punkt und schneidende Ebene, extremer Punkt und Tangentialebene.

Bei einem konvexen \emph{Polyeder} sind die extremen Punkte mit den Ecken, die Tangentialebenen mit den Begrenzungsebenen identisch. Die \emph{konvexen Polyeder} sind unter den \emph{konvexen Körpern} durch jede der beiden Eigenschaften charakterisiert: 1. daß sie \emph{nur endlich viele extreme Punkte}, 2. daß sie \emph{nur endlich viele Tangentialebenen} haben.

Entsprechend der dualistischen Natur der konvexen Körper hat H. Minkowski zwei analytische Darstellungsweisen für sie eingeführt. Es werde ein innerer Punkt \(O\) des konvexen Körpers \(\mathfrak K\) zum Koordinatenanfangspunkt gewählt. Unter der \emph{Distanzfunktion}\footnote{Ges. Abh. 2, p. 131 ff.; ähnlich schon in Geom. d. Zahlen.} von \(\mathfrak K\) ist die Funktion \(f(P)=f(x_1,\ldots,x_n)\) zu verstehen, die gleich 0 ist, wenn der Punkt \(P=(x_1,\ldots,x_n)\) mit \(O\) zusammenfällt, sonst aber durch das positive Streckenverhältnis \(\frac{OP}{OP_1}\) dargestellt wird, wo \(P_1\) den Punkt bezeichnet, wo der von \(O\) ausgehende und \(P\) enthaltende Strahl (Strahl = Halbgerade) die Oberfläche von \(\mathfrak K\) trifft. Die \emph{Stützebenenfunktion}\footnote{Ebenda, p. 144 ff.} \(H(u_1,\ldots,u_n)\) ist definiert als das Maximum der Linearform \NFolio{16}{92}\(u_1x_1+\cdots+u_nx_n\) für alle Punkte \(P=(x_1,\ldots,x_n)\) von \(\mathfrak K\). Je nachdem \(f(P)<1,=1,>1\) ist, liegt \(P\) im Innern, auf der Oberfläche, außerhalb von \(\mathfrak K\); je nachdem \(H(u_1,\ldots,u_n)<1,=1,>1\) ist, ist die Ebene \(u_1x_1+\cdots+u_nx_n=1\) schneidende, stützende oder äußere. Von zwei konvexen Körpern, die bezüglich der Einheitskugel um \(O\) reziprok-polar sind, hat jeder die Distanzfunktion des andern zur Stützebenenfunktion. Die charakteristischen Eigenschaften der Funktion \(f\) sind
\Li{1.}{\(f(x_1,\ldots,x_n)\geq0\), und nur dann \(=0\), wenn \(x_1=x_2=\cdots=x_n=0\) ist,}
\Li{2.}{\(f(tx_1,\ldots,tx_n)=t f(x_1,\ldots,x_n)\) für \(t>0\),}
\Li{3.}{\(f(x_1,\ldots,x_n)+f(x'_1,\ldots,x'_n)\geq f(x_1+x'_1,\ldots,x_n+x'_n)\),}
\noindent d. h. jede Funktion, die diese Eigenschaften besitzt, ist Distanzfunktion eines bestimmten konvexen Körpers. Dieselben charakteristischen Eigenschaften kommen der Funktion \(H\) bezüglich \(u_1,\ldots,u_n\) zu.

Einen für viele Anwendungen wichtigen Satz über konvexe Körper hat H. Brunn gefunden:

Sind \(\alpha,\beta,\gamma\) 3 parallele Ebenen, deren mittlere \(\beta\) den Abstand der beiden andern im Verhältnis \(t:(1-t)\) teilt und den konvexen \(n\)-dimensionalen Körper \(\mathfrak K\) schneidet, während die beiden andern ihn schneiden oder stützen, und sind \(A,B,C\) die \((n-1)\)-dimensionalen Inhalte der Schnittflächen, so besteht die Ungleichung
\[\sqrt[n-1]{B}\geq(1-t)\sqrt[n-1]{A}+t\sqrt[n-1]{C}. \tag{27}\]
Dabei gilt das Gleichheitszeichen, wenn der zwischen \(\alpha\) und \(\gamma\) gelegene Teil des Körpers ein Zylinder, Kegel oder Kegelstumpf ist, der zugleich die kleinste konvexe \(A\) und \(C\) enthaltende Punktmenge darstellt, \Sperr{und nur in diesem Falle}.\footnote{H. Brunn, Über Ovale und Eiflächen, Diss. München 1887, p. 23. Über Kurven ohne Wendepunkte, Hab. München 1889, p. 50. Referat über eine Arbeit: Exakte Grundlagen für eine Theorie der Ovale, Bayr. Akad. d. Wiss., Sitzungsber. d. math.-phil. Kl. 24 (1894), p. 101. H. Minkowski, Geom. d. Zahlen, §§ 56, 57; der letzte, im Text durch Sperrdruck bezeichnete Teil des Satzes ist hier zuerst streng bewiesen.}

\textbf{39. Strahlsysteme.} Unter \emph{Strahl} wird hier eine von einem Punkte \(O\), dem \emph{Ursprung}, ausgehende Halbgerade verstanden. Zwei Strahlen von gleichem Ursprung und entgegengesetzter Richtung heißen \emph{Gegenstrahlen}. \emph{Strahlsystem} bedeutet ein System von Strahlen desselben Ursprungs. Ein Strahlsystem \(\mathfrak S\) heißt \emph{allseitig}, wenn auf jeder Seite einer jeden durch den Ursprung gehenden Ebene wenigstens ein Strahl von \(\mathfrak S\) liegt; oder m. a. W., wenn \(\mathfrak S\) keine Stützebene besitzt.\NFolio{16}{93} Macht man den Ursprung zum Anfangspunkt eines rechtwinkligen Koordinatensystems, und bestimmt man jeden Strahl \(s_i\) durch seine \(n\) Richtungskosinus \(\alpha_{i1},\ldots,\alpha_{in}\), so ergibt sich als Bedingung für die Allseitigkeit eines (nicht in einer Ebene gelegenen) Systems von \(f\) Strahlen \(s_1,\ldots,s_f\): Es müssen \(f\) positive Zahlen \(c_1,\ldots,c_f\) so bestimmbar sein, daß
\[ \sum_{i=1}^{f}c_i\alpha_{ik}=0\qquad(k=1,\ldots,n) \]
ist. Ein Strahlsystem heißt \emph{konvex}, wenn die Menge der Punkte seiner Strahlen konvex ist. Zu jedem Strahlsystem \(\mathfrak S\) gehört ein \emph{kleinstes \(\mathfrak S\) enthaltendes konvexes Strahlsystem} \(\overline{\mathfrak S}\) desselben Ursprungs. Dieses umfaßt alle Strahlen des Ursprungs (erfüllt den ganzen Raum), wenn \(\mathfrak S\) allseitig ist, und nur dann.

Durch \(f\) Ebenen \(\eta_1,\ldots,\eta_f\) wird der Euklidische \(R_n\) in eine Anzahl polyedrischer Gebiete eingeteilt. Ein solches Gebiet \(\mathfrak G\) ist bestimmt, wenn ein auf keiner Ebene \(\eta_i\) gelegener Punkt \(O\) gegeben ist, der zu \(\mathfrak G\) gehören soll. Die Begrenzung von \(\mathfrak G\) möge mit zu \(\mathfrak G\) gerechnet werden. \(\mathfrak G\) besitzt \(f\) oder weniger als \(f\) Grenzflächen und stellt, falls es sich nicht ins Unendliche erstreckt, ein \emph{konvexes Polyeder} dar. Unter dem \emph{Normalensystem (Lotsystem)} von \(\mathfrak G\) ist das bis auf Parallelverschiebung bestimmte Strahlsystem \(\mathfrak S\) zu verstehen, dessen Strahlen die Richtungen der äußeren Normalen der Begrenzungsebenen haben. Ist \(\mathfrak G\) ein Polyeder (also beschränkt), so ist \(\mathfrak S\) allseitig, und umgekehrt. Anderseits ist auch jedes endliche allseitige Strahlsystem Normalensystem konvexer Polyeder.

In jedem \emph{unendlichen} allseitigen Strahlsystem ist ein \emph{endliches} allseitiges als Teil enthalten; ein solches besteht aus wenigstens \(n+1\) Strahlen (Normalensystem des Simplexes). Im allgemeinen kann man in einem allseitigen Strahlsystem \(\mathfrak S\) \(n+1\) Strahlen finden, die bereits ein allseitiges System bilden; ist dies nicht der Fall, so heißt \(\mathfrak S\) \emph{simplexfrei}. Ein allseitiges Strahlsystem \(\mathfrak S\) heißt \emph{irreduzibel}, wenn man keinen Strahl entfernen kann, ohne die Allseitigkeit aufzuheben. \(\mathfrak S\) besteht in diesem Falle aus höchstens \(2n\) Strahlen und stellt, wenn diese Zahl erreicht wird, das Normalensystem eines Parallelepipeds dar. Als ein \emph{vollständiges allseitiges simplexfreies Strahlsystem} wird ein solches bezeichnet, dem man keinen Strahl hinzufügen kann, ohne daß es aufhört, simplexfrei zu sein. --- Ein konvexes \(f\)-Flach \(\mathfrak P\) (\(f>n+1\)) läßt sich im allgemeinen aus einem \((f-1)\)-Flach durch einen ebenen Schnitt ableiten (Nr. 18). Eine Ausnahme findet nur statt, wenn das Normalensystem \(\mathfrak N\) von \(\mathfrak P\) irreduzibel ist. Ebenso gilt: Das \(f\)-Flach \(\mathfrak P\) ist durch \(f-n-1\) ebene Schnitte aus einem Simplex ableitbar, ausgenommen, wenn \(\mathfrak N\) simplexfrei ist.

\NFolio{16}{94}Im \(R_3\) gibt es nur die folgenden irreduziblen allseitigen Strahlsysteme: Das Normalensystem 1. des Tetraeders, 2. des dreiseitigen Prismas, 3. des Dachpolyeders, 4. des Parallelepipeds. Dabei bedeutet \emph{Dachpolyeder} ein Polyeder vom Typus des dreiseitigen Prismas, welches wie dieses drei Parallelkanten hat, von denen aber nur zwei gleich sind, während die dritte kürzer ist und sich auf einen Punkt reduzieren kann, so daß man eine Pyramide mit einem Parallelogramm als Grundfläche erhält. --- Ferner gibt es im \(R_3\) drei Arten von \emph{vollständigen tetraederfreien allseitigen} Strahlsystemen: Das erste besteht aus allen in einer Ebene \(\eta\) gelegenen Strahlen des Ursprungs \(O\) und zwei Gegenstrahlen; das zweite aus den Strahlen zweier Halbebenen, die einen inneren Strahl \(s\) gemein haben, und seinem Gegenstrahl \(s'\); das dritte aus drei Paaren von Gegenstrahlen \(aa',bb',cc'\), die nicht alle einer Ebene angehören, und den Strahlen innerhalb der ebenen Winkel \((a',b'),(b',c'),(c',a')\). Entsprechend kann man drei Klassen tetraederfreier \emph{Polyeder} unterscheiden, deren erste die Prismen umfaßt, während die Polyeder der beiden andern Klassen sich als Durchdringungen von zwei bzw. drei Prismen darstellen lassen. Das Parallelepiped ist das einzige Polyeder, das weder aus einem Tetraeder durch \(f-4\) noch aus einem Pentaeder durch \(f-5\) ebene Schnitte erhalten werden kann.\footnote{E. Steinitz, Arch. Math. Phys. (3) 14 (1908), p. 1--48.}

\textbf{40. Konvexe Polyeder mit gegebenen Normalenrichtungen.}\footnote{H. Minkowski, Allgemeine Lehrsätze über die konvexen Polyeder, Götting. Nachr. (1897), p. 198--219 = Ges. Abh. 2, p. 103--121.} Es bezeichne \(\mathfrak S\) ein allseitiges Strahlsystem im \(R_n\) mit dem Ursprung \(O\), bestehend aus \(f\) Strahlen \(s_i\) (\(i=1,\ldots,f\)) mit den Richtungskosinus \(\alpha_{i1},\ldots,\alpha_{in}\). Die Gesamtheit der konvexen Polyeder, die \(\mathfrak S\) zum Normalensystem haben, stellt eine in mancher Hinsicht, z. B. auch vom Standpunkt der Kristallographie, wichtige Einheit dar.\footnote{Von der Kristallographie ausgehend, wurde E. v. Fedorow auf dieses System geführt, das er unter dem Namen Polyederspecies einführt: Elemente der Gestaltenlehre, Zeitschr. f. Krist. u. Min. 21 (1893), p. 679--694.} Durch eine Parallelverschiebung eines solchen Polyeders kann man bewirken, daß der Punkt \(O\) im Innern liegt. Die Polyeder vom Normalensystem \(\mathfrak S\), welche dieser Bedingung genügen, seien zu einem System \(S\) zusammengefaßt.\footnote{Diese sowie einige andere, von Minkowski abweichende Festsetzungen dienen nur der bequemeren Darstellung.} Die Strahlen von \(\mathfrak S\) erscheinen hier als die Lote von \(O\) auf die Begrenzungsebenen des Polyeders. Dieses ist durch die Lotlängen \(r_1,\ldots,r_f\) bestimmt und wird deshalb mit \(\mathfrak P(r_1,\ldots,r_f)\) \NFolio{16}{95}oder kürzer \(\mathfrak P(r_i)\) bezeichnet. Die \(r_i\) sind positiv. Sind andererseits \(f\) positive Zahlen \(r_i\) gegeben, so bestimmen sie \(f\) Ebenen \(\eta_i\), welche die Strahlen \(s_i\) in den Abständen \(r_i\) senkrecht schneiden; und die Punkte, zu denen man von \(O\) aus ohne Überschreitung der Ebenen \(\eta_i\) gelangen kann, bilden ein konvexes Polyeder \(\mathfrak P\). Aber nur wenn alle \(f\) Ebenen \(\eta_i\) auch wirklich Begrenzungsebenen von \(\mathfrak P\) werden, was z. B. bei Gleichheit aller \(r_i\) eintritt, gehört \(\mathfrak P\) zu \(S\); andernfalls, wenn unter den \(\eta_i\) einige außerhalb \(\mathfrak P\) verlaufen oder \(\mathfrak P\) nur stützen, ist das Normalensystem von \(\mathfrak P\) nur ein Teil von \(\mathfrak S\).

Die Polyeder aus \(S\) sind im allgemeinen nicht alle isomorph. Ist \(\mathfrak P\) ein Polyeder aus \(S\) mit den Ecken \(A_1,\ldots,A_e\), und bezeichnet \(\mathfrak S_i\) den Teil von \(\mathfrak S\), welcher die Normalen zu den Ebenen durch \(A_i\) umfaßt, so erfüllen die konvexen Strahlsysteme \(\overline{\mathfrak S}_1,\ldots,\overline{\mathfrak S}_e\)\footnote{Der Strich über dem Buchstaben bedeutet, wie früher, die kleinste enthaltende konvexe Menge.} den ganzen Raum, ohne innere Strahlen gemein zu haben. Erst durch die Art, wie sich die Strahlen von \(\mathfrak S\) zu Systemen \(\mathfrak S_i\) gruppieren, ist der \emph{Typus} bestimmt.

Bezeichnet \(V=V(r_i)\) das Volumen des Polyeders \(\mathfrak P(r_i)\), \(F_i\) den Inhalt der zum Strahl \(s_i\) normalen Fläche, so ist
\[nV=F_1r_1+\cdots+F_fr_f, \tag{28}\]
\[dV=F_1\,dr_1+\cdots+F_f\,dr_f, \tag{29}\]
\[F_1\alpha_{1k}+\cdots+F_f\alpha_{fk}=0\qquad(k=1,\ldots,n). \tag{30}\]

Die positiven Wertsysteme \(r_i\), denen ein Polyeder \(\mathfrak P(r_i)\) des Systems \(S\) entspricht, stellen, als Koordinaten in einem \(f\)-dimensionalen Raume gedeutet, eine konvexe Punktmenge dar. Nimmt man ferner einen Raum \(R_{f+1}\) von \(f+1\) Dimensionen und den Koordinaten \(r_1,\ldots,r_f,w\) an, und errichtet man in jedem Punkte \(r_1,\ldots,r_f,0\) der Ebene \(w=0\), der einem Polyeder \(\mathfrak P(r_i)\) aus \(S\) entspricht, ein Lot von der Länge \(\sqrt[n]{V(r_i)}\), so ergibt die Anwendung des Brunnschen Satzes (Nr. 38), daß auch die von diesen Loten erfüllte Punktmenge \(\mathfrak W\) konvex ist. Die Endpunkte der Lote bilden eine (\(f\)-dimensionale) Fläche \(\mathfrak B\) des \(R_{f+1}\), deren Punkte den Polyedern aus \(S\) eindeutig entsprechen. In jedem Punkte besitzt \(\mathfrak B\) eine Tangentialebene, die zugleich \emph{einzige} Stützebene von \(\mathfrak W\) ist. Ihre Gleichung
\[nV^{\frac{n-1}{n}}\bar w=F_1\bar r_1+\cdots+F_f\bar r_f, \tag{31}\]
worin \(\bar r_1,\ldots,\bar r_f,\bar w\) die laufenden Koordinaten, \(F_1,\ldots,F_f,V\) die Inhalte der Flächen und das Volumen des dem Punkte von \(\mathfrak B\) entsprechenden Polyeders \(\mathfrak P(r_i)\) bezeichnen, ist aus (28), (29) zu gewinnen\NFolio{16}{96}, wenn man noch beachtet, daß die Punktmenge \(\mathfrak W\), falls man noch den Nullpunkt hinzunimmt, aus lauter Strahlen durch diesen Punkt gebildet wird. Die Ebene (31) berührt \(\mathfrak B\) in allen den Punkten, die den zu \(\mathfrak P(r_i)\) homothetischen, d. h. ähnlichen und (mit einem äußeren Ähnlichkeitspunkt) ähnlich gelegenen Polyedern aus \(S\) entsprechen, und schneidet die Ebene \(w=0\) in einer \((f-1)\)-dimensionalen Mannigfaltigkeit mit der Gleichung
\[F_1\bar r_1+\cdots+F_f\bar r_f=0. \tag{32}\]
Durch diese geht keine andere Tangentialebene von \(\mathfrak B\) hindurch. Die in (32) auftretenden Koeffizienten \(F_i\) sind positiv und an die Relalationen\Sic{16-26} (30) gebunden. Es zeigt sich aber auch umgekehrt, daß, wenn in (32) für die \(F_i\) irgendwelche positive, den Bedingungen (30) genügende Werte gesetzt werden, durch die dargestellte Mannigfaltigkeit eine Tangentialebene an \(\mathfrak B\) gelegt werden kann. Daraus ist weiter zu schließen:

1. \emph{Ein konvexes Polyeder ist bis auf eine Parallelverschiebung durch sein Normalensystem \(\mathfrak S\) und die Inhalte \(F_i\) seiner Flächen bestimmt. Diese sind nur an die Bedingungen gebunden, positiv zu sein und den Gleichungen (30) zu genügen.}\footnote{Einen zweiten Beweis gibt Minkowski in „Volumen und Oberfläche“, Math. Ann. 57 (1903), p. 447--495; Ges. Abh. 2, p. 230--276, § 9.}

Betrachtet man neben dem Polyeder \(\mathfrak P(r_i)\), auf das sich die in (31) auftretenden Größen \(F_i,V\) beziehen, ein zweites \(\mathfrak P(r'_i)\) mit dem Volumen \(V'\) und der Oberfläche \(F'\), und errichtet man in \(R_{f+1}\) im Punkte \(r'_1,\ldots,r'_f,0\) auf der Ebene \(w=0\) das Lot, so kann dieses von der Tangentialebene (31) nicht im Innern des Gebietes \(\mathfrak W\) geschnitten werden. Das auf diesem Lote abgeschnittene Stück \(w'\) ist also \(\geq\sqrt[n]{V'}\) und, wenn \(\mathfrak P(r'_i)\) nicht gerade zu \(\mathfrak P(r_i)\) homothetisch ist, so ist
\[w'>\sqrt[n]{V'}. \tag{33}\]
Andererseits ergibt sich aus (31) für \(w'\) der Wert
\[ w'=\frac{F_1r'_1+\cdots+F_fr'_f}{nV^{\frac{n-1}{n}}}. \]
Nimmt man nun speziell \(r'_1=r'_2=\cdots=r'_f=1\), so daß das Polyeder \(\mathfrak P(r'_i)\) einer Kugel umbeschrieben ist, so ergibt die letzte Gleichung für \(w'\) den Wert
\[w'=\frac{F}{nV^{\frac{n-1}{n}}}, \tag{34}\]
\NFolio{16}{97}unter \(F\) die Oberfläche von \(\mathfrak P(r_i)\) verstanden, während andererseits die Anwendung von (28) auf \(\mathfrak P(r'_i)\)
\[ nV'=F' \]
und daher
\[\sqrt[n]{V'}=\frac{F'}{nV'^{\frac{n-1}{n}}} \tag{35}\]
ergibt. Aus (33), (34), (35) folgt jetzt
\[ \frac{F^n}{V^{n-1}}>\frac{F'^n}{V'^{n-1}}, \]
so daß der Ausdruck \(\frac{F^n}{V^{n-1}}\) für das Polyeder \(\mathfrak P(r'_i=1)\) sein Minimum \(M\) erreicht. Das besagt:

2. \emph{Unter allen konvexen Polyedern mit gegebenem Normalensystem haben die, welche einer Kugel umbeschrieben sind, bei gegebener Oberfläche das größte Volumen.}

Das ist der für \(n=2\) von Lhuilier, für \(n=3\) von L. Lindelöf bewiesene Satz. Minkowski hat noch einige Ergänzungen hinzugefügt. Ist \(\mathfrak P(r_i)\) ein beliebiges Polyeder aus \(S\), jedoch keiner Kugel umbeschrieben und läßt man \(l\) wachsend die positiven Zahlen durchlaufen, so strebt der für das Polyder\Sic{16-27} \(\mathfrak P(r_1+l,\ldots,r_f+l)\) genommene Ausdruck \(\frac{F^n}{V^{n-1}}\) beständig abnehmend seinem Minimum \(M\) als Grenzwert zu. Sind ferner \(F_i\) die Inhalte der Flächen von \(\mathfrak P(r_i)\), \(F'_i\) die Inhalte der Flächen desjenigen Polyeders \(\mathfrak P(r'_i=r')\) vom Normalensystem \(\mathfrak S\), das einer Kugel umbeschreibbar ist und dieselbe Oberfläche wie \(\mathfrak P(r_i)\) hat, so sind für jedes \(t\) zwischen 0 und 1
\[ (1-t)F_i+tF'_i\qquad(i=1,\ldots,f) \]
positive, den Bedingungen (30) genügende Werte, so daß ein bis auf Parallelverschiebung bestimmtes Polyeder \(\mathfrak P\) vom Normalensystem \(\mathfrak S\) existiert, für welches diese Werte die Inhalte der Flächen darstellen. Läßt man \(t\) von 0 bis 1 laufen, so geht \(\mathfrak P\) von \(\mathfrak P(r_i)\) zu \(\mathfrak P(r'_i=r')\) über; und \emph{bei diesem Prozeß bleibt die Oberfläche konstant, während das Volumen ständig wachsend das Maximum erreicht.}

Die Anwendung des Satzes 1 auf solche Fälle, wo sich \(\mathfrak S\) aus Paaren von Gegenstrahlen zusammensetzt, liefert die Sätze:

3. \emph{Ein konvexes Polyeder mit paarweise parallelen Flächen gleichen Inhalts besitzt einen Mittelpunkt.}

4. \emph{Ein konvexes Polyeder, das sich aus lauter Polyedern mit Mittelpunkt zusammensetzt, besitzt selbst einen Mittelpunkt.}

\NFolio{16}{98}\textbf{41. Polyederscharen.}\footnote{H. Minkowski, Theorie der konv. Körper, III. und IV. Kap.; Volumen und Oberfläche, §§ 4--8.} Es sei im \(R_n\) ein beliebiges Parallelkoordinatensystem mit dem Anfangspunkt \(O\) angenommen. Ist \(P=(x_1,\ldots,x_n)\) ein beliebiger Punkt, \(s\) eine reelle Zahl, so soll unter \(sP\) der Punkt mit den Koordinaten \(sx_1,\ldots,sx_n\), und wenn \(P'=(x'_1,\ldots,x'_n)\) wieder ein beliebiger Punkt ist, unter \(P+P'\) der Punkt mit den Koordinaten \(x_1+x'_1,\ldots,x_n+x'_n\) verstanden werden. Hiermit ist, wenn \(P_1,\ldots,P_p\) Punkte, \(s_1,\ldots,s_p\) Zahlen sind, auch der Punkt
\[s_1P_1+\cdots+s_pP_p \tag{36}\]
erklärt. Er hängt außer von den Punkten \(P_i\) und den Zahlen \(s_i\) nur noch von der Wahl des Punktes \(O\) ab (III A B 11 (H. Rothe)); in dem besonderen Falle, wo \(s_1+\cdots+s_p=1\) ist, ist er auch von \(O\) unabhängig. Sind \(\mathfrak K_1,\ldots,\mathfrak K_p\) beliebige Punktmengen, \(s_1,\ldots,s_p\) reelle Zahlen, so soll mit
\[s_1\mathfrak K_1+\cdots+s_p\mathfrak K_p \tag{37}\]
die Menge aller Punkte bezeichnet werden, die man (ein- oder mehrfach) erhält, wenn man in (36) für \(P_i\) (\(i=1,\ldots,p\)) jeden Punkt von \(\mathfrak K_i\) setzt. Sind die \(\mathfrak K_i\) konvexe Körper, die \(s_i\geq0\) und nicht alle gleich 0, so stellt auch (37) einen konvexen Körper dar. Seine Stützebenenfunktion ist \(s_1H_1+\cdots+s_pH_p\), wenn \(H_i\) die Stützebenenfunktion von \(\mathfrak K_i\) ist. Eine Verlegung des Anfangspunktes würde nun zur Folge haben, daß der Körper (37) eine Translation (Parallelverschiebung) erfährt. Dasselbe ist der Fall, wenn man die einzelnen Körper \(\mathfrak K_i\) Translationen unterwirft. Wenn man also solche Körper, die durch Translationen auseinander hervorgehen, nicht unterscheidet, so kann der durch (37) dargestellte Körper als durch die \(\mathfrak K_i\) und \(s_i\) bestimmt gelten.

Sind die konvexen Körper \(\mathfrak K_1,\ldots,\mathfrak K_p\) gegeben, und läßt man \(s_1,\ldots,s_p\) die Zahlen \(\geq0\) durchlaufen (unter Ausschluß des Systems \(0,0,\ldots,0\)), so stellt (37) eine \emph{Schar konvexer Körper} dar. \emph{Das Volumen des Körpers ist eine homogene Funktion \(n\)-ten Grades der \(s_i\) mit konstanten positiven Koeffizienten}, die sich also z. B. im Falle \(n=3\) in der Form
\[\sum V_{ikl}s_is_ks_l \tag{38}\]
darstellen läßt, wo \(i,k,l\) unabhängig voneinander von 1 bis \(p\) gehn und diejenigen \(V_{ikl}\), die durch Permutation der Indizes \(ikl\) auseinander hervorgehen, gleich sind. \(V_{ikl}\), wofür auch \(V(\mathfrak K_i,\mathfrak K_k,\mathfrak K_l)\) geschrieben wird, ist nur von den Körpern \(\mathfrak K_i,\mathfrak K_k,\mathfrak K_l\) abhängig, ändert sich \NFolio{16}{99}nicht, wenn man beliebige Translationen mit ihnen vornimmt, und wird \emph{das gemischte Produkt} der Körper \(\mathfrak K_i,\mathfrak K_k,\mathfrak K_l\) genannt. Fallen diese mit einem und demselben Körper \(\mathfrak K\) zusammen, so ist \(V(\mathfrak K_i,\mathfrak K_k,\mathfrak K_l)\) das Volumen dieses Körpers. Es ist also \(V_{iii}\) das Volumen von \(\mathfrak K_i\). Es gilt die wichtige Ungleichung:
\[ V_{ikl}^3\geq V_{iii}V_{kkk}V_{lll}, \]
wobei das Gleichheitszeichen nur gilt, wenn alle drei Körper homothetisch sind. Ganz analog ist das \Example{30}gemischte Volumen von \(n\) konvexen Körpern im Raum \(R_n\) zu definieren, und es gelten hier die entsprechenden Bemerkungen.\footnote{Den Fall \(n=2\) haben E. Blaschke\Sic{16-28}, Jahresber. d. Deutsch. Math.-Ver. 23 (1914), p. 210--234, und G. Frobenius, Berlin. Sitzungsber. der Akad. (1915), p. 387--404, in verschiedener, von Minkowski abweichender, anschaulicher Form behandelt.}

Ein Punkt \(P\) eines Körpers (37) läßt sich im allgemeinen auf mannigfache Weise in der Form (36) darstellen. Ist aber \(P\) ein \emph{extremer} Punkt (Nr. 38), und sind alle \(s_i\neq0\), also \(>0\), so ist dies nur auf eine Weise möglich, und es sind dann die \(P_i\) auch extreme Punkte der \(\mathfrak K_i\). Daraus ergibt sich weiter, daß, wenn die \(\mathfrak K_i\) \emph{Polyeder} sind, die ganze Schar (37) aus Polyedern besteht. Ist \(E\) eine Ecke eines Polyeders \(\mathfrak K\) der Schar, für welches sämtliche Koeffizienten \(s_i>0\) sind, und sind \(E_1,\ldots,E_p\) diejenigen Ecken von \(\mathfrak K_1,\ldots,\mathfrak K_p\), für welche \(E=\sum s_iE_i\) wird, sind ferner \(\mathfrak S,\mathfrak S_i\) diejenigen Strahlsysteme des Ursprungs \(O\), welche sich aus den Normalen zu den durch \(E\) bzw. \(E_i\) gehenden Ebenen von \(\mathfrak K\) bzw. \(\mathfrak K_i\) zusammensetzen, so besteht \(\overline{\mathfrak S}\) aus den Strahlen, die \(\overline{\mathfrak S}_1,\ldots,\overline{\mathfrak S}_p\) miteinander gemein haben. Das System \(\mathfrak S\) ist daher durch \(\mathfrak S_1,\ldots,\mathfrak S_p\) bestimmt, also von den Koeffizienten \(s_i\) unabhängig. Daraus ist auch weiter zu schließen, daß die Polyeder, für welche alle \(s_i>0\) sind, sämtlich von gleichem Typus sind.

Sind \(\mathfrak K,\mathfrak K'\) konvexe Körper des \(R_n\), so ergibt sich für das Volumen von \(\mathfrak K+t\mathfrak K'\) (\(t\geq0\)) der Ausdruck
\[V(\mathfrak K+t\mathfrak K')=\sum_{k=0}^{n}\binom nk V_kt^k, \tag{39}\]
wo \(V_0,V_n\) die Volumina von \(\mathfrak K\) und \(\mathfrak K'\) sind und \(V_k\) das gemischte Volumen von \(n\) Körpern bezeichnet, von denen \(k\) mit \(\mathfrak K'\), die übrigen mit \(\mathfrak K\) zusammenfallen. Für \(n=3\) hat Minkowski die Ungleichungen
\[V_1^2\geq V_0V_2,\qquad V_2^2\geq V_1V_3 \tag{40}\]
hergeleitet. Das Gleichheitszeichen gilt nur dann, wenn \(\mathfrak K\) und \(\mathfrak K'\) \NFolio{16}{100}homothetisch sind. Auch in den aus ihnen folgenden Ungleichungen
\[ V_1^3\geq V_0^2V_3,\qquad V_2^3\geq V_0V_3^2 \]
gilt das Gleichheitszeichen nur in diesem Falle.

Wenn von den beiden konvexen Körpern \(\mathfrak K,\mathfrak K'\) des \(R_n\) der zweite ein Teil des ersten ist, so bestehen zwischen den in (39) auftretenden \(V_i\) die Ungleichungen
\[ V_0\geq V_1\geq\cdots\geq V_n. \]
Minkowski hat die Bedingungen angegeben, unter denen noch \(V_0=V_k\) gilt. Sie lassen sich noch besonders einfach formulieren, wenn es sich um \emph{Polyeder} handelt. Es ist dann für das Bestehen der Gleichung \(V_0=V_k\) notwendig und hinreichend, daß \(\mathfrak K'\) von jedem \((n-k)\)-dimensionalen Begrenzungselement von \(\mathfrak K\) noch wenigstens einen Punkt enthält.

In dem besondern Fall, daß nur der konvexe Körper \(\mathfrak K\) beliebig, \(\mathfrak K'\) aber die \emph{Einheitskugel} ist, ergibt die Betrachtung der Stützebenenfunktion sofort, daß der Körper \(\mathfrak K+t\mathfrak K'\) aus \(\mathfrak K\) erhalten werden kann als der Körper, dessen Oberfläche zu der von \(\mathfrak K\) parallel im Abstande \(t\) verläuft. Von dieser Erklärung ausgehend, hatte bereits J. Steiner für \(n=3\) die Volumenformel (39) abgeleitet\footnote{Über parallele Flächen, Berlin. Akad. Monatsber. (1840), p. 114--118.} und die Bedeutung der Koeffizienten erkannt. Es stellt dann \(3V_1\) (im allgemeinen Falle \(nV_1\)) die \emph{Oberfläche} von \(\mathfrak K\) dar. \(\frac{3V_2}{4\pi}\) ist nach Minkowski die \emph{mittlere Krümmung für die ganze Oberfläche} oder auch der \emph{mittlere Stützebenenabstand}. Da \(V_0=V\) das Volumen von \(\mathfrak K\) ist und \(V_3=\frac43\pi\) wird, so nehmen, wenn man noch die Oberfläche mit \(F\) bezeichnet, die Ungleichungen (40) die Form an
\[ F^2\geq9VV_2,\qquad 9V_2^2\geq4\pi F, \]
woraus die Ungleichung
\[ F^3\geq36\pi V^2 \]
folgt, in der die \emph{isoperimetrische Eigenschaft der Kugel} enthalten ist.

Ist \(\mathfrak K\) ein konvexes Polyeder im \(R_n\), \(\mathfrak K'\) die Einheitskugel, so lassen sich die sämtlichen Koeffizienten \(\binom nk V_k\) in (39) einfach interpretieren, wenn man, wie schon früher für die Ecken, so für alle Begrenzungselemente von \(\mathfrak K\) den Begriff der \emph{Krümmung} einführt. Ist \(\mathfrak a^{(k)}\) ein solches Element von \(k\) Dimensionen, so erfüllen die von \(O\) ausgehenden äußeren Normalen zu den Stützebenen, die sich durch \(\mathfrak a^{(k)}\) legen lassen, ein konvexes Gebiet in einer \((n-k)\)-dimensionalen linearen Mannigfaltigkeit und schneiden in dieser auf der Einheitskugel\NFolio{16}{101} um \(O\) ein \((n-k-1)\)-dimensionales Stück aus, dessen Inhalt passend als die \emph{Krümmung von \(\mathfrak K\) am Element \(\mathfrak a^{(k)}\)} bezeichnet wird. Ferner hat die Menge der in \(\mathfrak a^{(k)}\) gelegenen Punkte, wenn \(k>0\), einen bestimmten \emph{\(k\)-dimensionalen Inhalt}. Nennt man das Produkt aus diesem Inhalt (der im Falle \(k=0\) gleich 1 zu setzen ist) und der Krümmung kurz das \emph{Gewicht} von \(\mathfrak a^{(k)}\), so kann man den Satz aussprechen: \emph{Der Koeffizient \(\binom nk V_k\) in (39) ist gleich dem \(k\)-ten Teil der Gewichtssumme der \((n-k)\)-dimensionalen Begrenzungselemente des Polyeders \(\mathfrak K\).}

\section*{V. Die durch Symmetrieeigenschaften ausgezeichneten Polyeder\\ und die Raumeinteilungen.}

\textbf{42. Die regulären Polyeder. Allgemeine Übersicht der weiteren Untersuchungen.} Die durch ihre Regelmäßigkeit ausgezeichneten Polyeder haben schon frühzeitig das Interesse der Mathematiker auf sich gelenkt. Euklides behandelt im 13. Buch der \emph{Elemente} die \emph{regulären Polyeder (Platonische Körper)}. Er definiert sie als Körper, die von regulären und kongruenten Polygonen begrenzt sind, setzt aber in seinen Beweisführungen außer der Konvexität noch voraus, daß auch die Ecken regulär und von gleicher Kantenzahl sind. Er gibt für diese Polyeder geometrische Konstruktionen, zeigt, daß nicht mehr als 5 möglich sind, bestimmt ihre Kantenlängen im Verhältnis zum Radius der umbeschriebenen Kugel und bemerkt, daß diese Längen mit wachsender Eckenzahl abnehmen.

Das Problem der regulären Polyeder kann in verschiedener Weise erweitert werden. Wir zählen \emph{fünf Erweiterungsmöglichkeiten} auf. Zunächst kann man die Bedingungen regulärer Ecken und Flächen durch weniger einschränkende ersetzen. Dieser Weg wurde angeblich schon durch Archimedes mit dem Problem der \emph{halbregulären} Polyeder, welche reguläre Flächen und kongruente Ecken haben, betreten. Dieses fand dann in neuerer Zeit eine Fortbildung in dem Problem der \emph{gleichflächigen} bzw. \emph{gleicheckigen} Polyeder sowie in den Untersuchungen, die überhaupt die möglichen \emph{Symmetrieverhältnisse} bei Polyedern ins Auge fassen. Indem man zweitens die Beschränkung auf gewöhnliche Polyeder aufgibt, wird man von den Platonischen Körpern zu den \emph{regulären Polyedern höherer Art} geführt. Die noch zu nennenden Erweiterungen ergaben sich aus der Entwicklung dreier neuerer geometrischer Disziplinen, der \emph{\(n\)-dimensionalen Geometrie}, der \emph{nicht-Euklidischen} und der \emph{Analysis situs}. So entstanden das Problem der \emph{regulären Körper im \(R_n\)}, der \emph{regulären Einteilungen der Euklidischen, elliptischen und hyperbolischen Ebene}, endlich diejenigen \emph{topologischen} Untersuchungen\NFolio{16}{102}, bei welchen statt der \emph{metrischen} Regelmäßigkeit nur eine solche bezüglich der \emph{Anordnung der Polyederelemente} gefordert wird. Aus der Kombination dieser verschiedenen Gesichtspunkte eröffnet sich der geometrischen Forschung ein weites Feld.

\textbf{43. Reguläre Polygone und Polyeder höherer Art.} Werden die Ecken eines \emph{gewöhnlichen} regulären ebenen \(n\)-Ecks \(\mathfrak P\), ebenso seine Kanten, fortlaufend numeriert, so wird ein reguläres \(n\)-Eck \(a\)-ter Art (wo \(0<a<\frac n2\) angenommen werden kann, Nr. 2) sowohl durch die Strecken gebildet, welche allemal die \(p\)-te und \((p+a)\)-te Ecke von \(\mathfrak P\) verbinden, als auch durch die Strecken, die man erhält, wenn man allemal die \(p\)-te und \((p+a)\)-te Kante bis zum Schnitt miteinander verlängert. Durch die beiden Zahlen \(n\) und \(a\) ist das reguläre Polygon bestimmt. Da man in der Regel diskontinuierliche Polygone ausschließt, hat man \(a\) relativ prim zu \(n\) anzunehmen. Die Anzahl der regulären \(n\)-Ecke ist daher \(\frac12\varphi(n)\), wo \(\varphi(n)\) die Anzahl der zu \(n\) teilerfremden Zahlen unter \(n\) bezeichnet.\footnote{Poinsot, J. éc. pol. 10 (1809).}

In ähnlicher Weise lassen sich aus den \emph{gewöhnlichen regulären Polyedern} die \emph{außergewöhnlichen} ableiten. Es gibt deren vier; sie wurden von L. Poinsot\footnote{Ebenda.} angegeben, nachdem zwei von ihnen schon 200 Jahre früher von J. Kepler (Harmonice mundi, 1619) gefunden waren. Es sind das diejenigen beiden, die sternförmige Flächen, aber gewöhnliche Ecken haben. Die erst von Poinsot gefundenen sind zu den beiden andern reziprok.

Aus jeder Fläche des regulären Dodekaeders gewinnt man durch Verlängerung der Kanten ein reguläres Sternfünfeck. Die so erhaltenen Fünfecke setzen das \emph{zwölfeckige \Example{66}Sternzwölfflach} zusammen.\footnote{Die hier angegebenen Bezeichnungen für die vier regulären Polyeder höherer Art rühren von Ch. Wiener, V. u. V., her.} Die Ecken eines jeden Sternfünfecks sind zugleich die eines gewöhnlichen Fünfecks, das also aus einer Fläche des ursprünglichen Dodekaeders durch Erweiterung abgeleitet ist. Die 12 so erhaltenen gewöhnlichen Fünfecke bilden das \emph{sterneckige Zwölfflach}. Jedes dieser beiden zueinander reziproken Polyeder hat seine Ecken mit einem regulären Ikosaeder gemein und kann aus diesem abgeleitet werden, indem man allemal die zu einer Ikosaederecke benachbarten Ecken zu Sternfünfecken bzw. zu gewöhnlichen verbindet. --- Wird aus jeder Fläche des sterneckigen Zwölfflachs durch Verlängerung der Kanten wieder ein Sternfünfeck abgeleitet, so bilden diese Fünfecke das \NFolio{16}{103}\emph{zwanzigeckige Sternzwölfflach}. Dasselbe hat seine Ecken mit einem andern regulären Dodekaeder gemein und kann aus diesem erhalten werden, indem man je 5 Ecken, in denen die von einer Dodekaederfläche ausgehenden, aber nicht in ihr liegenden Kanten endigen, zu einem Sternfünfeck verbindet. In jeder Ecke dieses Sternpolyeders stoßen drei Fünfecke zusammen. Das zu ihm reziproke \emph{sterneckige Zwanzigflach} kann in doppelter Weise aus einem regulären Ikosaeder abgeleitet werden. Erstens, indem man jede Ikosaederfläche bis zu ihrem Schnitt mit den zu ihrer Gegenfläche benachbarten drei Flächen erweitert; zweitens, indem man je drei Ecken, welche die zu einer Ikosaederfläche benachbarten Flächen außerhalb dieser Fläche noch besitzen, zu einem Dreieck verbindet. --- Die hauptsächlichsten für die regulären Polyeder in Betracht kommenden Zahlen sind in der folgenden Tabelle zusammengestellt, die sich mit geringfügiger Abweichung in A. Cayleys weiter unten erwähnter Abhandlung findet. (Darin haben \(e,k,f\) die gewöhnliche Bedeutung, \(n,n'\) bezeichnen die Kantenzahl jeder Fläche bzw. Ecke, \(a,a'\) ihre Art, \(A\) und \(p\) geben Art und Geschlecht des Polyeders an.)
\begin{center} \begin{tabular}{@{}c@{\;}l|rrr|rr|rr|r|r@{}} \hline & Benennung & \(f\) & \(e\) & \(k\) & \(n\) & \(n'\) & \(a\) & \(a'\) & \(A\) & \(p\) \\ \hline  & Tetraeder & 4 & 4 & 6 & 3 & 3 & 1 & 1 & 1 & 0 \\ \Zwei & Hexaeder & 6 & 8 & 12 & 4 & 3 & 1 & 1 & 1 & 0 \\  & Oktoaeder\Sic{16-29} & 8 & 6 & 12 & 3 & 4 & 1 & 1 & 1 & 0 \\ \Zwei & Dodekaeder & 12 & 20 & 30 & 5 & 3 & 1 & 1 & 1 & 0 \\  & Ikosaeder & 20 & 12 & 30 & 3 & 5 & 1 & 1 & 1 & 0 \\ \Zwei & Sterneckiges Zwölfflach & 12 & 12 & 30 & 5 & 5 & 1 & 2 & 3 & 4 \\  & Zwölfeckiges Sternzwölfflach & 12 & 12 & 30 & 5 & 5 & 2 & 1 & 3 & 4 \\ \Zwei & Sterneckiges Zwanzigflach & 20 & 12 & 30 & 3 & 5 & 1 & 2 & 7 & 0 \\  & Zwanzigeckiges Sternzwölfflach & 12 & 20 & 30 & 5 & 3 & 2 & 1 & 7 & 0 \\ \hline \end{tabular} \end{center}
Aus diesen Konstruktionen ergibt sich noch, daß jedes sterneckige Zwölfflach mit einem Ikosaeder, jedes zwölfeckige Sternzwölfflach mit einem sterneckigen Zwanzigflach seine Ecken und Kanten, ebenso jedes zwölfeckige Sternzwölfflach mit einem gewöhnlichen Dodekaeder, jedes sterneckige Zwölfflach mit einem zwanzigeckigen Sternzwölfflach seine Ebenen und Kanten (genauer: die Geraden, in denen die Kanten liegen), endlich jedes zwölfeckige Sternzwölfflach mit einem sterneckigen Zwölfflach seine Ecken und Ebenen gemein hat.\footnote{Man hat hier ein Beispiel zweier Polyeder, die den Bedingungen 3a, 3b, in Nr. 28 genügen, bei denen zwischen den Systemen \(\mathfrak E+\mathfrak F\) ein Isomorphismus besteht, der aber nicht in einem Isomorphismus der Polyeder enthalten ist, so daß die schematische Darstellung durch ein Rechteck unbrauchbar wird (Nr. 32).} Faßt \NFolio{16}{104}man lediglich die \emph{Typen} der Sternpolyeder ins Auge, so sieht man, daß das sterneckige Zwanzigflach mit dem gewöhnlichen Ikosaeder, das zwanzigeckige Sternzwölfflach mit dem Dodekaeder isomorph ist; ersteres läßt sich punktweise eindeutig auf ein Ikosaeder so abbilden, daß die Abbildung in den einzelnen Flächen kongruent ist. Das zwölfeckige Sternzwölfflach und das sterneckige Zwölfflach sind zueinander isomorph und reziprok; ihr Geschlecht ist 4.\footnote{A. F. Möbius (Nachlaß), Werke 2, p. 555 ff.}

Den von Poinsot vergeblich angestrebten Beweis, daß es keine andern (kontinuierlichen) regulären Polyeder mehr gebe, erbrachte A. L. Cauchy (1811)\footnote{J. éc. pol. 16 (1813), p. 68--86.}, indem er zeigte, daß jedes reguläre Polyeder seine Ebenen mit einem gewöhnlichen regulären Polyeder gemein haben muß. Statt dessen kann man auch den Nachweis führen, daß die Ecken mit einem gewöhnlichen regulären Polyeder zusammenfallen müssen, oder auch, daß dies bei den Flächenmitten der Fall sein muß.\footnote{J. Bertrand, Paris C. R. 46 (1858), p. 79--82.}

Mit der Bestimmung der Art eines regulären Vielflachs hat sich bereits Poinsot beschäftigt. Er versteht darunter die Zahl, welche angibt, wie oft eine Kugel um den Mittelpunkt des Polyeders von seiner Zentralprojektion überdeckt wird. Er bestimmt diese Zahl aber nur für die beiden sterneckigen Polyeder mit 12 bzw. 20 Flächen richtig zu 3 und 7, während er bei den andern beiden, die sich aus Sternfünfecken zusammensetzen, die mittlere Zelle, welcher der Koeffizient 2 zukommt, nur einfach rechnet. Die von ihm für das 12- bzw. 20-eckige Sternflach angegebenen Werte 2 und 4 sind deshalb in 3 und 7 zu verbessern. A. Cayley, der Poinsots Untersuchungen wieder aufnahm, gab die richtigen Werte an.\footnote{London Phil. Mag. 17 (1859), p. 123--128.}

In Cauchys Abhandlung klingen bereits \emph{gruppentheoretische} Vorstellungen an. Er betrachtet diejenigen \emph{Bewegungen, welche das Polyeder mit sich selbst zur Deckung bringen}, und zeigt, daß die gewöhnlich für den Begriff \emph{regulär} gegebene Definition (bei kontinuierlichen) Polyedern identisch ist mit der folgenden: Ein Polyeder heißt regulär, wenn es möglich ist, durch die Deckbewegungen jede Fläche mit einer in ihr gegebenen Ecke in jede andere mit vorgeschriebener Ecke überzuführen. Es empfiehlt sich jedoch, die Definition noch etwas abzuändern, indem man noch \emph{symmetrische Operationen} (die sich aus Bewegungen und Spiegelungen zusammensetzen) in Betracht zieht. Man wird dann ein Polyeder regulär nennen, wenn seine \Example{13}Deckoperationen\NFolio{16}{105} (Bewegungen und symmetrische Operationen) es gestatten, jede \emph{Inzidenzgruppe} (Nr. 24) in jede andere überzuführen. Naturgemäß wird man diese Definition auch für \emph{diskontinuierliche} Polyeder gelten lassen. Es gibt dann nur ein reguläres unter ihnen, nämlich das \emph{System zweier Tetraeder}, die in bezug auf ihr gemeinsames Zentrum Spiegelbilder zueinander sind (J. Keplers \emph{stella octangula}, Harmonice mundi). Außerdem gibt es noch ein Polyeder, welches zwar nicht der letzten Definition, wohl aber der von Cauchy genügt. Es setzt sich aus 5 Tetraedern zusammen. Seine Ecken (Flächen) fallen mit denen eines regulären Dodekaeders (Ikosaeders) zusammen. Aus den Ecken (Flächen) des Dodekaeders (Ikosaeders) kann man zwei solche Polyeder bilden, die zueinander symmetrisch, aber durch keine Bewegung ineinander überführbar sind.\footnote{Das aus beiden Polyedern zusammengesetzte System genügt nicht der Definition Cauchys. M. Brückner rechnet es, E. Heß folgend, trotzdem zu den regulären (V. u. V., p. 167). Die seiner Aufzählung zugrunde liegende Definition, wonach ein diskontinuierliches Polyeder regulär heißt, wenn seine Ecken und Flächen regulär und kongruent sind und überdies sein \emph{Hüllpolyeder} (d. i. das von den Ecken bestimmte konvexe Polyeder) sowie seine \emph{innere Zelle} (das von den Ebenen eingeschlossene Polyeder) regulär sind, erscheint aber weniger naturgemäß als die oben im Anschluß an Cauchy gegebene Definition, die gleichmäßig für diskontinuierliche wie für kontinuierliche Polyeder gilt. E. v. Fedorow führt in Übereinstimmung mit dieser Definition nur die stella octangula an (Elem. d. Gestaltenlehre, Kap. XV).} Die Tetraeder der beiden Systeme sind einander in bestimmter Weise zugeordnet; je zwei entsprechende bilden eine stella octangula. Indem man entweder ihre Ecken oder ihre Flächen zusammenfaßt, erhält man 5 Würfel oder Oktaeder, deren Ecken bzw. Flächen zu je zwei mit denen eines Dodokaeders\Sic{16-30} bzw. Ikosaeders zusammenfallen. Die 30 Ecken der 5 Oktaeder sind zugleich die Kantenmitten eines andern regulären Ikosaeders.

\textbf{44. Der Symmetriebegriff. Historisches.} Zu einem genaueren Studium der bei Polyedern möglichen \emph{Symmetrieverhältnisse} gab zunächst die \emph{Kristallographie} Anlaß. J. Hessel gab zuerst (1830) nicht nur eine vollständige Aufzählung aller 32 \emph{Kristallklassen}, sondern aller bei Polyedern überhaupt möglichen Symmetrieverhältnisse.\footnote{Artikel „Krystall“ in Gehlers physik. Wörterbuch, Bd. 5.} Infolge der umständlichen Behandlung und Ausdrucksweise blieb seine Schrift gänzlich unbeachtet. A. Bravais gab (1849) eine elementare Lösung desselben Problems\footnote{Liouville Journ. 14 (1849), p. 137--180.}, die aber nicht ganz vollständig ist. Er unterscheidet drei Arten von Symmetrien. Ein Polyeder heißt \emph{symmetrisch in bezug auf eine Ebene (Symmetrieebene)} oder \emph{einen Punkt} \NFolio{16}{106}\emph{(Symmetriezentrum)}, wenn es mit seinem Spiegelbild bezüglich der Ebene oder des Punktes zusammenfällt; es heißt \emph{symmetrisch bezüglich einer Geraden (Symmetrieachse)}, wenn es durch eine Drehung um diese Gerade um einen Winkel \(<360^\circ\) in sich selbst übergeführt wird. Ist \(\frac{360^\circ}{q}\) der kleinste Drehungswinkel, der dies bewirkt, so ist \(q\) eine ganze Zahl. Je nachdem \(q=2,3,\ldots\) ist, wird die Achse \emph{binär, ternär}, \(\ldots\) oder auch \emph{\(q\)-zählig} (L. Sohncke) genannt. Die Einteilung der Polyeder erfolgt bei Bravais lediglich nach den Symmetrieelementen, d. h. es werden zwei Polyeder zu derselben Klasse gerechnet, wenn sie sich in solche Lage bringen lassen, daß sie dieselben Symmetrieelemente haben, wobei zusammenfallende Achsen auch gleichzählig sein sollen. --- Gleichzeitig mit Bravais beschäftigte sich A. F. Möbius mit demselben Gegenstande.\footnote{Über d. Ges. d. Symmetrie d. Kristalle usw., Leipzig. Ber. d. Kgl. Sächs. Ges. d. W. 1 (1849), p. 65--75 = Werke 2, p. 351--360; Über symmetrische Figuren, ebenda 3 (1851), p. 19--28 = Werke 2, p. 363--372; Theorie der symmetrischen Figuren (Nachlaß), Werke 2, p. 567--708.} Er legt dem Symmetriebegriff die einheitliche Definition zugrunde: \emph{Eine Figur heißt symmetrisch, wenn sie sich selbst auf mehr als eine Weise kongruent (eigentlich oder spiegelbildlich-kongruent) ist}, und rechnet demgemäß zwei Figuren zu derselben Klasse, wenn sie sich in eine solche Lage bringen lassen, daß sie dieselben \emph{Deckoperationen} haben. Daß ein im Sinne von Bravais symmetrisches Polyeder auch symmetrisch im Sinne von Möbius ist, ist evident, während die ebenfalls gültige Umkehrung eines Beweises bedarf. Ebenso ist es klar, daß zwei Polyeder, welche bei der Möbiusschen Einteilung zu derselben Klasse gehören, auch nach Bravais derselben Klasse zuzuweisen sind. Aber hier gilt in einem besonderen Falle die Umkehrung nicht mehr. Die Einteilung von Möbius, die übrigens inhaltlich sich mit der von Hessel deckt, ist jetzt allgemein angenommen.

Aus den Einzelheiten der Möbiusschen Untersuchungen sind die über den Begriff der regulären Polygone hervorzuheben. \(n\) Punkte \(A_1,\ldots,A_n\) in der Ebene bilden ein reguläres Polygon, wenn sie durch eine Deckoperation zyklisch permutiert werden. Läßt man diese Bedingung auch als Definition für \emph{nicht-ebene} reguläre Polygone gelten, so ergibt sich: Es gibt solche dann und nur dann, wenn \(n=2m\) gerade ist. Man erhält ein solches Polygon, indem man in den Ecken eines ebenen regulären Polygons \(A_1,\ldots,A_n\) auf seiner Ebene Lote von gleicher Länge abwechselnd nach der einen und der andern Seite errichtet und ihre Endpunkte verbindet. Ist \(m\) \NFolio{16}{107}ungerade, so gibt es noch eine andere Art regulärer \(2m\)-Ecke: Man errichte in jedem Eckpunkt \(A_i\) eines regulären ebenen \(m\)-Ecks \(A_1,\ldots,A_m\) auf seiner Ebene Lote von gleicher Länge nach beiden Seiten \(A_iA_i'\) und \(A_iA_{i+m}'\); die Bezeichnung ist so zu wählen, daß die Punkte \(A'\) mit geradem Index auf der einen, die mit ungeradem auf der andern Seite der Ebene liegen; dann ist \(A_1',\ldots,A_{2m}'\) ein reguläres \(n\)-Eck. Damit sind alle nicht-ebenen regulären \(n\)-Ecke erschöpft.

Die Möbiussche Behandlung des Symmetrieproblems ist vollständig\footnote{Die gegenteilige Behauptung E. v. Fedorows ist unrichtig.}, aber weitschweifig, da bei ihm der \emph{Gruppenbegriff (die Zusammensetzung der Deckoperationen)} noch nicht direkt Verwendung findet. Durch Verwertung dieses Begriffs konnte die Behandlung des Problems wesentlich vereinfacht werden, besonders seit F. Klein es in engere Verbindung mit der Analysis brachte\footnote{Erlang. Ber. 1874; Math. Ann. 9 (1875), p. 183.}, indem er zeigte, daß die hier zu betrachtenden Bewegungsgruppen bei Darstellung der komplexen Zahlen auf der Riemannschen Kugel als \emph{endliche Gruppen lineargebrochener Substitutionen} erscheinen, und daß auch umgekehrt jede solche endliche Substitutionsgruppe als Bewegungsgruppe gedeutet werden kann.

\textbf{45. Die endlichen Bewegungsgruppen} (vgl. V 7 B I (A. Schönflies)). Die sämtlichen \emph{Bewegungen (Operationen erster Art)} und \emph{symmetrischen Operationen (Operationen zweiter Art)}, welche ein geometrisches Gebilde in sich überführen, bilden eine Gruppe \(\mathfrak G\). Handelt es sich um ein \emph{Polyeder}, so ist die zugehörige Gruppe \emph{endlich}. Umgekehrt gilt, \emph{daß zu jeder endlichen Gruppe Polyeder gehören}. --- Die Gruppe \(\mathfrak G\) ist entweder eine \emph{reine Bewegungsgruppe (Gruppe erster Art)}, oder sie enthält auch \emph{symmetrische Operationen (Gruppe zweiter Art} oder \emph{erweiterte Bewegungsgruppe)}. Im zweiten Falle enthält sie gleich viele Operationen von beiden Arten, und die erster Art bilden eine \emph{invariante Untergruppe} \(\mathfrak G'\).

Das System der Punkte, welche aus einem beliebigen Punkte \(P\) durch Anwendung der Operationen einer Gruppe \(\mathfrak G\) hervorgehn, wird durch jede Operation aus \(\mathfrak G\) in sich übergeführt. Ist daher \(\mathfrak G\) \emph{endlich}, so bleibt der \emph{Schwerpunkt \(O\)} des Systems invariant.\footnote{Möbius, Werke 2, p. 571.} Die Bewegungen von \(\mathfrak G\) sind daher \emph{Drehungen um \(O\)}, während jede \emph{symmetrische} Operation entweder eine Spiegelung an einer Ebene durch \(O\) oder das Produkt einer solchen Spiegelung mit einer Drehung um eine zur Spiegelungsebene senkrechte Achse durch \(O\) ist. Diese Spiegelungsebene\NFolio{16}{108} ist im allgemeinen bestimmt (\emph{uneigentliche Spiegelungsebene}), unbestimmt nur, wenn der Drehungswinkel \(=\pi\) wird. Man hat dann die \emph{Inversion} oder \emph{Spiegelung am Punkte \(O\)}, die einzige Operation zweiter Art, die mit allen Operationen vertauschbar ist.

Wird ein reguläres Polyeder auf eine konzentrische Kugel zentral projiziert, so entsteht ein \emph{reguläres Kugelnetz}; zu ihm gehört dieselbe Gruppe wie zu dem Polyeder. Außer den so erhaltenen gibt es noch zwei reguläre Kugelnetze: das \emph{Diedernetz}, welches durch Teilung eines Großkreises (Äquators) in \(n\) gleiche Teile erhalten wird, und das \emph{Zweiecksnetz}, das entsteht, indem man zwei Gegenpunkte (Pole) durch \(n\) Halbkreise (Meridiane) unter gleichen Winkeln verbindet. Die zu den regulären Netzen gehörigen Bewegungsgruppen werden als \emph{Dieder-} (oder \emph{Zweiecks-}), \emph{Tetraeder-, Oktaeder-} (oder \emph{Hexaeder-}), \emph{Ikosaeder-} (oder \emph{Dodekaeder-}) Gruppe bezeichnet. Nimmt man noch die \emph{symmetrischen} Operationen hinzu, so erhält man die \emph{erweiterte} oder \emph{vollständige Diedergruppe} usw. Es zeigt sich nun, daß mit diesen Gruppen und ihren Untergruppen alle endlichen Gruppen erschöpft sind.

Man kann hiernach die sämtlichen endlichen Gruppen zunächst in drei \emph{Hauptklassen} \(\mathfrak D,\mathfrak O,\mathfrak I\) einteilen, indem man in \(\mathfrak D\) alle die aufnimmt, die in der vollständigen Gruppe irgendeines Dieders enthalten sind, in \(\mathfrak O\) diejenigen von den übrigen, die in der vollständigen Oktaedergruppe enthalten sind, alle andern in \(\mathfrak I\). Nur \(\mathfrak D\) umfaßt unendlich viele Gruppen und wird zweckmäßig weiter eingeteilt in \(\mathfrak D_1,\mathfrak D_2,\ldots\). Dabei soll zu \(\mathfrak D_1\) gerechnet werden: 1. die Gruppe, die nur aus der Identität besteht, 2. die, welche außerdem noch eine Spiegelung an einer Ebene enthält, während zu \(\mathfrak D_n\) (\(n>1\)) alle diejenigen in der vollständigen Gruppe des \(n\)-eckigen Dieders enthaltenen Gruppen zählen, die nicht schon in ein \(\mathfrak D_i\) mit kleinerem Index aufgenommen wurden.

\emph{Diskussion der einzelnen Gruppen.} Die vollständige Gruppe des \(n\)-eckigen Dieders besteht aus \(4n\) Operationen, und dieser ganze Komplex teilt sich ein in vier Teilkomplexe \(A,B,C,D\) von je \(n\) Operationen in der Weise, daß \(A+B\) die Bewegungen, \(C+D\) die symmetrischen Operationen, \(A+C\) diejenigen Operationen, welche jede der beiden Diederflächen in sich überführen, \(B+D\) diejenigen, welche sie vertauschen, umfaßt. Nicht jeder einzelne dieser Komplexe stellt eine Gruppe dar, doch ist dies bei den folgenden der Fall:

1. \(A\) (zyklische Gruppe der Ordnung \(n\)), 2. \(A+B\) (Diedergruppe der Ordnung \(2n\)), 3. \(A+C\) (erste Erweiterung der zyklischen Gruppe), 4. \(A+D\) (zweite Erweiterung der zyklischen Gruppe), 5. \(A+B+C+D\)\NFolio{16}{109} (vollständige Diedergruppe der Ordnung \(4n\), erste Erweiterung der Diedergruppe). --- \(A\) besteht aus der Identität und Drehungen um die „\(n\)-zählige Hauptachse“, welche die Flächenmitten des Diedernetzes (Ecken des Zweiecksnetzes) verbindet. Die Drehungswinkel sind die Vielfachen von \(\frac{2\pi}{n}\). Die Operationen aus \(B\) sind Drehungen von der Größe \(\pi\). Bezüglich der zugehörigen 2-zähligen „Nebenachsen“ sind die Fälle des geraden und ungeraden \(n\) zu unterscheiden. Ist \(n\) ungerade, so sind alle Nebenachsen von gleicher Art, d. h. jede kann durch die Operationen der Gruppe in jede andere übergeführt werden. Jede einzelne geht durch eine Ecke und die gegenüberliegende Kantenmitte des Dieders, sie ist also ungleichendig. Ist \(n\) gerade, so hat man zwei Arten von Nebenachsen, solche, die in Ecken, und solche, die in Kantenmitten endigen. Jede dieser Achsen ist gleichendig. Die Operationen von \(C\) sind Spiegelungen, ihre Symmetrieebenen verbinden die Hauptachse mit je einer Nebenachse. In \(D\) kommt die Spiegelung an der Ebene des Dieders vor, die übrigen Operationen ergeben sich aus der Verbindung dieser Spiegelung mit den Operationen aus \(A\). Im Falle \(n=2\), wo auch die Hauptachse binär wird, besteht zwischen ihr und den Nebenachsen kein Unterschied; die Diedergruppe \(A+B\) wird hier auch Vierergruppe genannt. --- Die unter 1. bis 5. genannten Gruppen gehören alle dem System \(\mathfrak D_n\) an und erschöpfen es, wenn \(n\) ungerade ist. Für gerades \(n>2\) kommen aber noch zwei Gruppen hinzu. In diesem Falle kann man nämlich aus den \(n\) abwechselnden Ecken des Dieders zwei \(\frac n2\)-eckige Dieder \(\Delta',\Delta''\) bilden und jeden der Komplexe \(A,B,C,D\) in zwei Hälften \(A=A_1+A_2\) usw. so zerlegen, daß \(A_1,B_1,C_1,D_1\) für jedes Dieder \(\Delta',\Delta''\) dieselbe Bedeutung haben wie \(A,B,C,D\) für das ursprüngliche. Die Operationen aus \(A_2,B_2,C_2,D_2\) vertauschen dann \(\Delta'\) mit \(\Delta''\). Das System \(\mathfrak D_n\) enthält dann noch die beiden Gruppen 6. \(A_1+D_2\) (dritte Erweiterung der zyklischen Gruppe) und 7. \(A_1+B_1+C_2+D_2\) (zweite Erweiterung der Diedergruppe). Im Falle \(n=2\) tritt dagegen zu den Gruppen 1. bis 5. nur noch eine hinzu, die aus der Identität und der Inversion besteht.

Die bei den übrigen regulären Netzen und ihren Gruppen auftretenden Achsen seien, je nachdem sie in Ecken-, Kanten- oder Flächenmitten endigen, als \emph{Ecken-, Kanten-} oder \emph{Flächenachsen} unterschieden. Beim Oktaeder hat man 3 4-zählige Eckenachsen (Flächenachsen des Würfels), 6 2-zählige Kanten- und 4 3-zählige Flächenachsen. Für die beiden Tetraeder \(T_1,T_2\), die aus den Flächenmitten (den Ecken des zugehörigen Würfels) gebilden\Sic{16-31} werden können (stella\NFolio{16}{110} octangula), sind die Eckenachsen des Oktaeders 2-zählige Kantenachsen. Die \(2\cdot2\cdot12\) Operationen der vollständigen Oktaedergruppe kann man wieder in vier Komplexe \(A,B,C,D\) zu je 12 so zerlegen, daß \(A+B\) und \(C+D\) die Operationen erster bzw. zweiter Art umfassen, daß ferner eine Operation, je nachdem sie jedes Tetraeder \(T_1,T_2\) in sich überführt oder beide vertauscht, zu \(A+C\) oder \(B+D\) gehört. --- Das System \(\mathfrak O\) umfaßt die Gruppen: 1. \(A\) (Tetraedergruppe), 2. \(A+B\) (Oktaedergruppe), 3. \(A+C\) (vollständige Tetraedergruppe oder erste Erweiterung der Tetraedergruppe), 4. \(A+D\) (zweite Erweiterung der Tetraedergruppe), 5. \(A+B+C+D\) (vollständige Oktaedergruppe).

Das Oktaeder besitzt 3 Symmetrieebenen senkrecht zu den Eckenachsen und 6 Symmetrieebenen senkrecht zu den Kantenachsen. Die zugehörigen Spiegelungen gehören den Komplexen \(D\) bzw. \(C\) an. Die zu den Flächenachsen senkrechten Ebenen sind uneigentliche Symmetrieebenen; die zugehörigen 8 \Example{18}Drehspiegelungen sind in \(D\) enthalten, wo auch die Inversion vorkommt. Durch die Operationen von \(A+B\) werden die 4 Flächenachsen, durch die Operationen von \(A+C\) die 4 Ecken eines jeden Tetraeders \(T_1,T_2\) allen Permutationen unterworfen (wobei die geraden Permutationen auf \(A\) fallen). Jede dieser Gruppen ist daher mit der symmetrischen Gruppe von 4 Dingen (die Tetraedergruppe \(A\) mit der alternierenden) isomorph.

Das System \(\mathfrak I\) umfaßt nur zwei Gruppen, die einfache und die vollständige Ikosaedergruppe. An Achsen hat man 6 5-zählige Ecken-, 15 2-zählige Kanten-, 10 3-zählige Flächenachsen. Nur die zu den Kantenachsen senkrechten Mittelebenen sind \emph{eigentliche} Symmetrieebenen. Die 5 Oktaeder, deren Ecken in die Kantenmitten des Ikosaeders fallen (Nr. 43), erfahren durch die Operationen der Ikosaedergruppe alle geraden Vertauschungen; diese ist also mit der alternierenden Gruppe von 5 Dingen isomorph. Den 5 Oktaedern entsprechen 5 Tetraedergruppen. Dies sind die einzigen Gruppen des Oktaedersystems \(\mathfrak O\), die in der vollständigen Ikosaedergruppe vorkommen.

\textbf{46. Die \Example{26}Fundamentalbereiche und die \Example{31}gleicheckigen und \Example{32}gleichflächigen Polyeder und Kugelnetze.} Bezüglich einer Gruppe \(\mathfrak G\) heißen zwei Punkte äquivalent, wenn sie durch die Operationen der Gruppe ineinander überführbar sind. Handelt es sich um eine \emph{Bewegungsgruppe}\footnote{Der Kürze wegen wird der Ausdruck auch gebraucht, wenn die Gruppe neben Bewegungen auch symmetrische Operationen enthält.}, so wird das System aller mit einem Punkte äquivalenten Punkte auch als \emph{regelmäßiges Punktsystem} bezeichnet. \emph{Fundamentalbereich}\Fn{159a}{F. Klein, Math. Ann. 14 (1879), p. 133. Später führte Fricke statt „Fundamentalbereich“ die Bezeichnung „Diskontinuitätsbereich“ ein; Klein-Fricke, Automorphe Funktionen I, Leipzig 1897, p. 62.} im allgemeinsten Sinne heißt eine solche Punktmenge, die aus jedem System äquivalenter Punkte genau einen Punkt enthält.

 \NFolio{16}{111}Es sei \(\mathfrak G\) eine \emph{endliche} Bewegungsgruppe im Euklidischen \(R_3\). Dann bleibt ein Punkt \(O\) bei allen Operationen von \(\mathfrak G\) fest. Es werde eine Kugel \(K\) um \(O\) betrachtet. \(\mathfrak G\) stellt sich dann für \(K\) als eine Gruppe von Bewegungen von \(K\) in sich dar. Als Fundamentalbereich kann man ein Flächenstück \(F\) wählen (dabei wird die Begrenzung von \(F\) nur zum Teil dem Fundamentalbereich zuzurechnen sein). Besteht \(\mathfrak G\) nur aus der Identität, so ist natürlich die \emph{ganze Kugel} Fundamentalbereich. In allen andern Fällen kann der Fundamentalbereich verschiedenartig gewählt werden. Bei den Gruppen, die außer der Identität nur noch eine Umwendung (Drehung um \(\pi\)) oder Spiegelung oder die Inversion enthalten, kann der Fundamentalbereich als \emph{Halbkugel} angenommen werden, deren Grenzkreis im ersten Fall durch die Achsenendpunkte gehen, im zweiten in die Symmetrieebene fallen muß, im dritten beliebig gewählt werden darf. Bei der zyklischen Gruppe \(n\)-ter Ordnung kann man als Fundamentalbereich ein \emph{Zweieck} vom Winkel \(\frac{2\pi}{n}\) nehmen, dessen Ecken in die Achsenpunkte fallen. In allen andern Fällen läßt er sich als \emph{sphärisches Dreieck} wählen. In jedem der Systeme \(\mathfrak D_n,\mathfrak O,\mathfrak I\) gibt es eine \emph{Gruppe größter Ordnung}, die \emph{vollständige} Gruppe des Dieders, Oktaeders, Ikosaeders. Durch die \emph{eigentlichen} Symmetrieebenen dieser Gruppen wird die Kugel in kongruente bzw. symmetrische Dreiecke zerlegt, deren Anzahl gleich der Ordnung der Gruppe ist. Jedes solche Dreieck (dessen Ecken mit einer Ecke, einer Kanten- und einer Flächenmitte des Netzes zusammenfallen) stellt einen Fundamentalbereich dar. Jede andere Gruppe desselben Systems umfaßt entweder die Hälfte oder den vierten Teil der Operationen der vollen Gruppe und wird dementsprechend als \emph{hemiedrisch} oder \emph{tetartoedrisch} bezeichnet. Ihr Fundamentalbereich ist ein Dreieck, das sich aus 2 bzw. 4 Dreiecken der vollen Gruppe zusammensetzt.

Ein Polyeder oder Kugelnetz heißt \emph{gleicheckig} bzw. \emph{gleichflächig}, wenn seine Gruppe gestattet, jede Ecke bzw. Fläche in jede andere überzuführen.\footnote{Die bisweilen zu lesende Erklärung eines solchen Polyeders als eines Polyeders mit kongruenten Ecken bzw. Flächen ist natürlich ungenügend. Unter den Polyedern, die dieser Forderung genügen, gibt es auch solche, die keiner Kugel ein- bzw. umbeschrieben sind. E. v. Fedorow, Grundlagen der Morphologie u. d. Systematik d. Polyeder, St. Petersburg Min. Ges. 30 (1893), p. 241 bis 342.} Da bei allen Operationen der Gruppe ein Punkt \(O\) \NFolio{16}{112}festbleibt, ist das gleicheckige Polyeder einer Kugel um \(O\) einbeschrieben, das gleichflächige umbeschrieben. Es entsprechen sich je zwei solche Polyeder reziprok, indem die Ebenen des zweiten die Tangentialebenen in den Ecken des ersten sind. --- Um zu einer Gruppe \(\mathfrak G\) ein gleicheckiges Polyeder zu konstruieren, geht man von einem Punkte \(P\) aus. Das System der äquivalenten Punkte wird dann durch \(\mathfrak G\) in sich übergeführt. Aber möglicherweise gibt es noch andere Operationen, die das System in sich überführen. Dies ist bei jeder Wahl von \(P\) der Fall, wenn \(\mathfrak G\) eine zyklische Gruppe oder eine der drei Erweiterungen einer solchen ist. Zu diesen Gruppen gehört daher kein gleicheckiges oder gleichflächiges Polyeder. Bei jeder andern Gruppe \(\mathfrak G\) kann man aber \(P\) so wählen, daß das entstehende Punktsystem keine andern Operationen mehr zuläßt, und daß auch nicht alle Punkte in eine Ebene fallen. Sie bilden dann die Ecken eines bestimmten konvexen gleicheckigen zu \(\mathfrak G\) gehörigen Polyeders. Unter diesen sind neben den regulären Polyedern besonders bemerkenswert diejenigen, deren Ecken in die Kantenmitten eines regulären fallen: das eine (Keplers \emph{Kubooktaeder}) entsteht, wenn man die Ecken eines Oktaeders oder Würfels bis zu den Kantenmitten wegschneidet, das andre wird in gleicher Weise aus dem Ikosaeder oder Dodekaeder hergeleitet. Die zu ihnen reziproken Polyeder sind als \emph{Rhombendodekaeder} und \emph{Rhombentriakontaeder} bekannt.

Die endliche Gruppe \(\mathfrak G\) gehört einem der Systeme \(\mathfrak D_n,\mathfrak O,\mathfrak I\) an. Ist \(F\) das Fundamentaldreieck der vollständigen Gruppe des Systems, so kann man, um zu einem zu \(\mathfrak G\) gehörigen gleicheckigen Polyeder zu gelangen, den Ausgangspunkt \(P\) im \emph{Innern} von \(F\) willkürlich wählen, auf einer \emph{Kante} jedoch nur dann, wenn die zu dieser gehörige Symmetrieebene der vollständigen Gruppe auch für \(\mathfrak G\) Symmetrieebene ist. Enthält also \(\mathfrak G\) nur Bewegungen, so bleibt \(P\) auf das Innere von \(F\) beschränkt, und man erhält nur \emph{ein} gleicheckiges Polyeder, wenn man zwei solche nicht als verschieden ansieht, von denen das eine stetig in das andre oder dessen Spiegelbild unter Wahrung des Typus und der Eigenschaft der Gleicheckigkeit übergeführt werden kann. Zur vollständigen Oktaeder- und Isokaedergruppe\Sic{16-32} gehören hingegen je 7 Typen, entsprechend der Tatsache, daß man hier den Ausgangspunkt im Innern von \(F\), auf jeder Kante und in jeder Ecke annehmen kann. Insgesamt erhält man im Oktaedersystem 15, im Ikosaedersystem 8, in jedem System \(\mathfrak D_{2m+1}\) 4, in jedem System \(\mathfrak D_{2m}\) \((m>1)\) 5, in \(\mathfrak D_2\) 2 gleicheckige Polyeder. Auf die Kugel projiziert ergeben sie ebenso viele gleicheckige Netze. Die Flächen eines gleicheckigen Polyeders können bezüglich der Gruppe höchstens in 3 verschiedene Arten \NFolio{16}{113}zerfallen, so daß ein solches Polyeder als eine Kombination von höchstens 3 verschiedenen gleichflächigen Polyedern aufgefaßt werden kann.

Übersichtliche Zusammenstellungen der gleicheckigen und gleichflächigen Polyeder gaben J. Hessel (Übersicht der gleicheckigen Polyeder usw., Marburg 1871), E. Heß (Einleitung in die Lehre von der Kugelteilung, Leipzig 1883), M. Brückner (V. u. V., Nr. 112--122). --- Diejenigen Varietäten der gleicheckigen Polyeder, bei denen die Flächen regulär sind, sind die \emph{Archimedischen}, die nebst den reziproken gleichflächigen Polyedern mit regulären Ecken als \emph{halbreguläre} Polyeder bekannt sind. Es gibt deren 7 im Oktaeder-, 6 im Ikosaedersystem, 2 in jedem System \(\mathfrak D_n\) (Prisma und Antiprisma).

Die Zahl der möglichen gleicheckigen bzw. gleichflächigen Polyeder vermehrt sich außerordentlich, wenn man auf die Forderung der Konvexität im gewöhnlichen Sinne verzichtet. Es gibt dann unter ihnen auch viele \emph{diskontinuierliche} und \emph{einseitige}. Seine Ecken (Flächen) hat jedes gleicheckige (-flächige) Polyeder mit einem konvexen gleicheckigen (-flächigen) gemein. Aber die Anzahl der Verbindungsmöglichkeiten, die auszuprobieren ist, ist so beträchtlich, daß man auf diesem direkten Wege kaum zum Ziele gelangen kann. Eine Aufzählung aller hierher gehörigen Polyeder ist auch noch nicht erfolgt. E. Heß hat insbesondere diejenigen behandelt, die gleicheckig und zugleich gleichflächig, außerdem kontinuierlich und \emph{im Sinne Poinsots konvex} mit konvexen Flächen sind.\footnote{Über die zugleich gleicheckigen und gleichflächigen Polyeder, Marburg Schriften d. Ges. z. Beförd. d. Naturw. 11 (1876), 1. Abhandl.} Zu diesen Polyedern gehört unter den im \emph{gewöhnlichen} Sinne konvexen außer den 5 regulären nur noch das \emph{Sphenoid}, ein Tetraeder, das von 4 kongruenten (beliebig spitzwinkligen) Dreiecken gebildet wird, demzufolge auch 4 kongruente Ecken hat. Ferner gehören hierher die vier regulären außergewöhnlichen Polyeder. Außerdem zählt Heß noch 8 paarweise reziproke außergewöhnliche Polyeder auf, die auch alle dem Ikosaedersystem angehören. Diese Aufzählung dürfte vollständig sein. --- Eine viel größere Anzahl gleicheckig-gleichflächiger Polyeder erhält man, wenn man nicht mehr Kontinuität und Konvexität im Sinne von Poinsot (bei Ecken und Flächen) verlangt. Heß gab einige Beispiele solcher Polyeder, und M. Brückner widmete dem Problem eine ausführliche Monographie, ohne es zum Abschluß zu bringen.\footnote{Über die gleicheckig-gleichflächigen diskontinuierlichen und nichtkonvexen Polyeder, Nova acta Leop.-Carol. 86, Nr. 1. Halle 1906.} Von solchen Polyedern oder Kugelnetzen, die nur gleichflächig sind, behandelt\NFolio{16}{114} E. Heß insbesondere diejenigen \emph{mit direkt-symmetrischen Kanten}, d. h. solche, deren Kanten sämtlich in die Symmetrieebenen der zugehörigen Gruppe fallen.\footnote{Kugelteilung, Kap. VII.} Die Aufgabe kann auch so formuliert werden: Es sollen diejenigen sphärischen Polygone ermittelt werden, die mit ihren kongruenten und symmetrischen Wiederholungen ein die Kugel ein- oder mehrfach überdeckendes Netz ergeben.\footnote{Für den Fall, daß die Kugel einfach überdeckt werden soll und das Polygon ein Dreieck ist, ist die Aufgabe in dieser Form von H. A. Schwarz gestellt und gelöst worden: J. f. Math. 75 (1873), p. 323.} Für diejenigen gleichflächigen Polyeder mit direkt-symmetrischen Kanten, welche zur vollständigen Oktaedergruppe gehören, hat A. Rosenthal eine in gewissem Sinne abschließende Behandlung gegeben.\footnote{Untersuchungen über gleichflächige Polyeder, Diss., Nova acta Leop. Carol. 93, Nr. 2, Halle 1910. --- Wegen weiterer Literatur sei auf Brückner, V. u. V., Nr. 137 u. 151, verwiesen.}

\textbf{47. Möbiussche Netze und kristallographische Gruppen.} Ein räumliches \emph{Möbiussches Netz} ist ein System von (unendlich vielen) Punkten, Geraden und Ebenen des projektiven Raumes, das so in sich abgeschlossen ist, daß die Verbindungsgeraden und -ebenen und die Schnittpunkte und -geraden von Elementen des Systems stets wieder dem System angehören.\footnote{A. F. Möbius, Baryzentrischer Kalkül (1827).} Es ist aber noch die Bedingung hinzuzufügen, daß 5 Punkte in allgemeiner Lage (d. h. von denen keine 4 in einer Ebene liegen) in dem System vorhanden sein müssen. Analog ist das Möbiussche Netz in der Ebene oder im Geraden- und Ebenenbündel eines Punktes \(O\) zu definieren. Die sämtlichen Doppelverhältnisse, die bei irgend 4 Punkten oder Ebenen einer Geraden eines Netzes auftreten, konstituieren einen \emph{Zahlkörper} (I B 1c (G. Landsberg), Nr. 2), den \emph{zum Netze gehörigen Körper}. Aus irgendeinem System \(S\) von Punkten, unter denen 5 von allgemeiner Lage vorkommen, wird ein räumliches Netz erzeugt, das alle die Elemente umfaßt, deren jedes einzelne aus \(S\) durch endlich viele Schnitt- oder Verbindungsprozesse erhalten werden kann. Das aus 5 Punkten in allgemeiner Lage erzeugte Netz ist \emph{rational}, d. h. der zugehörige Körper besteht nur aus den rationalen Zahlen. Entsprechendes gilt für die ebenen und Bündelnetze. Für die \emph{Kristallographie} sind diese Netze von Wichtigkeit. Das kristallographische \emph{Gesetz der rationalen Indizes} (V 7 A, Th. Liebisch) kann nämlich so formuliert werden: \emph{Legt man durch einen Punkt \(O\) Geraden und Ebenen parallel zu den Flächen und Kanten eines Kristalles, so ist das von ihnen erzeugte Bündelnetz rational.}

\NFolio{16}{115}Die Operationen 1. und 2. Art, die ein Bündelnetz mit sich zur Deckung bringen, bilden eine Gruppe, die aber nicht endlich zu sein braucht. Es gehört nun aber zu jeder endlichen Gruppe \(\mathfrak G\) von Deckoperationen ein bestimmter Zahlkörper \(\mathfrak K\), der mit \(\mathfrak G\) in folgender Beziehung steht:
\Li{1.}{Es gibt ein zum Körper \(\mathfrak K\) gehöriges Bündelnetz, welches die Operationen von \(\mathfrak G\) (aber eventuell auch noch andre) zuläßt;}
\Li{2.}{der Zahlkörper jedes Bündelnetzes, das die Operationen von \(\mathfrak G\) gestattet, enthält den Körper \(\mathfrak K\).}
\noindent \emph{Kristallographisch sind diejenigen Gruppen, die zum Körper der rationalen Zahlen gehören.} Zu jeder endlichen Gruppe gehört ein \emph{Kreisteilungskörper}; zu allen Gruppen desselben Systems \(\mathfrak D_n\) oder \(\mathfrak O\) oder \(\mathfrak I\) gehört derselbe Körper. Für \(\mathfrak D_n\) besteht er aus allen reellen Zahlen des Körpers der \(n\)-ten Einheitswurzeln, sein Grad ist daher (für \(n>2\)) \(=\frac12\varphi(n)\). Zu \(\mathfrak O\) gehört der Körper der rationalen Zahlen, zu \(\mathfrak I\) der Körper, welcher durch Adjunktion von \(\sqrt5\) erhalten wird. Hiernach ergeben sich \emph{die 6 kristallographischen Systeme}
\[ \mathfrak D_1,\ \mathfrak D_2,\ \mathfrak D_3,\ \mathfrak D_4,\ \mathfrak D_6,\ \mathfrak O \]
mit \(2+6+5+7+7+5=32\) \emph{Gruppen}\footnote{Doch schließt das Gesetz der rationalen Indizes nicht aus, daß ein einzelnes Kristallpolyeder einer andern Gruppe angehört. Es kommen aber nur prismatische Polyeder aus \(\mathfrak D_8\) und \(\mathfrak D_{12}\) vor, nämlich das gerade Prisma mit regulärer 8- oder 12-seitiger Grundfläche und Kombinationsgestalten aus mehreren solchen 8- bzw. 12-seitigen Prismen von gemeinsamer Achse.} oder \emph{Kristallklassen}.

Zwei räumliche Netze \(N_1,N_2\) sind \emph{isomorph} aufeinander bezogen, wenn ihre gleichartigen Elemente unter Wahrung der Inzidenzverhältnisse einander eindeutig zugewiesen sind. Man hat aber zwei Fälle zu unterscheiden. Ist die Zuordnung eine solche, daß zwei einander trennenden Punktepaaren einer Geraden des einen Netzes stets eben solche im andern Netz entsprechen, so hat man es einfach mit einer \emph{kollinearen} Beziehung zu tun. Andernfalls wird ein solcher Isomorphismus auch als \emph{Pseudokollineation} bezeichnet (vgl. III A B 5a (E. Steinitz), Nr. 14). Für die Möglichkeit einer \emph{Kollineation} zwischen \(N_1\) und \(N_2\) ist notwendig und hinreichend, daß beide Netze \emph{denselben} Zahlkörper haben, für die Möglichkeit irgendeines \emph{Isomorphismus} aber nur, daß die beiden Zahlkörper selbst \emph{isomorph} sind, d. h. so aufeinander beziehbar, daß der Summe und dem Produkt zweier Zahlen des einen Körpers immer Summe und Produkt der zugeordneten Zahlen des andern entsprechen. Hat man das Netz \(N\) auf ein homogenes Koordinatensystem so bezogen, daß die Ebenen des Koordinatentetraeders und die Einheitsebene dem Netz angehören, so stellt sich jede kollineare\NFolio{16}{116} Abbildung von \(N\) auf sich selbst analytisch durch eine \emph{lineare homogene Substitution} mit Koeffizienten aus dem zugehörigen Körper \(\mathfrak K\) dar; jeder Isomorphismus setzt sich aber in bestimmter Weise zusammen aus einer solchen Substitution und einer Abbildung, die man erhält, indem man eine beliebige \emph{isomorphe Beziehung \(\varphi\) des Körpers \(\mathfrak K\) auf sich selbst} wählt und jedem Punkte \(x_i\) \((i=1,2,3,4)\) den Punkt \(x_i'\) zuordnet, wo \(x_i'\) die \(x_i\) im Isomorphismus \(\varphi\) entsprechende Zahl bezeichnet. Besitzt \(\mathfrak K\) außer der Identität keinen Isomorphismus, so hat das Netz keine andern Isomorphismen als die Kollineationen. Dies ist z. B. der Fall, wenn \(\mathfrak K\) der Körper der rationalen oder der reellen Zahlen ist. \(N\) umfaßt im letzten Falle alle Elemente des (reellen) projektiven Raumes. Gleiches gilt für ebene Netze. Das aus den Ecken eines regulären ebenen \(n\)-Ecks \((n>3)\) erzeugte Netz besitzt z. B. einen Isomorphismus, der das reguläre \(n\)-Eck erster Art in irgendeines höherer Art überführt. Das räumliche durch ein reguläres Ikosaeder erzeugte Netz enthält reguläre Dodekaeder und die 4 regulären Polyeder höherer Art. Faßt man diese Polyeder nur als Systeme von Punkten, Geraden und Ebenen auf, so können diejenigen, welche isomorph sind, wie z. B. das gewöhnliche Ikosaeder und das sterneckige Zwanzigflach, auch durch eine isomorphe Beziehung des ganzen Netzes in sich ineinander übergeführt werden. Analytisch drückt sich diese Beziehung durch eine lineare homogene Substitution in Verbindung mit einer Vertauschung von \(\sqrt5\) und \(-\sqrt5\) aus.

\textbf{48. Gruppen aus Isomorphismen.} Durch eine Deckoperation werden die Elemente eines Polyeders unter Wahrung der Inzidenzbeziehungen miteinander permutiert. Es kommt hinzu, daß entsprechende Kanten und Winkel einander gleich sind. Indem man von dieser letzten metrischen Forderung absieht, wird man zu dem \emph{topologischen} Problem geführt, die verschiedenen isomorphen Abbildungen eines Polyeders oder allgemeiner polyedrischen Komplexes in sich selbst (Nr. 25) zu untersuchen. Hat der Komplex zwei unterscheidbare Indikatrizen, so kann man \emph{Isomorphismen erster und zweiter Art} unterscheiden, je nachdem ein solcher jede Indikatrix in sich überführt oder beide miteinander vertauscht. Diese Unterscheidung entspricht genau der der \emph{Deckoperationen} in solche erster und zweiter Art. Bei Komplexen mit umkehrbarer Indikatrix fällt natürlich eine solche Unterscheidung fort.

Wenn bei einer isomorphen Beziehung eine Inzidenzgruppe (Nr. 24) festbleibt, so bleiben alle Elemente fest. Es kann deshalb höchstens \emph{einen} Isomorphismus geben, der eine gegebene Inzidenzgruppe in eine gegebene andere überführt. Die Anzahl der Inzidenzgruppen beträgt \NFolio{16}{117}bei einem geschlossenen Polyeder \(4k\) \((k=\text{Kantenzahl})\); und dies ist demnach das Maximum für die Ordnung der Isomorphismengruppe, welches nur dann erreicht wird, wenn alle Inzidenzgruppen gleichartig sind. Das Polyeder heißt dann \emph{regulär im Sinne der Topologie}. Bei einem Polyeder mit zwei Indikatrizen ist noch der Fall denkbar, und kommt bei Polyedern höheren Geschlechts auch wirklich vor, daß von den beiden Systemen, in welche die Inzidenzgruppen, den Indikatrizen entsprechend, zerfallen, nur jedes einzelne aus lauter gleichartigen besteht.

Mit der Aufgabe, die Eulerschen Komplexe auf Grund der Isomorphismengruppen in Klassen einzuteilen, haben sich Th. P. Kirkman\footnote{On the theory of the polyhedra, Phil. Trans. (1862), p. 121 ff.} und C. Jordan\footnote{J. f. Math. 66 (1866), p. 22 ff., u. 68 (1868), p. 297 ff. Die erste Arbeit behandelt die Gruppen erster, die andre die zweiter Art. Die dieser entnommene Zusammenstellung bei Brückner, V. u. V., p. 219 f., bezieht sich nur auf die zweite.} beschäftigt. Aber nur Jordan hat diese Aufgabe auch wirklich durchgeführt, ohne stillschweigend aus der Anschauung Annahmen zu entlehnen. Das Resultat der langwierigen Untersuchungen kann leicht gefaßt werden. Kurz ausgedrückt: Es ergeben sich keine andern Gruppen als die, welche man bei der weitergehenden Forderung kongruenter bzw. symmetrischer Abbildung erhält. Es gilt nämlich der Satz: \emph{Jeder Eulersche Komplex läßt sich als ein Kugelnetz so darstellen, daß jede isomorphe Beziehung (erster oder zweiter Art) durch eine Deckoperation (erster oder zweiter Art) des Netzes verwirklicht wird.} Bei der Darstellung des Komplexes als Kugelnetz verbleibt zwar ein gewisser Spielraum, doch allemal ist die Gruppe der Deckoperationen die nämliche. Man kann also sagen, \emph{daß jeder Eulersche Komplex zu einer bestimmten Bewegungsgruppe (erster oder zweiter Art) gehört}. Aus diesem letzten Jordanschen Satze lassen sich sofort alle vorhergehenden ableiten, die bei der systematischen Entwicklung zu ihm hinführen. So sieht man, daß ein Isomorphismus \(J\) erster Art zwei Elemente in Ruhe läßt, alle andern zu je \(n\) zyklisch vertauscht, wenn \(n\) die Ordnung von \(J\) ist. Die festen Elemente können Ecken oder Flächen, im Falle \(n=2\) auch Kanten sein.

Jordan hat auch die Isomorphismengruppen der polyedrischen Komplexe vom Geschlecht 1 untersucht.\footnote{J. f. Math. 66 (1866), p. 86 ff., u. 68 (1868), p. 350 ff.} Seine Resultate sind aber hier nicht vollständig; Ergänzungen wurden von P. Godt gegeben.\footnote{Untersuchungen über Polyeder von mehrfachem Zusammenhange, Programm, Lübeck 1881.}\NFolio{16}{118} Wichtiger als diese Untersuchungen ist ein allgemeiner Satz Jordans, der die polyedrischen Komplexe vom Geschlecht \(p>1\) betrifft. Es zeigt sich, daß bei allen diesen (im Gegensatz zu den Fällen \(p=0\), \(p=1\)) eine bestimmte, nur von \(p\) abhängige Grenze für die Ordnung besteht, die eine Isomorphismengruppe haben kann. Der Beweis, welchen Jordan gibt, gilt übrigens für alle polyedrischen Komplexe von negativer Charakteristik, auch bei umkehrbarer Indikatrix. Die Existenz einseitiger Flächen war aber Jordan offenbar zur Zeit der Abfassung seiner Arbeit noch nicht bekannt.

\textbf{49. Reziproke Beziehungen.} Die bisher betrachteten Gruppen können zum Teil durch Hinzunahme \emph{reziproker Operationen} erweitert werden. Ist \(\mathfrak G\) eine endliche Bewegungsgruppe oder allgemeiner irgendeine endliche Gruppe von räumlichen Kollineationen, die alle einen Punkt \(O\) invariant lassen, so gibt es stets eine Schar von Flächen zweiter Ordnung (mit gemeinsamem imaginärem Kegelschnitt, längs dessen sich die Flächen berühren), die bei der Gruppe invariant bleiben. Bei den Gruppen von Deckoperationen sind es die (reellen und imaginären) Kugeln mit dem Mittelpunkt \(O\). Indem man die Operationen von \(\mathfrak G\) mit dem Polarsystem einer solchen Fläche verbindet, erhält man Korrelationen, die mit \(\mathfrak G\) zusammen eine Gruppe bilden.\footnote{E. Heß, Über die Korrelationen d. reg. Gruppen, Marburg Ber. (1894), Nr. 1.}

Geht man andererseits von einem geschlossenen polyedrischen Komplex \(\mathfrak C\) aus, so gibt es einen zu ihm reziproken \(\mathfrak C'\). Ist nun speziell \(\mathfrak C'\) isomorph zu \(\mathfrak C\), also \(\mathfrak C\) zu sich selbst reziprok, so erweitert sich die Isomorphismengruppe von \(\mathfrak C\) zu einer umfassenderen, indem noch ebensoviele reziproke Beziehungen hinzutreten. Bei der Korrespondenz, die bei Eulerschen Komplexen zwischen den \emph{Isomorphismengruppen} und den \emph{Bewegungsgruppen} besteht, liegt die Frage nahe, ob eine solche sich auch bei dem erweiterten Problem aufrechterhalten läßt. Diese Frage ist nur zur Hälfte zu bejahen. Es entspricht zwar jeder Gruppe von Isomorphismen und Reziprozitäten eine endliche durch Korrelationen erweiterte Gruppe von Deckoperationen, und es gibt auch immer konvexe Polyeder, die durch ihre Operationen in sich übergeführt werden, aber nicht jeder erweiterten Bewegungsgruppe entspricht eine Gruppe von Isomorphismen und reziproken Beziehungen. Z. B. ist dies bei der Erweiterung der einfachen oder vollständigen Ikosaedergruppe nicht der Fall. Die zu sich reziproken Eulerschen Polyeder hat Th. P. Kirkman behandelt; er nennt sie \emph{autopolar}. Indessen enthält seine Arbeit mehrere Irrtümer. Zunächst kommt seine \NFolio{16}{119}Behauptung, daß das Entsprechen zweier Elemente eines autopolaren Polyeders stets ein \emph{wechselseitiges} sei, darauf hinaus, dem Begriff \emph{autopolar} eine \emph{speziellere Bedeutung} zu geben, als ihm in der Definition beigelegt war; denn es gibt Polyeder, die zu sich selbst reziprok sind, ohne eine reziproke Beziehung \emph{involutorischen Charakters} zuzulassen. Aber auch wenn man die Bezeichnung autopolar in diesem engeren Sinne nimmt, ist die weitere Diskussion Kirkmans fehlerhaft. Er unterscheidet \emph{zwei} Arten von Autopolarität, je nachdem es vorkommt oder nicht vorkommt, daß eine Ecke in der zugeordneten Fläche liegt. Ist nun das erste der Fall und \(A,\alpha\) ein solches Paar, so folgt für die beiden Kanten, welche in \(\alpha\) durch \(A\) gehen, daß sie entweder einander zugeordnet sind oder jede sich selbst entspricht. Kirkman hält den zweiten Fall für ausgeschlossen, er widerspreche den elementarsten Gesetzen der projektiven Geometrie. Indessen ist dieser Fall ebenfalls möglich und liefert eine \emph{dritte} Art der Autopolarität (wenn wir das Wort hier in der \emph{engeren} Bedeutung nehmen). Die drei Arten dieser Beziehung entsprechen genau den drei Arten reeller \emph{Polarsysteme} 1. mit imaginärer, 2. mit reeller nicht geradliniger, 3. mit geradliniger Ordnungsfläche. --- Kirkman gibt Methoden an, um aus gegebenen autopolaren Polyedern andere abzuleiten.

Bei \emph{allgemeiner Behandlung der reziproken Beziehungen} hat man zunächst bei ihnen wie bei den Isomorphismen \emph{zwei Arten} zu unterscheiden, solche, die beide Indikatrizen in sich überführen, und solche, die sie vertauschen. Dabei ist aber zu beachten, daß, wenn die beiden Indikatrizen (die wir uns durch Bezeichnung des Umlaufssinnes gegeben denken) in sich übergeführt werden, die beiden Systeme von Inzidenzgruppen (Nr. 25) miteinander vertauscht werden, und umgekehrt. Bei analytischer Behandlung durch Substitutionen entsprechen den Reziprozitäten der ersten Art die Korrelationen mit negativer Determinante. Es ist noch zu bemerken, daß keine der beiden Arten vor der andern etwa so ausgezeichnet ist, wie die Isomorphismen der ersten Art, die ja eine Gruppe bilden, vor denen der zweiten. Kommen in der ganzen Gruppe eines zu sich reziproken polyedrischen Komplexes Isomorphismen beider Arten vor, so kommen auch Reziprozitäten beider Arten vor, von jeder Art gleich viele. Kommen nur Isomorphismen erster Art vor, so auch nur Reziprozitäten einer Art, der ersten oder zweiten.

Um die sämtlichen möglichen Gruppen aufzählen zu können, bedient man sich wiederum mit Vorteil des \(\Theta\)-Prozesses (Nr. 29). Es sei \(\mathfrak P\) ein zu sich reziproker Eulerscher Komplex, \(\mathfrak G\) die Gruppe seiner sämtlichen Isomorphismen und Reziprozitäten, \(\mathfrak G'\) die der Isomorphismen\NFolio{16}{120} allein. Jeder Operation \(A\) von \(\mathfrak G\) entspricht in dem Polyeder \(\Theta(\mathfrak P)\) ein Isomorphismus \(\Theta(A)\). Die Flächen von \(\Theta(\mathfrak P)\) zerfallen, den Ecken und Flächen von \(\mathfrak P\) entsprechend, in zwei Systeme derart, daß benachbarte zu verschiedenen Systemen gehören. Je nachdem \(A\) Isomorphismus oder Reziprozität ist, werden durch \(\Theta(A)\) die beiden Systeme in sich oder ineinander übergeführt. \(\Theta(A)\) ist ein Isomorphismus erster oder zweiter Art, je nachdem die isomorphe oder reziproke Beziehung \(A\) von erster oder zweiter Art ist. Den Gruppen \(\mathfrak G,\mathfrak G'\) entsprechen in \(\Theta(\mathfrak P)\) zwei Gruppen \(\Theta(\mathfrak G),\Theta(\mathfrak G')\), die beide derselben Hauptklasse \(\mathfrak D\) oder \(\mathfrak O\) oder \(\mathfrak I\) (Nr. 45) angehören, und von denen die zweite als Untergruppe vom Index 2 in der ersten enthalten ist. Man hat daher zunächst alle möglichen Verbindungen von je zwei solchen Gruppen von Deckoperationen aufzustellen; aber erst eine weitere Diskussion entscheidet dann, ob die Verbindung auch für \(\Theta(\mathfrak G),\Theta(\mathfrak G')\) wirklich in Betracht kommt.

Es ergeben sich folgende Resultate:

\(\Theta(\mathfrak G),\Theta(\mathfrak G')\) können nicht dem Ikosaedersystem angehören.

Im Oktaedersystem sind 3 Verbindungen realisierbar:
\Li{1.}{\(\Theta(\mathfrak G)=\) vollständige Oktaedergruppe, \(\Theta(\mathfrak G')=\) vollständige Tetraedergruppe,}
\Li{2.}{\(\Theta(\mathfrak G)=\) Oktaedergruppe, \(\Theta(\mathfrak G')=\) Tetraedergruppe,}
\Li{3.}{\(\Theta(\mathfrak G)=\) zweite Erweiterung der Tetraedergruppe, \(\Theta(\mathfrak G')=\) Tetraedergruppe.}
\noindent Im Diedersystem hat man zunächst 5 Reihen von je unendlich vielen Fällen: Es kann \(\Theta(\mathfrak G')\) die zyklische Gruppe \(n\)-ter Ordnung \((n\geq2)\) und \(\Theta(\mathfrak G)\) die Diedergruppe der Ordnung \(2n\), oder die zweite oder die dritte Erweiterung der zyklischen Gruppe \(\Theta(\mathfrak G')\) sein. --- Es kann ferner \(\Theta(\mathfrak G')\) die erste Erweiterung der zyklischen Gruppe \(n\)-ter Ordnung sein, während \(\Theta(\mathfrak G)\) eine erste oder zweite Erweiterung einer Diedergruppe ist und aus \(\Theta(\mathfrak G')\) erhalten wird, indem man Spiegelung an den Symmetrieebenen dieser Gruppe oder an solchen Ebenen vornimmt, welche die Winkel der Symmetrieebenen halbieren.

Hierzu kommen noch 20 einzelne Fälle: Die Ordnung von \(\mathfrak G\) hat bei diesen einen der Werte 2, 4, 8, 16; die Anzahlen der zugehörigen Fälle sind 3, 5, 8, 4.

\textbf{50. Die regulären Polytope.} Die (konvexen) regulären Körper oder Polytope in mehrdimensionalen Räumen hat W. J. Stringham bestimmt.\footnote{Amer. J. of math. 3 (1880), p. 1. Vgl. auch R. Hoppe, Arch. f. Math. (1), 67 (1881), p. 28; 68 (1882), p. 151; V. Schlegel, Nova acta Leop.-Carol. 44 (1883), p. 403; A. Puchta, Wien. Ber. 89, p. 806, u. 90 (1884), p. 168. K. Rudel, Vom Körper höherer Dimensionen, Kaiserslautern (1882); O. Biermann, Wien. Ber. 90 (1884), p. 144.} Zur Charakterisierung eines solchen Körpers \(\mathfrak K\) im \(R_n\) \NFolio{16}{121}dienen zwei reguläre \((n-1)\)-dimensionale Körper \(p(\mathfrak K)\) und \(q(\mathfrak K)\); \(p(\mathfrak K)\) bezeichnet die Begrenzungszelle von \(\mathfrak K\), \(q(\mathfrak K)\) das reguläre Polyeder, das die Endpunkte der von einer Ecke von \(\mathfrak K\) ausgehenden Kanten zu Ecken hat. Die Anzahl der möglichen Fälle wird aber durch zwei Bedingungen eingeschränkt. Erstens nämlich muß, wie man leicht sieht, \(q(p(\mathfrak K))=p(q(\mathfrak K))\) sein. Die zweite Bedingung ergibt sich daraus, daß bei jedem \emph{konvexen} Körper des \(R_n\) die in einer Ecke \(A\) zusammenstoßenden Ecken der \((n-1)\)-dimensionalen Begrenzungszellen sphärische Inhalte haben müssen, deren Summe kleiner ist als die \((n-2)\)-dimensionale Einheitskugelfläche. Wendet man dies für \(n=4\) an, so erhält man auf Grund der ersten Bedingung für \(p(\mathfrak K)\) und \(q(\mathfrak K)\) 11 mögliche Zusammenstellungen: 1. Tetraeder, Tetraeder; 2. Tetraeder, Oktaeder; 3. Tetraeder, Ikosaeder; 4. Oktaeder, Hexaeder; 5. Hexaeder, Tetraeder; 6. Dodekaeder, Tetraeder; 7. Hexaeder, Oktaeder; 8. Ikosaeder, Dodekaeder; 9. Hexaeder, Ikosaeder; 10. Dodekaeder, Oktaeder; 11. Dodekaeder, Ikosaeder. Eine nähere Untersuchung zeigt, daß 4, 8 oder 12 Tetraeder, 6 Oktaeder, 4 Hexaeder, 4 Dodekaeder den Raum um einen Punkt im \(R_3\) noch nicht ausfüllen; daß 8 Hexaeder hierfür gerade ausreichen, während für 12 Ikosaeder, 20 Hexaeder, 8 bzw. 20 Dodekaeder nicht genügend Platz vorhanden ist. Es bleiben hiernach nur die Fälle 1. bis 6. übrig. Daß diesen wirklich reguläre Körper entsprechen, zeigt eine weitere Diskussion, die analytisch durch Aufstellung der Koordinaten der Eckpunkte oder rein geometrisch durchgeführt werden kann. --- Die 6 regulären Polytope und ihre wichtigsten Merkmale sind in der folgenden Tabelle zusammengestellt.
\begin{center} \begin{tabular}{@{}c@{\;}r|r|r|r|r|r|l|l@{}} \hline & Benennung & \(e\) & \(k\) & \(f\) & \(r\) & \(i\) & \(p(\mathfrak K)\) & \(q(\mathfrak K)\) \\ \hline  & 5-Zell & 5 & 10 & 10 & 5 & 120 & Tetraeder & Tetraeder \\ \Zwei & 8-Zell & 16 & 32 & 24 & 8 & 384 & Hexaeder & Tetraeder \\  & 16-Zell & 8 & 24 & 32 & 16 & 384 & Tetraeder & Oktaeder \\  & 24-Zell & 24 & 96 & 96 & 24 & 1152 & Oktaeder & Hexaeder \\ \Zwei & 120-Zell & 600 & 1200 & 720 & 120 & 14400 & Dodekaeder & Tetraeder \\  & 600-Zell & 120 & 720 & 1200 & 600 & 14400 & Tetraeder & Ikosaeder \\ \hline \end{tabular} \end{center}
Das Polytop wird nach der Anzahl \(r\) der dreidimensionalen Begrenzungszellen benannt. Mit \(i\) ist die Anzahl der Inzidenzgruppen (Kombinationen aus je einer Ecke, Kante, Fläche und räumlichen Zelle in inzidenter Lage) bezeichnet; dies ist zugleich die Anzahl der Deckoperationen des Polytops, die zur Hälfte Bewegungen, zur Hälfte symmetrische\NFolio{16}{122} Operationen sind. Zwei der Polytope, das \emph{5-Zell} und das \emph{24-Zell}, sind zu sich selbst reziprok, während das \emph{8-Zell} und \emph{16-Zell}, das \emph{120-Zell} und \emph{600-Zell} reziproke Paare bilden. Wird das reguläre Polytop auf die umbeschriebene Kugel zentral projiziert, so erhält man ein \emph{reguläres Kugelnetz}. Diese Netze treten paarweise konjugiert auf in der Weise, daß die Zellmittelpunkte des einen die Ecken des andern sind; die zugehörigen Polytope sind reziprok. Modelle von Projektionen der regulären Körper auf den \(R_3\) sind nach den Angaben von V. Schlegel hergestellt worden.

Die \emph{regulären Sternpolytope des \(R_4\)} hat E. Heß bestimmt und ihre Art, d. h. die Anzahl der Überdeckungen, die ihre Zentralprojektion auf die umbeschriebene Kugel liefert, berechnet.\footnote{Marburg. Ber. (1885), p. 31--57.} Es gibt deren 10, zwei zu sich selbst reziproke und vier reziproke Paare. Sie gehören sämtlich der Gruppe des 120- und 600-Zells an.

In jedem \(R_n(n>4)\) gibt es, wie ebenfalls Stringham a. a. O. fand, nur drei reguläre Körper \(A_n,B_n,C_n\), die sich in drei Reihen \(A,B,C\) anordnen. Ihnen entsprechen im \(R_2\) Dreieck, Quadrat, Quadrat, im \(R_3\) Tetraeder, Hexaeder, Oktaeder, im \(R_4\) 5-Zell, 8-Zell, 16-Zell. Das reguläre Simplex \(A_n\) hat \(n+1\) Ecken in gleichen Abständen voneinander und ist zu sich reziprok. Für die \(2^n\) Ecken von \(B_n\) erhält man bei geeigneter Wahl eines rechtwinkligen Koordinatensystems die Koordinaten \(x_i=\pm1\) \((i=1,\ldots,n)\), während man die \(2n\) Ecken des dazu reziproken \(C_n\) erhält, indem man im rechtwinkligen Achsensystem auf allen Achsen nach beiden Seiten hin gleiche Stücke abträgt.

\textbf{51. Die endlichen Bewegungsgruppen im \(R_n\) und die zugehörigen Raumeinteilungen.} Da bei den hier zu besprechenden Gruppen ein Punkt \(O\) festbleibt, so stellen sie sich als \emph{Drehungsgruppen} (bzw. erweiterte Drehungsgruppen) oder auch als Bewegungsgruppen eines \((n-1)\)-dimensionalen sphärischen Raumes dar. Unter den Bewegungsgruppen eines solchen Raumes sind die endlichen \(\mathfrak G\) dadurch charakterisiert, daß sie keine \emph{infinitesimalen} Operationen enthalten (\emph{diskontinuierlich} sind). Diese Ausdrucksweise kann geometrisch so erklärt werden, daß zu jedem \((n-1)\)-dimensionalen Stück \(S\) der Kugel ein positives \(\varepsilon\) so bestimmbar ist, daß bei jeder von der Identität verschiedenen Operation aus \(\mathfrak G\) Punkte in \(S\) existieren, die eine Verschiebung \(>\varepsilon\) erfahren. Indem man \(O\) zum Anfangspunkt eines orthogonalen Koordinatensystems macht, stellen sich die Bewegungen und symmetrischen Operationen als diejenigen linearen homogenen Substitutionen dar, welche die positive quadratische Form \(E=\sum x_i^2\) (die \NFolio{16}{123}Einheitsform) ungeändert lassen, d. h. als orthogonale Substitutionen. Das \emph{Problem der Aufzählung der endlichen Bewegungsgruppen im \(R_n\)} oder aller endlichen Bewegungsgruppen \emph{des sphärischen \((n-1)\)-dimensionalen Raumes \(S_{n-1}\)} ist als spezieller Fall in dem allgemeineren enthalten, das die Aufzählung aller reellen endlichen Gruppen linearer Substitutionen oder Matrizen von \(n\) Variabeln zum Ziel hat. Andererseits läßt sich das allgemeinere Problem sofort auf das speziellere zurückführen. Zu jeder endlichen reellen Gruppe \(\mathfrak G\) gibt es nämlich eine \emph{positive definite quadratische Form \(F\)}, die bei allen Operationen aus \(\mathfrak G\) ungeändert bleibt. Man erhält sie, indem man auf eine beliebige positive definite Form alle Operationen von \(\mathfrak G\) anwendet und die erhaltenen Formen addiert (I B 3f (A. Wiman), Nr. 8). \(F\) kann durch eine reelle Substitution \(S\) in die Einheitsform \(E\) übergeführt werden, und diese bleibt alsdann bei allen Operationen von \(\mathfrak H=S^{-1}\mathfrak G S\) ungeändert. Die zu \(\mathfrak G\) „ähnliche“ Gruppe \(\mathfrak H\) ist also orthogonal. Im komplexen Gebiet gilt etwas Ähnliches. Hier läßt jede endliche Gruppe eine \emph{positive Hermitesche Form} ungeändert und ist deshalb einer Gruppe von \emph{unitären} Substitutionen ähnlich. Dabei heißt eine Substitution oder Matrix \(U\) unitär, wenn sie die Hermitesche Form \(\sum x_i\bar{x}_i\) invariant läßt, wo \(\bar{x}_i\) den zu \(x_i\) konjugiert komplexen Wert bezeichnet. Eine unitäre Substitution kann nun wieder als Drehung im komplexen \(R_n\) gedeutet werden, wofern man den Abstand zweier Punkte \(x_1,\ldots,x_n\) und \(y_1,\ldots,y_n\) durch den Ausdruck \(\sqrt{\sum(x_k-y_k)(\bar{x}_k-\bar{y}_k)}\) definiert. --- Für die Erledigung des allgemeinen Problems, alle endlichen Gruppen linearer Substitutionen in \(n\) Variablen aufzustellen, hat C. Jordan einen Ansatz gegeben (vgl. I B 3f (A. Wiman), Nr. 5), indem er zeigte, daß jede solche Gruppe eine invariante kommutative Untergruppe besitzt, deren Index eine gewisse nur von \(n\) abhängige Grenze nicht überschreitet. Einen einfacheren Beweis desselben Satzes haben L. Bieberbach und G. Frobenius gegeben.\footnote{L. Bieberbach, Berlin. Sitzungsber. d. Akad. d. W. 1911, p. 231--240; G. Frobenius, Berlin. Sitzungsber. d. Akad. d. W. 1911, p. 241--248.}

Wird die sphärische (reelle) Mannigfaltigkeit \(S_{n-1}\) aus dem Mittelpunkt \(O\) auf einen \emph{projektiven \(R_{n-1}\)} projiziert und so auf diesen \emph{zweieindeutig} abgebildet, und faßt man die Koordinaten eines Punktes von \(S_{n-1}\) zugleich als \emph{homogene} Koordinaten eines Punktes von \(R_{n-1}\) auf, so entsprechen den \emph{Bewegungen} von \(S_{n-1}\) in \(R_{n-1}\) \emph{Kollineationen}, die ebenfalls als Bewegungen aufgefaßt werden können, wenn man das invariante Gebilde \(\sum x_i^2=0\) als \emph{Fundamentalgebilde einer elliptischen Maßbestimmung} von \(R_{n-1}\) annimmt. Hierbei entsprechen jeder Operation von \(R_{n-1}\) zwei Operationen von \(S_{n-1}\), deren jede aus der andern \NFolio{16}{124}durch Multiplikation mit der Inversion \(J\) am Zentrum \(O\) erhalten wird. Ist nun \(n\) ungerade, so ist \(J\) eine symmetrische Operation, so daß von den beiden Operationen von \(S_{n-1}\) die eine eine Bewegung, die andere eine symmetrische ist. Im \(R_{n-1}\), dessen Indikatrix in diesem Falle umkehrbar ist, sind nicht mehr zwei Arten von Operationen zu unterscheiden, und die ganze Gruppe ist zur Gruppe der Bewegungen von \(S_{n-1}\) isomorph. Ist aber \(n\) gerade, so ist \(J\) eine Bewegung, in \(R_{n-1}\) sind zwei Indikatrizen und demgemäß Bewegungen und symmetrische Operationen unterscheidbar; jeder Operation von \(R_{n-1}\) entsprechen zwei gleichartige von \(S_{n-1}\).

Außer \(n=3\) ist noch der Fall \(n=4\) ausführlich behandelt worden. E. Goursat hat ihm eine umfangreiche Arbeit gewidmet, die zwar den Titel „Sur les substitutions orthogonales et les divisions réguliers\Sic{16-33} de l'espace“ führt\footnote{Ann. Éc. Norm. (3) 6 (1889), p. 9--102.}, sich aber weniger auf den sphärischen \(S_3\) als auf den elliptischen \(R_3\) bezieht. \emph{In diesem zerfällt}, wie wohl zuerst von Clifford und F. Klein bemerkt wurde\footnote{Klein, Math. Ann. 37 (1890), p. 548; s. auch die Literaturangaben, ebenda p. 546.}, \emph{die Gruppe \(\mathfrak G\) aller Bewegungen in das direkte Produkt zweier Untergruppen \(\mathfrak G_1,\mathfrak G_2\)}, welche den beiden Geradenscharen der imaginären Ordnungsfläche \(F\) entsprechen. Jede dieser Untergruppen vertauscht die Geraden der einen Schar und läßt die der andern ungeändert. Bei den \emph{symmetrischen Operationen} werden beide Scharen miteinander vertauscht. \(\mathfrak G_1\) und \(\mathfrak G_2\) können auf die \emph{Gruppe der (reellen) Drehungen im Euklidischen \(R_3\)}, also auf die Bewegungsgruppe von \(S_2\) holoedrisch isomorph bezogen werden. Indem man aus dieser Gruppe zwei endliche Untergruppen auswählt und die ihnen in \(\mathfrak G_1\) und \(\mathfrak G_2\) entsprechenden Untergruppen kombiniert, erhält man eine endliche Bewegungsgruppe des elliptischen Raumes \(E_3\). Mit den so erhaltenen Gruppen und ihren Untergruppen sind dann alle endlichen Bewegungsgruppen dieses \(E_3\) erschöpft. Wie leicht zu sehen, läßt sich nicht jede solche Gruppe zu einer Gruppe zweiter Art erweitern. Um alle \emph{diese} Gruppen zu erhalten, geht man von einer endlichen Untergruppe \(\mathfrak H_1\) von \(\mathfrak G_1\) aus. Bezeichnet dann \(S\) irgendeine involutorische Operation zweiter Art, also eine involutorische Kollineation, die \(F\) in sich unter Vertauschung der beiden Geradenscharen überführt und daher \(\mathfrak H_1\) in eine isomorphe Untergruppe \(\mathfrak H_2\) von \(\mathfrak G_2\) transformiert, so erhält man durch Verbindung von \(\mathfrak H_1,\mathfrak H_2,S\) eine Gruppe zweiter Art, und jede Gruppe zweiter Art ist mit einer so erhaltenen Gruppe oder einer Untergruppe einer solchen identisch.

Nicht ganz so einfach ist die Struktur der gesamten Bewegungsgruppe\NFolio{16}{125} des sphärischen \(S_3\). Die analytische Behandlung gestaltet sich sehr einfach unter Anwendung des \emph{Quaternionenkalkuls}. Die Quaternionen, komplexe Zahlen von der Form
\[ \xi=x_0+x_1i+x_2j+x_3k \]
mit reellen Koeffizienten \(x\) und den 4 Einheiten \(1,i,j,k\), für welche die Multiplikationsgesetze
\[ \begin{gathered} i^2=j^2=k^2=-1\\ jk=-kj=i,\qquad ki=-ik=j,\qquad ij=-ji=k \end{gathered} \]
gelten, sind dadurch ausgezeichnet, daß bei ihnen die Multiplikation \emph{eindeutig umkehrbar} ist in dem Sinne, daß jede der beiden Gleichungen \(\alpha\xi=\beta\), \(\xi\alpha=\beta\), wo \(\alpha,\beta\) gegebene Quaternionen sind, während \(\xi\) gesucht wird, wofern \(\alpha\neq0\) ist, stets eine und nur eine Lösung besitzt (I A 4, Nr. 9). (Diese beiden Lösungen sind, da die Multiplikation nicht kommutativ ist, im allgemeinen verschieden.) Die von 0 verschiedenen Quaternionen bilden daher eine \emph{Gruppe}. Eine ausgezeichnete Untergruppe \(\mathfrak G\) wird von den Quaternionen \(\xi\) gebildet, deren absoluter Wert
\[ |\xi|=\sqrt{x_0^2+x_1^2+x_2^2+x_3^2} \]
gleich 1 ist. \emph{\(\mathfrak G\) ist zur Gruppe der Drehungen im \(R_3\) zweistufig isomorph.} Deutet man nämlich jede Quaternion von der Form \(\xi=x_1i+x_2j+x_3k\) als einen Punkt \((x_1,x_2,x_3)\) im \(R_n\)\Sic{16-34}, und bezeichnet man, wenn \(\alpha\) irgendeine Quaternion vom absoluten Werte 1 ist, mit \((\alpha)\) die Operation, welche \(\xi\) in \(\alpha^{-1}\xi\alpha\) überführt, so stellt \((\alpha)\) eine \emph{Drehung}, \((-\alpha)\) \emph{dieselbe} Drehung dar. Deutet man hingegen jede Quaternion \(\xi=x_0+x_1i+x_2j+x_3k\) als einen Punkt \((x_0,x_1,x_2,x_3)\) im (Euklidischen) \(R_4\), so stellt die Operation \((\alpha,\beta)\) \((|\alpha|=1,\ |\beta|=1)\), welche \(\xi\) in \(\alpha\xi\beta\) überführt, eine \emph{Drehung im \(R_4\)} (um den Nullpunkt) dar. Auch hier wird jede Drehung zweimal dargestellt, indem \((\alpha,\beta)=(-\alpha,-\beta)\) ist. Durch Zusammensetzung dieser Operation mit der Inversion erhält man \((\alpha,-\beta)=(-\alpha,\beta)\). Jeder endlichen Bewegungsgruppe von \(S_2\) entspricht eine endliche Quaternionengruppe von doppelter Ordnung, die mit \(\alpha\) zugleich auch immer das Element \(-\alpha\) enthält. Man erhält so der Ikosaeder-, Oktaeder- und der in dieser enthaltenen Tetraedergruppe entsprechend drei Gruppen \(\mathfrak H_{120},\mathfrak H_{48},\mathfrak H_{24}\). Die Elemente von \(\mathfrak H_{120}\) stellen, als Punkte im \(R_4\) gedeutet, die Ecken eines regulären 600-Zells dar, und man erhält die zu ihm gehörige Bewegungsgruppe, indem man in \((\alpha,\beta)\) \(\alpha\) und \(\beta\) alle Elemente von \(\mathfrak H_{120}\) durchlaufen läßt. Die Elemente von \(\mathfrak H_{24}\) bzw. \(\mathfrak H_{48}\) ergeben die Ecken eines bzw. zweier konjugierter 24-Zelle. Die Operationen von \((\alpha,\beta)\), wo \(\alpha,\beta\) der Gruppe \(\mathfrak H_{48}\) entnommen sind, führen jedes der beiden Polytope in sich über, falls \(\alpha\) und \(\beta\) zugleich zu \(\mathfrak H_{24}\) gehören oder nicht gehören, andernfalls \NFolio{16}{126}werden beide Polytope miteinander vertauscht. Man kann die Gruppen so einrichten, daß sie mit \(\alpha=a_0+a_1i+a_2j+a_3k\) auch allemal die konjugierte Quaternion \(\bar\alpha=a_0-a_1i-a_2j-a_3k\) enthalten, und erhält dann, indem man die Operation, die im Vertauschen konjugierter Quaternionen besteht, hinzunimmt, alle Deckoperationen zweiter Art.

Statt des \emph{Quaternionenkalkuls} kann man ebenso die \emph{Matrizenrechnung} (lineare Substitutionen) verwenden. Ordnet man jeder Quaternion
\[a+bi+cj+dk \tag{41}\]
sowohl eine reelle Matrix vierten Grades
\[\begin{pmatrix} a&-b&-c&-d\\ b&a&-d&c\\ c&d&a&-b\\ d&-c&b&a \end{pmatrix} \tag{42}\]
als auch eine Matrix zweiten Grades mit gemeinen komplexen Zahlen
\[\begin{pmatrix} a+bi&c+di\\ -c+di&a-bi \end{pmatrix} = \begin{pmatrix} p&q\\ -\bar q&\bar p \end{pmatrix} \tag{43}\]
zu, so entspricht dem Produkt zweier Quaternionen das Produkt der entsprechenden Matrizen von der Form (42) bzw. (43). Insbesondere entsprechen dabei den Quaternionen vom absoluten Wert 1 die \emph{unitären} Substitutionen \(\begin{pmatrix}p&q\\-\bar q&\bar p\end{pmatrix}\) \((|p|^2+|q|^2=1)\), die also wie die Quaternionen zur Bezeichnung der Drehungen verwendbar sind.\footnote{Vgl. d. Darstellung bei F. Klein, Vorlesungen über das Ikosaeder, Leipzig 1884, Abschnitt I, Kap. II, § 3, wo auch der Zusammenhang der verschiedenen Rechnungsformen klargelegt und die einschlägige Literatur verzeichnet ist.}

Zu einer Gruppe \(\mathfrak G\) von \(m\) Deckoperationen einer sphärischen Mannigfaltigkeit \(S_{n-1}\) (oder einer elliptischen \(E_{n-1}\)), die wir uns im \(R_n\) gelegen denken und deren Mittelpunkt \(O\) sei, lassen sich stets in mannigfaltiger Weise \emph{Fundamentalbereiche} (Nr. 46) konstruieren, auch wenn man verlangt, daß die Begrenzung der Bereiche von Stücken größter sphärischer \(S_{n-2}\) gebildet werden soll. Wählt man, was stets möglich ist, in \(S_{n-1}\) einen Punkt \(P_1\), der durch die Operationen von \(\mathfrak G\) in lauter verschiedene Punkte \(P_1,\ldots,P_m\) übergeführt wird, so erhält man eine bestimmte, zu diesem System äquivalenter Punkte gehörige „\emph{normale}“ Gebietseinteilung der Gruppe, indem man in den Punkten \(P_i\) die Tangentialebenen \(\alpha_i\) an \(S_{n-1}\) legt. In jeder Ebene \(\alpha_i\) hat man dann ein \(P_i\) enthaltendes und von den Schnitten mit den übrigen Ebenen begrenztes Gebiet \(F_i'\), dessen Zentralprojektion auf \(S_{n-1}\) einen Fundamentalbereich \(F_i\) liefert. Die Fundamentalbereiche \NFolio{16}{127}\(F_1,\ldots,F_m\) erfüllen \(S_{n-1}\) lückenlos, und ohne innere Punkte gemein zu haben, und werden durch die Gruppe \(\mathfrak G\) permutiert. Dabei ist eine Operation von \(\mathfrak G\) bestimmt, wenn man vorschreibt, daß sie einen gegebenen Bereich \(F_i\) in einen andern gegebenen \(F_k\) überführen soll. \(F_i\) besteht aus allen Punkten von \(S_{n-1}\), deren (sphärischer) Abstand von \(P_i\) nicht größer ist als der Abstand von einem der übrigen Punkte aus der Reihe \(P_1,\ldots,P_m\).\footnote{Die Bezeichnung „normal“ für derartige Fundamentalbereiche bei R. Fricke, II B 4, Nr. 9.} Spezielle Untersuchungen liegen außer für \(S_2\) (Nr. 46) noch für \(S_3\) vor. E. Goursat hat (a. a. O.) insbesondere die Fälle abgeleitet, wo der Fundamentalbereich ein sphärisches Tetraeder ist und durch wiederholte Spiegelungen an den Grenzflächen die ganze Einteilung gewonnen werden kann, also das Analogon zu der für \(S_2\) von H. A. Schwarz behandelten Aufgabe. Doch lassen sich nicht (wie bei \(S_2\)) durch Zusammenfassen von solchen Tetraedern Fundamentalbereiche für jede beliebige Gruppe \(\mathfrak G\) gewinnen.

\textbf{52. Bewegungsgruppen und Raumeinteilungen bei Euklidischer und hyperbolischer Maßbestimmung.} Liegt eine endliche Gruppe \(\mathfrak G\) von Bewegungen (und symmetrischen Operationen) im \emph{Euklidischen \(R_n\)} oder \emph{hyperbolischen Raume \(H_n\)} vor, so bleibt wenigstens ein Punkt \(O\) invariant. Diese Gruppen sind also Drehungsgruppen, welche jede Kugel um \(O\) in sich überführen. Die Geometrie auf dieser ist die nämliche, mag man sie im Euklidischen oder hyperbolischen Raume betrachten. Man erhält also im letzteren Falle dieselben Gruppen, die schon früher betrachtet wurden. Es sei nun \(\mathfrak G\) eine unendliche Gruppe. Ist dann \(P\) ein beliebiger Punkt und \(\mathfrak M\) die Menge aller bezüglich \(\mathfrak G\) äquivalenter, d. h. durch die Operationen von \(\mathfrak G\) in \(P\) überführbarer Punkte, so sind zwei Fälle zu unterscheiden, je nachdem \(P\)\Sic{16-35} (im Endlichen) Häufungsstellen besitzt oder nicht. Im ersten Falle ist jeder Punkt von \(\mathfrak M\) selbst Häufungsstelle. Diese Fallunterscheidung ist lediglich durch die Natur der Gruppe, nicht aber durch die Wahl des Punktes \(P\) bedingt. Sind keine Häufungsstellen vorhanden, so heißt die Gruppe eigentlich diskontinuierlich.\footnote{H. Poincaré, Mémoire sur les groupes Kleinéens, Acta math. 3 (1883), p. 57.} Eine \emph{Bewegungs}gruppe, die in dem in Nr. 51 erklärten Sinne \emph{diskontinuierlich} ist, ist auch stets \emph{eigentlich} diskontinuierlich. Ist \(\mathfrak G\) nicht diskontinuierlich, so ist jeder Punkt Häufungsstelle äquivalenter Punkte.

Unter einem \emph{regelmäßigen Punktsystem} bzw. einer \emph{regelmäßigen Raumeinteilung} ist ein solches System von isolierten Punkten bzw. \NFolio{16}{128}den ganzen Raum erfüllenden Bereichen zu verstehen, dessen Deckoperationen (d. h. das ganze System in sich überführende Operationen erster oder zweiter Art) es gestatten, einen beliebigen Punkt bzw. Bereich des Systems an die Stelle eines beliebigen andern zu bringen. Diese Deckoperationen bilden insgesamt eine diskontinuierliche Gruppe. Die Begriffe \emph{regelmäßiges Punktsystem} bzw. \emph{regelmäßige Einteilung} und \emph{diskontinuierliche Gruppe} sind aufs engste miteinander verknüpft. \emph{Historisch} bildeten die regelmäßigen Systeme den Ausgangspunkt; durch ihre Untersuchung wurde man erst zu den Gruppen geführt. Einer fortgeschritteneren Entwicklung entspricht es offenbar, den Gruppenbegriff an die Spitze zu stellen, da die zu einem regelmäßigen System gehörige Gruppe völlig bestimmt ist, während umgekehrt zu jeder Gruppe verschiedene regelmäßige Punktsysteme (Systeme äquivalenter Punkte) und Raumeinteilungen (Fundamentalbereiche) gehören. Dieser Standpunkt ist aber zur Zeit noch nicht völlig erreicht, und insbesondere ist man in der \emph{hyperbolischen} Geometrie zumeist noch darauf angewiesen, die Gruppen \emph{durch Fundamentalbereiche zu definieren}.

Für jede beliebige Punktmenge \(\mathfrak M\) des \(R_n\) oder \(H_n\), die keine Häufungsstellen besitzt, gilt: Ordnet man jedem Punkte \(P_i\) von \(\mathfrak M\) das Raumstück \(F_i\) zu, das aus allen Punkten besteht, die zu keinem Punkte aus \(\mathfrak M\) näher gelegen sind als zu \(P_i\), so stellen die \(F_i\) konvexe Stücke dar, die den Raum lückenlos ausfüllen und keine inneren Punkte gemein haben. Ist der Raum Euklidisch und besitzt \(\mathfrak M\) keine \emph{ebene Schranke}, d. h. liegen zu jeder Seite einer jeden Ebene Punkte aus \(\mathfrak M\) (in welchem Falle wir sagen, daß \(\mathfrak M\) sich \emph{schrankenlos über den Raum verteilt}), so ist jeder Raumteil \(F_i\) ganz im Endlichen gelegen und nur von einer endlichen Anzahl von Ebenen begrenzt, mithin ein konvexes \emph{Polyeder}.

Liegt eine diskontinuierliche Bewegungsgruppe \(\mathfrak G\) vor, und wählt man, was möglich ist, einen Punkt \(P\) aus, der bei keiner Operation von \(\mathfrak G\) ungeändert bleibt, und konstruiert man zu dem System aller äquivalenten Punkte \(P_i\) die zugehörigen \(F_i\), so hat man \emph{eine zu \(\mathfrak G\) gehörige regelmäßige (normale) Raumeinteilung}. Zwei Fundamentalbereiche \(F_i,F_k\) bestimmen eindeutig eine Operation aus \(\mathfrak G\), die \(F_i\) in \(F_k\) überführt.

Natürlich sind es besondere Arten von Fundamentalbereichen bzw. Raumeinteilungen, die man gerade durch die angegebene Methode erhält. Ist \(P_1\) ein beliebiger Raumpunkt und \(\mathfrak G_1\) die Untergruppe aller Operationen von \(\mathfrak G\), welche \(P_1\) unverändert lassen, so muß, falls \(\mathfrak G_1\) sich nicht auf die Identität reduziert, \(P_1\) bei jeder Einteilung in \NFolio{16}{129}Fundamentalbereiche in der \emph{Begrenzung} solcher Bereiche und, falls außer \(P_1\) kein zweiter Punkt bei allen Operationen von \(\mathfrak G_1\) liegen bleibt, sogar als \emph{Eckpunkt der Einteilung} auftreten. Ein solcher Punkt wird deshalb als \emph{feste} Ecke bezeichnet im Gegensatz zu den \emph{zufälligen} Ecken einer Einteilung, die bei andern zu \(\mathfrak G\) gehörigen Einteilungen nicht Ecken sind (II B 4 (R. Fricke), Nr. 8). Man kann die diskontinuierlichen Gruppen \(\mathfrak G\) einteilen in solche, bei denen ein, und dann auch jedes System äquivalenter Punkte im Raume \emph{schrankenlos verteilt} ist, und solche, bei denen dies nicht der Fall ist; ferner danach, ob sie einen \emph{endlichen} Fundamentalbereich besitzen oder nicht. Im \(R_n\) decken sich beide Einteilungsprinzipe, im \(H_n\) ist die schrankenlose Verteilung der Systeme äquivalenter Punkte eine notwendige, aber nicht hinreichende Bedingung für die Existenz eines endlichen Fundamentalbereichs.

\textbf{53. Weitere Ausführungen für den Fall des Euklidischen \(R_n\).} Die einfachsten hier zu betrachtenden Gruppen sind diejenigen, welche nur Translationen enthalten. Die Operationen einer solchen Gruppe \(\mathfrak T\) sind miteinander vertauschbar und lassen sich eindeutig in der Form
\[ T_1^{r_1}\cdot T_2^{r_2}\cdots T_k^{r_k} \]
darstellen, wo die Exponenten \(r\) alle ganzen Zahlen durchlaufen. Dabei ist \(k\leq n\) und, wenn die Gruppe einen endlichen Fundamentalbereich hat, \(k=n\). \(T_1,\ldots,T_n\) sind dann Translationen in \(n\) unabhängigen Richtungen. Ein System äquivalenter Punkte stellt ein \emph{\Example{64}Raumgitter} dar, das von den Durchschnittspunkten von \(n\) Scharen äquidistanter Parallelebenen gebildet wird. Durch sie wird der Raum in kongruente (\emph{Elementar-}) Parallelepipeda geteilt, die zugleich Fundamentalbereiche für die Gruppe bilden. Aus einem System von \emph{Fundamentalverschiebungen} \(T_1,\ldots,T_n\) erhält man ein beliebiges anderes
\[ U_i=T_1^{p_{i1}}\cdots T_n^{p_{in}}\qquad(i=1,\ldots,n), \]
wenn man für \((p_{ik})\) eine Matrix von der Determinante \(\pm1\) wählt.

Die Gitter im \(R_2\) und \(R_3\) hat A. Bravais studiert.\footnote{J. éc. pol. 33 (1848), p. 1--128.} Ein Gitter wird außer durch Translationen auch noch durch \emph{Inversionen} mit sich zur Deckung gebracht, eventuell können noch andere Deckoperationen hinzukommen. Bravais teilt die Gitter nach ihren \emph{Symmetrieverhältnissen} in Arten ein, indem er solche zu derselben Art rechnet, die ohne Änderung der Symmetrieverhältnisse kontinuierlich ineinander überführbar sind. Es gibt 5 Arten ebener Gitter. Die Symmetrie des gewöhnlichen Gitters erfährt nämlich eine Erhöhung, wenn das \emph{Elementarparallelogramm} zum Rechteck oder Rhombus wird, und eine \NFolio{16}{130}weitere, wenn der Rhombus zum Quadrat wird oder sich aus zwei gleichseitigen Dreiecken zusammensetzt. Im \(R_3\) ergeben sich 14 verschiedene Arten\footnote{M. L. Frankenheim hatte diese schon früher (1835) gefunden, s. V 7, Anm. 109.} (V 7 (Liebisch-Schönflies-Mügge), Nr. 36). --- Das Problem der zu einer Translationsgruppe gehörigen Fundamentalbereiche kann so gefaßt werden: Es sollen die verschiedenen \emph{Einteilungen des Raumes in kongruente und parallelgelagerte Polyeder} angegeben werden. Da man durch Affinität aus einer solchen Einteilung eine ebensolche erhält, wird man affin-verwandte nicht als verschieden ansehn. Er\Sic{16-36} gibt dann im \(R_3\) nur 5 \emph{konvexe} Einteilungen dieser Art.\footnote{E. v. Fedorow, Elem. d. Gestaltenlehre, Ztschr. f. Krist. 21 (1893), p. 691, 692 (V 7, Nr. 44). Auch H. Minkowski behandelt diese Aufgabe, Werke 2, p. 120.}

Im Anschluß hieran mag noch erwähnt werden, daß das Problem der \emph{im engeren Sinne regulären} Raumeinteilungen, bei denen sowohl alle Zellen als auch alle Ecken regulär sind, wie im \(R_3\) so auch im \(R_n(n\geq5)\) nur \emph{eine} Lösung besitzt, das Analogon zur Quadrateinteilung in der Ebene und der Würfeleinteilung im Raume. In der Ebene kommt noch die \emph{Einteilung in reguläre Dreiecke oder Sechsecke}, im \(R_4\) die in \emph{reguläre 16- oder 24-Zelle} hinzu.\footnote{P. H. Schoute, Mehrdim. Geom. II, Leipzig 1905, p. 261.}

C. Jordan hat zuerst die Bewegungsgruppen erster Art im \(R_3\) bestimmt.\footnote{Ann. di mat. (2) 2 (1868/69), p. 180.} Nach ihm und zunächst unabhängig von ihm gelangte L. Sohncke\footnote{J. f. Math. 77 (1874), p. 47; Die unbegrenzten regelmäßigen Punktsysteme, Karlsruhe 1876; Entwicklung einer Theorie der Kristallstruktur, Leipzig 1879.} zu derselben Fragestellung, ausgehend von dem Bestreben, für die \emph{Theorie der Kristallstruktur} eine einheitliche Grundlage zu gewinnen. Seine Hypothese, daß die \emph{Schwerpunkte der Kristallmolekeln} (wenn man den Kristall unbegrenzt denkt) ein \emph{regelmäßiges Punktsystem} bilden, führte ihn zuerst unter der stillschweigenden Annahme, daß äquivalente Linien parallel sein müßten, zu den Bravaisschen Gittern. Dagegen liefert die von jener unnötigen Beschränkung befreite Untersuchung das Resultat, daß ein solches System aus einem oder mehreren ineinander gestellten Raumgittern besteht. Sohncke unterzog die Jordansche Arbeit einer Revision, ergänzte einige Lücken und schied diejenigen Gruppen aus, welche infinitesimale Operationen enthalten. A. Schönflies und E. Fedorow haben die Gruppen zweiter \NFolio{16}{131}Art hinzugefügt\footnote{A. Schönflies, Math. Ann. 28 (1887), p. 319; 29 (1887), p. 50; 34 (1889), p. 173; Kristallsysteme u. Kristallstruktur, Leipzig 1891. E. v. Fedorow, Symmetrie d. regelm. Systeme von Figuren, Petersburg 1890.} und die zugehörigen Raumeinteilungen bestimmt. Für den \(R_n\) hat L. Bieberbach das Problem behandelt\footnote{Math. Ann. 70 (1910), p. 297; Gött. Nachr. (1918\Sic{16-37}); Math. Ann. 72 (1912), p. 400.}, G. Frobenius hat seine Darstellung wesentlich vereinfacht und so modifiziert, daß sie auch für den \emph{komplexen \(R_n\)} gilt.\footnote{Berlin. Sitzungsber. d. Akad. d. W. (1911), p. 654.}

Jede Operation einer diskontinuierlichen Gruppe \(\mathfrak G\) erster oder zweiter Art kann in der Form \(T\cdot H\) dargestellt werden, wo \(T\) eine \emph{Translation}, \(H\) eine \emph{Rotation} um den Nullpunkt bezeichnet. \(T\) und \(H\) brauchen dabei aber nicht einzeln zu \(\mathfrak G\) zu gehören. Analytisch stellt sich die Operation als eine lineare nichthomogene Substitution
\[ y_i=p_i+\sum_{k=1}^{n}a_{ik}x_k\qquad(i=1,\ldots,n) \]
dar. Dabei entspricht die \emph{orthogonale} Matrix \((a_{ik})\) der Rotation \(H\), während \(T\) durch die Zahlen \(p_i\) bestimmt wird. Bei Ausdehnung auf das komplexe Gebiet treten an die Stelle der orthogonalen Matrizen \emph{unitäre}. Wenn das Koordinatensystem so gewählt werden kann, daß ein Teil der Variabeln \(y\), etwa \(y_1,\ldots,y_k\) \((0<k<n)\), sich durch die entsprechenden \(x\) allein homogen ausdrücken läßt, daß also in \emph{sämtlichen} Substitutionen der Gruppe die Größen \(p_i,a_{ir}\) \((i=1,\ldots,k;\ r=k+1,\ldots,n)\) verschwinden, so wird die Gruppe \emph{zerlegbar}, sonst \emph{unzerlegbar} genannt. Daß die Gruppe \emph{diskontinuierlich} sein soll, drückt sich analytisch in der Forderung aus, daß die absoluten Werte der Größen \(p_i\) und \(a_{ik}-e_{ik}\) \((i,k=1,\ldots,n;\ e_{ik}=1\) oder \(0\), je nachdem \(i=k\) oder \(i\neq k)\) in den sämtlichen Substitutionen der Gruppe, soweit sie nicht 0 sind, oberhalb einer festen positiven Größe liegen müssen. Mit der weiteren Forderung der \emph{Existenz eines endlichen Fundamentalbereichs} deckt sich die der \emph{Unzerlegbarkeit} der Gruppe. Die (von der Wahl des Anfangspunktes unabhängigen) Rotationen \(H\) bilden die zur Gruppe \(\mathfrak G\) gehörige \emph{Hilfsgruppe \(\mathfrak H\)}, die in \(\mathfrak G\) auftretenden Translationen stellen eine \emph{invariante Untergruppe \(\mathfrak T\)} dar. \(\mathfrak G:\mathfrak T\) ist zu \(\mathfrak H\) holoedrisch isomorph. Es gelten nun die fundamentalen Sätze:

\emph{Eine diskrete Bewegungsgruppe \(\mathfrak G\) mit endlichem Fundamentalbereich besitzt \(n\) unabhängige Translationen.} Es hat also bereits ihre Translationsgruppe \(\mathfrak T\) einen endlichen Fundamentalbereich. \emph{Ihre Hilfsgruppe \(\mathfrak G:\mathfrak T\) oder \(\mathfrak H\) ist endlich.}

\NFolio{16}{132}Eine weitere Einsicht in die Natur dieser Gruppen gewinnt man durch zweckmäßige Wahl des Koordinatensystems. Es bezeichne \(h\) die Ordnung von \(\mathfrak H\). Man kann zunächst durch passende Wahl des Anfangspunktes bewirken, daß bei der Darstellung der Operationen in der Form \(T\cdot H\) das \(h\)-fache jeder Translation \(T\) (also \(T^h\)) selbst in \(\mathfrak G\), also in \(\mathfrak T\) vorkommt. Sodann empfiehlt es sich, von der Forderung des orthogonalen Koordinatensystems abzugehen und Parallelkoordinaten einzuführen, indem man die Richtungen der Achsen mit den Richtungen von \(n\) die Gruppe \(\mathfrak T\) erzeugenden Translationen \(T_1,\ldots,T_n\) zusammenfallen läßt und als Maßeinheit in jeder Achse den \(h\)-ten Teil der durch die zugehörige Translation \(T_k\) bewirkten Verschiebung annimmt. Dadurch erreicht man, daß die linearen Substitutionen, welche die Gruppe \(\mathfrak G\) darstellen, \emph{ganzzahlig} werden. Die endliche Hilfsgruppe \(\mathfrak H\) wird also in linearen \emph{homogenen} ganzzahligen Substitutionen geschrieben. Nach einem Satze von C. Jordan gibt es zu jedem \(n\) nur \emph{endlich viele inäquivalente Gruppen} dieser Art.\footnote{C. Jordan, J. éc. polyt. 48 (1880). Andere Beweise gaben H. Minkowski, J. f. Math. 129 (1905), p. 220; L. Bieberbach, Über die Minkowskische Reduktion usw., Gött. Nachr. (1912).} Weiter aber läßt sich mittels einfacher Überlegungen zeigen, daß zu jeder solchen ganzzahligen Gruppe eine endliche Anzahl von Bewegungsgruppen gehört. Aus alledem folgt:

\emph{Die Anzahl der diskontinuierlichen Bewegungsgruppen mit endlichem Fundamentalbereich im \(R_n\) ist endlich.}

Dabei ist aber wohl zu beachten, daß zwei Gruppen als \emph{nicht verschieden} gelten, wenn sie durch eine lineare Substitution ineinander überführbar oder, geometrisch ausgedrückt, wenn sie \emph{affin} sind.\footnote{Diese schärfere Fassung bei Frobenius, während Bieberbach die Gruppen schon dann als gleich betrachtet, wenn sie isomorph sind.} (Wollte man nur \emph{kongruente} oder \emph{im geometrischen Sinne ähnliche} Gruppen als gleich gelten lassen, so würde bereits die Anzahl der Translationsgruppen unendlich sein.) --- Als ein für die \emph{Kristallographie} wichtiges Resultat ergibt sich aus diesen Untersuchungen, \emph{daß die und nur die endlichen Gruppen als Hilfsgruppen \(\mathfrak H\) auftreten, die in einem passenden Koordinatensystem rational dargestellt werden können}. Es sind dies für \(n=3\) eben die 32 \emph{kristallographischen} Gruppen, und es zeigt sich so, daß das \emph{Gesetz der rationalen Indizes} eine Folgeerscheinung der \emph{Strukturhypothese} ist.

\textbf{54. Weitere Ausführungen für den Fall des hyperbolischen \(H_n\).} In allen Fällen, in denen die diskrete Bewegungsgruppe (erster oder zweiter Art) \(\mathfrak G\) des \(H_n\) einen Fundamentalbereich \(F_0\) besitzt, der nur \NFolio{16}{133}von \emph{endlich} vielen Ebenen begrenzt wird, insbesondere also, wenn ein endlicher Fundamentalbereich existiert, kann \(\mathfrak G\) aus einer \emph{endlichen Anzahl erzeugender Operationen} abgeleitet werden, zwischen denen eine \emph{endliche Anzahl unabhängiger Relationen} besteht.\footnote{H. Poincaré, Acta math. 1 (1882), p. 1--62, und 3 (1883), p. 49--92.} Sind nämlich \(F_1,\ldots,F_m\) die zu \(F_0\) benachbarten Fundamentalbereiche, und bezeichnet \(\varphi_k\) die Operation, die \(F_0\) in \(F_k\) überführt, so stellen
\[\varphi_1,\ldots,\varphi_m \tag{44}\]
ein \emph{System erzeugender Operationen} dar. Dabei stimmen aber \(\varphi_1^{-1},\ldots,\varphi_m^{-1}\) bis auf die Reihenfolge mit \(\varphi_1,\ldots,\varphi_m\) überein. Man kann daher die Zahl der erzeugenden Operationen sofort auf \(\frac{m+\delta}{2}\) reduzieren, wenn \(\delta\) unter den Operationen (44) zu sich selbst reziprok sind. Ist ferner \(\mathfrak a\) ein \((n-2)\)-dimensionales Begrenzungselement von \(F_0\), also im Falle \(n=2\) eine Ecke, im Falle \(n=3\) eine Kante von \(F_0\), so ordnen sich die an \(\mathfrak a\) gelegenen Fundamentalbereiche zu einem Zyklus
\[ F_0=F'_0,F'_1,F'_2,\ldots,F'_{p-1},F'_p=F'_0 \]
an. Ist dann \(\sigma_k\) die Operation, die \(F_0\) in \(F'_k\) überführt, so ist \(\sigma_k\sigma_{k+1}^{-1}\) eine Operation aus der Reihe (44), und es ist, wenn \(\sigma_k\sigma_{k+1}^{-1}=\varphi_{r_{k+1}}\) gesetzt wird,
\[ \varphi_{r_1}\cdot\varphi_{r_2}\cdots\varphi_{r_p}=1. \]
Ist \(m'\) die Anzahl der \((n-2)\)-dimensionalen Begrenzungselemente von \(F_0\) (also \(m'\leq\frac{m(m-1)}{2}\)), so erhält man \(m'\) solche Relationen; und \emph{jede zwischen den erzeugenden Operationen (44) bestehende Relation läßt sich aus diesen ableiten.}

Das alles gilt in gleicher Weise für Gruppen erster und zweiter Art. Es sei jetzt vorausgesetzt, daß \(\mathfrak G\) nur \emph{Bewegungen} enthält. Bezeichnet dann \(\alpha_k\) die Fläche, in der \(F_0\) und \(F_k\) aneinander grenzen, so entspricht jedem reziproken Paar \(\varphi_r,\varphi_s=\varphi_r^{-1}\) aus (44) ein \emph{kongruentes Flächenpaar} \(\alpha_r,\alpha_s\); die Bewegung \(\varphi_s\) führt \(\alpha_r\) in \(\alpha_s\) über. Aus dem Innern von \(F_0\) betrachtet, erscheinen \(\alpha_r\) und \(\alpha_s\) symmetrisch aufeinander abgebildet. Hierdurch werden die Punkte der Begrenzung von \(F_0\) paarweise aufeinander bezogen. Es ordnen sich ferner die \((n-2)\)-dimensionalen Begrenzungselemente von \(F_0\) in \emph{Zyklen von äquivalenten} an. So geht aus dem oben mit \(\mathfrak a\) bezeichneten Element ein Zyklus
\[\mathfrak a=\mathfrak a_0,\mathfrak a_1,\ldots,\mathfrak a_{p-1},\mathfrak a_p=\mathfrak a_0 \tag{45}\]
hervor, wobei \(\mathfrak a_k\) durch \(\varphi_{r_{k+1}}\) in \(\mathfrak a_{k+1}\) übergeführt wird. Die Elemente (45) brauchen nicht alle verschieden zu sein. Ist \(\mathfrak a_q\) das erste schon \NFolio{16}{134}vorher dagewesene, so ist \(\mathfrak a_q=\mathfrak a_0\) und allgemein \(\mathfrak a_{q+k}=\mathfrak a_k\). Die ganze Zahl \(r=\frac{p}{q}\) gibt an, wieviele Operationen von \(\mathfrak G\) das Element \(\mathfrak a\) unverändert lassen. Die inneren Flächenwinkel von \(F_0\), welche an den Kanten \(\mathfrak a_0,\mathfrak a_1,\ldots,\mathfrak a_{q-1}\) gelegen sind, betragen zusammen \(\frac{2\pi}{r}\).

Von größter Wichtigkeit ist es, daß die in dieser Weise abgeleiteten Eigenschaften eines Fundamentalbereichs einer Bewegungsgruppe ihn als solchen \emph{vollständig charakterisieren}. D. h., liegt ein von endlich vielen Ebenen begrenztes konvexes Gebiet \(F_0\) vor, dessen Grenzflächen aufeinander paarweise kongruent bezogen sind, während die \((n-2)\)-dimensionalen Begrenzungselemente in Zyklen kongruenter zerfallen, und zwar so, daß, wenn \(\mathfrak a,\mathfrak a'\) zu demselben Zyklus gehören und \(\alpha\) die eine durch \(\mathfrak a\) gehende Grenzfläche ist, durch eine Bewegung \(\mathfrak a\) mit \(\mathfrak a'\) und zugleich \(\alpha\) mit der kongruenten Grenzfläche zur Deckung gebracht werden kann, und beträgt die Summe der Flächenwinkel an den Elementen jedes einzelnen Zyklus einen aliquoten Teil von \(2\pi\), so stellt \(F_0\) den \emph{Fundamentalbereich einer diskreten Bewegungsgruppe} dar.\footnote{Unter anderem ergibt sich hieraus, daß im \(H_3\) die im engeren Sinne regulären Raumeinteilungen möglich sind, die in Nr. 50 unter 8. bis 11. bezeichnet wurden; ebenso im \(H_2\) die Möglichkeit der Einteilung in reguläre \(p\)-Ecke, deren \(q\) in jeder Ecke zusammenstoßen, für \(\frac1p+\frac1q<\frac12\). Dies wurde bereits von V. Schlegel a. a. O. behauptet, aber nicht bewiesen.}

\emph{Zu einer diskontinuierlichen Bewegungsgruppe gehört eine im Sinne der Analysis situs vollkommen bestimmte Mannigfaltigkeit \(\mathfrak M\)}, die man dadurch erhält, daß man äquivalente Punkte nicht als verschieden betrachtet. Man kann sich \(\mathfrak M\) dadurch realisiert denken, daß man einen Fundamentalbereich \(F_0\) durch Dehnung und Biegung so deformiert, daß je zwei zugeordnete Punkte seiner Begrenzung zusammenfallen. Insbesondere wird für \(n=2\) \(\mathfrak M\) eine Fläche, der ein bestimmtes Geschlecht, das „\emph{Geschlecht der Gruppe}“, zukommt.\footnote{Bis hierher gilt alles für den Euklidischen \(R_n\) wie für \(H_n\).}

Die Untersuchungen im \(H_n\) lassen sich der Anschauung näher bringen durch \emph{Abbildung des \(H_n\) auf das Innere einer im Euklidischen \(R_n\) gelegenen Fläche \(\Phi\) zweiten Grades von elliptischer Krümmung}, der \emph{Fundamentalfläche}, deren Gleichung man in der Form
\[ \sum_{k=1}^{n}\frac{x_k^2}{a_k^2}=1 \]
annehmen kann, insbesondere auf das Innere einer \emph{Kugel}. Dabei kann man nach F. Klein so verfahren, daß jeder Ebene von \(H_n\) eine die Fläche \(\Phi\) schneidende \emph{Ebene} entspricht, soweit sie innerhalb \(\Phi\) verläuft\NFolio{16}{135}. Den \emph{Bewegungen} und \emph{symmetrischen Operationen} von \(H_n\) entsprechen dabei die \emph{Kollineationen, welche \(\Phi\) in sich überführen}; insbesondere stellt jede involutorische Kollineation, welche die Punkte einer \(\Phi\) schneidenden Ebene festhält, eine Spiegelung an dieser Ebene dar. Nimmt man für \(\Phi\) eine Kugel, so kann man nach H. Poincaré auch so verfahren, daß die Ebenen von \(H_n\) als die zu \(\Phi\) \emph{orthogonalen Kugeln}, soweit sie innerhalb \(\Phi\) verlaufen, erscheinen. Hier erscheinen die Deckoperationen als diejenigen \emph{Kreisverwandtschaften} (Transformationen, welche Kreise in Kreise überführen\footnote{A. F. Möbius, Leipz. Kgl. Sächs. Ges. d. W. 2 (1855), p. 529 = Werke 2, p. 243.}), welche \(\Phi\) in sich überführen. Der Spiegelung an einer Ebene entspricht die Transformation nach reziproken Radien an der zugehörigen Orthogonalkugel. Hat die Kleinsche Abbildung den Vorzug, daß Ebenen sich wieder als Ebenen darstellen, so werden dafür bei der Poincaréschen die \emph{Winkel in natürlicher Größe wiedergegeben}. Wird \(H_n\) durch Hinzunahme \emph{unendlich ferner} Punkte (die den Parallelstrahlenbündeln entsprechen) erweitert, so gehen diese bei der Abbildung in die Punkte der Fundamentalkugel \(\Phi\) über. Der Fundamentalbereich einer Gruppe \(\mathfrak G\) von \(H_n\) erscheint daher, wenn er sich ins Unendliche erstreckt, bei der Abbildung außer von ebenen bzw. Orthogonalkugelstücken noch von Stücken der Fläche \(\Phi\) begrenzt oder reicht wenigstens bis an diese heran.

Man kann mit \(H_n\) beide Abbildungen auf das Innere der Kugel \(\Phi\), deren Mittelpunkt und Radius wir jetzt mit \(O\) und \(\varrho\) bezeichnen, gleichzeitig vornehmen, und zwar so, daß jedem unendlich fernen Punkt von \(H_n\) beidemal derselbe Punkt auf \(\Phi\) entspricht. Sind dann \(P_1,P_2\) die einem beliebigen Punkte \(P\) von \(H_n\) in der Abbildung nach Klein bzw. Poincaré entsprechenden Punkte, und wird \(OP_1=r_1,\ OP_2=r_2\) gesetzt, so liegen \(P_1\) und \(P_2\) auf demselben von \(O\) ausgehenden Halbstrahl, und es wird
\[r_2=\frac{\varrho}{r_1}\left(\varrho-\sqrt{\varrho^2-r_1^2}\right), \qquad r_1=\frac{2r_2\varrho^2}{r_2^2+\varrho^2}. \tag{45\Sic{16-38}}\]
Beschränkt man sich nicht auf das Innere von \(\Phi\), so wird, wie auch aus (45) ersichtlich, die Beziehung zwischen \(P_1\) und \(P_2\) \emph{ein-zweideutig}. Jedem \(P_1\) im Innern von \(\Phi\) entsprechen zwei Punkte \(P_2\) zu beiden Seiten von \(\Phi\), die durch die zu \(\Phi\) gehörige Transformation nach reziproken Radien miteinander vertauscht werden. Den Punkten \(P_1\) des \emph{Außenraumes} entsprechen aber \emph{imaginäre} Punkte \(P_2\).\footnote{Der Zusammenhang zwischen \(P_1\) und \(P_2\) läßt sich durch geometrische Konstruktion im \(R_{n+1}\) übersichtlich veranschaulichen, s. W. Dyck, Leipz. Ber. d. Kgl. Sächs. Ges. d. W. (1883), p. 61.}

\NFolio{16}{136}Als \emph{Drehungsgruppen} \(\mathfrak D_n\) des \(H_n\) bezeichnet F. Klein\footnote{Automorphe Funkt. I, p. 164.} allgemein solche (diskontinuierliche) Gruppen des \(H_n\), denen bei der Abbildung eine Gruppe mit festem Punkte \(P_0\) entspricht, mag dieser innerhalb, auf oder außerhalb \(\Phi\) liegen. Dem zu \(P_0\) gehörigen Strahlenbündel entspricht in \(H\)\Sic{16-39} im ersten Fall ein gewöhnliches Strahlenbündel, in den beiden andern Fällen ein solches mit ideellem (im zweiten Falle unendlich fernem) Schnittpunkt. Diejenigen (\((n-1)\)-dimensionalen) Flächen, welche das Bündel zu Normalen haben, gehen bei den Operationen von \(\mathfrak D_n\) in sich über. Es sind dies im ersten Falle Kugeln \(S_{n-1}\), im zweiten Flächen mit der Maßgeometrie eines Euklidischen \(R_{n-1}\) (Lobatschefskijs Grenzkugeln), im dritten Flächen mit der Maßgeometrie eines \(H_{n-1}\) (Flächen konstanten Abstandes von einer Ebene des \(H_n\), die selbst zu ihnen gehört). Entsprechend erweisen sich die \emph{speziellen} Gruppen \(\mathfrak D_n\) des \(H_n\) in ihrer Gesamtheit äquivalent mit den \emph{sämtlichen} Gruppen eines \(S_{n-1},R_{n-1}\) und \(H_{n-1}\).

Den historischen Ausgangspunkt für die Betrachtungen der diskontinuierlichen Gruppen des hyperbolischen Raumes bildeten bei Poincaré \emph{funktionentheoretische} Untersuchungen.\footnote{Wegen dieser historischen Entwicklung und des Anteils, den insbesondere Poincaré und Klein daran haben, ist auf II B 4 (R. Fricke) zu verweisen.} Betrachtet man im Falle des \(H_2\) die Ebene des Fundamentalkreises \(\Phi\) als \emph{Ebene der komplexen Zahlen} \(z=x+yi\), so stellen sich die Bewegungen bei Poincares\Sic{16-40} Abbildung als \emph{linear gebrochene Substitutionen} \(z'=\frac{\alpha z+\beta}{\gamma z+\delta}\) dar. Nimmt man für \(\Phi\) die reelle Achse, so entsprechen den sämtlichen Bewegungen die sämtlichen Substitutionen mit reellen Koeffizienten und positiver Determinante. Die symmetrischen Operationen erhält man, indem man noch die Substitution \(z'=-\bar z\) hinzunimmt. --- Wählt man im Falle des \(H_3\) die \emph{Fundamentalkugel} \(\Phi\) zur Trägerin der komplexen Werte \(z\), so stellt sich die Transformation, welche die Fläche \(\Phi\) bei einer Bewegung von \(H_3\) erfährt, als eine Substitution \(z'=\frac{\alpha z+\beta}{\gamma z+\delta}\) dar, und umgekehrt entspricht \emph{jeder} solchen \emph{Substitution mit beliebigen komplexen Koeffizienten} eine bestimmte \emph{Bewegung} von \(H_3\).

Die Transformationen, welche \(\Phi\) selbst erfährt, sind aber nicht mehr Bewegungen im Sinne einer der Maßgeometrien, und dasselbe gilt, wenn man nach F. Klein die Bewegungen von \(H_3\) oder \(H_n\) durch \emph{Kollineationen} darstellt, für den \emph{Außenraum} von \(\Phi\), falls man diesen an den Kollineationen teilnehmen läßt. Bei der Betrachtung von Gruppen solcher Transformationen erweist es sich als notwendig, \emph{eigentliche}\NFolio{16}{137} und \emph{uneigentliche Diskontinuität} zu unterscheiden.\footnote{Auf die Notwendigkeit einer solchen Unterscheidung hat F. Klein, Math. Ann. 21 (1883), p. 176, hingewiesen. H. Poincaré hat sodann die Begriffe \emph{eigentlich} und \emph{uneigentlich diskontinuierlich} formuliert, Acta math. 3 (1883), p. 57.} Die Gruppe \(\mathfrak G\) heißt \emph{diskontinuierlich} (eigentlich oder uneigentlich), wenn sie (in dem in Nr. 51 angegebenen Sinne) keine infinitesimalen Operationen enthält\footnote{\emph{Analytisch} stellt sich die Bedingung der Diskontinuität, wenn man die Kollineationen durch Matrizen \((a_{ik})\) von der Determinante \(\pm1\) bezeichnet, wieder so dar: Es müssen alle in allen Matrizen vorkommenden \(|a_{ik}-e_{ik}|\), soweit sie nicht 0 sind, oberhalb einer festen positiven Größe liegen.}, sie heißt \emph{eigentlich diskontinuierlich} in einem Punkte \(P\), wenn dieser nicht Häufungsstelle äquivalenter Punkte ist. Eine \(\Phi\) in sich überführende Kollineationsgruppe \(\mathfrak G\) kann in den drei Gebieten: \emph{innerhalb, auf} und \emph{außerhalb} \(\Phi\) betrachtet werden. Ist sie in einem dieser Gebiete diskontinuierlich, so auch in den beiden andern; und zwar ist sie dann im \emph{Innern} von \(\Phi\) \emph{überall eigentlich diskontinuierlich}. Hier, wo \(\mathfrak G\) als Bewegungsgruppe eines \(H_n\) gedeutet werden kann, decken sich die Begriffe \emph{diskontinuierlich} und \emph{eigentlich diskontinuierlich}. Dagegen braucht die diskontinuierliche Gruppe \(\mathfrak G\) auf und außerhalb \(\Phi\) nicht eigentlich diskontinuierlich zu sein.

Es sei jetzt \(M\) die Menge aller derjenigen Punkte \emph{auf} \(\Phi\) oder auch \emph{außerhalb} \(\Phi\), in denen die Gruppe \(\mathfrak G\) \emph{eigentlich} diskontinuierlich ist. Vorausgesetzt, daß diese Menge \(M\) überhaupt existiert, so besteht sie nur aus \emph{inneren} Punkten, d. h. zu jedem Punkte aus \(M\) gibt es eine Umgebung, die ganz zu \(M\) gehört. Es braucht aber \(M\) kein zusammenhängendes Gebiet zu sein, in dem man von jedem Punkte zu jedem andern auf einer kontinuierlichen Linie gelangen kann. Im allgemeinen wird vielmehr \(M\) in eine endliche oder (abzählbar) unendliche Anzahl solcher Gebiete
\[G_1,G_2,\ldots \tag{46}\]
zerfallen. Dabei ist die Begrenzung eines solchen Gebietes im allgemeinen \emph{keine analytische} Mannigfaltigkeit. Durch eine Operation aus \(\mathfrak G\) wird ein Gebiet \(G_1\) entweder in sich selbst oder in ein anderes aus der Reihe (46) übergeführt. Man erhält so ein System von Gebieten, die mit \(G_1\) äquivalent sind. Ist \(\mathfrak G_1\) diejenige Untergruppe von \(\mathfrak G\), deren Operationen \(G_1\) in sich überführen, so läßt sich \(G_1\) in Fundamentalbereiche zerlegen, von denen keiner im Innern äquivalente Punkte enthält, und die durch die Operationen von \(\mathfrak G_1\) alle miteinander permutiert werden. Hiermit hat man auch in jedem zu \(G_1\) äquivalenten Gebiete eine entsprechende Einteilung, in welche die Einteilung von \(G_1\) durch eine Operation aus \(\mathfrak G\) übergeführt wird. Es gilt also hier \NFolio{16}{138}wieder etwas Ähnliches wie für den Innenraum von \(\Phi\), nur daß dieser eben ein \emph{einziges} Gebiet \(G\) und dieses \emph{nur sich selbst äquivalent} ist. Diese Verhältnisse wurden von F. Klein a. a. O. angedeutet; W. Dyck hat die verschiedenen Möglichkeiten in der bereits zitierten Arbeit durch einzelne Beispiele illustriert.

\textbf{55. Verschiedenartige Untersuchungen.} Die Einteilung einer Euklidischen oder hyperbolischen Ebene erweist sich, wenn man nur die Gruppierung ihrer Ecken, Kanten und Flächen ins Auge faßt, als ein (im allgemeinen) \emph{unendlicher polyedrischer Komplex von vollkommenem Zusammenhange}. Solcher Komplexe bedient sich W. Dyck, um eine abstrakte Gruppe von Operationen (I A 6 (H. Burkhardt), Nr. 15) darzustellen.\footnote{Gruppentheoretische Studien, Math. Ann. 20 (1882), p. 1--44; 22 (1883), p. 70.} Er setzt voraus, daß die Gruppe aus einer endlichen Anzahl erzeugender Operationen ableitbar ist, zwischen denen nur eine endliche Anzahl unabhängiger Relationen besteht. Bei den von ihm benützten polyedrischen Komplexen ist jede Fläche nur mit endlich vielen Elementen inzident, die also ein Polygon bilden, während in einer Ecke (im allgemeinen) unendlich viele Flächen zusammenstoßen. Er zeigt, wie man zu jeder abstrakten Gruppe einen derartigen Komplex \(\mathfrak C\) finden kann, dessen Isomorphismengruppe eine zu \(\mathfrak G\) einstufig isomorphe Untergruppe \(\mathfrak G'\) besitzt von solcher Beschaffenheit, daß jede Fläche \(\alpha\) in jede andere \(\beta\) durch eine bestimmte Operation aus \(\mathfrak G'\) übergeführt wird.

Unter den geschlossenen\footnote{\emph{Geschlossen} bedeutet nur, daß durch jede Kante \emph{zwei} Flächen gehen.} unendlichen, vollkommen zusammenhängenden polyedrischen Komplexen sind diejenigen besonders bemerkenswert, bei denen jedes Element nur mit endlich vielen inzidiert. Solche allein sollen jetzt in Betracht gezogen werden. Unter ihnen sind, was den Zusammenhang betrifft, diejenigen besonders einfach, welche durch jedes Polygon zerstückt werden (\emph{Komplexe vom Geschlecht 0}). Unter diesen sind wieder am einfachsten solche, bei denen bei jeder solchen Zerfällung der eine Teilkomplex \emph{endlich} ist (wie z. B. bei den Einteilungen der Euklidischen oder hyperbolischen Ebene). Diese mögen Komplexe \emph{erster Ordnung} genannt werden, während ein Komplex vom Geschlecht 0 von \emph{\(r\)-ter Ordnung} heißen soll, wenn in ihm \(r-1\), aber nicht \(r\) sich selbst und einander nicht schneidende Polygone existieren, die ihn in lauter \emph{unendliche} Teilkomplexe zerfällen. --- In anderer Beziehung bemerkenswert sind diejenigen Komplexe, bei denen die Anzahl der Flächen an jeder Ecke, ebenso die Anzahl der Ecken auf jeder Fläche dieselbe ist. Für den Eberhardschen Erweiterungsprozeß\NFolio{16}{139} (Nr. 35) sind die unendlichen \emph{Hexagonoide}\footnote{Morphologie, § 18--21. A. Schönflies, Gött. Nachr. (1894), p. 316.} von Wichtigkeit, \emph{Komplexe vom Geschlecht 0 mit lauter dreiflächigen Ecken und sechseckigen Flächen}. Die Einteilung der Euklidischen Ebene in reguläre Sechsecke repräsentiert ein solches Hexagonoid \emph{erster} Ordnung, und zwar das einzige. Aus ihm lassen sich Hexagonoide \emph{zweiter} Ordnung (zylinderartige) in folgender Weise ableiten. Man nehme in der Ebene der regulären Sechseckteilung ein Parallelkoordinatensystem so an, daß die Punkte mit ganzzahligen Koordinaten mit den Sechseckmitten zusammenfallen. Es seien ferner \(a,b\) zwei ganze Zahlen, deren eine \(=0\) sein kann, und für die \(a^2+b^2\geq4\) ist. Setzt man fest, daß zwei Punkte \(x,y\) und \(x',y'\) als nicht verschieden gelten sollen, wenn zwei Beziehungen von der Form
\[ x'=x+ka,\qquad y'=y+kb \]
bestehen, wo \(k\) eine ganze Zahl ist, so hat man aus der Ebene eine zylinderartige Mannigfaltigkeit gemacht. Dabei geht das Hexagonoid erster Ordnung in ein solches zweiter Ordnung über. Eberhard hat gezeigt, daß eine zu einem Elementarpolygon (Nr. 35) gehörige Einschaltungsfläche ein Stück eines auf diese Weise erhaltenen Hexagonoids zweiter Ordnung ist, und damit auch gezeigt, wie man erkennen kann, ob ein gegebenes Kantenpolygon eines konvexen Dreikantspolyeders Elementarpolygon ist.

J. Steiner\footnote{J. f. Math. 1 (1826), p. 349.} behandelt die Teilung des Raumes durch beliebige Ebenen und Kugeln. Maßgebend ist dabei allein die Frage nach der größtmöglichen Anzahl der Teile bei gegebener Anzahl der teilenden Elemente. Soweit es sich um Teilung durch Ebenen handelt, wurden diese Untersuchungen durch V. Eberhard\footnote{J. f. Math. 106 (1890), p. 89.} weitergeführt. Die Zahl der Teile, in die der projektive Raum durch \(n\) Ebenen von allgemeiner Lage zerlegt wird, ist stets \(\frac16n(n^2-3n+8)\). Es handelt sich weiter darum, die verschiedenen möglichen Systeme zu charakterisieren. Als gleich gelten hierbei zwei Ebenensysteme, wenn sie unter Wahrung der Allgemeinheit kontinuierlich ineinander überführbar sind.

\begin{center} (Abgeschlossen am 31. August 1916.) \end{center}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{17}{1927}{\texorpdfstring{Über isoperimetrische Probleme bei konvexen Polyedern I}{Über isoperimetrische Probleme bei konvexen Polyedern I}}
\PaperTitle{Über isoperimetrische Probleme bei konvexen Polyedern.}\SourceLine{Journal für die reine und angewandte Mathematik 158 (1927), 129--153} \begin{center} Von Ernst Steinitz in Kiel. \end{center}

\section*{§ 1.}

\NFolio{17}{129}Im 24. Bande dieses Journals hat J. Steiner zwei Aufsätze veröffentlicht, in denen er eine Fülle von Problemen der Maxima und Minima bei ebenen, sphärischen und räumlichen Figuren in Fortsetzung weit zurückliegender Untersuchungen Lhuiliers behandelt\footnote{Steiner, Werke 2, S. 177--308. Lhuilier, „De relatione mutua capacitatis et terminorum figurarum“ (Varsaviae 1782).}. Einen breiten Raum nehmen dabei die \Example{42}isoperimetrischen Probleme ein, bei denen aus einer Klasse von Figuren diejenige gesucht wird, die bei gegebenem Volumen \(V\) die kleinste Oberfläche, bzw. bei gegebener Oberfläche \(F\) das größte Volumen besitzt. Der Ausdruck
\[ \varkappa=\frac{F^3}{V^2}, \]
der eine bloße Zahl ist und bei ähnlichen Figuren denselben Wert hat, wird für die gesuchte zum Minimum.

Um uns bequem ausdrücken zu können, wollen wir von zwei Figuren diejenige, für welche \(\varkappa\) den kleineren Wert hat, die „\emph{bessere}“ nennen. In diesem Sinne ist dann die Kugel die beste Figur überhaupt. Für den Beweis dieser lange vermuteten Tatsache haben Lhuilier und Steiner bedeutende Ansätze gegeben. Vollständig geführt wurde er erst durch spätere Untersuchungen von Schwarz, Minkowski u. a.

Während das isoperimetrische Problem bei Polygonen mit dem Satze, daß das reguläre \(n\)-Eck oder \(n\)-Seit zugleich das beste ist (d. h. bei gegebenem Umfange die größte Fläche hat), erledigt ist, gestalten sich die entsprechenden Aufgaben im Raume mannigfaltiger und begegnen großen Schwierigkeiten. Die Untersuchungen sind auch über die ersten Anfänge noch nicht hinausgekommen\footnote{Vgl. die Einleitung der ersten oben zitierten Steinerschen Abhandlung.}. Zunächst erhalten wir \emph{zwei} Aufgaben, indem wir entweder zu gegebener \emph{Flächen-} oder \emph{Eckenanzahl} das beste Polyeder zu bestimmen suchen. Aber die Einteilung der Polyeder allein nach der Flächen- oder Eckenzahl ist eine zu äußerliche. Schon Euler hat in richtiger Erkenntnis des \emph{topologischen} Einteilungsprinzips die Polyeder nach \emph{Typen} unterschieden, und demgemäß hat Steiner das isoperimetrische Problem formuliert: \emph{Unter allen Polyedern eines Typus das beste zu finden.} Das ist so zu verstehen: Denken wir uns die Ecken eines Polyeders irgendwie bezeichnet, und schreiben wir die einzelnen das Polyeder begrenzenden Polygone auf, indem wir ihre Ecken in ihrer zyklischen Folge notieren. Wir erhalten \NFolio{17}{130}so eine schematische Darstellung des Polyeders oder genauer Polyeder\emph{typus}. Alle Polyeder nämlich, die bei geeigneter Bezeichnung der Ecken dasselbe Schema liefern, gelten als \emph{isomorph} oder \emph{von gleichem Typus}. So stellt
\[A_1A_2,\ldots,A_n;\quad SA_1A_2;\quad SA_2A_3;\ldots;\quad SA_{n-1}A_n;\quad SA_nA_1 \tag{1}\]
das Schema einer \emph{\(n\)-seitigen Pyramide} mit der Grundfläche \(A_1A_2,\ldots,A_n\) und der Spitze \(S\) dar. Für diesen Typus wurde das isoperimetrische Problem bereits von Lhuilier gelöst. Die beste \(n\)-seitige Pyramide ist durch drei Eigenschaften charakterisiert: 1. ihre Grundfläche ist ein reguläres \(n\)-Eck; 2. die Verbindungsgerade der Spitze \(S\) mit der Mitte \(M\) der Grundfläche steht auf dieser senkrecht; 3. die von \(S\) ausgehende Höhe einer Seitenfläche verhält sich zum Radius des der Grundfläche einbeschriebenen Kreises wie \(3:1\). Die dritte Bedingung läßt sich auch durch eine der folgenden, von Steiner angegebenen, ersetzen: 3a. die Grundfläche ist der vierte Teil der gesamten Oberfläche; oder 3b. die einbeschriebene Kugel berührt die Flächen in ihren Schwerpunkten. --- Der Fall \(n=3\) liefert den Satz, \emph{daß unter den Tetraedern das reguläre das beste ist.}

Außer \emph{Pyramiden} behandeln Lhuilier und Steiner noch \emph{Doppelpyramiden} und \emph{Prismen} (diese an erster Stelle). Eine Doppelpyramide entsteht durch Zusammenfügen zweier einfacher Pyramiden mit gemeinsamer Grundfläche. Ist diese ein \(n\)-Eck, so setzt sich die Oberfläche der Doppelpyramide aus \(2n\) Dreiecken zusammen; wir erhalten das Schema
\[\begin{aligned} &SA_1A_2;\ SA_2A_3;\ldots;\ SA_nA_1;\\ &S'A_1A_2;\ S'A_2A_3;\ldots;\ S'A_nA_1, \end{aligned} \tag{2}\]
wo \(S,S'\) die Spitzen der beiden einfachen Pyramiden sind. Als Schema des \(n\)-seitigen Prismas erhalten wir
\[\begin{aligned} &A_1A_2,\ldots,A_n;\quad B_1B_2,\ldots,B_n;\\ &A_1A_2B_2B_1;\quad A_2A_3B_3B_2;\ldots;\quad A_nA_1B_1B_n, \end{aligned} \tag{3}\]
wobei die beiden zuerst angegebenen Flächen die Grundflächen, die übrigen die Seitenflächen sind. Man erkennt leicht, daß die durch (2) und (3) bezeichneten Typen zueinander \emph{dual} sind. --- Man erhält nun die beste Doppelpyramide mit \(2n\) Dreiecken, indem man von einer Pyramide ausgeht, welche die beiden oben angegebenen Eigenschaften 1. und 2. der besten Pyramide hat, während die von der Spitze ausgehende Höhe des Seitendreiecks zum Radius des der Grundfläche einbeschriebenen Kreises im Verhältnis \(\sqrt3:1\) steht, und zu dieser Pyramide ihr bezüglich der Grundfläche genommenes Spiegelbild hinzufügt. Das beste \(n\)-seitige Prisma aber ist dadurch charakterisiert, daß es reguläre Grundflächen, dazu senkrechte Seitenflächen hat und einer Kugel umbeschrieben ist.

Zu diesen Resultaten war bereits Lhuilier gelangt. \emph{Doch ist damit, im Gegensatz zum Pyramidenfall, das isoperimetrische Problem im Sinne Steiners noch nicht erledigt,} weil nämlich „Doppelpyramide“ und „Prisma“ keine Bezeichnungen für \emph{Typen} sind. Denn ein Polyeder vom \emph{Typus der Doppelpyramide} mit \(2n\) Dreiecken, ein Polyeder also, das dem Schema (2) entspricht, ist, wenn \(n>3\), im allgemeinen selbst keine Doppelpyramide; es ist nur dann eine solche, wenn die mit \(A_1,\ldots,A_n\) bezeichneten Ecken alle in derselben Ebene liegen. Ebensowenig braucht ein Polyeder vom \emph{Typus des \(n\)-seitigen Prismas} (\(n\geq3\)) selbst ein Prisma zu sein. Schneiden wir z. B. von einem Tetraeder \(A_1A_2A_3S\) durch eine \NFolio{17}{131}Ebene, welche die Kanten \(SA_1,SA_2,SA_3\) in den Punkten \(B_1,B_2,B_3\) trifft, das Tetraeder \(B_1B_2B_3S\) weg, so entspricht das zurückbleibende Pentaeder dem Schema (3) für \(n=3\), ist also vom Typus des dreiseitigen Prismas, ohne selbst ein solches zu sein.

Steiner hat nun einen wesentlichen Fortschritt über Lhuilier hinaus erzielt, indem er zeigte, daß die beste Doppelpyramide mit \(2n\) Dreiecken zugleich das beste unter allen isomorphen Polyedern ist. \emph{Damit war also das isoperimetrische Problem für die Doppelpyramidentypen gelöst.} --- Der Fall \(n=4\) liefert den Satz, \emph{daß das reguläre Oktaeder unter allen isomorphen Polyedern das beste ist.}

Unter diesen Umständen lag die Vermutung nahe, daß auch das beste \(n\)-seitige \emph{Prisma} innerhalb des gesamten Typus das \Example{9}beste Polyeder sein möchte. Steiner hat diese Vermutung ausgesprochen, ohne in einem einzigen Falle über ihre Richtigkeit entscheiden zu können. Wir kommen auf diese Frage weiter unten (§ 5) zurück.

Noch auf einen Umstand hat Steiner nachdrücklich hingewiesen, daß nämlich bei Pyramiden, Doppelpyramiden und Prismen allemal das beste Polyeder einer Kugel umbeschrieben ist, und zwar so, daß jede Fläche in ihrem Schwerpunkt berührt wird. Er stellt hiernach die Frage: \emph{Hat bei jedem Typus konvexer Polyeder das beste Polyeder die Eigenschaft, eine einbeschriebene Kugel zu besitzen, welche die Flächen in ihren Schwerpunkten berührt?}

\section*{§ 2.}

Um später darauf verweisen zu können, stellen wir hier die Werte des Ausdrucks
\[ \varkappa=\frac{F^3}{V^2} \]
für eine Reihe von Körpern zusammen. Es mögen \(A_n,B_n,C_n\) die Werte von \(\varkappa\) für das beste Polyeder im Bereiche 1) der \(n\)-seitigen Pyramiden, 2) der \(n\)-seitigen Prismen, 3) der Doppelpyramiden mit \(2n\) Dreiecken sein (\(n\geq3\)). Durch elementare Rechnung erhält man die Formeln:
\[ A_n=72n\operatorname{tg}\frac{\pi}{n},\qquad B_n=54n\operatorname{tg}\frac{\pi}{n},\qquad C_n=27\sqrt3\cdot n\operatorname{tg}\frac{\pi}{n}. \]
Da \(\sin u\cdot\cos u-u\) für positives \(u\) stets negativ,
\[ \frac{d}{dx}\left(x\operatorname{tg}\frac{\pi}{x}\right) =\frac{\sin\frac{\pi}{x}\cdot\cos\frac{\pi}{x}-\frac{\pi}{x}} {\cos^2\frac{\pi}{x}} \]
und
\[ \lim_{x\to\infty}x\operatorname{tg}\frac{\pi}{x}=\pi \]
ist, so nähern sich \(A_n,B_n,C_n\) mit wachsendem \(n\) ständig abnehmend ihren Grenzwerten
\[ A_\infty=72\pi,\qquad B_\infty=54\pi,\qquad C_\infty=27\sqrt3\pi. \]
\NFolio{17}{132}Diese selbst stellen die Werte von \(\varkappa\) für den \emph{besten Kegel, Zylinder} und \emph{Doppelkegel} dar.

\(A_3,B_4,C_4\) sind die Werte von \(\varkappa\) beim \emph{regulären Tetraeder, Hexaeder} und \emph{Oktaeder}. Beim \emph{regulären Dodekaeder} und \emph{Ikosaeder} erhalten wir für \(\varkappa\) die Werte
\[ D=540\frac{\sqrt{10-2\sqrt5}(\sqrt5-1)}{(\sqrt5+1)^2} \qquad\text{und}\qquad J=270\sqrt3(7-3\sqrt5). \]
Die \emph{Kugel} endlich liefert den kleinsten Wert von \(\varkappa\), nämlich
\[ K=36\pi. \]
Als besonders bemerkenswert sei die Gleichung
\[B_3\Sic{17-1}=C_4=108\sqrt3 \tag{4}\]
hervorgehoben.

Die numerische, bis zur zweiten Dezimalstelle durchgeführte Berechnung ergibt die folgenden, nach absteigender Größe geordneten Werte:
\[ \begin{array}{llll} A_3=374{,}12. & A_4=288. & B_3=280{,}59. & A_5=261{,}55.\\ A_6=249{,}41. & C_3=243. & A_7=242{,}71. & A_\infty=226{,}19.\\ B_4=216. & B_6=C_4=187{,}06. & B_{12}=173{,}63. & B_{13}=173{,}02.\\ B_{33}=170{,}16. & B_{34}=170{,}11. & B_{48}=169{,}89. & C_5=169{,}88.\\ B_{49}=169{,}87. & B_\infty=169{,}64. & C_6=162. & C_{13}=150{,}19.\\ D=149{,}86. & C_{14}=149{,}78. & C_\infty=146{,}92. & J=136{,}46.\\ &&K=113{,}10.& \end{array} \]

\section*{§ 3.}

In einer im 2. Bd. der Math. Annalen erschienenen Abhandlung hat L. Lindelöf ein Resultat abgeleitet, das sowohl von ihm selbst wie von anderen als Beantwortung der am Ende von § 1 angegebenen, von Steiner aufgeworfenen Frage angesehen worden ist. Dies trifft nicht ganz zu; denn die Steinersche Fragestellung betrifft die \emph{Polyeder eines und desselben Typus}. Lindelöf aber zieht alle (konvexen) \emph{Polyeder einer bestimmten \emph{Flächenzahl} \(n\)} in Betracht. Sein Satz lautet:

„\emph{Von allen konvexen Polyedern mit derselben Anzahl \(n\) von Flächen hat dasjenige, welches bei gegebener Oberfläche das größte Volumen besitzt, die Eigenschaft, einer Kugel in der Weise umbeschrieben zu sein, daß jede Fläche von der Kugel in ihrem Schwerpunkt berührt wird.}“

Was Lindelöf tatsächlich beweist, ist, daß das Differential des Ausdrucks
\[ \varkappa=\frac{F^3}{V^2},\qquad \text{d. i.}\qquad d\varkappa=\frac{F^2}{V^3}(3V\,dF-2F\,dV), \]
falls die Flächen willkürlich veränderlich sind\footnote{Man hat hierbei \(\varkappa\) als Funktion von \(3n\) unabhängigen Parametern aufzufassen. Als solche kann man die Koeffizienten in den Gleichungen \(a_i x+b_i y+c_i z=1\ (i=1,\ldots,n)\) der Flächen wählen. Nimmt man ein anderes System \(p_1,\ldots,p_{3n}\), so müssen für die in Betracht kommenden Wertsysteme die \(a_i,b_i,c_i\) eindeutige Funktionen der \(p\) sein und die Funktionaldeterminante \(\dfrac{\partial(a_1,\ldots,c_n)}{\partial(p_1,\ldots,p_{3n})}\) muß \(\ne0\) sein.}, nur dann verschwinden kann, wenn das Polyeder die eben bezeichnete Eigenschaft besitzt, wenn es, wie wir \NFolio{17}{133}kurz sagen wollen, der \emph{Lindelöfschen Bedingung} genügt. Zu diesem Resultat gelangt Lindelöf in zwei Schritten:

Er betrachtet zuerst die Flächen nur als parallel verschiebbar und zeigt, daß unter diesen Umständen für das Verschwinden des Differentials \(d\varkappa\) notwendig und hinreichend ist, daß das Polyeder einer Kugel umbeschrieben ist. Zweitens wird gezeigt, daß wenn die Polyederebenen als Tangentialebenen einer festen Kugel sonst aber willkürlich veränderlich angenommen werden, das Verschwinden des Differentials \(d\varkappa\) erfordert, daß die Berührung in den Schwerpunkten stattfindet\footnote{Auch hier ist die Bedingung hinreichend. Die Bedingung \(d\varkappa=0\) und die Lindelöfsche Bedingung sind also bei unabhängig veränderlichen Flächen völlig gleichwertig.}. Hieraus folgt natürlich, daß das beste (konvexe) Polyeder von gegebener Flächenzahl die Lindelöfsche Bedingung erfüllen muß, falls ein solches bestes Polyeder überhaupt existiert. Auf die \emph{Existenzfragen} ist Lindelöf nicht weiter eingegangen.

Minkowski hat auf einem ganz andern Wege denjenigen Teil der Lindelöfschen Untersuchungen, der sich auf konvexe Polyeder mit parallel verschiebbaren Grenzebenen bezieht, nochmals behandelt und zwar so, daß zugleich auch der Existenzbeweis geführt wird. Sind ein konvexes Polyeder \(\mathfrak P\) und eine Kugel \(\mathfrak K\) gegeben, so ist klar, daß ein bestimmtes Polyeder \(\mathfrak P_1\) existiert, dessen Ebenen denen von \(\mathfrak P\) parallel sind (wobei die innern Normalen entsprechender Ebenen von \(\mathfrak P\) und \(\mathfrak P_1\) gleichgerichtet sein sollen) und die Kugel \(\mathfrak K\) berühren. Minkowski zeigt nun direkt, daß \(\mathfrak P_1\) besser als \(\mathfrak P\) ist, falls nicht schon \(\mathfrak P\) einer Kugel umbeschrieben ist, in welchem Falle natürlich \(\mathfrak P\) und \(\mathfrak P_1\) ähnlich, also auch von gleicher Güte sind. --- Auch für den zweiten Teil der Lindelöfschen Untersuchungen ist es nicht schwer, den fehlenden Existenzbeweis nachzuholen. Wir kommen später auf diese Angelegenheit noch einmal zurück.

Da das Verschwinden des Differentials nur eine \emph{notwendige} Bedingung für den Eintritt eines Extremums gibt, \emph{so stellt auch die Lindelöfsche Bedingung nur eine für das beste Polyeder von gegebener Flächenanzahl notwendige Bedingung dar.} Auf der Verkennung dieser Tatsache beruhen die Bemerkungen, die E. Hess zum Lindelöfschen Satze gemacht hat\footnote{Marburger Sitzungsber. 1880, S. 55.}. Die besten Polyeder, die wir im Bereiche der Pyramiden, Doppelpyramiden und Prismen antreffen, genügen alle der Lindelöfschen Bedingung. Unter ihnen haben aber immer je 2 oder 3 die gleiche Flächenzahl \(m\), nämlich im Falle eines ungeraden \(m\) ein Prisma und eine Pyramide, im Falle eines geraden \(m\) ein Prisma, eine Pyramide und eine Doppelpyramide. Hierin glaubt Hess einen Widerspruch zum Wortlaut des Lindelöfschen Satzes zu erkennen und hält die Anbringung einer Korrektur für erforderlich:

„Bei der Fassung dieses Satzes hat zwar Lindelöf die beschränkende Bestimmung, daß die zu vergleichenden konvexen Polyeder von derselben Zahl der Seitenflächen, auch die gleiche Anordnung und Beschaffenheit dieser Seitenflächen darbieten müssen, nicht hinzugefügt; doch ist dieser notwendige Zusatz nach den vorhergehenden Betrachtungen und zufolge des geführten Beweises beinahe selbstverständlich.“

\NFolio{17}{134}Indessen ist der Lindelöfsche Satz vollkommen richtig; der Zusatz, den Hess für notwendig hält, ist nicht nur überflüssig, sondern gibt sogar einen falschen Satz. Der Widerspruch, den Hess bemerken will, ist nicht vorhanden; denn Lindelöfs Satz will ja gar nicht besagen, daß ein Polyeder, das die angegebene Eigenschaft hat, das beste unter allen von gleicher Flächenzahl sei, es braucht auch nicht, wie Hess annimmt, das beste unter den Polyedern vom selben \emph{Typus} zu sein, wie wir weiter unten (§ 5 ff.) sehen werden. Natürlich ist es auch nicht statthaft, aus dem Lindelöfschen Satze Schlüsse auf die \emph{regulären Polyeder} zu ziehen. Es liegt ja nach den Erfahrungen aus der ebenen Geometrie und beim Tetraeder der Gedanke sehr nahe, es möchte jedes reguläre Polyeder unter den Polyedern gleicher Flächenzahl das beste sein. Allein eine nähere Betrachtung läßt leicht erkennen, daß für eine solche Vermutung keine Grundlage besteht. Man könnte zunächst mit gleichem Rechte dieselbe Vermutung bezüglich der Polyeder von gleicher Eckenzahl hegen; sie würde sich allerdings sehr bald als falsch erweisen. Die Anordnung der regulären Polyeder nach abnehmenden Werten von \(\varkappa\) stimmt mit der Anordnung nach zunehmender Flächenzahl überein. Die Anzahlen der Ecken bei dieser Anordnung werden dagegen 4, 8, 6, 20, 12. Es gibt also Polyeder mit nur 6 Ecken und daher natürlich auch solche mit 8 Ecken, die besser sind als der Würfel. Aber weiter lehrt die Gleichung (4), daß auch nicht jedes reguläre Polyeder besser ist als jedes andere von gleicher Flächenzahl; denn diese Gleichung zeigt uns, \emph{daß es zum wenigsten ein 8-flächiges Polyeder gibt, das bei gleicher Oberfläche auch dasselbe Volumen wie das reguläre Oktaeder hat, nämlich dar\Sic{17-2} beste 6-seitige Prisma}\footnote{Übrigens gibt es auch 8-Flache die besser als das reguläre Oktaeder sind.}. Diese von E. Hess hervorgehobene Tatsache dürfte auch Steiner bekannt und der Anlaß dazu gewesen sein, daß er nur annimmt, es seien \emph{reguläres Polyeder,\Sic{17-3} Dodekaeder} und \emph{Ikosaeder} die \emph{besten Polyeder innerhalb ihrer Typen}\footnote{Werke 2, S. 295.}. Für einen Beweis dieser Annahme ist auch nicht einmal ein schwacher Ansatz vorhanden, und da nach den Erfahrungen auf diesem Gebiete größte Zurückhaltung im Aussprechen von Vermutungen zu empfehlen ist, müssen wir diese Frage, insbesondere soweit sie Dodekaeder und Ikosaeder betrifft, als noch gänzlich ungeklärt bezeichnen.

\section*{§ 4.}

Wir knüpfen in dieser Arbeit an verschiedene Steinersche Vermutungen (s. § 1) an. Zunächst soll die bezüglich der Prismen zu stellende Frage behandelt werden: „Ist das beste \(n\)-seitige Prisma zugleich das beste Polyeder innerhalb seines Typus?“ Es trifft dies, wie bei anderer Gelegenheit ausgeführt werden soll, im Falle \(n=3\) tatsächlich zu. Wie es sich in den Fällen \(n=4,5,6,7\) verhält, bleibt dahingestellt. Hier werden wir zeigen, daß die Steinersche Vermutung für jedes \(n\geq8\) unrichtig ist, daß es also für jedes \(n\geq8\) Polyeder vom Typus des \(n\)-seitigen Prismas gibt, die ein größeres Volumen besitzen als jedes \(n\)-seitige Prisma von gleicher Oberfläche\footnote{Damit ist nicht ausgeschlossen, daß für das beste \(n\)-seitige Prisma ein \emph{relatives} Minimum von \(\varkappa\) auch innerhalb des Typus eintritt. Wir haben hier überall nur das absolute Minimum im Auge.}. Die Fortsetzung dieses Artikels, die der nächste Band dieses Journals \NFolio{17}{135}bringen wird, behandelt zwei allgemeinere Probleme: erstens die Frage, ob innerhalb jedes Polyedertypus ein bestes Polyeder existieren muß, und zweitens, ob in allen Fällen, wo ein solches existiert, dieses stets der Lindelöfschen Bedingung genügt. Es wird gezeigt werden, daß beide Fragen zu verneinen sind\footnote{Die die Prismentypen betreffenden Tatsachen sind mir seit 11 Jahren bekannt und (ohne Beweis) bereits in meinem Enzyklopädieartikel III AB 12 Nr. 16 mitgeteilt. Die Erledigung der beiden zuletzt erwähnten allgemeineren Probleme ist mir aber erst kürzlich gelungen.}.

Wir haben schon oben auf die merkwürdige durch die Gleichung \(B_4=C_6\)\Sic{17-4} ausgedrückte Tatsache hingewiesen. Gerade diese hat mir die Steinersche Vermutung zuerst verdächtig gemacht. --- Betrachten wir ein reguläres Oktaeder mit den beiden Parallelflächen \(\alpha=PQR\), \(\beta=P'Q'R'\) (s. Fig. 1 u. 2), deren Abstand wir mit \(h\) bezeichnen. Jede zu den Flächen \(\alpha,\beta\) parallele und zwischen ihnen gelegene Ebene schneidet aus dem Oktaeder ein halbreguläres Sechseck aus. Nehmen wir zwei solche Ebenen \(\alpha',\beta'\) an, so ist der von ihnen begrenzte Teil des Oktaeders ein von zwei Sechsecken \(A_1,\ldots,A_6\), \(B_1,\ldots,B_6\) und sechs Vierecken \(A_1A_2B_2B_1,A_2A_3B_3B_2,\ldots,A_6A_1B_1B_6\) umschlossenes konvexes Polyeder, also ein Polyeder \(\mathfrak P\) vom Typus des sechsseitigen Prismas. Es mögen \(\alpha\) und \(\alpha'\), ebenso \(\beta\) und \(\beta'\) den Abstand \(\delta<h/2\) haben. Lassen wir, während das Oktaeder festgehalten wird, \(\delta\) sich verkleinern und Null werden, so geht das Polyeder \(\mathfrak P\) in das Oktaeder über und der zu \(\mathfrak P\) gehörige Wert von \(\varkappa\) in den Wert \(C_4\), so daß für hinlänglich kleines \(\delta\) \(\varkappa\) von \(C_4\) beliebig wenig verschieden ist. Wäre \(C_4\) nicht gleich \(B_6\), sondern auch nur um ein weniges kleiner, das Oktaeder also besser als das beste 6-seitige Prisma, so würde für hinlänglich kleines \(\delta\) auch \(\mathfrak P\) besser sein als dieses Prisma, und die Steinersche Annahme wäre bereits für den Fall \(n=6\) als unrichtig nachgewiesen. Nun ist zwar eben nicht \(C_4<B_6\), sondern \(C_4=B_6\), aber diese Betrachtungen lassen doch schon einen Weg erkennen, auf dem man erwarten kann, \emph{zunächst für den Fall eines geraden} \(n>6\) die Steinersche Annahme zu widerlegen.

\begin{center} \Fig{17-1}\qquad \Fig{17-2} \end{center}

Zu diesem Zweck werden wir gewisse sehr spezielle Polyeder betrachten, die wir „\emph{Antiprismen}“ nennen\footnote{Diese Bezeichnung ist wohl auch sonst üblich, wenn sie auch nicht immer genau im gleichen Sinne gebraucht wird.}. In einer Ebene \(\varepsilon\), die wir uns horizontal vorstellen wollen, liege das reguläre \(2m\)-Eck \(A_1B'_1A_2B'_2,\ldots,A_mB'_m\). \(\alpha=A_1,\ldots,A_m\), \NFolio{17}{136}\(\beta'=B'_1,\ldots,B'_m\) sind dann kongruente reguläre \(m\)-Ecke. Indem wir \(\beta'\) auf eine zu \(\varepsilon\) parallele Ebene \(\varepsilon'\) im Abstande \(h\) projizieren, erhalten wir in ihr ein kongruentes reguläres \(m\)-Eck \(\beta=B_1,\ldots,B_m\). \(\alpha\) und \(\beta\) begrenzen im Verein mit den \(2m\) Dreiecken
\[ A_1A_2B_1,\ B_1B_2A_2,\ A_2A_3B_2,\ B_2B_3A_3,\ldots,\ A_mA_1B_m,\ B_mB_1A_1 \]
ein konvexes Polyeder (s. Fig. 3). Dieses ist unser „\emph{Antiprisma}“ \(\mathfrak A_m\).

\begin{center} \Fig[\Sic{17-13}]{17-3} \end{center}

Es sei \(r\) der Radius des der Grundfläche \(\alpha\) umbeschriebenen Kreises. Durch \(h\) und \(r\) ist \(\mathfrak A_m\) nach Form und Größe bestimmt, durch das Verhältnis \(h:r\) bereits seiner Form nach; der Wert, den \(\varkappa\) für \(\mathfrak A_m\) annimmt, hängt also (außer vom \(m\)) nur von diesem Verhältnis ab. Er wird unendlich groß, sowohl wenn dieses Verhältnis unendlich klein, als auch wenn es unendlich groß wird; denn wenn wir bei festgehaltener Grundfläche \(h\) unendlich klein werden lassen, so wird das Volumen unendlich klein, während die Oberfläche \(F\) dem doppelten Inhalt der Grundfläche als Grenzwert zustrebt. Lassen wir dagegen \(h\) unendlich groß werden, so werden \(F\) und \(V\) von derselben Ordnung wie \(h\) unendlich groß, und daher wird \(\frac{F^3}{V^2}\) unendlich groß. Es wird also (wenigstens) einen Wert von \(\frac hr\) geben, für den \(\varkappa\) sein Minimum\footnote{\Sic{17-6}Daß tatsächlich nur ein Minimum auftritt zeigt die folgende Berechnung.} hat, das wir \(S_m\) nennen wollen; wir haben dann \emph{das beste Antiprisma} \(\mathfrak A_m\). Nehmen wir wieder parallel zu den Grundflächen \(\alpha,\beta\) und zwischen ihnen liegend zwei Ebenen \(\alpha',\beta'\) in einem Abstand \(\delta<h/2\) von \(\alpha\) bzw. \(\beta\) an, so ist der von ihnen begrenzte Teil des Antiprismas ein von zwei halbregulären \(2m\)-Ecken und \(2m\) gleichschenkligen Paralleltrapezen begrenztes Polyeder \(P\)\Sic{17-5}, das also mit einem \(2m\)-seitigen Prisma isomorph ist. Lassen wir \(\delta\) nach Null konvergieren, so geht \(\mathfrak P\) in \(\mathfrak A_m\) über. Hieraus folgt, daß es Polyeder vom Typus des \(2m\)-seitigen Prismas geben muß, für welche \(\varkappa\) dem Werte \(S_m\) beliebig nahe kommt.

Wir können unsere Erklärung des Antiprismas auch schon für \(m=2\) gelten lassen. An die Stelle der Grundflächen \(\alpha,\beta\) treten dann zwei gleichlange Strecken, die zueinander windschief und rechtwinklig sind und auf der Verbindungsgeraden ihrer Mitten senkrecht stehen; \(\mathfrak A_2\) wird ein von vier kongruenten gleichschenkligen Dreiecken begrenztes Tetraeder, das \emph{beste} \(\mathfrak A_2\) ein reguläres Tetraeder. Mithin \(S_2=A_3>B_4=B_{2\cdot2}\). Im Falle \(m=3\) wird \(\mathfrak A_3\) vom Typus des regulären Oktaeders; das \emph{beste} \(\mathfrak A_3\) ist selbst ein reguläres Oktaeder und mithin \(S_3=C_4=B_6=B_{2\cdot3}\). \emph{Im Falle \(m>3\) ist aber}, wie wir nachweisen werden, \(S_m<B_{2\cdot m}\). Damit wird auch die Existenz von Polyedern vom Typus des \(2m\)-seitigen Prismas erbracht sein, für welche \(\varkappa<B_{2\cdot m}\) ist; und das zu zeigen, ist ja unsere Aufgabe.

\section*{§ 6.}

\NFolio{17}{137}Um in die folgenden Rechnungen bequemer einzuführen, wollen wir hier eine kurze Ableitung für das beste \(n\)-seitige Prisma angeben. Es sei zunächst ein beliebiges \(n\)-seitiges Prisma gegeben. Ist es ein schiefes Prisma, so erfährt, wenn wir es durch ein gerades Prisma mit derselben Grundfläche und gleicher Höhe ersetzen, das Volumen keine Änderung, während der Mantel und somit auch die gesamte Oberfläche verkleinert wird. Hat das gerade Prisma keine reguläre Grundfläche, so ersetzen wir es durch ein gerades Prisma mit gleicher Höhe und inhaltsgleicher aber regulärer Grundfläche. Da hierbei der Umfang der Grundfläche verkleinert wird, so wird auch der Mantel sowie die gesamte Oberfläche verkleinert; das Volumen bleibt aber wieder unverändert. Es handelt sich also jetzt nur noch darum, unter allen geraden \(n\)-seitigen Prismen mit regulärer Grundfläche dasjenige mit dem Minimalwert von \(\varkappa\) zu ermitteln. Es sei \(\varrho\) der Radius des der Grundfläche einbeschriebenen Kreises, \(h\) die Höhe des Prismas. Dann wird die Kantenlänge der Grundfläche \(2\varrho\cdot\operatorname{tg}\frac{\pi}{n}\), ihr Umfang \(2n\cdot\varrho\operatorname{tg}\frac{\pi}{n}\), ihr Inhalt \(n\cdot\varrho^2\operatorname{tg}\frac{\pi}{n}\), die Oberfläche des Prismas
\[ \begin{aligned} F&=2n\cdot\varrho^2\operatorname{tg}\frac{\pi}{n} +2n\varrho\cdot h\operatorname{tg}\frac{\pi}{n}\\ &=2n\varrho(\varrho+h)\operatorname{tg}\frac{\pi}{n}, \end{aligned} \]
das Volumen
\[ V=n\varrho^2h\operatorname{tg}\frac{\pi}{n}. \]
Für \(\varkappa\) ergibt sich somit
\[ \begin{aligned} \varkappa &=8n\cdot\frac{(\varrho+h)^3}{\varrho\cdot h^2} \cdot\operatorname{tg}\frac{\pi}{n}\\ &=8n\cdot\frac{(1+\omega)^3}{\omega^2} \cdot\operatorname{tg}\frac{\pi}{n}, \end{aligned} \]
wo \(\frac h\varrho=\omega\) gesetzt wurde.

Es kommt darauf an, den Wert des Verhältnisses \(\omega\) so zu bestimmen, daß der Ausdruck \(\frac{(1+\omega)^3}{\omega^2}\) ein Minimum wird. Durch Differenzieren nach \(\omega\) erhalten wir
\[ \frac{(1+\omega)^2}{\omega^3}\cdot(\omega-2). \]
Die einzige positive Nullstelle dieser Ableitung ist \(\omega=2\), und da die Ableitung an dieser Stelle vom Negativen zum Positiven übergeht, so haben wir hier die Stelle des Minimums von \(\varkappa\). Dieses tritt also ein für \(\omega=2\), \(h=2\varrho\), d. h. wenn sich in das Prisma eine Kugel einbeschreiben läßt; und der Minimalwert von \(\varkappa\) wird
\[ 8n\cdot\frac{27}{4}\cdot\operatorname{tg}\frac{\pi}{n} =54n\operatorname{tg}\frac{\pi}{n}, \]
also gleich dem früher angegebenen Werte \(B_n\).

Wir betrachten jetzt ein Antiprisma \(\mathfrak A_m\).

Es sei \(r\) der Radius des seiner Grundfläche umbeschriebenen Kreises, \(\varrho\) der Radius des einbeschriebenen Kreises, \(s\) die Kante der Grundfläche, \(h'\) die bezüglich der Basis genommene Höhe in den begrenzenden gleichschenkligen Dreiecken, \(h\) die Höhe des Körpers \(\mathfrak A_m\). Dann ist\
\NFolio{17}{138}\[\left\{ \begin{aligned} \varrho&=r\cos\frac{\pi}{m},\\ h'&=\sqrt{(r-\varrho)^2+h^2} =\sqrt{r^2\left(1-\cos\frac{\pi}{m}\right)^2+h^2},\\ s&=2r\sin\frac{\pi}{m}. \end{aligned} \right. \tag{5}\]
Der Inhalt jeder Grundfläche wird
\[ \frac12m\varrho s=mr^2\sin\frac{\pi}{m}\cdot\cos\frac{\pi}{m}, \]
der Inhalt jedes begrenzenden Dreiecks
\[ \frac12sh'=r\sin\frac{\pi}{m} \sqrt{r^2\left(1-\cos\frac{\pi}{m}\right)^2+h^2}. \]

Für die Oberfläche \(F\) ergibt sich daher:
\[\begin{aligned} F=2m\cdot r\sin\frac{\pi}{m}\cdot\biggl( r\cos\frac{\pi}{m} +\sqrt{r^2\left(1-\cos\frac{\pi}{m}\right)^2+h^2}\biggr). \end{aligned} \tag{6}\]
Die zu den Grundflächen parallele Ebene in der Mitte zwischen den beiden Grundflächen schneidet aus \(\mathfrak A_m\) ein reguläres \(2m\)-Eck von der Kantenlänge \(\frac s2\) aus. Der Inhalt \(M\) dieser Fläche ist
\[ \begin{aligned} M&=2m\cdot\frac{s}{4}\cdot\frac{s}{4}\cdot \operatorname{ctg}\frac{\pi}{2m} =\frac12mr^2\sin^2\frac{\pi}{m}\cdot \operatorname{ctg}\frac{\pi}{2m}\\ &=\frac12mr^2\sin\frac{\pi}{m}\cdot\left(1+\cos\frac{\pi}{m}\right). \end{aligned} \]
Das Volumen \(V\) von \(\mathfrak A_m\) wird nach einem bekannten elementargeometrischen Satze erhalten, indem man zu \(4M\) die Inhalte der beiden Grundflächen hinzufügt und diese Summe mit \(\frac h6\) multipliziert. Man erhält daher
\[V=\frac13mr^2h\sin\frac{\pi}{m}\cdot\left(1+2\cos\frac{\pi}{m}\right). \tag{7}\]
Aus (6) und (7) folgt
\[\begin{aligned} \frac{F^3}{V^2} &=\frac{72m\sin\frac{\pi}{m}} {\left(1+2\cos\frac{\pi}{m}\right)^2}\\ &\quad\cdot \frac{\left(r\cos\frac{\pi}{m} +\sqrt{r^2\left(1-\cos\frac{\pi}{m}\right)^2+h^2}\right)^3} {rh^2} \end{aligned} \tag{8}\]
oder
\[\frac{F^3}{V^2} =\frac{72m\sin\frac{\pi}{m}} {\left(1+2\cos\frac{\pi}{m}\right)^2}\cdot Q, \tag{9}\]
wo
\[Q=\frac{\left(r\cos\frac{\pi}{m} +\sqrt{r^2\left(1-\cos\frac{\pi}{m}\right)^2+h^2}\right)^3} {rh^2} \tag{10}\]
gesetzt ist.

\NFolio{17}{139}Setzen wir noch zur Abkürzung
\[\cos\frac{\pi}{m}=u,\qquad u+\sqrt{(1-u)^2+\left(\frac{h}{r}\right)^2}=w, \tag{11}\]
so wird
\[ Q=\frac{w^3}{\left(\frac{h}{r}\right)^2},\qquad (w-u)^2=(1-u)^2+\left(\frac{h}{r}\right)^2, \]
\[\left(\frac{h}{r}\right)^2=w^2-2uw+2u-1, \tag{12}\]
also
\[Q=\frac{w^3}{w^2-2uw+2u-1}. \tag{13}\]
Der Wert von \(\frac{F^3}{V^2}\) hängt, wenn \(m\) und somit auch \(u=\cos\frac{\pi}{m}\) gegeben ist, nur von dem Verhältnis \(h:r\) ab, welches jeden positiven Wert haben kann. Lassen wir nun dieses Verhältnis alle positiven Werte wachsend durchlaufen, so durchläuft \(w\), wie die Gleichung (11) zeigt, ebenfalls wachsend alle Werte \(>1\). Unsere Aufgabe ist es, denjenigen Wert \(w>1\) zu bestimmen, für welchen \(Q\) und somit \(\frac{F^3}{V^2}\) ein Minimum wird. Durch Differenzieren der Gleichung (12)\Sic{17-7} erhalten wir
\[ \frac{dQ}{dw} =\frac{w^2(w^2-4uw+6u-3)}{(w^2-2uw+2u-1)^2}. \]
Die Nullstellen von \(w^2-4uw+6u-3\) sind
\[ w=2u\pm\sqrt{4u^2-6u+3}. \]
Da \(u=\cos\frac{\pi}{m}<1\) ist, wird, wie eine einfache Umrechnung zeigt,
\[ 2u-\sqrt{4u^2-6u+3}<1. \]
Diese Nullstelle, welche ein Maximum liefern würde, kommt daher gar nicht in Betracht. Die andere --- wir wollen sie \(v\) oder, wenn die Abhängigkeit von \(m\) hervorgehoben werden soll, \(v_m\) nennen --- liefert das gesuchte Minimum. Dieses tritt also ein, wenn \(w\) den Wert
\[v=2u+\sqrt{4u^2-6u+3} =2u+\sqrt{\left(2u-\frac32\right)^2+\frac34} \tag{14}\]
annimmt. Setzen wir diesen Wert anstelle von \(w\) in \(Q\) ein, so erhalten wir nach den Gleichungen (9) und (12)\Sic{17-7} für den gesuchten Minimalwert \(S_m\) von \(\frac{F^3}{V^2}\) den Ausdruck
\[S_m=72m\cdot\sin\frac{\pi}{m}\cdot \frac{v^3}{(1+2u)^2\cdot(v^2-2uv+2u-1)}. \tag{15}\]
Die Einführung der Größe \(v\) bietet den Vorteil, daß sich der in (15) auftretende Quotient als rationale Funktion von \(v\) allein darstellen läßt. Aus der Gleichung (14) folgt:
\[ (v-2u)^2=4u^2-6u+3, \]
\NFolio{17}{140}\[u=\frac{v^2-3}{4v-6}, \tag{16}\]
\[1+2u=\frac{v^2+2v-6}{2v-3}. \tag{17}\]
Aus (12) und (16) ergibt sich im Falle des besten \(\mathfrak A_m\):
\[\left(\frac{h}{r}\right)^2 =v^2-2uv+2u-1=\frac{v(v-1)^2}{2v-3}. \tag{18}\]
Aus (15), (17), (18) erhalten wir endlich für \(S_m\) den für die weiteren Untersuchungen brauchbarsten Ausdruck
\[\begin{aligned} S_m &=72m\sin\frac{\pi}{m}\cdot \frac{v^2(2v-3)^3}{(v^2+2v-6)^2(v-1)^2}\\ &=72m\sin\frac{\pi}{m}\cdot \frac{v^2(2v-3)^3} {\bigl[(v+1+\sqrt7)(v+1-\sqrt7)(v-1)\bigr]^2}. \end{aligned} \tag{19}\]
Will man \(S_m\) ganz allein als Funktion von \(v\) darstellen, so hat man
\[ \begin{aligned} \sin\frac{\pi}{m} &=\sqrt{1-u^2} =\sqrt{27-48v+22v^2-v^4}:(4v-6)\\ &=\sqrt{(v-1)(3-v)(v+2+\sqrt{13})(v+2-\sqrt{13})}:(4v-6) \end{aligned} \]
und schließlich
\[ m=\frac{\pi}{\operatorname{arc\,cos}u} =\frac{\pi}{\operatorname{arc\,cos}\dfrac{v^2-3}{4v-6}} \]
zu setzen.

Es empfiehlt sich aber, bei dem Ausdruck (19) stehen zu bleiben.

Es war \(u=\cos\frac{\pi}{m}\), wo \(m\) nur natürliche Werte annimmt. Sehen wir aber \(u\) für den Augenblick als eine unbeschränkte reelle Veränderliche an und betrachten \(v\) als durch die Gleichung (14), in der die Wurzel stets positiv genommen werden soll, definiert, so folgt Gleichung (16) und aus dieser
\[ \frac{du}{dv} =\frac{v^2-3v+3}{(2v-3)^2} =\frac{\left(v-\frac32\right)^2+\frac34}{(2v-3)^2}. \]
Man ersieht daraus, daß \(u\) und \(v\) eindeutige Funktionen voneinander sind, und daß zugleich mit der einen dieser Größen auch die andere wächst. Aus (14) und (16) folgt weiter
\[ \sqrt{4u^2-6u+3}=v-2u =\frac{2v^2-6v+6}{4v-6} =\frac{\left(v-\frac32\right)^2+\frac34}{2v-3}. \]
Da die Wurzel positiv ist, kann, wie die letzte Gleichung zeigt, \(v\) nur Werte \(>\frac32\) annehmen. Man sieht auch, daß wenn \(v\) alle Werte \(>\frac32\) durchläuft, \(u\) das ganze reelle Gebiet durchläuft. Nehmen wir wieder \(u=\cos\frac{\pi}{m}\) an, und lassen \NFolio{17}{141}wir \(m\) durch alle reellen Zahlen von 2 bis \(+\infty\) gehen, so geht \(u\) ständig wachsend von 0 bis 1, \(v\) ständig wachsend von \(\sqrt3\) bis 3. Insbesondere ergeben sich die folgenden zusammengehörigen Werte von \(m,u,v\):
\[\left\{ \begin{aligned} m&=\frac32, & u&=-\frac12, & v&=-1+\sqrt7,\\ m&=2, & u&=0, & v&=\sqrt3,\\ m&=3, & u&=\frac12, & v&=2,\\ m&=4, & u&=\frac12\sqrt2, & v&=\sqrt2+\sqrt{5-3\sqrt2},\\ m&=6, & u&=\frac12\sqrt3, & v&=\sqrt3+\sqrt{6-3\sqrt3},\\ m&=\infty, & u&=1, & v&=3. \end{aligned} \right. \tag{20}\]

\section*{§ 7.}

Der Wert \(-1+\sqrt7\), den \(v\) für \(m=\frac32\) annimmt, ist die größte Nullstelle im Nenner des Quotienten auf der rechten Seite der Gleichung (19). Wenn wir also diese Gleichung als Definition von \(S_m\) für beliebige reelle \(m\) ansehen, so hat \(S_m\) für jedes \(m>\frac32\) einen bestimmten endlichen Wert. Für \(m=2\) wird \(\sin\frac{\pi}{m}\) gleich \(\frac12\sqrt2\)\Sic{17-8}, und wenn wir den zugehörigen Wert \(v=\sqrt3\) in (19) einsetzen, erhalten wir
\[ S_2=216\sqrt3=72\cdot3\cdot\operatorname{tg}\frac{\pi}{3}=A_3, \]
was mit unserm frühern Ergebnis, wonach das beste \(\mathfrak A_2\) das reguläre Tetraeder ist, übereinstimmt.

Für \(m=3\) erhalten wir \(v=2\), \(\sin\frac{\pi}{m}=\sin\frac{\pi}{3} =\frac12\sqrt3\), und es wird
\[ S_3=108\sqrt3=B_6=C_4, \]
wie wir ebenfalls von früher her wissen.

Für \(m=\infty\) wird \(v=3\), und da \(\lim_{m\to\infty}m\sin\frac{\pi}{m}=\pi\) ist, so ergibt sich nach (19)
\[ S_\infty=72\pi\cdot\frac34=54\pi=B_\infty. \]

Um allgemein \(S_m\) mit \(B_{2m}\) vergleichen zu können, setzen wir in unserer Formel \(B_n=54n\operatorname{tg}\frac{\pi}{n}\), \(n=2m\), was
\[ B_{2m}=108m\operatorname{tg}\frac{\pi}{2m} =108m\frac{\sin\frac{\pi}{m}}{1+\cos\frac{\pi}{m}} \]
\NFolio{17}{142}ergibt, und führen wieder
\[ u=\cos\frac{\pi}{m},\qquad v=2u+\sqrt{4u^2-6u+3} \]
ein, wonach
\[ u=\frac{v^2-3}{4v-6},\qquad 1+u=\frac{v^2+4v-9}{4v-6}, \]
also
\[B_{2m}=108m\sin\frac{\pi}{m}\cdot \frac{2(2v-3)}{v^2+4v-9} \tag{21}\]
wird.

Hier hat \(v\) dieselbe Bedeutung wie in Gleichung (19). Aus (19) und (21) folgt jetzt:
\[ \frac{S_m}{B_{2m}} =\frac{v^2(2v-3)^2(v^2+4v-9)} {3(v^2+2v-6)^2(v-1)^2}=\frac ZN, \]
wo
\[ Z=v^2(2v-3)^2(v^2+4v-9), \qquad N=3(v^2+2v-6)^2(v-1)^2 \]
ist.

Für \(m=3\) und \(m=\infty\) --- oder, was dasselbe besagt --- für \(v=2\) und \(v=3\) müssen \(Z\) und \(N\) einander gleich sein. Das Polynom \(N-Z\) muß also die Linearfaktoren \((v-2)\) und \((v-3)\) enthalten.

In der Tat ergibt sich
\begin{align*} N-Z &=-v^6+2v^5+30v^4-156v^3+309v^2-288v+108\\ &=-(v-2)(v-3)(v^4+3v^3-21v^2+33v-18)\\ &=-(v-2)(v-3)\{(v-2)^4+11(v-2)^3+21(v-2)^2+17(v-2)+4\}. \end{align*}

Wie man aus dem letzten Ausdruck erkennt, ist \(N-Z\) für alle Werte von \(v\) zwischen 2 und 3 positiv. Diese Werte entsprechen aber den endlichen Werten \(m>3\). \emph{Mithin ist für jedes \(m>3\) \(Z<N\) und somit \(S_m<B_{2m}\)}, was zu beweisen war.

\section*{§ 8.}

\emph{Die Behauptung, daß für \(n\geq8\) das beste \(n\)-seitige Prisma nicht das beste Polyeder seines Typus ist, ist jetzt für gerades \(n\) bewiesen.} Wir können sie etwas anders formulieren: Bezeichnen wir mit \(\lambda_n\) \emph{die untere Grenze des Wertes von \(\varkappa\) im Bereiche der Polyeder vom Typus des \(n\)-seitigen Prismas}, so lautet die Behauptung:
\[\lambda_n<B_n\qquad(n\geq8). \tag{22}\]

Der Beweis für gerades \(n=2m\) wurde geführt, indem einerseits durch die Tatsache, daß das Antiprisma \(\mathfrak A_m\) einen Grenzfall eines Polyeders vom Typus des \(2m\)-seitigen Prismas darstellt, die Ungleichung
\[ \lambda_{2m}\leq S_m, \]
andrerseits durch unsere letzten Untersuchungen die Ungleichung
\[ S_m<B_{2m} \]
bewiesen wurde.

Berechnet man nun \(S_4\), indem man in (19)
\[ m=4\quad\hbox{und}\quad v=v_4=\sqrt2+\sqrt{5-3\sqrt2}=2{,}28448 \]
einsetzt, so erhält man
\[ S_4=173{,}40. \]
\NFolio{17}{143}Das ist in der Tat kleiner als \(B_8\). Unsere Tabelle auf S. 132 zeigt sogar, daß \(S_4\) in der Reihe der abnehmenden Werte \(B_k\) seinen Platz erst zwischen \(B_{12}\) und \(B_{13}\) einnimmt. Da allgemein \(\lambda_{2m}\leq S_m\) ist, so folgt \(\lambda_8\leq S_4<B_{12}\), d. h. es gibt Polyeder vom Typus des 8-seitigen Prismas, die besser sind als das beste 12-seitige Prisma. Dies zeigt uns an, wie man den Beweis von (22) auf ungerade \(n\) wird ausdehnen können.

Betrachten wir irgendein Polyeder \(\mathfrak P_n\) vom Typus des \(n\)-seitigen Prismas, für welches \(\varkappa<\lambda_n+\varepsilon\) ist, wo \(\varepsilon\) eine beliebig kleine positive Zahl bedeutet. \(\mathfrak P_n\) habe das Schema (3) (s. § 1). In den Kanten \(A_1A_2\), \(B_1B_2\) nehmen wir die festen Punkte \(A'_1,B'_1\), in der Kante \(A_nA_1\) den variablen Punkt \(A_{n+1}\) an, der von \(A_n\) nach \(A_1\) laufen soll (s. Figur 4).

\begin{center} \Fig{17-4} \end{center}

Die variable Verbindungsebene \(\xi\) der Punkte \(A'_1B'_1A_{n+1}\) schneidet die Gerade \(B_nB_1\) in einem Punkte \(B_{n+1}\), der, wenn \(A_{n+1}\) nahe genug an \(A_1\) herangerückt ist, sicher innerhalb der Kante \(B_nB_1\) liegt; sie begrenzt dann im Verein mit den übrigen Ebenen von \(\mathfrak P_n\) ein Polyeder \(\mathfrak P_{n+1}\) vom Typus des \((n+1)\)-seitigen Prismas. Wenn am Ende seiner Bewegung \(A_{n+1}\) in \(A_1\) anlangt, geht \(\mathfrak P_{n+1}\) in \(\mathfrak P_n\) über; der Wert, den \(\varkappa\) für \(\mathfrak P_{n+1}\) hat, ist daher, wenn \(A_{n+1}\) nahe genug an \(A_1\) liegt, ebenfalls \(<\lambda_n+\varepsilon\). Hieraus folgt, daß \(\lambda_{n+1}\leq\lambda_n\) ist, daß also die Folge der Werte \(\lambda_n\) jedenfalls nirgends zunehmen kann. Da andrerseits die \(B_n\) eine abnehmende Folge bilden, so ergibt sich aus der bewiesenen Ungleichung \(\lambda_8<B_{12}\), daß die Ungleichung (22) für \(n=8,9,10,11,12\) zutrifft.

Für \(m=6\) erhält man \(v=\sqrt3+\sqrt{6-3\sqrt3}=2{,}62863\), \(S_6=170{,}14\), also \(B_{33}>S_6>B_{34}\) (s. S. 132). Damit ergibt sich die Richtigkeit der Ungleichung (22) für die Werte der Zahl \(n\) bis \(n=34\). --- Die Ungleichung wird allgemein bewiesen sein, wenn gezeigt ist, daß \(S_m<B_{2m+1}\) \((m\geq4)\) ist.

\section*{§ 9.}

Wir wollen zunächst zeigen, daß der Wert \(S_m\), den wir wieder durch die Gleichung (19) oder (15) für alle reellen \(m\) definieren, und der, wie wir sahen, für alle \(m>\frac32\) endlich und positiv, für \(m=\frac32\) unendlich, für \(m=\infty\) gleich \(54\pi\) ist, wenn \(m\) von \(\frac32\) aufwärts bis \(+\infty\) geht, monoton abnimmt.

Zu diesem Zweck nehmen wir mit dem durch (15) gegebenen Ausdruck eine Umformung vor. Da \(u=\cos\frac{\pi}{m}\) ist, erhalten wir nach (17)
\[ (1+2u)^2=(1+2u)^{\frac12}\cdot(1+2u)^{\frac32} =\left(1+2\cos\frac{\pi}{m}\right)^{\frac12}\cdot\left(\frac{v^2+2v-6}{2v-3}\right)^{\frac32}. \]
\NFolio{17}{144}Unter Benutzung dieser Gleichung und der Gleichung (18) gewinnen wir aus (15) für \(S_m\) den Ausdruck:
\[\begin{aligned} S_m &=\frac{72m\sin\frac{\pi}{m}} {\left(1+2\cos\frac{\pi}{m}\right)^{\frac12}} \cdot \frac{v^2(2v-3)^{\frac52}} {(v-1)^2(v^2+2v-6)^{\frac32}}\\ &=X\cdot Y, \end{aligned} \tag{23}\]
wo
\[X=\frac{72m\sin\frac{\pi}{m}} {\left(1+2\cos\frac{\pi}{m}\right)^{\frac12}}, \qquad Y=\frac{v^2(2v-3)^{\frac52}} {(v-1)^2(v^2+2v-6)^{\frac32}} \tag{24}\]
ist. Für \(m=\frac32\) wird \(\cos\frac{\pi}{m}=-\frac12\), \(v=-1+\sqrt7\); \(X\) und \(Y\) werden hier unendlich, weil \(\left(1+2\cos\frac{\pi}{m}\right)\) und \((v^2+2v-6)\) verschwinden. Sonst aber sind \(X\) und \(Y\) in dem von uns betrachteten Gebiet überall endlich und positiv. Wir wollen zeigen, daß jeder dieser beiden Ausdrücke monoton abnimmt.

Wir führen den Beweis erst für \(Y\). Während \(m\) von \(\frac32\) bis \(+\infty\) geht, wächst \(v\) monoton von \(-1+\sqrt7\) bis 3. Es genügt daher, zu zeigen, daß in diesem Intervalle \(\frac{d\log Y}{dv}\) negativ ist. Aus (24) ergibt sich
\[\begin{aligned} \frac{d\log Y}{dv} &=\frac2v+\frac5{2v-3}-\frac2{v-1} -\frac{3(v+1)}{v^2+2v-6}\\ &=\frac{-v^4+10v^3-36v^2+57v-36} {v(2v-3)(v-1)(v^2+2v-6)}. \end{aligned} \tag{25}\]
Der Nenner ist für \(v>-1+\sqrt7\) positiv; es ist also zu zeigen, daß der Zähler in unserm Intervalle negativ ist. Dieser ist
\[ F(v)=-v^4+10v^3-36v^2+57v-36=(v-3)G(v), \]
wobei
\[ G(v)=-v^3+7v^2-15v+12 \]
ist. Durch Differenzieren erhält man
\[ G'(v)=-3v^2+14v-15=-3\left(v-\frac53\right)(v-3). \]
Von den beiden Nullstellen \(\frac53\) und 3 von \(G'(v)\) liefert die erste ein Minimum, die zweite ein Maximum von \(G(v)\). Da aber an der Stelle des Minimums \(G(v)=G\left(\frac53\right)=\frac{49}{27}>0\) ist, so ist \(G(v)\) bis zur Stelle des Maximums, also bis \(v=3\) (und noch darüber hinaus) positiv, mithin \(F(v)=(v-3)G(v)\) für \(v<3\) und somit in unserm Intervall überall negativ.

\NFolio{17}{145}Wir kommen zu \(X\). Setzen wir
\[ \frac{\pi}{m}=z, \]
so wird
\[ X=\frac{72\pi\sin z}{z(1+2\cos z)^{\frac12}}. \]
Indem \(m\) von \(\frac32\) aufwärts bis \(+\infty\) läuft, geht \(z\) abnehmend von \(\frac23\pi\) nach 0. Wir haben zu zeigen, daß \(X\) mit \(z\) zugleich abnimmt, und zeigen dies, indem wir nachweisen, daß \(\frac{d\log X}{dz}\) positiv ist.

Es ist
\[\begin{aligned} \frac{d\log X}{dz} &=\frac{\cos z}{\sin z}-\frac1z +\frac{\sin z}{1+2\cos z}\\ &=\frac{\psi(z)}{z\cdot\sin z\cdot(1+2\cos z)}, \end{aligned} \tag{26}\]
wo
\[ \psi(z)=z\cdot\cos z\cdot(1+2\cos z)-\sin z\cdot(1+2\cos z)+z\sin^2z \]
ist. Weiter ergibt sich
\[ \psi(0)=0,\qquad \psi'(z)=\sin z\cdot[3\sin z-z(1+2\cos z)]=\sin z\cdot\varphi(z). \]
Dabei ist
\[ \varphi(z)=3\sin z-z(1+2\cos z), \]
\[ \varphi'(z)=\cos z+2z\sin z-1 =2\left(z\sin z-2\sin^2\frac z2\right). \]
Da im Innern des für \(z\) in Betracht kommenden Intervalls 0 bis \(\frac23\pi\) überall \(z>\sin z>\sin\frac z2>0\) ist, so ist \(\varphi'(z)\) daselbst positiv, \(\varphi(z)\) nimmt also zu. Hieraus und weil \(\varphi(0)=0\) ist, folgt, daß auch \(\varphi(z)\) in dem Intervall \(>0\) ist und daß dasselbe für \(\sin z\cdot\varphi(z)=\psi'(z)\) gilt. Mithin nimmt auch \(\psi(z)\) in diesem Intervall zu, und aus \(\psi(z)=0\)\Sic{17-9} folgt, daß \(\psi(z)\) daselbst positiv ist. Die Gleichung (26) zeigt jetzt, da der Nenner \(z\cdot\sin z\cdot(1+2\cos z)\) positiv ist, daß \(X\) mit wachsendem \(z\) zu-, also mit wachsendem \(m\) abnimmt. --- Damit ist der Beweis für das monotone Abnehmen von \(S_m\) bei wachsendem \(m\) erbracht.

Da der Ausdruck
\[ B_n=54n\cdot\operatorname{tg}\frac{\pi}{n}, \]
wenn \(n\) von 2 bis \(+\infty\) läuft, ebenfalls monoton abnehmend von \(+\infty\) bis \(54\pi\) geht, so werden je ein \(m>\frac32\) und ein \(n>2\), die durch die Beziehung
\[ B_n=S_m \]
miteinander verknüpft sind, einander eindeutig entsprechen.

\section*{§ 10.}

\NFolio{17}{146}Um nun die Ungleichung (22) auch für jeden Fall eines ungeraden \(n>8\) zu beweisen, geben wir der Gleichung (19) die Form
\[S_m=54m\cdot\sin\frac{\pi}{m}\cdot R, \tag{27}\]
wo
\[R=\frac43\cdot \frac{v^2(2v-3)^3}{(v^2+2v-6)^2(v-1)^2} \tag{27a}\]
ist. Substituieren wir
\[3-v=t, \tag{28}\]
so wird
\[R=\frac{972-2592t+2700t^2-1368t^3+336t^4-32t^5} {972-2700t+2955t^2-1608t^3+450t^4-60t^5+3t^6}. \tag{29}\]
Entwickelt man diesen Ausdruck nach steigenden Potenzen von \(t\), so werden die beiden ersten Glieder der Entwicklung \(1+\frac19t\), und man erhält
\[R=1+\frac19t+\frac{Z_1}{N_1}t^2, \tag{30}\]
wobei (nach Erweiterung mit 3)
\[ \begin{aligned} Z_1&=135-265t+194t^2-66t^3+11t^4-t^5,\\ N_1&=2916-8100t+8865t^2-4824t^3+1350t^4-180t^5+9t^6 \end{aligned} \]
ist. Daraus ergibt sich weiter
\begin{align*} 2N_1-9Z_1 &=4617-13815t+15984t^2-9054t^3+2601t^4-351t^5+18t^6\\ &=9(1-t)\cdot[28+132(1-t)+200(1-t)^2+124(1-t)^3\\ &\hspace{6em}+27(1-t)^4+2(1-t)^5]. \end{align*}
Da für \(v\), wenn wir \(m\geq3\) nehmen, nur das Intervall 2 bis 3, also für \(t\) das Intervall 0 bis 1 in Frage kommt, so ist, wie der letzte Ausdruck zeigt, \(2N_1-9Z_1>0\), also
\[ \frac{Z_1}{N_1}<\frac29, \]
mithin nach (30) und (27)
\[S_m\leq54m\cdot\sin\frac{\pi}{m}\cdot\left(1+\frac19t+\frac29t^2\right). \tag{31}\]
Nun war \(v=2u+\sqrt{4u^2-6u+3}\), \(u=\cos\frac{\pi}{m}\). Setzen wir also wieder \(\frac{\pi}{m}=z\), so wird nach (29)\Sic{17-10}
\[\begin{aligned} t=3-v &=3-2\cos z-\sqrt{4\cos^2z-6\cos z+3}\\ &=1+2(1-\cos z)-\sqrt{1+(1-\cos z)[6-4(1+\cos z)]}\\ &=1+4\sin^2\frac z2 -\sqrt{1+4\sin^2\frac z2\cdot\left(3-4\cos^2\frac z2\right)}\\ &=1+4\sin^2\frac z2 -\sqrt{1+4\sin^2\frac z2\cdot\left(-1+4\sin^2\frac z2\right)} \end{aligned} \tag{32}\]
\NFolio{17}{147}\[ \begin{aligned} &=1+4\sin^2\frac z2 -\sqrt{1-4\sin^2\frac z2+16\sin^4\frac z2}\\ &\leq1+4\sin^2\frac z2 -\sqrt{1-4\sin^2\frac z2+4\sin^4\frac z2}\\ &=1+4\sin^2\frac z2-\left(1-2\sin^2\frac z2\right)\\ &=6\sin^2\frac z2\leq\frac32z^2. \end{aligned} \]
Also
\[t\leq\frac32z^2\qquad\left(z=\frac{\pi}{m},\ m\geq3\right). \tag{33}\]
Ferner ist
\[ 54m\sin\frac{\pi}{m}=54\pi\frac{\sin z}{z} \leq54\pi\cdot\left(1-\frac{z^2}{3!}+\frac{z^4}{5!}\right). \]
Aus dieser Ungleichung und den Ungleichungen (31) und (33) ergibt sich jetzt
\begin{align*} S_m &\leq54\pi\left(1-\frac{z^2}{6}+\frac{z^4}{120}\right) \left(1+\frac{z^2}{6}+\frac{z^4}{2}\right)\\ &=54\pi\left(1+\frac{173}{360}z^4-\frac{59}{720}z^6 +\frac{z^8}{240}\right)\\ &\leq54\pi\left(1+\frac12z^4\right), \end{align*}
also
\[S_m\leq54\pi\left(1+\frac12\left(\frac{\pi}{m}\right)^4\right). \tag{34}\]
Für \(B_n\) erhalten wir
\[ B_n=54n\cdot\operatorname{tg}\frac{\pi}{n} =54\pi\cdot\frac{\operatorname{tg}x}{x}, \]
wenn \(\frac{\pi}{n}=x\) gesetzt wird.

Da für \(n\) nur Werte \(>2\) in Betracht kommen, so haben wir
\[ \frac{\operatorname{tg}x}{x} =1+\frac13x^2+\frac2{15}x^4+\frac{17}{315}x^6+\cdots. \]
Die in der Reihe auftretenden Koeffizienten sind bekanntlich positiv; es ist also
\[ \frac{\operatorname{tg}x}{x}\geq1+\frac13x^2, \]
\[B_n\geq54\pi\cdot\left(1+\frac13\left(\frac{\pi}{n}\right)^2\right). \tag{35}\]
Aus (34) und (35) ergibt sich, daß wenn \(S_m=B_n\) sein soll,
\[ \frac13\left(\frac{\pi}{n}\right)^2 <\frac12\left(\frac{\pi}{m}\right)^4, \]
d. h. \(n>\frac1\pi\cdot\sqrt{\frac23}\,m^2>\left(\frac m2\right)^2\) oder
\NFolio{17}{148}\[m<2\sqrt n \tag{36}\]
sein muss. Es sei jetzt \(n\geq18\) eine ganze Zahl, \(n=2k\) oder \(n=2k+1\), je nachdem \(n\) gerade oder ungerade ist; \(\lambda_n\) habe die frühere Bedeutung. Dann ist
\[\lambda_n\leq\lambda_{2k}\leq S_k. \tag{37}\]
Aus \(n\geq18\) folgt:
\[ (n-9)^2\geq81;\qquad (n-1)^2>16n;\qquad n-1>4\sqrt n. \]
Wird jetzt \(m\) durch die Gleichung \(S_m=B_n\) definiert, so folgt aus (36) weiter
\[ n-1>4\sqrt n>2m,\qquad n>2m+1, \]
also, da \(n\leq2k+1\) ist, \(2m+1<2k+1\), \(k>m\),
\[S_k<S_m=B_n, \tag{38}\]
endlich aus (37) und (38)
\[ \lambda_n<B_n. \]
Damit ist die Ungleichung (22) für alle \(n\geq18\) bewiesen. Da sie schon früher für \(8\leq n\leq34\) bewiesen wurde, so gilt sie, wie behauptet war, für alle \(n\geq8\); d. h. \emph{für kein \(n\geq8\) ist das beste \(n\)-seitige Prisma das beste Polyeder seines Typus.}

\section*{§ 11.}

Die beiden Folgen
\[ B_3,B_4,\ldots,B_n,\ldots \qquad\hbox{und}\qquad S_3,S_4,\ldots,S_n,\ldots \]
streben, wie gezeigt wurde, monoton abnehmend demselben Grenzwert \(54\pi\) zu, die zweite viel rascher als die erste. Dies wollen wir noch genauer verfolgen und eine einfache Formel aufstellen, nach der wir leicht ermitteln können, wie sich die Glieder der beiden Folgen ineinander einreihen. Wir betrachten jetzt \(B_n\) und \(S_m\) als analytische Funktionen der komplexen Argumente \(n\) und \(m\) oder --- indem wir \(\frac{\pi}{n}=x\), \(\frac{\pi}{m}=z\) setzen --- der komplexen Argumente \(x\) und \(z\). Die erste Funktion wird durch die Gleichung
\[ B_n=54\pi\cdot\frac{\operatorname{tg}x}{x} \]
in der ganzen komplexen Ebene als eine eindeutige Funktion von \(x\) definiert, die nur an den Stellen \(x=\frac{\pi}{2}+k\pi\) (\(k\) ganz) einfache Pole, an den Stellen \(x=k\pi\) mit Ausnahme von \(x=0\) einfache Nullstellen hat. Die Reihenentwicklung an der Stelle \(x=0\) beginnt mit
\[B_n=54\pi\left(1+\frac13x^2+\frac2{15}x^4 +\frac{17}{315}x^6+\cdots\right), \tag{39}\]
konvergiert im Kreise mit dem Radius \(\frac{\pi}{2}\) und stellt \(B_n\) daher für alle für die Polyeder in Betracht kommenden Werte \(n\) dar.

\(S_m\) wird durch die Gleichungen (27), (29), (28), (14), (11) definiert, und zwar wegen der auftretenden Quadratwurzel als zweideutige Funktion. Setzen wir
\NFolio{17}{149}\[\sqrt{4\cos^2z-6\cos z+3}=s, \tag{40}\]
wobei wieder \(z=\frac{\pi}{m}\) sein soll, so ist \(S_m\) eine eindeutige Funktion von \(z\) und \(s\). \(s^2\) ist (im Endlichen) überall regulär, und hat, da
\[ \frac{d(s^2)}{dz}=-8\cos z\cdot\sin z+6\sin z =-4\sin z\left(2\cos z-\frac32\right) \]
und
\[ s^2=\left(2\cos z-\frac32\right)^2+\frac34 \]
nicht zugleich verschwinden können, nur einfache Nullstellen. Diese sind daher Verzweigungsstellen von \(s\) und zugleich die einzigen Singularitäten von \(s\).

Um sie zu erhalten, haben wir die Gleichung
\[ 4\cos^2z-6\cos z+3=0 \]
nach \(z\) aufzulösen. Zunächst ergeben sich aus der Gleichung für \(\cos z\) die beiden konjugiert komplexen Werte \(\frac34\pm\frac{\sqrt3}{4}i\). Es ist also noch die Auflösung der Gleichung
\[\cos z=\frac34\pm\frac{\sqrt3}{4}i \tag{41}\]
zu leisten. Ist \(z_0=x_0+y_0i\) irgendein Wert, für den \(\cos z_0=\frac34+\frac{\sqrt3}{4}i\) ist, so werden alle Lösungen der Gleichung \(\cos z=\frac34+\frac{\sqrt3}{3}\)\Sic{17-11} in der Form \(2k\pi\pm z_0\) (\(k\) ganz), alle Lösungen der Gleichung \(\cos z=\frac34-\frac{\sqrt3}{4}i\) in der Form \(2k\pi\pm\bar z_0\) dargestellt, wo \(\bar z_0=x_0-y_0i\) ist. Teilen wir die komplexe Zahlenebene durch Parallelen zur \(y\)-Achse, die durch die Punkte \((2k+1)\pi\) gezogen sind, in vertikale Streifen, so enthält jeder solche Streifen 4 Nullstellen von \(s^2\). Wir wollen annehmen, daß \(z_0\) die Nullstelle in dem den Nullpunkt enthaltenden Streifen sei, deren Koordinaten positiv sind, also \(0<x_0<\pi\), \(y_0>0\). Die 4 Nullstellen in diesem Streifen sind dann
\[ x_0+y_0i,\quad -x_0+y_0i,\quad -x_0-y_0i,\quad x_0-y_0i \]
und liegen auf dem Kreise mit dem Radius \(r_0=\sqrt{x_0^2+y_0^2}\) um den Nullpunkt. Ebenso liegen die Nullstellen in dem Streifen mit dem Punkte \(k\pi\), nämlich \((2k\pi\pm x_0)\pm y_0i\) (\(k\gtrless0\)), auf dem Kreise mit dem Radius \(r_0\) um diesen Punkt. Sie haben, da (wegen \(0<x_0<\pi\)) \(|2k\pi\pm x_0|>\pi>x_0\) ist, einen absoluten Wert \(>r_0\). Jeder der betrachteten Kreise zerfällt durch die 4 auf ihm gelegenen Verzweigungspunkte in 4 Bögen; von diesen wollen wir immer nur die in Betracht ziehen, welche die \(x\)-Achse nicht schneiden. Über der \(z\)-Ebene denken wir uns 2 Blätter ausgebreitet, die wir längs der zuletzt bezeichneten Bögen aufschneiden und dann in bekannter Weise miteinander verknüpfen. Wir erhalten so eine Riemannsche Fläche \(\mathfrak R\) für \(s\). Die beiden Blätter unterscheiden wir als oberes und unteres. Als oberes Blatt soll das gelten, welches den Punkt \(z=0\), \(s=+1\) enthält. Es bezeichnet dann \(s\) für alle reellen \(z\) im oberen Blatt die positive, im untern Blatt die negative Quadratwurzel aus \(4\cos^2z-6\cos z+3\).

\NFolio{17}{150}Da \(z_0\) die Gleichung (41) befriedigt, so ist
\begin{align*} \frac34\pm\frac{\sqrt3}{4}i &=\cos z_0 =\frac12\left(e^{-z_0i}+e^{z_0i}\right)\\ &=\frac12\left(e^{y_0-x_0i}+e^{-y_0+x_0i}\right)\\ &=\frac12\cos x_0\cdot\left(e^{y_0}+e^{-y_0}\right) -\frac i2\sin x_0\cdot\left(e^{y_0}-e^{-y_0}\right). \end{align*}

Die Vergleichung des reellen und imaginären Bestandteils ergibt, da \(0<x_0<\pi\), \(y_0>0\) und somit \(\sin x_0>0\), \(e^{y_0}-e^{-y_0}>0\) ist,
\[ \cos x_0\cdot\left(e^{y_0}+e^{-y_0}\right)=\frac32, \qquad \sin x_0\cdot\left(e^{y_0}-e^{-y_0}\right)=\frac{\sqrt3}{2}. \]
Mithin ist \(\cos x_0>0\), \(0<x_0<\frac\pi2\). Setzen wir
\[ e^{y_0}+e^{-y_0}=p,\qquad e^{y_0}-e^{-y_0}=q, \]
so folgt
\[ p^2-q^2=4,\qquad p>q>0, \]
\[ \cos x_0=\frac3{2p},\qquad \sin x_0=\frac{\sqrt3}{2q}. \]
Durch Quadrieren und Addieren erhält man
\[ 1=\frac9{4p^2}+\frac3{4q^2} =\frac9{4(q^2+4)}+\frac3{4q^2}, \]
\[ q^4+q^2=3, \]
\[ q^2=\frac{\sqrt{13}-1}{2},\qquad p^2=\frac{\sqrt{13}+7}{2}. \]
Die positiven Größen \(p\) und \(q\) sind dadurch bestimmt. Es ergibt sich dann weiter
\[ e^{y_0}=\frac{p+q}{2},\qquad y_0=\log\frac{p+q}{2}. \]
\(x_0\) gewinnt man aus
\[ \sin x_0=\frac{\sqrt3}{2q},\qquad 0<x_0<\frac\pi2; \]
endlich wird
\[ r_0=\sqrt{x_0^2+y_0^2}. \]
Die numerische Berechnung ergibt
\[ p=2{,}3028,\qquad q=1{,}1414, \]
\[ x_0=0{,}8615,\qquad y_0=0{,}5435,\qquad r_0=1{,}0186. \]
Nach (19), (14) ist
\[ S_m=72\pi\frac{\sin z}{z}\cdot \frac{v^2(2v-3)^3}{(v^2+2v-6)^2(v-1)^2}, \]
\[ v=2\cos z+s,\qquad s^2=4u^2-6u+3,\qquad u=\cos z, \]
woraus man ersieht, daß \(S_m\), als Funktion von \(z\), abgesehen von den Verzweigungsstellen von \(s\) nur dort Singularitäten haben kann, wo der Nenner \((v^2+2v-6)^2(v-1)^2\) \NFolio{17}{151}verschwindet, also \(v\) einen der Werte \(1\), \(-1\pm\sqrt7\), bzw. \(u\) einen der Werte \(1\), \(-\frac12\) hat (s. Gl. (16)). Das erste tritt ein für \(z=2k\pi\) (\(k\) ganz), wenn man in \(v=2\cos z+s\) der Wurzel \(s\) den negativen Wert, d. i. \(-1\), gibt, also im unteren Blatte. Nun ist
\[ \frac{ds}{dz}=\frac{ds}{du}\cdot\frac{du}{dz} =\frac1{2s}\frac{d(s^2)}{du}\cdot\frac{du}{dz} =\frac{3-4\cos z}{s}\sin z, \]
\[ \frac{d^2s}{dz^2} =\frac{3-4\cos z}{s}\cos z+\frac3{s^3}\sin^3z, \]
\[ \frac{dv}{dz}=-2\sin z+\frac{3-4\cos z}{s}\sin z, \]
\[ \frac{d^2v}{dz^2} =-2\cos z+\frac{3-4\cos z}{s}\cos z+\frac3{s^3}\sin^3z, \]
so daß für \(z=2k\pi\) außer \(v-1\) noch \(\frac{dv}{dz}\) verschwindet, während \(\frac{d^2v}{dz^2}\) gleich \(-1\) wird. Die Stellen \(z=2k\pi\) im unteren Blatt sind also Nullstellen zweiter Ordnung von \(v-1\), Pole vierter Ordnung von
\[ \frac{v^2(2v-3)^3}{(v^2+2v-6)^2(v-1)^2} \]
und, abgesehen von \(z=0\) selbst, Pole dritter Ordnung von \(S_m\), weil \(\sin z\) von erster Ordnung verschwindet. Dagegen ist die Stelle \(z=0\) im unteren Blatt, wegen des \(z\) im Nenner, ein Pol vierter Ordnung. Im oberen Blatt sind die Stellen \(z=2k\pi\) sämtlich regulär. --- Der andere Fall, nämlich \(v=-1\pm\sqrt7\) bzw. \(u=-\frac12\) tritt für \(z=\pm\frac23\pi+2k\pi\) ein. Hier wird im oberen Blatt der Faktor \(v-1-\sqrt7\), im unteren \(v-1+\sqrt7\) gleich 0.\Sic{17-12} Da \(\frac{dv}{dz}\) an diesen Stellen nicht verschwindet, sind sie einfache Nullstellen von \(v^2+2v-6\), Pole zweiter Ordnung von \(S_m\), und zwar sowohl im oberen wie im unteren Blatte. Im oberen Blatt hat also der dem Punkt 0 zunächst gelegene Pol von diesem den Abstand \(\frac23\pi\). Dies ist \(>r_0\), d. h. größer als der Abstand des nächsten Verzweigungspunktes von Punkt 0. Entwickelt man also im oberen Blatt \(S_m\) nach Potenzen von \(z\), so ist \(r_0\) der Radius des Konvergenzkreises. Da \(\frac\pi4<1<r_0<\frac\pi3\) ist, so stellt diese Entwickelung die Werte von \(S_4,S_5,\ldots\) dar, aber noch nicht \(S_3\).

Wir wollen jetzt die Reihenentwicklung für \(S_m\) an der Stelle \(z=0\) des oberen Blattes in ihren ersten Gliedern feststellen. Aus
\[ \cos z=1-\frac{z^2}{2}+\frac{z^4}{24}-\frac{z^6}{720}+\cdots \]
ergibt sich zunächst
\[ \cos^2z=1-z^2+\frac13z^4-\frac2{45}z^6+\cdots \]
und weiter
\NFolio{17}{152}\[ s^2=1-z^2+\frac{13}{12}z^4-\frac{61}{360}z^6+\cdots. \]
Für \(s\) muß sich also eine Reihe von der Form
\[ s=c_0+c_1z^2+c_2z^4+c_3z^6+\cdots \]
ergeben. Da im oberen Blatt \(s\) an der Stelle 0 den Wert \(+1\) hat, so wird \(c_0=1\), die übrigen Koeffizienten ergeben sich durch Quadrieren der letzten Reihe und Koeffizientenvergleichung:
\[ s=1-\frac12z^2+\frac5{12}z^4+\frac{89}{720}z^6+\cdots. \]
Endlich wird (nach (28) und (14))
\[t=3-2\cos z-s=\frac32z^2-\frac12z^4-\frac{29}{240}z^6+\cdots. \tag{42}\]
Entwickeln wir die durch (29) gegebene rationale Funktion \(R\) von \(t\) nach steigenden Potenzen von \(t\), so erhalten wir
\[ R=1+\frac19t+\frac5{108}t^2+\frac{55}{1458}t^3+\cdots. \]
Setzen wir hier die in (42) angegebene Reihe für \(t\) ein, so wird
\[ R=1+\frac16z^2+\frac7{144}z^4+\frac2{45}z^6+\cdots. \]
Da nun
\[ S_m=54\pi\cdot\frac{\sin z}{z}\cdot R, \]
\[ \frac{\sin z}{z}=1-\frac{z^2}{6}+\frac{z^4}{120} -\frac{z^6}{5040}+\cdots \]
ist, so erhalten wir schließlich
\[S_m=54\pi\cdot\left(1+0\cdot z^2+\frac7{240}\cdot z^4 +\frac{227}{6048}z^6+\cdots\right). \tag{43}\]
Das Fehlen des Gliedes mit \(z^2\) in dieser Reihe zeigt, daß \(S_m-54\pi\) mit wachsendem \(m\) von derselben Größenordnung wie \(\frac1{m^4}\) unendlich klein wird, während \(B_n-54\pi\) nur unendlich klein wie \(\frac1{n^2}\) wird. Setzen wir mit Beschränkung auf reelle \(m>\frac32\)
\[ S_m=54\pi\cdot(1+\xi), \]
also
\[\xi=\frac7{240}z^4+\frac{227}{6048}z^6+\cdots, \tag{44}\]
und definieren wir \(n\) durch die Gleichung
\[ B_n=S_m, \]
so folgt aus (39) und (44)
\[ \xi=\frac13x^2+\frac2{15}x^4+\frac{17}{315}x^6+\cdots. \]
\NFolio{17}{153}Hieraus erhalten wir, wenn wir umgekehrt \(x^2\) als Potenzreihe von \(\xi\) darstellen,
\[ x^2=3\xi-\frac{18}{5}\xi^2+\frac{747}{175}\xi^3+\cdots, \]
und, wenn wir für \(\xi\) die durch (44) gegebene Reihe einsetzen,
\[ x^2=\frac7{80}z^4+\frac{227}{2016}z^6+\cdots =z^4\left(\frac7{80}+\frac{227}{2016}z^2+\cdots\right), \]
\[ x=z^2\left(\frac14\sqrt{\frac75} +\frac{227}{1008}\sqrt{\frac57}z^2+\cdots\right), \]
\[ \frac1x=\frac1{z^2}\left(4\sqrt{\frac57} -\frac{1135}{441}\sqrt{\frac57}z^2+\cdots\right) \]
oder, wenn wir wieder für \(x\) und \(z\) \(\frac\pi n\) und \(\frac\pi m\) einführen,
\[n=\frac4\pi\cdot\sqrt{\frac57}\cdot m^2 -\frac{1135}{441}\sqrt{\frac57}\,\pi+\sigma, \tag{45}\]
wo
\[ \sigma=\frac{c_1}{m^2}+\frac{c_2}{m^4}+\frac{c_3}{m^6}+\cdots \]
nach Potenzen von \(\frac1{m^2}\) fortschreitet, also mit wachsendem \(m\) unendlich klein wie \(\frac1{m^2}\) wird.

Durch Gleichung (45) wird die zu Anfang dieses Paragraphen gestellte Aufgabe im wesentlichen gelöst. Berechnet man nämlich für ein hinlänglich großes natürliches \(m\) die größte unter
\[ d_m=\frac4\pi\sqrt{\frac57}\,m^2 -\frac{1135}{441}\sqrt{\frac57}\,\pi \]
gelegene ganze Zahl \(n_0\), so wird \(S_m\) im allgemeinen zwischen \(B_{n_0}\) und \(B_{n_0+1}\) liegen müssen. Nur wenn \(d_m\) sehr nahe an \(n_0\) oder sehr nahe an \(n_0+1\) liegt, wird man mit Sicherheit nur schließen können, daß \(S_m\) zwischen \(B_{n_0-1}\) und \(B_{n_0+1}\) bzw. zwischen \(B_{n_0}\) und \(B_{n_0+2}\) liegen muß.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{18}{1928}{\texorpdfstring{Über isoperimetrische Probleme bei konvexen Polyedern II}{Über isoperimetrische Probleme bei konvexen Polyedern II}}
\PaperTitle{Über isoperimetrische Probleme bei konvexen Polyedern.}\SourceLine{Journal für die reine und angewandte Mathematik 159 (1928), 133--143} \begin{center} (Fortsetzung des Artikels aus Bd.~158, S. 129--153.)\\ Von Ernst Steinitz in Kiel. \end{center}

\section*{§ 11\footnote{Dieser Paragraph hatte ursprünglich seinen Platz unmittelbar hinter § 3 des ersten Teiles. Bei der aus äußeren Gründen erfolgten Teilung der Arbeit, deren vollständiges Manuskript im November 1926 der Redaktion übersandt war, erschien eine Umstellung geboten. Der frühere § 5 wurde dadurch zu § 4. Leider ist die entsprechende Umnumerierung der folgenden Paragraphen unterblieben. So erklärt sich das Fehlen von § 5. Die Paragraphennummern 6 bis 11 in Band 158 sind also in 5 bis 10 umzuändern.}.}

\NFolio{18}{133}Wie in § 3 ausgeführt wurde, muß ein konvexes Polyeder \(\mathfrak P\) der Lindelöfschen Bedingung genügen, wenn das Differential \(d\varkappa\) \emph{bei unabhängiger Veränderlichkeit der Ebenen} verschwinden soll. Nehmen wir nun an, daß in irgendeiner Ecke \(A\) von \(\mathfrak P\) mehr als 3 Ebenen zusammenstoßen. Nach willkürlicher, wenn auch beliebig kleiner Variation werden diese Ebenen im allgemeinen nicht mehr durch einen Punkt gehen, und das wird zur Folge haben, daß das Polyeder seinen Typus ändert. Dies ist der Grund, weshalb wir die Lindelöfschen Resultate nicht auf das \emph{System der Polyeder eines beliebig gegebenen Typus} beziehen können. Anders liegt aber der Fall, wenn \(\mathfrak P\) ein „\emph{Dreikantspolyeder}“ ist, d. h. wenn durch jede Ecke von \(\mathfrak P\) nur 3 Ebenen gehen. Hieran kann sich bei infinitesimaler Variation der Ebenen nichts ändern; es werden also dann die 3 durch eine Ecke \(A\) von \(\mathfrak P\) gehenden Ebenen \(\alpha,\beta,\gamma\) sich nach der Variation in einer Ecke des neu entstandenen Polyeders schneiden und die einzigen Ebenen dieser Ecke sein. Eine weitere Folge davon ist, wie man leicht sieht, \emph{daß auch der Typus keine Änderung erfährt.} Nehmen wir nun an, daß das \emph{Dreikantspolyeder} \(\mathfrak P\) ein \emph{bestes seines Typus} ist, so wird jede infinitesimale Variation der Ebenen, da sie den Typus ungeändert läßt, nur eine Vergrößerung von \(\varkappa\) herbeiführen können. Daher muß \(d\varkappa=0\) und somit die Lindelöfsche Bedingung erfüllt sein. Es gilt also der Satz:

\emph{Wenn ein Dreikantspolyeder bestes Polyeder seines Typus ist, so muß es der Lindelöfschen Bedingung genügen.}

Dieses Resultat werden wir in § 13 verwenden, um die schon in § 3 erwähnte Existenz von Typen ohne bestes Polyeder zu erweisen.

\section*{§ 12.}

Es soll jedoch zunächst der Beweis dafür nachgeholt werden, \emph{daß im Bereich der Polyeder von gegebener Flächen- oder Eckenzahl stets ein bestes existieren muß.}

Wir schicken einen Hilfssatz voraus:

Es sei \(\mathfrak K\) ein \emph{konvexer Körper}, d. h. eine konvexe, beschränkte und abgeschlossene Punktmenge, die nicht ganz in einer Ebene liegt. Es bezeichne \(s\) die obere Grenze für \NFolio{18}{134}den Abstand zweier innerhalb der Menge variabler Punkte, \(r\) die obere Grenze für die Radien der ganz in \(\mathfrak K\) enthaltenen Kugeln, \(V\) das Volumen, \(F\) die Oberfläche von \(\mathfrak K\). Wird \(\mathfrak K\) durch einen ähnlichen Körper ersetzt, so bleiben die Quotienten
\[ \varkappa=\frac{F^3}{V^2}\quad\text{und}\quad \nu=\frac{s}{r} \]
ungeändert. Wir werden zeigen, \emph{daß \(\frac\varkappa\nu\) für alle konvexen Körper oberhalb einer positiven unteren Grenze \(c_0\) bleibt.}

Aus der Abgeschlossenheit von \(\mathfrak K\) folgt, daß wir die Punkte \(A,B\) des Körpers so wählen können, daß ihr Abstand den Maximalwert \(s\) hat. \(\mathfrak K\) liegt dann vollständig zwischen den Parallelebenen \(\alpha,\beta\), die in den Punkten \(A\) und \(B\) auf der Geraden \(AB\) senkrecht stehen.

Es sei weiter \(C\) ein solcher Punkt von \(\mathfrak K\), dessen Abstand \(t\) von der Geraden \(AB\) möglichst groß ist, \(D\) ein solcher Punkt des Körpers, der von der Ebene \(\varepsilon\) der 3 Punkte \(A,B,C\) einen möglichst großen Abstand \(u\) hat. Dann ist, wie man sogleich sieht, \(s>t\geq u\) und der Körper \(\mathfrak K\) ganz in dem rechtwinkligen Parallelepiped enthalten, dessen Mittelpunkt \(M\) mit dem Mittelpunkt der Strecke \(AB\) zusammenfällt, dessen Oberfläche die Punkte \(A,C,D\) enthält, und dessen Ebenen bezw. zu \(AB\), dem Lot von \(C\) auf \(AB\), dem Lot von \(D\) auf die Ebene \(ABC\) senkrecht sind. Der Inhalt dieses Parallelepipeds ist \(4stu\), seine Oberfläche \(4st+4su+8tu\leq16st\). Der von dem Parallelepiped eingeschlossene Körper \(\mathfrak K\) kann kein größeres Volumen und, wie aus den elementaren Untersuchungen über konvexe Körper bekannt ist, auch keine größere Oberfläche haben. Es ist also
\[ V\leq4stu,\qquad F\leq16st. \]
Die Ebene \(\varepsilon=ABC\) schneidet aus \(\mathfrak K\) ein Flächenstück aus, in dem das Dreieck \(ABC\) enthalten ist, und dessen Inhalt also mindestens gleich dem Inhalt des Dreiecks, d. h. \(\geq\frac12st\) ist. Sie zerschneidet die Oberfläche von \(\mathfrak K\) in 2 Teile, deren jeder größer als das ausgeschnittene Flächenstück ist, so daß wir für die Oberfläche \(F\) die Ungleichung
\[ F\geq st \]
erhalten. Aus dieser und der Ungleichung für \(V\) ergibt sich
\[ \varkappa=\frac{F^3}{V^2}\geq \frac{s^3t^3}{16s^2t^2u^2}, \]
\[ \varkappa\geq\frac1{16}\frac{st}{u^2}. \]
Die dem Tetraeder \(ABCD\) einbeschriebene Kugel vom Radius \(\rho\) gehört, wie das Tetraeder selbst, ganz zu \(\mathfrak K\). Für das Volumen \(V_1\) und die Oberfläche \(F_1\) des Tetraeders gilt: \(V_1=\frac13\rho F_1\), und da \(V_1=\frac16stu\), \(F_1<F\leq16st\) ist, so folgt
\[ r\geq\rho=\frac{3V_1}{F_1}\geq \frac12stu:16st=\frac1{32}u, \]
also
\[ r\geq\frac1{32}u,\qquad \nu=\frac{s}{r}\leq\frac{32s}{u}, \]
\[ \frac{\varkappa}{\nu}\geq \frac1{16}\frac{st}{u^2}:\frac{32s}{u} =\frac1{512}\frac tu\geq\frac1{512}. \]
Damit ist unsere Behauptung bewiesen: \(\frac\varkappa\nu\) liegt für alle konvexen Körper oberhalb einer positiven untern Grenze \(c_0\). (Der wahre Wert von \(c_0\), der uns nicht weiter interessiert, ist natürlich erheblich größer als \(\frac1{512}\).)

\NFolio{18}{135}Es bezeichne jetzt \(\mathfrak S\) ein System von \(n\geq4\) variablen Punkten \(P_1\ldots P_n\); \(\mathfrak P\) sei die kleinste konvexe Punktmenge, welche alle Punkte von \(\mathfrak S\) enthält. \(\mathfrak P\) ist dann entweder ein konvexes Polyeder, dessen Ecken ein Teilsystem von \(\mathfrak S\) bilden oder reduziert sich auf ein konvexes ebenes Polygon oder eine Strecke oder einen Punkt. --- Die Variabilität der Punkte \(P_i\) werde jetzt in der Weise eingeschränkt, daß wir eine beliebige feste Kugel \(K_0\) annehmen und fordern, daß die konvexe Punktmenge \(\mathfrak P\) stets die Kugel \(K_0\) enthalten soll.

Die Systeme \(\mathfrak S\), die dieser Bedingung genügen, bilden eine abgeschlossene Menge. Denn wenn ein System \(\mathfrak S\) dieser Bedingung nicht genügt, wenn also irgend ein Punkt der Kugel außerhalb der zugehörigen Punktmenge \(\mathfrak P\) liegt, so gilt dies auch nach beliebiger, hinreichend kleiner Variation von \(\mathfrak S\). Durch die eingeführte Bedingung wird erreicht, daß \(\mathfrak P\) stets ein Polyeder ist, dessen Volumen \(V\) nicht unter das Volumen der Kugel \(K_0\) sinken kann. Daher ändert sich nicht nur \(V\) und die Oberfläche \(F\) von \(\mathfrak P\) sondern auch \(\varkappa=\frac{F^3}{V^2}\) stetig mit \(\mathfrak S\). Die Anzahl \(e\) der Ecken von \(\mathfrak P\) ist stets \(\leq n\); sie kann hinter \(n\) zurückbleiben nicht nur, weil einige der Punkte \(P_i\) ins Innere oder, ohne Ecken zu sein, auf die Oberfläche von \(\mathfrak P\) fallen können, sondern auch deshalb, weil ein Zusammenfallen von Punkten \(P_i\) nicht ausgeschlossen ist. Ein Punkt \(P_i\) ist dann und nur dann Ecke von \(\mathfrak P\), wenn er durch eine Ebene von den übrigen Punkten des Systems \(\mathfrak S\) (soweit diese nicht mit \(P_i\) zusammenfallen) getrennt werden kann. Andererseits muß unter den Punkten aus \(\mathfrak S\), welche auf einer und derselben Seite einer beliebig gewählten Ebene liegen, wenigstens eine Ecke von \(\mathfrak P\) sich befinden. Hieraus ergibt sich sogleich, daß, wenn man von irgendeiner Lage von \(\mathfrak S\) ausgehend eine infinitesimale Variation vornimmt, die Zahl der Ecken von \(\mathfrak P\) eventuell vergrößert, sicher aber nicht verkleinert werden kann.

Dasselbe gilt für die Flächenzahl. Um dies einzusehen, gehen wir von irgendeinem zulässigen System \(\mathfrak S\) aus und ziehen die äußeren Flächennormalen des zugehörigen Polyeders \(\mathfrak P\) in Betracht. Sie haben alle verschiedene Richtungen; unter den Winkeln, welche diese Richtungen miteinander bilden, sei \(\eta\) der kleinste. Im Innern von \(\mathfrak P\) nehmen wir einen Punkt \(O\) beliebig an, im Innern einer Begrenzungsfläche \(\alpha\) einen Punkt \(A\); und zwar wählen wir ihn so, daß er nicht in einer Geraden liegt, die zwei (verschiedene) Punkte aus \(\mathfrak S\) verbindet. Wir betrachten die sämtlichen \(\binom n3\) Tripel \(\mathfrak T_i\), die man aus den Punkten von \(\mathfrak S\) bilden kann. Zu jedem \(\mathfrak T_i\) gehört eine kleinste, \(\mathfrak T_i\) enthaltende konvexe Punktmenge \(\mathfrak D_i\) (Dreieck, Strecke oder Punkt). Die Tripel \(\mathfrak T_i\) und die zugehörigen \(\mathfrak D_i\) teilen wir in zwei Klassen ein: \(\mathfrak T_i\) und \(\mathfrak D_i\) sollen zur ersten Klasse gehören, wenn \(\mathfrak D_i\) den Punkt \(A\) enthält, sonst zur zweiten. Nach der bei der Wahl von \(A\) gemachten Voraussetzung muß jedes \(\mathfrak D_i\) der ersten Klasse ein Dreieck sein; dieses muß der Fläche \(\alpha\) angehören und \(A\) im Inneren enthalten. Man sieht auch sofort, daß es wenigstens ein \(\mathfrak D_i\) in der ersten Klasse geben muß. Diejenigen Punkte, welche wenigstens einem \(\mathfrak D_i\) der zweiten Klasse angehören, bilden eine abgeschlossene, \(A\) nicht enthaltende, in \(\mathfrak P\) enthaltene Punktmenge \(\mathfrak M\). Da die von \(O\) ausgehende, durch \(A\) führende Halbgerade beim Punkte \(A\) das Polyeder \(\mathfrak P\) verläßt, so hat der in \(A\) beginnende Teil dieser Halbgeraden einen positiven kürzesten Abstand \(\delta\) von \(\mathfrak M\). Wir nehmen in der Geraden \(OA\) die Punkte \(B,B_1\) so an, daß die Strecke \(BB_1\) mit \(OA\) gleichgerichtet ist, die Länge \(\delta\) und den Mittelpunkt \(A\) hat; \(h\) sei die Halbgerade, die aus der Strecke \(BB_1\) und ihrer Fortsetzung über \(B_1\) hinaus besteht. \(h\) hat von \(M\)\Sic{18-1} einen Abstand \(\geq\frac\delta2\). --- Während wir nun \(O,A,B,B_1\) und somit auch \(h\) festhalten, nehmen wir mit \(S\)\Sic{18-2} eine beliebige aber hinreichend kleine \NFolio{18}{136}Variation vor, durch welche \(\mathfrak S\) in \(\mathfrak S'\), jedes \(\mathfrak T_i\) in ein \(\mathfrak T_i'\) übergeht. \(\mathfrak P'\) und \(\mathfrak D_i'\) sollen wieder die kleinste \(\mathfrak S'\) bezw. \(\mathfrak T_i'\) enthaltende konvexe Punktmenge bedeuten. Die Klasseneinteilung der \(\mathfrak T_i,\mathfrak D_i\) übertragen wir auf die \(\mathfrak T_i',\mathfrak D_i'\), in die sie übergehen. Dann ergibt sich Folgendes: \(O\) ist innerer Punkt auch von \(\mathfrak P'\); die Halbgerade \(h\) hat mit keinem \(\mathfrak D_i'\) der zweiten Klasse einen Punkt gemein; jedes \(\mathfrak D_i'\) der ersten Klasse ist ein Dreieck, das im Innern genau einen Punkt der Strecke \(BB_1\) enthält. Unter den Punkten, welche so in \(BB_1\) erhalten werden, sei \(A'\) derjenige, welcher von \(O\) den größten Abstand hat. Dann liegt \(A'\) auf der Oberfläche des Polyeders \(\mathfrak P'\); diejenigen \(\mathfrak D_i'\), welche \(A'\) enthalten, sind Teile einer und derselben Begrenzungsfläche \(\alpha'\) von \(\mathfrak P'\), und die äußere Normale von \(\alpha'\) bildet mit der äußern Normalen der Fläche \(\alpha\) von \(\mathfrak P\) einen Winkel \(<\frac\eta2\). Was hier von \(\alpha\) gezeigt wurde, gilt von jeder Fläche des Polyeders \(\mathfrak P\); jeder Fläche \(\alpha\) von \(\mathfrak P\) können wir also in der angegebenen Weise eine Fläche \(\alpha'\) von \(\mathfrak P'\) entsprechen lassen. Aus der letzten den Normalenwinkel betreffenden Bemerkung folgt, daß dabei verschiedenen Flächen von \(\mathfrak P\) auch verschiedene von \(\mathfrak P\)\Sic{18-3} entsprechen, daß also \(\mathfrak P'\) wenigstens so viel Flächen wie \(\mathfrak P\) haben muß.

Das System \(\mathfrak S\) der \(n\) Punkte \(P_i\) sollte so beschaffen sein, daß das zugehörige Polyeder die Kugel \(K_0\) enthält. Unterwerfen wir es jetzt der weitern Bedingung, daß die \emph{Flächenzahl} von \(\mathfrak P\) einen gegebenen Wert \(f\geq4\) nicht überschreiten soll, so folgt aus unseren letzten Untersuchungen, daß die zulässigen Systeme \(\mathfrak S\) eine abgeschlossene Menge bilden. Dasselbe ergibt sich, wenn wir statt dieser Bedingung für die \emph{Eckenzahl} eine obere Grenze \(\geq4\) vorschreiben. Fügen wir noch die weitere Bedingung hinzu, daß der Wert von \(\varkappa=\frac{F^3}{V^2}\) beim Polyeder \(\mathfrak P\) einen vorgeschriebenen Wert \(\varkappa_0\) nicht überschreiten soll, so ist die Menge der zulässigen Systeme \(\mathfrak S\) ebenfalls noch abgeschlossen; nur müssen wir \(\varkappa_0\) groß genug wählen, damit es solche Systeme überhaupt gibt. Es genügt \(\varkappa_0=216\sqrt3\) zu nehmen. Dies ist der Wert von \(\varkappa\) beim regulären Tetraeder; und wenn wir 4 Punkte \(P_i\) in die Ecken eines regulären, die Kugel \(K_0\) einschließenden Tetraeders, die übrigen ins Innere dieses Tetraeders verlegen, so haben wir ein allen Bedingungen genügendes System \(\mathfrak S\). Verfügen wir endlich, daß \(\mathfrak S\) in einer gegebenen zu \(K_0\) konzentrischen Kugel \(K_1\) liegen soll, wobei auch die Lage auf der Oberfläche von \(K_1\) statthaft ist, so wird, falls nur \(K_1\) groß genug ist, um überhaupt Systeme der geforderten Art zu enthalten, die Menge dieser Systeme wieder abgeschlossen sein. Sie ist aber jetzt auch beschränkt. Da der Wert \(\varkappa\) von \(\mathfrak S\) stetig abhängt, wird er für die jetzt betrachtete Menge seine untere Grenze erreichen; es wird also unter den Polyedern \(\mathfrak P\), die den zugelassenen Systemen \(\mathfrak S\) entsprechen, ein bestes geben.

Es sei nun \(e\) oder \(f\) als natürliche Zahl \(\geq4\) gegeben. Wir setzen im ersten Fall \(n=e\), im zweiten \(n=2f-4\) und erinnern an die bekannte Folgerung aus dem Eulerschen Satze, nach welcher ein Polyeder mit \(f\) (oder weniger) Flächen nicht mehr als \(2f-4\) Ecken haben kann. Wir nehmen ferner \(\varkappa_0\geq216\sqrt3\), eine beliebige Kugel \(K_0\) vom Radius \(r_0\) und eine konzentrische \(K_1\) vom Radius \(r_1\geq c_0\cdot r_0\cdot\varkappa_0\)\Sic{18-4} an, wo \(c_0\) die im Anfang dieses Paragraphen erwähnte untere Grenze von \(\frac\varkappa\nu\) ist. Wir betrachten alle Systeme \(\mathfrak S\) von \(n\) Punkten, die folgenden Bedingungen genügen: \(\mathfrak S\) soll in \(K_1\) enthalten sein, das zugehörige Polyeder \(\mathfrak P\) soll \(K_0\) enthalten und, je nachdem \(e\) oder \(f\) gegeben war, nicht mehr als \(e\) Ecken bzw. nicht mehr als \(f\) Flächen haben, der Wert von \(\varkappa\leq\varkappa_0\) sein. Im Bereiche \(\mathfrak B\) dieser Polyeder gibt es dann ein bestes \(\mathfrak P_0\). Ist nun \(\mathfrak P\) irgend ein konvexes Polyeder, dessen Eckenzahl \(\leq e\), bzw. dessen Flächenzahl \(\leq f\) ist, so ist es, wenn sein \(\varkappa\)-Wert größer \NFolio{18}{137}als \(\varkappa_0\) ist, sicher schlechter als \(\mathfrak P\).\Sic{18-5} Ist aber \(\varkappa\leq\varkappa_0\), so betrachten wir das zu \(\mathfrak P\) ähnliche, also gleich gute Polyeder \(\mathfrak P_1\), für welches \(r_0\) das Maximum des Radius einer ganz in \(\mathfrak P_1\) enthaltenen Kugel darstellt. Dieses Polyeder denken wir uns so gelegt, daß es die Kugel \(K_0\) ganz enthält. Für das Maximum \(s\) des Abstandes zweier Punkte von \(\mathfrak P_1\) gilt, wie wir sahen, die Formel
\[ \varkappa:\frac{s}{r_0}\geq c_0, \]
und somit ist
\[ s\leq c_0\cdot r_0\cdot\varkappa\leq c_0\cdot r_0\cdot\varkappa_0\leq r_1,\Sic{18-4} \]
und da der Mittelpunkt der Kugel \(K_1\) vom Radius \(r_1\) in \(\mathfrak P\)\Sic{18-6} liegt, kann kein Punkt von \(\mathfrak P_1\) außerhalb \(K_1\) liegen. Die Anzahl \(e'\) der Ecken von \(\mathfrak P_1\) ist nach Voraussetzung \(\leq n\), und \(\mathfrak P_1\) stellt sich als kleinste konvexe, ein System \(\mathfrak S'\) von \(n\) Punkten enthaltende Punktmenge dar. Dabei besteht \(\mathfrak S'\) aus den \(e'\) Ecken von \(\mathfrak P_1\) und, im Falle \(e'<n\), noch \(n-e'\) beliebig in \(\mathfrak P_1\) anzunehmenden Punkten. \(\mathfrak S'\) genügt allen Bedingungen, denen wir die Systeme \(\mathfrak S\) unterwarfen, und mithin gehört \(\mathfrak P_1\) dem Bereiche \(\mathfrak B\) an, kann also nicht besser als \(\mathfrak P_0\) sein. Dasselbe gilt für das ähnliche Polyeder \(\mathfrak P\). \emph{Unter allen Polyedern, deren Eckenzahl \(\leq e\), bzw. deren Flächenzahl \(\leq f\) ist, gibt es also kein besseres als \(\mathfrak P_0\).}

Wir haben noch zu zeigen, daß \(\mathfrak P_0\) genau \(e\) Ecken, bzw. genau \(f\) Flächen haben muß. Dazu genügt es, nachzuweisen, daß zu jedem konvexen Polyeder mit \(e\) Ecken ein besseres mit \(e+1\) Ecken, zu jedem mit \(f\) Flächen ein besseres mit \(f+1\) Flächen gefunden werden kann. Sei \(\alpha\) eine Fläche eines \(f\)-Flachs \(\mathfrak P\), \(A\) ein innerer Punkt von \(\alpha\). In \(A\) errichten wir die äußere Normale und lassen den Punkt \(S\) diese durchlaufen. Indem wir zu \(\mathfrak P\) die Pyramide mit der Grundfläche \(\alpha\) und der Spitze \(S\) hinzufügen, erhalten wir ein Polyeder \(\mathfrak P'\) mit \(e+1\) Ecken, das, solange \(AS\) klein genug ist, konvex ausfällt. \(\mathfrak P'\) ist (für kleines \(AS\)) besser als \(\mathfrak P\). Denn betrachten wir \(V\) und \(F\) als Funktionen von \(x=AS\), so wird beim Übergang von \(\mathfrak P\) zu \(\mathfrak P'\): \(\Delta V=ax\), wo \(a\) den dritten Teil des Inhalts von \(\alpha\) bezeichnet, \(\frac{dV}{dx}=a\); \(\frac{dF}{dx}\) wird aber gleich 0, weil \(\Delta F\) die Differenz zwischen Mantel und Grundfläche der Pyramide oder auch die Summe der Differenzen zwischen je einer Seitenfläche und ihrer Projektion auf die Grundfläche ist, diese Differenzen aber unendlich klein wie \(x^2\) werden. Mithin wird
\[ 3V\frac{dF}{dx}-2F\frac{dV}{dx}=-2Fa<0, \]
was eine Verbesserung des Polyeders bedeutet. --- Hat man ferner ein konvexes Polyeder mit \(f\) Flächen, legt man durch eine Ecke \(A\) eine Ebene \(\varepsilon\), welche sonst keinen Punkt von \(\mathfrak P\) enthält, und schneidet man durch eine Parallelebene im Abstande \(x\), die \(A\) von den übrigen Ecken trennt, eine Pyramide ab, so hat das erhaltene Polyeder \(\mathfrak P'\) \(f+1\) Flächen. Beim Übergang von \(\mathfrak P\) zu \(\mathfrak P'\) hat man \(\Delta V=-ax^3\), \(\Delta F=-bx^2\), wo \(a\) das Volumen einer zur abgeschnittenen Pyramide ähnlichen Pyramide von der Höhe 1 bezeichnet, während \(b\) den Überschuß des Mantels über die Grundfläche bei eben dieser Pyramide angibt. Es wird
\[ 3V\cdot\Delta F-2F\cdot\Delta V=-x^2(3Vb-2Fax). \]
Dies ist für kleine \(x\) negativ, was wieder eine Verbesserung anzeigt. --- Die beiden Prozesse, die uns hier zur Verbesserung des Polyeders dienten, bezeichnen wir als „Aufsetzen einer Pyramide“ und „Abschneiden einer Ecke“.

\section*{§ 13.}

Handelt es sich um die Frage der Existenz eines besten Polyeders innerhalb eines gegebenen Typus \(\mathfrak T\), so kann man zunächst in ähnlicher Weise vorgehen. Hat man ein Polyeder \(\mathfrak P\) von diesem Typus, und ist \(\varkappa_0\) der zugehörige Wert von \(\varkappa\), so braucht man nur noch die Polyeder, für welche \(\varkappa\leq\varkappa_0\) ist, in Betracht zu ziehen. Durch ganz ähnliche Überlegungen wie bei der im vorigen Paragraphen behandelten Aufgabe erkennt man, daß man sich auf Polyeder beschränken kann, die eine gegebene Kugel \(K_0\) einschließen \NFolio{18}{138}und in einer zweiten hinreichend groß angenommenen \(K_1\) enthalten sind. Betrachtet man nun mit dieser Einschränkung alle Polyeder vom Typus \(\mathfrak T\) und die Systeme \(\mathfrak S\) ihrer Ecken, so werden diese Systeme im allgemeinen keine abgeschlossene Menge bilden. Man gelangt zu einer solchen erst, indem man alle Systeme hinzunimmt, die sich als \emph{Grenzfälle} der bisher zugelassenen ergeben. Ist \(\mathfrak S\) ein so hinzugenommenes System, so ist die kleinste konvexe \(\mathfrak S\) enthaltende Punktmenge ein Polyeder, dessen Typus \(\mathfrak T'\) von \(\mathfrak T\) verschieden ist und ein „Grenztypus“ von \(\mathfrak T\) genannt werden möge. Es läßt sich beweisen, daß alsdann jedes Polyeder vom Typus \(\mathfrak T'\) als Grenzfall von Polyedern des Typus \(\mathfrak T\) erhalten werden kann, und es lassen sich auch allgemeine Sätze aufstellen, die es gestatten, durch rein kombinatorische Untersuchungen aus dem Schema eines Typus die Schemata der Grenztypen abzuleiten. Hierauf kann an dieser Stelle nicht eingegangen werden. Man ersieht aber aus dem Bisherigen schon, daß man von vornherein mit der \emph{Möglichkeit des Vorkommens solcher Typen} rechnen muß, \emph{innerhalb deren es kein bestes Polyeder gibt}, und wo die untere Grenze von \(\varkappa\) erst durch ein Polyeder erreicht wird, das einem Grenztypus angehört. Unsere Untersuchung\Sic{18-7} über Prismentypen (mit \(n\geq8\)) legen die Vermutung nahe, daß bei ihnen der fragliche Fall eintritt. Ob es sich so verhält, habe ich nicht entschieden; doch konnte ich nach langen vergeblichen Versuchen feststellen, daß solche Typen überhaupt vorkommen.

\emph{Wir werden den Nachweis führen, indem wir zugleich eine Frage Steiners beantworten, die vom isoperimetrischen Problem ganz unabhängig ist:}

„\emph{Gibt es zu jedem konvexen Polyeder ein isomorphes konvexes Polyeder, das einer Kugel einbeschrieben und ein solches, das einer Kugel umbeschrieben ist?}“\footnote{Im Anhange zu Steiners „Systematischen Entwicklungen usw.“ (Werke I, S. 454).}

Wenn man die Ecken eines konvexen Dreieckspolyeders \(\mathfrak P\) aus einem inneren Punkt \(M\) auf eine Kugel um \(M\) projiziert und die Projektionen in derselben Weise zu Dreiecken verbindet, wie die Ecken von \(\mathfrak P\) verbunden sind, so hat man ein der Kugel einbeschriebenes zu \(\mathfrak P\) isomorphes gewöhnliches, d. h. sich selbst nicht durchsetzendes Polyeder \(\mathfrak P'\). Aber \(\mathfrak P'\) braucht nicht konvex zu sein, wie es doch Steiner fordert. Andererseits sind die Ecken von \(\mathfrak P'\) zugleich die Ecken eines bestimmten konvexen Polyeders; dieses braucht aber nicht isomorph zu \(\mathfrak P\) zu sein. Wir führen dies nur an, weil eine flüchtige Überlegung leicht zu der irrigen Meinung führt, die erste Steinersche Frage müsse wenigstens bei allen Dreieckspolyedern bejaht werden\footnote{s. M. Brückner „Vielecke und Vielflache“, Leipzig 1900, S. 163 Anmerkung.}.

Wir wollen einen Typus, innerhalb dessen ein konvexes einer Kugel ein- bzw. umbeschriebenes Polyeder existiert, kurz einen „\emph{ein}“- bzw. „\emph{\Example{79}umschreibbaren Typus}“ nennen. Beide Arten von Typen stehen einander dual gegenüber. Ist nämlich das konvexe Polyeder \(\mathfrak P\) einer Kugel umbeschrieben, so bilden die Berührungspunkte der Flächen die Ecken eines der Kugel einbeschriebenen konvexen Polyeders \(\mathfrak P'\). \(\mathfrak P\) und \(\mathfrak P'\) repräsentieren reziproke Typen. Der Mittelpunkt \(M\) der Kugel ist hierbei ein innerer Punkt von \(\mathfrak P'\); denn in dem Polarsystem der Kugel, welches die reziproke Beziehung zwischen \(\mathfrak P\) und \(\mathfrak P'\) vermittelt, entspricht dem Punkte \(M\) die uneigentliche Ebene, also eine Ebene, die \(\mathfrak P\) nicht schneidet. Nehmen wir umgekehrt an, \(\mathfrak P'\) sei ein einer Kugel einbeschriebenes konvexes Polyeder. Ist dann der Mittelpunkt \(M\) der Kugel ein innerer Punkt von \(\mathfrak P'\), so begrenzen die Tangentialebenen der Ecken von \(\mathfrak P'\) ein der Kugel umbeschriebenes konvexes Polyeder \(\mathfrak P\), das zu \(\mathfrak P'\) reziprok ist. Ist \(M\) kein innerer Punkt von \(\mathfrak P'\), so sei \(O\) ein solcher. Es gibt nun, da \(O\) und \(M\) im Innern der Kugel liegen, Kollineationen, die die Kugel in sich selbst und \(O\) in \(M\) überführen. Eine solche Kollineation führt \(\mathfrak P'\) in ein isomorphes, \NFolio{18}{139}derselben Kugel einbeschriebenes Polyeder \(\mathfrak P''\) über, das \(M\) im Innern enthält. Die Tangentialebenen in den Ecken von \(\mathfrak P''\) begrenzen dann ein der Kugel umbeschriebenes Polyeder, das zu \(\mathfrak P''\), also auch zu \(\mathfrak P'\) reziprok ist.

Es bedeute nun \(\mathfrak T\) irgend einen umschreibbaren Typus. \(\mathfrak P\) sei ein beliebiges Polyeder vom Typus \(\mathfrak T\), \(\mathfrak P'\) ein solches, das einer Kugel umbeschrieben ist; \(\mathfrak J\) bezeichne eine isomorphe Beziehung zwischen \(\mathfrak P\) und \(\mathfrak P'\). Aus dem System der Flächen von \(\mathfrak P\) denken wir uns ein solches Teilsystem \(\mathfrak F_1\) herausgegriffen, in dem nicht irgend zwei benachbarte Flächen vorkommen. \(\mathfrak K\) sei das System der in den Flächen von \(\mathfrak F_1\) auftretenden Kanten, \(\mathfrak F_2\) das System derjenigen Flächen, die wenigstens mit einer Fläche von \(\mathfrak F_1\) benachbart sind oder --- was dasselbe besagt --- die, ohne zu \(\mathfrak F_1\) zu gehören, wenigstens eine Kante aus \(\mathfrak K\) enthalten. Jede Kante aus \(\mathfrak K\) gehört also zu einer Fläche aus \(\mathfrak F_1\) und zu einer aus \(\mathfrak F_2\); aber eine Fläche aus \(\mathfrak F_2\) kann auch Kanten enthalten, die nicht zu \(\mathfrak K\) gehören. Die Anzahl der Flächen aus \(\mathfrak F_1\) sei \(p\), die der Flächen aus \(\mathfrak F_2\) sei \(q\).

Wir kommen nun zum Polyeder \(\mathfrak P'\), das einer Kugel umbeschrieben ist. Jede Fläche von \(\mathfrak P'\) zerlegen wir in Dreiecke, indem wir den Berührungspunkt mit den Ecken verbinden. Jede Kante von \(\mathfrak P'\) tritt, da sie bei zwei Flächen vorkommt, auch bei zwei der so entstehenden Dreiecke als Seite auf. Diese sind in der Weise kongruent, daß das eine in das andere durch Drehung um die gemeinsame Kante übergeführt werden kann. Den der Kante von \(\mathfrak P'\) in einem solchen Dreieck gegenüberliegenden Winkel nennen wir den \emph{der Kante zugeordneten Winkel}.

Durch den Isomorphismus \(\mathfrak J\) werden den Systemen \(\mathfrak F_1,\mathfrak K,\mathfrak F_2\) Systeme \(\mathfrak F_1',\mathfrak K_1',\mathfrak F_2'\)\Sic{18-8} zugeordnet. \(\mathfrak F_1'\) besteht aus \(p\), \(\mathfrak F_2'\) aus \(q\) Flächen von \(\mathfrak P'\). Jede Kante aus \(\mathfrak K'\) gehört zu einer Fläche aus \(\mathfrak F_1'\) und zu einer aus \(\mathfrak F_2'\). Mit \(\mathfrak K'\) sind alle Kanten der Flächen aus \(\mathfrak F_1'\), aber nicht notwendig die aller Flächen aus \(\mathfrak F_2'\) erschöpft. Jeder Kante aus \(\mathfrak K'\) ist ein Winkel zugeordnet. Die Summe dieser Winkel sei \(w\). Dann ist \(w=2p\pi\); denn die Kanten einer Fläche von \(\mathfrak F_1'\) gehören alle zu \(\mathfrak K'\), die Summe der ihnen entsprechenden Winkel ist \(2\pi\), und jede Kante aus \(\mathfrak K'\) tritt bei einer und nur einer Fläche aus \(\mathfrak F'\)\Sic{18-9} auf. Addieren wir in gleicher Weise die zu den Kanten der Flächen von \(\mathfrak F_2\)\Sic{18-10} gehörigen Winkel, so erhalten wir \(2q\pi\). In dieser Summe sind die zu den Kanten von \(\mathfrak K'\) gehörigen Winkel auch alle enthalten, im allgemeinen aber auch noch andere. Mithin ist \(2q\pi\geq w\), also \(2q\pi\geq2p\pi\), \(q\geq p\). Der Fall \(q=p\) wird nur dann eintreten, wenn auch alle Kanten der Flächen von \(\mathfrak F_2\)\Sic{18-10} zu \(\mathfrak K'\) gehören. In diesem Falle müssen mit \(\mathfrak F_1',\mathfrak F_2'\) alle Flächen, mit \(\mathfrak K'\) alle Kanten von \(\mathfrak P'\), also mit \(\mathfrak K\) alle Kanten von \(\mathfrak P\) erschöpft sein.

Wir erhalten so den Satz:

\emph{Greift man bei einem konvexen Polyeder, das einem umschreibbaren Typus angehört, \(p\) Flächen heraus, von denen keine zwei benachbart sind, so ist die Anzahl \(q\) derjenigen Flächen, die mit wenigstens einer der herausgegriffenen benachbart sind, \(\geq p\). Im Falle \(p=q\) muß jede Kante des Polyeders einer der herausgegriffenen Flächen angehören.}

Auf Grund dieses Satzes ist es nun leicht, Typen \emph{und zwar auch Dreikantstypen} anzugeben, die nicht umschreibbar sind. --- Es bezeichne \(\mathfrak P\) irgendein konvexes Polyeder mit \(e\) Ecken und \(f\) Flächen. Aus ihm leiten wir ein zweites \(\mathfrak P'\) mit \(e+f\) Flächen und lauter dreikantigen Ecken ab, indem wir den Prozeß des Eckenabschneidens (§ 12) auf alle Ecken von \(\mathfrak P\) anwenden, doch so, daß keine Kante von \(\mathfrak P\) vollständig weggeschnitten wird. Unter den \(e\) Flächen, die hierbei an die Stelle der \(e\) Ecken von \(\mathfrak P\) getreten sind, kommen benachbarte nicht vor, jede der übrigen \(f\) Flächen ist mit mindestens dreien der zuerst genannten \(e\) Flächen benachbart und enthält noch Kanten, die in diesen Flächen nicht auftreten. Soll also \(\mathfrak P'\) einem umschreibbaren Typus angehören, so muß \(f>e\) sein. M. a. W.: \emph{Wenn das Polyeder \(\mathfrak P\), von dem wir ausgingen, mehr Ecken als Flächen \NFolio{18}{140}hat, oder wenn es ebenso viele Ecken wie Flächen hat, so wird der Typus von \(\mathfrak P'\) nicht umschreibbar sein. Wir sehen aber weiter, daß es innerhalb dieses Typus auch kein bestes Polyeder geben kann;} denn ein solches müßte (§ 4)\Sic{18-11}, da es sich um einen Dreikantstypus handelt, einer Kugel umbeschrieben sein (und sogar der weitergehenden \Example{50}Lindelöfschen Bedingung genügen).

Es mag noch erwähnt werden, daß schon unter den sehr bekannten halbregulären Polyedern sich verschiedene finden, die nicht-umschreibbare bzw. nicht-\Example{21}einschreibbare Typen repräsentieren. Zu den letzteren gehören z. B. Rhombendodekaeder, Pyramidentetraeder, -oktaeder und -ikosaeder.

\section*{§ 14.}

Die am Ende von § 1 erwähnte Frage Steiners muß, wie die letzten Untersuchungen zeigen, so formuliert werden, daß sie nicht die Existenz eines besten Polyeders für jeden Typus voraussetzt. Wir fragen also: \emph{Muß ein Polyeder, wenn es innerhalb seines Typus ein bestes ist, der Lindelöfschen Bedingung genügen?} Die Frage ist, wie wir sahen (§ 4)\Sic{18-11} bei Dreikantstypen zu bejahen. Daß es nicht so für alle Typen ist, wird man nach den bisherigen Erörterungen schon vermuten. Wir begnügen uns damit, die Vermutung durch ein einziges Beispiel zu bestätigen.

\begin{center} \Fig[\Sic{18-14}]{18-5} \end{center}

Zunächst schicken wir einige Betrachtungen voraus, die sich auf Polyeder \(\mathfrak P\) beziehen, welche der Lindelöfschen Bedingung genügen. Wenn bei einem solchen Polyeder zwei benachbarte Dreiecke \(ABC\) und \(ABD\) vorkommen, so müssen sie in der Weise kongruent sein, daß durch Drehung um die gemeinsame Kante das eine in das andere übergeführt werden kann; denn wenn \(S\) und \(S'\) die Schwerpunkte sind, so folgt, weil in ihnen die Flächen von einer und derselben Kugel berührt werden, die Kongruenz \(ABS\cong ABS'\), sodann aber nach bekannten Eigenschaften des Dreiecksschwerpunktes die Kongruenz \(ABC\cong ABD\). Man ersieht hieraus z. B., daß wenn \(\mathfrak P\) ein Trigonalpolyeder ist, alle Dreiecke kongruent sind. Wenn überdies in \(\mathfrak P\) eine Ecke vorkommt, von der eine ungerade Anzahl von Kanten ausgeht, so werden die Dreiecke gleichschenklig, und wenn zwei benachbarte solche Ecken vorkommen, gleichseitig sein. Durch derartige Betrachtungen läßt sich bei vielen Typen die Unerfüllbarkeit der Lindelöfschen Bedingung nachweisen, was natürlich nicht ausschließt, daß umschreibbare Typen vorliegen. Wir wollen jetzt den Typus \(\mathfrak T\) des in der Figur dargestellten sechseckigen Siebenflachs mit dem Schema:
\[\begin{gathered} ABM,\quad BCM,\quad CDM,\quad ABN,\\ BCN,\quad CDN,\quad AMDN \end{gathered} \tag{46}\]
untersuchen. Nehmen wir an, die Lindelöfsche Bedingung sei erfüllt. Dann ergibt sich sofort die Kongruenz aller 6 Dreiecke; und zwar müßten, wenn wir die 11 Kanten in 3 Klassen \(a,b,c\) in der Weise einteilen, wie dies in der Figur kenntlich gemacht ist, die zu derselben Klasse gehörigen Kanten gleiche Längen haben. In jedem Dreieck haben wir eine \(a\)-, eine \(b\)- und eine \(c\)-Kante, und wenn wir das Dreieck von seinem Schwerpunkte aus in 3 Dreiecke zerlegen, so werden die diesen Kanten gegenüberliegenden Winkel \(\alpha,\beta,\gamma\) bei jedem Dreieck dieselben sein. Da die Schwerpunkte zugleich Berührungspunkte einer einbeschriebenen Kugel sein sollen, so sind \(\alpha,\beta,\gamma\) die den Kanten zugeordneten Winkel (§ 13). Die den Kanten einer und derselben Klasse zugeordneten \NFolio{18}{141}Winkel müssen also alle untereinander gleich sein. Die Summe der den Kanten einer Fläche entsprechenden Winkel ist stets \(2\pi\). Dies würde für jedes Dreieck die Gleichung \(\alpha+\beta+\gamma=2\pi\), für das Viereck aber \(2\alpha+2\beta=2\pi\) ergeben. Aus beiden Gleichungen würde \(\gamma=\pi\) folgen, was natürlich unmöglich ist. Die Annahme, die Lindelöfsche Bedingung sei erfüllt, führt also zu einem Widerspruch.

Wir wollen nun zeigen, daß es gleichwohl innerhalb des Typus \(\mathfrak T\) ein bestes Polyeder geben muß. Zu diesem Zweck erinnern wir an das Steinersche Symmetrisierungsverfahren. Es seien ein konvexer Körper \(\mathfrak K\) und eine Ebene \(\varepsilon\) gegeben. Wir betrachten die zu \(\varepsilon\) senkrechten Geraden, welche \(\mathfrak K\) treffen. Jede solche Gerade \(g\) hat mit \(\mathfrak K\) eine Strecke \(s\) oder einen Punkt \(P\) gemein. Wir denken uns allemal die Strecke \(s\) in \(g\) unter Wahrung der Länge so verschoben, daß ihr Mittelpunkt in \(\varepsilon\) fällt, bzw. den Punkt \(P\) in den Schnittpunkt von \(g\) und \(\varepsilon\) verlegt. So entsteht aus \(\mathfrak K\) ein neuer konvexer Körper \(\mathfrak K'\), der bezüglich \(\varepsilon\) symmetrisch ist und dasselbe Volumen wie \(\mathfrak K\) hat. Wenn \(\mathfrak K\) selbst schon eine zu \(\varepsilon\) parallele Symmetrieebene hat, so ist \(\mathfrak K'\) zu \(\mathfrak K\) kongruent, in allen andern Fällen hat \(\mathfrak K'\) eine kleinere Oberfläche als \(\mathfrak K\), ist also besser als \(\mathfrak K\).

Auf Polyeder angewandt führt das Verfahren stets wieder zu Polyedern, wobei aber im allgemeinen eine Vermehrung der Ecken- und Flächenzahl stattfindet. Zu den wenigen Typen, innerhalb deren jedes einzelne Polyeder eine Symmetrisierung ohne Änderung des Typus zuläßt, gehört der von uns betrachtete. Wir gehen von einem beliebigen Polyeder \(\mathfrak P\) des Typus \(\mathfrak T\) aus; \(\varepsilon\) sei die Ebene durch den Mittelpunkt der Vierecksdiagonale \(MN\) und senkrecht zu dieser. Beachten wir, daß \(\mathfrak P\) sich aus den 3 Tetraedern \(MNAB,MNBC,MNCD\) zusammensetzt, so sehen wir sogleich, daß durch Symmetrisierung bezüglich \(\varepsilon\) ein isomorphes Polyeder entsteht, indem die Ecken \(M,N\) festbleiben, während \(A,B,C,D\) durch ihre Projektionen \(A',B',C',D'\) auf \(\varepsilon\) ersetzt werden.

Da hierbei eine Verbesserung erzielt wird, können wir uns auf die Untersuchung solcher Polyeder beschränken, welche die erwähnte Symmetrie bereits besitzen. Dabei kann, weil ähnliche Polyeder hier nicht unterschieden zu werden brauchen, der Abstand \(MN\) noch vorgeschrieben und festgehalten werden. Wir nehmen also die Punkte \(M\) und \(N\) willkürlich an, legen durch den Mittelpunkt \(O\) von \(MN\) die senkrechte Ebene \(\varepsilon\), ziehen in dieser durch \(O\) eine Gerade \(g\) und nennen \(g_1,g_2\) die beiden Halbgeraden, in die sie durch \(O\) geteilt wird. Diese Elemente halten wir fest, unter \(A\) verstehen wir einen in \(g_1\), unter \(D\) einen in \(g_2\) variablen Punkt, während \(B\) und \(C\) in der einen durch \(g\) begrenzten Halbebene von \(\varepsilon\) variabel sind, doch so, daß das Viereck \(ABCD\) ständig konvex ist. \(M,N,A,B,C,D\) bilden das Eckensystem \(\mathfrak S\) eines konvexen Polyeders \(\mathfrak P\) mit dem Schema (46), und es kommt darauf an, in der Menge der so erhaltenen Polyeder ein bestes nachzuweisen; dieses wird alsdann auch ein bestes innerhalb des ganzen Typus sein. Wir können uns ferner auf solche Systeme \(\mathfrak S\) beschränken, für welche der \(\varkappa\)-Wert von \(\mathfrak P\) \(\leq\varkappa_0=216\sqrt3\) ist. Für jedes solche Polyeder wird
\[ r\geq\frac{c_0s}{\varkappa}\geq\frac{c_0s_0}{\varkappa_0}, \]
wo \(r\) den Radius einer größten in \(\mathfrak P\) enthaltenen Kugel, \(c_0\) die in § 12 eingeführte Konstante, \(s\) den größten Abstand zweier Punkte von \(\mathfrak P\) bedeutet und \(s_0=MN\) gesetzt ist. Damit ist für \(r\) im Bereiche der von uns betrachteten Polyeder eine untere Schranke in dem Werte
\[ r_0=\frac{c_0s_0}{\varkappa_0} \]
nachgewiesen. Andererseits stellt \(\frac{s_0}2\) selbst eine obere Schranke für \(r\) dar, da eine ganz in \(\mathfrak P\) enthaltene Kugel auch zwischen den Parallelebenen zu \(\varepsilon\) liegen muß, die durch \(M\) und \(N\) gehen. Es folgt also\ \NFolio{18}{142}\[ \frac12s_0\geq r\geq\frac{c_0s}{\varkappa} \geq\frac{c_0s}{\varkappa_0}, \qquad s\leq\frac{s_0\varkappa_0}{2c_0}. \]
Die letzte Ungleichung zeigt, daß die Menge der zugelassenen Systeme \(\mathfrak S\) beschränkt ist. Um sie abgeschlossen zu machen, müssen wir noch die Grenzlagen der bisher zugelassenen Systeme hinzunehmen. Im Bereiche \(\mathfrak B\) der Polyeder, die zu der so erweiterten Menge von Systemen \(\mathfrak S\) gehören, gibt es dann sicher ein bestes. Die hier möglichen Grenzlagen lassen sich nun leicht übersehen. Sie können nur so zustande kommen, daß entweder 1) einer der Punkte \(A,D\) in \(O\) hineinrückt oder 2) ein Zusammenfallen eines der Punktepaare \(AB,BC,CD\) stattfindet oder 3) eines der Tripel \(ABC,BCD\) in einer Geraden gelegen ist. Es können auch mehrere der genannten Fälle zugleich eintreten, doch ist (durch das Vorhandensein einer positiven untern Schranke für \(r\)) ausgeschlossen, daß \(A,B,C,D\) in einer Geraden liegen. Tritt der 1. Fall ein, so wird \(\mathfrak P\) eine 6-flächige Doppelpyramide. Wenn z. B. \(A\) nach \(O\) rückt, degeneriert das Viereck zum Dreieck \(MND\), die beiden Dreiecke mit der Kante \(AB\) verschmelzen zu dem einen \(MNB\); die Doppelpyramide setzt sich aus den 3-seitigen Pyramiden mit der gemeinsamen Grundfläche \(MNC\) und den Spitzen \(B\) und \(D\) zusammen. Im 2. und 3. Fall wird \(\mathfrak P\) eine 4-seitige Pyramide; so, wenn \(B\) in die Strecke \(AC\) tritt oder mit \(A\) oder \(C\) zusammenfällt, die Pyramide mit der Grundfläche \(AMDN\) und der Spitze \(C\). Beim gleichzeitigen Eintreten mehrerer Ausartungen wird \(ABCD\) ein Dreieck, von dem eine Ecke in \(O\) liegt, und \(\mathfrak P\) ein Tetraeder. Für die drei in Betracht kommenden Grenztypen sind die besten Polyeder bekannt und unter diesen dreien ist wieder die 6-flächige Doppelpyramide das beste. Können wir zeigen, daß es unter den Polyedern vom Typus \(\mathfrak T\) noch bessere gibt, so ist der Nachweis eines besten Polyeders vom Typus \(\mathfrak T\) erbracht.

\begin{center} \Fig[\Sic{18-15}]{18-6}\qquad \Fig[\Sic{18-15}]{18-7} \end{center}

Es sei \(\mathfrak P_0\) die beste 6-flächige Doppelpyramide. Sie setzt sich aus zwei Tetraedern \(MNBA\) und \(MNBC\) zusammen, deren gemeinsame Grundfläche regulär ist. Die begrenzenden Dreiecke sind gleichschenklig rechtwinklig, \(A\) und \(C\) die Scheitel der rechten Winkel. Setzen wir die Länge der von \(A\) und \(C\) ausgehenden Kanten \(=1\), so erhalten wir für Oberfläche \(F\) und Volumen \(V\) die Werte
\[ F=6\cdot\frac12=3,\qquad V=2\cdot\frac16=\frac13. \]
Im gleichseitigen Dreieck \(MNB\) wird die Seite \(=\sqrt2\), der Radius des einbeschriebenen \NFolio{18}{143}Kreises \(=\frac1{\sqrt6}\). Nennen wir seinen Mittelpunkt \(O\) und \(E\) den Mittelpunkt der Kante \(MN\), so ist
\[ OE=\frac1{\sqrt6},\qquad CE=\frac1{\sqrt2},\qquad OC=\frac1{\sqrt3}. \]
\(\sphericalangle AEC\) stellt den Innenwinkel des Polyeders \(\mathfrak P_0\) an der Kante \(MN\) dar. Wir setzen \(\sphericalangle AEC=\omega\); dann ist
\[ \sphericalangle OEC=\frac\omega2,\qquad \operatorname{ctg}\frac\omega2=\frac{OE}{OC}=\frac1{\sqrt2}. \]
\(\frac\omega2\) ist hiernach \(>\frac\pi4\), \(\omega\) ein stumpfer Winkel.

Wir ziehen nun die Strecke \(AE\), die wir über \(E\) hinaus um ein kleines variables Stück \(ED\) verlängern. Die Projektion \(D'\) des Punktes \(D\) auf die Ebene \(MNC\) fällt, weil \(\sphericalangle CED=\pi-\omega\) spitz ist, in die Dreiecksfläche \(MNC\) hinein und zwar in die Strecke \(CE\). Setzen wir auf die Fläche \(MNC\) ein Tetraeder mit der Spitze \(D\) auf, so vereinigt sich dessen Fläche \(MND\) mit der Fläche \(MNA\) von \(\mathfrak P_0\) zu einem Viereck \(MANB\)\Sic{18-12}, und das entstehende Polyeder \(\mathfrak P_1\) hat das Schema (46), ist also vom Typus \(\mathfrak T\). Wir wollen zeigen, daß \(\mathfrak P_1\), wenn \(ED\) bzw. die Höhe \(dh=D'D\) des aufgesetzten Tetraeders hinlänglich klein gewählt wird, besser als \(\mathfrak P_0\) ist.

Beim Übergange von \(\mathfrak P_0\) zu \(\mathfrak P_1\) wird
\[ dV=\frac13MNC\cdot dh=\frac16dh. \]
Der Zuwachs der Oberfläche ist
\[ \begin{gathered} MND+NCD+CMD-MNC\\ =(MND-MND')+(NCD-NCD')+(CMD-CMD'). \end{gathered} \]
Jede der drei Klammergrößen stellt die Differenz zwischen einer Seitenfläche des aufgesetzten Tetraeders und ihrer Projektion auf die Grundfläche dar. Da die Winkel, welche die Flächen \(NCD\) und \(CMD\) mit der Grundfläche bilden, mit \(ED\) bzw. mit \(dh\) unendlich klein werden, werden die Differenzen \(NCD-NCD'\) und \(CMD-CMD'\) unendlich klein wie \((dh)^2\) und kommen daher für die Berechnung von \(dF\) nicht in Betracht. Ferner ist
\begin{align*} MND-MND' &=MND\bigl(1-\cos(\pi-\omega)\bigr) =MND(1+\cos\omega)\\ &=\frac12MN\cdot ED(1+\cos\omega) =\frac12\sqrt2\,\frac{dh}{\sin\omega}(1+\cos\omega)\\ &=\frac1{\sqrt2}\operatorname{ctg}\frac\omega2\,dh =\frac12dh, \end{align*}
also
\[ dF=\frac12dh, \]
und somit
\[ 3V\cdot dF-2F\cdot dV=dV\Sic{18-13}-6dV=-\frac12dh<0. \]
Dies zeigt, daß \(\mathfrak P_1\) in der Tat besser als \(\mathfrak P_0\) ist. Es muß also innerhalb des Typus \(\mathfrak T\) ein bestes Polyeder geben. Daß dieses nicht der Lindelöfschen Bedingung genügen kann, haben wir früher gesehen.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{19}{1897}{\texorpdfstring{Homogene lineare Congruenzen}{Homogene lineare Congruenzen}}
\PaperTitle{Homogene lineare Congruenzen.}\SourceLine{Jahresbericht der Deutschen Mathematiker-Vereinigung 5 (1897), 87} \begin{center} \NFolio{19}{87}Von E. Steinitz (Berlin). \end{center}

Liegt ein System homogener linearer Congruenzen mit \(n\) Unbekannten nach einer natürlichen Zahl \(m\) als Modul vor
\[\left.\begin{array}{ccccc} a_{11}x_1 & + & \cdots & + & a_{1n}x_n \equiv 0 \\ \dots & \dots & \dots & \dots & \dots \\ \dots & \dots & \dots & \dots & \dots \\ a_{k1}x_1 & + & \cdots & + & a_{kn}x_n \equiv 0 \end{array}\right\} \pmod{m},\]
so bilden die \(k\) Coefficientensysteme die Basis eines Moduls im Sinne von Dedekind. Sind
\[e_1, e_2, \ldots, e_n\]
die Invarianten dieses Moduls, wo für den Fall, dass der Rang \(r\) kleiner als \(n\) ist, \(e_{r+1} = e_{r+2} = \cdots = e_n = 0\) zu setzen ist, und wird mit \((e_i, m)\) der grösste gemeinsame Teiler der Zahlen \(e_i\) und \(m\) bezeichnet, so stellt die Gesamtheit der Lösungssysteme der gegebenen Congruenzen einen Modul dar, welcher die Invarianten
\[\frac{m}{(e_n, m)}, \frac{m}{(e_{n-1}, m)}, \cdots, \frac{m}{(e_1, m)}\]
besitzt.

Der im Vorstehenden gegebene Satz bildet das Fundament der Theorie der linearen homogenen Congruenzen, aus welchem alle Sätze dieser Theorie entweder unmittelbar als specielle Fälle sich ergeben oder doch mit Hülfe einfacher Betrachtungen abgeleitet werden können.

Dies darzulegen, war der Zweck des Vortrages. Eine ausführlichere Publication des Gegenstandes im Zusammenhange mit anderen Untersuchungen soll später an anderer Stelle erfolgen.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{20}{1903}{\texorpdfstring{Über die linearen Transformationen, welche eine Determinante in sich überführen}{Über die linearen Transformationen, welche eine Determinante in sich überführen}}
\PaperTitle{Über die linearen Transformationen, welche eine Determinante in sich überführen.}\SourceLine{Sitzungsberichte der Berliner Mathematischen Gesellschaft 2 (1903), 47--52} \begin{center} \NFolio{20}{47}Von Ernst Steinitz. \end{center}

Sind \(u_{ik}\) \((i, k = 1, \ldots, n)\) \(n^2\) unabhängige Veränderliche, so ist die Determinante \(|u_{ik}|\) eine Form \(n\)ten Grades derselben. Werden die \(n^2\) Elemente einer linearen Transformation mit konstanten Koeffizienten und nicht verschwindender Determinante unterworfen
\[u_{ik} = \sum\limits_{lm} c^{(ik)}_{lm} \cdot v_{lm}, \qquad (i, k, l, m = 1, \ldots, n) \tag{1}\]
so geht die Form in eine Form \(n\)ten Grades der Veränderlichen \(v_{ik}\) über. Es sollen nun aus der Gesamtheit aller Transformationen (1) diejenigen aufgesucht werden, welche die Determinante \(|u_{ik}|\), abgesehen von einem konstanten Faktor, in sich transformieren, d. h. die Gleichung
\[|u_{ik}| = \varrho\, |v_{ik}| \tag{2}\]
nach sich ziehen, worin \(\varrho\) eine Konstante bedeutet. Dabei sollen zwei Transformationen, deren Koeffizienten sich nur um einen konstanten, d. i. von \(i\), \(k\), \(l\), \(m\) unabhängigen Faktor unterscheiden, nicht als verschieden angesehen werden.

Das Multiplikationstheorem der Determinanten führt auf derartige Transformationen. Sind nämlich \(v_{ik}\) \((i, k = 1, \ldots, n)\) unabhängige Variable, \(a_{ik}\) und \(b_{ik}\) \((i, k = 1, \ldots, n)\) Konstanten, sind ferner die Determinanten \(|a_{ik}| = A\) und \(|b_{ik}| = B\) von Null verschieden, und bildet man nach der gewöhnlichen Kompositionsregel für quadratische Systeme
\[(a_{ik}) \cdot (v_{ik}) = \left(\sum\limits_{l=1}^{n} a_{il} \cdot v_{lk}\right), \quad (v_{ik}) \cdot (b_{ik}) = \left(\sum\limits_{m=1}^{n} b_{mk} \cdot v_{im}\right),\]
so ist, wenn noch
\[u_{ik} = \sum\limits_{l} a_{il} \cdot v_{lk} \tag{3}\]
bezw. \((i, k, l, m = 1, \ldots, n)\)
\[u_{ik} = \sum\limits_{m} b_{mk} \cdot v_{im} \tag{4}\]
gesetzt wird,
\[|u_{ik}| = A \cdot |v_{ik}| \quad \text{bezw.} \quad |u_{ik}| = B \cdot |v_{ik}|,\]
d. h. die Transformationen (3) und (4) führen die Determinante \(|u_{ik}|\) in sich über. Daß ferner die Determinanten der Transformationen (3) und (4) von Null verschieden sind, erkennt man aus der Auflösbarkeit dieser Gleichungen nach den \(v_{ik}\), auch sieht man leicht, daß diese Determinanten die Werte \(A^n\) und \(B^n\) haben.

Die Gesamtheit aller Transformationen (3) bildet eine Gruppe \(G'\), ebenso die Gesamtheit aller Transformationen von der Form (4) eine Gruppe \NFolio{20}{48}\(G''\). \(G'\) und \(G''\) erzeugen eine größere Gruppe \(G\) von Transformationen der Determinante in sich. Jede Transformation von \(G\) hat die Form
\[u_{ik} = \sum\limits_{lm} a_{il} \cdot b_{mk} \cdot v_{lm} \qquad (i, k, l, m = 1, \ldots, n) \tag{5}\]
und ergibt sich durch Zusammensetzung einer Transformation (3) mit einer Transformation (4). Dabei können zwei verschiedene Zusammensetzungen nicht zu derselben Transformation (5) führen. Denn sollen die Transformationen
\[u_{ik} = \sum\limits_{lm} a_{il} \cdot b_{mk} \cdot v_{lm} \quad \text{und} \quad u_{ik} = \sum\limits_{lm} a'_{il} \cdot b'_{mk} \cdot v_{lm}\]
mit einander identisch sein, also Gleichungen von der Form
\[a_{il} \cdot b_{mk} = \varrho \cdot a'_{il} \cdot b'_{mk} \qquad (i, k, l, m = 1, \ldots, n)\]
bestehen, und sind etwa die Elemente \(a_{pq}\) und \(b_{rs}\) von Null verschieden, so folgt aus den letzten Gleichungen, wenn noch
\[\varrho \cdot \frac{a'_{pq}}{a_{pq}} = \sigma, \quad \varrho \cdot \frac{b'_{rs}}{b_{rs}} = \tau\]
gesetzt wird,
\[b_{mk} = \sigma \cdot b'_{mk}, \quad a_{il} = \tau \cdot a'_{il}, \qquad (i, k, l, m = 1, \ldots, n)\]
wo \(\sigma\) und \(\tau\) von \(i\), \(k\), \(l\), \(m\) unabhängig sind.

Mit den Transformationen (5) sind aber (für \(n > 1\)) nicht alle Transformationen erschöpft, welche die Determinante invariant lassen. Offenbar nämlich gehört zu den letzteren auch die Transformation
\[u_{ik} = v_{ki}, \qquad (i, k = 1, \ldots, n)\]
und man erhält, wenn man jede Transformation (5) mit ihr zusammensetzt, noch die Transformationen
\[u_{ik} = \sum\limits_{lm} a_{im} \cdot b_{lk} \cdot v_{lm}. \qquad (i, k, l, m = 1, \ldots, n) \tag{6}\]
Dieselben sind von den Transformationen (5) durchaus verschieden. Die Identität zweier Transformationen \(u_{ik} = \sum\limits_{lm} a_{il} \cdot b_{mk} \cdot v_{lm}\) und \(u_{ik} = \sum\limits_{lm} a'_{im} \cdot b'_{lk} \cdot v_{lm}\) würde sich nämlich in den Gleichungen
\[a_{il} \cdot b_{mk} = \varrho \cdot a'_{im} \cdot b'_{lk} \qquad (i, k, l, m = 1, \ldots, n)\]
aussprechen, und man könnte, weil \(|a_{il}| \neq 0\), \(|b'_{lk}| \neq 0\) ist, für irgend ein beliebiges \(l\) noch \(i\) und \(k\) so bestimmen, daß \(a_{il} \neq 0\), \(b'_{lk} \neq 0\) wird. Dann würde für ein \(j \gtrless i\) aus
\[a_{il} \cdot b_{mk} = \varrho \cdot a'_{im} \cdot b'_{lk} \quad \text{und} \quad a_{jl} \cdot b_{mk} = \varrho \cdot a'_{jm} \cdot b'_{lk} \qquad (m = 1, \ldots, n)\]
folgen:
\[a'_{jm} = \frac{a_{jl}}{\varrho \cdot b'_{lk}} \cdot b_{mk} = \frac{a_{jl}}{\varrho \cdot b'_{lk}} \cdot \frac{\varrho \cdot b'_{lk}}{a_{il}} \cdot a'_{im}\] \NFolio{20}{49}also
\[a'_{jm} = \frac{a_{jl}}{a_{il}} \cdot a'_{im}, \qquad (m = 1, \ldots, n)\]
was mit der Annahme \(|a'_{ik}| \neq 0\) unvereinbar ist.

Wir werden aber zeigen, daß durch (5) und (6) alle Transformationen dargestellt werden, welche die Determinante in sich überführen:

\emph{Theorem: Wenn eine Transformation von nicht verschwindender Determinante}
\[u_{ik} = \sum\limits_{lm} c^{(ik)}_{lm} \cdot v_{lm} \qquad (i, k, l, m = 1, \ldots, n) \tag{1}\]
\emph{die Gleichung}
\[|u_{ik}| = \varrho\, |v_{ik}| \tag{2}\]
\emph{zur Folge hat, so sind die Koeffizienten entweder von der Form}
\[c^{(ik)}_{lm} = a_{il} \cdot b_{mk} \tag{7}\]
\emph{oder von der Form}
\[c^{(ik)}_{lm} = a_{im} \cdot b_{lk}. \tag{8}\]

Bevor wir den Beweis allgemein führen, geben wir für den Fall \(n = 2\) eine geometrische Interpretation. Deutet man in diesem Falle \(u_{11}\), \(u_{12}\), \(u_{21}\), \(u_{22}\) als homogene Koordinaten der Punkte des Raumes, so stellt die Determinante \(u_{11} \cdot u_{22} - u_{12} \cdot u_{21}\), gleich Null gesetzt, eine allgemeine Fläche zweiten Grades \(F\) dar, und die Transformationen, welche die Determinante invariant lassen, werden zu Kollineationen, welche die Fläche in sich überführen. Es seien \(R_1\) und \(R_2\) die beiden Regelscharen von \(F\). Eine einfache Überlegung zeigt alsdann, daß durch die Gruppe \(G'\) der Kollineationen (3) unter den Strahlen der einen Regelschar, etwa \(R_1\), alle möglichen projektiven Vertauschungen hervorgerufen werden, während jeder Strahl der Schar \(R_2\) an seinem Platze bleibt. Bei den Kollineationen (4) (Gruppe \(G''\)) verhält es sich natürlich umgekehrt. Daraus folgt dann, daß die aus \(G'\) und \(G''\) kombinierte Gruppe der Kollineationen (5) alle Kollineationen umfaßt, welche jede der Regelscharen \(R_1\), \(R_2\) in sich überführen. Außer diesen kann es aber nur noch solche Kollineationen geben, welche \(R_1\) mit \(R_2\) vertauschen; und da alle diese Kollineationen sich durch die Kombination \emph{einer} von ihnen mit den sämtlichen früheren ergeben, so müssen sie alle durch (6) dargestellt werden. Damit wäre der Beweis für \(n = 2\) geführt.

Es liegt nahe, auch den Beweis des allgemeinen Falles in geometrisches Gewand zu kleiden, doch ziehen wir eine algebraische Behandlung vor.

\textbf{1.} Wenn irgend eine homogene Form \(U\) von Variabelen \(u\) durch lineare Transformation von nicht verschwindender Determinante in eine homogene Form \(V\) von Variabelen \(v\) übergeführt wird, so werden die nach den \(v\) genommenen partiellen Ableitungen einer bestimmten Ordnung \(r\) der Form \(V\) homogene lineare Funktionen der nach den \(u\) genommenen partiellen Ableitungen derselben Ordnung der Form \(U\); und umgekehrt. Wenn also für \NFolio{20}{50}irgend ein Wertsystem \(u\) bezw. \(v\) alle partiellen Ableitungen \(r\)ter Ordnung von \(U\) bezw. \(V\) verschwinden, so müssen für das entsprechende Wertsystem \(v\) bezw. \(u\) alle partiellen Ableitungen \(r\)ter Ordnung von \(V\) bezw. \(U\) verschwinden. Wir wenden diese Überlegung auf unseren Fall an, in welchem \(U = |u_{ik}|\), \(V = \varrho \cdot |v_{ik}|\) \((i, k = 1, \ldots, n)\) ist. Hier sind nun die partiellen Ableitungen \(r\)ter Ordnung von \(U\) bezw. \(V\) nichts anderes als die Subdeterminanten \((n - r)\)ten Grades aus dem System \((u_{ik})\) bezw. die mit \(\varrho\) multiplizierten Subdeterminanten \((n - r)\)ten Grades aus dem System \((v_{ik})\). Wenn also für ein Wertsystem \((u_{ik})\) alle Subdeterminanten eines bestimmten Grades verschwinden, so verschwinden für das entsprechende Wertsystem \((v_{ik})\) alle Subdeterminanten desselben Grades; und umgekehrt. Es gilt also der

\emph{Hilfssatz I. Wenn eine Transformation (1) die Gleichung (2) nach sich zieht, so haben je zwei einander vermöge der Transformation entsprechende Systeme \((u_{ik})\) und \((v_{ik})\) gleichen Rang.}

\textbf{2.} Wir fassen nun alle und nur die Systeme \((v_{ik})\) ins Auge, deren Rang gleich Eins ist. Wir erreichen diesen Zweck, indem wir
\[v_{ik} = v'_i \cdot v''_k \qquad (i, k = 1, \ldots, n) \tag{9}\]
setzen, wo die \(v'\) und \(v''\) unabhängige Variabele sind mit der einzigen Einschränkung, daß weder alle \(v'\) noch alle \(v''\) gleichzeitig verschwinden. Denn nicht nur ist jedes System \((v'_i \cdot v''_k)\) vom Range Eins, sondern es kann auch umgekehrt jedes System vom Range Eins in dieser Form dargestellt werden. Vermöge (1) und (9) werden jetzt die \(u_{ik}\) bilineare Formen der \(v'\) und \(v''\) nämlich
\[u_{ik} = \sum\limits_{lm} c^{(ik)}_{lm} \cdot v'_l \cdot v''_m. \qquad (i, k, l, m = 1, \ldots, n) \tag{10}\]
Aus Hilfssatz I folgt erstens, daß die durch die Gleichungen (10) in Abhängigkeit von einander gesetzten \(u_{ik}\) nur mehr fähig sind, quadratische Systeme vom Range Eins darzustellen, aber auch zweitens, daß sie fähig sind, \emph{jedes} quadratische System vom Range Eins darzustellen. Aus dem zweiten Umstande ergibt sich, daß keine der \(n^2\) Bilinearformen \(u_{ik}\) identisch verschwindet, und daß je zwei von ihnen wesentlich, d. h. nicht nur um einen konstanten Faktor, verschieden sind.

Es sei \(i \neq j\), \(k \neq l\). Da das System \((u_{ik})\) der durch (10) definierten Bilinearformen vom Range Eins ist, so folgt
\[\begin{vmatrix} u_{ik} & u_{il} \\ u_{jk} & u_{jl} \end{vmatrix} = 0 \quad \text{oder} \quad u_{ik} \cdot u_{jl} = u_{il} \cdot u_{jk}.\]
Die bilineare Form \(u_{ik}\) kann nicht irreduzibel sein; denn sonst müßte sie zufolge der letzten Gleichung in \(u_{il}\) oder in \(u_{jk}\) aufgehen, also mit \(u_{il}\) oder \(u_{jk}\), von einem konstanten Faktor abgesehen, übereinstimmen. Wir erhalten demnach:

\emph{Hilfssatz II. Wenn die Transformation (1) die Gleichung (2) nach sich zieht, so sind die durch (10) definierten bilinearen Formen \(u_{ik}\) sämtlich zerlegbar.}

\NFolio{20}{51}\textbf{3.} Eine zerlegbare Bilinearform der Variabelensysteme \(v'\) und \(v''\) ist das Produkt aus einer linearen Form der \(v'\) und einer linearen Form der \(v''\); diese Formen sind bis auf einen konstanten Faktor bestimmt. Es stelle
\[u_{11} = u'_1 \cdot u''_1\]
die Zerlegung von \(u_{11}\) dar, dergestalt, daß \(u'_1\) Linearform der \(v'\), \(u''_1\) Linearform der \(v''\) wird. Aus \(u'_1 \cdot u''_1 \cdot u_{22} = u_{11} \cdot u_{22} = u_{12} \cdot u_{21}\) folgt, daß von den beiden Linearformen \(u'_1\), \(u''_1\) die eine in \(u_{12}\), die andere in \(u_{21}\) aufgehen muß. Es sind also zwei Fälle möglich:

\emph{Erster Fall:} \(u'_1\) geht in \(u_{12}\), \(u''_1\) in \(u_{21}\) auf.

\emph{Zweiter Fall:} \(u'_1\) geht in \(u_{21}\), \(u''_1\) in \(u_{12}\) auf.

Wir behandeln den ersten Fall. Hier können wir setzen:
\[u_{12} = u'_1 \cdot u''_2, \quad u_{21} = u'_2 \cdot u''_1,\]
wo \(u''_2\) und \(u'_2\) lineare Formen der \(v''\) bezw. \(v'\) und von \(u''_1\) bezw. \(u'_1\) wesentlich verschieden sind, weil \(u_{11}\) von \(u_{12}\) und \(u_{21}\) wesentlich verschieden ist. Aus den letzten beiden Gleichungen und aus \(u_{11} = u'_1 \cdot u''_1\) folgt alsdann noch
\[u_{22} = u'_2 \cdot u''_2.\]
Betrachtet man nun für \(i > 2\), \(k > 2\) die Gleichungen \(u_{11} \cdot u_{i2} = u_{12} \cdot u_{i1}\) und \(u_{11} \cdot u_{2k} = u_{21} \cdot u_{1k}\), welche nach Division durch \(u'_1\) bezw. \(u''_1\) die Form \(u''_1 \cdot u_{i2} = u''_2 \cdot u_{i1}\) bezw. \(u'_1 \cdot u_{2k} = u'_2 u_{1k}\) annehmen, so folgt, daß \(u_{i1}\) durch \(u''_1\), \(u_{1k}\) durch \(u'_1\) teilbar ist, und man kann
\[u_{i1} = u'_i \cdot u''_1, \quad u_{1k} = u'_1 \cdot u''_k \qquad (i, k = 3, \ldots, n)\]
setzen, wo \(u'_i\) und \(u''_k\) lineare Formen der \(v'\) bezw. der \(v''\) sind. Endlich hat man \(u'_1 \cdot u''_1 \cdot u_{ik} = u_{11} \cdot u_{ik} = u_{i1} \cdot u_{1k} = u'_i \cdot u''_1 \cdot u'_1 \cdot u''_k\) und somit ganz allgemein die Gleichung
\[u_{ik} = u'_i \cdot u''_k. \qquad (i, k = 1, \ldots, n) \tag{11}\]
Da \((u_{ik})\) jedes System vom Range Eins darstellen kann, so sind
\[u_{11} = u'_1 \cdot u''_1, \quad u_{21} = u'_2 \cdot u''_1, \ldots \ldots u_{n1} = u'_n \cdot u''_1\]
und daher auch
\[u'_1, \quad u'_2, \ldots, \quad u'_n\]
beliebiger \(n\) Werte fähig. Es sind daher die Linearformen \(u'_1\), \(u'_2\), \(\ldots\), \(u'_n\) und aus gleichem Grunde die Linearformen \(u''_1\), \(u''_2\), \(\ldots\), \(u''_n\) von einander unabhängig. Ist also
\[u'_i = \sum\limits_{l} a_{il} v'_l, \quad u''_k = \sum\limits_{m} b_{mk} v''_m, \qquad (i, k, l, m = 1, \ldots, n) \tag{12}\]
so sind die Determinanten \(|a_{ik}|\) und \(|b_{ik}|\) von Null verschieden. Aus (11) und (12) folgt
\[u_{ik} = \sum\limits_{lm} a_{il} b_{mk} v'_l v''_m, \qquad (i, k, l, m = 1, \ldots, n) \tag{13}\] \NFolio{20}{52}und die Vergleichung von (10) und (13) ergibt, daß die Koeffizienten \(c^{(ik)}_{lm}\) die unter (7) angegebene Form haben.

Ganz ebenso erhält man in dem zweiten der oben angegebenen Fälle Gleichungen von der Form
\[u_{ik} = u'_k \cdot u''_i, \qquad (i, k = 1, \ldots, n) \tag{14}\]
wo die \(u'\) und \(u''\) dieselbe Bedeutung haben wie oben. Hier hat man nun
\[u'_k = \sum\limits_{l} b_{lk} \cdot v'_l, \quad u''_i = \sum\limits_{m} a_{im} \cdot v''_m \qquad (i, k, l, m = 1, \ldots, n) \tag{15}\]
zu setzen, um aus (14) und (15)
\[u_{ik} = \sum\limits_{lm} a_{im} \cdot b_{lk} \cdot v'_l \cdot v''_m \qquad (i, k, l, m = 1, \ldots, n) \tag{16}\]
zu erhalten und aus der Vergleichung von (10) und (16) die unter (8) angegebene Form der Koeffizienten zu konstatieren.

Damit ist der Nachweis des Theorems erbracht.

Beim Durchsuchen der Literatur fand ich das Theorem nur von S. Kantor (Sitzungsber. d. math.-phys. Klasse d. Akad. d. Wiss. zu München 1897, S. 370) angegeben mit der Bemerkung, es sollte auf den ersten Seiten jedes Lehrbuches der Determinanten stehen. J. Schur machte mich darauf aufmerksam, daß es auch bei Frobenius (Sitzungsber. d. Akad. d. Wiss. zu Berlin, 1897, S. 1011) vorkommt.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{21}{1905}{\texorpdfstring{Über die Anziehung hyperboloidischer Schalen}{Über die Anziehung hyperboloidischer Schalen}}
\PaperTitle{Über die Anziehung hyperboloidischer Schalen.}\SourceLine{Journal für die reine und angewandte Mathematik 129 (1905), 295--316} \begin{center} \NFolio{21}{295}Von Herrn E. Steinitz in Berlin. \end{center}

Die Aufgabe, die Anziehung eines homogenen Ellipsoids zu bestimmen, hat wie kaum ein anderes spezielles Problem der Potentialtheorie das Interesse der bedeutendsten Mathematiker auf sich gelenkt. Laplace gab die erste vollständige Lösung, andere Lösungen von Ivory, Gauss, Dirichlet folgten. Alle diese Mathematiker verfuhren durchaus analytisch, dagegen hat Chasles durch sehr elegante, wesentlich synthetisch-geometrische Betrachtungen das Problem bewältigt.

Es sind bei Chasles insbesondere zwei Sätze, von denen aus die ganze Theorie leicht beherrscht wird. Sie beziehen sich auf eine Masse, welche innerhalb des von zwei homothetischen, d. h. konzentrischen, ähnlichen und ähnlich liegenden Ellipsoiden begrenzten Raumes homogen ausgebreitet ist --- eine ellipsoidische Schale, wie wir kurz sagen wollen. Der erste, schon von Newton gefundene Satz besagt, daß innerhalb des von der Schale umschlossenen Raumes keine Anziehung herrscht, das Potential also konstant ist. Nach dem zweiten Satze, welcher sich nur auf den Fall einer unendlich dünnen Schale bezieht, stellen im äußeren Raum die konfokalen Ellipsoide die Flächen konstanten Potentials (Niveauflächen) dar. Chasles’ hauptsächlichstes Verdienst ist es, diesen Satz mit Hilfe eines Theorems von Ivory auf den ersten zurückgeführt zu haben. Sind einmal diese Sätze bewiesen, so sind auch die Ausdrücke für das Potential und die Anziehung der Schale leicht herzuleiten, und man gewinnt die entsprechenden Formeln für das Vollellipsoid, indem man dieses in ellipsoidische Schalen zerlegt.

Das hier in Rede stehende Problem ist später in mannigfacher Weise verallgemeinert bzw. erweitert worden. So wurden entsprechende Untersuchungen \NFolio{21}{296}für mehrdimensionale und nicht-euklidische Räume durchgeführt, man hat die Homogeneität durch allgemeinere Voraussetzungen über die Dichtigkeit ersetzt, man hat endlich statt des Newtonschen Anziehungsgesetzes andere zugrunde gelegt. Dagegen scheint die sehr naheliegende Ausdehnung der Untersuchung auf andere Flächen zweiten Grades noch nicht durchgeführt worden zu sein. Dies soll nun im folgenden geschehen; es wird sich dabei insbesondere um die Analoga der beiden oben angegebenen Sätze handeln, welche bei Chasles im Vordergrunde stehen. Der Umstand, daß hier Massen betrachtet werden, die sich ins Unendliche erstrecken, läßt die Zulässigkeit mancher in den Rechnungen vorkommenden Operationen nicht ohne weiteres erkennen. Die Rechtfertigung derselben wird, um den Gang der Untersuchung nicht zu unterbrechen, nachträglich (in §§ 6, 7) gegeben. Um ferner den Gedankengang durchsichtiger zu gestalten, schicke ich der Behandlung des eigentlichen Problems einige Betrachtungen über die Anziehung und das Potential einer gleichmäßig mit Masse belegten Geraden voran, welche für mich selbst den Ausgangspunkt für die folgenden Untersuchungen gebildet haben.

\section*{1. Anziehung und Potential einer homogenen Geraden.}

In einer Ebene sei eine Gerade \(g\) und ein Punkt \(P\) angenommen (siehe Figur) und um \(P\) der Kreis beschrieben, welcher die Gerade berührt. \(Q\) sei der Berührungspunkt. Durch Strahlen von \(P\) aus seien die Punkte der Geraden und die des Kreises perspektiv auf einander bezogen. Sind alsdann \(EF\) und \(E'F'\) zwei entsprechende Linienelemente von Gerade und Kreis und trifft der mit \(PE\) um \(P\) beschriebene Kreis die Strecke \(PF\) in \(G\), so folgt aus der Ähnlichkeit der Dreiecke \(EFG\) und \(PEQ\) die Proportion \(EF:EG=PE:PQ=PE:PE'\). Ferner ist \(EG:E'F'=PE:PE'\), und es wird daher
\[EF:E'F'=\overline{PE}^2:\overline{PE'}^2.\]

\begin{center} \FigPlain{21-1} \end{center}

\NFolio{21}{297}Entsprechende Linienelemente verhalten sich also wie die Quadrate ihrer Abstände von \(P\), sie werden demnach, wenn mit Masse von derselben Dichtigkeit belegt, auf \(P\) dieselbe Anziehung nach Richtung und Größe ausüben. Hieraus kann man die folgenden Schlüsse ziehen:

1. Wird eine endliche Strecke \(AB\) der Geraden mit Masse von konstanter Dichtigkeit \(k\) belegt, so ist die auf \(P\) ausgeübte Anziehung dieselbe wie diejenige des mit derselben Dichtigkeit belegten Bogens \(A'B'\), welcher von den Strecken \(PA\) und \(PB\) begrenzt wird. Hiernach ist evident, daß die Strecke \(AB\) auf jeden Punkt \(P\) eine Kraft ausübt, welche in die Halbierende des Winkels \(APB\) fällt, daß daher die Kraftlinien Hyperbeln mit den Brennpunkten \(A\) und \(B\) werden. Die Linien gleichen Potentials müssen die Kraftlinien senkrecht durchsetzen, sie bilden daher die zugehörige Schar konfokaler Ellipsen.

2. Es sei \(PC'\) der in Richtung \(AB\) gezogene Radius des Kreises. --- Die unendlich lange rechts von \(B\) befindliche Strecke der Geraden \(g\), mit der Dichtigkeit \(k\) belegt, ist in ihrer Wirkung auf \(P\) durch den in gleicher Weise belegten Bogen \(B'C'\) ersetzbar. Die Kraft, welche sie auf irgendeinen Punkt \(P\) ausübt, wirkt daher in der Halbierenden des Winkels, welcher von \(PB\) und der durch \(P\) in Richtung der unendlich langen Strecke gezogenen Geraden gebildet wird. Die Kraftlinien bilden eine Schar konfokaler Parabeln mit \(g\) als Achse, \(B\) als Brennpunkt, welche sich nach links ins Unendliche erstrecken.

3. Es seien \(A''\) und \(C''\) die den Punkten \(A'\) und \(C'\) gegenüberliegenden Punkte des Kreises. Wird die links von \(A\) liegende unendlich lange Strecke von \(g\) mit der Dichtigkeit \(-k\) belegt, d. h. mit einem Agens von entsprechender abstoßender Wirkung, so ist die auf \(P\) ausgeübte Wirkung dieselbe wie diejenige des mit der Dichtigkeit \(-k\) belegten Bogens \(C''A'\) oder auch des mit der Dichtigkeit \(+k\) belegten Bogens \(C'A''\). Wir belegen nun die Gerade \(g\) rechts von \(B\) mit der Dichtigkeit \(+k\), links von \(A\) mit der Dichtigkeit \(-k\), (während \(AB\) frei bleibt). Die auf \(P\) ausgeübte Kraft wird dann mit derjenigen übereinstimmen, welche der mit der Dichtigkeit \(k\) belegte Bogen \(B'A''\) auf \(P\) ausübt. Sie wird also in die Halbierende des Winkels \(B'PA''\), des Nebenwinkels von \(APB\) fallen. Für die hier betrachtete Belegung werden daher die Kraftlinien die konfokalen Ellipsen mit den Brennpunkten \(A\) und \(B\) werden.

Sucht man nun aber das Potential der Massenbelegung durch das \NFolio{21}{298}Integral \(\int\frac{dm}{r}\) zu bestimmen, so sieht man leicht, daß dieses im Falle 2. positiv unendlich wird, im Falle 3. aus einem positiven und einem negativen unendlichen Teil zusammengesetzt, also völlig unbestimmt ist. Daraus folgt jedoch nicht, daß in den Fällen 2. und 3. keine Potentialfunktion existiert, d. h. eine Funktion, deren Ableitungen die Kraftkomponenten darstellen. Solche Funktionen sind auch hier vorhanden und natürlich bis auf eine additive Konstante vollständig bestimmt; nur die unmittelbare Darstellung durch das Integral \(\int\frac{dm}{r}\) versagt, und man kann auch nicht, wie bei Massen von endlicher Ausdehnung, die willkürliche Konstante so wählen, daß die Funktion im Unendlichen verschwindet; sie wird vielmehr daselbst entweder unendlich oder unbestimmt. Um zu einer solchen Funktion zu gelangen, kann man zunächst das Integral für die Potentialdifferenz zweier Punkte \(P\) und \(P'\) in gewöhnlicher Weise ansetzen, also den Ausdruck
\[\int dm\left(\frac{1}{r}-\frac{1}{r'}\right)=\int\frac{r'-r}{rr'}dm,\]
wo \(r\) und \(r'\) die Abstände des jeweiligen Massenelementes \(dm\) von \(P\) und \(P'\) bezeichnen. Man überzeugt sich nun leicht, daß dieses Integral auch in den Fällen 2. und 3. einen bestimmten Wert hat. Betrachtet man sodann \(P'\) als festen, \(P\) als veränderlichen Punkt, so erhält man durch Differentiation nach den Koordinaten \(x\), \(y\) von \(P\) die Integrale \(\int dm\frac{\partial\left(\frac{1}{r}\right)}{\partial x}\), \(\int dm\frac{\partial\left(\frac{1}{r}\right)}{\partial y}\), also die bekannten Ausdrücke für die Kraftkomponenten. Das Integral \(\int dm\left(\frac{1}{r}-\frac{1}{r'}\right)\) stellt somit eine Potentialfunktion dar, und zwar diejenige, welche in \(P'\) verschwindet. Ist einmal die Existenz einer Potentialfunktion erwiesen, so folgt weiter, daß die Linien konstanten Potentials die Kraftlinien senkrecht durchsetzen. Im Falle 2. erhalten wir daher als Niveaulinien die Schar konfokaler Parabeln mit \(B\) als Brennpunkt \(g\) als Achse, welche sich nach rechts ins Unendliche erstrecken; im Falle 3. die Schar konfokaler Hyperbeln mit den Brennpunkten \(A\) und \(B\).

\section*{2. Das zweischalige Hyperboloid.}

Betrachten wir die Gerade \(g\) im Raume, so können wir die gefundenen Resultate mit geringfügiger Abänderung der Bezeichnung folgendermaßen \NFolio{21}{299}aussprechen: \emph{Wird \(g\) von einem festen Punkte \(A\) aus mit Masse von der konstanten Dichtigkeit \(k\) belegt und wird diese Massenbelegung kontinuierlich fortgesetzt, sodaß der Endpunkt \(B\) derselben weiter und weiter rückt, so treten als Niveauflächen zunächst Rotationsellipsoide mit den Brennpunkten \(A\) und \(B\) auf. Dieselben gehen, wenn \(B\) ins Unendliche rückt, in Rotationsparaboloide über. Wenn sodann \(B\), von der andern Seite aus dem Unendlichen kommend, seinen Weg fortsetzt, wobei jedoch die Massenbelegung auf dieser Seite bis \(B\) mit der Dichtigkeit \(-k\) fortzusetzen ist, so gehen die Niveauflächen in Rotationshyperboloide mit den Brennpunkten \(A\) und \(B\) über.}

Dies legt die Vermutung nahe, daß die für ellipsoidische Schalen geltenden Sätze auch für elliptisch-paraboloidische und zweischalig-hyperboloidische ihre Gültigkeit behalten, sofern im letzten Falle die Masse der einen Schale entsprechend negativ genommen wird. In der Tat läßt sich der Nachweis für diese Sätze in derselben Weise führen, wie dies Chasles für elliptische Schalen getan hat.

Der Nachweis des ersten Satzes beruht auf dem folgenden, für alle Flächen zweiten Grades geltenden Hilfssatze: Zwei homothetische Flächen zweiten Grades haben dasselbe System von konjugierten Durchmessern und Durchmesserebenen, daher fallen die Mittelpunkte der auf irgend einer Geraden von den beiden Flächen ausgeschnittenen Sehnen zusammen oder, mit anderen Worten, die vier Schnittpunkte liegen so, daß der Abstand der beiden ersten gleich dem der beiden letzten ist.

Nehmen wir nun, um einen bestimmten Fall zu haben, den des zweischaligen Hyperboloids. Wir gehen also von zwei solchen homothetischen Hyperboloiden aus, deren Hauptachse von links nach rechts gerichtet sein möge. Den Raum zwischen den beiden rechten Hyperboloidhälften denken wir uns mit Masse von der Dichtigkeit \(+k\), den zwischen den beiden linken Hälften mit Masse von der Dichtigkeit \(-k\) erfüllt. Der von Masse freie Raum zerfällt dann in drei Gebiete, ein \emph{mittleres} von beiden Schalen begrenztes Gebiet und rechts und links zwei von je einer Schale umgrenzte \emph{Seitengebiete.} \(O\) sei ein Punkt innerhalb eines der beiden letzteren. Dann ist zu zeigen, daß in \(O\) keine Anziehung stattfindet. Zu diesem Zweck nehmen wir einen Kegel von unendlich kleiner Öffnung mit \(O\) als Scheitel an. Derselbe schneidet aus der Masse zwei röhrenförmige Stücke aus, welche nach dem Hilfssatz gleiche Länge \(l\) besitzen. Für die von diesen Stücken auf \(O\) ausgeübten Kräfte ergeben sich durch leichte Überlegung gleiche absolute \NFolio{21}{300}Werte, nämlich \(k\cdot l\cdot d\omega\), wenn \(d\omega\) das von dem Kegel aus der um \(O\) beschriebenen Einheitskugel ausgeschnittene Flächenstück bezeichnet. Nun liegen die beiden röhrenförmigen Stücke entweder auf \emph{verschiedenen} Seiten von \(O\); dann gehören beide \emph{derselben Schale} an und wirken daher \emph{beide anziehend} oder \emph{beide abstoßend}. Oder aber die beiden Stücke liegen auf \emph{derselben Seite} von \(O\); dann gehört eines der \emph{positiven Schale} an und \emph{zieht an}, das andere der \emph{negativen} und \emph{stößt ab}. In beiden Fällen heben sich die Wirkungen auf. Hieraus wird ersichtlich, daß sich die sämtlichen auf \(O\) ausgeübten Kräfte gegenseitig vernichten. Damit ist der erste Satz bewiesen.

Es sei jetzt
\[\frac{x^2}{\alpha}+\frac{y^2}{\beta}+\frac{z^2}{\gamma}=1 \tag{1.}\]
die Gleichung der einen die Masse begrenzenden Fläche zweiten Grades. Wenden wir auf die Masse die affine Transformation
\[x'=ax,\; y'=by,\; z'=cz \qquad (a, b, c \text{ positiv})\]
an, d. h. denken wir uns jedes Massenteilchen von seiner ursprünglichen Stelle \((x, y, z)\) an die ihm durch die Transformation zugewiesene Stelle \((x', y', z')\) versetzt, so wird auch nach dieser Transformation die Masse von homothetischen Flächen begrenzt und homogen, nämlich von der Dichtigkeit \(\pm\frac{k}{abc}\) sein. Nehmen wir die beiden homothetischen Flächen unendlich nahe bei einander an, so wird die unendlich kleine Dicke der Schale an jeder Stelle proportional sein dem Produkt aus dem (vom Mittelpunkt ausgehenden) Radius vector \(r\) in den Cosinus des Winkels \(\nu\), welchen dieser Radius mit der Flächennormale bildet. Es kommt dann auf dasselbe hinaus, wenn wir statt von einer unendlich dünnen Schale von einer mit Masse belegten Fläche sprechen, wobei aber die Flächendichte \(\varrho\) nicht mehr konstant, sondern proportional \(r\cdot\cos\nu\) ist. Diese Größe ist auch proportional dem Abstand der Tangentialebene vom Mittelpunkt. Eine derartige Flächenbelegung soll fortan kurz als eine \emph{homothetische} bezeichnet werden.

Wir wenden nun die affine Transformation
\[x_t=\sqrt{\frac{\alpha+t}{\alpha}}\cdot x,\quad y_t=\sqrt{\frac{\beta+t}{\beta}}\cdot y,\quad z_t=\sqrt{\frac{\gamma+t}{\gamma}}\cdot z \tag{2.}\] \NFolio{21}{301}auf die homothetisch belegte Fläche (1.) an, wodurch dieselbe in die konfokale Fläche \(F_t\) mit der Gleichung
\[\frac{x_t^2}{\alpha+t}+\frac{y_t^2}{\beta+t}+\frac{z_t^2}{\gamma+t}=1 \tag{3.}\]
übergeht. \(t\) ist dabei eine reelle Zahl und nur der Beschränkung unterworfen, daß die Quotienten \(\frac{\alpha+t}{\alpha}\), \(\frac{\beta+t}{\beta}\), \(\frac{\gamma+t}{\gamma}\) positiv sein müssen. Die in (2.) auftretenden Wurzeln aus diesen Quotienten sind positiv zu nehmen. Betrachten wir ferner \(t\) als eine innerhalb der zulässigen Grenzen kontinuierlich veränderliche Größe --- die Zeit ---, so stellt die Transformation (2.) eine kontinuierliche Bewegung der Masse dar; diese bildet beständig die homothetische Belegung einer Fläche, welche die konfokale Schar (3.) durchläuft. Das Symbol \(F_t\) verwenden wir sowohl zur Bezeichnung der geometrischen Fläche als auch zur Bezeichnung ihrer materiellen Belegung. Für \(t=0\) erhalten wir unter der Bezeichnung \(F_0\) die Fläche, von welcher wir ausgingen.

Sind jetzt \(P=(x, y, z)\), \(P'=(x', y', z')\) zwei Punkte von \(F_0\), \(P_t=(x_t, y_t, z_t)\), \(P'_t=(x'_t, y'_t, z'_t)\) die ihnen vermöge der Gleichungen (2.) entsprechenden Punkte von \(F_t\), so sind nach dem Ivoryschen Satze die Strecken \(\overline{PP'_t}\) und \(\overline{P'P_t}\) einander gleich. Man erhält nämlich unter Berücksichtigung von (1.), (2.), (3.)
\[\begin{aligned} &\overline{PP'_t}^2=(x'_t-x)^2+(y'_t-y)^2+(z'_t-z)^2=\left(\sqrt{\frac{\alpha+t}{\alpha}}\,x'-x\right)^2+\left(\sqrt{\frac{\beta+t}{\beta}}\,y'-y\right)^2\\ &+\left(\sqrt{\frac{\gamma+t}{\gamma}}\,z'-z\right)^2=x'^2+y'^2+z'^2+x^2+y^2+z^2\\ &\qquad\qquad-2\Bigl(\sqrt{\frac{\alpha+t}{\alpha}}\,xx'+\sqrt{\frac{\beta+t}{\beta}}\,yy'+\Bigl(\sqrt{\frac{\gamma+t}{\gamma}}\,zz'\Bigr)\Sic{21-1}\\ &+t\left(\frac{x'^2}{\alpha}+\frac{y'^2}{\beta}+\frac{z'^2}{\gamma}\right)=x'^2+y'^2+z'^2+x^2+y^2+z^2\\ &\qquad\qquad-2\left(\sqrt{\frac{\alpha+t}{\alpha}}\,xx'+\sqrt{\frac{\beta+t}{\beta}}\,yy'+\sqrt{\frac{\gamma+t}{\gamma}}\,zz'\right)+t; \end{aligned}\]
und da dieser letzte Ausdruck sich nicht ändert, wenn man gestrichene und ungestrichene Buchstaben vertauscht, so folgt \(\overline{PP'_t}=\overline{P'P_t}\). Bezüglich der materiellen Fläche \(F_t\) haben die beiden Punkte \(P, P'\) eine Potentialdifferenz, welche durch das über \(F_t\) zu erstreckende Integral \(\int\limits_{F_t}dm_t\left(\frac{1}{r}-\frac{1}{r'}\right)\) dargestellt wird, wo \(r\) und \(r'\) die Abstände des Massenelements \(dm_t\) von \(P\) und \(P'\) \NFolio{21}{302}bezeichnen. (Die unbedingte Konvergenz dieses Integrals wird später nachgewiesen.) Ebenso wird die Potentialdifferenz der Punkte \(P_t, P'_t\) bezüglich \(F\)\Sic{21-2} durch das Integral \(\int\limits_{F}dm\left(\frac{1}{r_t}-\frac{1}{r'_t}\right)\) dargestellt. Vergleichen wir nun diese beiden Integrale elementweise, indem wir \(dm_t\) jedesmal das Element sein lassen, in welches \(dm\) durch die Transformation übergeht, so ist in zwei entsprechenden Integralelementen nicht nur \(dm_t=dm\), sondern zufolge des Ivoryschen Satzes auch \(r_t=r\), \(r'_t=r'\). Hieraus folgt
\[\int\limits_{F_t}dm_t\left(\frac{1}{r}-\frac{1}{r'}\right)=\int\limits_{F_0}dm\left(\frac{1}{r_t}-\frac{1}{r'_t}\right). \tag{4.}\]

Da wir bei diesen, die Transformation betreffenden Untersuchungen keine Voraussetzung über das Vorzeichen der Koeffizienten \(\beta\), \(\gamma\) gebraucht haben, so gelten diese Resultate natürlich für alle Mittelpunktsflächen zweiten Grades. (Beim Ellipsoid und einschaligen Hyperboloid haben wir natürlich nur Dichtigkeiten einerlei Vorzeichens.) Bleiben wir aber beim zweischaligen Hyperboloid stehen und nehmen wir an, daß \(P\) und \(P'\) auf derselben Schale von \(F_0\), mithin \(P_t\) und \(P'_t\) auf derselben Schale von \(F_t\) liegen. Dann liegen entweder \(P\) und \(P'\) in einem und demselben Seitengebiete von \(F_t\), in welchem, wie früher gezeigt wurde, \(F_t\) keine Anziehung ausübt, also ein konstantes Potential hat, oder aber es liegen umgekehrt \(P_t\) und \(P'_t\) in demselben Seitengebiete von \(F_0\). In jedem Falle muß eine der Potentialdifferenzen gleich Null sein. Dann ist es aber zufolge (4.) die andere auch. Wir können die Resultate dieses Paragraphen wie folgt zusammenfassen:

\emph{Wird ein zweischaliges Hyperboloid homothetisch belegt, so hat das Potential in den beiden seitlichen Raumgebieten je einen konstanten Wert, im mittleren Raumgebiet stellen die Schalen der konfokalen zweischaligen Hyperboloide die Flächen konstanten Potentials dar.}

\section*{3. Das Flächenintegral \(\int\limits_{F}\frac{\partial\left(\frac{1}{r}\right)}{\partial n}d\sigma=-\int\limits_{F}\frac{1}{r^2}\cos\nu\,d\sigma\).}

Bezeichnet \(F_0\) ein homothetisch belegtes \emph{einschaliges} Hyperboloid, \(O\) einen Punkt außerhalb \(F_0\) und ordnet man mittels Strahlen durch \(O\) die Punkte von \(F_0\) einander paarweise zu, so kann man wie in den Fällen der elliptisch gekrümmten Flächen zeigen, daß die Wirkungen zweier entsprechenden \NFolio{21}{303}Massenelemente auf \(O\) an absoluter Größe gleich sind. Indessen, wo auch \(O\) liegen mag, es wird unter den Paaren entsprechender Elemente stets sowohl solche geben, welche, auf \emph{verschiedenen} Seiten von \(O\) gelegen, ihre Wirkungen gegenseitig \emph{aufheben}, als auch solche, welche, auf \emph{derselben} Seite von \(O\) gelegen, sich in ihren Wirkungen \emph{verstärken}. Gleichgewicht findet auf keiner Seite der Fläche \(F_0\) statt, auch sind die konfokalen Flächen hier nicht mehr solche konstanten Potentials. Wir erhalten jedoch die den früheren analogen Resultate, wenn wir zwei konfokale Flächen homothetisch so belegen, daß entsprechende Massenelemente absolut gleich aber von entgegengesetztem Vorzeichen sind. Das Verfahren, welches wir hierbei einschlagen, ist von dem früheren wesentlich verschieden. Es ist für alle Flächen zweiten Grades geeignet, wird uns also auch die früheren Resultate wieder liefern und zwar, soweit sie das zweischalige Hyperboloid betreffen, in allgemeinerer Form. Den Ivoryschen Satz werden wir nicht benutzen.

Wir schicken einige Bemerkungen über das Flächenintegral
\[\int\limits_{F}\frac{\partial\left(\frac{1}{r}\right)}{\partial n}\,d\sigma=-\int\limits_{F}\frac{1}{r^2}\cos\nu\,d\sigma\]
voraus. --- Es bezeichne \(F\) eine beliebige Fläche, an welcher eine positive und eine negative Seite unterschieden werden, \(n\) die positive Normale, \(r\) den von einem willkürlichen, während der Integration unveränderlichen, nicht auf \(F\) gelegenen Punkte \(O\) nach dem Flächenelement \(d\sigma\) gezogenen Radius vector, \(\nu\) den Winkel zwischen \(r\) und \(n\). Das Integral stellt die Zentralprojektion der Fläche \(F\) aus dem Punkte \(O\) auf die um \(O\) beschriebene Einheitskugel dar. Dabei ist die Projektion eines Flächenelementes positiv oder negativ gerechnet, je nachdem der Radius vector von der positiven oder negativen Seite her an das Element herankommt. Werden auf jedem von \(O\) ausgehenden Halbstrahl diejenigen Schnittstellen, welche von der positiven zur negativen Seite führen, mit \(+1\), die andern mit \(-1\) gezählt, und wird die Summe dieser Zahlen als \emph{Charakteristik} des Halbstrahls, sowie als Charakteristik des entsprechenden Punktes der Einheitskugel bezeichnet, so zerfällt die letztere in Gebiete verschiedener Charakteristik; summiert man diese Gebiete, ein jedes so oft, wie seine Charakteristik angibt, so hat man die Projektion von \(F\), also den Wert des Integrals. Das Integral ist eine \NFolio{21}{304}Funktion des Ortes von \(O\), welche sich offenbar nur stetig ändern kann, so lange \(O\) nicht durch die Fläche selbst hindurchgeht. Um das Verhalten der Funktion genauer zu erkennen, haben wir zu sehen, wie sich die Charakteristik des Halbstrahls bei kontinuierlicher Bewegung desselben ändert. Es kommen für eine solche Änderung zunächst drei Fälle als möglich in Betracht:

1. der Halbstrahl passiert eine tangentiale Lage,

2. der Halbstrahl passiert einen Rand der Fläche,

3. der Punkt \(O\) tritt durch die Fläche hindurch.

Man sieht sofort, daß der erste Fall ausscheidet. Denn im Moment der tangentialen Lage haben wir zwei vereinigte mit \(+1\) und \(-1\) zu zählende Punkte, deren Zutritt oder Wegfall die Charakteristik nicht ändert. Dagegen bringt der zweite Fall den Gewinn oder Verlust eines Schnittpunktes, und die Charakteristik ändert sich um \(\pm 1\). Es gilt dies auch für die unendlich fernen Berandungen, welche der Halbstrahl in dem Augenblick passiert, wo er die Richtung einer Asymptote hat. --- Im dritten Falle endlich ist sofort zu sehen, daß der Übertritt des Punktes \(O\) von der positiven zur negativen (negativen zur positiven) Seite die Charakteristik um \(1\) abnehmen (wachsen) läßt.

Lassen wir jetzt \(O\) die Fläche \(F\) von der positiven zur negativen Seite durchschreiten und lassen wir die zu \(O\) gehörige Einheitskugel und die sämtlichen von \(O\) ausgehenden Halbstrahlen mittels einer Parallelverschiebung an dieser Bewegung teilnehmen, so können wir diejenigen Halbstrahlen, welche im Momente des Durchtritts den Rand passieren, gänzlich außer acht lassen, weil sie nur ein Gebiet von geringerer Dimension erfüllen. Die Charakteristik aller übrigen Halbstrahlen vermindert sich um \(1\), der Wert des Integrals \(\int\limits_{F}\frac{\partial\left(\frac{1}{r}\right)}{\partial n}\,d\sigma\) daher um \(4\pi\). \emph{Die Funktion \(\int\limits_{F}\frac{\partial\left(\frac{1}{r}\right)}{\partial n}\,d\sigma\) springt also, wenn \(O\) von der positiven (negativen) zur negativen (positiven) Seite von \(F\) übertritt, um \(-4\pi(+4\pi)\).}

Halten wir ferner \(O\) fest und lassen wir einen Halbstrahl sich um \(O\) drehen, so tritt eine Veränderung der Charakteristik desselben nur beim Passieren der Berandung von \(F\) ein. Auf der zu \(O\) gehörigen Einheitskugel sind daher die Gebiete verschiedener Charakteristik durch die Linien von \NFolio{21}{305}einander getrennt, welche von dem von \(O\) ausgehenden nach den Punkten der Berandung führenden Randkegel ausgeschnitten werden.

Nehmen wir nunmehr an, daß die Fläche im Endlichen keinen Rand besitzt, so wird (falls die Fläche sich ins Unendliche erstreckt, also daselbst einen Rand hat), bei einer Bewegung von \(O\) der Randkegel nur eine Parallelverschiebung erleiden. Lassen wir nun wieder bei der Bewegung von \(O\) das zugehörige Halbstrahlenbündel sich parallel verschieben, so werden diejenigen Halbstrahlen, welche zu Anfang keine Randstrahlen waren, auch niemals den Rand passieren und daher, so lange \(O\) nicht durch \(F\) hindurchgeht, ihre Charakteristik nicht ändern. Mithin bleibt so lange auch der Wert des Integrals \(\int\limits_{F}\frac{\partial\left(\frac{1}{r}\right)}{\partial n}\,d\sigma\) unverändert. Also gilt der Satz: \emph{Hat die Fläche \(F\) im Endlichen keinen Rand} (wie z. B. Ellipsoid, Paraboloid, hyperbolisches Hyperboloid, eine Schale des elliptischen Hyperboloids usw.), \emph{so bleibt der Wert des Integrals \(\int\limits_{F}\frac{\partial\left(\frac{1}{r}\right)}{\partial n}\,d\sigma\) unverändert, so lange \(O\) nicht durch die Fläche hindurchgeht.}

\section*{4. Ausdehnung der früheren Untersuchungen auf alle Mittelpunktsflächen zweiten Grades.}

Die Gleichung (1.) des § 2, in welcher wir nur \(\alpha>0\), \(\alpha>\beta>\gamma\) voraussetzen, kann ein Ellipsoid, ein einschaliges oder zweischaliges Hyperboloid darstellen. Unter \(F_0\) verstehen wir in den beiden ersten Fällen eine positive homothetische Belegung der Fläche, im dritten Falle aber soll \(F_0\) fortan nur die eine Schale des Hyperboloids bezeichnen, deren Punkte positive Abszissen haben, die homothetische Belegung nehmen wir auch hier positiv. Die andere Schale, aber ebenfalls positiv mit derselben Dichtigkeit in den entsprechenden Punkten belegt, bezeichnen wir mit \(F'_0\). Ferner bedeuten \(F_t\), \(F'_t\) diejenigen (materiellen) Flächen, welche durch die Transformation (2.) aus \(F_0\), \(F'_0\) hervorgehen, also geometrisch durch die Gleichung (3.) dargestellt werden, endlich \(-F_0\), \(-F'_0\), \(-F_t\), \(-F'_t\) diejenigen Massenbelegungen, in welche \(F_0\), \(F'_0\), \(F_t\), \(F'_t\) durch Umkehrung des Vorzeichens der Flächendichtigkeit \(\varrho\) übergehen. Jede der betrachteten Flächen teilt den \NFolio{21}{306}Raum in zwei Gebiete; die Seite der Fläche, nach welcher sie sich mit wachsendem \(t\) bewegt, soll als die positive gelten.

Die Tangentialebene von \(F_t\) im Punkte \(x_t\), \(y_t\), \(z_t\) hat die Gleichung
\[\frac{x_t}{\alpha+t\Sic{21-3}}\xi+\frac{y_t}{\beta+t}\eta+\frac{z_t}{\gamma+t}\zeta=1. \tag{5.}\]
Da die Flächendichte \(\varrho\) in \(x_t\), \(y_t\), \(z_t\) dem Abstande der Tangentialebene vom Mittelpunkt proportional ist, so folgt
\[\varrho=\frac{\varphi(t)}{\sqrt{\left(\frac{x_t}{a+t}\right)^2+\left(\frac{y_t}{\beta+t}\right)^2+\left(\frac{z_t}{\gamma+t}\right)^2}}, \tag{6.}\]
wo \(\varphi(t)\) auf der Fläche \(F_t\) konstant, aber noch eine Funktion von \(t\) ist. Für die Komponenten des vom Punkte \(x_t\), \(y_t\), \(z_t\) in der Zeit \(dt\) zurückgelegten Weges \(dn\) erhalten wir die Ausdrücke
\[dx_t=\frac{1}{2}\sqrt{\alpha(\alpha+t)}\,x\,dt\Sic{21-4}=\frac{1}{2}\frac{x_t}{\alpha+t}\,dt,\quad dy_t=\frac{1}{2}\frac{y_t}{\beta+t}\,dt,\quad dz_t=\frac{1}{2}\frac{z_t}{\gamma+t}\,dt, \tag{7.}\]
deren Proportionalität mit den Koeffizienten in Gleichung (5.) besagt, daß die Bewegung normal zur Fläche verläuft. Es wird ferner
\[dn=\sqrt{dx_t^2+dy_t^2+dz_t^2}=\frac{1}{2}\sqrt{\left(\frac{x_t}{\alpha+t}\right)^2+\left(\frac{y_t}{\beta+t}\right)^2+\left(\frac{z_t}{\gamma+t}\right)^2}\,dt,\]
\[\varrho\ldotp dn=\frac{1}{2}\varphi(t)\,dt. \tag{8.}\]
Wählen wir nun im Raum zwei feste Punkte \(P_1\), \(P_2\), und lassen wir \(F_t\) die konfokale Schar durchlaufen, so ist die Potentialdifferenz von \(P_1\) und \(P_2\) bezüglich \(F_t\) eine Funktion von \(t\), dargestellt durch den Ausdruck
\[\psi(t)=\int\limits_{F_t}dm\left(\frac{1}{r_2}-\frac{1}{r_1}\right), \tag{9.}\]
wo \(r_1\) und \(r_2\) den Abstand des Elementes \(dm\) von \(P_1\) und \(P_2\) bezeichnen. Die Differentiation nach \(t\) ergibt
\[\frac{d\psi(t)}{dt}=\int\limits_{F_t}dm\left(\frac{\partial\left(\frac{1}{r_2}\right)}{\partial t}-\frac{\partial\left(\frac{1}{r_1}\right)}{\partial t}\right)=\int\limits_{F_t}\varrho d\sigma\left(\frac{\partial\left(\frac{1}{r_2}\right)}{\partial n}-\frac{\partial\left(\frac{1}{r_1}\right)}{\partial n}\right)\frac{dn}{dt},\]
\[\frac{d\psi(t)}{dt}=\frac{1}{2}\varphi(t)\left(\int\limits_{F_t}\frac{\partial\left(\frac{1}{r_2}\right)}{\partial n}\,d\sigma-\int\limits_{F_t}\frac{\partial\left(\frac{1}{r_1}\right)}{\partial n}\,d\sigma\right). \tag{10.}\]

\NFolio{21}{307}Liegen nun \(P_1\) und \(P_2\) auf derselben Seite von \(F_t\), so haben nach dem letzten Satz in § 3 die beiden in (10.) auftretenden Integrale denselben Wert und es wird \(\frac{d\psi(t)}{dt}=0\). Daraus ergibt sich der Fundamentalsatz:

I'. \emph{So lange während der Bewegung von \(F_t\) die festen Punkte \(P_1\) und \(P_2\) auf derselben Seite von \(F_t\) liegen, bleibt ihre Potentialdifferenz \(\psi(t)\) konstant.}

Liegen \(P_1\) und \(P_2\) auf derselben Fläche \(F_{t'}\) der Schar, so liegt bezüglich jeder Fläche der Schar \(P_1\) auf derselben Seite wie \(P_2\). Daraus folgt:

II'. \emph{Die Potentialdifferenz zweier Punkte \(P_1\) und \(P_2\), die auf derselben Fläche der konfokalen Schar liegen, hat für alle Flächen der Schar einen und denselben Wert.}

Durch irgend zwei Flächen \(F_a\) und \(F_b\) der Schar wird der Raum in drei Gebiete, ein \emph{mittleres} und zwei \emph{Seitengebiete}, eingeteilt. Liegen \(P_1\) und \(P_2\) entweder beide in demselben Seitengebiete oder auf einer und derselben konfokalen Fläche des Mittelgebietes, so folgt aus I' bezw. II', daß ihre Potentialdifferenz bezüglich \(F_a\) denselben Wert hat wie bezüglich \(F_b\). Für das aus \(F_a\) und \(-F_b\) zusammengesetzte System \(F_a-F_b\) ist daher die Potentialdifferenz gleich Null. Damit haben wir die Sätze:

I. \emph{Das Potential des Systems \(F_a-F_b\) hat in jedem der Seitengebiete je einen konstanten Wert.}

II. \emph{In dem Gebiete zwischen \(F_a\) und \(-F_b\) sind für das System \(F_a-F_b\) die konfokalen Flächen zugleich Niveauflächen.}

Damit ist das gesuchte Resultat gefunden.

Im Falle des zweischaligen Hyperboloides, in welchem \(F_t\) nur die Schale mit positiven Abszissen bezeichnet, gelten die Sätze I, II natürlich auch für ein System von der Form \(F'_a-F'_b\). Daß sie aber auch für Systeme von der Form \(F_a-F'_b\) (oder \(F'_a-F_b\)) gelten, ist ebenfalls leicht zu erkennen. Wenn nämlich \(t\) sich der unteren Grenze \(-\alpha\) nähert, nähern sich die beiden Schalen \(F_t\) und \(F'_t\) unbegrenzt der \(yz\)-Ebene, und es existiert eine Belegung dieser Ebene, welche einen stetigen Übergang von den Flächen \(F_t\) zu den Flächen \(F'_t\) vermittelt. Faßt man daher alle Flächen \(F_t\), alle Flächen \(F'_t\), sowie die erwähnte Belegung der \(yz\)-Ebene unter dem Namen der konfokalen Schar zusammen, so gelten auch für eine diese ganze Schar durchlaufende Fläche die Sätze I' und II', und mithin auch die Sätze I, II für Systeme von der Form \(F_a-F'_b\). Für \(a=b\) gewinnen wir das in § 2 auf anderem Wege erhaltene Resultat wieder.

\NFolio{21}{308}Ist \(F_0\) ein Ellipsoid und liegen \(P_1\) und \(P_2\) entweder innerhalb \(F_0\) oder auf einem konfokalen Ellipsoid außerhalb \(F_0\), so bleibt, wenn \(t\) von \(0\) bis \(\infty\) wächst, nach I' und II' die Potentialdifferenz von \(P_1\) und \(P_2\) ungeändert. Für \(t=\infty\) aber wird sie Null, weil jedes der Integrale \(\int\frac{dm}{r_1}\), \(\int\frac{dm}{r_2}\) für sich gleich Null wird. Mithin hat auch schon das Potential von \(F_0\) in \(P_1\) und \(P_2\) denselben Wert, und wir erhalten so die bekannten beiden Sätze für das Ellipsoid.

\section*{5. Berechnung des Potentials.}

Es soll jetzt die Potentialdifferenz zweier Punkte \(P_1\), \(P_2\) für ein System von der Form \(F_a-F_b\) bestimmt werden. Wir können uns auch im Falle des elliptischen Hyperboloids auf Systeme von dieser Form beschränken. Denn die Potentialdifferenz von \(P_1\) und \(P_2\) für ein System \(F'_a-F'_b\) ist offenbar gleich derjenigen der zu \(P_1\), \(P_2\) in bezug auf die \(yz\)-Ebene symmetrisch gelegenen Punkte für das System \(F_a-F_b\); und ein System von der Form \(F_a-F'_b\) kann in \((F_a-F_{-\alpha})+(F'_{-\alpha}-F'_b)\) zerlegt werden, da \(F_t\) und \(F'_t\) für \(t=-\alpha\) in dieselbe Belegung der \(yz\)-Ebene übergehen. Da ferner das Potential von \(F_a-F_b\) in dem an \(F_a\,(F_b)\) angrenzenden Seitengebiet denselben Wert wie auf \(F_a\,(F_b)\) besitzt, so brauchen wir nur Punkte zwischen \(F_a\) und \(F_b\) in Betracht zu ziehen. Den Wert des Potentials denken wir uns für einen beliebigen Punkt des Raumes willkürlich festgesetzt, dann ist er für alle Punkte bestimmt. Bezeichnen wir den Wert des Potentials in einem Punkte \(P\) mit \(V(P)\) oder auch den für alle Punkte einer Fläche \(F_t\) gemeinsamen Wert mit \(V(t)\), und sind ferner \(F_{t_1}\) und \(F_{t_2}\) die Flächen, auf denen die Punkte \(P_1\) und \(P_2\) liegen, so wird \(V(P_2)-V(P_1)=V(t_2)-V(t_1)\).

Bezeichnet, wie in § 4, \(\psi(t)\) die Potentialdifferenz der beiden (festen) Punkte \(P_1\), \(P_2\) bezüglich einer einzelnen materiellen Fläche \(F_t\), so ist
\[V(t_2)-V(t_1)=\psi(a)-\psi(b)=\int\limits_{b}^{a}\frac{d\psi(t)}{dt}\,dt. \tag{11.}\]
Nehmen wir \(a\geq t_2\geq t_1\geq b\) an. Dann liegen für \(b\leq t<t_1\) und \(t_2<t\leq a\) \(P_1\) und \(P_2\) auf derselben, für \(t_1<t<t_2\) auf verschiedenen Seiten von \(F_t\). Da nun das über eine Fläche \(F_t\) erstreckte für einen Punkt \(O\) genommene Integral \(\int\frac{\partial\left(\frac{1}{r}\right)}{\partial n}\,d\sigma\) nach § 3 bei Bewegung des Punktes \(O\) konstant bleibt, \NFolio{21}{309}so lange \(O\) nicht durch die Fläche tritt, beim Übertritt von der negativen zur positiven Seite aber um \(4\pi\) wächst, so ist die in (10.) auftretende Differenz \(\int\frac{\partial\left(\frac{1}{r_2}\right)}{\partial n}\,d\sigma-\int\frac{\partial\left(\frac{1}{r_1}\right)}{\partial n}\,d\sigma\) für \(t_1<t<t_2\) gleich \(4\pi\), sonst gleich Null und wir erhalten aus (10.) und (11.)
\[V(t_2)-V(t_1)=2\pi\int\limits_{t_1}^{t_2}\varphi(t)\,dt. \tag{12.}\]
Nunmehr ist noch \(\varphi(t)\) zu bestimmen. Hierzu führt folgende Überlegung: Wird durch eine affine Transformation \(x'=ax\), \(y'=by\), \(z'=cz\) ein Flächenelement \(d\sigma\), dessen Normale die Richtungskoeffizienten \(\cos A\), \(\cos B\), \(\cos C\) hat, in \(d\sigma'\) übergeführt, so ergibt sich durch einfache Rechnung
\[\frac{d\sigma'}{d\sigma}=abc\sqrt{\frac{\cos^2 A}{a^2}+\frac{\cos^2 B}{b^2}+\frac{\cos^2 C}{c^2}}.\]
Wenden wir dies auf die Transformation (2.) und das im Punkte \((x, y, z)=(x_0, y_0, z_0)\) der Fläche \(F_0\) gelegene Element \(d\sigma=d\sigma_0\) an, dessen entsprechendes auf \(F_t\) \(d\sigma_t\) heißen möge, so wird, wenn wir noch zur Abkürzung
\[W(t)=\sqrt{(\alpha+t)(\beta+t)(\gamma+t)},\quad \chi(t)=\sqrt{\left(\frac{x_t}{\alpha+t}\right)^2+\left(\frac{y_t}{\beta+t}\right)^2+\left(\frac{z_t}{\gamma+t}\right)^2} \tag{13.}\]
setzen,
\[\frac{d\sigma_t}{d\sigma_0}=\frac{W(t)}{W(0)}\cdot\frac{\chi(t)}{\chi(0)}. \tag{14.}\]
Da sich die Dichtigkeiten der Massen in \(d\sigma_0\) und \(d\sigma_t\) nach (6.) wie \(\frac{\varphi(0)}{\chi(0)}:\frac{\varphi(t)}{\chi(t)}\) verhalten, so verhalten sich ihre Massen wie \(W(0)\cdot\varphi(0):W(t)\cdot\varphi(t)\). Andererseits aber enthalten ja beide Elemente genau dieselbe Masse, also ist \(\varphi(t)=\frac{W(0)\cdot\varphi(0)}{W(t)}\) und es wird nach (12.), (13.)
\[\left\{\begin{aligned} V(t_2)-V(t_1)&=2\pi\cdot\varphi(0)\int\limits_{t_1}^{t_2}\frac{dt\,W(0)}{W(t)}\\ &=2\pi\sqrt{|\alpha\beta\gamma|}\,c\int\limits_{t_1}^{t_2}\frac{dt}{\sqrt{|(\alpha+t)(\beta+t)(\gamma+t)|}}, \end{aligned}\right. \tag{15.}\]
wo \(c=\varphi(0)\) natürlich erst bestimmt ist, nachdem für irgend einen Punkt von \(F_0\) die Dichtigkeit willkürlich festgesetzt ist. --- Auf die weitere Behandlung dieses bekannten Integrals gehen wir hier nicht ein.

\NFolio{21}{310}\section*{6. Fälle, in denen bei unendlicher Ausdehnung der Massen Anziehung und Potentialdifferenz bestimmte endliche Werte haben.}

Es bezeichne \(P_0\) einen beliebigen Punkt, \(r_0\) die Strecke von \(P_0\) zum Massenelement \(dm\), \(\omega\) den Winkel zwischen \(r_0\) und einer beliebigen Richtung \(\nu\). Dann wird die nach der Richtung \(\nu\) genommene Komponente der auf \(P_0\) ausgeübten Kraft durch das über die ganze Masse zu erstreckende Integral \(\int\frac{dm}{r_0^2}\cos\omega\) dargestellt. Soll eine bestimmte endliche Kraft vorhanden sein, so muß für jede Richtung \(\nu\) dieses Integral unbedingt konvergieren, und hierfür ist notwendig und hinreichend, daß das aus den absoluten Werten seiner Elemente gebildete Integral \(\int\frac{|dm|}{r_0^2}|\cos\omega|\) endlich bleibt. Ziehen wir durch \(P_0\) diejenigen Halbstrahlen, welche mit \(\nu\) einen bestimmten spitzen Winkel, etwa \(60^0\), bilden, so muß, da für alle \(dm\) innerhalb des von diesen Strahlen gebildeten Rotationskegels \(\cos\omega\geq\frac{1}{2}\) ist, auch das über das Innere dieses Kegels erstreckte Integral \(\int\frac{|dm|}{r_0^2}\) endlich sein. Da dies für jede Richtung \(\nu\) gilt, so erhalten wir als notwendige Bedingung für das Vorhandensein einer bestimmten endlichen Kraft die Endlichkeit des über die ganze Masse erstreckten Integrals \(\int\frac{|dm|}{r_0^2}\). Ist andererseits diese Bedingung erfüllt, so kann man leicht rückwärts schließen, daß eine bestimmte endliche Kraft im Punkte \(P_0\) existiert.

Wir wollen nun annehmen, daß in der Tat für \emph{irgend einen Punkt} \(P_0\) das Integral \(\int\frac{|dm|}{r_0^2}\) endlich sei. Sind dann \(P_1\), \(P_2\) irgend zwei Punkte \(r_1\), \(r_2\) ihre Abstände von \(dm\), so bleibt für alle \(dm\) außerhalb zweier mit beliebig kleinem Radius \(\varrho\) um \(P_1\) und \(P_2\) beschriebener Kugeln der Quotient \(\frac{|dm|}{r_1\cdot r_2}:\frac{|dm|}{r_0^2}=\frac{r_0^2}{r_1\cdot r_2}\) unterhalb einer (nach Wahl von \(\varrho\)) angebbaren Größe. Mithin muß auch das über die Massen außerhalb der Kugeln erstreckte Integral \(\int\frac{|dm|}{r_1\cdot r_2}\) endlich sein. Von dem über die ganze Masse erstreckten Integral \(\int\frac{|dm|}{r_1\cdot r_2}\) können wir also sagen, daß es endlich ist, sofern nicht die Elemente in der Umgebung von \(P_1\) oder \(P_2\) einen unendlich großen Beitrag liefern, also z. B. sicher dann, wenn \(P_1\) und \(P_2\) außerhalb der Masse liegen. Nehmen wir \(P_1=P_2\), so sehen wir, daß überall außerhalb der Masse eine bestimmte Anziehung besteht. --- In gleicher Weise erkennt man, daß das Integral \(\int dm\left(\frac{1}{r_2}-\frac{1}{r_1}\right)\), die Potentialdifferenz der beiden Punkte \(P_1\) \NFolio{21}{311}und \(P_2\), durch die unendliche Ausdehnung der Masse nicht unendlich oder unbestimmt werden kann. Denn es ist \(\left|dm\left(\frac{1}{r_2}-\frac{1}{r_1}\right)\right|=\frac{|dm|}{r_1\cdot r_2}|r_1-r_2|\leq\frac{|dm|}{r_1\cdot r_2}\cdot\overline{P_1P_2}\). Halten wir \(P_1\) fest und lassen \(P_2\) an \(P_1\) so heranrücken, daß \(\overline{P_1P_2}\) eine feste Richtung \(\nu\) hat, teilen wir ferner die ganze Masse \(M\) durch eine Kugel mit beliebig großem Radius \(\varrho\) in zwei Teile, \(M_{\varrho}\) innerhalb, \(M'_{\varrho}\) außerhalb der Kugel gelegen, so wird
\[\frac{1}{P_1P_2}\int\limits_{M}dm\left(\frac{1}{r_2}-\frac{1}{r_1}\right)=\frac{1}{P_1P_2}\int\limits_{M_{\varrho}}dm\left(\frac{1}{r_2}-\frac{1}{r_1}\right)+\frac{1}{P_1P_2}\int\limits_{M'_{\varrho}}dm\left(\frac{1}{r_2}-\frac{1}{r_1}\right).\]

Für \(\lim P_2=P_1\) geht das erste Glied der rechten Seite in die nach der Richtung \(\nu\) genommene Komponente der von \(M_{\varrho}\) ausgeübten Kraft d. i. in \(\int\limits_{M_{\varrho}}\frac{dm}{r_1^2}\cdot\cos\omega\) über. Das zweite Glied ist dem absoluten Werte nach \(\leq\frac{1}{P_1P_2}\int\limits_{M'_{\varrho}}\frac{|dm|}{r_1\cdot r_2}|r_1-r_2|\leq\int\limits_{M'_{\varrho}}\frac{|dm|}{r_1\cdot r_2}\) und wird daher mit wachsendem \(\varrho\) unendlich klein. Daraus schließt man in bekannter Weise, daß auch
\[\lim_{P_2=P_1}\frac{1}{P_1P_2}\int\limits_{M}dm\left(\frac{1}{r_2}-\frac{1}{r_1}\right)=\int\limits_{M}\frac{dm}{r_1^2}\cos\omega\]
ist, daß also die Kraftkomponente nach der Richtung \(\nu\) durch Differentiation des Potentials in dieser Richtung gewonnen wird. In gleicher Weise kann man zeigen, daß unter der gemachten Voraussetzung, auch für die höheren Ableitungen alle für Massen von endlicher Ausdehnung bestehenden Sätze giltig bleiben.

Um die früher angewandten Schlußweisen zu rechtfertigen, haben wir also den Nachweis zu führen, daß für irgend einen Punkt das über eine homothetisch belegte Fläche \(F_t\) erstreckte Integral \(\int\frac{dm}{r^2}\) endlich ist. Dies soll in § 7 geschehen. Setzen wir es für den Augenblick als geschehen voraus, so bedarf nur noch die Differentiation unter dem Integralzeichen, durch welche Gleichung (10.) aus (9.) abgeleitet wurde, einer Rechtfertigung. Natürlich muß angenommen werden, daß für die Stelle \(t\), an welcher differentiiert wird, \(F_t\) keinen der Punkte \(P_1\), \(P_2\) enthält. Andernfalls existiert \(\frac{d\psi(t)}{dt}\) nicht; für den Durchgang von \(F_t\) durch \(P_1\) oder \(P_2\) genügt es aber auch zu wissen, daß \(\psi(t)\) existiert und stetig ist, und dies ist eine \NFolio{21}{312}einfache Folge des Satzes, daß das Potential einer \emph{endlichen Flächenbelegung} auch für einen Punkt in der Fläche existiert und beim Durchgang durch die Fläche stetig ist, ein Satz, der offenbar auch für \emph{unendlich ausgedehnte Flächen} gilt, falls die oben angegebene Voraussetzung erfüllt ist. Wir können uns ferner auf die Herleitung der Differentiation an der Stelle \(t=0\) beschränken, da ja die Fläche \(F_0\) durch jede beliebige Fläche der konfokalen Schar ersetzt werden kann. Hiernach handelt es sich um den Nachweis, daß \(\lim\limits_{t=0}\frac{\psi(t)-\psi(0)}{t}\) existiert und gleich \(\int dm\left(\left(\frac{\partial\frac{1}{r_2}}{\partial t}\right)_{t=0}-\left(\frac{\partial\frac{1}{r_1}}{\partial t}\right)_{t=0}\right)\) ist, vorausgesetzt, daß \(P_1\) und \(P_2\) nicht auf \(F_0\) liegen. Ferner können wir uns auf die Betrachtung nur \emph{eines} nicht in \(F_0\) gelegenen Punktes \(P\) beschränken und haben dann den Nachweis zu führen, daß der Ausdruck
\[J=\int\frac{\frac{1}{r(t)}-\frac{1}{r(0)}}{t}\,dm\tag{16.}\]
für \(t\neq 0\) als endlicher Wert existiert und für \(\lim t=0\) den limes \(\int\left(\frac{\partial\frac{1}{r(t)}}{\partial t}\right)_{t=0}dm\) hat. Dabei bedeutet \(r(t)\) den Abstand des Punktes \(P\) von dem Element \(dm_t\) der Fläche \(F_t\), welches dem Element \(dm\) der Fläche \(F_0\) entspricht. Ist dieser Nachweis geführt, so brauchen wir ihn nur auf die Punkte \(P_1\) und \(P_2\) anzuwenden, um das gewünschte Resultat zu haben. Nun ist aber, wenn \(a, b, c\) die Koordinaten von \(P\), \(x, y, z\) die Koordinaten von \(dm\), \(x_t, y_t, z_t\) die Koordinaten von \(dm_t\) sind, unter Berücksichtigung von (2.)
\[\left\{\begin{aligned}{}&(r(t))^2=(x_t-a)^2+(y_t-b)^2+(z_t-c)^2=x^2+y^2+z^2+t\\&\qquad+a^2+b^2+c^2-2\left(ax\sqrt{1+\frac{t}{\alpha}}+by\sqrt{1+\frac{t}{\beta}}+cz\sqrt{1+\frac{t}{\gamma}}\right),\end{aligned}\right.\tag{17.}\]
ferner nach dem Taylorschen Satze
\[\begin{aligned}\sqrt{1+\frac{t}{\alpha}}&=1+\frac{1}{2}\frac{t}{\alpha}+\frac{1}{2}\Alpha t^2\\\sqrt{1+\frac{t}{\beta}}&=1+\frac{1}{2}\frac{t}{\beta}+\frac{1}{2}\Beta t^2\\\sqrt{1+\frac{t}{\gamma}}&=1+\frac{1}{2}\frac{t}{\gamma}+\frac{1}{2}\Gamma t^2,\end{aligned}\]
wo \(\Alpha\), \(\Beta\), \(\Gamma\) stetige Funktionen von \(t\) sind und für \(t=0\)
\[\lim\Alpha=-\frac{1}{4\alpha^2},\ \lim\Beta=-\frac{1}{4\beta^2},\ \lim\Gamma=-\frac{1}{4\gamma^2}\ \text{ist.}\tag{18.}\]

\NFolio{21}{313}Hieraus folgt weiter
\[\begin{gathered}\left(r(t)\right)^2-\left(r(0)\right)^2=t\left(1-\frac{ax}{\alpha}-\frac{by}{\beta}-\frac{cz}{\gamma}\right)-t^2(\Alpha ax+\Beta by+\Gamma cz),\\\frac{1}{t}\left(\frac{1}{r(t)}-\frac{1}{r(0)}\right)=\frac{1}{(r(0)+r(t))r(0)r(t)}\left(\frac{ax}{\alpha}+\frac{by}{\beta}+\frac{cz}{\gamma}-1+t(\Alpha ax+\Beta by+\Gamma cz)\right).\end{gathered}\]

Setzen wir zur Abkürzung
\[(r(0)+r(t))\cdot r(0)\cdot r(t)=u,\tag{19.}\]
so haben wir den Nachweis der Existenz des Integrals \(J\) geführt, wenn wir die Existenz der Integrale
\[A=\int\frac{x}{u}dm,\quad B=\int\frac{y}{u}dm,\quad C=\int\frac{z}{u}dm,\quad D=\int\frac{dm}{u}\tag{20.}\]
nachgewiesen haben; und zwar wird alsdann
\[J=\left(\frac{a}{\alpha}+t\Alpha\Sic{21-5}\right)A+\left(\frac{b}{\beta}+t\Beta\right)B+\left(\frac{c}{\gamma}+t\Gamma\right)C-D\tag{21.}\]
sein. Für den vorliegenden Zweck genügt es, nach Annahme einer positiven Größe \(\eta\) die Existenz der Integrale \(A\), \(B\), \(C\), \(D\) für alle \(t\) zwischen \(-\eta\) und \(+\eta\) zu beweisen. Dieses \(\eta\) wählen wir so, daß \(P\) weder zwischen den Flächen \(F_{\eta}\) und \(F_{-\eta}\) noch auf einer dieser Flächen liegt. Dies ist, da \(P\) nicht auf \(F_0\) liegt, möglich. Alsdann liegen alle vorkommenden \(r(t)\) oberhalb einer angebbaren von 0 verschiedenen positiven Größe \(\varepsilon\) und dasselbe gilt daher für \(u\). \(\frac{1}{u}\) wird eine gleichmäßig stetige Funktion von \(t\) in dem betrachteten Gebiet, und wenn wir durch eine um den Anfangspunkt der Koordinaten mit beliebig großem Radius \(\varrho\) beschriebene Kugel die ganze Masse \(M\) von \(F_0\) in zwei Teile \(M_{\varrho}\) innerhalb, \(M'_{\varrho}\) außerhalb der Kugel befindlich, zerlegen, so folgt aus der letzten Bemerkung, daß die von der \emph{endlichen} Masse \(M_{\varrho}\) herrührenden Teile der Integrale \(A\), \(B\), \(C\), \(D\) nicht nur bestimmt und endlich, sondern daß sie auch stetige Funktionen von \(t\) sind. Bezeichnen wir nun mit \(r'\) den Abstand des Massenelementes \(dm\) vom Anfangspunkt, so wird \(r'^2=x^2+y^2+z^2\), und aus (17.) folgt, daß für hinlänglich groß gewähltes \(\varrho\) der Quotient \(\frac{(r(t))^2}{r'^2}\) und mithin auch der Quotient \(\frac{r(t)}{r'}\) für alle Elemente von \(M'_{\varrho}\) und für alle betrachteten Werte von \(t\) von 1 beliebig wenig verschieden ist. Aus (19.) folgt alsdann, daß \(u\) von \(2r'^3\) beliebig wenig abweicht, also sicher \(>r'^3\) ist. Da nun \(|x|\leq r'\), \(|y|\leq r'\), \(|z|\leq r'\) und \NFolio{21}{314}auf \(M'_{\varrho}\) überall \(r' \geq \varrho\), also bei hinlänglich großem \(\varrho\) \(r' > 1\) ist, so bleiben daselbst die Integranden \(\frac{x}{u}, \frac{y}{u}, \frac{z}{u}, \frac{1}{u}\) ihrem absoluten Werte nach unter \(\frac{1}{r'^2}\). Da ferner das Integral \(\int\limits_{M'_{\varrho}} \frac{dm}{r'^2}\) einen bestimmten endlichen Wert besitzt, welcher demnach mit wachsendem \(\varrho\) unendlich klein wird, so folgt, daß auch die Integrale \(\int\limits_{M'_{\varrho}} \frac{x}{u} dm\), \(\int\limits_{M'_{\varrho}} \frac{y}{u} dm\), \(\int\limits_{M'_{\varrho}} \frac{z}{u} dm\), \(\int\limits_{M'_{\varrho}} \frac{dm}{u}\) bestimmte endliche Werte haben und mit wachsendem \(\varrho\) gleichmäßig für alle betrachteten Werte von \(t\) unendlich klein werden. Hieraus und aus der Stetigkeit der auf \(M_{\varrho}\) bezüglichen Teile der Integrale \(A, B, C, D\) folgt nun, daß diese Integrale selbst existieren und in dem betrachteten Gebiete stetige Funktionen von \(t\) sind. Dann ergibt sich aber, daß die rechte Seite von (21.) eine stetige Funktion von \(t\) ist, daß \(J\) für \(t \neq 0\) existiert und für \(t = 0\) einen limes besitzt, der zufolge (19.), (20.) durch das Integral \(\int \frac{1}{2(r(0))^3} \left(\frac{ax}{\alpha} + \frac{by}{\beta} + \frac{cz}{\gamma} - 1\right) dm\) dargestellt wird. Daß hier der Integrand gleich \(\frac{\partial \frac{1}{r(t)}}{\partial t}\) für \(t = 0\) ist, ergibt sich durch Ausführung der Differentiation unter Benutzung von (17.) sofort.

\section*{7. Nachweis der Endlichkeit der Integrale \(\int\limits_{F} \frac{dm}{r^2}\).}

Ist eine gerade Linie \(g\) überall mit Masse von der konstanten Dichtigkeit \(k\) belegt, \(n\) irgend ein reeller Wert, \(P\) ein Punkt im Abstande \(e\) von der Geraden, so wird das über die Masse dieser Geraden erstreckte und für den Punkt \(P\) genommene Integral \(\int\limits_{g} \frac{dm}{r^n}\) gleich
\[2k \int_0^{\infty} \frac{ds}{(e^2 + s^2)^{\frac{n}{2}}},\]
und da der Integrand für \(s = \infty\) unendlich klein von der Ordnung \(n\) wird, so folgt, daß das Integral \(\int\limits_{g} \frac{dm}{r^n}\) dann und nur dann endlich ist, wenn \(n > 1\) ist.

Auf diesen Fall der homogenen Geraden läßt sich nun die Untersuchung des über ein homothetisch belegtes Hyperboloid erstreckten Integrals \(\int \frac{dm}{r^n}\) leicht zurückführen. (Im Falle des Ellipsoides hat natürlich \NFolio{21}{315}dieses Integral für jedes \(n\) ein endlichen Wert\Sic{21-6}.) Bezeichnen \(\cos A\), \(\cos B\), \(\cos C\) die Richtungskosinus der Normale der Fläche \(F_0\) im Punkte \(x, y, z\) und ist \(\varrho\) die Dichtigkeit in diesem Punkte, so wird
\[\frac{\varrho}{\cos A} = \frac{k\alpha}{x}, \quad \frac{\varrho}{\cos B} = \frac{k\beta}{y}, \quad \frac{\varrho}{\cos C} = \frac{k\gamma}{z},\]
wo \(k\) für alle Punkte denselben Wert hat. --- Es sei nun \(F_0\) die eine Schale eines elliptischen Hyperboloids. Dann können wir in Gleichung (1.) \(\alpha, \beta, \gamma\) durch \(a^2\), \(-b^2\), \(-c^2\) ersetzen, wo \(a\), \(b\), \(c\) positiv \((b \leq c)\) sind. Zwei zur \(yz\)-Ebene parallele Ebenen in den Abständen \(x\) \((> a)\) und \(x + dx\) schneiden aus \(F_0\) ein von zwei Ellipsen begrenztes Stück aus, dessen Masse sich leicht berechnen läßt. Zu dem Zweck denken wir uns diese Masse auf die \(yz\)-Ebene projiziert. Sie wird alsdann das von den beiden Ellipsen mit den Gleichungen
\[\frac{y^2}{b^2} + \frac{z^2}{c^2} = \frac{x^2 - a^2}{a^2}, \quad \frac{y^2}{b^2} + \frac{z^2}{c^2} = \frac{(x + dx)^2 - a^2}{a^2}\]
begrenzte Flächenstück homogen, nämlich mit der Dichtigkeit \(\frac{\varrho}{\cos A} = \frac{ka^2}{x}\) ausfüllen. Nun hat die erste Ellipse die Halbachsen \(\frac{b}{a} \sqrt{x^2 - a^2}\), \(\frac{c}{a} \sqrt{x^2 - a^2}\), also den Flächeninhalt \(\pi \cdot \frac{bc}{a^2} (x^2 - a^2)\), entsprechend die zweite den Inhalt \(\pi \cdot \frac{bc}{a^2} ((x + dx)^2 - a^2)\). Der Inhalt der von beiden Ellipsen begrenzten Fläche beträgt daher \(2\pi x dx \frac{bc}{a^2}\), und die auf derselben ausgebreitete Masse \(2\pi x dx \frac{bc}{a^2} \cdot \frac{ka^2}{x} = 2\pi kbc dx\). Hieraus folgt: Wird die Masse von \(F_0\) auf die \(x\)-Achse projiziert, so erhält man eine homogene von \(x = a\) bis \(x = +\infty\) reichende Belegung dieser Achse, und zwar beträgt die Dichtigkeit \(2\pi kbc\). --- Es bezeichne jetzt \(r\) die Entfernung eines Elementes der Fläche \(F_0\) vom Anfangspunkt, \(r'\) die Entfernung seiner Projektion auf die \(x\)-Achse vom Anfangspunkt. Sind dann \(x, y, z\) die Koordinaten des Elementes von \(F_0\), so ist
\[r^2 = x^2 + y^2 + z^2, \quad r'^2 = x^2\]
und aus der Gleichung \(\frac{x^2}{a^2} - \frac{y^2}{b^2} - \frac{z^2}{c^2} = 1\) \((b \leq c)\) des Hyperboloids folgt,
\[\begin{aligned} 1 \leq \frac{r^2}{r'^2} &= 1 + \frac{y^2 + z^2}{x^2} = 1 + \frac{y^2 + z^2}{c^2} \cdot \frac{c^2}{x^2} \leq 1 + \left(\frac{y^2}{b^2} + \frac{z^2}{c^2}\right) \frac{c^2}{x^2} \\ &= 1 + \left(\frac{x^2}{a^2} - 1\right) \frac{c^2}{x^2} = 1 + \frac{c^2}{a^2} - \frac{c^2}{x^2} < 1 + \frac{c^2}{a^2}. \end{aligned}\] \NFolio{21}{316}Da somit der Quotient \(\frac{r}{r'}\) beständig zwischen den festen Grenzen 1 und \(\sqrt{1 + \frac{c^2}{a^2}}\) liegt, so folgt, daß für jedes \(n\) die Integrale \(\int \frac{dm}{r^n}\) und \(\int \frac{dm}{r'^n}\) entweder beide endlich oder beide unendlich groß sein müssen. Von dem letzteren Integral, welches sich über eine homogene Gerade erstreckt, wurde aber gezeigt, daß es endlich ist, sobald \(n > 1\) ist. Da es bezüglich der Endlichkeit gleichgültig ist, für welchen Punkt außerhalb der Masse das Integral genommen wird, so folgt, daß das über ein homothetisch belegtes elliptisches Hyperboloid erstreckte Integral \(\int \frac{dm}{r^n}\) dann und nur dann außerhalb der Masse endlich ist, wenn \(n > 1\) ist.

In ganz ähnlicher Weise kann dasselbe für das einschalige homothetisch belegte Hyperboloid bewiesen werden, indem zunächst gezeigt wird, daß die Projektion seiner Masse auf die \(z\)-Achse eine homogene Belegung dieser Achse ergibt.

Aus alledem folgt, daß zwar das gewöhnlich zur Bestimmung des Potentials verwendete Integral \(\int \frac{dm}{r}\) bei hyperboloidischen Schalen unendlich groß wird, daß dagegen das Integral \(\int \frac{dm}{r^2}\) endlich bleibt, und somit Potentialdifferenzen und Anziehungskräfte einen bestimmten Sinn behalten.

Dies gilt nicht nur für alle wirklichen Flächen zweiten Grades \(F_t\) der Schar, sondern, wie sich leicht zeigen läßt, auch in den Grenzfällen, wo \(t\) einen der Werte \(-\alpha\), \(-\beta\), \(-\gamma\) hat und die Masse eine Ebene bezw. einen Teil einer Ebene in bestimmter Weise bedeckt. Es lassen sich ferner diese Betrachtungen ausdehnen sowohl auf Paraboloide wie auf Kegel und Zylinder zweiten Grades. Dabei erfordert die Untersuchung der Paraboloide, obgleich sie natürlich nach ganz denselben Prinzipien erfolgen kann, doch im einzelnen kompliziertere Betrachtungen. Auszuschließen ist der Fall der in zwei Ebenen zerfallenden Fläche zweiten Grades, weil in diesem Falle das Integral \(\int \frac{dm}{r^2}\) nicht mehr endlich ist.

Berlin-Wilmersdorf, den 7. Dezember 1905.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{22}{1910}{\texorpdfstring{III A B 5a. Konfigurationen der projektiven Geometrie}{III A B 5a. Konfigurationen der projektiven Geometrie}}
\PaperTitle{III A B 5a. Konfigurationen der projektiven Geometrie.}\SourceLine{Encyklopädie der mathematischen Wissenschaften III 1, 1, Artikel III AB 5a, 481--516} \begin{center} \NFolio{22}{481}Von\\ \textsc{Ernst Steinitz}\\ in Berlin. \end{center}

\section*{Inhaltsübersicht.}

\STZtoc{1}{Definitionen.} \STZtoc{2}{Historisches. Reyes Problem der Konfigurationen. Untersuchungsmethoden.} \STZtoc{3}{Schematische Bildungsweise der Konfigurationen \(n_3\).} \STZtoc{4}{Geometrische Eigenschaften der Konfigurationen \(n_3\).} \STZtoc{5}{Ebene Konfigurationen auf Kurven dritter Ordnung.} \STZtoc{6}{Konfigurationen von Punkten und Ebenen.} \STZtoc{7}{Kombinatorische Konfigurationen.} \STZtoc{8}{Die Reyesche Konfiguration und einige verwandte Konfigurationen.} \STZtoc{9}{Die Gruppe der Reyeschen Konfiguration. Beziehungen zur elliptischen Geometrie und zum 24-Zell des \(R_4\).} \STZtoc{10}{Die Konfiguration von Hess.} \STZtoc{11}{Die Kummersche Konfiguration.} \STZtoc{12}{Die Kleinsche Konfiguration und Gruppe.} \STZtoc{13}{Konfigurationen aus endlichen Kollineationsgruppen: binäres Gebiet.} \STZtoc{14}{Konfigurationen aus endlichen Kollineationsgruppen: ternäres Gebiet.} \STZtoc{15}{Konfigurationen aus endlichen Kollineationsgruppen: quaternäres Gebiet.}

\textbf{1. Definitionen.} Ist in der Ebene ein Punkt \(P\) und eine Gerade \(g\) gegeben, so unterscheidet die projektive Geometrie bezüglich der Lage dieser Elemente nur zwei Fälle: die spezielle \emph{inzidente} Lage, bei welcher \(P\) auf \(g\) liegt, und die allgemeine \emph{nicht-inzidente.} Hat man ein System von Punkten und Geraden der projektiven Ebene, so kann man in demselben Sinne die Gruppierung dieser Elemente als gegeben betrachten, wenn die zwischen ihnen statthabenden Inzidenzen gegeben sind. Zwei Systeme von Elementen haben hiernach \emph{dieselbe Gruppierung,} wenn die Punkte und Geraden des einen auf die Punkte und Geraden des andern in der Weise ein-eindeutig bezogen werden können, \NFolio{22}{482}daß inzidenten Elementen wieder inzidente entsprechen. Diese Möglichkeit liegt z. B. stets dann vor, wenn das eine System durch eine Kollineation in das andere übergeführt werden kann; doch ist die Existenz einer solchen Kollineation für die Gleichartigkeit der Gruppierung nicht notwendig. Analog bezeichnet der Ausdruck „\emph{reziprok}“ nur die Möglichkeit einer eindeutigen Beziehung zwischen den Punkten und Geraden des einen Systems und den Geraden und Punkten des andern, bei welcher inzidenten Elementen wieder inzidente entsprechen.

Als ebene \emph{Konfiguration} wird eine Gruppierung von Punkten und Geraden der Ebene dann bezeichnet, wenn jeder Punkt mit gleich vielen Geraden, jede Gerade mit gleich vielen Punkten inzident ist. Man legt der Konfiguration das Symbol \((p_\gamma, g_\pi)\) bei, wenn sie \(p\) Punkte, \(g\) Geraden enthält, durch jeden Punkt \(\gamma\) Geraden gehen und auf jeder Geraden \(\pi\) Punkte liegen\Fn{1}{J. de Vries, Acta math. 12 (1888), p. 63.}. Es ist \(p \cdot \gamma = g \cdot \pi\). Im Falle \(p = g = n\), \(\pi = \gamma = \varkappa\) ist das einfachere Zeichen \(n_\varkappa\) gebräuchlich\Fn{2}{Th. Reye, Acta math. 1 (1882), p. 94.}. Analog versteht man unter einer räumlichen Konfiguration \((A_b^{\mathfrak{c}}, B_a^{\gamma}, C_{\mathfrak{a}}^{\beta})\) eine Gruppierung von \(A\) Punkten, \(B\) Geraden, \(C\) Ebenen des projektiven \(R_3\), bei welcher jeder Punkt mit \(b\) Geraden und \(\mathfrak{c}\) Ebenen, jede Gerade mit \(a\) Punkten und \(\gamma\) Ebenen, jede Ebene mit \(\mathfrak{a}\) Punkten und \(\beta\) Geraden inzident ist\Fn{3}{J. de Vries, Wiener Ber. 100 (1891), p. 822.}. Es werden indessen nicht immer alle drei Arten von Elementen in Betracht gezogen.

Verschiedene Erweiterungen des Begriffs Konfiguration liegen auf der Hand: erstens können die Untersuchungen auf mehrdimensionale Räume ausgedehnt werden, ferner kann man statt der Punkte, Geraden, Ebenen andere Arten von Elementen, statt der Inzidenz eine andere spezielle Lagenbeziehung einführen, z. B. in der Ebene Konfigurationen von Geraden und Kegelschnitten betrachten, bei denen jede Gerade dieselbe Anzahl von Kegelschnitten, jeder Kegelschnitt dieselbe Anzahl von Geraden berührt. Doch soll, wo nichts anderes bemerkt, die Bezeichnung Konfiguration in dem zuerst angegebenen Sinne gebraucht werden.

Die Punkte, Geraden, Ebenen einer Konfiguration heißen ihre \emph{Elemente.} Neben diesen spielen in den Untersuchungen noch die \emph{Diagonalen, Diagonalebenen, Diagonalpunkte} eine Rolle, d. h. diejenigen Geraden, Ebenen, Punkte, welche, ohne selbst Konfigurationselemente zu sein, sich unmittelbar durch Verbindung oder als Schnitt solcher Elemente ergeben.

\NFolio{22}{483}Diejenigen Permutationen der Konfigurationselemente, welche Punkte in Punkte, Geraden in Geraden, Ebenen in Ebenen, inzidente Elemente in inzidente überführen, bilden \emph{die zur Konfiguration gehörige Gruppe}\Fn{4}{A. Schoenflies, Math. Ann. 31 (1888), p. 43.}. Dieselbe kann, wenn die Konfiguration zu sich selbst reziprok ist, durch Hinzunahme der \emph{reziproken Beziehungen} zu einer Gruppe von doppelter Ordnung erweitert werden. Insofern man allein die Permutationen der Punkte oder Geraden oder Ebenen betrachtet, kann man von zwei bzw. drei Gruppen sprechen, die aber in allen in Betracht kommenden Fällen holoedrisch isomorph sind. Elemente, welche durch die Permutationen ineinander übergehen, heißen \emph{gleichberechtigt.} Sind alle Elemente der einen Art, etwa alle Punkte gleichberechtigt, ist also ihre Gruppe transitiv, so folgt noch keineswegs dasselbe für die andern Gruppen\Fn{5}{Ebene Konfigurationen, bei denen alle Punkte gleichberechtigt sind, während verschiedenartige Geraden auftreten, wurden wohl zuerst von J. de Vries bemerkt; Acta math. 12 (1888), p. 75.}. Sind alle Gruppen transitiv, so heißt die Konfiguration \emph{regelmäßig}\Fn{6}{A. Schoenflies l. c.\textsuperscript{4}).}.

Das Symbol \((p_\gamma, g_\pi)\) bzw. \((A_b^{\mathfrak{c}}, B_a^{\gamma}, C_{\mathfrak{a}}^{\beta})\) wird zur Charakterisierung einer bestimmten Konfiguration im allgemeinen nicht ausreichen. Bei den Konfigurationen, welche nur zwei Arten von Elementen enthalten, z. B. den ebenen Konfigurationen, bedient man sich in der Regel folgender Bezeichnung. Man führt für die Elemente der einen Art Zeichen ein und ordnet diese in Kolonnen an, deren jede ein Element der andern Art darstellt, indem sie die Zeichen der mit ihm inzidenten Elemente enthält. So kann z. B. das Schema
\[\begin{array}{cccccccccccccccc} 1 & 2 & 3 & 4 & 1 & 2 & 3 & 4 & 1 & 2 & 3 & 4 & 1 & 2 & 3 & 4 \\ 5 & 6 & 7 & 8 & 6 & 5 & 8 & 7 & 7 & 8 & 5 & 6 & 8 & 7 & 6 & 5 \\ 9 & 9 & 9 & 9 & 10 & 10 & 10 & 10 & 11 & 11 & 11 & 11 & 12 & 12 & 12 & 12 \end{array}\]
zur Bezeichnung einer ebenen \((12_4, 16_3)\) oder auch \((16_3, 12_4)\) dienen, je nachdem die Ziffern Punkte oder Geraden darstellen. Das Schema einer ebenen Konfiguration muß offenbar so beschaffen sein, daß alle Kolonnen gleich viele und voneinander verschiedene Zeichen enthalten, daß ferner jedes Zeichen in gleich vielen Kolonnen auftritt, zwei Kolonnen aber niemals mehr als ein Zeichen gemein haben. Häufig wird der Name Konfiguration, besser \emph{schematische Konfiguration,} auch für jedes Schema gebraucht, das solchen Bedingungen genügt, gleichviel ob es geometrisch realisierbar ist oder nicht.

\NFolio{22}{484}\textbf{2. Historisches. Reyes Problem der Konfigurationen. Untersuchungsmethoden.} Wenn man von trivialen Fällen absieht, so sind zwei ebene Konfigurationen seit langer Zeit allgemein bekannt: 1) die Desarguessche Konfiguration \(10_3\), bestehend aus zwei perspektiven Dreiecken, den drei Schnittpunkten homologer Seiten, den drei Verbindungsgeraden homologer Ecken, dem Zentrum und der Achse der Perspektivität; 2) die Pascalsche Konfiguration \(9_3\), bestehend aus einem Pascalschen Sechseck, dessen Ecken abwechselnd auf zwei Geraden liegen, diesen beiden Geraden, den drei Schnittpunkten gegenüberliegender Seiten des Sechsecks und der Pascalschen Geraden, welche die drei Schnittpunkte verbindet. --- Daß die Ähnlichkeitspunkte von 4 Kugeln mit den Geraden und Ebenen, auf denen sie zu je 3 bzw. 6 liegen, eine Konfiguration \((12_4^6, 16_3^3, 12_6^4)\) bilden, bemerkte J. V. Poncelet\Fn{7}{Traité des propriétés projectives des figures, Paris (1822), p. 409.}. J. Steiner\Fn{8}{J. f. Math. 53 (1857), p. 135 \(=\) Werke 2, p. 651.} zeigte, daß die 27 Geraden einer allgemeinen Fläche dritter Ordnung, ihre Schnittpunkte und die Ebenen, welche 3 von den Geraden enthalten, eine Konfiguration \((135_2^9, 27_{10}^5\ 45_{27}^3)\Sic{22-1}\) bilden, daß man aus dieser eine Konfiguration \((135_{16}^9, 720_3^2, 45_{27}^{32})\) erhält, wenn man die 27 Geraden durch die Diagonalen ersetzt, nach welchen sich die 45 Ebenen der ersten Konfiguration schneiden. Zu der Erkenntnis einer ausgedehnten Klasse von Konfigurationen war jedoch schon 1845 A. Cayley\Fn{9}{J. f. Math. 31 (1846), p. 213 \(=\) Coll. math. Papers 1, p. 317.} gelangt. Seine Arbeit wurde indessen wenig beachtet, und als Th. Reye die Aufmerksamkeit der Mathematiker auf jene merkwürdigen Gruppierungen lenkte\Fn{10}{Zuerst in seiner \emph{Geometrie der Lage} I, 2. Aufl. (1876), p. 4. Die Bezeichnung \emph{Konfiguration} umfaßt zuerst nur diejenigen räumlichen (ebenen) Gebilde, für welche die Anzahl der Punkte gleich der der Ebenen (Geraden) ist.}, für die er den Namen Konfiguration einführte, wurden die Cayleyschen Konfigurationen (Nr. \textbf{7}) durch \emph{S. Kantor, H. Schubert, G. Veronese} und andere wieder entdeckt. Reye schlägt ein systematisches Studium der Konfigurationen vor. Sein \emph{Problem der Konfigurationen} verlangt vor allem die Ermittelung aller zu den verschiedenen Symbolen \((p_\gamma, g_\pi)\) bzw. \((A_b^{\mathfrak{c}}, B_a^{\gamma}, C_{\mathfrak{a}}^{\beta})\) gehörigen Konfigurationen. Um diese Aufgabe für einen bestimmten Fall näher ins Auge zu fassen, beschränken wir uns auf die ebenen Konfigurationen. Der sich zunächst darbietende Weg, um alle zu einem bestimmten Symbol \((p_\gamma, g_\pi)\) gehörigen Konfigurationen zu erhalten, ist der, daß man von der Aufstellung aller möglichen schematischen Konfigurationen ausgeht und dann untersucht, ob sich dieselben geometrisch realisieren lassen. Was den zweiten Teil der \NFolio{22}{485}Aufgabe betrifft, so ist zunächst festzusetzen, was man unter geometrischer Existenz bei Konfigurationen versteht. Am natürlichsten dürfte die Forderung sein, daß die geometrische Konfiguration \(p\) \emph{verschiedene} Punkte, \(g\) \emph{verschiedene} Geraden enthält, und daß auch \emph{nur} solche Inzidenzen zwischen ihnen statthaben, welche das Schema vorschreibt. Diesen Umständen tragen die den schematischen Konfigurationen auferlegten Bedingungen nur zum Teil Rechnung. Berücksichtigt man, daß bei der Konstruktion 4 Punkte, von denen den Bedingungen der Konfiguration gemäß keine 3 in einer Geraden liegen, willkürlich angenommen werden dürfen (wofern die Konfiguration überhaupt geometrisch existieren soll), daß ferner die vorgeschriebenen Inzidenzen \(p\gamma = g\pi\) Bedingungen darstellen, denen gemäß die übrigen \(p + g - 4\) Elemente zu wählen sind, so erkennt man, daß im Falle \(2(p + g) - p\gamma - 8 < 0\), falls zwischen den Inzidenzbedingungen nicht Abhängigkeiten in genügender Anzahl stattfinden, die Konfiguration geometrisch nicht realisierbar ist. Die Vermutung, daß solche Abhängigkeiten nur in einer Minderzahl von Fällen auftreten, wird durch die Prüfung der Konfigurationen mit einer kleinen Anzahl von Elementen verstärkt. Es darf als wahrscheinlich gelten, daß unter allen schematischen Konfigurationen \((p_\gamma, g_\pi)\), bei denen \(2(p + g) - p\gamma - 8 < 0\) ist, nur ein verschwindend kleiner Teil geometrisch herstellbar ist. Die vom Schema ausgehende Behandlung scheint daher in größerem Umfange nur zweckmäßig bei denjenigen Klassen von Konfigurationen, deren Indizes die Ungleichung \(2(\pi + \gamma) - \pi\gamma > 0\) erfüllen. Ähnliches gilt für die räumlichen Konfigurationen.

Demgemäß hat sich auch die Literatur über Konfigurationen gestaltet. Die meisten Arbeiten knüpfen an einzelne Konfigurationen an, auf welche geometrische Untersuchungen irgendwelcher Art geführt haben. Man untersucht die Umstände, welche das Zustandekommen der Konfigurationen bewirken und gelangt hiernach oft durch Verallgemeinerung zu einer ganzen Klasse verwandter Konfigurationen. Es handelt sich dabei fast ausschließlich um regelmäßige Konfigurationen. Zahlreich sind die Methoden, um aus einer Konfiguration andere herzuleiten\Fn{11}{Besondere Methoden dieser Art wurden von K. Zindler ausgebildet; Wiener Ber. 105 (1896), p. 311.}, es kann hier nur kurz darauf eingegangen werden. Durch Fortlassung von Konfigurationselementen wird man häufig zu weiteren Konfigurationen geführt. Dabei sind lediglich Überlegungen kombinatorischer Art auszuführen, indem die Betrachtung des Schemas der Konfiguration schon die in ihr enthaltenen Konfigurationen zeigt. \NFolio{22}{486}In dieser Hinsicht hat namentlich J. de Vries die Cayleyschen Konfigurationen untersucht\Fn{12}{Math. Ann. 34 (1889), p. 227; 35 (1890), p. 401.}. Doch ist zu beachten, daß, wenn auch die ursprüngliche Konfiguration allgemein konstruiert worden ist, so daß also durch Variation der bei der Konstruktion willkürlich angenommenen Elemente jede Konfiguration derselben Art erhalten werden kann, die abgeleitete nicht allgemein zu sein braucht. Was ferner die Herleitung komplizierterer Konfigurationen aus einfacheren durch Hinzufügen von Elementen anlangt, so sei nur bemerkt, daß hier für die ebenen Konfigurationen namentlich der Zusammenhang mit Kurven dritter Ordnung, für die räumlichen der Zusammenhang mit den endlichen Gruppen von Kollineationen und Korrelationen von Bedeutung ist. Endlich können aus einfacheren Konfigurationen in mehrdimensionalen Räumen durch die Methode des Projizierens und Schneidens kompliziertere Konfigurationen in Räumen von geringerer Dimensionenzahl hergeleitet werden. Allen diesen Untersuchungen gegenüber nehmen diejenigen, welche sich mit der schematischen Herleitung aller zu einem gegebenen Symbol gehörigen Konfigurationen beschäftigen, nur einen geringen Umfang ein. Sie beschränken sich in der Ebene fast ausschließlich auf die Konfigurationen \(n_3\). Nach obigem würden auch noch die Konfigurationen mit den Indizes \(\gamma = 3\), \(\pi = 4\) oder 5; \(\gamma = 4\) oder 5, \(\pi = 3\) eine ähnliche Behandlung zulassen.

\textbf{3. Schematische Bildungsweise der ebenen Konfigurationen \(n_3\)} Jeder Punkt einer Konfiguration \(n_3\) ist noch mit 6 anderen durch eine Konfigurationsgerade verbunden, \(n\) kann also nicht \(< 7\) sein. Für \(n = 7\) erhält man \emph{eine} schematische Konfiguration, ebenso für \(n = 8\). S. Kantor, welcher zuerst die systematische Aufsuchung aller zu einem gegebenen \(n\) gehörigen Konfigurationen \(n_3\) in Angriff nahm, zeigte noch, daß es 3 Konfigurationen \(9_3\) und 10 Konfigurationen \(10_3\) gibt\Fn{13}{Wien. Ber. 84, 2 (1881), p. 915, 1291.}. Sein Beweis wurde durch H. Schroeter ergänzt\Fn{14}{Göttinger Nachr. (1889), p. 193.}. Erledigt wurden ferner noch die Fälle \(n = 11\) und \(n = 12\), welche 31 bzw. 228 Konfigurationen liefern\Fn{15}{Den Fall \(n = 11\) erledigte V. Martinetti im Anschluß an seine im Texte auseinandergesetzten Untersuchungen: Ann. di mat. (2) 15 (1887), p. 1. R. Daublebsky v. Sterneck gab die Konfigurationen \(12_3\) an: Monatsh. Math. 6 (1895), p. 223.}. Während für \(n \leq 10\) jede Konfiguration \(n_3\) zu sich selbst reziprok ist, ist dies bei den Konfigurationen \(11_3\) nicht mehr der Fall. Eine allgemeine Methode, um aus den Konfigurationen \((n - 1)_3\) die Konfigurationen \(n_3\) herzuleiten, gab V. Martinetti an: Man greife aus einer Konfiguration \((n - 1)_3\) zwei Geraden \(ABC\) und \NFolio{22}{487}\(A_1B_1C_1\) ohne gemeinsamen Punkt heraus. Punkt \(A\) kann nicht mit \(A_1\), \(B_1\), \(C_1\) zugleich durch Konfigurationsgeraden verbunden sein. Ist nun \(A\) mit \(A_1\) nicht verbunden, so ersetze man in dem Schema die Kolonnen \(ABC\) und \(A_1B_1C_1\) durch \(A_2BC\), \(A_2B_1C_1\) und \(AA_1A_2\), wo \(A_2\) einen neuen Punkt bezeichnet. Dann hat man das Schema einer Konfiguration \(n_3\). Je nachdem eine Konfiguration \(n_3\) durch diesen Prozeß aus irgendeiner Konfiguration \((n - 1)_3\) abgeleitet werden kann oder nicht, nennt Martinetti sie \emph{reduzibel} oder \emph{irreduzibel}. Es gelingt ihm nun, die irreduziblen Konfigurationen \(n_3\) vollständig anzugeben. Es gibt zwei Klassen irreduzibler Konfigurationen \(n_3\), von denen die erste für jedes \(n\), die zweite für jedes \(n = 10m\) eine Konfiguration enthält. Die Konfigurationen der ersten Klasse werden durch das Schema
\[\begin{array}{ccccccccc} 1 & 2 & 3 & 4 & \ldots & n - 3 & n - 2 & n - 1 & n \\ 2 & 3 & 4 & 5 & \ldots & n - 2 & n - 1 & n & 1 \\ 4 & 5 & 6 & 7 & \ldots & n & 1 & 2 & 3 \end{array}\]
als \emph{sich selbst regelmäßig ein und umbeschriebene \(n\)-Ecke} charakterisiert. Die der zweiten werden aus \(2m\) Dreiecken \(D_1, D_2, \ldots D_{2m}\) erhalten, deren Ecken einander in bestimmter Weise zugeordnet sind, und von denen jedes mit dem folgenden, das letzte mit dem ersten perspektive Lage hat. Die Konfiguration enthält außer den Dreiecken noch von den Dreieckspaaren \(D_1D_2; D_3D_4; \ldots; D_{2m-1}D_{2m}\) die Verbindungsgeraden homologer Punkte, sowie die Perspektivitätszentren, von den Dreieckspaaren \(D_2D_3; D_4D_5; \ldots; D_{2m}D_1\) die Schnittpunkte homologer Seiten und die Perspektivitätsachsen. Für \(n = 10\) hat man die Desarguessche Figur. Außerdem gibt es nur noch 3 irreduzible Konfigurationen: die Pascalsche Konfiguration \(9_3\) und zwei unter den Konfigurationen \(10_3\). Bei dem von Martinetti angegebenen Verfahren wird man natürlich im allgemeinen eine und dieselbe Konfiguration mehrmals erhalten. Unter den Mitteln, welche die Prüfung der Identität erleichtern, ist die von Kantor eingeführte Betrachtung der \emph{Restfiguren}\Fn{16}{l c.\textsuperscript{13}) p. 1298.} hervorzuheben. Unter der Restfigur eines Konfigurationspunktes \(P\) versteht Kantor die Gesamtheit der mit \(P\) nicht verbundenen Konfigurationspunkte nebst den diese verbindenden Konfigurationsgeraden. Es gibt 2 verschiedene Restfiguren für \(n = 9\), 3 für \(n = 10\), 6 für \(n = 11\), 18 für \(n = 12\). Die Gesamtheit der zu den Punkten einer Konfiguration gehörigen Restfiguren bildet das \emph{Restsystem} der Konfiguration. Zur Identität zweier Konfigurationen ist natürlich die Gleichheit der Restsysteme erforderlich. Indessen zeigt Martinetti, daß schon bei den Konfigurationen \(11_3\) die Betrachtung \NFolio{22}{488}der Restfiguren nicht ausreicht, indem verschiedene Konfigurationen mit gleichen Restsystemen auftreten\Fn{17}{Ann. di mat. (2) 15 (1887), p. 26.}.

Ein System von einfachen Polygonen mit insgesamt \(n\) Ecken, welches im allgemeinsten Sinne sich selbst ein- und also auch umbeschrieben ist, so daß also jede Seite irgendeines Polygons außer den ihr zugehörigen Ecken noch eine Ecke desselben oder eines andern Systempolygons enthält, stellt eine Konfiguration \(n_3\) dar. Umgekehrt gilt, daß jede Konfiguration \(n_3\) sich (auf mannigfache Weise) als ein derartiges System von Polygonen auffassen läßt\Fn{18}{V. Martinetti l. c.\textsuperscript{17}) p. 2. Beweis bei E. Steinitz, Diss. Breslau (1894), p. 7.}. Es beruht dies auf der Möglichkeit, in dem Schema der Konfiguration die Elemente innerhalb der einzelnen Kolonnen so anzuordnen, daß jede Horizontalreihe alle Elemente umfaßt. Kantor zeigte, daß für \(n < 10\) jede Konfiguration \(n_3\) durch ein einziges Polygon dargestellt (in einem einzigen geschlossenen Zuge durchlaufen) werden kann. Dieser Satz gilt auch noch für \(n = 11\), aber, einer Angabe Kantors entgegen, nicht für alle Konfigurationen \(n_3\). Man kann vielmehr, wie groß auch die Zahl \(k\) angenommen werde, stets Konfigurationen \(n_3\) angeben, welche sich nicht in weniger als \(k\) Polygone auflösen lassen\Fn{19}{E. Steinitz, Monatsh. Math. Phys. 8 (1897), p. 293.}.

A. Schoenflies hat die Aufstellung der regelmäßigen Konfigurationen \(n_3\) in Angriff genommen\Fn{20}{Math. Ann. 31 (1888), p. 43.}. Er teilt dieselben nach der Anzahl \(\alpha\) der Konfigurationsdreiecke ein, welche einen gegebenen Konfigurationspunkt zur Ecke haben. Die Untersuchung ergibt zunächst diejenige oben angegebene Klasse irreduzibler Konfigurationen, deren es für jedes \(n\) eine gibt; die zugehörigen Werte von \(\alpha\) sind 12 für \(n = 7\), 9 für \(n = 8\), 8 für \(n = 9\), 6 für \(n \geq 10\). Mit diesen Konfigurationen sind alle diejenigen regelmäßigen Konfigurationen erschöpft, in denen die 3 Punkte einer Konfigurationsgeraden mit einem und demselben vierten Konfigurationspunkte durch Konfigurationsgeraden verbunden sind. Außer den genannten gibt es nur noch 2 regelmäßige Konfigurationen, für welche \(\alpha = 6\) ist: die Desarguessche und die Pascalsche; bei allen andern ist \(\alpha \leq 4\). Während so der Fall \(\alpha = 5\) nicht vorkommt, kann \(\alpha\) jeden der Werte 4, 3, 2, 1, 0 haben\Fn{21}{Die Angabe bei Schoenflies, daß der Fall \(\alpha = 1\) nicht vorkommt, beruht auf einem Irrtum; s. E. Steinitz, Arch. f. Math. u. Phys. (3) 16 (1910), No. 28, p. 311.}. Die Erledigung der Fälle \(\alpha = 4\) und \(\alpha = 3\) führt auf Cyklen von Polygonen, die einander regelmäßig ein- und umbeschrieben sind. Es werden im Anschluß daran alle derartigen Konfigurationen \NFolio{22}{489}und die zugehörigen Permutationsgruppen aufgestellt. Abgesehen von denjenigen Konfigurationen, die sich als ein einziges sich selbst regelmäßig ein- und umbeschriebenes Polygon auffassen lassen, hat man zwei Klassen zu unterscheiden, welche folgende Eigenschaften gemein haben: Sind \(P_0, P_1, \ldots P_q\) die Polygone (\((p + 1)\)-Ecke), \(E_{i0}, E_{i1}, \ldots E_{ip}\) die (geordneten) Ecken von \(P_i\), so enthält allgemein die Seite \(E_{ik}E_{i,k+1}\) von \(P_i\) die Ecke \(E_{i+1,k \cdot l}\), wo der zweite, die Nummer der Ecke innerhalb des Polygons angebende Index von \(E\) modulo \(p + 1\) zu nehmen ist, und \(l\) eine, ebenso wie \(p\) und \(q\) festgewählte, von \(i\) und \(k\) unabhängige Zahl ist, die zu \(p + 1\) relativ prim sein muß. Dies gilt für \(i = 0, 1, \ldots q - 1\). Bei den Polygonen der ersten Klasse liegt nun auf der Seite \(E_{q,k}E_{q,k+1}\) von \(P_q\) die Ecke \(E_{0,r+kl}\), und es bestehen die Beziehungen \(r(l - 1) \equiv 0\), \(l^{q+1} \equiv 1 \pmod{p + 1}\); bei der zweiten Klasse liegt auf der Seite \(E_{q,k}E_{q,k+1}\) der Punkt \(E_{0,r-kl}\), und es bestehen die Beziehungen \((r - 1)(l - 1) \equiv 1\), \(l^{q+1} \equiv -1 \pmod{p + 1}\), deren Notwendigkeit man leicht erkennt. Es kommt auch der Fall vor, daß eine Konfiguration sowohl als zur ersten wie zur zweiten Klasse gehörig aufgefaßt werden kann. Mit diesen Konfigurationen sind nicht alle regelmäßigen Konfigurationen \(n_3\) erschöpft.

Es sei noch folgendes bemerkt: Wenn in einer Konfiguration \(n_3\) alle Punkte gleichberechtigt sind und \(n\) nicht durch 3 teilbar ist, so ist die Konfiguration regelmäßig. Dagegen kann es für \(n = 3m\) vorkommen, daß 2 oder 3 verschiedene Arten von Geraden auftreten. Auch unter den regelmäßigen Konfigurationen \(n_3\) gibt es solche, die nicht zu sich reziprok sind.\Fn{22}{E. Steinitz l. c.\textsuperscript{21}) No. 24--27, p. 308--310.}

\textbf{4. Geometrische Eigenschaften der Konfigurationen \(n_3\).} Die Konfiguration \(7_3\) ist geometrisch nicht ausführbar. Die Konfiguration \(8_3\) kann aufgefaßt werden als ein System von zwei einander ein- und umbeschriebenen Vierecken. Daß ein solches System nicht vollständig reell sein kann, zeigte schon Möbius\Fn{23}{J. f. Math. 3 (1828), p. 276 = Werke 1, p. 437.}, doch existiert eine imaginäre Konfiguration, welche dem Schema entspricht. Ihre 4 Diagonalen schneiden sich in einem Punkte. Fügt man diesen und die Diagonalen zu der Konfiguration \(8_3\), so hat man die Konfiguration \((9_4, 12_3)\)\Fn{24}{S. Kantor, l. c.\textsuperscript{13}). --- H. A. Schwarz, der die dritte (unregelmäßige) Konfiguration \(9_3\) eingehend behandelt, konstruiert eine besondere Form derselben, die bei Drehung um \(120^0\) in sich übergeht, Berliner Ber. 1910.} (s. Nr. \textbf{5}). Die 3 Konfigurationen \(9_3\) existieren sämtlich reell\textsuperscript{24}). Von den 10 Konfigurationen \(10_3\) existieren nur 9 geometrisch\Fn{25}{H. Schroeter, Göttinger Nachr. (1889), p. 193.}, während \NFolio{22}{490}die Konfigurationen \(11_3\) wieder sämtlich geometrisch, und zwar reell konstruierbar sind. Anscheinend ist dies für alle Konfigurationen \(n_3\), \(n > 10\) der Fall; doch ist diese Frage noch nicht entschieden. Was nun die Konstruktion selbst betrifft, so zog bereits Martinetti aus der Auflösbarkeit der Konfigurationen \(n_3\) in Systeme von Polygonen den Schluß, daß dieselbe stets auf die Aufgabe der Ermittelung der Doppelelemente inzidenter projektiver Punktreihen zurückgeführt, also mit Zirkel und Lineal geleistet werden könne\Fn{26}{l. c.\textsuperscript{17}).}. Viele Konfigurationen \(n_3\) lassen sich indes auch linear konstruieren. So die 3 Konfigurationen \(9_3\), sowie allgemeiner alle diejenigen, welche sich als Cyklen von Dreiecken auffassen lassen, deren jedes dem folgenden umbeschrieben ist, ferner die irreduziblen Konfigurationen der zweiten Klasse, einige Konfigurationen \(10_3\), \(11_3\) usf. Ist eine allgemeine lineare Konstruktion nicht möglich, so werden doch in vielen Fällen spezielle Konfigurationen der vorgeschriebenen Art linear ausführbar sein. Derartige Konstruktionen, welche sich auf bekannte Eigenschaften der Kurven dritter Ordnung stützen, wurden zuerst von Schroeter für die irreduziblen Konfigurationen der ersten Klasse, sodann für die Konfigurationen \(10_3\) angegeben\Fn{27}{l. c.\textsuperscript{25}) und Göttinger Nachr. (1888), p. 237.}. Die Schroetersche Methode läßt sich derartig erweitern, daß sie für die meisten Konfigurationen \(n_3\) Anwendung findet\Fn{28}{E. Steinitz, Diss. Breslau (1894).}.

\textbf{5. Ebene Konfigurationen auf Kurven dritter Ordnung.} Zahlreiche Konfigurationen \((p_\gamma, g_\pi)\) können einer \(C_3\) einbeschrieben sein. So gibt es unter den \(n\)-Ecken, die der \(C_3\) zugleich ein- und umbeschrieben sind (III C 5, p. 502, G. Kohn) viele, deren Ecken Punkte einer Konfiguration \(n_3\) bilden. A. Schoenflies fand, daß die meisten der von ihm angegebenen regelmäßigen Konfigurationen \(n_3\) auf einer \(C_3\) vorkommen\Fn{29}{Gött. Nachr. (1889), p. 334. Man sehe auch die III C 5 (G. Kohn), Anm. 178, 179 angegebene Literatur.}. Besonders bemerkenswert sind solche Konfigurationen, durch deren Punkte notwendig eine \(C_3\) hindurchgehen muß. Natürlich kommt hierbei nur der Fall in Betracht, daß die Zahl der Konfigurationspunkte \(> 9\) ist. Von den Konfigurationen mit 9 Punkten sind aber noch diejenigen hier von Interesse, durch deren Punkte ein \(C_3\)-Büschel hindurchgeht. Es sind dies die Konfigurationen \((9_4, 12_3)\)\Fn{30}{s. III C 5, Nr. \textbf{16} ff.} und die Pascalsche Konfiguration \(9_3\). Alle Konfigurationen \((9_4, 12_3)\) sind untereinander kollinear. Die vier durch einen Punkt gehenden \NFolio{22}{491}Geraden bilden einen äquianharmonischen Wurf. Die Kurven \(C_3\), welche durch die Punkte einer Konfiguration \((9_4, 12_3)\) hindurchgehen, haben in ihnen ihre Wendepunkte. Die Konfiguration kann nicht vollständig reell sein. Sie besitzt 12 Diagonalpunkte, welche zusammen mit den 12 Konfigurationsgeraden 4 Dreiecke \(D\) bilden. Je 2 dieser Dreiecke sind auf sechsfache Weise perspektiv, die Zentren und Achsen dieser Perspektivitäten werden von den Ecken und Seiten der beiden übrigen Dreiecke gebildet. Die Figur dieser 4 Dreiecke ist zu sich selbst korrelativ: Wie ihre Seiten mit ihren Schnittpunkten eine Konfiguration \((9_4, 12_3)\) bilden, so liegen ihre Ecken zu je 4 auf 9 Geraden und bilden mit ihnen zusammen eine Konfiguration \((12_3, 9_4)\)\Fn{31}{Über die zu der Konfiguration gehörige Kollineationsgruppe \(G_{216}\) s. Nr. \textbf{14} und Enc. I B 3f. Nr. \textbf{5} (O. Hölder); III C 5, Nr. \textbf{18}, (Kohn).}.

Die Punkte der Pascalschen Konfiguration lassen sich durch \(A_i, B_i, C_i (i = 0, 1, 2)\) derart bezeichnen, daß je drei Punkte \(A_iB_kC_l\) in einer Geraden liegen, falls \(i + k + l\) durch 3 teilbar ist. Die Punkte und Diagonalen der Konfiguration bilden 3 Dreiecke \(A, B, C\) (\(A\) mit den Ecken \(A_0, A_1, A_2\) usf.), von denen je zwei dreifach perspektiv sind. Die Perspektivitätszentren sind die Ecken des dritten\Fn{32}{H. Schroeter, Math. Ann. 2 (1870), p. 555.}. Da die Konfiguration zu sich selbst reziprok ist, so gilt Entsprechendes für die Konfigurationsgeraden. Von der zweiten regelmäßigen Konfiguration \(9_3\) bemerkt S. Kantor, daß ihre Punkte und Diagonalen ein Neuneck bilden, welches der durch die Punkte bestimmten \(C_3\) zugleich umbeschrieben ist\Fn{33}{S. Kantor l. c.\textsuperscript{13}) p. 931.}.

Unter den ebenen Konfigurationen \((12_4, 16_3)\) gibt es zwei, deren Punkte in Quadrupel unverbundener zerfallen. J. de Vries bezeichnet sie mit \((12_4, 16_3)A\) und \((12_4, 16_3)B\)\Fn{34}{J. de Vries, Acta math. 12 (1888), p. 63; H. Schroeter, J. f. Math. 108 (1891), p. 269.}. \((12_4, 16_3)A\) ist die Hessesche Konfiguration (Nr. \textbf{8}). Ihre Punkte liegen auf einer zweizügigen \(C_3\). Die Punkte eines jeden Quadrupels haben denselben Tangentialpunkt, und die 3 Tangentialpunkte liegen in einer Geraden \(g\). Daß umgekehrt die Berührungspunkte dreier Tangentenquadrupel, die zu 3 in einer Geraden gelegenen Punkten einer \(C_3\) gehören, eine Konfiguration \((12_4, 16_3)\) bilden, bemerkte schon Hesse\Fn{35}{J. f. Math. 36 (1848), p. 153 = Ges. Abh. p. 164.}.

Die Konfiguration \((12_4, 16_3)B\) gehört zu einer Serie von Konfigurationen, die aus der Betrachtung \emph{zyklisch-perspektiver Polygone} entspringt. Perspektiv heißen hier zwei \(n\)-Ecke \(A\) und \(B\), sofern nur \NFolio{22}{492}bei gewisser Zuordnung die Verbindungsgeraden entsprechender Ecken durch einen Punkt laufen. Sind \(A\) und \(B\) mehrfach perspektiv, so gehen bei Festhaltung der Ecken von \(A\) die verschiedenen perspektiven Zuordnungen durch Permutationen der Ecken von \(B\) auseinander hervor. Liegt eine solche \(n\)-fache Perspektivität vor, daß durch Anwendung derselben zyklischen Permutation die verschiedenen Perspektivitäten erhalten werden, so heißen \(A\) und \(B\) zyklisch-perspektiv. Die Perspektivitätszentren bilden ein drittes \(n\)-Eck \(C\). Man kann die Ecken der 3 Polygone so mit \(A_i, B_i, C_i (i = 0, \ldots n - 1)\) bezeichnen, daß \(A_iB_kC_l\) in einer Geraden liegen, sobald \(i + k + l \equiv 0 \;\mathrm{mod}\;n\) ist. Es ergibt sich so eine Konfiguration \((3n_n, (n^2)_3)\), deren Diagonalen die Seiten der (vollständigen) \(n\)-Ecke \(A, B, C\) bilden, und man sieht, daß alle drei gleichartig auftreten. Solche Konfigurationen existieren reell für jeden Wert von \(n\), ihre Punkte liegen stets auf einer \(C_3\). Umgekehrt liegen auf jeder reellen allgemeinen \(C_3\) (ebenso auf jeder in einen Kegelschnitt und eine nicht schneidende Gerade zerfallenden, sowie auf der rationalen \(C_3\) mit isoliertem Doppelpunkt) \(\infty^2\) reelle Konfigurationen der hier besprochenen Art\Fn{36}{E. Steinitz, Arch. f. Math. u. Phys. (3) 16 (1910), p. 297, 304--306.}. Für \(n = 3\) hat man die Pascalsche Konfiguration, für \(n = 4\) die Konfiguration \((12_4, 16_3)B\)\Fn{37}{Der Zusammenhang der Konfiguration \((12_4, 16_3)B\) mit der \(C_3\) findet sich zuerst bei J. de Vries, Acta math. 12 (1889), p. 68. Weitere Literatur dieser Konfiguration: H. Schroeter, J. f. Math. 108 (1891), p. 297 ff.}.

\textbf{6. Konfigurationen von Punkten und Ebenen.} Es sind hier besonders solche Konfigurationen untersucht worden, bei denen keine zwei Punkte (Ebenen) mehr als zwei Ebenen (Punkte) gemein haben. Dies setzen wir im folgenden, sofern nichts anderes bemerkt, voraus. Sind Punkte und Ebenen in gleicher Anzahl vorhanden, so verwenden wir wieder das einfachere Symbol \(n_k\). Der kleinste interessierende Wert von \(k\) ist 4, und es muß alsdann \(n \geq 7\) sein. Die schematische Behandlung des Problems ergibt eine Konfiguration \(7_4\), die aber nicht geometrisch realisierbar ist\Fn{38}{Martinetti, Gi. di mat. 34 (1896), p. 192.}. Unter den Konfigurationen \(8_4\) ist eine seit langem bekannt. Im Jahre 1828 fand Möbius, daß zwei Tetraeder einander zugleich ein- und umbeschrieben sein können\Fn{39}{J. f. Math. 3 (1828), p. 273 = Werke 1, p. 437.}. Sie bilden alsdann eine Konfiguration \(8_4\). Werden --- unter Beobachtung der Reihenfolge --- mit \(A_0, B_0, C_0, D_0\) die Ecken des einen Tetraeders, mit \(A_1, B_1, C_1, D_1\) die auf den gegenüberliegenden Flächen gelegenen Ecken des andern bezeichnet, so werden auf den \(A_1, B_1, C_1, D_1\) gegenüberliegenden Flächen des zweiten Tetraeders die Ecken des ersten \NFolio{22}{493}entweder in der ursprünglichen Reihenfolge sich vorfinden oder eine Permutation aufweisen. Der erste Fall allein wird von Möbius behandelt, der auch darauf hinwies, daß \emph{eine} Inzidenzbedingung eine Folge der übrigen ist. Vier Punkte \(A_iB_jC_kD_l\) liegen in einer Ebene, wenn \(i + j + k + l\) ungerade ist, andernfalls bilden sie ein Tetraeder, welches dem Tetraeder der vier übrigen Punkte ein- und umbeschrieben ist. Den vier in der Konfiguration demgemäß enthaltenen Tetraederpaaren entsprechen vier Nullsysteme; jedes Nullsystem vertauscht die beiden zugehörigen Tetraeder. Die vier Nullsysteme stellen vertauschbare Operationen dar (liegen in Involution) und erzeugen eine Gruppe von 8 Kollineationen und 8 Korrelationen, die gerade ausreicht, alle Elemente der \(8_4\) ineinander überzuführen. --- Unter den Konstruktionen der \(8_4\) ist eine besonders übersichtlich, welche von zwei Geradenquadrupeln \(a_i\), \(b_i\) \((i = 1, \ldots 4)\) einer Fläche zweiter Ordnung ausgeht. Diese Geraden bilden mit ihren Schnittpunkten \(A_{ik} = (a_i, b_k)\) und Verbindungsebenen \(\alpha_{ik}\) eine Konfiguration \((16_2^7, 8_4^4, 16_7^2)\), in welcher 18 Möbiussche Konfigurationen (z. B. \(A_{ik}\), \(A_{lm}\), \(\alpha_{ik}\), \(\alpha_{lm}\); \(i, k = 1, 2\); \(l, m = 3, 4\)) enthalten sind. Andererseits kommt jede Möbiussche \(8_4\) in 3 Konfigurationen \((16_2^7, 8_4^4, 16_7^2)\) vor. Diese Betrachtung zeigt zugleich, daß zwei Möbiussche Tetraeder dreifach hyperbolisch liegen, und daß die \(8_4\) auf drei Arten in zwei vierfach hyperbolische Tetraeder (z. B. \(A_0B_0A_1B_1\), \(C_0D_0C_1D_1\)) zerlegt werden kann\Fn{40}{\emph{G. Galucci\Sic{22-2}}, Napoli Rend. fasc. \(3^0\) (1906), p. 29 f.}.

Nicht lange nach Erscheinen der Möbiusschen Arbeit regte Steiner an, die sämtlichen Fälle ein- und umbeschriebener Tetraeder zu diskutieren\Fn{41}{Systematische Entw. Art. 58. Berlin 1832 \(=\) Werke 1, p. 405 \(=\) Ostwalds Klassiker 83, p. 91.}. Die Aufgabe fand durch P. Muth\Fn{42}{Zeitsch Math. Phys. 37 (1892), p. 117.} und G. Bauer\Fn{43}{München. Ber. 27 (1897), p. 359.} eine Lösung. Den vier verschiedenartigen (d. h. nicht-ähnlichen) Permutationen, die man mit vier Elementen \(A_0\), \(B_0\), \(C_0\), \(D_0\) (abgesehen von der Identität) bilden kann, entsprechen 4 Möglichkeiten. Alle diese lassen sich auch geometrisch realisieren, ohne daß aber, wie im Möbiusschen Falle, zwischen den Inzidenzbedingungen eine Abhängigkeit besteht. Man hat so 5 verschiedene Konfigurationen \(8_4\), deren jede zu sich selbst reziprok ist.

Eine schematische Ableitung aller Konfigurationen \(8_4\) gab V. Martinetti\Fn{44}{Gi. di mat. 35 (1897), p. 81.}. Es zeigte sich aber, daß es nur die 5 schon erwähnten Konfigurationen gibt, sofern man an der Bedingung festhält, daß zwei \NFolio{22}{494}Konfigurationselemente der einen Art nie mehr als zwei der andern gemein haben sollen. Läßt man drei (aber nicht mehr) gemeinsame Elemente zu, so treten noch 10 weitere Konfigurationen auf, ebenfalls sämtlich geometrisch reell ausführbar. Martinetti hat in gleicher Weise die Konfigurationen \(9_4\) untersucht und 26 bzw. 250 derartige Konfigurationen erhalten\Fn{45}{Atti R. Acc. Pel. 15 (1901), p. 351.}.

Weitere Untersuchungen Martinettis beziehen sich auf den Fall dreier Tetraeder, deren je zwei einander ein- und umbeschrieben sind. Dabei werden nur eigentliche Tetraeder ohne gemeinsame Elemente betrachtet, so daß die Figur eine Konfiguration \(12_5\) darstellt. Von den 37 Fällen, die sich schematisch aufstellen lassen, existieren nur 28 geometrisch, und diese stellen im ganzen nur 23 verschiedene Konfigurationen \(12_5\) dar\Fn{46}{Atti R. Acc. Pel. 18 (1903), p. 136.}.

Die Anzahl \(n\) der Punkte und Ebenen einer \(n_k\) kann nicht \(< 1 + \frac{k(k-1)}{2}\) sein, und es muß, wenn diese Minimalzahl eintritt, jedes Punktepaar mit einem Ebenenpaar, jedes Ebenenpaar mit einem Punktepaar inzident sein. Die Untersuchung dieser Fälle ergibt eine \(4_3\), nämlich das Tetraeder, ferner, wie schon erwähnt, eine schematische aber nicht geometrische \(7_4\). Dasselbe Ergebnis zeigt der Fall \(11_5\)\Fn{47}{Martinetti, Gi. di mat. 34 (1896), p. 193.}. Anders steht es beim nächsten Fall \(16_6\). Hier hat man die Kummersche Konfiguration (Nr. \textbf{11}). E. Ciani\Fn{48}{Gi. di mat. 34 (1896), p. 177 und 37 (1899), p. 62. Erst der zweite Beweis von Ciani ist vollständig.} und V. Martinetti\Fn{49}{Gi. di mat. 35 (1897), p. 235.} zeigten, daß es keine andere Konfiguration \(16_6\) gibt.

\textbf{7. Kombinatorische Konfigurationen.} \(s\) Punkte \(1, 2, \ldots\) in allgemeiner Lage im projektiven \(R_n (s > n)\) bestimmen zu je zweien \(\binom{s}{2}\) Geraden \((R_1)\), zu je dreien \(\binom{s}{3}\) Ebenen \((R_2)\) usf. Aus dieser Figur, der Verallgemeinerung des vollständigen ebenen \(s\)-Ecks, können durch Schneiden, mittels eines \(R_r (r \leq n)\), der durch keinen der \(s\) Punkte geht, kompliziertere Konfigurationen gewonnen werden\Fn{50}{Diese Konfigurationen wurden zuerst von Cayley behandelt, J. f. Math. 31 (1846), p. 213 \(=\) Papers 1, p. 317; S. Kantor, Wien. Ber. 80 (1879), p. 715; ferner von G. Veronese, Math. Ann. 19 (1882), p. 161 ff.; H. Schubert, Hamburg. Mitt. Nr. 4 (1884), p. 82; Fr. Meyer, Württ. Korresp. 1884, Heft 7, 8; J. de Vries, Amst. Versl. en Meded. (3) 6 (1889), p. 8. In dieser Abhandlung wird im Zusammenhang mit den polyedralen Konfigurationen die Figur der 60 Pascalschen Geraden, 60 Kirkmanpunkte, 20 Steinerpunkte und 20 Cayleylinien behandelt, welche zusammen eine Konfiguration \(80_4\) bilden. J. de Vries, Amst. Versl. en Med. (3) 6, p. 45 (1889), Math. Ann. 34, p. 227 u. 35, p. 401 (1889); u. a.}. Die Gruppe \NFolio{22}{495}einer solchen Konfiguration ist mit der symmetrischen Gruppe von \(s\) Elementen holoedrisch isomorph.

Für den Fall \(r = 2\) erhält man eine ebene Konfiguration \(\left(\binom{s}{n-1}_{s-n+1}, \binom{s}{n}_n\right)\). Jeder Punkt (jede Gerade) entsteht durch Schnitt der Ebene mit einem \(R_{n-2}(R_{n-1})\) und wird passend durch die Kombination derjenigen \(n - 1\) (bzw. \(n\)) Elemente bezeichnet, welche den \(R_{n-2}(R_{n-1})\) bestimmen. Diese Bezeichnung läßt die Struktur der Konfiguration deutlich übersehen. Ein Punkt ist mit einer Geraden inzident, wenn die ihn bezeichnende Kombination in derjenigen der Geraden enthalten ist. Die Konfiguration ist vollkommen bestimmt durch die beiden Zahlen \(n\) und \(s\) oder die beiden Indizes \(\gamma = s - n + 1\), \(\pi = n\), so daß die ganze Klasse von Konfigurationen für jedes Indexpaar \(\pi\), \(\gamma\) eine Konfiguration besitzt. \(\pi = 3\), \(\gamma = 3\) gibt die Desarguessche Konfiguration. Bei Vertauschung der beiden Indizes geht die Konfiguration in die reziproke über. In jeder Konfiguration sind auch alle Konfigurationen dieser Klasse mit kleinerem Indexpaar enthalten, aber auch viele andere. Man kann diese Konfigurationen auch leicht, ohne vom \(R_n\) auszugehen und ohne Herbeiziehung von Hilfspunkten und -geraden linear konstruieren. Ein Punkt, die durch ihn gehenden Geraden und die weiteren auf diesen gelegenen \(\gamma(\pi - 1)\) Punkte sind willkürlich wählbar; dann ist die Konfiguration bestimmt.

Die Konfigurationen, in denen \(\pi\) oder \(\gamma\) gleich 3 ist, kann man aus \(s\) Kreisen in der Ebene ableiten. Im ersten Falle wird die Konfiguration von den äußeren Ähnlichkeitspunkten je zweier Kreise und den sie enthaltenden Ähnlichkeitsachsen je dreier Kreise gebildet\Fn{51}{J. de Vries, Math. Ann. 34 (1889), p. 227.}; im zweiten aus den Potenzlinien je zweier und den Potenzpunkten je dreier Kreise. G. Jung zeigt, daß \(m\) cyklisch geordnete Kräfte, die sich in einer Ebene im Gleichgewicht halten, und \(n\) zugehörige Seilpolygone einer Konfiguration\Sic{22-3} \(\left(\binom{m+n}{3}_3, \binom{m+n}{2}_{m+n-2}\right)\) der hier besprochenen Art bestimmen, in der die Kraftlinien und Seilpolygone vorkommen und auch die übrigen Elemente eine einfache mechanische Bedeutung haben\Fn{52}{Ann. di mat. (2) 12 (1884), p. 169. Vgl. Art. IV, 5, Graphische Statik, (G. Henneberg).}. Jung nennt diese Konfigurationen \emph{polyedrale}, eine Bezeichnung, die von J. de Vries und andern auf die ganze Klasse der hier besprochenen Konfigurationen ausgedehnt wird.

\NFolio{22}{496}Die polyedralen (Cayleyschen) Konfigurationen lassen sich noch verallgemeinern. Es seien im \(R_3\) \(s\) Punkte \(P_1\), \(P_2\), \(\ldots\) \(P_s (s > 3)\) in allgemeiner Lage gegeben. Auf jeder der Geraden \(P_1P_i\) werde ein Punkt \(1i = i1\) angenommen. Die Verbindungsgerade von \(1i\) und \(1k\) heiße \(1ik\) und schneide die Gerade \(P_iP_k\) in \(ik\). Je 3 Punkte \(ik\), \(il\), \(kl\) liegen in einer Geraden \(ikl\), je 4 Geraden \(ikl\), \(ikm\), \(ilm\), \(klm\) bilden ein vollständiges Vierseit in einer Ebene \(iklm\). Es sei jetzt \(\nu\) irgendeine natürliche Zahl. Dann gehören zu jedem Punktquadrupel \(P_iP_kP_lP_m\) \(\nu^3\) Kollineationen \(\varkappa\), welche diese Punkte ungeändert lassen und der Bedingung \(\varkappa^\nu = 1\) genügen. Dieselben sind allerdings, sobald \(\nu > 2\) ist, nicht mehr alle reell. Durch diese Kollineationen wird jeder der Punkte \(ik\), \(il\), \(im\), \(kl\), \(km\), \(lm\) in \(\nu\) Punkte, jede der Geraden \(ikl\), \(ikm\), \(ilm\), \(klm\) in \(\nu^2\) Geraden, und wird die Ebene \(iklm\) in \(\nu^3\) Ebenen übergeführt. Verfährt man so mit allen Quadrupeln, so bilden die aus den Punkten \(ik\), Geraden \(ikl\) und Ebenen \(iklm\) erhaltenen Elemente eine gewisse Konfiguration. Analog kann man im \(R_n\) verfahren und dann das entstandene Gebilde durch einen \(R_r (r \leq n)\) schneiden. Im Falle \(\nu = 1\) erhält man die polyedralen Konfigurationen; aber auch der Fall \(\nu = 2\) liefert reelle und linear herstellbare Konfigurationen.

Die einfachsten Konfigurationen dieser Art kann man in der Ebene wiederum erhalten, indem man von \(s\) Kreisen \(1, 2, \ldots s\) ausgeht, nunmehr aber \emph{alle} Ähnlichkeitspunkte und -achsen in Betracht zieht. Dieselben bilden dann eine Konfiguration \(\left(2\binom{s}{2}_{2(s-2)}, 4\binom{s}{3}_3\right)\), von J. de Vries mit \(\sigma_s\) bezeichnet\Fn{53}{J. de Vries, Arch. Néerl. 25 (1892), p. 33.}. \(\sigma_4\) ist die Hessesche Konfiguration (Nr. \textbf{5} u. \textbf{8}). Behufs übersichtlicher Darstellung gebe man jedem Kreise zwei Zeichen \(i\) und \(\bar{i}\) (oder auch \(+i\) und \(-i\)), die man auch geometrisch als die beiden verschiedenen Orientierungen nach dem Umlaufssinn interpretieren kann, und bezeichne mit \(ik = \bar{i}\bar{k}\) den äußeren, mit \(i\bar{k} = \bar{i}k\) den inneren Ähnlichkeitspunkt. Zu zwei orientierten Kreisen gehört dann ein Ähnlichkeitspunkt, zu dreien eine Ähnlichkeitsachse. Verfährt man im \(R_3\) in gleicher Weise mit Kugeln, so kommt noch hinzu, daß je 4 orientierte Kugeln eine Ebene bestimmen, in der ihre Ähnlichkeitspunkte und -achsen ein vollständiges Vierseit bilden. Es entsteht eine Konfiguration \(\left(2\binom{s}{2}_{2(s-2)}^{4\binom{s-2}{2}}, 4\binom{s}{3}_3^{2(s-3)}, 8\binom{s}{4}_6^4\right)\). In derselben kommen noch andere Vierseite vor, welche durch die sämtlichen Ähnlichkeitspunkte und -achsen je dreier nicht-orientierter \NFolio{22}{497}Kugeln gebildet werden. Fügt man die Ebenen dieser Vierseite hinzu, so hat man eine Konfiguration \(\sum_s\) mit dem Symbol
\[\left(2\binom{s}{2}_{2(s-2)}^{s-2+4\binom{s-2}{2}},\ 4\binom{s}{3}_{3}^{1+2(s-3)},\ \left(\binom{s}{3}+8\binom{s}{4}\right)_{6}^{4}\right).\]
Diese Konfiguration ist für \(s>4\) im Gegensatz zu allen anderen in dieser Nr. besprochenen Konfigurationen nicht mehr regelmäßig, weil zwar alle ihre Punkte und Geraden, aber nicht alle Ebenen gleichberechtigt sind. Die Konfiguration \(\sum_4\) ist aber die regelmäßige Reyesche Konfiguration (Nr. \textbf{8}).

Andere Arten kombinatorischer Konfigurationen wurden von J. A. Barrau angegeben\Fn{54}{Haarlem, Arch. Musée Teyler (2) 11, 3 (1908), p. 1.}.

\textbf{8. Die Reyesche Konfiguration und einige verwandte Konfigurationen.} Die Reyesche Konfiguration, welcher das Symbol \((12_4^6, 16_3^3, 12_6^4)\) zukommt, wurde bereits von Poncelet bei Betrachtung der Ahnlichkeitspunkte\Sic{22-4} von 4 Kugeln bemerkt. Die grundlegenden Untersuchungen gaben C. Stephanos\Fn{55}{Bull. sc. math. astr. (2) 3 (1879), p. 424.}, G. Veronese\Fn{56}{Memorie Acc. R. Lincei (3) 9 (1881), p. 307.}, Th. Reye\Fn{57}{Acta math. 1 (1882), p. 97; ferner A. Vietor, Freiburg. Ber. (8) 2 (1882), p. 206.}. Alle Reyeschen Konfigurationen gehen sowohl durch Kollineationen wie durch Korrelationen ineinander über. Die 12 Punkte der Konfiguration gruppieren sich zu 3 Tetraedern \(A\), \(B\), \(C\), deren Kanten die sämtlichen Diagonalen der Konfiguration darstellen. Die Ecken der Tetraeder lassen sich derart durch \(A_{ik}\), \(B_{ik}\), \(C_{ik}(i, k = 0, 1)\) bezeichnen, daß drei Punkte \(A_{ik}\), \(B_{lm}\), \(C_{np}\) in einer Konfigurationsgeraden liegen, sobald die Summen \(i+l+n\), \(k+m+p\) beide gerade sind. Demnach sind je zwei Tetraeder vierfach (aber nicht zyklisch) perspektiv. Die Perspektivitätszentren bilden die Ecken des dritten Tetraeders, ebenso schneiden sich bei jeder Perspektivität die homologen Ebenen der zwei ersten Tetraeder in den Geraden eines Vierseits, dessen Ebene dem dritten Tetraeder angehört. Die 3 Tetraeder bilden nach der Ausdrucksweise von C. Stephanos ein \emph{desmisches System} \(\Delta\), indem ihre hier beschriebene Lage die notwendige und hinreichende Bedingung dafür darstellt, daß sie, als zerfallende Flächen vierter Ordnung aufgefaßt, einem Büschel (\(\delta\varepsilon\sigma\mu\acute{\eta}\)) angehören. Ein zweites desmisches System \(\Delta'\) wird von den Ebenen der Konfiguration gebildet. \(\Delta\) und \(\Delta'\) heißen \emph{konjugierte} Systeme. Ebenso treten die Reyeschen Konfigurationen selbst paarweise \emph{konjugiert} auf: die \NFolio{22}{498}Ecken von \(\Delta'\) und die Ebenen von \(\Delta\) sind die Elemente der konjugierten Konfiguration\Fn{58}{Die Ecken, Kanten, Flächen eines Würfels sind Elemente einer Reyeschen Konfiguration; die Ecken, Kanten, Flächen des dem Würfel einbeschriebenen regulären Oktaeders Elemente der konjugierten Konfiguration; Reye l. c. p. 99, 100.}. Jedes Tetraeder des einen Systems hat mit jedem des andern ein Gegenkantenpaar gemein. Die beiden auf einer Kante liegenden Eckenpaare, ebenso die hindurchgehenden Ebenenpaare der beiden Tetraeder trennen einander harmonisch. Die Ecken, Kanten, Flächen aller 6 Tetraeder bilden eine Konfiguration \((24_3^9, 18_4^4, 24_9^3)\), die \emph{harmonische} Konfiguration. Die Hessesche Konfiguration und die harmonische Konfiguration \((24_3, 18_4)\) in der Ebene können durch Projektion der Punkte und Geraden der Reyeschen Konfiguration bzw. der räumlichen harmonischen Konfiguration aufgefaßt werden\Fn{59}{E. Hess, J. f. Math. 111 (1893), p. 53. Die räumliche harmonische Konfiguration wurde von Reye l. c.\textsuperscript{57}) und A. Vietor l. c.\textsuperscript{57}) studiert, die ebene von J. de Vries, Amst. Versl. en Meded. (3) 5 (1888); Arch. Néerl. 23 (1888), p. 93; Acta math. 12 (1888), p. 74; Amst. Versl. en Meded. (3) 7 (1890), p. 177; V. Martinetti, Atti Acc. Gioenia Sc. nat. Catania (4) 3 (1891), p. 20. Die Hessesche Konfiguration behandeln eingehend J. de Vries, Acta math. 12 (1888), p. 72; H. Schroeter, J. f. Math. 108 (1891), p. 269; E. Hess, J. f. Math. 111 (1893), p. 53.}. Viele ihrer Eigenschaften ergeben sich unmittelbar aus denen der räumlichen Konfigurationen. Je zwei Hessesche Konfigurationen sind „konjugiert“, und ihre Punkte sind die Ecken zweier Systeme von je drei „desmischen Vierecken“. Die Beziehungen der Hesseschen Konfiguration zur Kurve dritter Ordnung wurden oben (Nr. \textbf{5}) angegeben. J. de Vries zeigte, daß die Punkte zweier konjugierter Hessescher Konfigurationen oder also die Punkte der harmonischen Konfiguration \((24_3, 18_4)\) auf einer Kurve vierter Ordnung liegen.

\textbf{9. Die Gruppe der Reyeschen Konfiguration. Beziehungen zur elliptischen Geometrie und zum 24-Zell des \(R_4\).} Um die Regelmäßigkeit der Reyeschen Konfiguration und ihre Reziprozität in Evidenz zu setzen, kann man folgendes Verfahren einschlagen\Fn{60}{E. Steinitz, Arch. f. Math. u. Phys. (3) 1 (1901), p. 124. G. Gallucci, Atti del IV. congr. internazionale dei mat. Roma (1909) II, p. 290.}. 16 Elemente \(a_{ik}(i, k = 1, 2, 3, 4)\) zu einem quadratischen System \((a_{ik})\) angeordnet, deute man als Geraden im Raum, und zwar sollen zwei Elemente, wenn sie derselben Zeile oder Kolonne angehören, windschiefe, andernfalls schneidende Geraden darstellen. Dann hat man die Geraden einer Reyeschen Konfiguration. Zur Bezeichnung der Punkte und Ebenen der Konfiguration dienen die positiven und negativen Determinantenterme \NFolio{22}{499}(bzw. umgekehrt). Jeder Punkt (jede Ebene) ist mit den Geraden inzident, deren Zeichen in dem Term vorkommen.

Die geometrische Bedeutung des quadratischen Systems \((a_{ik})\) bleibt bei den Permutationen der Zeilen und der Kolonnen sowie bei den Vertauschungen der Zeilen mit den Kolonnen ungeändert. Mit diesen \(24 \cdot 24 \cdot 2 = 1152\) Operationen sind alle Permutationen und Reziprozitäten der Reyeschen Konfiguration erschöpft. Sie werden sämtlich durch Kollineationen bzw. Korrelationen realisiert. Von Wichtigkeit sind zwei Untergruppen \(G'_{24}\) und \(G''_{24}\) der Gruppe \(G_{1152}\), welche den \emph{bloßen} Zeilen bzw. Kolonnenpermutationen entsprechen. Durch die Operationen von \(G'_{24}\) (oder \(G''_{24}\)) wird jeder Punkt, jede Ebene des Raumes in die 12 Punkte und 12 Ebenen einer Reyeschen Konfiguration übergeführt. Die \(2 \cdot 6\) Vertauschungen von je zwei Zeilen oder Kolonnen ergeben die einzigen in \(G_{1152}\) enthaltenen Nullsysteme\Fn{61}{Reye, l. c.\textsuperscript{57}) p. 101.}. Die vollständige Aufzählung der verschiedenen in \(G_{1152}\) enthaltenen Operationen wurde zuerst von J. Feder gegeben\Fn{62}{Math. Ann. 47 (1896), p. 375.}.

Durch die Operationen von \(G_{1152}\) wird auch die konjugierte Konfiguration in sich übergeführt. Nimmt man noch die Kollineationen und Korrelationen hinzu, welche die beiden konjugierten Konfigurationen miteinander vertauschen, so erhält man eine \(G_{2304}\). Unter ihren Korrelationen ist ein ausgezeichnetes Polarsystem \(P\) mit imaginärer Ordnungsfläche \(F\) enthalten, in welchem die 6 desmischen Tetraeder Poltetraeder sind. Die Regelscharen von \(F\) stehen zu den Gruppen \(G'_{24}\) und \(G''_{24}\) in einfacher Beziehung. Jede dieser Gruppen läßt die Geraden der einen Schar unverändert, während sie in bezug auf die andere eine \emph{Oktaedergruppe}\Fn{63}{Enc. I B 3 f (A. Wiman), Nr. \textbf{2}, p. 524.} darstellt\Fn{64}{Steinitz, l. c., p. 132. Zwei Oktaedergruppen auf den Regelscharen einer Fläche zweiter Ordnung angenommen, bestimmen ihrerseits zwei konjugierte Reyesche Konfigurationen.}. Die 3 von der Identität verschiedenen Operationen der in einer solchen Oktaedergruppe enthaltenen \emph{Vierergruppe}\Fn{65}{Enc. I B 3 f., Nr. \textbf{2}, p. 525.} geben in Verbindung mit \(P\) Nullsysteme. So erhält man \(2 \cdot 3\) Nullsysteme, die miteinander vertauschbar sind\Fn{66}{Dieselben erzeugen die Kummersche Gruppe (Nr. \textbf{11}).}.

Die Ordnungsfläche \(F\) wird durch alle Operationen der \(G_{2304}\) in sich übergeführt. Hierauf beruhen die einfachen Beziehungen der Reyeschen Konfiguration zur elliptischen Geometrie, die sich im Prinzip bei Hess finden\Fn{67}{Nova acta Leop.-Carol. 75 (1899), p. 241.}. Jede Konfigurationsebene wird durch die 4 in ihr \NFolio{22}{500}gelegenen Konfigurationsgeraden in 3 Vierecke und 4 Dreiecke eingeteilt. Werden alle Vierecke entfernt, so teilen die zurückbleibenden Dreiecke den Raum in 12 Oktaeder ein. Wird die Fläche \(F\) einer elliptischen Maßbestimmung zugrunde gelegt, so erscheinen die 12 Oktaeder regulär und kongruent. Hiernach wird eine Reyesche Konfiguration auch erhalten, indem man das reguläre 24-Zell des \(R_4\) aus seinem Zentrum auf einen \(R_3\) projiziert.

\textbf{10. Die Konfiguration von Hess.} Ähnliche Verhältnisse findet man bei einer von E. Hess sehr eingehend behandelten Konfiguration \((60_6^{15}, 72_5^5, 60_{15}^6)\)\Fn{68}{Math. Ann. 28 (1886), p. 107; Nova acta Leop.-Carol. 75 (1899), p. 273. Man vgl. auch das Referat über diese Arbeit Arch. f. Math. u. Phys. (3) 3 (1902), p. 302.}, deren Beschreibung an das Schema einer Determinante 5\textsuperscript{ten} Grades \(|a_{ik}|\) angeknüpft sei. Die 60 positiven Determinantenterme dienen sowohl zur Bezeichnung der 60 Punkte wie der 60 Ebenen der Konfiguration; ein Punkt und eine Ebene sind inzident, wenn die zugehörigen Terme genau ein Element \(a_{ik}\) gemein haben. Hierdurch ist die Konfiguration vollständig charakterisiert. Das Schema läßt die 72 Geraden, die mit je 5 Punkten und 5 Ebenen inzident sind, ablesen, ebenso 200 3-punktige und 3-flächige Diagonalen. Die Konfiguration enthält 25 desmische Systeme. Die 12 positiven Terme, welche ein gegebenes Element \(a_{ik}\) enthalten, stellen die Ecken und Flächen eines solchen Systems dar. Zu der Konfiguration gehört ein ausgezeichnetes Polarsystem \(P\) mit imaginärer Ordnungsfläche \(F\). Die beiden durch denselben Determinantenterm bezeichneten Konfigurationselemente werden durch \(P\) miteinander vertauscht. Die 60 geraden Zeilenpermutationen werden durch eine Gruppe von 60 Kollineationen (und 60 Korrelationen) verwirklicht. Dieselben lassen die Geraden der einen Regelschar von \(F\) unverändert und unterwerfen die der andern einer \emph{Ikosaedergruppe}. Entsprechendes gilt von den Kolonnen. Zwei auf den beiden Regelscharen einer Fläche 2. Grades angenommene Ikosaedergruppen bestimmen stets eine Hesssche Konfiguration. Die ganze zur Hessschen Konfiguration gehörige Transformationsgruppe umfaßt \(60 \cdot 60 \cdot 2 \cdot 2 = 14400\) Operationen.

Jede Konfigurationsebene wird durch die 6 in ihr gelegenen Konfigurationsgeraden in 6 Fünfecke und 10 Dreiecke eingeteilt. Nach Ausschaltung der Fünfecke teilt die Konfiguration den projektiven Raum in 300 Tetraeder, die bei elliptischer Maßbestimmung mit der Ordnungsfläche \(F\) regulär und kongruent werden. Die Hesssche Konfiguration \NFolio{22}{501}wird deshalb auch erhalten, indem man das reguläre 600-Zell des \(R_4\) aus seinem Zentrum auf einen \(R_3\) projiziert.

\textbf{11. Die Kummersche Konfiguration.} Wie schon am Ende von Nr. \textbf{6} erwähnt wurde, haben E. Ciani und V. Martinetti bewiesen, daß es nur eine Konfiguration \(16_6\) von Punkten und Ebenen gibt, wenn gefordert wird, daß 2 Elemente der einen Art niemals mehr als 2 der andern Art gemein haben sollen. Eine solche Konfiguration wird, wie E. Kummer fand, von den 16 Doppelpunkten und 16 singulären Ebenen der nach ihm benannten Fläche vierter Ordnung gebildet\Fn{69}{Berlin. Ber. (1864), p. 247.}. Kummer bemerkte auch, daß die 6 in einer Ebene gelegenen Punkte einem Kegelschnitt angehören und die 6 durch einen Punkt gehenden Ebenen Tangentialebenen eines Kegels zweiten Grades sind. Durch die singulären Elemente ist die Kummersche Fläche bestimmt, doch gibt es \(\infty^3\) Konfigurationen \(16_6\), welche der Fläche zugleich ein- und umbeschrieben sind\Fn{70}{F. Klein, Math. Ann. 27 (1886), p. 106.}.

Ein Schema, welches die Inzidenzverhältnisse der Konfiguration \(16_6\) leicht übersehen läßt, gab C. Jordan\Fn{71}{J. f. Math. 70 (1869), p. 182.}. Die Punkte und Ebenen lassen sich nämlich so durch zwei quadratische Systeme \((A_{ik})\) und \((\alpha_{ik})\), \(i, k = 1, 2, 3, 4\) bezeichnen, daß zwischen \(A_{ik}\) und \(\alpha_{ik}\)\Sic{22-5} Inzidenz stattfindet, wenn entweder \(i = l\), \(k \gtrless m\) oder \(i \gtrless l\), \(k = m\) ist. Dies zeigt, daß jede Zeile oder Kolonne des ersten Systems mit der entsprechenden Zeile bzw. Kolonne des zweiten ein Tetraeder darstellt, in dem \(A_{ik}\) und \(\alpha_{ik}\) einander gegenüberliegen, ferner, daß je zwei Zeilen oder Kolonnen ein Möbiussches Tetraederpaar (Nr. \textbf{6}) darstellen\Fn{72}{V. Martinetti, Palermo Rend. 16 (1902), p. 196.}. Daraus aber ist weiter die Existenz von 6 vertauschbaren (involutorisch gelegenen) Nullsystemen abzuleiten, welche die Konfiguration in sich überführen. Auf das Auftreten der Möbiusschen Tetraeder gründen sich lineare Konstruktionen, welche von V. Martinetti\Fn{73}{l. c.\textsuperscript{72}) p. 197.} und L. Berzolari\Fn{74}{Roma Acc. L. Rend. (5) 16, (1907) p. 726 ff.} gegeben wurden.

In Nr. \textbf{9} war auf das Auftreten vertauschbarer Nullsysteme in der zu zwei konjugierten Reyeschen Konfigurationen gehörigen Gruppe hingewiesen worden. F. Klein wurde durch seine Behandlung der Liniengeometrie unmittelbar auf diese Nullsysteme geführt\Fn{75}{Math. Ann. 2 (1870), p. 212.}. Indem er die linearen Komplexe oder Nullsysteme des \(R_3\) durch Punkte im \NFolio{22}{502}\(R_5\) repräsentiert, erscheinen vertauschbare Nullsysteme als konjugierte Punkte derjenigen quadratischen Mannigfaltigkeit \(M^{(2)}\) des \(R_5\), deren Punkte die geraden Linien (oder degenerierten linearen Komplexe) des \(R_3\) darstellen. Ein Polhexatop der \(M^{(2)}\) liefert 6 vertauschbare Nullsysteme. Hieraus wird sofort klar, daß zwei derartige Sextupel kollinear zueinander sind und daß bei Berücksichtigung von Realitätsverhältnissen unter den 10 möglichen Einteilungen eines solchen Sextupels in zwei Tripel \emph{eine} ausgezeichnet ist, indem von den 6 konjugierten Punkten des \(R_5\) je 3 zu beiden Seiten der \(M^{(2)}\) liegen. Auch die übrigen Verhältnisse lassen sich in der liniengeometrischen Behandlung leicht übersehen. Das Produkt der 6 Nullsysteme ergibt die Identität, die Nullsysteme erzeugen daher eine Gruppe von 32 Operationen --- sie werde Kummersche Gruppe genannt. Werden die Nullsysteme mit \(1 2 3 4 5 6\) bezeichnet, und wird unter \(iklmnp\) eine Permutation dieser Ziffern verstanden, so besteht die Kummersche Gruppe aus der Identität, 6 Nullsystemen \(i\), 15 gescharten Involutionen \(ik\) und 10 Polarsystemen \(ikl = mnp\). Die Direktrizen von \(ik\) sind reell, wenn die Punkte, welche \(i\) und \(k\) im \(R_5\) repräsentieren, zu verschiedenen Seiten von \(M^{(2)}\) liegen, andernfalls konjugiert-komplex\Fn{76}{Es wird hier wie vorher vorausgesetzt, daß alle 6 Nullsysteme reell sind.}. Dasjenige Polarsystem \(ikl\), bei welchem die \(i\), \(k\), \(l\) entsprechenden Punkte des \(R_5\) auf derselben Seite von \(M^{(2)}\) liegen, hat eine imaginäre Ordnungsfläche, die 9 übrigen Ordnungsflächen sind reell und hyperbolisch. Diese 10 Flächen heißen auch Fundamentalflächen\Fn{77}{F. Klein, l. c.\textsuperscript{75}), p. 208.}.

Durch die 32 Operationen der zugehörigen Kummerschen Gruppe wird jedes Element der Konfiguration \(16_6\) in jedes andere übergeführt. Dadurch gewinnt man eine übersichtliche Darstellung der 32 Konfigurationselemente, indem man ein beliebiges Element mit \(0\), jedes andere durch diejenige Operation bezeichnet, durch welche es aus \(0\) hervorgeht\Fn{78}{H. Weber, J. f. Math. 84 (1878), p. 332.}. Diese Darstellung läßt sofort erkennen, daß jedem der 10 Polarsysteme ein Jordansches Schema (s. oben) entspricht, z. B. dem Polarsystem \(ikl = mnp\) das Schema
\[\begin{array}{cccc} 0 & i & k & l \\ m & mi & mk & ml \\ n & ni & nk & nl \\ p & pi & pk & pl. \end{array}\]

\NFolio{22}{503}Es gibt \(\infty^{18}\) Kummersche Konfigurationen, von denen natürlich immer nur \(\infty^{15}\) kollinear verwandt sind. Der Überschuß von 3 äußert sich in einem projektiven, 6-elementigen Wurf auf einstufigem Träger, der jeder Konfiguration zukommt\Fn{79}{Th. Reye, J. f. Math. 86 (1879), p. 84, 209.}. Zwei Konfigurationen, die denselben Wurf haben, sind kollinear. Dieser Wurf, dessen Elemente den 6 Nullsystemen eindeutig zugeordnet sind, tritt in verschiedener Weise an der Konfiguration in Erscheinung. Einmal haben die 6 in einer Ebene \(0\) gelegenen Punkte \(i\), \(k\), \(l\), \(m\), \(n\), \(p\) auf dem sie verbindenden Kegelschnitt diesen Wurf, und Entsprechendes gilt natürlich von den Ebenen eines Punktes. Sodann kommt den 6 Punkten (Ebenen) \(0\), \(mn\), \(np\), \(pk\), \(kl\), \(lm\) in der durch sie bestimmten Raumkurve dritter Ordnung eben dieser Wurf zu. Auf die Punkt- oder Ebenensextupel dieser letzten Art hatten auch die Untersuchungen von C. W. Borchardt\Fn{80}{J. f. Math. 83 (1877), p. 234 \(=\) Werke, p. 341.}, A. Cayley\Fn{81}{J. f. Math. 83 (1877), p. 210 \(=\) Papers 10, p. 157.} und H. Weber\Fn{82}{J. f. Math. 84 (1878), p. 332.} über die Parameterdarstellung der Kummerschen Fläche durch Thetafunktionen zweier Veränderlichen geführt (vgl. II B 6, Krazer-Wirtinger). Dabei zeigte es sich, daß zur Konstruktion der Konfiguration ein solches Sextupel (in allgemeiner Lage) willkürlich angenommen werden darf, und die Konfiguration alsdann eindeutig bestimmt und linear konstruierbar ist. Th. Reye\Fn{83}{l. c.\textsuperscript{79}), p. 209.}, H. Schroeter\Fn{84}{J. f. Math. 100 (1887), p. 231.} und F. Geiser\Fn{85}{Zürich Naturf. Ges. 41, 2, (1896), p. 24.} leiten dieses Resultat synthetisch her.

Besondere Kummersche Konfigurationen erhält man, indem man den charakteristischen Wurf speziell wählt. Den Fall eines zyklisch projektiven Wurfes repräsentiert eine von J. de Vries angegebene Konfiguration\Fn{86}{Wiener Ber. 100 (1891), p. 828.}, deren Punkte die Kantenmitten und unendlich fernen Punkte der räumlichen Diagonalen eines Würfels sind. E. Hess\Fn{87}{Nova acta Leop.-Carol. 55 (1890), p. 97. Das Sechseck kann ein 1-, 2-, 3-, 4-, 6-fach Brianchonsches sein.} und E. Bertini\Fn{88}{Milano R. Ist. Lomb. Rend. (2) 29 (1896), p. 566.} behandeln die Fälle, in denen das auf der Konfigurationsebene gelegene Pascalsche Sechseck zugleich ein Brianchonsches ist.

Zu jeder Kummerschen Gruppe gehören \(\infty^3\) Konfigurationen \(16_6\), da ein beliebiger Punkt \(P\) durch die 32 Operationen der Gruppe in die Elemente einer Kummerschen Konfiguration übergeführt wird. Ausartungen treten nur ein, wenn \(P\) auf einer Fundamentalfläche an \NFolio{22}{504}genommen wird. Die Konfiguration wird dann im allgemeinen eine \(16_7\), bei welcher die Kegelschnitte zerfallen und ihr Doppelpunkt als weiterer Konfigurationspunkt auf die Ebene getreten ist; sie wird eine \(8_5\), bei der je 4 Punkte und Ebenen mit einer Geraden inzident sind, wenn \(P\) auf einer Direktrix einer Involution \(ik\) liegt, und reduziert sich auf ein Fundamentaltetraeder (s. Nr. \textbf{12}), wenn \(P\) Ecke eines solchen ist. G. Veronese\Fn{89}{Memorie Acc. R. Lincei (3) 9 (1881), p. 307.} und E. Hess haben eine Reihe von Konfigurationen angegeben, die sich aus der Kummerschen ableiten lassen. W. Wirtinger\Fn{90}{Gött. Nachr. (1889), p. 474; Monatsh. Math. Phys. 1 (1890), p. 113.} und A. Barrau\Fn{91}{Proceed. Amsterdam (1907/8), p. 263, 503.} untersuchten Analoga zur Kummerschen Fläche und Konfiguration in mehrdimensionalen Räumen. Das vollständige Formensystem der Kummerschen Gruppe wurde von E. Study\Fn{92}{Leipzig. Ber. 44 (1892), p. 122.} angegeben.

Über den Zusammenhang der Kummerschen Konfiguration mit den Doppeltangenten einer \(C_4\) sehe man Enc. III C 5 Nr. \textbf{73} (G. Kohn).

\textbf{12. Die Kleinsche Konfiguration und Gruppe\Fn{93}{Diese Konfiguration findet sich zuerst in F. Kleins Dissertation, Bonn (1868), (Abdruck Math. Ann. 23 (1884), p. 539), sodann Math. Ann. 2 (1870), p. 212. Die Gruppe der \(6!\) Operationen zuerst Math. Ann. 4 (1871) p. 356. Zu den in dieser und den folgenden Nummern des Textes behandelten Gruppen vgl. noch R. Bagnera, Palermo Rend. 9 (1905), p. 1.}.} Bezeichnet in einer Kummerschen Gruppe \((ik)\) das zu der gescharten Involution \(ik\) gehörige Direktrizenpaar, so sind zwei Paare wie \((ik)\), \((il)\) windschief, während zwei Paare wie \((ik)\), \((lm)\) einander in 4 Punkten schneiden. Drei Paare \((ik)\), \((il)\), \((kl)\) gehören einer Regelschar --- sie heiße \((ikl)\) --- an und trennen einander harmonisch, sind also niemals gleichzeitig reell. \((ikl)\) und \((mnp)\) sind die beiden Regelscharen, welche auf der zum Polarsystem \(ikl = mnp\) gehörigen Ordnungsfläche (Fundamentalfläche) liegen. Drei Direktrizenpaare \((ik)(lm)(np)\) bilden die Kanten eines Tetraeders, „Fundamentaltetraeder“ genannt. Es gibt 15 solche Tetraeder, sie bilden die Kleinsche Konfiguration \((60_3^{15}, 30_6^6, 60_{15}^3)\). In jedem der Polarsysteme \(ikl = mnp\) sind 6 Fundamentaltetraeder, nämlich \((im)(kn)(lp)\), \((in)(kp)(lm)\), \((ip)(km)(ln)\); \((im)(kp)(ln)\), \((ip)(kn)(lm)\), \((in)(km)(lp)\), Poltetraeder; sie bilden zwei konjugierte desmische Systeme. Durch ein desmisches System ist die ganze Konfiguration bestimmt. Besteht die Kummersche Gruppe nur aus reellen Operationen, so gehört zu der imaginären Fundamentalfläche (s. Nr. \textbf{11}) ein reelles Paar desmischer Systeme, die übrigen Tetraeder sind imaginär.

Die Kummersche Gruppe, welche jedes Fundamentaltetraeder in \NFolio{22}{505}sich überführt, ist ausgezeichnete Untergruppe derjenigen (Kleinschen) Gruppe, die alle linearen Transformationen umfaßt, durch welche die Kleinsche Konfiguration (oder Kummersche Gruppe) in sich übergeführt wird. In der liniengeometrischen Behandlung Kleins wird diese Gruppe durch die Permutationen und Vorzeichenumkehrungen von 6 homogenen Variablen (den homogenen Punktkoordinaten im \(R_5\)) dargestellt. Sie umfaßt \(6! \cdot 32 = 23040\) Operationen\Fn{94}{Enc. I B 3f. Nr. \textbf{22}, (Wiman).}. Die bloßen Zeichenumkehrungen liefern die Kummersche Gruppe.

Die 320 Geraden der 20 Reyeschen Konfigurationen, welche zu den desmischen Systemen der Kleinschen Konfiguration gehören, sind in dieser 3-punktige und zugleich 3-flächige Diagonalen. Jeder Punkt, jede Ebene der Konfiguration ist mit 16 dieser Diagonalen inzident, welche die Geraden einer (speziellen) Konfiguration \((12_4, 16_3)\,B\) (s. Nr. \textbf{5}) darstellen. Die Kleinsche Konfiguration besitzt außerdem noch 360 2punktige und zugleich 2flächige Diagonalen\Fn{95}{F. Klein, l. c.\textsuperscript{93}), p. 208.}. C. Stephanos gab ihre Diagonalebenen an\Fn{96}{Bull. p. 450, s. Note 55).}. Es sind 240, auf denen je 6 Punkte zu einem Vierseit angeordnet sind und 960, welche je 4 Punkte, davon 3 in einer Geraden enthalten. Weitere sehr umfangreiche Untersuchungen der Kleinschen Konfiguration führte E. Hess aus; auch gab er die geometrische Bedeutung aller in der Kleinschen Gruppe enthaltener Operationen an\Fn{97}{Nova acta Leop.-Carol. 55 (1890), p. 97; 75 (1899), p. 5.}.

\textbf{13. Konfigurationen aus endlichen Kollineationsgruppen: binäres Gebiet.} Zu den in den letzten Nummern besprochenen Konfigurationen gehörten Gruppen von Kollineationen (und Korrelationen). Man kann umgekehrt von einer endlichen Kollineationsgruppe ausgehen und nach zugehörigen Konfigurationen fragen. Diese Fragestellung war gegeben, seit man überhaupt anfing, sich mit den endlichen Kollineationsgruppen zu beschäftigen. Im binären Gebiet wurden diese Gruppen von F. Klein zuerst vollständig aufgezählt\Fn{98}{Vgl. die Literaturangaben Enc. I B 3f, Nr. \textbf{2}, (Wiman).}. Das Ergebnis war, daß außer der zyklischen Gruppe beliebiger Ordnung, der Vierergruppe (Diedergruppe der Ordnung 4) und der Diedergruppe von der Ordnung \(2n\,(n \geq 3)\), den einzigen reell darstellbaren Gruppen, nur noch drei Gruppen existieren, die man nach den regulären Polyedern \emph{Tetraeder}, \emph{Oktaeder}, \emph{Ikosaeder} zu bezeichnen pflegt. Wird ein reguläres Oktaeder oder Ikosaeder aus seinem Mittelpunkt auf die umbeschriebene Kugel projiziert, so entsteht auf dieser eine reguläre \NFolio{22}{506}Einteilung. Die 24 bzw. 60 Drehungen, welche diese Einteilung in sich überführen, lassen je ein Punktepaar invariant, und diese Pole stellen sich als Ecken-, Kanten- und Flächenmitten des Netzes dar. Bezeichnet man die Punkte der Kugel in üblicher Weise durch komplexe Zahlen \(z\), und deutet man diese als Koordinaten in einem rationalen Träger (Gerade, Kegelschnitt usf.), so entspricht der Gruppe der Drehungen eine Gruppe linear-gebrochener Substitutionen von \(z\) bzw. von Projektivitäten des rationalen Trägers. Die hier auftretenden drei Arten von Polen bezeichnen wir als \emph{Ecken-}, \emph{Flächen-}, \emph{Kantenpunkte} und fassen sie alle unter der Bezeichnung \emph{binäre Oktaeder-} bzw. \emph{Ikosaederkonfiguration} zusammen\Fn{99}{Wir gebrauchen hier und im folgenden die Bezeichnung Konfiguration häufig in einer von der ursprünglichen etwas abweichenden, in jedem Falle genau angegebenen Bedeutung.}. --- Die vier Gegenflächenpaare des Oktaeders werden durch die zugehörige Gruppe auf alle Arten miteinander vertauscht, so daß die Gruppe mit der symmetrischen Gruppe von vier Dingen isomorph ist. Die \emph{Tetraedergruppe} ist in der Oktaedergruppe enthalten und entspricht der alternierenden Gruppe von vier Dingen. --- Daß die Ikosaedergruppe mit der alternierenden Gruppe von fünf Dingen isomorph ist, spricht sich darin aus, daß die 30 Kantenpunkte des Ikosaeders die Ecken von fünf Oktaedern bilden, welche bei den Drehungen alle geraden Permutationen erfahren. Die zwei Gegentetraeder, die sich aus den Flächenpunkten eines solchen Oktaeders (die, auf der Kugel betrachtet, zugleich Flächenpunkte des Ikosaeders sind) bilden lassen, treten innerhalb der Gruppe nicht als gleichberechtigt auf, und man erhält demnach zwei verschiedene Systeme von je fünf Tetraedern, zu denen sich die 20 Flächenpunkte des Ikosaeders gruppieren lassen. Vgl. I B 3f., (Wiman).

\textbf{14. Konfigurationen aus Kollineationsgruppen: ternäres Gebiet\Fn{100}{Vgl. I B 3f, Nr. \textbf{5} (Wiman).}.} In der Ebene zählen wir, unter Beiseitelassung trivialer Fälle, fünf Kollineationsgruppen auf: 1. Die \emph{ternäre Oktaedergruppe} \(G_{24}\) (mit der \emph{Tetraedergruppe} \(G_{12}\)), 2. die \emph{ternäre Ikosaedergruppe} \(G_{60}\), 3. die \emph{Hessesche Gruppe} \(G_{216}\) (mit ihren Untergruppen \(G_{72}\), \(G_{36}\), \(G_{18}\)), 4. die \emph{Kleinsche Gruppe} \(G_{168}\), 5. die \emph{Valentinersche Gruppe} \(G_{360}\). --- Zu jeder dieser Gruppen gehört ein bestimmter algebraischer Körper in der Weise, daß zur Schreibung der Gruppe die Zahlen dieses Körpers notwendig, aber auch hinreichend sind. Es ist dies bei der \(G_{24}\) der Körper \(R\) der rationalen Zahlen, bei jeder der Gruppen \(G_{60}\), \(G_{116}\Sic{22-6}\), \(G_{168}\) ist es ein Körper zweiten Grades \(R(\omega)\), \(R(\varepsilon)\), \(R(\eta)\), bei der \(G_{360}\) ein Körper vierten Grades \(R(\omega, \varepsilon)\). Dabei bezeichnen wir mit \(\omega\), \(\omega'\); \(\varepsilon\), \(\varepsilon'\); \NFolio{22}{507}\(\eta\), \(\eta'\) die Wurzeln der Gleichungen \(x^2 + x - 1 = 0\), \(x^2 + x + 1 = 0\), \(x^2 + x + 2 = 0\), also
\[\omega, \omega' = \frac{-1 \pm \sqrt{5}}{2}, \quad \varepsilon, \varepsilon' = \frac{-1 \pm \sqrt{-3}}{2}, \quad \eta, \eta' = \frac{-1 \pm \sqrt{-7}}{2}.\]

Man ersieht hieraus, daß nur die beiden ersten Gruppen reell darstellbar sind.

Bei der geometrischen Behandlung dieser Gruppen ist folgendes zu beachten. Jede in einer Gruppe enthaltene Operation zweiter Ordnung stellt sich als eine Involution dar; es gehören zu ihr ein \emph{„Hauptpol“} \(P\) und eine \emph{„Hauptachse“} \(a\), alle durch \(P\) gehenden Geraden und alle auf \(a\) liegenden Punkte bleiben bei der Operation ungeändert. Hat man zwei vertauschbare Operationen zweiter Ordnung \(\sigma\), \(\tau\), so ist auch \(\sigma \cdot \tau\) von der zweiten Ordnung. Die Operationen \(\sigma\), \(\tau\), \(\sigma \cdot \tau\) und die Identität bilden die \emph{ternäre Vierergruppe}. Zu dieser gehört ein Dreieck (\emph{„Hauptdreieck“}), dessen Ecken und Seiten die Hauptpole und -achsen der drei Involutionen sind. Zu jeder \emph{Diedergruppe} von der Ordnung \(2n\,(n \geq 3)\) gehört ebenfalls ein „Hauptpol“ und eine „Hauptachse“. Es sind dies die einzigen Elemente (Punkte, Geraden), welche bei allen Operationen der Diedergruppe ungeändert bleiben. Die Diedergruppe enthält außer einer zyklischen Gruppe der Ordnung \(n\) noch \(n\) Involutionen, deren Hauptachsen mit dem Hauptpol, deren Hauptpole mit der Hauptachse der Diedergruppe inzident sind. Ist \(n\) gerade, so enthält die zyklische Untergruppe noch eine Involution, welche denselben Hauptpol und dieselbe Hauptachse hat wie die Diedergruppe.

Das System der Hauptpole und -achsen aller in einer Gruppe enthaltenen Involutionen und Diedergruppen fassen wir unter der Bezeichnung \emph{Konfiguration der Gruppe} zusammen. Dabei sind immer ein Punkt und eine Gerade, welche als Hauptelemente derselben Involution oder Diedergruppe auftreten, einander zugeordnet. Diese Zuordnung, welche wir im folgenden mit \(\Pi\) bezeichnen, stellt eine reziproke Beziehung (Nr. \textbf{1}) der Konfiguration auf sich selbst dar. --- Andere als die schon im vorstehenden erwähnten Inzidenzen finden zwischen den Konfigurations-Elementen nicht statt, und es ist hiernach die Konfiguration durch die abstrakt gegebene Gruppe völlig bestimmt. Da die Konfigurations-Elemente durch die Operationen der Gruppe eindeutig bestimmt sind, so können alle ihre Koordinaten in dem zur Gruppe gehörigen Körper geschrieben werden.

Jede Kollineation der Gruppe bewirkt eine Permutation der zugehörigen Konfiguration. Aber nur im Falle der \(G_{24}\) ist die Permutationsgruppe mit der Kollineationsgruppe erschöpft. Dagegen ist \NFolio{22}{508}in den Fällen der \(G_{60}\), \(G_{216}\), \(G_{168}\) die Permutationsgruppe von der doppelten, im Falle \(G_{360}\) von der vierfachen Ordnung. Dies hängt mit den algebraischen Körpern zusammen, welche zu den Gruppen gehören. Die nicht durch Kollineationen realisierbaren Permutationen können durch gewisse andere Operationen (\emph{„Pseudokollineationen“}) dargestellt werden, die sich aus der Kombination von (nicht notwendig zur Gruppe gehörigen) Kollineationen mit der Galoisschen Gruppe des Zahlkörpers ergeben\Fn{101}{Zu den Pseudokollineationen gehören auch die Antiprojektivitäten (III A B 5, Nr. \textbf{20}, Schoenflies). Die hier vorkommenden Pseudokollineationen sind immer nur als Operationen innerhalb des Netzes aufzufassen, dessen Elemente durch die Zahlen des zugrunde liegenden algebraischen Körpers ausgedrückt werden.}. Alle diese Gruppen lassen sich auch in bestimmter Weise durch Korrelationen und --- abgesehen von der \(G_{24}\) --- „Pseudokorrelationen“ erweitern.

Wir gehen nun auf die Konfigurationen im einzelnen ein.

Bei der ternären \emph{Oktaeder-} und \emph{Ikosaederkonfiguration}\Fn{102}{Klein-Fricke, Automorphe Funktionen I (1897), p. 69 ff.} ist \(\Pi\) ein Polarsystem. Der zugehörige Kegelschnitt \(\varkappa\) wird von den Konfigurations-Geraden in den Punktepaaren einer \emph{binären} Oktaeder- bzw. Ikosaederkonfiguration (Nr. \textbf{13}) geschnitten. Umgekehrt ist die ternäre Konfiguration durch die binäre bestimmt, was auch daraus hervorgeht, daß jede Projektivität auf einem Kegelschnitt in einer Kollineation der Ebene enthalten und sonach auch jede binäre Gruppe zu einer ternären führt. Ist \(\varkappa\) ein Kreis, so ergeben sich die Punkte der ternären Konfigurationen, indem man die Ecken-, Flächen-, Kantenmitten eines regulären Oktaeders oder Ikosaeders aus dem Kugelzentrum \(O\) projiziert. Die zu den Projektionsstrahlen senkrechten Ebenen durch \(O\) schneiden die zugehörigen Konfigurationsgeraden aus. Man kann also auch bei den ternären Konfigurationen Ecken-, Flächen-, Kantenpunkte unterscheiden. Wir bezeichnen dieselben mit \(A\), \(B\), \(C\), mit \(a\), \(b\), \(c\) die zugehörigen Geraden.

Die \emph{Oktaederkonfiguration} wird durch die willkürlich zu wählenden vier Flächenpunkte \(B\) bestimmt, und die Gruppe besteht aus den Kollineationen, welche diese Punkte permutieren\Fn{103}{Von hier aus läßt sich sofort ein Analogon der Gruppe und Konfiguration in jedem \(R_n\) ableiten. Den Fall des \(R_3\) behandelt eine Arbeit von E. Ciani, Palermo Rend. 21 (1906), p. 322.}. Das vollständige Viereck (Vierseit) der Punkte \(B\) (Geraden \(b\)) hat die sechs Geraden \(c\) (Punkte \(C\)) zu Seiten (Ecken); die drei Punkte \(A\) und Geraden \(a\) bilden das Hauptdreieck der Konfiguration, welches sowohl für das vollständige \NFolio{22}{509}Viereck wie Vierseit Diagonaldreieck ist. Macht man dasselbe zum Koordinatendreieck, einen Punkt \(B\) zum Einheitspunkt \((1, 1, 1)\), so haben je zwei durch \(\varPi\) zugeordnete Elemente dieselben Koordinaten. Außer den Elementen der ternären Konfiguration treten als Pole und Achsen\Fn{104}{Als Pol wird hier ein Punkt \(P\) bezeichnet, der bei einer Operation \(\sigma\) festbleibt, vorausgesetzt, daß er nicht auf einer Geraden \(g\) liegt, deren sämtliche Punkte bei \(\sigma\) festbleiben. In diesem Falle heißt \(P\) nur dann Pol, wenn noch eine andere Operation \(\tau\) existiert, welche \(P\), nicht aber alle Punkte von \(g\) festhält. Für die Bezeichnung „Achse“ gilt Entsprechendes. Aus diesem Grunde sind z. B. bei der ternären Ikosaedergruppe im folgenden die Kantenpunkte der zugehörigen binären Konfiguration nicht zu den Polen gezählt. Nach dieser Erklärung gibt es stets nur eine endliche Anzahl von Polen und Achsen.} der Gruppe noch die Punkte der binären Konfiguration und die zugehörigen Tangenten auf. Um alle diese Elemente auszudrücken, braucht man den Körper der 24. Einheitswurzeln (vom Grade 8).

Die \emph{ternäre Ikosaederkonfiguration} enthält 6 Punkte \(A\), 10 Punkte \(B\), 15 Punkte \(C\) sowie die entsprechende Anzahl von Geraden \(a\), \(b\), \(c\). Jede Gerade \(a\) enthält 5 Punkte \(C\), jede Gerade \(b\) 3 Punkte \(C\), jede Gerade \(c\) 2 Punkte \(A\), 2 Punkte \(B\) und 2 Punkte \(C\). Für die Punkte gilt natürlich das Duale. Die Punkte \(C\) und Geraden \(c\) bilden 5 Hauptdreiecke. Die 24 Operationen 5. Ordnung aus \(G_{60}\) zerfallen in zwei Systeme \(T\), \(T'\) von je 12; nur die Operationen desselben Systems sind innerhalb der \(G_{60}\) (oder auch innerhalb der Gruppe aller Kollineationen der Ebene) gleichberechtigt. Gehört \(\sigma\) zu \(T\), so gehört \(\sigma^2\) zu \(T'\). Macht man drei der Punkte \(A\) zu Ecken eines Koordinatendreiecks und gibt man einem vierten die Koordinaten \((\omega, 1, 1)\), so erhalten die beiden übrigen die Koordinaten \((1, \omega, 1)\) und \((1, 1, \omega)\)\Fn{105}{Aus den 6 Punkten \(A\) lassen sich 10 Paare perspektiver Dreiecke bilden, die Punkte \(B\) und Geraden \(b\) sind die Zentren und Achsen der 10 Perspektivitäten. Das Sechseck der Punkte \(A\) ist deshalb ein zehnfach Brianchonsches. Von dieser Seite her tritt die Figur schon bei A. Clebsch (Math. Ann. 4 (1871), p. 284 und 476) auf. Arbeiten von H. Schroeter (Math. Ann. 28 (1886), p. 457) und E. Heß (ebenda p. 167) schließen sich an. Aber erst bei F. Klein findet sich der gruppentheoretische Gesichtspunkt und die Bemerkung, daß die Figur die Projektion eines Ikosaeders ist.}. Wendet man die Transformation
\[y_1 = \omega' x_1 + x_2 + x_3, \quad y_2 = x_1 + \omega' x_2 + x_3, \quad y_3 = x_1 + x_2 + \omega' x_2\Sic{22-7}\]
an, und vertauscht man hierauf in den Koordinaten aller Punkte \(\omega\) mit \(\omega'\), so werden die Konfigurationspunkte nur untereinander permutiert; man hat also eine zur Konfiguration gehörige Pseudokollineation. Die ganze Permutationsgruppe der Konfiguration ist mit der symmetrischen \NFolio{22}{510}Gruppe von fünf Dingen isomorph. Die Kollineationen bewirken unter den fünf Hauptdreiecken alle geraden, die Pseudokollineationen alle ungeraden Vertauschungen; die letzteren vertauschen die oben genannten Systeme \(T\), \(T'\). An Polen und Achsen besitzt die \(G_{60}\) noch die Ecken- und Flächenpunkte der binären Ikosaederkonfiguration auf \(\varkappa\), sowie die zugehörigen Tangenten. Alle diese Elemente können wieder in einem Körper 8. Grades, dem der 15. (oder 30.) Einheitswurzeln geschrieben werden.

Bei den Gruppen \(G_{216}\), \(G_{168}\), \(G_{360}\) stellt \(\varPi\) eine Pseudokorrelation (speziell eine Antireziprozität) dar, und man kann, ohne den zur Gruppe gehörigen Zahlkörper zu erweitern, das Koordinatensystem so einrichten, daß zwei durch \(\varPi\) aufeinander bezogene Elemente konjugiert-komplexe Koordinaten haben. Den unten bei den einzelnen Konfigurationen angegebenen Koordinatensystemen kommt diese Eigenschaft zu.

Alle in der \(G_{216}\) enthaltenen Involutionen und Diedergruppen kommen schon in einer ausgezeichneten Untergruppe \(G_{18}\) vor. Wir bezeichnen die zugehörige Konfiguration deshalb auch als „\(G_{18}\)-Konfiguration“. Dieselbe enthält zwei Arten von Elementen: 9 Punkte \(A\) (Geraden \(a\)), welche den Involutionen, und 12 Punkte \(B\) (Geraden \(b\)), welche den Diedergruppen (der Ordnung \(2 \cdot 3\)) entsprechen. Die Punkte \(A\) und Geraden \(b\) bilden eine \((9_4, 12_3)\), die Punkte \(B\) und Geraden \(a\) eine \((12_3, 9_4)\) (s. Nr. \textbf{5})\Fn{106}{Vgl. III C 5 (Kohn) Nr. \textbf{15--18}, insbesondere p. 476, vorletzte Zeile ff.}. Die Punkte \(B\) und Geraden \(b\) setzen sich zu vier Dreiecken \(\Delta\) zusammen. Dieselben bleiben bei den Operationen von \(G_{18}\) invariant, erfahren durch die Kollineationsgruppe \(G_{216}\) alle geraden, durch die Pseudokollineationen (ebenso durch die Korrelationen) der erweiterten Gruppe alle ungeraden Permutationen. Man kann so verfügen, daß ein Dreieck \(\Delta\) Koordinatendreieck wird, und die Koordinaten \(x_1\), \(x_2\), \(x_3\) der übrigen Punkte \(B\) und Geraden \(b\) durch \(x_1^3 = x_2^3 = x_3^3 = 1\) definiert sind. Die Geraden \(a\) und \(b\) schneiden sich außer in den Punkten \(B\) noch in 36 Punkten \(C\), deren auf jeder Geraden \(b\) drei, auf jeder Geraden \(a\) vier liegen. Auf jeder Geraden \(a\) bilden die Punkte \(B\) und \(C\) die acht Ecken-Flächenpunkte einer binären Tetraederkonfiguration, die von den \(a\) invariant lassenden Operationen der \(G_{216}\) hervorgerufen wird. Zu ihr gehören sechs Kantenpunkte \(D\). Im ganzen hat man 54 Punkte \(D\). Den Punkten \(C\) und \(D\) stehen ebensoviele Geraden \(c\), \(d\) gegenüber. Alle diese Elemente sind Pole und Achsen der \(G_{216}\). Außer ihnen gibt es nur noch 72 Pole \(E\) und Achsen \(e\), die sich zu 24 Dreiecken anordnen. Jede der vier \NFolio{22}{511}äquianharmonischen Kurven 3. Ordnung, die in den Punkten \(A\) ihre Wendepunkte haben, geht durch die Ecken von sechs dieser Dreiecke\Fn{107}{Hierzu und für die folgende Angabe vgl. III C 5, Nr. \textbf{33}, (Kohn), wo auch die einschlägige Literatur angegeben ist.}. Alle 72 Punkte \(E\) liegen auf einer Kurve 6. Ordnung, welche bei allen Operationen der \(G_{216}\) invariant ist. Die Schreibung aller Pole und Achsen der \(G_{216}\) erfordert den Körper der 36. Einheitswurzeln (vom Grade 12).

Die \(G_{168}\)\Fn{108}{F. Klein, Math. Ann. 14 (1879), p. 428. H. Weber, Algebra II (2. Aufl. 1899), § 88, § 133 ff. Vgl. I B 3 f., Nr. \textbf{16}, (Wiman).} ist isomorph mit der Kongruenzgruppe
\[y_1 \equiv a x_1 + b x_2, \quad y_2 \equiv c x_1 + d x_2 \pmod{7},\]
wenn \(x_1\), \(x_2\) \((y_1, y_2)\) nur ihren Verhältnissen nach in Betracht kommen und nur solche Substitutionen betrachtet werden, für welche \(ad - bc\) quadratischer Rest von 7 (und natürlich nicht \(\equiv 0\)) ist. Diese Gruppe ist einfach\Fn{109}{H. Weber, Algebra II, § 82.}. Läßt man für \(ad - bc\) auch quadratische Nichtreste zu, so hat man eine Gruppe von 336 Operationen. Mit dieser ist die volle Permutationsgruppe der zur \(G_{168}\) gehörigen Konfiguration isomorph. Diese Konfiguration enthält zwei Arten von Punkten und Geraden: 21 Punkte \(A\) (Geraden \(a\)), den Diedergruppen der Ordnung \(2 \cdot 4\) (oder den Involutionen) entsprechend, und 28 Punkte \(B\) (Geraden \(b\)), welche den Diedergruppen von der Ordnung \(2 \cdot 3\) entsprechen. Die Punkte \(A\) und Geraden \(a\) bilden eine \(21_4\), die Punkte \(A\) und Geraden \(b\) eine \((21_4, 28_3)\), die Punkte \(B\) und Geraden \(a\) eine \((28_3, 21_4)\). Kein Punkt \(B\) liegt auf einer Geraden \(b\). Die vier Punkte \(A\) einer Geraden \(a\) bilden einen harmonischen Wurf. Bei geeigneter Wahl des Koordinatensystems gehen die Punkte \(A\) aus \((1, 0, 0)\), \((0, 1, 1)\), \((\eta, 1, 1)\), die Punkte \(B\) aus \((1, 1, 1)\), \((\eta', 1, 0)\), \((1 - \eta', 1, 1)\) durch Permutation der Koordinaten hervor. Durch Vertauschung von \(\eta\) mit \(\eta'\) erhält man aus einem Punkt die zugehörige Gerade. F. Klein gab eine Aufzählung aller Untergruppen der \(G_{168}\), unter denen besonders 14 Oktaedergruppen bemerkenswert sind. Diese sowie die zugehörigen Konfigurationen treten zwar innerhalb der vollen Permutationsgruppe der \(G_{168}\)-Konfiguration als gleichberechtigt auf, in bezug auf die Kollineationsgruppe aber zerfallen sie in zwei Systeme zu je sieben. Den 14 Oktaederkonfigurationen entsprechend besitzt die Konfiguration der \(G_{168}\) 14 Hauptdreiecke. Jeder Punkt \(A\) tritt in je einer Oktaederkonfiguration eines jeden der beiden Systeme als Ecken-, in je zweien als Kantenpunkt auf. Einer Oktaederkonfiguration gegenüber spalten sich die sieben des \NFolio{22}{512}andern Systems in drei und vier. Mit dreien hat die Konfiguration je eine Ecke des Hauptdreiecks (und die zugehörige Gegenseite), mit den übrigen vieren je einen Flächenpunkt \(B\) gemein. Zu jeder Oktaederkonfiguration gehört ein Kegelschnitt \(\varkappa\) und auf diesem eine binäre Oktaederkonfiguration. Die Eckenpunkte \(C\) und Flächenpunkte \(D\) derselben sind vier- bzw. dreizählige Pole der \(G_{168}\). Man hat 42 Punkte \(C\), 56 Punkte \(D\). Jeder Kegelschnitt \(\varkappa\) wird von drei Kegelschnitten des andern Systems in einem Punktepaar \(C\) (und noch zwei andern Punkten) geschnitten, von den übrigen vieren in je einem Punktepaar \(D\) berührt. Außer den Punkten \(A\), \(B\), \(C\), \(D\) und den zugehörigen Geraden besitzt die \(G_{168}\) noch 24 siebenzählige Pole \(E\), die mit den zugehörigen Achsen \(e\) acht Dreiecke bilden. Es sind dies die Fundamentaldreiecke der acht Untergruppen 7. Ordnung der \(G_{168}\).

Es gibt eine Kurve 4. Ordnung, die bei allen Operationen der \(G_{168}\) invariant bleibt. Ihre Wendepunkte sind die Punkte \(E\), ihre Wendetangenten die Geraden \(e\), ihre Doppeltangenten die Geraden \(b\) und die Berührungspunkte dieser Tangenten die Punkte \(D\)\Fn{110}{F. Klein, l. c.\textsuperscript{108}) p. 437 ff.}.

Die \(G_{360}\) ist der alternierenden Gruppe von sechs Elementen \(1, \ldots 6\) isomorph\Fn{111}{A. Wiman, Math. Ann. 47 (1896), p. 531.}, ihre Operationen mögen deshalb durch die Substitutionen dieser Elemente bezeichnet werden. Die zugehörige Konfiguration wurde von F. Gerbaldi\Fn{112}{Palermo Rend. 12 (1898), p. 23.} und W. Burnside\Fn{113}{London Math. Soc. Proc. (2) 4 (1906), p. 54.} untersucht. Sie besteht aus 36 (innerhalb der \(G_{360}\)) gleichberechtigten Punkten \(A\) (Geraden \(a\)), 120 Punkten \(B\) (Geraden \(b\)), 45 gleichberechtigten Punkten \(C\) (Geraden \(c\)). Diese Elemente entsprechen den Diedergruppen der Ordnungen \(2 \cdot 5\), \(2 \cdot 3\), \(2 \cdot 4\), die letzteren auch den Involutionen, also Substitutionen von der Form \((ik)\,(lm)\,(n)\,(p)\). Es bilden \(A\) und \(c\) eine \((36_5, 45_4)\), \(B\) und \(c\) eine \((120_3, 45_8)\), \(C\) und \(c\) eine \(45_4\). Die 120 Punkte \(B\) und Geraden \(b\) gruppieren sich zu 40 Dreiecken \(\Delta\). Andere Inzidenzen finden nicht statt. Die 40 Dreiecke zerfallen in zwei Systeme \(S\), \(S'\) zu je 20; nur die zu demselben System gehörigen Dreiecke (bzw. ihre 60 Punkte oder Geraden) sind innerhalb der \(G_{360}\) gleichberechtigt. Die Dreiecke des Systems \(S\) sind die Fundamentaldreiecke in den Operationen vom Typus \((ikl)\,(m)\,(n)\,(p)\), während die andern den Operationen \((ikl)\,(mnp)\) entsprechen. Die Konfiguration besitzt ferner zwei Systeme \(U\), \(U'\) von je 15 Hauptdreiecken, die von den Elementen \(C\), \(c\) gebildet werden. Zu einem Dreieck aus \(U\) gehören drei Involutionen \((ik)\,(lm)\), \((il)\,(km)\), \((im)\,(kl)\), zu einem Dreieck aus \NFolio{22}{513}\(U'\) drei Involutionen \((ik)\,(lm)\), \((ik)\,(np)\), \((lm)\,(np)\). Wie bei der Ikosaedergruppe, so teilt sich auch bei der \(G_{360}\) das System der Operationen 5. Ordnung --- 144 an Zahl --- in zwei gleichgroße Systeme \(T\), \(T'\).

Die \(G_{360}\) enthält zehn Gruppen \(G_{18}\), die den zehn möglichen Einteilungen von sechs Dingen in zwei Tripel entsprechen. Die \(G_{360}\) enthält ferner zwei Systeme \(I\), \(I'\) von je sechs Ikosaedergruppen. Die Gruppen aus \(I\) erhält man, indem man je eines von sechs Elementen festhält, die übrigen den geraden Permutationen unterwirft; die andern stellen sich als die sechs möglichen transitiven Gruppen der sechs Elemente vom Typus der Ikosaedergruppe dar. Die Konfiguration der \(G_{360}\) enthält demgemäß zehn \(G_{18}\)-Konfigurationen und zwei Systeme von je sechs Ikosaederkonfigurationen. Die Punkte \(A\), \(B\), \(C\) sind die Ecken-, Flächen-, Kantenpunkte der Ikosaederkonfigurationen. Die \(G_{18}\)-Konfigurationen setzen sich nur aus den Elementen \(B\), \(b\), \(C\), \(c\) zusammen, wobei \(B\), \(b\) dieselbe Bedeutung wie früher (p. 510, Z. 20) hat, \(C\), \(c\) aber die Stelle des früheren \(A\), \(a\) vertritt. Die in den zehn \(G_{18}\)-Konfigurationen auftretenden \(10 \cdot 4\) Dreiecke \(\Delta\) sind die 40 Dreiecke \(\Delta\) der \(G_{360}\)-Konfiguration. Jede \(G_{18}\)-Konfiguration enthält zwei Dreiecke aus \(S\), zwei aus \(S'\). Die in den sechs Ikosaederkonfigurationen des Systems \(I\,(I')\) auftretenden \(6 \cdot 10\) Punkte \(B\) und Geraden \(b\) sind die Elemente des Systems \(S\,(S')\), je zwei dieser sechs Konfigurationen haben immer eins der 15 Hauptdreiecke des Systems \(U\,(U')\) gemein, welches auch das gemeinsame Poldreieck der zu den Ikosaederkonfigurationen gehörigen Kegelschnitte \(\varkappa\) darstellt. Die sechs Kegelschnitte des Systems \(I\,(I')\) schneiden sich in den \(4 \cdot 15\) Punkten \(B\) des Systems \(S\,(S')\). Die Punkte \(B\) sind zugleich die Flächenpunkte der auf den Kegelschnitten \(\varkappa\) gelegenen binären Ikosaederkonfigurationen. Die vier Schnittpunkte zweier Kegelschnitte desselben Systems bezeichnen auf diesen reguläre Tetraeder (äquianharmonische Würfe). Je zwei Ikosaederkonfigurationen verschiedener Systeme haben allemal je einen Punkt \(A\), die zugehörige Gerade \(a\) und die mit \(A\) und \(a\) inzidenten Geraden \(c\) und Punkte \(C\) gemein. Die zugehörigen Kegelschnitte haben doppelte Berührung. Im ganzen hat man 72 solche Berührungspunkte \(D\); es sind die Eckenpunkte der binären Ikosaederkonfigurationen auf den Kegelschnitten \(\varkappa\)\Fn{114}{Das System der \(2 \cdot 6\) Kegelschnitte \(\varkappa\) kommt schon 1882 bei F. Gerbaldi vor, Torino Atti 17, p. 566.}. Auf jeder Geraden \(a\) hat man zwei harmonische Punktepaare \(A\), durch welche ein drittes zu den beiden ersten harmonisches Paar \(E\) bestimmt ist. Man hat 90 Punkte \(E\). Die Punkte \(A\), \(B\), \(C\), \(D\), \(E\) sind die sämtlichen Pole der \(G_{360}\).

Von einer ternären Ikosaederkonfiguration ausgehend, welche 15 \NFolio{22}{514}Punkte \(C\) und Geraden \(c\) enthält, gelangt man zur \(G_{360}\)-Konfiguration wie folgt: Man bestimme die Flächenpunkte der zugehörigen binären Ikosaederkonfiguration. Es seien \(P_1\), \(P_2\) die beiden Systeme von je fünf regulären Tetraedern, zu denen sich die 20 Flächenpunkte auf \(\varkappa\) anordnen lassen. Man betrachte die \(5 \cdot 4\) Punkte des einen der beiden Systeme als Ecken von fünf vollständigen Vierecken und bilde aus den Tangenten der \(5 \cdot 4\) Punkte des andern fünf vollständige Vierseite. Dann geben die Seiten der vollständigen Vierecke und die Ecken der vollständigen Vierseite die noch fehlenden 30 Geraden \(c\) und Punkte \(C\). Die Elemente \(A\), \(B\), \(a\), \(b\) stellen die übrigen Schnittpunkte der Geraden \(c\) und Verbindungsgeraden der Punkte \(C\) dar. Es läßt sich daher jede Ikosaederkonfiguration auf zwei Arten zu einer \(G_{360}\)-Konfiguration erweitern. Dasselbe gilt von der \(G_{18}\)-Konfiguration\Fn{115}{Von der \(G_{18}\)-Konfiguration ausgehend gelangt W. Burnside zur \(G_{360}\)-Konfiguration, l. c.\textsuperscript{113}).}.

Die volle Permutationsgruppe der \(G_{360}\)-Konfiguration wird realisiert durch die Kollineationsgruppe \(G_{360} = H_0\), ein System \(H_1\) von Pseudokollineationen, welche \(\omega\) mit \(\omega'\) vertauschen, ein System \(H_2\), welches \(\varepsilon\) mit \(\varepsilon'\) vertauscht, endlich ein System \(H_3\), durch welches sowohl \(\omega\) mit \(\omega'\) als auch \(\varepsilon\) mit \(\varepsilon'\) vertauscht wird. Jedes dieser Systeme umfaßt 360 Pseudokollineationen. Entsprechend hat man neben einem System \(K_0\) von 360 Korrelationen noch drei Systeme \(K_1\), \(K_2\), \(K_3\) von je 360 Pseudokorrelationen. Die Operation \(\varPi\) gehört zu \(K_2\). Die Systeme \(H_0 + H_1\), \(H_0 + H_2\), \(H_0 + H_3\) stellen ausgezeichnete Untergruppen der vollen Permutationsgruppe dar; die letzte ist der symmetrischen Gruppe isomorph, indem sie die Ikosaederkonfigurationen eines jeden der Systeme \(I\), \(I'\) auf alle Arten vertauscht. Durch \(H_1\) und \(H_2\) werden die Systeme \(I\), \(I'\) (und damit auch \(S\), \(S'\) sowie \(U\), \(U'\)) miteinander vertauscht, durch \(H_1\) und \(H_3\) die beiden Systeme \(T\), \(T'\) von Operationen 5. Ordnung. Die Korrelationen vertauschen ebenfalls \(I\) und \(I'\).

\textbf{15. Konfigurationen aus endlichen Kollineationsgruppen: quaternäres Gebiet.} Nur einzelne der quaternären Kollineationsgruppen sind hinsichtlich der zugehörigen Konfigurationen näher untersucht worden.

Für die mit der symmetrischen Gruppe von 7 Dingen holoedrisch isomorphe Gruppe \(G_{7!}\) von Kollineationen und Korrelationen hat H. Maschke eine bemerkenswerte Konfiguration angegeben\Fn{116}{Math. Ann. 36 (1890), p. 190.}. Zu der genannten Gruppe gelangte F. Klein durch die Einführung überzähliger Linienkoordinaten, welche den beiden Bedingungen \(\sum\limits_{i=0}^{6} x_i = 0\), \NFolio{22}{515}\(\sum\limits_{i=0}^{6} x_i^2\Sic{22-8}\) genügen (s. Enz. I B 3 f., Wiman, Nr. \textbf{19}). Die geraden Permutationen der 7 Koordinaten stellen Kollineationen, die ungeraden Korrelationen dar. Die Zahlen \(3\), \(\eta\), \(\eta\), \(\eta\), \(\eta'\), \(\eta'\), \(\eta'\), wo \(\eta\) dieselbe Bedeutung wie in Nr. \textbf{14} hat, stellen die Koordinaten einer Geraden dar. Dieselbe wird durch die Operationen von \(G_{7!}\) in 140 Geraden (\emph{Hauptgeraden}) übergeführt. Es gibt 120 Punkte (\emph{Hauptpunkte}) und 120 Ebenen (\emph{Hauptebenen}), die mit je 7 Hauptgeraden inzident sind; mit ihnen sind alle Schnittpunkte und Verbindungsebenen von Hauptgeraden erschöpft. Die Haupt-Punkte, -Geraden und -Ebenen bilden eine Konfiguration \((120_7^{21}, 140_6^6, 120_{21}^7)\), deren Punkte und Ebenen durch die \(G_{7!}\) sämtlich untereinander vertauscht werden. Jede Konfigurationsebene wird durch die 21 in der \(G_{7!}\) enthaltenen Nullsysteme --- welche den Vertauschungen je zweier Koordinaten entsprechen --- in die mit ihr inzidenten Hauptpunkte übergeführt. Die 6 mit einer Konfigurations-Geraden inzidenten Punkte (Ebenen) bilden einen bestimmten projektiven Wurf, sie gruppieren sich in zwei Tripel \(A_1A_2A_3\); \(B_1B_2B_3\) und drei Paare \(A_iB_i(i = 1, 2, 3)\) derart, daß \(A_iB_k\) und \(A_kB_i\) einander harmonisch trennen\Fn{117}{Maschke bezeichnet einen solchen Wurf als \emph{metharmonisch}. Wenn man einem von 2 regulären Dreiecken und 3 Quadraten begrenzten Prisma die Kugel umschreibt und ihre Punkte, wie üblich, als komplexe Zahlen deutet, so geben die 6 Ecken des Prismas den metharmonischen Wurf; l. c.\textsuperscript{116}) p. 201 Anm.}. Die 120 Hauptpunkte liegen ferner zu je dreien auf 840 Geraden (\emph{Nebengeraden}), durch jede derselben gehen zugleich drei Hauptebenen. Die Haupt-Punkte und -Ebenen bilden mit den Nebengeraden eine Konfiguration \((120_{21}^{21}, 840_3^3, 120_{21}^{21})\).

Ein anderes zur \(G_{7!}\) gehöriges Geradensystem betrachtet E. Meyer\Fn{118}{Math. Ann. 65 (1908), p. 299.}; es sind die 720 Geraden \(g\), deren Koordinaten eine Permutation der Werte \(\gamma^k\left(k = 0, 1, \ldots, 6,\ \gamma = e^{\frac{2\pi i}{7}}\right)\) darstellen. Es gibt 120 Tetraeder, deren Kanten von Geraden \(g\) gebildet werden. Jede Gerade \(g\) kommt in \emph{einem} Tetraeder vor, und es gruppieren sich daher diese Geraden in 360 Paare von \emph{Gegengeraden}, welche als Gegenkanten in einem Tetraeder auftreten. Außer den Tetraeder-Ecken und -Ebenen gibt es noch 840 Punkte \(P\) und ebensoviele Ebenen \(\pi\), welche mit je drei Geraden \(g\) inzident sind. Jede Gerade \(g\) ist entweder mit 7 Punkten \(P\) und keiner Ebene \(\pi\) (Gerade \emph{erster Art}) oder mit 7 Ebenen \(\pi\) und keinem Punkt \(P\) (Gerade \emph{zweiter Art}) inzident. Zwei Gegengeraden sind stets von verschiedener Art. Daher enthält jedes Tetraeder eine \emph{ausgezeichnete} Ecke, deren drei Kanten von derselben \NFolio{22}{516}Art sind. Eine genauere Untersuchung zeigt, daß sie von der zweiten Art sind, und die der Ecke gegenüberliegende \emph{ausgezeichnete} Fläche des Tetraeders enthält demgemäß drei Geraden erster Art. Die ausgezeichneten Ecken und Ebenen der 120 Tetraeder sind mit den Haupt-Punkten und -Ebenen Maschkes identisch.

Eine aus der Gruppe von \(25\,920 = 3 \cdot 40 \cdot 216\) Operationen\Fn{119}{I B 3 f, Nr. \textbf{23}, (Wiman).} entspringende Konfiguration hat A. Witting untersucht\Fn{120}{Dissertation, Göttingen 1887, Math. Ann. 29 (1886), p. 168.}. Die Gruppe besitzt 40 gleichberechtigte Untergruppen der Ordnung \(3 \cdot 216\). Bei jeder derselben bleibt ein Punkt \(A\) und eine Ebene \(\alpha\) fest. Es gibt 90 Geraden \(g\), deren jede mit vier Punkten \(A\) und vier Ebenen \(\alpha\) inzident ist, und die einander paarweise zugeordnet sind. Die Punkte \(A\), Ebenen \(\alpha\) und Geraden \(g\) bilden eine Konfiguration \((40_{12}^9, 90_4^4, 40_9^{12})\Sic{22-9}\). Es gibt keine andere Konfiguration mit diesem Symbol. Die zu einer Ebene \(\alpha\) gehörige Untergruppe der Ordnung \(3 \cdot 216\) enthält drei Operationen (einschl. Identität), bei denen jeder Punkt von \(\alpha\) fest bleibt. Die genannte Untergruppe ergibt daher für \(\alpha\) eine ternäre \(G_{216}\). Die zugehörige Konfiguration \((12_3, 9_4)\) wird von den in \(\alpha\) gelegenen Konfigurationselementen gebildet. Die Konfiguration \((40_{12}^9, 90_4^4, 40_9^{12})\Sic{22-9}\) besitzt 240 Diagonalen \(d\), jede von ihnen ist mit zwei Punkten \(A\) und zwei Ebenen \(\alpha\) inzident. Die Elemente \(A\), \(\alpha\), \(d\) sind Ecken, Flächen und Kanten von 40 Tetraedern \(T\). Ecken und gegenüberliegende Flächen sind zugeordnete Elemente der Konfiguration. Die Flächen eines solchen Tetraeders enthalten sämtliche Konfigurationspunkte. Man kann so verfügen, daß eins der Tetraeder Koordinatentetraeder wird und die übrigen Konfigurationspunkte und -ebenen die Koordinaten \((0, -\varepsilon_2, \varepsilon_3, \varepsilon_4)\), \((\varepsilon_1, 0, -\varepsilon_3, \varepsilon_4)\), \((-\varepsilon_1, \varepsilon_2, 0, \varepsilon_4)\), \((\varepsilon_1, \varepsilon_2, \varepsilon_3, 0)\) erhalten, wo für \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\), \(\varepsilon_4\) beliebige (gleiche oder verschiedene) dritte Einheitswurzeln zu setzen sind. Je zwei zugeordnete Elemente \(A\), \(\alpha\) haben dann konjugiert-komplexe Koordinaten.

\begin{center} (Abgeschlossen im April 1910.) \end{center}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{23}{1923}{\texorpdfstring{Über die Maximalzahl der Doppelpunkte bei ebenen Polygonen von gerader Seitenzahl}{Über die Maximalzahl der Doppelpunkte bei ebenen Polygonen von gerader Seitenzahl}}
\PaperTitle{Über die Maximalzahl der Doppelpunkte bei ebenen Polygonen von gerader Seitenzahl.}\SourceLine{Mathematische Zeitschrift 17 (1923), 116--129} \begin{center} \NFolio{23}{116}Von\\ Ernst Steinitz in Kiel. \end{center}

Die folgenden Betrachtungen sollen eine Bemerkung in meinem Encyklopädieartikel „Polyeder und Raumeinteilungen“, die sich auf die Doppelpunkte ebener Polygone bezieht, näher begründen.

Die Ecken eines ebenen \(n\)-Ecks seien fortlaufend mit \(A_i\) oder auch durch bloße Angabe des Index \(i\), seine Kanten (Seiten) mit \(a_i = A_i A_{i+1}\) bezeichnet. Dabei soll \(i\) alle ganzen Zahlen durchlaufen, indem festgesetzt wird, daß für \(i \equiv k \;\mathrm{mod}\;n\) \(A_i = A_k\) ist. Zu jeder Kante \(a_i\) gibt es zwei \emph{benachbarte}: \(a_{i-1}\) und \(a_{i+1}\); jeder Schnittpunkt von \(a_i\) mit einer der \(n-3\) übrigen Kanten zählt als ein \emph{Doppelpunkt.} Die Anzahl der Doppelpunkte --- sie sei \(\vartheta\) genannt --- ist also gleichbedeutend mit der Anzahl der sich schneidenden Paare nicht benachbarter Kanten, und ein Punkt, durch den \(r\) nicht benachbarte Kanten hindurchlaufen, zählt für \(\frac{r(r-1)}{2}\) Doppelpunkte. Um jede Unbestimmtheit bei der Berechnung von \(\vartheta\) zu vermeiden, sollen ein für allemal solche Fälle ausgeschlossen werden, in denen eine Kante \(a_i\) noch andere Ecken außer \(A_i\) und \(A_{i+1}\) enthält. Damit ist zugleich ein Zusammenfallen von Ecken oder Aufeinanderfallen von Kanten ausgeschlossen.

Die Frage nach den möglichen Werten von \(\vartheta\) bei gegebenem \(n\) ist wohl erstmalig von R. Baltzer\Fn{1}{Eine Erinnerung an Möbius und seinen Freund Weiske. Ber. d. Kgl. Sächs. Ges. d. Wiss. zu Leipzig (1885) S. 1.} behandelt worden. Doch enthält sein kurzer Aufsatz mehrere Irrtümer. Erst G. Brunel\Fn{2}{Mém. de la soc. d. sc. phys. et nat. de Bordeaux (4) \textbf{4} (1891), S. 273.} hat diese beseitigt und die Frage vollständig beantwortet; aber die Begründung seiner Angaben ist mangelhaft. Es läßt sich leicht zeigen, daß mit einem Wert von \(\vartheta\) zugleich auch alle diejenigen möglich sein müssen, die um eine \NFolio{23}{117}gerade Zahl kleiner sind. Hiernach reduziert sich die Aufgabe auf die Bestimmung der \emph{größten} Werte von \(\vartheta\), des größten geraden und des größten ungeraden. In jedem Falle stellt die Zahl \(\frac{n(n-3)}{2}\) eine obere Schranke für \(\vartheta\) dar; denn dies ist die Anzahl aller Paare nicht benachbarter Kanten.

\emph{Ist nun zunächst \(n\) eine ungerade Zahl,} \(n = 2k+1\), so erkennt man leicht, daß die angegebene obere Schranke \(\frac{n(n-3)}{2}\) auch wirklich erreicht wird, also \(n\)-Ecke existieren, bei denen nicht benachbarte Kanten sich stets schneiden. Eine besonders übersichtliche Figur dieser Art findet sich unter den \emph{regulären Sternpolygonen.} Man erhält sie, indem man einen Kreis in \(n = 2k+1\) gleiche Teile teilt und immer je zwei Teilpunkte verbindet, die zwischen sich \(k\) dieser Teile fassen. Die Fig. 1 stellt den Fall \(n = 9\) dar. In allgemeinster Weise kann man ein \(n\)-Eck mit \(\frac{n(n-3)}{2}\) Doppelpunkten konstruieren, indem man beim Zeichnen des Streckenzuges \(a_0 a_1 a_2 \ldots a_{n-1}\) es so einrichtet, daß jede neu hinzukommende Strecke alle schon vorhandenen schneidet (Baltzer). Die Durchführung dieses Verfahrens läßt auch leicht erkennen, daß ein \(n\)-Eck mit \(\frac{n(n-3)}{2} - 1\) Doppelpunkten nicht möglich ist, daß somit für diejenigen Werte von \(\vartheta\), die sich von \(\frac{n(n-3)}{2}\) um eine ungerade Zahl unterscheiden, die Zahl \(\frac{n(n-3)}{2} - 3\) eine obere Schranke darstellt. Daß diese erreichbar ist, hat erst Brunel gezeigt. Von dem regulären \(n\)-Eck mit \(\frac{n(n-3)}{2}\) Doppelpunkten ausgehend, kann man so verfahren: Sind \(ABCDE\) fünf aufeinander folgende Ecken (Fig. 1), so lasse man die Kanten \(AB\) und \(DE\) fort, was einen Verlust der auf diesen Kanten gelegenen \(2(n-3)-1\) Doppelpunkte und einen Zerfall der zurückbleibenden Figur in zwei Züge von 2 bzw. \(n-4\) Kanten zur Folge hat. Fügt man jetzt die (in Fig. 1 gestrichelten) einander nicht schneidenden Strecken \(AD\) und \(EB\) hinzu, \NFolio{23}{118}so hat man wieder ein kontinuierliches \(n\)-Eck (Fig. 2) und auf jeder der neu hinzugekommenen Kanten \(n-5\) Doppelpunkte, so daß für dieses \(n\)-Eck
\[\vartheta = \frac{n(n-3)}{2} - (2(n-3)-1) + 2(n-5) = \frac{n(n-3)}{2} - 3\]
wird. Alles in allem ergeben sich also als mögliche Werte von \(\vartheta\) alle Zahlen von 0 bis \(\frac{n(n-3)}{2}\) mit Ausnahme von \(\frac{n(n-3)}{2} - 1\).

\begin{center} \Fig{23-1}\qquad \Fig{23-2} \end{center}

\emph{Es sei jetzt \(n\) eine gerade Zahl,} \(n = 2k\). Hier liegt die Sache nicht ganz so einfach. Versucht man auch hier zur Maximalzahl von \(\vartheta\) zu gelangen, indem man den Zug \(a_0, a_1 \ldots\) so zeichnet, daß jede hinzutretende Strecke die schon vorhandenen schneidet, so zeigt sich, nachdem man bis zur \((n-1)\)-ten Strecke \(a_{n-2}\) gelangt ist, daß Anfangs- und Endpunkt dieses Zuges bezüglich jeder der Geraden, in denen die Kanten \(a_1, \ldots, a_{n-3}\) enthalten sind, notwendig auf derselben Seite gelegen sein müssen. Die letzte Kante \(a_{n-1}\) kann also keinen Doppelpunkt mehr enthalten, und man erhält für das so konstruierte Polygon
\[\vartheta = 1 + 2 + \ldots + (n-3) = \frac{(n-2)(n-3)}{2}.\]

Baltzer hielt diesen Wert für das Maximum von \(\vartheta\) bei geradem \(n\). Er ist es schon für \(n = 6\) nicht mehr; denn wie Fig. 3 zeigt, gibt es ein Sechseck mit 7 Doppelpunkten. Von dieser Figur ausgehend erkannte Brunel allgemein die Möglichkeit eines \(n\)-Ecks mit \(\frac{n(n-4)}{2} + 1\) Doppelpunkten. Er bemerkte auch, daß ein \(n\)-Eck mit \(\frac{n(n-4)}{2}\) Doppelpunkten existiert. Für den komplizierteren Fall \(n = 4r+2\) ist jedoch die Konstruktion eines solchen erst von M. Brückner in seinem bekannten Buche \emph{Vielecke und Vielflache} (Leipzig 1909, S. 12) gegeben worden. Im Falle \(n = 4r\) liefern schon die regulären Sternpolygone ein einfaches Beispiel. Man braucht nur einen Kreis in \(n = 2k\) gleiche Teile zu teilen und je zwei Teilpunkte zu verbinden, die \(k-1\) Teile zwischen sich fassen (Fig. 4 für \(n = 12\)). In dem so entstehenden \(n\)-Eck entspricht jeder Ecke \(A\) eine ihr diametral gegenüberliegende \(A'\). Die Strecke (der Durchmesser) \(AA'\) wird von allen \(n-4\) Kanten, die außer den durch \(A\) und \(A'\) gehenden noch vorhanden sind, geschnitten. Jeder Kante \(AB\) entspricht eine zweite, die die gegenüberliegenden Ecken \(A'\), \(B'\) verbindet. Sie ist die einzige unter den nicht zu \(AB\) benachbarten Kanten, die \(AB\) nicht schneidet. Auf jeder Kante hat man also \(n-4\) und insgesamt \(\frac{n(n-4)}{2}\) \NFolio{23}{119}Doppelpunkte. --- Alle diese Angaben gelten zwar auch im Falle \(n = 2k = 4r+2\), doch ist alsdann \(k-1\) nicht relativ prim zu \(n = 2k\), und das \(n\)-Eck nicht mehr kontinuierlich; es zerfällt in zwei \(k\)-Ecke (s. Fig. 5, wo \(n = 14\)). Aber in beiden Fällen kann man in gleicher Weise aus dem \(n\)-Eck mit \(\frac{n(n-4)}{2}\) ein \emph{kontinuierliches} mit \(\frac{n(n-4)}{2} + 1\) Doppelpunkten herleiten. Es seien \(AB\) und \(A'B'\) zwei parallele Seiten des \(n\)-Ecks in derselben Bezeichnung wie oben (Fig. 4 u. 5). Durchläuft man im Falle \(n = 4r\) das Polygon in dem Sinne, daß man von \(A\) ausgehend zunächst nach \(B\) gelangt, so wird die parallele Kante in der Richtung \(A'B'\) durchlaufen; im Falle \(n = 2k = 4r+2\) aber gehört die eine der beiden Kanten dem einen, die andere dem andern \(k\)-Eck an. In beiden Fällen wird nach Wegnahme der Kanten \(AB\), \(A'B'\) die zurückbleibende Figur in zwei Streckenzüge zerfallen; von diesen wird im ersten Falle der eine in den Punkten \(A\) und \(B'\), der andere in \(A'\) und \(B\), im zweiten Falle der eine in \(A\) und \(B\), der andere in \(A'\) und \(B'\) endigen. Fügt man jetzt die Strecken \(AA'\) und \(BB'\) als neue Kanten hinzu, so hat man in beiden Fällen ein \emph{kontinuierliches} \(n\)-Eck. Dabei bewirkt der Fortfall der Kanten \(AB\), \(A'B'\) einen Verlust von \(2(n-4)\) Doppelpunkten, während durch die beiden neu eingeführten einander schneidenden Kanten \(2(n-4)+1\) Doppelpunkte hinzukommen, so daß ihre Zahl jetzt \(\frac{n(n-4)}{2} + 1\) ist.

\begin{center} \Fig{23-3}\qquad \Fig{23-4}\qquad \Fig{23-5} \end{center}

Die Geraden, welche die von \(AA'\) und \(BB'\) gebildeten Winkel halbieren, sind Symmetrieachsen des Polygons. In unseren Figuren ist die eine, welche durch die Mitten der kleinen Bögen \(AB'\), \(A'B\) geht, vertikal, die andere horizontal. Diese geht im Falle \(n = 4r+2\) durch zwei Ecken \(CD\) (Fig. 7). Wenn man das \(n\)-Eck mit der Kante \(AA'\) beginnend durchläuft, so treten, wie aus seiner Entstehung zu ersehen ist, im Falle \(n = 4r\) die Ecken in der Folge \(AA' \ldots BB' \ldots\), im Falle \(n = 4r+2\) \NFolio{23}{120}in der Folge \(AA'\ldots B'B\ldots\) auf. Da nun bei der Spiegelung an der horizontalen Achse \(AA'\) mit \(BB'\), bei der Spiegelung an der vertikalen aber mit \(B'B\) vertauscht wird, so folgt: Im Falle \(n=4r\) bleibt bei der Spiegelung an der horizontalen Achse der Umlaufssinn erhalten, während er sich bei der Spiegelung an der vertikalen Achse umkehrt; im Falle \(n=4r+2\) ist es gerade umgekehrt.

\begin{center} \Fig{23-6}\qquad \Fig{23-7} \end{center}

Wir verfolgen jetzt den Fall \(n=4r+2\) weiter (Fig. 7). Von den in der horizontalen Achse gelegenen Ecken \(C, D\) gehen, auf derselben Seite dieser Achse gelegen, die Kanten \(CE\) und \(DF\) aus; dabei sind die Bögen \(CF\), \(DE\) gleich dem \(n\)-ten Teil der Kreisperipherie. Bei der den Umlaufssinn erhaltenden Spiegelung an der vertikalen Achse vertauschen sich \(CE\) und \(DF\). Man kann daher das Polygon so durchlaufen, daß die Ecken in der Folge \(CE\ldots DF\ldots\) auftreten. Daraus folgt weiter, daß man wieder zu einem \emph{kontinuierlichen} \(n\)-Eck gelangt, wenn man die Kanten \(CE\), \(DF\) fortläßt und durch \(CD\) und \(EF\) ersetzt (Fig. 8). Hierbei werden zuerst \(2(n-4)-1\) Doppelpunkte verloren, sodann \((n-4)+(n-6)\) gewonnen; ihre Anzahl ist also jetzt \(\frac{n(n-4)}{2}\). Nachdem so für jeden geraden Wert \(n\) die Existenz (kontinuierlicher) \(n\)-Ecke sowohl mit \(\frac{n(n-4)}{2}+1\) als auch mit \(\frac{n(n-4)}{2}\) Doppelpunkten erwiesen ist, kann, wie oben bemerkt wurde, leicht gezeigt werden, daß \(\vartheta\) jeden Wert von \(0\) bis \(\frac{n(n-4)}{2}+1\) anzunehmen vermag.

\begin{center} \Fig{23-8} \end{center}

Hiermit ist aber die Frage nach den möglichen Werten von \(\vartheta\) bei geradem \(n\) noch nicht endgültig entschieden. \emph{Denn es ist in keiner Weise gezeigt, daß \(\vartheta\) nicht noch größere Werte annehmen kann.} Brunel \NFolio{23}{121}hat dies auch nicht direkt behauptet: Erst bei Brückner wird \(\frac{n(n-4)}{2}+1\) ausdrücklich als \emph{Maximalzahl} der Doppelpunkte bezeichnet; doch fehlt auch hier jede Begründung. Eine solche soll jetzt gegeben werden.

Wir bezeichnen mit \(\bar{a}_i\) die Gerade, in welcher die \(n\)-Eckskante \(a_i\) gelegen ist. \(a_i\) heiße „\emph{Wendekante}“, wenn die beiden Nachbarkanten \(a_{i-1}\) und \(a_{i+1}\) zu verschiedenen Seiten der Geraden \(\bar{a}_i\) liegen, „\emph{ausgezeichnete Kante}“, wenn alle \(n-3\) nicht benachbarten Kanten \(a_i\) schneiden. \(n\) wird als gerade vorausgesetzt. Dann ist zunächst klar, daß jede ausgezeichnete Kante \(a_i\) auch Wendekante sein muß. Denn der Streckenzug \(a_{i+2}a_{i+3}\ldots a_{i+n-2}=a_{i-2}\) umfaßt \(n-3\), also eine ungerade Anzahl von Kanten, die sämtlich \(a_i\) schneiden; seine Endpunkte \(A_{i+2}\), \(A_{i-1}\), die zugleich den Streckenzug \(a_{i-1}\), \(a_i\), \(a_{i+1}\) begrenzen, liegen also zu verschiedenen Seiten der Geraden \(\bar{a}_i\). Ist \(a_i\) Wendekante, so können \(a_{i-1}\) und \(a_{i+1}\) einander nicht schneiden, und es kann also weder \(a_{i-1}\) noch \(a_{i+1}\) eine ausgezeichnete Kante sein. Daher können zwei benachbarte Kanten nicht beide zugleich ausgezeichnete Kanten sein.

\emph{Wir ordnen nun jeder Wendekante \(a_i\) einen bestimmten Drehungssinn zu}, indem wir sie um einen ihrer inneren Punkte, etwa den Mittelpunkt, in der Weise sich drehend denken, daß jeder ihrer Endpunkte \(A_i\), \(A_{i+1}\) nach der Seite sich bewegt, nach welcher die von ihm ausgehende Nachbarkante \(a_{i-1}\) bzw. \(a_{i+1}\) hinweist. Die beiden Wendekanten \(1\ 2\) und \(4\ 5\) in Fig. 3 zeigen verschiedenen Drehungssinn, und dasselbe gilt für die Wendekanten \(AA'\) und \(BB'\) in den Figuren 6 und 7.

Es liege nun irgendein Polygon von gerader Kantenzahl \(n\) vor, von dem nur vorausgesetzt werde, daß es mehrere ausgezeichnete Kanten enthält. Wir greifen dann aus diesen irgend zwei: \(a_i\) und \(a_k\) heraus, \((0\leq i<k\leq n)\). \(a_i\) und \(a_k\) sind nicht benachbart, müssen sich also schneiden. Werden die Kanten \(a_i\), \(a_k\) fortgelassen, so bleiben zwei Kantenzüge zurück, von denen, wie wir zunächst annehmen wollen, jeder wenigstens zwei Kanten umfassen soll. Dann sind die sechs Kanten \(a_{i-1}\), \(a_i\), \(a_{i+1}\); \(a_{k-1}\), \(a_k\), \(a_{k+1}\) sämtlich voneinander verschieden. Die Endpunkte \(A_{i-1}\), \(A_{i+2}\) des Zuges \(a_{i-1}\), \(a_i\), \(a_{i+1}\) liegen zu verschiedenen Seiten der Geraden \(\bar{a}_i\), weil \(a_i\) Wendekante ist; sie liegen zu verschiedenen Seiten der Geraden \(\bar{a}_k\), weil \(a_k\) von \(a_{i-1}\), \(a_i\) und \(a_{i+1}\) geschnitten wird. Durch die Geraden \(\bar{a}_i\) und \(\bar{a}_k\) wird die Ebene in vier Quadranten zerlegt, die wir in zyklischer Folge mit I, II, III, IV bezeichnen und zwar so, daß \(A_{i-1}\) in I fällt und I und II auf derselben Seite der Geraden \(\bar{a}_i\) gelegen sind. \(A_{i+2}\) liegt dann in III (Fig. 9). Wir betrachten jetzt den Zug \(A_{i+2}A_{i+3}\ldots A_{k-1}\). Im Falle \(k-i=3\) reduziert er sich auf den einzigen Punkt \(A_{i+2}=A_{k-1}\), andernfalls schneiden alle Kanten des Zuges \NFolio{23}{122}sowohl \(a_i\) als \(a_k\) und liegen daher die Ecken abwechseln\Sic{23-1} in III und I. In jedem Falle gilt: \emph{\(A_{k-1}\) liegt in} I \emph{oder} III, \emph{je nachdem \(k-i\) gerade oder ungerade ist.} Bezeichnen wir also mit \(U\) den Endpunkt der Kante \(a_k\), welcher auf der Begrenzung der Quadranten I, II liegt, den andern mit \(V\), so muß, weil \(A_{k-1}\) und \(A_k\) zu verschiedenen Seiten von \(\bar{a}_i\) liegen, bei geradem \(k-i\) \(V=A_k\), \(U=A_{k+1}\), bei ungeradem \(k-i\) \(U=A_k\), \(V=A_{k+1}\) werden. In jedem Falle muß diejenige der beiden Kanten \(a_{k-1}\), \(a_{k+1}\), welche von \(U\) ausgeht, in III, die, welche von \(V\) ausgeht, in I endigen, da beide Kanten die Kante \(a_i\) schneiden und zu verschiedenen Seiten von \(\bar{a}_k\) liegen. Ist \(S\) der Schnittpunkt von \(a_i\) und \(a_k\), so gehören \(SA_i\) und \(SU\) der Begrenzung von II an, und in diesen Quadranten führt sowohl die von \(A_i\) ausgehende Kante \(a_{i-1}\) als auch die von \(U\) ausgehende Kante \(a_{k-1}\) oder \(a_{k+1}\) zunächst hinein. \emph{Hieraus ersieht man, daß die beiden Wendekanten \(a_i\), \(a_k\) verschiedenen Drehungssinn haben.} In dem bisher ausgeschlossenen Fall, daß einer der beiden Kantenzüge, welche nach Weglassung von \(a_i\) und \(a_k\) zurückbleiben, sich auf eine einzige Kante reduziert, gilt aber, wie man sofort sieht, genau dasselbe. Es müssen also irgend zwei ausgezeichnete Kanten allemal entgegengesetzten Drehungssinn haben. Daraus folgt:

\begin{center} \Fig{23-9} \end{center}

\emph{Ein Polygon von gerader Kantenzahl \(n\) kann höchstens zwei ausgezeichnete Kanten haben, nämlich je eine für jeden Drehungssinn.}

Hieraus ergibt sich aber auch sofort, was wir zeigen wollten. Denn günstigsten Falles gibt es zwei Kanten mit je \(n-3\) Doppelpunkten; bei jeder der übrigen Kanten kann die Zahl der Doppelpunkte höchstens \(n-4\) sein, so daß sich
\[\frac{2(n-3)+(n-2)(n-4)}{2}=\frac{n^2-4n+2}{2}=\frac{n(n-4)}{2}+1\]
als obere Schranke für \(\vartheta\) ergibt.

Wir wollen nun die Polygone, für welche \(\vartheta\) seinen Maximalwert \(\frac{n(n-4)}{2}+1\) erreicht, noch etwas näher untersuchen. Es wird sich zeigen, daß sie alle im wesentlichen dieselbe Struktur haben\Fn{3}{Dies ist schon bei den Polygonen mit \(\vartheta=\frac{n(n-4)}{2}\) nicht mehr der Fall. Hier ergeben sich, wie man leicht sieht, verschiedene Möglichkeiten in der Verteilung der Doppelpunkte; und die Zahl dieser Möglichkeiten wächst mit \(n\) unbegrenzt.}. Aus unseren bisherigen Betrachtungen ergibt sich bereits, daß die Maximalzahl nur so \NFolio{23}{123}erreicht werden kann, daß zwei ausgezeichnete Kanten vorhanden sind, während zu jeder der übrigen Kanten \(a\) genau eine nicht benachbarte Kante \(a'\) gehört, die sie nicht schneidet. Wir nennen \(a\) und \(a'\) \emph{konjugierte Kanten} und wollen jede der beiden ausgezeichneten Kanten als \emph{zu sich selbst konjugiert} bezeichnen, so daß also jede Kante ihre konjugierte hat. Wir setzen \(n=2k\) und wählen die Anordnung so, daß \(a_0\) ausgezeichnete Kante wird. Dann wollen wir zeigen:

\emph{Es sind allemal \(a_r\) und \(a_{-r}\) konjugierte Kanten} (also \(a_{-k}=a_k\) die zweite ausgezeichnete Kante).

Ferner soll gezeigt werden, \emph{daß jede nicht ausgezeichnete Kante \(a_r\) nicht nur mit \(a_{-r}\), sondern auch mit der Geraden \(\bar{a}_{-r}\) keinen Punkt gemein hat.} --- Zunächst sieht man, daß die Kanten \(a_1\) und \(a_{-1}\) konjugiert sind; denn sie sind nicht benachbart und schneiden sich nicht, weil \(a_0\) Wendekante ist. Da ferner \(a_0\) und \(a_2\) sich schneiden, so liegen sie, und somit auch ihre Endpunkte \(A_0\), \(A_3\) auf derselben Seite der Geraden \(\bar{a}_1\). Ebenso liegen die Endpunkte \(A_3\), \(A_{-1}\) des Kantenzuges \(a_3a_4\ldots a_{n-2}=a_{-2}\) auf derselben Seite der Geraden \(\bar{a}_1\). Denn die Anzahl \(n-4\) der Kanten dieses Zuges ist gerade und, da die zu \(a_1\) konjugierte Kante \(a_{-1}\), sowie die zu \(a_1\) benachbarten Kanten \(a_0\), \(a_2\) nicht vorkommen, so schneiden sie sämtlich \(a_1\). Hieraus folgt, daß \(A_{-1}\) und \(A_0\) auf derselben Seite von \(\bar{a}_1\) liegen, die Kante \(a_{-1}\),\Sic{23-2} also die Gerade \(\bar{a}_1\) nicht schneidet. Ganz ebenso ergibt sich, daß \(\bar{a}_{-1}\) von \(a_1\) nicht geschnitten werden kann. --- Nachdem so unsere Behauptungen für \(r=\pm 1\) bewiesen sind, wenden wir die vollständige Induktion an. Es sei \(1<r<k=\frac{n}{2}\), und es sei für \(0<s<r\) bewiesen, daß \(a_s\) und \(a_{-s}\) konjugiert sind und weder \(\bar{a}_s\) von \(a_{-s}\) noch \(\bar{a}_{-s}\) von \(a_s\) geschnitten wird. Dann ist dasselbe für \(s=r\) nachzuweisen. Nun sind die Kanten des Zuges
\[a_{-r+1}a_{-r+2}\ldots a_0\ldots a_{r-2}a_{r-1}\]
paarweise (\(a_0\) zu sich selbst) konjugiert. \(a_r\) kommt nicht vor, also auch die zu \(a_r\) konjugierte Kante nicht. Lassen wir \(a_{r-1}\) fort, so enthält der zurückbleibende Zug
\[a_{-r+1}a_{r-2}\ldots a_{r-2}\Sic{23-3}\]
auch keine zu \(a_r\) benachbarte Kante, und da die Zahl seiner Kanten gerade ist und alle \(a_r\) schneiden, so liegen seine Endpunkte \(A_{-r+1}\) und \(A_{r-1}\) auf derselben Seite der Geraden \(\bar{a}_r\). Die beiden von \(A_r\) ausgehenden Strahlen (Strahl \(=\) Halbgerade), in denen die Kanten \(a_{r-1}\) und \(a_r\) gelegen sind, bestimmen einen Winkel \(\mathfrak{W}\) (Fig. 10). Da die Kante \(a_{-r+1}\) zu \(a_{r-1}\) konjugiert ist, so schneidet sie \(a_{r-1}\) nicht, wohl aber \(a_r\). Daher muß einer der beiden Endpunkte von \(a_{-r+1}\) innerhalb \(\mathfrak{W}\) liegen; und zwar \NFolio{23}{124}muß dies der Endpunkt \(A_{-r+1}\) sein; denn dieser liegt, wie wir sahen, auf derselben Seite der Geraden \(\bar{a}_r\) wie der Endpunkt \(A_{r-1}\) der Kante \(a_{r-1}\). Die andere von \(A_{-r+1}\) ausgehende Kante \(a_{-r}\) muß \(a_{r-1}\) schneiden, kann daher nicht auch \(a_r\) schneiden. Daraus folgt: \emph{\(a_r\) und \(a_{-r}\) sind konjugiert.} Der in den Ecken \(A_{r+2}\), \(A_{-r}\) endigende Kantenzug
\[a_{r+2}\, a_{r+3} \ldots a_{n-r-1} = a_{-r-1}\]
umfaßt \(n - 2r - 2\), also eine gerade Zahl von Kanten (im Falle \(r = k - 1 = \frac{n}{2} - 1\) reduziert er sich auf den Punkt \(A_{r+2} = A_{k+1} = A_{-r}\)). Alle diese schneiden \(a_r\), weil weder die konjugierte Kante \(a_{-r}\), noch eine der beiden Nachbarkanten vorkommt. Daher liegen \(A_{r+2}\) und \(A_{-r}\) auf derselben Seite der Geraden \(\bar{a}_r\). Dasselbe gilt von \(A_{r-1}\) und \(A_{r+2}\), weil \(a_{r-1}\) und \(a_{r+1}\) sich schneiden, und, wie früher gezeigt wurde, von \(A_{r-1}\) und \(A_{-r+1}\). Es liegen also die Endpunkte \(A_{-r}\) und \(A_{-r+1}\) der Kante \(a_{-r}\) auf derselben Seite von \(\bar{a}_r\). Somit wird \(\bar{a}_r\) von \(a_{-r}\) nicht geschnitten. Ebenso zeigt man, daß \(\bar{a}_{-r}\) von \(a_r\) nicht geschnitten wird. Nachdem so der Beweis für \(r = 1, 2, \ldots, k - 1\) geführt ist, folgt, daß die noch übrig bleibende Kante \(a_k = a_{-k}\) die zu sich selbst konjugierte zweite ausgezeichnete Kante sein muß.

\begin{center} \Fig{23-10} \end{center}

\emph{Die beiden ausgezeichneten Kanten \(a_0\), \(a_k\) sind zugleich die einzigen Wendekanten.} Denn wenn \(a_r\) Wendekante ist, so schneiden \(a_{r-1}\) und \(a_{r+1}\) sich nicht, müssen also konjugiert sein. Daraus folgt \(r - 1 \equiv -(r + 1)\), \(2r \equiv 0 \;\mathrm{mod}\; n = 2k\), also \(r \equiv 0\) oder \(\equiv k\). --- Die zu den von irgendeiner Ecke \(A_r\) ausgehenden Kanten \(a_{r-1}\), \(a_r\) konjugierten Kanten \(a_{-r+1}\), \(a_{-r}\) haben die Ecke \(A_{-r+1}\) gemein; wir bezeichnen nun auch die Ecken \(A_r\), \(A_{-r+1}\) als \emph{konjugiert.}

Wir beweisen jetzt folgenden Satz:

\emph{Wenn bei einem nicht geschlossenen Streckenzuge}
\[c_{-m}\, c_{-m+1} \ldots c_0 \ldots c_{m-1}\, c_m\]
\emph{der Schnittpunkt der Geraden \(\bar{c}_r\), \(\bar{c}_{-r}\) \((r = 1 \ldots m)\), in denen die Strecken \(c_r\), \(c_{-r}\) liegen, außerhalb dieser Strecken fällt, während sonst je zwei nicht benachbarte Strecken sich schneiden, so erhält man nach Hinzufügung der Verbindungsstrecke \(s\) der Endpunkte des Zuges ein \((2m + 2)\)-Eck, in welchem die Zahl der Doppelpunkte den Maximalwert \(\frac{(2m + 2)(2m - 2)}{2} + 1\) erreicht.}

\NFolio{23}{125}Offenbar hat man nur zu zeigen, daß die Strecke \(s\) von jeder der Strecken \(c_{-m+1}, \ldots c_0, \ldots c_{m-1}\) geschnitten wird. Nun erhellt aus unseren Voraussetzungen, daß \(c_0\) die einzige Wendekante des gegebenen Zuges ist\Fn{4}{Daß \(c_0\) überhaupt Wendekante ist, muß im Falle \(m = 1\) besonders vorausgesetzt werden, ist aber im Falle \(m > 1\) eine Folge der übrigen Voraussetzungen unseres Satzes.}. Die Endpunkte des Zuges \(c_{-1}\, c_0\, c_1\) liegen zu verschiedenen Seiten der Geraden \(\bar{c}_0\), jede der \(2m - 2\) übrigen Strecken \(c_{-m}, \ldots c_{-2}, c_2, \ldots c_m\) führt von der einen Seite von \(\bar{c}_0\) auf die andere. Daher liegen die Endpunkte des ganzen Zuges zu verschiedenen Seiten von \(\bar{c}_0\), d. h. \(s\) schneidet die Gerade \(\bar{c}_0\). Es sei jetzt \(r \neq 0\), \(-m + 1 \leq r \leq m - 1\). Dann liegen die Endpunkte des Zuges \(c_{r-1}\, c_r\, c_{r+1}\) auf derselben Seite der Geraden \(\bar{c}_r\), ebenso die Endpunkte der Strecke \(c_{-r}\). Dagegen führt jede der noch übrigen \(2m - 3\) Strecken \(c\) von der einen Seite von \(\bar{c}_r\) auf die andere, und mithin liegen auch die Endpunkte des ganzen Zuges auf verschiedenen Seiten von \(\bar{c}_r\). --- Damit ist gezeigt, daß \(s\) die \(2m - 1\) \emph{Geraden} \(\bar{c}_r\), \((-m + 1 \leq r \leq m - 1)\) schneidet; es ist aber weiter zu zeigen, daß \(s\) die \emph{Strecken} \(c_r\) schneidet. Zu diesem Zweck betrachten wir die Geraden \(\bar{c}_m\), \(\bar{c}_{-m}\). Ihr Schnittpunkt \(S\) liegt außerhalb der Strecken \(c_m\), \(c_{-m}\). Die beiden von \(S\) ausgehenden Strahlen, in denen die Strecken \(c_m\), \(c_{-m}\) gelegen sind, begrenzen ein konvexes Gebiet (Winkelgebiet) \(\mathfrak{W}\). (Falls \(\bar{c}_m\) und \(\bar{c}_{-m}\) sich überhaupt nicht schneiden, so soll unter \(\mathfrak{W}\) das Gebiet zwischen den ganzen Geraden \(\bar{c}_m\), \(\bar{c}_{-m}\) verstanden werden.) Die Endpunkte der Strecke \(s\) gehören den Strecken \(c_m\) bzw. \(c_{-m}\) an. Daher ist \(s\) ganz in \(\mathfrak{W}\) gelegen. Dasselbe gilt also auch von den Punkten, in denen \(s\) die Geraden \(\bar{c}_r\), \((-m + 1 \leq r \leq m - 1)\) schneidet. Nun hat jede Strecke \(c_r\) sowohl mit \(c_m\) als mit \(c_{-m}\) einen Punkt gemein. Daraus ergibt sich, daß derjenige Teil der Geraden \(\bar{c}_r\), welcher in das Gebiet \(\mathfrak{W}\) fällt, ganz der Strecke \(c_r\) angehört; und somit liegt auch der Schnittpunkt von \(s\) und \(\bar{c}_r\) auf der Strecke \(c_r\). Damit ist der Beweis erbracht.

Es liege wieder ein \(n = 2k\)-Eck mit \(\frac{n(n - 4)}{2} + 1\) Doppelpunkten vor, und es mögen die früheren Bezeichnungen wieder gelten. Zwei konjugierte Ecken \(A_r\), \(A_{-r+1}\) \((1 < r < k)\) begrenzen zwei Kantenzüge
\[a_{-r+1}\, a_{-r+2} \ldots a_0 \ldots a_{r-1}\]
und
\[a_r\, a_{r+1} \ldots a_k \ldots a_{n-r} = a_{-r}.\]
Bei jedem dieser Züge treffen die Voraussetzungen unseres letzten Satzes zu; jeder von ihnen wird daher durch Hinzufügung der Kante \(s = A_r A_{-r+1}\) zu einem Polygon (\(2r\)-Eck bzw. \((n - 2r + 2)\)-Eck) mit der Maximalzahl von Doppelpunkten ergänzt. Die Strecke \(s\) wird von den \(n - 4\) Kanten \(a\), \NFolio{23}{126}die durch keinen ihrer Endpunkte gehen, geschnitten. Die vier noch übrigen Kanten \(a\) verteilen sich nach unseren früheren Betrachtungen (s. Fig. 10) so, daß \(a_r\) und \(a_{-r+1}\) auf der einen, \(a_{r-1}\) und \(a_{-r}\) auf der andern Seite der Geraden \(\bar{s} = A_r A_{-r+1}\) liegen. Insbesondere liegen \(a_{k-1}\) und \(a_{-k+2}\) auf der einen, \(a_{-k+1}\) und \(a_{k-2}\) auf der andern Seite der Geraden \(A_{k-1} A_{-k+2}\).

Diese Betrachtungen führen uns zur \emph{allgemeinen Konstruktion des \(n\)-Ecks mit maximalem \(\vartheta\) bei geradem \(n\).} Wir sehen diese Aufgabe für den Fall \(n = 4\), wo sie trivial ist, und, wenn ein größerer Wert von \(n\) vorgelegt ist, für alle kleineren als bereits erledigt an. Bezeichnen wir die Ecken und Kanten des zu konstruierenden \(n = (2k)\)-Ecks wie bisher, so wird der Streckenzug \(a_{-k+2} \ldots a_0 \ldots a_{k-2}\) zusammen mit der Verbindungsstrecke \(s\) seiner Endpunkte \(A_{-k+2}\), \(A_{k-1}\) ein \((n - 2)\)-Eck mit maximalem \(\vartheta\) darstellen, in welchem \(a_0\) und \(s\) die ausgezeichneten Kanten sind. Wir werden daher unsere Konstruktion damit beginnen, daß wir ein beliebiges solches \((n - 2)\)-Eck zeichnen. Es handelt sich dann weiter darum, die noch fehlenden Kanten \(a_{-k+1}\), \(a_{k-1}\), \(a_k\) passend zu bestimmen.

\begin{center} \Fig{23-11} \end{center}

Die Gerade \(\bar{s}\), in welcher die Kante \(s\) des \((n - 2)\)-Ecks liegt, besteht aus \(s\) und den beiden unendlich langen Stücken \(s_1\), \(s_2\), die sich an \(A_{-k+2}\) und \(A_{k-1}\) anschließen (Fig. 11); sie teilt die Ebene in zwei Halbebenen \(\mathfrak{U}\) und \(\mathfrak{V}\). Die Ecken des Zuges
\[Z = a_{-k+3} \ldots a_0 \ldots a_{k-3},\]
dessen sämtliche Kanten \(s\) schneiden, liegen abwechselnd in diesen Halbebenen, etwa \(A_{-k+4}\), \(A_{-k+6}\), \(\ldots\), \(A_{k-2}\) in \(\mathfrak{U}\), \(A_{-k+3}, A_{-k+5}, \ldots, A_{k-3}\) in \(\mathfrak{V}\). Wir denken uns von \(A_{-k+2}\) Strahlen nach den sämtlichen in \(\mathfrak{U}\) gelegenen Ecken \(A\) gezogen und bezeichnen mit \(u\) den Strahl, der mit \(s\) den kleinsten Winkel bildet, mit \(u'\) seinen (ihn zur Geraden \(\bar{u}\) ergänzenden) Gegenstrahl. Die Strahlen \(u\) und \(s + s_2\) begrenzen ein konvexes Gebiet \(\mathfrak{P}\), \NFolio{23}{127}die Strahlen \(u'\) und \(s_1\) das zugehörige Scheitelgebiet \(\mathfrak{P}'\). Die von \(A_{-k+2}\) ausgehenden Strahlen des Gebietes \(\mathfrak{P}\) schneiden alle Kanten des Zuges \(Z\); dagegen kann ein Strahl, der in \(\mathfrak{U}\), aber nicht in \(\mathfrak{P}\) verläuft, diejenigen Kanten von \(Z\) nicht schneiden, welche von einer in \(u\) gelegenen Ecke ausgehen. Derjenige Strahl \(p\), welcher die zu konstruierende Kante \(a_{-k+1}\) enthalten soll, muß also dem Gebiet \(\mathfrak{P}\) angehören. In gleicher Weise erhalten wir für diejenigen von \(A_{k-1}\) ausgehenden Strahlen der Halbebene \(\mathfrak{V}\), welche alle Strahlen von \(Z\) schneiden, ein bestimmtes Gebiet \(\mathfrak{Q}\), welches von \(s+s_1\) und einem zweiten Strahle \(v\) begrenzt wird und auch den Strahl \(q\) enthalten muß, in welchem die Kante \(a_{k-1}\) liegen soll. Wir nehmen nun die Strahlen \(p\) und \(q\) in den Gebieten \(\mathfrak{P}\) und \(\mathfrak{Q}\) willkürlich an. Sind \(p', q'\) ihre Gegenstrahlen, so kann der Schnittpunkt der Geraden \(\bar{p}=p+p'\) und \(\bar{q}=q+q'\) nur entweder \(p\) und \(q'\) oder \(p'\) und \(q\) angehören. Nehmen wir das letztere an. Der Schnittpunkt \(T\) von \(p'\) und \(q\) liegt (wie der ganze Strahl \(p'\)) im Gebiete \(\mathfrak{P}'\), in welchem auch der Strahl \(q\) von dem Punkte \(S\) an, in welchem er \(u'\) schneidet, verläuft. Die Schnittpunkte von \(q\) mit den Kanten des Zuges \(Z\), deren letzter \(Q\) heiße, gehören aber alle der Strecke \(A_{k-1}S\) an. Denn in das Gebiet \(\mathfrak{P}'\) kommen die Kanten von \(Z\), weil jede mit \(u\) und \(s\) einen Punkt gemein hat, nicht hinein. \emph{Es liegt also \(T\) auf dem Strahle \(q\) \emph{hinter} \(S\).} Nennen wir noch \(P\) den letzten Schnittpunkt von \(p\) mit den Kanten von \(Z\). Die auf \(p\) anzunehmende Kante \(a_{-k+1}\) soll alle Kanten aus \(Z\) schneiden; ihr Endpunkt \(A_{-k+1}\) muß also hinter \(P\) liegen. Aus gleichem Grund muß der Endpunkt \(A_k\) von \(a_{k-1}\) auf \(q\) hinter \(Q\) liegen. Ferner aber muß \(A_k\) vor \(T\) liegen, weil \(a_{k-1}\) die Gerade \(\bar{a}_{-k+1}\) nicht schneiden darf. Andererseits sieht man sofort, daß, wenn man für \(A_{-k+1}\) einen beliebigen Punkt von \(p\) hinter \(P\), für \(A_k\) einen beliebigen Punkt zwischen \(Q\) und \(T\) wählt und \(A_{-k+1}A_{-k+2}=a_{-k+1}\), \(A_{k-1}A_k=a_{k-1}\) setzt, der Kantenzug
\[a_{-k+1}\ldots a_0\ldots a_{k-1}\]
allen Bedingungen des Satzes S. 124 genügt, somit durch Hinzunahme der Kante \(a_k=A_kA_{-k+1}\) zu einem \(n\)-Eck mit maximalem \(\vartheta\) ergänzt wird.

Es mögen nun noch einige Angaben folgen, die wir nicht in allen Einzelheiten näher begründen, die sich aber aus dem Vorhergehenden leicht ergeben. Zunächst läßt sich im Anschluß an die allgemeine Konstruktion des \(n=(2k)\)-Ecks mit maximalem \(\vartheta\) leicht der Nachweis führen, daß alle diese Polygone ein einziges Kontinuum bilden; d. h. daß man jedes in jedes andere stetig so überführen kann, daß es während der ganzen Bewegung stets ein \(n\)-Eck mit maximalem \(\vartheta\) bleibt. Und das ist es eigentlich, was wir oben im Sinne hatten, wenn wir allen diesen \(n\)-Ecken dieselbe Struktur zusprachen. Im übrigen sind aber noch gewisse Verschiedenheiten \NFolio{23}{128}möglich. So ist z. B. die Reihenfolge der Punkte, in denen eine Kante von den übrigen geschnitten wird (für \(n\geq 8\)), nicht mehr vollständig bestimmt, wie z. B. die Kanten \(3\,4\) in den beiden Achtecken Fig. 12 und 13 zeigen.

\begin{center} \Fig{23-12}\qquad \Fig{23-13}\qquad \Fig{23-14} \end{center}

Auch die äußere Form der Figuren zeigt Verschiedenheiten; doch lassen sich hier auch mehrere für alle unsere \(n\)-Ecke gültige Merkmale aufstellen. Um dies näher auseinanderzusetzen, schicken wir einige allgemeine Bemerkungen voraus.

Durch ein Polygon \(P\) (s. das Siebeneck \(0\ldots 6\) Fig. 14) wird die Ebene in eine Anzahl von Gebieten zerschnitten, von denen eines sich ins Unendliche erstreckt, die übrigen endlich sind. Läßt man das unendliche Gebiet fort, so bleibt ein Flächenstück übrig, dessen Perimeter wieder ein Polygon \(P'\) ist (in Fig. 14 das Polygon \(0\,1'\,2'\,2\,1\,3'\,3\,4'\,5'\,5\,6\)). Die Ecken von \(P'\) sind teils Ecken teils Doppelpunkte von \(P\), doch brauchen nicht alle Ecken oder Doppelpunkte von \(P\) Ecken von \(P'\) zu sein; sie können auch (wie Ecke \(4\) der Figur) ins Innere von \(P'\) fallen. Die Kanten von \(P'\) können sich nicht schneiden, wohl aber können zwei Ecken von \(P'\) zusammenfallen (s. die Ecken \(1', 5'\) der Figur). Unter den Ecken von \(P'\) können wir \emph{ein-} und \emph{ausspringende} unterscheiden. Doch nur bei denen, die \emph{Ecken} von \(P\) sind, können beide Arten vorkommen (Fig. 14); die \emph{Doppelpunkte} von \(P\) können nur einspringende Ecken von \(P'\) sein.

Wir betrachten jetzt den Fall, daß das Ausgangspolygon \(P\) ein \(n=(2k)\)-Eck mit maximalem \(\vartheta\) ist, und nehmen die früheren Bezeichnungen wieder auf. Die Seitenzahl des zugehörigen Polygons \(P'\) ist nicht völlig bestimmt, wie die beiden Achtecke Fig. 12 und 13 zeigen, von denen das erste für \(P'\) ein 19-, das zweite ein 17-Eck ergibt. Allgemein gilt aber folgendes: Sämtliche Ecken von \(P\) sind auch Ecken von \(P'\), und zwar ausspringende Ecken. Zwei benachbarte Ecken von \(P'\) können nicht beide Ecken von \(P\) sein. Vor allem aber gilt: \emph{Die zyklische Anordnung,} \NFolio{23}{129}\emph{in welcher die Ecken von \(P\) in \(P'\) erscheinen, ist völlig bestimmt.} Um diese Anordnung genau zu bezeichnen, machen wir noch die folgenden Angaben. Sind \(A_r, A_s\) zwei Ecken des \(n\)-Ecks \(P\), so gibt es unter den Geraden \(\bar{a}_i\), welche durch keine dieser Ecken gehen, im allgemeinen solche, die \(A_r\) und \(A_s\) voneinander trennen. \emph{Es gehören aber zu jeder Ecke \(A_r\) genau zwei Ecken, die von ihr durch keine Gerade \(\bar{a}_i\) getrennt werden.} Wenn \(A_r\) auf keiner der beiden ausgezeichneten Kanten liegt, so sind es die beiden Ecken, die (im Polygon \(P\)) zur konjugierten Ecke benachbart sind, also \(A_{-r}\) und \(A_{-r+2}\). Ist aber \(A_r\) auf einer ausgezeichneten Kante gelegen, also eine der Ecken \(A_0, A_1, A_k, A_{k+1}=A_{-k+1}\), so erhält man in dieser Weise nur eine der beiden gesuchten Ecken, da hier \(A_{-r}\) oder \(A_{-r+2}\) mit \(A_r\) selbst identisch ist. Die noch fehlende Ecke ergibt sich aus der Bemerkung, daß im Falle \(n\equiv 0\;\mathrm{mod}\;4\) das Eckenpaar \(A_0, A_{-k+1}\) durch keine Gerade \(\bar{a}_i\) getrennt wird, ebenso das Paar \(A_1, A_k\); während im Falle \(n\equiv 2\;\mathrm{mod}\;4\) dasselbe von den Paaren \(A_0, A_k\) und \(A_1, A_{-k+1}\) gilt. Verbindet man nun je zwei Ecken, die durch keine Gerade \(\bar{a}_i\) getrennt werden, so erhält man ein kontinuierliches \(n\)-Eck \(P''\) (in Fig. 13 gestrichelt), und die Folge, welche die Ecken in diesem haben, ist dieselbe, in welcher sie unter den Ecken von \(P'\) erscheinen. Die Kanten von \(P''\) verlaufen ganz im Außengebiet von \(P'\), und jede schneidet von diesem Gebiet ein konvexes Polygon ab. Das Polygon \(P''\) braucht nicht konvex zu sein (Fig. 13), aber es ist frei von Doppelpunkten. Das zeigt man leicht, indem man sich die Ebene durch die Geraden \(\bar{a}_i\) zerstückt denkt. Jede Kante von \(P''\) verläuft dann ganz in einem der so erhaltenen Gebiete, aber jede in einem andern.

Breslau, den 24. Oktober 1919.

\begin{center} (Eingegangen am 21. September 1922.) \end{center}

\clearpage\endgroup
\begingroup\renewcommand{\Here}{en}\renewcommand{\Other}{de}\renewcommand{\HereName}{English}\renewcommand{\OtherName}{German}
\bookmark[dest=Steinitz-1894-1928-en-1,level=0]{English AI translations}
\setcounter{footnote}{0}\selectlanguage{english}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{1}{1894}{\texorpdfstring{On the Construction of the Configurations \(n_3\)}{On the Construction of the Configurations n₃}}
\PaperTitle{On the Construction of the Configurations \(n_3\).}\SourceLine{Inaugural-Dissertation, Breslau 1894}

\begin{center} Inaugural Dissertation\\ for the attainment of the degree of Doctor\\ approved by the\\ high philosophical faculty of the Royal University of Breslau\\ to be publicly defended\\ together with the appended theses\\ on Saturday, 17 March 1894\\ in the music hall of the University\\ by\\ Ernst Steinitz\\ of Breslau.\\ Opponents:\\ Mr. Hans Räck, cand. phil.\\ Mr. Reinhold Pyrkosch, stud. phil.\\ Breslau, 1894.\\ Printed by Dr. R. Galle, Schuhbrücke No. 42. \end{center}

\begin{center} To his highly revered teacher\\[0.5em] {\Large Professor Dr. Rosanes}\\[0.6em] dedicated \end{center}

\begin{flushright} by the author. \end{flushright}

\NFolio{1}{5}The construction of the configurations \(n_3\) has hitherto been treated in detail only for special cases. That in general it leads to a problem of the second degree, thus for instance to the problem of determining the double elements of two incident point-rows, was recognized by Martinetti, who also gave an indication of the path leading to this.\footnote{Martinetti. ``Sulle configurazione\Sic{1-1} piane \(\mu_3\)''. Section 3. Annali di matematica pura ed applicata. Series II, vol. 15.} This subject is nevertheless interesting enough to deserve a more detailed treatment. Such a treatment is to be given in what follows.

Methods for the linear construction of the Cff. \(n_3\) are then to be joined to this. Schroeter\footnote{Schroeter. ``Über lineare Construktionen zur Herstellung der Configurationen \(n_3\)'' and ``Über die Bildungsweise und geometrische Construktion der \Example{12}Configurationen \(10_3\)''. Nachrichten der Königl. Gesellschaft der Wissenschaften zu Göttingen. 1888 and 1889.} first gave such a procedure for a special class of Cff.; it can also be applied to many other Cff. We shall see that a linear construction is possible for most Cff. \(n_3\). The methods of construction that we shall give are admittedly not always executable, but they fail in only a few cases.

\paragraph{\S 1.} Definition: A plane configuration \(n_3\) (Cf.~\(n_3\)) is a plane geometrical figure consisting of \(n\) lines and \(n\) points, which have such a position with respect to \NFolio{1}{6}one another that each line contains 3 points and through each point pass 3 lines.

We denote the points of the Cf. by \(n\) signs, for example the digits \(1,2,\ldots,n\), and write these digits in \(n\) columns, each of which is to represent one line of the Cf., by containing the three digits that denote the points lying on the line. In this way we arrive at a schematic representation of the Cf. Each Cf. can be denoted in many ways. Apart from the fact that it is immaterial how we arrange the columns of the schema and how we arrange the elements (digits) within each individual column, the order in which we denote the points of the Cf. by the digits \(1,2,\ldots,n\) is also arbitrary; we shall therefore regard two Cff. as equal if the schema of the one passes into that of the other by a substitution of the signs \(1,2,\ldots,n\).

From the definition of the Cff.~\(n_3\) the following properties for their notation result:
\Li{1.}{Every column contains 3 elements.}
\Li{2.}{Every element occurs in 3 columns.}
\Li{3.}{A column may not contain one and the same element more than once.}
\Li{4.}{Two columns may not agree in more than one element.}

Every grouping of \(n\) elements in \(n\) columns which has these four properties shall be called the schema of a Cf.~\(n_3\) or, when no misunderstanding is possible, simply a Cf.~\(n_3\); the elements shall also be called Cf.-points, the columns Cf.-lines, even if the schema does not owe its origin to a geometrical Cf. Conversely, starting from any such schema, we shall now investigate how geometrical Cff. corresponding to the given schema can be produced.

\paragraph{\S 2.} A property that belongs not only to the Cff.~\(n_3\), but to all \NFolio{1}{7}Cff.~\(n_\mu\),\footnote{By a Cf.~\(n_\mu\) we here understand a grouping of \(n\) elements in \(n\) columns, in which each column (line) contains \(\mu\) elements (points), each element occurs in \(\mu\) columns, and which also satisfies the third and fourth of the conditions set up for the Cff.~\(n_3\).} helps us to a construction valid for all these Cff.; we shall therefore prove the existence of this property in general for the Cff.~\(n_\mu\).

Theorem: In the schema of every Cf.~\(n_\mu\) the elements can be arranged within the columns in such a way that each horizontal row\footnote{We imagine that the columns of the Cf. are written next to one another in such a way that next to the \(k\)th element of an arbitrary column there stands the \(k\)th element of the next following one.} contains each of the elements \(1,2,\ldots,n\) once (and thus also only once).

To prove this theorem we first show that one can assign the points and lines of the Cf. to one another in such a way that in each case a point and a line passing through it correspond to one another. Suppose that we have already carried out such an assignment with a number of points and lines. We shall denote the complex of these lines by \(A\), that of the points by \(\mathfrak A\), furthermore the complex of the remaining lines by \(B\), and that of the remaining points by \(\mathfrak B\). Then to each point of \(\mathfrak A\) there corresponds a line of \(A\) passing through it, and our task will clearly consist in extending the complex \(A\) so that it comprises all lines of the Cf. Then the complex \(\mathfrak A\) will contain all points of the Cf., and the complexes \(B\) and \(\mathfrak B\) will disappear.

If a line \(b\) of \(B\) contains a point \(\mathfrak b\) of \(\mathfrak B\), then we can assign \(b\) and \(\mathfrak b\) to one another. In this way the point \(\mathfrak b\) passes from \(\mathfrak B\) to \(\mathfrak A\), and the line \(b\) from \(B\) to \(A\). This procedure is not applicable if all lines of \(B\) contain only points of \(\mathfrak A\).

In this case we denote all points of \(\mathfrak A\) that are contained on a line of \(B\) by \(\mathfrak a_0\) \NFolio{1}{8}(and, if a distinction is necessary, with an appended second index), the corresponding lines, which must all be contained in \(A\), by \(a_0\); the points of the complex \(\mathfrak A\) contained on these lines which do not occur among the points \(\mathfrak a_0\) by \(\mathfrak a_1\), the corresponding lines by \(a_1\); the points of \(\mathfrak A\) contained in these lines which are not among the points \(\mathfrak a_0\) and \(\mathfrak a_1\) by \(\mathfrak a_2\), the corresponding lines by \(a_2\), and so on. Since \(n\) is finite, we must in this way finally arrive at points \(\mathfrak a_k\) whose corresponding lines \(a_k\) contain only such points of \(\mathfrak A\) as already all occur among the points \(\mathfrak a_0,\mathfrak a_1,\ldots,\mathfrak a_k\). We now divide the complex \(\mathfrak A\) into two complexes \(\mathfrak A^0\) and \(\mathfrak A'\), the first of which contains all points \(\mathfrak a_0,\ldots,\mathfrak a_k\), while the other is made up of the remaining points of \(\mathfrak A\). If the lines corresponding to the points of \(\mathfrak A^0\) are assigned to a complex \(A^0\), and the lines corresponding to the points of \(\mathfrak A'\) to a complex \(A'\), then \(A^0\) and \(A'\) together form the complex \(A\).

Suppose that a line of the complex \(A^0\), for example \(a'_i\) \((i\leq k)\), contains a point of the complex \(\mathfrak B\), for example \(\mathfrak b'\). If \(\mathfrak a'_i\) is the point corresponding to \(a'_i\), then it is contained in at least one of the lines \(a_{i-1}\). Let \(a'_{i-1}\) be such a line, \(\mathfrak a'_{i-1}\) the point corresponding to it. Then \(\mathfrak a'_{i-1}\) is contained in at least one of the lines \(a_{i-2}\); let \(a'_{i-2}\) be such a line. Continuing in this way, we arrive at a sequence of points and lines
\[ \mathfrak b'\ a'_i\ \mathfrak a'_i\ a'_{i-1}\ \mathfrak a'_{i-1}\ \cdots\ a'_1\ \mathfrak a'_1\ a'_0\ \mathfrak a'_0\ b', \]
whose last member \(b'\) is one of the lines of the complex \(B\) containing the point \(\mathfrak a'_0\). This sequence has the following properties. Each point, with the exception of \(\mathfrak b'\), is assigned to the preceding line and lies on that line. But each point also lies on the following line. We can therefore change the assignment in such a way that we let each point correspond to the following line. The points which previously belonged to \NFolio{1}{9}the complex \(\mathfrak A\) remain in it, and likewise all the lines that were previously in the complex \(A\) remain there. In addition, however, the point \(\mathfrak b'\), to which the line \(a'_i\) is now assigned, passes from \(\mathfrak B\) to \(\mathfrak A\), and the line \(b'\), to which the point \(\mathfrak a'_0\) belongs, passes from \(B\) to \(A\).

It remains only to examine the case in which no line of the complex \(A^0\) contains a point of the complex \(\mathfrak B\). Then the points of the complex \(\mathfrak B\), since they are also contained in no line of \(B\), can occur only in the lines of the complex \(A'\). But this is likewise impossible. For the points of the complex \(\mathfrak A'\), as follows immediately from their definition, occur neither on the lines of \(B\) nor on those of \(A^0\), and hence are confined to the lines of \(A'\) alone. Since \(\mathfrak A'\) contains just as many points as \(A'\) contains lines, while each point occurs \(\mu\) times in the Cf. and each line contains \(\mu\) points, it follows that the lines of \(A'\) contain only the points of \(\mathfrak A'\). Thus the complex \(\mathfrak B\), and likewise the complex \(B\), is no longer present at all; the desired assignment of the lines and points has therefore already been reached.

We now put, in each of the columns denoting the lines of the Cf., that element in the first position which denotes the point corresponding to the line in question. Then the first horizontal row of the Cf.-schema will contain each element once. The schema remaining after removal of this row plainly denotes a Cf.~\(n_{\mu-1}\), for which the theorem proved in general for Cff. \(n_\mu\) must likewise hold. We can therefore arrange the elements within the columns of the schema in such a way that the first horizontal row of this schema — the second of the original — contains each element once. It is immediately seen that the elements of the still remaining horizontal rows, which always form a Cf., can be arranged so that each of \NFolio{1}{10}these rows also contains each element once. This completely proves the theorem stated above.

We shall apply the method given above to the
\[ \text{Cf.}\ 20_3\quad \begin{array}{rrrrrrrrrrrrrrrrrrrr} 1&1&1&2&2&2&3&3&4&4&5&5&6&6&6&8&9&11&11&12\\ 3&4&8&9&11&15&5&15&7&12&7&10&7&8&14&12&17&15&16&13\\ 10&9&17&16&14&18&13&19&13&16&14&18&20&10&19&19&20&20&17&18 \end{array} \]
If we assign to the lines
\[ \begin{array}{rrrrrrrrrrrrrrr} 1&2&2&3&3&4&4&5&5&6&6&6&9&11&12\\ 8&9&15&5&15&7&12&7&10&7&8&14&17&15&13\\ 17&16&18&13&19&13&16&14&18&20&10&19&20&20&18 \end{array} \]
of this Cf. respectively the points
\[ \begin{array}{rrrrrrrrrrrrrrr} 1&9&2&3&19&4&16&5&10&7&8&14&17&11&12 \end{array} \]
then these lines form the complex \(A\), the corresponding points the complex \(\mathfrak A\). The complex \(B\) consists of the lines
\[ \begin{array}{rrrrr} 1&1&2&8&11\\ 3&4&11&12&16\\ 10&9&14&19&17, \end{array} \]
the complex \(\mathfrak B\) of the points
\[ 6\quad 13\quad 15\quad 18\quad 20. \]
All points lying on the lines of \(B\) belong to \(\mathfrak A\); these are the points \(\mathfrak a_0\). By the points \(\mathfrak a_1\) the points 5 and 7 are now to be understood.

The points belonging to \(\mathfrak B\)
\[ 13\quad 18\quad 15\quad 6 \]
lie respectively on the lines, to be denoted by \(a_0\),
\[ \begin{array}{rrrr} 4&2&11&6\\ 7&5\Sic{1-3}&15&8\\ 13&18&20&10. \end{array} \]
If we assign them to these lines and in return let there correspond to the points
\[ 4\quad 2\quad 11\quad 8 \]
the lines
\[ \begin{array}{rrrr} 1&2&11&8\\ 4&11&16&12\\ 9&14&17&19 \end{array} \]
\NFolio{1}{11}then \(B\) contains only the line \(\Col{1}{3}{10}\) and \(\mathfrak B\) only the point 20. Furthermore there are to be denoted by
\[ \begin{array}{lll} \mathfrak a_0&\text{the points}&1\quad 3\quad 10\quad\text{by}\\ \mathfrak a_1&\text{the points}&5\quad 8\quad 13\quad 17\quad 18\quad\text{by}\\ \mathfrak a_2&\text{the points}&2\quad 4\quad 7\quad 9\quad 12\quad 14\quad 15\quad 19\quad\text{by}\\ \mathfrak a_3&\text{the points}&6\quad 11\quad 16. \end{array} \]

\[ \begin{array}{l} \text{Point 20 lies on the line belonging to point 17:}\ \Col{9}{17}{20}\\[1.6em] \text{Point 17 lies on the line belonging to point 1:}\ \Col{1}{8}{17}\\[1.6em] \text{Point 1 lies on the line belonging to }B\text{:}\ \Col{1}{3}{10} \end{array} \]
If we now assign to the points
\[ 20\quad 17\quad 1 \]
the lines
\[ \begin{array}{rrr} 9&1&1\\ 17&8&3\\ 20&17&10 \end{array} \]
the desired assignment is completely carried out.

If now we put in the first place in each column that element which denotes the point assigned to the line in question, and then omit the first horizontal row of the schema, there result 3 polygons:
\[ 1\;\;9\;\;17\;\;16\;\;2\;\;15\;\;3\;\;10\;\;8;\quad 4\;\;7\;\;14\;\;11\;\;20\;\;6\;\;19\;\;12;\quad 5\;\;13\;\;18, \]
which make up the Cf.

From this decomposition of the Cf. further decompositions are easily derived. Namely, if we arrange also the second and third horizontal rows so that each contains all elements — and, if one regards as\NFolio{1}{12} equal such arrangements as can be transformed into one another by interchange of columns and horizontal rows, this is possible in four ways —, then, after omission of the second or third horizontal row, new representations of the Cf. as a cycle of polygons result. The four essentially different possible arrangements are
\[ \begin{array}{rrrrrrrrrrrrrrrrrrrr} \multicolumn{20}{c}{\text{I.}}\\ 4&20&11&9&18&19&1&6&17&13&5&2&15&7&14&8&16&3&12&10\\ 1&9&17&16&2&15&3&10&8&4&7&14&11&20&6&19&12&5&13&18\\ 9&17&16&2&15&3&10&8&1&7&14&11&20&6&19&12&4&13&18&5\\[0.7em] \multicolumn{20}{c}{\text{II.}}\\ 4&20&11&9&18&19&1&6&17&16&8&14&7&15&2&5&13&3&12&10\\ 1&9&17&16&2&15&3&10&8&4&12&19&6&20&11&14&7&5&13&18\\ 9&17&16&2&15&3&10&8&1&12&19&6&20&11&14&7&4&13&18&5\\[0.7em] \multicolumn{20}{c}{\text{III.}}\\ 4&20&11&9&18&19&1&6&17&16&8&14&7&15&2&5&13&10&12&3\\ 1&9&17&16&2&15&3&10&8&4&12&19&6&20&11&14&7&5&18&13\\ 9&17&16&2&15&3&10&8&1&12&19&6&20&11&14&7&4&18&13&5\\[0.7em] \multicolumn{20}{c}{\text{IV.}}\\ 4&20&11&9&18&19&1&6&17&13&5&2&15&7&14&8&16&10&12&3\\ 1&9&17&16&2&15&3&10&8&4&7&14&11&20&6&19&12&5&18&13\\ 9&17&16&2&15&3&10&8&1&7&14&11&20&6&19&12&4&18&13&5 \end{array}. \]

If in these schemata we omit, in order, first the second and then the third horizontal row, we obtain the following 8 new decompositions of the Cf. into polygons:
\[ \begin{array}{rl} 1)&1\;\;10\;\;5\;\;14\;\;19\;\;3\;\;13\;\;7\;\;6\;\;8\;\;12\;\;18\;\;15\;\;20\;\;17;\quad 2\;\;11\;\;16\;\;4\;\;9.\\ 2)&1\;\;3\;\;5\;\;7\;\;20\;\;9\;\;16\;\;12\;\;13\;\;4;\quad 2\;\;14\;\;6\;\;10\;\;18;\quad 8\;\;19\;\;5\Sic{1-5}\;\;11\;\;17.\\ 3)&1\;\;10\;\;5\;\;7\;\;20\;\;17;\quad 2\;\;14\;\;6\;\;8\;\;19\;\;3\;\;13\;\;4\;\;9;\quad 11\;\;16\;\;12\;\;18\;\;15.\\ 4)&1\;\;3\;\;5\;\;14\;\;19\;\;15\;\;20\;\;9\;\;16\;\;4;\quad 2\;\;11\;\;17\;\;8\;\;12\;\;13\;\;7\;\;6\;\;10\;\;18.\\ 5)&1\;\;10\;\;18\;\;15\;\;11\;\;16\;\;12\;\;13\;\;4\;\;9\;\;2\;\;14\;\;6\;\;8\;\;19\;\;3\;\;5\;\;7\;\;20\;\;17.\\ 6)&1\;\;3\;\;13\;\;7\;\;6\;\;10\;\;5\;\;14\;\;19\;\;15\;\;20\;\;9\;\;16\;\;4;\quad 2\;\;11\;\;17\;\;8\;\;12\;\;18.\\ 7)&1\;\;10\;\;18\;\;15\;\;20\;\;17;\quad 2\;\;11\;\;16\;\;4\;\;9;\quad 3\;\;5\;\;14\;\;19;\quad 6\Sic{1-6}\;\;12\;\;13\;\;7.\\ 8)&1\;\;3\;\;13\;\;4;\quad 2\;\;14\;\;6\;\;10\;\;5\;\;7\;\;20\;\;9\;\;16\;\;12\;\;18;\quad 8\;\;19\;\;15\;\;11\;\;17. \end{array} \]

Further ones can be derived from these in the same way.

\paragraph{\S 3.} \NFolio{1}{13}The proof just given is valid in general and also includes the case in which the Cf.~\(n_\mu\) decomposes into several Cff. The latter case occurs, for example, whenever the complex \(A'\) vanishes.

If we omit \(\nu\) horizontal rows from the Cf.~\(n_\mu\), there remains a Cf.~\(n_{\mu-\nu}\), which of course may itself decompose. For \(\nu=\mu-2\) we obtain a polygon or a cycle of polygons, each side of which still contains \(\mu-2\) further points of the Cf., while through each vertex there still pass \(\mu-2\) lines. We see from this that every Cf.~\(n_\mu\) can be traversed in several closed paths in such a way that every line occurs once as a side and every point once as a vertex.

If the given Cf.~\(n_\mu\) decomposes, then every Cf.~\(n_\nu\) \((\nu<\mu)\) contained in it must also decompose. But the converse of this assertion is not true. A Cf.~\(n_\mu\) can be completely connected, so that one can pass from each of its points to every other point by proceeding along Cf.-lines, and yet it may happen that every Cf.~\(n_{\mu-1}\) contained in it decomposes. Such cases already occur among the Cff.~\(n_3\). Thus not every connected Cf.~\(n_3\) can be traversed in a single closed path; rather, for every prescribed number \(k\), one can form Cff.~\(n_3\) which do not decompose and which nevertheless cannot be traversed in fewer than \(k\) paths.

\paragraph{\S 4.} For the following investigations, in which we shall deal only with the Cff.~\(n_3\), assume that these do not decompose.

If in the schema of a Cf.~\(n_3\) the elements are arranged so that each horizontal row contains every element, then this property is preserved when we interchange the horizontal rows; after this interchange the schema also denotes the same Cf. as before. We now put an arbitrarily chosen horizontal row in first place; the other two denote a number of polygons. To make this still clearer, we make the following arrangement of the columns, while keeping the order of the elements \NFolio{1}{14}within the columns unchanged. We choose an arbitrary column as the first and then determine the following columns in such a way that every second element of a column is identical with the third element of the preceding column. This procedure can be continued until we arrive at a column whose third element is identical with the second element of the column first chosen. We call the totality of the columns or lines obtained in this way a complex of the Cf. If the complex does not yet include all columns of the Cf., we pass to the formation of a second one, again taking an arbitrary column from among the remaining columns and determining each following one in the same way as in forming the first complex. If the Cf. is not exhausted by this second complex, we form a third, a fourth, and so on. That such a formation is possible follows at once from the fact that each horizontal row of the schema contains each element once. If we omit the first horizontal row of the Cf., there remains from each complex a polygon; the second and likewise the third horizontal row of the complex give at the same time the order in which the vertices of the polygon follow one another. This property is preserved when the columns of a complex are cyclically permuted with one another; any other permutation is inadmissible.

We now arrange the complexes, whose number is \(k\), in the following way. We first choose an arbitrary complex to be the last one; call it \(C_k\), call its first horizontal row \(R_k\), and call the polygon represented by the other two rows \(P_k\). If the Cf. consists of more than this complex, not all elements of \(P_k\) can be contained in \(R_k\); at least one of them must occur in the first row of another complex. Otherwise the complex \(C_k\) would by itself already form a Cf. We put such a complex in the next-to-last position and make a cyclic permutation of its columns in such a way that the first \NFolio{1}{15}element of the last column belongs to the elements contained in \(P_k\). Let the complex so determined be called \(C_{k-1}\); let \(R_{k-1}\) be its first horizontal row, and \(P_{k-1}\) the polygon of the Cf. contained in it. If \(k>2\), not all points of \(P_{k-1}\) and \(P_k\) can be represented in the rows \(R_{k-1}\) and \(R_k\); rather, at least one of them must occur in the first row of another complex. We choose such a complex as the third from last, \(C_{k-2}\), and by cyclic permutation of its columns arrange that the element of \(P_{k-1}\) or \(P_k\) contained in \(R_{k-2}\) becomes the first element of the last column of \(C_{k-2}\). It is clear how this procedure is to be continued, and that by it we arrive at a sequence of complexes \(C_1,C_2,\ldots,C_k\), with first horizontal rows \(R_1,R_2,\ldots,R_k\) and polygons \(P_1,P_2,\ldots,P_k\), having the following property: the last point of the row \(R_i\) \((i<k)\), as a point of the second and third rows, first occurs in one of the following polygons \(P_{i+1},\ldots,P_k\).

\paragraph{\S 5.} After the columns of the Cf. have been arranged in this way, we replace the elements of the first horizontal row of the schema, in their order, by the signs \(\mathfrak r_1,\mathfrak r_2,\ldots,\mathfrak r_n\), and those of the second row by the signs \(\mathfrak p_1,\mathfrak p_2,\ldots,\mathfrak p_n\). Each element of the third row is to be replaced by the sign that was introduced for the same element in the second row. Further, by \(r_i\) \((i=1,2,\ldots,n)\) we denote the column whose first element is \(\mathfrak r_i\), and by \(p_i\) the column whose first element denotes the point that is also represented by the sign \(\mathfrak p_i\). We shall use the notation introduced for the elements and columns also for the points and lines themselves. Thus every point and every line of the Cf. receives two names in this way. If \(\alpha_i\) \((i=1,2,\ldots,k)\) is the number of lines belonging to the complex \(C_i\), then we have the following schema of the Cf.: \NFolio{1}{16}\[ \begin{array}{c} \text{Cf.}\ n_3\\[0.4em] \begin{array}{cccccccc} \mathfrak r_1&\mathfrak r_2&\cdots&\mathfrak r_{\alpha_1-1}&\mathfrak r_{\alpha_1}&\mathfrak r_{\alpha_1+1}&\cdots&\mathfrak r_{\alpha_1+\alpha_2}\\ \mathfrak p_1&\mathfrak p_2&\cdots&\mathfrak p_{\alpha_1-1}&\mathfrak p_{\alpha_1}&\mathfrak p_{\alpha_1+1}&\cdots&\mathfrak p_{\alpha_1+\alpha_2}\\ \mathfrak p_2&\mathfrak p_3&\cdots&\mathfrak p_{\alpha_1}&\mathfrak p_1&\mathfrak p_{\alpha_1+2}&\cdots&\mathfrak p_{\alpha_1+1} \end{array}\\ \cdots\cdots\cdots\cdots\cdots\cdots\\ \cdots\cdots\cdots\cdots\cdots\cdots\\ \cdots\cdots\cdots\cdots\cdots\cdots\\[0.3em] \begin{array}{cccccc} \mathfrak r_{n-\alpha_k-\alpha_{k-1}+1}&\cdots&\mathfrak r_{n-\alpha_k}&\mathfrak r_{n-\alpha_k+1}&\cdots&\mathfrak r_n\\ \mathfrak p_{n-\alpha_k-\alpha_{k+1}+1}\Sic{1-8}&\cdots&\mathfrak p_{n-\alpha_k}&\mathfrak p_{n-\alpha_k+1}&\cdots&\mathfrak p_n\\ \mathfrak p_{n-\alpha_k-\alpha_{k+1}+2}\Sic{1-8}&\cdots&\mathfrak p_{n-\alpha_k-\alpha_{k-1}+1}&\mathfrak p_{n-\alpha_k+2}&\cdots&\mathfrak p_{n-\alpha_k+1} \end{array} \end{array}. \]

We now fix the following normal order for the points and lines of the Cf.:
\[ \mathfrak p_1\ r_1\ \mathfrak p_2\ r_2\ \cdots\ \mathfrak p_{n-1}\ r_{n-1}\ \mathfrak p_n\ r_n. \]
This order is always meant when, of two elements (points, lines) of the Cf., one is said to precede or follow the other. Expressions such as ``the first point'', ``the last line of a polygon'', and similar ones are thereby also made intelligible.

\paragraph{\S 6.} One may regard the Cf.~\(n_3\) as a grouping of \(n\) lines \(r_1,r_2,\ldots,r_n\) \((p_1,p_2,\ldots,p_n)\) and \(n\) points \(\mathfrak p_1,\mathfrak p_2,\ldots,\mathfrak p_n\) \((\mathfrak r_1,\mathfrak r_2,\ldots,\mathfrak r_n)\), which arises by subjecting these elements, initially thought of as arbitrary, successively to \(3n\) conditions (not always independent), imagining that \(n\) lines and \(n\) points in the plane are moved so that they assume the position corresponding to the Cf. We first try to construct a figure in which only \(3n-1\) of the \(3n\) conditions are satisfied: for the time being we dispense with the requirement that the line \(r_n\) contain the point \(\mathfrak r_n\). Notice that the omitted condition is distinguished in no way from the others. For since we placed an arbitrary complex last, and since any cyclic permutation could be made with the lines of that complex, every \NFolio{1}{17}line of the Cf. can occupy the last position; \(r_n\) is therefore an arbitrary line of the Cf. Since, furthermore, the horizontal rows of the schema could be arbitrarily interchanged, \(\mathfrak r_n\) is an arbitrary point of the line \(r_n\).

We now construct the figure in question by determining the points and lines in the normal order
\[ \mathfrak p_1\ r_1\ \mathfrak p_2\ r_2\ \cdots\ \mathfrak p_n\ r_n \]
and by ensuring that the remaining \(3n-1\) conditions of the Cf. are satisfied. That this is possible is easily seen. Suppose that we have already constructed the elements
\[ \mathfrak p_1\ r_1\ \mathfrak p_2\ r_2\ \cdots\ \mathfrak p_i\ r_i \]
The point \(\mathfrak p_{i+1}\) is now to be determined. We distinguish two cases.

1. If \(\mathfrak p_{i+1}\) is not the first point of one of the polygons \(P_1,\ldots,P_k\), then the Cf. prescribes that the point is to lie on the lines \(r_i,r_{i+1},p_{i+1}\). Of these lines \(r_{i+1}\) has not yet been constructed, whereas \(r_i\) has; for \(p_{i+1}\) both cases are possible. Therefore, according as \(p_{i+1}\) belongs to the already constructed lines or not, the point \(\mathfrak p_{i+1}\) is to be placed at the intersection of the lines \(p_{i+1}\) and \(r_i\), or is to be taken as an arbitrary point of \(r_i\).

2. If \(\mathfrak p_{i+1}\) is the first point of a polygon, and \(\mathfrak p_j\) the last point of the same polygon, then \(\mathfrak p_{i+1}\) must lie on the lines \(r_{i+1},r_j,p_{i+1}\), of which at most \(p_{i+1}\) has already been constructed. According as this is the case or not, \(\mathfrak p_{i+1}\) is to be taken arbitrarily on the line \(p_{i+1}\), or arbitrarily altogether.

In constructing the following line \(r_{i+1}\) there are likewise two cases to distinguish.

1. If \(r_{i+1}\) is not the last line of a polygon, then the points \(\mathfrak p_{i+1},\mathfrak p_{i+2},\mathfrak r_{i+1}\) must lie on it. Of these, we have already determined the first but not yet the second. According as the point \(\mathfrak r_{i+1}\) belongs to the already constructed elements or not, \(r_{i+1}\) must be the joining \NFolio{1}{18}line of \(\mathfrak p_{i+1}\) and \(\mathfrak r_{i+1}\), or an arbitrary line through the former point.

2. If \(r_{i+1}\) is the last line of one of the polygons \(P_1,P_2,\ldots,P_{k-1}\), and \(r_h\) the first line of the same polygon, then \(r_{i+1}\) must contain the points \(\mathfrak p_h,\mathfrak r_{i+1},\mathfrak p_{i+1}\). The points \(\mathfrak p_h\) and \(\mathfrak p_{i+1}\) have already been determined, but \(\mathfrak r_{i+1}\) has not; for in our arrangement of the Cf.-lines, the points which occur on the last line of a polygon, but not there as vertices of that polygon, must be vertices of one of the following polygons. Thus we have to construct \(r_{i+1}\) as the joining line of \(\mathfrak p_h\) and \(\mathfrak p_{i+1}\).

Finally, if \(\mathfrak p_m\) is the first point of the last polygon and we construct \(r_n\) as the joining line \(\mathfrak p_m\mathfrak p_n\), then the constructed figure satisfies \(3n-1\) conditions of the Cf.

\paragraph{\S 7.} In order also to satisfy the last condition of the Cf., we look in the sequence of elements
\[ \mathfrak p_1\ r_1\ \mathfrak p_2\ r_2\ \cdots\ \mathfrak p_n\ r_n \]
for the last element which, after construction of the preceding elements (and neglecting the last Cf.-condition), is still not completely determined, and we try to choose this element so that the last condition will also be fulfilled when we complete the construction of the Cf. by the method described in § 6. It is clear that the element sought belongs to the last polygon (as vertex or side); for the first point of this polygon, \(\mathfrak p_m\), is not yet completely determined by the preceding elements. The element sought may be partially determined by the preceding ones; that is, if it is a point, it may be constrained to lie on an already constructed line, or, if it is a line, this line may be constrained to pass through an already constructed point. But the case is also possible in which, after construction of the preceding elements, it is \NFolio{1}{19}still completely undetermined. This case, which, as follows from the discussion of § 6, can occur only when \(\mathfrak p_m\), the first point of the last polygon, is the element sought, can be avoided. For since the point \(\mathfrak r_{m-1}\) must be a vertex of the last polygon, one can, by a cyclic permutation of the vertices and sides of the latter, arrange that \(\mathfrak p_m \equiv \mathfrak r_{m-1}\). Then \(\mathfrak p_m\) lies on the already constructed line \(r_{m-1}\).

Let the element sought be a point \(\mathfrak p_i\), and \(i>m\). If, in the manner given in § 6, we construct the points and lines
\[ \mathfrak p_1\ r_1\ \mathfrak p_2\ r_2\ \cdots\ \mathfrak p_{i-1}\ r_{i-1}, \]
whose totality may be denoted by \(A\), while the remaining ones are to be collected under the sign \(B\), then one easily sees the following: The line \(p_i\) belongs to \(B\); for the point \(\mathfrak p_i\) lies on the lines \(r_{i-1}\) and \(p_i\), of which the first belongs to \(A\); it would therefore, contrary to the assumption, be completely determined if \(p_i\) also belonged to \(A\). If now
\[ p_i \equiv r_k,\quad \text{then}\quad \mathfrak p_i \equiv \mathfrak r_k \]
and \(k>i\). The elements
\[ \mathfrak r_i\ p_{i+1}\ \mathfrak r_{i+1}\ p_{i+2}\ \cdots\ p_n\ \mathfrak r_n \]
all belong to \(A\) with the exception of the point \(\mathfrak r_k\).

This is seen as follows: If a point \(\mathfrak r_j\) \((j\geq i)\) different from \(\mathfrak r_k\) belongs to \(B\), and if \(\mathfrak r_j\equiv \mathfrak p_l\), then \(l>i\) (\(l=i\) is not possible; for from \(\mathfrak p_l\equiv \mathfrak p_i\) it would follow that \(\mathfrak r_j\equiv \mathfrak r_k\)). Now if \(l>j\), then the line \(r_j\), which contains the points \(\mathfrak r_j,\mathfrak p_j,\mathfrak p_{j+1}\),\footnote{\(\mathfrak r_j\) cannot be \(\equiv \mathfrak r_n\); otherwise \(\mathfrak p_l\,(\equiv \mathfrak r_n)\), since it precedes the line \(p_l\,(\equiv r_n)\), would not be completely determined by the preceding elements, and would therefore either belong to \(A\) or be identical with \(\mathfrak p_i\), whereas the case \(\mathfrak p_i \equiv \mathfrak r_j\) was excluded.} would not yet be completely determined after construction of all preceding elements
\[ \mathfrak p_1\ r_1\ \cdots\ \mathfrak p_j \]
but this is not possible, \NFolio{1}{20}since \(\mathfrak p_i\) was to be the last such element and \(r_j\) follows \(\mathfrak p_i\). Thus only the possibility \(j>l>i\) remains. (\(j=l\) is not possible, because \(\mathfrak r_j\equiv \mathfrak p_l\) and \(\mathfrak p_j\) are to be distinct points of the line \(r_j\).) Since now \(r_j\) belongs to \(B\) and \(r_j\equiv p_l,\ j>l>i\), it follows that in the sequence of elements
\[ \mathfrak r_i\ p_{i+1}\ \mathfrak r_{i+1}\ p_{i+2}\ \cdots\ p_n\ \mathfrak r_n \]
there is contained, already before \(\mathfrak r_j\), an element different from \(\mathfrak r_k\) (namely \(p_l\)) which belongs to \(B\). In the same way, from the existence of a line contained in the sequence
\[ \mathfrak r_i\ p_{i+1}\ \cdots\ p_n\ \mathfrak r_n \]
and belonging to \(B\) we can infer the existence of a point of the same kind (different from \(\mathfrak r_k\)) which stands in this sequence before the line. Namely, if \(p_j\equiv r_l\) is the line in question, then through \(\mathfrak p_j\) pass the lines \(r_{j-1}, r_j, p_j\equiv r_l\). Since now \(p_j\equiv r_l\) is to be contained in the sequence
\[ \mathfrak r_i\ p_{i+1}\ \cdots\ p_n\ \mathfrak r_n \]
and is to belong to \(B\), we first obtain \(j>i,\ l\geq i\). Since the point \(\mathfrak p_j\) is to be determined after construction of the preceding elements (because \(j>i\)), the line \(p_j\equiv r_l\), on which it is to lie, must precede it (in the normal order). From this it follows that \(j>l\). From \(j>i\) it follows that \(\mathfrak p_j\) belongs to \(B\); from \(j>l\), that the point \(\mathfrak p_j\equiv \mathfrak r_l\) stands in the sequence of elements
\[ \mathfrak r_i\ p_{i+1}\ \cdots\ p_n\ \mathfrak r_n \]
before the line \(p_j\). Finally, \(\mathfrak r_l\) cannot be identical with \(\mathfrak r_k\); for from \(l=k\) it would follow that \(j=i\), whereas \(j>i\) must hold.

From this we see that every element which
\Li{1)}{belongs to the elements \(\mathfrak r_i\ p_{i+1}\ \cdots\ p_n\ \mathfrak r_n\),}
\Li{2)}{is different from \(\mathfrak r_k\),}
\Li{3)}{belongs to \(B\),}
\noindent must be preceded (in the order given under 1)) by an element which has the same three \NFolio{1}{21}properties. This leads to a contradiction, since the elements in question exist only in finite number.

If we now also take into account the last condition of the Cf., it follows from the foregoing that the elements
\[ r_n\ \mathfrak p_n\ r_{n-1}\ \mathfrak p_{n-1}\ \cdots\ \mathfrak p_{k+1} \]
can be determined in this order as joining lines and points of intersection of previously determined elements. Namely, we obtain:
\[ \mathfrak p_m\mathfrak r_n=r_n,\ (r_n,p_n)=\mathfrak p_n,\ \mathfrak p_n\mathfrak r_{n-1}=r_{n-1},\ (r_{n-1},p_{n-1})=\mathfrak p_{n-1},\ \ldots,\ (r_{k+1},p_{k+1})=\mathfrak p_{k+1}. \]

On the other hand, as soon as \(\mathfrak p_i\) has been taken on the line \(r_{i-1}\), we obtain:
\[ \mathfrak p_i\mathfrak r_i=r_i,\ (r_i,p_{i+1})=\mathfrak p_{i+1},\ \mathfrak p_{i+1}\mathfrak r_{i+1}=r_{i+1},\ \ldots,\ \mathfrak p_{k-1}\mathfrak r_{k-1}=r_{k-1},\ (r_{k-1},p_k)=\mathfrak p_k. \]

The Cf. still requires that the points \(\mathfrak r_k\equiv \mathfrak p_i,\ \mathfrak p_k,\ \mathfrak p_{k+1}\) (or \(\mathfrak r_n,\ \mathfrak p_n,\ \mathfrak p_m\), if \(k=n\)) lie on one line. If we first put the joining line
\[ \mathfrak p_{k+1}\mathfrak p_k=r_k,\quad\text{the point of intersection}\quad (r_k,r_{i-1})=\mathfrak p'_i, \]
then, as \(\mathfrak p_i\) runs along the line \(r_{i-1}\), the point \(\mathfrak p'_i\) describes a projective \Example{62}point-row on the same line. In order that all conditions of the Cf. be satisfied, we must have \(\mathfrak p'_i\equiv \mathfrak p_i\). We thus arrive at the problem of finding the \Example{17}double elements of two incident point-rows. As is well known, there are two such elements, whose determination in general requires a quadratic construction.

In quite a similar way one disposes of the cases in which \(\mathfrak p_i\) is identical with \(\mathfrak p_m\), or in which the last element not yet completely determined by the preceding elements is a line. These cases therefore need not be discussed.

\MidHead{Linear Constructions.}

\paragraph{\S 8.} We have seen that the construction of every Cf.~\(n_3\) can be accomplished by a number of linear operations and a single quadratic one. In special \NFolio{1}{22}cases, however, the problem of finding the double elements of two incident point-rows or \Example{71}pencils of rays reduces to linear constructions; we are then able to construct the Cf.~\(n_3\) in full generality linearly. Also, when the procedure given in §§ 6--7 makes a quadratic construction unavoidable, it is not excluded that another procedure may require only linear operations.

If a general linear construction of the Cf. is not possible, it is nevertheless possible in most cases to produce certain kinds of the desired Cf. by linear construction. Such constructions were first given by Schroeter for those Cff. which may be regarded as polygons in which the first, second, and fourth vertices always lie on a line. Schroeter's procedure is applicable also to many other Cff., and was used by Schroeter himself to produce those Cff.~\(10_3\) for which no general linear construction succeeded. In what follows, without making any special assumption on the Cff. to be treated, a procedure is to be given by which one arrives at a linear production of them. For each Cf. to which we wish to apply this procedure, a special investigation is, however, still necessary, since in certain cases the procedure becomes illusory.

\paragraph{\S 9.} In order to arrive at a general construction of the Cff.~\(n_3\), we looked in the sequence of their elements
\[ \mathfrak p_1\ r_1\ \mathfrak p_2\ r_2\ \cdots\ \mathfrak p_n\ r_n \]
for an element which was not yet completely determined by the preceding ones, but which together with them determined the following elements. The element sought is either a point \(\mathfrak p_i\) or a line \(r_i\); for the time being we shall not distinguish these two cases and shall denote the element by \(\varepsilon_i\). The case which we earlier avoided, namely that after construction of the preceding elements \(\varepsilon_i\) is still completely undetermined, is favorable for our present purpose, but we shall \NFolio{1}{23}temporarily exclude it, since after the consideration of the remaining cases it can easily be dealt with.

We now look among the elements preceding \(\varepsilon_i\) for one which is not yet completely determined by its predecessors, but after whose construction the following elements up to \(\varepsilon_i\) (excluding \(\varepsilon_i\) itself) are uniquely determined. It is clear that exactly one such element must always exist; we shall call it \(\varepsilon_h\), and express by the number \(h\) that it is identical with \(\mathfrak p_h\) or \(r_h\). After the construction of the preceding elements, \(\varepsilon_h\) may still be completely undetermined. For the moment we also exclude this case from consideration, since it too will later be readily disposed of.

The element \(\varepsilon_i\) always belongs to the last polygon; the element \(\varepsilon_h\) belongs either to the last or to the next-to-last. If it belongs to the next-to-last, then \(\varepsilon_i\) must be the first point of the last polygon. This property remains true for the Cf. even if we cyclically permute the lines of the last complex. We shall again make such a cyclic permutation that \(\mathfrak p_m\), the first point of the last polygon, becomes identical with \(\mathfrak r_{m-1}\).

We now construct, by the procedure given in § 6, the elements which precede \(\varepsilon_h\), and we shall investigate whether and how it is then still possible to finish the Cf. using the ruler alone. We denote the totality of the elements which precede \(\varepsilon_h\):
\[ \mathfrak p_1\ r_1\ \mathfrak p_2\ r_2\ \cdots\ \mathfrak p_{h-1}\ r_{h-1}\ (\mathfrak p^h)\Sic{1-11} \]
by \(A\), that of the remaining ones
\[ (\mathfrak p_h)\ r_h\ \mathfrak p_{h+1}\ r_{h+1}\ \cdots\ \mathfrak p_n\ r_n \]
by \(B\).

According to our assumptions \(\varepsilon_h\) is incident with one and only one element of \(A\); the two other elements incident with \(\varepsilon_h\) therefore belong to \(B\). Of these two, one is always the element immediately following \(\varepsilon_h\) (\(\varepsilon_h\) cannot be the last line of the polygon \(P_{k-1}\)\NFolio{1}{24} , since that line is completely determined by the preceding elements); the other we shall denote by \(\eta^h\). Among the elements incident with \(\varepsilon_i\), one and only one must precede \(\varepsilon_i\); of the two others one immediately follows \(\varepsilon_i\), and the other we shall denote by \(\eta^i\).

The elements \(\varepsilon_h,\varepsilon_i,\eta^h,\eta^i\) occur in the sequence
\[ \mathfrak p_1\ r_1\ \mathfrak p_2\ r_2\ \cdots\ \mathfrak p_n\ r_n \]
either in the order
\[ \varepsilon_h\ \varepsilon_i\ \eta^h\ \eta^i \quad\text{(Case I.)} \]
or in the order
\[ \varepsilon_h\ \varepsilon_i\ \eta^i\ \eta^h \quad\text{(Case II.)} \]
or in the order
\[ \varepsilon_h\ \eta^h\ \varepsilon_i\ \eta^i \quad\text{(Case III.)}. \]

It will be shown that in cases I and II we can complete the Cf. linearly in arbitrarily many different ways, but that in case III no linear solution of the problem is possible.

The last line \(r_n\) contains the three points \(\mathfrak r_n,\mathfrak p_n,\mathfrak p_m\). It can happen that \(\mathfrak r_n\) is identical with one of the elements \(\varepsilon_h,\varepsilon_i\), and \(\mathfrak p_m\) with the other; then \(r_n\equiv \eta^h \equiv \eta^i\). Although the construction of the Cf. presents no difficulties in this case,\footnote{The case can be dealt with by the same considerations as Case II.} we shall nevertheless regard it as always avoided in what follows. It is to be shown that it is always possible to avoid it. We prove more generally that in all cases in which — with the present decomposition into complexes — the Cf. contains more than one complex, a mere change in the arrangement of the last complex can bring it about that \(\mathfrak r_n\) is different from \(\varepsilon_h\) and \(\varepsilon_i\) and hence, since the point \(\mathfrak p_s\) identical with \(\mathfrak r_n\) cannot be completely determined after construction of the preceding elements, belongs to \(A\). Indeed, if the number \(k\) of the \NFolio{1}{25}complexes is greater than 1, then at least one element of \(R_k\) — let it be denoted by \(\mathfrak r\equiv \mathfrak p\) — must be a vertex of one of the preceding polygons; otherwise \(C_k\) would by itself form a Cf. If \(\varepsilon_h\) belongs to the last polygon, then \(\mathfrak p\equiv \mathfrak r\) belongs to \(A\), and by cyclic permutation of the columns of \(C_k\) we can arrange that \(\mathfrak p\equiv \mathfrak r\) becomes the first point of the last line, so that this point belongs to \(A\). Such a permutation is not admissible when \(\varepsilon_h\) belongs to the next-to-last polygon, since in this case the arrangement of the columns of the last complex was to be made in such a way that \(\varepsilon_i\equiv \mathfrak p_m\) became identical with \(\mathfrak r_{m-1}\). In this case \(\mathfrak r_n\) cannot be identical with \(\varepsilon_i\) (since \(r_n\) contains the points \(\mathfrak r_n,\mathfrak p_n,\mathfrak p_m\equiv\varepsilon_i\)); thus only the case \(\mathfrak r_n\equiv\varepsilon_h\) remains to be dealt with. If this occurs, we need only interchange the second and third horizontal rows of \(C_k\) and reverse the order of the columns of this complex. Then as \(P_k\) we obtain the same polygon as before, only with the order of the elements reversed. If we now, by a cyclic permutation of the columns of the last complex, arrange that \(\varepsilon_i\equiv \mathfrak p_m\) becomes identical with \(\mathfrak r_{m-1}\), then the element now to be denoted by \(\varepsilon_h\) will be identical with the one previously so denoted, whereas the point now to be denoted by \(\mathfrak r_n\) will be different from the one previously so denoted. From this follows the distinctness of the elements \(\mathfrak r_n\) and \(\varepsilon_h\). Hence \(\mathfrak r_n\) belongs to \(A\).

\paragraph{\S 10.} The following considerations hold for all cases.

1. The elements \(\varepsilon_h,\varepsilon_i,\eta^h,\eta^i\) are always distinct from one another; of the elements \(\varepsilon_h\) and \(\eta^h\) one is a point and the other a line, and the same holds for the elements \(\varepsilon_i\) and \(\eta^i\).

2. Every element belonging to \(B\), different from \(\varepsilon_h,\varepsilon_i,\eta^h,\eta^i\), is incident with the immediately preceding element (apart from \(r_n\), also with the immediately following one) and with an element belonging to \(A\).

If \(\varepsilon\) is one of the elements in question, it is first clear that \(\varepsilon\) is incident with the immediately \NFolio{1}{26}preceding element. For this property is possessed by every element of the Cf. which is not the first point of a polygon. Among the elements belonging to \(B\), however, this case can concern only \(\varepsilon_h\) and \(\varepsilon_i\).

Since \(\varepsilon\) is to be completely determined by the preceding elements, it must be incident with two of those elements. We denote by \(\varepsilon'\) the first element, in the normal order, incident with \(\varepsilon\); between \(\varepsilon'\) and \(\varepsilon\) there thus lies another element incident with \(\varepsilon\), namely the one which immediately precedes \(\varepsilon\). The element \(\varepsilon'\) cannot be identical with any of \(\varepsilon_h\) and \(\varepsilon_i\), because the element incident with \(\varepsilon'\) and following \(\varepsilon'\), namely \(\varepsilon\), neither immediately follows \(\varepsilon'\) nor is identical with \(\eta^h\) or \(\eta^i\). Nor can \(\varepsilon'\) be identical with \(\eta^h\) or \(\eta^i\). Each of these elements is incident with the element immediately following it and with two elements which precede it; this property does not hold for the element \(\varepsilon'\). We now show that \(\varepsilon'\) belongs to \(A\). If \(\varepsilon'\) belonged to \(B\), then it would be incident with the element immediately preceding it and, since it is different from \(r_n\), also with the element immediately following it. Since \(\varepsilon'\) is in addition incident with \(\varepsilon\), it would follow that all three elements incident with \(\varepsilon'\) belong to \(B\). We have therefore proved the following: if among the elements of \(B\), different from \(\varepsilon_h,\varepsilon_i,\eta^h,\eta^i\), there is an element \((\varepsilon)\) which is incident with no element of \(A\), then it is preceded by an element \((\varepsilon')\) which also belongs to \(B\), is different from \(\varepsilon_h,\varepsilon_i,\eta^h,\eta^i\), and is incident with no element of \(A\). This necessarily leads to a contradiction, since \(B\) contains only finitely many elements. Hence \(\varepsilon\) is incident with an element \((\varepsilon')\) of \(A\).

3. The last of the elements \(\varepsilon_h,\varepsilon_i,\eta^h,\eta^i\) to occur in the sequence
\[ \mathfrak p_1\ r_1\ \mathfrak p_2\ r_2\ \cdots\ \mathfrak p_n\ r_n \]
that is \(\eta^h\) or \(\eta^i\), may be identical with \(r_n\). Then one of the \NFolio{1}{27}points \(\mathfrak r_n\) and \(\mathfrak p_m\) is identical with one of the elements \(\varepsilon_h\) or \(\varepsilon_i\), and by § 9 only one of these points is so. Thus if \(\mathfrak p_m\equiv\varepsilon_h\) or \(\varepsilon_i\), then \(\mathfrak r_n\) belongs to \(A\); if, on the other hand, \(\mathfrak r_n\equiv\varepsilon_h\) or \(\varepsilon_i\), then \(\varepsilon_h\) and \(\varepsilon_i\) belong to the last polygon and are different from \(\mathfrak p_m\), so that \(\mathfrak p_m\) belongs to \(A\).

If \(\eta^h\) and \(\eta^i\) are different from \(r_n\), thus identical, say, with \(\mathfrak p_s\) or \(r_s\), then the Cf.-conditions (including the last, which expresses the incidence of \(\mathfrak r_n\) and \(r_n\)) give us a rule for the construction of the elements following \(\eta\):
\[ (r_s)\ \mathfrak p_{s+1}\ r_{s+1}\ \cdots\ \mathfrak p_n\ r_n. \]

Namely (§ 10, 2), the elements
\[ (\mathfrak r_s)\ p_{s+1}\ \mathfrak r_{s+1}\ \cdots\ p_n\ r_n\Sic{1-14}\quad\text{as well as}\quad \mathfrak p_m \]
must all belong to \(A\); accordingly we obtain as points of intersection and joining lines:
\[ \begin{gathered} \mathfrak p_m\mathfrak r_n=r_n,\quad (r_n,p_n)=\mathfrak p_n,\quad \mathfrak p_n\mathfrak r_{n-1}=r_{n-1},\quad (r_{n-1},p_{n-1})=\mathfrak p_{n-1},\ \ldots,\\ \mathfrak p_{s+2}\mathfrak r_{s+1}=r_{s+1},\quad (r_{s+1},p_{s+1})=\mathfrak p_{s+1},\quad (\mathfrak p_{s+1}\mathfrak r_s=r_s). \end{gathered}. \]

Since by the conditions of the Cf. \(\mathfrak p_{s+1}\) and \(r_s\) (or \(r_s\) and \(\mathfrak p_s\)) are to be incident, the following results:

Once the elements belonging to \(A\) have been constructed in order, then, if the last condition of the Cf. is also taken into account, all elements following \(\eta\) are determined as well. We construct these elements and collect all elements constructed so far under the sign \(A'\), the remaining ones under the sign \(B'\). Then, in choosing \(\varepsilon_h\) and \(\varepsilon_i\), we have to see to it that the element \(\eta\) determined by these elements is incident with the immediately following one belonging to \(A'\). In the case that \(\eta^h\) or \(\eta^i\equiv r_n\), the place of the latter element is taken by that one of the points \(\mathfrak r_n\) and \(\mathfrak p_m\) which belongs to \(A\).

\paragraph{\S 11.} Assume first that one of cases I or II (§ 9) obtains. Once all elements belonging to \(A'\) have been constructed, then, after a completely arbitrary choice of \(\eta_i\)\Sic{1-15}, the remaining elements can still be determined in such a way that, of all conditions of the Cf., \NFolio{1}{28}only one remains unsatisfied. In the two cases assumed, none of the elements \(\eta^h\) and \(\eta^i\) lies between \(\varepsilon_h\) and \(\varepsilon_i\). Hence every element lying between \(\varepsilon_h\) and \(\varepsilon_i\) is (§ 10, 2) incident with the immediately preceding element, with the immediately following element, and with an element belonging to \(A\). Thus if \(\varepsilon_i\) is chosen, then the elements lying between \(\varepsilon_h\) and \(\varepsilon_i\), including \(\varepsilon_h\) itself, are obtained in the reverse order, each as the intersection or joining line of the following, just constructed element with an element of \(A\). But now, as follows from the definition of the element \(\varepsilon_i\), all elements following \(\varepsilon_i\) are determined and can be obtained by the procedure given in § 6. Of these elements those following \(\eta\) have already been constructed. If, therefore, we construct the remaining elements up to \(\eta\), then of the \(3n\) conditions of the Cf., \(3n-1\) will be satisfied and one not. Namely, for an arbitrary choice of \(\varepsilon_i\), the element \(\eta\) will not be incident with the following one. In order that this condition also be fulfilled, \(\varepsilon_i\) will have to be a point or tangent of a curve. Our task will therefore be to determine points, respectively tangents, of this curve in arbitrary number by linear constructions.

Case III (§ 9) is essentially different from the other two, because in this case the element \(\eta^h\) occurs between \(\varepsilon_h\) and \(\varepsilon_i\), and \(\eta^h\) is incident with no element belonging to \(A'\).

Apart from the order in which the elements \(\varepsilon_h,\varepsilon_i,\eta^h,\eta^i\) occur, we can further distinguish of what kind these elements are. Namely, either
\[ \begin{array}{rll} &\text{a)}&\varepsilon_h=\mathfrak p_h,\ \varepsilon_i=\mathfrak p_i,\ \eta^h\text{ a line, }\eta^i\text{ a line,}\\ \text{or}&\text{b)}&\varepsilon_i\Sic{1-16}=r_h,\ \varepsilon_i=r_i,\ \eta^h\text{ a point, }\eta^i\text{ a point}\\ \text{or}&\text{c)}&\varepsilon_h=\mathfrak p_h,\ \varepsilon_i=r_i,\ \eta^h\text{ a line, }\eta^i\text{ a point}\\ \text{or}&\text{d)}&\varepsilon_h=r_h,\ \varepsilon_i=\mathfrak p_i,\ \eta^h\text{ a point, }\eta^i\text{ a line.} \end{array} \]
Thus there are altogether 12 cases to be distinguished, which we shall denote by
\[ \begin{array}{cccc} \mathrm{Ia},&\mathrm{Ib},&\mathrm{Ic},&\mathrm{Id};\\ \mathrm{IIa},&\mathrm{IIb},&\mathrm{IIc},&\mathrm{IId};\\ \mathrm{IIIa},&\mathrm{IIIb},&\mathrm{IIIc},&\mathrm{IIId} \end{array} \]
\NFolio{1}{29}respectively.

We pass to the discussion of the individual cases.

\paragraph{\S 12. Case I.} In Cases I and II, \(\varepsilon_h\) cannot be the first point of the penultimate polygon; otherwise we would have \(\eta^h=r_{m-1}\), \(i=m\), \(\varepsilon_i=\mathfrak p_m\). Thus \(\eta^h\) would occur between \(\varepsilon_h\) and \(\varepsilon_i\); but this is Case III. In Case I, \(\varepsilon_h\) also cannot be the first point of the last polygon; for then \(\eta^h=r_n=\eta\) would follow, and we would have Case II.

To have a definite picture before our eyes, we first settle Case Ia. We then have
\[ \varepsilon_h=\mathfrak p_h,\quad \varepsilon_i=\mathfrak p_i,\quad \eta^h=p_h,\quad \eta_i\Sic{1-17}=p_i \]
(or, if \(i=m\), \(\eta^i=r_n\)).\footnote{Here and in what follows we carry out in detail only the cases in which \(\varepsilon_h\) and \(\varepsilon_i\) belong to the last polygon; the kind of construction is exactly the same in the other cases.}

Let further
\[ \begin{gathered} \mathfrak p_h\equiv \mathfrak r_j,\quad \mathfrak p_i\equiv \mathfrak r_l,\quad\text{hence}\quad p_h\equiv r_j,\quad p_i\equiv r_l\\ h<i<j<l. \end{gathered}. \]

Here, as in the cases to be treated later, we assume that the elements belonging to \(A'\) have already been constructed. As was shown in § 11, it is possible, after an arbitrary choice of \(\mathfrak p_i\), to construct the remaining elements of \(B'\) in such a way that of all conditions of the Cf. only the one remains unsatisfied which prescribes the incidence of the elements \(p_i\equiv r_l\) and \(\mathfrak p_{l+1}\). Instead of this, however, we can also proceed in this construction in such a way that the condition mentioned is satisfied, while another is left out of account.

By § 10, 2 each of the elements belonging to \(B\)
\[ r_h\ \mathfrak p_{h+1}\ \cdots\ r_{i-1}\mid r_i\ \mathfrak p_{i+1}\ \cdots\ \mathfrak p_j\mid \mathfrak p_{j+1}\ r_{j+1}\ \cdots\ \mathfrak p_l \]
\NFolio{1}{30}must be incident with an element of \(A'\). Accordingly there belong to \(A'\) the elements
\[ \mathfrak r_h\ p_{h+1}\ \mathfrak r_{h+1}\ p_{h+2}\ \cdots\ \mathfrak r_{i-1}\mid \mathfrak r_i\ p_{i+1}\ \cdots\ p_j\mid p_{j+1}\ \mathfrak r_{j+1}\ \cdots\ p_l; \]
furthermore there belong to \(A'\) the elements \(r_{h-1}\) and \(\mathfrak p_{l+1}\). Hence, once the point \(\mathfrak p_i\) has been chosen, we can carry out the following constructions in accordance with the prescriptions of the Cf.:
\[ \begin{array}{rl} 1.&\mathfrak p_i\mathfrak r_{i-1}=r_{i-1},\ (r_{i-1},p_{i-1})=\mathfrak p_{i-1},\ \mathfrak p_{i-1}\mathfrak r_{i-2}=r_{i-2},\ \ldots,\ \mathfrak p_{h+1}\mathfrak r_h=r_h,\ (r_h,r_{h-1})=\mathfrak p_h.\\ 2.&\mathfrak p_i\mathfrak r_i=r_i,\ (r_i,p_{i+1})=\mathfrak p_{i+1},\ \ldots,\ (r_{j-1},p_j)=\mathfrak p_j.\\ 3.&\mathfrak p_i\mathfrak p_{l+1}=p_i\equiv r_l,\ (r_l,p_l)=\mathfrak p_l,\ \mathfrak p_l\mathfrak r_{l-1}=r_{l-1},\ (r_{l-1},p_{l-1})=\mathfrak p_{l-1},\ \ldots,\ (r_{j+1},p_{j+1})=\mathfrak p_{j+1}. \end{array} \]

With an arbitrary choice of \(\mathfrak p_i\) only one Cf.-condition will now remain unsatisfied. Namely, in general the points
\[ \mathfrak p_h\equiv \mathfrak r_j,\quad \mathfrak p_j\quad\text{and}\quad \mathfrak p_{j+1} \]
will not lie on one line (the Cf.-line \(r_j\)).

Now the following is easily seen: When the point \(\mathfrak p_i\) moves in the plane, the other elements of \(B'\) will move as well. In particular the lines
\[ \mathfrak p_i\mathfrak r_{i-1}=r_{i-1},\quad \mathfrak p_i\mathfrak r_i=r_i\quad\text{and}\quad \mathfrak p_i\mathfrak p_{l+1}=p_i\equiv r_l \]
will turn about the fixed points \(\mathfrak r_{i-1}\), \(\mathfrak r_i\), \(\mathfrak p_{l+1}\), and the points
\[ \mathfrak p_h\equiv \mathfrak r_j,\quad \mathfrak p_j,\quad \mathfrak p_{j+1} \]
will run along the fixed lines \(r_{h-1}\), \(p_j\), \(p_{j+1}\).

Here the pencil of rays described by \(r_{i+1}\)\Sic{1-18} will be projectively related to the point-row traversed by \(\mathfrak p_h\), the pencil of rays described by \(r_i\) to the point-row traversed by \(\mathfrak p_j\), the pencil of rays described by \(r_l\) to the point-row traversed by \(\mathfrak p_{j+1}\). Since now the points \(\mathfrak p_h\), \(\mathfrak p_j\), \(\mathfrak p_{j+1}\) are to lie on one line, we are led to the following problem:

Given are three points, centers of three pencils of rays, and three lines, carriers of three point-rows. To \NFolio{1}{31}each pencil of rays a point-row is projectively assigned. Through every point \(\mathfrak p\) of the plane there passes one ray of each pencil; to each of these three rays there corresponds a point in the assigned point-row. It is required to determine points for which the points obtained in this way lie on one line. Every solution of this problem yields at the same time a solution of the dual one; for the latter requires that lines be determined in the plane with the property that the three rays corresponding to the points of intersection of these lines with the three given ones meet in one point. It is immediately evident that with the solution of this problem Case Ib is settled, in which \(\varepsilon_h=r_h\), \(\varepsilon_i=r_i\).

But Cases Ic and Id, too, result from the same considerations. In the first of the cases mentioned we have
\[ \varepsilon_h=\mathfrak p_h,\quad \varepsilon_i=r_i,\quad \eta^h=p_h,\quad \eta^i=\mathfrak r_i; \]
if further
\[ \mathfrak p_h\equiv \mathfrak r_j,\quad r_i\equiv p_l\quad\text{hence}\quad p_h\equiv r_j,\quad \mathfrak r_i\equiv \mathfrak p_l, \]
then the inequalities \(h\leq i<j<l\) hold.

One easily sees how this case is to be derived from the first (Ia). In place of \(\mathfrak p_i\) there enters the line \(r_i\); in place of the three lines issuing from \(\mathfrak p_i\)
\[ \mathfrak p_i\mathfrak r_{i-1}=r_{i-1},\quad \mathfrak p_i\mathfrak r_i=r_i,\quad \mathfrak p_i\mathfrak p_{l+1}=r_l \]
there enter the three points lying on \(r_i\)
\[ (r_i,p_i)=\mathfrak p_i,\quad (r_i,p_{i+1})=\mathfrak p_{i+1},\quad (r_i,r_l)=\mathfrak r_i=\mathfrak p_l \]
the points \(\mathfrak p_h,\mathfrak p_j,\mathfrak p_{j+1}\) have in the present case the same meaning as in Case Ia. Namely, if we let the line \(r_i\) move in the plane and determine for each of its positions the elements still missing, leaving out of account, of the conditions of the Cf., only the one that the points \(\mathfrak p_h,\mathfrak p_j,\mathfrak p_{j+1}\) are to lie on one line, it turns out that the points \(\mathfrak p_i\) and \(\mathfrak p_h\) thereby traverse projective point-rows on the lines \(p_i\) and \(r_{h-1}\), the points \(\mathfrak p_{i+1}\) and \(\mathfrak p_j\) on the lines \(p_{i+1}\) and \(p_j\), the points \(\mathfrak p_l\) and \(\mathfrak p_{j+1}\) on the lines \(r_l\) and \(p_{j+1}\).

\NFolio{1}{32}It is therefore clear that the construction of the Cf. is tied to the solution of the following problem: Given are three lines \((p_i,p_{i+1},r_l)\), carriers of three point-rows, and further three lines \((r_{h-1},p_j,p_{j+1})\), carriers of three point-rows, each of which is projectively assigned to one of the first three. Sought are lines which cut the first three lines in points whose corresponding points again lie on one line.

To the dual problem we are led by Case Id.

\paragraph{\S 13. Case II.} We first treat Case IIa.

We have
\[ \varepsilon_h=\mathfrak p_h,\quad \varepsilon_i=\mathfrak p_i,\quad \eta^i=p_i,\quad \eta^h=p_h. \]
If further
\[ \mathfrak p_h\equiv \mathfrak r_j,\quad \mathfrak p_i\equiv \mathfrak r_l,\quad\text{then}\quad p_i\equiv r_l,\quad p_h\equiv r_j \]
and \(h<i<l<j\).

Among the elements of \(A'\) all the following are contained (§ 10, 2):
\[ \mathfrak r_h\ p_{h+1}\ \mathfrak r_{h+1}\ \cdots\ \mathfrak r_{i-1}\mid \mathfrak r_i\ p_{i+1}\ \mathfrak r_{i+1}\ \cdots\ p_l\mid p_{l+1}\ \mathfrak r_{l+1}\ p_{l+2}\ \cdots\ p_j \]
likewise the line \(r_{h-1}\) and the point \(\mathfrak p_{j+1}\).

If the point \(\mathfrak p_i\) is taken arbitrarily in the plane, then it determines the elements of the Cf. not yet constructed. Namely, we obtain:
\[ \begin{array}{rl} 1.&\mathfrak p_i\mathfrak r_{i-1}=r_{i-1},\ (r_{i-1},p_{i-1})=\mathfrak p_{i-1},\ \mathfrak p_{i-1}\mathfrak r_{i-2}=r_{i-2},\ \ldots,\ \mathfrak p_{h+1}\mathfrak r_h=r_h,\ (r_h,r_{h-1})=\mathfrak p_h\equiv \mathfrak r_j,\\ &\mathfrak r_j\mathfrak p_{j+1}=r_j,\ (r_j,p_j)=\mathfrak p_j,\ \mathfrak p_j\mathfrak r_{j-1}=r_{j-1},\ \ldots,\ (r_{l+1},p_{l+1})=\mathfrak p_{l+1}.\\ 2.&\mathfrak p_i\mathfrak r_i=r_i,\ (r_i,p_{i+1})=\mathfrak p_{i+1},\ \ldots,\ (r_{l-1},p_l)=\mathfrak p_l,\ \mathfrak p_l\mathfrak p_{l+1}=r_l. \end{array} \]

In this procedure, of all conditions of the Cf. only the one is neglected which prescribes that the point \(\mathfrak p_i\equiv r_l\)\Sic{1-20} is to lie on the line \(r_l\). When the point \(\mathfrak p_i\) moves in the plane, the \NFolio{1}{33}elements determined by it change as well. Here the lines \(r_{i-1}\) and \(r_i\) will describe pencils of rays, the points \(\mathfrak p_{l+1}\) and \(\mathfrak p_l\) point-rows, which are respectively projective to those pencils of rays. Taking into account the Cf.-condition not yet satisfied therefore leads us to the following problem:

Given are two points (\(\mathfrak r_{i-1}\) and \(\mathfrak r_i\)), centers of pencils of rays, and two lines (\(p_{l+1}\) and \(p_l\)), carriers of point-rows; each point-row is projectively related to one of the pencils of rays. Through these relations a line is assigned to every point of the plane, and conversely to this line the same point.\footnote{This relation expresses a reciprocal transformation of the 2nd degree.} For through every point there passes one ray of each pencil, and to each of these rays there corresponds a point of the projectively assigned point-row. The joining line of the points so obtained is the line assigned to the given point. Sought are points which lie on the line belonging to them. By every solution of this problem there is found at the same time a line which passes through the point corresponding to it. The problem of determining such lines is dual to the one stated before. By its solution Case IIb is settled.

Case IId is hardly different from Case IIa. Here we have
\[ \begin{gathered} \varepsilon_h=r_h,\quad \varepsilon_i=\mathfrak p_i,\quad \eta^i=p_i,\quad \eta^h=r_h\Sic{1-21},\\ r_h\equiv p_j,\quad \mathfrak p_i\equiv \mathfrak r_l,\quad p_i\equiv r_l,\quad \mathfrak r_h\equiv \mathfrak p_j,\quad h<i<l<j. \end{gathered}. \]

The elements
\[ p_{h+1}\ \mathfrak r_{h+1}\ \cdots\ \mathfrak r_{i-1}\mid \mathfrak r_i\ p_{i+1}\ \cdots\ p_l\mid p_{l+1}\ \mathfrak r_{l+1}\ p_{l+2}\ \cdots\ \mathfrak r_{j+1}\Sic{1-22} \]
all belong to \(A'\), likewise \(\mathfrak p_h\) and \(r_j\). If we carry out the following constructions:
\[ \begin{array}{rl} 1.&\mathfrak p_i\mathfrak r_{i-1}=r_{i-1},\ (r_{i-1},p_{i-1})=\mathfrak p_{i-1},\ \mathfrak p_{i-1}\mathfrak r_{i-2}=r_{i-2},\ \ldots,\ (r_{h+1},p_{h+1})=\mathfrak p_{h+1},\ \mathfrak p_{h+1}\mathfrak p_h=r_h\equiv p_j,\\ &(p_j,r_j)=\mathfrak p_j,\ \mathfrak p_j\mathfrak r_{j-1}=r_{j-1},\ (r_{j-1},p_{j-1})=\mathfrak p_{j-1},\ \ldots,\ (r_{l+1},p_{l+1})=\mathfrak p_{l+1}.\\ 2.&\mathfrak p_i\mathfrak r_i=r_i,\ (r_i,p_{i+1})=\mathfrak p_{i+1},\ \ldots,\ (r_{l-1},p_l)=\mathfrak p_l,\ \mathfrak p_l\mathfrak p_{l+1}=r_l, \end{array} \]
\NFolio{1}{34}then for the elements
\[ r_{i-1},\ r_i,\ \mathfrak p_{l+1},\ \mathfrak p_l,\ \mathfrak p_i,\ r_l \]
exactly the same considerations hold as in Case IIa; we are therefore led here to the same problem as there. Case IIc is dual to Case IId; it thus requires no new consideration.

\paragraph{\S 14. Case III.} We treat Case IIIa. We have
\[ \varepsilon_h=\mathfrak p_h,\quad \varepsilon_i=\mathfrak p_i,\quad \eta^h=p_h,\quad \eta^i=p_i\footnotemark \]
\footnotetext{The inessential modifications, which do not alter the kind of construction in any way, and which are necessary if one of the elements \(\varepsilon_h\) and \(\varepsilon_i\) is identical with \(\mathfrak p_m\), we do not discuss further here either.}
\[ \mathfrak p_h\equiv \mathfrak r_j,\quad \mathfrak p_i\equiv \mathfrak r_l,\quad p_h\equiv r_j,\quad p_i\equiv r_l\quad h<j<i<l. \]

Among the elements contained in \(A'\) are in our case also the following:
\[ \mathfrak r_h\ p_{h+1}\ \cdots\ p_j\mid p_{j+1}\ \mathfrak r_{j+1}\ \cdots\ \mathfrak r_{i-1}\mid \mathfrak r_i\ p_{i+1}\ \cdots\ p_l \]
likewise \(\mathfrak p_{l+1}\).

We can now carry out the following constructions:

1. We take the point \(\mathfrak p_h\) arbitrarily on \(r_{h-1}\) and determine
\[ \mathfrak p_h\mathfrak r_h=r_h,\quad (r_h,p_{h+1})=\mathfrak p_{h+1},\ \ldots,\ (r_{j-1},p_j)=\mathfrak p_j. \]

2. We take the point \(\mathfrak p_{j+1}\) arbitrarily on \(p_{j+1}\) and determine
\[ \mathfrak p_{j+1}\mathfrak r_{j+1}=r_{j+1},\quad (r_{j+1},p_{j+2})=\mathfrak p_{j+2},\ \ldots,\ \mathfrak p_{i-1}\mathfrak r_{i-1}=r_{i-1}. \]

3. We draw an arbitrary line \(r_i\) through \(\mathfrak r_i\) and determine
\[ (r_i,p_{i+1})=\mathfrak p_{i+1},\quad \mathfrak p_{i+1}\mathfrak r_{i+1}=r_{i+1},\ \ldots,\ (r_{l-1},p_l)=\mathfrak p_l,\quad \mathfrak p_l\mathfrak p_{l+1}=r_l. \]

From this construction there results:

\NFolio{1}{35}If \(\mathfrak p_h\) runs along the line \(r_{h-1}\), then \(\mathfrak p_j\) describes a projective point-row on \(p_j\).

If \(\mathfrak p_{j+1}\) runs along the line \(p_{j+1}\), then \(r_{i-1}\) describes a projective pencil of rays about \(\mathfrak r_{i-1}\).

If \(r_i\) turns about the point \(\mathfrak r_i\), then \(r_l\) describes a projective pencil of rays about \(\mathfrak p_{l+1}\).

If we also take into account that the points \(\mathfrak p_h\equiv \mathfrak r_j,\mathfrak p_j,\mathfrak p_{j+1}\) are to lie on one line \((r_j)\), and that the lines \(r_{i+1}\)\Sic{1-23}, \(r_i\), \(r_l\equiv p_i\) are to pass through one point \((\mathfrak p_i)\) — the only Cf.-conditions which our constructions do not in general satisfy —, we are led to the following problem:

Given are two projective point-rows, a point-row projective to a pencil of rays, and two projective pencils of rays. It is required to determine pairs of corresponding elements such that the three points lie on one line and the three lines pass through one point. Case IIIb leads to the same problem.

From similar considerations it results that Case IIIc leads to the following problem:

Three pairs of lines \(a,a_1\); \(b,b_1\); \(c,c_1\) are given. The points of \(a\) are projectively related to the points of \(a_1\), the points of \(b\) to the points of \(b_1\), the points of \(c\) to the points of \(c_1\). Points \(\mathfrak a,\mathfrak a_1\); \(\mathfrak b,\mathfrak b_1\); \(\mathfrak c,\mathfrak c_1\), lying respectively on \(a,a_1\); \(b,b_1\); \(c,c_1\), are to be determined in such a way that \(\mathfrak a\) and \(\mathfrak a_1\), \(\mathfrak b\) and \(\mathfrak b_1\), \(\mathfrak c\) and \(\mathfrak c_1\) correspond to one another and that \(\mathfrak a,\mathfrak a_1\) and \(\mathfrak b\) lie on one line, \(\mathfrak b_1,\mathfrak c\) and \(\mathfrak c_1\) on a second line.

Case IIId leads to the dual of this problem.

\paragraph{\S 15.} It still remains for us to discuss the two cases excluded in § 9.

If the element \(\varepsilon_i\) is not yet determined at all by the preceding elements, then we must have \((i=m)\) \(\varepsilon_i\equiv \mathfrak p_m\). The point \(\mathfrak r_{m-1}\) must be identical with a vertex of the \NFolio{1}{36}last polygon. If, by a cyclic permutation of the lines of the last complex, we arrange that this vertex becomes the first of the last polygon, and if we change the notation of the vertices and sides of this polygon as corresponds to the new arrangement, then the point previously denoted by \(\mathfrak p_m\) will now receive, say, the sign \(\mathfrak p_s\equiv \mathfrak r_t\) \((s>m,t\geq m)\). One easily sees that now \(\varepsilon_h=\mathfrak p_m\equiv \mathfrak r_{m-1}\), \(\varepsilon_i=\mathfrak p_s\) or \(=r_t\), \(\eta^i=p_s\) or \(=\mathfrak r_t\), \(\eta^h=r_n=\eta\), from which it results that we have one of the Cases IIa or IIc.

If the element \(\varepsilon_h\) is not yet determined at all by the preceding ones, then it is the first point of the next-to-last or of the last polygon.

Suppose first that \(\varepsilon_h=\mathfrak p_h\) is the first point of the polygon \(P_{k-1}\); then \((i=m)\) \(\varepsilon_i=\mathfrak p_m\). The line \(p_h\) must now be a side of one of the polygons \(P_{k-1}\) or \(P_k\). In the former case it suffices to rearrange the complexes of the Cf. in such a way that the complex \(C_{k-1}\) takes the last place — which is always possible —; then the present case is reduced to the previous one.

If the line \(p_h\) belongs to the last complex and \(p_h\equiv r_s\), hence \(\mathfrak p_h\equiv \mathfrak r_s\) \((s>m)\), then we have the following elements belonging to \(\mathfrak A'\)\Sic{1-25}:
\[ \mathfrak r_h\ p_{h+1}\ \mathfrak r_{h+1}\ \cdots\ p_{m-1}\mid \mathfrak r_m\ p_{m+1}\ \cdots\ p_s\mid p_{s+1}\ \mathfrak r_{s+1}\ \cdots\ \mathfrak r_n. \]

We draw the line \(r_h\) arbitrarily through \(\mathfrak r_h\) and construct the following elements:
\[ (r_h,p_{h+1})=\mathfrak p_{h+1},\quad \mathfrak p_{h+1}\mathfrak r_{h+1}=r_{h+1},\ \ldots,\ (r_{m-2},p_{m-1})=\mathfrak p_{m-1}. \]

If now the point \(\mathfrak r_{m-1}=\mathfrak p_m\) is chosen arbitrarily, there results further:
\[ \begin{array}{rl} 1.&\mathfrak p_m\mathfrak r_m=r_m,\ (r_m,p_{m+1})=\mathfrak p_{m+1},\ \ldots,\ (r_{s-1},p_s)=\mathfrak p_s.\\ 2.&\mathfrak p_m\mathfrak r_n=r_n,\ (r_n,p_n)=\mathfrak p_n,\ \mathfrak p_n\mathfrak r_{n-1}=r_{n-1},\ \ldots,\ (r_{s+1},p_{s+1})=\mathfrak p_{s+1}.\\ 3.&\mathfrak p_m\mathfrak p_{m-1}=r_{m-1},\ (r_{m-1},r_h)=\mathfrak p_h\equiv \mathfrak r_s. \end{array} \]

If all conditions of the Cf. are to be satisfied, then the points \(\mathfrak p_s\), \(\mathfrak p_{s+1}\), \(\mathfrak r_s\) must also lie on one line \((r_s)\). From \NFolio{1}{37}this one sees that this case leads to the same problem as Case Ia.

The case in which \(\varepsilon_h\) is the first point of the last polygon and, after construction of the preceding elements, is still entirely undetermined, we shall, in order to have a short designation, call ``Case IV''. We shall show that this case can always be reduced, by cyclic permutation of the lines of the last complex \(C_k\), to one of the Cases I or II.

Every element (vertex, side) of the last polygon is incident with the two elements adjacent to it; this also holds for the first point and the last line of the polygon, if these elements are regarded as adjacent. In our case the element \(\varepsilon_h\) is incident also with an element not adjacent to it, which we denote by \(\eta_h\); likewise \(\varepsilon_i\) is incident with an element \(\eta_i\) not adjacent to it. One easily sees that of all vertices and sides of the polygon \(P_k\) only the elements \(\varepsilon_h,\varepsilon_i,\eta_h,\eta_i\) have the property of being incident also with a non-adjacent element of \(P_k\). The elements \(\varepsilon_h,\varepsilon_i,\eta_h,\eta_i\) therefore play a distinguished role, which they do not lose when the lines of \(C_k\) are cyclically permuted. Among the elements \(\varepsilon_h,\varepsilon_i,\eta_h,\eta_i\) are two points and two lines; we denote the points by \(\varepsilon_1\) and \(\varepsilon_2\), the non-adjacent line passing through \(\varepsilon_1\) by \(\eta_1\), the non-adjacent line passing through \(\varepsilon_2\) by \(\eta_2\). The newly introduced notation is to be understood in such a way that \(\varepsilon_1,\varepsilon_2,\eta_1,\eta_2\) always indicate these quite definite points and lines of the Cf., independently of the place which they receive in consequence of the arrangement of the Cf.-elements. By \(\varepsilon_h\) and \(\varepsilon_i\), on the other hand (without attaching any further meaning to the indices \(h\) and \(i\)), we denote, in the various arrangements brought about by cyclic permutation of the lines of \(C_k\), the respective last but one and last element which is not yet determined after the construction of the preceding ones, and further by \(\eta_h\) and \(\eta_i\) the elements respectively incident with, but not adjacent to, \(\varepsilon_h\) \NFolio{1}{38}and \(\varepsilon_i\). From the property characteristic of the elements \(\varepsilon_1,\varepsilon_2,\eta_1,\eta_2\) it results that they must be identical with the elements \(\varepsilon_h,\varepsilon_i,\eta_h,\eta_i\); only the order in which the identities hold will shift in the cyclic permutations. But this order can be stated as soon as the order in which the elements \(\varepsilon_1,\varepsilon_2,\eta_1,\eta_2\) occur is known: Of these elements the one occurring first is identical with \(\varepsilon_h\), of the others the one with the same index with \(\eta_h\), of those now still remaining the preceding one with \(\varepsilon_i\), the following one with \(\eta_i\). It is also easy to state in each instance which case is present. If one of the points \(\varepsilon_1,\varepsilon_2\) becomes the first vertex of the last polygon, then we have Case IV; otherwise one of the Cases I and II, or Case III, occurs, according as the indices of the two elements occurring first are different or equal.

Let us first assume that \(\varepsilon_1\) and \(\eta_2\) are incident, hence also adjacent; then \(\varepsilon_2\) cannot at the same time lie on \(\eta_1\), so that \(\varepsilon_2\) and \(\eta_1\) cannot be adjacent either. If, by a cyclic permutation, we arrange that \(\eta_2\) becomes the first side of \(P_k\), then either \(\varepsilon_1\) is the second vertex of \(P_k\), and we have one of the Cases I and II, since \(\varepsilon_2\) and \(\eta_2\) are not adjacent, or \(\varepsilon_1\) becomes the first vertex of \(P_k\). In the latter case we can make \(\eta_2\) the last side of \(P_k\); then \(\varepsilon_1\) becomes the last vertex, and the first vertex (adjacent to \(\eta_2\)) must be different from \(\varepsilon_2\). This arrangement again corresponds to one of the Cases I and II.

The case that the point \(\varepsilon_2\) lies on the line \(\eta_1\) differs from the one just treated only in the notation.

If neither \(\varepsilon_1\) lies on \(\eta_2\) nor \(\varepsilon_2\) on \(\eta_1\), then no two of the elements \(\varepsilon_1,\varepsilon_2,\eta_1,\eta_2\) can be adjacent. It is therefore possible, by cyclic permutation of the lines of \(C_k\), to carry the elements \(\varepsilon_1,\varepsilon_2,\eta_1,\eta_2\) from the order in which they occur into any other order which can be obtained from the existing one by cyclic \NFolio{1}{39}permutation. If we make first \(\eta_1\), then \(\eta_2\) the first side of \(P_k\), Case IV is excluded both times. That we obtain Case III with both arrangements is possible only if the elements considered occur in the order \(\eta_1,\varepsilon_1,\eta_2,\varepsilon_2\) (or in one derived from it by cyclic permutation). But if we now make, for instance, \(\varepsilon_1\) the second point of \(P_k\), then the elements receive the order \(\varepsilon_1\ \eta_2\ \varepsilon_2\ \eta_1\), and we have Case II.

With this it is proved that Case IV can always be reduced to one of the Cases I and II.

\paragraph{\S 16.} One easily sees that in Cases I and II the element sought, \(\varepsilon_i\), must be a point or tangent of a curve of the third order or class, respectively, determined by the preceding construction.

We first return to the problem to which we were led in the discussion of Case Ia, and shall now denote the centers \((\mathfrak r_{i-1},\mathfrak r_i,\mathfrak p_{l+1})\) of the three pencils of rays by \(\mathfrak A,\mathfrak B,\mathfrak C\), the carriers of the three point-rows by \(A,B,C\), in such a way that the pencil of rays \(\mathfrak A\) is projectively related to the point-row \(A\), the pencil of rays \(\mathfrak B\) to the point-row \(B\), the pencil of rays \(\mathfrak C\) to the point-row \(C\). If \(\mathfrak p\) denotes a point variable in the plane and if we put
\[ \mathfrak p\mathfrak A=a, \quad \mathfrak p\mathfrak B=b, \quad \mathfrak p\mathfrak C=c \]
if finally \(\mathfrak a,\mathfrak b,\mathfrak c\) are the points assigned to the lines \(a,b,c\) on the point-rows \(A,B,C\) respectively, then those points \(\mathfrak p\) are to be determined for which the points \(\mathfrak a,\mathfrak b,\mathfrak c\) lie on one line. Now if \(\mathfrak p\) traverses a rectilinear point-row, then the lines \(a,b,c\) describe pencils of rays, the points \(\mathfrak a,\mathfrak b,\mathfrak c\) point-rows, which are projective to the one described by \(\mathfrak p\) and hence also to one another. On the lines \(A,B,C\), whose points are projectively related to one another, we thus seek such triples of corresponding points as lie on one line. While \(\mathfrak p\) traverses the rectilinear point-row, the line \(\mathfrak a\mathfrak b\) \NFolio{1}{40}moves in such a way that it constantly touches a conic \(\mathfrak K\), the line \(\mathfrak a\mathfrak c\) in such a way that it touches a conic \(\mathfrak K'\). If the points \(\mathfrak a,\mathfrak b,\mathfrak c\) lie on one line, then this line is a common tangent of the two conics. Now \(\mathfrak K\) and \(\mathfrak K'\) have, besides \(a\)\Sic{1-29}, in general at most three common tangents. From this it follows that the line traversed by \(\mathfrak p\) contains at most three points which have the desired property. The locus of all points of the required kind is therefore a curve of the third order. If we suppose that we had two points \(\mathfrak p_1\) and \(\mathfrak p_2\) of this curve, then the line \(\mathfrak p_1\mathfrak p_2\) will contain a third point \(\mathfrak p_3\) of the curve, which can be constructed linearly. For, as results from the foregoing, this problem can be reduced to the problem of constructing the fourth common tangent of two algebraically uniquely determined conics \(\mathfrak K\) and \(\mathfrak K'\) when three common tangents \(t_1,t_2,t_3\) are known. Two of these tangents, \(t_1\) and \(t_2\), are cut by the remaining tangents of the conic \(\mathfrak K\) in projective point-rows, likewise by the tangents of the conic \(\mathfrak K'\). In this way the points of \(t_2\) are projectively related to the points of \(t_1\) in a twofold manner. We therefore have on \(t_1\) two (incident) projective point-rows; one double point of them is the point of intersection \((t_1,t_3)\), the other can therefore be determined by linear construction. To the point so obtained there corresponds on \(t_2\) one and the same point in a twofold manner, and the line joining the two points is the fourth common tangent sought. To the points of intersection \(\mathfrak a_3,\mathfrak b_3,\mathfrak c_3\) of this tangent with the lines \(A,B,C\) there correspond in the pencils of rays \(\mathfrak A,\mathfrak B,\mathfrak C\) respectively the lines \(a_3,b_3,c_3\), which pass through the point \(\mathfrak p_3\) sought of the line \(\mathfrak p_1,\mathfrak p_2\).

To every point \(\mathfrak p\) of the required kind there belongs a line \(g=\mathfrak a\mathfrak b\mathfrak c\), and the totality of these lines envelops a curve of the third class. As from two points of the curve of the third order the third point lying on \NFolio{1}{41}their joining line can be obtained by linear construction, so from two tangents of the class curve the third tangent passing through their point of intersection can be constructed linearly. This again yields at the same time a new point of the order curve.

It is immediately evident that in Cases Ib, c, d one is led by quite analogous constructions to new elements of the curves in question; but Case II, too, is settled by similar considerations. Namely, if \(\mathfrak A\) and \(\mathfrak B\) are the centers of the two pencils of rays that come into consideration, \(A\) and \(B\) the carriers of the two point-rows, of which the first is projectively related to the first pencil of rays, the second to the second, if further \(\mathfrak p\) is a point variable in the plane,
\[ \mathfrak p\mathfrak A=a, \quad \mathfrak p\mathfrak B=b, \]
\(\mathfrak a\) the point of the line \(A\) assigned to the ray \(a\), \(\mathfrak b\) the point of the line \(B\) assigned to the ray \(b\), then \(\mathfrak a\mathfrak b=g\) is the line belonging to the point \(\mathfrak p\). Now if \(\mathfrak p\) describes a rectilinear point-row, then \(\mathfrak a\) and \(\mathfrak b\) traverse projective point-rows on \(A\) and \(B\). It will therefore occur three times that the points \(\mathfrak p,\mathfrak a,\mathfrak b\) lie on one line, or that the line \(g\) passes through \(\mathfrak p\); and as soon as two points are known on the line traversed by \(\mathfrak p\) for which \(g\) passes through \(\mathfrak p\), we can determine the third such point by linear construction.

Another method of arriving at new elements of the curve is to construct the tangent at a point and to determine its point of intersection with the curve or, when the tangents of a class curve are concerned, to determine the point of contact of the tangent and the further tangent issuing from this point.

All these constructions presuppose that elements of the curve are already known. But this is the case. Thus one easily sees that, for example, in Case Ia the points \(\mathfrak A,\mathfrak B,\mathfrak C\) \NFolio{1}{42}belong to the curve sought. In Case II the same holds of the points \(\mathfrak A\) and \(\mathfrak B\); a third point can easily be given. For to the point of intersection of the lines \(A\) and \(B\) there corresponds both a line of the point \(\mathfrak A\) and one of the point \(\mathfrak B\); these meet in a point \(\mathfrak C\) of the curve sought. Likewise to the line \(\mathfrak A\mathfrak B\) there corresponds a point both on \(A\) and on \(B\); the joining line \(C\) of these points is a tangent of the class curve whose tangents are assigned to the points of the order curve. The third points of the curve of the third order lying on the sides of the triangle \(\mathfrak A,\mathfrak B,\mathfrak C\) are the points of intersection
\[ (\mathfrak B\mathfrak C,A),\quad (\mathfrak C\mathfrak A,B),\quad (\mathfrak A\mathfrak B,C). \]

\paragraph{\S 17.} Quite different are the circumstances in Cases III. The consideration of the problem to which we were led in discussing Case IIIc shows easily that the construction of points of the required kind with the aid of the ruler alone is in general not possible. One sees this already from the fact that it can occur — and this case is not a special one — that a real system of such points does not exist at all. We take up again the notation introduced in § 14, but understand by \(\mathfrak a,\mathfrak a_1\); \(\mathfrak b,\mathfrak b_1\), \(\mathfrak c,\mathfrak c_1\) at first variable pairs of corresponding points on the lines \(a,a_1\); \(a\)\Sic{1-31}, \(b_1\); \(c,c_1\); the following is then easily seen:

The totality of the lines \(\mathfrak a\mathfrak a_1\) envelops a conic \(\mathfrak K\), the totality of the lines \(\mathfrak c\mathfrak c_1\) a conic \(\mathfrak K_1\). Now if the line \(b\) cuts the conic \(\mathfrak K\), and the line \(b_1\) the conic \(\mathfrak K_1\), in real points, then each of these lines decomposes into two parts (\(b'\ b''\) and \(b'_1\ b_1''\)) in such a way that from the points of the one part \((b',b_1')\) real tangents, from the points of the other part \((b'',b_1'')\) imaginary tangents go to the corresponding conics. If now the projective assignment of the points of \(b\) and \(b_1\) is such that the part of \(b_1\) corresponding to the segment \(b'\) falls entirely within the segment \(b_1''\), then there is no \NFolio{1}{43}pair of corresponding points \(\mathfrak b\) and \(\mathfrak b_1\) of which the first sends real tangents to the conic \(\mathfrak K\), the second to the conic \(\mathfrak K_1\). From this the above assertion follows at once. In just the same way the impossibility of a linear construction is to be recognized in Cases IIIa, b, d.

\paragraph{\S 18.} We have seen that it is possible to construct every Cf.~\(n_3\) (which does not decompose) by means of linear construction with the addition of at most one quadratic one. The construction given is a quite general one, i.e.
\Li{1)}{every figure obtained by such a construction is a Cf. of the required kind, and}
\Li{2)}{every Cf. of the required kind is contained among the figures that can be produced by such a construction.}

If the second condition, too, is to be fulfilled, the construction given is to be understood in such a way that in all cases in which two lines whose point of intersection is to be determined coincide, any point of these lines takes the place of the point of intersection, and that likewise in all cases in which two points whose joining line is to be determined coincide, an arbitrary line passing through these points takes the place of the joining line.

In general, the special cases must not be excluded in the construction. The problem of giving a general construction which yields all Cff. of the required kind in which no distinct Cf.-points or Cf.-lines coincide is entirely different from the one treated by us. For many Cff. it turns out, moreover, that certain of their lines or points must always coincide. One of these Cff. is the one given by Schroeter
\[ \text{Cf.}\ 10_3 \left\{ \begin{array}{rrrrrrrrrr} 1&1&1&2&2&3&3&4&5&8\\ 2&4&6&4&5&6&7&6&7&9\\ 3&5&7&8&9&8&9&10&10&10 \end{array} \right. \]

If one wishes to construct a Cf.~\(n_3\) linearly, then in decomposing it into polygons and arranging these polygons one \NFolio{1}{44}has to see to it that Case III is avoided, since this case as a rule makes it impossible to complete the construction of the Cf. with the aid of the ruler alone. Since it is possible in many ways to arrange the elements of the schema of the Cf. so that every horizontal row contains every element once, since further it is arbitrary which two horizontal rows are used to form the polygons, and since finally the order of the polygons and of the lines within them can also be fixed in different ways, it will in most cases be possible to bring about one of the Cases I and II. Whether this is possible for every Cf., or whether there are also Cff. for which every arrangement leads to Case III, could not be decided so far.

For most Cff. it seems to be possible to bring about any one of the Cases I, II, III by different arrangement of their elements. If in the Cf.~\(20_3\) treated in § 2 we arrange the elements in the following way:
\[ \begin{array}{c} \begin{array}{rrr@{\hspace{2.4em}}rrrrrrrr} 10&3&12&7&14&8&16&13&5&2&15\\ 18&5&13&20&6&19&12&4&7&14&11\\ 5&13&18&6&19&12&4&7&14&11&20 \end{array}\\[1.8em] \begin{array}{rrrrrrrrr} 19&1&6&17&4&20&11&9&18\\ 15&3&10&8&1&9&17&16&2\\ 3&10&8&1&9&17&16&2&15 \end{array} \end{array} \]
there results
\[ \varepsilon_h=\Col{17}{18}{1}\Sic{1-32},\quad \varepsilon_i=9,\quad \eta^h=17,\quad \eta^i=\Col{9}{16}{2} \]
(Case I).

With the following arrangement:
\[ \begin{array}{c} \begin{array}{rrr@{\hspace{2.4em}}rrrrrrrr} 10&3&12&7&14&8&16&13&5&2&15\\ 18&5&13&20&6&19&12&4&7&14&11\\ 5&13&18&6&19&12&4&7&14&11&20 \end{array}\\[1.8em] \begin{array}{rrrrrrrrr} 11&9&18&19&1&6&17&4&20\\ 17&16&2&15&3&10&8&1&9\\ 16&2&15&3&10&8&1&9&17 \end{array} \end{array} \]
there results
\[ \varepsilon_h=\Col{9}{16}{2},\quad \varepsilon_i=\Col{1}{3}{10},\quad \eta^i=1,\quad \eta^h=9 \]
\NFolio{1}{45}(Case II).

With a third arrangement
\[ \begin{array}{c} \begin{array}{rrrrrrrr@{\hspace{2.4em}}rrrrrrrrr} 7&14&8&16&13&5&2&15&19&1&6&7\Sic{1-33}&4&20&11&9&8\Sic{1-34}\\ 20&6&19&12&4&7&14&11&15&3&10&8&1&9&17&16&2\\ 6&19&12&4&7&14&11&20&3&10&8&1&9&17&16&2&15 \end{array}\\[1.8em] \begin{array}{rrr} 10&3&12\\ 18&5&13\\ 5&13&18 \end{array} \end{array} \]
we finally have:
\[ \varepsilon_h=9,\quad \eta^h=\Col{9}{16}{2},\quad \varepsilon_i=18,\quad \eta^i=\Col{12}{13}{18} \]
(Case III).

All these three arrangements arise from a single decomposition of the Cf., namely from the decomposition first determined in § 2 into the polygons
\[ 1\;\;9\;\;17\;\;16\;\;2\;\;15\;\;3\;\;10\;\;8;\quad 4\;\;7\;\;14\;\;11\;\;20\;\;6\;\;19\;\;12;\quad 5\;\;13\;\;18. \]

Cases I and II led to the problem of determining further points, by linear construction, of a uniquely determined curve of the third order of which certain points are known (and to the dual problem). In general it suffices to know one point of the curve in order to derive from it arbitrarily many others, which cover the whole curve or a branch of it in such a way that all distances between two successive ones are smaller than an arbitrarily small given segment. In particular cases, however, it is impossible, even if three points of a uniquely determined curve without double point are known, to determine any other point of the curve by linear constructions. The applicability of the methods given to linear production will therefore, for each Cf., still require a special examination.

\section*{Vita.} \NFolio{1}{46}I, Ernestus Steinitz, was born in the village called Laurahuette on 13 June 1871, my father being Sigismund, whose death I deeply mourn, and my mother Augusta, née Cohn. After attending the Friedrich Gymnasium in Breslau for ten years, I received the certificate of maturity in 1890. Soon thereafter I was admitted to the order of philosophers and for eight semesters devoted myself chiefly to mathematical studies, first in Breslau, then in Berlin, and then again in Breslau. I heard the most distinguished men Baeumker, Dieterici, Hintze, Lipps, London, Meyer, Milch, Rosanes, Schmarsow, Schroeter in Breslau, and Aegidi, Delbrueck, Ebbinghaus, Frobenius, Fuchs, Grimm, Knoblauch, Kronecker, Planck, Schwarz in Berlin. To all these men I give my greatest thanks, above all to Jacob Rosanes, whose benevolent support of my studies I acknowledge with grateful devotion.

\NFolio{1}{47}\section*{Theses.}
\Li{1.}{The elements of number theory should already be taught in school.}
\Li{2.}{The reintroduction of the Latin language as a written language would have many advantages for the mathematical sciences.}
\Li{3.}{The geometry of \(n\) dimensions has, as a mathematical discipline, no less reality than the geometry of three dimensions.}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{2}{1897}{\texorpdfstring{On the Impossibility of Traversing Certain Configurations \(n_3\) in a Closed Path}{On the Impossibility of Traversing Certain Configurations n₃ in a Closed Path}}
\PaperTitle{On the Impossibility of Traversing Certain Configurations \(n_3\) in a Closed Path.}\SourceLine{Monatshefte für Mathematik und Physik 8 (1897), 293--296}

\begin{center} \NFolio{2}{293}By Ernst Steinitz in Berlin. \end{center}

The usual definition of configurations \(n_3\) permits two configurations \Cf\ \(m_3\) and \Cf\ \(m'_3\) to be regarded as a single configuration \Cf\ \((m+m')_3\). We shall retain this convention and call a configuration \Cf\ \(n_3\) composed of two configurations in this way ``decomposable.''

The property of a configuration \Cf\ \(n_3\), whether it is decomposable or indecomposable, can also be expressed in another way. Every line of \Cf\ \(n_3\) contains three configuration segments, or simply ``segments,'' meaning the joins of each pair of its points. We call a polygonal chain made up of segments a ``path,'' and call two points ``connected'' when one can travel from either to the other along a path. Clearly, any two points connected to a third are connected to one another. If we call a configuration \Cf\ \(n_3\) connected when all its points are mutually connected, then a decomposable configuration \Cf\ \(n_3\) is necessarily disconnected; conversely, it is easy to see that every indecomposable configuration \Cf\ \(n_3\) is connected.

For \(n=7,8,9,10\), Mr.\ Schröter\footnote{Göttinger Nachrichten, 1889.} appears first to have proved that every \Cf\ \(n_3\) can be traversed in \emph{one} closed path and therefore forms a self-inscribed and self-circumscribed \(n\)-gon whose vertices are the points of the configuration, while each of its \(n\) lines supplies one of its three segments as a side. For \(n=11\) I have succeeded in proving the same theorem. What follows will show, however, that the theorem is not true for arbitrary \(n\), as Mr.\ S. Kantor\footnote{Wiener Sitzungsberichte, vol. 84, II, p. 1305.} believes.

It is evident at once that a decomposable configuration cannot be traversed in a single path. Yet even if this trivial fact is set aside, Kantor's theorem remains false. To prove this, we begin with some auxiliary considerations.

Theorem: \emph{If a connected configuration \Cf\ \(n_3\) contains the configuration line 1, 2, 3, then every point of the configuration can be joined to point 1 without using the segments 12 or 13.} (In other words: \emph{the connectedness of the figure is not destroyed when the segments 12 and 13 are removed.})

\NFolio{2}{294}\emph{Proof.} Suppose there were also points from which 1 cannot be reached unless one traverses one of the segments 21 or 31. Let \(\mathfrak B\) denote the set of all such points and \(\mathfrak A\) the set of all remaining points. Then points 2 and 3 belong to \(\mathfrak B\). Indeed, take any point \(\mathfrak b\) of \(\mathfrak B\). Since \Cf\ \(n_3\) is connected, there is a path from \(\mathfrak b\) to 1, and we may assume that this path does not reach point 1 before its endpoint. By assumption it must contain one of the segments 21 or 31, say 21. Since the path reaches point 1 only at its endpoint, 21 must be its last segment; the part of the path from \(\mathfrak b\) to 2 therefore contains neither 21 nor 31. If one of points 2 and 3, and hence also the other (because they are joined by segment 23), belonged to \(\mathfrak A\), one could travel from 2 to 1, and consequently from \(\mathfrak b\) to 1, along a path containing neither 21 nor 31. This contradicts the assumption that \(\mathfrak b\) belongs to \(\mathfrak B\). Let \(A\) now denote the set of all lines containing at least one point of \(\mathfrak A\), with the line 1, 2, 3 excluded: once segments 21 and 31 have been destroyed, that line contains only the two points 2 and 3, both of which belong to \(\mathfrak B\). It follows immediately that not just \emph{one} point but \emph{every} point of any line in \(A\) belongs to \(\mathfrak A\). If we therefore count how often it happens that some point of \(\mathfrak A\) lies on a line of \(A\), the number sought is
\[ 3g, \]
where \(g\) denotes the number of lines of \(A\). The same number can, however, be found in another way. Three lines pass through every point of \(\mathfrak A\), and by definition these lines belong to \(A\), except at point 1: only two lines of \(A\) pass through 1, while the third line, namely 1, 2, 3, does not belong to \(A\). Thus, if \(\nu\) is the number of points in \(\mathfrak A\), the number sought is
\[ 3\nu-1, \]
and we obtain the equation
\[ 3g=3\nu-1, \]
which is plainly impossible. Hence there are no points from which point 1 cannot be reached without using one of the segments 21 and 31.

Let \BCf\ \(n_3\) and \BCf\ \(m_3\) now be two fixed \emph{connected} configurations. Label the points of the first \(1,2,\ldots,n\) and suppose it contains the line 1, 2, 3; label the points of the second \(1',2',\ldots,m'\) and suppose it contains the line \(1',2',3'\). Together the two \NFolio{2}{295}configurations may be regarded as a single configuration \Cf\ \((m+n)_3\), which is of course disconnected. Now remove point 1 from the line 1, 2, 3 and replace it by \(1'\); remove point \(1'\) from the line \(1',2',3'\) and replace it by 1. This gives another well-defined configuration \Cf\ \((m+n)_3\), which we shall denote by \BCf\ \((m+n)_3\). We shall show that \BCf\ \((m+n)_3\) is connected.

Since \BCf\ \(n_3\) is connected by assumption, every one of its points can be joined to point 1 along a path that contains neither the segment 21 nor the segment 31. The same path also exists within \BCf\ \((m+n)_3\); for this \Cf\ contains all segments of \BCf\ \(n_3\) except 21 and 31, which have been replaced by \(21'\) and \(31'\). Hence, within \BCf\ \((m+n)_3\) , all the points denoted by unprimed digits are connected with point 1 and therefore also with one another. The same results for the points of \BCf\ \((m+n)_3\) denoted by primed digits, if one takes into account the assumption that \BCf\ \(m_3\) is connected. Since, finally, the segments \(21'\), \(31'\), \(2'1\), and \(3'1\) provide a passage between the points of the first and those of the second category, it is clear that all points of \BCf\ \((m+n)_3\) are connected. Which was to be proved.

Consider now a connected \((m+n)\)-gon, should one exist, whose sides and vertices are respectively the lines and points of \BCf\ \((m+n)_3\). It is clear that the scheme of this \((m+n)\)-gon contains transitions from primed to unprimed digits and conversely. But there exist only the 4 transition segments in all: \(21'\), \(31'\), \(2'1\), and \(3'1\). Since \(21'\) and \(31'\) belong to the same configuration line, only one of them can be a side of the \((m+n)\)-gon; for the same reason, only one of \(2'1\) and \(3'1\) can be a side. Hence exactly one of \(21'\), \(31'\), and exactly one of \(2'1\), \(3'1\), forms a side of the \((m+n)\)-gon. \emph{Hence the segments 23 and \(2'3'\)} (since they also belong to the lines \(1',2,3\) and \(1,2',3'\)) \emph{are certainly not sides of the \((m+n)\)-gon.}

We have therefore proved:

\emph{(1) There exist connected configurations containing segments that cannot occur in any simple closed polygonal chain containing all the lines and points of the configuration.}

Suppose that \BCf\ \((m+n)_3\) can be traversed in a single path and that segment \(21'\) occurs as a side of the polygon. The polygon must then have the following scheme:

\begin{center} \begin{tikzpicture}[x=0.78cm,y=0.78cm] \node at (1.3,1.25) {\small primed digits}; \node at (5.1,1.25) {\small unprimed digits}; \node at (8.9,1.25) {\small primed digits}; \draw[decorate,decoration={brace,amplitude=3.5pt}] (0.0,0.95) -- (2.6,0.95); \draw[decorate,decoration={brace,amplitude=3.5pt}] (3.0,0.95) -- (7.2,0.95); \draw[decorate,decoration={brace,amplitude=3.5pt}] (7.6,0.95) -- (10.1,0.95); \draw[dotted,thick] (0,0) -- (2.45,0); \node at (2.75,0) {\(1'\)}; \node at (3.25,0) {\(2\)}; \draw[dotted,thick] (3.55,0) -- (6.75,0); \node at (7.05,0) {\(1\)}; \draw[dotted,thick] (7.35,0) -- (10.1,0); \draw[dotted,thick] (0,-0.15) -- (0,-1.2); \draw[dotted,thick] (10.1,-0.15) -- (10.1,-1.2); \draw[dotted,thick] (0,-1.2) -- (10.1,-1.2); \end{tikzpicture} \end{center}

\NFolio{2}{296}and one easily recognises from this that the scheme

\begin{center} \begin{tikzpicture}[x=0.78cm,y=0.78cm] \node at (2.0,1.0) {\small unprimed digits}; \draw[decorate,decoration={brace,amplitude=3.5pt}] (0.0,0.72) -- (4.0,0.72); \node at (0,0) {\(2\)}; \draw[dotted,thick] (0.35,0) -- (3.2,0); \node at (3.55,0) {\(1,\)}; \end{tikzpicture} \end{center}

because points 2 and 1 are joined in \BCf\ \(n_3\), represents an \(n\)-gon containing all the lines and points of \BCf\ \(n_3\). Therefore:

\emph{(2) If \BCf\ \((m+n)_3\) can be traversed by a simple closed polygonal chain containing segment \(21'\), then \BCf\ \(n_3\) can be traversed by a simple path containing segment 21.}

Now suppose that our \BCf\ \(n_3\) is already a configuration of the kind described in (1), with segment 21 unable to occur in any simple polygonal chain that traverses all of \BCf\ \(n_3\). It follows from (2) that \BCf\ \((m+n)_3\) cannot be traversed by a simple polygonal chain containing segment \(21'\). As shown above, such a chain also cannot contain segment 23. We have therefore proved:

\emph{(3) There exist connected configurations containing two segments on the same line, neither of which lies in any simple polygonal chain that traverses the entire configuration.}

We may now suppose that our \BCf\ \(n_3\) already has the property stated in (3), and that neither segment 21 nor segment 31 can lie in a simple polygonal chain containing the whole configuration. A simple polygonal chain traversing the whole of \BCf\ \((m+n)_3\) could then contain neither segment 23 nor, by (2), either of the segments \(21'\) and \(31'\). Such a chain would contain no segment of the line \(1',2,3\), which is a contradiction.

Thus \BCf\ \((m+n)_3\) cannot be traversed by a simple path, proving the existence of connected configurations \(n_3\) for which Kantor's theorem fails.

The proof also provides a method for constructing configurations of the kind described. By repeatedly applying the method, one can construct connected configurations that cannot be traversed in fewer than \(k\) paths, however large the natural number \(k\) may be. A simple examination of the method, together with the fact that configurations exist for every \(n\geq 7\), shows that configurations with the stated property must exist for every \(n\geq(3k-2)\cdot 7\).

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{3}{1899}{\texorpdfstring{On the Theory of Modules}{On the Theory of Modules}}
\PaperTitle{On the Theory of Modules}\SourceLine{Mathematische Annalen 52 (1899), 1--57} \begin{center} \NFolio{3}{1}By Ernst Steinitz in Charlottenburg. \end{center}

The following investigations concern those modules whose introduction into number theory is due to Dedekind. In the eleventh supplement to Dirichlet's lectures edited by him, the theory of modules is presented in its basic features. In addition, two further papers must be considered here: Frobenius: Theory of linear forms with integral coefficients; Frobenius and Stickelberger: On groups of permutable elements (Journal für die reine und angewandte Mathematik, vols. 86, 88). In the latter, the connection between modules and groups of permutable elements is made clear, and after this it is easy to transfer results obtained in one theory to the other. I shall therefore confine myself to the treatment of modules, although it would be natural to include group-theoretic questions.

I first state the most important relevant theorems of Dedekind and Frobenius, in the form and with the notation which I shall use throughout what follows.

\section*{§ 1. Rectangular systems; their division into classes.}

\subsection*{1. Rectangular systems.}

In what follows, capital Latin letters denote systems of rational integers\footnote{This assumption, that the elements are rational integers, will be maintained throughout.} arranged in rows and columns. To such systems the operations of addition, subtraction, and multiplication are to be applied in the generally customary way. The possibility of addition and subtraction requires \NFolio{3}{2}that the rectangular systems contain the same number of rows and the same number of columns, that of multiplication that the number of columns of each factor be equal to the number of rows of the following one; the product then has as many rows as its first factor and as many columns as its last factor.

The number of columns of a rectangular system \(A\) is called its degree. If this degree is \(n\) and \(0<k\le n\), then the greatest common divisor of the determinants of degree \(k\) in \(A\) is called ``the \(k\)th determinantal divisor of \(A\)''. It is also to be noted that the greatest common divisor of given numbers is to be taken positive and is to be put \(=0\) only when all the numbers are equal to zero. If the number \(r\) of rows of \(A\) is \(<n\), \(n\) determinantal divisors are nevertheless to be counted, by stipulating that for \(k>r\) the \(k\)th determinantal divisor is to be put \(=0\). The number of non-zero determinantal divisors of a rectangle is called its ``rank''.

If the system \(A\) is square, it is called a diagonal system when all elements outside the diagonal vanish. If \(a_1,a_2,\ldots,a_n\) are the diagonal elements of such a system, it will also be denoted by \(\operatorname{Dg}(a_1\mid a_2\mid\cdots\mid a_n)\). This diagonal system is called a ``principal system'' when none of the elements \(a\) is negative and each is a divisor of the following one. A square system \(A\) is called \Example{80}unimodular when its ``norm'' \((\operatorname{Nm} A)\) --- that is, the absolute value of its determinant --- is equal to 1. The letter \(E\) will always denote only unimodular systems; the symbol \(E_+\) will denote those of determinant \(+1\). If \(E^0\) is the diagonal system of degree \(n\) all of whose diagonal elements are equal to 1, then for every square system \(A\) of degree \(n\) one has \(AE^0=A\), \(E^0A=A\), and to every unimodular system \(E\) there belongs a second one \(E^{-1}\) for which
\[ EE^{-1}=E^{-1}E=E^0 \]
holds.

\subsection*{2. Division of square systems into classes.}

We shall first restrict ourselves to considering square systems.

\emph{Definition 1.} If \(A\) and \(B\) are square systems of the same degree \(n\), and if \(A\) can be represented as a product in which \(B\) occurs as a factor, then we say: ``The class of the system \(A\) \((\operatorname{Cl} A)\) is divisible by the class of the system \(B\).''

If \(\operatorname{Cl} A\) is divisible by \(\operatorname{Cl} B\) and \(\operatorname{Cl} B\) is divisible by \(\operatorname{Cl} C\), then, as is immediately seen, \(\operatorname{Cl} A\) is also divisible by \(\operatorname{Cl} C\).

\emph{Definition 2.} Two classes are called equal when each is divisible by the other.

The admissibility of these definitions is easily verified. --- All square systems are accordingly divided \NFolio{3}{3}into classes; each class is completely determined by a single system contained in it.

The problems now arise: given two square systems \(A\) and \(B\), to decide whether \(\operatorname{Cl} A\) is divisible by \(\operatorname{Cl} B\), or whether the systems \(A\) and \(B\) belong to the same class. These questions are decided by two theorems, probably first developed by Frobenius, which in what follows will be called Fundamental Theorems I and II.

\emph{Fundamental Theorem I.} In order that two square systems \(A\) and \(B\) belong to the same class, it is necessary and sufficient that they possess the same determinantal divisors. If this requirement is fulfilled, \(A\) can always be represented in the form
\[ A=EBE' \]
and, if in addition the determinants of \(A\) and \(B\) agree also in sign, also in the form
\[ A=E_+BE'_+. \]

To this theorem there is joined a second one, which at the same time reveals an important property of the determinantal divisors.

Ia. Every class contains one and only one principal system.

Let \(\operatorname{Dg}(e_1\mid e_2\mid\cdots\mid e_n)\) be a principal system, and let \(d_1,d_2,\ldots,d_n\) be its determinantal divisors. Then \(d_k=e_1\cdot e_2\cdots e_k\). Hence, if \(d_1,d_2,\ldots,d_n\) are the determinantal divisors of any square system and the first \(r\) of them are non-zero, then
\[ e_1=d_1,\qquad e_2={d_2\over d_1},\quad \ldots,\quad e_r={d_r\over d_{r-1}},\qquad e_{r+1}=0,\ldots,e_n=0 \]
are the elements of the principal system of its class; hence, among the quotients
\[ {d_1\over 1},\quad {d_2\over d_1},\quad \ldots,\quad {d_r\over d_{r-1}}, \]
each is a divisor of the following one.

The diagonal elements of the principal system are called the ``elementary divisors'' or ``invariants'' of its class, or also of every system of this class. In what follows classes are denoted by capital Greek letters, or by giving their invariants; thus, if \(a_1,a_2,\ldots,a_n\) are the invariants of \(\operatorname{Cl} A=\Alpha\), we write
\[ \Alpha=\operatorname{Cl}(a_1\mid a_2\mid\cdots\mid a_n). \]
All systems of a class \(\Alpha\) agree in degree, rank, norm, and determinantal divisors, and consequently one can speak of the degree, rank, and so on of the class \(\Alpha\).

\emph{Fundamental Theorem II.} The class \(\Alpha\) is divisible by the class \(\Beta\) if and only if each invariant of \(\Alpha\) is divisible by the corresponding invariant of \(\Beta\).

To simplify expression, we now introduce a few elementary notations. The greatest common divisor of \(s\) numbers \(a_1,a_2,\ldots,a_s\) \NFolio{3}{4}will be denoted by
\[ (a_1,a_2,\ldots,a_s), \]
and their least common multiple by
\[ [a_1,a_2,\ldots,a_s]. \]
The latter is to be put \(=0\) as soon as one of the numbers \(a\) vanishes; otherwise it is to be taken positive. --- Now let \(\Alpha_1,\Alpha_2,\ldots,\Alpha_s\) be classes of degree \(n\), let
\[ \Alpha_i=\operatorname{Cl}(a_{i1}\mid a_{i2}\mid\cdots\mid a_{in})\qquad (i=1,\ldots,s), \]
and put
\[ (a_{1k},a_{2k},\ldots,a_{sk})=d_k,\qquad [a_{1k},a_{2k},\ldots,a_{sk}]=c_k \qquad (k=1,\ldots,n). \]
Then \(d_1,d_2,\ldots,d_n\) form the system of invariants of a certain class of degree \(n\), and the same is true of the numbers \(c_1,c_2,\ldots,c_n\). The first of these classes is denoted by
\[ (\Alpha_1,\Alpha_2,\ldots,\Alpha_s), \]
the second by
\[ [\Alpha_1,\Alpha_2,\ldots,\Alpha_s]. \]
Thus \((\Alpha_1,\Alpha_2,\ldots,\Alpha_s)\) is the greatest common divisor, and \([\Alpha_1,\Alpha_2,\ldots,\Alpha_s]\) the least common multiple, of the classes \(\Alpha_1,\Alpha_2,\ldots,\Alpha_s\). That is, the divisors common to all the classes \(\Alpha_1,\ldots,\Alpha_s\) are exactly the divisors of \((\Alpha_1,\ldots,\Alpha_s)\), and the multiples common to all the classes \(\Alpha_1,\Alpha_2,\ldots,\Alpha_s\) are exactly the multiples of \([\Alpha_1,\ldots,\Alpha_s]\). --- The class of degree \(n\) whose invariants are all equal to 1, and which is therefore a divisor of every class of degree \(n\), will be denoted by \(\Epsilon^{(n)}\) (or simply by \(\Epsilon\) when the degree is clear from the context). --- Two classes \(\Alpha,\Beta\) are called relatively prime when \((\Alpha,\Beta)=\Epsilon\).

\subsection*{3. Classes of positive norm.}

Let \(\Alpha=\operatorname{Cl}(a_1\mid a_2\mid\cdots\mid a_n)\) be a class of positive norm and \(\operatorname{Nm} \Alpha=a\) the product of the relatively prime numbers \(a',a''\); then \(\Alpha\) has only one divisor \(\Alpha'\) of norm \(a'\) and one divisor \(\Alpha''\) of norm \(a''\). These classes
\[ \Alpha'=\operatorname{Cl}((a_1,a')\mid(a_2,a')\mid\cdots\mid(a_n,a')), \]
\[ \Alpha''=\operatorname{Cl}((a_1,a'')\mid(a_2,a'')\mid\cdots\mid(a_n,a'')) \]
are called ``components'' of \(\Alpha\); \(\Alpha\) is ``decomposable'' into the components \(\Alpha'\) and \(\Alpha''\). The characteristic relations for this decomposability are
\[ (\Alpha',\Alpha'')=\Epsilon, \qquad [\Alpha',\Alpha'']=\Alpha. \]
The decomposition of \(\Alpha\) can be continued until one reaches primary classes, i.e. classes whose norm is a power of a prime. In general, if \(m\) is \NFolio{3}{5}a positive integer and \(p\) a prime, let \(\underset{p}{m}\) denote the highest power of \(p\) dividing \(m\); correspondingly put
\[ \underset{p}{\Alpha}=\operatorname{Cl}(\underset{p}{a_1}\mid\underset{p}{a_2}\mid\cdots\mid\underset{p}{a_n}). \]
Then \(\underset{p}{\Alpha}\) is the primary component of \(\Alpha\) corresponding to the prime \(p\). For primes \(p\) which do not divide \(\operatorname{Nm} \Alpha\), one has \(\underset{p}{\Alpha}=\Epsilon\). Every class \(\Alpha\) of positive norm can be decomposed into primary components in one way only, and is the least common multiple of these components. If \(\Alpha\) is divisible by \(\Beta\), then for every prime \(p\), \(\underset{p}{\Alpha}\) is divisible by \(\underset{p}{\Beta}\); and if for every prime \(p\), \(\underset{p}{\Alpha}\) is divisible by \(\underset{p}{\Beta}\), then \(\Alpha\) is divisible by \(\Beta\). If \(\Alpha_1,\Alpha_2,\ldots,\Alpha_s,\Delta,\Gamma\) are classes of positive norm, then the relations
\[ (\Alpha_1,\Alpha_2,\ldots,\Alpha_s)=\Delta,\qquad [\Alpha_1,\Alpha_2,\ldots,\Alpha_s]=\Gamma \]
are respectively equivalent to the systems of relations
\[ (\underset{p}{\Alpha_1},\underset{p}{\Alpha_2},\ldots,\underset{p}{\Alpha_s})=\underset{p}{\Delta}, \qquad [\underset{p}{\Alpha_1},\underset{p}{\Alpha_2},\ldots,\underset{p}{\Alpha_s}]=\underset{p}{\Gamma}. \]

\subsection*{4. Division of rectangular systems into classes.}

In order now to include all rectangular systems among the classes, let it be stipulated that every rectangular system \(A\) belongs to the class which possesses the same determinantal divisors as \(A\). If the invariants of the class \(\operatorname{Cl} A\) are also called the invariants of the system \(A\), then the following theorem holds:

If \(A\) and \(B\) are rectangular systems, then in order that an equation of the form
\[ A=P\cdot B\cdot Q \]
be possible, it is necessary and sufficient that \(\operatorname{Rg} A\le \operatorname{Rg} B\) and that each positive invariant of \(A\) be divisible by the corresponding invariant of \(B\).

If \(A\) and \(B\) have the same degree, this condition amounts to \(\operatorname{Cl} A\) being divisible by \(\operatorname{Cl} B\). If the rectangles \(A\) and \(B\) have the same degree \((n)\) and the same number of rows \((r)\), and if \(\operatorname{Cl} A\) is divisible by \(\operatorname{Cl} B\), then in an equation of the form \(A=P\cdot B\cdot Q\) the systems \(P\) and \(Q\) are square systems; and if \(\operatorname{Cl} A=\operatorname{Cl} B\), it can always be arranged that \(P\) and \(Q\) are unimodular.

\section*{§ 2. Modules.}

\NFolio{3}{6}According to Dedekind, a system of numbers is called a ``\Example{55}module'' if the difference of any two numbers of the system again belongs to the system. The module \(\mathfrak a\) is said to be divisible by the module \(\mathfrak b\) (a multiple of \(\mathfrak b\), and \(\mathfrak b\) a divisor of \(\mathfrak a\)) when every number of \(\mathfrak a\) is also contained in \(\mathfrak b\). If the numbers
\[ \alpha_1,\alpha_2,\ldots,\alpha_r \]
belong to the module \(\mathfrak a\), then the same is true of every number of the form
\begin{equation} \alpha=c_1\alpha_1+c_2\alpha_2+\cdots+c_r\alpha_r, \tag{1} \end{equation}
where the coefficients \(c\) are rational integers. The module \(\mathfrak a\) is called finite when one can take from it a finite number of numbers \(\alpha_1,\alpha_2,\ldots,\alpha_r\) such that every number of \(\mathfrak a\) can be represented in the form (1). The numbers \(\alpha_1,\alpha_2,\ldots,\alpha_r\) are then said to form a basis of \(\mathfrak a\), and this will be indicated by writing
\[ \mathfrak a=\operatorname{Md}(\alpha_1,\alpha_2,\ldots,\alpha_r). \]
The basis is called reduced if the expression (1) can vanish only by all coefficients vanishing. Then every number \(\alpha\) of \(\mathfrak a\) can be brought into the form (1) in only one way; every basis of \(\mathfrak a\) consists of at least \(r\) numbers; and the module \(\mathfrak a\) is called \(r\)-termed. Every multiple of an \(r\)-termed module is at most \(r\)-termed.

Suppose one has an \(n\)-termed module
\[ \mathfrak e=\operatorname{Md}(\eta_1,\eta_2,\ldots,\eta_n). \]
If one considers only numbers of this module and performs no operations on them other than addition and subtraction, the basis elements \(\eta_1,\eta_2,\ldots,\eta_n\) may be treated as indeterminate quantities. This amounts to considering, in place of the numbers contained in \(\mathfrak e\)
\[ \eta=c_1\eta_1+\cdots+c_n\eta_n, \]
the systems of the \(n\) coefficients
\[ c_1,c_2,\ldots,c_n \]
by which the numbers \(\eta\) are assembled from the numbers \(\eta_1,\eta_2,\ldots,\eta_n\). Such a system of coefficients will always be thought of as arranged in a horizontal row. Doing this, while otherwise retaining the notation used so far, we shall understand by a module a totality of systems or ``rows'' \(\sigma\) which reproduce themselves under subtraction.

\NFolio{3}{7}Now let
\[ \mathfrak a=\operatorname{Md}(\alpha_1,\alpha_2,\ldots,\alpha_r) \]
be any module. If one forms the rectangle \(A\) whose rows are \(\alpha_1,\alpha_2,\ldots,\alpha_r\), then the module \(\mathfrak a\) is completely determined by it. We call the rectangle \(A\) a basis of the module \(\mathfrak a\) and write
\[ \mathfrak a=\operatorname{Md} A. \]
The necessary and sufficient condition that the module \(\mathfrak b=\operatorname{Md} B\) be divisible by the module \(\mathfrak a=\operatorname{Md} A\) is evidently the existence of an equation of the form
\[ B=P\cdot A. \]
Taking account of the definitions and theorems given in § 1, it follows that:

If the rectangles \(A_1,A_2,\ldots\) are bases of one and the same module \(\mathfrak a\), then they all belong to the same class. It is convenient to call this class the class of the module \(\mathfrak a\), so that
\[ \operatorname{Cl} A_1=\operatorname{Cl} A_2=\cdots=\operatorname{Cl}\mathfrak a. \]
By transferring to the modules belonging to a class the concepts previously introduced for the class itself, it is then clear what is to be understood by the degree, rank, norm of a module \(\mathfrak a\) \((\operatorname{Gd}\mathfrak a,\operatorname{Rg}\mathfrak a,\operatorname{Nm}\mathfrak a)\), and by its determinantal divisors and invariants. One sees that the rank of a module is the same thing as what was earlier called the number of its terms, so that a module of rank \(r\) is \(r\)-termed. --- Divisibility can of course occur only between modules of the same degree.

I now state several important theorems from the theory of modules, which will be used frequently later.

I. If \(\operatorname{Rg}\mathfrak a=r\), the module \(\mathfrak a\) possesses a basis of \(k\) systems if and only if \(k\ge r\). Since \(\operatorname{Gd}\mathfrak a\ge\operatorname{Rg}\mathfrak a\), every module of degree \(n\) also possesses a basis of \(n\) systems (a square basis).

II. Every module \(\mathfrak a\) possesses a square basis of the form \(AE\), where \(A\) is the principal system of \(\operatorname{Cl}\mathfrak a\).

The class \(\Epsilon^{(n)}\) contains only one module; this module is a divisor of every module of degree \(n\), and will be denoted by \(\mathfrak e^{(n)}\) (or \(\mathfrak e\)). Every unimodular system of degree \(n\) is a basis of \(\mathfrak e^{(n)}\). --- Theorem II can therefore also be formulated as follows:

IIa. If \(\operatorname{Cl}\mathfrak a=\Alpha=\operatorname{Cl}(a_1\mid a_2\mid\cdots\mid a_n)\), one can give \(n\) rows \(\alpha_1,\alpha_2,\ldots,\alpha_n\) such that
\[ \operatorname{Md}(\alpha_1,\alpha_2,\ldots,\alpha_n)=\mathfrak e, \qquad \operatorname{Md}(a_1\cdot\alpha_1,a_2\cdot\alpha_2,\ldots,a_n\cdot\alpha_n)=\mathfrak a. \]
If \(\operatorname{Rg}\mathfrak a=r\), then \(\mathfrak a\) is also equal to \(\operatorname{Md}(a_1\alpha_1,\ldots,a_r\alpha_r)\).

\NFolio{3}{8}III. If the module \(\mathfrak a\) is a multiple of \(\mathfrak b\), then \(\operatorname{Cl}\mathfrak a\) is a multiple of \(\operatorname{Cl}\mathfrak b\); and if the class \(\Alpha\) is a multiple of \(\Beta\), then every module of \(\Alpha\) has at least one divisor within \(\Beta\), and every module of \(\Beta\) has at least one multiple within \(\Alpha\).

IV. If \(\mathfrak a\) is a multiple of \(\mathfrak b\) and \(\operatorname{Cl}\mathfrak a\) is a divisor of \(\operatorname{Cl}\mathfrak b\), then \(\mathfrak a=\mathfrak b\).

Let \(\mathfrak a_1=\operatorname{Md} A_1\), \(\mathfrak a_2=\operatorname{Md} A_2\), \ldots, \(\mathfrak a_s=\operatorname{Md} A_s\) be modules of the same degree \(n\). They possess a greatest common divisor, that is, there exists a definite module \(\mathfrak d\) with the property that every divisor common to the modules \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\) is a divisor of \(\mathfrak d\), and conversely. The rectangle whose rows are all the rows of the rectangles \(A_1,A_2,\ldots,A_s\) is a basis of this module. The modules \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\) also possess a least common multiple, that is, there exists a definite module \(\mathfrak c\) with the property that every common multiple of the modules \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\) is a multiple of \(\mathfrak c\), and conversely. Simple considerations show how to find a basis of this module \(\mathfrak c\) by a finite number of operations, even in the cases in which some of the modules \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\) have vanishing norm. We denote by
\[ (\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s), \qquad [\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s]\footnote{Bei Dedekind \(\mathfrak a_1+\mathfrak a_2+\cdots+\mathfrak a_s\) bez. \(\mathfrak a_1-\mathfrak a_2-\cdots-\mathfrak a_s\).} \]
the greatest common divisor and the least common multiple of the modules \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\), respectively.

The fact that the module \(\mathfrak a\) is a multiple of the module \(\mathfrak b\) may be expressed by either of the equations
\[ (\mathfrak a,\mathfrak b)=\mathfrak b, \qquad [\mathfrak a,\mathfrak b]=\mathfrak a, \]
but also, since \((\mathfrak a,\mathfrak b)\) is in any case a divisor of \(\mathfrak b\), (by Theorem IV) through the equation
\[ \operatorname{Cl}(\mathfrak a,\mathfrak b)=\operatorname{Cl}\mathfrak b. \]
This gives a simple means of recognizing whether, for two modules \(\mathfrak a,\mathfrak b\) each given by a basis, the first has the second as divisor. For then one also has a basis of \((\mathfrak a,\mathfrak b)\), so one can immediately determine the class of the module \((\mathfrak a,\mathfrak b)\) and has only to see whether it is identical with \(\operatorname{Cl}\mathfrak b\).

V. Between the norms of two modules \(\mathfrak a,\mathfrak b\), their greatest common divisor, and their least common multiple, there is the relation
\[ \operatorname{Nm}\mathfrak a\cdot\operatorname{Nm}\mathfrak b =\operatorname{Nm}(\mathfrak a,\mathfrak b)\cdot\operatorname{Nm}[\mathfrak a,\mathfrak b]. \]

If \(A\) is the principal system of the class \(\Alpha\), the module \(\operatorname{Md} A\) is called the ``principal module'' of the class \(\Alpha\). --- In order that the class \(\Alpha\) be divisible by \(\Beta\), it is \NFolio{3}{9}necessary and sufficient that the principal module of \(\Alpha\) be divisible by the principal module of \(\Beta\). The greatest common divisor (respectively, the least common multiple) of the principal modules of the classes \(\Alpha_1,\Alpha_2,\ldots,\Alpha_s\) is the principal module of the class \((\Alpha_1,\Alpha_2,\ldots,\Alpha_s)\) (respectively, \([\Alpha_1,\Alpha_3\Sic{3-1},\ldots,\Alpha_s]\)). Two modules \(\mathfrak a,\mathfrak b\) are called relatively prime when \((\mathfrak a,\mathfrak b)=\mathfrak e\).

\subsection*{2. Unimodular transformations.}

Let \(A\) and \(B\) be square systems of degree \(n\), let \(E\) be a unimodular system of the same degree, and suppose that between \(A\) and \(B\) there is an equation of the form
\begin{equation} A=CB. \tag{2} \end{equation}
Then it follows that
\begin{equation} AE=CBE. \tag{3} \end{equation}
Conversely, (2) also follows from (3). This result can be stated as follows:

If \(\operatorname{Md} A\) is divisible by \(\operatorname{Md} B\), then \(\operatorname{Md} AE\) is divisible by \(\operatorname{Md} BE\), and conversely. --- Of the relations
\begin{equation} \operatorname{Md} A=\operatorname{Md} B, \qquad \operatorname{Md} AE=\operatorname{Md} BE, \tag{4} \end{equation}
each is therefore a consequence of the other. Thus, for every square basis \(A\) of a definite module \(\mathfrak a\), \(AE\) represents the basis of a definite second module \(\mathfrak a'\). We therefore say:

``The module \(\mathfrak a\) is carried by the unimodular transformation \([E]\) into the module \(\mathfrak a'\)''

and write
\[ \mathfrak a'=\mathfrak a E. \]
The inverse transformation \([E^{-1}]\) carries \(\mathfrak a'\) back into \(\mathfrak a\). ---

From the equivalence of equations (2) and (3) it follows further that:

VI. If the module \(\mathfrak a\) is divisible by the module \(\mathfrak b\), then \(\mathfrak a E\) is divisible by \(\mathfrak bE\), and conversely.

A simple consideration then gives:

VII. The greatest common divisor (respectively, the least common multiple) of the modules \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\) is carried by the unimodular transformation \([E]\) into the greatest common divisor (respectively, the least common multiple) of the transformed modules; in other words, the identities
\[ (\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s)E =(\mathfrak a_1E,\mathfrak a_2E,\ldots,\mathfrak a_sE), \]
\[ [\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s]E =[\mathfrak a_1E,\mathfrak a_2E,\ldots,\mathfrak a_sE] \]
hold.

If \(A\) is a square basis of the module \(\mathfrak a\) and \(\mathfrak aE=\mathfrak a'\), then \(\mathfrak a'=\operatorname{Md} AE\) and \(\operatorname{Cl}\mathfrak a'=\operatorname{Cl} AE=\operatorname{Cl} A=\operatorname{Cl}\mathfrak a\). Conversely, if \(\mathfrak a'=\operatorname{Md} A'\) \NFolio{3}{10}is a module of the class \(\operatorname{Cl}\mathfrak a\) and \(A'\) is square, then by Fundamental Theorem I one may write \(A'=E_1AE_2\), and it follows that
\[ \mathfrak a'=\operatorname{Md} E_1AE_2=\operatorname{Md} AE_2=\mathfrak a E_2. \]
Thus:

VIII. A module \(\mathfrak a\) can be carried by unimodular transformations into every module of its class, but into no further module.

This is the basis for the fact that all essential properties of a module are determined by its class.

One of the most important problems to be solved will consist in determining the number of modules which belong to the same class \(\Alpha\), given by its system of invariants. We denote this number, which is a ``function of \(\Alpha\)'', by
\[ \psi(\Alpha). \]
It is easy to see that for classes whose norm vanishes, \(\psi(\Alpha)=\infty\), except in the case in which all invariants of \(\Alpha\) vanish, where evidently one must put \(\psi(\Alpha)=1\). We shall therefore be able to restrict ourselves to determining the function \(\psi\) for classes of positive norm.

\subsection*{3. Multiplication of modules by a number.}

Let \(\alpha_1,\alpha_2,\ldots,\alpha_r\) be rows of \(n\) integers each, and let \(m\) be any integer. Then the module \(\operatorname{Md}(m\alpha_1,m\alpha_2,\ldots,ma_r\Sic{3-2})\) consists of all rows which arise from the rows of the module \(\operatorname{Md}(\alpha_1,\alpha_2,\ldots,\alpha_n\Sic{3-3})\) by multiplication by \(m\). We denote it by ``\(m\cdot\mathfrak a\)'' and suppose \(m>0\). If \(\mathfrak a\) is divisible by \(\mathfrak b\), then \(m\mathfrak a\) is divisible by \(m\mathfrak b\), and conversely. If the module \(\mathfrak a\) has invariants \(a_1,a_2,\ldots,a_n\), then \(m\mathfrak a\) has invariants \(ma_1,ma_2,\ldots,ma_n\); conversely, if a module \(\mathfrak c\) has invariants \(ma_1,ma_2,\ldots,ma_n\), one may write \(\mathfrak c=m\mathfrak a'\), and then \(a_1,a_2,\ldots,a_n\) are the invariants of \(\mathfrak a'\). Hence, if \(\Alpha=\operatorname{Cl}(a_1\mid a_2\mid\cdots\mid a_n)\) is any class and if \(\operatorname{Cl}(ma_1\mid ma_2\mid\cdots\mid ma_n)=m\Alpha\) is put, the classes \(\Alpha\) and \(m\Alpha\) contain equally many modules, i.e.
\[ \text{IX.}\qquad \psi(m\cdot\Alpha)=\psi(\Alpha). \]

The class \(\Epsilon\) contains only the module \(\mathfrak e\), and hence \(m\Epsilon\) contains only the single module \(m\mathfrak e\), so that for every unimodular system \(E\) one has \(m\mathfrak eE=m\mathfrak e\).

X. In order that the module \(\mathfrak a\) be a divisor or a multiple of \(m\mathfrak e\), it is necessary (Theorem III) and sufficient that \(\operatorname{Cl}\mathfrak a=\Alpha\) be a divisor or multiple of \(m\Epsilon\).

Indeed, if the stated condition is fulfilled, the principal module \(\mathfrak a'\) of \(\Alpha\) is a divisor or multiple of \(m\mathfrak e\). By Theorem VIII one can then write \NFolio{3}{11}\(\mathfrak a=\mathfrak a'E\), whence it follows that \(\mathfrak a\) is a divisor or multiple of \(m\mathfrak eE=m\mathfrak e\). --- In entirely similar fashion one proves:

XI. If \(\Alpha\) is any class of the same degree as \(\Epsilon\), and \(\mathfrak a\) is any module of \(\Alpha\), then
\[ \operatorname{Cl}(\mathfrak a,m\mathfrak e)=(\Alpha,m\Epsilon), \qquad \operatorname{Cl}[\mathfrak a,m\mathfrak e]=[\Alpha,m\Epsilon]. \]

\subsection*{4. Modules of positive norm.}

XII. Let \(\mathfrak a\) be a module of the class \(\Alpha\), let \(\operatorname{Nm}\mathfrak a=\operatorname{Nm} \Alpha=a>0\), let \(a\) be the product of the relatively prime numbers \(a'\) and \(a''\), and let \(\Alpha'\) and \(\Alpha''\) be the components of \(\Alpha\) whose norms are \(a',a''\), respectively. Then \(\mathfrak a\) has one and only one divisor \(\mathfrak a'\) in the class \(\Alpha'\), and likewise one and only one divisor \(\mathfrak a''\) in the class \(\Alpha''\), and
\[ \mathfrak a=[\mathfrak a',\mathfrak a'']. \]

XIII. If the classes of the modules \(\mathfrak a'\) and \(\mathfrak a''\) are relatively prime, then
\[ \operatorname{Cl}[\mathfrak a',\mathfrak a'']=[\operatorname{Cl}\mathfrak a',\operatorname{Cl}\mathfrak a'']. \]

\emph{Proofs.} That, under the hypotheses of XII, \(\mathfrak a\) has a divisor \(\mathfrak a'\) in the class \(\Alpha'\) is already asserted by Theorem III. We now show that \(\mathfrak a\) has no divisor of norm \(a'\) other than \(\mathfrak a'\). Suppose there were a second such module \(\mathfrak a'_1\). Then \(\mathfrak a'\) and \(\mathfrak a'_1\) would be divisors of \(\mathfrak a\) and, by Theorem X, of \(a'\cdot\mathfrak e\); hence \([\mathfrak a',\mathfrak a'_1]\) would be a divisor of \((\mathfrak a,a'\mathfrak e)\), \(\operatorname{Cl}[\mathfrak a',\mathfrak a'_1]\) would be a divisor of \(\operatorname{Cl}(\mathfrak a,a'\mathfrak e)=(\Alpha,a'\Epsilon)=\Alpha'=\operatorname{Cl}\mathfrak a'\), and Theorem IV would imply \([\mathfrak a',\mathfrak a'_1]=\mathfrak a'\), i.e. \(\mathfrak a'_1\) is a divisor of \(\mathfrak a'\). Since, however, the norms of \(\mathfrak a'\) and \(\mathfrak a'_1\) are positive and equal, it follows that \(\mathfrak a'_1=\mathfrak a'\). Thus \(\mathfrak a\) has only one divisor \(\mathfrak a'\) in \(\Alpha'\), and likewise only one divisor \(\mathfrak a''\) in \(\Alpha''\). --- From the fact that the classes \(\Alpha'=\operatorname{Cl}\mathfrak a'\) and \(\Alpha''=\operatorname{Cl}\mathfrak a''\) are relatively prime, it already follows that \([\mathfrak a',\mathfrak a'']\) belongs to the class \(\Alpha=[\Alpha',\Alpha'']\). Namely, put \(\operatorname{Cl}[\mathfrak a',\mathfrak a'']=\Alpha_1\). Then \(\operatorname{Nm} \Alpha_1=\operatorname{Nm}[\mathfrak a',\mathfrak a'']\) is divisible by \([a',a'']=a\), while on the other hand, by Theorem V,
\[ \operatorname{Nm} \Alpha_1=\operatorname{Nm}[\mathfrak a',\mathfrak a''] ={a'\cdot a''\over \operatorname{Nm}(\mathfrak a',\mathfrak a'')} ={a\over \operatorname{Nm}(\mathfrak a',\mathfrak a'')} \]
is a divisor of \(a\), so \(\operatorname{Nm} \Alpha_1=a\). The modules \(\mathfrak a',\mathfrak a''\), which by the preceding are uniquely determined by the conditions that they have the norms \(a',a''\) and are divisors of \([\mathfrak a',\mathfrak a'']\), must therefore belong to the components \(\Alpha'_1,\Alpha''_1\) of \(\Alpha_1\) satisfying \(\operatorname{Nm} \Alpha'_1=a'\), \(\operatorname{Nm} \Alpha''_1=a''\); and these can be identical with \(\Alpha',\Alpha''\) only if also \(\Alpha_1=\Alpha\). --- Finally, since \(\mathfrak a\) is divisible by \(\mathfrak a',\mathfrak a''\), and hence also by \([\mathfrak a',\mathfrak a'']\), and since \(\operatorname{Cl}\mathfrak a=\operatorname{Cl}[\mathfrak a',\mathfrak a'']\), it follows that
\[ \mathfrak a=[\mathfrak a',\mathfrak a'']. \]
This proves Theorems XII and XIII.

\NFolio{3}{12}XIV. Let the module \(\mathfrak a\), of norm \(a(>0)\), be divisible by the module \(\mathfrak b\), of norm \(b\). Let \(a\) be the product of the relatively prime numbers \(a'\) and \(a''\), and let \(\mathfrak a',\mathfrak a''\) be the divisors of \(\mathfrak a\) which have the norms \(a',a''\). Then the modules \(\mathfrak b'=(\mathfrak a',\mathfrak b)\) and \(\mathfrak b''=(\mathfrak a'',\mathfrak b)\) have norms \(b'=(a',b)\) and \(b''=(a'',b)\), and their least common multiple is \(\mathfrak b\).

\emph{Proof.}
\[ \operatorname{Nm}[\mathfrak a',\mathfrak b] ={a'\cdot b\over \operatorname{Nm}(\mathfrak a',\mathfrak b)} \]
is a divisor of \(a'\cdot b\) and also of \(\operatorname{Nm}\mathfrak a=a=a'\cdot a''\), hence also of \(a'\cdot(a'',b)=a'\cdot b''\). Therefore
\[ \operatorname{Nm}\mathfrak b'=\operatorname{Nm}(\mathfrak a',\mathfrak b) ={a'\cdot b\over \operatorname{Nm}[\mathfrak a',\mathfrak b]} \]
is divisible by \({a'b\over a'b''}={b\over b''}=b'\). On the other hand, \(\operatorname{Nm}\mathfrak b'\) is evidently a divisor of \((a',b)=b'\). Thus \(\operatorname{Nm}\mathfrak b'=b'\), and similarly \(\operatorname{Nm}\mathfrak b''=b''\). Since \(b'\) and \(b''\) are relatively prime, it follows from XII and XIII that \(\operatorname{Nm}[\mathfrak b',\mathfrak b'']=[b',b'']=\operatorname{Nm}\mathfrak b\), and since \(\mathfrak b\) is divisible by \([\mathfrak b',\mathfrak b'']\), it must now be that \([\mathfrak b',\mathfrak b'']=\mathfrak b\).

If \(\mathfrak a'\) is a divisor of the module \(\mathfrak a\) and \(\operatorname{Cl}\mathfrak a'=\Alpha'\) is a component of \(\operatorname{Cl}\mathfrak a=\Alpha\), we call \(\mathfrak a'\) a ``component of \(\mathfrak a\)''. From XII and XIII it follows that each component of \(\Alpha\) corresponds to a definite component of \(\mathfrak a\), and each decomposition of \(\Alpha\) into two components \(\Alpha',\Alpha''\) corresponds to a decomposition of \(\mathfrak a\) into two components \(\mathfrak a'\) and \(\mathfrak a''\) such that \([\mathfrak a',\mathfrak a'']=\mathfrak a\). If \(\mathfrak a'\) is allowed to run through every module of \(\Alpha'\) and \(\mathfrak a''\) through every module of \(\Alpha''\), then \([\mathfrak a',\mathfrak a'']\) represents every module of \(\Alpha\) exactly once; hence the relation
\begin{equation} \psi(\Alpha)=\psi(\Alpha')\cdot\psi(\Alpha'') \tag{5} \end{equation}
holds. The decomposition of the module \(\mathfrak a\) can be continued until one reaches its primary components, whose norms are powers of primes. We denote by \(\underset{p}{\mathfrak a}\) the component of \(\mathfrak a\) belonging to the class \(\underset{p}{\Alpha}\). From XIV one now obtains:

XV. If \(\mathfrak a\) and \(\mathfrak b\) are modules of positive norm, then for the divisibility of \(\mathfrak a\) by \(\mathfrak b\) it is necessary and sufficient that for every prime \(p\), \(\underset{p}{\mathfrak b}\) be a divisor of \(\underset{p}{\mathfrak a}\).

It follows further that:

XVI. If \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\) are modules of positive norm, then the relations
\[ (\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s)=\mathfrak d, \qquad [\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s]=\mathfrak c \]
are respectively equivalent to the systems of relations
\[ (\underset{p}{\mathfrak a_1},\underset{p}{\mathfrak a_2},\ldots,\underset{p}{\mathfrak a_s})=\underset{p}{\mathfrak d}, \qquad [\underset{p}{\mathfrak a_1},\underset{p}{\mathfrak a_2},\ldots,\underset{p}{\mathfrak a_s}]=\underset{p}{\mathfrak c}. \]
Finally, from (5) one also obtains the formula
\NFolio{3}{13}\[ \text{XVII.}\qquad \psi(\Alpha)=\prod_p \psi(\underset{p}{\Alpha}), \]
where the product ranges over all primes, or only over those which divide \(\operatorname{Nm} \Alpha\), since for the others \(\underset{p}{\Alpha}=\Epsilon\) and \(\psi(\underset{p}{\Alpha})=1\).

\section*{§ 3. Congruences; the functions \(\varphi_r\) and \(\varphi\).}

Two rows \(\sigma,\sigma'\) each of \(n\) elements are called congruent modulo the module \(\mathfrak a\) of degree \(n\) ---
\[ \sigma\equiv\sigma'\pmod{\mathfrak a} \]
--- when \(\sigma-\sigma'\) belongs to the module \(\mathfrak a\). If \(R,R'\) are rectangles of degree \(n\) with \(r\) rows each, then
\[ R\equiv R'\pmod{\mathfrak a} \]
means that each row of \(R\) is congruent to the corresponding row of \(R'\). Each row of \(n\) elements represents a definite residue of the module \(\mathfrak a\), in the sense that congruent rows are regarded as representatives of the same residue. Likewise, a rectangle of degree \(n\) with \(r\) rows represents a definite \(r\)-rowed residue of \(\mathfrak a\). From the congruence
\[ R\equiv R'\pmod{\mathfrak a} \]
it follows that
\[ RE\equiv R'E\pmod{\mathfrak aE}, \]
where \(E\) denotes any unimodular system. Thus the unimodular transformation \([E]\), which carries \(\mathfrak a\) into \(\mathfrak a\cdot E\), at the same time carries every residue of \(\mathfrak a\) into a definite residue of \(\mathfrak aE\). Since the transformation is uniquely reversible, it establishes a one-to-one correspondence between the residues of \(\mathfrak a\) and those of \(\mathfrak aE\). From this and from § 2, VIII it follows that for all modules of a class, the number of residues with a given number of rows is the same. Consideration of the principal module of a class \(\Alpha\) shows that, if \(\operatorname{Nm} \Alpha\ne 0\), the number of one-row residues of a module of \(\mathfrak a\Sic{3-5}\) is equal to \(\operatorname{Nm} \Alpha\), and consequently the number of \(r\)-rowed residues is equal to \((\operatorname{Nm} \Alpha)^r\). If, on the other hand, \(\operatorname{Nm} \Alpha=0\), then the number of residues is evidently infinite.

If to a basis of the module \(\mathfrak a\) one adjoins the rows of a rectangle \(R\), one obtains a basis of the module
\[ (\mathfrak a,\operatorname{Md} R), \]
\NFolio{3}{14}which, for brevity, we shall denote simply by
\[ (\mathfrak a,R). \]
The module \((\mathfrak a,R)\) is a divisor of \(\mathfrak a\). If \(R\equiv R'\pmod{\mathfrak a}\), then
\[ (\mathfrak a,R')=(\mathfrak a,R). \]

Now suppose that \(\operatorname{Nm}\mathfrak a>0\), and that
\[ \mathfrak a=[\mathfrak a',\mathfrak a''] \]
\NFolio{3}{15}is a decomposition of \(\mathfrak a\) into components, so that \((\mathfrak a',\mathfrak a'')=\mathfrak e\). To every residue \(R\) of \(\mathfrak a\) there then corresponds a definite residue \(R'\) of \(\mathfrak a'\) and a residue \(R''\) of \(\mathfrak a''\), satisfying the congruences
\begin{equation} R\equiv R'\pmod{\mathfrak a'}, \qquad R\equiv R''\pmod{\mathfrak a''}. \tag{1} \end{equation}
Conversely, it is easily seen (for example, by comparing the numbers of residues of the modules \(\mathfrak a,\mathfrak a',\mathfrak a''\)) that to every combination of a residue of \(\mathfrak a'\) and a residue of \(\mathfrak a''\) with the same number of rows there belongs a residue \(R\) of \(\mathfrak a\) determined by the congruences (1). --- We now prove the theorem:

I. If
\[ \mathfrak a=[\mathfrak a',\mathfrak a''] \]
is a component decomposition of \(\mathfrak a\), and if the residues \(R,R',R''\) of \(\mathfrak a,\mathfrak a',\mathfrak a''\) satisfy the congruences (1), then between the modules
\[ \mathfrak b=(\mathfrak a,R), \qquad \mathfrak b'=(\mathfrak a',R'), \qquad \mathfrak b''=(\mathfrak a'',R'') \]
there is the equality
\[ \mathfrak b=[\mathfrak b',\mathfrak b'']. \]

\emph{Proof.} One has
\[ \mathfrak b'=(\mathfrak a',R')=(\mathfrak a',R)=((\mathfrak a,\mathfrak a'),R) =(\mathfrak a',(\mathfrak a,R))=(\mathfrak a',\mathfrak b), \]
and similarly \(\mathfrak b''=(\mathfrak a'',\mathfrak b)\). Hence by § 2, XIV, \([\mathfrak b',\mathfrak b'']=\mathfrak b\).

Let \(r\) be a positive integer, and let the number of \(r\)-rowed residues of \(\mathfrak a\) for which
\[ (\mathfrak a,R)=\mathfrak e \]
be denoted by
\[ \varphi_r(\mathfrak a). \]
Since for every residue \(R\) and every unimodular system \(E\) the relation
\[ (\mathfrak aE,RE)=(\mathfrak a,R)E \]
holds, the function \(\varphi_r\) has the same value for all modules of the same class. Thus \(\varphi_r(\mathfrak a)\) is a function only of the class of \(\mathfrak a\); if \(\operatorname{Cl}\mathfrak a=\Alpha\), we put
\[ \varphi_r(\mathfrak a)=\varphi_r(\Alpha). \]

We now turn to the determination of the function \(\varphi_r(\Alpha)\), excluding the case \(\operatorname{Nm} \Alpha=0\).

Again write
\[ \mathfrak a=[\mathfrak a',\mathfrak a''] \]
as a component decomposition of \(\mathfrak a\). Let \(R\) run through every \(r\)-rowed residue of \(\mathfrak a\), and let \(R',R''\) run through every combination of an \(r\)-rowed residue of \(\mathfrak a'\) and one of \(\mathfrak a''\), subject to the condition that \(R,R',R''\) are connected by congruences (1). Then I shows that the equation
\begin{equation} (\mathfrak a,R)=\mathfrak e \tag{2} \end{equation}
is equivalent to the system of equations
\begin{equation} (\mathfrak a',R')=\mathfrak e, \qquad (\mathfrak a'',R'')=\mathfrak e. \tag{3} \end{equation}
Since (2) is satisfied by \(\varphi_r(\mathfrak a)\) residues \(R\), and (3) by \(\varphi_r(\mathfrak a')\cdot\varphi_r(\mathfrak a'')\) combinations \(R',R''\), it follows that
\[ \varphi_r(\mathfrak a)=\varphi_r(\mathfrak a')\cdot\varphi_r(\mathfrak a''), \]
or, putting \(\operatorname{Cl}\mathfrak a'=\Alpha'\) and \(\operatorname{Cl}\mathfrak a''=\Alpha''\),
\[ \varphi_r(\Alpha)=\varphi_r(\Alpha')\cdot\varphi_r(\Alpha''). \]
Continuing the decomposition of \(\Alpha\) into primary components gives
\[ \text{II.}\qquad \varphi_r(\Alpha)=\prod_p \varphi_r(\underset{p}{\Alpha}). \]

Thus we can confine ourselves to determining the function \(\varphi_r\) for primary classes.

Let \(A\) be the principal system of the primary class \(\Alpha=\underset{p}{\Alpha}\), so \(\operatorname{Md} A=\mathfrak a=\underset{p}{\mathfrak a}\) is its principal module. Suppose that among the invariants of \(\Alpha\) only the last \(q\) are divisible by \(p\), while the first \(n-q\) are equal to 1. In order that, for an \(r\)-rowed rectangle \(R\), one have \((\mathfrak a,R)=\mathfrak e\), the determinants of degree \(n\) in the rectangle formed from the rows of \(A\) and \(R\) must have unity as greatest common divisor. Evidently this is possible only when \(r\ge q\). Thus for \(r<q\) one has \(\varphi_r(\Alpha)=0\). Now suppose \(r\ge q\). In order that \((\mathfrak a,R)=\mathfrak e\), it is necessary and sufficient that the determinants of degree \(q\) which can be taken from the last \(q\) columns of \(R\) should not all be divisible by \(p\). --- The module \((\mathfrak a,p\mathfrak e)\) is the principal module of the class \((\Alpha,p\Epsilon)\), whose first \(n-q\) invariants are equal to 1 and whose last \(q\) invariants are equal to \(p\). If the rectangle \(R\) satisfies \((\mathfrak a,R)=\mathfrak e\), then also \((\mathfrak a,p\mathfrak e,R)=\mathfrak e\); conversely, from \((\mathfrak a,p\mathfrak e,R)=\mathfrak e\) it follows that \((\mathfrak a,R)=\mathfrak e\). Moreover, among the representatives of a definite \(r\)-rowed residue of \((\mathfrak a,p\mathfrak e)\), there are exactly
\[ \left({\operatorname{Nm}\mathfrak a\over p^q}\right)^r \]
residues incongruent modulo \(\mathfrak a\). Hence one obtains the relation
\begin{equation} \varphi_r(\mathfrak a)=\left({\operatorname{Nm}\mathfrak a\over p^q}\right)^r\cdot \varphi_r(\mathfrak a,p\mathfrak e). \tag{4} \end{equation}

\NFolio{3}{16}Two rectangles \(R_1,R_2\) are congruent modulo \((\mathfrak a,p\mathfrak e)\) when the rectangles \(R'_1,R'_2\) formed from their last \(q\) columns are congruent modulo \(p\). (The statement that two rectangles of the same degree and the same number of rows are congruent modulo a number means that corresponding elements are congruent modulo that number.) Hence \(\varphi_r(\mathfrak a,p\mathfrak e)\) is the number of rectangles, incongruent modulo \(p\), with \(r\) rows and \(q\) \((\le r)\) columns, in which not all determinants of degree \(q\) are divisible by \(p\). This number, as a simple calculation gives,\footnote{Compare C. Jordan, \emph{Traité des substitutions}, no. 123.} is
\[ p^{qr}\left(1-{1\over p^r}\right) \left(1-{1\over p^{r-1}}\right) \cdots \left(1-{1\over p^{r-q+1}}\right), \]
and therefore, taking (4) into account,
\begin{equation} \varphi_r(\Alpha)=(\operatorname{Nm} \Alpha)^r \left(1-{1\over p^r}\right) \left(1-{1\over p^{r-1}}\right) \cdots \left(1-{1\over p^{r-q+1}}\right). \tag{5} \end{equation}
This equation remains correct also for \(q>r\), since in that case the expression on the right side of (5) vanishes.

Thus we have the following theorem:

III. If \(\Alpha=\underset{p}{\Alpha}\) is a primary class and if \(q\) of its invariants are divisible by \(p\) (the others therefore being equal to 1), then
\[ \varphi_r(\Alpha)=(\operatorname{Nm} \Alpha)^r \left(1-{1\over p^r}\right) \left(1-{1\over p^{r-1}}\right) \cdots \left(1-{1\over p^{r-q+1}}\right). \]
It is noteworthy that the expression for \(\varphi_r(\Alpha)\) does not contain the degree of the class \(\Alpha\) at all. We now introduce another function into the calculation, in which this degree does play a role: if \(n\) is the degree of \(\Alpha\), then \(\varphi_n(\Alpha)\) will be denoted simply by \(\varphi(\Alpha)\). For the function \(\varphi\) one has the relation
\[ \text{IIa.}\qquad \varphi(\Alpha)=\prod_p \varphi(\underset{p}{\Alpha}). \]

For abbreviation put
\[ \vartheta(p,k)=\left(1-{1\over p}\right) \left(1-{1\over p^2}\right)\cdots \left({1\over p^k}\right)\Sic{3-7}\qquad (k>0), \]
\[ \vartheta(p,0)=1. \]
Then Theorem III gives:

IIIa. If \(\Alpha=\underset{p}{\Alpha}\) is a primary class of degree \(n\), and if \(q\) of its invariants are divisible by \(p\) (so the first \(n-q\) are equal to 1), then
\[ \varphi(\Alpha)=(\operatorname{Nm} \Alpha)^n\cdot {\vartheta(p;n)\over \vartheta(p;n-q)}. \]

\section*{§ \NFolio{3}{17}4. Isomorphism; the function \(\chi\).}

\subsection*{Definition of isomorphism.}

Suppose that between the residues \(\rho\) of a module \(\mathfrak a\) and the residues \(\rho'\) of a module \(\mathfrak a'\) one can establish a one-to-one correspondence with the following property: whenever \(\rho_i,\rho_i'\) and \(\rho_k,\rho_k'\) are two pairs of corresponding residues, then \(\rho_i+\rho_k\) and \(\rho_i'+\rho_k'\) also form a pair of corresponding residues. Then the correspondence is called an ``isomorphic'' relation between \(\mathfrak a\) and \(\mathfrak a'\). Two modules \(\mathfrak a,\mathfrak a'\) which admit (at least) one isomorphic relation are called ``isomorphic to one another''.\footnote{The term isomorphic is borrowed from group theory.} Thus the relation of isomorphism is always reciprocal.

If \(\rho_1,\rho_2,\ldots\) are all residues of \(\mathfrak a\), and if \(\rho_1',\rho_2',\ldots\) are, in this order, the residues of \(\mathfrak a'\) assigned to them isomorphically, then the isomorphic relation in question will be denoted by
\[ \rho_i\parallel \rho_i'. \]
It follows easily from the definition of isomorphism that, in general,
\[ \sum_i c_i\rho_i, \qquad \sum_i c_i\rho_i' \]
are corresponding residues of \(\mathfrak a\) and \(\mathfrak a'\). If \(\mathfrak a'\) is isomorphic to \(\mathfrak a''\) and
\[ \rho_i'\parallel \rho_i'' \]
denotes an isomorphic relation between \(\mathfrak a'\) and \(\mathfrak a''\), then
\[ \rho_i\parallel \rho_i'' \]
is an isomorphic relation between \(\mathfrak a\) and \(\mathfrak a''\); it is called the relation ``composed of \(\rho_i\parallel\rho_i'\) and \(\rho_i'\parallel\rho_i''\)''. If one composes the isomorphic relation \(\rho_i\parallel\rho_i'\) successively with all distinct isomorphic relations from \(\mathfrak a'\) to \(\mathfrak a''\), one obtains the same number of isomorphic relations between \(\mathfrak a\) and \(\mathfrak a''\), and these exhaust all of them. Thus, if
\[ \chi(\mathfrak a\parallel\mathfrak a') \]
denotes the number of isomorphic relations existing between two modules \(\mathfrak a\) and \(\mathfrak a'\), then the following theorem holds:

If \(\mathfrak a\) is isomorphic to \(\mathfrak a'\), and \(\mathfrak a'\) is isomorphic to \(\mathfrak a''\), then \(\mathfrak a\) is isomorphic to \(\mathfrak a'\Sic{3-8}\) and
\[ \chi(\mathfrak a\parallel\mathfrak a'')= \chi(\mathfrak a'\parallel\mathfrak a'')= \chi(\mathfrak a\parallel\mathfrak a'). \]

The modules \(\mathfrak a,\mathfrak a',\mathfrak a''\) need not, of course, all be distinct. Taking \(\mathfrak a=\mathfrak a''\), and assuming the isomorphism of \(\mathfrak a\) and \(\mathfrak a''\Sic{3-9}\), one obtains
\[ \chi(\mathfrak a\parallel\mathfrak a')= \chi(\mathfrak a\parallel\mathfrak a)= \chi(\mathfrak a'\parallel\mathfrak a'). \]

\NFolio{3}{18}An isomorphic relation of a module \(\mathfrak a\) onto itself may be interpreted as a permutation among its residues. The permutations so obtained form a group; \(\chi(\mathfrak a\parallel\mathfrak a)\), for which we shall also simply write
\[ \chi(\mathfrak a), \]
is the order of this group.

We now examine more closely under what conditions two modules \(\mathfrak a\) and \(\mathfrak a'\) are isomorphic. It is easy to see that this is so when they belong to the same class. For if \([E]\) is a unimodular transformation carrying \(\mathfrak a\) into \(\mathfrak a'\), then (§ 2) it also carries every residue of \(\mathfrak a\) into a residue of \(\mathfrak a'\) and in this way establishes a one-to-one correspondence between the residues of \(\mathfrak a\) and those of \(\mathfrak a'\), which is immediately recognized as isomorphic.

Conversely, let us now show that two isomorphic modules \emph{of the same degree}, \(\mathfrak a,\mathfrak a'\), must also belong to the same class. On the basis of the preceding considerations, and without loss of generality, we may assume that \(\mathfrak a\) and \(\mathfrak a'\) are the principal modules within their classes. We also exclude the case in which the norms of \(\mathfrak a\) and \(\mathfrak a'\) vanish, since it is irrelevant for our purpose. Let
\[ \rho_i\parallel \rho_i' \]
be an isomorphic relation between \(\mathfrak a\) and \(\mathfrak a'\), let \(m\) be any integer, and let \(\rho_i,\rho_i'\) run successively through all residues of \(\mathfrak a,\mathfrak a'\). Then the system \(m\rho_i\) belongs to the module \(\mathfrak a\) just as often as the system \(m\rho_i'\) belongs to the module \(\mathfrak a'\). The computation of the number in question is particularly simple when \(\mathfrak a,\mathfrak a'\) are principal modules. If \(a_1,a_2,\ldots,a_n\) are the invariants of \(\mathfrak a\), and \(a_1',a_2',\ldots,a_n'\) those of \(\mathfrak a'\), one immediately sees that the number of residues \(\rho_i\) for which \(m\rho_i\) is contained in \(\mathfrak a\) is
\[ (m,a_1)\cdot(m,a_2)\cdots(m,a_n), \]
and similarly, the number of residues \(\rho_i'\) for which \(m\cdot\rho_i'\) belongs to \(\mathfrak a'\) is
\[ (m,a_1')\cdot(m,a_2')\cdots(m,a_n'). \]
Hence for every integer \(m\) the equality
\[ (m,a_1)(m,a_2)\cdots(m,a_n)=(m,a_1')(m,a_2')\cdots(m,a_n') \]
must hold; and this, as a simple consideration shows, can occur only when
\[ a_1=a_1',\quad a_2=a_2',\quad\ldots,\quad a_n=a_n', \]
that is, when \(\mathfrak a\) and \(\mathfrak a'\) belong to the same class.

\NFolio{3}{19}Nevertheless two modules of different degrees may certainly be isomorphic; the question of the isomorphism of two modules is settled by the following theorem.

I. Two modules are isomorphic if and only if their systems of invariants are identical after the invariants which reduce to \(1\) have been removed.

To prove that the stated condition is sufficient, suppose that the module \(\mathfrak a\) has invariants
\[ a_1=1,\ldots,a_r=1,a_{r+1},a_{r+2},\ldots,a_n, \]
and that the module \(\mathfrak a'\) has invariants
\[ a_1'=a_{r+1},\quad a_2'=a_{r+2},\quad\ldots,\quad a_{n-r}'=a_n. \]
We must show that \(\mathfrak a\) and \(\mathfrak a'\) are isomorphic. We may assume \(\mathfrak a\) and \(\mathfrak a'\) to be principal modules, and under this assumption the proof is very simple. Let
\[ \rho_1,\rho_2,\ldots \]
be a complete system of residues with respect to \(\mathfrak a\), and let \(\rho_i'\) denote the row obtained from \(\rho_i\) by deleting the first \(r\) elements. Then it follows at once that
\[ \rho_1',\rho_2',\ldots \]
form a complete system of residues of \(\mathfrak a'\), and that
\[ \rho_i\parallel\rho_i' \]
defines an isomorphic relation between \(\mathfrak a\) and \(\mathfrak a'\). Combining this result with the earlier one, according to which modules of the same degree are isomorphic only when they belong to the same class, makes clear the necessity of the condition stated in Theorem I.

Some simple consequences for the function \(\chi\) may be drawn from this theorem. First, one sees that for all modules \(\mathfrak a\) of a class \(\Alpha\), \(\chi\) has the same value, so that the symbol \(\chi(\mathfrak a)\) may conveniently be replaced by
\[ \chi(\Alpha). \]
Moreover one has:

II. If the systems of invariants of the classes \(\Alpha\) and \(\Alpha'\) are identical after the invariants reducing to \(1\) have been removed, then
\[ \chi(\Alpha)=\chi(\Alpha'). \]

\section*{§ \NFolio{3}{20}5. Relation among the functions \(\varphi\), \(\chi\), \(\psi\).}

The functions \(\varphi,\chi,\psi\) considered here stand in a very simple relation to one another, made clear by the following argument.

Let \(\Alpha\) be a class of degree \(n\), let \(\mathfrak a\) be a module in \(\Alpha\), and let \(R\) be an \(r\)-rowed residue of \(\mathfrak a\). Then, as a simple consideration shows, the following theorem holds: in order that
\begin{equation} (\mathfrak a,R)=\mathfrak e \tag{1} \end{equation}
hold, it is necessary and sufficient that for every row \(\rho\) of \(n\) elements one can find a row \(\sigma\) of \(r\) elements satisfying the congruence
\begin{equation} \sigma R\equiv\rho\pmod{\mathfrak a}. \tag{2} \end{equation}
--- Now suppose that (1) is satisfied and that \(r=n\). Then all \(\sigma\) for which \(\sigma R\) is contained in \(\mathfrak a\) form a module \(\mathfrak a'\) of degree \(n\); all \(\sigma\) satisfying a congruence of the form (2), where \(\rho\) is regarded as given, are representatives of a definite residue of \(\mathfrak a'\); and conversely, for all representatives of a definite residue of \(\mathfrak a'\), \(\sigma R\) represents one and the same residue of \(\mathfrak a\). Thus one obtains a one-to-one correspondence between the residues of \(\mathfrak a\) and those of \(\mathfrak a'\) by making the residue \(\sigma\) of \(\mathfrak a'\) correspond to the residue \(\sigma R\) of \(\mathfrak a\). This relation is, as one easily sees, an isomorphic one. It follows that the module \(\mathfrak a'\) belongs to the class \(\Alpha\) (§ 4, I). We shall say that the residue \(R\) of \(\mathfrak a\) belongs to the module \(\mathfrak a'\), and we shall denote the isomorphic relation mediated by \(R\) by \([R]\).

If \(R'\) is also an \(n\)-rowed residue of \(\mathfrak a\) satisfying condition (1), but distinct from \(R\), then \(R'\) may well belong to the same module \(\mathfrak a\Sic{3-11}\), but the isomorphic relation \([R']\) is different from \([R]\). Otherwise, for every row \(\sigma\) the congruence
\[ \sigma R\equiv\sigma R'\pmod{\mathfrak a} \]
would have to hold; and by putting for \(\sigma\) successively the rows of the system
\[ E^0=\begin{pmatrix} 1&0&0&\cdots&0\\ 0&1&0&\cdots&0\\ 0&0&1&\cdots&0\\ \vdots&&&&\\ 0&0&0&\cdots&1 \end{pmatrix}, \]
one would infer the congruence
\[ R'\equiv R\pmod{\mathfrak a}. \]

\NFolio{3}{21}On the other hand, it is easy to show that, when \(R\) is allowed to run through every \(n\)-rowed residue of \(\mathfrak a\) satisfying (1), the symbol \([R]\) represents exactly once every \emph{isomorphic} relation possible between \(\mathfrak a\) and any module \(\mathfrak a'\) of \(\Alpha\). Indeed, suppose such a relation between \(\mathfrak a\) and \(\mathfrak a'\) is given. If it assigns to the residues of \(\mathfrak a'\) represented by the \(n\) rows of \(E^0\) the residues \(\rho_1,\rho_2,\ldots,\rho_n\) of \(\mathfrak a\), and if \(R\) is the \(n\)-rowed residue formed from them, then the definition of isomorphism gives that the residue \(\sigma\) of \(\mathfrak a'\) must correspond to the residue \(\sigma R\) of \(\mathfrak a\). Since every residue of \(\mathfrak a\) is thus representable in the form \(\sigma R\), it first follows that \(R\) satisfies
\[ (\mathfrak a,R)=\mathfrak e, \]
and then that the given isomorphic relation is identical with the one denoted by \([R]\).

The result of these considerations is that each of the residues \(R\), whose number is \(\varphi(\Alpha)\), belongs to a definite one of the \(\psi(\Alpha)\) modules of the class \(\Alpha\), and that to each module \(\mathfrak a'\) of \(\Alpha\) there belong \(\chi(\Alpha)\) residues \(R\), namely as many as there are isomorphic relations between \(\mathfrak a\) and \(\mathfrak a'\). Hence one obtains the important relation
\[ \text{I.}\qquad \varphi(\Alpha)=\chi(\Alpha)\cdot\psi(\Alpha). \]

From this and the formulas (§ 3, II; § 2, XVII) one obtains further
\[ \chi(\Alpha)=\prod_p \chi(\underset{p}{\Alpha}), \]
which of course could also easily be proved directly.

\section*{§ 6. Determination of the functions \(\psi\) and \(\chi\).}

From the theorems § 2, IX; § 4, II; § 5, I it is now easy to express the functions \(\psi\) and \(\chi\), first of all, as quotients of products of \(\varphi\)-functions.

If \(\Alpha=\operatorname{Cl}(a_1\mid a_2\mid\cdots\mid a_n)\) is any class of degree \(n\) and of positive norm, and if one puts
\[ \Alpha'=\operatorname{Cl}\left(1\mid {a_2\over a_1}\mid {a_3\over a_1}\mid\cdots\mid {a_n\over a_1}\right), \]
\[ \Alpha_i=\operatorname{Cl}\left({a_{i+1}\over a_i}\mid {a_{i+2}\over a_i}\mid\cdots\mid{a_n\over a_i}\right)\qquad (i=1,2,\ldots,n-1) \]
\[ \Alpha_i'=\operatorname{Cl}\left(1\mid {a_{i+2}\over a_{i+1}}\mid {a_{i+3}\over a_{i+1}}\mid\cdots\mid {a_n\over a_{i+1}}\right), \]
so that \(\Alpha_i\), \(\Alpha_i'\) are classes of degree \(n-i\), then
\NFolio{3}{22}\[ \Alpha=a_1\cdot\Alpha',\qquad \Alpha_i={a_{i+1}\over a_i}\cdot\Alpha_i', \]
\[ \psi(\Alpha)=\psi(\Alpha'),\quad \psi(\Alpha_i)=\psi(\Alpha_i'),\quad \text{(\S~2, IX)}, \]
\[ \psi(\Alpha')={\varphi(\Alpha')\over\chi(\Alpha')},\quad \psi(\Alpha_i')={\varphi(\Alpha_i')\over\chi(\Alpha_i')},\quad \text{(\S~5, I)}, \]
\[ \chi(\Alpha')=\chi(\Alpha_1),\quad \chi(\Alpha_i')=\chi(\Alpha_{i+1}),\quad \text{(\S~4, II)}, \]
\[ \chi(\Alpha_1)={\varphi(\Alpha_1)\over\psi(\Alpha_1)},\quad \chi(\Alpha_{i+1})={\varphi(\Alpha_{i+1})\over\psi(\Alpha_{i+1})},\quad \text{(\S~5, I)}, \]
and hence
\[ \psi(\Alpha)={\varphi(\Alpha')\over\varphi(\Alpha_1)}\psi(\Alpha_1), \qquad \psi(\Alpha_i)={\varphi(\Alpha_i')\over\varphi(\Alpha_{i+1})}\psi(\Alpha_{i+1}). \]
Since \(\psi(\Alpha_{n-1})=1\), it \NFolio{3}{23}follows from these relations that
\[ \text{I.}\qquad \psi(\Alpha)={\varphi(\Alpha')\varphi(\Alpha_1')\cdots\varphi(\Alpha_{n-2}') \over \varphi(\Alpha_1)\varphi(\Alpha_2)\cdots\varphi(\Alpha_{n-1})}, \]
\[ \text{II.}\qquad \chi(\Alpha)={\varphi(\Alpha)\varphi(\Alpha_1)\cdots\varphi(\Alpha_{n-1}) \over \varphi(\Alpha')\varphi(\Alpha_1')\cdots\varphi(\Alpha_{n-2}')}. \]

The further calculation, which we shall carry out only for the function \(\psi\), first requires that the case of the primary class be settled. Thus let
\[ \operatorname{Cl}(a_1\mid a_2\mid\cdots\mid a_n)=\Alpha=\underset{p}{\Alpha}= \operatorname{Cl}(p^{r_1}\mid p^{r_2}\mid\cdots\mid p^{r_n}) \]
and consequently
\[ r_1\le r_2\le\cdots\le r_n. \]
Let \(e_1,e_2,\ldots,e_k\) denote the distinct ones among the exponents \(r\) in their natural order. If \(e_1\) occurs \(s_1\) times, \(e_2\) \(s_2\) times, \ldots, \(e_k\) \(s_k\) times among the exponents \(r\), then
\begin{equation} s_1+s_2+\cdots+s_k=n. \tag{1} \end{equation}
Among the differences \(r_m-r_l\) in which \(m>l\), the difference \(e_i-e_h\) \((i>h)\) occurs \(s_h\cdot s_i\) times. Hence
\begin{align} \sum_{i>h}(e_i-e_h)s_i\cdot s_h&=\sum_{m>l}r_m-r_l \tag{2}\\ &=(1-n)r_1+(3-n)r_2+(5-n)r_3+\cdots+(n-3)r_{n-1}+(n-1)r_n. \notag \end{align}

If one now puts
\[ s_1+s_2+\cdots+s_i=t_i,\qquad (i=1,2,\ldots,k) \]
\[ \Alpha'=\operatorname{Cl}\left({a_1\over a_1}\mid{a_2\over a_2}\mid\cdots\mid{a_{t_1}\over a_{t_1}}\mid{a_{t_1+1}\over a_{t_1}}\mid\cdots\mid{a_n\over a_{t_1}}\right), \]
\[ \Alpha_i=\operatorname{Cl}\left({\alpha_{t_i+1}\over \alpha_{t_i}}\Sic{3-12}\mid{a_{t_i+2}\over a_{t_i}}\mid\cdots\mid{a_n\over a_{t_i}}\right), \]
\[ \Alpha_i'=\operatorname{Cl}\left({a_{t_i+1}\over a_{t_i+1}}\mid\cdots\mid{a_{t_{i+1}}\over a_{t_{i+1}}}\mid{a_{t_{i+1}+1}\over a_{t_{i+1}}}\mid\cdots\mid{a_n\over a_{t_{i+1}}}\right), \]
then it follows from
\begin{equation} \begin{aligned} p^{e_1}&=a_1=a_2=\cdots=a_{t_1},\\ p^{e_2}&=a_{t_1+1}=\cdots=a_{t_2},\\ &\;\;\vdots\\ p^{e_k}&=a_{t_{k-1}+1}=\cdots=a_{t_k}, \end{aligned} \tag{3} \end{equation}
that
\[ \psi(\Alpha)=\psi(\Alpha')={\varphi(\Alpha')\over\chi(\Alpha')}={\varphi(\Alpha')\over\varphi(\Alpha_1)}\psi(\Alpha_1), \]
\[ \psi(\Alpha_i)=\psi(\Alpha_i')={\varphi(\Alpha_i')\over\chi(\Alpha_i')}={\varphi(\Alpha_i')\over\varphi(\Alpha_{i+1})}\psi(\Alpha_{i+1}). \]
Taking into account that \(\psi(\Alpha_{k-1})=1\), one obtains
\begin{equation} \psi(\Alpha)= {\varphi(\Alpha')\cdot\varphi(\Alpha_1')\cdots\varphi(\Alpha_{k-2}') \over \varphi(\Alpha_1)\cdot\varphi(\Alpha_2)\cdots\varphi(\Alpha_{k-1})}. \tag{4} \end{equation}

But the classes \(\Alpha'\), \(\Alpha_i\), \(\Alpha_i'\) have respectively the degrees \(n\), \(n-t_i\), \(n-t_i\), while the numbers of their invariants divisible by \(p\) are respectively equal to \(n-t_1\), \(n-t_i\), \(n-t_{i+1}\); consequently (§ 3, IIIa)
\[ \varphi(\Alpha')=(\operatorname{Nm} \Alpha')^n {\vartheta(p;n)\over\vartheta(p;t_1)}=(\operatorname{Nm} \Alpha')^n {\vartheta(p;n)\over\vartheta(p;s_1)}, \]
\[ \varphi(\Alpha_i)=(\operatorname{Nm} \Alpha_i)^{n-t_i}\vartheta(p;n-t_i), \]
\[ \varphi(\Alpha_i')=(\operatorname{Nm} \Alpha_i')^{n-t_i} {\vartheta(p;n-t_i)\over\vartheta(p;t_{i+1}-t_i)} = (\operatorname{Nm} \Alpha_i')^{n-t_i}{\vartheta(p;n-t_i)\over\vartheta(p;s_{i+1})}, \]
and so, by (4),
\begin{equation} \psi(\Alpha)= { (\operatorname{Nm} \Alpha')^n\cdot(\operatorname{Nm} \Alpha_1')^{n-t_1}\cdots(\operatorname{Nm} \Alpha_{k-2}')^{n-t_{k-2}} \over (\operatorname{Nm} \Alpha_1)^{n-t_1}\cdot(\operatorname{Nm} \Alpha_2)^{n-t_2}\cdots(\operatorname{Nm} \Alpha_{k-1})^{n-t_{k-1}} }\cdot {\vartheta(p;n)\over\vartheta(p;s_1)\vartheta(p;s_2)\cdots\vartheta(p;s_k)}. \tag{5} \end{equation}
Now
\[ { (\operatorname{Nm} \Alpha_{i-1}')^{n-t_{i-1}} \over (\operatorname{Nm} \Alpha_i)^{n-t_i} } =\left({\operatorname{Nm} \Alpha_{i-1}'\over\operatorname{Nm} \Alpha_i}\right)^{n-t_i}\cdot(\operatorname{Nm} \Alpha_{i-1}')^{t_i-t_{i-1}}=(\operatorname{Nm} \Alpha_{i-1}')^{t_i-t_{i-1}}, \]
and therefore
\begin{align} &{ (\operatorname{Nm} \Alpha')^n(\operatorname{Nm} \Alpha_1')^{n-t_1}\cdots(\operatorname{Nm} \Alpha_{k-2}')^{n-t_{k-2}} \over (\operatorname{Nm} \Alpha_1)^{n-t_1}(\operatorname{Nm} \Alpha_2)^{n-t_2}\cdots(\operatorname{Nm} \Alpha_{k-1})^{n-t_{k-1}} } \tag{6}\\ &\quad=\left({\operatorname{Nm} \Alpha'\over\operatorname{Nm} \Alpha_1'}\right)^{t_1} \left({\operatorname{Nm} \Alpha_1'\over\operatorname{Nm} \Alpha_2'}\right)^{t_2}\cdots \left({\operatorname{Nm} \Alpha_{k-3}'\over\operatorname{Nm} \Alpha_{k-2}'}\right)^{t_{k-2}} (\operatorname{Nm} \Alpha_{k-2}')^{t_{k-1}}. \notag \end{align}
\NFolio{3}{24}Furthermore one obtains
\[ {\operatorname{Nm} \Alpha_{i-1}'\over\operatorname{Nm} \Alpha_i'}=\left({a_{t_{i+1}}\over a_{t_i}}\right)^{n-t_i}, \qquad \operatorname{Nm} \Alpha_{k-2}'=\left({a_{t_k}\over a_{t_{k-1}}}\right)^{n-t_{k-1}}, \]
\begin{align} \prod_{i=1}^{k-2}\left({\operatorname{Nm} \Alpha_{i-1}'\over\operatorname{Nm} \Alpha_i'}\right)^{t_i}\cdot (\operatorname{Nm} \Alpha_{k-2}')^{t_{k-1}} &=\prod_{i=1}^{k-1}\left({a_{t_{i+1}}\over a_{t_i}}\right)^{(n-t_i)t_i} \tag{7}\\ &=\prod_{i=1}^{n-1}\left({a_{i+1}\over a_i}\right)^{i(n-i)} =\prod_{i=1}^n a_i^{2i-1-n}. \notag \end{align}

From (5), (6), (7) one now obtains
\[ \text{III.}\qquad \psi(\Alpha)=a_1^{1-n}\cdot a_2^{3-n}\cdot a_3^{5-n}\cdots a_{n-1}^{n-3}\cdot a_n^{n-1}\cdot {\vartheta(p;n)\over\vartheta(p;s_1)\vartheta(p;s_2)\cdots\vartheta(p;s_k)} \]
or, taking (2), (3) into account,
\[ \text{IIIa.}\qquad \psi(\Alpha)=p^{\sum_{i>h}s_i s_h(e_i-e_h)}\cdot {\vartheta(p;n)\over\vartheta(p;s_1)\vartheta(p;s_2)\cdots\vartheta(p;s_k)}. \]

Let a function \(g(x;n,m)\)\footnote{It is the same function that is denoted by \((n,m)\) in Gauss's paper ``Summatio quarundam serierum singularium''.} be introduced by the equation
\begin{equation} g(x;n,m)= { (1-x^n)(1-x^{n-1})\cdots(1-x^{n-m+1}) \over (1-x)(1-x^2)\cdots(1-x^m) } \tag{8} \end{equation}
where \(n\) denotes an integer and \(m\) a positive integer; then
\begin{equation} g(x;n,m)=g(x{:}\,n-1,m)\Sic{3-13}+x^{n-m}g(x;n-1,m-1), \tag{9} \end{equation}
and this equation also holds for arbitrary integral \(m\) if it is stipulated that
\begin{equation} g(x;n,0)=1, \tag{10} \end{equation}
\begin{equation} g(x;n,m)=0\qquad (m<0). \tag{11} \end{equation}
There is also the relation
\begin{equation} g(x;n,m)=x^{m(n-m)}\cdot g\left({1\over x};n,m\right). \tag{12} \end{equation}
From equations (9), (10), (11) it follows that, for \(n\ge0\), \(g(x;n;m)\Sic{3-14}\) is an integral function of \(x\) which has only integral non-negative coefficients. For \(n\ge m\ge0\) there subsists between the functions \(g\) and \(\vartheta\) the relation
\begin{equation} g\left({1\over x};n,m\right)={\vartheta(x;n)\over\vartheta(x;m)\vartheta(x;n-m)}. \tag{13} \end{equation}

\NFolio{3}{25}If for abbreviation one puts
\begin{equation} \psi(\Alpha)=p^{\sum_{i>h}s_i s_h(e_i-e_h)}\cdot\bar\psi(\Alpha) =a_1^{1-n}\cdot a_2^{3-n}\cdots a_n^{n-1}\bar\psi(\Alpha) \tag{14} \end{equation}
then for the functions \(\psi\), \(\bar\psi\) there result the following expressions
\begin{align} \bar\psi(\Alpha)&= {\vartheta(p;n)\over\vartheta(p;s_1)\vartheta(p;n-s_1)}\cdot{\vartheta(p;n-s_1)\over\vartheta(p;s_2)\vartheta(p;n-s_1-s_2)}\cdot {\vartheta(p;n-s_1-s_2)\over\vartheta(p;s_3)\vartheta(p;n-s_1-s_2-s_3)}\cdots \tag{15}\\ &=g\left({1\over p};n,s_1\right)\cdot g\left({1\over p};n-s_1,s_2\right)\cdots g\left({1\over p};n-s_1-\cdots-s_{k-2},s_{k-1}\right), \notag \end{align}
\begin{align} \psi(\Alpha)&=p^{\sum_{i>h}s_i s_h(e_i-e_h)}\bar\psi(\Alpha)=p^{\sum_{i>h}s_h s_i(e_i-e_h-1)}\cdot p^{\sum_{i>h}s_i s_h}\cdot\bar\psi(\Alpha) \tag{16}\\ &=p^{\sum_{i>h}s_i s_h(e_i-e_h-1)}\cdot p^{s_1(n-s_1)}g\left({1\over p};n,s_1\right)\cdot p^{s_2(n-s_1-s_2)}\cdot g\left({1\over p};n-s_1,s_2\right)\cdots. \notag \end{align}
\[ \text{IIIb.}\qquad \psi(\Alpha)=p^{\sum_{i>h}s_i s_h(e_i-e_h-1)}\cdot g(p;n,s_1)\cdot g(p;n-s_1,s_2)\cdots g(p;n-s_1-\cdots-s_{k-2},s_{k-1}). \]
From this representation one sees that \(\psi(\Alpha)\) is an integral function of \(p\), further that the coefficient of the highest power of \(p\) is equal to 1 and that the remaining coefficients are non-negative integers.

For an arbitrary class \(\Alpha\) of positive norm, § 2, XVII reduces the computation of \(\psi(\Alpha)\) to the case of a primary class. If one sets
\[ \prod_p\bar\psi(\underset{p}{\Alpha})=\bar\psi(\Alpha), \]
then
\[ \psi(\Alpha)=\prod_p\left(\underset{p}{a_1}^{1-n}\cdot\underset{p}{a_2}^{3-n}\cdots\underset{p}{a_n}^{n-1}\cdot\bar\psi\,\underset{p}{\Alpha}\Sic{3-15}\right) =a_1^{1-n}\cdot a_2^{3-n}\cdots a_n^{n-1}\cdot\bar\psi(\Alpha), \]
so that equation (14) holds in general.

Applying the results obtained to the case \(n=2\), one obtains, for \(\Alpha=\operatorname{Cl}(a_1\mid a_2)\),
\[ \psi(\Alpha)={a_2\over a_1}\bar\psi(\Alpha) ={a_2\over a_1}\prod_p\bar\psi(\underset{p}{\Alpha}) ={a_2\over a_1}\prod_{(p,\frac{a_2}{a_1})=p}{\vartheta(p;2)\over(\vartheta(p;1))^2} ={a_2\over a_1}\prod_{(p,\frac{a_2}{a_1})=p}\left(1+{1\over p}\right), \]
\NFolio{3}{26}where the product extends over the primes dividing \({a_2\over a_1}\).

\emph{Example.} For
\[ a_1=3,\quad a_2=90 \]
one has
\[ {a_2\over a_1}=30=2\cdot 3\cdot 5, \]
\[ \psi(\Alpha)=30\cdot{3\over2}\cdot{4\over3}\cdot{6\over5}=72. \]
For
\[ n=3,\quad \Alpha=\operatorname{Cl}(a_1\mid a_2\mid a_3) \]
one has
\[ \psi(\Alpha)=\left({a_3\over a_1}\right)^2\bar\psi(\Alpha) =\left({a_3\over a_1}\right)^2 \prod_{(p,\frac{a_3}{a_1})=p}{\vartheta(p;3)\over\vartheta(p;1)\vartheta(p;2)}\cdot \prod_{(p,\frac{a_2}{a_1},\frac{a_3}{a_2})=p} {\vartheta(p;2)\over\vartheta(p;1)\vartheta(p;1)}, \]
\[ \psi(\Alpha)=\left({a_3\over a_1}\right)^2\cdot \prod_{(p,\frac{a_3}{a_1})=p}\left(1+{1\over p}+{1\over p^2}\right) \prod_{(p,\frac{a_2}{a_1},\frac{a_3}{a_2})=p} \left(1+{1\over p}\right), \]
where the first product extends over the primes dividing \({a_3\over a_1}\), the second over those dividing both \({a_2\over a_1}\) and \({a_3\over a_2}\).

\emph{Example.} For
\[ a_1=2,\qquad a_2=210,\qquad a_3=6930 \]
one has
\[ {a_3\over a_1}=3465=3^2\cdot5\cdot7\cdot11, \qquad {a_2\over a_1}=105=3\cdot5\cdot7, \qquad {a_3\over a_2}=33=3\cdot11. \]
\[ \psi(\Alpha)=(3465)^2\cdot {13\over9}\cdot {31\over25}\cdot {57\over49}\cdot {133\over121}\cdot {4\over3}=36\,661\,716. \]

\section*{§ 7. Introduction of some functions depending on several classes.}

The function \(\psi\) forms the basis for determining other functions which are important for the theory of modules and which will be treated below. We shall consider only modules and classes of positive norm.

A module \(\mathfrak a\) of positive norm has, as one easily sees, only finitely many divisors, which (§ 2, III) are distributed among those classes that are divisors of \(\operatorname{Cl}\mathfrak a\). We now \NFolio{3}{27}focus on the divisors of \(\mathfrak a\) which belong to a specified class \(\Beta\). If
\[ \mathfrak b_1,\mathfrak b_2,\ldots,\mathfrak b_l \]
are these modules and \(E\) denotes a unimodular system, then (§ 2, VI)
\[ \mathfrak b_1E,\mathfrak b_2E,\ldots,\mathfrak b_lE \]
are all divisors of \(\mathfrak aE\) within the class \(\Beta\). It follows that the number of divisors of \(\mathfrak a\) within \(\Beta\) depends only on the classes \(\Alpha=\operatorname{Cl}\mathfrak a\) and \(\Beta\). We denote this number by
\[ t(\Alpha\mid \Beta). \]
Similarly, the number of multiples which a module \(\mathfrak b\) of class \(\Beta\) possesses within the class \(\Alpha\) is a function solely of the classes \(\Alpha\) and \(\Beta\). Let it be denoted by
\[ v(\Alpha\mid \Beta). \]
The number of pairs of modules \(\mathfrak a_i,\mathfrak b_k\) satisfying
\[ \operatorname{Cl}\mathfrak a_i=\Alpha, \qquad \operatorname{Cl}\mathfrak b_k=\Beta, \qquad (\mathfrak a_i,\mathfrak b_k)=\mathfrak b_k \]
is represented by each of the expressions \(\psi(\Alpha)\cdot t(\Alpha\mid\Beta)\) and \(\psi(\Beta)\cdot v(\Alpha\mid\Beta)\). Thus
\[ \text{I.}\qquad \psi(\Alpha)\cdot t(\Alpha\mid\Beta)=\psi(\Beta)\cdot v(\Alpha\mid\Beta). \]
Furthermore § 2, XV gives the formulas
\[ \text{II.}\qquad t(\Alpha\mid \Beta)=\prod_p t(\underset{p}{\Alpha}\mid \underset{p}{\Beta}), \]
\[ \text{III.}\qquad v(\Alpha\mid \Beta)=\prod_p v(\underset{p}{\Alpha}\mid \underset{p}{\Beta}). \]
From § 2, III we know that \(t(\Alpha\mid \Beta)\) and \(v(\Alpha\mid \Beta)\) are non-zero or zero according as \(\Alpha\) is or is not divisible by \(\Beta\). Finally, for every class \(\Alpha\) one has (§ 2, IV)
\[ \text{IV.}\qquad t(\Alpha\mid \Alpha)=v(\Alpha\mid \Alpha)=1. \]

Other class functions are reached by the following considerations.

If the modules \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\), which need not all be distinct, are divisors of a module \(\mathfrak c\), then their least common multiple \([\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s]\) is also a divisor of \(\mathfrak c\). One may therefore pose the problem of determining, for a given \(\mathfrak c\), \(s\) modules \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\) such that
\[ [\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s]=\mathfrak c. \]
This problem is of course always solvable, and in general in many ways. It is different, \NFolio{3}{28}however, if one imposes the condition that each module \(\mathfrak a_i\) shall belong to a specified given class \(\Alpha_i\). From § 2, VII follows the theorem: if for some module \(\mathfrak c\) of class \(\Gamma\) it is possible to represent it as the least common multiple of \(s\) modules \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\) belonging respectively to the classes \(\Alpha_1,\Alpha_2,\ldots,\Alpha_s\), then the same is possible for every module of the class \(\Gamma\). More generally, the number of systems of \(s\) modules \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s\) satisfying
\[ \operatorname{Cl}\mathfrak a_1=\Alpha_1, \quad \operatorname{Cl}\mathfrak a_2=\Alpha_2, \quad\ldots\quad \operatorname{Cl}\mathfrak a_s=\Alpha_s; \qquad [\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_s]=\mathfrak c \]
is the same for every module \(\mathfrak c\) of class \(\Gamma\). We denote this number by
\[ \bar\gamma(\Gamma;\Alpha_1,\Alpha_2,\ldots,\Alpha_s). \]
It is a function of the classes \(\Gamma,\Alpha_1,\ldots,\Alpha_s\), symmetric in \(\Alpha_1,\ldots,\Alpha_s\). The question whether a module \(\mathfrak c\) of class \(\Gamma\) can be represented as the least common multiple of \(s\) modules \(\mathfrak a_1,\ldots,\mathfrak a_s\) belonging respectively to the classes \(\Alpha_1,\ldots,\Alpha_s\) is therefore exactly the question whether \(\bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)>0\). In any given case this can of course be decided by a finite number of trials. The problem, however, is whether one can state general, readily surveyable relations whose existence among the classes \(\Gamma,\Alpha_1,\ldots,\Alpha_s\) is the necessary and sufficient condition for the non-vanishing of the function \(\bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)\).

First one sees that \(\bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)\) can be non-zero only when \(\Gamma\) is divisible by each of the classes \(\Alpha_1,\ldots,\Alpha_s\). Thus, if the \NFolio{3}{29}classes \(\Alpha_1,\ldots,\Alpha_s\) are regarded as given, their least common multiple \(\Gamma'=[\Alpha_1,\ldots,\Alpha_s]\) is, in a sense, the minimum among the classes \(\Gamma\) for which \(\bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)>0\): first, \(\bar\gamma(\Gamma';\Alpha_1,\ldots,\Alpha_s)>0\), since the principal module of \(\Gamma'\) is the least common multiple of the principal modules of \(\Alpha_1,\ldots,\Alpha_s\); and second, every class \(\Gamma\) satisfying \(\bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)>0\) is a multiple of \(\Gamma'\). A further investigation shows that among the classes \(\Gamma\) under discussion there also exists a maximum, namely one of them, call it \(\Gamma''\), that is divisible by all the others. The construction of the class \(\Gamma''\) will be given shortly.

Entirely analogous results are obtained in the investigation of the greatest common divisor of modules. We denote by
\[ \bar\delta(\Delta;\Alpha_1,\ldots,\Alpha_s) \]
the number of systems of \(s\) modules \(\mathfrak a_1,\ldots,\mathfrak a_s\) respectively taken from the classes \(\Alpha_1,\ldots,\Alpha_s\) and having a given module \(\mathfrak d\) of class \(\Delta\) as their greatest common divisor. If the classes \(\Alpha_1,\ldots,\Alpha_s\) are regarded as given, then all classes \(\Delta\) for which \(\bar\delta(\Delta;\Alpha_1,\ldots,\Alpha_s)>0\) lie between a maximum \(\Delta'\) and a minimum \(\Delta''\), so that
\[ \bar\delta(\Delta';\Alpha_1,\ldots,\Alpha_s)>0, \qquad \bar\delta(\Delta'';\Alpha_1,\ldots,\Alpha_s)>0, \]
and every other class of the kind considered is a divisor of \(\Delta'\) and a multiple of \(\Delta''\). Here \(\Delta'\) is plainly the greatest common divisor of the classes \(\Alpha_1,\ldots,\Alpha_s\).

To obtain the classes \(\Gamma''\), \(\Delta''\), proceed as follows. Let
\[ \Alpha_i=\operatorname{Cl}(a_{i1}\mid a_{i2}\mid\cdots\mid a_{in})\qquad (i=1,2,\ldots,s). \]
From all \(s\cdot n\) invariants
\[ a_{11},\ldots,a_{1n},\ldots,a_{s1},\ldots,a_{sn} \]
of the classes \(\Alpha_1,\ldots,\Alpha_s\), form a diagonal system \(K\) and determine its class \(\Kappa\). This has degree \(s\cdot n\) and is plainly independent of the order of the classes \(\Alpha_1,\ldots,\Alpha_s\). The first \(n\) invariants of \(\Kappa\) form the invariant system of a class of degree \(n\), which we call the ``limiting divisor'' of the classes \(\Alpha_1,\ldots,\Alpha_s\) and denote by
\[ (|\Alpha_1,\ldots,\Alpha_s|). \]
Similarly, the last \(n\) invariants of \(\Kappa\) form the invariant system of a class of degree \(n\). This class is called the ``limiting multiple'' of the classes \(\Alpha_1,\ldots,\Alpha_s\) and is denoted by
\[ [|\Alpha_1,\ldots,\Alpha_s|]. \]
It is the maximum mentioned above for the classes \(\Gamma\) for which \(\bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)>0\); likewise, the limiting divisor of \(\Alpha_1,\ldots,\Alpha_s\) is the minimum of the classes \(\Delta\) for which \(\bar\delta(\Delta;\Alpha_1,\ldots,\Alpha_s)>0\). It is not hard to prove this without entering into a general determination of the functions \(\bar\gamma\) and \(\bar\delta\). But the question now arises whether conversely, for all classes \(\Gamma\) lying between \([|\Alpha_1,\ldots,\Alpha_s|]\) and \([\Alpha_1,\ldots,\Alpha_s]\), and for all classes \(\Delta\) lying between \((\Alpha_1,\ldots,\Alpha_s)\) and \((|\Alpha_1,\ldots,\Alpha_s|)\), the functions \(\bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)\) and \(\bar\delta(\Delta;\Alpha_1,\ldots,\Alpha_s)\) always turn out \(>0\). I was able to decide this question only by a detailed study of the functions \(\bar\gamma\) and \(\bar\delta\); it turned out that the question just raised must be answered affirmatively. Thus one obtains the following double theorem, which is also of interest especially for the theory of groups of permutable elements:

V. a. In order that a module \(\mathfrak c\) of class \(\Gamma\) can be represented as the least common multiple of \(s\) modules \(\mathfrak a_1,\ldots,\mathfrak a_s\) belonging respectively to the classes \(\Alpha_1,\ldots,\Alpha_s\), it is necessary and sufficient that \NFolio{3}{30}\(\Gamma\) lie between the limiting multiple and the least common multiple of the classes \(\Alpha_1,\ldots,\Alpha_s\).

b. In order that a module \(\mathfrak d\) of class \(\Delta\) can be represented as the greatest common divisor of \(s\) modules \(\mathfrak a_1,\ldots,\mathfrak a_s\) belonging respectively to the classes \(\Alpha_1,\ldots,\Alpha_s\), it is necessary and sufficient that \(\Delta\) lie between the greatest common divisor and the limiting divisor of the classes \(\Alpha_1,\ldots,\Alpha_s\).

In what follows, the proof of this theorem is completely supplied by the investigation of the functions \(\bar\gamma\) and \(\bar\delta\).

From § 2, XVI follow the relations
\[ \text{VI.}\qquad \bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s) =\prod_p \bar\gamma(\underset{p}{\Gamma};\underset{p}{\Alpha_1},\ldots,\underset{p}{\Alpha_s}), \]
\[ \bar\delta(\Delta;\Alpha_1,\ldots,\Alpha_s) =\prod_p \bar\delta(\underset{p}{\Delta};\underset{p}{\Alpha_1},\ldots,\underset{p}{\Alpha_s}). \]
It is also easy to see from this that, in order to prove V, it is necessary only to prove it for primary classes.

\section*{§ 8. The functions \(t\) and \(v\) expressed by the function \(\psi\).}

We now turn to a closer examination of the functions \(t(\Alpha\mid \Beta)\) and \(v(\Alpha\mid \Beta)\), and first show how they can be represented with the help of \(\psi\)-functions. This can be done in various ways.

Let \(\Alpha=\operatorname{Cl}(a_1\mid a_2\mid\cdots\mid a_n)\), \(\Beta=\operatorname{Cl}(b_1\mid b_2\mid\cdots\mid b_n)\), let \(\mathfrak a\) be an arbitrary module of \(\Alpha\), and finally let
\begin{equation} \mathfrak b_1,\mathfrak b_2,\ldots,\mathfrak b_{\psi(\Beta)} \tag{1} \end{equation}
be all modules of \(\Beta\). The module \(\mathfrak a\) is divisible by \(a_1\cdot\mathfrak e\) (§ 2, X); hence, if \(\mathfrak a\) is divisible by \(\mathfrak b_k\), then \(\mathfrak a\) is also divisible by \([a_1\mathfrak e,\mathfrak b_k]\), and conversely. The modules
\begin{equation} [a_1\mathfrak e,\mathfrak b_1], [a_1\mathfrak e,\mathfrak b_2],\ldots, [a_1\mathfrak e,\mathfrak b_{\psi(\Beta)}] \tag{2} \end{equation}
all belong to the class \([a_1\Epsilon,\Beta]\) (§ 2, XI), and a simple consideration shows that every module of \([a_1\Epsilon,\Beta]\) occurs in the sequence (2) equally often, namely
\[ {\psi(\Beta)\over\psi([a_1\Epsilon,\Beta])} \]
times. Since \(\mathfrak a\) is divisible by \(t(\Alpha\mid [a_1\Epsilon,\Beta])\) modules of the class \([a_1\Epsilon,\Beta]\), one obtains the theorem:

I. If \(a_1\) is the first invariant of the class \(\Alpha\), then
\[ t(\Alpha\mid \Beta)={\psi(\Beta)\over\psi([a_1\Epsilon,\Beta])}\cdot t(\Alpha\mid [a_1\Epsilon,\Beta]). \]
Furthermore the following theorem holds:

\NFolio{3}{31}II. If the classes
\[ \Alpha=\operatorname{Cl}(a_1\mid a_2\mid\cdots\mid a_n) \quad\text{and}\quad \Beta=\operatorname{Cl}(b_1\mid b_2\mid\cdots\mid b_n) \]
have the same first invariant \(a_1=b_1\), and if
\[ \Alpha'=\operatorname{Cl}(a_2\mid\cdots\mid a_n), \qquad \Beta'=\operatorname{Cl}(b_2\mid\cdots\mid b_n) \]
is put, then
\[ t(\Alpha\mid \Beta)=t(\Alpha'\mid \Beta'). \]

\emph{Proof.} Let \(A\) be the principal system of \(\Alpha\), let \(\alpha\) be its first row, let \(\operatorname{Md} A=\mathfrak a\), let \(\mathfrak a'\) be the principal module of \(\Alpha'\), and let \(\mathfrak b=\operatorname{Md} B\) be any divisor of \(\mathfrak a\) within the class \(\Beta\). If
\[ B=\begin{pmatrix} b_{11}&\ldots&b_{1n}\\ \vdots&&\vdots\\ b_{n1}&\ldots&b_{nn} \end{pmatrix} \]
and if \(\beta_1,\beta_2,\ldots,\beta_n\) denote the rows of \(B\), then first \(\mathfrak b=\operatorname{Md}(\beta_1,\ldots,\beta_n)\); and since \(\mathfrak a\) is divisible by \(\mathfrak b\), so that the row \(\alpha\) belongs to the module \(\mathfrak b\), one has
\[ \mathfrak b=\operatorname{Md}(\alpha,\beta_1,\ldots,\beta_n). \]
From \(\operatorname{Cl} B=\Beta\) and \(a_1=b_1\) it follows that all elements \(b_{ik}\) are divisible by \(a_1\). Put \(b_{i1}=m_i a_1\) \((i=1,\ldots,n)\) and \(\beta_i-m_i\alpha=\gamma_i\). Then
\[ \mathfrak b=\operatorname{Md}(\alpha,\gamma_1,\ldots,\gamma_n). \]
In \(\gamma_i\) the first element \(=0\); let \(\gamma_i'\) denote the row of \(n-1\) elements left after deleting this zero. Then \(\mathfrak b'=\operatorname{Md}(\gamma_1',\ldots,\gamma_n')\) is a module of degree \((n-1)\). If
\begin{equation} B'=\begin{pmatrix} b_{11}'&\ldots&b_{1\,n-1}'\\ \vdots&&\vdots\\ b_{n-1\,1}'&\ldots&b_{n-1\,n-1}' \end{pmatrix} \tag{3} \end{equation}
is any square basis of this module, then
\begin{equation} \bar B=\begin{pmatrix} a_1&0&\ldots&0\\ 0&b_{11}'&\ldots&b_{1\,n-1}'\\ \vdots&\vdots&&\vdots\\ 0&b_{n-1\,1}'&\ldots&b_{n-1\,n-1}''\Sic{3-17} \end{pmatrix} \tag{4} \end{equation}
is a basis of \(\mathfrak b\). From \(\operatorname{Cl}\bar B=\Beta\) it follows easily that \(\operatorname{Cl}\mathfrak b'=\operatorname{Cl} B'=\Beta'\), and from the divisibility of \(\mathfrak a\) by \(\mathfrak b\) it follows that \(\mathfrak a'\) is divisible by \(\mathfrak b'\). Conversely, the following is easy to see: if one has two square systems \(B'\), \(\bar B\) represented as in (3) and (4), and if \(\operatorname{Md} B'=\mathfrak b'\) is a divisor of \(\mathfrak a'\) with \(\operatorname{Cl} B'=\Beta'\), then \(\operatorname{Md}\bar B=\mathfrak b\) is a divisor of \(\mathfrak a\) and \(\operatorname{Cl}\bar B=\Beta\). Finally, one sees that, in the way described, the module \(\mathfrak b'\) is uniquely determined by \(\mathfrak b\), and likewise \(\mathfrak b\) by \(\mathfrak b'\). Thus \(\mathfrak a\) \NFolio{3}{32}has just as many divisors in the class \(\Beta\) as \(\mathfrak a'\) has in the class \(\Beta'\), that is,
\[ t(\Alpha\mid\Beta)=t(\Alpha'\mid\Beta'). \]

Now let \(\Alpha=\operatorname{Cl}(a_1\mid a_2\mid\cdots\mid a_n)\) be divisible by \(\Beta=\operatorname{Cl}(b_1\mid b_2\mid\cdots\mid b_n)\), and put
\begin{equation} \left\{ \begin{aligned} \operatorname{Cl}(a_{i+1}\mid a_{i+2}\mid\cdots\mid a_n)&=\Alpha_i,\\ \operatorname{Cl}([a_i,b_{i+1}]\mid[a_i,b_{i+2}]\mid\cdots\mid[a_i,b_n])&=\Beta_i,\\ \operatorname{Cl}([a_{i+1},b_{i+1}]\mid[a_{i+1},b_{i+2}]\mid\cdots\mid[a_{i+1},b_n])&=\bar \Beta_i,\\ (i=0,1,\ldots,n-1)\phantom{{}=\bar \Beta_i,}& \end{aligned} \right. \tag{5} \end{equation}
Then
\[ \bar \Beta_i=[a_{i+1}\Epsilon,\Beta_i] \]
and hence by Theorem I
\[ t(\Alpha_i\mid \Beta_i)={\psi(\Beta_i)\over\psi(\bar \Beta_i)}\cdot t(\Alpha_i\mid\bar \Beta_i). \]
Moreover \([a_{i+1},b_{i+1}]=a_{i+1}\), whence by Theorem II
\[ t(\Alpha_i\mid\bar \Beta_i)=t(\Alpha_{i+1}\mid \Beta_{i+1}). \]
Finally, taking into account that \(t(\Alpha_{n-1}\mid \Beta_{n-1})=1\), one obtains the formula
\[ \text{III.}\qquad t(\Alpha\mid \Beta)= {\psi(\Beta)\psi(\Beta_1)\cdots\psi(\Beta_{n-2}) \over \psi(\bar \Beta)\psi(\bar \Beta_1)\cdots\psi(\bar \Beta_{n-2})}. \]

The function \(v(\Alpha\mid \Beta)\) can also be represented as a quotient of products of \(\psi\)-functions by using two theorems that form a dual analogue of I and II. The same result can also be obtained by applying the formulas § 7, I and the formula just found for \(t(\Alpha\mid \Beta)\). One then obtains
\[ \text{IV.}\qquad v(\Alpha\mid \Beta)= {\psi(\Alpha)\psi(\Beta_1)\cdots\psi(\Beta_{n-2}) \over \psi(\bar \Beta)\psi(\bar \Beta_1)\cdots\psi(\bar \Beta_{n-2})}. \]

The further calculation of the functions \(t(\Alpha\mid \Beta)\) and \(v(\Alpha\mid \Beta)\), in which we may restrict ourselves to primary classes, will be carried out only later.

\section*{§ 9. Representation of the function \(\bar\gamma\) by \(t\)-functions and of the function \(\bar\delta\) by \(v\)-functions.}

Having shown in § 8 how the functions \(t\) and \(v\) can be expressed by \(\psi\)-functions, we now show how the functions \(\bar\gamma\) and \(\bar\delta\) can be represented with the aid of \(t\) and \(v\).

\NFolio{3}{33}Let \(\Alpha_1,\ldots,\Alpha_s,\Gamma,\Delta\) be arbitrary classes of degree \(n\), and let
\[ \mathfrak a^{(i)}_1,\mathfrak a^{(i)}_2,\ldots, \mathfrak a^{(i)}_{\psi(\Alpha_i)}\qquad (i=1,2,\ldots,s) \]
be all the modules of \(\Alpha_i\). The number of systems of \(s\) modules
\begin{equation} \mathfrak a^{(1)}_{q_1},\mathfrak a^{(2)}_{q_2},\ldots, \mathfrak a^{(s)}_{q_s}, \tag{1} \end{equation}
which respectively belong to the classes \(\Alpha_1,\Alpha_2,\ldots,\Alpha_s\) is
\[ \psi(\Alpha_1)\cdot\psi(\Alpha_2)\cdots\psi(\Alpha_s). \]
The number of systems (1) for which the least common multiple
\begin{equation} [\mathfrak a^{(1)}_{q_1},\mathfrak a^{(2)}_{q_2},\ldots, \mathfrak a^{(s)}_{q_s}] \tag{2} \end{equation}
is equal to a specified module of a class \(\Theta\) is represented by the function \(\bar\gamma(\Theta;\Alpha_1,\ldots,\Alpha_s)\). Hence, if \(\mathfrak c\) is any module of \(\Gamma\), the number of systems (1) for which (2) becomes some divisor of \(\mathfrak c\) belonging to the class \(\Theta\) is
\[ t(\Gamma\mid\Theta)\cdot\bar\gamma(\Theta;\Alpha_1,\ldots,\Alpha_s). \]
Finally, to obtain the number of all systems (1) for which (2) is some divisor of \(\mathfrak c\), one has only to form the sum
\[ \sum_{\Theta}t(\Gamma\mid\Theta)\bar\gamma(\Theta;\Alpha_1,\ldots,\Alpha_s), \]
where \(\Theta\) runs through all classes of degree \(n\). But the module (2) is a divisor of \(\mathfrak c\) if and only if all modules in the system (1) are divisors of \(\mathfrak c\). Therefore this same number is also represented by
\[ t(\Gamma\mid\Alpha_1)\cdot t(\Gamma\mid\Alpha_2)\cdots t(\Gamma\mid \Alpha_s). \]
We therefore obtain the relation
\[ \text{I.}\qquad \sum_{\Theta}t(\Gamma\mid\Theta)\cdot\bar\gamma(\Theta;\Alpha_1,\ldots,\Alpha_s) =t(\Gamma\mid\Alpha_1)\cdots t(\Gamma\mid\Alpha_s). \]

This relation, valid for every system of classes \(\Gamma,\Alpha_1,\ldots,\Alpha_s\), is fully sufficient to define the function \(\bar\gamma\).

First, one sees from I that \(\bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)\) vanishes if \(\Gamma\) is not a multiple of each of the classes \(\Alpha_1,\ldots,\Alpha_s\). For in this case the product on the right-hand side of I vanishes. If we now assume our assertion to be already proved for all divisors of \(\Gamma\) with the exception of \(\Gamma\) itself, then for every \(\Theta\) different from \(\Gamma\) a factor of the product under the summation sign vanishes, while \(t(\Gamma\mid\Gamma)=1\). One therefore obtains
\[ \bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)=0. \]
\NFolio{3}{34}It follows from this that, for every class \(\Gamma\), relation I can be given the form:
\begin{equation} \sum_{\substack{(\Theta,\Gamma)=\Theta\\(\Theta,\Gamma')=\Gamma'}} t(\Gamma\mid\Theta)\cdot\bar\gamma(\Theta;\Alpha_1,\ldots,\Alpha_s) =t(\Gamma\mid \Alpha_1)\cdots t(\Gamma\mid \Alpha_s), \tag{3} \end{equation}
where \(\Gamma'\) denotes the least common multiple of the classes \(\Alpha_1,\ldots,\Alpha_s\), and the summation extends over all classes \(\Theta\) lying between \(\Gamma\) and \(\Gamma'\) (limits included), as is indicated by the conditions
\[ (\Theta,\Gamma)=\Theta,\quad (\Theta,\Gamma')=\Gamma' \]
placed under the summation sign. If therefore \(\Gamma=\Gamma'\), one obtains simply
\[ \bar\gamma(\Gamma';\Alpha_1,\ldots,\Alpha_s)=t(\Gamma'\mid \Alpha_1)\cdots t(\Gamma'\mid \Alpha_s); \]
but if \(\Gamma\) is a multiple of \(\Gamma'\), yet different from \(\Gamma'\), we suppose the computation of \(\bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)\) to have been preceded by the computation of those expressions \(\bar\gamma(\Theta;\Alpha_1,\ldots,\Alpha_s)\) (present only in finite number) in which \(\Theta\) lies between \(\Gamma\) and \(\Gamma'\) and is different from \(\Gamma\). One then obtains from (3)
\[ \text{Ia.}\quad \bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s) =t(\Gamma\mid \Alpha_1)\cdots t(\Gamma\mid \Alpha_s) -\sum_{\substack{(\Theta,\Gamma)=\Theta\\(\Theta,\Gamma')=\Gamma'\\\Theta\ne\Gamma}} t(\Gamma\mid\Theta)\bar\gamma(\Theta;\Alpha_1,\ldots,\Alpha_s), \]
and here only known quantities stand on the right-hand side.

In the same way one obtains for \(\bar\delta\), putting
\[ (\Alpha_1,\ldots,\Alpha_s)=\Delta', \]
the formulas
\[ \text{II.}\qquad \sum_{\Theta}v(\Theta\mid\Delta)\bar\delta(\Theta;\Alpha_1,\ldots,\Alpha_s) =v(\Alpha_1\mid\Delta)\cdots v(\Alpha_s\mid\Delta), \]
\[ \text{IIa.}\quad \bar\delta(\Delta;\Alpha_1,\ldots,\Alpha_s)=v(\Alpha_1\mid\Delta)\cdots v(\Alpha_s\mid\Delta) -\sum_{\substack{(\Theta,\Delta)=\Delta\\(\Theta,\Delta')=\Theta\\\Theta\ne\Delta}} v(\Theta\mid\Delta)\bar\delta(\Theta;\Alpha_1,\ldots,\Alpha_s). \]

The recursion formulas Ia and IIa show that the functions \(\bar\gamma\) and \(\bar\delta\) can be put together from \(t\)-functions and \(v\)-functions respectively by addition, subtraction, and multiplication. This representation is, however, substantially more complicated than the representation of \(t\) and \(v\) by \(\psi\)-functions. In the latter representation the number of representing \(\psi\)-functions is bounded by the degree \(n\) of the classes under consideration, whereas the number of \(t\)- and \(v\)-functions used in representing \(\bar\gamma(\Gamma;\Alpha_1,\ldots,\Alpha_s)\) and \(\bar\delta(\Delta;\Alpha_1,\ldots,\Alpha_s)\) is finite in each individual case \NFolio{3}{35}but has no upper bound even when \(n\) and \(s\) are fixed. Moreover the subtraction occurring in these formulas makes the question of the vanishing of the \(\bar\gamma\)- and \(\bar\delta\)-functions very difficult. These difficulties are removed by transforming the expressions obtained for \(\bar\gamma\) and \(\bar\delta\) into products of functions which are easier to survey.

\section*{§ 10. Preliminary considerations.}

1. From now on we restrict ourselves to the consideration of primary classes. Such a class
\[ \Alpha=\operatorname{Cl}(p^{r_1}\mid p^{r_2}\mid\cdots\mid p^{r_n}) \]
is completely determined by the system of exponents
\begin{equation} r_1,r_2,\ldots,r_n \tag{1} \end{equation}
and the prime number \(p\). If we think of only the system of exponents (1) as given, we are dealing with a so-called ``half-determined'' primary class. In what follows, lower-case Greek letters always denote half-determined primary classes. If \(\alpha\) is such a class and (1) is the system of its exponents, we also write
\[ \alpha=\operatorname{cl}(r_1\mid r_2\mid\cdots\mid r_n). \]
If, as in § 6,
\[ \begin{aligned} r_1&=\cdots=r_{s_1}=e_1,\\ r_{s_1+1}&=\cdots=r_{s_1+s_2}=e_2,\\ &\;\;\vdots\\ r_{n-s_k+1}&=\cdots=r_n=e_k, \end{aligned} \]
\[ e_1<e_2<\cdots<e_k, \]
then one obtains (§ 6, III; a, b)
\begin{align} \psi(\alpha) &=p^{\sum_{i>h}s_i s_h(e_i-e_h)} {\vartheta(p;n)\over \vartheta(p;s_1)\vartheta(p;s_2)\cdots\vartheta(p;s_k)} \tag{2}\\ &=p^{\sum_{i>h}s_i s_h(e_i-e_h-1)}\cdot g(p;n,s_1)g(p;n-s_1,s_2)\cdots g(p;n-s_1-\cdots-s_{k-2},s_{k-1}) \notag \end{align}
as an integral function of the indeterminate prime number \(p\).

When several classes \(\alpha,\beta,\ldots\) are considered simultaneously, it is understood that the indeterminate prime number \(p\) is the same for all of them. It is then clear what expressions such as ``\(\alpha\) is divisible by \(\beta\)'' and the like mean. If one has \(s\) classes
\[ \alpha_1,\alpha_2,\ldots,\alpha_s \]
and if
\[ \alpha_i=\operatorname{cl}(a_{i1}\mid a_{i2}\mid\cdots\mid a_{in})\qquad (i=1,\ldots,s), \]
\[ \gamma'=[\alpha_1,\ldots,\alpha_s]=\operatorname{cl}(c'_1\mid\cdots\mid c'_n) \]
\NFolio{3}{36}is their least common multiple,
\[ \delta'=(\alpha_1,\ldots,\alpha_s)=\operatorname{cl}(d'_1\mid\cdots\mid d'_n) \]
their greatest common divisor, then \(c'_k\) \((k=1,\ldots,n)\) is the greatest, \(d'_k\) the least of the numbers \(a_{1k},\ldots,a_{sk}\). Further, it follows easily from the definition given in § 7 how the limiting multiple \(\gamma''=[|\alpha_1,\ldots,\alpha_s|]\) and the limiting divisor \(\delta''=(|\alpha_1,\ldots,\alpha_s|)\) of the classes \(\alpha_1,\ldots,\alpha_s\) are to be determined: let the \(n\cdot s\) exponents of \(\alpha_1,\ldots,\alpha_s\) be arranged according to their size (so that they form a nowhere decreasing sequence). If \(d''_1,\ldots,d''_n\) are the \(n\) smallest, \(c''_1,\ldots,c''_n\) the \(n\) largest, then
\[ \gamma''=\operatorname{cl}(c''_1\mid\cdots\mid c''_n),\qquad \delta''=\operatorname{cl}(d''_1\mid\cdots\mid d''_n). \]

That \(\alpha\) is divisible by \(\beta\) we express by the inequality \(\alpha\ge\beta\) or \(\beta\le\alpha\); the notations \(\alpha>\beta\), \(\beta<\alpha\) exclude equality of the classes \(\alpha\) and \(\beta\).

If the inequality \(\alpha\ge\beta\) is not satisfied, then \(t(\alpha\mid\beta)\) and \(v(\alpha\mid\beta)\) vanish identically, i.e. for every \(p\). Otherwise the meaning of \(t(\alpha\mid\beta)\) and \(v(\alpha\mid\beta)\) results from the formulas § 8, III, IV, just as that of the functions \(\bar\gamma(\gamma;\alpha_1,\ldots,\alpha_s)\), \(\bar\delta(\delta;\alpha_1,\ldots,\alpha_s)\) does from the formulas § 9, Ia, IIa. All these functions are, as one easily sees, integral functions of \(p\). The presentation gains in clarity if we here regard \(p\) as a quantity arbitrarily variable in the real domain. We express this outwardly by replacing the letter \(p\) by \(x\).

2. We thus now have
\[ \begin{aligned} \psi(\alpha) &=x^{\sum_{i>h}s_i s_h(e_i-e_h)} {\vartheta(x;n)\over \vartheta(x;s_1)\cdots\vartheta(x;s_k)}\\ &=x^{\sum_{i>h}s_i s_h(e_i-e_h-1)} g(x;n,s_1)\cdots g(x;n-s_1-\cdots-s_{k-2},s_{k-1}), \end{aligned} \]
where \(s_1,\ldots,s_k,e_1,\ldots,e_k\) have their earlier meanings. Thus, if the exponents of \(\alpha\) are not numerically given, one must still know the numbers \(s_1,\ldots,s_k\) in order to form \(\psi(\alpha)\); that is, one must know whether two successive exponents are equal or not. Even greater inconveniences arise for \(t\) and \(v\), and the treatment of \(\bar\gamma\) and \(\bar\delta\) becomes completely opaque. These difficulties can be removed by replacing \NFolio{3}{37}the exponents by other quantities, which we introduce under the name ``indices''.

By the ``sequence of indices'' of a class \(\alpha\) we mean an infinite sequence of integers
\[ a_1,a_2,a_3,\ldots, \]
whose \(h\)th element \(a_h\) states how many exponents of \(\alpha\) are smaller than \(h\). For example, to the classes
\[ \operatorname{cl}(2\mid 3\mid 3\mid 5\mid 8);\qquad \operatorname{cl}(0\mid 4\mid 7) \]
there correspond the sequences
\[ 0,0,1,3,3,4,4,4,5,5,5,\ldots; \qquad 1,1,1,1,2,2,2,3,3,\ldots. \]

The correctness of the following theorems is easily recognized:

1) The sequence of indices of a class \(\alpha\) of degree \(n\) is an infinite non-decreasing sequence of non-negative integers which rises to the number \(n\).

2) Conversely, every sequence having the properties stated in 1) is the sequence of indices of a certain class \(\alpha\) of degree \(n\).

3) By definition, the \(h\)th index of \(\alpha\) gives the number of exponents \(<h\).

4) Conversely, the \(h\)th exponent of \(\alpha\) gives the number of indices \(<h\).

The sequence of indices \(a_1,a_2,\ldots\) of a class \(\alpha\) can also be thought of as continued in the negative direction. One then has to put \(a_0=0\), \(a_{-1}=0\), \(a_{-2}=0,\ldots\).

To the theorems 1) to 4) we now add the following, whose proof is also easy.

5) If \(\alpha\) and \(\beta\) are classes of degree \(n\), \(a_h\) (where for \(h\) every integer is to be put) the indices of \(\alpha\), \(b_h\) the indices of \(\beta\), then the inequality \(\alpha\ge\beta\) is satisfied if and only if, for every \(h\), \(a_h\le b_h\).

Now let
\[ \alpha_1,\alpha_2,\ldots,\alpha_s \]
be classes of degree \(n\), and put
\[ [\alpha_1,\alpha_2,\ldots,\alpha_s]=\gamma',\quad (\alpha_1,\alpha_2,\ldots,\alpha_s)=\delta', \]
\[ [|\alpha_1,\alpha_2,\ldots,\alpha_s|]=\gamma'',\quad (|\alpha_1,\alpha_2,\ldots,\alpha_s|)=\delta''; \]
let \(a_h^{(i)}\) \((i=1,2,\ldots,s)\), \(c'_h,d'_h,c''_h,d''_h\) denote the indices of the classes \(\alpha_i\) \((i=1,2,\ldots,s)\), \(\gamma'\), \(\delta'\), \(\gamma''\), \(\delta''\). From 5) it follows:

6) The \(h\)th index \(c'_h\) of the least common multiple \(\gamma'\) of \(\alpha_1,\ldots,\alpha_s\) is equal to the smallest, the \(h\)th index \(d'_h\) of the greatest common divisor \(\delta'\) of \(\alpha_1,\ldots,\alpha_s\) is equal to the greatest among the \(h\)th indices \(a_h^{(1)},\ldots,a_h^{(s)}\) of \(\alpha_1,\ldots,\alpha_s\).

\NFolio{3}{38}For the sequences of indices of the limiting multiple and limiting divisor one obtains the theorem:

7) The \(h\)th index \(c''_h\) of the limiting multiple \(\gamma''\) of the classes \(\alpha_1,\ldots,\alpha_s\) is equal to the greater of the two numbers
\[ 0\quad\text{and}\quad n-\sum_{i=1}^s(n-a_h^{(i)})=\biggl(\sum_{i=1}^s a_h^{(i)}\biggr)-(s-1)n, \]
the \(h\)th index \(d''_h\) of their limiting divisor \(\delta''\) is equal to the smaller of the two numbers
\[ n\quad\text{and}\quad \sum_{i=1}^s a_h^{(i)}. \]
Here \(a_h^{(i)}\) denotes the indices of \(\alpha_i\).

From 4) one easily obtains:

8) Among other relations, the indices \(a_h\) and the exponents \(\bar a_1,\ldots,\bar a_n\) of a class \(\alpha\) satisfy
\[ (1-n)\bar a_1+(3-n)\bar a_2+(5-n)\bar a_3+\cdots+(n-1)\bar a_n =\sum_h a_h(n-a_h). \]

No bounds for the summation need be stated, since the relation is correct when \(h\) runs through all integers.

3. In § 6 the function \(g(x;n,m)\) was introduced and defined for all integral values of \(n\) and \(m\). We collect here several formulas and facts about this function which will be needed later.
\[ \begin{array}{r@{\quad}l} 1)&\displaystyle g(x;n,m)={ (1-x^n)(1-x^{n-1})\cdots(1-x^{n-m+1})\over(1-x)(1-x^2)\cdots(1-x^m)}\quad\text{for}\quad m>0.\\[1.4ex] 2)&g(x;n,0)=1.\\ 3)&g(x;n,m)=0\quad\text{for}\quad m<0.\\ 4)&g(x;0,m)=0\quad\text{for}\quad m\gtrless 0,\qquad g(x;0,0)=1.\\ 5)&g(x;n,m)=g(x;n-1,m)+x^{n-m}g(x;n-1,m-1).\\ 6)&g(x;n,m)=g(x;n-1,m-1)+x^m g(x;n-1,m).\\ 7)&\displaystyle g(x;n,m)=x^{m(n-m)}g\left({1\over x};n,m\right).\\ 8)&g(x;s,q)\cdot g(x;s-q,r)=g(x;s,r)\cdot g(x;s-r,q).\\ 9)&g(x;-n,m)=(-1)^m x^{-mn-{m(m-1)\over2}}g(x;n+m-1,m).\\ 10)&g(x;n,m)=g(x;n,n-m)\quad\text{for}\quad n\ge 0.\\[0.5ex] 11)&\displaystyle g\left({1\over x};n,m\right)={\vartheta(x;n)\over\vartheta(x;m)\vartheta(x;n-m)}\quad\text{for}\quad n\ge m\ge 0. \end{array} \]

12) In all cases the expansion of \(g\) in powers \NFolio{3}{39}of \(x\) contains only finitely many positive and negative powers, and the coefficients are non-negative integers.

13) For \(n\ge0\), \(g(x;n,m)\) is an integral function of \(x\); for \(n>0\), \(m\ge0\), it does not vanish identically.

\section*{§ 11. The functions \(\psi(\alpha)\), \(t(\alpha\mid\beta)\), \(v(\alpha\mid\beta)\) represented with the aid of the indices.}

If the class
\[ \alpha=\operatorname{cl}(\bar a_1\mid\bar a_2\mid\cdots\mid\bar a_n) \]
has the indices \(a_h\), then \(a_h-a_{h-1}\) represents the number of those exponents which are equal to \(h-1\). Taking into account, therefore, that \(\vartheta(x;0)=1\), one obtains from § 6, III the formula
\begin{equation} \psi(\alpha)=x^{(1-n)\bar a_1+(3-n)\bar a_2+\cdots+(n-1)\bar a_n}\cdot {\vartheta(x;a)\Sic{3-23}\over\prod_h\vartheta(x;a_h-a_{h-1})}. \tag{1} \end{equation}
But (§ 10, 2, 8))
\[ x^{(1-n)\bar a_1+(3-n)\bar a_2+\cdots+(n-1)\bar a_n}=x^{\sum_h(n-a_h)a_h}, \]
further
\[ \vartheta(x;n)=\prod_h{\vartheta(x;n-a_{h-1})\over\vartheta(x;n-a_h)}=\prod_h{\vartheta(x;a_h)\over\vartheta(x;a_{h-1})}, \]
\begin{align*} {\vartheta(x;n)\over\prod_h\vartheta(x;a_h-a_{h-1})} &=\prod_h {\vartheta(x;n-a_{h-1})\over\vartheta(x;n-a_h)\vartheta(x;a_h-a_{h-1})}\\ &=\prod_h {\vartheta(x;a_h)\over\vartheta(x;a_{h-1})\vartheta(x;a_h-a_{h-1})}\\ &=\prod_h g\left({1\over x};n-a_{h-1},n-a_h\right)\\ &=\prod_h g\left({1\over x};a_h,a_{h-1}\right)\qquad \text{(§ 10, 3, 11)),} \end{align*}
and therefore, taking § 10, 3, 7) into account,
\begin{align*} \text{I.}\quad \psi(\alpha)&=x^{\sum_h(n-a_h)a_h}\prod_h g\left({1\over x};n-a_{h-1},n-a_h\right)\\ &=x^{\sum_h(n-a_h)a_h}\prod_h g\left({1\over x};a_h,a_{h-1}\right)\\ &=x^{\sum_h(n-a_h)a_{h-1}}\prod_h g(x;n-a_{h-1},n-a_h)\\ &=x^{\sum_h(n-a_h)a_{h-1}}\prod_h g(x;a_h,a_{h-1}). \end{align*}

\NFolio{3}{40}If of the classes
\[ \begin{aligned} \alpha&=\operatorname{cl}(a'_1\mid\cdots\mid a'_n),\\ \beta&=\operatorname{cl}(b'_1\mid\cdots\mid b'_n)=\beta_0 \end{aligned} \]
the first is divisible by the second, then (§ 8, III)
\begin{equation} t(\alpha\mid\beta)= {\psi(\beta)\cdot\varphi(\beta_1)\cdots\psi(\beta_{n-2}) \over \varphi(\bar\beta)\cdot\psi(\bar\beta_1)\cdots\psi(\bar\beta_{n-2})}\Sic{3-24} = {\psi(\beta)\cdot\psi(\beta_1)\cdots\psi(\beta_{n-1}) \over \psi(\bar\beta)\cdot\psi(\bar\beta_1)\cdots\psi(\bar\beta_{n-1})}. \tag{2} \end{equation}
Here the meaning of the classes
\[ \bar\beta=\bar\beta_0,\ \beta_i,\ \bar\beta_i\qquad (i=1,\ldots,n-1) \]
results from § 8, (5). We denote by
\[ a_h,\ b_h=b_h^{(0)},\ \bar b_h^{(0)},\ b_h^{(i)},\ \bar b_h^{(i)}\qquad (i=1,\ldots,n-1) \]
the indices of the classes
\[ \alpha,\ \beta=\beta_0,\ \bar\beta=\bar\beta_0,\ \beta_i,\ \bar\beta_i \]
and obtain, since \(\beta_i\) and \(\bar\beta_i\) \((i=0,\ldots,n-1)\) are of degree \(n-i\),
\[ \psi(\beta_i)=x^{\sum_h(n-i-b_h^{(i)})b_h^{(i)}}\prod_h g\left({1\over x};b_h^{(i)},b_{h-1}^{(i)}\right), \]
\[ \psi(\bar\beta_i)=x^{\sum_h(n-i-\bar b_h^{(i)})\bar b_h^{(i)}}\prod_h g\left({1\over x};\bar b_h^{(i)},\bar b_{h-1}^{(i)}\right), \]
and hence, by (2),
\begin{equation} t(\alpha\mid\beta) =x^{\sum_h\sum_{i=0}^{n-1}\{(n-i-b_h^{(i)})b_h^{(i)}-(n-i-\bar b_h^{(i)})\bar b_h^{(i)}\}} \prod_h\prod_{i=0}^{n-1} {g\left({1\over x};b_h^{(i)};b_{h-1}^{(i)}\right)\Sic{3-25}\over g\left({1\over x};\bar b_h^{(i)},\bar b_{h-1}^{(i)}\right)}. \tag{3} \end{equation}
We shall transform the expression just found in such a way that it contains only the indices of \(\alpha\) and \(\beta\).

For \(a_h<i\) one has, for the exponent of \(\alpha\), \(a'_i\ge h\); therefore, as can be seen from § 8, (5), \(b_h^{(i)}=0\), \(\bar b_h^{(i)}=0\),
\[ \text{for}\quad a_h=i\quad\text{one has}\quad a'_i<h\le a'_{i+1} \]
and hence
\[ \bar b_h^{(i)}=0, \qquad b_h^{(i)}=b_h-i=b_h-a_h, \]
\[ \text{for}\quad a_h>i\quad\text{one has}\quad a'_{i+1}<h, \]
so that
\[ b_h^{(i)}=\bar b_h^{(i)}=b_h-i. \]
From this it follows that
\begin{align*} (n-i-b_h^{(i)})b_h^{(i)}-(n-i-\bar b_h^{(i)})\bar b_h^{(i)}&=0\quad\text{for}\quad i\gtrless a_h,\\ &=(n-b_h)(b_h-a_h)\quad\text{for}\quad i=a_h, \end{align*}
\begin{equation} \sum_h\sum_{i=0}^{n-1}(n-i-b_h^{(i)})b_h^{(i)}-(n-i-\bar b_h^{(i)})\bar b_h^{(i)} =\sum_h(n-b_h)(b_h-a_h). \tag{4} \end{equation}
\NFolio{3}{41}The sum on the right is to be extended over all \(h\) for which \(a_h\) has one of the values \(0,1,\ldots,n-1\); but since besides these \(a_h\) can be equal only to \(n\), and in this case also \(b_h=n\), we need not impose any restriction on \(h\). Further there results
\begin{align*} {g\left({1\over x};b_h^{(i)},b_{h-1}^{(i)}\right)\over g\left({1\over x};\bar b_h^{(i)},\bar b_{h-1}^{(i)}\right)}&=1\quad\text{for}\quad i\gtrless a_{h-1},\\ &=g\left({1\over x};b_h-a_{h-1},b_{h-1}-a_{h-1}\right)\quad\text{for}\quad i=a_{h-1}, \end{align*}
\begin{equation} \prod_h\prod_{i=0}^{n-1}{g\left({1\over x};b_h^{(i)},b_{h-1}^{(i)}\right)\over g\left({1\over x};\bar b_h^{(i)},\bar b_{h-1}^{(i)}\right)}=\prod_h g\left({1\over x};b_h-a_{h-1},b_{h-1}-a_{h-1}\right). \tag{5} \end{equation}
\begin{align*} \text{II.}\quad t(\alpha\mid\beta) &=x^{\sum_h(n-b_h)(b_h-a_h)}\cdot \prod_h g\left({1\over x};b_h-a_{h-1},b_{h-1}-a_{h-1}\right)\\ &=x^{\sum_h(n-b_h)(b_{h-1}-a_{h-1})} \prod_h g(x;b_h-a_{h-1},b_{h-1}-a_{h-1})\\ &=x^{\sum_h(n-b_h)(b_h-a_h)}\cdot \prod_h g\left({1\over x};b_h-a_{h-1},b_h-b_{h-1}\right)\\ &=x^{\sum_h(n-b_h)(b_{h-1}-a_{h-1})} \prod_h g(x;b_h-a_{h-1},b_h-b_{h-1})\\ &\qquad\text{(§ 10, 3, 10)).} \end{align*}
By § 7, I one now has
\begin{align} v(\alpha\mid\beta)={\psi(\alpha)\over\psi(\beta)}t(\alpha\mid\beta)&=x^{\sum_h\{(n-a_h)a_h-(n-b_h)b_h+(n-b_h)(b_h-a_h\}}\Sic{3-26} \tag{6}\\ &\quad\cdot\prod_h {g\left({1\over x};a_h,a_{h-1}\right)g\left({1\over x};b_h-a_{h-1},b_{h-1}-a_{h-1}\right)\over g\left({1\over x};b_h,b_{h-1}\right)}. \notag \end{align}
But
\begin{equation} x^{\sum_h\{(n-a_h)a_h-(n-b_h)b_h+(n-b_h)(b_h-a_h)\}}=x^{\sum_h(b_h-a_h)a_h}, \tag{7} \end{equation}
and, by § 10, 3, 11), the expression behind the product sign is equal to
\NFolio{3}{42}\[ {\vartheta(x;a_h\Sic{3-27}\over\vartheta(x;a_{h-1})\vartheta(x;a_h-a_{h-1})}\cdot{\vartheta(x;b_{h-1})\vartheta(x;b_h-b_{h-1})\over\vartheta(x;b_h)}\cdot{\vartheta(x;b_h-a_{h-1})\over\vartheta(x;b_{h-1}-a_{h-1})\vartheta(x;b_h-b_{h-1})}. \]
Since now
\[ \prod_h{\vartheta(x;a_h)\over\vartheta(x;a_{h-1})}=\vartheta(x;n),\qquad \prod_h{\vartheta(x;b_{h-1})\over\vartheta(x;b_h)}={1\over\vartheta(x;n)}, \]
\begin{align*} \prod_h{\vartheta(x;b_h-a_{h-1})\over\vartheta(x;a_h-a_{h-1})\vartheta(x;b_{h-1}-a_{h-1})}&=\prod_h{\vartheta(x;b_h-a_{h-1})\over\vartheta(x;a_h-a_{h-1})\vartheta(x;b_h-a_h)}\\ &=\prod_h g\left({1\over x};b_h-a_{h-1},b_h-a_h\right), \end{align*}
(6) passes over into
\begin{align*} \text{III.}\quad v(\alpha\mid\beta)&=x^{\sum_h(b_h-a_h)a_h} \prod_h g\left({1\over x};b_h-a_{h-1},b_h-a_h\right)\\ &=x^{\sum_h(b_h-a_h)a_{h-1}} \prod_h g(x;b_h-a_{h-1},b_h-a_h)\\ &=x^{\sum_h(b_h-a_h)a_h} \prod_h g\left({1\over x};b_h-a_{h-1},a_h-a_{h-1}\right)\\ &=x^{\sum_h(b_h-a_h)a_{h-1}} \prod_h g(x;b_h-a_{h-1},a_h-a_{h-1}). \end{align*}

All these expressions have been derived under the assumption that \(\alpha\ge\beta\). If, however, this assumption is not fulfilled, one can choose \(h\) so that \(b_{h-1}<a_{h-1}\le b_h\); then
\begin{align*} g\left({1\over x};b_h-a_{h-1},b_{h-1}-a_{h-1}\right)&=0,\\ g(x;b_h-a_{h-1},b_{h-1}-a_{h-1})&=0,\\ g\left({1\over x};b_h-a_{h-1},b_h-b_{h-1}\right)&=0,\\ g(x;b_h-a_{h-1},b_h-b_{h-1})&=0, \end{align*}
the four expressions given under II thus vanish identically, and the same holds of the four expressions III. Since now, in the case discussed here, actually \(t(\alpha\mid\beta)=0\), \(v(\alpha\mid\beta)=0\), the formulas given hold without any restriction.

\section*{§ 12. The degrees of the functions \(\psi\), \(t\), \(v\), \(\bar\gamma\), \(\bar\delta\).}

\NFolio{3}{43}Since henceforth it will nowhere be necessary to consider classes of different degrees side by side, let the degree of all occurring classes be denoted by \(n\).

The formulas § 11, I show that \(\psi(\alpha)\) is an integral function of \(x\) with integral coefficients, that the coefficient of the highest power of \(x\) is equal to 1, and that the degree of \(\psi(\alpha)\) is equal to
\begin{equation} \sum_h(n-a_h)a_h \tag{1} \end{equation}
if the indices of \(\alpha\) are denoted by \(a_h\). If \(\beta\) is a divisor of \(\alpha\), then (§ 11, II, III) \(t(\alpha\mid\beta)\), \(v(\alpha\mid\beta)\) are likewise integral functions of \(x\) with integral coefficients, and in them too the coefficient of the highest power of \(x\) is equal to 1. As the degrees of the functions \(t(\alpha\mid\beta)\), \(v(\alpha\mid\beta)\) there result, if \(b_h\) denotes the indices of \(\beta\), the expressions
\begin{equation} \sum_h(n-b_h)(b_h-a_h), \tag{2} \end{equation}
\begin{equation} \sum_h(b_h-a_h)a_h. \tag{3} \end{equation}

For the functions \(\bar\gamma(\gamma;\alpha_1,\ldots,\alpha_s)\), \(\bar\delta(\delta;\alpha_1,\ldots,\alpha_s)\) we have, by § 9, IIa, IIIa\Sic{3-29}, the relations
\begin{equation} \left\{ \begin{aligned} \bar\gamma(\gamma;\alpha_1,\ldots,\alpha_s) &=t(\gamma\mid\alpha_1)\cdots t(\gamma\mid\alpha_s) -\sum_{\gamma'\le\mu<\gamma}t(\gamma\mid\mu)\bar\gamma(\mu;\alpha_1,\ldots,\alpha_s),\\ \bar\delta(\delta;\alpha_1,\ldots,\alpha_s) &=v(\alpha_1\mid\delta)\cdots v(\alpha_s\mid\delta) -\sum_{\delta'\ge\mu>\delta}v(\mu\mid\delta)\bar\delta(\mu;\alpha_1,\ldots,\alpha_s), \end{aligned} \right. \tag{4} \end{equation}
in which \(\gamma'=[\alpha_1,\ldots,\alpha_s]\), \(\delta'=(\alpha_1,\ldots,\alpha_s)\), and the summation is to be extended over all those classes \(\mu\) which satisfy the conditions given under the summation signs. From (4) and the properties of the functions \(t\) and \(v\) one sees that \(\bar\gamma\) and \(\bar\delta\) are integral functions of \(x\) with integral coefficients, further that \(\bar\gamma\) vanishes when the condition \(\gamma\ge\gamma'\) is not fulfilled, and that \(\bar\delta\) vanishes when the condition \(\delta\le\delta'\) is not fulfilled.

We shall first examine the degree of \(\bar\delta\) more closely, and assume \(\delta\le\delta'\). The coefficient of the highest power of \(x\) can be negative in no \(\bar\delta\)-function, because the function can be negative for no prime \NFolio{3}{44}value of \(x\), since it then represents a certain count. From (4) it follows therefore that the degree of \(\bar\delta(\delta;\alpha_1,\ldots, \alpha_s)\) can be at most equal to the degree of \(v(\alpha_1\mid\delta)\cdots v(\alpha_s\mid\delta)\), i.e. --- if the indices of \(\alpha_i\) \((i=1, \ldots,s)\), \(\delta\) are denoted by \(a_h^{(i)}\), \(d_h\) ---
\begin{equation} \sum_{i=1}^s\sum_h(d_h-a_h^{(i)})a_h^{(i)} \tag{5} \end{equation}
and that only the two following cases are possible:

Either the degrees of the functions
\begin{equation} v(\mu\mid\delta)\bar\delta(\mu;\alpha_1,\ldots,\alpha_s) \tag{6} \end{equation}
\((\delta'\ge\mu>\delta)\) are all smaller than the expression (5); then \(\bar\delta\) attains the stated maximal degree, and the coefficient of the highest power is 1. Or one of the functions (6) rises to the degree
\[ \sum_{i=1}^s\sum_h(d_h-a_h^{(i)})a_h^{(i)}; \]
then the degree of \(\bar\delta\) remains below this expression.

We shall prove that the function \(\bar\delta(\delta;\alpha_1, \ldots,\alpha_s)\) attains the stated maximal degree (5) if and only if the class \(\delta\), which has already been assumed to be a divisor of \(\delta'\), is a multiple of the limiting divisor \(\delta''\) of the classes \(\alpha_1, \ldots,\alpha_s\). --- If for this purpose we denote by \(m_h\) the indices of the variable class \(\mu\), there results as the maximum for the degree of
\[ v(\mu\mid\delta)\cdot\bar\delta(\mu;\alpha_1,\ldots,\alpha_s) \]
the expression
\begin{align} &\sum_h(d_h-m_h)m_h+\sum_{i=1}^s\sum_h(m_h-a_h^{(i)})a_h^{(i)} \notag\\ &\qquad =\sum_{i=1}^s\sum_h(d_h-a_h^{(i)})a_h^{(i)} -\sum_h\biggl\{(d_h-m_h)\biggl(\biggl(\sum_{i=1}^s a_h^{(i)}\biggr)-m_h\biggr)\biggr\}. \tag{7} \end{align}
Further (§ 10, 2, 7) and 5)), \(\delta\) will be a multiple of \(\delta''\) if and only if, for every \(h\),
\begin{equation} d_h\le\sum_{i=1}^s a_h^{(i)}. \tag{8} \end{equation}

If now this inequality is always fulfilled, it follows from \(\mu>\delta\) that no term of the sum
\begin{equation} \sum_h\biggl\{(d_h-m_h)\biggl(\biggl(\sum_{i=1}^s a_h^{(i)}\biggr)-m_h\biggr)\biggr\} \tag{9} \end{equation}
\NFolio{3}{45}becomes negative. On the other hand, at least one positive term must occur in the sum, since equality of \(\mu\) and \(\delta\) is excluded, so that for at least one \(h\) the difference \(d_h-m_h\) turns out positive, and hence also
\[ \biggl(\sum_{i=1}^s a_h^{(i)}\biggr)-m_h>0. \]
In the case considered, therefore, the expression (7) is, for every \(\mu\), smaller than the expression (5).

If, on the other hand, the conditions (8) are not all fulfilled, we put
\[ [\delta,\delta'']=\mu', \]
then the index \(m'_h\) of \(\mu'\) is equal to the smaller of the two numbers \(\sum_{i=1}^s a_h^{(i)}\) and \(d_h\), and the class \(\mu'\), because \(\delta'\ge\mu'>\delta''\Sic{3-30}\), occurs among the classes \(\mu\). From \(m'_h\le\sum_{i=1}^s a_h^{(i)}\) it follows, by what has just been proved, that the function \(\bar\delta(\mu';\alpha_1, \ldots,\alpha_s)\) actually rises to the degree
\[ \sum_{i=1}^s\sum_h(m'_h-a_h^{(i)})a_h^{(i)}, \]
the function
\[ v(\mu'\mid\delta)\cdot\bar\delta(\mu';\alpha_1,\ldots,\alpha_s) \]
to the degree
\[ \sum_{i=1}^s\sum_h(d_h-a_h^{(i)})a_h^{(i)} -\sum_h\biggl\{(d_h-m'_h)\biggl(\biggl(\sum_{i=1}^s a_h^{(i)}\biggr)-m'_h\biggr)\biggr\}; \]
and since moreover the product
\[ (d_h-m'_h)\biggl(\biggl(\sum_{i=1}^s a_h^{(i)}\biggr)-m'_h\biggr) \]
vanishes for every \(h\), the degree of
\[ v(\mu'\mid\delta)\cdot\bar\delta(\mu';\alpha_1,\ldots,\alpha_s) \]
becomes equal to
\[ \sum_{i=1}^s\sum_h(d_h-a_h^{(i)})a_h^{(i)}. \]

In quite similar fashion the following results are obtained for the function \(\bar\gamma(\gamma;\alpha_1, \ldots,\alpha_s)\):

\NFolio{3}{46}If \(\gamma\) is a multiple of \(\gamma'=[\alpha_1, \ldots,\alpha_s]\), then \(\bar\gamma(\gamma;\alpha_1, \ldots,\alpha_s)\) is at most of degree
\begin{equation} \sum_{i=1}^s\sum_h(n-a_h^{(i)})(a_h^{(i)}-c_h), \tag{10} \end{equation}
where \(c_h\) denotes the indices of \(\gamma\). The function \(\bar\gamma\) attains this degree if \(\gamma\) is a divisor of \(\gamma''=[|\alpha_1, \ldots,\alpha_s|]\), and the coefficient of the highest power of \(x\) is then \(=1\); in the other cases the maximal degree is not attained.

Since \(\bar\gamma\) and \(\bar\delta\) do not vanish identically in the cases where the stated maximal degree is reached, they must remain positive as soon as \(x\) exceeds a certain positive bound. It will later be shown that this already occurs for \(x>1\), so that the functions do not vanish for any prime value of \(x\). It will also emerge that in all other cases, where so far it has only been shown that the maximal degree is not reached, the functions \(\bar\gamma\) and \(\bar\delta\) vanish identically.

This will complete the proof of Theorem V of § 7. In order to reach that point, however, it is not enough to consider the degrees of \(\bar\gamma\) and \(\bar\delta\). We must examine their nature more closely, first considering the functions from which, as will be shown later, \(\bar\gamma\) and \(\bar\delta\) can be constructed by multiplication, up to the insertion of a factor that is only a power of \(x\), in the same way that the functions \(\psi,t,v\) were expressed by means of the \(g\)-functions.

\section*{§ 13. The \(\omega\)-functions.}

1. We denote by
\[ \omega(x\mid k\mid e\mid q_1,r_1;q_2,r_2;\ldots;q_s,r_s) \]
the sum
\begin{equation} \sum_m(-1)^m x^{{m(m-1)\over2}-km}\cdot g(x;e,m)g(x;q_1-m,r_1)g(x;q_2-m,r_2)\cdots g(x;q_s-m,r_s). \tag{1} \end{equation}

\(x\) is called the argument, \(k\) the first, \(e\) the second parameter of the \(\omega\)-functions; \(q_1\) and \(r_1\) form the first, \(q_2\) and \(r_2\) the second, \(\ldots\), \(q_s\) and \(r_s\) the \(s\)th parameter pair. All parameters are to be integers, and the sum extends over all integers \(m\). If \(e\ge0\) --- and to this case we can confine ourselves here --- then only a finite number of terms of the sum are different from 0. \NFolio{3}{47}The \(\omega\)-function is then a rational function of \(x\), which can possibly become infinite only for \(x=0\) and \(x=\infty\).

The function (1) shall be called a ``proper'' \(\omega\)-function if no parameter is negative and if, further,
\[ q_i\ge \begin{cases}e\\ r_i \end{cases}\qquad(i=1,\ldots,s). \]
In this case the expression
\[ k+r_1+\cdots+r_s-e \]
is called the critical number of the \(\omega\)-function; we shall soon become acquainted with its significance.

2. We first treat the \(\omega\)-function without parameter pairs
\[ \omega(x\mid k\mid e)=\sum_m(-1)^m x^{{m(m-1)\over2}-km}\cdot g(x;e,m). \]

One has
\begin{equation} \omega(x\mid k\mid0)=1 \tag{2} \end{equation}
and for \(e>0\) it follows from
\[ g(x;e,m)=g(x;e-1,m-1)+x^m g(x;e-1,m) \]
that
\begin{align} \omega(x\mid k\mid e) &=\sum_m(-1)^m x^{{m(m-1)\over2}-km}g(x;e-1,m-1)\tag{3}\\ &\quad+\sum_m(-1)^m x^{{m(m-1)\over2}-(k-1)m}\cdot g(x;e-1,m). \notag \end{align}

Since now
\[ {m(m-1)\over2}-km={(m-1)(m-2)\over2}-(k-1)(m-1)-k, \]
and hence
\begin{align*} &\sum_m(-1)^m x^{{m(m-1)\over2}-km}\cdot g(x;e-1,m-1)\\ &\quad=-x^{-k}\sum_m(-1)^{m-1}x^{{(m-1)(m-2)\over2}-(k-1)(m-1)}\cdot g(x;e-1,m-1)\\ &\quad=-x^{-k}\sum_m(-1)^m x^{{m(m-1)\over2}-(k-1)m}\cdot g(x;e-1,m) \end{align*}
one obtains from (3)
\begin{equation} \omega(x\mid k\mid e)=(1-x^{-k})\omega(x\mid k-1\mid e-1) \tag{4} \end{equation}
\NFolio{3}{48}and further, taking (2) into account,
\begin{equation} \omega(x\mid k\mid e)=(1-x^{-k})(1-x^{-k+1})\cdots(1-x^{-k+e-1}). \tag{5} \end{equation}
Now let the \(\omega\)-function under consideration be a proper one, so that
\[ k\ge0, \qquad e\ge0. \]
Then \(k-e\) is the critical number, and one sees from (5) that the function vanishes identically when the critical number is negative, but that otherwise it has a positive value (different from 0) for every \(x>1\).

3. For the \(\omega\)-function with \(s\) parameter pairs, of which we shall at first assume only that its second parameter \(e\) is not negative, one obtains, by applying the relation
\[ g(x;q_s-m,r_s)=g(x;q_s-1-m,r_s-1)+x^{r_s}g(x;q_s-1-m,r_s), \]
the formula
\begin{align} &\omega(x\mid k\mid e\mid q_1,r_1;\ldots;q_s,r_s)\notag\\ &\quad=x^{r_s}\cdot\omega(x\mid k\mid e\mid q_1,r_1;\ldots;q_{s-1},r_{s-1};q_s-1,r_s)\notag\\ &\qquad+\omega(x\mid k\mid e\mid q_1,r_1;\ldots;q_{s-1},r_{s-1};q_s-1,r_s-1), \tag{6} \end{align}
and from this, more generally,
\begin{align} &\omega(x\mid k\mid e\mid q_1,r_1;\ldots;q_s,r_s)\notag\\ &\quad=\sum_{l=0}^t C'_l\, \omega(x\mid k\mid e\mid q_1,r_1;\ldots;q_{s-1},r_{s-1};q_s-t,r_s-l), \tag{7} \end{align}
where \(t\) denotes any non-negative integer. The coefficient \(C'_l\) is, as one easily finds by induction, equal to
\[ x^{(r_s-l)(t-l)}\cdot g(x;t,l); \]
what matters to us is that for every positive value of \(x\) it is itself positive.

4. In the special case \(q_s=e\), with \(e\ge0\), the identity
\[ g(x;e,m)\cdot g(x;e-m,r_s)=g(x;e,r_s)\cdot g(x;e-r_s,m) \]
gives
\begin{align} &\omega(x\mid k\mid e\mid q_1,r_1;\ldots;q_{s-1},r_{s-1};e,r_s)\notag\\ &\quad=g(x;e,r_s)\omega(x\mid k\mid e-r_s\mid q_1,r_1;\ldots;q_{s-1},r_{s-1}). \tag{8} \end{align}
The \(\omega\)-function on the right contains one fewer parameter pair. The factor \(g(x;e,r_s)\) vanishes if \(r_s<0\) or \(>e\); otherwise, for positive \(x\), it has a positive value.

5. Now let
\[ \omega(x\mid k\mid e\mid q_1,r_1;\ldots;q_s,r_s) \]
be a proper \(\omega\)-function. Then \(q_s-e\ge0\), and if we \NFolio{3}{49}apply formula (7) for \(t=q_s-e\) and thereupon formula (8), we obtain
\begin{align} &\omega(x\mid k\mid e\mid q_1,r_1,\ldots,q_s,r_s)\Sic{3-31}\notag\\ &\quad=\sum_{l=0}^{q_s-e}C'_l g(x;e,r_s-l)\cdot \omega(x\mid k\mid e-r_s+l\mid q_1,r_1;\ldots;q_{s-1},r_{s-1}). \tag{9} \end{align}
If one puts \(r_s-l=h\), there results accordingly
\begin{align} &\omega(x\mid k\mid e\mid q_1,r_1,\ldots,q_s,r_s)\notag\\ &\quad=\sum_{\BR{0}{r_s+e-q_s}\le h\le\BL{e}{r_s}} C'_{r_s-h}\cdot g(x;e,h)\cdot\omega(x\mid k\mid e-h\mid g_1\Sic{3-32},r_1;\ldots;q_{s-1},r_{s-1})\notag\\ &\quad=\sum_{\BR{0}{r_s+e-q_s}\le h\le\BL{e}{r_s}} C_h\cdot\omega(x\mid k\mid e-h\mid q_1,r_1;\ldots;q_{s-1},r_{s-1}). \tag{10} \end{align}
The sum extends over all \(h\) which satisfy the conditions
\[ \left.\begin{array}{r}0\\ r_s+e-q_s\end{array}\right\}\le h\le\left\{\begin{array}{l}e\\ r_s\end{array}\right., \]
and the coefficients \(C\) have a positive value for every positive \(x\). The \(\omega\)-functions on the right-hand side of (10) are proper and contain only \(k-1\Sic{3-33}\) parameter pairs. From this it can be seen that every proper \(\omega\)-function can be expressed linearly and homogeneously by proper \(\omega\)-functions without parameter pairs in such a way that all coefficients become positive for positive \(x\).

The critical number of the \(\omega\)-function under consideration is
\[ k+r_1+\cdots+r_s-e; \]
the function
\[ \omega(x\mid k\mid e-h\mid g_1\Sic{3-34},r_1;\ldots;q_{s-1},r_{s-1}) \]
has the critical number
\[ k+r_1+\cdots+r_{s-1}+h-e, \]
which, for all values of \(h\) that come into consideration, is
\[ \le k+r_1+\cdots+r_s-e. \]
It follows from this that a proper \(\omega\)-function with negative critical number can be expressed linearly and homogeneously by \(\omega\)-functions of the same kind without parameter pairs, and hence vanishes.

We shall now assume that the critical number
\[ k+r_1+\cdots+r_s-e\ge0. \]
On the right-hand side of (10) the \(\omega\)-functions with negative critical number vanish; but there still remains at least one \(\omega\)-function whose critical number is not negative, namely the \NFolio{3}{50}one which is obtained by putting \(h\) equal to the smaller of the two numbers \(e\) and \(r_s\). One sees from this that in this case the \(\omega\)-function can be expressed linearly and homogeneously by proper \(\omega\)-functions without parameter pairs and with non-negative critical number, and that at least one such function actually occurs in this expression. Since, further, the coefficients occurring are themselves positive for positive \(x\), and the \(\omega\)-functions are so as soon as \(x>1\), \(\omega(x\mid k\mid e\mid q_1,r_1;\ldots;q_s,r_s)\) also has a positive value for \(x>1\).

We have reached the important conclusion:

I. A proper \(\omega\)-function whose critical number is \(<0\) vanishes identically.

II. A proper \(\omega\)-function whose critical number is \(\ge0\) has a positive value for \(x>1\).

\section*{§ 14. The functions \(\bar t\) and \(\bar v\).}

For \(e>0\) one has
\begin{equation} 0=\omega(x\mid0\mid e)=\sum_m(-1)^m x^{{m(m-1)\over2}}\cdot g(x;e,m). \tag{1} \end{equation}
If therefore \(a,b,c\) are integers which satisfy the conditions
\begin{equation} 0\le c\le a<b, \tag{2} \end{equation}
then, if \(e\) is replaced by \(b-a\) and \(m\) by \(b-m\), equation (1) passes over into
\[ \sum_m(-1)^{b-m}x^{{(b-m)(b-m-1)\over2}}\cdot g(x;b-a,b-m)=0, \]
and by multiplication by
\[ x^{c(b-a)}\cdot g(x;b-c,a-c) \]
and with regard to the identities
\begin{align*} g(x;b-a,b-m)g(x;b-c,a-c) &=g(x;m-c,a-c)g(x;b-c,b-m)\\ &=g(x;m-c,m-a)g(x;b-c,b-m) \end{align*}
one obtains the relation
\begin{equation} \sum_m(-1)^{b-m}x^{{(b-m)(b-m-1)\over2}+c(b-a)}\cdot g(x;m-c,m-a)g(x;b-c,b-m)=0. \tag{3} \end{equation}

Now let \(\alpha\) and \(\beta\) be two classes whose indices may be denoted by \(a_h,b_h\). The sum
\begin{align} F_h&=\sum_{m_h}(-1)^{b_h-m_h}\cdot x^{{(b_h-m_h)(b_h-m_h-1)\over2}+(m_h-a_h)a_{h-1}+(b_h-m_h)b_{h-1}}\tag{4}\\ &\quad\cdot g(x;m_h-a_{h-1},m_h-a_h)\cdot g(x;b_h-b_{h-1},b_h-m_h) \notag \end{align}
\NFolio{3}{51}then has, for every \(h\), when \(m_h\) runs through all integers, only a finite number of non-vanishing terms. One sees further that \(F_h=1\) when \(h\le0\) or is greater than all exponents of \(\alpha\) and \(\beta\).

Since in the summation one can confine oneself to those values of \(m_h\) which satisfy the conditions
\begin{equation} b_h\ge m_h\ge\begin{cases}b_{h-1}\\ a_h \end{cases}, \tag{5} \end{equation}
\(F_h\) vanishes for \(a_h>b_h\). But \(F_h\) also vanishes when \(a_{h-1}=b_{h-1}\) and at the same time \(a_h<b_h\). For then, if one puts \(a_{h-1}=b_{h-1}=c\), \(a_h=a\), \(b_h=b\), the expression (4) passes over into (3), and the condition (2) is fulfilled. If, on the other hand, \(a_{h-1}=b_{h-1}\), \(a_h=b_h\), there results \(F_h=1\). The product
\[ \prod_hF_h \]
therefore has the value 1 or 0 according as the classes \(\alpha\) and \(\beta\) are equal or different. From the definition given in § 7 for the functions \(\bar\gamma\) and \(\bar\delta\) it follows, for the case in which the number \(s\) of the classes \(\alpha\) occurring in \(\bar\gamma(\gamma;\alpha_1,\ldots,\alpha_s)\), \(\bar\delta(\delta;\alpha_1, \ldots,\alpha_s)\) reduces to 1, that \(\bar\gamma(\gamma;\alpha)=1\) or \(=0\), \(\bar\delta(\delta;\alpha)=1\) or \(=0\), according as \(\gamma\) and \(\alpha\), respectively \(\delta\) and \(\alpha\), are equal or different. The result obtained for \(\prod_hF_h\) can therefore be expressed by the equation
\begin{equation} \prod_hF_h=\bar\delta(\alpha;\beta). \tag{6} \end{equation}

From (4) it follows that
\begin{align} \prod_hF_h =\sum_{\ldots,m_0,m_1,\ldots} \biggl\{&\biggl((-1)^{\sum_h(b_h-m_h)}\cdot x^{\sum_h{(b_h-m_h)(b_h-m_h-1)\over2}+(b_h-m_h)b_{h-1}}\cdot \prod_h g(x;b_h-b_{h-1},b_h-m_h)\biggr)\tag{7}\\ &\cdot\biggl(x^{\sum_h(m_h-a_h)a_{h-1}}\cdot \prod_h g(x;m_h-a_{h-1},m_h-a_h)\biggr)\biggr\}. \notag \end{align}
\NFolio{3}{52}One obtains a term of this sum by assigning to \(m_h\), for every \(h\), a definite value at will. But one may confine oneself to those sequences of values for \(m_h\) which satisfy the conditions (5); other sequences of values yield vanishing terms and may therefore be added or omitted at pleasure. One therefore obtains the sum (7) completely if one takes into account all those sequences of values \(m_h\) which satisfy the conditions
\begin{equation} \begin{gathered} b_h\ge m_h\ge a_h,\\ m_h\ge m_{h-1}, \end{gathered} \tag{8} \end{equation}
or even all those which satisfy the conditions
\begin{equation} m_h\ge m_{h-1}\ge0, \qquad \lim_{h=\infty}m_h=n. \tag{9} \end{equation}
The latter say precisely that the \(m_h\) form the indices of a class \(\mu\) of degree \(n\), while (8) expresses in addition that this class satisfies the inequality
\[ \alpha\ge\mu\ge\beta. \]
Under the assumption that the \(m_h\) form the indices of a class \(\mu\), the second factor under the summation sign in (7) is nothing other than our function \(v(\alpha\mid\mu)\), while the first represents a well-defined function of \(\beta\) and \(\mu\), which may be denoted by \(\bar v(\mu\mid\beta)\):
\begin{equation} \bar v(\mu\mid\beta)=(-1)^{\sum_h(b_h-m_h)}\cdot \prod_h x^{{(b_h-m_h)(b_h-m_h-1)\over2}+(b_h-m_h)b_{h-1}}\cdot g(x;b_h-b_{h-1},b_h-m_h). \tag{10} \end{equation}
Equation (6) accordingly passes over into
\begin{equation} \sum_{\mu}v(\alpha\mid\mu)\bar v(\mu\mid\beta)=\bar\delta(\alpha;\beta), \tag{11} \end{equation}
where the sum is to be extended over all classes \(\mu\) or only over those lying between \(\alpha\) and \(\beta\).

From (11) follows
\begin{align*} &\sum_\nu\sum_\mu v(\alpha\mid\nu)\bar v(\nu\mid\mu)v(\mu\mid\beta) =\sum_\mu\bar\delta(\alpha;\mu)v(\mu\mid\beta),\\ &\sum_\nu\sum_\mu v(\alpha\mid\nu)\bar v(\nu\mid\mu)v(\mu\mid\beta)=v(a\mid\beta)\Sic{3-35}, \tag{12} \end{align*}
further
\begin{equation} \bar v(\alpha\mid\beta)=\bar\delta(\alpha;\beta) -\sum_{\mu<\alpha}v(\alpha\mid\mu)\bar v(\mu\mid\beta). \tag{13} \end{equation}
The sum on the right extends over the classes \(\mu\) which are \(<\alpha\); \NFolio{3}{53}if therefore \(\bar v(\mu\mid\beta)\) is known for all these classes, (13) teaches us to compute \(\bar v(\alpha\mid\beta)\). Accordingly the function \(\bar v(\alpha\mid\beta)\) is completely defined by the relation (11).

If \(\alpha\) is not a multiple of \(\beta\), then \(\bar v(\alpha\mid\beta)=0\); this is seen from (13) if for \(\mu<\alpha\) the equation \(\bar v(\mu\mid\beta)=0\) is assumed to be proved.

Next, (13) shows that for \(\alpha=\beta\) one has \(\bar v(\alpha\mid\beta)=1\). In both cases one has:
\begin{equation} \sum_\mu\bar v(\alpha\mid\mu)v(\mu\mid\beta)=\bar\delta(\alpha;\beta). \tag{14} \end{equation}
When we now set out to prove the correctness of (14) for the case \(\alpha>\beta\) not yet considered, we can again regard the equation
\[ \sum_\mu\bar v(\nu\mid\mu)v(\mu\mid\beta)=\bar\delta(\nu;\beta) \]
as proved for every class \(\nu<\alpha\). From this follows
\begin{align} \sum_{\nu<\alpha}\sum_\mu v(\alpha\mid\nu)\bar v(\nu\mid\mu)v(\mu\mid\beta) &=\sum_{\nu<\alpha}v(\alpha\mid\nu)\delta(\nu;\beta)\Sic{3-36},\notag\\ \sum_{\nu<\alpha}\sum_\mu v(\alpha\mid\nu)\bar v(\nu\mid\mu)v(\mu\mid\beta)&=v(\alpha\mid\beta). \tag{15} \end{align}
If (15) is subtracted from (12), one obtains zero on the right and on the left
\[ \sum_\mu v(\alpha\mid\alpha)\bar v(\alpha\mid\mu)v(\mu\mid\beta) =\sum_\mu\bar v(\alpha\mid\mu)v(\mu\mid\beta). \]
With this (14) is proved in general.

For the function
\begin{equation} \bar t(\mu\mid\beta)={\psi(\beta)\over\psi(\mu)}\cdot\bar v(\mu\mid\beta) \tag{16} \end{equation}
there follow from
\[ t(\alpha\mid\mu)\bar t(\mu\mid\beta) ={\psi(\beta)\over\psi(\alpha)}v(\alpha\mid\mu)\bar v(\mu\mid\beta), \]
\[ \bar t(\alpha\mid\mu)t(\mu\mid\beta) ={\psi(\beta)\over\psi(\alpha)}\bar v(\alpha\mid\mu)v(\mu\mid\beta), \]
\[ {\psi(\beta)\over\psi(\alpha)}\bar\delta(\alpha;\beta)=\bar\delta(\alpha;\beta)=\bar\gamma(\alpha;\beta) \]
and with (11), (14) taken into account
\begin{equation} \sum_\mu t(\alpha\mid\mu)\bar t(\mu\mid\beta)=\bar\gamma(\alpha;\beta); \tag{17} \end{equation}
\begin{equation} \sum_\mu\bar t(\alpha\mid\mu)t(\mu\mid\beta)=\bar\gamma(\alpha;\beta). \tag{18} \end{equation}

\NFolio{3}{54}The computation of \(\bar t\) with the aid of the formulas holding for \(v\) and \(\psi\) gives, by (16),\footnote{Cf. the computation of \(v(\alpha\mid\beta)\), p. 41.}
\begin{equation} \bar t(\mu\mid\beta)=(-1)^{\sum_h(b_h-m_h)} \prod_h x^{{(b_h-m_h)(b_h-m_h-1)\over2}+(n-m_h)(b_{h-1}-m_{h-1})}\cdot g(x;m_h-m_{h-1},b_{h-1}-m_{h-1}). \tag{19} \end{equation}

By § 9, I, II
\begin{equation} \sum_\mu t(\nu\mid\mu)\bar\gamma(\mu;\alpha_1,\ldots,\alpha_s) =t(\nu\mid\alpha_1)\cdot t(\nu\mid\alpha_2)\cdots t(\nu\mid\alpha_s), \tag{20} \end{equation}
\begin{equation} \sum_\mu v(\mu\mid\lambda)\bar\delta(\mu;\alpha_1,\ldots,\alpha_s) =v(\alpha_1\mid\lambda)\cdot v(\alpha_2\mid\lambda)\cdots v(\alpha_s\mid\lambda). \tag{21} \end{equation}
If (20), (21) are multiplied respectively by \(\bar t(\gamma\mid\nu)\), \(\bar v(\lambda\mid\delta)\) and if one then sums over \(\nu\) and \(\lambda\) respectively, one obtains on the left, by application of (18), (11),
\[ \sum_{\nu,\mu}\bar t(\gamma\mid\nu)t(\nu\mid\mu)\bar\gamma(\mu;\alpha_1,\ldots,\alpha_s) =\sum_\mu\bar\gamma(\gamma;\mu)\cdot\bar\gamma(\mu;\alpha_1,\ldots,\alpha_s) =\bar\gamma(\gamma;\alpha_1,\ldots,\alpha_s), \]
and
\[ \sum_{\lambda,\mu}v(\mu\mid\lambda)\bar v(\lambda\mid\delta)\bar\delta(\mu;\alpha_1,\ldots,\alpha_s) =\sum_\mu\delta(\mu\mid\delta)\Sic{3-37}\cdot\bar\delta(\mu;\alpha_1,\ldots,\alpha_s) =\bar\delta(\delta;\alpha_1,\ldots,\alpha_s), \]
respectively, and thus the equations
\begin{equation} \bar\gamma(\gamma;\alpha_1, \ldots,\alpha_s)=\sum_\nu \bar t(\gamma\mid\nu)\cdot t(\nu\mid\alpha_1)\cdots t(\nu\mid\alpha\Sic{3-38}), \tag{22} \end{equation}
\begin{equation} \bar\delta(\delta;\alpha_1, \ldots,\alpha_s)=\sum_\lambda \bar v(\lambda\mid\delta)\cdot v(\alpha_1\mid\lambda)\cdots v(\alpha_s\mid\lambda). \tag{23} \end{equation}

\section*{§ 15. Representation of \(\bar\gamma\) and \(\bar\delta\) by \(\omega\)-functions.}

The last two equations lead directly to representations of \(\bar\gamma(\gamma;\alpha_1, \ldots,\alpha_s)\) and \(\bar\delta(\delta;\alpha_1, \ldots,\alpha_s)\) by \(\omega\)-functions. Let \(a_h^{(i)},c_h,d_h\) denote the indices of \(\alpha_i\) \((i=1,\ldots,s)\), \(\gamma\), and \(\delta\).

We shall treat only the function \(\bar\delta\) somewhat more fully. By substituting the expressions found for the functions \(v,\bar v\) one obtains the equation
\begin{align} &\bar v(\mu\mid\delta)v(\alpha_1\mid\mu)\cdots v(\alpha_s\mid\mu)\notag\\ &=\prod_h\biggl\{(-1)^{d_h-m_h}\cdot x^{{(d_h-m_h)(d_h-m_h-1)\over2}+(d_h-m_h)d_{h-1}+(m_h-a_h^{(1)})a_{h-1}^{(1)}+\cdots+(m_h-a_h^{(s)})a_{h-1}^{(s)}} \notag\\ &\qquad\cdot g(x;d_h-d_{h-1},d_h-m_h)g(x;m_h-a_{h-1}^{(1)},a_h^{(1)}-a_{h-1}^{(1)}) \cdots g(x;m_h-a_{h-1}^{(s)},a_h^{(s)}-a_{h-1}^{(s)})\biggr\}, \tag{1} \end{align}
\NFolio{3}{55}where the \(m_h\) denote the indices of \(\mu\). To obtain \(\bar\delta(\delta;\alpha_1, \ldots,\alpha_s)\), one has to form the sum of all those products which are obtained for the different sequences of values \(m_h\). The \(m_h\) are here subject to the restrictions holding for the indices of a class of degree \(n\). But since one sees at once that for every sequence of numbers \(m_h\) which are not indices of a class of degree \(n\) the product on the right-hand side of (1) vanishes, the restriction stated can be removed. One then obtains:
\begin{align} &\bar\delta(\delta;\alpha_1,\ldots,\alpha_s) =\sum_\mu \bar v(\mu\mid\delta)\cdot v(\alpha_1\mid\mu)\cdots v(\alpha_s\mid\mu)\notag\\ &=\prod_h\biggl\{\sum_{m_h}\biggl[(-1)^{d_h-m_h}\cdot x^{{(d_h-m_h)(d_h-m_h-1)\over2}+(d_h-m_h)d_{h-1}+(m_h-a_h^{(1)})a_{h-1}^{(1)}+\cdots+(m_h-a_h^{(s)})a_{h-1}^{(s)}}\notag\\ &\qquad\cdot g(x;d_h-d_{h-1},d_h-m_h)\cdot g(x;m_h-a_{h-1}^{(1)},a_h^{(1)}-a_{h-1}^{(1)})\cdots g(x;m_h-a_{h-1}^{(s)},a_h^{(s)}-a_{h-1}^{(s)})\biggr]\biggr\}. \tag{2} \end{align}
If for abbreviation one puts
\begin{align} (d_h-a_h^{(1)})a_{h-1}^{(1)}+\cdots+(d_h-a_h^{(s)})a_{h-1}^{(s)}&=f_h, \tag{3}\\ a_{h-1}^{(1)}+\cdots+a_{h-1}^{(s)}-d_{h-1}&=k_{h-1}, \tag{4}\\ d_h-d_{h-1}&=e_h, \tag{5}\\ d_h-a_{h-1}^{(i)}=q_h^{(i)},\qquad a_h^{(i)}-a_{h-1}^{(i)}&=r_h^{(i)}\quad(i=1,\ldots,s), \tag{6} \end{align}
the sum occurring in (2) becomes equal to
\[ x^{f_h}\omega(x\mid k_{h-1}\mid e_h\mid q_h^{(1)},r_h^{(1)};\ldots;q_h^{(s)},r_h^{(s)}), \]
and one obtains
\[ \text{I.}\qquad \bar\delta(\delta;\alpha_1, \ldots,\alpha_s)=\prod_h x^{f_h}\cdot \omega(x\mid k_{h-1}\mid e_h\mid q_h^{(1)},r_h^{(1)};\ldots;q_h^{(s)},r_h^{(s)}). \]
Each of the \(\omega\)-functions occurring here
\begin{equation} \omega_h=\omega(x\mid k_{h-1}\mid e_h\mid q_h^{(1)},r_h^{(1)};\ldots;q_h^{(s)},r_h^{(s)}) \tag{7} \end{equation}
is represented by a sum which contains only a finite number of non-vanishing terms, because by (5) \(e_h\ge0\). If \(h\le0\) \NFolio{3}{56}or is greater than all exponents of the classes \(\delta,\alpha_1,\ldots, \alpha_s\), then \(f_h=0\) and \(\omega_h=1\), because all parameters of \(\omega_h\) except the first become equal to 0. In the product I, therefore, only a finite number of factors are different from 1.

By (5) and (6)
\begin{equation} e_h\ge0, \qquad r_h\ge0\Sic{3-39}. \tag{8} \end{equation}
In order that \(\bar\delta(\delta;\alpha_1, \ldots,\alpha_s)\) should not vanish identically, it is necessary and sufficient that no \(\omega_h\) vanish. We shall assume that this is the case, and see what conclusions we can draw from it.

For \(h\le0\) one has \(q_h^{(i)}=0=r_h^{(i)}\). If now \(h\) is any integer for which \(q_{h-1}^{(i)}\ge r_{h-1}^{(i)}\), then
\[ 0\le q_{h-1}^{(i)}-r_{h-1}^{(i)}=d_{h-1}-a_{h-1}^{(i)}\le d_h-a_{h-1}^{(i)}=q_h^{(i)}, \]
hence
\[ q_h^{(i)}=0\Sic{3-40}. \]
If now \(q_h^{(i)}<r_h^{(i)}\) were the case, \(\omega_h=0\) would result from \(r_h^{(i)}>q_h^{(i)}\ge0\). This contradicts the assumption, and therefore for every \(h\)
\begin{equation} q_h^{(i)}\ge r_h^{(i)}\qquad(i=1, \ldots,s). \tag{9} \end{equation}
From \(q_h^{(i)}-r_h^{(i)}=d_h-a_h^{(i)}=q_{h+1}^{(i)}-e_{h+1}\) it follows that the condition (9) is equivalent to each of the two following:
\begin{equation} d_h\ge a_h^{(i)}\qquad(i=1, \ldots,s), \tag{10} \end{equation}
\begin{equation} q_h^{(i)}\ge e_h\qquad(i=1,\ldots,s). \tag{11} \end{equation}

For \(h\le0\) one has \(k_h=0\). If \(h\) is any integer for which \(k_{h-1}\ge0\), then, in consequence of (8), (9), (10), (11), \(\omega_h\) is a proper \(\omega\)-function. Its critical number is
\[ k_{h-1}+r_h^{(1)}+\cdots+r_h^{(s)}-e_h=k_h \]
and must, in order that \(\omega_h\) may not vanish, be \(\ge0\). One has therefore, for every \(h\),
\begin{equation} k_h\ge0. \tag{12} \end{equation}

Conversely, it results from (8) to (12) that every \(\omega_h\) is a proper \(\omega\)-function with non-negative critical number, and from this it follows (§ 13, II) not only that \(\bar\delta\) does not vanish identically, but also that \(\bar\delta\) has a positive value for every \(x>1\). The relation (12) is equivalent to
\begin{equation} d_h\le\sum_{i=1}^s a_h^{(i)}, \tag{13} \end{equation}
\NFolio{3}{57}the relation (10) to (9) and (11), while (8) is fulfilled of itself. The necessary and sufficient conditions for the non-vanishing of the function
\[ \bar\delta(\delta;\alpha_1, \ldots,\alpha_s) \]
are thus represented by the relations (10) and (13); and of these the first says that \(\delta\) must be a divisor of \(\delta'=(\alpha_1, \ldots,\alpha_s)\), the second that \(\delta\) must be a multiple of \(\delta''=(|\alpha_1, \ldots,\alpha_s|)\).

For the function \(\bar\gamma(\gamma;\alpha_1, \ldots,\alpha_s)\) one obtains in the same way, if one here puts
\[ \begin{gathered} (n-a_{h+1}^{(1)})(a_h^{(1)}-c_h)+\cdots+(n-a_{h+1}^{(s)})(a_h^{(s)}-c_h)=f_h,\\ (n-a_{h+1}^{(1)})+\cdots+(n-a_{h+1}^{(s)})-(n-c_{h+1})=k_{h+1},\\ c_{h+1}-c_h=e_h,\\ a_{h+1}^{(i)}-c_h=q_h^{(i)}, \qquad a_{h+1}^{(i)}-a_h^{(i)}=r_h^{(i)}\\ (i=1,\ldots,s) \end{gathered} \]
\[ \text{II.}\qquad \bar\gamma(\gamma;\alpha_1, \ldots,\alpha_s)=\prod_h x^{f_h}\cdot \omega(x\mid k_{h+1}\mid e_h\mid q_h^{(1)},r_h^{(1)};\ldots;q_h^{(s)},r_h^{(s)}). \]

In order that \(\bar\gamma\) may not vanish, all
\[ \omega_h=\omega(x\mid k_{h+1}\mid e_h\mid q_h^{(1)},r_h^{(1)};\ldots;q_h^{(s)},r_h^{(s)}) \]
must become proper \(\omega\)-functions with non-negative critical number, and then \(\bar\gamma\) has a positive value for every \(x>1\). The necessary and sufficient conditions for this are represented by the relations
\[ \begin{gathered} c_h\le a_h^{(i)},\\ c_h\ge n-\sum_{i=1}^s(n-a_h^{(i)}), \end{gathered} \]
of which the first says that \(\gamma\) must be a multiple of \(\gamma'=[\alpha_1, \ldots,\alpha_s]\), the second that \(\gamma\) must be a divisor of \(\gamma''=[|\alpha_1, \ldots,\alpha_s|]\).

This completes the proof of Theorem V, § 7.

Charlottenburg, 9 April 1898.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{4}{1899}{\texorpdfstring{Continuity and the Differential Quotient}{Continuity and the Differential Quotient}}
\PaperTitle{Continuity and the Differential Quotient.}\SourceLine{Mathematische Annalen 52 (1899), 58--69}

\begin{center} \NFolio{4}{58}By Ernst Steinitz in Charlottenburg. \end{center}

That there are continuous functions which possess a \Example{15}differential quotient at no point was first proved by Weierstrass. Other authors have added a series of further examples to those given by him. In what follows, some general considerations on continuity and differentiability of functions will be set out, from which the existence of continuous non-differentiable functions arises quite naturally, so that the ordinary character of the case is brought out in a clear way and, I hope, in a form suitable for teaching. Throughout, only finite real single-valued functions of one real variable will be considered.

\worksection{1}

Let \(p\) and \(q\) be two real numbers, \(q>p\); let \(A\) be the domain of all numbers between \(p\) and \(q\) inclusive; and let \(f(x)\) be a continuous real single-valued function defined on this domain. Then \(f(x)\) is also \Example{33}uniformly continuous. If
\[ a_0,a_1,a_2,\ldots \]
is a \Example{27}fundamental sequence of numbers in \(A\), then its limit \(a\) also belongs to the domain \(A\), and from the continuity of \(f(x)\) it follows that the corresponding function values
\[ f(a_0),f(a_1),f(a_2),\ldots \]
form a fundamental sequence with limit \(f(a)\).

From this we can draw an important conclusion. Let \(B\) be a numerical domain contained in \(A\) (so that every number of \(B\) is also in \(A\)), and suppose it has the property that every number of \(A\) can be represented as the limit of a fundamental sequence of numbers from \(B\). It follows that the continuous function \(f(x)\) is determined on the whole domain \(A\) by the values which it assumes at the points of the domain \(B\). Thus, if \(\varphi(x)\) is a function defined on the domain \(B\), there can \NFolio{4}{59}certainly be no more than one function \(f(x)\) whose domain of validity is \(A\), which everywhere there satisfies the condition of continuity, and which agrees with \(\varphi(x)\) at the points of \(B\).

Of course, not every function \(\varphi(x)\) defined on the domain \(B\) will admit a function \(f(x)\) of the indicated kind. For if such a function exists, then it follows that \(\varphi(x)\) has the following property: if \(\varepsilon>0\) is an arbitrarily small quantity, one can choose \(\delta>0\) so that for any two points \(x_1\) and \(x_2\) of the domain \(B\) whose difference is \(<\delta\), the difference of the corresponding function values \(\varphi(x_2)\) and \(\varphi(x_1)\) is \(<\varepsilon\). Conversely, if \(\varphi(x)\) satisfies this condition, it is also easy to prove that a function \(f(x)\) of the indicated kind exists. Indeed, if \(a\) is any point of \(A\), then the assumption made about \(\varphi(x)\) shows that to every fundamental sequence of points of \(B\)
\[ b_0,b_1,b_2,\ldots \]
with limit \(a\) there corresponds a fundamental sequence
\[ \varphi(b_0),\varphi(b_1),\varphi(b_2),\ldots, \]
and that all these fundamental sequences have the same limit. Denoting this limit by \(f(a)\), one obtains a uniquely defined function \(f(x)\) on the entire domain \(A\), and it is easily seen that it is continuous and agrees with \(\varphi(x)\) at the points of \(B\).

I shall say that a function \(\varphi(x)\), defined on any domain, is continuous within this domain if, for any two points \(x_1,x_2\) of the domain, as soon as their difference is sufficiently small, the difference \(\varphi(x_2)-\varphi(x_1)\) remains below a prescribed magnitude. It is immaterial here whether the domain of validity of \(\varphi(x)\) itself is continuous or not. The result just obtained can then be stated as follows:

The necessary and sufficient condition for the existence of a function \(f(x)\), continuous in the domain \(A\), which agrees at all points of the domain \(B\) with a function \(\varphi(x)\) defined there, is the continuity of the function \(\varphi(x)\) within \(B\).

\worksection{2}

To have a more definite picture before us, choose as the domain \(A\) the numbers between \(0\) and \(1\), including the endpoints. Let \(m\) be a positive integer \(>1\), and let \(B\) be the totality of the rational fractions in \(A\) whose denominator is a \NFolio{4}{60}power of \(m\). Since every number between \(0\) and \(1\) can be represented as the limit of a fundamental sequence formed from such fractions, the considerations made in § 1 apply; and in order to obtain all functions \(f(x)\) continuous in \(A\), it is only necessary to construct the functions \(\varphi(x)\) continuous in \(B\), to each of which a definite function \(f(x)\) corresponds. In contrast to the numbers of \(A\), the numbers of \(B\) constitute a countable set, and it is on this fact that the introduction of the domain \(B\) in place of \(A\) actually makes it easier to survey the totality of continuous functions.

We shall restrict ourselves to functions which vanish at \(x=0\); all others may be derived from these by adding a constant. Let \(\varphi(x)\) be a function of this kind, defined on the domain \(B\), which at first need not be continuous. The numbers of \(B\) may be arranged by first dividing the interval \(0\ldots1\) into \(m\), then into \(m^2,m^3\) equal parts, and so on, and writing down the division-points obtained in their natural order, as the following scheme shows:
\[ \begin{array}{ccccccccc} 0&&&&1\\[2mm] 0&&\frac1m&&\frac2m&\cdots&1\\[2mm] 0&\frac1{m^2}&\frac2{m^2}&\cdots&\frac1m&\frac{m+1}{m^2}&\cdots&\frac2m&\cdots 1\\ \cdots&&&&&&&& \end{array}. \]

Put
\[ \varphi(1)-\varphi(0)=\Delta_{0,0}, \]
\[ \varphi\!\left(\frac{1}{m}\right)-\varphi(0)=\Delta_{1,0},\quad \varphi\!\left(\frac{2}{m}\right)-\varphi\!\left(\frac{1}{m}\right)=\Delta_{1,1},\ldots, \varphi(1)-\varphi\!\left(\frac{m-1}{m}\right)=\Delta_{1,m-1}, \]
and in general
\begin{equation} \varphi\!\left(\frac{l+1}{m^k}\right)-\varphi\!\left(\frac{l}{m^k}\right)=\Delta_{k,l} \qquad \begin{pmatrix} k=0,1,\ldots\infty\\ l=0,1,\ldots m^k-1 \end{pmatrix}. \tag{1} \end{equation}
Then not only are all the differences \(\Delta_{k,l}\) determined by the function \(\varphi(x)\), but conversely, since \(\varphi(0)=0\) has been assumed, the function \(\varphi(x)\) is completely determined by the differences \(\Delta_{k,l}\). From (1) it follows that
\begin{equation} \Delta_{k,l}=\Delta_{k+1,lm}+\Delta_{k+1,lm+1}+\cdots+\Delta_{k+1,lm+m-1}. \tag{2} \end{equation}
Thus, if one wants to construct a function \(\varphi(x)\) valid on the domain \(B\) by prescribing its value differences \(\Delta_{k,l}\), one must proceed as follows. Choose \(\Delta_{0,0}\) arbitrarily; split \(\Delta_{0,0}\) in any manner into \(m\) parts \(\Delta_{1,0},\Delta_{1,1},\ldots,\Delta_{1,m-1}\) so \NFolio{4}{61}that \(\Delta_{1,0}+\cdots+\Delta_{1,m-1}=\Delta_{0,0}\); then split each difference \(\Delta\) so obtained again into \(m\) parts, and continue in infinitum, as prescribed by (2). Then the function \(\varphi(x)\) is defined on \(B\) by the condition \(\varphi(0)=0\) and the equations (1), compatible with one another by (2). Naturally, if a function \(\varphi(x)\) is to be constructed by the indicated method, some rule must be given according to which the subdivision of the quantities \(\Delta\) is to be carried out.

The function \(\varphi(x)\) thus obtained will in general not be continuous. But if it is continuous, then by means of it we pass to a function \(f(x)\) valid on the whole domain \(A\) and continuous there, as was shown in § 1.

\worksection{3}

In order to lead to a function \(\varphi(x)\) valid on the domain \(B\), the differences \(\Delta\) must be chosen according to the conditions of § 2, (2). The question now arises: what further conditions must be added if the function \(\varphi(x)\) is to turn out continuous?

Let \(\alpha_k\) \((0=0,1,\ldots\infty)\)\Sic{4-1} denote the greatest of the absolute values of
\[ \Delta_{k,0},\Delta_{k,1},\ldots,\Delta_{k,m^k-1}. \]
Then \(\alpha_k\) is an increment of the function \(\varphi(x)\) corresponding to an increment of the variable by \(\frac{1}{m^k}\); and since \(\lim_{k=\infty}\frac{1}{m^k}=0\), it follows as a necessary condition for the continuity of \(\varphi(x)\) that one must also have
\begin{equation} \lim_{k=\infty}\alpha_k=0. \tag{1} \end{equation}
But that this condition is not sufficient is easily shown by examples. It is not at all difficult to translate the condition of continuity of \(\varphi(x)\) into conditions on the differences \(\Delta\), but these conditions do not take a perspicuous form. I shall therefore restrict myself to giving a very general condition under which one is certainly led to a continuous function. I assert:

If the sequence of quantities just defined,
\[ \alpha_0,\alpha_1,\alpha_2,\ldots \]
which we may call the ``maximal differences'', satisfies not only condition (1) but the stronger condition that their sum
\begin{equation} \alpha_0+\alpha_1+\alpha_2+\cdots \tag{2} \end{equation}
converges, then the function \(\varphi(x)\) defined by the equations § 2, (1) is continuous.

To prove this \NFolio{4}{62}assertion, assume the convergence of the sum (2) and set
\begin{equation} \sum_{k=i}^{\infty}\alpha_k=\mu_i\qquad (i=0,1,\ldots). \tag{3} \end{equation}
Then
\begin{equation} \lim_{i=\infty}\mu_i=0. \tag{4} \end{equation}

If \(\frac{p}{m^k}\) and \(\frac{q}{m^k}\) are any two numbers in \(B\), then from the definition of the quantities \(\alpha\) one obtains
\begin{equation} \left|\varphi\!\left(\frac{q}{m^k}\right)-\varphi\!\left(\frac{p}{m^k}\right)\right|\le |q-p|\cdot\alpha_k, \tag{5} \end{equation}
where the vertical bars mean that the absolute value of the enclosed quantity is to be taken. If \(x\) is a number of \(B\) lying between \(\frac{l}{m^k}\) and \(\frac{l+1}{m^k}\),
\begin{equation} \frac{l}{m^k}\le x\le \frac{l+1}{m^k}, \tag{6} \end{equation}
then \(x\) has the form
\begin{equation} x=\frac{s}{m^{k+r}}\qquad (r\ge0), \tag{7} \end{equation}
and, if \(x<\frac{l+1}{m^k}\), one may write
\begin{equation} x=\frac{l}{m^k}+\frac{c_1}{m^{k+1}}+\frac{c_3}{m^{k+2}}\text{\Sic{4-2}}+\cdots+\frac{c_r}{m^{k+r}} \tag{8} \end{equation}
and if \(\frac{l}{m^k}<x\), one may write
\begin{equation} \frac{l+1}{m^k}-\left(\frac{c'_1}{m^{k+1}}+\frac{c'_2}{m^{k+2}}+\cdots+\frac{c'_r}{m^{k+r}}\right), \tag{9} \end{equation}
where the coefficients \(c,c'\) are integers satisfying the conditions
\begin{equation} 0\le c\le m-1, \qquad 0\le c'\le m-1. \tag{10} \end{equation}
If for abbreviation we set
\[ \frac{l}{m^k}=x_0, \quad \frac{l+1}{m^k}=x'_0, \]
\[ \frac{l}{m^k}+\frac{c_1}{m^{k+1}}+\cdots+\frac{c_h}{m^{k+h}}=x_h, \quad \frac{l+1}{m^k}-\left(\frac{c'_1}{m^{k+1}}+\cdots+\frac{c'_h}{m^{k+h}}\right)=x'_h, \]
\[ (h=1,\ldots,r), \]
so that \(x_r=x=x'_r\), then from
\[ \begin{aligned} x_{h-1} &= \frac{l m^h+c_1m^{h-1}+\cdots+c_{h-1}m}{m^{k+h}},\\ x_h &= \frac{l m^h+c_1m^{h-1}+\cdots+c_{h-1}m+c_h}{m^{k+h}},\\ x'_{h-1} &= \frac{(l+1)m^h-\left(c'_1m^{h-1}+\cdots+c'_{h-1}m\right)}{m^{k+h}},\\ x'_h &= \frac{(l+1)m^h-\left(c'_1m^{h-1}+\cdots+c'_{h-1}m\right)-c'_h}{m^{k+h}} \end{aligned} \]
\NFolio{4}{63}there follows, on taking account of (5) and (10),
\[ \left|\varphi(x_h)-\varphi(x_{h-1})\right|\le c_h\alpha_{k+h}\le(m-1)\alpha_{k+h}, \]
\[ \left|\varphi(x'_h)-\varphi(x'_{h-1})\right|\le c'_h\alpha_{k+h}\le(m-1)\alpha_{k+h}, \]
and hence by (3)
\[ \left|\varphi(x)-\varphi\!\left(\frac{l}{m^k}\right)\right|=|\varphi(x_r)-\varphi(x_0)|\le(m-1)\mu_{k+1}\le(m-1)\mu_k, \]
\[ \left|\varphi(x)-\varphi\!\left(\frac{l+1}{m^k}\right)\right|=|\varphi(x'_r)-\varphi(x'_0)|\le(m-1)\mu_{k+1}\le(m-1)\mu_k. \]
The inequalities
\begin{equation} \left|\varphi(x)-\varphi\!\left(\frac{l}{m^k}\right)\right|\le(m-1)\mu_k, \quad \left|\varphi(x)-\varphi\!\left(\frac{l+1}{m^k}\right)\right|\le(m-1)\mu_k \tag{11} \end{equation}
also hold when \(x=\frac{l}{m^k}\) or \(=\frac{l+1}{m^k}\).

Now let \(x_1\) and \(x_2\ge x_1\) be two numbers in \(B\) whose difference is \(<\frac{1}{m^k}\). Choose the integer \(l\) so that
\begin{equation} \frac{l}{m^k}\le x_1\le \frac{l+1}{m^k} \tag{12} \end{equation}
and thus by (11)
\begin{equation} \left|\varphi(x_1)-\varphi\!\left(\frac{l+1}{m^k}\right)\right|\le(m-1)\mu_k. \tag{13} \end{equation}
Then \(x_2\) lies either between \(\frac{l}{m^k}\) and \(\frac{l+1}{m^k}\) or between \(\frac{l+1}{m^k}\) and \(\frac{l+2}{m^k}\). In both cases
\begin{equation} \left|\varphi(x_2)-\varphi\!\left(\frac{l+1}{m^k}\right)\right|\le(m-1)\mu_k, \tag{14} \end{equation}
and therefore
\begin{equation} |\varphi(x_2)-\varphi(x_1)|\le 2(m-1)\mu_k.\text{\Sic{4-3}}. \tag{14} \end{equation}

But by (4), \(\lim_{k=\infty}2(m-1)\mu_k=0\), and thus the continuity of \(\varphi(x)\) is proved.

The convergence of the sum (2) gives a sufficient but not necessary condition for the continuity of \(\varphi(x)\). Hence, if we construct in all possible ways systems of quantities \(\Delta_{k,l}\) satisfying the relations § 2, (2), and for which the sum \(\sum_{k=0}^{\infty}\alpha_k\) converges, then each such system does indeed yield a continuous function, but the totality of functions obtained in this way represents only a part of all continuous functions.

\worksection{4}

\NFolio{4}{64}The indicated method for producing continuous functions may be illustrated by a simple example.

Choose for \(\Delta_{0,0}\) any nonzero number, and split \(\Delta_{0,0}\) in any manner into \(m\) parts \(\Delta_{1,0},\ldots,\Delta_{1,m-1}\); assume only that these are all also nonzero. For further subdivision we shall give the following rule: the \(m\) parts into which any \(\Delta\) is split shall stand in the same ratio to one another as the \(m\) parts \(\Delta_{1,0},\ldots,\Delta_{1,m-1}\) into which \(\Delta_{0,0}\) was split. This rule determines the entire system of differences \(\Delta\). If \(\Delta_{k,l}\) is given, then from
\[ \Delta_{1,0}+\cdots+\Delta_{1,m-1}=\Delta_{0,0}, \]
\[ \Delta_{k+1,lm}+\cdots+\Delta_{k+1,lm+m-1}=\Delta_{k,l}, \]
\[ \Delta_{k+1,lm}:\Delta_{k+1,lm+1}:\cdots:\Delta_{k+1,lm+m-1} =\Delta_{1,0}:\Delta_{1,1}:\cdots:\Delta_{1,m-1}, \]
it follows that
\[ \Delta_{k+1,lm}=\frac{\Delta_{k,l}}{\Delta_{0,0}}\Delta_{1,0}, \quad \Delta_{k+1,lm+1}=\frac{\Delta_{k,l}}{\Delta_{0,0}}\Delta_{1,1}\cdots \]
We shall call the indicated method of dividing the \(\Delta\) a ``periodic subdivision procedure''. For abbreviation set
\[ \Delta_{1,0}=\delta_1, \quad \Delta_{1,1}=\delta_2, \quad\ldots\quad \Delta_{1,m-1}=\delta_m. \]
Then, under a periodic subdivision procedure, \(\delta_1,\ldots,\delta_m\) determine a function \(\varphi(x)\) valid on \(B\), satisfying the condition \(\varphi(0)=0\) and the equations § 2, (1). We denote this function by
\[ \varphi(x;\delta_1,\delta_2,\ldots,\delta_m). \]
If it is continuous, it corresponds to a continuous function valid on all of \(A\), for which we introduce the notation
\[ f(x;\delta_1,\delta_2,\ldots,\delta_m). \]
To see when the function \(\varphi(x;\delta_1, \ldots, \delta_m)\) becomes continuous, one must consider the maximal differences \(\alpha_0,\alpha_1, \ldots\). In the present case it is immediate that these form a geometric sequence. Thus the condition \(\lim_{k=\infty}\alpha_k=0\) and the condition of convergence of the sum \(\alpha_0+\alpha_1+\cdots\) coincide here; they are fulfilled when \(\alpha_1<\alpha_0\). We can state the result obtained in this way as follows:

In order that a periodic subdivision procedure lead to a continuous function, it is necessary and sufficient that the \(m\) parts into which \(\Delta_{0,0}\) is split are all, in absolute value, smaller than \(\Delta_{0,0}\) itself.

\NFolio{4}{65}For \(m=2,3,4\) the functions
\[ f(x;1,2),\quad f(x;3,3,-2),\quad f(x;1,1,1,-1) \]
are continuous functions formed by a periodic subdivision procedure; for in all three cases one has
\[ |\delta_1+\delta_2+\cdots+\delta_m|>\delta_i\text{\Sic{4-4}} \qquad (i=1,2,\ldots m). \]
Writing \(f_1(x),\varphi_1(x)\) for \(f(x;1,2),\varphi(x;1,2)\), one obtains
\[ f_1(0)=\varphi_1(0)=0, \quad f_1\!\left(\frac{1}{2}\right)=\varphi_1\!\left(\frac{1}{2}\right)=1, \quad f_1(1)=\varphi_1(1)=3, \]
\[ f_1\!\left(\frac{1}{4}\right)=\varphi_1\!\left(\frac{1}{4}\right)=\frac{1}{3}, \quad f_1\!\left(\frac{3}{4}\right)=\varphi_1\!\left(\frac{3}{4}\right)=\frac{5}{3}. \]

For \(f_1\!\left(\frac{1}{3}\right)\), since
\[ \frac{1}{3}=\frac{1}{4}+\left(\frac{1}{4}\right)^2+\left(\frac{1}{4}\right)^3+\cdots, \]
one obtains the value
\[ \frac{1}{3}+\frac{1}{3}\left(\frac{2}{9}\right)+\frac{1}{3}\left(\frac{2}{9}\right)^2+\cdots, \qquad f_1\!\left(\frac{1}{3}\right)=\frac{3}{7}. \]

The computation of the function \(f(x;\delta_1,\ldots,\delta_m)\) for definite values of \(x\) is therefore very simple. If the numbers \(\delta_1,\ldots,\delta_m\) are rational, it is easy to see that for rational \(x\) the function always assumes a rational value.

\worksection{5}

Let \(f(x)\) be, as at the beginning, a continuous function defined on the domain \(A\). To every interval \(x_1\ldots x_2\) which forms a part of the interval \(0\ldots1\) there corresponds a definite \Example{16}difference quotient
\[ \frac{f(x_2)-f(x_1)}{x_2-x_1}. \]
To determine whether the function \(f(x)\) has a differential quotient at the point \(x=x_0\), one forms the difference quotient for an interval \(x_1\ldots x_2\) containing the point \(x_0\), and contracts the interval \(x_1\ldots x_2\) to the point \(x_0\). If, for every way in which this contraction can be performed, the difference quotient approaches one and the same finite limit, then this limit is the differential quotient of \(f(x)\) at the point \(x=x_0\). Otherwise no finite differential quotient exists at this point. If, for example, the interval \(x_1\ldots x_2\) can be contracted in such a way that the absolute value of \(\frac{f(x_2)-f(x_1)}{x_2-x_1}\) grows beyond all bounds, then no finite differential quotient is present at the point under consideration. The differential quotient may still \NFolio{4}{66}have a definite infinitely large value \(+\infty\) or \(-\infty\), that is, under every manner of contraction of the interval the difference quotient may grow beyond all positive numbers or fall below all negative numbers; but we shall not enter into this at first. We shall diminish the interval enclosing the point \(x_0\) in the following way. For the variable \(k\), which is to run through all positive integers, determine the integer \(l_k\) so that \(x_0\) lies between \(\frac{l_k}{m^k}\) and \(\frac{l_k+1}{m^k}\), including the lower endpoint and, if \(x_0\ne1\), excluding the upper endpoint. If \(\varphi(x)\) again denotes the function defined on \(B\) and agreeing there with \(f(x)\), and if the \(\Delta_{k,l}\) have their former meaning, then for \(x_1=\frac{l_k}{m^k}\), \(x_2=\frac{l_k+1}{m^k}\) one has
\[ \frac{f(x_2)-f(x_1)}{x_2-x_1}=m^k\Delta_{k,l_k}. \]
If
\(\lim_{k=\infty}m^k|\Delta_{k,l_k}|=\infty\)
then there is no finite differential quotient at the point \(x_0\). Let \(\beta_k\) denote the smallest of the absolute values \(|\Delta_{k,0}|,|\Delta_{k,1}|,\ldots,|\Delta_{k,m^k-1}|\). Then \(m^k\beta_k\) gives the smallest of the corresponding difference quotients. Hence, if
\[ \lim_{k=\infty}m^k\beta_k=\infty, \]
then \(f(x)\) has no finite differential quotient at any point.

\worksection{6}

From the last result one obtains a simple procedure for constructing continuous functions without finite differential quotients. We produce a system of differences \(\Delta_{k,l}\) by specifying a procedure according to which the subdivision of the \(\Delta\) is to be carried out (§ 2). In order to arrive certainly at a continuous function, choose the procedure so that the resulting absolute maximal differences
\begin{equation} \alpha_0,\alpha_1,\alpha_2,\ldots \tag{1} \end{equation}
yield a convergent sum (§ 3). Then the sequence of minimal differences considered in § 5,
\begin{equation} \beta_0,\beta_1,\beta_2,\ldots, \tag{2} \end{equation}
will \NFolio{4}{67}also have a convergent sum. The same is true in any case of the sequence
\begin{equation} 1,\frac{1}{m},\frac{1}{m^2},\ldots. \tag{3} \end{equation}
If it is now possible to make the convergence of the second sum so slow in comparison with the convergence of the third that the quotients formed from corresponding terms of (2) and (3),
\begin{equation} \beta_1\text{\Sic{4-6}},m\beta_1,m^2\beta_2,\ldots, \tag{4} \end{equation}
which form the sequence of minimal difference quotients, grow beyond all bounds, then the continuous function obtained in this way is nowhere differentiable (§ 5).

That this can be achieved in many ways is very easy to see. The simplest examples are obtained by using a periodic subdivision procedure (§ 4). Then the sequence (4), like the others, is geometric. The condition \(\lim_{k=\infty}m^k\beta_k=\infty\) is fulfilled when \(m\beta_1>\beta_0\), that is, when \(\beta_1\), the smallest of the differences \(|\Delta_{1,0}|\ldots|\Delta_{1,m-1}|\), is greater than \(\frac1m\beta_0=\frac1m|\Delta_{0,0}|\). Thus, combining this result with that obtained in § 4, one obtains the following rule: construct, by a periodic subdivision procedure, a system of differences \(\Delta\) such that the \(m\) parts into which \(\Delta_{0,0}\) is split are, in absolute value, smaller than \(\Delta_{0,0}\) but greater than \(\frac1m\Delta_{0,0}\). Then this system leads to a continuous function which is nowhere differentiable.

Such a subdivision is always possible if \(m>2\). The functions
\[ f(x;3,-2,3),\quad f(x;1,1,1,-1),\quad f(x;4,4,-5,-5,4,4) \]
are examples of this.

\worksection{7}

So far the question of the possible presence of a definite infinitely large differential quotient has been left undiscussed. The method given in § 6 does not exclude the possibility that an infinitely large differential quotient occurs at certain points. We shall now avoid this. If, as is done here, one restricts oneself to functions produced by a periodic subdivision procedure, then one need add to the rules given at the end of § 6 only one more rule (executable for \(m>5\)) in order also to make the occurrence of infinitely large differential quotients impossible. This rule is realized by the last function given above, \(f(x;4,4,-5,-5,4,4)\), and may be explained using this example. --- Here we have
\[ m=6, \qquad \Delta_{0,0}=6, \]
\[ \Delta_{1,0}=4,\quad \Delta_{1,1}=4, \quad \Delta_{1,2}=-5, \quad \Delta_{1,3}=-5, \quad \Delta_{1,4}=4, \quad \Delta_{1,5}=4. \]
\NFolio{4}{68}Alongside the differences \(\Delta_{1,l}\), consider the sums formed from adjacent such differences, namely the sums
\[ \begin{aligned} &\Delta_{1,0}+\Delta_{1,1},\quad \Delta_{1,1}+\Delta_{1,2},\quad \ldots,\quad \Delta_{1,m-2}+\Delta_{1,m-1},\\ &\Delta_{1,0}+\Delta_{1,1}+\Delta_{1,2},\quad \ldots,\quad \Delta_{1,m-3}+\Delta_{1,m-2}+\Delta_{1,m-1},\quad \ldots,\\ &\Delta_{1,0}+\Delta_{1,1}+\Delta_{1,2}+\cdots+\Delta_{1,m-1}. \end{aligned} \]
To each difference \(\Delta_{1,l}\) we assign one of these sums, denoted by \(\Delta'_{1,l}\), in such a way that \(\Delta_{1,l}\) itself occurs among the summands of \(\Delta'_{1,l}\). In the present example one can choose \(\Delta'_{1,l}\) \((l=0,1,\ldots,m-1)\) so that \(\Delta'_{1,l}\) and \(\Delta_{1,l}\) have opposite signs, for instance by setting
\begin{align} \Delta'_{1,0}&=\Delta_{1,0}+\Delta_{1,1}+\Delta_{1,2}+\Delta_{1,3}, &\Delta'_{1,1}&=\Delta_{1,1}+\Delta_{1,2},\notag\\ \Delta'_{1,2}&=\Delta_{1,0}+\Delta_{1,1}+\Delta_{1,2}, &\Delta'_{1,3}&=\Delta_{1,3}+\Delta_{1,4}+\Delta_{1,5},\tag{1}\\ \Delta'_{1,4}&=\Delta_{1,3}+\Delta_{1,4}, &\Delta'_{1,5}&=\Delta_{1,2}+\Delta_{1,3}+\Delta_{1,4}+\Delta_{1,5}. \notag \end{align}
This gives
\[ \Delta'_{1,0}=-2, \quad \Delta'_{1,1}=-1, \quad \Delta'_{1,2}=3, \quad \Delta'_{1,3}=3, \quad \Delta'_{1,4}=-1, \quad \Delta'_{1,5}=-2. \]
Whenever such a case occurs, and the conditions stated in the preceding paragraph are also fulfilled, we are dealing, as will now be shown, with a function which possesses neither a finite nor an infinitely large differential quotient at any point.

The quantity \(\Delta_{1,l}\)\Sic{4-7} represents a function increment corresponding to an increment of the variable by \(\frac{\varepsilon_l}{m}\), where \(\varepsilon_l\) denotes the number of summands of which \(\Delta'_{1,l}\) is composed. The corresponding difference quotient is
\[ \frac{1}{\varepsilon_l}m\cdot\Delta'_{1,l}=\mathfrak D_l\cdot m\Delta_{1,l}, \]
where \(\mathfrak D_l\) stands for \(\frac1{\varepsilon_l}\cdot\frac{\Delta'_{1,l}}{\Delta_{1,l}}\). By the preceding construction, \(\mathfrak D_0,\mathfrak D_1,\ldots,\mathfrak D_{m-1}\) are negative numbers. The difference \(\Delta_{k,l}\) splits as the sum
\[ \Delta_{k,l}=\Delta_{k+1,lm}+\cdots+\Delta_{k+1,lm+m-1}. \]
By
\[ \Delta'_{k+1,lm},\Delta'_{k+1,lm+1},\ldots,\Delta'_{k+1,lm+m-1} \]
we mean the quantities obtained by replacing, in equations (1), \(\Delta_{1,s},\Delta'_{1,s}\) \((s=0, \ldots,m-1)\) by \(\Delta_{k+1,lm+s},\Delta'_{k+1,lm+s}\). Then
\[ \frac{\Delta'_{k+1,lm+s}}{\Delta_{k+1,lm+s}}=\frac{\Delta'_{1,s}}{\Delta_{1,s}}; \]
each \(\Delta_{k,l}\) and each \(\Delta'_{k,l}\) represents a function increment, and the corresponding difference quotients are
\[ m^k\Delta_{k,l}, \qquad \mathfrak D_l\cdot m^k\Delta_{k,l}. \]
\NFolio{4}{69}Here \(\mathfrak D_l\) is equal to that one of the numbers \(\mathfrak D_0,\mathfrak D_1,\ldots,\mathfrak D_{m-1}\) whose index is congruent to \(l\) modulo \(m\).

Let \(x_0\) be an arbitrary point of the domain \(A\), and choose the integer \(l_k\) so that \(\frac{l_k}{m^k}\le x_0<\frac{l_{k+1}}{m^k}\)\Sic{4-9}. Then not only \(\Delta_{k,l_k}\) but also \(\Delta'_{k,l_k}\) corresponds to an interval which encloses the point \(x_0\). The associated difference quotients are
\[ m^k\Delta_{k,l_k}, \qquad \mathfrak D_{l_k}m^k\Delta_{k,l_k}. \]

By § 6 the first, and hence also the second, grows beyond all bounds in absolute value as \(k\) increases. The two quotients also always have opposite signs. Hence at the point \(x_0\) there is neither a finite nor a definite infinitely large differential quotient. Rather, inside every arbitrarily small interval \(x'_1\ldots x'_2\) containing \(x_0\) in its interior, one can determine a second interval \(x_1\ldots x_2\) of the same kind for which the difference quotient
\(\frac{f(x_2)-f(x_1)}{x_2-x_1}\)
assumes any prescribed value. The latter follows from the preceding if one observes that the difference quotient \(\frac{f(x_2)-f(x_1)}{x_2-x_1}\), apart from points where \(x_1=x_2\), is a continuous function of the variables \(x_1,x_2\).

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{5}{1901}{\texorpdfstring{On the Theory of Abelian Groups}{On the Theory of Abelian Groups}}
\PaperTitle{On the Theory of Abelian Groups}\SourceLine{Jahresbericht der Deutschen Mathematiker-Vereinigung 9 (1901), 80--85} \begin{center} \NFolio{5}{80}By E. Steinitz in Charlottenburg. \end{center}

Among the \emph{finite groups}, those whose operations are \emph{\Example{81}permutable}, the so-called \emph{commutative} or \emph{\Example{1}Abelian groups}, are distinguished by particular simplicity and transparency. This transparency rests on the fact that we are able to characterize the different commutative groups by definite numbers standing in a very simple connection with them, their ``\emph{invariants}''. For from every Abelian group one can select a \emph{system of \Example{24}generating operations}
\[ A_1,A_2,\ldots,A_n \]
which has the following properties: 1. Every operation can be represented, and in only one way, as a product of powers of the operations \(A_1,\ldots,A_n\). 2. Of the orders \(a_1,a_2,\ldots,a_n\) of the operations \(A_1,A_2,\ldots,A_n\), each is divisible by the following one. Here the \(a\) are completely determined by the group and in turn determine the group (if holohedrically isomorphic groups are not regarded as different). They are called the ``\emph{invariants}'' of the group. Of course the system of invariants of the group can be extended at will by adding invariants of the value \(1\), since the identity may be adjoined to the system of generating operations as often as desired. The number of \NFolio{5}{81}invariants different from \(1\) is called the ``rank'' of the group and indicates how many operations are needed to generate it.

For a subgroup isomorphic with
\[ \beta=(b_1,b_2,\ldots) \]
to be present in a commutative group \(\alpha=(a_1,a_2,\ldots)\), i.e. a group \(\alpha\) with the invariants \(a_1,a_2,\ldots\), it is necessary and sufficient that the quotients \(\frac{a_1}{b_1}\), \(\frac{a_2}{b_2}\), \(\ldots\) be integers.

These theorems, and such investigations as can easily be settled with their help, by no means exhaust the theory of Abelian groups, however, and further study of them soon leads to questions which require entirely new investigations. One such question concerns the \emph{composition of groups from given factors} in the sense first stated by C. Jordan. If
\[ \gamma=(c_1,c_2,\ldots),\qquad \alpha=(a_1,a_2,\ldots),\qquad \beta=(b_1,b_2,\ldots) \]
are Abelian groups, we shall say: ``\emph{\(\gamma\) is contained in the product \(\alpha\cdot\beta\)}'', if \(\gamma\) possesses a subgroup \(\alpha'\) isomorphic with \(\alpha\) for which, moreover, \(\frac{\gamma}{\alpha'}\) is isomorphic with \(\beta\). If, accordingly, by the \emph{product} \(\alpha\cdot\beta\) one understands the totality of the groups contained in \(\alpha\cdot\beta\), the investigation readily shows that for this formation of products the \emph{commutative} and the \emph{associative} law do indeed hold, but that from an equation of the form \(\alpha\cdot\beta=\alpha\cdot\beta'\) the equality of the groups \(\beta\) and \(\beta'\) by no means follows. Nevertheless the calculation with commutative groups can easily be so arranged that the formal operations of calculation are valid throughout. One arrives at this by sharpening the question whether a group \(\gamma\) is contained in the product \(\alpha\cdot\beta\) as follows: \emph{How often is the group \(\gamma\) contained in \(\alpha\cdot\beta\)}, i.e. how many subgroups \(\alpha'\) does \(\gamma\) possess such that \(\alpha'\) is isomorphic with \(\alpha\) and \(\frac{\gamma}{\alpha'}\) with \(\beta\)? If this number is denoted by \(t(\gamma;\alpha,\beta)\), it is natural to define a symbolic calculation with groups by the equation
\[ \alpha\cdot\beta=\sum_{\pi} t(\pi;\alpha,\beta)\cdot\pi \]
which represents the \emph{product} of two groups as a \emph{sum} of groups, whose summands are the groups \(\pi\) contained, in the terminology \NFolio{5}{82}above, in the product \(\alpha\cdot\beta\), each of them as often as it is contained in the product. By virtue of the easily proved relation
\[ t(\gamma;\alpha,\beta)=t(\gamma;\beta,\alpha) \]
the commutative law holds for this calculation. Further, it follows from an equation of the form \(\alpha\cdot\beta=\alpha\cdot\beta'\) that \(\beta=\beta'\) must hold. Every \emph{integral function of groups} can, by virtue of the defining equation, be represented as a \emph{linear homogeneous function} of groups, and in \emph{only one} way.

But in spite of these elegant properties of the commutative groups one is still far from answering the cardinal question as to the groups contained in a product \(\alpha\cdot\beta\). This requires deciding by a general theorem on the vanishing or non-vanishing of the function \(t(\gamma;\alpha,\beta)\). (In each particular given case the decision can of course be reached by a finite procedure.) For various special cases, however, many remarkable results are obtained. If, for example, one of the groups \(\alpha,\beta\), say \(\beta\), is of rank \(1\), so that only its first invariant \(b_1\) has a value different from \(1\), the groups contained in \(\alpha\cdot\beta\) can easily be specified. Let
\[ \alpha=(a_1,a_2,\ldots),\qquad \gamma=(c_1,c_2,\ldots); \]
then the following conditions are necessary and sufficient for \(\gamma\) to be contained in \(\alpha\cdot\beta\):
\[ 1.\qquad c_1\cdot c_2\cdot c_3\cdots=a_1\cdot a_2\cdot a_3\cdots b_1. \]

2. \emph{The quotients} \(\frac{c_1}{a_1}\), \(\frac{a_1}{c_2}\), \(\frac{c_2}{a_2}\), \(\frac{a_2}{c_3}\), \(\frac{c_3}{a_3}\), \(\frac{a_3}{c_4}\cdots\) \emph{must be integers.}

This theorem can also be stated in another form: For it to be possible to extend a group \(\alpha=(a_1,a_2,\ldots)\) to a group \(\gamma=(c_1,c_2,\ldots)\) by adjoining a single generating operation, it is necessary and sufficient that the quotients \(\frac{c_1}{a_1}\), \(\frac{a_1}{c_2}\), \(\frac{c_2}{a_2}\), \(\frac{a_2}{c_3}\), \(\ldots\) be integers. --- Also for the case that one of the groups \(\alpha,\beta\) is only of rank \(2\) (the other being arbitrary) I have determined the groups contained in \(\alpha\cdot\beta\).

A further special case: Of the groups
\[ \alpha=(a_1,a_2,a_3),\qquad \beta=(b_1,b_2,b_3),\qquad \gamma=(c_1,c_2,c_3) \]
\NFolio{5}{83}let none be of rank higher than the third. For \(\gamma\) to be contained in \(\alpha\cdot\beta\) it is necessary and sufficient that:
\[ 1.\qquad c_1\cdot c_2\cdot c_3=a_1\cdot a_2\cdot a_3\cdot b_1\cdot b_2\cdot b_3. \]

2. \emph{The quotients}
\[ \begin{array}{llll} \dfrac{c_1}{a_1\cdot b_1},& \dfrac{a_1\cdot b_3}{c_1},& \dfrac{a_3\cdot b_1}{c_1},\\[1.1em] \dfrac{c_2}{a_1\cdot b_2},& \dfrac{c_2}{a_2\cdot b_1},& \dfrac{a_2\cdot b_3}{c_2},& \dfrac{a_3\cdot b_2}{c_2},\\[1.1em] \dfrac{c_3}{a_1\cdot b_3},& \dfrac{c_3}{a_2\cdot b_2},& \dfrac{c_3}{a_3\cdot b_1},& \dfrac{a_3\cdot b_3}{c_3} \end{array} \]
\emph{must be integers.}

In these investigations one can, as is easily seen, confine oneself to such Abelian groups as have orders that are powers of one and the same prime \(p\). Let now, therefore,
\[ \alpha=(p^{a_1},p^{a_2},\ldots),\qquad \beta=(p^{b_1},p^{b_2},\ldots),\qquad \gamma=(p^{c_1},p^{c_2},\ldots). \]
Then it is natural to attack the question of the vanishing or non-vanishing of the function \(t(\gamma;\alpha,\beta)\) by setting out to determine the function \(t\) in general. Such a determination I have carried out with the help of recursion formulas. \(t(\gamma;\alpha,\beta)\) is a function of the prime \(p\) and of the exponents \(a_i,b_i,c_i\); if the exponents are regarded as definite given numbers and \(t\) as a function of \(p\) alone, the investigation shows that \(t\) is a rational integral function with integral coefficients, whose degree certainly does not exceed the number
\[ m=(c_1-a_1-b_1)+2(c_2-a_2-b_2)+3(c_3-a_3-b_3)+\cdots \]
If, therefore, the coefficient of \(p^m\) is denoted by \(h(\gamma;\alpha,\beta)\), then \(h(\gamma;\alpha,\beta)\) is independent of \(p\) and cannot be negative, because otherwise, for large values of the prime \(p\), the function \(t(\gamma;\alpha,\beta)\) would take negative values, which would contradict its nature as a count. --- However, the form in which the function \(t(\gamma;\alpha,\beta)\) presents itself is not suited to deciding in general when it vanishes identically (i.e. with the exponents \(a_i,b_i,c_i\) fixed, for every value of \(p\)) and when it does not. According to the investigations made so far, the following theorems may be regarded as very probable: 1. \emph{If the function \(t(\gamma;\alpha,\beta)\) does not vanish identically, it vanishes for no value of the prime \(p\).} 2. \emph{The function \(t(\gamma;\alpha,\beta)\) either actually rises to the degree \(m\), or it vanishes identically altogether.} \NFolio{5}{84}According to this, the vanishing and non-vanishing of the function \(t(\gamma;\alpha,\beta)\) would be quite independent of \(p\) and conditioned by the vanishing or non-vanishing of \(h(\gamma;\alpha,\beta)\) alone.

The coefficient \(h(\gamma;\alpha,\beta)\) now admits a remarkable representation, which may be touched on briefly here. For this purpose we think of a natural number \(n\) as chosen arbitrarily large but fixed, then take into consideration only such groups
\[ \alpha=(p^{a_1},p^{a_2},\ldots,p^{a_n}) \]
as have rank \(\leq n\), and assign to each such group a definite \emph{symmetric function of \(n\) indeterminates} \(x_1,x_2,\ldots,x_n\) as follows. The exponents \(a_1,a_2,\ldots,a_n\) satisfy the inequalities \(a_1\geq a_2\geq\cdots\geq a_n\geq0\); if, therefore, one puts
\[ a'_i=a_i+n-i, \]
then between the \(a'\) there hold the inequalities
\[ a'_1>a'_2>\cdots>a'_n\geq0. \]

The expression
\[ S'(\alpha)=\sum \pm x_1^{a'_1}\cdot x_2^{a'_2}\cdot x_3^{a'_3}\cdots x_n^{a'_n}, \]
whose terms arise from \(x_1^{a'_1}\cdot x_2^{a'_2}\cdots x_n^{a'_n}\) by subjecting the exponents to all permutations, the sign \(+\) or \(-\) being taken according as the permutation belongs to the even or the odd class, represents an \emph{alternating} function of \(x_1, \ldots,x_n\). The \Example{6}alternating functions \(S'(\alpha)\) which correspond in this way to the groups \(\alpha\) we shall call \emph{simple alternating functions}. It is then easy to see that every alternating function can be expressed, and in only one way, linearly and homogeneously by simple alternating functions. If, further, \(D\) denotes the product of the differences of \(x_1, \ldots,x_n\), and if the symmetric function \(S(\alpha)=\frac{S'(\alpha)}{D}\) is called a \emph{simple symmetric function}, it is clear that every symmetric function can be expressed, and in only one way, linearly by simple symmetric functions. If now the product \(S(\alpha)\cdot S(\beta)\) of two simple symmetric functions is expressed linearly by simple symmetric functions, the remarkable result is obtained:
\[ S(\alpha)\cdot S(\beta)=\sum h(\gamma;\alpha,\beta)\cdot S(\gamma), \]
where the sum extends over those groups \(\gamma\) whose rank is \(\leq n\), and the coefficients \(h(\gamma;\alpha,\beta)\) have the meaning \NFolio{5}{85}stated above. According to this, everything would come down to deciding which coefficients in the expansion of \(S(\alpha)\cdot S(\beta)\) turn out to be \(>0\). Whether this makes it easier to answer our question must, to be sure, remain open. So far I have myself been unable to prove that negative coefficients can never occur in the expansion of \(S(\alpha)\cdot S(\beta)\) otherwise than by the detour through the theory of Abelian groups.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{6}{1901}{\texorpdfstring{The Lines of the Reye Configuration}{The Lines of the Reye Configuration}}
\PaperTitle{The Lines of the Reye Configuration.}\SourceLine{Archiv der Mathematik und Physik (3) 1 (1901), 124--132}

\begin{center} \NFolio{6}{124}By Ernst Steinitz in Charlottenburg. \end{center}

The Reye configuration and its \emph{transformation group} have been the subject of numerous investigations. The purpose of this note is to introduce a symmetric notation which, by connecting with familiar ideas, makes many of the remarkable properties of the configuration immediately apparent and also proves useful in all further investigations. The lines of the configuration play an important role in this. Their exceedingly simple, but hitherto little-noticed, grouping is the starting point of the following account.

Poncelet first encountered the configuration in question while considering the centers of similitude of four spheres. For three spheres, the six centers of similitude are known to form a complete quadrilateral. Of its sides --- the ``axes of similitude'' --- one contains the three external centers, while each of the others contains one external and two internal centers of similitude. Starting with four spheres \(K_1,K_2,K_3,K_4\), one obtains twelve centers of similitude, distributed three at a time on sixteen axes of similitude. Four of the latter pass through each of the twelve points.

Let \(pqrs\) denote any ordering of the digits \(1\,2\,3\,4\); let \((pq)\) denote the external and \((\overline{pq})\) the internal center of similitude of \(K_p\) and \(K_q\); furthermore, let \((pqr)\) denote the axis of similitude through \((pq),(pr),(qr)\), and \((pq\overline r)\) the one through \((pq),(\overline{pr}),(\overline{qr})\). The axes may then be assembled in the following square array:
\[ \begin{array}{cccc} (234) & (13\overline4) & (1\overline2 4) & (12\overline3)\\ (1\overline3 4) & (\overline2 34) & (123) & (\overline1 24)\\ (12\overline4) & (\overline1 23) & (2\overline3 4) & (134)\\ (1\overline2 3) & (124) & (\overline1 34) & (23\overline4). \end{array} \]

In this array, two axes belonging to neither the same row nor the same column always have a center of similitude in common, whereas two axes \NFolio{6}{125}belonging to the same row or the same column have no common center of similitude. It is also easy to see that line pairs of the latter kind are skew, provided only that the centers of the four spheres do not lie in one plane.

\section*{I.}

By a ``\emph{Reye system}'' we mean \emph{a system of sixteen lines arranged in a square}
\begin{equation} \begin{matrix} a_{11}&a_{12}&a_{13}&a_{14}\\ a_{21}&a_{22}&a_{23}&a_{24}\\ a_{31}&a_{32}&a_{33}&a_{34}\\ a_{41}&a_{42}&a_{43}&a_{44} \end{matrix} \tag{1} \end{equation}
\emph{such that the lines belonging to one row or column are mutually skew, while every two lines belonging to neither the same row nor the same column intersect.}

We have observed that the axes of similitude of four spheres form such a system, but we shall make no further use of that fact. The \emph{existence} of Reye systems will later also be proved by giving a simple construction. First, however, assuming their existence, we shall draw several consequences from definition (1).

If the rows, and likewise the columns, of the Reye system \((a_{ik})\) are permuted among themselves, its character is preserved. We denote these permutations by
\begin{equation} \begin{pmatrix} z_1&z_2&z_3&z_4&c_1&c_2&c_3&c_4\\ z_p&z_q&z_r&z_s&c_t&c_u&c_v&c_w \end{pmatrix}, \tag{2} \end{equation}
where \(z_i\) and \(c_k\) (\(i,k=1,\ldots,4\)) designate the row and column having the element \(a_{ik}\) in common, while \(pqrs\) and \(tuvw\) are any two orderings of the digits \(1\,2\,3\,4\). In addition to these \(4!\cdot4!=576\) permutations, there are equally many permutations
\begin{equation} \begin{pmatrix} z_1&z_2&z_3&z_4&c_1&c_2&c_3&c_4\\ c_t&c_u&c_v&c_w&z_p&z_q&z_r&z_s \end{pmatrix}, \tag{3} \end{equation}
in which rows and columns are interchanged. These exhaust all admissible permutations; together they form a \emph{group} \(\mathfrak R\) of order 1152. --- We shall return later to the geometric meaning of the permutations.

If we operate on the line symbols \(a_{ik}\) as though they were indeterminates, then \(\mathfrak R\) is the permutation group of the elements \(a_{ik}\) that leaves the determinant \(\lvert a_{ik}\rvert\) unchanged apart from its sign. Those permutations which do not change the sign either \NFolio{6}{126}form an invariant subgroup \(\mathfrak R'\) of \(\mathfrak R\) of index 2 and hence of order 576. A second invariant subgroup \(\mathfrak S\) of order 576 is formed by the permutations (2). Every such permutation is the product of a row permutation
\[ \begin{pmatrix} z_1&z_2&z_3&z_4\\ z_p&z_q&z_r&z_s \end{pmatrix} \]
and a column permutation
\[ \begin{pmatrix} c_1&c_2&c_3&c_4\\ c_t&c_u&c_v&c_w \end{pmatrix}, \]
which may be taken in either order. Thus the group \(\mathfrak S\) is the direct product of the group \(\mathfrak S'\) of row permutations and the group \(\mathfrak S''\) of column permutations. --- Among other invariant subgroups, we shall also mention a group \(\mathfrak T\) of order 16, which is the direct product of the group \(\mathfrak T'\) of row permutations \(1\) (= identity) \((z_1z_2)(z_3z_4)\), \((z_1z_3)(z_2z_4)\), \((z_1z_4)(z_2z_3)\) and the group \(\mathfrak T''\) of the corresponding column permutations. The group \(\mathfrak T\) is distinguished by the fact that all its operations commute with one another.

\section*{II.}

\emph{The 24 terms of the determinant \(\lvert a_{ik}\rvert\)}, twelve of which receive a positive and twelve a negative sign, \emph{admit a very simple geometric interpretation.} The factors of each term represent four mutually intersecting lines, which must therefore either all pass through one point or all lie in one plane. Let \(pqrs\) be any ordering of the digits \(1\,2\,3\,4\). From the four lines denoted by the factors of \(a_{1p}a_{2q}a_{3r}a_{4s}\), choose three, say \(a_{1p},a_{2q},a_{3r}\). The line \(a_{3s}\) intersects \(a_{1p}\) and \(a_{2q}\) (by (1)), but is skew to \(a_{3r}\). It follows that the lines \(a_{1p},a_{2q},a_{3r}\) cannot at once lie in one plane and pass through one point. Since this holds for any three of the lines \(a_{1p},a_{2q},a_{3r},a_{4s}\), only two cases are possible: either the four lines pass through a point, in which case no three of them lie in a plane, or they all lie in a plane, in which case no three of them can pass through a point. In the first case we regard the intersection point of the lines, and in the second their joining plane, as the geometric image of the determinant term \(a_{1p}a_{2q}a_{3r}a_{4s}\). Now consider two terms \(a_{1p}a_{2p}a_{3r}a_{4s}\)\Sic{6-1} and \(a_{1p}a_{2q}a_{3s}a_{4r}\), which are transformed into one another by a single transposition of two column indices. Each of them represents either the intersection point or the joining plane of the lines \(a_{1p}\) and \(a_{2q}\); and they cannot both represent the same thing, since otherwise all six lines \(a_{1p},a_{2q},a_{3r},a_{4s},a_{3s},a_{4r}\) would intersect one another, whereas \(a_{3r},a_{3s}\) are required to be skew. Hence one term must represent the intersection point, \NFolio{6}{127}and the other the joining plane. It follows further that, of the two classes into which the 24 terms of \(\lvert a_{ik}\rvert\) fall, one represents only points and the other only planes. These twelve points and twelve planes, which exhaust all intersection points and joining planes of the sixteen lines, together with those lines form the Reye configuration. Inspection of the square system \((a_{ik})\) and its determinant shows at once that every line is incident with three points and three planes; that the lines and points lying in a plane form a complete quadrilateral; and that the lines and planes through a point form a complete \Example{82}four-edge. One also sees that a point and a plane are incident if and only if the corresponding determinant terms are transformed into one another by a single transposition of column indices. Replacing the term \(a_{1p}a_{2q}a_{3r}a_{4s}\) by the simple symbol \(pqrs\), we therefore obtain:

\emph{Of the 24 orderings of the digits \(1\,2\,3\,4\), the twelve in one class represent points and those in the other class represent planes. A point and a plane are incident if their corresponding orderings are transformed into one another by a single interchange of two elements (and only then).}

Instead of taking the system of lines described in (1) as the basis of the discussion, one may equally begin with the system of points and planes just described and pass from it to the former system.

From this it is easy to derive those properties of the configuration that concern the arrangement of its points and planes into \emph{desmic tetrahedra} and lead to the \emph{conjugate configuration}; we shall not, however, pursue them here.

\section*{III.}

A simple \emph{construction of a Reye system}
\[ \begin{array}{c|ccc} a_{11}&a_{12}&a_{13}&a_{14}\\ \hline a_{21}&a_{22}&a_{23}&a_{24}\\ a_{31}&a_{32}&a_{33}&a_{34}\\ a_{41}&a_{42}&a_{43}&a_{44} \end{array} \]
is obtained by starting from those lines that are skew to one line, e.g. \(a_{11}\). They must form two groups \(a_{12},a_{13},a_{14};\ a_{21},a_{31},a_{41}\), each consisting of three skew lines, and every line of one group must meet every line of the other, so that \NFolio{6}{128}the two groups belong to the two rulings of a quadric surface. Once the six lines have been chosen in accordance with the stated conditions, the construction of the lines
\begin{equation} \begin{matrix} a_{22}&a_{23}&a_{24}\\ a_{32}&a_{33}&a_{34}\\ a_{42}&a_{43}&a_{44} \end{matrix}. \tag{4} \end{equation}
follows. Each of them must intersect two of the lines \(a_{12},a_{13},a_{14}\) and two of the lines \(a_{21},a_{31},a_{41}\). Since these four lines form a skew quadrilateral, the required line must be a diagonal of this quadrilateral. To remove the remaining ambiguity, one must still decide whether, for the Reye system \((a_{ik})\) being constructed, the positive terms of the determinant \(\lvert a_{ik}\rvert\) are to represent points and the negative terms planes, or conversely. Either decision leads to one definite Reye system. It suffices to demonstrate this for one of them. Let us stipulate that the positive terms of \(\lvert a_{ik}\rvert\) represent points. Then, for example, the line \(a_{22}\) must pass through the intersection of \(a_{13}\) and \(a_{41}\) and through that of \(a_{14}\) and \(a_{31}\); so determined, it also lies in the plane joining \(a_{13}\) and \(a_{31}\) and in the one joining \(a_{14}\) and \(a_{41}\). All the lines in (4) are determined in the same way, and one easily verifies that the lines constructed so far satisfy the prescribed conditions. The lines \(a_{22},a_{33},a_{44}\) now \emph{intersect} one another, but they do \emph{not} lie in a \emph{plane}, because the plane determined by \(a_{22}a_{33}\) also contains the lines \(a_{14},a_{41}\), which are skew to \(a_{44}\). Hence \(a_{22},a_{33},a_{44}\) pass through one point. It follows that, in the determinant of (4), each of the three positive terms yields a point as the intersection point, and each of the three negative terms a plane as the joining plane of the lines denoted by its factors. But every positive term has one element in common with every negative term, and therefore each of the three intersection points is incident with each of the three joining planes. Consequently the three planes must intersect in a line that also contains the three points. This is the unique line intersecting all nine lines in (4), so it must be chosen as \(a_{11}\). Finally, it follows that the last condition is also fulfilled, namely that \(a_{11}\) is skew to \(a_{12},a_{13},a_{14},a_{21},a_{31},a_{41}\). The lines \(a_{11}\) and \(a_{12}\), for example, are skew because both intersect the three skew lines \(a_{23},a_{33},a_{43}\).

Let the intersection of \(a_{i1},a_{1k}\) be denoted by \(P_{ik}\) (\(i,k=2,3,4\)). Then the five points \(P_{22},P_{23},P_{32},P_{33},P_{44}\) are in \emph{general} position, that is, no four of them lie in one plane, and one may \NFolio{6}{129}begin the construction by choosing these five points arbitrarily, subject only to their being in general position. The lines \(a_{1i},a_{i1}\) (\(i=2,3,4\)) are then determined, and the construction is to be continued as above. It is now clear that every \emph{linear transformation (collineation} or \emph{correlation)} takes a Reye system into another Reye system. Conversely, the preceding results, together with familiar arguments, show \emph{that to any two Reye systems \((a_{ik})\), \((b_{ik})\) there always belongs a definite linear transformation which takes every line \(a_{ik}\) into the line \(b_{ik}\)} (bearing the same indices). According as the determinant terms designating the points of the configuration in \(\lvert a_{ik}\rvert\) and \(\lvert b_{ik}\rvert\) have the same or opposite signs, the transformation is a collineation or a correlation.

\section*{IV.}

The \emph{geometric meaning of the 1152 permutations} that take a Reye system \((a_{ik})\) into itself is now clear: \emph{they are realized by} just as many completely determined \emph{linear transformations}. Those that leave the sign of the determinant \((a_{ik})\) unchanged are realized by collineations, and the others by correlations. The former permute the points of the Reye configuration among themselves and likewise the planes, whereas the latter interchange points and planes. We denote these transformations by the permutations they induce among the lines, or among the rows and columns, of the Reye system ((2) and (3)). With this notation it is very easy to survey the division of the transformations into types whose members occur on an equal footing within the full group \(\mathfrak R\). We shall not, however, carry out this classification in every detail here.

The transformation \((z_1z_2)\) has order two: applying it twice gives the identity. Hence \((z_1z_2)\) can only be a \Example{59}polar system or a \Example{57}null system. But \((z_1z_2)\) leaves the lines of \(z_3\) unchanged, and since these lines are skew, with three of them intersected by \(a_{44}\) but not the fourth, they belong to no \Example{67}regulus. Thus \((z_1z_2)\) cannot be a polar system and must be a null system. This may also be seen from the fact that \((z_1z_2)\) takes every element (point or plane) of the configuration into an element incident with it, while the points of the configuration do not all lie on a quadric surface. Corresponding to the six row permutations and six column permutations, one therefore obtains twelve null systems. Every null system is known to be a ``\emph{proper}'' \emph{transformation}; that is, the transformation determinant occurring in its analytic representation is positive. It follows that all permutations resulting from arbitrarily many \NFolio{6}{130}row and column transpositions must likewise correspond to proper transformations. These are precisely all the permutations of the group \(\mathfrak S\) displayed in (2). To show that the remaining permutations, those denoted in (3), correspond to \emph{improper transformations}, it is enough to prove this for one of them, since composition of that one with all permutations (2) gives all permutations (3). The transformation of order two \((z_1c_1)(z_2c_2)(z_3c_3)(z_4c_4)\) interchanges \(a_{ik}\) and \(a_{ki}\). It takes into themselves the lines \(a_{11}\ a_{22}\ a_{33}\ a_{44}\) incident with one point or one plane, and is therefore a central involutory transformation, hence an improper transformation.

\section*{V.}

The eight lines in the rows \(z_1\) and \(z_2\) are unchanged by the null system \((z_3z_4)\) and therefore belong to a linear complex. The complexes determined by the null systems \((z_2z_4)\) and \((z_3z_4)\) have a linear line \Example{72}congruence in common. The four lines of \(z_1\) belong to this congruence and determine it, since they lie in no regulus. We denote this congruence by \(Z_1\), and in general denote the congruence determined by the lines of \(z_i\), respectively \(c_i\), by \(Z_i\), respectively \(C_i\). Because the congruence \(Z_1\) is contained in the complexes determined by the null systems \((z_2z_3)\), \((z_2z_4)\), \((z_3z_4)\), each of the six transformations that permute only the last three rows leaves every line of \(Z_1\) unchanged. The collineation \((z_2z_3z_4)\) subjects the points of such a line to a cyclic projectivity of order three. The double points of such a projectivity are known to be conjugate imaginary, and the same is therefore true of the directrices of the congruence \(Z_1\). The lines of \(Z_1\) fill all real space in such a way that every point lies on one and only one line of \(Z_1\). --- The same holds for every congruence \(Z_i\) and \(C_i\).

\emph{Two congruences \(Z_i\) (or two congruences \(C_i\)) cannot have a real line in common:} Suppose \(Z_1\) and \(Z_2\) had the real line \(g\) in common. Every null system \((z_iz_k)\) then leaves this line unchanged, so that \(g\) also belongs to \(Z_3\) and \(Z_4\). The line \(g\) also belongs to the congruence common to the complexes determined by the null systems \((z_1z_2)\) and \((z_3z_4)\). These two null systems commute (they are in involution), and their composite, the involutory collineation \((z_1z_2)(z_3z_4)\), takes every line of the last-mentioned congruence into itself while pairing the points on the line involutorily. In this way, each of the three collineations \((z_1z_2)(z_3z_4)\), \((z_1z_3)(z_2z_4)\), \((z_1z_4)(z_2z_3)\) induces \NFolio{6}{131}an involution on the points of \(g\). The three involutions commute with one another, and the product of any two is the third. It is known that, among three commuting real involutions on a real one-dimensional form, two always have real double elements, while the third has no real double element. (For involutions among the points of a conic, the three centers of involution form a self-polar triangle.) In the present case, however, the reality of the double elements is determined by the reality of the directrices belonging to the congruences determined by the involutions \((z_1z_2)(z_3z_4)\), \((z_1z_3)(z_2z_4)\), \((z_1z_4)(z_2z_3)\). A closer investigation could show that all these directrices are imaginary. But it is immediately clear that the three congruences cannot differ with respect to the reality of their directrices, since the transformation group \(\mathfrak S'\) permutes the congruences and their directrices together with the rows. Thus the assumption of a real line common to \(Z_1\) and \(Z_2\) leads to a contradiction.

\section*{VI.}

The following investigations are considerably simplified by employing von Staudt's theory of imaginary elements. --- In connection with the preceding proof, we observe that \emph{a line common to the congruences \(Z_1\) and \(Z_2\) cannot even contain a real point.} For through a real point there passes only one line of the congruence \(Z_1\), and that line is real; it therefore cannot belong to \(Z_2\). The directrices of a congruence \(Z_i(C_i)\) are skew. The eight directrices of \(Z_1,\ldots,Z_4\) are all skew; for if, say, two directrices belonging respectively to \(Z_1\) and \(Z_2\) intersected, the other two would intersect at the conjugate imaginary point. The line joining the two points would then be a real line common to \(Z_1\) and \(Z_2\). --- We now consider the congruences \(Z_1\) and \(C_1\). The directrices of \(Z_1(C_1)\) are transversals of the regulus determined by \(a_{12},a_{13},a_{14}\) (\(a_{21},a_{31},a_{41}\)), and hence belong to the regulus determined by \(a_{21},a_{31},a_{41}\) (\(a_{12},a_{13},a_{14}\)). Thus the directrices of \(C_1\) must be met by the directrices of \(Z_1\). The same holds for every pair of congruences \(Z_i,C_k\). Therefore the directrices of \(Z_1,\ldots,Z_4\) belong to one regulus \(R'\), and those of \(C_1,\ldots,C_4\) to its \Example{49}opposite regulus \(R''\).

The directrices of \(Z_1\), being lines of the regulus determined by \(a_{21},a_{31},a_{41}\), also belong to the congruence \(C_1\). In general, \NFolio{6}{132}the directrices of every congruence \(Z_i(C_i)\) are contained in every congruence \(C_i(Z_i)\). It follows further that \emph{the congruences \(Z_i\) have the lines of the regulus \(R''\) in common, while the congruences \(C_i\) have in common the lines of the opposite regulus \(R'\). The quadric surface \(P\) containing these reguli is imaginary.}

The directrices of \(Z_i\) and \(C_k\) form a skew quadrilateral. Its diagonals are polar with respect to \(P\); they are the only lines belonging to both \(Z_i\) and \(C_k\), and they are real because the opposite vertices of the quadrilateral are conjugate imaginary. One of them is the line \(a_{ik}\); denote the other by \(a'_{ik}\) (\(i,k=1,\ldots,4\)). Since the polar system of the surface \(P\) interchanges \(a_{ik}\) and \(a'_{ik}\), \((a'_{ik})\) is a Reye system, called the \emph{system} ``\emph{conjugate}'' to \((a_{ik})\). Because both systems are real, the polar system of \(P\) is a real transformation. The rows and columns of \((a'_{ik})\) determine the same congruences as those of the original system. Starting from \((a'_{ik})\), one therefore arrives at the same surface \(P\) and obtains \((a_{ik})\) as the conjugate system. --- The transformation group belonging to \((a'_{ik})\) is identical with the group \(\mathfrak R\) belonging to \((a_{ik})\); indeed, it is immediately apparent that every transformation of \(\mathfrak R\) permutes the lines \(a'_{ik}\) in the same way as the lines \(a_{ik}\).

The operations of \(\mathfrak R\) transform the surface \(P\) into itself. Since the operations of \(\mathfrak S\) merely permute the rows (columns), and hence also the directrices of the congruences arising from them, among themselves, they preserve each of the reguli \(R'\), \(R''\); the other operations of \(\mathfrak R\) interchange the two reguli. The lines of the regulus \(R'(R'')\), since they belong simultaneously to the four congruences \(C_i(Z_i)\) (\(i,k=1,\ldots,4\)\Sic{6-3}), are left unchanged by the operations of the group \(\mathfrak S''(\mathfrak S')\).

Thus \(\mathfrak R\) appears as a subgroup of a group \(\mathfrak P\) consisting of all operations that leave the quadric surface \(P\) unchanged. Within \(\mathfrak P\) there is a subgroup \(\mathfrak Q\) of index two consisting of the operations that carry each regulus of \(P\) into itself. Finally, \(\mathfrak Q\) has two subgroups \(\mathfrak Q'\) and \(\mathfrak Q''\); one fixes every line of one regulus, the other every line of the other regulus. The operations of \(\mathfrak Q'\) commute with those of \(\mathfrak Q''\), and every operation of \(\mathfrak Q\) can be represented, essentially in only one way, as the product of an operation of \(\mathfrak Q'\) and one of \(\mathfrak Q''\). The groups \(\mathfrak R,\mathfrak S,\mathfrak S',\mathfrak S''\) are respectively contained as subgroups in \(\mathfrak P,\mathfrak Q,\mathfrak Q',\mathfrak Q''\).

\begin{center} Charlottenburg, February 1901.

\rule{3cm}{0.3pt} \end{center}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{7}{1905}{\texorpdfstring{On a Remarkable Polyhedron with One-Sided Total Surface}{On a Remarkable Polyhedron with One-Sided Total Surface}}
\PaperTitle{On a Remarkable Polyhedron with One-Sided Total Surface}\SourceLine{Journal für die reine und angewandte Mathematik 130 (1905), 281--307} \begin{center} \NFolio{7}{281}By Ernst Steinitz in Berlin. \end{center}

The purpose of the following pages is to pursue, for polyhedra and especially for one particular polyhedron, several facts concerning \Example{22}one-sided surfaces which are known from analysis situs.

\section*{1. Derivation and description of the one-sided heptahedron.}

We begin with the consideration of a regular octahedron. Let its center be \(O\), and let its vertices, grouped into three pairs of opposite vertices, be \(X_-,X_+;Y_-,Y_+;Z_-,Z_+\). For a more definite picture, suppose the octahedron placed as in Fig. 1, so that the diagonal \(X_-X_+\) is directed from left to right, \(Y_-Y_+\) from front to back, and \(Z_-Z_+\) from below upward. We divide the eight octahedral faces into two groups, the positive and the negative, assigning to each face the sign of the product of the signs used in denoting its vertices. Thus the positive faces are
\[ \alpha=X_+Y_-Z_-,\qquad \beta=X_-Y_+Z_-,\qquad \gamma=X_-Y_-Z_+,\qquad \delta=X_+Y_+Z_+, \]
and the negative faces are
\[ \alpha'=X_-Y_+Z_+,\qquad \beta'=X_+Y_-Z_+,\qquad \gamma'=X_+Y_+Z_-,\qquad \delta'=X_-Y_-Z_-. \]
Besides these two groups of faces we consider a third, the group of squares
\[ \xi=Y_-Z_-Y_+Z_+, \qquad \eta=Z_-X_-Z_+X_+, \qquad \zeta=X_-Y_-X_+Y_+. \]
\NFolio{7}{282}Through each edge of the octahedron there passes one face from each of these three groups. Hence, if we omit any one of the three groups, the remaining faces form a closed polyhedron, since two of them pass through each edge. Thus, in addition to the octahedron, by combining the squares with the positive or the negative octahedral faces respectively, we obtain two mutually similar heptahedra. All three polyhedra have the same vertices and edges. --- The octahedron can be brought onto itself in \(24\) ways by rotations about \(O\); in addition, there are \(24\) symmetric operations, that is, reflections and rotatory reflections, which do the same. Of these operations, one half --- namely \(12\) rotations and \(12\) symmetric operations --- carry each heptahedron into itself, while the other half interchange the two heptahedra.

\begin{center} \Fig{7-1} \end{center}

In what follows we refer to the heptahedron formed from the faces
\[ \left\{ \begin{aligned} \alpha&=X_+Y_-Z_-,\quad \beta=X_-Y_+Z_-,\quad \gamma=X_-Y_-Z_+,\quad \delta=X_+Y_+Z_+,\\ \xi&=Y_-Z_-Y_+Z_+,\quad \eta=Z_-X_-Z_+X_+, \quad \zeta=X_-Y_-X_+Y_+ \end{aligned} \right.\tag{1.} \]
and call it, for short, the ``\emph{one-sided heptahedron}''. It is indeed one-sided. Suppose we move on the side of the face \(X_+Y_+Z_+\) away from \(O\) (Fig. 1). Crossing the edge \(X_+Y_+\), we reach the lower side of \(X_+Y_+X_-Y_-\); then, crossing \(X_-Y_-\), the side of \(X_-Y_-Z_+\) away from \(O\); then, crossing \(Y_-Z_+\), the right side of \(Y_-Z_-Y_+Z_+\); and finally, crossing \(Y_+Z_+\), the side of the original face \(X_+Y_+Z_+\) facing the center. Without appealing to the picture, one can prove the one-sidedness of the polyhedron in the following way, after Möbius. Consider the sequence of traversed polygons, each adjacent to the next, while the last coincides with the first. Give the first an arbitrary sense of rotation, say \(X_+Y_+Z_+\), and determine the sense of rotation of each following polygon so that the common edge with the preceding polygon is traversed in the opposite sense. We then obtain
\[ X_+Y_+Z_+, \quad Y_+X_+Y_-X_-, \quad X_-Y_-Z_+, \quad Z_+Y_-Z_-Y_+, \quad Z_+Y_+X_+. \]
\NFolio{7}{283}We see that the face appearing as the initial and final polygon receives opposite senses of rotation in the two cases. This shows that the path just followed leads continuously from one side of the initial face to the other. --- W. Dyck has pointed out, however, that the property just used, by which along certain closed paths the indicatrix (the sense of rotation) is reversed, is something belonging to the surface itself, while one-sidedness is a relation of the surface to its surrounding space and can be lost when the surface is considered in a different surrounding space, that is, in a space with different connectivity relations. In Euclidean three-space, and also in projective three-space, the one-sided surfaces are indeed precisely those with reversible indicatrix, and conversely; but in certain spaces of other kinds this is no longer so. A general theorem on the relations between one-sidedness and two-sidedness on the one hand, and reversibility and non-reversibility of the indicatrix on the other, for configurations of arbitrarily many dimensions, will be given in a second article.

\begin{center} \Fig{7-2} \end{center}

If the one-sided heptahedron is cut along the edge path \(X_+Y_-Z_+X_-Y_+Z_-X_+\), the surface becomes simply connected and can be unfolded into a plane as shown in Fig. 2. The fact that this transformation is effected by a single closed cut shows, as analysis situs teaches, that the heptahedron, as a one-sided surface of least connectivity, is equivalent to the projective plane, that is, it can be mapped onto it one-to-one and (in the sense of projective geometry) \NFolio{7}{284}continuously. This mapping will concern us below. --- In each of the diagonals \(X_-X_+\), \(Y_-Y_+\), \(Z_-Z_+\) two squares intersect. The points of these diagonals are therefore double points of the total surface, except for the vertices, which are simple, and for the point \(O\), which counts triple. In the mapping under discussion two different points of the plane will correspond to each double point, and three to the point \(O\).

\section*{2. Division of the plane by a complete quadrilateral.}

The plane of projective geometry is divided by four lines \(a,b,c,d\), no three of which pass through a point, into seven regions convex in the sense of this geometry, four triangles and three quadrilaterals, if the connection at infinity is taken into account. Let the vertices of the \Example{83}complete quadrilateral be
\[ \left\{ \begin{aligned} (a,d)&=X_-, &\qquad (b,c)&=X_+,\\ (b,d)&=Y_-, & (c,a)&=Y_+,\\ (c,d)&=Z_-, & (a,b)&=Z_+. \end{aligned} \right.\tag{2.} \]

On each of the lines \(a,b,c,d\) there are three vertices; by the segment (edge) determined by two of them we always mean, of course, the segment, finite or infinitely long, which does not contain the third vertex. With this convention, the seven polygons are determined by the cyclic order of their vertices. We obtain the triangles
\[ \alpha=X_+Y_-Z_-,\quad \beta=X_-Y_+Z_-,\quad \gamma=X_-Y_-Z_+,\quad \delta=X_+Y_+Z_+ \]
and the quadrilaterals
\[ \xi=Y_+Z_+Y_-Z_-, \quad \eta=Z_+X_+Z_-X_-, \quad \zeta=X_+Y_+X_-Y_- \]
(Fig. 3). This notation agrees exactly with the scheme (1.) set up for the heptahedron. The elements, that is, vertices, edges, and faces of the heptahedron, are therefore grouped in the same way as in the division of the plane by the complete quadrilateral; in Eberhard's terminology, the two configurations are ``\emph{isomorphic}''.

It is now easy to see the possibility of mapping the heptahedron and the projective plane point by point, one-to-one and (in the sense of projective \NFolio{7}{285}geometry) continuously, in such a way that each heptahedron face corresponds to the polygon of the plane division bearing the same name. To construct such a mapping, one may first put equally named edges continuously into correspondence and then, in infinitely many ways, establish for each pair of equally named faces a one-to-one continuous mapping which respects the already fixed correspondence on the edges.

\begin{center} \Fig{7-3} \end{center}

\section*{3. The general one-sided heptahedron.}

Every polyhedron is transformed by any collineation into an isomorphic one. If we are to admit arbitrary collineations, we must of course also admit polyhedra extending to infinity. Only for a few polyhedra with a small number of faces does the converse of this statement hold, namely that isomorphic polyhedra must also be collinear. For the one-sided heptahedron it does hold, provided we impose only the conditions \emph{that the polyhedron be} really \emph{a spatial figure and that its faces be convex.}\footnote{We keep this assumption throughout.} If one tries to construct, in the most general way, a polyhedron with the seven faces
\[ \begin{gathered} X_+Y_+Z_+, X_+Y_-Z_-, X_-Y_+Z_-, X_-Y_-Z_+,\\ Y_+Z_+Y_-Z_-, Z_+X_+Z_-X_-, X_+Y_+X_-Y_-, \end{gathered} \]
one sees that, since of the three lines \(X_-X_+\), \(Y_-Y_+\), \(Z_-Z_+\) each pair is to lie in a quadrilateral plane and hence to intersect, the three lines must either all pass through a point or all lie in a plane. The latter is excluded by the requirement of \emph{spatiality}. The three lines therefore have a \NFolio{7}{286}common point \(O\). This point must not coincide with any of the six vertices, if genuine quadrilaterals are to arise. Thus, to construct the heptahedron, one first draws through a point \(O\) three lines not lying in one plane and chooses on each of them two distinct points different from \(O\), otherwise arbitrary, \(X_-,X_+,Y_-,Y_+,Z_-,Z_+\). Once this has been done, the rest of the construction can be carried out always and in only one way. In the construction of each edge, for example \(X_-Y_+\), there is at first an ambiguity as to which of the two joining segments completing the whole line is to be taken. This ambiguity is removed by the requirement of \emph{convexity}. For example, if \(X_-Y_-X_+Y_+\) is to be a convex quadrilateral, then the intersection of the unlimited lines \(Y_+X_-\) and \(Y_-X_+\) must lie outside the bounded sides \(Y_+X_-\) and \(Y_-X_+\). Accordingly, the six opposite pairs of edges of the heptahedron
\[ \begin{array}{llllll} Y_+Z_+,&Y_+Z_-,&Z_+X_+,&Z_+X_-,&X_+Y_+,&X_+Y_-,\\ Y_-Z_-,&Y_-Z_+,&Z_-X_-,&Z_-X_+,&X_-Y_-,&X_-Y_+ \end{array} \]
are to be constructed so that only the extensions of the edges of each pair intersect. These edges then bound not only the three convex quadrilaterals
\[ Y_-Z_-Y_+Z_+, \quad Z_-X_-Z_+X_+, \quad X_-Y_-X_+Y_+, \]
but also the four triangles
\[ X_+Y_-Z_-, \quad X_-Y_+Z_-, \quad X_-Y_-Z_+, \quad X_+Y_+Z_+. \]

To show, for instance, that the edges \(Y_+Z_+\), \(Z_+X_+\), \(X_+Y_+\) bound a triangle and not an odd open polygonal path, it suffices to exhibit a line or plane which meets not these segments themselves but their complementary segments. By our construction this is the case for the plane \(X_-Y_-Z_-\), which contains the opposite edges \(Y_-Z_-\), \(Z_-X_-\), \(X_-Y_-\).

Given \emph{two} such heptahedra, with their vertices denoted by the same letters \(X_-,X_+,Y_-,Y_+,Z_-,Z_+\), we must show that there is one and only one collineation which carries the first heptahedron onto the second, taking each vertex to the equally named one.

\NFolio{7}{287}Such a collineation must carry the planes \(X_+Y_+Z_+\), \(X_-Y_-Z_-\), \(X_+Y_+X_-Y_-\), \(Y_+Z_+Y_-Z_-\), \(Z_+X_+Z_-X_-\) of the first figure to the equally named planes of the second. Since no four of these planes pass through one point, this condition determines a collineation uniquely. As is immediately seen, this collineation takes the vertices of the first heptahedron to the equally named vertices of the second; and, since convex polygons can go only to convex polygons and, as we saw, the heptahedron is determined by its vertices under the imposed convexity condition, it also takes the faces and edges of the first heptahedron to the equally named faces and edges of the second.

\section*{4. Facewise collinear mapping of the one-sided heptahedron onto the plane division determined by a complete quadrilateral.}

Suppose two isomorphic polyhedra are mapped one-to-one and continuously onto each other in such a way that every straight segment on a face of one corresponds to a straight segment on the other, or, in other words, that each two corresponding faces are collinear. Such a mapping will be called ``\emph{facewise collinear}''. It should be expressly emphasized, however, that uniqueness and continuity of the mapping are required for the edges too. Given, for example, a cube and any hexahedron isomorphic to it and formed by convex quadrilaterals, there is, for each pair of corresponding faces, a definite collineation carrying one to the other. But the cube edges, belonging to two faces each, then acquire two mappings, and these are in general not identical. Thus the mapping considered in this example is not facewise collinear in our sense. --- A spatial collineation carrying one polyhedron to a second at the same time gives a facewise collinear mapping of the two polyhedra onto each other. But it is evident that not every such mapping must conversely be contained in a spatial collineation. In the case of the one-sided heptahedron, however, the mapping furnished by the spatial collineation is the only facewise collinear one. For first the collineations of the quadrilaterals are completely \NFolio{7}{288}determined by the assignment of the vertices, and the projective correspondences of all the edges thereby fixed in turn determine the collineations in the triangles.

If the phrase ``facewise collinear mapping'' is applied, analogously, not only to polyhedra but also to divisions of the plane into regions, then a collineation of the whole plane at once supplies a facewise collinear mapping of every region-division contained in it; conversely, however, not every such mapping of an arbitrary region-division need arise from a collineation of the whole plane. But if the division is specifically one of two planes \(\varepsilon\) and \(\varepsilon'\) by complete quadrilaterals \(abcd\) and \(a'b'c'd'\), then one proves --- exactly as for the heptahedra --- that the collineation of the whole planes determined by assigning \(a,b,c,d\) to \(a',b',c',d'\) is the unique facewise collinear mapping of the two divisions.

The preceding discussion naturally raises the question \emph{whether among the} infinitely many possible one-to-one and continuous \emph{mappings of a one-sided heptahedron onto an isomorphically corresponding division of a plane \(\varepsilon\) into regions, effected by a quadrilateral \(abcd\), there is also a facewise collinear one.} It is clear that there can be no more than one; hence it remains only to prove that one exists.

As before, denote the vertices of the heptahedron and the corresponding vertices of the quadrilateral in \(\varepsilon\) by the same letters \(X_-X_+Y_-Y_+Z_-Z_+\). But now \(\alpha,\beta,\gamma,\delta;\xi,\eta,\zeta;\alpha',\beta',\gamma',\delta'\) denote not the bounded heptahedron faces or negative octahedron faces but the unbounded planes in which those faces lie. Extend opposite edges to meet, and denote their intersection points as follows:
\[ \left\{ \begin{array}{ll} (Y_+Z_+,Y_-Z_-)=X_-^\infty,&(Y_+Z_-,Y_-Z_+)=X_+^\infty,\\ (Z_+X_+,Z_-X_-)=Y_-^\infty,&(Z_+X_-,Z_-X_+)=Y_+^\infty,\\ (X_+Y_+,X_-Y_-)=Z_-^\infty,&(X_+Y_-,X_-Y_+)=Z_+^\infty, \end{array}\right.\tag{3.} \]
Thus on every edge we have three points, denoted by the letters \(X,Y,Z\) and signs whose product is negative. The six intersection points lie, three at a time, on four lines
\[ X_-^\infty Y_+^\infty Z_+^\infty, \quad X_+^\infty Y_-^\infty Z_+^\infty, \quad X_+^\infty Y_+^\infty Z_-^\infty, \quad X_-^\infty Y_-^\infty Z_-^\infty. \]
\NFolio{7}{289}They are therefore the vertices of a complete quadrilateral, whose plane we denote by \(\varepsilon^\infty\); in the heptahedron described in § 1 this is the plane at infinity. As in \(\varepsilon^\infty\), so also in each heptahedron plane there is a complete quadrilateral. They are assembled in the following table:
\[ \renewcommand{\arraystretch}{1.15} \left\{ \begin{array}{lllll} (\alpha)&X_-^\infty Y_+^\infty Z_+^\infty,&X_+Y_-Z_+^\infty,&X_+Y_+^\infty Z_-,&X_-^\infty Y_-Z_-,\\ (\beta)&X_-Y_+Z_+^\infty,&X_+^\infty Y_-^\infty Z_+,&X_+^\infty Y_+Z_-,&X_-Y_-^\infty Z_-,\\ (\gamma)&X_-Y_+^\infty Z_+,&X_+^\infty Y_-Z_+,&X_+^\infty Y_+^\infty Z_-^\infty,&X_-Y_-Z_-^\infty,\\ (\delta)&X_-^\infty Y_+Z_+,&X_+Y_-^\infty Z_+,&X_+Y_+Z_-^\infty,&X_-^\infty Y_-^\infty Z_-^\infty,\\ (\xi)&X_-^\infty Y_+Z_+,&X_+^\infty Y_-Z_+,&X_+^\infty Y_+Z_-,&X_-^\infty Y_-Z_-,\\ (\eta)&X_-Y_+^\infty Z_+,&X_+Y_-^\infty Z_+,&X_+Y_+^\infty Z_-,&X_-Y_-^\infty Z_-,\\ (\zeta)&X_-Y_+Z_+^\infty,&X_+Y_-Z_+^\infty,&X_+Y_+Z_-^\infty,&X_-Y_-Z_-^\infty. \end{array}\right.\tag{4.} \]
Each of these planes is divided by the complete quadrilateral into seven regions, one of which is the bounded heptahedron face. We now map the seven heptahedron planes collinearly onto the plane \(\varepsilon\) by making the lines of the quadrilaterals lying in those planes correspond to the lines
\[ a=X_-Y_+Z_+, \quad b=X_+Y_-Z_+, \quad c=X_+Y_+Z_-, \quad d=X_-Y_-Z_- \]
of the plane \(\varepsilon\). Under this mapping the seven bounded heptahedron faces are collinearly mapped to the seven equally named regions of \(\varepsilon\). To show that the mapping is also facewise collinear in the sense specified above, it remains only to verify that uniqueness on the edges is not violated. This is clear if the two projective mappings of an edge are followed not merely along the edge itself but also along its extension; for then on the line we have three points --- the vertices of the complete quadrilateral ---, for which we already know that the two mappings assign the same images.

The complete quadrilaterals given in (4.) are the intersections of the heptahedron planes with the negative octahedron planes \(\alpha',\beta',\gamma',\delta'\). If the heptahedron has the semiregular form from which we started, then these planes form a regular tetrahedron whose vertices \(A',B',C',D'\) (Fig. 1), together with the vertices of the regular tetrahedron \NFolio{7}{290}\(ABCD\) formed by \(\alpha,\beta,\gamma,\delta\), are the vertices of the cube circumscribed about the octahedron. The heptahedron planes are collinearly related to the plane \(\varepsilon\) and hence to each other. Moreover, as is easily seen, every triangular plane is in perspective position with every quadrilateral plane: the intersection line of such a pair of planes lies in one of \(\alpha',\beta',\gamma',\delta'\), and the collineation is exactly the perspectivity whose center is the intersection point of the remaining three. Accordingly, given a point in any one heptahedron plane, one can find in the simplest way the corresponding points in the others, and, given two arbitrary points on the total surface of the heptahedron, one can construct the polygonal path joining them which becomes a straight line under the mapping to the plane.

If \(\varepsilon\) is made to coincide with \(\varepsilon^\infty\), and the points \(X_-X_+Y_-Y_+Z_-Z_+\) lying in \(\varepsilon\) with \(X_-^\infty X_+^\infty Y_-^\infty Y_+^\infty Z_-^\infty Z_+^\infty\), then we have eight collinear planes, ordered in two groups
\[ \alpha,\beta,\gamma,\delta \qquad\hbox{and}\qquad \xi,\eta,\zeta,\varepsilon^\infty. \]
Every plane of one group is in perspective with every plane of the other, and the centers of perspectivity are the vertices of the tetrahedron \(\alpha'\beta'\gamma'\delta'\). We are thus led to the much-studied system of three tetrahedra in desmic position: \(\alpha\,\beta\,\gamma\,\delta\), \(\xi\,\eta\,\zeta\,\varepsilon^\infty\), and \(\alpha'\beta'\gamma'\delta'\) form such a system. In every desmic tetrahedron system there are \(24\) one-sided heptahedra; the planes of one of them are obtained by omitting, among the twelve planes of the desmic system, the planes of one tetrahedron and one further arbitrary plane. The conjugate desmic system likewise supplies \(24\) one-sided heptahedra. Thus these heptahedra occur in groups of \(48\), in such a way that any one of them determines the entire group.

We shall not pursue these relations further. Instead, let us add one point to the proof given above for the possibility of the facewise collinear mapping of heptahedron and plane. If the initial task is merely to give \emph{a polygonal division of the plane isomorphic to the one-sided heptahedron}, the division produced by a complete quadrilateral is clearly not the only possible one. For example, one may continuously move the vertices of a complete quadrilateral and with them its twelve edges, so that three edges which previously together made up a line now \NFolio{7}{291}form an odd closed polygonal path. As long as the displacements remain within certain bounds, the new figure (Fig. 4) will still give a polygonal division of the plane isomorphic to the heptahedron. It is noteworthy, however, that \emph{a facewise collinear mapping of the heptahedron onto the plane is possible only in such a way that the seven plane regions corresponding to the heptahedron faces are bounded by the lines of a complete quadrilateral.}

\begin{center} \Fig{7-4} \end{center}

To prove this, we formulate our mapping problem as follows:

The faces of a one-sided heptahedron are to be mapped onto a plane in such a way that

1. the mapping of each individual face is collinear,

2. the points of each edge have the same images under the two collineations belonging to the faces containing that edge,

3. the mapping of the whole heptahedron covers the plane once and without gaps.

For the moment we ignore the third requirement and suppose that a mapping of the heptahedron onto a plane \(\varepsilon\) is given which satisfies the conditions 1. and 2. We denote the heptahedron vertices and faces as before. Each vertex participates in four collineations; but from 2. it follows that all four images must coincide. Here too we denote the images like the vertices to which they correspond. In the plane \(\varepsilon\) we also extend the opposite sides of the quadrilaterals \(Y_+Z_+Y_-Z_-\), \(Z_+X_+Z_-X_-\), \(X_+Y_+X_-Y_-\) to meet and introduce for their intersection points the notation given in (3.). We further suppose the collinear mappings extended beyond the bounded heptahedron faces to the whole planes. Then condition 2. is fulfilled also on the extensions of the edges. Looking at the collineations of the quadrilateral planes, we find that the points \(X_-^\infty X_+^\infty Y_-^\infty Y_+^\infty Z_-^\infty Z_+^\infty\) \NFolio{7}{292}lying in them correspond to the equally named points of \(\varepsilon\). But from 2. it follows that the points \(X_-^\infty X_+^\infty Y_-^\infty Y_+^\infty Z_-^\infty Z_+^\infty\), if we count them as belonging to the triangular planes, receive the same images under the collineations of these planes. Now in the triangular planes \(\alpha,\beta,\gamma,\delta\) these points lie three at a time on a line \(X_-^\infty Y_+^\infty Z_+^\infty\), \(X_+^\infty Y_-^\infty Z_+^\infty\), \(X_+^\infty Y_+^\infty Z_-^\infty\), \(X_-^\infty Y_-^\infty Z_-^\infty\); the points of the plane \(\varepsilon\) so denoted must therefore have the same position.

We now have to examine further, therefore, under what conditions in the plane \(\varepsilon\) the points \(X_-^\infty X_+^\infty Y_-^\infty Y_+^\infty Z_-^\infty Z_+^\infty\) derived from the points \(X_-X_+Y_-Y_+Z_-Z_+\) have the stated position. This is first of all the case when \(X_-X_+Y_-Y_+Z_-Z_+\) are the vertices of a complete quadrilateral; then these points coincide with \(X_-^\infty X_+^\infty Y_-^\infty Y_+^\infty Z_-^\infty Z_+^\infty\). If we now exclude this case, which has already been treated, not every one of the four triples of points
\[ X_-Y_+Z_+, \quad X_+Y_-Z_+, \quad X_+Y_+Z_-, \quad X_-Y_-Z_- \]
can lie on a line. Let us assume that the points \(X_-Y_-Z_-\) do not lie on a line, and consider the two triangles
\[ X_-Y_-Z_- \quad\hbox{and}\quad X_+Y_+Z_+. \]
(That \(X_+,Y_+,Z_+\) do not lie on a line follows from the collinear mapping of the heptahedron triangle \(X_+Y_+Z_+\).) Here the intersections of homologous sides
\[ X_-^\infty=(Y_-Z_-,Y_+Z_+), \quad Y_-^\infty=(Z_-X_-,Z_+X_+), \quad Z_-^\infty=(X_-Y_-,X_+Y_+) \]
lie on a line. The points \(X_-^\infty,Y_-^\infty,Z_-^\infty\) are distinct from the points \(X_-X_+Y_-Y_+Z_-Z_+\). For example, since the quadrilateral \(X_+Y_+X_-Y_-\), like the collinear one of the heptahedron, must be convex, the point \(Z_-^\infty\) can coincide with none of the points \(X_+,Y_+,X_-,Y_-\); and since \(Z_+\) does not lie on the line \(X_+Y_+\), nor \(Z_-\) on the line \(X_-Y_-\), it cannot coincide with \(Z_+\) or \(Z_-\) either. The points \(X_-^\infty,Y_-^\infty,Z_-^\infty\) are also distinct from one another because of the collinear relation, like the points with the same names in the heptahedron. The six lines \(Y_+Z_+\), \(Z_+X_+\), \(X_+Y_+\), \(Y_-Z_-\), \(Z_-X_-\), \(X_-Y_-\) are distinct from one another; for example, neither of the two points \(X_-,Y_-\) can lie on the line \(X_+Y_+\). But the six lines are also distinct from the line \(X_-^\infty Y_-^\infty Z_-^\infty\). For if, say, \(X_+Y_+=X_-^\infty Y_-^\infty Z_-^\infty\), then this line would also have to contain the point \(Z_+\) lying on \(Y_+X_-^\infty\), \NFolio{7}{293}whereas \(X_+,Y_+,Z_+\) cannot lie on a line. Under these circumstances, Desargues's theorem applied to the two triangles \(X_+Y_+Z_+\) and \(X_-Y_-Z_-\) implies that the joining lines of homologous vertices \(X_-X_+\), \(Y_-Y_+\), \(Z_-Z_+\) must pass through one point \(O\). The resulting figure can plainly be regarded as the central projection of a spatial one-sided heptahedron onto the plane. It is then immediate that the mapping supplied by such a projection does satisfy the conditions 1. and 2., but it is also easy to see that it does not satisfy the condition 3. Indeed, if a closed polyhedron lies wholly in the finite part of space and is cut by a plane, the section consists of closed finite polygonal paths, which are met by any line through no vertex in an even number of points. Such a polyhedron is therefore met by every line cutting no edge in an even number of points. The same holds for every closed polyhedron collinear with one lying wholly in the finite part of space; consequently, the projection of such a polyhedron onto a plane can cover that plane everywhere --- apart from individual lines --- only an even number of times, and hence not once. This reasoning applies to the one-sided heptahedron. --- Thus it is proved that the unique facewise collinear mapping of the one-sided heptahedron into the projective plane can yield only the region-division of a complete quadrilateral.

\section*{5. The double surface of the one-sided heptahedron.}

\emph{To every one-sided surface there belongs a definite double surface.} Imagine first cutting out a simply connected piece of the one-sided surface, placing a congruent piece on one side of it, and then continuing this covering process continuously. In the end it forms a connected surface which covers the original surface everywhere on both sides. This new surface is two-sided, since on it one can distinguish the side with which it lies on the original surface from the other side. In the case of a one-sided polyhedron the new surface is again a polyhedron, with twice the number of vertices, edges, and \NFolio{7}{294}faces. This polyhedron also has the peculiarity that its points coincide in pairs. But this circumstance is irrelevant if one has only the type of the polyhedron in view, that is, if one does not distinguish between isomorphic polyhedra; for among the many isomorphic polyhedra there will in general certainly be some which do not have that peculiarity.

\begin{center} \Fig{7-1}\qquad \Fig{7-5} \end{center}

\emph{To every one-sided polyhedron type there corresponds a definite two-sided one.} In the case of the one-sided heptahedron the double surface must be composed of six quadrilaterals and eight triangles. One easily recognizes in it a type which can be represented by a very familiar semiregular polyhedron. It is the \emph{cuboctahedron}, which one can obtain, for instance, from the cube by cutting off its corners by planes as far as the midpoints of the edges issuing from them. --- In Figures 1 and 5 the heptahedron and cuboctahedron are placed side by side. Of the vertices of the latter, two at a time bear the same designation, namely the same designation as the isomorphically corresponding vertex of the heptahedron. From this one may verify, by reading off the faces, that the cuboctahedron is indeed isomorphic to the double surface of the heptahedron. Moreover the heptahedron is taken in its semiregular form and its edge equal to that of the cuboctahedron. This gives rise to the quite special property that corresponding faces become congruent. \emph{One can therefore cut open the cuboctahedron along certain edges, fold it together in a definite way, and finally attach together again the same points that had previously been separated by the cut, thereby transforming it into the double surface of a heptahedron without altering the shape or size of the individual faces.} In this transformation, each two points of the \NFolio{7}{295}cuboctahedron which lie on the same diameter drawn through its center \(M\) are brought together into the same point of the heptahedron. Thus there arises a two-to-one and facewise congruent mapping of cuboctahedron and heptahedron. The two cuboctahedron points that correspond to one heptahedron point in turn yield one and the same image if the cuboctahedron is projected from its center \(M\) onto a plane \(\varepsilon\). From the two mappings there results a one-to-one mapping between heptahedron and plane \(\varepsilon\) which, being composed of a facewise congruent and a facewise perspectival mapping, must be facewise collinear. Furthermore one sees that the edges of the cuboctahedron can be arranged into four regular hexagons
\[ X_-Y_+Z_+X_-Y_+Z_+, \quad X_+Y_-Z_+X_+Y_-Z_+, \quad X_+Y_+Z_-X_+Y_+Z_-, \quad X_-Y_-Z_-X_-Y_-Z_- \]
whose planes pass through \(M\); hence the present mapping of the cuboctahedron onto the plane \(\varepsilon\) supplies a division into regions effected by four straight lines. This again proves the possibility of mapping such a region-division facewise collinearly onto the one-sided heptahedron.

The case just treated is not the only one in which a convex cuboctahedron --- by which we now mean any polyhedron isomorphic to the polyhedron otherwise so called --- and the double surface of a one-sided heptahedron are facewise congruent. If in Figures 1 and 5, instead of the two congruent cubes, we imagine congruent parallelepipeds with all edges equal, and therefore with rhombic faces, and if, as before, we understand by \(X_-X_+Y_-Y_+Z_-Z_+\) in Fig. 1 the midpoints of the faces and in Fig. 5 the midpoints of the edges, then these figures will still represent a heptahedron and a cuboctahedron with congruent corresponding faces. For each two corresponding edges are equal, namely half as large as the face-diagonal of the parallelepiped parallel to them, and the quadrilaterals are rectangles. Starting from the heptahedron, one sees that the double surface of an arbitrary rectangular heptahedron, that is, one that has arisen from an octahedron with a center and with equally long diagonals cutting one another at arbitrary angles, admits transformation into a cuboctahedron. If one restricts oneself to those cuboctahedra whose vertices are edge-midpoints of a parallelepiped, then all cases in which the transformation in question is possible have thereby been dealt with. For, even if one assumes only an ordinary parallelepiped, consideration of the parallelogram formed by the \NFolio{7}{296}midpoints of four parallel edges --- and this parallelogram is congruent to two parallelepiped faces --- shows that one has a rhombus, since in the transformation to the double heptahedron all four sides come to coincide with one another. If, however, that restriction is removed, there are still other cases.

To settle the question quite generally, we first note that \emph{every convex polyhedron which is facewise congruent to the double surface of a one-sided polyhedron must necessarily have a center.} Namely, if we map the double surface onto itself by assigning to every point the point coinciding with it, this mapping is a facewise symmetrically congruent one. Hence the convex polyhedron arising from the double surface is also facewise symmetrically congruent to itself. On the other hand, by Cauchy's polyhedron theorem, two isomorphic facewise congruent, or symmetrically congruent, polyhedra are congruent, or symmetrically congruent, as wholes. Therefore the convex polyhedron under consideration must be transformable into itself by a symmetric operation. This symmetric operation, moreover, interchanges the polyhedron points in pairs, and is therefore involutory. There are, however, only two involutory symmetric operations: reflection in a plane and reflection in a point (inversion). If reflection in a plane occurred, the polyhedron would have to lie on both sides of the reflecting plane and thus be cut by it. But then there would be points on the polyhedron which coincide with their corresponding points. That would be possible only if the polyhedron cut itself, and this is excluded by convexity. Thus only reflection in a point remains, and this point is then the center. --- Suppose now that there is a convex cuboctahedron which can be transformed into the double surface of a heptahedron. Let \(M\) denote its center, and otherwise retain the earlier notation. It then contains two quadrilaterals \(\xi=Y_+Z_+Y_-Z_-\), two quadrilaterals \(\eta=Z_+X_+Z_-X_-\), and two quadrilaterals \(\zeta=X_+Y_+X_-Y_-\). We denote the diagonal points in these quadrilaterals respectively by \(O_\xi,O_\eta,O_\zeta\). Altogether these are six points which, after the transformation has been carried out, coalesce into a single point. Since the segments \(X_+X_+\) and \(X_-X_-\) are bisected at \(M\), the four points \(X_+X_-X_+X_-\) are the vertices of a parallelogram with center \(M\). On the sides of this parallelogram lie the \NFolio{7}{297}four points \(O_\eta O_\zeta O_\eta O_\zeta\); if we divide the sides at them, we obtain eight segments, equal in fours. Indeed, the four segments issuing from the two points \(X_+\) must be equal, since in the double heptahedron they all come to coincide with one another; and for the same reason the equality of the four segments issuing from the two points \(X_-\) follows. Hence \(X_+X_-X_+X_-\) is a rhombus and \(O_\eta O_\zeta O_\eta O_\zeta\) is a rectangle; the rhombus is circumscribed about the rectangle, and its vertices lie in the angle bisectors of the rectangle diagonals. The same conclusions hold for the quadrilaterals \(Y_+Y_-Y_+Y_-\) and \(O_\zeta O_\xi O_\zeta O_\xi\), \(Z_+Z_-Z_+Z_-\) and \(O_\xi O_\eta O_\xi O_\eta\), from which it also follows that the points \(O_\xi,O_\eta,O_\zeta\) must be at equal distance from the center \(M\). To the conditions previously derived for the convex cuboctahedron from the assumed existence of a facewise congruent heptahedron there are now added others which have the form of inequalities and result from the consideration of the angles formed in the quadrilaterals \(\xi,\eta,\zeta\) by the diagonals. If we put
\[ \sphericalangle Y_+O_\xi Z_+=x,\qquad \sphericalangle Z_+O_\eta X_+=y,\qquad \sphericalangle X_+O_\zeta Y_+=z, \tag{5.} \]
then, if a facewise congruent heptahedron exists, these angles occur in it as the sides of a trihedral angle; hence they are subject to the inequalities
\[ \left\{ \begin{array}{l} x+y+z<2\pi\\ y+z>x\\ z+x>y\\ x+y>z. \end{array} \right.\tag{6.} \]

Conversely, if these inequalities and the conditions previously derived for the cuboctahedron are satisfied, the cuboctahedron can be transformed into the double surface of a heptahedron. For, first, it follows from the validity of the inequalities (6.) that one can construct a trihedral angle with the sides \(x,y,z\). If one then lays off on its edges, starting from the vertex \(O\), the pieces occurring in the cuboctahedron quadrilaterals as parts of the diagonals,
\[ O_\eta X_+=O_\zeta X_+, \quad O_\zeta Y_+=O_\xi Y_+, \quad O_\xi Z_+=O_\eta Z_+, \]
and on the backward extensions of the edges the segments
\[ O_\eta X_-=O_\zeta X_-, \quad O_\zeta Y_-=O_\xi Y_-, \quad O_\xi Z_-=O_\eta Z_-,\]
and if the endpoints so laid off \NFolio{7}{298}are again denoted by \(X_+,Y_+,Z_+,X_-,Y_-,Z_-\), it follows at once that the one-sided heptahedron constructed from these points as vertices, with faces denoted by (1.), is facewise congruent to the cuboctahedron. --- We now carry out the construction of a cuboctahedron of the required kind as follows. Around a point \(M\) describe a sphere of radius \(r\), and draw three diameters \(O_\xi O_\xi,O_\eta O_\eta,O_\zeta O_\zeta\) not lying in one plane. Denote by \(\xi',\eta',\zeta'\) the planes of the rectangles \(O_\eta O_\zeta O_\eta O_\zeta\), \(O_\zeta O_\xi O_\zeta O_\xi\), \(O_\xi O_\eta O_\xi O_\eta\), or also these rectangles themselves; and by \(x_+,x_-;y_+,y_-;z_+,z_-\) the bisectors of the angles which the diameters lying in \(\xi',\eta',\zeta'\) form with one another. These six lines are known to lie, three at a time, in four planes. In choosing their notation one must ensure that the triple \(x_-y_-z_-\) lies in one plane; then the same holds for the triples \(x_-y_+z_+\), \(x_+y_-z_+\), \(x_+y_+z_-\). We regard the figure constructed so far as fixed, but now circumscribe about the fixed rectangles \(\xi',\eta',\zeta'\) movable rhombi \(X_+X_-X_+X_-\), \(Y_+Y_-Y_+Y_-\), \(Z_+Z_-Z_+Z_-\) whose vertices \(X_+,X_-,Y_+,Y_-,Z_+,Z_-\) respectively slide on the lines \(x_+,x_-,y_+,y_-,z_+,z_-\). As the initial position of such a rhombus we take the one in which its sides are parallel to the diagonals of the inscribed rectangle, hence also equal to \(2r\), and are bisected by the vertices of the rectangle. If we fix the three rhombi in any one of their positions, their vertices form the vertices of a cuboctahedron whose faces are given by (1.). In order that this cuboctahedron may be transformable into the double surface of a heptahedron, it remains only necessary that the angles defined in (5.) satisfy the inequalities (6.). If, to begin with, we take all three rhombi in their initial position, one sees at once that the cuboctahedron has that special form which can be derived from a parallelepiped with equal edges by cutting off the corners as far as the edge-midpoints. One also sees immediately that it is facewise congruent to the one-sided heptahedron having the six points \(O_\xi,O_\xi,O_\eta,O_\eta,O_\zeta,O_\zeta\) as vertices. In the initial position of the rhombi the cuboctahedron is therefore certainly convex and the inequalities (6.) hold. If the three rhombi are now allowed to move independently of one another, then certainly, as long as the deviations from the initial position remain within certain bounds, both the convexity of the cuboctahedron and the inequalities (6.) will persist. But as long as these inequalities hold, the cuboctahedron can \NFolio{7}{299}also be transformed into the double surface of a one-sided heptahedron. The most general cuboctahedron of the required kind therefore depends on \(7\) constants. --- Among the different positions which the movable rhombi can assume, besides the initial position the following is also noteworthy: the one in which the sides of the rhombi stand perpendicular to the diagonals of the rectangles, so that the quadrilateral faces of the cuboctahedron are touched by the sphere of radius \(r\). Then the angles \(x,y,z\) become equal to the angles between the faces of the corner formed from the edges \(MO_\xi,MO_\eta,MO_\zeta\), and the inequalities (6.) become inequalities between these angles. It is moreover not difficult to prove that, in the case here considered, these inequalities simultaneously express the conditions for the convexity of the cuboctahedron.

\section*{6. Relations to elliptic geometry.}

In the preceding discussion we considered two one-to-one relations: one between the cuboctahedron and the double surface of the one-sided heptahedron, which is facewise congruent, and one between the simple heptahedron and the plane divided by a complete quadrilateral. The latter relation is facewise collinear; it is natural to ask whether in special cases the collineations may become congruences. This can indeed occur, both for ordinary and for elliptic measurement. The latter case is particularly interesting and is closely connected with our last investigations. We shall discuss it more fully in one special case. First we note that the considerations of the preceding section remain essentially unchanged if, instead of ordinary measurement, one takes elliptic or hyperbolic measurement as the basis. In particular, in all three cases the following holds: 1. If through a point \(O\) one draws three mutually perpendicular lines and describes about \(O\) a sphere of radius \(r\), then the sphere cuts the lines in \(6\) points, which form the vertices of a one-sided heptahedron composed of regular triangles and quadrilaterals. 2. If through a point \(M\) one draws three mutually perpendicular lines, and also the six lines which bisect the angles formed by the first three, then these angle bisectors are cut by a sphere about \(M\) \NFolio{7}{300}of radius \(\rho\) in \(12\) points, which form the vertices of a convex cuboctahedron composed of regular triangles and quadrilaterals. The \(24\) edges of the cuboctahedron form four regular hexagons whose planes pass through \(M\). 3. Once the radius \(\rho\) has been chosen, the radius \(r\) can be chosen so that the cuboctahedron and the double surface of the heptahedron become facewise congruent. --- Now assume elliptic measurement, and let \(\pi\) denote the length of the whole line. Let the radius \(\rho\) then increase, and with it at the same time the radius \(r\), in such a way that the corresponding polyhedra --- cuboctahedron and double heptahedron --- always remain facewise congruent. At the instant when \(\rho\) reaches the length \(\frac{\pi}{2}\), every point of the sphere of radius \(\rho\) collides with the opposite point, and the sphere degenerates into a double plane. The cuboctahedron also degenerates into the same double plane, the four regular hexagons becoming double lines. Two coincident points of the double heptahedron again correspond to two coincident points of the double plane, so that we now also obtain a one-to-one relation between the simple heptahedron and the simple plane which is facewise congruent. The radius \(r\) of the sphere circumscribed about the heptahedron is equal to half the diagonal in the squares and hence, as is easily seen, equal to \(\frac{\pi}{4}\).

If the heptahedron is now cut open, as in § 1, along the edge path \(X_+Y_-Z_+X_-Y_+Z_-X_+\) and spread out in a plane, then the cut places fit together again and the total surface becomes a plane. Henceforth we shall call this heptahedron, and all heptahedra sharing this property with it, ``\emph{developable}''. It should be noted, however, that a continuous transformation of a heptahedron into a plane without cutting is never possible, even if changes of length are allowed during the motion. This rests on the fact that already among closed lines of projective space there exist two essentially different kinds: lines of the first kind (even circuits) are cut by every plane, and indeed by every closed surface, in an even number of points; lines of the second kind (odd circuits) are cut by every plane in an odd number of points. Only lines of the same kind can be continuously transformed into one another (without cutting), \NFolio{7}{301}and likewise a collineation cannot change the kind of a line. Correspondingly one must distinguish surfaces of the first kind, which contain only closed lines of the first kind, and surfaces of the second kind, which also contain closed lines of the second kind. Every closed line or surface lying entirely in the finite part under ordinary measurement, and therefore every line or surface collinear with such a one, is of the first kind. Thus between the heptahedron and the plane there is the purely topological difference that the heptahedron is a surface of the first kind whereas the plane is one of the second kind.

The task with which we shall be concerned here is the \emph{determination of all developable one-sided heptahedra or, respectively, of all divisions of a plane into regions which can arise by the development of a heptahedron.} In view of the discussion in § 4 and of the fact that congruence is only a special case of collineation, it is clear that only such region-divisions can come into question as are produced by a complete quadrilateral.

We first treat the problem for ordinary geometry, retain the previous notation, and assume that a heptahedron and a facewise congruent division of a plane \(\varepsilon\) are given. To the diagonal points \(O_\xi,O_\eta,O_\zeta\) lying in the faces \(\xi,\eta,\zeta\) of \(\varepsilon\) correspond on the heptahedron three points coinciding in a single point \(O\). Because of the congruence of the mapping, according as \(O\) is a finite or an infinitely distant point, the points \(O_\xi,O_\eta,O_\zeta\) must either all three lie in the finite part or all three be infinitely distant. The latter is excluded, since \(O_\xi,O_\eta,O_\zeta\) cannot lie on a single straight line; hence \(O_\xi,O_\eta,O_\zeta\) are finite points. On the sides of the diagonal triangle \(O_\xi O_\eta O_\zeta\) the vertex pairs \(X_+,X_-;Y_+,Y_-;Z_+,Z_-\) of the complete quadrilateral lie so that they are harmonically separated by the vertices of the triangle. Suppose that the quadrilateral vertices lying on the finite sides of \(O_\xi O_\eta O_\zeta\) are \(X_+,Y_+,Z_+\). Then the equations
\[ O_\eta X_+=O_\zeta X_+, \qquad O_\zeta Y_+=O_\xi Y_+, \qquad O_\xi Z_+=O_\eta Z_+ \]
must hold, because these pairs of segments lying in \(\varepsilon\) must be respectively equal to the segments \(OX_+,OY_+,OZ_+\) of the heptahedron figure. Therefore in \(\varepsilon\) the points \(X_+,Y_+,Z_+\) are side midpoints of the triangle \(O_\xi O_\eta O_\zeta\), from which it further follows that \(X_-,Y_-,Z_-\) fall to infinity.

\NFolio{7}{302}We can also derive this result from a general consideration. Suppose there is some polygonal division of the plane \(\varepsilon\), and that there exists a polyhedron of the first kind, that is, one containing only even circuits, which is facewise congruent to the division of \(\varepsilon\). Then it is easy to see that the line at infinity of \(\varepsilon\) must be composed entirely of edges of the polygonal division. Otherwise one could draw a straight line \(g\) in \(\varepsilon\) whose point at infinity lay on no edge of the division. This line would be divided by the division of \(\varepsilon\) into a number of segments, and on the polyhedron there would correspond to it a closed circuit composed of the same number of segments. Like \(g\), this circuit would contain a single point at infinity, and this point would not be a vertex but would lie in the interior of a segment. Since it cuts the plane at infinity in one point, the closed circuit would be odd, contrary to the assumption made about the polyhedron. This consideration, which can readily be generalized in various directions, shows at once, when applied to our case, that one of the lines of the complete quadrilateral must be the line at infinity; from this it again follows that the vertices formed by the other three lines must be the side midpoints of the diagonal triangle \(O_\xi O_\eta O_\zeta\).

If we next compare the plane figure with the heptahedron, we see that the angles of the finite triangle \(O_\xi O_\eta O_\zeta\) in \(\varepsilon\) appear in the heptahedron figure as the sides of a trihedral angle. They are therefore subject to the condition that the sum of any two of them be greater than the third; in other words, they must be acute. Since these angles agree with those of the triangle \(X_+Y_+Z_+\), we have the theorem:

\emph{In order that, under ordinary measurement, a division by a complete quadrilateral be able to represent the development of a heptahedron, it is necessary that one line of the complete quadrilateral be the line at infinity and that the finite triangle formed by the other three be acute-angled.}

But these conditions are also sufficient. For if they are satisfied, one may first construct a trihedral angle whose sides are the angles of the triangle \(X_+Y_+Z_+\). If the edges of the corner are then made correspondingly equal to the sides of the triangle, and their endpoints are denoted by \(X_+,Y_+,Z_+\), while the edges are extended backward beyond the vertex \(O\) to infinity and their infinitely distant points are denoted by \(X_-,Y_-,Z_-\), then one immediately sees that the faces of the heptahedron constructed from the last-named points as vertices \NFolio{7}{303}are congruent to the equally named faces of the division by the complete quadrilateral.

The investigation is quite similar if, instead of ordinary measurement, one uses elliptic measurement. Suppose again that the plane development of a heptahedron is given. Then the comparison of the two figures shows that the following equations must hold among the segments occurring in it:
\[ \left\{ \begin{array}{lll} O_\eta X_+=O_\zeta X_+, & O_\zeta Y_+=O_\xi Y_+, & O_\xi Z_+=O_\eta Z_+,\\ O_\eta X_-=O_\zeta X_-, & O_\zeta Y_-=O_\xi Y_-, & O_\xi Z_-=O_\eta Z_-. \end{array} \right.\tag{7.} \]

Moreover the angles \(x,y,z\) specified in (5.), since they occur in the heptahedron as the sides of a trihedral angle, must satisfy the inequalities (6.). Conversely, if these conditions are satisfied, one may first construct a trihedral angle with sides \(x,y,z\). If one then lays off, on its edges and on their backward extensions, the segments denoted in (7.) in the corresponding way, one obtains the vertices of a heptahedron facewise congruent to the division by the complete quadrilateral.

We can give the conditions (6.) a more symmetric form by introducing the supplementary angles \(x',y',z'\) of \(x,y,z\). They then read
\[ \left\{ \begin{array}{l} x+y+z<2\pi\\ x+y'+z'<2\pi\\ x'+y+z'<2\pi\\ x'+y'+z<2\pi \end{array} \right.\tag{\ensuremath{6^{\mathrm a}.}} \]
and say that in each of the four triangles into which the plane is divided by the three lines \(O_\eta O_\zeta\), \(O_\zeta O_\xi\), \(O_\xi O_\eta\), the sum of the angles is \(<2\pi\), that is, the spherical excess is \(<\pi\). Since the area of the whole plane is \(2\pi\), and the area of a triangle equals its spherical excess, these conditions say that each of the four triangles must have area smaller than half the plane. Thus, if \(O_\xi,O_\eta,O_\zeta\) are chosen arbitrarily except for these inequalities, the side midpoints of the corresponding four triangles form the vertices of a complete quadrilateral which represents the development figure of a heptahedron; in this way one has constructed a complete quadrilateral of the required kind in full generality. If, in particular, the vertices \(O_\xi,O_\eta,O_\zeta\) are taken at distances \(\frac{\pi}{2}\) from one \NFolio{7}{304}another, the corresponding triangles become regular and congruent, their angles right angles, and the complete quadrilateral constructed from their side midpoints as vertices gives a division into regular triangles and quadrilaterals. Thus we have the special case that we derived at the beginning of this section as a limiting case of a cuboctahedron. It is also easy to see that the general solution of the problem treated here can be derived in the same way as a limiting case of a cuboctahedron facewise congruent to the double surface of a heptahedron, most simply by starting from the cuboctahedra mentioned at the very end of § 5.

We shall also give another solution of our problem, one in which the side conditions troublesome for the construction are avoided. In § 4 it was shown that there is only one way of mapping the one-sided heptahedron facewise collinearly onto the division of a plane \(\varepsilon\) by a complete quadrilateral, and that, when the \(7\) collineations are continued beyond the bounded faces into the unbounded planes, the \(7\) complete quadrilaterals given in (4.) pass into the complete quadrilateral in \(\varepsilon\). Here we are concerned with the case in which these collineations, so far as they refer to the bounded heptahedron faces, are congruences. Then they are also congruences in their full extent, and we have the theorem:

If the one-sided heptahedron is developable, then the complete quadrilaterals given in (4.), which the negative octahedral planes \(\alpha',\beta',\gamma',\delta'\) cut out from the heptahedron planes, are congruent to the complete quadrilateral obtained in the development.

From the congruence follows the equality of those edges occurring in the complete quadrilaterals which, after suppressing the index \(\infty\), have the same notation, for example
\[ Y_+Z_+=Y_+^\infty Z_+=Y_+Z_+^\infty=Y_+^\infty Z_+^\infty,\quad\hbox{and so on.} \]
It follows again that also the complete quadrilateral cut out on \(\varepsilon^\infty\) by \(\alpha',\beta',\gamma',\delta'\), namely
\[ X_-^\infty Y_+^\infty Z_+^\infty, X_+^\infty Y_-^\infty Z_+^\infty, X_+^\infty Y_+^\infty Z_-^\infty, X_-^\infty Y_-^\infty Z_-^\infty, \]
is congruent to the others just named. --- Now consider the complete quadrilaterals lying in the planes \(\alpha',\beta',\gamma',\delta'\):
\[ \renewcommand{\arraystretch}{1.2} \left\{ \begin{array}{lllll} (\alpha')&X_-^\infty Y_+Z_+,&X_-Y_+^\infty Z_+,&X_-Y_+Z_+^\infty,&X_-^\infty Y_+^\infty Z_+^\infty;\\ (\beta')&X_+^\infty Y_-Z_+,&X_+Y_-^\infty Z_+,&X_+Y_-Z_+^\infty,&X_+^\infty Y_-^\infty Z_+^\infty;\\ (\gamma')&X_+^\infty Y_+Z_-,&X_+Y_+^\infty Z_-,&X_+Y_+Z_-^\infty,&X_+^\infty Y_+^\infty Z_-^\infty;\\ (\delta')&X_-^\infty Y_-Z_-,&X_-Y_-^\infty Z_-,&X_-Y_-Z_-^\infty,&X_-^\infty Y_-^\infty Z_-^\infty. \end{array}\right.\tag{8.} \]
\NFolio{7}{305}The diagonals occurring in these,
\[ X_-X_-^\infty, X_+X_+^\infty, Y_-Y_-^\infty, Y_+Y_+^\infty, Z_-Z_-^\infty, Z_+Z_+^\infty, \]
are identical with the intersection lines
\[ (\alpha',\delta'),\quad(\beta',\gamma'),\quad(\beta',\delta'),\quad(\gamma',\alpha'),\quad(\gamma',\delta'),\quad(\alpha',\beta'). \]
The diagonal points are therefore the vertices of the tetrahedron \(\alpha'\beta'\gamma'\delta'\), and so the point-pairs \(X_-X_-^\infty\), \(X_+X_+^\infty\), \(Y_-Y_-^\infty\), \(Y_+Y_+^\infty\), \(Z_-Z_-^\infty\), \(Z_+Z_+^\infty\) are harmonically separated by the vertices of the tetrahedron. This holds for every heptahedron. In the case now under consideration, however, it turns out that in each of the simple quadrilaterals occurring in the complete quadrilaterals (8.), for example \(X_+^\infty Y_-X_+Y_-^\infty\), two opposite sides are equal; from this, by congruences of triangles, it follows that the diagonals bisect one another. But the point of intersection is, as we saw, a vertex of the tetrahedron \(\alpha'\beta'\gamma'\delta'\). Considering therefore one of the diagonals, say \(X_+X_+^\infty\), we see that the two tetrahedron vertices lying on it are the midpoints of the two connecting segments from \(X_+\) to \(X_+^\infty\). The two connecting segments of the tetrahedron vertices under consideration are therefore equal to each other, hence equal to half the whole line, that is, to \(\frac{\pi}{2}\). Since this must hold for every pair of vertices of the tetrahedron \(\alpha'\beta'\gamma'\delta'\), we have the theorem:

\emph{If the one-sided heptahedron is to be developable, then the vertices of the associated tetrahedron of the negative octahedral faces \(\alpha',\beta',\gamma',\delta'\) must have mutual distances \(\frac{\pi}{2}\).}

We shall show that this condition is also sufficient, so that the developability of the heptahedron depends solely on the nature of the tetrahedron \(\alpha'\beta'\gamma'\delta'\). To make this clear, we start from the construction of an arbitrary one-sided heptahedron. This construction can be carried out by taking the planes \(\alpha',\beta',\gamma',\delta',\varepsilon^\infty\) associated with the heptahedron as planes in general position, otherwise arbitrarily. As the intersections of the plane \(\varepsilon^\infty\) with the edges \((\alpha',\delta')\), \((\beta',\gamma')\), \((\beta',\delta')\), \((\gamma',\alpha')\), \((\gamma',\delta')\), \((\alpha',\beta')\) of the tetrahedron \(\alpha'\beta'\gamma'\delta'\), we then obtain the points \(X_-^\infty,X_+^\infty,Y_-^\infty,Y_+^\infty,Z_-^\infty,Z_+^\infty\), and finally the vertices \(X_-,X_+,Y_-,Y_+,Z_-,Z_+\) of the heptahedron as those points on the same edges which are harmonically separated from the first-named points by the tetrahedron \NFolio{7}{306}vertices. --- Furthermore the four planes \(\alpha',\beta',\gamma',\delta'\) divide space into \(8\) regions, bounded tetrahedra, and any fifth plane in general position penetrates, as the complete-quadrilateral division cut out on it shows, into \(7\) of these regions and not into the eighth. So too does the plane \(\varepsilon^\infty\); and one sees easily, for example from the special case in § 1, where \(\varepsilon^\infty\) is the plane at infinity and the heptahedron lies inside the finite tetrahedron \(\alpha'\beta'\gamma'\delta'\), that in every case the heptahedron is completely contained in that one of the \(8\) regions into which the plane \(\varepsilon^\infty\) does not enter.

If now the distances between the vertices of \(\alpha'\beta'\gamma'\delta'\) are equal to \(\frac{\pi}{2}\), then the \(8\) tetrahedra in question are regular and mutually congruent; the angles occurring in their faces are all right angles; the intersection line of two of the planes \(\alpha',\beta',\gamma',\delta'\) is perpendicular to the other two; and two points lying on it are harmonically separated by the vertices lying on it precisely when these vertices are the midpoints of the connecting segments of those points. Two such points are therefore mirror images of one another with respect to each of the two tetrahedron planes that do not pass through them, while with respect to the other two each is of course its own mirror image. Applying this to the point-pairs \(X_-X_-^\infty\), \(X_+X_+^\infty\), \(Y_-Y_-^\infty\), \(Y_+Y_+^\infty\), \(Z_-Z_-^\infty\), \(Z_+Z_+^\infty\), we see that the complete quadrilaterals contained in \(\alpha,\beta,\gamma,\delta,\xi,\eta,\zeta,\varepsilon^\infty\) and cut out by \(\alpha',\beta',\gamma',\delta'\) are interchanged with one another by reflection in these four planes. More precisely, each of the four planes \(\alpha,\beta,\gamma,\delta\) is the mirror image of each of the four planes \(\xi,\eta,\zeta,\varepsilon^\infty\) with respect to one of the four planes \(\alpha',\beta',\gamma',\delta'\). From all this it follows that the \(8\) complete quadrilaterals are congruent to one another, and therefore also the simple quadrilaterals and triangles which have the same notation after suppressing the index \(\infty\). Thus the heptahedron with faces (1.) is also facewise congruent to the division of \(\varepsilon^\infty\).

Accordingly we obtain the following general construction. Take four points \(A',B',C',D'\) at mutual distances \(\frac{\pi}{2}\), and take a plane \(\varepsilon'\) passing through none of them and otherwise entirely arbitrary. The planes \(\alpha'=B'C'D'\), \(\beta'=C'D'A'\), \(\gamma'=D'A'B'\), \(\delta'=A'B'C'\) divide space into \(8\) tetrahedra. Into one of these --- call it \(T\) --- the plane \(\varepsilon'\) does not enter. By repeated reflection of \(\varepsilon'\) in the planes \(\alpha',\beta',\gamma',\delta'\) there arise \(7\) further planes. The parts of these planes lying in \(T\) form a one-sided developable heptahedron for which \NFolio{7}{307}\(\varepsilon^\infty=\varepsilon'\); the development gives the complete-quadrilateral division which occurs both in \(\varepsilon'\) and in the heptahedron planes.

Of course, in each of the \(8\) tetrahedra formed by \(\alpha',\beta',\gamma',\delta'\) we obtain a developable heptahedron by collecting the parts of the plane \(\varepsilon\) and of its mirror images contained there. All these heptahedra pass into one another under the reflections, and the corresponding planes \(\varepsilon^\infty\) are the \(8\) planes from whose parts they are assembled.

In general, the reflections of an arbitrary point in the planes \(\alpha',\beta',\gamma',\delta'\) produce altogether \(8\) points distributed among the \(8\) tetrahedra formed by these planes. Again denote one of these tetrahedra by \(T\), and map the whole space eight-to-one onto \(T\) by assigning to each point that one of its mirror points which lies in \(T\). Then a straight line, since it is split by its intersections with \(\alpha',\beta',\gamma',\delta'\) into four segments, will have in \(T\) as image a closed circuit consisting of four segments. It is clear that this circuit describes the path of a light ray moving inside \(T\) and reflected at the boundary faces of \(T\). If a plane pencil of light rays is emitted from a point inside \(T\), then the rays, over their entire course, fill a surface which, as the image of a plane of space, represents a one-sided developable heptahedron. Furthermore, if \(F\) is any connected surface in space, its image \(\Phi\) in \(T\) is also connected, and the individual parts of \(\Phi\) are congruent or symmetric to the corresponding parts of \(F\). On the surface \(\Phi\), as in \(T\) generally, only even line-circuits are possible.

All these considerations apply, with only very slight modifications, also to the case of ordinary measurement. In particular it follows here as well that the developability of the heptahedron depends only on the associated negative octahedral planes. Of these, three must be mutually perpendicular and the fourth must fall to infinity. Thus take three mutually perpendicular planes \(\alpha',\beta',\gamma'\), and also a plane \(\varepsilon'\) which neither passes through their point of intersection nor is parallel to one of their intersection lines. If one collects all those parts of \(\varepsilon'\) and of the planes arising from \(\varepsilon'\) by (repeated) reflections in \(\alpha',\beta',\gamma'\) which fall in one and the same octant, then one has constructed, in the most general way, a developable one-sided heptahedron.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{8}{1906}{\texorpdfstring{On the Eulerian Polyhedron Relations}{On the Eulerian Polyhedron Relations}}
\PaperTitle{On the Eulerian Polyhedron Relations.}\SourceLine{Archiv der Mathematik und Physik (3) 11 (1906), 86--88}

\begin{center} \NFolio{8}{86}By Ernst Steinitz in Berlin. \end{center}

Between the numbers \(e, f\) and \(k\) of the vertices, faces and edges of a convex polyhedron there hold, besides the equation
\begin{equation} e+f=k+2, \end{equation}
also the inequalities valid for every polyhedron,
\begin{equation} e\leq \frac{2}{3}k,\qquad f\leq \frac{2}{3}k, \end{equation}
which, like that equation, were found by Euler. From the indicated relations Euler drew some simple conclusions, for example that there can be no polyhedron with 7 edges; on the other hand he did not examine whether the conditions for \(e, f\) and \(k\) are exhausted by (1) and (2). Since I have not found a remark on this elsewhere either, I give here a short proof that, in fact, if one adds only the further condition that \(e, f\) and \(k\) be integers, the relations (1) and (2) are not only necessary but also sufficient conditions for there to exist convex polyhedra with \(e\) vertices, \(f\) faces, and \(k\) edges.

We start from the consideration of a convex polyhedron which we assume has among its boundary faces at least \emph{one} triangle and among its vertices at least \emph{one} three-sided vertex. Let \(e'\), \(f'\), and \(k'\) be the numbers of vertices, faces, and edges of the polyhedron. We can then obtain a new polyhedron from this polyhedron by the following two processes:

First process: On the edges \(OA\), \(OB\), \(OC\), which go out from a three-sided vertex \(O\), we take points \(A'\), \(B'\), \(C'\), and cut the tetrahedron \(OA'B'C'\) off from the polyhedron. There then remains a convex polyhedron with \(e'+2\) vertices, \(f'+1\) faces, and \(k'+3\) edges, which has at least three three-sided vertices, namely \(A'\), \(B'\), \(C'\), and at least one triangle, namely \(A'B'C'\).

Second process: Let \(XYZ\) be a triangle of the original polyhedron; let \(\xi\), \(\eta\), \(\zeta\) be the unbounded polyhedral planes, distinct from \(XYZ\), which respectively pass also through the edges \(YZ\), \(ZX\), \(XY\). Within the region bounded by the plane \(XYZ\) and the planes \(\xi\), \(\eta\), \(\zeta\), into which one arrives, coming from the interior of the polyhedron, after crossing the triangular face \(XYZ\)\NFolio{8}{87} , we take a point \(U\). By adjoining to the original polyhedron the tetrahedron \(UXYZ\), there arises a new convex polyhedron with \(e'+1\) vertices, \(f'+2\) faces, and \(k'+3\) edges, which has the three-sided vertex \(U\) and the triangles \(YZU\), \(ZXU\), \(XYU\).

Since both processes give rise to polyhedra with triangles and three-sided vertices, one can repeat these processes arbitrarily often. If one applies the first process \(\alpha\) times and the second process \(\beta\) times, one obtains a polyhedron with \(e'+2\alpha+\beta\) vertices, \(f'+\alpha+2\beta\) faces, and \(k'+3\alpha+3\beta\) edges.

To prove our assertion, assume now that \(e, f, k\) are any three integers satisfying the relations (1) and (2). We then have to show that there exists a convex polyhedron with \(e\) vertices, \(f\) faces, and \(k\) edges. --- First, from (1) and (2) there follows
\begin{equation} e\geq \frac{1}{3}k+2, \qquad f\geq \frac{1}{3}k+2; \end{equation}
and these inequalities, if we put
\begin{equation} k=3q-r, \end{equation}
where \(q\) is an integer and \(r\) denotes one of the numbers 0, 1, 2, take the form
\[ e\geq q+2-\frac{1}{3}r, \qquad f\geq q+2-\frac{1}{3}r, \]
or also, since \(e, f, r\) are integers and \(0\leq \frac{1}{3}r<1\), the form
\[ e\geq q+2, \qquad f\geq q+2. \]

If, therefore, we put
\begin{equation} \alpha=e-q-2, \qquad \beta=f-q-2, \end{equation}
then \(\alpha\) and \(\beta\) are integers \(\geq 0\). From (5), (4), (1) there follows
\[ e=q+2+\alpha, \qquad f=q+2+\beta, \]
\[ 3q-r=k=e+f-2=2q+2+\alpha+\beta, \]
\[ q=(2+r)+\alpha+\beta, \]
hence
\begin{equation} \left\{ \begin{aligned} e&=(4+r)+2\alpha+\beta,\\ f&=(4+r)+\alpha+2\beta,\\ k&=(6+2r)+3\alpha+3\beta. \end{aligned} \right. \end{equation}

If there is now a convex polyhedron \(P\) with \(4+r\) vertices, \(4+r\) faces, and \(6+2r\) edges, which has both triangles and three-sided vertices, then, as the equations (6) show, we need only apply the first process \(\alpha\) times and the second process \(\beta\) times to it in order to \NFolio{8}{88}obtain a convex polyhedron with \(e\) vertices, \(f\) faces, and \(k\) edges. But such a polyhedron \(P\) does exist in fact, namely for \(r=0\) the triangular pyramid, for \(r=1\) the quadrangular pyramid, and for \(r=2\) the pentagonal pyramid. --- This completes the proof.

Addendum: By eliminating \(k\) by means of (1), the inequalities (2) can be put into the form
\begin{equation} 2f\geq e+4, \qquad 2e\geq f+4; \end{equation}
and conversely, from the inequalities (7), if one sets \(e+f-2=k\), one can derive the inequalities (2). The inequalities (7) are therefore necessary and sufficient conditions for two integers \(e\) and \(f\) to be able to be the numbers of vertices and faces of a convex polyhedron.

\begin{flushleft} Breslau, 1 September 1906. \end{flushleft}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{9}{1908}{\texorpdfstring{Contributions to Analysis Situs}{Contributions to Analysis Situs}}
\PaperTitle{Contributions to Analysis Situs}\SourceLine{Sitzungsberichte der Berliner Mathematischen Gesellschaft 7 (1908), 29--49}
\begin{center} By Ernst Steinitz. \end{center}

\section*{I.}

\NFolio{9}{29}Whereas Euclid starts from the \emph{general} concepts of \emph{line} and \emph{surface} and only then characterizes the \emph{straight line} and the \emph{plane} as \emph{special} lines and surfaces, in modern systems it is customary to introduce the straight line and the plane directly, indeed as fundamental concepts, and not to employ those general concepts at all in the axiomatic foundation. And there is a widespread inclination to declare any such use simply inadmissible. Yet precisely the many investigations undertaken in recent times into the foundations of geometry have made it increasingly clear that it does not seem possible to declare apodictically: \emph{this concept is a fundamental \NFolio{9}{30}concept, that one is not}, or: \emph{this proposition is an axiom, that one must be proved}; rather, one can set up different systems of fundamental concepts and axioms in such a way that a concept or proposition belongs among the fundamental concepts or axioms in one system but not in another. Thus one cannot reject in advance a system that operates with lines and surfaces as fundamental concepts. One must instead examine whether the statements made about these concepts in the form of axioms are free of contradiction. If that is the case, and if one is moreover inclined to concede agreement with intuition, then there is no further doubt about the admissibility of the system. Its value can be judged only by what it can accomplish.

There is in fact a geometrical discipline for which the use of the \emph{general concepts} of line and surface is a necessity from the outset: \emph{analysis situs}. For it the usual construction of geometry proves unsuitable, because even the most primitive facts, which appear entirely self-evident to someone who, unaccustomed to adhering to definitions, operates only with intuition, can be derived from the usual axioms only with great difficulty. One may think, for example, of Jordan's theorem. In fact even such outstanding mathematicians as Riemann have by no means hesitated to appeal to intuition in treating analysis situs. In more recent times many attempts have been made to avoid this by analytical treatment: the greatest difficulties are then evaded by assuming, for the defining functions, not merely continuity but at least the existence and continuity of the first derivatives. But anyone who has occupied himself with problems of analysis situs can scarcely escape the feeling that concepts foreign to the nature of the matter are being introduced in such a treatment. Nor do I know of any case in which an analytical treatment has been carried through consistently. In my opinion Riemann's procedure needs supplementation only inasmuch as Riemann tacitly operated with a group of axioms that neither he nor anyone before him had expressly postulated anywhere.

It is therefore certainly to be welcomed as an advance that the article on analysis situs in the Encyclopaedia of the Mathematical Sciences\footnote{Encyclopaedia, III AB 3. Analysis situs by M. Dehn and P. Heegaard.} presents a system of axioms sufficient for the construction of this discipline, at least in three-dimensional space. This naturally neither solves nor disposes of the important and difficult problems that analysis situs presents within ordinary geometry; but it makes it possible to pursue analysis situs as an independent discipline \emph{in full rigor} without having to await the resolution of those questions.

As fundamental concepts or elements in analysis situs we have first of all the point, the segment (by which one is to imagine a non-self-intersecting line joining two points), the (simply connected) surface piece, and the (simple, ball-like) space piece.\footnote{The remarks in this section serve only as an introduction. For that reason no strict separation of purely combinatorial and intuitive considerations has been attempted.} We shall \NFolio{9}{31}refer to these elements collectively as \emph{cells} and distinguish them as \emph{cells of dimensions 0, 1, 2, and 3}. They are followed by \emph{cells of dimension \(n\)}. A cell is to be conceived as a set of points, and in it we have to distinguish \emph{interior points} from points of the \emph{boundary}. The boundary of a cell of dimension \(n\) is a \emph{spherical \Example{53}manifold} of \(n-1\) dimensions, which can be built up in different ways from \((n-1)\)-dimensional cells. Two such cells suffice, in which case they have their entire boundary in common. --- The cell and the spherical manifold are the simplest representatives of \emph{manifolds with boundary} and of \emph{closed manifolds} (in themselves).

One reaches the general concept of \(n\)-\emph{dimensional manifolds} by conceiving them, in a manner to be defined more precisely, as built up from \(n\)-dimensional cells in the form of \emph{polyhedra}. The elements of the polyhedron are its \(n\)-dimensional cells, the \((n-1)\)-dimensional cells from which the boundaries of the \(n\)-dimensional ones are composed, the \((n-2)\)-dimensional cells that form the boundaries of the \((n-1)\)-dimensional ones, and so on, and finally the points that bound the segments or edges. Two elements \(a,b\) of different dimensions shall be called \emph{\Example{40}incident} if the one of lower dimension belongs to the boundary of the other; for equal dimensions, incidence shall mean identity. The symbol \((a,b)\) shall be set equal to 1 or 0 according as \(a\) and \(b\) are incident or not.

Not every construction from cells counts here as a polyhedron and hence as a manifold. The conception that it should be possible to construct an \(n\)-dimensional manifold in such a way that any given interior point of it becomes an interior point of a cell leads to a law that we shall call the \emph{first law of duality}. It reads:

\emph{For every closed \(n\)-dimensional polyhedron \(\mathfrak{P}\) there exists a} reciprocal polyhedron \(\mathfrak{P}'\) such that the \(k\)-dimensional cells of \(\mathfrak{P}\) correspond one-to-one to the \((n-k)\)-dimensional cells of \(\mathfrak{P}'\), and incident cells again correspond to incident cells.\footnote{A second law of duality, probably first proved by Poincaré, states that reciprocal polyhedra always represent \Example{36}homeomorphic manifolds.}

In a closed manifold \(\mathfrak{M}^{(n)}\)\footnote{A superscript placed in parentheses always denotes the dimension here and in what follows.} every \((n-1)\)-dimensional cell lies on the boundaries of two cells; in a manifold with boundary it lies on the boundaries of two or one \(n\)-dimensional cells. The \((n-1)\)-dimensional cells of the second kind, together with the lower-dimensional cells incident with them, are called \emph{boundary cells}; they form the \emph{boundary} of \(\mathfrak{M}^{(n)}\). This boundary consists of one or more closed manifolds \(\mathfrak{M}^{(n-1)}\).

One of the most important problems of analysis situs is to enumerate the different types of manifolds of dimension \(n\). One usually defines: Two manifolds are called \emph{homeomorphic} (equivalent), or \emph{of the same type}, if they can be mapped one-to-one and continuously onto one another. If, however, one starts from the purely combinatorial conception of polyhedral manifolds as systems determined by the incidences existing among their elements, then the introduction of the concept of continuity must naturally be avoided. The definition of homeomorphism must therefore be framed differently. This is done \NFolio{9}{32}by Dehn--Heegaard by means of the concept of an ``\emph{internal transformation},'' or, as we may also say, a ``\emph{division of a cell}.'' A segment \(s^{(1)}=a^{(0)}b^{(0)}\) is ``divided'' into two segments \(a^{(0)}c^{(0)}\) and \(c^{(0)}b^{(0)}\) by introducing an interior point \(c^{(0)}\). To arrive at the division of an \(n\)-dimensional cell \(a^{(n)}\;(n>1)\), one must first assume an \((n-2)\)-dimensional spherical manifold \(\mathfrak K_{n-2}\) (a pair of points when \(n=2\)) whose elements are incident with \(a^{(n)}\). The boundary of \(a^{(n)}\) is divided by \(\mathfrak K_{n-2}\) into two parts \(\mathfrak Z'_{n-1}\) and \(\mathfrak Z''_{n-1}\). By introducing a new \((n-1)\)-dimensional cell \(c^{(n-1)}\), the cell \(a^{(n)}\) is now ``divided'' into two cells \(a_1^{(n)}\) and \(a_2^{(n)}\), one bounded by \(\mathfrak Z'_{n-1}\) and \(c^{(n-1)}\), the other by \(\mathfrak Z''_{n-1}\) and \(c^{(n-1)}\). If we now have two polyhedra \(\mathfrak P_1\) and \(\mathfrak P_2\), then both represent homeomorphic manifolds: first, if they are isomorphic, i.e. if a one-to-one relation between their elements of the same dimension is possible in which incident elements again correspond to incident elements; second, if they can be transformed into isomorphic polyhedra by internal transformations. This is Dehn--Heegaard's definition of homeomorphism; that it agrees with our intuition must be accepted as an axiom.\footnote{The decomposition axioms (loc. cit., pp. 168/169) are at issue here. The axioms listed under a), by which the stated conditions for homeomorphism are characterized as sufficient, will doubtless be recognized by everyone without further ado as conforming to intuition. The formulation of axiom b), however, from which the necessity of the conditions would follow, seems to me bold --- especially when one passes to higher dimensions, but even already in the three-dimensional domain. Its consistency is naturally not enough. I have not yet been able to convince myself whether one might not nevertheless be compelled, for \(n\ge3\), to base the concept of homeomorphism on a more general division of cells. I shall return on another occasion to this point, which requires a more detailed discussion.}

For the most important questions of analysis situs, the polyhedral representation is merely a means to an end. We shall be interested chiefly in properties belonging to the type as such, hence independent of the particular polyhedral representation, and therefore unchanged under internal transformations; for this reason they are also called \emph{invariants}. Our aim will be to establish for manifolds of \(n\) dimensions a \emph{complete system of invariants}, i.e. a system of such a character that agreement of two manifolds in the invariants of the system is necessary and sufficient for homeomorphism. The three invariants that already occur for two-dimensional manifolds are: the \emph{\Example{11}characteristic}, the \emph{number of boundaries}, and the \emph{behavior of the indicatrix}.

The characteristic \(C\), the familiar number \(e+f-k\) of ordinary polyhedron theory, can be defined for (polyhedral) manifolds of arbitrary dimension by the equation
\[C=\sum_a(-1)^{[a]}, \tag{1}\]
where the sum extends over all elements \(a\) of the manifold \(\mathfrak M\) under consideration and the symbol \([a]\) denotes the dimension of \(a\). By the usual Euler theorem, \(C\) is equal to 2 for spherical manifolds of second \NFolio{9}{33}dimension, and the familiar generalization to spherical manifolds of dimension \(n\) states that \(C\) is equal to 2 or 0 according as \(n\) is even or odd. If, therefore, one has an arbitrary \(\mathfrak M^{(n)}\), and if \(a\) is any element of it, then the sum \(\sum_b(-1)^{[b]}\), extended over the elements \(b\) of the boundary of \(a\), is equal to \(1-(-1)^{[a]}\). If we extend the sum also over the element \(a\) itself, then \((-1)^{[a]}\) is added, and we obtain \(\sum_b(-1)^{[b]}=1\). With the aid of the symbol \((a,b)\) (see p. 31), we can give this equation the form
\[\sum_b(a,b)\cdot(-1)^{[b]}=1 \qquad([b]\le[a]) \tag{2}\]
where the sum extends over all elements \(b\) of \(\mathfrak M^{(n)}\) that satisfy the condition \([b]\le[a]\). Multiplying (2) by \((-1)^{[a]}\) gives
\[ \sum_{a,b}(a,b)\cdot(-1)^{[a]+[b]}=\sum_a(-1)^{[a]}, \qquad([b]\le[a]) \]
and hence, by (1),
\[C=\sum_{a,b}(a,b)\cdot(-1)^{[a]+[b]}. \qquad([b]\le[a]) \tag{3}\]
Here the sum extends over all pairs of elements \(a,b\), where the case \(a\) \(=b\) is also allowed, but no distinction is made between \(a,b\) and \(b,a\). Equation (3) holds for every manifold \(\mathfrak M^{(n)}\). If \(\mathfrak M^{(n)}\) is closed, the first law of duality immediately gives an equation analogous to (2),
\[ \sum_a(a,b)\cdot(-1)^{n-[a]}=1. \qquad([a]\ge[b]) \]
If, after multiplying this equation, valid for every element \(b\) of \(\mathfrak M^{(n)}\), by \((-1)^{[b]}\), we sum over \(b\), then after a simple rearrangement we obtain
\[ (-1)^n\cdot\sum_{a,b}(a,b)\cdot(-1)^{[a]+[b]} =\sum_b(-1)^{[b]}=C. \qquad([a]\ge[b]) \]
Comparison with (3) gives
\[ C=(-1)^n\cdot C, \]
and hence \(C=0\) for odd \(n\). That is, \emph{every closed manifold of odd dimension has characteristic 0}, a theorem probably first proved by Poincaré for \(n=3\), and by Dehn--Heegaard in general. --- If \(\alpha_{pq}\) denotes the number of incidences of one element of dimension \(p\) with one of dimension \(q\), where \(\alpha_{kk}=\alpha_k\) becomes the number of elements of dimension \(k\), then equations (1) and (3) can be written in the form
\[C=\sum_p(-1)^p\alpha_p =\sum_{pq}(-1)^{p+q}\alpha_{pq}. \qquad(q\le p) \tag{4}\]
Thus spherical manifolds of odd dimension are in no way distinguished by their characteristic from other closed manifolds. For manifolds of even dimension the situation is \NFolio{9}{34}different, yet here too, when the dimension is \(\ge4\), there are nonspherical manifolds with characteristic 2. For \(n=2\), on the other hand, characteristic 2 belongs exclusively to spherical manifolds; all others, whether closed or with boundary, have a characteristic \(<2\). On this rests the dominant position of Euler's theorem in the theory of ordinary polyhedra.

In considering the concept of the indicatrix, one must first consider the cell. At every cell two indicatrices can be distinguished. For a segment, \emph{indicatrix} is equivalent to \emph{sense of direction}; for a surface cell, to \emph{sense of rotation}. We may also say: we assign a definite indicatrix to the surface cell by assigning a definite indicatrix to each of its boundary segments, in such a way that a point at which two segments meet appears as the terminal point of one and the initial point of the other. Likewise, we assign a definite indicatrix to a three-dimensional cell by assigning a definite indicatrix to each of the bounding surface cells, subject to the (Möbius edge) law: Every edge \(s^{(1)}=a^{(0)}b^{(0)}\) receives, in the indicatrix of one of the surface cells bounded by it, the direction (indicatrix) \(a^{(0)}b^{(0)}\), and in the indicatrix of the other the direction \(b^{(0)}a^{(0)}\). In the same way the indicatrix can be defined for cells of higher dimension, since the Möbius law plainly admits of generalization. It will now also be clear how the continuation of an indicatrix given for a cell \(a^{(n)}\) of a manifold \(\mathfrak M^{(n)}\) is to be understood along a path starting from \(a^{(n)}\) and proceeding from cell to neighboring cell. If we traverse a closed path, the indicatrix at the end may agree with that at the beginning, or the two may be opposite. If every closed path leads back to the initial indicatrix, then we can distinguish two indicatrices for the whole manifold \(\mathfrak M^{(n)}\). Otherwise we have a manifold \(\mathfrak M^{(n)}\) with a reversible indicatrix; the two indicatrices pass into one another like the different branches of an analytic function.\footnote{No \emph{branch elements} occur, however. If we wish to maintain the comparison at this point, we must not consider functions on the sphere, but certain functions on Riemann surfaces of higher genus.} With respect to the behavior of the indicatrix, then, two different kinds of manifold must be distinguished.

The theory of the \emph{homeomorphism of two-dimensional manifolds} culminates in the proof of the theorem that for these the characteristic, the number of boundaries, and the behavior of the indicatrix form the \emph{complete} system of invariants. For higher-dimensional manifolds this is no longer the case. Riemann and Betti already undertook to seek further invariants. Poincaré, who continued work in this direction, added to the ``\emph{Betti numbers}'' (which do not have quite the same meaning for him as for Betti) other invariants under the name \emph{torsion coefficients}, without thereby completing the theory of homeomorphism even for three-dimensional manifolds.

These investigations, which lead to the purely arithmetical theory of elementary divisors and can be settled comparatively simply by means of it, will not be pursued here.

\section*{II.}

\NFolio{9}{35}Instead, one point shall be discussed in detail which connects with the preceding considerations concerning the indicatrix.

For \emph{surfaces in our space} we easily recognize that the \emph{one-sided} ones have a \emph{reversible}, the \emph{two-sided} ones a \emph{nonreversible indicatrix}. Imagine that we walk on the surface and, for every cell we pass, assign the indicatrix corresponding to a counterclockwise rotation; then it is easy to see, first, that the edge law is satisfied, and second, that after traversing a closed path the side is preserved or changed together with the indicatrix.

The decisive point in this consideration is the possibility of distinguishing between a counterclockwise and a clockwise rotation. This possibility expresses the fact that the indicatrix of our space is not reversible. \emph{Thus in our deduction we make use of a property of our space that does not belong to all manifolds, not even to all three-dimensional ones.}

Failure to observe this circumstance has become the source of an error that runs through almost the entire literature. Again and again one encounters the assertion that ``side'' expresses not a relation of a manifold \(\mathfrak M^{(n-1)}\) to a manifold \(\mathfrak M^{(n)}\) containing it, but an intrinsic property of \(\mathfrak M^{(n-1)}\). Evidently the matter is conceived as though the concept of the \emph{indicatrix} furnished the exact formulation of the concept of \emph{side}, for which the customary definition by means of the normal is indeed inadequate. To my knowledge, the erroneous nature of this view was recognized only by Dyck. In a paper published in 1888 it is said (Math. Ann. vol. 32, p. 474), with reference to \emph{one-sidedness} and \emph{two-sidedness}: ``\emph{This latter property is, however,} --- as I intend to explain on another occasion --- \emph{only a property of the position of surfaces in our three-dimensional space, and it may be lost if we disregard this position.}''

Dyck did not return to this point, however, and his remark was evidently not correctly understood, since no one took account of it although his work was well known. I myself became aware of the error some years ago in investigations of a special one-sided polyhedron,\footnote{Crelle's Journal, vol. 130, p. 281 ff.} namely in the following example. Let \(x_k\;(k=0,\ldots n)\) denote the homogeneous point coordinates in projective space \(\mathfrak R^{(n)}\). Then the equation \(\sum x_k=0\) represents a linear manifold \(\mathfrak M^{(n-1)}\)---call it \(\mathfrak A\)---which is one-sided in \(\mathfrak R^{(n)}\). If the transformation \(y_k=|x_k|\;(k=0,\ldots n)\), where the bars denote absolute value, is applied to \(\mathfrak A\), then \(\mathfrak A\) passes into a homeomorphic manifold \(\mathfrak B\). (The relation between \(\mathfrak A\) and \(\mathfrak B\) is collinear in the individual parts into which \(\mathfrak A\) is cut by the linear manifolds \(x_k=0\), and, if we choose the manifold \(\mathfrak M^{(n-1)}\;\sum x_k^2=0\) as the fundamental manifold of a projective determination of measure, even congruent.) For \(n=3\), \(\mathfrak B\) becomes the one-sided heptahedron (indeed, if the coordinate tetrahedron is taken regular and \(\mathfrak A\) as the infinitely distant plane, the special heptahedron that forms the starting \NFolio{9}{36}point). In contrast, \(\mathfrak B\) is two-sided for every even \(n\). The fact that \emph{of the two homeomorphic manifolds \(\mathfrak A,\mathfrak B\), one is then one-sided and the other two-sided} may at first seem strange, but appears quite trivial when one observes that the same phenomenon already occurs with lines on surfaces in our space. For suppose that in our space we have a one-sided surface \(\mathfrak F\), and on it a closed line \(l\) along which the side of \(\mathfrak F\) is reversed; then \(l\) is also one-sided within \(\mathfrak F\), i.e. if one proceeds in the surface \(\mathfrak F\) along one bank of \(l\), one arrives after one circuit at the other bank. But the line \(l\) is homeomorphic to other closed lines of \(\mathfrak F\) that may also be two-sided (in \(\mathfrak F\)). Furthermore, one can pass two-sided, for example spherical, surfaces through \(l\); on these, \(l\) is two-sided. Thus the straight line of projective geometry is likewise \emph{one-sided} in the plane and \emph{two-sided} on the hyperboloid. In a word, \emph{the line is not in itself one-sided or two-sided; it is so only in its relation to the surface. The same phenomenon now confronts us with manifolds of every dimension whatever.}

Naturally, one must first have a \emph{definition of the concept of side}. Such a definition is obtained very easily if one starts from the polyhedral construction of manifolds. To keep a definite case before us, let us take a surface \(\mathfrak M^{(2)}\) within a manifold \(\mathfrak M^{(3)}\). Two \emph{three-dimensional} cells \(a^{(3)}\) and \(b^{(3)}\) then adjoin a \emph{surface cell} \(c^{(2)}\) of \(\mathfrak M^{(2)}\), and with respect to the cell \(c^{(2)}\) we may initially speak of an \(a^{(3)}\)-\emph{side} and a \(b^{(3)}\)-\emph{side}. Let \(c_1^{(2)}\) now be a surface cell of \(\mathfrak M^{(2)}\) adjacent to \(c^{(2)}\), reached from \(c^{(2)}\) by crossing the edge \(s^{(1)}\); then two three-dimensional cells \(a_1^{(3)},b_1^{(3)}\) again adjoin \(c_1^{(2)}\). The three-dimensional cells containing the edge \(s^{(1)}\) form a cycle \(\mathfrak K\), which is separated by the surface cells \(c^{(2)},c_1^{(2)}\) into two groups \(\mathfrak A\) and \(\mathfrak B\), in such a way that, if leaving the cycle \(\mathfrak K\) and crossing the cells \(c^{(2)}\) and \(c_1^{(2)}\) are not permitted, one cannot pass from \(\mathfrak A\) to \(\mathfrak B\). Of the three-dimensional cells \(a^{(3)},b^{(3)}\), one belongs to \(\mathfrak A\) and the other to \(\mathfrak B\); the same holds for \(a_1^{(3)}\) and \(b_1^{(3)}\). The two groups \(\mathfrak A\) and \(\mathfrak B\) represent ``\emph{the two sides of \(\mathfrak M^{(2)}\) at the place} (edge) \(s^{(1)}\).'' Suppose, for instance, that \(a^{(3)}\) and \(a_1^{(3)}\) belong to \(\mathfrak A\), while \(b^{(3)}\) and \(b_1^{(3)}\) belong to \(\mathfrak B\). We then say: ``\emph{From the \(a^{(3)}\)-side (respectively, \(b^{(3)}\)-side) of \(c^{(2)}\), after crossing the edge \(s^{(1)}\), one passes to the \(a_1^{(3)}\)-side (respectively, \(b_1^{(3)}\)-side) of \(c_1^{(2)}\).}'' By these conventions, which can easily be framed in complete generality, the concept of ``side'' (``continuation of the side'') is defined in a manner that plainly corresponds perfectly to the ideas ordinarily associated with this concept.

One also arrives very easily at the following theorem, which gives the \emph{relations between side and indicatrix} for a manifold \(\mathfrak M^{(n)}\) and a manifold \(\mathfrak M^{(n-1)}\) lying in it. With respect to a closed line \(l\) of \(\mathfrak M^{(n-1)}\), we may ask: first, about the behavior of the side of \(\mathfrak M^{(n-1)}\); second, about the behavior of the indicatrix of \(\mathfrak M^{(n-1)}\); and third (since the line \(l\) also runs within \(\mathfrak M^{(n)}\)), about the behavior of the indicatrix of \(\mathfrak M^{(n)}\). It follows that:

\emph{If, on traversing the line \(l\), both the indicatrix of \(\mathfrak M^{(n-1)}\) and that of \(\mathfrak M^{(n)}\) are preserved, then \(l\) leads back to the initial side. The same occurs when both indicatrices are reversed. If, however, one of \NFolio{9}{37}the two indicatrices is preserved and the other is reversed, then after traversing \(l\) one arrives at the opposite side of \(\mathfrak M^{(n-1)}\).}\footnote{The remark on p. 283, line 13, of my paper cited above refers to this theorem.}

These considerations suggest a number of further questions, some of which will be discussed here. Thus, once ``\emph{side}'' has been recognized as \emph{a relation between a manifold \(\mathfrak M^{(n-1)}\) and a manifold \(\mathfrak M^{(n)}\)}, it is natural to seek analogous relations between manifolds whose difference in dimension is \(>1\). Such relations do indeed exist. If, for example, we have a line in a manifold \(\mathfrak M^{(3)}\), we can \emph{circle} it at every point in either of two senses; and once we have chosen a definite sense, we can continue it continuously along the line. If the line is closed, the question arises \emph{whether, after the circuit has been completed, the sense of circling agrees with the original one or not.} What holds for a line within a manifold \(\mathfrak M^{(3)}\) holds in general for a manifold \(\mathfrak M^{(n-2)}\) within a manifold \(\mathfrak M^{(n)}\): at every point we can circle \(\mathfrak M^{(n-2)}\) in either of two senses. This corresponds to the fact that the \(n\)-dimensional cells incident with an \((n-2)\)-dimensional cell of \(\mathfrak M^{(n-2)}\) form a cycle. Plainly, we have here a phenomenon entirely similar to that of the \Example{38}indicatrix of a surface cell, except that the latter is determined by a cycle of elements of \emph{lower} dimension, whereas in considering \(\mathfrak M^{(n-2)}\) within \(\mathfrak M^{(n)}\), the cycle is formed from elements of \emph{higher} dimension. Accordingly, we contrast the concept of indicatrix used hitherto, for which we shall occasionally use the designation ``\emph{lower indicatrix},'' with the concept of an ``\emph{upper indicatrix}.'' We shall further call the indicatrix encountered for the \(n\)-dimensional cell an \emph{\(n\)-dimensional (lower) indicatrix}, and use the corresponding terminology for the upper indicatrix. At every point of a manifold \(\mathfrak M^{(n-k)}\) lying within a manifold \(\mathfrak M^{(n)}\), we can then distinguish (with respect to \(\mathfrak M^{(n)}\)) \emph{two opposite upper indicatrices of dimension \(k\)}. The concept of \emph{side} now falls under the concept of \emph{upper indicatrix}: \emph{side \(=\) upper indicatrix of the first dimension}. As a generalization of our theorem above, for a manifold \(\mathfrak M^{(n-k)}\) lying within a manifold \(\mathfrak M^{(n)}\), it now follows easily that: \emph{After a closed line \(l\) lying in \(\mathfrak M^{(n-k)}\) has been traversed, the upper indicatrix of \(\mathfrak M^{(n-k)}\) (with respect to \(\mathfrak M^{(n)}\)) is preserved or reversed according as, during this circuit, the (lower) indicatrices of \(\mathfrak M^{(n-k)}\) and \(\mathfrak M^{(n)}\) exhibit the same or different behavior.}

\section*{III.}

To supplement our preceding considerations, let us set out here \emph{those properties of polyhedral manifolds} \emph{which suffice for an abstract foundation of the theorems stated last:}

1. \emph{A polyhedral manifold is a finite system of elements.}

2. \emph{To every element \(a\) there is assigned a \emph{dimension} \([a]\); it is equal to one of the numbers \(0,1,\ldots n\).}

\NFolio{9}{38}3. \emph{Two elements \(a,b\) are called either incident} (in symbols, \((a,b)=1\) or \((b,a)=1\)) \emph{or not incident} (\((a,b)=0\) or \((b,a)=0\)).

4. \emph{If \([a]=[b]\), then \((a,b)=1\) if and only if \(a=b\); if \((a,b)=1,(b,c)=1,[a]\ge[b]\ge[c]\), then \((a,c)=1\).}

5. \emph{Every element of the first dimension (segment) is incident with two elements of dimension 0 (vertices), and every element of dimension \(n-1\) is incident with one or two elements of dimension \(n\).}

To this is appended the definition of the \emph{boundary elements} given on p. 31.

6. \emph{If \((a,b)=1,[a]=[b]+2\), there are exactly two elements \(x\) satisfying the conditions \([x]=[b]+1,(a,x)=1,(b,x)=1\).}

By a \emph{path} we mean an ordered sequence of elements \(a_1,a_2,\ldots a_p\) such that \((a_1,a_2)=1,(a_2,a_3)=1,\ldots(a_{p-1},a_p)=1\). If \(\mathfrak S\) denotes a subsystem of \(\mathfrak M^{(n)}\), or the entire system itself, then \(\mathfrak S\) is called \emph{connected} if, for every two elements \(a,b\), a path can always be found with \(a\) as its initial element and \(b\) as its terminal element. The following conditions are then appended to those already stated:

7. \emph{\(\mathfrak M^{(n)}\) is a connected system.}

8. \emph{If \([a]\ge2\)} (respectively, \([b]\le n-2\)), \emph{there exist elements} (i.e. at least one element exists) \(x\) \emph{satisfying the conditions \([x]<a,(a,x)=1\)} (respectively, \([x]>b,(b,x)=1\)),\Sic{9-3} \emph{and these elements form a connected system.}

In the case \(n=2\), the statements made under 1 through 8 constitute a \emph{complete} system of fundamental concepts and axioms. If \(n>2\), condition 8 is followed first by the following:

9. \emph{If \((a,b)=1,[a]\ge[b]+3\), there exist elements \(x\) satisfying the conditions \((a,x)=1,(b,x)=1,[a]>[x]>[b]\); these form a connected system.}\footnote{It is now easy also to state \emph{in full} the properties to be assumed for \(\mathfrak M^{(3)}\). Formally, the simplest way to do this is to add the following to the preceding conditions: In the case \([a]=3\), let \(\displaystyle\sum_b(a,b)\cdot(-1)^{[b]}=1\); in the case \([a]=0\), let \(\displaystyle\sum(a,b)\cdot(-1)^{[b]}=0\) or \(=-1\), according as \(a\) is or is not a boundary element.}

We now introduce several further designations. A path \(a_1,a_2,\ldots a_p\) in which the last element \(a_p\) coincides with the first \(a_1\) shall also be allowed to count as a \emph{closed path}. Then \(p-1\) is the number of its elements, and we do not distinguish the path from those obtained from it by cyclic permutation. --- If two elements \(a_{k-1}\) and \(a_{k+1}\) of a closed path \(w\) are incident with one another, omission of the element \(a_k\) gives a new closed path \(w'\); \(w\) and \(w'\) are called \emph{neighboring paths}. We designate the (single or repeated) passage from a path to a neighboring one as a \emph{continuous variation of the path}; paths obtained from one another by continuous variation are also called \emph{homotopic}. A single element shall also be allowed to be regarded as a closed path. All closed paths that can be contracted to a single element (these include, for example, all those consisting of two or three \NFolio{9}{39}elements), are mutually homotopic (as follows from 7.). We say: they are \emph{homotopic} to 0.

A system of elements of \(\mathfrak M^{(n)}\) shall be called an \emph{incidence group} if it consists either of only a single element or of several elements all incident with one another. An incidence group can contain at most \(n+1\) elements; it is called \emph{total} if it contains this many, and \emph{partial} otherwise. Two total incidence groups shall be called \emph{neighboring} if they have \(n\) elements in common, and thus differ in only one. We call a system \(\sigma\) of total incidence groups \emph{connected} if, starting from any incidence group belonging to it and proceeding always to neighboring groups (within \(\sigma\)), one can reach every other group of \(\sigma\). The total incidence groups containing a given partial one always form a connected system, as can be inferred from conditions 1 through 9.

We now come to the \emph{indicatrix}. According to the preceding explanations, we would assign a definite indicatrix to an element \(a^{(n)}\) by choosing an element \(a^{(n-1)}\) incident with \(a^{(n)}\) and giving it a definite indicatrix. This is done in turn by choosing an element \(a^{(n-2)}\) incident with \(a^{(n-1)}\), and so on. Finally, we descend in this way to a ``segment'' \(a^{(1)}\), whose indicatrix is then determined by specifying one of its vertices \(a^{(0)}\), namely the one (as we shall stipulate once and for all) that is to count as the initial point. Thus the indicatrix of \(a^{(n)}\) would be determined by a total incidence group containing \(a^{(n)}\). But the possibility of distinguishing, in accordance with the principle stated earlier, two indicatrices of \(a^{(n)}\) \emph{cannot} (when \(n\ge3\)) \emph{be derived from the data 1. through 9.}, but must be formulated as a further property to be assumed in the definition of manifolds. Adding the dual property at the same time, we state the new condition as follows:

10. \emph{The total incidence groups containing a given element \(a^{(n)}\), respectively \(a^{(0)}\), fall into two classes such that every two neighboring groups belong to different classes.}

Now let \(a\) be an element of \(\mathfrak M^{(n)}\) whose dimension is \(>0\) and \(<n\). Associated with \(a\) are two systems \(a_u\) and \(a_o\) of partial incidence groups, defined as follows: \(a_u\) (respectively, \(a_o\)) consists of those incidence groups of \([a]+1\) (respectively, \(n-[a]+1\)) elements that contain the element \(a\) and, besides it, only elements whose dimension is \(<[a]\) (respectively, \(>[a]\)). It follows easily from 10 that each of the systems \(a_u\) and \(a_o\) also falls into two classes \(a'_u\) and \(a''_u\) (respectively, \(a'_o\) and \(a''_o\)), such that neighboring groups, i.e. groups differing in only one element, belong to different classes.\footnote{In the case where \([a]=n-1\) and \(a\) is a boundary element, \(a_o\) admittedly consists of only a single group; nevertheless it is advisable, in this case too, to count two classes \(a'_o\) and \(a''_o\), one of which is of course empty. Similar conventions are to be observed in what follows.}

We call \(a'_u\) and \(a''_u\) \emph{the two lower indicatrices}, and \(a'_o\) and \(a''_o\) \emph{the two upper indicatrices of the element \(a\)}. Every total incidence group containing \(a\) ``belongs'' to one of the indicatrices \(a'_u,a''_u\), insofar as, after those of its elements whose dimension is \(>[a]\) are omitted, an incidence group belonging to \(a'_u\) or \(a''_u\) remains. The analogous statement holds for \(a'_o\) and \(a''_o\). --- As a further consequence \NFolio{9}{40}of the preceding assumptions, it follows quite generally that the total incidence groups containing a given partial one fall into two classes such that neighboring groups belong to different classes.

If the partial incidence group consists of a single element \(a\), we also designate the two classes as \emph{``the two indicatrices of the manifold \(\mathfrak M^{(n)}\) at the place \(a\).''} --- As one sees at once, in the case \([a]=n\), respectively \([a]=0\), the two indicatrices of \(\mathfrak M^{(n)}\) at the place \(a\) agree with the two lower, respectively upper, indicatrices of the element \(a\); in the case \(n>[a]>0\), those total incidence groups belonging (simultaneously) to \(a'_u\) and \(a'_o\), or to \(a''_u\) and \(a''_o\), represent the one indicatrix of \(\mathfrak M^{(n)}\) at the place \(a\), and those belonging to \(a'_u\) and \(a''_o\), or to \(a''_u\) and \(a'_o\), represent the other.

Let \(a\) and \(b\) now be any two incident elements; let \(a',a''\), respectively \(b',b''\), be the two indicatrices of \(\mathfrak M^{(n)}\) at the place \(a\), respectively \(b\); and finally let \(c'\) and \(c''\) be the two classes into which the system of total incidence groups of \(\mathfrak M^{(n)}\) containing both \(a\) and \(b\) falls. All the groups of the class \(c'\) then belong to one and the same indicatrix of \(a\), and likewise all belong to one and the same indicatrix of \(b\). Suppose that they belong to the indicatrices \(a'\) and \(b'\); then \(c'\) (respectively, \(c''\)) consists of those total incidence groups belonging both to \(a'\) and to \(b'\) (respectively, both to \(a''\) and to \(b''\)). We say: the path from \(a\) to \(b\) carries the indicatrix \(a'\) into \(b'\), and the indicatrix \(a''\) into \(b''\). This defines the \emph{continuation of the indicatrix}. --- The designations introduced are justified by the easily proved theorem: \emph{If the indicatrix is reversed} (respectively, is not reversed) \emph{on the closed path \(w\), then the same holds for all paths obtained from \(w\) by continuous variation.}

If all total incidence groups of \(\mathfrak M^{(n)}\) can be divided into two classes such that neighboring groups always belong to different classes, then we have a manifold \(\mathfrak M^{(n)}\) with a \emph{nonreversible indicatrix}. Otherwise, there are paths on which the indicatrix is reversed. In this case we may regard the indicatrices \(a',a''\) which \(a\)\Sic{9-4} possesses at the different places \(a\) as \emph{elements of a new manifold} \(\mathfrak M_1^{(n)}\), by stipulating that in general \([a']=[a'']=[a]\), and that \((a',b')=1\) if and only if \((a,b)=1\) and, in addition, the path leading from \(a\) to \(b\) carries the indicatrix \(a'\) into the indicatrix \(b'\). The manifold \(\mathfrak M_1^{(n)}\) always has a nonreversible indicatrix, and its characteristic is twice that of \(\mathfrak M^{(n)}\). --- This doubling process becomes important because, when applied to two homeomorphic manifolds \(\mathfrak M^{(n)},\mathfrak P^{(n)}\), it always again yields two homeomorphic manifolds \(\mathfrak M_1^{(n)},\mathfrak P_1^{(n)}\), so that every type with a reversible indicatrix corresponds to one with a nonreversible indicatrix.\footnote{The proof of this last assertion cannot, of course, when \(n>2\), be based on properties 1 through 10, since even the definition of homeomorphism rests on further properties. Apart from this, one naturally encounters in the proof no difficulties beyond those that stand in the way of defining homeomorphism. Cf. p. 32 n. That, if \(\mathfrak M^{(n)}\) and \(\mathfrak P^{(n)}\) can be derived from one another by the Dehn--Heegaard internal transformations, the same holds for \(\mathfrak M_1^{(n)}\) and \(\mathfrak P_1^{(n)}\), is easy to see.} For closed surfaces (\(\mathfrak M^{(2)}\)), this correspondence is one-to-one\NFolio{9}{41}, since here the different types are completely distinguished by the characteristic, which assumes all values \(\le1\) for the types with reversible indicatrix and all even values \(\le2\) for the others, hence twice the former values.

Let \(\mathfrak M^{(\nu)}\) (\(\nu=n-k,\ 0<k<n\)) be a manifold lying in \(\mathfrak M^{(n)}\); that is, let \(\mathfrak M^{(\nu)}\) be a subsystem of \(\mathfrak M^{(n)}\), consisting of elements of dimensions 0 through \(\nu\), which satisfy conditions 1 through 10 when \(n\) therein is replaced by \(\nu\), and \(\mathfrak M^{(n)}\) by \(\mathfrak M^{(\nu)}\).\footnote{According to the explanation above, \(\mathfrak M^{(\nu)}\) would have no singularities in \(\mathfrak M^{(n)}\). This assumption is unnecessary for what follows and is made only for greater intuitiveness. In general, one may regard \(\mathfrak M^{(\nu)}\) as the image of a manifold \(\mathfrak P^{(\nu)}\) (whose elements are distinct from those of \(\mathfrak M^{(n)}\)) mapped onto \(\mathfrak M^{(n)}\), subject to the following rules (cf. Encyclopaedia III AB 3, no. 6): To every element of \(\mathfrak P^{(\nu)}\) there corresponds an element of the same dimension of \(\mathfrak M^{(n)}\); incident elements of \(\mathfrak P^{(\nu)}\) correspond to incident elements of \(\mathfrak M^{(n)}\); two distinct elements of \(\mathfrak P^{(\nu)}\) that are incident with the same \(\nu\)-dimensional element correspond to distinct elements of \(\mathfrak M^{(n)}\).} Further, let \(w\) be a closed path consisting of elements of \(\mathfrak M^{(\nu)}\), and let \(a\) and \(b\) be two successive elements of \(w\). At the place \(a\), the manifold \(\mathfrak M^{(n)}\) has two indicatrices \(a',a''\), and likewise \(\mathfrak M^{(\nu)}\) has two indicatrices \(a'_1,a''_1\). Let \(\mathfrak A\) denote the system of those total incidence groups that contain both the element \(a\) and an incidence group that is total with respect to \(\mathfrak M^{(\nu)}\). Then \(\mathfrak A\) falls into four classes: \(a'a'_1,a'a''_1,a''a'_1,a''a''_1\), defined as follows: an incidence group from \(\mathfrak A\) is counted in the class \(a'a'_1\) if it belongs to the indicatrix \(a'\), and if the incidence group contained in it and total with respect to \(\mathfrak M^{(\nu)}\) belongs to \(a'_1\), and so on. We combine these four classes in pairs into double classes, namely \(a'a'_1+a''a''_1\) and \(a'a''_1+a''a'_1\). Two neighboring incidence groups from \(\mathfrak A\) belong to the same or to different double classes according as the dimension of the elements in which they differ is \(\le\nu\) or \(>\nu\). If, therefore, \(\mathfrak a\) is any \(\nu\)-dimensional element of \(\mathfrak M^{(\nu)}\) incident with \(a\), its two upper indicatrices \(\mathfrak a'_o\) and \(\mathfrak a''_o\) correspond to the two double classes in such a way that all incidence groups from \(\mathfrak A\) containing \(\mathfrak a\) and belonging to \(\mathfrak a'_o\) are contained in the one double class, while all those belonging to \(\mathfrak a''_o\) are contained in the other. Accordingly, we speak of the two upper indicatrices of \(\mathfrak M^{(\nu)}\) with respect to \(\mathfrak M^{(n)}\) at the place \(a\), and denote them by the double classes \(a'a'_1+a''a''_1\) and \(a'a''_1+a''a'_1\). By the designation ``upper indicatrix \(a'a'_1+a''a''_1\)'' we collect together those upper indicatrices of the \(\nu\)-dimensional elements of \(\mathfrak M^{(\nu)}\) incident with \(a\) that correspond to the double class \(a'a'_1+a''a''_1\). If, in proceeding from the element \(a\) to the following element \(b\) of the path \(w\), the indicatrices \(a',a'',a'_1,a''_1\) pass respectively into \(b',b'',b'_1,b''_1\), then we say: the upper indicatrix (double class) \(a'a'_1+a''a''_1\) passes into the upper indicatrix (double class) \(b'b'_1+b''b''_1\). What is essential here is that a \(\nu\)-dimensional element \(\mathfrak c\) incident with both \(a\) and \(b\) always has in \(a'a'_1+a''a''_1\) the same upper indicatrix as in \(b'b'_1+b''b''_1\).

Our theorem stated above (p. 37) concerning the behavior of the upper indicatrix of \(\mathfrak M^{(\nu)}\) on traversing a closed path appears here as an immediate consequence of the last definitions, and in this formulation \NFolio{9}{42}has properties 1 through 10 of \(\mathfrak M^{(n)}\) as its sole assumptions; it therefore holds not only for manifolds (since manifolds are not completely characterized by properties 1 through 10), but also for more general complexes.

If, however---now restricting ourselves to the case \(\nu=n-1\)---we wish to prove that the concept of the \emph{``upper indicatrix of \(\mathfrak M^{(n-1)}\)''} in its \emph{present} formulation coincides with the concept of \emph{``side''}, when side is defined as before (p. 36), we must further \emph{make use of an additional property of \(\mathfrak M^{(n)}\)}, one expressing the fact \emph{that two sides can be distinguished at every place of \(\mathfrak M^{(n-1)}\) at all.} Retaining our last designations, the double class \(a'a'_1+a''a''_1\) assigns to every \((n-1)\)-dimensional element \(\mathfrak a\) of \(\mathfrak M^{(n-1)}\) incident with \(a\), a definite upper indicatrix, and thus a definite one of the two \(n\)-dimensional elements incident with \(\mathfrak a\). Thus the double class \(a'a'_1+a''a''_1\) corresponds to a system \(\mathfrak T'\) consisting of one or more \(n\)-dimensional elements.\footnote{If one permits \((n-1)\)-dimensional cells of \(\mathfrak M^{(n-1)}\) to belong to the boundary of \(\mathfrak M^{(n)}\), then \(\mathfrak T'\) may also be empty.} An analogous system \(\mathfrak T''\) corresponds to the double class \(a'a''_1+a''a'_1\). If \(\mathfrak S\) denotes the system of those elements of \(\mathfrak M^{(n)}\) incident with \(a\) that do not belong to \(\mathfrak M^{(n-1)}\),\footnote{Here it is assumed that \(a\) is not a boundary element of \(\mathfrak M^{(n-1)}\); otherwise, only those elements are to be included in \(\mathfrak S\) that, without belonging to \(\mathfrak M^{(n-1)}\), are incident not only with \(a\) but also with an element of \(\mathfrak M^{(n-1)}\) that is itself incident with \(a\) and is not a boundary element of \(\mathfrak M^{(n-1)}\).} then \(\mathfrak T'\) and \(\mathfrak T''\) are subsystems of \(\mathfrak S\). On the basis of properties 1 through 10, it is now easy to prove that the elements of \(\mathfrak T'\) (and likewise those of \(\mathfrak T''\)) are connected with one another within \(\mathfrak S\). Since, moreover, every element of \(\mathfrak S\) is incident with certain elements of \(\mathfrak T'\) or \(\mathfrak T''\), it follows that, insofar as the system \(\mathfrak S\) is not connected, it falls into only two systems \(\mathfrak S'\) and \(\mathfrak S''\), each of which is connected and of which the one contains \(\mathfrak T'\), the other \(\mathfrak T''\). \emph{That \(\mathfrak S\) actually does fall apart must here be introduced as a new property of manifolds, independent of 1 through 10.} The systems \(\mathfrak S'\) and \(\mathfrak S''\) represent \emph{the two sides of \(\mathfrak M^{(n-1)}\) at the place \(a\)}; they correspond to the two upper indicatrices. Further, let \(\mathfrak U'\) and \(\mathfrak U''\) be the two sides of \(\mathfrak M^{(n-1)}\) at the following place \(b\) of the path, and suppose that the upper indicatrices corresponding to \(\mathfrak S'\) and \(\mathfrak U'\) are ones that pass into each other on proceeding from \(a\) to \(b\). Then \(\mathfrak S'\) has certain elements in common with \(\mathfrak U'\), and \(\mathfrak S''\) with \(\mathfrak U''\), but \(\mathfrak S'\) has no such elements in common with \(\mathfrak U''\), nor \(\mathfrak S''\) with \(\mathfrak U'\); thus the continuation of the upper indicatrix also corresponds to continuation of the side in the sense defined earlier.

\section*{IV.}

Among the many operations by means of which new manifolds can be derived from given ones, one is particularly noteworthy; we shall call it \emph{multiplication}. If we regard manifolds as \emph{continuous structures}, the multiplication of two manifolds \(\mathfrak A\) and \(\mathfrak B\) consists in this, \emph{that every combination of an element (point) \NFolio{9}{43}of \(\mathfrak A\) and one of \(\mathfrak B\) is regarded as an element of a new continuous manifold \(\mathfrak A\cdot\mathfrak B\)}, whose dimension equals the sum of the dimensions of \(\mathfrak A\) and \(\mathfrak B\). Multiplication obeys the commutative and associative laws. Naturally, most manifolds cannot be decomposed into manifolds of lower dimension in this way. The simplest decomposable manifolds are those of the type of cells. If \(\mathfrak Z_n\) denotes the type of the \(n\)-dimensional cell, then
\[ \mathfrak Z_p\cdot\mathfrak Z_q=\mathfrak Z_{p+q},\qquad \mathfrak Z_n=\mathfrak Z_1^n. \]
This corresponds exactly to the ordinary conception of the rectangle as the product of two segments, and the rectangular parallelepiped as the product of three segments, and so forth, except that no distinction is made between homeomorphic manifolds. If \(\mathfrak K_n\) denotes the spherical manifold of \(n\) dimensions, then
\[ \mathfrak Z_1^2,\qquad \mathfrak Z_1\mathfrak K_1,\qquad \mathfrak K_1^2 \]
represent the only decomposable surfaces: types represented by the rectangle, the lateral surface of a bounded cylinder, and the torus. The ruled quadric \(\mathfrak F\) is also of the last type. The reguli \(\mathfrak R,\mathfrak R'\) lying on \(\mathfrak F\) represent manifolds of type \(\mathfrak K_1\), and every point of \(\mathfrak F\), as the intersection of two lines, represents a combination of one element from \(\mathfrak R\) and one element from \(\mathfrak R'\). If, however, we regard a general quadric surface \(\mathfrak F\) as a complex point manifold, then \(\mathfrak F\) is four-dimensional, while the reguli \(\mathfrak R,\mathfrak R'\) are two-dimensional and indeed of type \(\mathfrak K_2\), so that \(\mathfrak F\) has type \(\mathfrak K_2^2\). A simple representative of the same type is provided in projective space by the manifold of real oriented lines, that is, lines furnished with a sense of direction. If we use Plücker coordinates
\[ l_{23},l_{31},l_{12},l_{14},l_{24},l_{34} \qquad (l_{23}l_{14}+l_{31}l_{24}+l_{12}l_{34}=0), \]
then two systems \(l_{pq},l'_{pq}\) represent the same element when they differ only by a \emph{positive} factor of proportionality; when they differ by a negative one, we have the same line but with the opposite sense of direction. Between the manifold \(\mathfrak M\) of oriented lines and the complex point manifold of the quadric surface \(\mathfrak F\), to which we may assign the equation
\[ x_1^2+x_2^2+x_3^2+x_4^2=0 \]
we obtain a one-to-one continuous relation by assigning to the point \(\lambda x_1,\lambda x_2,\lambda x_3,\lambda x_4\) of \(\mathfrak F\) the element
\[ l_{pq}=\lambda\lambda'(x_p x'_q-x_q x'_p)\cdot i \]
of \(\mathfrak M\), where \(\lambda',x'_p,x'_q\) denote the complex conjugates of \(\lambda,x_p,x_q\), and \(i\) denotes the imaginary unit. The same line, but with opposite senses of direction, corresponds to two conjugate-complex points of \(\mathfrak F\).

An example of a decomposable manifold of five dimensions is supplied by the real surface elements in projective space, if by a surface element we mean the combination of a plane with a point lying on it. If we set \NFolio{9}{44}\[\left\{ \begin{aligned} u_1&=\lambda_3x_2-\lambda_2x_3+\lambda_1x_4\\ u_2&=-\lambda_3x_1+\lambda_1x_3+\lambda_2x_4\\ u_3&=\lambda_2x_1-\lambda_1x_2+\lambda_3x_4\\ u_4&=-\lambda_1x_1-\lambda_2x_2-\lambda_3x_3 \end{aligned} \right. , \tag{1}\]
then
\[ u_1^2+u_2^2+u_3^2+u_4^2 =(\lambda_1^2+\lambda_2^2+\lambda_3^2)(x_1^2+x_2^2+x_3^2+x_4^2) \tag{2}\]
\[ u_1x_1+u_2x_2+u_3x_3+u_4x_4=0. \tag{3}\]
Equation (2) shows that, when we restrict ourselves to real quantities and assume throughout, as we shall here, that neither the \(\lambda_k\) (\(k=1,2,3\)) nor the \(x_k\) (\(k=1,2,3,4\)) all vanish, the \(u_k\) likewise cannot all vanish. It follows further that, for fixed \(x_k\), linearly independent systems \(\lambda_k\) correspond to linearly independent systems \(u_k\), and that, as the \(\lambda_k\) vary, equations (1) represent all solutions \(u_k\) of equation (3). If, therefore, one interprets the \(x_k\), respectively the \(u_k\), as coordinates of a point \(x\), respectively of a plane \(u\), in projective space, and the \(\lambda_k\) as coordinates of a point \(\lambda\) in a projective plane, then (3) is the condition that \(x\) and \(u\) determine a surface element \((x\mid u)\). It follows from the preceding discussion that equations (1) establish a one-to-one relation between combinations of an \(x\) and a \(\lambda\), on the one hand, and the surface elements \((x\mid u)\), on the other. If \(\mathfrak R_2\) and \(\mathfrak R_3\) denote the types represented by the point manifolds of the projective plane and projective space, respectively, then the system of surface elements in projective space is of type \(\mathfrak R_2\cdot\mathfrak R_3\).

Starting from the equation \(\mathfrak Z_p\cdot\mathfrak Z_q=\mathfrak Z_{p+q}\), we arrive at the following definition of the \emph{multiplication of polyhedral manifolds} \(\mathfrak A,\mathfrak B\) of \(m\), respectively \(n\), dimensions:

The product \(\mathfrak A\cdot\mathfrak B=\mathfrak B\cdot\mathfrak A=\mathfrak C\) denotes a polyhedral manifold of \(m+n\) dimensions. The elements of \(\mathfrak C\) are denoted by the combinations (products) \(ab=ba\), formed from one element \(a\) of \(\mathfrak A\) and one element \(b\) of \(\mathfrak B\). We have \([ab]=[a]+[b]\). If \([ab]\ge[a_1b_1]\), then \((ab,a_1b_1)=(a_1b_1,ab)=1\) when \((a,a_1)=1,(b,b_1)=1,[a]\ge[a_1],[b]\ge[b_1]\); otherwise \((ab,a_1b_1)=(a_1b_1,ab)=0\).

It is readily verified that the system \(\mathfrak C\) must possess properties 1 through 10 listed in Section III, provided only that these same properties are assumed for \(\mathfrak A\) and \(\mathfrak B\). For properties 1 through 9 this follows almost immediately; to prove property 10 it is useful to divide the total incidence groups of \(\mathfrak C\) into two ``categories'' \(\varkappa',\varkappa''\). Let \(\mathfrak c\) be such a group, consisting of the elements \(c^{(0)},c^{(1)},\ldots c^{(m+n)}\), and let \(c^{(k)}=a_k\cdot b_k\) (\(k=0,\cdots m+n\)), where \(a_k\) belongs to \(\mathfrak A\) and \(b_k\) to \(\mathfrak B\). One must then distinguish whether the sum \(\sum\limits_{k=0}^{m+n}[a_k]\) is even or odd, and make the division into the two categories accordingly. We could equally well have based the division on \NFolio{9}{45}the sum \(\sum\limits_{k=0}^{m+n}[b_k]\). But since
\[ \begin{aligned} \sum_{k=0}^{m+n}[a_k]+\sum_{k=0}^{m+n}[b_k] &=\sum_{k=0}^{m+n}[a_k]+[b_k] =\sum_{k=0}^{m+n}[c^{(k)}]\\ &=\sum_{k=0}^{m+n}k =\frac{(m+n)(m+n-1)}{2}\Sic{9-5}, \end{aligned} \]
and hence is constant, both procedures give the same division. Among the elements \(a_k\), \(m+1\) are distinct and form a total incidence group \(\mathfrak a\) of \(\mathfrak A\); similarly, the elements \(b_k\) form such a group \(\mathfrak b\) of \(\mathfrak B\). Calling \(\mathfrak a\) and \(\mathfrak b\) the \emph{components} of \(\mathfrak c\), every total incidence group of \(\mathfrak C\) has two definite components, although the same two components belong to several different total incidence groups of \(\mathfrak C\). Let \(c=ab\) now be any element of \(\mathfrak C\), let \(\gamma\) be the system of total incidence groups of \(\mathfrak C\) that contain the element \(c\), and finally let \(a',a''\), respectively \(b',b''\), denote the indicatrices that \(\mathfrak A\), respectively \(\mathfrak B\), possesses at the place \(a\), respectively \(b\). For each group in \(\gamma\) one must distinguish whether its first component belongs to \(a'\) or \(a''\), whether its second belongs to \(b'\) or \(b''\), and whether the group itself belongs to category \(\varkappa'\) or \(\varkappa''\). Accordingly, the system \(\gamma\) falls into eight systems, denoted by the symbols
\[ \begin{gathered} a'b'\varkappa',\ a'b'\varkappa'',\ a'b''\varkappa',\ a'b''\varkappa'',\\ a''b'\varkappa',\ a''b'\varkappa'',\ a''b''\varkappa',\ a''b''\varkappa'' \end{gathered} \]
If \(\mathfrak c_1\) and \(\mathfrak c_2\) are two neighboring incidence groups from \(\gamma\), it is easily found that only two cases are possible: either \(\mathfrak c_1\) and \(\mathfrak c_2\) agree in both components --- in which case they belong to different categories; or \(\mathfrak c_1\) and \(\mathfrak c_2\) agree in one component while the other components are neighboring --- in which case they belong to the same category. If, therefore, the eight subsystems of \(\gamma\) are grouped four at a time into the two classes
\[ a'b'\varkappa'+a'b''\varkappa''+a''b'\varkappa''+a''b''\varkappa' \]
and
\[ a'b'\varkappa''+a'b''\varkappa'+a''b'\varkappa'+a''b''\varkappa'' \]
then neighboring groups \(\mathfrak c_1\) and \(\mathfrak c_2\) always belong to different classes; that is, \(\mathfrak C\) possesses property 10. The theorems concerning the indicatrix stated below also follow easily from this.

It is of interest to trace the relations between the invariants of a product and those of its factors.\footnote{The deeper significance of multiplication rests naturally on the fact that the type of the product remains unchanged when the factors are replaced by others of the same type; it follows that one can speak of multiplication of types. As for the proof, the remark made on p. 40, note, applies here as well.} We restrict ourselves to the invariants considered earlier:

1. The \emph{characteristic}. We have
\[ \begin{aligned} \sum_c(-1)^{[c]} &=\sum_{a,b}(-1)^{[ab]} =\sum_{a,b}(-1)^{[a]+[b]}\\ &=\sum_a(-1)^{[a]}\cdot\sum_b(-1)^{[b]}, \end{aligned} \]
that is, \emph{the characteristic of a product equals the product of the characteristics.}

2. The \emph{number of boundaries}. One finds readily: if both factors are closed, the product is closed. If one factor is closed and the other has \(r\) boundaries, the product has \(r\) boundaries. If both factors have boundary, the product always has \emph{one} boundary.

3. The \emph{indicatrix}. If neither factor has a reversible indicatrix, then the indicatrix of the product is likewise not reversible; otherwise it is reversible.

\NFolio{9}{46}It follows, among other things, from the theorem on the characteristic, on observing that the characteristic of a closed surface can have every integral value \(\le2\), that the characteristic of a closed \(\mathfrak M^{(n)}\), when \(n\) is even and \(\ge4\), can have any value. --- The behavior of the indicatrix of the product \(\mathfrak C\) along a closed path \(w=c_1,c_2,\cdots c_p=c_1\) is, as is readily seen, determined by the behavior of the indicatrices of \(\mathfrak A\) and \(\mathfrak B\) along the components \(w_a\) and \(w_b\) of \(w\). Here the components of \(w\) are the paths \(w_a=a_1,a_2,\cdots a_p=a_1\) and \(w_b=b_1,b_2,\cdots b_p=b_1\), where \(c_k=a_k\cdot b_k\). The indicatrix of \(\mathfrak C\) is preserved along the path \(w\) if the indicatrices of \(\mathfrak A\) and \(\mathfrak B\) are both preserved along the paths \(w_a\) and \(w_b\), or if both are reversed. Otherwise the indicatrix is reversed along \(w\).

Let \(b^{(0)}\) be any point of \(\mathfrak B\). Then the product \(\mathfrak A'=\mathfrak A\cdot b^{(0)}\) represents a manifold lying in \(\mathfrak C\), isomorphic to \(\mathfrak A\). The elements and paths of \(\mathfrak A\) and \(\mathfrak A'\) correspond uniquely. Let \(w_a=a_1,a_2,\cdots a_p=a_1\) be a closed path on \(\mathfrak A\), and thus \(w=a_1b^{(0)},a_2b^{(0)},\cdots a_pb^{(0)}=a_1b^{(0)}\) the corresponding path on \(\mathfrak A'\). If we regard \(w\) as a path within \(\mathfrak C\), then \(w_a\) is one component, while the other, \(w_b\), consists only of the repeated element \(b^{(0)}\). Since the indicatrix of \(\mathfrak B\) therefore does not reverse along \(w_b\), the indicatrix of \(\mathfrak C\) along \(w\) behaves like the indicatrix of \(\mathfrak A\) along \(w_a\). The latter in turn behaves like the indicatrix of \(\mathfrak A'\) along \(w\). It follows from the theorem at the end of Section II that the upper indicatrix of \(\mathfrak A'\) with respect to \(\mathfrak C\) does not reverse along the path \(w\); and since \(w\) is an arbitrary path on \(\mathfrak A'\), this indicatrix, whose dimension equals the dimension \(n\) of \(\mathfrak B\), is not reversible at all. This proves: \emph{Every manifold can appear furnished with a non-reversible upper indicatrix of prescribed dimension.} In particular: \emph{Every manifold can appear two-sided.}

A (singularity-free) \(\mathfrak M^{(n-1)}\) lying in an \(\mathfrak M^{(n)}\), by which \(\mathfrak M^{(n)}\) is divided into two parts, is naturally always two-sided. Likewise, in accordance with our entire formation of concepts, the boundary manifolds of \(\mathfrak M^{(n)}\), at which we can distinguish an outer and an inner side, must be regarded as two-sided. In connection with the preceding results, the question now arises whether, for a given system of \(q\) closed manifolds \(\mathfrak M_1^{(n-1)},\mathfrak M_2^{(n-1)},\ldots\mathfrak M_q^{(n-1)}\), one can always find an \(\mathfrak M^{(n)}\) having \(q\) boundaries homeomorphic to these manifolds. The answer is no. A necessary condition is that the sum of the characteristics of \(\mathfrak M_1^{(n-1)},\mathfrak M_2^{(n-1)},\ldots\mathfrak M_q^{(n-1)}\) be even. To show this, suppose that there exists an \(\mathfrak M^{(n)}\) of the kind sought; denote its characteristic by \(C'\), and denote by \(C_k\) (\(k=1,\cdots q\)) the characteristics of the \(\mathfrak M_k^{(n-1)}\), and set \(C=C_1+C_2+\cdots+C_q\). If \(\mathfrak M_1^{(n)}\) is a manifold isomorphic to \(\mathfrak M^{(n)}\), we have a one-to-one relation between the elements of \(\mathfrak M^{(n)}\) and those of \(\mathfrak M_1^{(n)}\). By identifying corresponding boundary elements, we join \(\mathfrak M^{(n)}\) and \(\mathfrak M_1^{(n)}\) into a closed manifold \(\mathfrak M_2^{(n)}\), whose characteristic \(C''\), as is immediately seen, is given by \(C''=2C'-C\). If \(n\) is even, then by the theorem proved on p. 33 the characteristics \(C_k\) of the closed manifolds \(\mathfrak M_k^{(n-1)}\) are all 0; if \(n\) is odd, then by the same theorem \(C''=0\), and \(C=2C'\). \emph{Thus in every case \(C\) must be even.}

\NFolio{9}{47}For \(n=3\), the condition just derived is also sufficient. To see this, consider first two arbitrary manifolds \(\mathfrak M_1^{(n)}\) and \(\mathfrak M_2^{(n)}\). If, after removing from each an \(n\)-dimensional cell lying wholly in its interior, we attach the two manifolds along the resulting spherical boundaries, we obtain an \(\mathfrak M^{(n)}\) whose entire boundary consists of the boundaries of \(\mathfrak M_1^{(n)}\) and those of \(\mathfrak M_2^{(n)}\). On the basis of this observation, the theorem to be proved can be reduced to two special cases. It remains to show:

a) There exists an \(\mathfrak M^{(3)}\) with one boundary having a prescribed closed type of even characteristic.

b) There exists an \(\mathfrak M^{(3)}\) with two boundaries having prescribed closed types of odd characteristic.

In case a), one must distinguish whether the prescribed type has a non-reversible or a reversible indicatrix. If the indicatrix is not reversible, the characteristic has the form \(2-2p\) (\(p\ge0\)), and, as is well known, the ``sphere with \(p\) handles'' satisfies the prescribed conditions. If the indicatrix is reversible, the characteristic has the form \(-2p\) (\(p\ge0\)). Here we start with any \(\mathfrak M^{(3)}\) having a reversible indicatrix and choose in it a closed line \(l\) along which the indicatrix of \(\mathfrak M^{(3)}\) reverses. If we now consider a region \(\mathfrak T\), described with sufficient clarity as a ``tubular neighborhood of the line \(l\),'' then it is easily seen that \(\mathfrak T\) has \emph{one} boundary surface whose indicatrix is reversible and whose characteristic is \(=0\). After attaching \(p\) handles, the characteristic of the boundary surface decreases to \(-2p\), and we have an \(\mathfrak M^{(3)}\) of the desired kind. --- In case b), the prescribed characteristics have the form \(1-2p,1-2q\) (\(p\ge0,q\ge0\)). We multiply the closed surface type of characteristic 1 by a segment. This gives an \(\mathfrak M^{(3)}\) with two boundaries, both of characteristic 1. We attach \(p\) handles to one boundary and \(q\) handles to the other, thereby obtaining the desired \(\mathfrak M^{(3)}\).

\emph{Whereas every manifold can appear two-sided, not every manifold can appear one-sided.} --- Let a manifold \(\mathfrak M^{(n)}\) and a natural number \(p\) be given. We seek to construct a manifold \(\mathfrak M_1^{(n)}\) such that a relation of the following kind is possible between \(\mathfrak M^{(n)}\) and \(\mathfrak M_1^{(n)}\): to every element of \(\mathfrak M_1^{(n)}\) there shall correspond an element of the same dimension in \(\mathfrak M^{(n)}\); to incident elements of \(\mathfrak M_1^{(n)}\) there shall correspond incident elements of \(\mathfrak M^{(n)}\); and two distinct elements of \(\mathfrak M_1^{(n)}\), if they are incident with one and the same \(n\)-dimensional element, shall correspond to distinct elements of \(\mathfrak M^{(n)}\). To every element of \(\mathfrak M^{(n)}\) there shall correspond without exception \(p\) distinct elements of \(\mathfrak M_1^{(n)}\). If an \(\mathfrak M_1^{(n)}\) with such a relation can be constructed, we shall say: the manifold \(\mathfrak M^{(n)}\) admits a \emph{singularity-free connected \(p\)-fold covering}.

We can now state the following theorem: \emph{In order that an \(\mathfrak M^{(n)}\) can appear one-sided} (more generally: \emph{in order that an \(\mathfrak M^{(n)}\) can occur as a manifold with a reversible upper indicatrix of prescribed dimension}), it is necessary and sufficient that it admit a singularity-free double covering.

Proof. 1. The condition is \emph{necessary}. --- Suppose that \(\mathfrak M^{(n)}\) lies in \(\mathfrak M^{(n+k)}\) and that the upper indicatrix of \(\mathfrak M^{(n)}\) is reversible. Then \NFolio{9}{48}we may regard the \emph{upper} indicatrices \(a',a''\) possessed by \(\mathfrak M^{(n)}\) at its various places as the elements of a new manifold \(\mathfrak M_1^{(n)}\), just as we did for the \emph{lower} indicatrices on p. 40. The one-to-two relation thereby obtained between \(\mathfrak M^{(n)}\) and \(\mathfrak M_1^{(n)}\) shows that \(\mathfrak M^{(n)}\) admits a singularity-free double covering.

2. The condition is \emph{sufficient}. --- We now suppose that there exists between \(\mathfrak A=\mathfrak M^{(n)}\) and a manifold \(\mathfrak M_1^{(n)}\) a one-to-two relation of the kind described above. Let \(\mathfrak B=\mathfrak B^{(1)}\) be a manifold consisting of a segment with its two endpoints \(b_1^{(0)},b_2^{(0)}\), and set \(\mathfrak M_1^{(n)}\cdot\mathfrak B=\mathfrak C\), \(\mathfrak M_1^{(n)}\cdot b_1^{(0)}=\overline{\mathfrak M}_1^{(n)}\). The manifold \(\overline{\mathfrak M}_1^{(n)}\) forms part of the boundary of \(\mathfrak C\) and is isomorphic to \(\mathfrak M_1^{(n)}\), so that a one-to-two relation exists between \(\mathfrak M^{(n)}\) and \(\overline{\mathfrak M}_1^{(n)}\). If each pair of elements of \(\overline{\mathfrak M}_1^{(n)}\) corresponding to the same element of \(\mathfrak M^{(n)}\) is now identified, then \(\mathfrak C\) and \(\overline{\mathfrak M}_1^{(n)}\) become new manifolds --- let them be called \(\mathfrak M^{(n+1)}\) and \(\overline{\mathfrak M}^{(n)}\) ---, and it is immediately seen that \(\overline{\mathfrak M}^{(n)}\) is isomorphic to \(\mathfrak M^{(n)}\) and is one-sided within \(\mathfrak M^{(n+1)}\). --- Let \(\mathfrak D^{(k-1)}\) now be any manifold of \(k-1\) dimensions, let \(d^{(0)}\) be an element of \(\mathfrak D^{(k-1)}\), and set \(\mathfrak M^{(n+1)}\mathfrak D^{(k-1)}=\mathfrak M^{(n+k)}\), \(\mathfrak M^{(n+1)}\cdot d^{(0)}=\overline{\mathfrak M}^{(n+1)}\), \(\overline{\mathfrak M}^{(n)}\cdot d^{(0)}=\overline{\overline{\mathfrak M}}^{(n)}\). Then \(\overline{\mathfrak M}^{(n+1)}\) is isomorphic to \(\mathfrak M^{(n+1)}\), and the upper indicatrix of \(\overline{\mathfrak M}^{(n+1)}\) with respect to \(\mathfrak M^{(n+k)}\) is not reversible. The manifold \(\overline{\overline{\mathfrak M}}^{(n)}\) is isomorphic to \(\overline{\mathfrak M}^{(n)}\) and \(\mathfrak M^{(n)}\); and since \(\overline{\mathfrak M}^{(n)}\) is one-sided in \(\mathfrak M^{(n+1)}\), \(\overline{\overline{\mathfrak M}}^{(n)}\) is likewise one-sided in \(\overline{\mathfrak M}^{(n+1)}\). We can therefore specify a closed path \(w\) in \(\overline{\overline{\mathfrak M}}^{(n)}\) along which the side of \(\overline{\overline{\mathfrak M}}^{(n)}\), with respect to \(\overline{\mathfrak M}^{(n+1)}\), is reversed. Along this path the indicatrices of \(\overline{\overline{\mathfrak M}}^{(n)}\) and \(\overline{\mathfrak M}^{(n+1)}\) therefore behave differently. But the latter indicatrix behaves like that of \(\mathfrak M^{(n+k)}\), since the upper indicatrix of \(\overline{\mathfrak M}^{(n+1)}\) with respect to \(\mathfrak M^{(n+k)}\) is not reversible. Thus the indicatrices of \(\overline{\overline{\mathfrak M}}^{(n)}\) and \(\mathfrak M^{(n+k)}\) behave differently along the path \(w\), and hence the upper indicatrix of the manifold isomorphic to \(\mathfrak A=\mathfrak M^{(n)}\), namely \(\overline{\overline{\mathfrak M}}^{(n)}\), is reversible with respect to \(\mathfrak M^{(n+k)}\).

Some further remarks are in order. --- A manifold \(\mathfrak M^{(n)}\) with a reversible indicatrix admits, as the doubling process explained on p. 40 shows, a double covering and can therefore appear one-sided. --- Let there be given, within a manifold \(\mathfrak A=\mathfrak A^{(n)}\), a second manifold \(\mathfrak B=\mathfrak B^{(n-1)}\); denote the elements of \(\mathfrak B\) by \(b\); those not belonging to \(\mathfrak B\) but belonging to \(\mathfrak A\) are denoted by \(a\). We assume that an element \(b\) is a boundary element of \(\mathfrak B\) if and only if it is a boundary element of \(\mathfrak A\). We can then state the theorem:

\emph{If the manifold \(\mathfrak A\) is not cut into pieces by \(\mathfrak B\)} (that is, if the elements \(a\) form a connected system), \emph{then \(\mathfrak A\) can appear one-sided.}

For the proof, imagine \(\mathfrak A\) ``cut open'' along the manifold \(\mathfrak B\). By our assumption this does not destroy the connectedness of \(\mathfrak A\), and hence produces a new manifold \(\mathfrak A'\). In this process, every element \(b\) is replaced by two elements \(b',b''\), corresponding to the two sides of \(\mathfrak B\) at the place \(b\), which shall be called \emph{conjugate}. The elements \(b',b''\) belong to the boundary of \(\mathfrak A'\) and together form \NFolio{9}{49}a system \(\mathfrak S'\) consisting of a single \(\mathfrak M^{(n-1)}\), or splitting into two \(\mathfrak M^{(n-1)}\), according as \(\mathfrak B\) was one-sided or two-sided within \(\mathfrak A\). Let \(\mathfrak A''\) now be a manifold isomorphic to \(\mathfrak A'\). Then the system \(\mathfrak S'\) of \(\mathfrak A'\) corresponds to a system \(\mathfrak S''\) of \(\mathfrak A''\), whose elements are likewise paired as ``conjugates.'' We now join \(\mathfrak A'\) and \(\mathfrak A''\) into a manifold \(\mathfrak A_1\) by identifying every element \(e'\) of \(\mathfrak S'\) with that element of \(\mathfrak S''\) which is conjugate to the element corresponding to \(e'\) on \(\mathfrak S''\), namely \(e''\). We then have a one-to-two relation between \(\mathfrak A\) and \(\mathfrak A_1\) which is readily seen to satisfy the conditions stated above. That is, \(\mathfrak A\) is doubly coverable and can therefore appear one-sided.

It follows, among other things, that \emph{all surface types, with the exception of the spherical and the cell type, can appear one-sided.} For, apart from these exceptions, one can make cross-sections or closed cuts on every surface that do not cut the surface into pieces. --- Conversely, the fact that the spherical and surface-cell types can occur only two-sided follows from every closed line on them being contractible to a point. It is clear, however, that a closed line along which the upper indicatrix of a manifold is reversed retains this property under continuous variation and therefore cannot be contracted to a single element. For this reason all manifolds \(\mathfrak Z_n\) of the type of cells of \(n\) dimensions, as well as all spherical manifolds \(\mathfrak K_n\) whose dimension \(n>1\), can appear only two-sided. If \(n>2\), however, there are still other \(\mathfrak M^{(n)}\) with this property.

Simple examples can again be constructed easily by multiplication. First observe that if, in a product \(\mathfrak C=\mathfrak A\cdot\mathfrak B\), a closed path \(w\) with components \(w_a\) and \(w_b\) passes by continuous variation into a path \(w'\) with components \(w'_a\) and \(w'_b\), then \(w_a\) can also be continuously transformed into \(w'_a\), and \(w_b\) into \(w'_b\). Conversely, it can readily be proved that two paths \(w,w'\) of \(\mathfrak C\) can be continuously transformed into one another whenever this is true of their components.\footnote{In the proof one need rely only on properties 1 through 4 (Section III).} In particular, if every closed path on both \(\mathfrak A\) and \(\mathfrak B\) can be contracted to a single element, then the same is true of \(\mathfrak C=\mathfrak A\cdot\mathfrak B\). By multiplying cells with spheres, and spheres with one another, one can thus again form manifolds that cannot appear one-sided. (Such manifolds are therefore cut into pieces by every closed cut or cross-section.) That genuinely new manifolds are thereby obtained is easy to see. For example, the power \(\mathfrak K_{2q}^n\) (\(n>1\)) cannot be a spherical manifold, since by the theorem on the characteristic of a product its characteristic is \(2^n\).

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{10}{1910}{\texorpdfstring{Algebraic Theory of Fields}{Algebraic Theory of Fields}}
\PaperTitle{Algebraic Theory of Fields}\SourceLine{Journal für die reine und angewandte Mathematik 137 (1910), 167--309}

\begin{center} By Mr. Ernst Steinitz in Berlin. \end{center}

\NFolio{10}{167}In the present essay the concept ``field'' is taken in the same abstract and general manner as in H. Weber's investigations \emph{on the general foundations of Galois equation theory}\footnote{Math. Ann. 43, p. 521.}, namely as a system of elements with two operations, addition and multiplication, which are subject to the associative and commutative laws, are connected by the distributive law, and admit unrestricted and unique inverse operations\footnote{Only division by zero is to be excluded.}. Whereas in Weber, however, the aim is a general treatment of Galois theory independent of the numerical meaning of the elements, for us the concept of field itself stands at the center of interest. \emph{To obtain a survey of all possible types of fields and to establish, in their basic outlines, their relations to one another} may be taken as the program of this work\footnote{I was led to these general investigations especially by Hensel's \emph{Theory of Algebraic Numbers} (Leipzig, 1908), in which the field of \(p\)-adic numbers forms the point of departure: a field which is to be counted neither among function fields nor among number fields in the ordinary sense of the word.}. Since in this connection the distinctions belonging to arithmetic in the narrower sense between integral and fractional quantities were not to be pursued further, the title \emph{Algebraic Theory of Fields} was chosen.

The tendency just indicated also prescribes the path which we have to take. We shall begin with the formation of the simplest fields and then consider the methods by \NFolio{10}{168}which one passes from a given field, by extension, to a more comprehensive one. The first task leads to the concept of the \emph{prime field} and to a distinction among fields according to their \emph{characteristic}. In every field there is contained a smallest field, or prime field; it is either of the type of the field of rational numbers (characteristic 0) or of the type of the system of residue classes modulo a prime number \(p\) (characteristic \(p\)). In many questions the characteristic is without significance; in others, however, a deep difference appears between fields of characteristic 0 and those of prime characteristic. An analogous distinction is prompted by the consideration of the so-called \emph{simple} extensions, which can be obtained by adjoining a single element. According as such an element does or does not satisfy an algebraic equation in the ground field, it is called \emph{algebraic} or \emph{transcendental} (with respect to the ground field). By an \emph{algebraic extension} we mean, quite generally, any extension all of whose elements are algebraic, whereas every other extension is called \emph{transcendental}. Among the algebraic extensions are the \emph{finite} ones, characterized by the fact that all elements of the extension field can be represented linearly and homogeneously, with coefficients from the ground field, by means of a finite number of elements of the extension field. In the literature, usually only these extensions are called algebraic. The investigations belonging here form the content of Galois theory.

Following the procedure of Cauchy, who showed that the introduction of the complex numbers can be avoided by considerations of congruences modulo \(x^2+1\)\footnote{Exerc. d'anal. et de phys. math. 4 (1847), p. 87.}, Kronecker proved that any introduction of irrationalities in the treatment of algebraic problems\footnote{For Kronecker it is always only a matter of problems requiring \emph{finite} extensions.} can likewise be avoided if one replaces equations by congruences with respect to modular systems. We use the Kroneckerian idea first of all to prove that, given a field \(\mathfrak K\) and a function \(\varphi(x)\) irreducible in \(\mathfrak K\), one can find an extension field which arises from \(\mathfrak K\) by adjoining a zero of \NFolio{10}{169}\(\varphi(x)\). In doing so, however, by introducing a symbol through which we represent all elements of the extension field, and which itself becomes a zero of \(\varphi(x)\), we pass back from the notation of \emph{congruences} to \emph{equations}. The further investigations are built synthetically upon this first result. The method followed here may be regarded as just as \emph{purely arithmetical} as the method of congruences, to which the transition is of course always possible and, although sometimes inconvenient, by no means to be missed.

From the domain of finite extensions, it is especially to be emphasized that Galois theory, as we find it for algebraic number fields, does not exist in full scope for all fields. A large part of that theory rests on the theorem that every equation with vanishing discriminant (multiple zeros) must be reducible. But precisely this theorem is not valid in general. This gives us occasion to divide fields into \emph{perfect} and \emph{imperfect} ones. To the former belong all fields of characteristic 0; among the fields of characteristic \(p\), however, only those within which extraction of the \(p\)-th root is possible without exception. I have gone somewhat further into the properties of imperfect fields, with their laws partly diverging from ordinary Galois theory, than would have been strictly necessary for the continuous investigation. The fields with only finitely many elements still required special treatment. Although in them, as in all other perfect fields, the theorems of Galois theory hold without restriction\footnote{This also holds, for example, with respect to the questions settled by Weber for fields with infinitely many elements, but left open for finite fields; see the conclusion of the cited work.}, the proof must nevertheless be shaped partly differently.

Under the title ``\emph{a fundamental theorem of general arithmetic}'' Kronecker published in this journal a paper\footnote{Vol. 100, p. 490. = Works III, I, p. 209.} which deals with determining a prime modular system for which a given integral function in one variable can be represented as a product of linear factors. That the existence of such a prime modular system is of fundamental importance for general arithmetic is beyond question; the \NFolio{10}{170}reference to the fundamental theorem of algebra, by which Kronecker justifies calling his theorem a fundamental theorem, does not appear quite apt. The fundamental theorem of algebra gives more: in the domain of general arithmetic, the corresponding statement would be the proof of a prime modular system for which \emph{every} function of the rationality domain under consideration decomposes into linear factors. The treatment of this problem lay outside the circle of Kronecker's investigations insofar as its solution requires the introduction of \emph{infinitely many} indeterminates. If we translate the problem into our manner of speaking, it is a question of extending a given field to an \emph{algebraically closed} one, that is, to a field in which every integral function of one indeterminate decomposes into linear factors. This task belongs to the domain of \emph{infinite} algebraic extensions; in § 16 it will first be solved for the case of a prime field of prime characteristic. The method used there is also applicable in other cases, for instance in the natural rationality domains considered by Kronecker alone; it requires no appeal to principles which would not be acknowledged by all mathematicians. Matters stand otherwise with the proof that our problem, if one further requires that the extension field contain no superfluous elements, has essentially\footnote{For the precise explanation of this expression, see § 5.} only \emph{one} solution. This proof cannot be carried out even for the field of rational numbers, for example, without use of the \emph{\Example{7}principle of choice}. This principle also appears unavoidable if one wants to prove the existence of an algebraically closed extension for \emph{every arbitrary} field. The \emph{well-ordering theorem} of Zermelo, resting on the principle of choice, forms an essential auxiliary means for this proof\footnote{The first application of the well-ordering theorem to an arithmetical problem is found, to my knowledge, in Hamel, Mathem. Ann. 60, p. 459.}. --- Many mathematicians still stand opposed to the principle of choice. With the increasing recognition \emph{that there are questions in mathematics which cannot be decided without this principle}, resistance to it should diminish more and more. On the other hand, in the interest of purity of method it appears appropriate to avoid the \NFolio{10}{171}principle named as far as the nature of the question does not require its use. I have endeavored to make this boundary stand out sharply.

This also applies to the discussions of the last section, which deals with \emph{transcendental} extensions. Among them the simplest appear to be the \emph{purely transcendental} ones. A purely transcendental extension amounts essentially to the adjunction of indeterminates, which may form a finite or also an infinite set of arbitrary cardinality. The well-ordering theorem leads immediately to the recognition that every extension can be decomposed into a purely transcendental and an algebraic one.

From here it is easy to characterize the position which the fields considered by Kronecker occupy within the totality of fields. In Kronecker, the concept of field develops in three stages\footnote{Festschrift for Kummer's doctoral jubilee, §§ 1--3. This journal, vol. 92, p. 1. = Works II, p. 237.}. The point of departure is the ``\emph{absolute rationality domain},'' that is, the field of rational numbers, hence a particular prime field. From it one arrives, by adjoining a finite number of indeterminates, hence by a special purely transcendental extension, at the ``\emph{natural rationality domain}''; from this, finally, by adjoining an algebraic quantity, that is, by a special algebraic extension, at the ``\emph{genus domain}.'' --- If, instead, one starts from an \emph{arbitrary} prime field, undertakes an \emph{arbitrary} purely transcendental extension and then an \emph{arbitrary} algebraic extension, one thereby has a procedure by which one can arrive at \emph{every} field.

The present essay treats only the \emph{basic outlines} of a general theory of fields. I intend to let more extensive investigations, as well as applications to geometry, number theory, and the theory of functions, follow in several further papers.

\begin{center} \rule{0.18\textwidth}{0.4pt} \end{center}

\emph{Overview of contents}: I. Foundations (§§ 1--6); II. Algebraic extensions (§§ 7--15); III. Infinite algebraic extensions (§§ 16--21); IV. Transcendental extensions (§§ 22--24). --- (Detailed table of contents at the end of the work.)

\NFolio{10}{172}\section*{§ 1. Systems with double composition. Isomorphism. Fields.}

If \(\mathfrak S\) denotes a system of elements, then by a \emph{law of composition of the system} \(\mathfrak S\) we mean any specification by which to each pair \(a,b\) of elements of this system, which may also be equal, an element \(c\) of the same system is assigned. --- By a \emph{system with double composition} we mean one for which \emph{two} laws of composition are given, which we call \emph{addition} and \emph{multiplication}. By addition, to every two elements \(a,b\) their \emph{sum} \(a+b\) is assigned; by multiplication, their \emph{product} \(a\cdot b\) is assigned.

\emph{Isomorphism.} Two systems \(\mathfrak S_1,\mathfrak S_2\) with double composition are called \emph{isomorphic} or \emph{of the same (composition-) type} if it is possible to put their elements into a one-to-one correspondence in such a way that, to the sum and the product of any two elements of one system, there are always assigned in the other the sum and the product of the corresponding elements; the correspondence itself is called an isomorphic one, or an isomorphism.

\emph{Fields.} --- Up to now we have subjected the two laws of composition to no further condition than that of uniqueness. If we introduce further conditions, we arrive at special kinds of systems with double composition. Among these, the \emph{rationality domains (Kronecker)} or \emph{\Example{47}fields (Dedekind)} are of particular importance: systems satisfying the following 7 conditions:

\Li{1.}{\emph{The associative law of addition:}
\[ (a+b)+c=a+(b+c), \]}

\Li{2.}{\emph{the commutative law of addition:}
\[ a+b=b+a, \]}

\Li{3.}{\emph{the associative law of multiplication:}
\[ (a\cdot b)\cdot c=a\cdot(b\cdot c), \]}

\Li{4.}{\emph{the commutative law of multiplication:}
\[ a\cdot b=b\cdot a, \]}

\Li{5.}{\NFolio{10}{173}\emph{the distributive law:}
\[ a(b+c)=ab+ac, \]}

\Li{6.}{\emph{the law of unrestricted and unique subtraction:}}

\emph{If \(a,b\) are elements of the system, then in it there is one and only one element \(x\) for which \(a+x=b\).} --- Let this element be denoted by \(b-a\) and called the \emph{difference} of \(a\) and \(b\), so that in general \(a+(b-a)=b\) holds.

Before setting out the seventh and last condition, we draw from the preceding ones a few simple consequences. Let \(a,b\) be any two elements of our system. If we put \(a-a=x\), \(b-b=y\), then, by 6., the equations \(a+x=a\), \(b=b+y\) hold; and when we add them, then by applying 1. and 2. we obtain \((a+b)+x=(a+b)+y\), and from this by 6. \(x=y\), or \(a-a=b-b\). Thus there is a distinguished element --- we call it \emph{zero} (0) --- which is represented by every difference of the form \(a-a\). --- If again \(a,b\) denote arbitrary elements of the system, then \(a\cdot b=a(b+0)=a\cdot b+a\cdot0\), whence \(a\cdot0=a\cdot b-a\cdot b=0\), i.e. \emph{a product in which one factor is 0 is itself 0.} --- We now let the last condition follow:

\Li{7.}{\emph{the law of unrestricted and unique division:}}

\emph{The system contains, besides 0, at least one further element; and if \(a\) is an element different from 0 and \(b\) is any element of the system, then in it there is one and only one element \(x\) for which \(a\cdot x=b\).} --- We call \(x\) the \emph{quotient} of \(b\) by \(a\), in symbols \(x=\frac ba\) or \(=b:a\).

If all 7 conditions are satisfied, the system is called a \emph{field}. Examples of fields are the systems of rational, real, complex numbers, and so forth. The significance of the stated conditions rests on the fact that all laws prevailing in the named fields, insofar as they can be expressed by equations between aggregates built up rationally from their elements, appear as consequences of those conditions and therefore recur in all fields. Without carrying this out in every detail, we will nevertheless emphasize here some of the essential points: if \(a,b\) are two non-zero elements of a field \(\mathfrak K\), then by 7. \(a\cdot b\) is different from \(a\cdot0=0\); that is, \emph{a product is equal to 0 only when at least one factor\NFolio{10}{174} vanishes.} --- If \(a\) and \(b\) are different from 0, and one determines \(x\) and \(y\) by the conditions \(a\cdot x=a\), \(b\cdot y=b\), then \((ab)x=b(ax)=ba=(by)a=(ab)y\), \((ab)x=(ab)y\), hence by 7. \(x=y\). If we therefore denote the solution of the equation \(ax=a\) by \(\varepsilon\), then \(\varepsilon\), as the unique element of \(\mathfrak K\), has the property that, multiplied by any element of \(\mathfrak K\), it leaves that element unchanged, and it is represented by every quotient of the form \(\frac aa\,(a\ne0)\). This distinguished element we call the \emph{unit}; we shall always denote it by \(\varepsilon\).

Among the theorems whose proof can be conducted solely on the basis of the 7 stated conditions are also the fundamental theorems from determinant theory. In particular, for every field \(\mathfrak K\) the following holds:

\Li{1)}{\(n\) linear equations with \(n\) unknowns
\[ \sum_{k=1}^{n} a_{ik}x_k=c_i,\qquad (i=1,\ldots,n) \]
in which the coefficients \(a_{ik},c_i\) are given elements of \(\mathfrak K\), have, if the determinant \(|a_{ik}|\) is not 0, one and only one system of solutions in \(\mathfrak K\).}

\Li{2)}{\(n\) homogeneous linear equations with \(n+1\) unknowns
\[ \sum_{k=0}^{n} a_{ik}x_k=0\qquad (i=1,\ldots,n) \]
have at least one system of solutions whose elements are not all 0.}

Finally, at this point let it also be noted that there are fields which possess only a \emph{finite} number of elements. Thus the \(p\) residue classes modulo a prime number \(p\) form a system with double composition which satisfies all 7 conditions, hence is a field in our sense.

\section*{§ 2. Subfields, extension, adjunction.}

A subsystem \(\mathfrak K'\) of a field \(\mathfrak K\) can, by means of the laws of composition prevailing in \(\mathfrak K\), itself represent a field. It is plainly necessary and sufficient for this that, whenever \(\alpha\) and \(\beta\) are elements of \(\mathfrak K'\), also \(\alpha+\beta\), \(\alpha-\beta\), \(\alpha\cdot\beta\) and, if \(\beta\ne0\), \(\frac{\alpha}{\beta}\) belong to \(\mathfrak K'\). We then say: \emph{the field \(\mathfrak K\) contains the field \(\mathfrak K'\), \(\mathfrak K'\) is contained in \(\mathfrak K\)}; \NFolio{10}{175}and we call \(\mathfrak K'\) a \emph{subfield} of \(\mathfrak K\), and \(\mathfrak K\) an \emph{extension field} or \emph{extension} of \(\mathfrak K'\). As a rule, among the subfields and extension fields of a field we shall count the field itself; where this is not the case, it will be apparent from the expression used (``proper extension,'' ``proper subfield,'' ``only a subfield'') or from the context. --- One now immediately verifies the validity of the following theorem:

1. \emph{If \(\mathfrak S\) denotes a system of finitely or infinitely many subfields of a field \(\mathfrak K\), then in \(\mathfrak K\) there are elements (for example 0, \(\varepsilon\)) which occur in all fields of the system \(\mathfrak S\). The totality of these elements again constitutes a field.}

We shall call this field the \emph{intersection} of the field-system \(\mathfrak S\). --- Alongside Theorem 1 there stands a second theorem, no less important:

2. \emph{If \(\mathfrak U\) denotes a system of finitely or infinitely many fields with the property that any two fields \(\mathfrak K_1\), \(\mathfrak K_2\) from \(\mathfrak U\) are always contained in at least one field \(\mathfrak K_3\) of the system \(\mathfrak U\), then there is a definite field \(\mathfrak K\) (not necessarily occurring in \(\mathfrak U\)) which has all fields of the system \(\mathfrak U\) as subfields and contains no elements other than those which occur in fields of \(\mathfrak U\).}

Proof: Let \(\mathfrak K\) denote the system of all elements which occur in fields of the system \(\mathfrak U\). Suppose one has a finite number of elements \(a_1,a_2,\ldots,a_n\) from \(\mathfrak K\), and that \(\mathfrak K_i\) (\(i=1,\ldots,n\)) is a field from \(\mathfrak U\) which contains \(a_i\). Then in \(\mathfrak U\) there is a field \(\mathfrak K'_2\) containing \(\mathfrak K_1\) and \(\mathfrak K_2\), a field \(\mathfrak K'_3\) containing \(\mathfrak K'_2\) and \(\mathfrak K_3\), and so forth. Thus there are fields in \(\mathfrak U\) which contain all the fields \(\mathfrak K_i\) (\(i=1,\ldots,n\)) and therefore all the elements \(a_i\). If now \(a,b\) are any two elements from \(\mathfrak K\), and \(\mathfrak K'\) is any field from \(\mathfrak U\) which contains \(a\) and \(b\), then \(a+b\) and \(a\cdot b\) have in \(\mathfrak K'\) a definite meaning. If \(\mathfrak K''\) is any other field belonging to \(\mathfrak U\) and containing \(a\) and \(b\), then \(a+b\) and \(a\cdot b\) likewise have in it a definite meaning. But that \(a+b\) and \(a\cdot b\) can designate in \(\mathfrak K''\) nothing other than they do in \(\mathfrak K'\) is a consequence of the assumption that there is a field containing \(\mathfrak K'\) and \(\mathfrak K''\). Thus the sum and product of two elements from \(\mathfrak K\) are unambiguously defined, i.e. \(\mathfrak K\) is a system with double composition. From the circumstance that every two elements from \NFolio{10}{176}\(\mathfrak K\) occur simultaneously in fields from \(\mathfrak U\), it follows now that composition laws 2. and 4. of § 1 hold; further, that at least one element \(x_1\), and, if \(a\ne0\), at least one element \(x_2\), occurs in \(\mathfrak K\) for which \(a+x_1=b\), \(a\cdot x_2=b\). Since three elements from \(\mathfrak K\) also occur in a field from \(\mathfrak U\), it follows that composition laws 1., 3., and 5. are also satisfied. Finally, since the same also holds for 4 elements \(a,b,x,y\) from \(\mathfrak K\), the equations \(a+x=b\), \(a+y=b\) and, if \(a\ne0\), also the equations \(a\cdot x=b\), \(a\cdot y=b\), can hold only when \(x=y\). The system \(\mathfrak K\) is therefore a field, and it is immediately evident that \(\mathfrak K\) contains all fields from \(\mathfrak U\) and possesses only such elements as occur in the fields from \(\mathfrak U\); and likewise that a field possessing these two properties must necessarily be identical with \(\mathfrak K\).

If the field \(\mathfrak K\) is contained in the field \(\mathfrak L\), and \(\mathfrak S\) is any system of elements from \(\mathfrak L\), then by \(\mathfrak K(\mathfrak S)\) we denote the intersection of all those fields between\footnote{A field lies ``between'' \(\mathfrak K\) and \(\mathfrak L\) if it contains \(\mathfrak K\) and is contained in \(\mathfrak L\).} \(\mathfrak K\) and \(\mathfrak L\) which contain all elements of the system \(\mathfrak S\). Of the field \(\mathfrak K(\mathfrak S)\) we say that it has arisen from \(\mathfrak K\) by \emph{adjunction} of the system \(\mathfrak S\). The field \(\mathfrak K(\mathfrak S)\) can be equal to \(\mathfrak L\), and is, for example, equal to \(\mathfrak L\) when \(\mathfrak S=\mathfrak L\). But \(\mathfrak K(\mathfrak S)\) can also be equal to \(\mathfrak K\); this case occurs when all elements of \(\mathfrak S\) belong to \(\mathfrak K\). If from a field \(\mathfrak K\), by adjunction of a system \(\mathfrak S_1\), there arises a second field, and from this, by adjunction of a system \(\mathfrak S_2\), a third, and so forth, then, if \(\mathfrak S_1,\mathfrak S_2,\ldots,\mathfrak S_n\) have been adjoined successively, we denote the last field obtained by \(\mathfrak K(\mathfrak S_1,\mathfrak S_2,\ldots,\mathfrak S_n)\). As is easily seen, the final result does not depend on the order of the systems \(\mathfrak S\). --- Suppose that from a field \(\mathfrak K\), by adjunction of a system \(\mathfrak S\) of infinitely many elements, the field \(\mathfrak K(\mathfrak S)\) arises. Let \(\mathfrak U\) denote the system of those fields which arise from \(\mathfrak K\) by adjunction of one \emph{finite} subsystem of \(\mathfrak S\) at a time. Then all fields from \(\mathfrak U\) are contained in \(\mathfrak K(\mathfrak S)\). If \(\mathfrak K_1,\mathfrak K_2\) are any two fields from \(\mathfrak U\), then \(\mathfrak K_1=\mathfrak K(\mathfrak S_1)\), \(\mathfrak K_2=\mathfrak K(\mathfrak S_2)\), where \(\mathfrak S_1,\mathfrak S_2\) are finite subsystems of \(\mathfrak S\). If \(\mathfrak S_3\) denotes that subsystem of \(\mathfrak S\) which contains all elements from \(\mathfrak S_1\) and \(\mathfrak S_2\), but no other element, then \(\mathfrak S_3\) is also finite; the \NFolio{10}{177}field \(\mathfrak K_3=\mathfrak K(\mathfrak S_3)\), which contains \(\mathfrak K_1\) and \(\mathfrak K_2\), therefore also belongs to \(\mathfrak U\). Thus the system \(\mathfrak U\) satisfies the hypothesis of Theorem 2; hence there exists a definite field \(\mathfrak L\) which contains all fields of the system \(\mathfrak U\), therefore also \(\mathfrak K\) and all elements from \(\mathfrak S\), hence also \(\mathfrak K(\mathfrak S)\), but which also contains only such elements as occur in fields of the system \(\mathfrak U\). Since, however, all these elements already occur in \(\mathfrak K(\mathfrak S)\), the field in question is identical with \(\mathfrak K(\mathfrak S)\). We therefore obtain the theorem:

3. \emph{If \(\mathfrak S\) is an infinite system, then every element of the field \(\mathfrak K(\mathfrak S)\) --- and likewise every system of finitely many elements from \(\mathfrak K(\mathfrak S)\) --- occurs in a field which arises from \(\mathfrak K\) by adjunction of a finite subsystem of \(\mathfrak S\).}

\section*{§ 3. Integral domains.}

By an \emph{\Example{39}integral domain} we shall here mean a system with double composition which satisfies conditions 1. through 6. of § 1, does not consist only of the single element 0, possesses a unit, and in which the product of two elements different from 0 is always again different from 0. By a unit is meant here an element \(\varepsilon\) for which the equation \(x\varepsilon=x\) is satisfied by all elements of the system; it is immediately seen that no more than one unit can exist.

Every field is at the same time an integral domain, whereas the system of integers proves that not every integral domain is a field. --- The considerations made in § 2 about fields extend without further ado to integral domains. A subsystem \(\mathfrak J'\) of an integral domain \(\mathfrak J\) represents an integral domain if it contains the unit, and if the sum, difference, and product of two elements from \(\mathfrak J'\) always again belong to \(\mathfrak J'\). Theorems 1. and 2. of § 2 also hold for integral domains, as one immediately sees; in them one has only to replace the word (sub-)field everywhere by (sub-)integral domain. \emph{Adjunction} for integral domains we denote by square brackets, so that \(\mathfrak J[\mathfrak S]\) represents an integral domain \(\overline{\mathfrak J}\) which contains the integral domain \(\mathfrak J\) and the system of elements \(\mathfrak S\), and is so constituted that \(\mathfrak S\) is not already contained in an integral domain different from \(\overline{\mathfrak J}\) and lying between \(\mathfrak J\) and \(\overline{\mathfrak J}=\mathfrak J[\mathfrak S]\). \NFolio{10}{178}If \(\mathfrak J\) is a field, then according to this one must distinguish between \(\mathfrak J[\mathfrak S]\) and \(\mathfrak J(\mathfrak S)\). --- Now, as is immediately evident, Theorem 3 of § 2 can also be extended to integral domains.

If \(a\) and \(b\) are elements of an integral domain \(\mathfrak J\), we say: \emph{\(b\) is divisible by \(a\), \(a\) goes into \(b\), is a divisor of \(b\)}, and so forth, if in \(\mathfrak J\) there is an element \(x\) for which the equation \(ax=b\) is satisfied. If \(b\) and \(c\) are divisible by \(a\), then the same holds for \(b+c\), \(b-c\), and for \(b\cdot d\), where \(d\) is any element from \(\mathfrak J\). The concept of divisibility is, however, a relative one, depending on the integral domain under consideration: if the element \(b\) is not divisible by \(a\) in \(\mathfrak J\), it may nevertheless become divisible by \(a\) in an enlarged domain.

\emph{Formation of quotients:} --- Let an integral domain \(\mathfrak J\) be contained in a field \(\mathfrak L\). If by the individual letters we denote elements from \(\mathfrak J\), then in \(\mathfrak L\), according to the laws holding for every field, we have:

\Li{1)}{if one of the equations \(a=\frac{a'}{b'}\), \(\frac{a'}{b'}=a\), \(ab'=a'\) holds, then the other two also hold,}

\Li{2)}{from \(\frac ab=\frac{a'}{b'}\) follows \(ab'=a'b\), and conversely,}

\Li{3)}{\(\displaystyle \frac ab+\frac{a'}{b'}=\frac{ab'+a'b}{bb'}\), \(\displaystyle \frac ab\cdot\frac{a'}{b'}=\frac{aa'}{bb'}\),}

\Li{4)}{\(\displaystyle \frac ab-\frac{a'}{b'}=\frac{ab'-a'b}{bb'}\), \(\displaystyle \frac ab:\frac{a'}{b'}=\frac{ab'}{a'b}\).}

Of course it is assumed here that the denominators are different from 0, while otherwise the letters denote arbitrary elements from \(\mathfrak J\). From 3) and 4) it is seen that those elements of \(\mathfrak L\) which can be represented as quotients of elements from \(\mathfrak J\) form a field \(\mathfrak K\); from 1) --- since according to it \(\frac a\varepsilon=a\) --- it is seen that \(\mathfrak K\) contains the integral domain \(\mathfrak J\). We say: \(\mathfrak K\) arises from \(\mathfrak J\) by \emph{formation of quotients}. Such a field must therefore exist as soon as \(\mathfrak J\) can be contained at all in a field \(\mathfrak L\). To test this possibility, one therefore only has to investigate whether it is legitimate to define, for expressions of the form \(\frac ab\), the concepts \emph{equality, sum, product} by 1), 2), and 3), and whether in this way one arrives at a field containing \(\mathfrak J\). That this is in fact the case for every integral domain \(\mathfrak J\) is easily seen. If, for example, we examine the \NFolio{10}{179}definition of equality, then from the assumption \(\frac ab=\frac{a'}{b'}\), \(\frac{a'}{b'}=\frac{a''}{b''}\), there result by 2) the equations \(ab'=a'b\), \(a'b''=a''b'\); from these, according to the laws valid in \(\mathfrak J\), by multiplication, \(ab'a'b''=a'ba''b'\), hence, since \(b'\ne0\), \(ab''a'=a''ba'\), and, if \(a'\ne0\), \(ab''=a''b\). If, however, \(a'=0\), then from \(ab'=a'b\), \(a'b''=a''b'\), \(b\ne0\), \(b'\ne0\), it follows that \(a=0\), \(a''=0\), and hence again that \(ab''=a''b\). In every case it follows from \(\frac ab=\frac{a'}{b'}\), \(\frac{a'}{b'}=\frac{a''}{b''}\) that also \(\frac ab=\frac{a''}{b''}\); and the corresponding assertion holds, on the basis of 1), also when one considers not 3 quotients but perhaps only two and a single element from \(\mathfrak J\), and so forth. Further, from \(\frac ab=\frac{a'}{b'}\) it follows, on the basis of 2), that conversely \(\frac{a'}{b'}=\frac ab\). Finally, by 2), always \(\frac ab=\frac ab\). As far as the definitions of sum and product are concerned, one has to prove that they are unambiguous, i.e. that the result is not changed when one summand or factor is replaced by one equal to it. Once this has been done, it is proved that a system with double composition is present, and it remains to show that all 7 conditions stated in § 1 are satisfied. On the basis of 1), the field then contains the integral domain \(\mathfrak J\). --- All these investigations are disposed of in a manner similar to the proof of the legitimacy of the definition of equality given by 1) and 2), and it is therefore unnecessary to enter more closely into the details of the proof.

The field \(\mathfrak K\) which arises from \(\mathfrak J\) by formation of quotients is, of course, identical with \(\mathfrak J\) if \(\mathfrak J\) is a field. This case always occurs when \(\mathfrak J\) contains only finitely many, say \(m\), elements. For if then \(a\,(\ne0)\) and \(b\) are elements of \(\mathfrak J\), then as \(x\) runs through all \(m\) elements of \(\mathfrak J\), so too does \(ax\); hence it is once equal to \(b\), i.e. condition 7 of § 1 is satisfied, and \(\mathfrak J\) is a field. --- From isomorphic integral domains there arise, by formation of quotients, isomorphic fields, as is immediately evident.

\section*{§ 4. Prime fields. Characteristic.}

In order to gain an insight into the various possible types of fields, we must first start from the formation of the simplest fields, \NFolio{10}{180}and then investigate how, from fields once present, new ones can be derived by extension. The first task leads to the concept of the \emph{\Example{61}prime field}. By this we understand a field which has no subfield apart from itself. The following theorem holds:

1. \emph{In every field \(\mathfrak K\) there is contained one and only one prime field.} Namely, let \(\mathfrak U\) denote the system of all subfields of \(\mathfrak K\), and \(\mathfrak P\) their intersection. \(\mathfrak P\) is itself a field belonging to \(\mathfrak U\); and if \(\mathfrak P'\) is a subfield of \(\mathfrak P\), then \(\mathfrak P'\) likewise belongs to \(\mathfrak U\), hence must contain \(\mathfrak P\), and therefore is identical with \(\mathfrak P\). Thus \(\mathfrak P\) is a prime field. Conversely, if \(\mathfrak T\) is a subfield of \(\mathfrak K\), then \(\mathfrak P\) is a subfield of \(\mathfrak T\); if therefore \(\mathfrak T\) is to be a prime field, \(\mathfrak T\) must be identical with \(\mathfrak P\).

In the same way we define, as a \emph{prime integral domain}, one which contains no integral domain apart from itself. The intersection of all integral domains contained in an integral domain \(\mathfrak J\) represents the unique prime integral domain contained in \(\mathfrak J\).

Let \(\mathfrak K\) now be a system which for the time being we shall assume only to be an integral domain, and let \(\alpha\) be an element of \(\mathfrak K\). We put
\[ \alpha=1\alpha,\quad \alpha+\alpha=2\alpha,\quad 2\alpha+\alpha=3\alpha,\ldots, \]
where \(1,2,3,\ldots\) are to be understood as abbreviating symbols, but not as elements of \(\mathfrak K\). The elements \(\alpha,2\alpha,3\alpha,\ldots\) are called the \emph{natural multiples of \(\alpha\)}. If, further, \(-n\) denotes a negative integer, we put
\[ -(n\alpha)=(-n)\alpha. \]
By this, for every integer \(m\) the element \(m\alpha\) is defined. The elements \(m\alpha\) are called the \emph{integral multiples of \(\alpha\)}. For \(\alpha=\varepsilon\), if \(m,m'\) denote integers, the equations
\[m\varepsilon+m'\varepsilon=(m+m')\varepsilon,\quad m\varepsilon-m'\varepsilon=(m-m')\varepsilon,\quad (m\varepsilon)\cdot(m'\varepsilon)=(mm')\varepsilon \tag{1.}\]
result at once; from them it follows that the integral multiples of \(\varepsilon\) form an integral domain \(\mathfrak J\). Since every integral domain contained in \(\mathfrak K\) contains the unit \(\varepsilon\), and hence also the integral multiples of \(\varepsilon\), \(\mathfrak J\) represents the prime integral domain contained in \(\mathfrak K\). If \(\mathfrak K\) is a field and \(\mathfrak P\) is the prime field contained in \(\mathfrak K\), then \(\mathfrak P\) contains all elements of \(\mathfrak J\), and \NFolio{10}{181}hence also all quotients of elements of \(\mathfrak J\). But since these already form a field, the prime field \(\mathfrak P\) is exhausted by them.

\emph{Two cases are now conceivable:} either the integral multiples of \(\varepsilon\) are all distinct from one another, i.e. \(m\varepsilon=m'\varepsilon\) only when \(m=m'\), or that equation can also hold without this being so. In the first case one has a one-to-one relation between \(\mathfrak J\) and the system of integers, which by (1.) proves to be an isomorphism. If \(\mathfrak K\) is a field, it follows further from this that the prime field \(\mathfrak P\) contained in \(\mathfrak K\) is isomorphic to the field of rational numbers. In the second case there are natural multiples of \(\varepsilon\) which are equal to 0. If \(p\) is the smallest natural number for which \(p\cdot\varepsilon=0\), and if \(m,m'\) are natural numbers \(<p\), then from \(m\varepsilon\ne0\), \(m'\varepsilon\ne0\) it follows that \((mm')\varepsilon=(m\varepsilon)\cdot(m'\varepsilon)\ne0=p\varepsilon\), and hence \(mm'\ne p\). Thus \(p\) is not the product of any two smaller numbers, and is therefore prime. We call \(p\) the \emph{\Example{10}characteristic} of \(\mathfrak K\), while in the case first discussed we assign the \emph{characteristic} 0 to \(\mathfrak K\). \emph{Accordingly every integral domain has a characteristic, which is either 0 or a prime number.} If the characteristic is a prime number \(p\), it further follows that \(m\varepsilon=m'\varepsilon\) holds if and only if \(m\equiv m'\pmod p\). In connection with equations (1.), this shows that here the prime integral domain \(\mathfrak J\) is isomorphic to the system of residue classes modulo the prime number \(p\); and since this system is already a field, here \(\mathfrak J=\mathfrak P\). Thus we obtain:

2. \emph{The only prime fields which exist are the fields of the type of the field of rational numbers (which from now on we denote by \(\mathfrak P_0\)) and those of the type of the residue-class system modulo a prime number \(p\) (from now on denoted by \(\mathfrak P_p\)).}

From the preceding it follows further:

3. \emph{All subfields of a field \(\mathfrak K\) have the same characteristic as \(\mathfrak K\).}

If \(\alpha\) is any element of a field \(\mathfrak K\), and \(m\) is an integer, then \(m\alpha=(m\varepsilon)\cdot\alpha\); thus, if \(\alpha\ne0\), then \(m\alpha\) is equal to 0 only when \(m\varepsilon=0\). Hence:

4. \emph{An integral multiple \(m\alpha\) of a non-zero element \(\alpha\) in the field \(\mathfrak K\) is equal to 0 if and only if either \(m=0\), or the characteristic of \(\mathfrak K\) is a prime number and \(m\) is divisible by this prime number.}

Of course these theorems also hold for integral domains.

\NFolio{10}{182}\section*{§ 5. Equivalent extensions. Simple extensions. Transcendental and algebraic elements. Adjunction of a transcendental element. Integral and rational functions.}

If \(\mathfrak L\) and \(\mathfrak L'\) are extension fields of a field \(\mathfrak K\), we say: \emph{\(\mathfrak L\) and \(\mathfrak L'\) represent \emph{equivalent} extensions of \(\mathfrak K\)}, if \(\mathfrak L\) and \(\mathfrak L'\) can be mapped isomorphically onto one another in such a way that every element of \(\mathfrak K\) corresponds to itself. --- Thus the equivalence of two extensions \(\mathfrak L,\mathfrak L'\) presupposes an isomorphism; but non-equivalent extensions of a field may very well give isomorphic fields. --- If the problem is to extend a field so that the newly arisen field satisfies certain conditions, and if it turns out that all extensions satisfying the imposed conditions are equivalent, then we say that \emph{the extension problem has essentially only one solution}. In this sense, for example, the problem of extending the field \(\mathfrak R\) of real numbers so that every element of the new field satisfies an algebraic equation in \(\mathfrak R\), but not every element is already contained in \(\mathfrak R\), is solvable in essentially only one way.

The simplest extensions of a field \(\mathfrak K\) are those which arise from \(\mathfrak K\) by adjoining a single element. We call these \emph{\Example{20}simple} extensions, and, if \(\mathfrak L\) is such an extension, we call every element \(\alpha\) of \(\mathfrak L\) for which \(\mathfrak K(\alpha)=\mathfrak L\) a \emph{primitive element of \(\mathfrak L\) with respect to \(\mathfrak K\)}. --- Let the field \(\mathfrak K(x)\) arise from \(\mathfrak K\) by adjoining an element \(x\). Between \(\mathfrak K\) and \(\mathfrak K(x)\) lies the integral domain \(\mathfrak K[x]\) (§ 3). It contains all elements of the form
\[ c_0+c_1x+c_2x^2+\cdots+c_nx^n, \]
where the coefficients \(c\) are arbitrary elements of \(\mathfrak K\). For more convenient notation we think of the named elements of \(\mathfrak K[x]\) as written in the form of infinite series
\[\sum c_k x^k, \tag{1.}\]
where of course it is always assumed that from some index \(k\) on all coefficients are equal to 0. \NFolio{10}{183}Then the equations
\[\begin{cases} \displaystyle \sum a_kx^k+\sum b_kx^k=\sum(a_k+b_k)x^k,\\[0.45em] \displaystyle \left(\sum a_kx^k\right)\cdot\left(\sum b_kx^k\right)=\sum c_kx^k,\quad (c_k=a_0b_k+a_1b_{k-1}+\cdots+a_kb_0), \end{cases} \tag{2.}\]
and
\[\sum a_kx^k-\sum b_kx^k=\sum(a_k-b_k)x^k \tag{3.}\]
hold. They show that the elements of the form (1.) reproduce themselves under addition, subtraction, and multiplication. Since all elements of \(\mathfrak K\), in particular also \(\varepsilon\), are among the elements of the form (1.), these elements form an integral domain containing \(\mathfrak K\); and since it also contains \(x\), it must be identical with \(\mathfrak K[x]\). The field \(\mathfrak K(x)\) contains the integral domain \(\mathfrak K[x]\), hence also a definite field \(\mathfrak L\) arising from \(\mathfrak K[x]\) by formation of quotients (§ 3). But since \(\mathfrak L\) contains both \(\mathfrak K\) and \(x\), \(\mathfrak K(x)\) is identical with \(\mathfrak L\).

As in the formation of the simplest \emph{fields}, so also in the formation of the simplest \emph{extensions} we have to distinguish two cases. The first corresponds to the assumption that two elements \(\sum a_kx^k\), \(\sum b_kx^k\) of \(\mathfrak K[x]\) are equal only when \(a_k=b_k\) for every \(k\); the second is the contrary case. In the first case we call the element \(x\) \emph{\Example{75}transcendental}, in the second \emph{algebraic with respect to \(\mathfrak K\)}. We shall also introduce here some further terminology that will be important later. If \(\mathfrak L\) is any extension field of \(\mathfrak K\), then \(n\) elements \(\alpha_1,\ldots,\alpha_n\) of \(\mathfrak L\) are called \emph{linearly dependent} or \emph{linearly independent with respect to \(\mathfrak K\)} according as a homogeneous linear relation
\[ a_0\alpha_0+\cdots+a_n\alpha_n=0,\Sic{10-1} \]
in which the coefficients \(a\) are elements of \(\mathfrak K\) and are not all equal to 0, exists or does not exist. The elements \(\alpha_1,\ldots,\alpha_n\) need not all be distinct from one another; but it is clear that if equal ones occur among them, they are always linearly dependent. We also note that the elements \(\alpha_1,\ldots,\alpha_n\) are linearly dependent if even a part of them is linearly dependent. On this basis we arrive at an extension of our definition to systems of infinitely many elements. A system \(\mathfrak S\) of infinitely many elements \NFolio{10}{184}from \(\mathfrak L\) is called linearly dependent or independent with respect to \(\mathfrak K\) according as there exists, or does not exist, a \emph{finite} subsystem of \(\mathfrak S\) which is linearly dependent with respect to \(\mathfrak K\). The distinction made above between (relatively) transcendental and algebraic elements can now also be formulated as follows: \emph{The element \(x\) is transcendental or algebraic with respect to \(\mathfrak K\) according as its powers}
\[ \varepsilon,x,x^2,\ldots x^n,\ldots \]
\emph{are linearly independent or dependent with respect to \(\mathfrak K\).}

We first consider the adjunction of a \emph{transcendental} element, which alone will be treated in the present section. Here the following holds.

1. \emph{Every field \(\mathfrak K\) can be extended by adjoining a transcendental element \(x\).}

Namely, using the elements of \(\mathfrak K\) we form all expressions of the form (1.), stipulate that two such expressions \(\sum a_kx^k\), \(\sum b_kx^k\) are to count as equal only when \(a_k=b_k\) for every \(k\), and set equations (2.) as definitions for addition and multiplication. We have thereby created a system with double composition containing \(\mathfrak K\), which, as direct calculation immediately gives, satisfies conditions 1.--6. of § 1. Further, if \(\alpha=\sum a_kx^k\) and \(\beta=\sum b_kx^k\) are two non-zero elements of this system, and if \(a_m,b_n\) are the last coefficients different from 0, then in the product \(\alpha\cdot\beta=\sum c_kx^k\) the coefficient \(c_{m+n}=a_m\cdot b_n\ne0\), hence \(\alpha\cdot\beta\ne0\). Since the system also contains a unit, it is an integral domain \(\mathfrak J\), and since all elements of \(\mathfrak J\) are formed from \(x\) and the elements of \(\mathfrak K\) by addition and multiplication, \(\mathfrak J=\mathfrak K[x]\). From \(\mathfrak J\), however, as from every integral domain, one obtains by formation of quotients a field, the field \(\mathfrak K(x)\).

2. \emph{All extensions of a field which arise by adjoining a transcendental element are equivalent.}

For if \(\mathfrak K(x)\) and \(\mathfrak K(y)\) are two such extensions, and to every element of \(\mathfrak K(x)\), thought of as represented in the form of a quotient of two elements of the form (1.), one assigns that element of \(\mathfrak K(y)\) which is obtained by replacing \(x\) by \(y\), then it is \NFolio{10}{185}easy to see that one has an isomorphic relation between \(\mathfrak K(x)\) and \(\mathfrak K(y)\) in which every element of \(\mathfrak K\) corresponds to itself.

The elements of the field \(\mathfrak K(x)\) are also called \emph{rational functions}; the elements of the integral domain \(\mathfrak K[x]\) are called \emph{integral functions of the transcendental or indeterminate \(x\) in the field \(\mathfrak K\)}. For their notation we use, in the usual way, function symbols \(f(x)\), \(g(x)\), and so on. An integral function
\[ f(x)=c_0+c_1x+\cdots+c_nx^n \]
is said to be of \emph{degree \(n\)} if \(c_n\ne0\); thus the integral functions of degree 0 are represented by the non-zero elements of \(\mathfrak K\). We assign no degree to the element 0; however, if it is asserted of an integral function that its degree lies below a certain bound, the case that the function is equal to 0 is always to be included.

If \(f(x)\) and \(g(x)\) are integral functions of the indeterminate \(x\) in the field \(\mathfrak K\), with \(g(x)\ne0\) and \(n\) the degree of \(g(x)\), then by the familiar division process in the field \(\mathfrak K\) one can determine two integral functions \(q(x)\) and \(r(x)\) such that, first,
\[f(x)=q(x)\cdot g(x)+r(x) \tag{4.}\]
and, second, the degree of \(r(x)\) is \(<n\). The functions \(q(x)\) and \(r(x)\) are uniquely determined by these two requirements. The equation \(r(x)=0\) says that \(f(x)\) is divisible by \(g(x)\). It may also happen that each of the functions \(f(x)\), \(g(x)\) is divisible by the other; then they differ only by a factor of degree 0, hence by an element of \(\mathfrak K\). In all questions concerning divisibility, two such functions are to be regarded as essentially equal. The unique determination of the functions \(q(x),r(x)\) occurring in (4.) is the reason that, for these questions, unlike the questions of irreducibility treated later, it is immaterial in which field \(\mathfrak K\) the functions are considered; it need only be a field to which the coefficients of the functions belong as elements, while \(x\) is transcendental with respect to it. --- This also applies to the question of the \emph{greatest common divisor} \(t(x)\) of two integral functions \(f(x),g(x)\), in which every common divisor of \(f(x)\) and \(g(x)\) is contained. The function \(t(x)\) is equal to 0 if \NFolio{10}{186}\(f(x)=0\), \(g(x)=0\); otherwise it is different from 0 and determined only up to a factor of degree 0. To fix \(t(x)\) uniquely, we stipulate that the coefficient of the highest power of \(x\) shall be the unit, and we denote the greatest common divisor \(t(x)\) of \(f(x)\) and \(g(x)\) so determined by
\[ (f(x),g(x)). \]

Euler's\Sic{10-2} procedure teaches how to find \(t(x)\) and how to represent it in the form
\[t(x)=f(x)\cdot g_1(x)+g(x)\cdot f_1(x). \tag{5.}\]
The integral functions \(f_1(x),g_1(x)\) occurring here are uniquely determined if it is required that their degrees be respectively smaller than the degrees of \(f(x)\) and \(g(x)\); like \(t(x)\), they belong to every field to which the functions \(f(x),g(x)\) belong. The equation
\[ (f(x),g(x))=\varepsilon \]
expresses that \(f(x)\) and \(g(x)\) are relatively prime.

From Euler's\Sic{10-3} algorithm one proceeds, in the usual way, to the further theorems:

3. \emph{If \(f(x)\) is relatively prime to \(g(x)\) and \(f(x)\cdot h(x)\) is divisible by \(g(x)\), then \(h(x)\) is divisible by \(g(x)\).}

4. \emph{If \(f(x)\) and \(h(x)\) are relatively prime to \(g(x)\), then \(f(x)\cdot h(x)\) is also relatively prime to \(g(x)\).}

Let the field \(\mathfrak K\) be extended by adjoining a transcendental element \(x\) to \(\mathfrak K(x)\). Every element \(\xi\) of \(\mathfrak K(x)\) can then be represented in infinitely many ways as a quotient of two elements \(f(x),g(x)\) of \(\mathfrak K[x]\). By cancelling by the greatest common divisor one can arrange that numerator and denominator are relatively prime; then by multiplying numerator and denominator by an element of \(\mathfrak K\) one can arrange that in the denominator the coefficient of the highest power is equal to \(\varepsilon\). In this way we obtain a ``reduced'' representation of \(\xi\), and there is only one such representation. Indeed, suppose two reduced representations of \(\xi\) are given,
\[ \xi=\frac{f(x)}{g(x)}=\frac{f_1(x)}{g_1(x)}. \]
Then it follows that
\NFolio{10}{187}\[ f(x)\cdot g_1(x)=f_1(x)\cdot g(x). \]
Since \(g(x)\) is relatively prime to \(f(x)\), but divides the product \(f(x)\cdot g_1(x)\), it follows that \(g(x)\) must divide \(g_1(x)\). Likewise \(g_1(x)\) must divide \(g(x)\); and since both functions have \(\varepsilon\) as the coefficient of the highest power, we get \(g(x)=g_1(x)\), \(f(x)\cdot g(x)=f_1(x)\cdot g(x)\), hence also \(f(x)=f_1(x)\). --- Let again \(\xi=\frac{f(x)}{g(x)}\) denote the reduced representation of the element \(\xi\) of \(\mathfrak K(x)\). Assume that \(\xi\) is algebraic with respect to \(\mathfrak K\). Then there is a relation of the form
\[c_0+c_1\xi+\cdots+c_n\xi^n=0, \tag{6.}\]
where the coefficients \(c\) belong to the field \(\mathfrak K\) and where we may suppose \(c_n\ne0\). If \(\xi\ne0\), we may also suppose \(c_0\ne0\). For if \(c_\mu\) is the first coefficient different from 0, then (6.) implies the equation
\[ c_\mu+c_{\mu+1}\xi+\cdots+c_n\xi^{n-\mu}=0, \]
in which again the term free of \(\xi\) is non-zero. Thus, assuming at once that \(c_0\ne0\), and multiplying (6.) by \((g(x))^n\), we obtain an equation to which we can give the forms
\[ g(x)\bigl[c_0(g(x))^{n-1}+\cdots+c_{n-1}(f(x))^{n-1}\bigr]=-c_n(f(x))^n, \]
\[ -c_0(g(x))^n=f(x)\bigl[c_1(g(x))^{n-1}+\cdots+c_n(f(x))^{n-1}\bigr]. \]
From these it is clear that \((f(x))^n\) is divisible by \(g(x)\) and \((g(x))^n\) by \(f(x)\). But since \(f(x)\) and \(g(x)\) are relatively prime, by 4. this is possible only when \(f(x)\) and \(g(x)\) have degree 0, hence when \(\xi\) is an element of the field \(\mathfrak K\). Thus we have the theorem:

5. \emph{In the field \(\mathfrak K(x)\), which arises from \(\mathfrak K\) by adjoining a transcendental element \(x\), all elements except those of \(\mathfrak K\) itself are transcendental with respect to \(\mathfrak K\).}

This theorem, which has its counterpart in Theorem 3 of § 6, shows that the extensions obtained by adjoining a transcendental element are quite different from those supplied by adjoining an algebraic element.

In the field \(\mathfrak K(x)\), which arises from \(\mathfrak K\) by adjoining the transcendental element \(x\), all elements are rational functions \NFolio{10}{188}of \(x\), or of course also of any other primitive element; by contrast, the distinction of the elements of \(\mathfrak K(x)\) into \emph{integral} and \emph{fractional} depends on a particular element \(x\). A concept independent of the choice of primitive element is, as will still be shown, the \emph{degree of a rational function} \(R(x)\). If \(R(x)=\frac{f(x)}{g(x)}\) is the representation of \(R(x)\) in reduced form, and if \(m\) and \(n\) are the degrees of \(f(x)\) and \(g(x)\), then the \emph{degree} of the rational function \(R(x)\) is the larger of the numbers \(m\) and \(n\), and, if they are equal, the common number \(m=n\). We prove:

6. \emph{A rational function of degree \(n\) of a rational function of degree \(\nu\) (\(n>0\), \(\nu>0\)) is a function of degree \(n\cdot\nu\).}

Let, in reduced representation,
\[R(x)=\frac{f(x)}{g(x)},\qquad \Rho(x)=\frac{\varphi(x)}{\psi(x)} \tag{7.}\]
be rational functions of \(x\) in the field \(\mathfrak K\), and let \(n\) and \(\nu\) be their degrees,
\[\begin{cases} f(x)=a_0x^n+\cdots+a_n, \qquad g(x)=b_0x^n+\cdots+b_n,\\ \varphi(x)=\alpha_0x^\nu+\cdots+\alpha_\nu, \qquad \psi(x)=\beta_0x^\nu+\cdots+\beta_\nu. \end{cases} \tag{8.}\]
Then neither the elements \(a_0,b_0\) nor the elements \(\alpha_0,\beta_0\) can vanish simultaneously. Since \(f(x)\) and \(g(x)\) are relatively prime, two integral functions \(f_1(x),g_1(x)\) of degrees \(<n\) can be chosen so that
\[f(x)\cdot g_1(x)+g(x)\cdot f_1(x)=\varepsilon. \tag{9.}\]
Put
\[\gamma=a_0\alpha_0^n+a_1\alpha_0^{n-1}\beta_0+\cdots+a_n\beta_0^n, \qquad \delta=b_0\alpha_0^n+b_1\alpha_0^{n-1}\beta_0+\cdots+b_n\beta_0^n. \tag{10.}\]
If \(\beta_0\ne0\), then
\[ \gamma=f\!\left(\frac{\alpha_0}{\beta_0}\right)\beta_0^n, \qquad \delta=g\!\left(\frac{\alpha_0}{\beta_0}\right)\beta_0^n, \]
and so by (9.)
\[ \gamma g_1\!\left(\frac{\alpha_0}{\beta_0}\right)+\delta f_1\!\left(\frac{\alpha_0}{\beta_0}\right)=\beta_0^n\ne0. \]
Thus \(\gamma\) and \(\delta\) cannot both be 0. The same is also the case when \(\beta_0=0\). For then \(\alpha_0\ne0\), \(\gamma=a_0\alpha_0^n\), \(\delta=b_0\alpha_0^n\), and the assertion follows because \(a_0\) and \(b_0\) do not both vanish. \NFolio{10}{189}But now \(\gamma\) and \(\delta\) are the coefficients of the \(n\cdot\nu\)-th power of \(x\) in the integral functions
\[\begin{cases} \sigma(x)=a_0\varphi^n+a_1\varphi^{n-1}\psi+\cdots+a_n\psi^n,\\ \tau(x)=b_0\varphi^n+b_1\varphi^{n-1}\psi+\cdots+b_n\psi^n \end{cases} \tag{11.}\]
(where \(\varphi\) and \(\psi\) are written for \(\varphi(x)\) and \(\psi(x)\)). Of the functions \(\sigma(x)\) and \(\tau(x)\), neither of which, as is clear from (11.) and (8.), exceeds degree \(n\cdot\nu\), at least one must therefore attain this degree. By (8.)
\[\sigma(x)=f\!\left(\frac{\varphi}{\psi}\right)\psi^n, \qquad \tau(x)=g\!\left(\frac{\varphi}{\psi}\right)\psi^n, \tag{12.}\]
and hence, by (7.),
\[R(\Rho(x))=\frac{\sigma(x)}{\tau(x)}. \tag{13.}\]
From (12.) and (9.) it follows that
\[\sigma(x)\cdot g_1\!\left(\frac{\varphi}{\psi}\right)\psi^{n-1}+\tau(x)\cdot f_1\!\left(\frac{\varphi}{\psi}\right)\psi^{n-1}=\psi^{2n-1}, \tag{14.}\]
and here \(g_1\!\left(\frac{\varphi}{\psi}\right)\psi^{n-1}\) and \(f_1\!\left(\frac{\varphi}{\psi}\right)\psi^{n-1}\) are integral functions of \(x\). Applying the notation introduced above for the greatest common divisor, put
\[(\sigma(x),\tau(x))=t(x), \tag{15.}\]
\[(t(x),\psi(x))=u(x). \tag{16.}\]
Then \(u(x)\) divides \(\sigma(x)\), \(\tau(x)\), and \(\psi(x)\), hence, by (11.), also divides \(\varphi^n\). But since \(\varphi(x)\) and \(\psi(x)\) are relatively prime, we must have \(u(x)=\varepsilon\). Thus \(t(x)\) is relatively prime to \(\psi(x)\), and hence also to \(\psi^{2n-1}\). From (15.) and (14.), however, it follows that \(t(x)\) divides \(\psi^{2n-1}\). Therefore \(t(x)=\varepsilon\), that is, the functions \(\sigma(x)\) and \(\tau(x)\) are relatively prime. Since at least one of them has degree \(n\cdot\nu\) and neither has a higher degree, it follows from (13.) that the degree of the rational function \(R(\Rho(x))\) is \(n\cdot\nu\), which was to be proved.

\NFolio{10}{190}In the preceding proof we used the theorem that equations holding between rational functions of a transcendental element \(x\) in a field \(\mathfrak K\) remain correct when any element of the field \(\mathfrak K\), or of any extension field of \(\mathfrak K\), is substituted for \(x\), provided only that this substitution introduces no vanishing denominators. This theorem is an immediate consequence of the fact that, for equality, sum, and product of two rational functions of a transcendental element, only such stipulations were made as hold for every element \(x\) on the basis of the general properties of fields, whether that element is transcendental or not.

If \(y\) is an element of the field \(\mathfrak K(x)\), then \(\mathfrak K(y)\) is a field between \(\mathfrak K\) and \(\mathfrak K(x)\). Every element of \(\mathfrak K(y)\), viewed as a rational function of \(x\) in \(\mathfrak K\), has a degree which by 6. is divisible by the degree \(n\) of the element \(y\). If \(y\) is to be a primitive element of \(\mathfrak K(x)\) with respect to \(\mathfrak K\), so that \(\mathfrak K(y)=\mathfrak K(x)\), then the degree of the element \(x\), namely 1, must also be divisible by \(n\), hence \(n=1\). This condition is also sufficient. Indeed, if \(y=\frac{ax+b}{cx+d}\) has degree 1, then, as is easy to see, \(ad-bc\ne0\), and \(x=\frac{dy-b}{-cy+a}\); hence \(x\) belongs to the field \(\mathfrak K(y)\), and \(\mathfrak K(y)=\mathfrak K(x)\). Thus:

7. \emph{The primitive elements of the field \(\mathfrak K(x)\) are the rational functions of degree 1.}

If \(z\) is any element of the field \(\mathfrak K(x)=\mathfrak K(y)\), which arises from \(\mathfrak K\) by adjoining the transcendental element \(x\) or \(y\), then \(z\) can be represented as a rational function of \(x\) or of \(y\):
\[ z=R(x)=R_1(y). \]
Since \(y\), considered as a function of \(x\), has degree 1, it follows from 6. that the degree of \(R(x)\) in \(x\) is equal to the degree of \(R_1(y)\) in \(y\). Hence:

8. \emph{If the field \(\mathfrak L\) can be obtained from \(\mathfrak K\) by adjoining a transcendental element, then every element of \(\mathfrak L\) has a definite degree with respect to \(\mathfrak K\), independent of the choice of primitive element.}

We also prove the following theorem:

\NFolio{10}{191}9. \emph{Suppose that \(n\) elements \(x_1,x_2,\ldots,x_n\) are successively adjoined to a field \(\mathfrak K_0\), so that the fields}
\[ \mathfrak K_0(x_1)=\mathfrak K_1, \quad \mathfrak K_1(x_2)=\mathfrak K_2,\ldots, \quad \mathfrak K_{n-1}(x_n)=\mathfrak K_n \]
\emph{arise, and that every element \(x_k\) \((k=1,\ldots,n)\) is transcendental with respect to \(\mathfrak K_{k-1}\). Then every element \(x_k\) is transcendental with respect to the field obtained from \(\mathfrak K_0\) by adjoining the remaining \(n-1\) elements.}

Proof: We first show that \(x_1\) is transcendental with respect to the field \(\mathfrak K_0(x_2)\). If this were not the case, there would be a relation
\[c_0+c_1x_1+c_2x_1^2+\cdots+c_mx_1^m=0, \tag{17.}\]
where the coefficients \(c\) are elements of \(\mathfrak K_0(x_2)\) and are not all equal to 0. Think of the coefficients \(c\) as written as quotients of elements of \(\mathfrak K_0[x_2]\) and multiply (17.) by the denominators; one obtains a relation of the same form (17.) in which the coefficients \(c\) are now elements of \(\mathfrak K_0[x_2]\) and again are not all equal to 0. Let, for example,
\[ c_k=c_{k0}+c_{k1}x_2+\cdots+c_{kr}x_2^r\ne0. \]
Then at least one of the coefficients \(c_{k0},c_{k1},\ldots,c_{kr}\), all of which are elements of \(\mathfrak K_0\), say \(c_{kl}\), is different from 0. If the left hand side of (17.) is now ordered by powers of \(x_2\), one obtains
\[C_0+C_1x_2+C_2x_2^2+\cdots+C_sx_2^s=0, \tag{18.}\]
where the coefficients \(C\) are elements of \(\mathfrak K_0[x_1]\), hence also of \(\mathfrak K_0(x_1)\), and where \(C_l\ne0\), since the coefficient of the power \(x_1^k\) occurring in \(C_l\) is \(c_{kl}\ne0\). But (18.) would imply that \(x_2\) is algebraic with respect to \(\mathfrak K_0(x_1)=\mathfrak K_1\). Since this contradicts the hypothesis, \(x_1\) is transcendental with respect to \(\mathfrak K_0(x_2)\). --- Thus Theorem 9 is proved in the case \(n=2\). If \(n>2\), one can proceed inductively. The fields \(\mathfrak K_2,\mathfrak K_3,\ldots,\mathfrak K_n\) arise from \(\mathfrak K_1\) by successively adjoining the \(n-1\) elements \(x_2,x_3,\ldots,x_n\). Since \(x_k\,(k\ge2)\) is transcendental with respect to \(\mathfrak K_{k-1}\), it may be regarded as proved that each element \(x_k\,(k\ge2)\) is transcendental with respect to the field \(\mathfrak K'_k\) obtained from \(\mathfrak K_1\) by adjoining the remaining elements of the sequence \(x_2,x_3,\ldots,x_n\). This \NFolio{10}{192}field \(\mathfrak K'_k\) is identical with the field obtained from \(\mathfrak K_0\) by adjoining the elements \(x_1,\ldots,x_n\) with the exception of \(x_k\). It remains only to show that \(x_1\) is also transcendental with respect to \(\mathfrak K_0(x_2,x_3,\ldots,x_n)\). Put \(\mathfrak K_0(x_2)=\mathfrak K'_1\). As has already been shown, \(x_1\) is transcendental with respect to \(\mathfrak K'_1\). From \(\mathfrak K'_1\) one obtains the fields \(\mathfrak K_2,\mathfrak K_3,\ldots,\mathfrak K_n\) by adjoining successively \(x_1,x_3,\ldots,x_n\). Since these are again only \(n-1\) elements, it follows that \(x_1\) is transcendental with respect to \(\mathfrak K'_1(x_3,x_4,\ldots,x_n)\); and since \(\mathfrak K'_1(x_3,x_4,\ldots,x_n)=\mathfrak K_0(x_2,x_3,\ldots,x_n)\), the assertion is proved also in this case.

We say of the field \(\mathfrak K_n\) that it arises from \(\mathfrak K_0\) by adjoining \(n\) transcendentals or indeterminates \(x_1,x_2,\ldots,x_n\), and we call the elements of \(\mathfrak K_n\) \emph{rational functions}, and those of the integral domain \(\mathfrak K_0[x_1,x_2,\ldots,x_n]\) \emph{integral functions} of these indeterminates. --- Repeated application of Theorem 2 gives the following general fact: two extensions \(\mathfrak L\) and \(\mathfrak M\) of a field \(\mathfrak K\), each of which is derived by adjoining \(n\) transcendentals to \(\mathfrak K\), are equivalent. If \(\mathfrak L=\mathfrak K(x_1,\ldots,x_n)\) and \(\mathfrak M=\mathfrak K(y_1,\ldots,y_n)\), then there is a definite isomorphic relation between \(\mathfrak L\) and \(\mathfrak M\) which assigns the elements \(y_1,\ldots,y_n\) to the elements \(x_1,\ldots,x_n\) and makes every element of \(\mathfrak K\) correspond to itself.

\section*{§ 6. Adjunction of an algebraic element.}

Let \(f(x)\) be an integral function of degree \(n\) in a field \(\mathfrak K\), and let \(\alpha\) be an element of \(\mathfrak K\). By division by \(x-\alpha\) one obtains
\[f(x)=(x-\alpha)q(x)+r, \tag{1.}\]
where \(q(x)\) is a function of degree \(n-1\) in \(\mathfrak K\) and \(r\) is an element of \(\mathfrak K\). From (1.) it follows that \(f(\alpha)=r\); hence, if \(\alpha\) is a zero of \(f(x)\), that is, if \(f(\alpha)=0\), we have the decomposition of \(f(x)\) into \((x-\alpha)\cdot q(x)\), from which one further concludes that an integral function of degree \(n\) in a field cannot have more than \(n\) zeros. --- From the representation of the greatest common divisor \(t(x)\) of two integral functions \(f(x),g(x)\) in § 5, (5.), it follows that every common zero of \(f(x)\) and \(g(x)\) must be a zero of \(t(x)\), and therefore that relatively prime functions have no common zero.

\NFolio{10}{193}\emph{Reducible and irreducible functions.} --- An integral function \(f(x)\) of degree \(n\ge1\), whose coefficients belong to a field \(\mathfrak K\), is called \emph{reducible in \(\mathfrak K\)} if there are in \(\mathfrak K\) two integral functions of smaller degree whose product is equal to \(f(x)\); otherwise \(f(x)\) is called \emph{irreducible in \(\mathfrak K\)}. If \(\mathfrak K_1\) is a subfield of \(\mathfrak K\) and the coefficients of \(f(x)\) already belong to \(\mathfrak K_1\), then it is clear that if \(f(x)\) is irreducible in \(\mathfrak K\), it must also be irreducible in \(\mathfrak K_1\); on the other hand, \(f(x)\) can be irreducible in \(\mathfrak K_1\) and reducible in \(\mathfrak K\). --- Since a function \(\varphi(x)\) irreducible in the field \(\mathfrak K\) is relatively prime to every other function from \(\mathfrak K\) which it does not divide, by § 5, 4. the product of two integral functions \(f(x),g(x)\) from \(\mathfrak K\) is divisible by \(\varphi(x)\) only if at least one of the two functions \(f(x),g(x)\) is divisible by \(\varphi(x)\). From this one concludes in the usual way that every integral function \(f(x)\) from \(\mathfrak K\) can be decomposed into irreducible factors in only one way. Of course factors of degree zero are to be disregarded\footnote{On the extension of these theorems to functions of several variables, see Weber, Math. Ann. 43, p. 521 ff., § 3.}.

Let \(\varphi(x)\) be an integral function of the indeterminate \(x\) in the field \(\mathfrak K\), with degree \(n\,(\ge1)\), and call two elements \(g_1(x),g_2(x)\) of \(\mathfrak K[x]\) \emph{congruent modulo \(\varphi(x)\)},
\[ g_1(x)\equiv g_2(x)\quad \mathrm{mod.}\ \varphi(x), \]
if \(g_1(x)-g_2(x)\) is divisible by \(\varphi(x)\). Then all functions that are congruent to a given one are also congruent to one another, and every function \(f(x)\) is congruent to a \emph{reduced} function, i.e. to a function whose degree is \(<n\). From two congruences
\[ g_1(x)\equiv g_2(x),\qquad h_1(x)\equiv h_2(x)\quad \mathrm{mod.}\ \varphi(x) \]
we obtain the congruences
\[ g_1(x)+h_1(x)\equiv g_2(x)+h_2(x),\qquad g_1(x)\cdot h_1(x)\equiv g_2(x)\cdot h_2(x)\quad \mathrm{mod.}\ \varphi(x). \]

If, therefore, congruent functions are collected into one \emph{residue class}, then by two such classes \(A,B\) two further classes \(C,D\) are uniquely determined in such a way that, whenever \(g(x)\) is any element of \NFolio{10}{194}\(A\) and \(h(x)\) one of \(B\), \(g(x)+h(x)\) belongs to \(C\) and \(g(x)\cdot h(x)\) belongs to \(D\). Thus, putting
\[ A+B=C,\qquad A\cdot B=D, \]
the \Example{68}residue classes form a system with double composition; and from the fact that the integral domain \(\mathfrak K[x]\) satisfies conditions 1. through 6. of § 1, the same is easily inferred for the residue-class system. The \emph{zero class}, which may be denoted by 0, consists here of the functions divisible by \(\varphi(x)\). If \(\varphi(x)\) is reducible and
\[g(x)\cdot h(x)=\varphi(x) \tag{2.}\]
is a decomposition, and if \(A\) and \(B\) denote the residue classes to which \(g(x)\) and \(h(x)\) respectively belong, then by (2.) we have
\[ A\ne0,\qquad B\ne0,\qquad A\cdot B=0. \]
On the other hand, assume that \(\varphi(x)\) is irreducible. Then a product of two functions is divisible by \(\varphi(x)\) only if at least one factor is divisible by \(\varphi(x)\), and therefore a product of two residue classes is equal to 0 only if at least one factor is equal to 0. It further follows that from \(A\ne0\) and \(AB=AC\) one always obtains \(B=C\). Finally, let \(A\) and \(B\) be two residue classes, let \(A\ne0\), and let \(f(x),g(x)\) be functions from \(A\) and \(B\) respectively. Then \(f(x)\) is relatively prime to \(\varphi(x)\); hence two elements \(\psi(x),\chi(x)\) of \(\mathfrak K[x]\) can be chosen such that
\[ f(x)\cdot\psi(x)+\varphi(x)\cdot\chi(x)=\varepsilon, \]
and so
\[f(x)\cdot(\psi(x)\cdot g(x))\equiv g(x)\quad \mathrm{mod.}\ \varphi(x). \tag{3.}\]
If \(C\) denotes the residue class to which the function \(\psi(x)\cdot g(x)\) belongs, then by (3.)
\[ A\cdot C=B, \]
and thus the residue-class system also satisfies condition 7. of § 1. We therefore obtain the theorem:

\NFolio{10}{195}1. \emph{The residue-class system belonging to the integral function \(\varphi(x)\) from \(\mathfrak K\) represents a field if \(\varphi(x)\) is irreducible in \(\mathfrak K\).}

Now let \(\mathfrak K(j)\) be a field arising from \(\mathfrak K\) by adjoining an algebraic element \(j\). Then the powers
\[ \varepsilon,j,j^2,\ldots\quad\text{in inf.} \]
are linearly dependent; and if \(n\) is the smallest number for which
\[ \varepsilon,j,j^2,\ldots,j^n \]
are linearly dependent, then among these powers there exists a homogeneous linear relation with coefficients in \(\mathfrak K\) whose last coefficient is non-zero and hence, since one can divide by it, may be taken to be \(\varepsilon\). The relation so obtained,
\[a_0+a_1j+a_2j^2+\cdots+a_{n-1}j^{n-1}+j^n=0, \tag{4.}\]
is uniquely determined. For if there were a second one, then by subtraction one would obtain a homogeneous linear relation among the elements \(\varepsilon,j,\ldots,j^{n-1}\), which are supposed to be linearly independent. We now consider the integral domain \(\mathfrak K[j]\) contained in \(\mathfrak K(j)\), which will subsequently prove to be identical with \(\mathfrak K(j)\), and compare it with an integral domain \(\mathfrak K[x]\) arising from \(\mathfrak K\) by adjoining a transcendental element \(x\). The domain \(\mathfrak K[x]\) contains the function
\[ \varphi(x)=x^n+a_{n-1}x^{n-1}+\cdots+a_0, \]
which by (4.) has the zero \(j\). If \(g(x),h(x)\) are elements of \(\mathfrak K[x]\) and their degrees are \(<n\), then, because \(\varepsilon,j,\ldots,j^{n-1}\) are linearly independent, \(g(j)\ne0\) and \(h(j)\ne0\); hence
\[ \varphi(j)=0\ne g(j)\cdot h(j), \]
and therefore
\[ \varphi(x)\ne g(x)\cdot h(x). \]
That is, \(\varphi(x)\) is not the product of two functions of smaller degree in \(\mathfrak K\), hence is irreducible in \(\mathfrak K\). By the stated theorems on irreducible functions, \(\varphi(x)\) is the only irreducible function from \(\mathfrak K\) with \(j\) as a zero, apart from a factor from \(\mathfrak K\); but here that factor also disappears because of the additional \NFolio{10}{196}condition that the coefficient of the highest power shall be equal to \(\varepsilon\). We call the degree \(n\) of \(\varphi(x)\) also the \emph{degree of the element \(j\) with respect to \(\mathfrak K\)}, in symbols:
\[ n=[j:\mathfrak K]. \]
We now assign to every element \(f(x)\) of \(\mathfrak K[x]\) the element \(f(j)\) of \(\mathfrak K[j]\). If \(f(x)\) has degree 0, hence is an element of \(\mathfrak K\), then \(f(j)=f(x)\). The elements of \(\mathfrak K[j]\) corresponding to elements of \(\mathfrak K[x]\) contain all elements of the form
\[ c_0+c_1j+\cdots+c_kj^k \]
with arbitrary coefficients \(c\) from \(\mathfrak K\), and hence exhaust the integral domain \(\mathfrak K[j]\). However, infinitely many elements of \(\mathfrak K[x]\) correspond to each element of \(\mathfrak K[j]\). If \(f_1(x),f_2(x)\) are any two elements of \(\mathfrak K[x]\), one can write
\[f_1(x)-f_2(x)=q(x)\cdot\varphi(x)+r(x), \tag{5.}\]
where \(q(x),r(x)\) are elements of \(\mathfrak K[x]\) and the degree of \(r(x)\) is \(<n\). It follows that
\[ f_1(j)=f_2(j)+r(j), \]
and since \(r(j)\) can be equal to 0 only when \(r(x)=0\), that is, when by (5.) \(f_1(x)\equiv f_2(x)\) mod. \(\varphi(x)\), the elements corresponding to a single element of \(\mathfrak K[j]\) are precisely the elements of a definite residue class mod. \(\varphi(x)\). Thus we have a one-to-one relation between these residue classes and \(\mathfrak K[j]\). Further, since from
\[ f(x)+g(x)=h(x),\qquad f(x)\cdot g(x)=k(x) \]
it always follows that
\[ f(j)+g(j)=h(j),\qquad f(j)\cdot g(j)=k(j), \]
the relation is isomorphic. Since \(\varphi(x)\) is irreducible, the residue-class system is a field; hence the isomorphic system \(\mathfrak K[j]\) must also be a field, and therefore \(\mathfrak K[j]=\mathfrak K(j)\). Since every residue class contains exactly \emph{one} function whose degree is \(<n\), every element of \(\mathfrak K(j)\) is represented exactly once in the form
\NFolio{10}{197}\[c_0+c_1j+\cdots+c_{n-1}j^{n-1}, \tag{6.}\]
where the coefficients \(c\) are arbitrary elements of \(\mathfrak K\).

Let \(\mathfrak K(\bar j)\) be a second extension of \(\mathfrak K\), and let \(\bar j\) be a zero of the same irreducible function \(\varphi(x)\). Then, just as there is an isomorphic relation between \(\mathfrak K(j)\) and the residue-class system mod. \(\varphi(x)\), there is one between this system and \(\mathfrak K(\bar j)\). These yield an isomorphism between \(\mathfrak K(j)\) and \(\mathfrak K(\bar j)\) in which, by the preceding, every element of \(\mathfrak K\) corresponds to itself. The two extensions are therefore equivalent. --- Conversely, it is easy to see that to every irreducible function \(\varphi(x)\) from \(\mathfrak K\) there really belongs an extension \(\mathfrak K(j)\) in which \(j\) is a zero of \(\varphi(x)\). Namely, let \(\overline{\mathfrak L}\) denote the residue-class field belonging to \(\varphi(x)\). There is an isomorphic relation \(\pi_0\) between \(\mathfrak K\) and a subfield \(\overline{\mathfrak K}\) of \(\overline{\mathfrak L}\), assigning to each element \(a\) of \(\mathfrak K\) the residue class represented by \(a\). We now introduce a system \(\mathfrak S\) of new elements, which we assign one-to-one to the elements of \(\overline{\mathfrak L}\) that do not belong to \(\overline{\mathfrak K}\). This assignment and \(\pi_0\) give a mapping \(\pi_1\) between \(\overline{\mathfrak L}\) and the system \(\mathfrak L=\mathfrak K+\mathfrak S\). If \(A,B,C,D\) are elements of \(\overline{\mathfrak L}\) and \(a,b,c,d\) are the corresponding elements of \(\mathfrak L\), and if \(A+B=C\), \(A\cdot B=D\), then, if \(a\) and \(b\) belong to \(\mathfrak K\), \(a+b=c\) and \(a\cdot b=d\). If we decree that these equations are to hold also in the other cases, then \(\mathfrak L\) becomes a field isomorphic to \(\overline{\mathfrak L}\), and it is an extension of \(\mathfrak K\). Let \(j\) be the element of \(\mathfrak L\) which under the isomorphism \(\pi_1\) corresponds to the residue class represented by \(x\). It follows immediately from the definition of addition and multiplication of residue classes that: \emph{An element \(g(x)\) of \(\mathfrak K[x]\) represents a residue class to which \(\pi_1\) assigns the element \(g(j)\) of \(\mathfrak L\).} Consequently \(\varphi(j)=0\), and the elements of the form \(g(j)\) exhaust the field \(\mathfrak L\); hence \(\mathfrak L=\mathfrak K(j)\). Thus:

2. \emph{Every irreducible function \(\varphi(x)\) from \(\mathfrak K\) determines one and --- apart from equivalent extensions --- only one extension \(\mathfrak K(j)\) in which \(j\) is a zero of \(\varphi(x)\).}

If \(\varphi(x)\) has degree \(n\) and if \(\gamma_0,\gamma_1,\ldots,\gamma_n\) are any \(n+1\) elements of \(\mathfrak K(j)\), we can represent them in the form
\[ \gamma_i=c_{i0}+c_{i1}j+\cdots+c_{i,n-1}j^{n-1}\qquad (i=0,\ldots,n) \]
\NFolio{10}{198}with coefficients in \(\mathfrak K\). From the theorem on linear equations mentioned in § 1, it follows that we can choose in \(\mathfrak K\) \(n+1\) elements \(b_0,\ldots,b_n\), not all zero, such that \(\sum_{i=0}^n b_i\gamma_i=0\). Thus \(n+1\) elements are always linearly dependent. Since this also holds for the powers \(\varepsilon,\gamma,\gamma^2,\ldots,\gamma^n\) of any element of \(\mathfrak K(j)\), we have the theorem:

3. \emph{If the field \(\mathfrak L\) arises from \(\mathfrak K\) by adjoining an algebraic element \(j\), then all elements of \(\mathfrak L\) are algebraic. If \(n\) is the degree of \(j\), then every system of more than \(n\) elements is linearly dependent.}

\section*{§ 7. Foundations of algebraic extensions.}

\emph{Algebraic extensions; \Example{4}algebraically closed fields.} --- After §§ 5 and 6 have investigated the simplest extensions, the primitive ones, and have led to a distinction between (relatively) algebraic and transcendental elements, we shall now first consider \emph{algebraic} extensions more closely. A field \(\mathfrak L\) is called \emph{algebraic with respect to a subfield \(\mathfrak K\)}, or an \emph{algebraic extension of \(\mathfrak K\)}, if every element of \(\mathfrak L\) is algebraic with respect to \(\mathfrak K\). Every field \(\mathfrak L\) contains elements that are algebraic with respect to a given subfield \(\mathfrak K\). For it is clear that every element of \(\mathfrak K\) itself is algebraic with respect to \(\mathfrak K\), and in fact of degree 1. Likewise one sees immediately that an element of \(\mathfrak L\) not belonging to \(\mathfrak K\), if it is algebraic with respect to \(\mathfrak K\), has degree \(>1\), hence is a zero of a function irreducible in \(\mathfrak K\) and of degree greater than the first. Thus, if an algebraic extension \(\mathfrak L\) of \(\mathfrak K\) is to exist, and specifically a proper one, i.e. one different from \(\mathfrak K\), it is necessary, and by § 6, 2. also sufficient, that there be irreducible functions in \(\mathfrak K\) whose degree is \(>1\). If none are present, so that every integral function of higher degree decomposes into linear factors, then the field \(\mathfrak K\) is no longer capable of any algebraic extension and will therefore be called \emph{algebraically closed}. The existence of such fields was first proved by the fundamental theorem of algebra, which asserts that the field of complex numbers is algebraically closed.

\NFolio{10}{199}\emph{Absolutely algebraic elements and fields.} --- If an element \(\alpha\) of a field \(\mathfrak K\) is algebraic with respect to a subfield \(\mathfrak K_1\), then of course it is also algebraic with respect to every field between \(\mathfrak K_1\) and \(\mathfrak K\). Therefore, if \(\alpha\) is algebraic with respect to the prime field contained in \(\mathfrak K\), then \(\alpha\) is algebraic with respect to every subfield. Such an element \(\alpha\) shall therefore be called \emph{absolutely algebraic}. Likewise we call a field \emph{absolutely algebraic} if it is already algebraic with respect to its prime field, or, equivalently, if all of its elements are absolutely algebraic.

\emph{Finite extensions.} --- If \(\mathfrak K\) is a subfield of \(\mathfrak L\), we say that \(\mathfrak L\) is \emph{finite with respect to \(\mathfrak K\) and of degree \(n\)} --- in symbols
\[ [\mathfrak L:\mathfrak K]=n \]
 --- if one can specify in \(\mathfrak L\) \(n\) elements linearly independent with respect to \(\mathfrak K\), while every system of more than \(n\) elements from \(\mathfrak L\) is linearly dependent with respect to \(\mathfrak K\).

1. \emph{Every finite extension of a field is algebraic.}

For if \([\mathfrak L:\mathfrak K]=n\) and \(\alpha\) is an element of \(\mathfrak L\), then the elements \(\varepsilon,\alpha,\alpha^2,\ldots \alpha^n\) are linearly dependent with respect to \(\mathfrak K\), i.e. \(\alpha\) is algebraic with respect to \(\mathfrak K\). But there are also \emph{infinite} (non-finite) algebraic extensions, for example the extension of the field of rational numbers to the field of all algebraic numbers. --- One sees at once that every field \(\mathfrak K\) is finite with respect to itself, namely of degree 1, while every proper finite extension has degree \(>1\).

\emph{Basis of a finite extension.} --- Suppose the field \(\mathfrak L\) is finite with respect to its subfield \(\mathfrak K\), \([\mathfrak L:\mathfrak K]=n\), and that the elements \(\alpha_1,\ldots \alpha_n\) of \(\mathfrak L\) are linearly independent with respect to \(\mathfrak K\). If \(\beta\) is any element of \(\mathfrak L\), then among \(\alpha_1,\ldots \alpha_n\) and \(\beta\) there is a homogeneous linear relation with coefficients in \(\mathfrak K\), which, because the coefficient of \(\beta\) is non-zero, can be given the form
\[\beta=c_1\alpha_1+\cdots+c_n\alpha_n. \tag{1.}\]
This representation is possible in only one way, because two equations for \(\beta\) of this form would by subtraction give a homogeneous linear relation among \(\alpha_1,\ldots \alpha_n\). --- Conversely, let us now assume that \(\alpha_1,\ldots \alpha_n\) are elements of some extension field \NFolio{10}{200}\(\mathfrak L\) of \(\mathfrak K\). If it is known that every element \(\beta\) of \(\mathfrak L\) can be represented in \emph{at most} one way in the form (1.), then this also holds for \(\beta=0\); hence the expression \(c_1\alpha_1+\cdots+c_n\alpha_n\) is equal to 0 only when all coefficients are 0. Therefore the extension \(\mathfrak L\), if it is finite at all, has degree \emph{at least} \(n\). If, on the other hand, it is known that every element \(\beta\) of \(\mathfrak L\) can be represented in \emph{at least} one way in the form (1.), then for any \(n+1\) elements \(\beta_0,\beta_1,\ldots \beta_n\) one obtains representations of the form
\[ \beta_i=c_{i1}\alpha_1+\cdots+c_{in}\alpha_n\qquad (i=0,\ldots n), \]
and hence, by the theorem on homogeneous linear equations cited in § 1, one can choose \(n+1\) elements \(d_0,\ldots d_n\) in \(\mathfrak K\), not all zero, such that \(d_0\beta_0+\cdots+d_n\beta_n=0\). Thus the extension \(\mathfrak L\) is finite and has degree \emph{at most} \(n\). --- Consequently, if the representation (1.) is to be possible in one and only one way for all elements of \(\mathfrak L\), then one must have \([\mathfrak L:\mathfrak K]=n\), and the system \(\alpha_1,\ldots \alpha_n\) must be linearly independent. For this reason, a system of \(n\) linearly independent elements of an extension field of degree \(n\) is called a \emph{basis} of this field with respect to the ground field. --- If the elements \(\alpha_1,\ldots \alpha_n\) form a basis for the extension field \(\mathfrak L\), and if \(\beta_1,\ldots \beta_n\) are any elements of \(\mathfrak L\) whose representation in the form (1.) is
\[ \beta_i=c_{i1}\alpha_1+\cdots+c_{in}\alpha_n\qquad (i=1,\ldots n), \]
then one shows in the usual way that the elements \(\beta_1,\ldots \beta_n\) form a basis for \(\mathfrak L\) if and only if the determinant \(|c_{ik}|\) is different from zero.

In connection with this we derive some simple theorems on finite extensions:

2. \emph{If \(\mathfrak L\) is an extension of \(\mathfrak K\) and \(\mathfrak M\) an extension of \(\mathfrak L\), then \(\mathfrak M\) is finite with respect to \(\mathfrak K\) if and only if \(\mathfrak L\) is finite with respect to \(\mathfrak K\) and \(\mathfrak M\) is finite with respect to \(\mathfrak L\); and in this case}
\[ [\mathfrak M:\mathfrak K]=[\mathfrak L:\mathfrak K]\cdot[\mathfrak M:\mathfrak L]. \]

Indeed, if \([\mathfrak M:\mathfrak K]=\nu\), then among \(\nu+1\) elements of \(\mathfrak M\) there is a homogeneous linear relation with coefficients belonging to \(\mathfrak K\), hence also to \(\mathfrak L\). \NFolio{10}{201}Thus \(\mathfrak M\) is finite with respect to \(\mathfrak L\). Likewise, among \(\nu+1\) elements of \(\mathfrak L\), since they belong to \(\mathfrak M\), there is a homogeneous linear relation with coefficients in \(\mathfrak K\); that is, \(\mathfrak L\) is finite with respect to \(\mathfrak K\). Conversely, suppose that
\[ [\mathfrak L:\mathfrak K]=m, \qquad [\mathfrak M:\mathfrak L]=n. \]
Choose a basis \(\alpha_1,\ldots \alpha_m\) of \(\mathfrak L\) with respect to \(\mathfrak K\) and a basis \(\beta_1,\ldots \beta_n\) of \(\mathfrak M\) with respect to \(\mathfrak L\). Then the \(m\cdot n\) elements \(\alpha_i\cdot\beta_k\) \((i=1,\ldots m;\ k=1,\ldots n)\) are linearly independent with respect to \(\mathfrak K\). For from a relation \(\sum_{i,k}c_{ik}\alpha_i\beta_k=0\), in which the coefficients \(c_{ik}\) belong to the field \(\mathfrak K\), it follows, if
\[\sum_{i=1}^m c_{ik}\alpha_i=\gamma_k\qquad (k=1,\ldots n) \tag{2.}\]
is put, that \(\sum_{k=1}^n\gamma_k\beta_k=0\). Since the coefficients \(\gamma_k\) belong to \(\mathfrak L\) and the elements \(\beta_k\) form a basis of \(\mathfrak M\), one must have \(\gamma_1=0,\ldots \gamma_n=0\). But then (2.) implies that all \(m\cdot n\) coefficients \(c_{ik}\) must be equal to 0, proving the linear independence of the elements \(\alpha_i\beta_k\). Further, if \(\tau\) is any element of \(\mathfrak M\), then one obtains
\[ \tau=\sigma_1\beta_1+\cdots+\sigma_n\beta_n, \]
where the coefficients \(\sigma_k\) belong to \(\mathfrak L\), and
\[ \sigma_k=a_{1k}\alpha_1+\cdots+a_{mk}\alpha_m, \]
where the coefficients \(a_{ik}\) are elements of \(\mathfrak K\). Hence
\[ \tau=\sum_{i,k}a_{ik}\alpha_i\beta_k. \]
Thus every element of \(\mathfrak M\) is expressible linearly and homogeneously, with coefficients from \(\mathfrak K\), in terms of the \(m\cdot n\) elements \(\alpha_i\beta_k\), which are linearly independent with respect to \(\mathfrak K\); hence
\[ [\mathfrak M:\mathfrak K]=m\cdot n. \]

3. \emph{If \(\mathfrak L\) and \(\mathfrak M\) are finite extensions of \(\mathfrak K\) of equal degree and \(\mathfrak L\) is contained in \(\mathfrak M\), then \(\mathfrak L\) is identical with \(\mathfrak M\).}

\NFolio{10}{202}For by 2. \([\mathfrak M:\mathfrak L]=1\), hence \(\mathfrak L=\mathfrak M\).

4. \emph{If \(\mathfrak K(j)\) is a simple algebraic extension of \(\mathfrak K\), then}
\[ [\mathfrak K(j):\mathfrak K]=[j:\mathfrak K]. \]

Indeed, if \([j:\mathfrak K]=n\), then, as was shown in the preceding section, every element of \(\mathfrak K(j)\) is representable in one and only one way in the form
\[ c_0+c_1j+\cdots+c_{n-1}j^{n-1} \]
with coefficients from \(\mathfrak K\); hence the elements \(\varepsilon,j,\ldots j^{n-1}\) form a basis of \(\mathfrak K(j)\) with respect to \(\mathfrak K\).

5. \emph{If the field \(\mathfrak L\) is finite of degree \(n\) with respect to its subfield \(\mathfrak K\), then the degree of every element of \(\mathfrak L\) (with respect to \(\mathfrak K\)) divides \(n\); the extension \(\mathfrak L\) is simple if and only if elements of degree \(n\) occur, and in that case these elements are primitive and all others imprimitive.}

For if \(j\) is any element of \(\mathfrak L\), then by 2. and 4.
\[ n=[\mathfrak L:\mathfrak K]=[\mathfrak L:\mathfrak K(j)]\cdot[j:\mathfrak K], \]
so \([j:\mathfrak K]\) divides \(n\). Further, for \(j\) to be a \Example{60}primitive element of \(\mathfrak L\), i.e. for \(\mathfrak L=\mathfrak K(j)\), it is necessary and sufficient that \([\mathfrak L:\mathfrak K(j)]=1\), hence that \([j:\mathfrak K]=n\).

6. \emph{An extension is finite if and only if it can be obtained by adjoining a finite number of (relatively) algebraic elements.}

Indeed, if \(\mathfrak L=\mathfrak K_0(j_1,j_2,\ldots j_\nu)\), where the elements \(j_1,j_2,\ldots j_\nu\) are algebraic with respect to \(\mathfrak K_0\), and if one sets
\[ \mathfrak K_0(j_1)=\mathfrak K_1, \quad \mathfrak K_1(j_2)=\mathfrak K_2, \ldots \quad \mathfrak K_{\nu-1}(j_\nu)=\mathfrak K_\nu=\mathfrak L, \]
then every element \(j_k\) is algebraic with respect to the field \(\mathfrak K_{k-1}\) lying between \(\mathfrak K_0\) and \(\mathfrak L\); hence \(\mathfrak K_k\) is a simple algebraic and therefore finite extension of \(\mathfrak K_{k-1}\). It follows from 2. that \(\mathfrak K_\nu=\mathfrak L\) is also a finite extension of \(\mathfrak K_0\). --- Conversely, suppose \(\mathfrak L\) is a finite extension of \(\mathfrak K_0\), \([\mathfrak L:\mathfrak K_0]=n\), and let \(j_1\) be an element of \(\mathfrak L\) not belonging to \(\mathfrak K_0\); further, if \(\mathfrak K_1=\mathfrak K_0(j_1)\) is not yet equal to \(\mathfrak L\), let \(j_2\) be an element not \NFolio{10}{203}belonging to \(\mathfrak K_1\); if \(\mathfrak K_2=\mathfrak K_1(j_2)\) is not yet equal to \(\mathfrak L\), let \(j_3\) be an element of \(\mathfrak L\) not belonging to \(\mathfrak K_2\), and so on. Then the degrees \([\mathfrak K_1:\mathfrak K_0]\), \([\mathfrak K_2:\mathfrak K_0],\ldots\) form a strictly increasing sequence not exceeding \(n\), which can be continued as long as the number \(n\) has not yet been reached. Therefore, after a finite number \(\nu\) of steps the number \(n\) is reached, and then \(\mathfrak K_0(j_1,j_2,\ldots j_\nu)=\mathfrak K_\nu=\mathfrak L\).

To these theorems are added several more that concern \emph{arbitrary} algebraic extensions:

7. \emph{If the field \(\mathfrak L=\mathfrak K(\mathfrak S)\) is obtained from its subfield \(\mathfrak K\) by adjoining a system \(\mathfrak S\), all of whose elements are algebraic with respect to \(\mathfrak K\), then \(\mathfrak L\) is algebraic with respect to \(\mathfrak K\).}

If \(\mathfrak S\) is a finite system, then by 6. \(\mathfrak L\) is finite with respect to \(\mathfrak K\), and hence algebraic. If, however, \(\mathfrak S\) is infinite, then nevertheless (§ 2, 3.) every element \(\alpha\) of \(\mathfrak L\) is contained in a field arising from \(\mathfrak K\) by adjoining a finite subsystem of \(\mathfrak S\); hence, as in the preceding case, it is algebraic with respect to \(\mathfrak K\).

8. \emph{The elements of a field \(\mathfrak L\) that are algebraic with respect to a subfield \(\mathfrak K\) form a field between \(\mathfrak K\) and \(\mathfrak L\); in particular, the absolutely algebraic elements of \(\mathfrak L\) form a field.}

Indeed, let \(\mathfrak S\) be the system of all elements of \(\mathfrak L\) algebraic with respect to \(\mathfrak K\). Then the field \(\mathfrak K(\mathfrak S)\) lying between \(\mathfrak K\) and \(\mathfrak L\) contains only elements algebraic with respect to \(\mathfrak K\) (Theorem 7), whence \(\mathfrak S=\mathfrak K(\mathfrak S)\).

9. \emph{If the field \(\mathfrak L\) lies between the fields \(\mathfrak K\) and \(\mathfrak M\), and if \(\mathfrak L\) is algebraic with respect to \(\mathfrak K\) and \(\mathfrak M\) is algebraic with respect to \(\mathfrak L\), then \(\mathfrak M\) is algebraic with respect to \(\mathfrak K\).}

Let \(\beta\) be any element of \(\mathfrak M\). If \([\beta:\mathfrak L]=n\), then we have an equation
\[\alpha_0+\alpha_1\beta+\cdots+\alpha_{n-1}\beta^{n-1}+\beta^n=0, \tag{3.}\]
where \(\alpha_0,\alpha_1,\ldots \alpha_{n-1}\) are elements of \(\mathfrak L\). These elements are algebraic with respect to \(\mathfrak K\), and so by 6. the field \(\mathfrak K'=\mathfrak K(\alpha_0,\alpha_1,\ldots \alpha_{n-1})\) is finite with respect to \(\mathfrak K\). Further, by equation (3.), the element \(\beta\) is algebraic with respect to \(\mathfrak K'\), so \(\mathfrak K'(\beta)\) is finite with respect to \(\mathfrak K'\). Thus by 2. \(\mathfrak K'(\beta)\) is finite with respect to \(\mathfrak K\), and hence \(\beta\) is algebraic with respect to \(\mathfrak K\), which proves Theorem 9.

\NFolio{10}{204}\section*{§ 8. Decomposition of an arbitrary integral function into linear factors. Normal fields and normal functions.}

In § 6 it was shown that every integral function irreducible in a field has a zero in a suitable extension field. Following this, one can now treat the further problem \emph{of extending a field in such a way that an arbitrarily given function from the original field decomposes completely, that is, into linear factors, in the extension field.}

Let \(f(x)\) now be an arbitrary integral function in a field \(\mathfrak K_0\), let \(n\) be the degree of \(f(x)\), and let \(m_0\) be the number of factors of \(f(x)\) irreducible in \(\mathfrak K_0\). Then \(m_0\leq n\), and it is equal to \(n\) if and only if \(f(x)\) decomposes completely in \(\mathfrak K_0\). Suppose that \(m_0<n\). Then \(f(x)\) has an irreducible factor \(g_1(x)\) whose degree is \(>1\). We extend \(\mathfrak K_0\) by adjoining an element \(j_1\) for which \(g_1(j_1)=0\) (§ 6). Since in the field \(\mathfrak K_1=\mathfrak K_0(j_1)\) the function \(g_1(x)\) is no longer irreducible, the number \(m_1\) of irreducible factors of \(f(x)\) in \(\mathfrak K_1\) is \(>m_0\); hence \(m_0<m_1\leq n\). If \(m_1<n\), let \(g_2(x)\) be an irreducible non-linear factor of \(f(x)\) within \(\mathfrak K_1\). We adjoin a zero \(j_2\) of \(g_2(x)\), put \(\mathfrak K_1(j_2)=\mathfrak K_2\), and denote by \(m_2\) the number of irreducible factors of \(f(x)\) in \(\mathfrak K_2\), so that \(m_0<m_1<m_2\leq n\). We continue in this way until we arrive at a field \(\mathfrak K_\nu\) for which \(m_\nu=n\), that is, in which \(f(x)\) decomposes into linear factors. The field \(\mathfrak K_\nu\) is then a finite extension of \(\mathfrak K_0\). --- Let \(j_1,\ldots j_\nu\) be the elements successively adjoined, let \(\mathfrak K_r=\mathfrak K_{r-1}(j_r)\) \((r=1,\ldots \nu)\) be the fields successively obtained, and let \(g_r(x)\) be the factor of \(f(x)\) irreducible in \(\mathfrak K_{r-1}\) with zero \(j_r\). We may say that the extension \(\mathfrak K_\nu\) \emph{just suffices} for the complete decomposition of \(f(x)\). This means that no field different from \(\mathfrak K_\nu\) between \(\mathfrak K_0\) and \(\mathfrak K_\nu\) already suffices for this purpose; and this follows from the fact that the adjoined elements \(j_1,\ldots j_\nu\) are all zeros of \(f(x)\) and therefore must occur in every subfield of \(\mathfrak K_\nu\) which effects the decomposition.

Let \(\overline{\mathfrak K}_0\) now be a field isomorphic to \(\mathfrak K_0\), and let \(\pi_0\) denote an isomorphism between \(\mathfrak K_0\) and \(\overline{\mathfrak K}_0\). By \(\pi_0\), every \NFolio{10}{205}integral function \(g(x)\) from \(\mathfrak K_0\) is assigned a definite integral function \(\overline g(x)\) from \(\overline{\mathfrak K}_0\), obtained by replacing the coefficients of \(g(x)\) by the corresponding elements in \(\overline{\mathfrak K}_0\). The resulting relation between \(\mathfrak K_0[x]\) and \(\overline{\mathfrak K}_0[x]\) is plainly also an isomorphism. Therefore, if \(\overline f(x)\) and \(\overline{g}_1(x)\) are the functions from \(\overline{\mathfrak K}_0\) assigned to the functions \(f(x)\) and \(g_1(x)\) occurring above, then \(\overline f(x)\) decomposes in \(\overline{\mathfrak K}_0\) into \(m_0\) irreducible factors, and \(\overline{g}_1(x)\) is one of them. Let \(\mathfrak L\) be any extension field of \(\overline{\mathfrak K}_0\) in which \(\overline f(x)\) decomposes completely. Then the extension \(\mathfrak L\) either just suffices for the complete decomposition of \(\overline f(x)\) or it does not; in every case a definite field \(\mathfrak M\) between \(\overline{\mathfrak K}_0\) and \(\mathfrak L\), namely the one obtained by adjoining to \(\overline{\mathfrak K}_0\) the zeros of \(\overline f(x)\) lying in \(\mathfrak L\), has this property. Since \(\overline f(x)\) decomposes completely in \(\mathfrak M\), the factor \(\overline{g}_1(x)\) of \(\overline f(x)\) has zeros in \(\mathfrak M\). Let \(\overline j_1\) be such a zero, and let \(r\) denote the degree of \(g_1(x)\) and \(\overline{g}_1(x)\). By the isomorphism between \(\mathfrak K_0[x]\) and \(\overline{\mathfrak K}_0[x]\), the functions \(g_1(x)\) and \(\overline{g}_1(x)\) are assigned to one another; hence the residue-class fields belonging to these functions as moduli are isomorphic to one another. These residue-class fields, however, stand in isomorphic relation to the fields \(\mathfrak K_0(j_1)=\mathfrak K_1\) and \(\overline{\mathfrak K}_0(\overline j_1)=\overline{\mathfrak K}_1\), and there results an isomorphism \(\pi_1\) between \(\mathfrak K_1\) and \(\overline{\mathfrak K}_1\) by which each element of \(\mathfrak K_1\), written in the form
\[ a_0+a_1j+\cdots+a_{r-1}j^{r-1}\Sic{10-4} \]
with coefficients \(a\) from \(\mathfrak K_0\), is assigned the element
\[ \overline a_0+\overline a_1\overline j+\cdots+\overline a_{r-1}\overline j^{r-1}\Sic{10-5} \]
of \(\overline{\mathfrak K}_1\) obtained by replacing \(a_k\) \((k=0,\ldots,r-1)\) by the corresponding element \(\overline a_k\) of \(\overline{\mathfrak K}_0\) under \(\pi_0\). The relation \(\pi_0\) is contained in \(\pi_1\), since \(\pi_1\) assigns to one another the elements of the fields \(\mathfrak K_0\) and \(\overline{\mathfrak K}_0\) in the same way as \(\pi_0\). We may therefore say: there is an isomorphism \(\pi_1\) between \(\mathfrak K_1\) and \(\overline{\mathfrak K}_1\) under which the function \(f(x)\) from \(\mathfrak K_1\) is assigned the function \(\overline f(x)\) from \(\overline{\mathfrak K}_1\); the field \(\mathfrak M\) is an extension of \(\overline{\mathfrak K}_1\) which just suffices for the complete decomposition of \(\overline f(x)\). We can \NFolio{10}{206}therefore apply to \(\mathfrak K_1,\overline{\mathfrak K}_1,\pi_1,f(x),\overline f(x)\) the same argument just applied to \(\mathfrak K_0,\overline{\mathfrak K}_0,\pi_0,f(x),\overline f(x)\). Continuing in this way, we arrive at a sequence of fields
\[ \overline{\mathfrak K}_0,\overline{\mathfrak K}_1,\ldots \overline{\mathfrak K}_\nu \]
with the following properties: each preceding field is contained in the following one, and all are contained in \(\mathfrak M\). Between \(\mathfrak K_r\) and \(\overline{\mathfrak K}_r\) \((r=0,\ldots \nu)\) there is an isomorphism \(\pi_r\) which includes \(\pi_0\) and therefore assigns the functions \(f(x)\) and \(\overline f(x)\) to one another. Since \(f(x)\) decomposes into linear factors in \(\mathfrak K_\nu\), the same holds for \(\overline f(x)\) in \(\overline{\mathfrak K}_\nu\); and since \(\overline{\mathfrak K}_\nu\) lies between \(\overline{\mathfrak K}_0\) and \(\mathfrak M\), while \(\mathfrak M\) was to be an extension of \(\overline{\mathfrak K}_0\) just sufficient for the complete decomposition of \(\overline f(x)\), we have \(\overline{\mathfrak K}_\nu=\mathfrak M\). Thus we have the theorem:

1. \emph{Let \(\mathfrak K_0\) and \(\overline{\mathfrak K}_0\) be isomorphic fields, and let \(\pi_0\) denote an isomorphism between them which assigns to the integral function \(f(x)\) from \(\mathfrak K_0\) the integral function \(\overline f(x)\) from \(\overline{\mathfrak K}_0\). If \(\mathfrak N\) and \(\overline{\mathfrak N}\) are extensions of \(\mathfrak K_0\) and \(\overline{\mathfrak K}_0\), respectively, which just suffice for the complete decomposition of \(f(x)\) and \(\overline f(x)\), respectively, then there is an isomorphism \(\pi'\) between \(\mathfrak N\) and \(\overline{\mathfrak N}\) which includes the relation \(\pi_0\).}

The hypotheses of Theorem 1 are fulfilled if \(\overline{\mathfrak K}_0=\mathfrak K_0\) is taken and \(\pi_0\) is understood as the relation which lets every element of \(\mathfrak K_0\) correspond to itself. Then \(\overline f(x)=f(x)\), and the relation \(\pi'\) likewise leaves every element of \(\mathfrak K_0\) unchanged; that is, \(\mathfrak N\) and \(\overline{\mathfrak N}\) are equivalent extensions. Thus we have the following result:

2. \emph{To every integral function \(f(x)\) of a field \(\mathfrak K_0\) there belongs one, and essentially only one, extension of this field which just suffices for the complete decomposition of \(f(x)\).}

This is the reason why all theorems about roots of equations that matter for us are independent of the way in which we extend the ground field in order to solve the equations. To spell this out somewhat more closely, let
\[ f(x)=(x-\omega_1)(x-\omega_2)\cdots(x-\omega_n) \]
be the decomposition of a function \(f(x)\) of a field \(\mathfrak K_0\) in an extension field \NFolio{10}{207}\(\mathfrak L\). Then the field \(\mathfrak N=\mathfrak K_0(\omega_1,\ldots \omega_n)\) lying between \(\mathfrak K_0\) and \(\mathfrak L\) is an extension just sufficient for this decomposition. If one has a second decomposition of \(f(x)\) in another extension field \(\mathfrak L'\), and if \(\overline{\mathfrak N}\) is the field obtained from \(\mathfrak K_0\) by adjoining the zeros of \(f(x)\) occurring in \(\mathfrak L'\), then there is an isomorphism \(\pi'\) between \(\mathfrak N\) and \(\overline{\mathfrak N}\) which leaves all elements of \(\mathfrak K_0\) unchanged, and the decomposition of \(f(x)\) in \(\mathfrak L'\) is
\[ f(x)=(x-\overline\omega_1)(x-\overline\omega_2)\cdots(x-\overline\omega_n), \]
where \(\omega_i\) and \(\overline\omega_i\) \((i=1,\ldots n)\) correspond to one another under the isomorphism \(\pi'\). Thus if we have a rational combination of \(\omega_1,\ldots \omega_n\) with coefficients from \(\mathfrak K_0\), hence an element of \(\mathfrak N\), we obtain the corresponding element of \(\overline{\mathfrak N}\) by replacing each \(\omega_i\) by \(\overline\omega_i\). In particular, if certain of the roots \(\omega_i\) are equal, then the corresponding roots \(\overline\omega_i\) must also be equal. Hence we can speak of the \emph{number of simple, double, triple, \ldots\ roots} of an equation without specifying the extension field. The determination of these numbers will be carried out later (§ 10).

\emph{Normal extensions.} --- The extensions of a field \(\mathfrak K_0\) which just suffice for the complete decomposition of a function \(f(x)\) belong to the special kind of \emph{normal} extensions. An extension field \(\mathfrak N\) of \(\mathfrak K_0\) is called \emph{normal with respect to \(\mathfrak K_0\)} if it is algebraic with respect to \(\mathfrak K_0\) and if, moreover, every integral function \(f(x)\) from \(\mathfrak K_0\) which is irreducible in \(\mathfrak K_0\) and has a zero in \(\mathfrak N\) decomposes into linear factors in \(\mathfrak N\). Plainly every extension equivalent to a \Example{56}normal extension is again normal. --- We derive a few simple theorems concerning normal fields:

3. \emph{If the field \(\mathfrak N\) is normal with respect to its subfield \(\mathfrak K_0\), then it is also normal with respect to every field \(\mathfrak K_1\) between \(\mathfrak K_0\) and \(\mathfrak N\).}

First, \(\mathfrak N\) is algebraic with respect to \(\mathfrak K_1\). Now let \(\varphi(x)\) be an integral function irreducible in \(\mathfrak K_1\), and suppose that \(\varphi(x)\) has a zero \(j\) in \(\mathfrak N\). Then \(j\) is also a zero of an irreducible integral function \(f(x)\) of the field \(\mathfrak K_0\), and since \(\mathfrak N\) is normal with respect to \(\mathfrak K_0\), \(f(x)\) decomposes into linear factors in \(\mathfrak N\). But \(f(x)\) is also a function in the field \(\mathfrak K_1\) and has the zero \(j\) in common with the irreducible function \NFolio{10}{208}\(\varphi(x)\) of this field; therefore \(\varphi(x)\) is a factor of \(f(x)\). Hence \(\varphi(x)\) also decomposes into linear factors in \(\mathfrak N\). This proves the assertion.

\emph{Normal functions.} --- An integral function \(f(x)\) of a field \(\mathfrak K_0\) is to be called \emph{normal in \(\mathfrak K_0\)} if it is irreducible in \(\mathfrak K_0\) and, in addition, the extension \(\mathfrak K_0(j)\) obtained by adjoining a zero \(j\) of \(f(x)\) is normal. --- If \(f(x)\) is normal in \(\mathfrak K_0\), then \(f(x)\) decomposes into linear factors in the field \(\mathfrak K_0(j)\) obtained by adjoining a zero \(j\) of \(f(x)\). This follows directly from the definition of normal extensions and functions. But the converse also holds:

4. \emph{If a function \(f(x)\) irreducible in a field \(\mathfrak K_0\) decomposes completely in the field \(\mathfrak K_0(j)\) obtained by adjoining a zero \(j\), then it is normal with respect to \(\mathfrak K_0\).}

Indeed, if \(g(x)\) is an irreducible function from \(\mathfrak K_0\) and \(g(x)\) has a zero \(\alpha\) in \(\mathfrak K_0(j)\), then we can put \(\alpha=\varphi(j)\), where \(\varphi(x)\) denotes an integral function from \(\mathfrak K_0\). If
\[ f(x)=(x-j)(x-j_1)\cdots(x-j_{n-1}) \]
is the assumed decomposition of \(f(x)\) in \(\mathfrak K_0(j)\), then one concludes in the known way that the coefficients of the function
\[ h(x)=(x-\varphi(j))(x-\varphi(j_1))\cdots(x-\varphi(j_{n-1})) \]
are symmetric functions of \(j,j_1,\ldots j_{n-1}\) and hence elements of \(\mathfrak K_0\). Thus \(h(x)\) is a function in \(\mathfrak K_0\) which has with the function \(g(x)\) irreducible in \(\mathfrak K_0\) the common factor \(x-\varphi(j)\), and therefore is divisible by \(g(x)\). Since \(h(x)\) decomposes completely in \(\mathfrak K_0(j)\), the same holds for \(g(x)\); that is, for every irreducible function in \(\mathfrak K_0\) which has a zero in \(\mathfrak K_0(j)\). Thus \(\mathfrak K_0(j)\) is a normal extension of \(\mathfrak K_0\), and consequently \(f(x)\) is normal in \(\mathfrak K_0\).

5. \emph{If \(f(x)\) is a normal function of the field \(\mathfrak K_0\), and \(\mathfrak L\) is any extension of \(\mathfrak K_0\), then every factor of \(f(x)\) irreducible in \(\mathfrak L\) is normal in \(\mathfrak L\).}

Indeed, if \(g(x)\) is such a factor and \(\mathfrak L\) is extended by adjoining a zero \(j\) of \(g(x)\), then \(\mathfrak L(j)\) contains the field \(\mathfrak K_0(j)\), and \(j\) is a zero of \(f(x)\). Since the function \(f(x)\) is normal in \(\mathfrak K_0\), it decomposes into linear factors in \(\mathfrak K_0(j)\) and therefore also in \(\mathfrak L(j)\). Since in the field \(\mathfrak L\) the function \(g(x)\) is a factor of \(f(x)\), \(g(x)\) also decomposes into linear factors in \(\mathfrak L(j)\). Therefore by Theorem 4, \(g(x)\) is normal in \(\mathfrak L\), which was to be proved.

\NFolio{10}{209}6. \emph{An extension \(\mathfrak N\) of a field \(\mathfrak K_0\) which just suffices to decompose completely a function \(f(x)\) from \(\mathfrak K_0\) is normal.}

For if
\[ f(x)=(x-j_1)(x-j_2) \cdots(x-j_n) \]
is the decomposition of \(f(x)\) in \(\mathfrak N\), and if \(g(x)\) is an irreducible function of the field \(\mathfrak K_0\) which has in \(\mathfrak N\) a zero \(\beta\), then \(\beta\) can be represented in the form
\[ \beta=\psi(j_1,j_2,\ldots j_n), \]
where \(\psi(x_1,x_2,\ldots x_n)\) denotes an integral function from \(\mathfrak K_0\). The \(n!\) permutations of the elements \(j_1,j_2,\ldots j_n\) give from \(\beta\) \(n!\) elements of the field \(\mathfrak N\), which we may call \(\beta,\beta_1,\ldots \beta_{n!-1}\). The function
\[ \varphi(x)=(x-\beta)(x-\beta_1)\cdots(x-\beta_{n!-1}) \]
lies in the field \(\mathfrak K_0\), since its coefficients are symmetric functions of \(j_1,j_2,\ldots j_n\) with coefficients from \(\mathfrak K_0\); it has with the function \(g(x)\) irreducible in \(\mathfrak K_0\) the common factor \(x-\beta\), and so is divisible by \(g(x)\). Since \(\varphi(x)\) decomposes completely in \(\mathfrak N\), \(g(x)\) also decomposes completely in \(\mathfrak N\). Thus the conditions for a normal extension are fulfilled.

In Theorems 1, 2, and 6 of this section, in place of a single function \(f(x)\) of the field \(\mathfrak K_0\) one may of course put a system \(S\) consisting of a \emph{finite} number of functions of this field. For if the system \(S\) consists of the functions
\[ \varphi_1(x),\ \varphi_2(x),\ldots \varphi_m(x) \]
and if
\[ f(x)=\varphi_1(x)\cdot\varphi_2(x)\cdots\varphi_m(x) \]
is set, then it is clear that in an extension field \(\mathfrak L\) of \(\mathfrak K_0\) all functions of the system \(S\) decompose completely if and only if the function \(f(x)\) decomposes completely in \(\mathfrak L\).

\section*{§ 9. Differentiation.}

To determine the number of zeros of specified multiplicity, we bring in the derivatives of functions. The \NFolio{10}{210}\emph{derivative}, or \emph{differential quotient}, \(\frac{d}{dx}f(x)=f'(x)\) of an integral function
\[ f(x)=a_0+a_1x+\cdots+a_nx^n \]
in an indeterminate \(x\) with respect to this indeterminate is defined by us purely formally as the expression
\[ a_1+2a_2x+\cdots+na_nx^{n-1}, \]
so that \(f'(x)\) occurs as a function in every field \(\mathfrak K\) in which \(f(x)\) occurs. From this definition it follows immediately, if
\[ g(x)=b_0+b_1x+\cdots+b_mx^m \]
is a second function from \(\mathfrak K\), that
\[ \frac{d}{dx}(f(x)\pm g(x))=\frac{d}{dx}f(x)\pm\frac{d}{dx}g(x). \]
Furthermore,
\[ \begin{aligned} \frac{d}{dx}(f(x)\cdot g(x)) &=\frac{d}{dx}\sum a_qb_rx^{q+r} =\sum(q+r)a_qb_rx^{q+r-1}\\ &=\sum a_qx^q\cdot r b_rx^{r-1}+\sum q a_qx^{q-1}b_rx^r =f(x)\frac{d}{dx}g(x)+\frac{d}{dx}f(x)\cdot g(x), \end{aligned} \]
hence
\[ \frac{d}{dx}(f(x)\cdot g(x))=f(x)\cdot g'(x)+f'(x)\cdot g(x). \]

Let \(R(x)\) now be a rational function of \(x\). We can represent it in different ways as a quotient of integral functions,
\[ R(x)=\frac{u}{v}=\frac{u_1}{v_1}. \]
Then
\[uv_1=vu_1. \tag{1.}\]
Taking the derivative on both sides, one obtains
\[ u v_1'+u'v_1=v u_1'+v'u_1, \]
and hence
\[u'v_1-vu_1'=v'u_1-uv_1'. \tag{2.}\]
\NFolio{10}{211}Multiplying this equation by \(vv_1\), one obtains
\[v_1^2vu'-v^2v_1u_1'=vv_1(v'u_1-uv_1'). \tag{3.}\]
Multiplying equation (1.) by \(vv_1'+v'v_1\), one obtains
\[ vv_1uv_1'+v_1^2uv'=vv_1v'u_1+v^2u_1v_1', \]
therefore
\[v_1^2uv'-v^2u_1v_1'=vv_1(v'u_1-uv_1'). \tag{4.}\]
From (3.) and (4.) follows
\[ (vu'-uv')v_1^2=(v_1u_1'-u_1v_1')v^2, \]
so that
\[\frac{vu'-uv'}{v^2}=\frac{v_1u_1'-u_1v_1'}{v_1^2}. \tag{5.}\]
We are therefore justified in understanding by the derivative of a rational function \(R(x)=\frac{u}{v}\) the expression \(\frac{vu'-uv'}{v^2}\), because this definition, as equation (5.) shows, is independent of the particular representation of \(R(x)\), and because, in the case in which \(R(x)\) is equal to an integral function \(u\) (which can be written in the form \(\frac{u}{\varepsilon}\)), it agrees with the earlier definition. Direct calculation then immediately gives, for any two rational functions \(u,v\), the laws
\[\frac{d}{dx}(u\pm v)=u'\pm v', \tag{6.}\]
\[\frac{d}{dx}(uv)=uv'+u'v, \tag{7.}\]
\[\frac{d}{dx}\left(\frac{u}{v}\right)=\frac{vu'-uv'}{v^2}. \tag{8.}\]
From (7.) one further obtains
\[ \frac{d}{dx}u^n=nu^{n-1}u', \]
and hence, if \(\lambda(u)=a_0+a_1u+\cdots+a_nu^n\) is an integral function of \(u\) (in \NFolio{10}{212}the field \(\mathfrak K\)),
\[ \frac{d}{dx}\lambda(u)=(a_1+2a_2u+\cdots+na_nu^{n-1})u'=\frac{d}{du}\lambda(u)\cdot\frac{du}{dx}. \]
Application of this equation gives, if \(\mu(x)\) likewise denotes an integral function,
\[ \frac{d}{dx}\frac{\lambda(u)}{\mu(u)}= \frac{\mu(u)\frac{d}{du}\lambda(u)-\lambda(u)\frac{d}{du}\mu(u)}{(\mu(u))^2}\,\frac{du}{dx} =\frac{d}{du}\frac{\lambda(u)}{\mu(u)}\cdot\frac{du}{dx}. \]
In other words: if \(v\) is a rational function of \(u\), and \(u\) is a rational function of \(x\), then
\[ \frac{dv}{dx}=\frac{dv}{du}\cdot\frac{du}{dx}. \]
The concept of differential quotient can also be extended still further, but this will not be pursued here.

\section*{§ 10. The multiplicity of the zeros of an integral function.}

In the questions treated so far, the characteristic of the field has been of no importance. In the following investigations, however, we encounter essential differences between fields of characteristic 0 and fields of prime characteristic. This first appears in the question under what circumstances the derivative of a rational function vanishes.

Let a field \(\mathfrak K\) be given, and let
\[ f(x)=a_0+a_1x+\cdots+a_nx^n \]
be an integral function of the indeterminate \(x\) in \(\mathfrak K\). Then
\[ f'(x)=a_1+2a_2x+\cdots+na_nx^{n-1}, \]
so that in the case of characteristic 0, \(f'(x)\) vanishes only when \(a_1=0,\ a_2=0,\ldots a_n=0\), that is, when \(f(x)\) does not contain \(x\). But if the characteristic of \(\mathfrak K\) is a prime \(p\), then the coefficient \(q\cdot a_q\) occurring in \(f'(x)\) is equal to 0 when \(a_q=0\) or when \(q\) is divisible by \(p\) (§ 4, 4.). Hence \NFolio{10}{213}\(f'(x)\) vanishes if and only if in \(f(x)\) only powers of \(x\) whose exponent is divisible by \(p\) actually occur --- in other words, if \(f(x)\) is an integral function of \(x^p\). --- If we have a rational function in \(\mathfrak K\) which we write, in reduced form, as the quotient \(\frac{u}{v}\) of two integral functions, then its derivative is \(\frac{vu'-uv'}{v^2}\) and is therefore equal to 0 only when \(vu'=uv'\). Since \(u\) and \(v\) are relatively prime, this equation can hold only when \(v\) divides \(v'\) and \(u\) divides \(u'\) (§ 5, 3.). But since the degrees of \(u'\) and \(v'\) are respectively smaller than the degrees of \(u\) and \(v\), this is possible only when \(u'=0\), \(v'=0\), that is, when \(u\) and \(v\) are free of \(x\), or, in the case of characteristic \(p\), functions of \(x^p\). Thus we have the theorem:

1. \emph{For the derivative of a rational function \(R(x)\) to vanish, it is necessary and sufficient that \(R(x)\) be free of \(x\), respectively a rational function of \(x^p\), according as the characteristic is 0 or \(p\).}

Let \(f(x)\) now be an integral function in a field \(\mathfrak K\). Within a suitable extension field \(f(x)\) decomposes into linear factors, and if \(x-\alpha\) is an \(r\)-fold factor \((r>0)\), then
\[f(x)=(x-\alpha)^rg(x), \tag{1.}\]
where \(g(x)\) no longer contains the factor \(x-\alpha\). From (1.) follows
\[f'(x)=(x-\alpha)^{r-1}(r\varepsilon g(x)+(x-\alpha)g'(x)), \tag{2.}\]
from which one sees that the derivative \(f'(x)\) contains the factor \(x-\alpha\) at least \((r-1)\) times, and contains it exactly \((r-1)\) times when \(r\varepsilon\ne0\). If, however, \(\mathfrak K\) has characteristic \(p\) and \(r\) is divisible by \(p\), then \(r\varepsilon=0\), and \(f'(x)=(x-\alpha)^rg'(x)\) is divisible by \((x-\alpha)^r\). Thus:

2. \emph{If \(f(x)\) has an \(r\)-fold linear factor \((r\geq1)\), then the derivative \(f'(x)\) has this factor at least \((r-1)\) times; it has it at least \(r\) times if the field \(\mathfrak K\) to which \(f(x)\) belongs has characteristic \(p\) and \(r\) is divisible by the prime \(p\), otherwise exactly \((r-1)\) times.} (If the derivative vanishes, then it is divisible by every arbitrarily high power of \(x-\alpha\), and in this sense contains the factor \(x-\alpha\) infinitely often.)

From 2 one easily obtains, for fields of arbitrary characteristic:

\NFolio{10}{214}3. \emph{If \(f(x)\) has only simple factors, then the greatest common divisor
\[(f(x),f'(x))\]
of \(f(x)\) and \(f'(x)\) is equal to \(\varepsilon\); otherwise it is at least of first degree.}

Let
\[f(x)=(x-\alpha_1)^{r_1}\cdot(x-\alpha_2)^{r_2}\cdots(x-\alpha_\nu)^{r_\nu}, \tag{3.}\]
where the zeros \(\alpha_i\) are distinct and the exponents \(r_i>0\). If the characteristic is \(p\) and \(f(x)\) is the \(p\)-th power of an integral function (of the original field or of an extension field), then all exponents \(r_i\) are divisible by \(p\). Therefore, by 2, \(f'(x)\) contains each factor \(x-\alpha_i\) at least as often as \(f(x)\) and is thus divisible by \(f(x)\). Since, however, the degree of \(f'(x)\) is smaller than the degree of \(f(x)\), this is possible only when \(f'(x)=0\). This also follows immediately from the fact that, by differentiating an equation of the form \(f(x)=[\varphi(x)]^p\), one obtains \(f'(x)=p[\varphi(x)]^{p-1}\cdot\varphi'(x)\), and hence, in characteristic \(p\), \(f'(x)=0\). It follows, however, that \(f(x)\) is an integral function of \(x^p\). Conversely, if \(f(x)\) is assumed to be an integral function of \(x^p\), then \(f'(x)\) vanishes, and by 2 it follows that all exponents \(r_i\) are divisible by \(p\). Thus:

4. \emph{If, in the case of characteristic \(p\), \(f(x)\) is an integral function of \(x^p\), then \(f(x)\) is the \(p\)-th power of an integral function, and conversely.}

We can derive this result in another way. If \(a\) and \(b\) are any two elements of a field \(\mathfrak K\) of characteristic \(p\), the binomial expansion gives
\[ (a+b)^p=a^p+b^p, \]
because all other terms of the expansion have a numerical coefficient divisible by \(p\) and hence disappear. Raising this equation to the \(p\)-th power, one obtains
\[ (a+b)^{p^2}=(a^p+a^p)^p\Sic{10-6}=a^{p^2}+b^{p^2}, \]
and, continuing in this way, in general
\[(a+b)^{p^f}=a^{p^f}+b^{p^f} \tag{4.}\]
for every natural number \(f\). Similarly,
\NFolio{10}{215}\[(a-b)^{p^f}=a^{p^f}-b^{p^f}. \tag{5.}\]
For odd \(p\) this follows from the same expansion. If \(p=2\), however, then \(2b=0\), \(2b^{p^f}=0\), so that \(-b=b\), \(-b^{p^f}=b^{p^f}\), and formulas (4.) and (5.) are identical. From (4.) follows immediately
\[(a_1+a_2+\cdots+a_n)^{p^f}=a_1^{p^f}+a_2^{p^f}+\cdots+a_n^{p^f}. \tag{4'.}\]
We can also apply this equation to integral functions of an indeterminate \(x\) in the field \(\mathfrak K\), since these belong to the field \(\mathfrak K(x)\), which also has characteristic \(p\) (§ 4, 3.). Then one sees at once that the \(p^f\)-th power of such a function is an integral function of \(x^{p^f}\). Conversely, if \(f(x)\) is an integral function of \(x^{p^f}\),
\[ f(x)=c_0+c_1x^{p^f}+c_2x^{2p^f}+\cdots+c_nx^{np^f}, \]
and if we extend the field \(\mathfrak K\) to a field \(\mathfrak L\) in which the functions \(x^{p^f}-c_0\), \(x^{p^f}-c_1\), ..., \(x^{p^f}-c_n\) decompose into linear factors, then one can determine in \(\mathfrak L\) elements \(\gamma_0,\gamma_1,\ldots \gamma_n\) such that \(\gamma_k^{p^f}=c_k\). Then
\[ f(x)=(\gamma_0+\gamma_1x+\gamma_2x^2+\cdots+\gamma_nx^n)^{p^f}. \]
Thus Theorem 4 is again proved, in a somewhat more general form:

4\textsuperscript{a}. \emph{If, in the case of characteristic \(p\), \(f(x)\) is an integral function of \(x^{p^f}\), then \(f(x)\) is the \(p^f\)-th power of an integral function of \(x\), and conversely.}

Let \(F(x)\) be an integral function of the indeterminate \(x\) in a field \(\mathfrak K\) of arbitrary characteristic; let the coefficient of the highest power of \(x\) be \(\varepsilon\), and let
\[F(x)=(x-\alpha_1)^{r_1}\cdots(x-\alpha_\nu)^{r_\nu} \tag{6.}\]
be the decomposition of \(F(x)\) in a suitable extension field, with \(\alpha_1,\ldots \alpha_\nu\) assumed distinct. For every natural number \(m\) we denote by \(f_m(x)\) the product of those linear factors, taken simply, of \(F(x)\) which occur in \(F(x)\) with multiplicity \(m\). If none occur, set \(f_m(x)=\varepsilon\). Thus
\[F(x)=f_1(x)\cdot(f_2(x))^2\cdot(f_3(x))^3\cdots. \tag{7.}\]
We now prove the following theorems:

\NFolio{10}{216}5. \emph{If the characteristic of \(\mathfrak K\) is 0, then each of the functions \(f_m(x)\) belongs to the field \(\mathfrak K\) and can be determined rationally.}

6. \emph{If the characteristic of \(\mathfrak K\) is \(p\), and \(m\) is not divisible by \(p\), then \(f_m(x)\) belongs to the field \(\mathfrak K\) and can be determined rationally.}

7. \emph{If the characteristic of \(\mathfrak K\) is \(p\), and \(\pi=p^f\) is the highest power of \(p\) contained in \(m\), then \((f_m(x))^\pi\) belongs to the field \(\mathfrak K\) and can be determined rationally.}

Indeed, if \(F'(x)\) denotes the derivative of \(F(x)\) with respect to \(x\), then from 2 it follows that the function belonging to the field \(\mathfrak K\),
\[ \varphi(x)=\frac{F(x)}{(F(x),F'(x))}, \]
is, in characteristic 0, equal to the product of \emph{all} linear factors taken simply, and in characteristic \(p\) equal to the product of \emph{those} linear factors \(x-\alpha_k\), taken simply, for which the exponent \(r_k\) in equation (6.) is not divisible by \(p\). Consider the expression
\[ \chi_m(x)=\frac{((\varphi(x))^m,F(x))}{((\varphi(x))^{m-1},F(x))}\qquad (m\geq1). \]
This is an integral function composed of factors \(x-\alpha_k\), and in characteristic \(p\) it can contain only those factors \(x-\alpha_k\) for which \(r_k\) is not divisible by \(p\). Assuming this, in characteristic \(p\), for \(r_k\), if \(r_k<m\), both numerator and denominator of \(\chi_m(x)\) contain the factor \(x-\alpha_k\) exactly \(r_k\) times. If \(r_k\geq m\), then \(x-\alpha_k\) occurs in the numerator \(m\) times and in the denominator \((m-1)\) times. Therefore \(\chi_m(x)\) is the product of those linear factors \(x-\alpha_k\) for which \(r_k\geq m\) and, in characteristic \(p\), \(r_k\) is not divisible by \(p\). Hence
\[ \frac{\chi_m(x)}{\chi_{m+1}(x)}=f_m(x), \]
provided the characteristic is not \(p\) with \(m\) divisible by \(p\).

This proves Theorems 5 and 6. In the case \(f=0\), Theorem 7 coincides with Theorem 6. We prove Theorem 7 by induction, assuming that it has been proved for every \(m\) which contains the prime \(p\) as a factor fewer than \(f\) times. Then those factors \NFolio{10}{217}\((f_m(x))^m\) in which \(m\) is not divisible by \(\pi=p^f\) are already known to belong to the field \(\mathfrak K\) and to have been determined. Dividing both sides of (7.) by these factors, we obtain an equation of the form
\[\Phi(x)=(f_\pi(x))^\pi\cdot(f_{2\pi}(x))^{2\pi}\cdots, \tag{8.}\]
where \(\Phi(x)\) is a known function from \(\mathfrak K\). Let
\[\Phi(x)=(x-\beta_1)^{\varrho_1\pi}\cdot(x-\beta_2)^{\varrho_2\pi}\cdots(x-\beta_\lambda)^{\varrho_\lambda\pi} \tag{9.}\]
be the decomposition of \(\Phi(x)\) into powers of distinct linear factors, and let \(m=\mu\pi\), where \(\mu\) no longer contains the factor \(p\). The functions \((f_{k\pi}(x))^\pi\) are integral functions of \(x^\pi\) (Theorem 4\textsuperscript{a}), and the same is therefore true of \(\Phi(x)\). If we put
\[ x^\pi=y, \quad \beta_l^\pi=\gamma_l, \quad (f_{k\pi}(x))^\pi=g_k(y), \quad \Phi(x)=G(y), \]
then equations (8.) and (9.) pass into
\[G(y)=g_1(y)\cdot(g_2(y))^2\cdot(g_3(y))^3\cdots, \tag{10.}\]
\[G(y)=(y-\gamma_1)^{\varrho_1}\cdot(y-\gamma_2)^{\varrho_2}\cdots(y-\gamma_\lambda)^{\varrho_\lambda}, \tag{11.}\]
where \(G(y)\) is a known function from \(\mathfrak K\). The zeros \(\gamma_1,\gamma_2,\ldots \gamma_\lambda\) are distinct; for from \(\gamma_k=\gamma_l\) would follow
\[ 0=\gamma_k-\gamma_l=\beta_k^\pi-\beta_l^\pi=(\beta_k-\beta_l)^\pi, \]
\[ 0=\beta_k-\beta_l,\qquad \beta_k=\beta_l, \]
although \(\beta_1,\beta_2,\ldots \beta_\lambda\) were assumed distinct. The function \(g_\mu(y)\) is the product of those factors \(y-\gamma_l\), linear with respect to \(y\) and taken simply, for which \(\varrho_l=\mu\). Since by hypothesis \(\mu\) is not divisible by \(p\), Theorem 6 gives that \(g_\mu(y)\) is a function in \(\mathfrak K\) and can be determined rationally. Putting \(x^\pi\) back for \(y\) in \(g_\mu(y)\), we obtain, since \(m=\mu\pi\),
\[ g_\mu(y)=(f_m(x))^\pi, \]
which proves Theorem 7.

Thus in all cases \((f_m(x))^m\) is a function in \(\mathfrak K\) and can be determined rationally. Dividing the degree of this function by \(m\), we obtain the number of \(m\)-fold zeros of the function \(F(x)\).

\NFolio{10}{218}\section*{§ 11. Perfect and imperfect fields.}

In § 7 it was shown that a number of theorems of Galois theory hold in every field. But if this theory is to hold in a field \(\mathfrak K\) unchanged in all its basic outlines, one still needs the theorem that an integral function irreducible in \(\mathfrak K\) can have only simple zeros. This theorem, however, does not hold in full generality, and we are thus compelled to make a distinction, expressed by the following definition:

\emph{A field \(\mathfrak K\) is called \emph{perfect} if every integral function \(f(x)\) from \(\mathfrak K\) which has multiple zeros (in a suitable extension field) is reducible in \(\mathfrak K\); it is called \emph{\Example{84}imperfect} if there are irreducible functions in \(\mathfrak K\) with multiple zeros.}

We obtain the simple criteria:

1. \emph{Every field of characteristic 0 is perfect.}

2. \emph{Among fields whose characteristic is a prime number \(p\), there are perfect and imperfect fields; such a field is perfect if extraction of the \(p\)-th root (which here turns out to be a unique operation) can always be carried out in it, and otherwise imperfect.}

For the proof we first observe that in a field \(\mathfrak K\) of characteristic \(p\) there can never be more than one \(p\)-th root, and hence never more than one \(p^f\)-th root, of an element \(\gamma\). For if, for two elements \(\alpha,\beta\), one has \(\alpha^p=\beta^p=\gamma\), then (compare p. 217, lines 17--19) \(0=\alpha^p-\beta^p=(\alpha-\beta)^p\), hence \(\alpha-\beta=0\), \(\alpha=\beta\). No extension of \(\mathfrak K\) can alter this, since the characteristic remains \(p\). The function \(x^{p^f}-\gamma\) is therefore, in \(\mathfrak K\) or in an extension field in which it decomposes completely, the \(p^f\)-th power of a linear factor:
\[ x^{p^f}-\gamma=(x-\delta)^{p^f}, \]
which also follows from § 10, 4\textsuperscript{a}. The prime field \(\mathfrak P_p\) (§ 4) gives the simplest example of a field in which extraction of \(p\)-th roots can always be carried out. For by Fermat's theorem, every element of \(\mathfrak P_p\) satisfies \(a^p=a\), hence also \(\sqrt[p]{a}=a\). Now let \(\mathfrak K\) be any field of characteristic \(p\); we extend \NFolio{10}{219}it by adjoining a transcendental element \(u\) to obtain \(\mathfrak L=\mathfrak K(u)\). If \(\alpha\) is an element of \(\mathfrak L\), then either \(\alpha\) is an element of \(\mathfrak K\), in which case the same holds for \(\alpha^p\), or \(\alpha\) does not belong to \(\mathfrak K\); then, considered as a rational function of \(u\), \(\alpha\) has a definite degree \(>0\), and the degree of \(\alpha^p\) is \(p\) times this degree (§ 5, 6.). In no case can \(\alpha^p=u\). Thus the element \(u\) of the field \(\mathfrak L\) has no \(p\)-th root in \(\mathfrak L\). --- Now let \(\mathfrak K\) again be any field of characteristic \(p\), and let \(\gamma\) be any element of \(\mathfrak K\). Then for the function \(x^{p^f}-\gamma\), either in \(\mathfrak K\) itself or in an extension field, one has the decomposition
\[x^{p^f}-\gamma=(x-\delta)^{p^f}. \tag{1.}\]
If one decomposes \(x^{p^f}-\gamma\) in \(\mathfrak K\) itself into irreducible factors, then all these factors are powers of \(x-\delta\), and all must have the same exponent, since otherwise a factor with larger exponent would be divisible by one with smaller exponent and hence would not be irreducible. The factor irreducible in \(\mathfrak K\) therefore has the form
\[(x-\delta)^{p^r}=x^{p^r}-\delta^{p^r}, \tag{2.}\]
where \(0\leq r\leq f\). The case \(r=0\) occurs when \(\delta\), that is, the \(p^f\)-th root of \(\gamma\), belongs to the field \(\mathfrak K\). But if the \(p\)-th (and hence also the \(p^f\)-th) root of \(\gamma\) is not present in \(\mathfrak K\), then \(r>0\), and then \(x^{p^r}-\delta^{p^r}\) is an irreducible function in \(\mathfrak K\) with \(p^r>1\) equal roots. The field \(\mathfrak K\) is therefore imperfect.

Now suppose that \(\mathfrak K\) either has characteristic 0, or has characteristic \(p\) but contains the \(p\)-th root of each of its elements. If \(f(x)\) is then an integral function of degree \(n\) in \(\mathfrak K\) which has multiple zeros, then
\[ (f(x),f'(x)) \]
is at least of degree 1. If \(f'(x)\) is different from 0, then the degree of \((f(x),f'(x))\), like that of \(f'(x)\), is smaller than \(n\); hence \(f(x)\) is reducible. If, however, \(f'(x)=0\), which can occur only when the characteristic is a prime \(p\), then \(f(x)\) is an integral function of \(x^p\):
\[ f(x)=a_0+a_1x^p+\cdots+a_\nu x^{\nu p}\quad(\nu p=n), \]
\NFolio{10}{220}and it follows that
\[ f(x)=\bigl(\sqrt[p]{a_0}+\sqrt[p]{a_1}x+\cdots+\sqrt[p]{a_\nu}x^\nu\bigr)^p, \]
where by our hypothesis the elements \(\sqrt[p]{a_0},\sqrt[p]{a_1},\ldots \sqrt[p]{a_\nu}\) belong to the field \(\mathfrak K\); thus in this case too \(f(x)\) is reducible in \(\mathfrak K\). --- This proves Theorems 1 and 2.

Of the theorems of ordinary Galois theory which do not hold without exception in all fields, we single out two which, as will be shown later, are most closely connected with one another and may be called the \emph{theorem of primitive elements} and the \emph{theorem of intermediate fields}. The first says \emph{that every finite extension is simple}; the second says \emph{that between a field \(\mathfrak K\) and a finite extension \(\mathfrak L\) of it there are always only finitely many fields.} The converse of the latter theorem holds without exception, as is easy to see:

3. \emph{If between a field \(\mathfrak K\) and its extension field \(\mathfrak L\) there lie only finitely many fields, then \(\mathfrak L\) is finite with respect to \(\mathfrak K\).}

First, \(\mathfrak L\) cannot contain an element \(x\) that is transcendental with respect to \(\mathfrak K\); for otherwise one would have infinitely many fields
\[ \mathfrak K(x),\ \mathfrak K(x^2),\ \mathfrak K(x^3),\ldots \mathfrak K(x^n),\ldots, \]
which are all distinct, as one sees at once (for example from § 5, 6.), and lie between \(\mathfrak K\) and \(\mathfrak L\). By § 2, 3., every element of \(\mathfrak L\) belongs to a field \(\mathfrak K_i\) between \(\mathfrak K\) and \(\mathfrak L\) which is obtained from \(\mathfrak K\) by adjoining a system \(\mathfrak S_i\) of finitely many elements. By hypothesis, however, there are only finitely many such fields. Let them be denoted by \(\mathfrak K_1,\mathfrak K_2,\ldots \mathfrak K_n\); let \(\mathfrak S_i\) \((i=1,\ldots n)\) be a finite system of elements for which \(\mathfrak K(\mathfrak S_i)=\mathfrak K_i\); and let \(\mathfrak S\) be the finite system containing all elements of the systems \(\mathfrak S_i\). Then \(\mathfrak K(\mathfrak S)\) contains all the fields \(\mathfrak K_i\), and hence \(\mathfrak K(\mathfrak S)=\mathfrak L\). Since, moreover, the elements of \(\mathfrak S\) are finite in number and, as we saw, algebraic with respect to \(\mathfrak K\), it follows (§ 7, 6.) that \(\mathfrak K(\mathfrak S)=\mathfrak L\) is finite with respect to \(\mathfrak K\).

The theorem of primitive elements in ordinary Galois theory rests on the following theorem, valid for all fields:

4. \emph{If the field \(\mathfrak L\) is obtained from its subfield \(\mathfrak K\) by adjoining finitely many elements \(\alpha,\beta,\gamma,\ldots\), each of which satisfies in \(\mathfrak K\) an \NFolio{10}{221}equation with only simple roots, then \(\mathfrak L\) is simple with respect to \(\mathfrak K\) and can also be obtained from \(\mathfrak K\) by adjoining one element which likewise satisfies in \(\mathfrak K\) an equation with only simple roots.}

It is of course enough to prove the assertion for the case in which \(\mathfrak L\) is first derived from \(\mathfrak K\) by adjoining two elements \(\alpha,\beta\); repeating the same argument then gives the same result for any finite number. --- \emph{We give the proof here under the hypothesis that \(\mathfrak K\) contains infinitely many elements; for the case of a field with finitely many elements a different proof will appear below} (§ 15, 9.). --- Let \(f(x)\) and \(g(x)\) be integral functions from \(\mathfrak K\) which vanish for \(x=\alpha\) and \(x=\beta\), respectively, and which decompose in a suitable extension field \(\mathfrak M\) into pairwise distinct linear factors. Let the decompositions be
\[ f(x)=(x-\alpha_1)(x-\alpha_2)\cdots(x-\alpha_m), \]
\[ g(x)=(x-\beta_1)(x-\beta_2)\cdots(x-\beta_n), \]
where \(\alpha_1\) and \(\beta_1\) are put for \(\alpha\) and \(\beta\). By our hypothesis the elements \(\alpha_1,\alpha_2,\ldots \alpha_m\) are all distinct, and likewise \(\beta_1,\beta_2,\ldots \beta_n\). If \(\mu\) is any element of \(\mathfrak K\), then \(\alpha+\mu\beta\) is an element of \(\mathfrak K(\alpha,\beta)=\mathfrak L\). Consider the \(m\cdot n\) elements \(\alpha_i+\mu\beta_k\). If two of them, \(\alpha_i+\mu\beta_k\) and \(\alpha_r+\mu\beta_s\), are equal without \(i=r\) and \(k=s\) both holding, then \(\beta_k\ne\beta_s\), since otherwise \(k=s\), \(\alpha_i=\alpha_r\), and \(i=r\) would follow. Thus in this case one obtains
\[\mu=\frac{\alpha_r-\alpha_i}{\beta_k-\beta_s}. \tag{3.}\]
Since only finitely many elements can be represented in this form, while \(\mathfrak K\) contains infinitely many, we can and shall choose an element \(\mu\) from \(\mathfrak K\) which is not of the form (3.), and we fix it for what follows. Let now \(\delta=\delta_1\) be an arbitrary element of \(\mathfrak K(\alpha,\beta)\), hence an integral function \(\chi(\alpha,\beta)=\chi(\alpha_1,\beta_1)\) in \(\alpha\) and \(\beta\) with coefficients from \(\mathfrak K\). We denote by
\[ \gamma_1,\gamma_2,\ldots \gamma_{mn}, \qquad \delta_1,\delta_2,\ldots \delta_{mn} \]
\NFolio{10}{222}the elements of \(\mathfrak M\) which arise from
\[ \gamma=\gamma_1=\alpha+\mu\beta, \qquad \delta=\delta_1=\chi(\alpha,\beta) \]
when all possible combinations \(\alpha_i,\beta_k\) are substituted for \(\alpha,\beta\), and form the function
\[ h(x)=(x-\gamma_1)(x-\gamma_2)\cdots(x-\gamma_{mn}). \]
By the preceding, the elements \(\gamma_1,\gamma_2,\ldots \gamma_{mn}\) are all distinct, so
\[ \frac{h(x)}{x-\gamma_1},\quad \frac{h(x)}{x-\gamma_2},\quad \ldots \quad \frac{h(x)}{x-\gamma_{mn}} \]
are integral functions of \(x\); the first takes at \(x=\gamma_1\) the nonzero value \(h'(\gamma_1)\) (where \(h'(x)\) denotes the derivative of \(h(x)\)), while the others vanish at \(x=\gamma_1\). The function \(h(x)\) is symmetric in \(\alpha_1,\ldots \alpha_m\) and in \(\beta_1,\ldots \beta_n\), hence is a function in \(\mathfrak K\); therefore \(h'(x)\) is also a function in \(\mathfrak K\). Finally, the function
\[\varphi(x)=\frac{h(x)}{x-\gamma_1}\delta_1+\frac{h(x)}{x-\gamma_2}\delta_2+\cdots+\frac{h(x)}{x-\gamma_{mn}}\delta_{mn} \tag{4.}\]
is also symmetric in \(\alpha_1,\ldots \alpha_m\) and in \(\beta_1,\ldots \beta_n\), and hence a function in \(\mathfrak K\). Setting \(x=\gamma_1=\gamma\) in (4.), one obtains
\[ \varphi(\gamma)=h'(\gamma)\cdot\delta, \qquad \delta=\frac{\varphi(\gamma)}{h'(\gamma)}, \]
from which it follows that \(\delta\) belongs to the field \(\mathfrak K(\gamma)\). Since \(\gamma\) belongs to \(\mathfrak K(\alpha,\beta)\) and \(\delta\) is an arbitrary element of \(\mathfrak K(\alpha,\beta)\), it follows that
\[ \mathfrak K(\alpha,\beta)=\mathfrak K(\gamma). \]
Moreover, the equation \(h(x)=0\) satisfied by \(\gamma\) in the field \(\mathfrak K\) has only simple roots. Thus Theorem 4 is proved.

If \(\mathfrak K\) is a perfect field, then the irreducible equations in \(\mathfrak K\) satisfied by \(\alpha\) and \(\beta\) have only simple zeros; the hypotheses imposed on \(\alpha\) and \(\beta\) in Theorem 4 therefore always hold in this case. It follows from § 7, 6.:

\NFolio{10}{223}5. \emph{Every finite extension of a perfect field is simple.}

To show now that neither the theorem of primitive elements nor the theorem of intermediate fields is valid without restriction, we prove here the following theorem, which will be needed later in the more detailed investigations of this subject:

6. \emph{Let \(\mathfrak K\) be a field of characteristic \(p\), and let \(\mathfrak L\) be an extension of \(\mathfrak K\). Suppose that the \(p\)-th power of every element of \(\mathfrak L\) is contained in \(\mathfrak K\), but that \([\mathfrak L:\mathfrak K]>p\) (provided \(\mathfrak L\) is finite with respect to \(\mathfrak K\) at all). Then \(\mathfrak L\) is not a simple extension, and there lie infinitely many fields between \(\mathfrak K\) and \(\mathfrak L\).}

Proof: The first assertion is immediate; for the degree of a primitive element would have to be \([\mathfrak L:\mathfrak K]>p\), whereas the hypothesis implies that every element of \(\mathfrak L\) satisfies an equation of degree \(p\) in \(\mathfrak K\). --- As for the second assertion, it follows first from the hypothesis that \(\mathfrak K\) is an imperfect field; otherwise the elements of \(\mathfrak L\), which are \(p\)-th roots of elements of \(\mathfrak K\), would all belong to \(\mathfrak K\), so that \([\mathfrak L:\mathfrak K]=1\). It follows further that \(\mathfrak K\) contains infinitely many elements, because all fields with only finitely many elements are perfect (see § 12, 2.). Let \(\alpha\) be any element contained in \(\mathfrak L\) but not in \(\mathfrak K\). Then \(\alpha\) is a zero of the function \(x^p-\alpha^p\) of the field \(\mathfrak K\), which is irreducible in this field. \(\mathfrak K(\alpha)\) is a field between \(\mathfrak K\) and \(\mathfrak L\) and is different from \(\mathfrak L\), since \([\mathfrak K(\alpha):\mathfrak K]=p\). Let \(\beta\) be an element belonging to \(\mathfrak L\) but not to \(\mathfrak K(\alpha)\). Then also \([\mathfrak K(\beta):\mathfrak K]=p\), and \(\mathfrak K(\alpha)\) and \(\mathfrak K(\beta)\) are distinct. Let \(\mu_1,\mu_2,\ldots,\mu_k,\ldots\) be infinitely many nonzero elements of \(\mathfrak K\), all distinct from one another. Then all elements \(\omega_k=\alpha+\mu_k\beta\) belong to \(\mathfrak L\), but none belongs to \(\mathfrak K\). For if \(\omega_k\) belonged to \(\mathfrak K\), then \(\alpha=\omega_k-\mu_k\beta\) would belong to \(\mathfrak K(\beta)\), which cannot be the case, since \(\alpha\) and \(\beta\) have the same degree with respect to \(\mathfrak K\), and \(\mathfrak K(\alpha)\) and \(\mathfrak K(\beta)\) are distinct. The fields \(\mathfrak K(\omega_k)\) all lie between \(\mathfrak K\) and \(\mathfrak L\), have degree \(p\) with respect to \(\mathfrak K\), and are all distinct. For from \(\mathfrak K(\omega_k)=\mathfrak K(\omega_l)\) it would follow that
\[ \alpha=\frac{\mu_l\omega_k-\mu_k\omega_l}{\mu_l-\mu_k}\quad\text{and}\quad \beta=\frac{\omega_l-\omega_k}{\mu_l-\mu_k} \]
belong to the field \(\mathfrak K(\omega_k)=\mathfrak K(\omega_l)\), and hence are primitive elements of this field with respect to \(\mathfrak K\). \NFolio{10}{224}But then \(\mathfrak K(\alpha)=\mathfrak K(\omega_k)=\mathfrak K(\beta)\), whereas \(\mathfrak K(\alpha)\) and \(\mathfrak K(\beta)\) have already been shown to be distinct. Thus infinitely many fields \(\mathfrak K(\omega_k)\) lie between \(\mathfrak K\) and \(\mathfrak L\). This completes the proof of 6.

It is now easy to show that the hypotheses of Theorem 6 can be realized by finite extensions. For this purpose we adjoin two transcendental elements \(t,u\) to an arbitrary field \(\mathfrak M\) of characteristic \(p\) and consider, besides the field \(\mathfrak L=\mathfrak M(t,u)\), the fields \(\mathfrak K=\mathfrak M(t^p,u^p)\) and \(\mathfrak K'=\mathfrak M(t,u^p)\). Then neither \(t\) occurs in \(\mathfrak K\) nor \(u\) in \(\mathfrak K'\), and therefore the function \(x^p-t^p\) is irreducible in \(\mathfrak K\) and the function \(x^p-u^p\) is irreducible in \(\mathfrak K'\), whence
\[ [\mathfrak L:\mathfrak K]=[\mathfrak K':\mathfrak K]\cdot[\mathfrak L:\mathfrak K']=[t:\mathfrak K]\cdot[u:\mathfrak K']=p^2. \]
On the other hand, if \(v\) is any element of \(\mathfrak L=\mathfrak M(t,u)\) and we write it in the form \(v=\frac{v_1}{v_2}\), where \(v_1\) and \(v_2\) belong to the integral domain \(\mathfrak M[t,u]\), then \(v_1\) and \(v_2\) are sums of terms of the form \(ct^mu^n\), where \(c\) is an element of \(\mathfrak M\). Thus \(v_1^p\) and \(v_2^p\) are sums of terms of the form \(c^pt^{mp}u^{np}\) (§ 10, (4'.)), and so belong to the integral domain \(\mathfrak M[t^p,u^p]\). Therefore \(v^p=\frac{v_1^p}{v_2^p}\) is an element of the field \(\mathfrak K=\mathfrak M(t^p,u^p)\). Hence the extension \(\mathfrak L\) of the field \(\mathfrak K\), although finite, is not simple, and there are infinitely many fields between \(\mathfrak K\) and \(\mathfrak L\).

\section*{§ 12. Imperfect fields: smallest containing and largest contained perfect field. --- Root fields.}

If \(\mathfrak K\) is a field of characteristic \(p\), and if \(a\) and \(b\) are elements of \(\mathfrak K\), then the following equations hold:
\[\left\{\begin{array}{ll} a^p+b^p=(a+b)^p, & a^p-b^p=(a-b)^p,\\[0.3em] a^p\cdot b^p=(a\cdot b)^p, & a^p:b^p=(a:b)^p. \end{array}\right. \tag{1.}\]
From these equations we read off the following result:

\NFolio{10}{225}1. \emph{The \(p\)-th powers of all elements of a field \(\mathfrak K\) of characteristic \(p\) form a field \(\mathfrak K^p\). If the field \(\mathfrak K\) is perfect, then \(\mathfrak K^p\) is identical with \(\mathfrak K\); otherwise it is only a part of \(\mathfrak K\) (§ 11, 2.). One obtains an isomorphic relation between \(\mathfrak K\) and \(\mathfrak K^p\) by assigning to each element of \(\mathfrak K\) its \(p\)-th power.}

Since the isomorphic relation between \(\mathfrak K\) and \(\mathfrak K^p\) is one-to-one, if \(\mathfrak K\) has only finitely many elements, then necessarily \(\mathfrak K^p=\mathfrak K\). Thus:

2. \emph{Every field which has only finitely many elements is perfect.}

Starting from a field \(\mathfrak K\) of characteristic \(p\), we form the infinite sequence of fields
\[ \mathfrak K=\mathfrak K^{p^0},\ \mathfrak K^p,\ \mathfrak K^{p^2},\ldots \mathfrak K^{p^f},\ldots, \]
in which \(\mathfrak K^{p^f}\) denotes, in general, the field consisting of the \(p\)-th powers of the elements of \(\mathfrak K^{p^{f-1}}\), hence of the \(p^f\)-th powers of the elements of \(\mathfrak K\). All these fields are isomorphic, and therefore either all are perfect or all are imperfect. In the first case \(\mathfrak K=\mathfrak K^p=\mathfrak K^{p^2}=\cdots\); in the second case, which alone interests us here, each following field is only a part of the preceding one. We can also continue this sequence in the opposite direction. To do so, we must first extend the field \(\mathfrak K\) to a field \(\mathfrak K^{p^{-1}}\) such that \(\mathfrak K\) consists of the \(p\)-th powers of all elements of \(\mathfrak K^{p^{-1}}\). For this purpose we first observe that every element of \(\mathfrak K\) can be written in the form \(\sqrt[p]{a}\), where \(a\) is an element of \(\mathfrak K^p\). If \(\sqrt[p]{a}\) and \(\sqrt[p]{b}\) are any two elements of \(\mathfrak K\), then, as is immediately seen from (1.),
\[ \begin{array}{ll} 1) & \sqrt[p]{a}\text{ is equal to }\sqrt[p]{b}\text{ if and only if }a=b,\\[0.4em] 2) & \sqrt[p]{a}+\sqrt[p]{b}=\sqrt[p]{a+b},\\[0.4em] 3) & \sqrt[p]{a}\cdot\sqrt[p]{b}=\sqrt[p]{a\cdot b}. \end{array} \]
We now form a system \(\mathfrak K^{p^{-1}}\) by adjoining to \(\mathfrak K\) all symbols of the form \(\sqrt[p]{a}\) in which \(a\) denotes an element belonging to \(\mathfrak K\) but not to \(\mathfrak K^p\), without at first assigning to such a symbol the meaning \NFolio{10}{226}of a \(p\)-th root of \(a\). We further prescribe that, even when the elements \(a,b\) of \(\mathfrak K\) do not belong to \(\mathfrak K^p\), or when one of these elements does not belong to \(\mathfrak K^p\), the statements made under 1), 2), 3) are to hold for equality, sum, and product. In this way we have made \(\mathfrak K^{p^{-1}}\) into a system with double composition. From 1), 2), 3) it further follows that we obtain an isomorphic relation between \(\mathfrak K\) and \(\mathfrak K^{p^{-1}}\) by assigning to each element \(a\) of \(\mathfrak K\) the element \(\sqrt[p]{a}\) of \(\mathfrak K^{p^{-1}}\); hence \(\mathfrak K^{p^{-1}}\), like \(\mathfrak K\), is a field. If we now apply the rules of calculation valid in every field, then with reference to 3) we obtain
\[ (\sqrt[p]{a})^p=\sqrt[p]{a^p}. \]
But since the element \(a^p\) belongs to \(\mathfrak K^p\), the symbol \(\sqrt[p]{a^p}\) already has the meaning of a \(p\)-th root of \(a^p\), and therefore \(\sqrt[p]{a^p}=a\); hence
\[ (\sqrt[p]{a})^p=a. \]
Thus the meaning of \(\sqrt[p]{a}\) as a \(p\)-th root of \(a\) is established generally, and at the same time it is established that \(\mathfrak K\) consists of the \(p\)-th powers of the elements of \(\mathfrak K^{p^{-1}}\). Repeating the step which led us from \(\mathfrak K\) to \(\mathfrak K^{p^{-1}}\), we obtain a sequence of fields \(\mathfrak K^{p^{-1}},\mathfrak K^{p^{-2}},\ldots\), and hence \(\mathfrak K^{p^n}\) is defined for every integer \(n\).

3. \emph{All elements which occur in the fields \(\mathfrak K^{p^n}\) belonging to a field \(\mathfrak K\) of characteristic \(p\) form a field \(\mathfrak C\); likewise, the fields \(\mathfrak K^{p^n}\) have as their intersection a field \(\mathfrak D\). Both fields \(\mathfrak C\) and \(\mathfrak D\) are perfect; more precisely, \(\mathfrak D\) is the largest perfect field contained in \(\mathfrak K\), while \(\mathfrak C\) proves to be a smallest perfect extension field of \(\mathfrak K\).}

Indeed, of any two of the fields \(\mathfrak K^{p^n}\) (\(n\lesseqqgtr 0\)), one is always contained in the other. Thus the totality of all elements occurring in these fields gives a field (§ 2, 2.). If \(a\) is an element of this field \(\mathfrak C\) and occurs, say, in \(\mathfrak K^{p^n}\), then in \(\mathfrak K^{p^{n-1}}\), and hence in \(\mathfrak C\), there is a \(p\)-th root of \(a\). The field \(\mathfrak C\) is therefore perfect. When we call it the \emph{smallest} perfect extension field of \(\mathfrak K\), this is to \NFolio{10}{227}mean that no field different from \(\mathfrak C\) between \(\mathfrak K\) and \(\mathfrak C\) is perfect. For if \(\mathfrak C'\) is a field between \(\mathfrak K\) and \(\mathfrak C\), if \(a\) is an element of \(\mathfrak C\) not contained in \(\mathfrak C'\), and if \(n\) is the least natural number such that \(a\) occurs in \(\mathfrak K^{p^{-n}}\), then \(a^{p^n}\) is an element of \(\mathfrak K\), hence also of \(\mathfrak C'\). If now, among the elements \(a^p,a^{p^2},a^{p^3},\ldots\), \(a^{p^m}\) is the first one contained in \(\mathfrak C'\), then \(a^{p^m}\) has no \(p\)-th root in \(\mathfrak C'\), and the field \(\mathfrak C'\) is therefore imperfect. --- Further, if \(a\) is an element of the intersection field \(\mathfrak D\) and \(n\) is an arbitrary integer, then \(a\) occurs in \(\mathfrak K^{p^{n+1}}\), and therefore \(\sqrt[p]{a}\) occurs in \(\mathfrak K^{p^n}\), that is, in every field of the sequence \(\mathfrak K^{p^n}\), and hence in \(\mathfrak D\). The field \(\mathfrak D\) is therefore perfect. Finally, if \(\mathfrak D'\) is any perfect field contained in \(\mathfrak K\), if \(a\) is an arbitrary element of \(\mathfrak D'\), and if \(n\) is an arbitrarily large natural number, then \(a\) has in \(\mathfrak D'\) a \(p^n\)-th root \(b\). Then \(b\) belongs to \(\mathfrak K\), and hence \(a=b^{p^n}\) belongs to \(\mathfrak K^{p^n}\), that is, to all fields of our sequence, and therefore to \(\mathfrak D\). Thus \(\mathfrak D'\) is contained in \(\mathfrak D\), and \(\mathfrak D\) is the largest perfect field contained in \(\mathfrak K\).

Let \(\mathfrak K\) be an arbitrary field of characteristic \(p\), and let \(a\) be an element of \(\mathfrak K\). It determines a sequence of elements
\[ a,\ a^p,\ a^{p^2},\ldots, \]
in which each element is a \(p\)-th root of the following one. If a \(p\)-th root of \(a\) exists in \(\mathfrak K\), we can continue this sequence in the opposite direction without extending the field. Either, for every natural number \(n\), however large, there exists a \(p^n\)-th root of \(a\), which we denote by \(a^{p^{-n}}\), or there is a largest number \(n\) such that \(a^{p^{-n}}\) still exists but has no further \(p\)-th root. In the first case we obtain a sequence of elements extending infinitely in both directions; in the second it has an initial element. Perfect fields are characterized by having only sequences of the first kind. The elements of a sequence \(a^{p^n}\) are either all distinct from one another, or they repeat periodically, in which case the sequence is of course of the first kind. Here the following simple theorem holds:

4. \emph{The sequence of elements \(a^{p^n}\) determined by an element \(a\) of a field \(\mathfrak K\) of characteristic \(p\) is periodic if and \NFolio{10}{228}only if the element \(a\) is absolutely algebraic. The number of elements in the period is equal to the absolute degree} (= degree with respect to the prime field) \emph{of \(a\), and the elements of the period are all the roots of one and the same irreducible equation in the prime field \(\mathfrak P_p\).}

For if the sequence belonging to \(a\) is periodic and consists of \(n\) different elements, then every element is equal to its \(p^n\)-th power, and is therefore a solution of the equation \(x^{p^n}-x=0\), whose coefficients belong to the prime field \(\mathfrak P_p\) contained in \(\mathfrak K\); hence it is absolutely algebraic. Conversely, suppose that \(a\) is an absolutely algebraic element of \(\mathfrak K\) and that
\[\varphi(x)=x^m+a_1x^{m-1}+\cdots+a_m=0 \tag{2.}\]
is the irreducible equation of the prime field which is satisfied by \(a\). Then
\[ a^m+a_1a^{m-1}+\cdots+a_m=0. \]
Raising this equation to the \(p\)-th power and taking into account that every element of the prime field is equal to its \(p\)-th power, we obtain
\[ a^{pm}+a_1a^{p(m-1)}+\cdots+a_m=0, \]
that is, equation (2.) is also satisfied by \(a^p\). In the same way one sees that the elements \(a^{p^2},a^{p^3},\ldots\) must be solutions of equation (2.), and therefore there are at most \(m\) different elements among them. Suppose that there are \(n\) different ones, so that \(a,a^p,a^{p^2},\ldots a^{p^{n-1}}\) are distinct while \(a^{p^n}=a\). Then \(\varphi(x)\) is divisible by
\[(x-a)(x-a^p)\cdots(x-a^{p^{n-1}})=x^n+b_1x^{n-1}+\cdots+b_n=\psi(x). \tag{3.}\]
Raising to the \(p\)-th power and then replacing \(x^p\) by \(x\) (which is permissible because \(x^p\) is transcendental with respect to \(\mathfrak K\)), the factors on the left side of (3.) undergo only a cyclic permutation. Thus one obtains
\[ \psi(x)=x^n+b_1^px^{n-1}+\cdots+b_n^p, \]
and hence \(b_1^p=b_1,\ldots b_n^p=b_n\). But the equation \(x^p=x\) is satisfied by the \(p\) elements of the prime field, and since it can have no more than \NFolio{10}{229}\(p\) solutions, it follows that the coefficients of \(\psi(x)\) belong to the prime field. Since \(\varphi(x)\) is divisible by \(\psi(x)\) and is irreducible in the prime field, we must have \(\varphi(x)=\psi(x)\). This proves Theorem 4 completely.

If the field \(\mathfrak K\) is absolutely algebraic, then every element of \(\mathfrak K\) belongs to a periodic sequence, and therefore has a \(p\)-th root. We thus obtain the following theorem, of which 2. is a special case:

5. \emph{Every absolutely algebraic field is perfect.}

\emph{Root elements and root fields.} --- Let \(\mathfrak K\) be a field of characteristic \(p\), and let \(\mathfrak L\) be an extension of \(\mathfrak K\). An element \(a\) of \(\mathfrak L\) is to be called a \emph{\Example{87}root element with respect to \(\mathfrak K\)} if \(a^{p^n}\) belongs to \(\mathfrak K\) for sufficiently large \(n\). We then call the least number \(n\geq 0\) for which \(a^{p^n}\) becomes an element of \(\mathfrak K\) the \emph{exponent of \(a\) with respect to \(\mathfrak K\)}. If this exponent is \(f\), then, as is easily seen (see p. 219), \(x^{p^f}-a^{p^f}=0\) is the irreducible equation in \(\mathfrak K\) which is satisfied by \(a\). We call the field \(\mathfrak L\) a \emph{root field with respect to \(\mathfrak K\)} if all its elements are root elements. All elements of \(\mathfrak K\) itself are root elements; they are characterized by exponent 0. If \(a\) and \(b\) are root elements and their exponents do not exceed the natural number \(f\), then \(a^{p^f},b^{p^f}\) are elements of \(\mathfrak K\), and the same is therefore true of \((a\pm b)^{p^f}=a^{p^f}\pm b^{p^f}\), as well as of \((a\cdot b)^{p^f}\) and \(\left(\frac{a}{b}\right)^{p^f}\). Hence the elements \(a\pm b,a\cdot b,\frac{a}{b}\) are also root elements, and their exponents are \(\leq f\). Therefore the root elements contained in \(\mathfrak L\) whose exponent does not exceed \(f\) form a field between \(\mathfrak K\) and \(\mathfrak L\); and the same is true, as follows at once, of the totality of all root elements contained in \(\mathfrak L\). Further, an extension \(\mathfrak L\) which arises by adjoining a finite or infinite system \(\mathfrak S\) of root elements is a root field. For the field formed by the root elements contains \(\mathfrak K\) and the system \(\mathfrak S\), and hence is identical with the field \(\mathfrak K(\mathfrak S)=\mathfrak L\). --- From the definitions just given it also follows immediately that if the field \(\mathfrak L\) lies between \(\mathfrak K\) and \(\mathfrak M\), and if \(\mathfrak L\) is a root field with respect to \(\mathfrak K\) while \(\mathfrak M\) is a root field with respect to \(\mathfrak L\), then \(\mathfrak M\) is also a root field with respect to \(\mathfrak K\). --- Now suppose that the extension field \(\mathfrak L\) itself, or more generally some field \(\mathfrak T\) between \(\mathfrak K\) and \(\mathfrak L\), is perfect, and \NFolio{10}{230}denote by \(\mathfrak C\) the field of all root elements contained in \(\mathfrak L\) with respect to \(\mathfrak K\). If \(a\) is an element of \(\mathfrak C\) and \(f\) is its exponent, then \(a^{p^f}\) belongs to \(\mathfrak K\), hence also to \(\mathfrak T\). But \(a\) itself must already belong to \(\mathfrak T\); for otherwise, if \(n\) denoted the least number for which \(a^{p^n}\) belongs to \(\mathfrak T\), then \(a^{p^n}\) would have no \(p\)-th root within \(\mathfrak T\), whereas \(\mathfrak T\) was supposed to be a perfect field. Hence \(a\) belongs to \(\mathfrak T\), and so the field \(\mathfrak C\) is contained in \(\mathfrak T\). On the other hand, \(\mathfrak C\) itself is a perfect field. For if \(a\) is again an element of \(\mathfrak C\) and \(f\) denotes its exponent, then as an element of \(\mathfrak T\) it has, within this perfect field, a \(p\)-th root \(\sqrt[p]{a}=b\), and \(b^{p^{f+1}}=a^{p^f}\) becomes an element of \(\mathfrak K\). Thus the element \(\sqrt[p]{a}\) is a root element and therefore belongs to \(\mathfrak C\). Hence every extension field \(\mathfrak L\) of \(\mathfrak K\), if it is perfect, contains a \emph{smallest} field of this kind, and this field is formed by all root elements contained in \(\mathfrak L\). --- Now let \(\mathfrak C\) be a smallest perfect extension field of \(\mathfrak K\) (therefore a root field), and let \(\mathfrak K_f\) (\(f\geq0\)) denote the field of those elements of \(\mathfrak C\) whose exponent is \(\leq f\). Then \(\mathfrak K_0=\mathfrak K\). If \(a\) is an element of \(\mathfrak K_f\), then the exponent of \(\sqrt[p]{a}\) cannot be \(>f+1\), that is, \(\sqrt[p]{a}\) belongs to \(\mathfrak K_{f+1}\); conversely, if \(\sqrt[p]{a}\) belongs to \(\mathfrak K_{f+1}\), one may conclude that \(a\) is an element of \(\mathfrak K_f\). Hence \(\mathfrak K_{f+1}^p=\mathfrak K_f\). Let \(\overline{\mathfrak K}\) be a field of the same type as \(\mathfrak K\), let \(\pi_0\) be an isomorphic relation between \(\mathfrak K\) and \(\overline{\mathfrak K}\), let \(\overline{\mathfrak C}\) be a smallest perfect extension field of \(\overline{\mathfrak K}\), and let \(\overline{\mathfrak K}_f\) be the field of those elements of \(\overline{\mathfrak C}\) whose exponent with respect to \(\overline{\mathfrak K}\) is \(\leq f\). Then on the one hand we have an isomorphic relation between \(\mathfrak K_1\) and \(\mathfrak K=\mathfrak K_0\), and on the other between \(\overline{\mathfrak K}_1\) and \(\overline{\mathfrak K}_0\), by assigning to each element of \(\mathfrak K_1\) or \(\overline{\mathfrak K}_1\) its \(p\)-th power. From these two isomorphisms, together with \(\pi_0\), there results an isomorphic relation \(\pi_1\) between \(\mathfrak K_1\) and \(\overline{\mathfrak K}_1\) which includes \(\pi_0\). In the same way we obtain a relation \(\pi_2\) between \(\mathfrak K_2\) and \(\overline{\mathfrak K}_2\) which includes \(\pi_1\), and so on. The totality of these isomorphisms \(\pi_0,\pi_1,\pi_2,\ldots\) establishes an isomorphism between \(\mathfrak C\) and \(\overline{\mathfrak C}\). Here we may again identify \(\mathfrak K\) with \(\overline{\mathfrak K}\) and suppose that \(\pi_0\) carries every element of \(\mathfrak K\) to itself. Then the following result is obtained:

\NFolio{10}{231}6. \emph{Every imperfect field can essentially be extended in only one way to a smallest possible perfect field; and thus to every imperfect type there is assigned a definite perfect type.}

\section*{§ 13. Imperfect fields: algebraic extensions of the first kind.}

Let \(\mathfrak K\) be an arbitrary field. An irreducible function in \(\mathfrak K\) shall be called \emph{\Example{85}of the first kind} if it has only simple zeros. An element \(\gamma\) algebraic with respect to \(\mathfrak K\) shall be called of the first kind if the irreducible function in \(\mathfrak K\) which has \(\gamma\) as a zero is of the first kind. An algebraic extension shall be called of the first kind if all elements of the extension field are of the first kind.

For perfect fields, and therefore in particular for all fields of characteristic \(0\), there are only functions, algebraic elements, and algebraic extensions of the first kind.

Let the field \(\mathfrak K\) have characteristic \(p\), and let \(g(x)\) be an irreducible function in \(\mathfrak K\). We can then determine a non-negative integer \(f\) such that \(g(x)\) is an integral rational function of \(x^{p^{f}}\), but no longer of \(x^{p^{f+1}}\). Then \(g(x)\) has the form
\[ g(x)=x^{np^{f}}+a_{1}x^{(n-1)p^{f}}+\cdots +a_{n}, \]
and at least one term whose exponent is not divisible by \(p^{f+1}\) actually occurs. We call the number \(n\) the \emph{reduced degree}, and \(f\) (generalizing a designation introduced in the preceding section) the \emph{exponent} of the irreducible function \(g(x)\); the same terminology is transferred to the zeros of the function.\footnote{The term ``reduced degree'' is justified by the fact that, as can easily be shown by means of the following theorems, the reduced degree of an element with respect to \(\mathfrak K\) is equal to the degree which the element has with respect to the smallest perfect field containing \(\mathfrak K\).}

Two special cases are especially noteworthy. First, if the reduced degree has its smallest value, \(1\), then \(g(x)\) assumes the form \(x^{p^{f}}-\alpha\) and has all its zeros equal; the algebraic elements \NFolio{10}{232}of reduced degree \(1\) are therefore the root elements considered in the preceding section. Secondly, if the exponent \(f\) has its smallest value, \(0\), then \(g(x)\) is no longer an integral rational function of \(x^{p}\), the derivative \(g'(x)\) does not vanish and therefore cannot have a common factor with \(g(x)\); hence the function \(g(x)\) has only simple zeros and is of the first kind. By contrast, in the case \(f>0\), \(g(x)\) is the \(p\)-th power of another integral function and therefore has only multiple zeros. We shall chiefly be concerned in this section with the case \(f=0\).

We now prove a series of theorems concerning a field \(\mathfrak K\) of characteristic \(p\); some of these theorems have significance only when \(\mathfrak K\) is imperfect.

1. \emph{If \(\gamma\) is algebraic with respect to \(\mathfrak K\) and has exponent \(f\), \(f>0\), then \(\gamma^{p}\) has exponent \(f-1\) with respect to \(\mathfrak K\), and \([\mathfrak K(\gamma):\mathfrak K(\gamma^{p})]=p\).}

Indeed, if \(\gamma\) is a zero of the irreducible function
\[ g(x)=x^{np^{f}}+a_{1}x^{(n-1)p^{f}}+\cdots +a_{n}, \tag{1.} \]
then \(\gamma^{p}\) is a zero of
\[ h(x)=x^{np^{f-1}}+a_{1}x^{(n-1)p^{f-1}}+\cdots +a_{n}. \]
The function \(h(x)\) is irreducible in \(\mathfrak K\), since from \(h(x)=\varphi(x)\cdot\psi(x)\) it would follow that
\[ g(x)=h(x^{p})=\varphi(x^{p})\cdot\psi(x^{p}), \]
whereas \(g(x)\) is irreducible. Thus \(f-1\) is the exponent of \(\gamma^{p}\); and since \([\gamma:\mathfrak K]=n\cdot p^{f}\) and \([\gamma^{p}:\mathfrak K]=np^{f-1}\), it follows that \([\mathfrak K(\gamma):\mathfrak K(\gamma^{p})]=p\).

2. \emph{If}
\[ \varphi(x)=x^{n}+a_{1}x^{n-1}+\cdots +a_{n} \tag{2.} \]
\emph{is an irreducible function of the first kind in \(\mathfrak K\), then}
\[ \psi(x)=x^{n}+a_{1}^{p}x^{n-1}+\cdots +a_{n}^{p} \tag{3.} \]
\emph{(more generally, \(x^{n}+a_{1}^{p^{f}}x^{n-1}+\cdots +a_{n}^{p^{f}}\)) is also irreducible and of the first kind.}

Proof: Let \(h(x)\) denote a factor of \(\psi(x)\) belonging to \(\mathfrak K\) and having degree greater than \(0\). Then \(h(x^{p})\) is a factor of \(\psi(x^{p})=(\varphi(x))^{p}\), and therefore, since \(\varphi(x)\) is irreducible, it is a power of \(\varphi(x)\). We thus obtain
\NFolio{10}{233}\[ h(x^{p})=(\varphi(x))^{r}\qquad(0<r\le p). \tag{4.} \]
But by hypothesis \(\varphi(x)\) has only simple zeros, and hence \((\varphi(x))^{r}\) has only \(r\)-fold zeros; while \(h(x^{p})\) is the \(p\)-th power of an integral function (of an extension field), and therefore every one of its zeros has multiplicity at least \(p\). It follows from (4.) that \(r=p\),
\[ h(x^{p})=(\varphi(x))^{p}=\psi(x^{p}), \]
and hence
\[ h(x)=\psi(x). \]
Thus \(\psi(x)\) is irreducible. Since \(\varphi(x)\) actually contains at least \emph{one} power of \(x\) whose exponent is not divisible by \(p\), it follows from (2.) and (3.) that the same is true for \(\psi(x)\). Therefore \(\psi(x)\) is of the first kind.

3. \emph{If}
\[ \varphi(x)=x^{n}+a_{1}x^{n-1}+\cdots +a_{n} \tag{2.} \]
\emph{is an irreducible function of the first kind in \(\mathfrak K\), and if \(\mathfrak L\) is an extension field of \(\mathfrak K\) which contains the \(p\)-th roots of the coefficients of \(\varphi(x)\) and one zero \(\gamma\) of \(\varphi(x)\), then \(\mathfrak L\) also contains the \(p\)-th root of \(\gamma\).}

Proof: By hypothesis \(\mathfrak L\) contains the two functions
\[ \chi(x)=x^{n}+\sqrt[p]{a_{1}}x^{n-1}+\cdots +\sqrt[p]{a_{n}},\quad x^{p}-\gamma=(x-\sqrt[p]{\gamma})^{p}, \]
and therefore also their greatest common divisor \(t(x)\). Since \(\gamma\) is a zero of \(\varphi(x)\), \(\sqrt[p]{\gamma}\) is a zero of \(\varphi(x^{p})=(\chi(x))^{p}\), and therefore a zero of \(\chi(x)\); moreover it is a simple zero, because the zeros of \(\chi(x)\) are the \(p\)-th roots of the zeros of \(\varphi(x)\) and therefore, like them, are distinct. Since \(\sqrt[p]{\gamma}\) is the only zero of \(x^{p}-\gamma\), it follows that \(t(x)=x-\sqrt[p]{\gamma}\), and hence \(\sqrt[p]{\gamma}\) is an element of \(\mathfrak L\).

4. \emph{Every algebraic extension of a perfect field is a perfect field.}

Proof: Let \(\mathfrak K\) be a perfect field of characteristic \(p\) --- for characteristic \(0\) the assertion is immediate --- let \(\mathfrak L\) be an algebraic extension of \(\mathfrak K\), let \(\gamma\) be an element of \(\mathfrak L\), and let \(\varphi(x)\) be the irreducible function in \(\mathfrak K\) having \(\gamma\) as a zero. Since \(\mathfrak K\) is \NFolio{10}{234}perfect, \(\varphi(x)\) is of the first kind; and for the same reason \(\mathfrak K(\gamma)\), just like \(\mathfrak K\) itself, contains the \(p\)-th roots of the coefficients of \(\varphi(x)\) and, in addition, contains \(\gamma\). Therefore, by 3., it also contains \(\sqrt[p]{\gamma}\). Since \(\mathfrak K(\gamma)\) is a subfield of \(\mathfrak L\), the \(p\)-th root of every element \(\gamma\) of \(\mathfrak L\) is contained in \(\mathfrak L\); hence \(\mathfrak L\) is a perfect field. --- The hypothesis of Theorem 4. is satisfied when \(\mathfrak K\) is a prime field, so that \(\mathfrak L\) is an absolutely algebraic field; this again proves the assertion of § 12, 5.

5. \emph{If \(\gamma\) is algebraic with respect to \(\mathfrak K\) and is of the first kind, then \(\mathfrak K(\gamma^{p})=\mathfrak K(\gamma)\).}

Indeed, if \(\gamma\) is a zero of the irreducible function \(\varphi(x)=x^{n}+a_{1}x^{n-1}+\cdots +a_{n}\) in \(\mathfrak K\), then \(\gamma^{p}\) is a zero of the function \(\psi(x)=x^{n}+a_{1}^{p}x^{n-1}+\cdots +a_{n}^{p}\), which is likewise irreducible by 2. Thus \(n=[\gamma:\mathfrak K]=[\gamma^{p}:\mathfrak K]\), and the assertion follows. --- Conversely, Theorem 1 already says that from \(\mathfrak K(\gamma^{p})=\mathfrak K(\gamma)\) one may conclude that \(\gamma\) is of the first kind.

6. \emph{If the element \(\gamma\) is algebraic with respect to \(\mathfrak K\) and is of the first kind, then \(\mathfrak K(\gamma)\) is an algebraic extension of the first kind.}

Proof: Let \(\alpha\) be an arbitrary element of \(\mathfrak K(\gamma)\), and put
\[ \left\{\begin{array}{ll} [\mathfrak K(\alpha):\mathfrak K]=m_{1}, & [\mathfrak K(\gamma):\mathfrak K(\alpha)]=m_{2},\\[0.3em] [\mathfrak K(\alpha^{p}):\mathfrak K]=n_{1}, & [\mathfrak K(\gamma):\mathfrak K(\alpha^{p})]=n_{2}, \end{array}\right. \tag{5.} \]
then
\[ m_{1}\cdot m_{2}=n_{1}\cdot n_{2}=[\mathfrak K(\gamma):\mathfrak K], \tag{6.} \]
and, since \(\mathfrak K(\alpha^{p})\) is a subfield of \(\mathfrak K(\alpha)\),
\[ m_{1}\ge n_{1},\quad m_{2}\le n_{2}. \tag{7.} \]
Now let \(\chi(x)=x^{m_{2}}+b_{1}x^{m_{2}-1}+\cdots +b_{m_{2}}\) be the irreducible function of the field \(\mathfrak K(\alpha)\) which has \(\gamma\) as a zero. Then \(\gamma^{p}\) is a zero of \(x^{m_{2}}+b_{1}^{p}x^{m_{2}-1}+\cdots +b_{m_{2}}^{p}\), and the coefficients of this function belong, as is easily seen, to the field \(\mathfrak K(\alpha^{p})\). Hence
\[ n_{2}=[\mathfrak K(\gamma):\mathfrak K(\alpha^{p})]=[\mathfrak K(\gamma^{p}):\mathfrak K(\alpha^{p})]\le m_{2}. \]
Consequently, by (7.) and (6.), \(m_{2}=n_{2}\) and \(m_{1}=n_{1}\). The elements \(\alpha\) and \(\alpha^{p}\) therefore have the same degree with respect to \(\mathfrak K\). Hence \(\mathfrak K(\alpha^{p})=\mathfrak K(\alpha)\), so that \(\alpha\) is an element of the first kind, which was to be proved.

\NFolio{10}{235}7. \emph{Every finite extension of the first kind is simple.}

Indeed, if \(\mathfrak L\) is a finite extension of the first kind of \(\mathfrak K\), then we can write \(\mathfrak L=\mathfrak K(\mathfrak S)\), where \(\mathfrak S\) contains only finitely many elements (§ 7, 6.); and since all of these are of the first kind, \(\mathfrak L\) is simple with respect to \(\mathfrak K\) by § 11, 4.

8. \emph{A field \(\mathfrak K(\mathfrak S)\) which arises from \(\mathfrak K\) by adjunction of a system \(\mathfrak S\) of algebraic elements of the first kind is an extension of the first kind.}

If \(\mathfrak S\) is a finite system, this follows from § 11, 4. and Theorem 6 of this section; if \(\mathfrak S\) is infinite, the same conclusion follows after adding § 2, 3.

9. \emph{If the field \(\mathfrak L\) lies between \(\mathfrak K\) and \(\mathfrak M\), and if \(\mathfrak L\) is of the first kind with respect to \(\mathfrak K\) while \(\mathfrak M\) is of the first kind with respect to \(\mathfrak L\), then \(\mathfrak M\) is of the first kind with respect to \(\mathfrak K\).}

Proof: Let \(\delta\) be an arbitrary element of \(\mathfrak M\). By § 7, 9., \(\delta\) is algebraic with respect to \(\mathfrak K\). To prove 9. it remains only to show that \(\delta\) is of the first kind, i.e. has exponent \(0\), with respect to \(\mathfrak K\). Denote the exponent in question first by \(f\). Then by 1. \(\delta^{p^{f}}\) has exponent \(0\) with respect to \(\mathfrak K\). With respect to \(\mathfrak L\), \(\delta\) is of the first kind by hypothesis, whence by 5. we have \(\mathfrak L(\delta)=\mathfrak L(\delta^{p})=\mathfrak L(\delta^{p^{2}})=\cdots\), and hence \(\mathfrak L(\delta)=\mathfrak L(\delta^{p^{f}})\). The field \(\mathfrak L(\delta^{p^{f}})\) is obtained from \(\mathfrak K\) by adjoining all elements of \(\mathfrak L\) as well as \(\delta^{p^{f}}\). But all these elements are of the first kind with respect to \(\mathfrak K\); hence, by Theorem 8, the same holds for all elements of the field \(\mathfrak L(\delta^{p^{f}})=\mathfrak L(\delta)\), and in particular for \(\delta\), which was to be proved.

Let \(\mathfrak K\) be an arbitrary field, and let \(\mathfrak L\) be a finite extension of the first kind of \(\mathfrak K\). Then the extension is simple, and any primitive element \(\alpha\) of \(\mathfrak L\) is a zero of an irreducible function \(\varphi(x)\) in \(\mathfrak K\) of the first kind. It may happen that \(\varphi(x)\) already decomposes completely in \(\mathfrak L\); then we put \(\mathfrak L=\mathfrak N\). Otherwise, let \(\mathfrak N\) denote an extension of \(\mathfrak L\) which is just sufficient to decompose \(\varphi(x)\) completely. Then \(\mathfrak N\) arises from \(\mathfrak L\), and, since \(\mathfrak L=\mathfrak K(\alpha)\), also from \(\mathfrak K\), solely by adjunction of zeros of the function \(\varphi(x)\). It is therefore a finite extension of the first kind of \(\mathfrak K\), and moreover is normal with respect to \(\mathfrak K\) (§ 8, 6.). Thus, if \(j_{1}\) is a primitive element of \(\mathfrak N\) (with respect to \(\mathfrak K\)) and \(g(x)\) is the irreducible function in \(\mathfrak K\) having \(j_{1}\) as a zero, then in \(\mathfrak N\) one has a decomposition
\NFolio{10}{236}\[ g(x)=(x-j_{1})\cdot(x-j_{2})\cdots (x-j_{n}). \]
Here the elements \(j_{1},j_{2},\ldots ,j_{n}\) are distinct, and
\[ \mathfrak N=\mathfrak K(j_{1})=\mathfrak K(j_{2})=\cdots =\mathfrak K(j_{n});\quad[\mathfrak N:\mathfrak K]=n. \]
Since \(j_{1},j_{2},\ldots ,j_{n}\) are zeros of the same irreducible function in \(\mathfrak K\), we obtain an isomorphic relation \(\pi_{k}\) (\(k=1,\ldots ,n\)) of \(\mathfrak N\) with respect to itself, in which every element of \(\mathfrak K\) remains unchanged, by replacing \(j_{1}\) by \(j_{k}\) in each element of \(\mathfrak N\), conceived as written in the form
\[ c_{0}+c_{1}j_{1}+\cdots +c_{n-1}j_{1}^{n-1} \tag{8.} \]
with coefficients in \(\mathfrak K\) (§ 6). Let the system of these \(n\) isomorphisms (the \emph{Galois group}) be denoted by \(\mathfrak G\). Now let \(\mathfrak M\) be any field between \(\mathfrak K\) and \(\mathfrak N\), let \([\mathfrak M:\mathfrak K]=m\), let \(\beta=\psi(j_{1})\) be a primitive element of \(\mathfrak M\) represented in the form (8.), and let \(h(x)\) be the irreducible function in \(\mathfrak K\) with zero \(\beta\). Since the isomorphisms \(\pi_{k}\) leave the element \(0\) unchanged and carry \(\beta=\psi(j_{1})\) into \(\psi(j_{k})\), it follows from \(0=h(\beta)=h(\psi(j_{1}))\) that also \(h(\psi(j_{k}))=0\). The function
\[ f(x)=(x-\psi(j_{1}))\cdot(x-\psi(j_{2}))\cdots (x-\psi(j_{n})) \]
belongs to the field \(\mathfrak K\), since its coefficients are symmetric in the zeros \(j_{k}\) of \(g(x)\); and, by the preceding argument, all its zeros are zeros of the irreducible function \(h(x)\). Thus \(f(x)\) can have no irreducible factor in \(\mathfrak K\) other than \(h(x)\), and, by considering the degrees of \(f(x)\) and \(h(x)\), one obtains
\[ f(x)=h(x)^{\frac{n}{m}}. \]
Hence among the elements \(\psi(j_{k})\) exactly \(\frac{n}{m}\) are equal to \(\beta=\psi(j_{1})\). Thus among the isomorphisms \(\pi_{k}\) there are exactly \(\frac{n}{m}\) which leave the element \(\beta\), and therefore every element of \(\mathfrak K(\beta)=\mathfrak M\), unchanged. Let \(\mathfrak H\) be the system of these \(\frac{n}{m}\) isomorphisms. --- If \(\mathfrak M'\) is a second field between \(\mathfrak K\) and \(\mathfrak N\), then to \(\mathfrak M'\) there belongs a system \(\mathfrak H'\) consisting of all isomorphisms \NFolio{10}{237}\(\pi_{k}\) which leave all elements of \(\mathfrak M'\) unchanged. Suppose that \(\mathfrak H'\) is identical with \(\mathfrak H\). If \(\delta\) is then an element of \(\mathfrak M'\), the isomorphisms belonging to \(\mathfrak H\) leave all elements of \(\mathfrak M\) and also \(\delta\) unchanged, and hence also all elements of the field \(\mathfrak M(\delta)\) unchanged. If
\[ [\mathfrak M(\delta):\mathfrak M]=\mu, \]
then \([\mathfrak M(\delta):\mathfrak K]=m\cdot\mu\). By the preceding argument, therefore, the number of isomorphisms \(\pi_{k}\) which leave all elements of \(\mathfrak M(\delta)\) unchanged is \(\frac{n}{m\cdot\mu}\). Since all \(\frac{n}{m}\) isomorphisms of \(\mathfrak H\) belong to them, it follows that \(\mu=1\), \(\mathfrak M(\delta)=\mathfrak M\), and hence \(\delta\) is an element of \(\mathfrak M\). Since \(\delta\) denoted an arbitrary element of \(\mathfrak M'\), \(\mathfrak M'\) is therefore a part of \(\mathfrak M\); and since the converse can be proved in the same way, \(\mathfrak M=\mathfrak M'\). Thus different fields \(\mathfrak M\) between \(\mathfrak K\) and \(\mathfrak N\) correspond to different subsystems \(\mathfrak H\) of the system \(\mathfrak G\). Since the number of subsystems of \(\mathfrak G\) is finite, only finitely many fields lie between \(\mathfrak K\) and \(\mathfrak N\), and hence also between \(\mathfrak K\) and \(\mathfrak L\). That is:

10. \emph{Between a field \(\mathfrak K\) and a finite extension \(\mathfrak L\) of the first kind there lie only finitely many fields.}

Moreover, since for perfect fields all algebraic extensions are of the first kind, we obtain:

11. \emph{Between a perfect field and a finite extension of it there lie only finitely many fields.}

\section*{§ 14. Imperfect fields: arbitrary algebraic extensions, the theorem of primitive elements, and the theorem of intermediate fields.}

According to § 11, 5. and § 13, 11., the theorems named in the heading hold for every perfect field. But there are certain imperfect fields in which these theorems still hold. For a closer investigation of the questions connected with this, after having studied in §§ 12 and 13 two special kinds of algebraic extensions, namely root fields and extensions of the first kind, we must now consider arbitrary algebraic extensions. \NFolio{10}{238}First it appears that every such extension is composed in a definite way from two special ones:

1. \emph{If \(\mathfrak L\) is an algebraic extension of the imperfect field \(\mathfrak K\), then there is between \(\mathfrak K\) and \(\mathfrak L\) a definite field \(\mathfrak L_{0}\) with the following property: \(\mathfrak L_{0}\) is of the first kind with respect to \(\mathfrak K\), and \(\mathfrak L\) is a root field with respect to \(\mathfrak L_{0}\). The field \(\mathfrak L_{0}\) consists of all elements of \(\mathfrak L\) which are of the first kind with respect to \(\mathfrak K\).}

Indeed, let \(\mathfrak L_{0}\) denote the system of all elements of the first kind in \(\mathfrak L\). Then, by § 13, 8., the field \(\mathfrak K(\mathfrak L_{0})\) contains only elements of the first kind, and is therefore identical with \(\mathfrak L_{0}\); thus \(\mathfrak L_{0}\) is a field between \(\mathfrak K\) and \(\mathfrak L\). Further, if \(\delta\) is any element of \(\mathfrak L\) and \(f\) is its exponent with respect to \(\mathfrak K\), then \(\delta^{p^{f}}\) is of the first kind, hence is an element of \(\mathfrak L_{0}\), and consequently \(\delta\) is a root element of \(\mathfrak L_{0}\). This field \(\mathfrak L_{0}\) is the only one having the properties required in 1. For if \(\mathfrak L_{0}'\) has these properties, and if the element \(\delta\) of \(\mathfrak L\) is of the first kind with respect to \(\mathfrak K\), then \(\delta\) is also of the first kind with respect to \(\mathfrak L_{0}'\); and since \(\delta\) is at the same time to be a root element of \(\mathfrak L_{0}'\), \(\delta\) must itself belong to the field \(\mathfrak L_{0}'\). Hence \(\mathfrak L_{0}'\) must contain all elements of the first kind, and so is identical with \(\mathfrak L_{0}\).

2. \emph{If \(\mathfrak L\) is an algebraic extension of the imperfect field \(\mathfrak K\), and \(f\) is an integer \(\ge0\), then the system \(\mathfrak L_{f}\) of those elements of \(\mathfrak L\) whose exponent is \(\le f\) is a field (between \(\mathfrak K\) and \(\mathfrak L\)).}

This is first true for \(\mathfrak L_{0}\) by Theorem 1. Next, the requirement that an element \(a\) of \(\mathfrak L\) have exponent \(\le f\) is equivalent to the requirement that \(a^{p^{f}}\) have exponent \(0\), and therefore be an element of \(\mathfrak L_{0}\). Thus, if \(a\) and \(b\) are elements of \(\mathfrak L_{f}\), then \(a^{p^{f}}\) and \(b^{p^{f}}\), and hence also the sum, difference, product, and quotient of \(a^{p^{f}}\) and \(b^{p^{f}}\), are elements of \(\mathfrak L_{0}\). But these combinations are the \(p^{f}\)-th powers of \(a+b\), \(a-b\), \(a\cdot b\), and \(\frac{a}{b}\). Therefore these four elements again belong to the system \(\mathfrak L_{f}\), and this system is a field.

3. \emph{If to an imperfect field \(\mathfrak K\) one adjoins a system \(\mathfrak S\) of algebraic elements whose exponents do not exceed the number \(f\), then the exponents of all elements of \(\mathfrak K(\mathfrak S)\) are \(\le f\).}

For let \(\mathfrak S'\) denote the system of all elements of \(\mathfrak K(\mathfrak S)\) whose exponents are \(\le f\). By 2. \(\mathfrak S'\) is a field; and since all elements of \(\mathfrak K\) and of \(\mathfrak S\) occur in \(\mathfrak S'\), we have \(\mathfrak S'=\mathfrak K(\mathfrak S)\).

\NFolio{10}{239}\emph{Exponent and reduced degree of a finite extension.} --- Let \(\mathfrak L\) be a finite extension of an imperfect field \(\mathfrak K\). Then there is an integer \(f\ge0\) such that \(\mathfrak L\) contains elements of exponent \(f\), but none of larger exponent. We call the number \(f\) the \emph{exponent of \(\mathfrak L\) (with respect to \(\mathfrak K\))}. Further, if \(\mathfrak L_{0}\) is the subfield of \(\mathfrak L\) formed by the elements of the first kind, and if \([\mathfrak L_{0}:\mathfrak K]=n\), then we call the number \(n\) the \emph{reduced degree of \(\mathfrak L\) (with respect to \(\mathfrak K\))}. --- Now if \(\delta\) is an element of \(\mathfrak L\) of exponent \(f\), then, among the powers
\[ \delta,\delta^{p},\delta^{p^{2}},\ldots ,\delta^{p^{f}}, \]
only the last has exponent \(0\), and is therefore an element of \(\mathfrak L_{0}\). Hence \([\mathfrak L_{0}(\delta):\mathfrak K]=n\cdot p^{f}\), so that \(n\cdot p^{f}\) divides \([\mathfrak L:\mathfrak K]\). Further, if \(\eta\) is an arbitrary element of \(\mathfrak L\), with reduced degree \(n_{1}\) and exponent \(f_{1}\), then \(f_{1}\le f\). The element \(\eta^{p^{f_{1}}}\) belongs to \(\mathfrak L_{0}\), and \(n_{1}\) is equal to the degree of \(\eta^{p^{f_{1}}}\), hence is a divisor of \(n\). Since \(n_{1}\cdot p^{f_{1}}\) is the degree of \(\eta\), it follows that:

4. \emph{If \(\mathfrak L\) is a finite extension of the imperfect field \(\mathfrak K\), with reduced degree \(n\) and exponent \(f\), then the degree of \(\mathfrak L\) (with respect to \(\mathfrak K\)) is a multiple, and the degree of each element of \(\mathfrak L\) is a divisor, of the number \(n\cdot p^{f}\).}

If \(\mathfrak L\) is a simple extension, then the primitive elements have the same degree as \(\mathfrak L\) itself; by 4. this degree must therefore be equal to \(n\cdot p^{f}\), and in that case \(f\) is the exponent and \(n\) the reduced degree of every primitive element.

Let \(\mathfrak L\) again denote a finite, not necessarily simple extension of the imperfect field \(\mathfrak K\), and let \(\mathfrak L_{0}\), \(n\), and \(f\) retain their earlier meanings. In \(\mathfrak L\) there are elements of exponent \(f\), and likewise elements of reduced degree \(n\): for the field \(\mathfrak L_{0}\) is of the first kind and therefore has primitive elements. The degree of such an element is \(n\), and since it is of the first kind, \(n\) is also its reduced degree. The question is whether one can always find in \(\mathfrak L\) an element which is simultaneously of exponent \(f\) and of reduced degree \(n\). For understanding the structure of finite extensions it is important to show that such elements always exist. Thus, in supplement to 4., we shall now prove:

\NFolio{10}{240}5. \emph{If \(\mathfrak L\) is a finite extension of the imperfect field \(\mathfrak K\), with reduced degree \(n\) and exponent \(f\), then there exist in \(\mathfrak L\) elements of degree \(n\cdot p^{f}\).}

We first observe that the field \(\mathfrak K\), since it is imperfect, has infinitely many elements. In such a field \(\mathfrak K\) the following theorem holds: in a non-zero integral function \(F\) of \(n\) indeterminates \(t_{0},t_{1},\ldots ,t_{n-1}\) one can substitute elements of \(\mathfrak K\) for these indeterminates in such a way that the resulting element of \(\mathfrak K\) is also \(\ne 0\). This is shown in the usual way, first for \(n=1\), using the fact that infinitely many values are available while the number of zeros is at most equal to the degree of the function, and then in general by induction from \(n\) to \(n+1\). --- We now make use of this fact. Returning to the previous notation, choose from the field \(\mathfrak L_{0}\) a primitive element \(\gamma\), from the field \(\mathfrak L\) an element \(\delta\) of exponent \(f\) (if \(f=0\), any non-zero element \(\delta\)), and put \(\delta^{p^{f}}=\eta\).

Of the powers
\[ \delta,\delta^{p},\ldots ,\delta^{p^{f}}=\eta \tag{1.} \]
the last is then the only one which belongs to \(\mathfrak L_{0}\). The elements
\[ \varepsilon,\gamma,\gamma^{2},\ldots ,\gamma^{n-1} \tag{2.} \]
form a basis of \(\mathfrak L_{0}\); and since \(\gamma\) is of the first kind and
\[ \mathfrak L_{0}=\mathfrak K(\gamma)=\mathfrak K(\gamma^{p})=\mathfrak K(\gamma^{p^{2}})=\cdots =\mathfrak K(\gamma^{p^{f}}), \]
so that \(\gamma^{p^{f}}\) is a primitive element of \(\mathfrak L_{0}\), and since \(\eta\ne 0\), the elements
\[ \eta,\ \eta\cdot\gamma^{p^{f}},\ \eta\cdot\gamma^{2p^{f}},\ \ldots \ \eta\cdot\gamma^{(n-1)p^{f}} \tag{3.} \]
also form a basis of \(\mathfrak L_{0}\). We now introduce \(2n\) indeterminates \(t_{0},\ldots ,t_{n-1};u_{0},\ldots ,u_{n-1}\) and form the two linear forms
\[ \xi=t_{0}+\gamma t_{1}+\gamma^{2}t_{2}+\cdots +\gamma^{n-1}t_{n-1}, \tag{4.} \]
\[ \zeta=\eta u_{0}+\eta\gamma^{p^{f}}u_{1}+\eta\gamma^{2p^{f}}u_{2}+\cdots +\eta\gamma^{(n-1)p^{f}}u_{n-1}. \tag{5.} \]
Both \(\xi\) and \(\zeta\) represent every element of \(\mathfrak L_{0}\) once, as \NFolio{10}{241}the \(t\)'s respectively the \(u\)'s range over all elements of \(\mathfrak K\). For every non-negative integer \(k\), \(\zeta^{k}\) represents an integral homogeneous function of the indeterminates \(u\) with coefficients from \(\mathfrak L_{0}\). Express these coefficients in the basis (3.) and then arrange the expression according to the elements of this basis. We obtain
\[ \zeta^{k}=\eta A_{k0}+\eta\gamma^{p^{f}}A_{k1}+\cdots +\eta\gamma^{(n-1)p^{f}}A_{k\,n-1}. \tag{6.} \]
Here the \(A\)'s are integral homogeneous functions of the \(u\)'s with coefficients in \(\mathfrak K\), and the same is true of the determinant
\[ |A_{kl}|\qquad(k,l=0,\ldots n-1). \]
If arbitrary elements of \(\mathfrak K\) are substituted for the indeterminates \(u\), then \(\zeta\) becomes an element of \(\mathfrak L_{0}\) and \(|A_{kl}|\) an element of \(\mathfrak K\); it is equal to \(0\) precisely when the elements
\[ \varepsilon,\zeta,\zeta^{2},\ldots ,\zeta^{n-1} \]
become linearly dependent (with respect to \(\mathfrak K\)). But since the \(u\)'s can be chosen so that \(\zeta\) is primitive, \(|A_{kl}|\), considered as a function of the indeterminates \(u\), is not zero. Therefore \(|A_{kl}|\) passes into a non-zero function \(\Delta\) of the indeterminates \(t_{0},\ldots ,t_{n-1}\) when \(u_{0},\ldots ,u_{n-1}\) are replaced by \(t_{0}^{p^{f}},\ldots ,t_{n-1}^{p^{f}}\). After this substitution, as is clear from (4.) and (5.),
\[ \zeta=\eta\xi^{p^{f}}. \tag{7.} \]
Now substitute for \(t_{0},\ldots ,t_{n-1}\) elements of \(\mathfrak K\) for which \(\Delta\ne 0\) (and in the case \(n=1\) assume \(t_{0}\ne 0\)). Then \(\zeta=\eta\xi^{p^{f}}\) is a primitive element, and \(\xi\) a non-zero element, of \(\mathfrak L_{0}\). The element \(\delta\cdot\xi\) of \(\mathfrak L\) has exponent \(f\): for, since among the elements (1.) only the last belongs to the field \(\mathfrak L_{0}\), while \(\xi\) is an element of \(\mathfrak L_{0}\), among the powers
\[ \delta\xi,\delta^{p}\xi^{p},\ldots ,\delta^{p^{f}}\xi^{p^{f}}=\eta\xi^{p^{f}} \tag{8.} \]
again only the last is an element of \(\mathfrak L_{0}\), and hence of the first kind. Moreover, the elements (8.) all have the same reduced degree; and since \(\eta\xi^{p^{f}}\) is a \NFolio{10}{242}primitive element of \(\mathfrak L_{0}\), the reduced degree of \(\delta\xi\) is equal to \(n\). Therefore the degree of \(\delta\xi\) is \(n\cdot p^{f}\), and 5. is proved.

From 5. and § 7, 5. we immediately obtain:

I. \emph{A finite extension \(\mathfrak L\) of an imperfect field \(\mathfrak K\) is simple if and only if \([\mathfrak L:\mathfrak K]=n\cdot p^{f}\), where \(n\) denotes the reduced degree and \(f\) the exponent of \(\mathfrak L\).}

Let \(\mathfrak L\) again be an arbitrary finite extension of the imperfect field \(\mathfrak K\), and let \(\mathfrak M\) be a field between \(\mathfrak K\) and \(\mathfrak L\). Let \(n\) and \(m\) denote the reduced degrees of the fields \(\mathfrak L\) and \(\mathfrak M\), and let \(f\) and \(g\) denote their exponents. Then \(g\le f\) and
\[ [\mathfrak M:\mathfrak K]\ge mp^{g}. \tag{9.} \]
Further, for each non-negative integer \(r\), let \(\mathfrak L_{r}\) respectively \(\mathfrak M_{r}\) denote the field of those elements of \(\mathfrak L\) respectively \(\mathfrak M\) whose exponents are \(\le r\), so that
\[ \mathfrak L_{f}=\mathfrak L,\quad\mathfrak M_{g}=\mathfrak M, \]
\[ [\mathfrak L_{0}:\mathfrak K]=n,\quad[\mathfrak M_{0}:\mathfrak K]=m \]
and every field \(\mathfrak M_{r}\) is a subfield of \(\mathfrak L_{r}\). The field \(\mathfrak L_{0}\) is of the first kind with respect to \(\mathfrak K\), hence also with respect to \(\mathfrak M_{0}\), and therefore is simple. A primitive element \(\gamma\) of \(\mathfrak L_{0}\) is thus a zero of an irreducible function \(\varphi(x)\) in \(\mathfrak M_{0}\) of degree \(\frac{n}{m}\) and of the first kind. But the function \(\varphi(x)\) is also irreducible in the field \(\mathfrak M=\mathfrak M_{g}\). For if in \(\mathfrak M\) we had a decomposition
\[ \varphi(x)=\chi(x)\cdot\psi(x), \tag{10.} \]
and if \(\overline{\varphi}(x)\), \(\overline{\chi}(x)\), \(\overline{\psi}(x)\) denote the functions obtained from \(\varphi(x)\), \(\chi(x)\), \(\psi(x)\) by replacing each coefficient by its \(p^{g}\)-th power, then (10.) would imply
\[ \overline{\varphi}(x)=\overline{\chi}(x)\cdot\overline{\psi}(x). \tag{11.} \]
Since the exponent of every element of \(\mathfrak M\) is \(\le g\), its \(p^{g}\)-th power is contained in \(\mathfrak M_{0}\); hence by (11.) \(\overline{\varphi}(x)\) would be reducible in the field \NFolio{10}{243}\(\mathfrak M_{0}\). This, however, contradicts § 13, 2. Thus \(\varphi(x)\) is also irreducible in \(\mathfrak M\), and consequently \([\gamma:\mathfrak M]=\frac{n}{m}\); with (9.) this gives
\[ [\mathfrak M(\gamma):\mathfrak K]=\frac{n}{m}[\mathfrak M:\mathfrak K]\ge n\cdot p^{g}. \tag{12.} \]
Since \(\mathfrak M\) has exponent \(g\) and \(\gamma\) exponent \(0\), it follows by 3. that \(\mathfrak M(\gamma)\) has exponent \(g\), and is therefore a part of the field \(\mathfrak L_{g}\), which contains all elements of \(\mathfrak L\) whose exponents are \(\le g\). --- The field \(\mathfrak L\) contains elements of exponent \(f\), hence elements of every exponent \(\le f\) (§ 13, 1.). Therefore, among the fields
\[ \mathfrak L_{0},\mathfrak L_{1},\ldots ,\mathfrak L_{f}=\mathfrak L, \]
each preceding one is only a part of the following one.

\emph{Assume now that \(\mathfrak L\) is simple with respect to \(\mathfrak K\).} Then by I, \([\mathfrak L:\mathfrak K]=n\cdot p^{f}\) and \([\mathfrak L:\mathfrak L_{0}]=p^{f}\); hence
\[ [\mathfrak L_{r+1}:\mathfrak L_{r}]=p,\qquad(r=0,\ldots f-1) \]
\[ [\mathfrak L_{g}:\mathfrak K]=n\cdot p^{g}. \tag{13.} \]
But since \(\mathfrak M(\gamma)\) is a subfield of \(\mathfrak L_{g}\), (12.) and (13.) imply
\[ \mathfrak M(\gamma)=\mathfrak L_{g},\quad\frac{n}{m}[\mathfrak M:\mathfrak K]=n\cdot p^{g},\quad[\mathfrak M:\mathfrak K]=m\cdot p^{g}. \]
But by I this says that \(\mathfrak M\) is a simple extension of \(\mathfrak K\). Thus we have the theorem:

II. \emph{If \(\mathfrak L\) is a simple algebraic}\footnote{Exactly the same, however, holds also for simple transcendental extensions (theorem of Lüroth, see § 24).} \emph{extension of \(\mathfrak K\), then every field between \(\mathfrak K\) and \(\mathfrak L\) is also simple with respect to \(\mathfrak K\).}

The field \(\mathfrak M\) contains only those elements of \(\mathfrak L\) whose \(p^{g}\)-th power belongs to \(\mathfrak M_{0}\), but it must also contain all these elements. For these elements first form a field \(\mathfrak M'\) (see Theorem 2.) between \(\mathfrak M\) and \(\mathfrak L\), and by II \(\mathfrak M'\) must contain a primitive element \(\delta\). Since then \(\delta^{p^{g}}\) belongs to \(\mathfrak M_{0}\), we have \([\mathfrak M':\mathfrak K]=[\delta:\mathfrak M_{0}]\cdot[\mathfrak M_{0}:\mathfrak K]\le p^{g}\cdot m\), hence \(\mathfrak M'=\mathfrak M\). \NFolio{10}{244}Every field \(\mathfrak M\) between \(\mathfrak K\) and \(\mathfrak L\) is therefore uniquely determined by the field \(\mathfrak M_{0}\) of its elements of the first kind and by its exponent \(g\). Now \(g\le f\), and for \(\mathfrak M_{0}\), since it lies between \(\mathfrak K\) and \(\mathfrak L_{0}\) and \(\mathfrak L_{0}\) is an extension of the first kind, only finitely many fields can occur by § 13, 10. Hence only finitely many fields can lie between \(\mathfrak K\) and \(\mathfrak L\).

\emph{We now drop the hypothesis that the finite extension \(\mathfrak L\) is simple, but instead assume that the number of fields between \(\mathfrak K\) and \(\mathfrak L\) is finite.} Since the \(p\)-th power of every element of \(\mathfrak L_{r}\) (\(0<r\le f\)) belongs to \(\mathfrak L_{r-1}\), \([\mathfrak L_{r}:\mathfrak L_{r-1}]\) cannot be \(>p\); otherwise, contrary to our hypothesis, there would already be infinitely many fields between \(\mathfrak L_{r-1}\) and \(\mathfrak L_{r}\) (§ 11, 6.). Since, on the other hand, \(\mathfrak L_{r-1}\) is only a part of \(\mathfrak L_{r}\), we have \([\mathfrak L_{r}:\mathfrak L_{r-1}]=p\), and therefore
\[ [\mathfrak L:\mathfrak K]=[\mathfrak L_{f}:\mathfrak L_{0}]\cdot[\mathfrak L_{0}:\mathfrak K]=n\cdot p^{f}, \]
which says that \(\mathfrak L\) is simple with respect to \(\mathfrak K\). Taking account of the earlier results (§ 11, 3., § 11, 5., § 13, 11.), this proves:

III. \emph{In order that only finitely many fields lie between an arbitrary field \(\mathfrak K\) and an extension \(\mathfrak L\) of it, it is necessary and sufficient that \(\mathfrak L\) be algebraic and simple with respect to \(\mathfrak K\).}

Finally we prove:

IV. \emph{The theorem of primitive elements and the theorem of intermediate fields (§ 11) hold, besides for perfect fields, also for those imperfect fields \(\mathfrak K\) of characteristic \(p\) which are finite with respect to \(\mathfrak K^{p}\) and of degree \(p\). They do not hold for the other imperfect fields.}

First suppose that the stated theorems hold for the imperfect field \(\mathfrak K\) of characteristic \(p\), and form, as in § 12, the extension field \(\mathfrak L=\mathfrak K^{p^{-1}}\) so that \(\mathfrak L^{p}=\mathfrak K\). If \(a\) is then an element not belonging to \(\mathfrak K\), and \(b\) an arbitrary element of \(\mathfrak L\), then \([\mathfrak K(a):\mathfrak K]=p\), but also \([\mathfrak K(a,b):\mathfrak K]=p\). For if \([\mathfrak K(a,b):\mathfrak K]>p\), then, since the \(p\)-th powers of all elements of \(\mathfrak K(a,b)\) belong to \(\mathfrak K\), infinitely many fields would lie between \(\mathfrak K\) and \(\mathfrak K(a,b)\) by § 11, 6., and the extension would not be simple. Since this contradicts our assumption, \([\mathfrak K(a,b):\mathfrak K]=p=[\mathfrak K(a):\mathfrak K]\); the element \(b\) therefore belongs to \NFolio{10}{245}\(\mathfrak K(a)\). Since \(b\) was an arbitrary element of \(\mathfrak L\), we have \(\mathfrak L=\mathfrak K(a)\); hence \([\mathfrak L:\mathfrak L^{p}]=[\mathfrak K(a):\mathfrak K]=p\), and, because \(\mathfrak L\) is isomorphic to \(\mathfrak K\), also \([\mathfrak K:\mathfrak K^{p}]=p\).

Secondly, suppose that \([\mathfrak K:\mathfrak K^{p}]=p\), and let \(\mathfrak L\) be any finite extension of \(\mathfrak K\), with exponent \(f\) and reduced degree \(n\). If \(\mathfrak L_{r}\) has the earlier meaning, and if to each element of \(\mathfrak L_{r}\) in \(\mathfrak L_{r}^{p}\) we assign its \(p\)-th power, we obtain an isomorphic relation between \(\mathfrak L_{r}\) and \(\mathfrak L_{r}^{p}\), in which \(\mathfrak K\) is mapped isomorphically onto \(\mathfrak K^{p}\). From this it follows at once that
\[ [\mathfrak L_{r}:\mathfrak K]=[\mathfrak L_{r}^{p}:\mathfrak K^{p}], \]
and hence
\[ [\mathfrak L_{r}:\mathfrak L_{r}^{p}]\cdot[\mathfrak L_{r}:\mathfrak K]=[\mathfrak L_{r}:\mathfrak L_{r}^{p}]\cdot[\mathfrak L_{r}^{p}:\mathfrak K^{p}]=[\mathfrak L_{r}:\mathfrak K^{p}]=[\mathfrak L_{r}:\mathfrak K]\cdot[\mathfrak K:\mathfrak K^{p}]=p[\mathfrak L_{r}:\mathfrak K], \]
so that
\[ [\mathfrak L_{r}:\mathfrak L_{r}^{p}]=p. \tag{14.} \]
Let now \(0<r\le f\). Then \(\mathfrak L_{r-1}\) is only a part of \(\mathfrak L_{r}\); on the other hand, the \(p\)-th power of every element of \(\mathfrak L_{r}\) belongs to \(\mathfrak L_{r-1}\), that is, \(\mathfrak L_{r-1}\) lies between \(\mathfrak L_{r}^{p}\) and \(\mathfrak L_{r}\). From (14.) it follows that \(\mathfrak L_{r-1}=\mathfrak L_{r}^{p}\), and therefore
\[ [\mathfrak L_{r}:\mathfrak L_{r-1}]=p. \]
Consequently
\[ [\mathfrak L:\mathfrak K]=[\mathfrak L_{f}:\mathfrak L_{0}]\cdot[\mathfrak L_{0}:\mathfrak K]=np^{f}. \]
This equality expresses precisely that \(\mathfrak L\) is simple with respect to \(\mathfrak K\), which was to be proved.

\section*{§ 15. Finite fields.}

By a \emph{finite field} we mean a field with only finitely many elements. If \(\mathfrak K\) is a finite field, then the prime field \(\mathfrak P\) contained in \(\mathfrak K\) is also finite; hence the characteristic of \(\mathfrak K\) is a prime number. Moreover \(\mathfrak K\) must be finite with respect to its prime field. Conversely, suppose that \(\mathfrak K\) has characteristic \(p\) and is finite with respect to its prime field \(\mathfrak P_p=\mathfrak P\), say \([\mathfrak K:\mathfrak P]=n\), and that the elements \(a_1,\ldots a_n\) \NFolio{10}{246}form a basis of \(\mathfrak K\) with respect to \(\mathfrak P\). Then every element of \(\mathfrak K\) is represented once in the form
\[ c_1a_1+c_2a_2+\cdots+c_na_n, \]
when \(c_1,\ldots c_n\) are allowed to range over all elements of the prime field. Thus \(\mathfrak K\) consists of \(p^n\) elements. Consequently the number of elements of a finite field is always a prime power. Conversely, let an arbitrary prime power \(p^n\) be given, and form, from the prime field \(\mathfrak P_p\), an extension just sufficient to decompose the function \(x^{p^n}-x\) completely; then the following results. In the extension field \(\mathfrak K\) the function \(x^{p^n}-x\) has \(p^n\) distinct zeros, because its derivative is \(p^n\varepsilon x^{p^n-1}-\varepsilon=-\varepsilon\), and hence is relatively prime to \(x^{p^n}-x\). If, moreover, \(a\) and \(b\) are any two zeros of \(x^{p^n}-x\), then from \(a^{p^n}=a\), \(b^{p^n}=b\) it follows that
\[ (a\pm b)^{p^n}=a^{p^n}\pm b^{p^n}=a\pm b, \]
and likewise \((a\cdot b)^{p^n}=a\cdot b\) and \(\left(\frac{a}{b}\right)^{p^n}=\frac{a}{b}\); this says that the zeros of \(x^{p^n}-x\) form a field with \(p^n\) elements. Conversely, if \(\mathfrak K\) is a finite field with \(p^n\) elements, then \(p\) is its characteristic and \(n\) its degree with respect to the prime field. The field \(\mathfrak K\) is absolutely algebraic, and likewise every element \(a\) of \(\mathfrak K\) is absolutely algebraic; its absolute degree \(m\) is a divisor of \(n\). By § 12, 4., the sequence
\[ a,\ a^p,\ a^{p^2},\ldots \]
consists of a period of \(m\) distinct elements; hence for every exponent \(f\) divisible by \(m\) one has \(a^{p^f}=a\), and therefore also \(a^{p^n}=a\). Thus the \(p^n\) elements of \(\mathfrak K\) are the zeros of the function \(x^{p^n}-x\), and \(\mathfrak K\) is an extension of the prime field which is just sufficient to decompose the function \(x^{p^n}-x\) completely. But since all extensions of a field which are just sufficient for the complete decomposition of a given function are equivalent, all fields with \(p^n\) elements are isomorphic. We have therefore obtained:

1. \emph{The number of elements of a finite field is a prime power, and every prime power \(p^n\) gives the number of elements for one and only one\footnote{This was probably first stated and proved by Moore (Math. Papers read at the intern. math. congress, Chicago 1893, (New York 1896), p. 210 ff.).} field type; \(p\) is its characteristic and \(n\) its absolute degree.}

\NFolio{10}{247}We shall denote this type by \(\mathfrak E_{p,n}\).

In order that a field \(\mathfrak K\) of characteristic \(p\) should contain a field \(\mathfrak E_{p,n}\), it is, by the foregoing, necessary and sufficient that the function \(x^{p^n}-x\) decompose in \(\mathfrak K\) into linear factors. The \(p^n\) zeros of \(x^{p^n}-x\) then form the field. From this it follows first that:

2. \emph{A field can contain no more than \emph{one} subfield of type \(\mathfrak E_{p,n}\)} (for given \(n\)).

If \(d\) is a divisor of \(n\), then \(p^d-1\) is a divisor of \(p^n-1\); hence
\[ x^{p^d}-x=x\bigl(x^{p^d-1}-\varepsilon\bigr) \]
is a divisor of
\[ x^{p^n}-x=x\bigl(x^{p^n-1}-\varepsilon\bigr). \]
Thus if the field \(\mathfrak K\) contains a field \(\mathfrak E_{p,n}\), the function \(x^{p^n}-x\) decomposes in \(\mathfrak K\), and therefore so too does the function \(x^{p^d}-x\), into linear factors. Hence the following theorem holds:

3. \emph{If a field \(\mathfrak K\) contains a field \(\mathfrak E_{p,n}\), then it also contains fields of all types \(\mathfrak E_{p,d}\), where \(d\) denotes a divisor of \(n\).}

A further consequence of 2. and 3. is:

4. \emph{A field \(\mathfrak E_{p,n}\) has as many subfields as the number \(n\) has divisors; each divisor of \(n\) denotes the degree of a subfield;} moreover:

5. \emph{If the field \(\mathfrak K\) contains a field \(\mathfrak E_{p,n}\), then this field consists of all absolutely algebraic elements of \(\mathfrak K\) whose degree is a divisor of \(n\).}

For first, every element of \(\mathfrak E_{p,n}\) is absolutely algebraic and its degree is a divisor of \(n\). Conversely, if \(a\) is an absolutely algebraic element of \(\mathfrak K\) and its degree \(d\) is a divisor of \(n\), then the field \(\mathfrak P_p(a)\) contained in \(\mathfrak K\) is of type \(\mathfrak E_{p,d}\) and, since \(\mathfrak K\) contains only \emph{one} field of this type, it is identical with the one which is also contained in \(\mathfrak E_{p,n}\). Thus \(a\) is an element of \(\mathfrak E_{p,n}\).

Let \(\mathfrak K\) be an arbitrary field of characteristic \(p\); let \(a\) and \(b\) be absolutely algebraic elements of \(\mathfrak K\), let \(m\) and \(n\) be their degrees, let \(m\) be relatively prime to \(n\), and let \(t\) be the degree of \(a+b\). Then (§ 12, 4.)
\[ a+b=(a+b)^{p^{tn}}=a^{p^{tn}}+b^{p^{tn}}=a^{p^{tn}}+b, \]
so that
\[ a=a^{p^{tn}}. \]
It follows that \(m\) divides \(tn\), and hence also divides \(t\). Similarly one shows \NFolio{10}{248}that \(n\) divides \(t\), whence \(t\) is divisible by \(m\cdot n\). On the other hand,
\[ (a+b)^{p^{mn}}=a^{p^{mn}}+b^{p^{mn}}=a+b, \]
so that \(mn\) is divisible by \(t\), and hence \(t=mn\). This result extends at once to sums of more than two elements, and gives:

6. \emph{If \(a_1,a_2,\ldots a_\nu\) are absolutely algebraic elements of a field of prime characteristic, and if their degrees are pairwise relatively prime, then the degree of \(a_1+a_2+\cdots+a_\nu\) is equal to the product of these degrees.}

From this we draw a few simple consequences. Suppose
\[n=q_1^{r_1}\cdot q_2^{r_2}\cdots q_\nu^{r_\nu} \tag{1.}\]
is the decomposition of the natural number \(n\) into powers of distinct primes. Then a field of type \(\mathfrak E_{p,n}\) contains a subfield \(\mathfrak A\) of absolute degree \(q_i^{r_i}\) \((i=1,\ldots \nu)\), and this contains a subfield \(\mathfrak B\) of degree \(q_i^{r_i-1}\). If \(a_i\) is an element contained in \(\mathfrak A\) but not in \(\mathfrak B\), then the degree of \(a_i\) is a divisor of \(q_i^{r_i}\) but, by 5., not a divisor of \(q_i^{r_i-1}\), and hence is equal to \(q_i^{r_i}\). We can therefore take from the field \(\mathfrak E_{p,n}\) \(\nu\) elements \(a_1,a_2,\ldots a_\nu\) of degrees \(q_1^{r_1},q_2^{r_2},\ldots q_\nu^{r_\nu}\). The element \(a_1+a_2+\cdots+a_\nu\) is then of degree \(n\), hence primitive, and so we have proved:

7. \emph{Every finite field is simple with respect to its prime field, and therefore there are in the latter irreducible functions of every degree \(n\).}

Suppose that the field \(\mathfrak K\) of characteristic \(p\) contains the fields \(\mathfrak E_{p,n_1}\) and \(\mathfrak E_{p,n_2}\); let \(n\) be the least common multiple of \(n_1\) and \(n_2\), and let equation (1.) give the decomposition of \(n\) into prime powers. Then \(q_i^{r_i}\) \((i=1,\ldots \nu)\) divides at least one of the numbers \(n_1,n_2\); hence \(\mathfrak K\) contains a finite field of degree \(q_i^{r_i}\), and therefore also an element \(a_i\) of this degree. If for \(i=1,\ldots \nu\) we choose one such element each, then \(a=a_1+a_2+\cdots+a_\nu\) is an element and \(\mathfrak P_p(a)\) is a field of absolute degree \(n\). Thus:

8. \emph{If the field \(\mathfrak K\) contains finite fields of (absolute) degrees \(n_1\) and \(n_2\), and if \(n\) is the least common multiple of \(n_1\) and \(n_2\), then \(\mathfrak K\) also contains a field of degree \(n\).}

By Theorem 7. we can fill the gap which remained in the proof of § 11, 4., where the case of a finite field had been excluded. Namely, if we extend a finite field \(\mathfrak K\)\NFolio{10}{249} , by adjoining finitely many algebraic elements \(\alpha,\beta,\gamma,\ldots\), to a field \(\mathfrak L\), then \(\mathfrak L\) is finite with respect to \(\mathfrak K\), and hence also with respect to the prime field; therefore \(\mathfrak L\) is a finite field. By 7. there are elements \(\xi\) in \(\mathfrak L\) such that \(\mathfrak P_p(\xi)=\mathfrak L\), and consequently also \(\mathfrak K(\xi)=\mathfrak L\). Thus \(\mathfrak L\) is simple with respect to \(\mathfrak K\); and since \(\mathfrak K\) is a perfect field, \(\xi\) is a zero of an irreducible function of \(\mathfrak K\) with simple zeros. Hence:

9. \emph{The theorem § 11, 4. also holds for finite fields.}

Every element of the field \(\mathfrak E_{p,n}\) satisfies, in the prime field \(\mathfrak P_p=\mathfrak E_{p,1}\), an irreducible equation \(g(x)=0\) whose degree is a divisor of \(n\). Therefore, if the function \(x^{p^n}-x\), whose zeros are all elements of \(\mathfrak E_{p,n}\), is decomposed in \(\mathfrak P_p\) into irreducible factors, these factors are all distinct and their degrees are divisors of \(n\). Conversely, however, every irreducible function \(g(x)\) from \(\mathfrak P_p\) whose degree \(d\) divides \(n\) must occur among the factors of \(x^{p^n}-x\). For let \(\mathfrak L\) be an extension of \(\mathfrak P_p\) just sufficient for the decomposition of \(g(x)\), and let \(a\) be a zero of \(g(x)\) in \(\mathfrak L\). Then \(\mathfrak P_p(a)\) is a field \(\mathfrak E_{p,d}\) and, by 5., contains all elements of \(\mathfrak L\) whose degree is a divisor of \(d\), hence in particular all zeros of \(g(x)\). It follows that \(\mathfrak P_p(a)=\mathfrak L\), and the function \(x^{p^d}-x\), which has all elements of \(\mathfrak P_p(a)=\mathfrak E_{p,d}=\mathfrak L\) as zeros, must be divisible by \(g(x)\). Therefore \(g(x)\) also divides \(x^{p^n}-x\), and we obtain the theorem:

10. \emph{The function \(x^{p^n}-x\) is the product of all irreducible functions of the prime field \(\mathfrak P_p\) whose degree is a divisor of \(n\).}

\section*{§ 16. The absolutely algebraic fields of prime characteristic.}

Let \(p\) be an arbitrary prime number, but one fixed once and for all for the following considerations. --- We now wish to consider the \emph{absolutely algebraic fields of characteristic \(p\)}. Among these are all \emph{finite} fields of characteristic \(p\), which are characterized by being finite with respect to the prime field \(\mathfrak P\). In the more comprehensive domain of all absolutely algebraic fields of characteristic \(p\) one now finds, in the main, the same laws as in the narrower domain of finite fields. In order to make this \NFolio{10}{250}stand out more clearly, denote all prime numbers in their natural order by \(q_1,q_2,q_3,\ldots\), so that
\[ q_1=2,\quad q_2=3,\quad q_3=5,\ldots \]
Then every natural number is represented in one way in the form
\[\prod_{i=1}^{\infty}q_i^{\varkappa_i}, \tag{1.}\]
where the exponents \(\varkappa_i\) are non-negative integers, only finitely many of which differ from \(0\). We shall now more generally consider all (symbolic) expressions of the form (1.), in which for each exponent \(\varkappa_i\) one may put, at will, \(0\) or a natural number or also the sign \(\infty\); for these expressions, which we call \emph{\(G\)-numbers} (\(G\) = \emph{Grad}, degree), and which include the natural numbers, we stipulate, in agreement with the laws valid for natural numbers, the following: \emph{Two \(G\)-numbers}
\[ m=\prod q_i^{\varkappa_i},\qquad n=\prod q_i^{\lambda_i} \]
\emph{are called equal if and only if, for every \(i\), \(\varkappa_i=\lambda_i\). The number \(m\) is called divisible by \(n\), a multiple of \(n\), and so on, if for every \(i\) one has \(\lambda_i\le \varkappa_i\).} Here \(\infty\) counts as greater than every other exponent. If \(m\) is divisible by \(n\), we also form the quotient by stipulating that
\[ \frac{m}{n}=\prod q_i^{\varkappa_i-\lambda_i} \]
where \(\varkappa_i-\lambda_i\) is to be set equal to \(0\) when \(m=\infty\), \(n=\infty\)\Sic{10-7}, and equal to \(\infty\) when \(\varkappa_i=\infty\) but \(\lambda_i\) is finite. It then follows at once: all \(G\)-numbers are divisible by \(1\), and all divide the \(G\)-number whose exponents \(\varkappa_i\) are all equal to \(\infty\). Given any system of finitely or infinitely many \(G\)-numbers, these always possess a \emph{greatest common divisor \(t\)}, into which all common divisors divide, and a \emph{least common multiple \(v\)}, which divides all common multiples. The exponent of \(q_i\) in \(t\) is equal to the smallest exponent which \(q_i\) has in the given \(G\)-numbers; the exponent of \(q_i\) in \(v\) is equal to the largest of these \NFolio{10}{251}exponents, or, if no such largest exponent exists --- namely, if no exponent of \(q_i\) is equal to \(\infty\), but every finite number is exceeded by some of these exponents ---, equal to \(\infty\).

If \(m\) is any \(G\)-number, then the natural numbers which divide \(m\) form a system \(\mathfrak S\) with the following properties:

1) \emph{If \(n\) is a number in \(\mathfrak S\), then every divisor of \(n\) also belongs to \(\mathfrak S\).}

2) \emph{If \(n_1,n_2\) are numbers in \(\mathfrak S\), then their least common multiple is also a number in \(\mathfrak S\).}

The number \(m\) is then in every case the least common multiple of all the numbers in \(\mathfrak S\), and hence is itself completely determined by the system \(\mathfrak S\). Conversely, if one has any system \(\mathfrak S\) of natural numbers which has the properties 1) and 2), and if \(m\) is the least common multiple of all numbers in \(\mathfrak S\), then \(\mathfrak S\) consists of all natural numbers which divide \(m\).

Now let \(\mathfrak K\) be any absolutely algebraic field of characteristic \(p\). The degrees of the finite fields contained in \(\mathfrak K\) then form a system \(\mathfrak S\) of natural numbers which, by § 15, 3. and 8., has the properties 1) and 2). Let \(m\) be the least common multiple of the numbers in \(\mathfrak S\). If \(m\) is a natural number, then \(\mathfrak K\) is a finite field of degree \(m\). Conversely, if \(\mathfrak K\) is a finite field, then \(m\) represents the degree of this field. We shall now also, however, in the cases where \(\mathfrak K\) is not finite and accordingly \(m\) is not a natural number, call \(m\) the (absolute) degree of \(\mathfrak K\). Thus:

1. \emph{Every absolutely algebraic field of characteristic \(p\) has a definite degree, which is a \(G\)-number.}

Moreover, the following theorems hold, as we still have to show:

2. \emph{There is an absolutely algebraic field of characteristic \(p\) whose degree is equal to any prescribed \(G\)-number.}

3. \emph{All absolutely algebraic fields of the same characteristic \(p\) and the same degree are isomorphic.}

To arrive at a proof of 2., we assign a numbering to the integral functions with integer coefficients reduced mod. \(p\). By the \emph{number \(\nu\)} of such a function
\[f(x)=a_nx^n+a_{n-1}x^{n-1}+\cdots+a_0, \tag{2.}\]
\NFolio{10}{252}in which the coefficients are therefore numbers from the sequence \(0,1,\ldots p-1\), we mean the number \(f(p)\), so that
\[\nu=a_np^n+a_{n-1}p^{n-1}+\cdots+a_0. \tag{3.}\]
Then not only does every function considered here have a number \(\ge0\), but every integer \(\ge0\) also represents the number of one and only one of these functions. For equation (3.) is nothing other than the representation of the number \(\nu\) in the system with base \(p\). We then transfer this numbering to the integral functions of a prime field \(\mathfrak P=\mathfrak P_p\), that is, to all elements of \(\mathfrak P[x]\), which are also represented uniquely in the form (2.). As is seen at once, of two functions of different degree the one of smaller degree also has the smaller number; and among functions of the same degree, those in which the coefficient of the highest power is the unit have smaller numbers than the others.

If \(n\) is any natural number, then, as we know, there are irreducible functions of degree \(n\) in \(\mathfrak P\). Among these let the one with the smallest number be denoted by \(\varphi_n(x)\). If \(d\) is a divisor of \(n\), then in a finite extension field \(\mathfrak E_{p,n}\) there are \(n\) elements \(j,j_1,\ldots j_{n-1}\) which satisfy the equation \(\varphi_n(x)=0\), and \(d\) elements which satisfy the equation \(\varphi_d(x)=0\). The latter can be represented as integral functions of \(j\), of degree \(<n\), with coefficients belonging to \(\mathfrak P\). In the language of congruences this can be expressed as follows: there are in \(\mathfrak P\) \(d\) functions \(\chi_1(x),\ldots \chi_d(x)\), of degree \(<n\), for which
\[ \varphi_d(\chi_i(x))\equiv0\pmod{\varphi_n(x)} \qquad (i=1,\ldots d). \]
Among these we denote the one with the smallest number by \(\psi_{d,n}(x)\). We can then say: if in an extension field of \(\mathfrak P\) the element \(j\) is a zero of \(\varphi_n(x)\), then \(\psi_{d,n}(j)\) is a zero of \(\varphi_d(x)\). The functions \(\varphi_n(x)\) and \(\psi_{d,n}(x)\) are well-defined functions from \(\mathfrak P\) for every natural number \(n\) and every divisor \(d\) of \(n\), and they are easily computed for each given \(n,d\). Let it also be noted that \(\varphi_1(x)=x\), \(\psi_{1,n}(x)=0\), while \(\psi_{d,n}(x)\), as soon as \(d>1\), is at least of first degree. For \(n>1\), \(\psi_{n,n}(x)\) is equal to \(x\).

\NFolio{10}{253}Now let any \(G\)-number
\[ m=\prod q_i^{\varkappa_i} \]
be given. For each natural number \(n\), denote by \(r_n\) the greatest common divisor of \(n!\) and \(m\); then
\[r_1,r_2,\ldots \tag{4.}\]
form a sequence of natural numbers, each of which divides the following ones. A natural number \(n\) which divides \(m\) divides \(r_n\) as well, because it divides \(n!\). But a number which does not divide \(m\) cannot divide any of the numbers (4.). Hence the system \(\mathfrak S\) of natural divisors of \(m\) is identical with the system of numbers which divide numbers of the sequence (4.). Apart from the already settled case in which \(m\) is finite, that is, a natural number, the numbers (4.) will grow beyond all bounds. By omitting elements from (4.) we can arrange that an infinite sequence of numbers remains in which the very first element is already \(>1\) and no two are equal. This sequence of numbers still has the properties on which alone we rely: namely, every number divides the following ones, and the natural numbers which divide numbers of the sequence are precisely the divisors of \(m\).

We now introduce a system of elements
\[ j_1,j_2,\ldots\ \text{in inf.} \]
by stipulating that \(j_n\) is to be a zero of the function \(\varphi_{r_n}(x)\) --- for which we shall also write \(\overline{\varphi}_n(x)\). Then \(\mathfrak P(j_n)=\mathfrak K_n\) is a finite field of degree \(r_n\). Thus we obtain a system of fields
\[ \mathfrak K_1,\mathfrak K_2,\ldots, \]
which at first have nothing to do with one another. If we replace the function symbol \(\psi_{r_n,r_{n+1}}\) by \(\overline{\psi}_{n,n+1}\), then \(\overline{\psi}_{n,n+1}(j_{n+1})\) is a zero of \(\overline{\varphi}_n(x)\), and therefore there is a uniquely determined isomorphic relation between \(\mathfrak K_n=\mathfrak P(j_n)\) and the field \(\mathfrak P(\overline{\psi}_{n,n+1}(j_{n+1}))\) contained in \(\mathfrak K_{n+1}=\mathfrak P(j_{n+1})\), under which the element \(j_n\) corresponds to the element \(\overline{\psi}_{n,n+1}(j_{n+1})\)\NFolio{10}{254} . We may therefore, without thereby invalidating the relations so far existing between the elements, stipulate that \(j_n=\overline{\psi}_{n,n+1}(j_{n+1})\). By this stipulation, which is to hold for every \(n\), each field of the sequence
\[\mathfrak K_0=\mathfrak P,\ \mathfrak K_1,\ \mathfrak K_2,\ \ldots \tag{5.}\]
becomes a part of the following one. The totality of all elements occurring in these fields forms a field \(\mathfrak L\), and it is easy to show that this field has the desired properties. First it is clear that \(\mathfrak L\) is an absolutely algebraic field of characteristic \(p\), since this holds for all the fields in (5.). If, moreover, \(n\) is a natural number which divides \(m\), then \(n\) divides \(r_n\), and the field \(\mathfrak K_n\), whose degree is \(r_n\), has a subfield of degree \(n\), which is also a subfield of \(\mathfrak L\). But if \(n\) does not divide \(m\), and hence does not divide any number \(r_\varkappa\), then none of the fields \(\mathfrak K_\varkappa\) contains an element of degree \(n\); thus \(\mathfrak L\) contains no such element either, and hence no field of degree \(n\). Therefore \(m\) is the degree of \(\mathfrak L\).

We now come to the proof of 3. and suppose that, besides the field \(\mathfrak L\) just constructed, a second field \(\mathfrak L'\) is given which, like \(\mathfrak L\), is absolutely algebraic, has characteristic \(p\), and has degree \(m\). We must show that \(\mathfrak L\) and \(\mathfrak L'\) are isomorphic. --- In this proof we may, as is easily seen, suppose that the prime field of \(\mathfrak L'\) is identical with that of \(\mathfrak L\). Since each of the numbers \(r_n\) divides the degree \(m\) of \(\mathfrak L'\), by hypothesis \(\mathfrak L'\) has a finite subfield \(\mathfrak K'_n\) of degree \(r_n\), and therefore the function \(\overline{\varphi}_n(x)\) irreducible in \(\mathfrak P\), whose degree is \(r_n\), must decompose into linear factors in \(\mathfrak L'\). Let us now imagine that from \(\mathfrak L'\) some system of elements
\[ i_1,i_2,\ldots\ \text{in inf.} \]
has been selected in such a way that \(i_n\) becomes a zero of \(\overline{\varphi}(x)\)\Sic{10-8}.\footnote{At this point the \emph{principle of choice} is used here for the first time. \emph{It cannot in any way be avoided in the proof of the present theorem.}} From this system we shall now derive, in a uniquely determined way, a second such system
\[ j'_1,j'_2,\ldots\ \text{in inf.} \]
\NFolio{10}{255}For this purpose we stipulate that \(j'_1=i_1\), and give a method by which \(j'_{n+1}\) is determined once the elements \(j'_1,\ldots j'_n\) have already been determined. Now \(i_{n+1}\) is a zero of the function \(\overline{\varphi}_{n+1}(x)\) irreducible in \(\mathfrak P\); hence every power \(i_{n+1}^{p^f}\) is also a zero of \(\overline{\varphi}_{n+1}(x)\), and each zero is obtained once when the exponent \(f\) is given the values \(0,1,\ldots (r_{n+1}-1)\). Furthermore, from \(\overline{\varphi}_{n+1}(i_{n+1})=0\) it follows that \(\overline{\psi}_{n,n+1}(i_{n+1})\) is a zero of \(\overline{\varphi}_n(x)\). By
\[\bigl(\overline{\psi}_{n,n+1}(i_{n+1})\bigr)^{p^f} \tag{6.}\]
each zero of \(\overline{\varphi}_n(x)\), and therefore also \(j'_n\), is represented once when \(f\) is set equal to \(0,1,\ldots (r_n-1)\). Let \(\nu\) be that one of these numbers for which the expression (6.) is equal to \(j'_n\). We then stipulate that \(j'_{n+1}=i_{n+1}^{p^\nu}\). Since \(\overline{\psi}_{n,n+1}(x)\) is a function in the prime field, we have
\[ j'_n=\bigl(\overline{\psi}_{n,n+1}(i_{n+1})\bigr)^{p^\nu} =\overline{\psi}_{n,n+1}(i_{n+1}^{p^\nu}) =\overline{\psi}_{n,n+1}(j'_{n+1}), \]
and hence for every \(n\) we have the equations
\[\overline{\varphi}_n(j'_n)=0,\qquad j'_n=\overline{\psi}_{n,n+1}(j'_{n+1}). \tag{7.}\]
Of the fields of the sequence
\[\mathfrak P,\quad \mathfrak K'_1=\mathfrak P(j'_1),\quad \mathfrak K'_2=\mathfrak P(j'_2),\ldots \tag{8.}\]
each is contained in the next, and all are subfields of \(\mathfrak L'\). But every element of \(\mathfrak L'\) also occurs in fields of this sequence. For the degree of an element of \(\mathfrak L'\) is a divisor of \(m\), hence a divisor of some number \(r_n\), and the field \(\mathfrak K'_n\), whose degree is \(r_n\), contains (§ 15, 5.) all elements of \(\mathfrak L'\) whose degree divides \(r_n\). Now the element \(j_n\) of \(\mathfrak K_n\) and the element \(j'_n\) of \(\mathfrak K'_n\) are zeros of the same irreducible function \(\overline{\varphi}_n(x)\) from \(\mathfrak P\); therefore there exists a definite isomorphic relation \(\pi_n\) between \(\mathfrak K_n=\mathfrak P(j_n)\) and \(\mathfrak K'_n=\mathfrak P(j'_n)\) in which the elements \(j_n\) and \(j'_n\) correspond to one another. From
\[ j_n=\overline{\psi}_{n,n+1}(j_{n+1}),\qquad j'_n=\overline{\psi}_{n,n+1}(j'_{n+1}) \]
\NFolio{10}{256}it follows further that the relation \(\pi_{n+1}\) includes the relation \(\pi_n\). It follows at once that the isomorphisms
\[ \pi_1,\pi_2,\ldots \]
produce a one-to-one, and indeed isomorphic, relation between \(\mathfrak L\) and \(\mathfrak L'\). Theorem 3 is thereby proved.

We shall now, even when \(m\) is an infinite \(G\)-number, denote by \(\mathfrak E_{p,m}\) an absolutely algebraic field of characteristic \(p\) and degree \(m\). The degree \(m\) was defined as the least common multiple of the degrees of the finite fields contained in \(\mathfrak E_{p,m}\), or, equivalently, of the degrees of the elements of \(\mathfrak E_{p,m}\); and the system of these degrees is identical with the system of natural numbers which divide \(m\). On this basis one easily proves:

4. \emph{If one adjoins to the prime field \(\mathfrak P_p\) a system \(\mathfrak S\) of algebraic elements, then there arises an absolutely algebraic field \(\mathfrak E_{p,m}\) whose degree \(m\) is equal to the least common multiple of the degrees of the elements of \(\mathfrak S\).}

For let \(m'\) be this least common multiple. Then \(m\), as least common multiple of the degrees of \emph{all} elements of \(\mathfrak E_{p,m}\), is divisible by \(m'\). Suppose first that \(\mathfrak S\) is a finite system; then \(\mathfrak E_{p,m}=\mathfrak P_p(\mathfrak S)\) is a finite field and contains a field \(\mathfrak E_{p,m'}\). To this latter field, however, belong all elements of \(\mathfrak E_{p,m}\) whose degree divides \(m'\). Since all elements of \(\mathfrak S\) belong to it, it follows that \(\mathfrak E_{p,m'}=\mathfrak E_{p,m}\), and hence \(m'=m\). --- If the system \(\mathfrak S\) is infinite and \(\alpha\) is an element of \(\mathfrak E_{p,m}\), of degree \(n\), then one can determine a finite subsystem \(\mathfrak S'\) of \(\mathfrak S\) such that \(\alpha\) is contained in the finite field \(\mathfrak P_p(\mathfrak S')\). Then \(n\) divides the degree of \(\mathfrak P_p(\mathfrak S')\), and by what precedes this degree is equal to the least common multiple of the degrees of the elements of \(\mathfrak S'\), hence is a divisor of \(m'\). Thus \(n\) divides \(m'\), and \(m'\) is therefore the least common multiple not only of the degrees of the elements of \(\mathfrak S\), but of all elements of \(\mathfrak E_{p,m}\). Again, then, \(m'=m\).

If a field \(\mathfrak K\) contains a field \(\mathfrak E_{p,m}\), and the natural number \(n\) divides \(m\), then \(\mathfrak E_{p,m}\) contains a finite field \(\mathfrak E_{p,n}\), and this contains all elements of degree \(n\) occurring in \(\mathfrak K\) (§ 15, 5.). On the other hand, the degree of every element of \(\mathfrak E_{p,m}\) must divide \(m\). Thus \(\mathfrak E_{p,m}\) consists \NFolio{10}{257}of all absolutely algebraic elements of \(\mathfrak K\) whose degree divides \(m\). This is the extension of the theorem § 15, 5. to all absolutely algebraic fields of prime characteristic. It follows at once from it that the Theorems 2., 3., 4., and 8. of § 15 also hold generally in the domain of absolutely algebraic fields of prime characteristic.

Let \(m\) and \(m'\) be two \(G\)-numbers, with \(m\) divisible by \(m'\). Then a field \(\mathfrak E_{p,m}\) contains a field \(\mathfrak E_{p,m'}\). Now let \(\alpha\) be an element of \(\mathfrak E_{p,m}\), and let \(n\) be its absolute degree. By 4., the absolute degree of the field \(\mathfrak E_{p,m'}(\alpha)\) is then equal to the least common multiple \(v\) of \(m'\) and \(n\). If \(m'\) is finite, then \(v=[\mathfrak E_{p,m'}(\alpha):\mathfrak P]=[\alpha:\mathfrak E_{p,m'}]\cdot m'\), \([\alpha:\mathfrak E_{p,m'}]=\frac{v}{m'}\), or finally
\[[\alpha:\mathfrak E_{p,m'}]=\frac{n}{(n,m')}, \tag{9.}\]
where again \((n,m')\) denotes the greatest common divisor of \(n\) and \(m'\). The same equation also holds when \(m'\) is not a natural number. For if, in this case, \(\nu\) denotes any natural number dividing \(m'\), then \(\mathfrak E_{p,m'}\) contains a subfield \(\mathfrak E_{p,\nu}\), and by (9.) one has
\[ [\alpha:\mathfrak E_{p,m'}]\le [\alpha:\mathfrak E_{p,\nu}] =\frac{n}{(n,\nu)}. \]
Conversely, \(\nu\) can be chosen so that \([\alpha:\mathfrak E_{p,m'}]=\frac{n}{(n,\nu)}\). For the irreducible function \(f(x)\) from \(\mathfrak E_{p,m'}\) which has \(\alpha\) as a zero belongs to a \emph{finite} field, namely to the one obtained from \(\mathfrak P\) by adjoining the coefficients of \(f(x)\). If \(\nu\) is the degree of this field, then \([\alpha:\mathfrak E_{p,m'}]=[\alpha:\mathfrak E_{p,\nu}]=\frac{n}{(n,\nu)}\). Hence \([\alpha:\mathfrak E_{p,m'}]\) is equal to the minimum of the expression \(\frac{n}{(n,\nu)}\), and this occurs when \((n,\nu)\) reaches its maximum. Since \(\nu\) is to be a divisor of \(m'\), this maximum cannot be \(>(n,m')\), but this value is also reached, namely for \(\nu=(n,m')\). Hence equation (9.) holds in general.

We now consider the fields \(\mathfrak E_{p,k}\) between \(\mathfrak E_{p,m'}\) and \(\mathfrak E_{p,m}\). Every \(G\)-number \(k\) which is a multiple of \(m'\) and a divisor of \(m\) represents the degree of such a field. If this field is finite with respect to \(\mathfrak E_{p,m'}\), then it is also simple (§ 11, 5.; § 12, 5.). If then \(\alpha\) is a primitive element of \(\mathfrak E_{p,k}\) \NFolio{10}{258}with respect to \(\mathfrak E_{p,m'}\), and \(n\) is its absolute degree, then by the preceding
\[ [\mathfrak E_{p,k}:\mathfrak E_{p,m'}]=\frac{n}{(n,m')}. \]
If all fields \(\mathfrak E_{p,k}\) finite with respect to \(\mathfrak E_{p,m'}\) are considered, then \(n\) may be any natural number dividing \(m\). The totality of all numbers of the form \(\frac{n}{(n,m')}\) is, however (as follows at once from the definition given above of the quotient of two \(G\)-numbers), identical with the totality of all natural numbers dividing \(\frac{m}{m'}\), and therefore has \(\frac{m}{m'}\) as least common multiple. Thus if \(\mathfrak E_{p,m}\) is finite with respect to \(\mathfrak E_{p,m'}\), then \(\frac{m}{m'}\) is a natural number, and conversely; and in this case
\[ [\mathfrak E_{p,m}:\mathfrak E_{p,m'}]=\frac{m}{m'}. \]
It is therefore advisable to take this equation as the definition of the relative degree in the cases in which \(\frac{m}{m'}\) is not finite. Now, if \(k\) is made to run through all multiples of \(m'\) which divide \(m\), then \(\frac{k}{m'}\) gives all divisors of \(\frac{m}{m'}\), each exactly once. Thus:

5. \emph{If \(\mathfrak E_{p,m'}\) is a subfield of \(\mathfrak E_{p,m}\), then the degrees, taken with respect to \(\mathfrak E_{p,m'}\), of the fields between \(\mathfrak E_{p,m'}\) and \(\mathfrak E_{p,m}\) are divisors of \(\frac{m}{m'}\); every divisor of \(\frac{m}{m'}\) gives the relative degree of one and only one such field.}

Let
\[ m=\prod q_i^{\varkappa_i}, \]
let \(\varphi(x)\) be an irreducible function in a field \(\mathfrak E_{p,m}\), and let \(n\) be its degree. By adjoining a zero of \(\varphi(x)\), \(\mathfrak E_{p,m}\) is extended to a field \(\mathfrak E_{p,\mu}\), and \(n=\frac{\mu}{m}\). It follows that \(n\) can contain no prime factor \(q_i\) whose exponent \(\varkappa_i\) in the decomposition of \(m\) is equal to \(\infty\). Conversely, if \(n\) is a natural number which contains no such prime factor, then \(\mu\) can be chosen so that \(\frac{\mu}{m}=n\). A field \(\mathfrak E_{p,\mu}\) is then simple with respect to its subfield \(\mathfrak E_{p,m}\), and every primitive element is a zero of a function irreducible in \(\mathfrak E_{p,m}\) of degree \(n\). Hence:

\NFolio{10}{259}6. \emph{In a field \(\mathfrak E_{p,m}\) there are irreducible functions of all and only the (finite) degrees \(n\) which contain only such prime factors \(q_i\) whose exponent \(\varkappa_i\) in}
\[ m=\prod q_i^{\varkappa_i} \]
\emph{is finite.}

One further remark may be made here. The preceding investigations on algebraic extensions (as well as those which follow) can also be presented in Kronecker's form of expression by means of modular systems; but one must then enlarge this concept by also bringing integral functions with integer coefficients of infinitely many indeterminates into consideration. As such indeterminates we must then interpret the elements \(j_1,j_2,\ldots\) introduced above, while \(\varphi_n(x)\) and \(\psi_{d,n}(x)\) are to be regarded as integral functions with integer coefficients, reduced mod. \(p\), of a further indeterminate \(x\). Let \(m\) again be an arbitrary \(G\)-number, let \(r_1,r_2,\ldots\) be an associated sequence of natural numbers of the kind described earlier, and write \(\overline{\varphi}_n\), \(\overline{\psi}_{n,n+1}\) for \(\varphi_{r_n}\), \(\psi_{r_n,r_{n+1}}\). Further let \(S\) denote the system of all integral functions with integer coefficients of the indeterminates \(j\) (this is of course to be understood so that each individual element of \(S\) is always to contain only a finite number of these indeterminates), and let \(T\) be the subsystem of \(S\) consisting of the functions
\[ p;\quad \overline{\varphi}_1(j_1),\quad \overline{\varphi}_2(j_2),\ldots;\quad \overline{\psi}_{1,2}(j_2)-j_1,\quad \overline{\psi}_{2,3}(j_3)-j_2,\ldots \]
The system \(T\) defines a ``\emph{modular system \(M\)}''. Two elements of \(S\) are called congruent modulo \(M\) if their difference can be represented in the form
\[ A_1B_1+A_2B_2+\cdots+A_\nu B_\nu, \]
where \(A_1,A_2,\ldots A_\nu\) are elements of \(S\) and \(B_1,B_2,\ldots B_\nu\) are elements of \(T\). Now every integral function of \(x\) with integer coefficients, reduced mod. \(p\), whose degree divides \(m\), decomposes modulo \(M\) in a definite way into linear factors whose coefficients are elements of \(S\), and the residue classes of the modular system \(M\) within \(S\) form a field of type \(\mathfrak E_{p,m}\). If one takes
\[ m=\prod q_i^\infty, \]
then every integral function of \(x\) whose coefficients belong to \(S\) decomposes modulo \(M\) into linear factors (see § 17).

\section*{§ 17. Algebraically closed fields.}

\NFolio{10}{260}In § 8 we treated the problem: \emph{in a field \(\mathfrak K\) an integral function \(f(x)\) is given; sought is an extension field \(\mathfrak L\) in which \(f(x)\) decomposes completely.} But we can now also pose the substantially more far-reaching problem of \emph{finding, for the field \(\mathfrak K\), an extension \(\mathfrak L\) in which \emph{every} function from \(\mathfrak K\) decomposes.} The preceding section contains the solution of this problem for the case of the prime field \(\mathfrak P_{p}\). Namely, if we put
\[ m=\prod q_{i}^{\infty},\quad\mathfrak E_{p,m}=\mathfrak A_{p}, \]
then \(m\) is divisible by every natural number \(n\), and therefore in \(\mathfrak A_{p}\) every irreducible, and hence also every reducible, function from \(\mathfrak P_{p}\) must decompose completely.\footnote{L. E. Dickson speaks of such a field (Transactions of the American Math. Soc. 8 (1907), p. 389). He explains it incorrectly, however, as the totality of all Galois fields belonging to the prime number \(p\) (Galois field = finite field, or the type of such a field); no proof of existence is given.} From § 16, 6. it is further seen that in \(\mathfrak A_{p}\) only irreducible functions of degree \(1\) exist. Thus \(\mathfrak A_{p}\) belongs to that special kind of fields which we designated in § 7 as closed. These are of course of the greatest importance for the question touched on here, and we therefore collect here some simple theorems concerning them.

1. \emph{If \(\mathfrak L\) is an algebraic extension of a field \(\mathfrak K\), and every integral function from \(\mathfrak K\) decomposes in \(\mathfrak L\) into linear factors, then \(\mathfrak L\) is algebraically closed.}

Indeed, let \(\varphi(x)\) be an irreducible function from \(\mathfrak L\), and let \(j\) be a zero which \(\varphi(x)\) has in \(\mathfrak L\) or in an extension field of \(\mathfrak L\). Then \(\mathfrak L(j)\) is algebraic with respect to \(\mathfrak L\), and hence also with respect to \(\mathfrak K\), and \(j\) is a zero of an integral function \(f(x)\) from \(\mathfrak K\). Since this integral function decomposes in \(\mathfrak L\) into linear factors, while in \(\mathfrak L(j)\) it has the linear factor \(x-j\), the element \(j\) belongs to \(\mathfrak L\). Thus \(\varphi(x)\) has degree \(1\), and Theorem 1 is proved.

Let \(\mathfrak L\) be an algebraically closed field, let \(\mathfrak K\) be a subfield of \(\mathfrak L\), and let \(\mathfrak A\) be the field between \(\mathfrak K\) and \(\mathfrak L\) which comprises the elements algebraic with respect to \(\mathfrak K\). An arbitrary function \(\varphi(x)\) from \(\mathfrak A\) then \NFolio{10}{261}decomposes in \(\mathfrak L\) into linear factors; its zeros are algebraic with respect to \(\mathfrak A\), and therefore also with respect to \(\mathfrak K\), and hence are elements of \(\mathfrak A\). Thus \(\varphi(x)\) already decomposes completely in \(\mathfrak A\), so that the field \(\mathfrak A\) is algebraically closed. --- If \(\mathfrak T\) is a field between \(\mathfrak K\) and \(\mathfrak L\), if \(\alpha\) is an element of \(\mathfrak A\), and if \(\psi(x)\) is the irreducible function from \(\mathfrak K\) with zero \(\alpha\), then \(\psi(x)\) also belongs to the field \(\mathfrak T\); and if \(\mathfrak T\) is algebraically closed, then \(\psi(x)\) decomposes in \(\mathfrak T\) into linear factors, so that \(\alpha\) is an element of \(\mathfrak T\), and hence \(\mathfrak A\) is a subfield of \(\mathfrak T\). Thus \(\mathfrak A\) proves to be the \emph{smallest} algebraically closed field between \(\mathfrak K\) and \(\mathfrak L\); it is contained in every other such field. If \(\mathfrak L\) itself is to be as small as possible among algebraically closed extensions of \(\mathfrak K\), then one must have \(\mathfrak L=\mathfrak A\). Therefore:

2. \emph{In every extension \(\mathfrak L\) of a field \(\mathfrak K\) which represents an algebraically closed field, there is a smallest extension of this kind; it is distinguished from all the others by being algebraic.}

In the preceding considerations take, for \(\mathfrak K\), the prime field \(\mathfrak P\) contained in \(\mathfrak L\). Then \(\mathfrak A\) becomes an absolutely algebraic field and consists of all absolutely algebraic elements of \(\mathfrak L\). If the characteristic of \(\mathfrak L\) is a prime number \(p\), then \(\mathfrak A\) also has this characteristic and is therefore a field \(\mathfrak E_{p,m}\). Since every irreducible function from \(\mathfrak P_{p}\) decomposes in \(\mathfrak E_{p,m}\), the number \(m\) must be divisible by every natural number, whence
\[ m=\prod q_{i}^{\infty},\quad\mathfrak E_{p,m}=\mathfrak A_{p}. \]
Thus:

3. \emph{In every algebraically closed field \(\mathfrak L\) of characteristic \(p\) there is contained a field of type \(\mathfrak A_{p}\); it consists of all absolutely algebraic elements of \(\mathfrak L\).}

The analogous statement holds for fields of characteristic \(0\). Appealing first to known facts, we note that the field of all algebraic numbers is algebraically closed and that it is an algebraic extension of the field of rational numbers. For the latter type we use, as before, the symbol \(\mathfrak P_{0}\); for the former we introduce the symbol \(\mathfrak A_{0}\). One ordinarily arrives at the field of all algebraic numbers by regarding them as special complex numbers. But even without calling upon the general complex numbers, one can pass, just as from \(\mathfrak P_{p}\) to \(\mathfrak A_{p}\), from \(\mathfrak P_{0}\) to an absolutely algebraic and algebraically closed field by defining an \NFolio{10}{262}infinite sequence of fields
\[ \mathfrak K_{0}=\mathfrak P_{0},\mathfrak K_{1},\mathfrak K_{2},\ldots , \]
each of which contains the preceding ones and is still finite with respect to \(\mathfrak P_{0}\), and whose elements, taken together, represent an algebraically closed field. Here too, by using the principle of choice, one succeeds in proving that \(\mathfrak A_{0}\) is the unique type of the required kind. Hence Theorem 3 also holds for characteristic \(0\).

We shall not enter further into these special investigations. Rather, we shall prove quite generally that \emph{every field \(\mathfrak K\) can be extended to an algebraically closed field, and that the problem of finding such an extension has, in essence, only one solution if one further requires that the extension be as small as possible, or} --- what by 2. amounts to the same thing --- \emph{that it be algebraic.}

\section*{§ 18. Relations between systems of integral functions and extension fields.}

In the investigations of this section we take as fixed an arbitrarily chosen field \(\mathfrak K\). We consider systems of integral functions of one indeterminate \(x\) with coefficients from \(\mathfrak K\). Such functions are always meant when function systems are mentioned without qualification; likewise expressions such as ``extension field'', ``normal function'', and so forth always refer to the ground field \(\mathfrak K\).

Let \(\mathfrak L\) be an extension field, and let \(S\) be a system of finitely or infinitely many functions which decompose completely in \(\mathfrak L\). Then \(\mathfrak L\) contains a definite extension \(\mathfrak L'\) which just suffices for the complete decomposition of the functions from \(S\). Namely, one has \(\mathfrak L'=\mathfrak K(\mathfrak T)\), where \(\mathfrak T\) denotes the system of zeros which the functions of the system \(S\) possess inside \(\mathfrak L\).

If \(S\) denotes any finite system of functions, then there always exist (see the end of § 8) extension fields in which the functions from \(S\) decompose completely. We now set up the definition:

\emph{Definition 1.} A function \(\varphi(x)\) is called \emph{subordinate to the finite function system \(S\)} if it likewise decomposes completely in every extension field in which the functions from \(S\) decompose completely.

\NFolio{10}{263}It follows immediately:

1. \emph{The function \(\varphi(x)\) is subordinate to the finite system \(S\) as soon as it also decomposes in some extension field \(\mathfrak L_{1}\) which just suffices for the complete decomposition of the system \(S\).}

For if \(\mathfrak L_{2}\) is any second extension inside which \(S\) decomposes completely, then \(\mathfrak L_{2}\) contains an extension \(\mathfrak L_{2}'\) which just suffices for the complete decomposition of \(S\). By § 8, 2., the extensions \(\mathfrak L_{1}\) and \(\mathfrak L_{2}'\) are equivalent; and since \(\varphi(x)\) decomposes completely in \(\mathfrak L_{1}\), it also decomposes completely in \(\mathfrak L_{2}'\) and hence in \(\mathfrak L_{2}\).

There would now be nothing to prevent Definition 1 from being used also in the case where the system \(S\) consists of infinitely many functions, if it had already been proved that extension fields in which the functions of \(S\) decompose completely exist in this case too. Since this has not yet been done, we must rely on another definition. We arrive at one by starting from the observation that, in the case of a finite system \(S\), a function \(\varphi(x)\) which is subordinate to a subsystem of \(S\) is also subordinate to \(S\) itself.

\emph{Definition 2.} A function \(\varphi(x)\) is called \emph{subordinate to the infinite system \(S\)} if it is subordinate to some \emph{finite} subsystem of \(S\). --- If \(S_{1},S_{2}\) are any two function systems, we say that \emph{\(S_{1}\) is subordinate to \(S_{2}\)} if every function from \(S_{1}\) is subordinate to the system \(S_{2}\).

Then the following theorem holds:

2. \emph{If the system \(S_{1}\) is subordinate to the system \(S_{2}\), and the latter is subordinate to the system \(S_{3}\), then \(S_{1}\) is subordinate to the system \(S_{3}\).}

Indeed, an arbitrary function \(\varphi(x)\) from \(S_{1}\) is subordinate to a finite subsystem \(S_{2}'\) of \(S_{2}\), and this is subordinate to a finite subsystem \(S_{3}'\) of \(S_{3}\) (Definition 2). Since \(S_{3}'\) is finite, there exist extensions inside which all functions of \(S_{3}'\) decompose completely. In every such extension the functions of \(S_{2}'\) decompose, and therefore \(\varphi(x)\) also decomposes completely (Definition 1). Thus \(\varphi(x)\) is subordinate to the system \(S_{3}'\), and hence also to the system \(S_{3}\), proving 2.

\emph{Definition 3.} Two function systems are called equivalent if each is subordinate to the other.

The preceding definitions and theorems show at once that every function system is equivalent to itself; that two function systems \NFolio{10}{264}equivalent to a third are equivalent to one another; and that every finite system of functions is equivalent to the product of these functions.

\emph{Definition 4.} A function system \(S\) will be called \emph{complete} if every function subordinate to \(S\) belongs to \(S\).

If \(S\) is any system, then a system \(S'\), if it is to be complete and equivalent to \(S\), must contain only such functions as are subordinate to \(S\), but it must contain all of them. Conversely, one sees at once that the system of all functions subordinate to \(S\) is in fact equivalent to \(S\) and complete. Thus every system \(S\) is equivalent to exactly \emph{one} complete system. The \emph{smallest} complete system is evidently formed by the functions which decompose completely in \(\mathfrak K\) itself, and the \emph{largest} by the totality of all functions from \(\mathfrak K\). It is also evident that the intersection of two complete systems, or of any system, finite or infinite, of complete systems, is again a complete system.

To these theorems are appended some others which express relations between function systems and the associated decomposition fields. First, the preceding definitions and theorems immediately give:

3. \emph{If \(\mathfrak L\) is an extension of \(\mathfrak K\), and \(S\) is a function system which decomposes completely in \(\mathfrak L\), then every system \(S'\) subordinate to \(S\) also decomposes completely in \(\mathfrak L\); and if \(S\) and \(S'\) are equivalent and the extension \(\mathfrak L\) just suffices for the complete decomposition of \(S\), then it also just suffices for the complete decomposition of \(S'\).}

This theorem shows that in questions concerning the existence and the properties of extensions in which a given function system decomposes, that system may be replaced by any equivalent one.

We prove further:

4. \emph{If the extension \(\mathfrak N\) just suffices to decompose the function system \(S\) completely, then it is normal, and every function which decomposes completely in \(\mathfrak N\) is subordinate to the system \(S\).}

Proof: Let \(\mathfrak T\) be the system of those elements of \(\mathfrak N\) which are zeros of functions from \(S\). Then our assumption implies that \(\mathfrak N=\mathfrak K(\mathfrak T)\). Now let \(\varphi(x)\) denote any irreducible \NFolio{10}{265}function from \(\mathfrak K\) which has a zero \(\alpha\) in \(\mathfrak N\). Then one can specify a finite subsystem \(\mathfrak T'\) of \(\mathfrak T\) such that \(\alpha\) already belongs to the field \(\mathfrak K(\mathfrak T')\); and, because \(\mathfrak T'\) is finite, a finite subsystem \(S'\) of \(S\) can be specified such that the elements of \(\mathfrak T'\) are zeros of functions from \(S'\). If \(\mathfrak T''\) denotes the system of all zeros of the functions from \(S'\), then the extension field \(\mathfrak N'=\mathfrak K(\mathfrak T'')\) also contains the element \(\alpha\) and just suffices to decompose completely the functions from \(S'\). Since \(S'\) is finite, \(\mathfrak N'\) is therefore normal with respect to \(\mathfrak K\) by § 8, 6.; and consequently the function \(\varphi(x)\) must decompose completely in \(\mathfrak N'\) and hence in \(\mathfrak N\). This shows that the algebraic extension \(\mathfrak N=\mathfrak K(\mathfrak T)\) is likewise normal. Next, from the fact that \(\varphi(x)\) also decomposes in the field \(\mathfrak N'\), which just suffices for the complete decomposition of the finite system \(S'\), it follows that \(\varphi(x)\) is subordinate to the system \(S'\) (Theorem 1). Hence \(\varphi(x)\) is also subordinate to \(S\). Finally, if \(f(x)\) is any function which decomposes completely in \(\mathfrak N\), then by what precedes every irreducible factor of \(f(x)\) is subordinate to the system \(S\); hence the same is true of \(f(x)\) itself. Theorem 4 is proved. --- It also follows from it that, once the existence of an extension field in which \(S\) decomposes completely is established for a system \(S\), Definitions 1 and 2 amount to the same thing for this system \(S\).

5. \emph{The totality \(S\) of all functions which decompose completely in an extension field \(\mathfrak N\) forms a complete system, and if the extension is normal, then it just suffices for the complete decomposition of \(S\).}

Indeed, a function \(\varphi(x)\) which is subordinate to \(S\) must decompose completely in \(\mathfrak N\), and therefore belongs to \(S\); that is, the system \(S\) is complete. Further, if \(\mathfrak T\) denotes the system of elements of \(\mathfrak N\) which are zeros of functions from \(S\), then the extension \(\mathfrak K(\mathfrak T)\) contained in \(\mathfrak N\) just suffices for the decomposition of \(S\). If now \(\mathfrak N\) is normal, hence also algebraic, then every element \(\alpha\) of \(\mathfrak N\) is a zero of a function \(\varphi(x)\) irreducible in \(\mathfrak K\) which decomposes completely in \(\mathfrak N\), and therefore belongs to \(S\). Hence \(\alpha\) is an element of \(\mathfrak T\), and so of \(\mathfrak K(\mathfrak T)\); thus \(\mathfrak N=\mathfrak K(\mathfrak T)\), proving 5.

We conclude these investigations with the proof of the theorem:

\NFolio{10}{266}6. \emph{Every function system \(S\) is equivalent to a system of normal functions.}

Proof: (Compare § 13, 3.) Suppose first that \(S\) consists of a single irreducible function \(\varphi(x)\), and let \(\mathfrak N\) denote an extension which just suffices for the complete decomposition of \(\varphi(x)\). Then \(\mathfrak N\) is a normal field. If \(\mathfrak N\) has a primitive element \(\alpha\), then the function \(\psi(x)\) irreducible in \(\mathfrak K\) which has \(\alpha\) as a zero is normal and equivalent to \(\varphi(x)\). If \(\mathfrak N\) has no primitive element, then \(\mathfrak K\) must be an imperfect field and \(\varphi(x)\) must have an exponent \(f>0\) (§ 13, 7.). Let
\[ \varphi(x)=x^{np^{f}}+a_{1}x^{(n-1)p^{f}}+\cdots +a_{n}. \]
Then, in the field \(\mathfrak N\) in which it decomposes, the function \(\varphi(x)\) is the \(p^{f}\)-th power of another function
\[ \chi(x)=(x-\gamma_{1})\cdots (x-\gamma_{n})=x^{n}+b_{1}x^{n-1}+\cdots +b_{n}, \]
and from \(\varphi(x)=(\chi(x))^{p^{f}}\) it follows that
\[ a_{k}=b_{k}^{p^{f}}.\qquad(k=1,\ldots n) \]
The function \(\varphi(x)\) has the zeros \(\gamma_{1},\gamma_{2},\ldots ,\gamma_{n}\), while the function
\[ \overline{\varphi}(x)=x^{n}+a_{1}x^{n-1}+\cdots +a_{n}, \]
which is an irreducible function of the first kind, has the zeros \(\gamma_{1}^{p^{f}},\gamma_{2}^{p^{f}},\ldots ,\gamma_{n}^{p^{f}}\). These are distinct from one another, and therefore the same is true of \(\gamma_{1},\gamma_{2},\ldots ,\gamma_{n}\). From \(a_{k}=b_{k}^{p^{f}}\) it follows that \(x^{p^{f}}-a_{k}=(x-b_{k})^{p^{f}}\). Therefore the irreducible function from \(\mathfrak K\) with zero \(b_{k}\) has the form
\[ (x-b_{k})^{p^{f_{k}}}\qquad(0\le f_{k}\le f;\ k=1,\ldots n) \]
and is a normal function. The field \(\mathfrak N'=\mathfrak K(\gamma_{1}^{p^{f}},\gamma_{2}^{p^{f}},\ldots ,\gamma_{n}^{p^{f}})\), which just suffices for the complete decomposition of \(\overline{\varphi}(x)\), is normal, is contained in \(\mathfrak N\), and is a finite extension of the first kind of \(\mathfrak K\). Hence there are primitive elements in \(\mathfrak N'\). Let \(\alpha\) be one such element, and let \(\overline{\psi}(x)\) be the irreducible function from \(\mathfrak K\) with zero \(\alpha\). Then \(\overline{\psi}(x)\) is a normal function equivalent to \(\overline{\varphi}(x)\). The system \(T\) of normal functions
\[ \overline{\psi}(x),\ (x-b_{1})^{p^{f_{1}}},\ (x-b_{2})^{p^{f_{2}}},\ \ldots \ (x-b_{n})^{p^{f_{n}}} \]
\NFolio{10}{267}passes to an equivalent system \(T'\) if \(\overline{\psi}(x)\) is replaced by \(\overline{\varphi}(x)\). All these functions decompose completely in \(\mathfrak N\), and hence are subordinate to the function \(\varphi(x)\). A field \(\mathfrak M\) between \(\mathfrak K\) and \(\mathfrak N\) which suffices for the complete decomposition of the system \(T'\) must contain the elements \(b_{1},b_{2},\ldots ,b_{n}\), and hence the function \(\chi(x)\); it must also contain the zeros \(\gamma_{k}^{p^{f}}\) of \(\overline{\varphi}(x)\) and therefore the functions \(x^{p^{f}}-\gamma_{k}^{p^{f}}=(x-\gamma_{k})^{p^{f}}\). Hence it also contains the functions
\[ (\chi(x),(x-\gamma_{k})^{p^{f}})=x-\gamma_{k} \]
and therefore the elements \(\gamma_{k}\) as well. Since \(\mathfrak N=\mathfrak K(\gamma_{1},\gamma_{2},\ldots ,\gamma_{n})\), it follows that \(\mathfrak M=\mathfrak N\); from this follows the equivalence of \(\varphi(x)\) and \(T'\), and finally the equivalence of \(\varphi(x)\) and the normal-function system \(T\).

This proves Theorem 6 for the case where \(S\) consists of a single irreducible function. Now let \(S\) be an arbitrary function system; let \(S'\) be the system of all irreducible factors of the functions occurring in \(S\), and let \(S''\) be the system of all normal functions subordinate to \(S'\). Then first \(S\) is equivalent to \(S'\), and \(S''\) is subordinate to the system \(S'\). Since, furthermore, every function from \(S'\) is, by what precedes, equivalent to a system of normal functions, and since this is a subsystem of \(S''\), it follows that \(S'\) and \(S''\) are equivalent; and \(S\) is equivalent to the normal-function system \(S''\).

\section*{§ 19. Auxiliary considerations from set theory.}

By Theorem 5 of the preceding section, every normal extension of a field \(\mathfrak K\) corresponds to a class of equivalent function systems for whose decomposition the extension just suffices; and, as is immediately seen, the same system class corresponds to every equivalent extension. To prove conversely that to every system class there corresponds one, and, apart from equivalent extensions, only one, normal extension, it becomes necessary to bring in considerations from set theory; in particular, the proof cannot be carried out completely without using the principle of choice. We therefore give here a brief compilation of some concepts and theorems from that discipline which will be needed in what follows.

\NFolio{10}{268}1. \emph{Ordered sets.} --- A set, or a system of elements, is called \emph{ordered}, according to G. Cantor, if a stipulation has been made by which, of any two distinct elements \(a,b\), one, say \(a\), counts as the earlier (smaller), and the other \(b\) as the later (larger); in symbols:
\[ a\prec b\ \text{ or }\ b\succ a. \]
The stipulation must, however, be such that from \(a\prec b\), \(b\prec c\) it always follows that \(a\prec c\).

2. \emph{Cut.} --- If the elements of an ordered set \(M\) are divided into two subsets \(A,B\) in such a way that every element of \(M\) belongs to one and only one of these subsets, and that all elements of \(A\) are earlier than all elements of \(B\), such a division is called a \emph{cut} (Dedekind); the subset \(A\) is called the \emph{initial \Example{2}segment}, and \(B\) the \emph{remainder} (Cantor).

3. \emph{Order types.} --- By a \emph{\Example{3}similar mapping} of two ordered sets \(M\) and \(N\) one understands a one-to-one relation between their elements in which, whenever one of two elements of \(M\) is the earlier, the corresponding one of the two assigned elements in \(N\) is again the earlier. Ordered sets which admit such a mapping are called \emph{similar}, or \emph{of the same order type} (Cantor).

4. \emph{Well-ordered sets.} --- A set \(M\) is called \emph{well ordered} (Cantor) if a stipulation has been made according to which, of any two elements \(a,b\), one counts as the earlier and the other as the later, and if this stipulation is such that both \(M\) and every subset of \(M\) contain a \emph{first} element, that is, one which is earlier than every other element of the set or subset. --- \emph{Every \Example{86}well-ordered set is also ordered;} for if \(a\prec b\) and \(b\prec c\), then it cannot be that \(a=c\), since the cases \(a\prec b\) and \(b\prec a\) exclude one another; nor can it be that \(c\prec a\), for otherwise the set consisting of the elements \(a,b,c\) would contain no first element; hence \(a\prec c\). --- The ordered finite sets also belong to the well-ordered sets; they are characterized by the fact that every subset of them also has a last element.

5. \emph{Ordinal numbers.} --- The order types of well-ordered sets are called \emph{\Example{58}ordinal numbers}; the ordinal numbers of finite sets are denoted by \(1,2,3,\ldots\). --- \emph{If \(M\) and \(N\) are well-ordered sets, then one of the following three mutually exclusive cases always occurs:}

\NFolio{10}{269}a) \emph{\(M\) and \(N\) are similar; then there is one and only one similar relation between \(M\) and \(N\);}

b) \emph{\(M\) is similar to a definite initial segment of \(N\);}

c) \emph{\(N\) is similar to a definite initial segment of \(M\).}

In the first case \(M\) and \(N\) have the same ordinal number; in the second, the ordinal number of \(M\) is called \emph{smaller}, and in the third, \emph{larger}, than that of \(N\). It is useful also to introduce an ordinal number \(0\), which counts as the smallest of all.

Every system of ordinal numbers, when they are ordered by increasing size, forms a well-ordered set; in particular, all ordinal numbers, including \(0\), which are smaller than an ordinal number \(\sigma\) (\(\sigma>0\)), form a well-ordered set to which the ordinal number \(\sigma\) itself belongs. Thus if one has a well-ordered set of ordinal number \(\sigma\), it is convenient to represent its elements by a symbol with an index:
\[ a_{0},a_{1},a_{2},\ldots a_{\nu},\ldots, \]
where the index \(\nu\) runs through all ordinal numbers \(0\le\nu<\sigma\). Each ordinal number \(\nu\) (for \(0<\nu<\sigma\)) then corresponds to a definite initial segment of the well-ordered system, which has precisely the ordinal number \(\nu\). It is formed by all elements preceding \(a_{\nu}\), and is therefore also called the \emph{initial segment determined by \(a_{\nu}\)}. --- For simplicity of notation we make the following conventions: a well-ordered system of elements \(a_{\nu}\) is denoted by
\[ \{a_{\nu}\}\ \text{ or, more precisely, }\ \{a_{\nu}\}\quad(0\le\nu<\sigma), \]
where \(\sigma\) indicates the ordinal number of the system, or else by a single letter, say \(A\). In the last case \(A_{\nu}\) (\(0<\nu<\sigma\)) is always to be understood as the initial segment of \(A\) determined by \(a_{\nu}\), while \(A_{\sigma}=A\) is to be put.

Among the ordinal numbers distinct from \(0\), those of the \emph{first} and \emph{second kind} are to be distinguished. An ordinal number \(\alpha\) is said to be of the first or of the second kind according as a well-ordered set of ordinal number \(\alpha\) does or does not contain a last element. Since the system of all ordinal numbers below \(\alpha\) itself has ordinal number \(\alpha\), \NFolio{10}{270}if \(\alpha\) is of the first kind, then there is an ordinal number \(\beta\) which immediately precedes \(\alpha\). We put \(\beta=\alpha-1\), \(\alpha=\beta+1\). If \(\alpha\) is of the second kind, then there is no immediately preceding ordinal number. These ordinal numbers are also called limit numbers. The reason for this designation is clear from the following consideration. Let \(S\) be a system of ordinal numbers with the property that there is no greatest among them, so that each is exceeded by other numbers of the same system (for example, the system of all finite ordinal numbers, or of all even finite ordinal numbers). Let \(T\) further denote the system of all those ordinal numbers which are exceeded by some ordinal number from \(S\). It is then evident that \(S\) is contained in \(T\); that \(T\) too contains no greatest number; and that if \(\sigma\) is any ordinal number from \(T\), then every ordinal number \(<\sigma\) also belongs to \(T\). The system \(T\) itself has an ordinal number \(\tau\), which is a limit number. If now \(\sigma>0\) is any element of \(T\), then the ordinal numbers which are \(<\sigma\) form an initial segment of \(T\) whose ordinal number is smaller than the ordinal number of \(T\). That is, \(\sigma<\tau\). Conversely, every ordinal number \(<\tau\) must belong to \(T\). For if the system \(T\) were only a part of the system \(T'\) of all ordinal numbers \(<\tau\), then the numbers belonging to \(T\) in \(T'\) would precede those not belonging to \(T\); that is, \(T\) would be an initial segment of \(T'\), and the ordinal number \(\tau\) of \(T\) would be smaller than that of \(T'\), whereas \(T'\), as the system of all ordinal numbers \(<\tau\), must have the ordinal number \(\tau\). Thus \(T\) consists of all and only the ordinal numbers \(<\tau\), and by the definition of \(T\), \(\tau\) now represents the smallest ordinal number which is not exceeded by any ordinal number of the system \(S\). Such a number therefore exists for every system of ordinal numbers which has no maximum, and by analogy with ordinary usage it would be called the \emph{upper bound of \(S\)}. Every limit number \(\tau\) is, among other things, the upper bound of all ordinal numbers \(<\tau\).

6. \emph{Complete induction and the well-ordering theorem.} --- If a certain assertion concerning ordinal numbers holds for an ordinal number \(\alpha\), does not hold for another \(\beta>\alpha\), and \(T\) denotes the system of those ordinal numbers between \(\alpha\) and \(\beta\) (including \(\alpha\) and \(\beta\)) for which the assertion does not hold, then \(T\), as a well-ordered set, has a first element \(\gamma\); and \(\gamma\) is then the smallest ordinal number \(>\alpha\) for \NFolio{10}{271}which the assertion does not hold. Thus in the domain of ordinal numbers there is the \emph{principle of complete induction}: \emph{if a theorem holds for the ordinal number \(\alpha\), and one can prove that it must hold for the ordinal number \(\beta>\alpha\) whenever it is correct for all ordinal numbers which are \(<\beta\) and \(\ge\alpha\), then the theorem holds for all ordinal numbers \(\ge\alpha\).} The importance of ordinal numbers for applications rests on the principle of complete induction. \emph{Their extensive applicability, however, is opened up by Zermelo's theorem,\footnote{E. Zermelo, Math. Ann. Bd. 59 (1904), p. 514.} according to which every set is capable of being well ordered.} The theorem concerns, of course, only the \emph{existence} of the well-ordering; it gives no method for actually carrying it out for an arbitrarily given set.

\section*{§ 20. The next applications.}

\emph{Definition 1. Progressive function systems.} --- Let \(\mathfrak K_0\) be an arbitrary field. A well-ordered system \(S=\{f_\nu(x)\}\) of integral functions from \(\mathfrak K_0\) shall be called \emph{progressive (with respect to \(\mathfrak K_0\))} if \(f_0(x)\) does not decompose completely in \(\mathfrak K_0\) and if, among the remaining functions \(f_\nu(x)\), none is subordinate to the initial segment of \(S\) determined by it (§ 18).

\textbf{1.} \emph{If \(S\) is a well-ordered system of integral functions from \(\mathfrak K_0\), not all of which decompose completely in \(\mathfrak K_0\), then \(S\) contains a progressive subsystem \(S'\) which is equivalent to \(S\).}

Indeed, form a subsystem \(S'\) of \(S\) as follows: include the first function \(f_0(x)\) in \(S'\) if it does not decompose completely in \(\mathfrak K_0\), and include any other function if it is not subordinate to the initial segment of \(S\) determined by it. It is then clear, first, that the first function in \(S\) which does not decompose completely in \(\mathfrak K_0\) belongs to \(S'\), and also that \(S'\) is progressive and subordinate to \(S\). It remains only to show that every function in \(S=\{f_\nu(x)\}\) is subordinate to \(S'\). This is immediate for \(f_0(x)\), since \(f_0(x)\) either decomposes completely in \(\mathfrak K_0\) or belongs to \(S'\). To prove the same for every other function \(f_\nu(x)\), we apply complete induction. We may then regard it as proved that the initial segment of \(S\) determined by \(f_\nu(x)\) is subordinate to \(S'\). If \NFolio{10}{272}\(f_\nu(x)\) is subordinate to this initial segment, then \(f_\nu(x)\) is also subordinate to \(S'\); but if \(f_\nu(x)\) is not subordinate to the initial segment just indicated, then \(f_\nu(x)\) belongs to \(S'\), and is therefore again subordinate to that system.

\emph{Definition 2. Progressive systems of elements of an extension field.} --- Let \(\mathfrak K_0\) be an arbitrary field, \(\mathfrak L\) any extension of \(\mathfrak K_0\), and \(\mathfrak S=\{a_\nu\}\) a well-ordered system of elements of \(\mathfrak L\). The system \(\mathfrak S\) shall be called \emph{progressive} if \(a_0\) does not belong to the field \(\mathfrak K_0\), nor any of the remaining elements \(a_\nu\) to the field obtained from \(\mathfrak K_0\) by adjoining the initial segment determined by \(a_\nu\). --- The following theorem holds:

2. \emph{If \(\mathfrak S=\{a_\nu\}\) is a well-ordered system of elements of an extension field \(\mathfrak L\) of \(\mathfrak K_0\), and not all elements of \(\mathfrak S\) belong to \(\mathfrak K_0\), then \(\mathfrak S\) contains a progressive subsystem \(\mathfrak S'\) for which \(\mathfrak K(\mathfrak S')=\mathfrak K(\mathfrak S)\)\Sic{10-9}. One can form \(\mathfrak S'\) by including the element \(a_0\) in \(\mathfrak S'\) if it does not belong to \(\mathfrak K_0\), and including any other element \(a_\nu\) if it does not belong to the field obtained from \(\mathfrak K_0\) by adjoining the initial segment of \(\mathfrak S\) determined by \(a_\nu\).}

The proof is entirely analogous to that of Theorem 1 and may therefore be omitted. Since \(\mathfrak L\) itself can be obtained by adjoining a system \(\mathfrak S\), and since this system can be well-ordered, it also follows that:

3. \emph{Every extension of a field can be obtained by adjoining a progressive system.}

\emph{Definition 3. Well-ordered fields.} --- We may suppose that the elements of a field \(\mathfrak K_0\) have been put into a well-ordered sequence \(\{c_\nu\}\) \((0\leq \nu<\sigma)\). Under this ordering the field \(\mathfrak K_0\) is assigned a definite ordinal number \(\sigma\). \emph{We shall, however, explicitly make the convention that, whenever a well-ordered field \(\mathfrak K_0=\{c_\nu\}\) is spoken of, one always has \(c_0=0\), \(c_1=\varepsilon\).} If two well-ordered fields have the same ordinal number, then there is between them a unique well-defined similar relation (§ 19, 5.). If that relation is also an isomorphism, we call the fields \emph{similarly isomorphic}.

4. \emph{Let \(\{\mathfrak K_\mu\}\) \((0\leq \mu<\sigma)\) be a well-ordered sequence of well-ordered fields, let \(\sigma\) be a limit number, and suppose that, for any two fields in this sequence, the earlier one is always similarly isomorphic to an initial segment of the later one. Then there are well-ordered fields \(\mathfrak L\) with the following property: each field \(\mathfrak K_\mu\) is similarly isomorphic to an initial segment of \(\mathfrak L\), and for each element of \(\mathfrak L\) an initial segment can be \NFolio{10}{273}specified which contains this element and is similarly isomorphic to some field \(\mathfrak K_\mu\). All fields \(\mathfrak L\) having the indicated properties are similarly isomorphic to one another.}

Proof. Let the field \(\mathfrak K_\mu\) of the sequence \(\{\mathfrak K_\mu\}\) have ordinal number \(\tau_\mu\), and let its elements in their well-ordered sequence be denoted by \(c_{\mu\nu}\) \((0\leq \nu<\tau_\mu)\). From our hypotheses it follows that the numbers \(\tau_\mu\) increase with \(\mu\) and that there is no largest among them. We denote by \(\tau\) the upper bound of the numbers \(\tau_\mu\) (§ 19, 5.):
\[ \tau=\lim_{\mu=\sigma}\tau_\mu \]
and take a well-ordered system \(\mathfrak L=\{c_\lambda\}\) \((0\leq\lambda<\tau)\), for which we define addition and multiplication as follows. If \(c_\lambda\), \(c_\rho\) \((\lambda\leq\rho)\) are any two elements of \(\mathfrak L\), then from \(\rho<\tau\) it follows that among the ordinal numbers \(\tau_\mu\) of the fields \(\mathfrak K_\mu\) there are some which are \(>\rho\). Let \(\tau_{\mu'}\) be the smallest of these. The field \(\mathfrak K_{\mu'}=\{c_{\mu'\nu}\}\) \((0\leq\nu<\tau_{\mu'})\) then contains the two elements \(c_{\mu'\lambda}\), \(c_{\mu'\rho}\), as well as their sum and their product. If
\begin{equation*} \tag{1.} c_{\mu'\lambda}+c_{\mu'\rho}=c_{\mu'\alpha},\qquad c_{\mu'\lambda}\cdot c_{\mu'\rho}=c_{\mu'\beta}, \end{equation*}
then \(\alpha<\tau_{\mu'}<\tau\), \(\beta<\tau_{\mu'}<\tau\); hence the system \(\mathfrak L\) contains two elements \(c_\alpha\), \(c_\beta\). \emph{We stipulate that}
\begin{equation*} \tag{2.} c_\lambda+c_\rho=c_\rho+c_\lambda=c_\alpha,\qquad c_\lambda\cdot c_\rho=c_\rho\cdot c_\lambda=c_\beta \end{equation*}
\emph{shall hold}, which makes \(\mathfrak L\) a system with double composition.

Now let \(\mathfrak K_\mu\) be any field in the sequence \(\{\mathfrak K_\mu\}\). Since \(\tau_\mu<\tau\), \(\mathfrak L\) has an initial segment \(\mathfrak L_\mu\) of ordinal number \(\tau_\mu\). In the similar relation \(\pi_\mu\) between \(\mathfrak K_\mu\) and \(\mathfrak L_\mu\), the elements \(c_{\mu\lambda}\) and \(c_\lambda\) \((0\leq\lambda<\tau_\mu)\) correspond to one another. Suppose now that \(c_\lambda\) and \(c_\rho\) \((\lambda\leq\rho)\) are any two elements of \(\mathfrak L_\mu\), and that their sum and product are given by equations (2.). Then \(\rho<\tau_\mu\), and hence, if \(\tau_{\mu'}\) is again the smallest number in the sequence \(\{\tau_\mu\}\) exceeding \(\rho\), one has
\begin{equation*} \tag{3.} \tau_{\mu'}\leq\tau_\mu,\qquad \mu'\leq\mu . \end{equation*}
By the stipulations made for the compositions in \(\mathfrak L\), equations (2.) entail equations (1.). From (3.) it \NFolio{10}{274}follows that \(\mathfrak K_{\mu'}\) is either identical with \(\mathfrak K_\mu\) or similarly isomorphic to an initial segment of \(\mathfrak K_\mu\). In both cases (1.) implies
\begin{equation*} \tag{4.} c_{\mu\lambda}+c_{\mu\rho}=c_{\mu\alpha},\qquad c_{\mu\lambda}\cdot c_{\mu\rho}=c_{\mu\beta}. \end{equation*}
Since the elements \(c_{\mu\alpha}\), \(c_{\mu\beta}\) again belong to the field \(\mathfrak K_\mu\), one has \(\alpha<\tau_\mu\), \(\beta<\tau_\mu\), and therefore the elements \(c_\alpha\), \(c_\beta\) again belong to the initial segment \(\mathfrak L_\mu\) of \(\mathfrak L\). Comparison of (2.) and (4.) also shows that the similar relation \(\pi_\mu\) between \(\mathfrak K_\mu\) and \(\mathfrak L_\mu\) is an isomorphism. Thus \(\mathfrak L_\mu\) represents a field similarly isomorphic to \(\mathfrak K_\mu\). Since for every element \(c_\lambda\) of \(\mathfrak L\) one can choose \(\tau_\mu>\lambda\), every element of \(\mathfrak L\) occurs in some field \(\mathfrak L_\mu\); and since of any two of these fields one contains the other, \(\mathfrak L\) itself is a field. As shown, it satisfies the conditions of Theorem 4.

Let \(\mathfrak L'=\{c'_\lambda\}\) be another field satisfying these conditions, let \(\tau'\) be its ordinal number, and let \(\mathfrak L'_{\mu}\) be the initial segment similarly isomorphic to \(\mathfrak K_\mu\). Then the ordinal number of \(\mathfrak L'_{\mu}\) is \(\tau_\mu\), whence \(\tau_\mu<\tau'\). Conversely, if \(\lambda\) is any ordinal number \(<\tau'\), then \(\mathfrak L'\) contains an element \(c'_\lambda\); this occurs in some initial segment \(\mathfrak L'_\mu\), so that \(\lambda<\tau_\mu\). Hence \(\tau'=\lim_{\mu=\sigma}\tau_\mu=\tau\), and there is a similar relation \(\pi\) between \(\mathfrak L\) and \(\mathfrak L'\) which assigns to each element \(c_\lambda\) of \(\mathfrak L\) the element \(c'_\lambda\) of \(\mathfrak L'\). If the composition equations (2.) hold for any two elements \(c_\lambda\), \(c_\rho\) \((\lambda\leq\rho)\) of \(\mathfrak L\), and if \(\mu\) is chosen so large that \(\tau_\mu>\rho\), then the field \(\mathfrak L_\mu\) contains the elements \(c_\lambda\), \(c_\rho\), and hence also \(c_\alpha\) and \(c_\beta\). The fields \(\mathfrak L_\mu\) and \(\mathfrak L'_\mu\) are similarly isomorphic to \(\mathfrak K_\mu\), and therefore also to one another. Under the similar relation between \(\mathfrak L_\mu\) and \(\mathfrak L_{\mu'}\)\Sic{10-10}, the elements \(c_\lambda\), \(c_\rho\), \(c_\alpha\), \(c_\beta\) of \(\mathfrak L_\mu\) are assigned the elements \(c'_\lambda\), \(c'_\rho\), \(c'_\alpha\), \(c'_\beta\) of \(\mathfrak L'_\mu\). Since this relation is also an isomorphism, it follows that
\[ c'_\lambda+c'_\rho=c'_\alpha,\qquad c'_\lambda\cdot c'_\rho=c'_\beta. \]
Thus the similar relation \(\pi\) between \(\mathfrak L\) and \(\mathfrak L'\) is itself an isomorphism, and this proves (4.) completely.

\emph{Definition 4. Well-ordering of the integral functions in a well-ordered field.} --- Let \(\mathfrak K_0=\{c_\nu\}\) \((c_0=0, c_1=\varepsilon)\) be a well-ordered field, and let \(g(x)\) and \(h(x)\) be two distinct integral functions from \(\mathfrak K_0\). We write them in the form of infinite series
\NFolio{10}{275}\[ g(x)=c_{\mu_0}+c_{\mu_1}x+c_{\mu_2}x^2+\cdots, \]
\[ h(x)=c_{\nu_0}+c_{\nu_1}x+c_{\nu_2}x^2+\cdots. \]
Then, once the natural number \(n\) exceeds a certain value,
\[ c_{\mu_n}=c_{\nu_n}=0=c_0,\qquad \mu_n=\nu_n=0 \]
will hold. \emph{If \(k\) \((\geq0)\) is the largest number for which \(\mu_k\ne\nu_k\), then in the case \(\mu_k<\nu_k\) we say that the function \(g(x)\) precedes the function \(h(x)\) within \(\mathfrak K_0\).} This convention turns the system of integral functions from \(\mathfrak K_0\) into a well-ordered system. Indeed, let \(S\) be any system of integral functions from \(\mathfrak K_0\). Since \(c_0=0\), the functions of least degree in \(S\) precede the others. Let \(n\) be this degree; let \(S_n\) be the subsystem of \(S\) consisting of the functions of degree \(n\); let \(S_{n-1}\) be the system of functions in \(S_n\) in which the coefficient \(c_\nu\) of \(x^n\) has the smallest possible index \(\nu\); let \(S_{n-2}\) be the system of those functions in \(S_{n-1}\) in which the coefficient of \(x^{n-1}\) has the smallest possible index; and so on. Finally, let \(f(x)\) be the function in \(S_0\) in which the term free of \(x\) has the smallest possible index. Then \(f(x)\) is the first function of \(S\). The existence of a first function inside every system \(S\) of functions proves the asserted well-ordering.

\emph{Definition 5. Primitive well-ordering.} --- Let \(\mathfrak K_0=\{c_\nu\}\) be a well-ordered field, let \(\mathfrak K_1\) be a simple algebraic extension of degree \(n\) \((n>1)\) of \(\mathfrak K_0\), and let \(j\) be a primitive element of \(\mathfrak K_1\). Every element of \(\mathfrak K_1\) is then represented uniquely in the form \(g(j)\), where \(g(x)\) denotes any integral function from \(\mathfrak K_0\) of degree \(<n\). For any two elements \(g(j)\) and \(h(j)\), stipulate that \(g(j)\) is the earlier one if the function \(g(x)\) precedes the function \(h(x)\) within \(\mathfrak K_0\). By the preceding discussion it is clear that this makes \(\mathfrak K_1\) into a well-ordered field. From \(c_0=0\) it follows that the well-ordered field \(\mathfrak K_0\) represents an initial segment of the well-ordered field \(\mathfrak K_1\); from \(c_1=\varepsilon\) it follows that \(j\) is the first element following the initial segment \(\mathfrak K_0\). We say: \(\mathfrak K_1\) \emph{is primitively ordered with respect to \(\mathfrak K_0\)}, and we call \(j\) the \emph{principal element} of the primitive well-ordering. --- Then the following theorem holds:

5. \emph{If \(\mathfrak K_1\) is a simple algebraic extension of a well-ordered field \(\mathfrak K_0\), and \(j\) is a primitive element, then \(\mathfrak K_1\) can be \NFolio{10}{276}ordered primitively with respect to \(\mathfrak K_0\) in one and only one way such that \(j\) becomes the principal element. Then \(\mathfrak K_0\) is the initial segment of \(\mathfrak K_1\) determined by \(j\).}

\emph{Definition 6. Regular well-ordering.} --- Let \(\mathfrak K_0\) be a well-ordered field and let \(\mathfrak L\) be an arbitrary algebraic extension of \(\mathfrak K_0\). We shall assume that \(\mathfrak L\) is also well-ordered, and that this well-ordering has the following properties. The field \(\mathfrak K_0\), and also every field obtained from \(\mathfrak K_0\) by adjoining an initial segment of \(\mathfrak L\), shall be an \emph{initial segment} of \(\mathfrak L\) whenever it does not contain all elements of \(\mathfrak L\). The initial segments of \(\mathfrak L\) so obtained --- these are plainly all those initial segments containing \(\mathfrak K_0\) which are at the same time fields --- shall be called \emph{principal segments}; the element immediately following a principal segment will be called (\emph{the corresponding}) \emph{principal element}. The principal elements form a (well-ordered) subset \(\mathfrak J=\{j_\nu\}\) \((0\leq\nu<\sigma)\) of \(\mathfrak L\). The field \(\mathfrak K_0\) is the principal segment determined by \(j_0\); in general we shall denote by \(\mathfrak K_\nu\) \((0\leq\nu<\sigma)\) the principal segment determined by \(j_\nu\), and by \(\mathfrak K_\sigma\) the field \(\mathfrak L\) itself. --- From the preceding assumptions it follows that every field \(\mathfrak K_\nu(j_\nu)\) \((0\leq\nu<\sigma)\) also represents a principal segment (or is equal to \(\mathfrak K_\sigma=\mathfrak L\)). We now make the additional assumption that \(\mathfrak K_\nu(j_\nu)\) is primitively ordered with respect to \(\mathfrak K_\nu\). Thus \(j_\nu\) appears as the principal element of the primitive ordering. --- If the well-ordered field \(\mathfrak L\) has all these properties, we call it \emph{regularly ordered with respect to \(\mathfrak K_0\)}. --- The primitive well-ordering is therefore the simplest case of the regular one, characterized by \(\sigma=1\).

The preceding explanations immediately imply several facts, which we therefore record without proof:

6. \emph{If the field \(\mathfrak L=\mathfrak K_\sigma\) is regularly ordered with respect to \(\mathfrak K_0\), and \(\mathfrak K_\nu\) \((0<\nu<\sigma)\) is a principal segment, then both \(\mathfrak K_\nu\) with respect to \(\mathfrak K_0\) and \(\mathfrak L\) with respect to \(\mathfrak K_\nu\) are regularly ordered. If here \(\mathfrak J=\{j_\mu\}\) \((0\leq\mu<\sigma)\) is the system of principal elements of \(\mathfrak L\) with respect to \(\mathfrak K_0\), \(\mathfrak J'\) is the initial segment of \(\mathfrak J\) determined by \(j_\nu\), and \(\mathfrak J''\) is the corresponding remainder, then \(\mathfrak J'\) represents the system of principal elements of \(\mathfrak K_\nu\) with respect to \(\mathfrak K_0\), while \(\mathfrak J''\) represents the system of principal elements of \(\mathfrak L\) with respect to \(\mathfrak K_\nu\).}

7. \emph{If \(\mathfrak L\) is regularly ordered with respect to \(\mathfrak K_0\), and \(\mathfrak M\) is regularly ordered with respect to \(\mathfrak L\), then \(\mathfrak M\) is regularly ordered with respect to \(\mathfrak K_0\), and \(\mathfrak L\) is a principal segment of \(\mathfrak M\).}

\NFolio{10}{277}Keep the notation of Definition 6, and let \(\mathfrak L'\) denote any field between \(\mathfrak K_0\) and \(\mathfrak L\). Suppose that \(\mathfrak L'\) is different from \(\mathfrak L\), let \(a\) be the first element of \(\mathfrak L\) not belonging to \(\mathfrak L'\), and let \(\mathfrak A\) be the initial segment of \(\mathfrak L\) determined by \(a\). Then \(\mathfrak L'\) contains the field \(\mathfrak K_0(\mathfrak A)\), which by Definition 6 is a principal segment of \(\mathfrak L\). Since \(\mathfrak K_0(\mathfrak A)\) contains the initial segment \(\mathfrak A\) but not the element \(a\) following it, \(a\) must be a principal element. Hence, if \(\mathfrak L'\) is to contain all principal elements, then one must have \(\mathfrak L'=\mathfrak L\), and it follows that \(\mathfrak K_0(\mathfrak J)=\mathfrak L\). Moreover, let \(\mathfrak J_\nu\) \((0<\nu<\sigma)\) denote the initial segment of \(\mathfrak J\) determined by the principal element \(j_\nu\), and put \(\mathfrak L'=\mathfrak K_0(\mathfrak J_\nu)\). Then \(\mathfrak L'\) is part of \(\mathfrak K_\nu\), since \(\mathfrak K_\nu\) contains the system \(\mathfrak J_\nu\). Since, moreover, \(j_\nu\) does not occur in \(\mathfrak K_\nu\) and therefore also not in \(\mathfrak L'\), and since the first element \(a\) of \(\mathfrak L\) not contained in \(\mathfrak L'\) must be a principal element, it follows that \(a=j_\nu\) and \(\mathfrak L'=\mathfrak K_\nu=\mathfrak K_0(\mathfrak J_\nu)\). Taking Definition 2 into account, we thus obtain:

8. \emph{If the field \(\mathfrak L\) is regularly ordered with respect to \(\mathfrak K_0\), then the principal elements form a progressive system \(\mathfrak J\), one has \(\mathfrak L=\mathfrak K_0(\mathfrak J)\), and the principal segment of \(\mathfrak L\) determined by the principal element \(j_\nu\) is obtained from \(\mathfrak K_0\) by adjoining the initial segment of \(\mathfrak J\) determined by \(j_\nu\).}

Keeping the same notation, let \(a\) be any element of \(\mathfrak L\), and let \(\mathfrak K_\nu\) \((0\leq\nu\leq\sigma)\) be the first principal segment of \(\mathfrak L\) containing \(a\), or, if no such initial segment exists, the field \(\mathfrak L=\mathfrak K_\sigma\) itself. If \(\nu>0\), then from \(\mathfrak K_\nu=\mathfrak K_0(\mathfrak J_\nu)\) it follows that there must be a finite subsystem \(\mathfrak S\) of \(\mathfrak J_\nu\) such that the element \(a\) also occurs in \(\mathfrak K_0(\mathfrak S)\). If \(j_\mu\) is the last element of \(\mathfrak S\), then \(\mu<\nu\). Furthermore, there can be no ordinal number \(\rho\) for which \(\mu<\rho<\nu\). Otherwise \(\mathfrak S\) would be part of \(\mathfrak J_\rho\), and \(a\) would be an element of \(\mathfrak K_0(\mathfrak J_\rho)=\mathfrak K_\rho\), contrary to the assumption made about \(\mathfrak K_\nu\). Hence \(\nu=\mu+1\), and we have the theorem:

9. \emph{Let \(\{\mathfrak K_\nu\}\) \((0\leq\nu<\sigma)\) be the system of principal segments of the field \(\mathfrak L=\mathfrak K_\sigma\) regularly ordered with respect to \(\mathfrak K_0\), and let \(\mathfrak K_\nu\) be the first field in the sequence \(\{\mathfrak K_\nu\}\) \((0\leq\nu\leq\sigma)\) which contains an arbitrarily given element \(a\) of \(\mathfrak L\). Then \(\nu\) cannot be a limit number.}

From this it follows easily that:

10. \emph{The regular well-ordering of a field \(\mathfrak L\) is completely determined by the well-ordering of the ground field \(\mathfrak K_0\) and by the well-ordered system \(\mathfrak J=\mathfrak J_\sigma=\{j_\nu\}\) \((0\leq\nu<\sigma)\) of principal elements.}

\NFolio{10}{278}Indeed, suppose that we had two different regular well-orderings of \(\mathfrak L\). Denote them by \(\mathfrak L'=\{c'_\lambda\}\) and \(\mathfrak L''=\{c''_\lambda\}\), and denote by \(\mathfrak K'_\nu\), \(\mathfrak K''_\nu\) \((0\leq\nu<\sigma)\) their principal segments corresponding to the initial segments \(\mathfrak J_\nu\) of the system \(\mathfrak J\); put \(\mathfrak L'=\mathfrak K'_\sigma\), \(\mathfrak L''=\mathfrak K''_\sigma\). Then the fields \(\mathfrak K'_\nu\), \(\mathfrak K''_\nu\), if one disregards the order of their elements, are of course identical, namely equal to \(\mathfrak K_0(\mathfrak J_\nu)\). But if the equality sign is also to express agreement in the ordering, then certainly \(\mathfrak K'_\sigma\ne\mathfrak K''_\sigma\), whereas \(\mathfrak K'_0=\mathfrak K_0=\mathfrak K''_0\). Let \(c'_\lambda\) be the first element of \(\mathfrak L'\) which no longer has the same index inside \(\mathfrak L''\), and let \(\mathfrak K'_\nu\) be the first field of the sequence \(\{\mathfrak K'_\nu\}\) \((0<\nu\leq\sigma)\) containing the element \(c'_\lambda\). Then \(\nu>0\), and by 9. \(\nu\) is not a limit number. We have \(\mathfrak K'_\nu\ne\mathfrak K''_\nu\), but \(\mathfrak K'_{\nu-1}=\mathfrak K''_{\nu-1}\). However, by the rules of regular well-ordering, \(\mathfrak K'_\nu=\mathfrak K'_{\nu-1}(j_{\nu-1})\) must be primitively ordered with respect to \(\mathfrak K'_{\nu-1}\), and \(\mathfrak K''_\nu=\mathfrak K''_{\nu-1}(j_{\nu-1})\) must be primitively ordered with respect to \(\mathfrak K''_{\nu-1}=\mathfrak K'_{\nu-1}\); in both cases \(j_{\nu-1}\) is the principal element. It follows from 5. that \(\mathfrak K'_\nu=\mathfrak K''_\nu\), and we obtain a contradiction. Thus 10. is proved.

11. \emph{Let \(\mathfrak L\) be an algebraic extension of the well-ordered field \(\mathfrak K_0\), let \(\mathfrak J=\mathfrak J_\sigma=\{j_\nu\}\) \((0\leq\nu<\sigma)\) be a progressive system of elements of \(\mathfrak L\), and suppose that \(\mathfrak K_0(\mathfrak J)=\mathfrak L\). Then there is one and only one regular well-ordering of \(\mathfrak L\) with respect to \(\mathfrak K_0\) having \(\mathfrak J\) as its system of principal elements.}

The assertion that there cannot be more than one well-ordering of the indicated kind is precisely Theorem 10. That there is one at all is expressed, in the case \(\sigma=1\), by Theorem 5. For \(\sigma>1\) we prove this by induction. --- If \(\sigma\) is not a limit number, first order the field \(\mathfrak K_{\sigma-1}=\mathfrak K_0(\mathfrak J_{\sigma-1})\) regularly with respect to \(\mathfrak K_0\), in such a way that \(\mathfrak J_{\sigma-1}\) becomes the system of principal elements; then order \(\mathfrak L=\mathfrak K_0(\mathfrak J)=\mathfrak K_{\sigma-1}(j_{\sigma-1})\) primitively with respect to \(\mathfrak K_{\sigma-1}\), with \(j_{\sigma-1}\) as principal element. By 6. and 7., the field \(\mathfrak L\) so ordered satisfies the required conditions. --- If \(\sigma\) is a limit number, then first, for each \(\nu<\sigma\), we have a field \(\mathfrak K_\nu=\mathfrak K_0(\mathfrak J_\nu)\) which is regularly ordered with respect to \(\mathfrak K_0\) and has \(\mathfrak J_\nu\) as its system of principal elements. If \(\mu<\nu<\sigma\), then the field \(\mathfrak K_0(\mathfrak J_\mu)\) occurs as a principal segment of \(\mathfrak K_\nu\); by 6. and 7. it is regularly ordered with respect to \(\mathfrak K_0\) and has \(\mathfrak J_\mu\) as its system of principal elements. By 10. the indicated initial segment also agrees with \(\mathfrak K_\mu\) in the order of its elements. Thus, among the fields in the sequence \(\{\mathfrak K_\nu\}\) \((0\leq\nu<\sigma)\), each is an initial segment of all later ones. From this, and because \NFolio{10}{279}the sequence \(\{\mathfrak K_\nu\}\) contains no last field, it is immediately seen that these fields in their totality constitute a well-ordered field \(\mathfrak L'\) of which they are all initial segments. Since \(\mathfrak J\) has no last element, every element of \(\mathfrak J\) occurs in some initial segment \(\mathfrak J_\nu\), hence in some field \(\mathfrak K_\nu\), and therefore in \(\mathfrak L'\); hence \(\mathfrak L'\) contains all elements of \(\mathfrak K_0(\mathfrak J)=\mathfrak L\), and so gives a well-ordering of the field \(\mathfrak L\). If \(\mathfrak A\) is any initial segment of \(\mathfrak L'\), \(a\) the element of \(\mathfrak L'\) following this initial segment, and \(\mathfrak K_\nu\) a field in the sequence \(\{\mathfrak K_\nu\}\) containing \(a\), then \(\mathfrak K_0(\mathfrak A)\) is a principal segment of \(\mathfrak K_\nu\), hence a field \(\mathfrak K_\mu\) \((\mu<\nu)\). Thus adjoining an initial segment of \(\mathfrak L'\) to \(\mathfrak K_0\) always again yields an initial segment of \(\mathfrak L'\), and the initial segments so obtained are the fields in the sequence \(\{\mathfrak K_\nu\}\) \((0\leq\nu<\sigma)\). These therefore form the only principal segments of \(\mathfrak L'\), and the elements from \(\mathfrak J\), since they follow these initial segments, are the principal elements. Since none of them is last, \(\mathfrak K_\nu(j_\nu)\) is each time again a field in the sequence \(\{\mathfrak K_\nu\}\) \((0\leq\nu<\sigma)\), and as such is regularly ordered with respect to \(\mathfrak K_0\), hence primitively ordered with respect to \(\mathfrak K_\nu\). Thus \(\mathfrak L'\) is a regular well-ordering of \(\mathfrak L\) with respect to \(\mathfrak K_0\), with \(\mathfrak J\) as system of principal elements.

Together with 3., Theorem 11 gives:

12. \emph{Every algebraic extension of a well-ordered field can be regularly ordered with respect to that field.}

\section*{§ 21. The fundamental theorem of algebraic extensions.}

\emph{Definition 1. Principal functions and principal factors of the regular well-ordering.} --- Let \(\mathfrak N=\mathfrak K_\sigma\) be an algebraic extension of the well-ordered field \(\mathfrak K_0\), regularly ordered with respect to \(\mathfrak K_0\), and let \(\mathfrak J=\mathfrak J_\sigma=\{j_\nu\}\) \((0\leq\nu<\sigma)\) be the system of principal elements; let \(\mathfrak K_\nu\) and \(\mathfrak J_\nu\) denote, respectively, the principal segment of \(\mathfrak N\) and the initial segment of \(\mathfrak J\) determined by \(j_\nu\). The element \(j_\nu\) is a zero of a certain irreducible function \(f_\nu(x)\) from \(\mathfrak K_0\) (with \(\varepsilon\) as coefficient of the highest power), and likewise a zero of a certain irreducible function \(\varphi_\nu(x)\) of the field \(\mathfrak K_\nu\). This \(\varphi_\nu(x)\) may be equal to \(f_\nu(x)\), and for \(\nu=0\) is always equal to \(f_\nu(x)\); in every case it is a factor of \(f_\nu(x)\). We thus arrive at two function systems
\[ F_\sigma=F=\{f_\nu(x)\},\qquad \Phi_\sigma=\Phi=\{\varphi_\nu(x)\}\qquad (0\leq \nu<\sigma). \]
\NFolio{10}{280}We call the functions \(f_\nu(x)\) the \emph{principal functions}, and the functions \(\varphi_\nu(x)\) the \emph{principal factors of the regular well-ordering}, and denote by \(F_\nu\) and \(\Phi_\nu\) the initial segments of \(F\) and \(\Phi\) determined by \(f_\nu(x)\) and \(\varphi_\nu(x)\), respectively (\(\nu\geq1\)).\footnote{To avoid misunderstandings, we add that within \(F\) the functions \(f_\nu(x)\) have a definite order, indicated by the index. This order of course has nothing to do with the order assigned to functions in \(\mathfrak K_0\) by § 20, Def. 4.} --- With reference to this notation one now easily obtains:

1. \emph{If all principal functions are normal} (with respect to \(\mathfrak K_0\)), \emph{then the regularly ordered field \(\mathfrak N=\mathfrak K_\sigma\) is itself normal. It is just large enough to decompose completely the system \(F\) of principal functions; likewise each principal segment \(\mathfrak K_\nu\) is normal and is just sufficient for the decomposition of \(F_\nu\). The system \(F\) is progressive.}

Indeed, each of the normal functions \(f_\rho(x)\) \((0\leq \rho<\nu)\) from \(F_\nu\) \((0<\nu\leq\sigma)\) has in \(\mathfrak K_\nu=\mathfrak K_0(\mathfrak J_\nu)\) a zero \(j_\rho\); hence it must decompose completely in \(\mathfrak K_\nu\). Since the field \(\mathfrak K_\nu\) arises from \(\mathfrak K_0\) solely by adjoining zeros of functions from \(F_\nu\), it is just sufficient for the decomposition of \(F_\nu\), and is therefore normal. Moreover, if \(\nu<\sigma\), the field \(\mathfrak K_\nu\) no longer contains the element \(j_\nu\); thus \(f_\nu(x)\) does not decompose completely in \(\mathfrak K_\nu\), and so \(F\) is a progressive system.

\emph{Definition 2. Normal well-ordering.} --- Let \(\mathfrak N\) be a normal extension of the well-ordered field \(\mathfrak K_0\); let \(\mathfrak N\) be regularly ordered with respect to \(\mathfrak K_0\), and suppose that all principal functions are normal. Keeping the letters in the same meaning as before, \(j_\nu\) \((0\leq\nu<\sigma)\) is a zero of the irreducible function \(\varphi_\nu(x)\) from \(\mathfrak K_\nu\), and \(\varphi_\nu(x)\) is a factor of the function \(f_\nu(x)\) irreducible in \(\mathfrak K_0\). Since \(\mathfrak K_\nu\) is a well-ordered field, Def. 4 of § 20 assigns a definite order also to the functions inside \(\mathfrak K_\nu\). This therefore also applies to the irreducible factors that \(f_\nu(x)\) has inside \(\mathfrak K_\nu\). We shall now assume that every function \(\varphi_\nu(x)\), unless it is the sole irreducible factor of \(f_\nu(x)\) inside \(\mathfrak K_\nu\), precedes the remaining irreducible factors of \(f_\nu(x)\) inside \(\mathfrak K_\nu\). If this condition is fulfilled, we say: \(\mathfrak N\) \emph{is normally ordered with respect to \(\mathfrak K_0\).} Thus normal well-ordering is a special case of regular well-ordering.

\NFolio{10}{281}\emph{Definition 3. Distinguished zeros of the principal functions belonging to a normal well-ordering.} --- Let \(\mathfrak N\) be a normal and normally ordered extension of the well-ordered field \(\mathfrak K_0\), and let the symbols used so far keep their meanings. Since the principal function \(f_\nu(x)\) is normal with respect to \(\mathfrak K_0\), the field \(\mathfrak K_\nu(j_\nu)\) can be obtained by adjoining to \(\mathfrak K_\nu\) any zero of \(f_\nu(x)\). All these zeros are primitive elements of the field \(\mathfrak K_\nu(j_\nu)\) with respect to \(\mathfrak K_\nu\); their degree is equal to the degree of the principal factor \(\varphi_\nu(x)\), which in any case is greater than 1. In the case of imperfect fields the zeros of \(\varphi_\nu(x)\) need not all be distinct. Suppose therefore that \(\varphi_\nu(x)\) has \(r\) distinct zeros \(j_\nu,j_\nu',\ldots j_\nu^{(r-1)}\) and has degree \(n\); then \(n\geq r\geq1\), \(n>1\). If now \(i_\nu\) is any zero of \(f_\nu(x)\) (in the field \(\mathfrak N\)), then we obtain all elements of the field \(\mathfrak K_\nu(j_\nu)\) by replacing \(x\) by \(i_\nu\) in all integral functions \(g(x)\) from \(\mathfrak K_\nu\) whose degree is smaller than \(n\). Among these functions there are \(r\) which, for \(x=i_\nu\), become zeros of \(\varphi_\nu(x)\). By Def. 4 of § 20 these \(r\) functions have a definite order within \(\mathfrak K_\nu\). If \(\psi(x)\) is the first among them and if \(\psi(i_\nu)=j_\nu\), then we call \(i_\nu\) a \emph{distinguished zero of \(f_\nu(x)\).} (We also use this designation when \(r=1\), which can occur only for imperfect fields.) The following theorem holds:

2. \emph{The principal element \(j_\nu\) is a distinguished zero of \(f_\nu(x)\), and among the zeros of the principal factor \(\varphi_\nu(x)\) there is no other distinguished one.}

Indeed, since the zeros \(j_\nu,j_\nu',\ldots j_\nu^{(r-1)}\) of \(\varphi_\nu(x)\) do not occur in \(\mathfrak K_\nu\), the \(r\) functions from \(\mathfrak K_\nu\) that for \(x=i_\nu\) become these zeros all have degree at least 1. From the fact that the well-ordered field \(\mathfrak K_\nu\) begins with the elements \(0,\varepsilon\), it follows that among all functions from \(\mathfrak K_\nu\) of degree \(\geq1\), the first is \(x\). Thus, if for \(i_\nu\) we choose one of the zeros of \(\varphi_\nu(x)\), then \(x\) is the first function from \(\mathfrak K_\nu\) which for \(x=i_\nu\) becomes a zero of \(\varphi_\nu(x)\). But this zero is equal to \(j_\nu\) if and only if we choose \(i_\nu=j_\nu\), proving the assertion. --- From 2. one further obtains:

3. \emph{In the case \(\varphi_\nu(x)=f_\nu(x)\), hence in particular for \(\nu=0\), \(j_\nu\) is the unique distinguished zero of \(f_\nu(x)\).}

We now prove:

\NFolio{10}{282}4. \emph{Let \(\mathfrak N=\mathfrak K_0(\overline{\mathfrak J})\) be a normal extension of the well-ordered field \(\mathfrak K_0\). Suppose every element \(i_\nu\) of the system \(\overline{\mathfrak J}_\sigma=\overline{\mathfrak J}=\{i_\nu\}\) \((0\leq\nu<\sigma)\) is a zero of a normal function \(f_\nu(x)\) from \(\mathfrak K_0\), and suppose the function system \(F_\sigma=F=\{f_\nu(x)\}\) is progressive (or, what here amounts to the same thing, suppose the system \(\overline{\mathfrak J}\) is progressive). Then the field \(\mathfrak N\) can be normally ordered with respect to \(\mathfrak K_0\) in one and only one way so that \(F\) is the system of principal functions and the elements \(i_\nu\) become distinguished zeros of the corresponding principal functions \(f_\nu(x)\).}

We first show that two distinct normal orderings of the indicated kind cannot exist. Assume that there are two such normal orderings \(\mathfrak N'\) and \(\mathfrak N''\) of the field \(\mathfrak N\). Denote by \(\mathfrak J_\sigma'=\mathfrak J'=\{j_\nu'\}\), \(\{\mathfrak K_\nu'\}\), \(\Phi_\sigma'=\Phi'=\{\varphi_\nu'(x)\}\) the systems of principal elements, principal segments, and principal factors of \(\mathfrak N'\), and by \(\mathfrak J_\sigma''=\mathfrak J''=\{j_\nu''\}\), \(\{\mathfrak K_\nu''\}\), \(\Phi_\sigma''=\Phi''=\{\varphi_\nu''(x)\}\) the corresponding systems for \(\mathfrak N''\). Let \(\overline{\mathfrak J}_\nu\), \(F_\nu\), \(\mathfrak J_\nu'\), \(\mathfrak J_\nu''\), \(\Phi_\nu'\), \(\Phi_\nu''\) denote the initial segments of \(\overline{\mathfrak J}\), \(F\), and so on determined by \(i_\nu\), \(f_\nu(x)\), and so forth. Then \(\mathfrak K_\nu'\) and \(\mathfrak K_\nu''\) are two normal orderings of the same field \(\mathfrak K_0(\overline{\mathfrak J}_\nu)=\mathfrak K_0(\mathfrak J_\nu')=\mathfrak K_0(\mathfrak J_\nu'')\), which is just sufficient for decomposing the system \(F_\nu\). Since \(i_0\) is to be a distinguished element of \(f_0(x)\), it follows by 3. that \(j_0'=i_0=j_0''\). If the equality \(j_\nu'=j_\nu''\) does not hold for every index, take the least one for which \(j_\nu'\neq j_\nu''\). Then \(\mathfrak J_\nu'=\mathfrak J_\nu''\), and since \(\mathfrak J_\nu'\) and \(\mathfrak J_\nu''\) are the systems of principal elements of the fields \(\mathfrak K_\nu'\), \(\mathfrak K_\nu''\) regularly ordered with respect to \(\mathfrak K_0\), we have (also taking order into account) \(\mathfrak K_\nu'=\mathfrak K_\nu''\) (§ 20, 10.). It follows further that \(\varphi_\nu'(x)=\varphi_\nu''(x)\), because \(\varphi_\nu'(x)\) and \(\varphi_\nu''(x)\) are the first irreducible factor of \(f'_\nu(x)\)\Sic{10-12} inside \(\mathfrak K_\nu'=\mathfrak K_\nu''\). If, furthermore, inside \(\mathfrak K_\nu'=\mathfrak K_\nu''\), \(\psi(x)\) is the first function that for \(x=i_\nu\) becomes a zero of \(\varphi_\nu'(x)=\varphi_\nu''(x)\), then, since \(i_\nu\) is to be a distinguished zero of \(f_\nu(x)\), we get \(j_\nu=\psi(i_\nu)=j_\nu''\)\Sic{10-13}, contrary to the assumption \(j_\nu'\neq j_\nu''\). Hence \(\mathfrak J'=\mathfrak J''\), and from § 20, 10. it follows that \(\mathfrak N'=\mathfrak N''\).

It remains to show that a normal ordering of the required kind exists. --- For \(\sigma=1\) we obtain it by ordering \(\mathfrak N\) primitively with respect to \(\mathfrak K_0\), with \(i_0\) as principal element. For \(\sigma>1\) the proof is by induction. If \(\sigma\) is not a limit number, let \(\mathfrak K_{\sigma-1}\) denote the normal ordering of the field \(\mathfrak K_0(\overline{\mathfrak J}_{\sigma-1})\) for which \(F_{\sigma-1}\) is the system of principal functions and every element \(i_\nu\) \((\nu<\sigma-1)\) \NFolio{10}{283}is a distinguished zero of \(f_\nu(x)\). If then, within the well-ordered field \(\mathfrak K_{\sigma-1}\), \(\varphi_{\sigma-1}(x)\) is the first irreducible factor of \(f_{\sigma-1}(x)\), and \(\psi(x)\) is the first function that for \(x=i_{\sigma-1}\) becomes a zero of \(\varphi_{\sigma-1}(x)\), put \(\psi(i_{\sigma-1})=j_{\sigma-1}\) and order \(\mathfrak N\) primitively with respect to \(\mathfrak K_{\sigma-1}\), with \(j_{\sigma-1}\) as principal element. This plainly gives the required normal ordering. --- If \(\sigma\) is a limit number, then for every \(\nu<\sigma\) let \(\mathfrak K_\nu\) be the normal ordering of the field \(\mathfrak K_0(\overline{\mathfrak J}_\nu)\) for which \(F_\nu\) is the system of principal functions, while every element \(i_\mu\) \((\mu<\nu)\) is a distinguished zero of \(f_\mu(x)\). A simple consideration then shows that each field of the sequence \(\{\mathfrak K_\nu\}\) \((0\leq\nu<\sigma)\) is an initial segment of every later one, and that the totality of the elements occurring in these fields yields a well-ordering of \(\mathfrak N\) satisfying all conditions of the problem.

5. \emph{Let \(\mathfrak K_0\) and \(\overline{\mathfrak K}_0\) be similarly isomorphic fields. Let \(\mathfrak N=\mathfrak K_\sigma\) be a normal and normally ordered extension of \(\mathfrak K_0\), and \(\overline{\mathfrak N}=\overline{\mathfrak K}_\sigma\) such an extension of \(\overline{\mathfrak K}_0\). Let \(F=\{f_\nu(x)\}\) and \(\overline F=\{\overline f_\nu(x)\}\) \((0\leq\nu<\sigma)\) be the corresponding systems of principal functions, and suppose that the similarly isomorphic relation \(\pi_0\) between \(\mathfrak K_0\) and \(\overline{\mathfrak K}_0\) assigns the functions \(f_\nu(x)\) and \(\overline f_\nu(x)\) to one another. Then \(\mathfrak N\) and \(\overline{\mathfrak N}\) are similarly isomorphic.}

Proof by induction. If \(\sigma=1\), if \(n\) is the degree of \(f_0(x)\) and \(\overline f_0(x)\), and if \(j_0\), \(\overline j_0\) are the principal elements, then every element of \(\mathfrak N\) or \(\overline{\mathfrak N}\) is obtained by replacing \(x\) by \(j_0\) or \(\overline j_0\) in all functions \(g(x)\) or \(\overline g(x)\) from \(\mathfrak K_0\) or \(\overline{\mathfrak K}_0\) of degree smaller than \(n\). The functions \(g(x)\) in \(\mathfrak K_0\) and the functions \(\overline g(x)\) in \(\overline{\mathfrak K}_0\) have a definite order, and since \(\pi_0\) is a similar relation between \(\mathfrak K_0\) and \(\overline{\mathfrak K}_0\), it follows at once that the relation between the functions from \(\mathfrak K_0\) and \(\overline{\mathfrak K}_0\) induced by \(\pi_0\) is also similar. Further, from § 20, Def. 5, we obtain a similar relation \(\pi_1\) between \(\mathfrak N=\mathfrak K_0(j_0)\) and \(\overline{\mathfrak N}=\overline{\mathfrak K}_0(\overline j_0)\) extending \(\pi_0\), by making the element \(\overline g(\overline j_0)\) of \(\overline{\mathfrak N}\) correspond to the element \(g(j_0)\) of \(\mathfrak N\), where \(\overline g(x)\) denotes the function from \(\overline{\mathfrak K}_0\) corresponding under \(\pi_0\) to \(g(x)\) from \(\mathfrak K_0\). Since \(\pi_0\) is moreover an isomorphism, it follows, as in § 8, 1., that \(\pi_1\) is also an isomorphism. --- If \(\sigma>1\) and if \(\mathfrak K_\nu\), \(\overline{\mathfrak K}_\nu\) \((\nu<\sigma)\) denote the principal segments of \(\mathfrak N\) and \(\overline{\mathfrak N}\), then \(\mathfrak K_\nu\) and \(\overline{\mathfrak K}_\nu\) are normal and normally \NFolio{10}{284}ordered extensions of \(\mathfrak K_0\) and \(\overline{\mathfrak K}_0\) whose principal functions are carried into each other by \(\pi_0\). We may therefore regard it as proved that \(\mathfrak K_\nu\) and \(\overline{\mathfrak K}_\nu\) are similarly isomorphic, i.e. that the unique similar relation \(\pi_\nu\) between \(\mathfrak K_\nu\) and \(\overline{\mathfrak K}_\nu\) is also an isomorphism. If \(\mu<\nu<\sigma\), then \(\mathfrak K_\mu\) and \(\overline{\mathfrak K}_\mu\) are similar initial segments of \(\mathfrak K_\nu\) and \(\overline{\mathfrak K}_\nu\), and hence are mapped similarly onto one another by \(\pi_\nu\) just as by \(\pi_\mu\). Thus \(\pi_\mu\) is a part of \(\pi_\nu\). If \(\sigma\) is a limit number, so that every element of \(\mathfrak N\) or \(\overline{\mathfrak N}\) occurs in some field \(\mathfrak K_\nu\) or \(\overline{\mathfrak K}_\nu\), it follows that the relations \(\pi_\nu\) determine a one-to-one mapping \(\pi_\sigma\) from \(\mathfrak N\) onto \(\overline{\mathfrak N}\). A simple consideration shows that \(\pi_\sigma\) is similar, because each \(\pi_\nu\) is similar; likewise \(\pi_\sigma\) is an isomorphism, because the \(\pi_\nu\) are isomorphisms. --- If \(\sigma\) is not a limit number, then first there is the similarly isomorphic relation \(\pi_{\sigma-1}\) between \(\mathfrak K_{\sigma-1}\) and \(\overline{\mathfrak K}_{\sigma-1}\) extending \(\pi_0\), and it assigns the principal functions \(f_{\sigma-1}(x)\) and \(\overline f_{\sigma-1}(x)\) to one another. Moreover, \(\pi_{\sigma-1}\) transforms the principal factor \(\varphi_{\sigma-1}(x)\), the first factor of \(f_{\sigma-1}(x)\) inside \(\mathfrak K_{\sigma-1}\), into the first factor of \(\overline f_{\sigma-1}(x)\) inside \(\overline{\mathfrak K}_{\sigma-1}\), namely \(\overline\varphi_{\sigma-1}(x)\). The fields \(\mathfrak N\) and \(\overline{\mathfrak N}\) are normal and normally ordered extensions of \(\mathfrak K_{\sigma-1}\) and \(\overline{\mathfrak K}_{\sigma-1}\) with only one principal function, \(\varphi_{\sigma-1}(x)\) and \(\overline\varphi_{\sigma-1}(x)\) respectively. Since \(\mathfrak K_{\sigma-1}\) and \(\overline{\mathfrak K}_{\sigma-1}\) are mapped similarly and isomorphically by \(\pi_{\sigma-1}\) and \(\pi_{\sigma-1}\) also carries the principal functions into one another, the existence of the similarly isomorphic relation between \(\mathfrak N\) and \(\overline{\mathfrak N}\) follows as in the case \(\sigma=1\).

Letting in Theorem 5 \(\mathfrak K_0\) and \(\overline{\mathfrak K}_0\) coincide as one and the same well-ordered field, we obtain:

6. \emph{If \(\mathfrak N\) and \(\overline{\mathfrak N}\) are normal and normally ordered extensions of the well-ordered field \(\mathfrak K_0\) and the same system \(\{f_\nu(x)\}\) of principal functions belongs to both, then \(\mathfrak N\) and \(\overline{\mathfrak N}\) are similarly isomorphic.}

7. \emph{If \(\mathfrak K_0\) is a well-ordered field and \(F=F_\sigma=\{f_\nu(x)\}\) \((0\leq\nu<\sigma)\) is a progressive system of normal functions from \(\mathfrak K_0\), then there exist normal and normally ordered extensions of \(\mathfrak K_0\) with \(F\) as their system of principal functions.}

Proof by induction. In the case \(\sigma=1\), by § 8, 1. we can determine an extension \(\mathfrak N\) that is just sufficient for the decomposition of \(f_0(x)\). It is normal; and since \(f_0(x)\) is normal, we \NFolio{10}{285}have \(\mathfrak N=\mathfrak K_0(j_0)\) if \(j_0\) is any zero of \(f_0(x)\) in \(\mathfrak N\). If we order \(\mathfrak N\) primitively with respect to \(\mathfrak K_0\) so that \(j_0\) is principal element, then it is immediately clear that \(\mathfrak N\) satisfies the conditions of the theorem. --- If \(\sigma>1\) and is not a limit number, let \(\mathfrak K_{\sigma-1}\) be a normal and normally ordered extension of \(\mathfrak K_0\) with principal-function system \(F_{\sigma-1}=\{f_\nu(x)\}\) \((0\leq\nu<\sigma-1)\). Among the irreducible factors that the normal function \(f_{\sigma-1}(x)\) has in the well-ordered field \(\mathfrak K_{\sigma-1}\), let \(\varphi_{\sigma-1}(x)\) be the first. Its degree must be greater than 1, because \(\mathfrak K_{\sigma-1}\) is just sufficient for the decomposition of \(F_{\sigma-1}\) (Theorem 1) and the normal-function system \(F\) is progressive. If one extends \(\mathfrak K_{\sigma-1}\) by adjoining a zero \(j_{\sigma-1}\) of \(\varphi_{\sigma-1}(x)\) to a field \(\mathfrak N\) and orders this field primitively with respect to \(\mathfrak K_{\sigma-1}\) with \(j_{\sigma-1}\) as principal element, then \(\mathfrak N\) plainly satisfies the conditions of Theorem 7. --- If \(\sigma\) is a limit number, let \(\mathfrak K_\nu'\) \((0<\nu<\sigma)\) be a normal and normally ordered extension of \(\mathfrak K_0\) with principal-function system \(F_\nu=\{f_\lambda(x)\}\) \((0\leq\lambda<\nu)\). If \(\mu<\nu\), then \(\mathfrak K_\nu'\) has a principal segment that is normal and normally ordered with respect to \(\mathfrak K_0\) and has principal-function system \(F_\mu\). By 6. this initial segment must be similarly isomorphic to \(\mathfrak K_\mu'\). Thus we obtain: \emph{Of the fields of the sequence \(\mathfrak K_0,\{\mathfrak K_\nu'\}\) \((0<\nu<\sigma)\), each is similarly isomorphic to an initial segment of every later one.} Hence (§ 20, 4.) there is a well-ordered field \(\overline{\mathfrak N}\) such that \(\mathfrak K_0\) is similarly isomorphic to an initial segment \(\overline{\mathfrak K}_0\), each field \(\mathfrak K_\nu'\) \((0<\nu<\sigma)\) is similarly isomorphic to an initial segment \(\overline{\mathfrak K}_\nu\) of \(\overline{\mathfrak N}\), and every element of \(\overline{\mathfrak N}\) occurs in some such initial segment \(\overline{\mathfrak K}_\nu\). Since a similarly isomorphic relation exists between \(\mathfrak K_0\) and \(\overline{\mathfrak K}_0\), it follows that one obtains a field \(\mathfrak N\) similarly isomorphic to \(\overline{\mathfrak N}\), and at the same time an extension field of \(\mathfrak K_0\), by replacing the initial segment \(\overline{\mathfrak K}_0\) of \(\overline{\mathfrak N}\) by the well-ordered system \(\mathfrak K_0\) and requiring that every composition equation \((a+b=c,\ a\cdot b=d)\) in \(\overline{\mathfrak N}\) become a composition equation in \(\mathfrak N\), whenever the elements of \(\overline{\mathfrak K}_0\) that may occur in it are substituted by the corresponding elements of \(\mathfrak K_0\). By this substitution each initial segment \(\overline{\mathfrak K}_\nu\) of \(\overline{\mathfrak N}\) passes into an initial segment \(\mathfrak K_\nu\) of \(\mathfrak N\) similarly isomorphic to it, and hence also to \(\mathfrak K_\nu'\), and every element of \(\mathfrak N\) occurs in such initial segments \(\mathfrak K_\nu\). Through the similarly isomorphic relation \(\pi_\nu\) between \(\mathfrak K_\nu'\) and \(\mathfrak K_\nu\), all order relations and equations of one field are carried into correct order relations \NFolio{10}{286}and equations of the other. Since \(\pi_\nu\) does not alter the elements of \(\mathfrak K_0\), nor therefore the functions of the system \(F\), \(\mathfrak K_\nu\), like \(\mathfrak K_\nu'\), is a normal and normally ordered extension of \(\mathfrak K_0\) with \(F_\nu\) as principal-function system. From the fact that the field \(\mathfrak N\) is composed of the elements of the field sequence \(\{\mathfrak K_\nu\}\), and that each field of this sequence is an initial segment of every later one and an initial segment of \(\mathfrak N\), it is immediately clear that \(\mathfrak N\) itself is normally ordered with respect to \(\mathfrak K_0\), and that \(F\) is the corresponding system of principal functions.

From what has gone before one easily obtains the fundamental theorem:

8. \emph{If \(\mathfrak K_0\) is an arbitrary field and \(S\) is an arbitrary system of integral functions in \(\mathfrak K_0\), then there is one, and essentially only one, extension of \(\mathfrak K_0\) which is just large enough to decompose all functions of the system \(S\) into linear factors.}

Proof: For the question considered here, the system \(S\) may be replaced by any equivalent system (§ 18, 3.); hence it may be assumed that \(S\) contains only normal functions (§ 18, 6.). Moreover we may regard \(S\) as well-ordered and, if it is not progressive, replace it by an equivalent progressive subsystem (§ 20, 1.). Thus from the outset we may assume that a progressive system of normal functions \(F=\{f_\nu(x)\}\) is given. It is further permissible to suppose that the field \(\mathfrak K_0\) is well-ordered. But then by 7. there is a normal and normally ordered extension \(\mathfrak N\) of \(\mathfrak K_0\) with \(F\) as principal-function system, and by 1. this extension is just sufficient for the complete decomposition of \(F\). --- Now suppose that there is a second extension \(\overline{\mathfrak N}\) of \(\mathfrak K_0\) which is just sufficient for the complete decomposition of \(F\). We must prove the equivalence of the extensions \(\mathfrak N\) and \(\overline{\mathfrak N}\). \emph{For this purpose we use the principle of choice.} Namely, from the zeros that each of the functions \(f_\nu(x)\) has in \(\overline{\mathfrak N}\) we select one, so that we obtain a system \(\overline{\mathfrak J}=\{i_\nu\}\) where \(i_\nu\) is a zero of \(f_\nu(x)\). Since these are normal functions, \(\overline{\mathfrak N}=\mathfrak K_0(\overline{\mathfrak J})\). By 4. \(\overline{\mathfrak N}\) can be normally ordered with respect to \(\mathfrak K_0\) so that \(F\) becomes the system of principal functions (and so that the elements \(i_\nu\) become distinguished \NFolio{10}{287}zeros of the principal functions. This latter point is now of no further importance, but without it Theorem 4 could not have been proved). Thus \(\mathfrak N\) and \(\overline{\mathfrak N}\) are normal and normally ordered extensions of \(\mathfrak K_0\) with the same system of principal functions, and there exists between them a similarly isomorphic relation \(\pi\) (Theorem 6). Since under this relation every element of the common initial segment \(\mathfrak K_0\) is assigned to itself, the extensions \(\mathfrak N\) and \(\overline{\mathfrak N}\) are equivalent.

By specialization, 8. further gives:

9. \emph{Every field can be extended algebraically to an algebraically closed field, and essentially in only one way. --- In this way to every arbitrary field type there corresponds a definite closed one.}

Indeed, if by \(S\) we understand the system of \emph{all} integral functions from \(\mathfrak K_0\), then an extension field of \(\mathfrak K_0\) is algebraically closed and algebraic with respect to \(\mathfrak K_0\) if and only if it is just sufficient for the decomposition of \(S\). Hence the first part of 9. follows from 8. --- Let any field type be given; let \(\mathfrak K_0\) and \(\mathfrak K_0'\) be two fields of this type, and let \(\mathfrak L\) and \(\mathfrak L'\) be algebraic and algebraically closed extensions of \(\mathfrak K_0\) and \(\mathfrak K_0'\). We must show that \(\mathfrak L\) and \(\mathfrak L'\) are of the same type. To this end introduce a system \(\mathfrak S\) of new elements, which we put in one-to-one correspondence with the elements of \(\mathfrak L'\) that do not belong to \(\mathfrak K_0'\). This assignment, together with an isomorphism \(\pi_0\) between \(\mathfrak K_0\) and \(\mathfrak K_0'\), gives a mapping \(\pi_1\) between \(\mathfrak L'\) and \(\overline{\mathfrak L}=\mathfrak K_0+\mathfrak S\). If we require that under \(\pi_1\) every composition equation \(a'+b'=c'\), \(a'\cdot b'=d'\) from \(\mathfrak L'\), even when \(a'\) and \(b'\) do not both belong to \(\mathfrak K_0'\), shall pass into a composition equation in \(\overline{\mathfrak L}\), then \(\overline{\mathfrak L}\) becomes a field isomorphic to \(\mathfrak L'\), hence algebraically closed, and is an algebraic extension of \(\mathfrak K_0\). Therefore, by the first part of 9. already proved, \(\mathfrak L\) and \(\overline{\mathfrak L}\) are equivalent extensions of \(\mathfrak K_0\), and we have an isomorphic relation \(\overline\pi_1\) between \(\mathfrak L\) and \(\overline{\mathfrak L}\) that leaves the elements of \(\mathfrak K_0\) unchanged. The desired isomorphic relation between \(\mathfrak L\) and \(\mathfrak L'\) is obtained from \(\overline\pi_1\) and \(\pi_1\). It is an extension of the isomorphism \(\pi_0\) existing between \(\mathfrak K_0\) and \(\mathfrak K_0'\).

\section*{§ 22. Transcendental extensions. Algebraic dependence among elements of an extension field.}

\NFolio{10}{288}\emph{Every non-algebraic extension of a field will be called transcendental.} --- In the following investigations, which are meant to lead us to a clear division of all fields, we fix a field \(\mathfrak K\) and refer to it expressions such as ``extension field,'' ``transcendental,'' and so on, unless something else is expressly stated. If \(\mathfrak S\) is a system of elements of an extension field \(\mathfrak L\), and \(a\) is an element of \(\mathfrak L\), we call \(a\) \emph{\Example{5}algebraically dependent on \(\mathfrak S\)} (\emph{with respect to \(\mathfrak K\)}) if \(a\) is algebraic with respect to the field \(\mathfrak K(\mathfrak S)\). We call a system of elements \(\mathfrak S'\) algebraically dependent on \(\mathfrak S\) if every element of \(\mathfrak S'\) is algebraically dependent on \(\mathfrak S\).

1. \emph{If the element \(a\) is algebraically dependent on the system \(\mathfrak S\), then there is a finite subsystem \(\mathfrak S'\) of \(\mathfrak S\) on which \(a\) is algebraically dependent.}

For our assumption implies that \(a\) is a zero of an integral function \(\varphi(x)\) of the field \(\mathfrak K(\mathfrak S)\). Since \(\varphi(x)\) has only finitely many coefficients, there is a finite subsystem \(\mathfrak S'\) of \(\mathfrak S\) such that these coefficients already occur in \(\mathfrak K(\mathfrak S')\). Then \(a\) is algebraically dependent on \(\mathfrak S'\).

2. \emph{If \(\mathfrak S_3\) is algebraically dependent on \(\mathfrak S_2\), and \(\mathfrak S_2\) on \(\mathfrak S_1\), then \(\mathfrak S_3\) is algebraically dependent on \(\mathfrak S_1\).}

Indeed, put \(\mathfrak K(\mathfrak S_1)=\mathfrak K_1\), \(\mathfrak K(\mathfrak S_2)=\mathfrak K_2\). It follows from our assumption that \(\mathfrak K_1(\mathfrak S_2)\) is algebraic with respect to \(\mathfrak K_1\), and \(\mathfrak K_2(\mathfrak S_3)\) is algebraic with respect to \(\mathfrak K_2\) (§ 7, 7.). Since \(\mathfrak K_2\) is a subfield of \(\mathfrak K_1(\mathfrak S_2)\), the elements of \(\mathfrak K_2(\mathfrak S_3)\) are algebraic with respect to \(\mathfrak K_1(\mathfrak S_2)\), hence also with respect to \(\mathfrak K_1=\mathfrak K(\mathfrak S_1)\) (§ 7, 9.). Therefore the elements of \(\mathfrak S_3\) are algebraic with respect to \(\mathfrak K(\mathfrak S_1)\), which was to be proved.

Accordingly, if we call two systems \(\mathfrak S_1,\mathfrak S_2\) \emph{algebraically equivalent} (\emph{with respect to \(\mathfrak K\)}), or simply \emph{equivalent}, when each is algebraically dependent on the other, then any two systems equivalent to a third are equivalent to each other, and so on.

We call a system \(\mathfrak S\) of elements of an extension field \emph{algebraically reducible} (\emph{with respect to \(\mathfrak K\)}), or simply \emph{reducible}, if it is equivalent to a proper part of itself or consists of a single element algebraic with \NFolio{10}{289}respect to \(\mathfrak K\); otherwise we call \(\mathfrak S\) (\emph{algebraically}) \emph{irreducible}. It is immediately clear from this definition that in a reducible system containing more than one element, at least \emph{one} element occurs which is algebraically dependent on the system of the remaining elements. In conjunction with 1. this gives at once:

3. \emph{Every subsystem of an \Example{41}irreducible system is irreducible.}

4. \emph{Every reducible system contains a finite reducible subsystem.}

\emph{Purely transcendental extensions.} --- We call an extension of a field \emph{purely transcendental} if it can be obtained by adjoining an irreducible system \(\mathfrak S\). If \(\mathfrak S\) consists of only finitely many elements \(x_1,x_2,\ldots x_n\), then we have an extension of the kind considered at the end of § 5: the field \(\mathfrak K(\mathfrak S)\) consists of the rational functions of the transcendentals, or indeterminates, \(x_1,x_2,\ldots x_n\) with coefficients in \(\mathfrak K\). If the system \(\mathfrak S\) is infinite, then \(\mathfrak K(\mathfrak S)\) consists of the elements of all fields \(\mathfrak K(\mathfrak S')\), where \(\mathfrak S'\) denotes any finite subsystem of \(\mathfrak S\). The most general purely transcendental extension is therefore obtained by introducing an arbitrary system \(\mathfrak S\) of infinitely many ``indeterminates.'' Each finite subsystem \(\mathfrak S'\) of \(\mathfrak S\) then gives an extension \(\mathfrak K(\mathfrak S')\) of the kind previously considered, and the totality of all fields \(\mathfrak K(\mathfrak S')\) constitutes a field (§ 2, 2.) which arises from \(\mathfrak K\) by adjoining the irreducible system \(\mathfrak S\). --- Suppose now we have two extensions \(\mathfrak K(\mathfrak S_1)\), \(\mathfrak K(\mathfrak S_2)\), where \(\mathfrak S_1\) and \(\mathfrak S_2\) are irreducible systems and the finite or infinite number of their elements (cardinal number, \Example{52}power) is the same; that is, suppose a one-to-one relation \(\varphi\) can be established between their elements. Then there is a definite isomorphism \(\pi\) between \(\mathfrak K(\mathfrak S_1)\) and \(\mathfrak K(\mathfrak S_2)\) under which every element of \(\mathfrak K\) corresponds to itself and the elements of \(\mathfrak S_1\) and \(\mathfrak S_2\) correspond in the same way as under \(\varphi\). This was shown in § 5 for finite systems, and in the infinite case follows at once from the same result by a simple consideration. Thus:

5. \emph{Two purely transcendental extensions \(\mathfrak K(\mathfrak S_1)\), \(\mathfrak K(\mathfrak S_2)\) of a field \(\mathfrak K\), in which the irreducible systems \(\mathfrak S_1\), \(\mathfrak S_2\) contain equally many elements, are equivalent.}

6. \emph{If an irreducible system \(\mathfrak S\) becomes reducible upon adding an element \(a\), then \(a\) is algebraically dependent on \(\mathfrak S\).}

\NFolio{10}{290}For the reducible system \(\mathfrak S+a\) contains a finite reducible system \(\mathfrak T\). The element \(a\) must occur in \(\mathfrak T\), since otherwise \(\mathfrak T\) would be a part of \(\mathfrak S\) and hence irreducible. Let \(\mathfrak T=\mathfrak T'+a\), and suppose \(\mathfrak T'\) consists of the elements \(x_1,x_2,\ldots x_n\). Since \(\mathfrak T'\) is irreducible, every field in the sequence
\[ \mathfrak K, \quad \mathfrak K_1=\mathfrak K(x_1), \quad \mathfrak K_2=\mathfrak K_1(x_2), \quad \ldots \quad \mathfrak K_n=\mathfrak K_{n-1}(x_n)=\mathfrak K(\mathfrak T') \]
is transcendental with respect to the preceding one. If \(\mathfrak K_n(a)\) were also transcendental with respect to \(\mathfrak K_n\), then (§ 5, 9.) every element of \(\mathfrak T\) would be algebraically independent of the system of the remaining elements, so that \(\mathfrak T\) would be irreducible. Since this is not the case, \(a\) is algebraic with respect to \(\mathfrak K_n=\mathfrak K(\mathfrak T')\), hence algebraically dependent on \(\mathfrak T'\) and therefore also on \(\mathfrak S\).

7. \emph{Let \(\mathfrak S\) be an irreducible system (with respect to \(\mathfrak K\)), and let \(a\) be transcendental with respect to \(\mathfrak K\) but algebraically dependent on \(\mathfrak S\). Then \(\mathfrak S\) contains a definite finite subsystem \(\mathfrak T\) with the following properties: \(a\) is algebraically dependent on \(\mathfrak T\); every subsystem of \(\mathfrak S\) on which \(a\) is algebraically dependent contains \(\mathfrak T\); if any element of \(\mathfrak T\) is replaced by \(a\), then \(\mathfrak S\) passes into an equivalent irreducible system; none of the other elements of \(\mathfrak S\) has this property.}

Proof: Let \(\mathfrak S'\) denote any subsystem of \(\mathfrak S\) on which \(a\) is algebraically dependent (not excluding \(\mathfrak S\) itself). Then \(\mathfrak S'\) has finite subsystems on which \(a\) is algebraically dependent. Let \(\mathfrak T\) be such a subsystem with as few elements as possible. Let its elements be \(\alpha_1,\alpha_2,\ldots \alpha_m\), and let \(\mathfrak T_i\) \((i=1,\ldots m)\) denote the system that remains after omitting \(\alpha_i\) from \(\mathfrak T\) (in the case \(m=1\), the empty system). Since \(a\) is algebraically dependent on \(\mathfrak T\) and algebraically independent of each of the systems \(\mathfrak T_i\), the system \(\mathfrak T+a\) is reducible, whereas the systems \(\mathfrak T_i+a\) are irreducible (Theorem 6). This remains true in the case \(m=1\), because \(a\) is transcendental with respect to \(\mathfrak K\). Since the irreducible system \(\mathfrak T_i+a\) passes into the reducible system \(\mathfrak T+a\) by adjoining \(\alpha_i\), the element \(\alpha_i\) is algebraically dependent on \(\mathfrak T_i+a\), and the systems \(\mathfrak T_i+a\) and \(\mathfrak T+a\) are equivalent. Likewise \(\mathfrak T\) and \(\mathfrak T+a\) are equivalent. Thus we see: \emph{The \(m+1\) systems \(\mathfrak T_i+a\), \(\mathfrak T\) are equivalent to \(\mathfrak T+a\), and therefore also to one another.}

We now show that every subsystem \(\mathfrak S''\) of \(\mathfrak S\) on which \(a\) is algebraically dependent must contain the system \(\mathfrak T\). To this end let \(\mathfrak U\) be a finite \NFolio{10}{291}subsystem of \(\mathfrak S''\) with as few elements as possible among those on which \(a\) is algebraically dependent, and prove that \(\mathfrak U\) and \(\mathfrak T\) are identical. Suppose \(\mathfrak U\) consists of the elements \(\beta_1,\ldots \beta_n\), and let \(\mathfrak U_i\) \((i=1,\ldots n)\) be the system left after omitting \(\beta_i\) from \(\mathfrak U\). Then the systems \(\mathfrak U_i+a\) and \(\mathfrak U\) are irreducible and are equivalent to one another and to the reducible system \(\mathfrak U+a\). --- Because \(\mathfrak T\) and \(\mathfrak U\) are smallest systems on which \(a\) is algebraically dependent, neither of them can be a proper part of the other. If they were different, we could therefore assume that \(\alpha_1\) is not in \(\mathfrak U\) and \(\beta_1\) is not in \(\mathfrak T\). Let \(\mathfrak V\) be the subsystem of \(\mathfrak S\) containing all elements of \(\mathfrak T\) and all elements of \(\mathfrak U\), and no other elements. Since \(\mathfrak T_1+a\) is equivalent to the system \(\mathfrak T\) contained in \(\mathfrak V\), one obtains from \(\mathfrak V\) a system \(\mathfrak V'\) equivalent to \(\mathfrak V\) by replacing \(\alpha_1\) by \(a\). The system \(\mathfrak V'\) contains \(\mathfrak U+a\), and since this is equivalent to \(\mathfrak U\), one obtains a system \(\mathfrak V''\) equivalent to \(\mathfrak V'\) by omitting the element \(a\) from \(\mathfrak V'\). Thus \(\mathfrak V\) would be equivalent to a proper part \(\mathfrak V''\) of itself, hence reducible. But this is impossible, because \(\mathfrak V\) is a part of the irreducible system \(\mathfrak S\).

\emph{Thus \(\mathfrak T\) must indeed be contained in every subsystem of \(\mathfrak S\) on which \(a\) is algebraically dependent.} Therefore, if \(\mathfrak S_i\) \((i=1,\ldots m)\) denotes the system left after omitting \(\alpha_i\) from \(\mathfrak S\), then \(a\) is algebraically independent of the irreducible system \(\mathfrak S_i\), so that \(\mathfrak S_i+a\) is likewise irreducible. But \(\mathfrak S_i+a\) arises from \(\mathfrak S\) by replacing \(\alpha_i\) by \(a\), or, what is the same thing, by replacing \(\mathfrak T=\mathfrak T_i+\alpha_i\) by the equivalent system \(\mathfrak T_i+a\). Hence \(\mathfrak S\) and \(\mathfrak S_i+a\) are equivalent systems. Thus: \emph{One obtains an irreducible system equivalent to \(\mathfrak S\) by replacing one of the elements of \(\mathfrak T\) by \(a\).} --- On the other hand, if \(\gamma\) is an element of \(\mathfrak S\) not occurring in \(\mathfrak T\), and if \(\mathfrak S'\) remains after omitting it, then \(\mathfrak S'\) contains \(\mathfrak T\); hence \(a\) is algebraically dependent on \(\mathfrak S'\), and the system \(\mathfrak S'+a\) arising from \(\mathfrak S\) by replacing \(\gamma\) by \(a\) is reducible. It is equivalent to \(\mathfrak S'\), and since \(\mathfrak S'\), as a proper part of the irreducible system \(\mathfrak S\), cannot be equivalent to \(\mathfrak S\), neither can \(\mathfrak S'+a\) be equivalent to \(\mathfrak S\). This completes the proof of 7. in all parts.

8. \emph{Let \(\mathfrak U\) and \(\mathfrak V\) be finite irreducible systems of \(m\) and \(n\) elements, respectively; suppose \(n\leq m\) and that \(\mathfrak V\) is algebraically dependent on \(\mathfrak U\). Then, in \NFolio{10}{292}the case \(m=n\), the systems \(\mathfrak U\) and \(\mathfrak V\) are equivalent; in the case \(n<m\), \(\mathfrak U\) is equivalent to an irreducible system consisting of \(\mathfrak V\) and \(m-n\) elements from \(\mathfrak U\).}

Let \(u_1,\ldots u_m\) be the elements of \(\mathfrak U\), and \(v_1,\ldots v_n\) those of \(\mathfrak V\). Since \(v_1\) is transcendental with respect to \(\mathfrak K\) and algebraically dependent on \(\mathfrak U\), Theorem 7 gives at least one element of \(\mathfrak U\) such that replacing it by \(v_1\) changes \(\mathfrak U\) into an equivalent irreducible system. This proves the assertion for \(n=1\). For \(n>1\) the proof is by complete induction. Let \(\mathfrak V'\) be the system consisting of \(v_1,\ldots v_{n-1}\). Since it is irreducible and algebraically dependent on \(\mathfrak U\), we may regard it as proved that \(\mathfrak U\) is equivalent to an irreducible system \(\mathfrak U'\) consisting of \(\mathfrak V'\) and \(m-n+1\) elements from \(\mathfrak U\). The element \(v_n\) is algebraically dependent on \(\mathfrak U'\), but not on \(\mathfrak V'\). Hence, if \(\mathfrak T\) is the smallest subsystem of \(\mathfrak U'\) on which \(v_n\) is algebraically dependent, then \(\mathfrak T\) contains at least one of the \(m-n+1\) elements from \(\mathfrak U\). Replacing such an element by \(v_n\) turns \(\mathfrak U'\) into an irreducible system equivalent to \(\mathfrak U\), consisting of \(\mathfrak V\) and \(m-n\) elements of \(\mathfrak U\). In the case \(m=n\), therefore, \(\mathfrak U\) and \(\mathfrak V\) are equivalent.

We also see from this that an irreducible system \(\mathfrak V\) algebraically dependent on \(\mathfrak U\) cannot contain more than \(m\) elements. Otherwise a proper part \(\mathfrak V'\) of \(\mathfrak V\) consisting of \(m\) elements would, by what has just been proved, be equivalent to \(\mathfrak U\). Then \(\mathfrak V\) would be algebraically dependent on \(\mathfrak V'\), hence reducible. Thus:

9. \emph{An irreducible system \(\mathfrak V\) algebraically dependent on a finite system \(\mathfrak U\) cannot contain more elements than that system; in the case of equal numbers of elements the two systems are equivalent.}

\section*{§ 23. The transcendence degree and the division of fields into classes.}

In the following considerations, in which as before we refer to a ground field \(\mathfrak K\), the well-ordering theorem again enters into use.

1. \emph{Every system \(\mathfrak S\) whose elements are not all algebraic with respect to \(\mathfrak K\) is equivalent to an irreducible subsystem.}

\NFolio{10}{293}Proof: If \(\mathfrak S\) contains algebraic elements, then after omitting them a system equivalent to \(\mathfrak S\) remains, and we may continue with it. We may therefore assume from the outset that every element of \(\mathfrak S\) is transcendental with respect to \(\mathfrak K\). If first \(\mathfrak S\) is finite, and \(\mathfrak T\) is an equivalent subsystem of \(\mathfrak S\) with as few elements as possible, then \(\mathfrak T\) is plainly irreducible. --- If the system \(\mathfrak S\) is infinite, we think of it as well-ordered --- \(\mathfrak S=\{a_\nu\}\) --- and denote by \(\mathfrak S_\nu\) the initial segment of \(\mathfrak S\) determined by \(a_\nu\). We omit from \(\mathfrak S\) every element \(a_\nu\) \((\nu>0)\) which is algebraically dependent on its associated initial segment \(\mathfrak S_\nu\). There remains a system \(\mathfrak S'\) which is irreducible and equivalent to \(\mathfrak S\). First, \(a_0\), since it belongs to \(\mathfrak S'\), is algebraically dependent on \(\mathfrak S'\). Suppose further that it has already been proved that the elements of the initial segment \(\mathfrak S_\nu\) are algebraically dependent on \(\mathfrak S'\). Then the same is true of \(a_\nu\), because \(a_\nu\) either is algebraically dependent on \(\mathfrak S_\nu\) or belongs to \(\mathfrak S'\). This gives the equivalence of \(\mathfrak S\) and \(\mathfrak S'\). If \(\mathfrak S'\) were reducible, and if \(\mathfrak T\) were a finite reducible subsystem of \(\mathfrak S'\) with as few elements as possible, and \(a_\nu\) the last element of \(\mathfrak T\), then, since \(a_\nu\) is transcendental with respect to \(\mathfrak K\), it could not be the sole element of \(\mathfrak T\); and the system \(\mathfrak T'\) which remains after omitting \(a_\nu\) from \(\mathfrak T\), being part of \(\mathfrak S_\nu\), would be irreducible. Hence (§ 22, 6.) \(a_\nu\) would be algebraically dependent on \(\mathfrak T'\), and therefore on \(\mathfrak S_\nu\). But then \(a_\nu\) would not belong to \(\mathfrak S'\), and we would obtain a contradiction. Thus \(\mathfrak S'\) is irreducible, and Theorem 1 is proved.

Now let \(\mathfrak L=\mathfrak K(\mathfrak S)\) denote an arbitrary transcendental extension of \(\mathfrak K\). Then \(\mathfrak S\) is equivalent to an irreducible system \(\mathfrak S'\); hence the elements of \(\mathfrak S\) are algebraic with respect to \(\mathfrak K(\mathfrak S')\). Thus \(\mathfrak K(\mathfrak S)\) is an algebraic extension of \(\mathfrak K(\mathfrak S')\), while \(\mathfrak K(\mathfrak S')\) is a purely transcendental extension of \(\mathfrak K\), and we obtain the theorem:

2. \emph{Every transcendental extension of a field can be decomposed into a purely transcendental extension followed by an algebraic extension.}

Of course such a decomposition can be made in infinitely many ways. Suppose that \(\mathfrak S_1\) and \(\mathfrak S_2\) are two irreducible systems in \(\mathfrak L\), on which all elements of \(\mathfrak L\) are algebraically dependent. Then \(\mathfrak S_1\) and \(\mathfrak S_2\) are equivalent. If one of these systems is finite, it was shown above that the other is also finite and contains the same number of elements (§ 22, 9.). We shall show that in the case of infinite systems \NFolio{10}{294}as well the cardinal numbers agree, and hence (§ 22, 5.) that \(\mathfrak K(\mathfrak S_1)\) and \(\mathfrak K(\mathfrak S_2)\) are equivalent extensions of \(\mathfrak K\). For this purpose we first introduce some notation.

Let \(\{c_\mu\}\) \((0\leq\mu<\tau)\) be a well-ordered sequence of elements of an extension field, let \(\tau\) be a limit number, and suppose that from a certain \(\mu\) onward all elements \(c_\mu\) are equal, say equal to \(a\). We then say: \emph{the sequence has a limit, and this is equal to \(a\);} in symbols
\[ \lim_{\mu=\tau} c_\mu=a. \]
--- Suppose there is a well-ordered double sequence: \(\{c_{\mu\nu}\}\) \((0\leq\mu<\tau,\ 0\leq\nu<\sigma)\), which we think of as ordered in rows and columns, and let the rows be denoted by \(\mathfrak W_\mu\), so that \(\mathfrak W_\mu=\{c_{\mu\nu}\}\) \((0\leq\nu<\sigma)\). If \(\tau\) is a limit number and every column has a limit
\[ \lim_{\mu=\tau}c_{\mu\nu}=c'_{\nu}\qquad(0\leq\nu<\sigma), \]
then we say: \emph{the sequence \(\{\mathfrak W_\mu\}\) has the limit \(\mathfrak W'=\{c'_{\nu}\}\).}

Let \(\mathfrak U\) and \(\mathfrak V=\{v_\mu\}\) \((0\leq\mu<\tau)\) be two irreducible systems, well-ordered in arbitrary ways; suppose that \(\mathfrak V\) is algebraically dependent on \(\mathfrak U\). Let \(v_\mu\) be an arbitrary element of \(\mathfrak V\), and let \(\mathfrak V_\mu\) denote the initial segment of \(\mathfrak V\) determined by \(v_\mu\). \(\mathfrak U\) contains (§ 22, 7.) a definite least subsystem \(\mathfrak T\) on which \(v_\mu\) is algebraically dependent. The system \(\mathfrak T\) may well contain elements that occur in \(\mathfrak V_\mu\), but it certainly also contains elements that do not occur in \(\mathfrak V_\mu\). If we replace the last of these by \(v_\mu\), then \(\mathfrak U\) is transformed into an irreducible system, equivalent to \(\mathfrak U\), with the same ordinal number. \emph{For this system, completely determined by \(\mathfrak U\), \(\mathfrak V\), and \(\mu\), we introduce the symbol \(\vartheta_\mu(\mathfrak U,\mathfrak V)\).}

Now let \(\mathfrak U=\{u_\nu\}\) \((0\leq\nu<\sigma)\) and \(\mathfrak V=\{v_\mu\}\) \((0\leq\mu<\tau)\) be irreducible well-ordered systems, and suppose that \(\mathfrak V\) is algebraically dependent on \(\mathfrak U\). Suppose further that there is a double sequence \(\{c_{\mu\nu}\}\) \((0\leq\mu\leq\tau,\ 0\leq\nu<\sigma)\)\footnote{Note here the equality sign before \(\tau\).}, whose rows we denote by \(\mathfrak W_\mu\). We shall assume the following relations:

\NFolio{10}{295}1) Each row \(\mathfrak W_\mu=\{c_{\mu\nu}\}\) \((0\leq\nu<\sigma)\) is an irreducible system and is equivalent to \(\mathfrak U\), so that \(\mathfrak V\) is algebraically dependent on every system \(\mathfrak W_\mu\).

2) \(\mathfrak W_0=\mathfrak U\), hence \(c_{0\nu}=u_\nu\) \((0\leq\nu<\sigma)\).

3) If \(0<\mu\leq\tau\) and \(\mu\) is not a limit number, then \(\mathfrak W_\mu=\vartheta_{\mu-1}(\mathfrak W_{\mu-1},\mathfrak V)\).

4) If \(0<\mu\leq\tau\) and \(\mu\) is a limit number, then the sequence \(\{\mathfrak W_\lambda\}\) \((0\leq\lambda<\mu)\) has a limit, and this limit is \(\mathfrak W_\mu\).

When these conditions are fulfilled, we say: \emph{the system sequence \(\{\mathfrak W_\mu\}\)} \((0\leq\mu\leq\tau)\) --- or also: \emph{the double sequence \(\{c_{\mu\nu}\}\)} --- \emph{belongs to the system pair \(\mathfrak U,\mathfrak V\).} This manner of speaking therefore always presupposes that \(\mathfrak U\) and \(\mathfrak V\) are well-ordered irreducible systems and that \(\mathfrak V\) is algebraically dependent on \(\mathfrak U\).

The conditions 1) through 4) determine every row by the preceding rows; and since \(\mathfrak W_0=\mathfrak U\) is to hold, we first obtain:

a) \emph{To a system pair \(\mathfrak U,\mathfrak V\) there can belong at most one system sequence.} Moreover our conditions immediately give:

b) If the system sequence \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\tau)\) belongs to the system pair \(\mathfrak U,\mathfrak V\), and if \(0<\rho<\tau\), while \(\mathfrak V_\rho\) is the initial segment of \(\mathfrak V\) determined by \(v_\rho\), then the system sequence \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\rho)\) belongs to the system pair \(\mathfrak U,\mathfrak V_\rho\).

Assume now that the system sequence \(\{\mathfrak W_\mu\}\) belongs to \(\mathfrak U,\mathfrak V\), and select a column \(\{c_{\mu\nu}\}\) \((0\leq\mu\leq\tau)\) from the double sequence \(\{c_{\mu\nu}\}\). If not all elements of the column are equal to the initial element \(c_{0\nu}=u_\nu\), let \(c_{\rho\nu}\) be the first one different from \(u_\nu\). Then \(\rho\) cannot be a limit number; for otherwise, by 4), \(c_{\rho\nu}\) would be the limit of \(\{c_{\mu\nu}\}\) \((0\leq\mu<\rho)\), and so would be equal to preceding elements of the column. Since \(\rho\) is not a limit number, by 3) \(\mathfrak W_\rho=\vartheta_{\rho-1}(\mathfrak W_{\rho-1},\mathfrak V)\); and \(\mathfrak W\)\Sic{10-14} is obtained from \(\mathfrak W_{\rho-1}\) by replacing some element of \(\mathfrak W_{\rho-1}\) by \(v_{\rho-1}\). Since \(c_{\rho\nu}\) is different from \(c_{\rho-1,\nu}\), it follows that \(c_{\rho\nu}=v_{\rho-1}\). But then \(c_{\mu\nu}=v_{\rho-1}\) for every \(\mu>\rho\). For otherwise let \(\mu\) be the least ordinal number \(>\rho\) for which \(c_{\mu\nu}\neq v_{\rho-1}\). As before, it follows that \(\mu\) is not a limit number and that \(\mathfrak W_\mu\) is obtained from \(\mathfrak W_{\mu-1}\) by replacing \(c_{\mu-1,\nu}=v_{\rho-1}\) by \(c_{\mu\nu}=v_{\mu-1}\). But by the definition of \(\vartheta\), \(\vartheta_{\mu-1}(\mathfrak W_{\mu-1},\mathfrak V)\) is obtained from \(\mathfrak W_{\mu-1}\) by replacing a certain element of \(\mathfrak W_{\mu-1}\) which does \emph{not} belong to the initial segment of \(\mathfrak V\) determined by \(v_{\mu-1}\), by \(v_{\mu-1}\). The element \(v_{\rho-1}\), however, does belong to this initial segment. Hence:

\NFolio{10}{296}c) If the system sequence \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\tau)\), with \(\mathfrak W_\mu=\{c_{\mu\nu}\}\), belongs to the system pair \(\mathfrak U,\mathfrak V\), then in a column \(\{c_{\mu\nu}\}\) \((0\leq\mu\leq\tau)\) either all elements are equal to \(u_\nu\), or there is an ordinal number \(\rho\), \(0<\rho\leq\tau\), not a limit number, such that \(c_{\mu\nu}=u_\nu\) for \(\mu<\rho\), and \(c_{\mu\nu}=v_{\rho-1}\) for \(\mu\geq\rho\).

Under the same assumptions, select any element \(v_{\rho-1}\) from \(\mathfrak V\). By 3) it occurs in \(\mathfrak W_\rho\), say as \(c_{\rho\nu}\); and, as we have seen, when \(\mu\) runs through the ordinal numbers \(>\rho\), it cannot be replaced by any \(v_{\mu-1}\). Thus \(v_{\rho-1}\) occurs in every system \(\mathfrak W_\mu\) whose index satisfies \(\mu\geq\rho\). Therefore:

d) If the system sequence \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\tau)\) belongs to the system pair \(\mathfrak U,\mathfrak V=\{v_\mu\}\) \((0\leq\mu<\tau)\), and if \(\mathfrak V_\mu\) \((0<\mu<\tau)\) denotes the initial segment determined by \(v_\mu\), while \(\mathfrak V=\mathfrak V_\tau\), then \(\mathfrak W_\mu\) \((0<\mu\leq\tau)\) contains all elements of \(\mathfrak V_\mu\) (of course not necessarily in the same order as \(\mathfrak V_\mu\)).

We now assert:

e) \emph{To every pair \(\mathfrak U,\mathfrak V\) of irreducible well-ordered systems, the second of which is algebraically dependent on the first, there belongs a system sequence.}

As before, put \(\mathfrak U=\{u_\nu\}\) \((0\leq\nu<\sigma)\), \(\mathfrak V=\mathfrak V_\tau=\{v_\mu\}\) \((0\leq\mu<\tau)\), and denote by \(\mathfrak V_\mu\) the initial segment of \(\mathfrak V\) determined by \(v_\mu\). In the case \(\tau=1\) we plainly obtain the required system sequence by putting \(\mathfrak W_0=\mathfrak U\), \(\mathfrak W_1=\vartheta_0(\mathfrak U,\mathfrak V)\). For \(\tau>1\), e) is to be proved by induction. --- If \(\tau\) is not a limit number, then to begin with there belongs to the system pair \(\mathfrak U,\mathfrak V_{\tau-1}\) a system sequence \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\tau-1)\); and if we put \(\vartheta_{\tau-1}(\mathfrak W_{\tau-1},\mathfrak V)=\mathfrak W_\tau\), it follows at once that the system sequence \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\tau)\) satisfies all conditions 1) through 4), and hence belongs to \(\mathfrak U,\mathfrak V\). --- Let \(\tau\) be a limit number. If \(0<\lambda\leq\rho<\tau\), then to the pair \(\mathfrak U,\mathfrak V_\rho\) there belongs one, and by a) only one, system sequence \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\rho)\); and by b) the subsequence \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\lambda)\) belongs to \(\mathfrak U,\mathfrak V_\lambda\). Hence for each \(\mu<\tau\) there exists a uniquely determined system \(\mathfrak W_\mu\) such that the initial segment of the sequence \(\{\mathfrak W_\mu\}\) \((0\leq\mu<\tau)\) extending through some \(\mathfrak W_\rho\) inclusive is the system sequence belonging to \(\mathfrak U,\mathfrak V_\rho\). We put \(\mathfrak W_\mu=\{c_{\mu\nu}\}\) \((0\leq\nu<\sigma)\) and consider a column \(\{c_{\mu\nu}\}\) \((0\leq\mu<\tau)\). If not all elements are equal to \(u_\nu\), and if \(c_{\rho\nu}\) is the first one different from \(u_\nu\), then all elements of the column following \(c_{\rho\nu}\) are equal to \(c_{\rho\nu}\); for the assumption \(c_{0\nu}\neq c_{\rho\nu}\), \(c_{\rho\nu}\neq c_{\varkappa\nu}\), \(\rho<\varkappa\) is incompatible, by c), with the fact that the sequence \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\varkappa)\) belongs to \NFolio{10}{297}\(\mathfrak U,\mathfrak V_\varkappa\). Thus every column, and hence also the sequence \(\{\mathfrak W_\mu\}\) \((0\leq\mu<\tau)\), has a limit. We put
\[ \lim_{\mu=\tau}\mathfrak W_\mu=\mathfrak W_\tau, \qquad \mathfrak W_\tau=\{c_{\tau\nu}\}\quad(0\leq\nu<\sigma) \]
and assert that the system sequence \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\tau)\) belongs to \(\mathfrak U,\mathfrak V\). --- To prove this, we have to show two things:

f) \(\mathfrak W_\tau\) is irreducible,

g) \(\mathfrak W_\tau\) is equivalent to \(\mathfrak W_0=\mathfrak U\).

If the system \(\mathfrak W_\tau\) were reducible, it would contain a finite reducible subsystem \(\mathfrak T\). Each element of \(\mathfrak T\), being the limit of its column, is equal to preceding elements of that column; and since \(\mathfrak T\) contains only finitely many elements, one can choose \(\rho<\tau\) so that all elements of \(\mathfrak T\) already occur in \(\mathfrak W_\rho\). But then \(\mathfrak W_\rho\) would be reducible, contrary to the fact that the system sequence \(\{\mathfrak W_\mu\}\) \((0\leq\mu\leq\rho)\) belongs to \(\mathfrak U,\mathfrak V_\rho\). This proves f). --- An arbitrary element of \(\mathfrak V\) may be denoted by \(v_{\rho-1}\), where \(\rho<\tau\). The element \(v_{\rho-1}\) occurs in \(\mathfrak W_\rho\), say as \(c_{\rho\nu}\); and then in \(\{c_{\mu\nu}\}\) \((0\leq\mu<\tau)\), for every \(\mu\geq\rho\), one has \(c_{\mu\nu}=v_{\rho-1}\), hence also \(c_{\tau\nu}=\lim_{\mu=\tau}c_{\mu\nu}=v_{\rho-1}\). Thus \(\mathfrak W_\tau\) contains all elements of \(\mathfrak V\). Further, every element of \(\mathfrak W_\tau\) already occurs in some system \(\mathfrak W_\rho\) \((\rho<\tau)\), and \(\mathfrak W_\rho\) is equivalent to \(\mathfrak W_0\); hence \(\mathfrak W_\tau\) is algebraically dependent on \(\mathfrak W_0\). To prove g) it remains only to show that \(\mathfrak W_0\) is also algebraically dependent on \(\mathfrak W_\tau\). For this purpose we give a more general proof. We denote by \(\mathfrak W_{\mu\nu}\) \((0\leq\mu\leq\tau,\ 0<\nu<\sigma)\) the initial segment of \(\mathfrak W_\mu\) determined by \(c_{\mu\nu}\), and put \(\mathfrak W_\mu=\mathfrak W_{\mu\sigma}\). We further denote by \(\mathfrak W'_{\mu\nu}\) \((0<\mu\leq\tau,\ 0<\nu\leq\sigma)\) that subsystem of \(\mathfrak W_\mu\) which contains all elements of \(\mathfrak W_{\mu\nu}\), all elements of \(\mathfrak V_\mu\), and no other element; and put \(\mathfrak W'_{0\nu}=\mathfrak W_{0\nu}\) \((0<\nu\leq\sigma)\). We now assert:

h) Every system \(\mathfrak W'_{\mu\nu}\) \((0\leq\mu\leq\tau,\ 0<\nu\leq\sigma)\) is algebraically dependent on every system \(\mathfrak W'_{\rho\nu}\) \((\mu\leq\rho\leq\tau)\).

This assertion includes, when we choose \(\mu=0\), \(\nu=\sigma\), \(\rho=\tau\), the assertion that \(\mathfrak W_0\) is algebraically dependent on \(\mathfrak W_\tau\). Thus h) proves g), and hence e). If h) did not hold for every system \(\mathfrak W'_{\mu\nu}\), we would choose \NFolio{10}{298}among the systems for which it fails one for which the second index \(\nu\) is as small as possible. We then choose for this \(\mathfrak W'_{\mu\nu}\) the system \(\mathfrak W'_{\rho\nu}\) with least index \(\rho>\mu\) on which \(\mathfrak W'_{\mu\nu}\) is not algebraically dependent. Let \(a\) be an element of \(\mathfrak W'_{\mu\nu}\) which is not algebraically dependent on \(\mathfrak W'_{\rho\nu}\). Then \(a\) does not belong to \(\mathfrak W'_{\rho\nu}\), hence not to \(\mathfrak V_\rho\), hence also not to \(\mathfrak V_\mu\); consequently it belongs to \(\mathfrak W_{\mu\nu}\). It must moreover be the last element of \(\mathfrak W_{\mu\nu}\). Otherwise \(a\) would belong to an initial segment \(\mathfrak W_{\mu\lambda}\) of \(\mathfrak W_{\mu\nu}\), and hence also to the system \(\mathfrak W'_{\mu\lambda}\); since this system, by the minimal property of \(\nu\), is algebraically dependent on \(\mathfrak W'_{\rho\lambda}\), and \(\mathfrak W'_{\rho\lambda}\) is a part of \(\mathfrak W'_{\rho\nu}\), the element \(a\) would be algebraically dependent on \(\mathfrak W'_{\rho\nu}\). Thus \(a\) is the last element of \(\mathfrak W_{\mu\nu}\); hence \(\nu\) is not a limit number, and
\[ a=c_{\mu,\nu-1},\qquad \mathfrak W_{\mu\nu}=\mathfrak W_{\mu,\nu-1}+c_{\mu,\nu-1}, \]
and, since \(a\) does not belong to \(\mathfrak V_\mu\),
\[ \mathfrak W'_{\mu\nu}=\mathfrak W'_{\mu,\nu-1}+c_{\mu,\nu-1}, \]
where in the case \(\nu=1\) both \(\mathfrak W_{\mu,\nu-1}\) and \(\mathfrak W'_{\mu,\nu-1}\) denote the empty system. Let \(\lambda\) run through all numbers \(\geq\mu\) and \(<\rho\). By the minimal property of \(\rho\), \(\mathfrak W'_{\mu\nu}\) is algebraically dependent on every system \(\mathfrak W'_{\lambda\nu}\); therefore none of these systems may be algebraically dependent on \(\mathfrak W'_{\rho\nu}\). But, apart from \(c_{\lambda,\nu-1}\), all elements of \(\mathfrak W'_{\lambda\nu}\) belong to \(\mathfrak W'_{\lambda,\nu-1}\), and hence are algebraically dependent on \(\mathfrak W'_{\rho,\nu-1}\), and therefore on \(\mathfrak W'_{\rho\nu}\). Consequently \(c_{\lambda,\nu-1}\) cannot be algebraically dependent on \(\mathfrak W'_{\rho\nu}\). Thus the elements \(c_{\lambda,\nu-1}\) must be distinct from the element \(c_{\rho,\nu-1}\) contained in \(\mathfrak W'_{\rho\nu}\). It follows that \(\rho\) is not a limit number and
\[c_{\rho-1,\nu-1}=u_{\nu-1},\qquad c_{\rho,\nu-1}=v_{\rho-1}, \qquad \mathfrak W_\rho=\vartheta_{\rho-1}(\mathfrak W_{\rho-1},\mathfrak V) \tag{1.}\]
holds. Let \(\mathfrak T\) denote the least subsystem of \(\mathfrak W_{\rho-1}\) on which \(v_{\rho-1}\) is algebraically dependent. By the definition of \(\vartheta_{\rho-1}\), \(\mathfrak W_\rho\) is obtained from \(\mathfrak W_{\rho-1}\) by replacing the last element of \(\mathfrak T\) not belonging to \(\mathfrak V_{\rho-1}\) by \(v_{\rho-1}\). In view of (1.), this last element must be \(c_{\rho-1,\nu-1}=u_{\nu-1}\); that is, every element of \(\mathfrak T\) belongs either to \(\mathfrak W_{\rho-1,\nu}\) or to \(\mathfrak V_{\rho-1}\). If therefore \(\mathfrak T'\) denotes the system into which \(\mathfrak T\) is transformed by substituting \(v_{\rho-1}\) for \(u_{\nu-1}\), then every element of \(\mathfrak T'\) belongs either to \(\mathfrak W_{\rho,\nu}\) or to \(\mathfrak V_{\rho-1}\); thus \(\mathfrak T'\) is part of \(\mathfrak W'_{\rho\nu}\). On \NFolio{10}{299}the other hand \(\mathfrak T'\) is equivalent to \(\mathfrak T\), and the element \(a=u_{\nu-1}=c_{\rho-1,\nu-1}\) contained in \(\mathfrak T\) is therefore algebraically dependent on \(\mathfrak W'_{\rho\nu}\). This contradicts the preceding conclusion. Hence the assertion h) is true for all systems \(\mathfrak W'_{\mu\nu}\), and e) is proved.

For our purpose the only point of interest is that the system \(\mathfrak V\), as part of \(\mathfrak W_\tau\), is mapped one-to-one onto a part of \(\mathfrak U\) in the similar relation existing between \(\mathfrak U=\mathfrak W_0\) and \(\mathfrak W_\tau\). If the systems \(\mathfrak U\) and \(\mathfrak V\) are equivalent, then in the same way there is a one-to-one mapping of \(\mathfrak U\) onto a part of \(\mathfrak V\). By a known theorem of Bernstein it follows that there is also a one-to-one relation between \(\mathfrak U\) and \(\mathfrak V\), and hence:

3. \emph{Equivalent irreducible systems have the same cardinal number.}

When a transcendental extension \(\mathfrak L\) of a field \(\mathfrak K\) is decomposed, by inserting a field \(\mathfrak K(\mathfrak S)\), into a purely transcendental extension followed by an algebraic one, all possible such decompositions are obtained from this one by replacing the irreducible system \(\mathfrak S\) by all possible equivalent irreducible systems. The cardinal number of \(\mathfrak S\) is therefore completely determined by \(\mathfrak K\) and \(\mathfrak L\). We call it the \emph{\Example{76}transcendence degree of the extension}, or the \emph{transcendence degree of \(\mathfrak L\) with respect to \(\mathfrak K\)}. We assign transcendence degree 0 to algebraic extensions.

Let \(\mathfrak L\) be a field between \(\mathfrak K\) and \(\mathfrak M\), let \(\mathfrak S\) be a system of elements of \(\mathfrak L\) irreducible with respect to \(\mathfrak K\), and let \(\mathfrak T\) be a system of elements of \(\mathfrak M\) irreducible with respect to \(\mathfrak L\). Suppose \(\mathfrak L\) is algebraic with respect to \(\mathfrak K(\mathfrak S)\), and \(\mathfrak M\) algebraic with respect to \(\mathfrak L(\mathfrak T)\), so that the cardinal numbers \(s\) and \(t\) of \(\mathfrak S\) and \(\mathfrak T\) are the transcendence degrees of \(\mathfrak L\) with respect to \(\mathfrak K\), and of \(\mathfrak M\) with respect to \(\mathfrak L\). --- Then, with respect to \(\mathfrak K(\mathfrak S+\mathfrak T)\), all elements of \(\mathfrak L\) and all elements of \(\mathfrak T\) are algebraic. But by adjoining all these elements to \(\mathfrak K(\mathfrak S+\mathfrak T)\) one obtains the field \(\mathfrak L(\mathfrak T)\), which is therefore algebraic with respect to \(\mathfrak K(\mathfrak S+\mathfrak T)\). Since likewise \(\mathfrak M\) is algebraic with respect to \(\mathfrak L(\mathfrak T)\), \(\mathfrak M\) is an algebraic extension of \(\mathfrak K(\mathfrak S+\mathfrak T)\). --- Consider an arbitrary finite subsystem of \(\mathfrak S+\mathfrak T\), and write it in the form \(\mathfrak S'+\mathfrak T'\), where \(\mathfrak S'\) is part of \(\mathfrak S\) and \(\mathfrak T'\) part of \(\mathfrak T\). The system \(\mathfrak S'\) is irreducible with respect to \(\mathfrak K\), and \(\mathfrak T'\) is irreducible with respect to \(\mathfrak L\), hence also with respect to \(\mathfrak K(\mathfrak S')\). If therefore \(\mathfrak S'\) consists of the elements \(x_1,\ldots x_m\), and \(\mathfrak T'\) of the elements \(y_1,\ldots y_n\), then of the elements \(x_1,\ldots x_m,y_1,\ldots y_n\), each \NFolio{10}{300}is transcendental with respect to the field obtained by adjoining the preceding ones to \(\mathfrak K\). Thus, with respect to \(\mathfrak K\), none of these elements is algebraically dependent on the system of the remaining ones. Hence the system \(\mathfrak S'+\mathfrak T'\) is irreducible with respect to \(\mathfrak K\); since it was an arbitrary finite subsystem of \(\mathfrak S+\mathfrak T\), the system \(\mathfrak S+\mathfrak T\) itself is irreducible with respect to \(\mathfrak K\) (§ 22, 4.). The cardinal number of \(\mathfrak S+\mathfrak T\) is denoted by \(s+t\), so that the following theorem holds:

4. \emph{An extension composed of two successive extensions of transcendence degrees \(s\) and \(t\) has transcendence degree \(s+t\).}

It is immediate that this remains valid when \(s\) or \(t\) is 0.

By the \emph{absolute transcendence degree} of a field \(\mathfrak K\) we mean its transcendence degree with respect to the prime field; and we collect in a class \(K_{c,t}\) all fields (or field types) which have the same characteristic \(c\) and the same absolute transcendence degree \(t\). Here \(c\) may be 0 or any prime number, and \(t\) may be 0, a natural number, or any transfinite cardinal number. In each class \(K_{c,t}\) there are two notable types. Namely, if one takes a prime field \(\mathfrak P_c\) and forms a purely transcendental extension of transcendence degree \(t\), one reaches a well-determined type (§ 22, 5.), which belongs to the class \(K_{c,t}\) and will be denoted by \(\mathfrak R_{c,t}\). To this type there further belongs, by § 21, 9., a definite algebraically closed type --- let it be called \(\mathfrak A_{c,t}\) --- which arises from \(\mathfrak R_{c,t}\) by algebraic extension, and therefore also belongs to the class \(K_{c,t}\).

5. \emph{If a field \(\mathfrak R'_{c,t}\) of type \(\mathfrak R_{c,t}\) is algebraically extended to an algebraically closed field \(\mathfrak A'_{c,t}\), then all fields between \(\mathfrak R'_{c,t}\) and \(\mathfrak A'_{c,t}\) belong to the class \(K_{c,t}\). Moreover every type of the class \(K_{c,t}\) is represented by at least one field between \(\mathfrak R'_{c,t}\) and \(\mathfrak A'_{c,t}\).}

That all fields between \(\mathfrak R'_{c,t}\) and \(\mathfrak A'_{c,t}\) belong to the class \(K_{c,t}\) follows from the fact that they are algebraic with respect to \(\mathfrak R'_{c,t}\), and that \(\mathfrak R'_{c,t}\) belongs to this class. Next it follows from our hypotheses that \(\mathfrak A'_{c,t}\) is of type \(\mathfrak A_{c,t}\). Let now \(\mathfrak K\) be any field of the class \(K_{c,t}\), and let \(\overline{\mathfrak P}_c\) be the prime field contained in \(\mathfrak K\). We may choose from \(\mathfrak K\) a system \(\mathfrak S\), irreducible with respect to \(\overline{\mathfrak P}_c\), such that \(\mathfrak K\) is algebraic with respect to \(\overline{\mathfrak R}_{c,t}=\overline{\mathfrak P}_c(\mathfrak S)\). If we algebraically extend \(\mathfrak K\) to an algebraically closed field \(\overline{\mathfrak A}_{c,t}\), then this field is also algebraic with respect to \(\overline{\mathfrak R}_{c,t}\). \NFolio{10}{301}The fact that \(\mathfrak K\) belongs to \(K_{c,t}\) implies that \(\mathfrak S\) has cardinal number \(t\), that \(\overline{\mathfrak R}_{c,t}\) is of type \(\mathfrak R_{c,t}\), and that \(\overline{\mathfrak A}_{c,t}\) is of type \(\mathfrak A_{c,t}\). It follows further (compare the proof of § 21, 9.) that \(\overline{\mathfrak A}_{c,t}\) can be mapped isomorphically onto \(\mathfrak A'_{c,t}\) in such a way that \(\overline{\mathfrak R}_{c,t}\) passes into \(\mathfrak R'_{c,t}\). Under this mapping \(\mathfrak K\) is mapped isomorphically onto a field between \(\mathfrak R'_{c,t}\) and \(\mathfrak A'_{c,t}\); hence the type of \(\mathfrak K\) is represented among these fields. --- If \(\mathfrak K\) itself is algebraically closed, then \(\mathfrak K=\overline{\mathfrak A}_{c,t}\) is of type \(\mathfrak A_{c,t}\). Therefore:

6. \emph{The type \(\mathfrak A_{c,t}\) is the only algebraically closed type in the class \(K_{c,t}\).}

\section*{§ 24. Additional remarks of various kinds.}

\emph{The cardinal number} (power, number of elements) \emph{of a field.} --- From the well-ordering theorem it follows easily that cardinal numbers also form a well-ordered sequence; that the sum and the product of two cardinal numbers, at least one of which is transfinite, is equal to the larger one; and that the system of all finite subsets of an infinite set \(M\) has the same power as \(M\). From this one further concludes that the number of integral functions of one indeterminate \(x\) in an infinite field is no greater than the number of elements of the field, and that the same is true for the zeros of these functions. Algebraic extension of an infinite field therefore does not increase its power. Another simple consequence of the cited theorems is that, in the case \(t\geq\aleph_0\) (where \(\aleph_0\) denotes the least transfinite cardinal number, the power of the countable sets), the field \(\mathfrak R_{c,t}\), and hence every field of the class \(K_{c,t}\), has cardinal number \(t\); while in the case of finite \(t\), a field of the class \(K_{c,t}\), if it is not finite (which can occur only for \(c=p\), \(t=0\)), has \(\aleph_0\) elements. --- Thus for a field whose elements are not countable, the cardinal number agrees with the absolute transcendence degree. Since the continuum is not countable, it follows (§ 23, 6.) that all algebraically closed fields of the power of the continuum and of characteristic 0 are isomorphic. Among these fields are: the field of complex numbers, the field of all algebraic functions of one or more variables, and others.

\NFolio{10}{302}\emph{Lüroth's theorem.} --- Beside Theorem II of § 14 stands the following:

\emph{If \(\mathfrak K(x)\) is a simple transcendental extension of \(\mathfrak K\), then every field between \(\mathfrak K\) and \(\mathfrak K(x)\) is also simple with respect to \(\mathfrak K\).}

We can also formulate this theorem as follows: \emph{If \(\mathfrak L\) is a purely transcendental extension of \(\mathfrak K\) of transcendence degree 1, then every field between \(\mathfrak K\) and \(\mathfrak L\) is likewise a purely transcendental extension of \(\mathfrak K\).} --- The natural question whether the same theorem holds for every purely transcendental extension has not yet been settled.

To arrive at a proof of Lüroth's theorem, introduce beside \(x\) a new indeterminate \(t\), and consider the integral functions of \(t\) with coefficients in \(\mathfrak K(x)\). To every such function \(g(t)\) there belongs a function obtained from it by multiplication by a factor from \(\mathfrak K(x)\), \emph{primitive with respect to \(x\)},
\[ \overline g(t)=\varphi_0(x)t^n+\varphi_1(x)t^{n-1}+\cdots+\varphi_n(x), \]
which is distinguished by the fact that its coefficients are integral functions of \(x\) not all having a common divisor. This function is determined up to a factor from \(\mathfrak K\); if one wants it to be completely determined, one may further require that in \(\varphi_0(x)\) the coefficient of the highest power shall be \(\varepsilon\). --- It is shown in the usual way that the product of two primitive functions is again primitive; from this it follows immediately that from an equation of the form \(f(t)=g(t)\cdot h(t)\), where \(f(t),g(t),h(t)\) are integral functions of \(t\) with coefficients in \(\mathfrak K(x)\), one again obtains a correct equation by replacing these functions by the associated primitive ones.

Let \(\frac{\varphi(t)}{\psi(t)}\) be a rational function of \(t\), with coefficients in \(\mathfrak K\), in reduced form; let \(m\) be its degree \((>0)\), and let \(y\) be an element transcendental with respect to \(\mathfrak K(t)\). Then the function
\[ \varphi(t)-y\cdot\psi(t) \]
has degree \(m\) in \(t\); it is primitive in \(y\), and, as we shall show at once, irreducible in the field \(\mathfrak K(y)\). For if there were a decomposition
\[ \varphi(t)-y\cdot\psi(t)=g(t)\cdot h(t), \]
\NFolio{10}{303}then, on passing to the functions primitive in \(y\), the left hand side would not change; hence we may assume at once that \(g(t)\) and \(h(t)\) are primitive. One of these functions, say \(g(t)\), would then have to be free of \(y\), and the other of first degree in \(y\). Ordering by powers of \(y\), one sees that \(g(t)\) would have to divide both \(\varphi(t)\) and \(\psi(t)\), whereas \(\varphi(t)\) and \(\psi(t)\) were assumed relatively prime. --- Put \(y=\frac{\varphi(x)}{\psi(x)}\). Then \(\mathfrak K(y)\) is a field between \(\mathfrak K\) and \(\mathfrak K(x)\), and \(x\) is a zero of \(\varphi(t)-y\cdot\psi(t)\), which has degree \(m\) and is irreducible in \(\mathfrak K(y)\). Hence \([\mathfrak K(x):\mathfrak K(y)]=m\), i.e. the degree of \(\mathfrak K(x)\) with respect to \(\mathfrak K(y)\) is equal to the degree of \(y\) as a rational function of \(x\). --- We now show that the function
\[ \psi(x)\cdot(\varphi(t)-y\cdot\psi(t))=\varphi(t)\psi(x)-\psi(t)\varphi(x) \]
is primitive in \(x\) as an integral function of \(t\). For this purpose put
\[ \varphi(x)=a_0+a_1x+\cdots,\qquad \psi(x)=b_0+b_1x+\cdots, \]
so that
\[ \varphi(t)\psi(x)-\psi(t)\varphi(x)=(a_0\psi(x)-b_0\varphi(x))+(a_1\psi(x)-b_1\varphi(x))t+\cdots. \]
If all coefficients \(\gamma_i=a_i\psi(x)-b_i\varphi(x)\) had a common factor \(\chi(x)\), then this factor would also divide all expressions
\[ \gamma_i b_k-\gamma_k b_i=(a_i b_k-a_k b_i)\psi(x), \qquad \gamma_i a_k-\gamma_k a_i=(a_i b_k-a_k b_i)\varphi(x), \]
and hence, since (as \(m>0\)) we can choose \(i\) and \(k\) so that \(a_i b_k-a_k b_i\neq0\), it would also divide \(\varphi(x)\) and \(\psi(x)\), contradicting the assumption that \(\varphi(x)\) and \(\psi(x)\) are relatively prime. Therefore, if \(\varphi(t)\psi(x)-\psi(t)\varphi(x)\) decomposes in the integral domain \(\mathfrak K[t,x]\) into two factors, neither of them can be a function of \(x\) alone. In precisely the same way one shows that neither of the two factors can be a function of \(t\) alone.

Let now \(\mathfrak M\) be an arbitrary field, distinct from \(\mathfrak K\), between \(\mathfrak K\) and \(\mathfrak K(x)\). Then \(\mathfrak K(x)\) is finite with respect to \(\mathfrak M\); for if \(y\) is an element of \(\mathfrak M\) not contained in \(\mathfrak K\), then, as we saw, \(\mathfrak K(x)\) is finite with respect to \(\mathfrak K(y)\), and \(\mathfrak M\) lies between \(\mathfrak K(y)\) and \(\mathfrak K(x)\). Let
\[[\mathfrak K(x):\mathfrak M]=n. \tag{1.}\]
Then \(x\) is a zero of an irreducible function of degree \(n\) from \(\mathfrak M\),
\NFolio{10}{304}\[ g(t)=t^n+u_1t^{n-1}+\cdots+u_n, \]
whose coefficients, since \(x\) is transcendental with respect to \(\mathfrak K\), cannot all occur in \(\mathfrak K\). Let, in reduced form, \(y=\frac{\varphi(x)}{\psi(x)}\) be one of the coefficients of \(g(t)\) which does not occur in \(\mathfrak K\), and let \(m\) be its degree in \(x\). Then \(\mathfrak M\) lies between \(\mathfrak K(y)\) and \(\mathfrak K(x)\), and we obtain \([\mathfrak K(x):\mathfrak K(y)]=m\), hence, by (1.),
\[[\mathfrak M:\mathfrak K(y)]=\frac{m}{n},\qquad m\geq n. \tag{2.}\]
To \(g(t)\) there belongs a function primitive in \(x\),
\[ \overline g(t)=\varphi_0(x)t^n+\varphi_1(x)t^{n-1}+\cdots+\varphi_n(x), \]
where \(\frac{\varphi_k(x)}{\varphi_0(x)}=u_k\) \((k=1,\ldots n)\). Since among the functions \(u_k\) there also occurs \(y\), \(\overline g(t)\) has degree at least \(m\) in \(x\). --- Now \(x\) is a zero of the function \(\varphi(t)-y\psi(t)\) belonging to the field \(\mathfrak M\); this function must therefore be divisible by the function \(g(t)\) irreducible in \(\mathfrak M\). Thus we get
\[ \varphi(t)-\frac{\varphi(x)}{\psi(x)}\cdot\psi(t)=g(t)\cdot h(t), \]
and, on passing to the associated functions primitive in \(x\),
\[\varphi(t)\psi(x)-\psi(t)\varphi(x)=\overline g(t)\,\overline h(t). \tag{3.}\]
The left hand side of (3.) has degree \(m\) in \(x\); \(\overline g(t)\), as we saw, has degree \emph{at least} \(m\) in \(x\). It follows from (3.) that \(\overline g(t)\) has \emph{exactly} degree \(m\) in \(x\), and that \(\overline h(t)\) is free of \(x\). Since it was further shown that \(\varphi(t)\psi(x)-\psi(t)\varphi(x)\) cannot have a factor that is a function of \(t\) alone, \(\overline h(t)\) cannot contain \(t\) either. Comparing degrees in \(t\) on both sides of (3.), we obtain
\[ m=n, \]
and from (2.)
\[ \mathfrak M=\mathfrak K(y). \]
This proves Lüroth's theorem.

This ``rational'' proof of the theorem has the advantage that it holds without any restriction for all fields \(\mathfrak K\), whereas the usual form of the proof contains the assumptions that the field \(\mathfrak K\) \NFolio{10}{305}is perfect and has infinitely many elements. In the case of an imperfect field that form of proof requires cumbersome modifications; for finite fields it fails altogether.

\emph{The algebraically closed extensions.} --- Proving the existence of an algebraically closed extension belonging to a given field \(\mathfrak K\) still gives no method for actually constructing such an extension. Even for arranging the elements of a field \(\mathfrak K\) into a well-ordered system, to which that proof refers, there is naturally no general method. The construction of an algebraically closed extension is, however, by no means tied to an already carried-out well-ordering of \(\mathfrak K\). Two examples follow. In both, the ground field has the power of the continuum, of which, as is known, it has not even been established whether it is equal to \(\aleph_1\), the second transfinite cardinal number. Of this power are, among others, the field of real or complex numbers, the field of rational functions of one variable \(z\) with complex coefficients, and also the field \(K(p)\) of the so-called \(p\)-adic numbers introduced by K. Hensel.\footnote{Theorie der algebraischen Zahlen I (Leipzig and Berlin 1908).}

In the case \(\mathfrak K=K(p)\), one reaches the goal on the basis of various investigations which Hensel carried out in the cited work and in a paper recently appearing in this journal.\footnote{Vol. 136 (1909), p. 183.} The essential point is the proof that every integral function \(f(x)\) from \(K(p)\) decomposes completely in a field obtained from \(K(p)\) by adjoining a zero of a function \(g(x)\) which is irreducible in \(K(p)\) and whose coefficients are ordinary integers. Thus it is proved that the system of all integral functions from \(K(p)\) is equivalent to the system \(S\) of integral functions with integer coefficients. While the first-mentioned system has the power of the continuum, the system \(S\) is countable and may therefore be arranged in a simple sequence. Once one has decided on some order and denotes the functions so ordered by \(f_n(x)\), where \(n\) runs through the natural numbers, Hensel's methods allow one, by a finite procedure, to compute the first function from \(S\) which is equivalent to the system
\[ f_1(x),f_2(x),\ldots,f_n(x), \]
irreducible in \NFolio{10}{306}\(K(p)\), and moreover normal. If this function is denoted by \(\varphi_n(x)\), one has a system of normal functions
\[ \varphi_1(x),\varphi_2(x),\ldots,\varphi_n(x),\ldots, \]
in which each initial segment is subordinate to the following function. Introducing a system of symbols \(j_n\), with the stipulation that \(j_n\) is to be a zero of \(\varphi_n(x)\), one obtains a system of extensions of the field \(\mathfrak K=K(p)\):
\[\mathfrak K_1=\mathfrak K(j_1),\ldots,\mathfrak K_n=\mathfrak K(j_n),\ldots. \tag{4.}\]
Let \(r_n\) denote the degree of \(\varphi_n(x)\). Then every element of \(\mathfrak K_n\) can be represented in the form \(g(j_n)\), where \(g(x)\) is an integral function from \(K(p)\) of degree less than \(r_n\). Among the elements of \(\mathfrak K_n\), \(r_{n-1}\) are zeros of \(\varphi_{n-1}(x)\). If we want every field of the sequence (4.) to be part of the following one, so that, as in the case treated in § 16, these fields together constitute the desired algebraically closed field, we must still make a stipulation by which it is decided which of the zeros of \(\varphi_{n-1}(x)\) contained in \(\mathfrak K_n\) is to be equal to \(j_{n-1}\). Now it has indeed not yet been possible to represent \(K(p)\), or any system of the power of the continuum, as a well-ordered system; but \(K(p)\) can very easily be represented as an ordered system.\footnote{Hensel, Neue Grundlagen der Arithmetik. This journal, Vol. 127, pp. 52, 53.} On the basis of such an order of \(K(p)\), one obtains an order of the integral functions from \(K(p)\) by stipulating that the function \(g(x)=a_0+a_1x+\cdots\) shall precede the function \(h(x)=b_0+b_1x+\cdots\) when, in the case \(a_k=b_k\) \((k<n)\), \(a_n\neq b_n\), the element \(a_n\) is earlier than \(b_n\). One can then require that, if \(g(x)\) is the first function from \(K(p)\) which, for \(x=j_n\), goes over into a zero of \(\varphi_{n-1}(x)\), then \(g(j_n)=j_{n-1}\). --- This solves the problem.

As a second case consider the field \(\mathfrak K=\mathfrak C(z)\), obtained from the field \(\mathfrak C\) of complex numbers by adjoining a transcendental element \(z\) (the field of rational functions in one variable). Here the system of all integral functions of one indeterminate \NFolio{10}{307}\(x\) in \(\mathfrak K\) is no longer equivalent to a countable system; yet the construction of an algebraically closed extension of \(\mathfrak K\) (without the principle of choice) is easily achieved using the means of analysis. Namely, let \(\mathfrak A\) be the system of all series, convergent for sufficiently small values of \(r\), of the form
\[ \sum_{k=q}^{+\infty} a_k r^{\frac{k}{n}}\left(\cos\frac{k}{n}\varphi+i\sin\frac{k}{n}\varphi\right), \]
where \(r\) is a positive variable, \(\varphi\) a real variable, \(n\) an arbitrary natural number, \(q\) an arbitrary integer, \(r^{\frac{k}{n}}\) is always to be taken positive, and the coefficients \(a_k\), whose index \(k\) runs through all integers from \(q\) upward, are arbitrary complex numbers. Each such series represents, in its region of convergence, a single-valued function of \(r\) and \(\varphi\). Two series are regarded as the same element of \(\mathfrak A\) if, for all pairs of values \(r,\varphi\) in their common region of convergence, they converge to the same value. To two elements \(\alpha,\beta\) of \(\mathfrak A\) there belong, as is shown in the usual way, two further elements \(\gamma,\delta\), such that within the common convergence region the relations between \(\alpha,\beta,\gamma,\delta\), regarded as functions of \(r\) and \(\varphi\), are
\[\alpha+\beta=\gamma,\qquad \alpha\cdot\beta=\delta. \tag{5.}\]
If we let equations (5.) serve as composition equations for \(\mathfrak A\), then \(\mathfrak A\) becomes a system with double composition, which is easily seen to be an algebraically closed field. To each element \(R(z)\) of \(\mathfrak K=\mathfrak C(z)\) there corresponds in \(\mathfrak A\) an element \(\alpha\) such that, for sufficiently small values of \(r\), \(R(r(\cos\varphi+i\sin\varphi))\) becomes equal to \(\alpha\). The field \(\mathfrak K\) is thus mapped isomorphically onto a subfield \(\mathfrak K'\) of \(\mathfrak A\); and since \(\mathfrak A\) is algebraically closed, the elements of \(\mathfrak A\) algebraic with respect to \(\mathfrak K'\) form a field \(\mathfrak A'\), which is algebraically closed and algebraic with respect to \(\mathfrak K'\).

\emph{Isomorphic mapping of a field onto a subfield.} --- Let \(\mathfrak L\) be an algebraic extension of the field \(\mathfrak K\), let \(\mathfrak L'\) be a field between \(\mathfrak K\) and \(\mathfrak L\) and different from \(\mathfrak L\), let \(\alpha\) be an element of \(\mathfrak L\) not contained in \(\mathfrak L'\), and let \(\varphi(x)\) be the irreducible function from \(\mathfrak K\) with zero \(\alpha\). Then the number of irreducible factors of \(\varphi(x)\) in the field \(\mathfrak L\) is greater than in the field \(\mathfrak L'\); hence \(\mathfrak L\) and \(\mathfrak L'\) are not equivalent extensions. If \(\mathfrak K\) is a prime field, then \(\mathfrak L\) and \(\mathfrak L'\) cannot be isomorphic, because in an \NFolio{10}{308}isomorphic relation between \(\mathfrak L\) and \(\mathfrak L'\) every element of the prime field would remain unchanged, and \(\mathfrak L\) and \(\mathfrak L'\) would therefore be equivalent extensions of \(\mathfrak K\). Thus:

1. \emph{An absolutely algebraic field is not isomorphic to any proper part of itself.}

Since every subfield of an absolutely algebraic field is again absolutely algebraic, we have:

2. \emph{Two subfields of an absolutely algebraic field, one of which is a proper part of the other, cannot be isomorphic.}

The property described in 2. is characteristic of absolutely algebraic fields. For if the field \(\mathfrak L\) is not absolutely algebraic and \(x\) is transcendental with respect to its prime field \(\mathfrak P\), then \(\mathfrak P(x^2)\) is a proper part of \(\mathfrak P(x)\), but the two fields are isomorphic. In contrast, 1. expresses no characteristic property of absolutely algebraic fields; for one sees very easily, for example, that a field of type \(\mathfrak A_{c,t}\), where \(t\) is finite, cannot be isomorphic to any proper part of itself.

Among the fields that are isomorphic to a proper part of themselves, we have to distinguish two kinds. A representative of the first kind is the field \(\mathfrak R_{c,1}\). It possesses infinitely many subfields, but, except for the prime field, all are of type \(\mathfrak R_{c,1}\) by Lüroth's theorem. A field lying between a field \(\mathfrak R_{c,1}\) and an isomorphic subfield is therefore always again isomorphic to \(\mathfrak R_{c,1}\). Of another kind is the field \(\mathfrak A_{c,t}\) for infinite \(t\). By adjoining one transcendental element \(x\), from \(\mathfrak A_{c,t}\) one obtains a field \(\mathfrak A_{c,t}(x)\) which again has transcendence degree \(t\), but is plainly not algebraically closed, and so is not of type \(\mathfrak A_{c,t}\). If, however, we algebraically extend \(\mathfrak A_{c,t}(x)\) to an algebraically closed field, this field is again of type \(\mathfrak A_{c,t}\). Here, therefore, between two isomorphic fields lies a non-isomorphic one. Whenever such a case occurs, we have two fields \(\mathfrak K_1,\mathfrak K_2\) of different types, each of which is isomorphic to a part of the other. The subfields of \(\mathfrak K_1\) therefore represent the same types as the subfields of \(\mathfrak K_2\).

\section*{Contents.}

\TocR{}{\NFolio{10}{309}Introduction}{167}
\TocH{I. Foundations}
\TocR{§ 1.}{Systems with double composition. Isomorphism. Fields}{172}
\TocR{§ 2.}{Subfields, extension, adjunction}{174}
\TocR{§ 3.}{Integral domains}{177}
\TocR{§ 4.}{Prime fields. Characteristic}{179}
\TocR{§ 5.}{Equivalent extensions. Simple extensions. Transcendental and algebraic elements. Adjunction of a transcendental element. Integral and rational functions}{182}
\TocR{§ 6.}{Adjunction of an algebraic element}{192}
\TocH{II. Algebraic extensions}
\TocR{§ 7.}{Foundations of algebraic extensions}{198}
\TocR{§ 8.}{Decomposition of an arbitrary integral function into linear factors. Normal fields and normal functions}{204}
\TocR{§ 9.}{Differentiation}{209}
\TocR{§ 10.}{The multiplicity of the zeros of an integral function}{212}
\TocR{§ 11.}{Perfect and imperfect fields}{218}
\TocR{§ 12.}{Imperfect fields: smallest containing and largest contained perfect field. --- Root fields}{224}
\TocR{§ 13.}{Imperfect fields: algebraic extensions of the first kind}{231}
\TocR{§ 14.}{Imperfect fields: arbitrary algebraic extensions, the theorem of primitive elements, and the theorem of intermediate fields}{237}
\TocR{§ 15.}{Finite fields}{245}
\TocH{III. Infinite algebraic extensions}
\TocR{§ 16.}{The absolutely algebraic fields of prime characteristic}{249}
\TocR{§ 17.}{Algebraically closed fields}{260}
\TocR{§ 18.}{Relations between systems of integral functions and extension fields}{262}
\TocR{§ 19.}{Auxiliary considerations from set theory}{267}
\TocR{§ 20.}{The next applications}{271}
\TocR{§ 21.}{The fundamental theorem of algebraic extensions}{279}
\TocH{IV. Transcendental extensions}
\TocR{§ 22.}{Transcendental extensions. Algebraic dependence among elements of an extension field}{288}
\TocR{§ 23.}{The transcendence degree and the division of fields into classes}{292}
\TocR{§ 24.}{Additional remarks of various kinds}{301}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{11}{1912}{\texorpdfstring{Rectangular Systems and Modules in Algebraic Number Fields. I}{Rectangular Systems and Modules in Algebraic Number Fields. I}}
\PaperTitle{Rectangular Systems and Modules in Algebraic Number Fields. I}\SourceLine{Mathematische Annalen 71 (1912), 328--354}
\begin{center} By Ernst Steinitz in Breslau. \end{center}

\section*{Introduction.}

\NFolio{11}{328}1. In the following investigations we take an arbitrary (finite) algebraic number field \(\mathfrak K\) as given. We consider exclusively numbers and ideals from \(\mathfrak K\), and, unless the contrary is expressly stated, integral numbers and integral ideals.

2. If two rectangular systems \(A=(a_{ik})\), \(B=(b_{ik})\) of integral numbers from \(\mathfrak K\) are given, and the number of columns of \(A\) equals the number of rows of \(B\), then by ``multiplication'' they give rise to a new rectangle \(C=(c_{ik})\), where
\[ c_{ik}=\sum_l a_{il}b_{lk}. \]
\(C\) has as many rows as \(A\) and as many columns as \(B\). This kind of multiplication obeys the associative, but not necessarily the commutative, law. If two rectangles \(A,B\) satisfy a relation of the form
\[ B=PAQ, \]
then \(B\) is called ``divisible by \(A\).'' If at the same time \(A\) is divisible by \(B\), then \(A\) and \(B\) are called ``equivalent.''

3. We treat the question of the conditions for the equivalence of two systems \(A,B\), and --- in a second article --- the more general question of the conditions for the divisibility of \(B\) by \(A\). If \(\mathfrak K\) is the field of rational numbers, the answer to these questions is known. In the case of an arbitrary algebraic field, the final results are the same provided one restricts oneself to square systems with nonvanishing determinant. Their derivation, however, still requires tools other than those that lead to the goal in the natural domain of rationality. If the restriction to square systems is abandoned, or square systems of determinant \(0\) are admitted, the results themselves are also modified.

\NFolio{11}{329}4. Special cases of divisibility and equivalence are ``left (respectively right) divisibility'' and ``left (respectively right) equivalence.'' \(B\) is called left- (right-) divisible by \(A\) if a relation \(B=PA\) (respectively \(B=AQ\)) holds; the systems \(A\) and \(B\) are called left- (respectively right-) equivalent if each is left- or right-divisible, respectively, by the other.

\section*{§ 1. Preliminary remarks.}

5. We first collect several familiar facts from ideal theory, at the same time explaining various notations to be used later. The nonzero ideals of the field \(\mathfrak K\) fall into finitely many classes, whose number may be \(h\). The class to which the product of two ideals \(\mathfrak a,\mathfrak b\) belongs (\(\operatorname{Kl.}\mathfrak a\cdot\mathfrak b\)) is determined by the classes to which \(\mathfrak a\) and \(\mathfrak b\) belong and is therefore called the ``product'' of these classes; in symbols
\[\operatorname{Kl.}\mathfrak a\cdot\mathfrak b=\operatorname{Kl.}\mathfrak a\cdot\operatorname{Kl.}\mathfrak b. \tag{1}\]
The \(h\) classes form a group, indeed a commutative one, so that the quotient of two classes is also uniquely determined. The unit of this group is represented by the ``principal class,'' which comprises the ideals represented by numbers from \(\mathfrak K\), the ``principal ideals.'' The \Example{29}fractional ideals from \(\mathfrak K\) are also assigned to the \(h\) classes in such a way that equation (1) remains valid under this extension.

6. Any \(n\) integral ideals \(\mathfrak a_1,\cdots,\mathfrak a_n\) have a ``greatest common divisor'' \(\mathfrak t\), into which every common divisor divides; we denote it by
\[ (\mathfrak a_1,\mathfrak a_2,\cdots,\mathfrak a_n). \]
Zeros are not excluded; if all the ideals \(\mathfrak a_i\) equal \(0\), then \(\mathfrak t=0\) is also to be set. By the greatest common divisor of \(n\) numbers \(a_1,\cdots,a_n\) we mean the greatest common divisor \(\mathfrak t\) of the principal ideals represented by the numbers. The expression
\[ a_1x_1+a_2x_2+\cdots+a_nx_n \]
represents all and only the numbers divisible by \(\mathfrak t\). If \((\mathfrak a_1,\mathfrak a_2,\cdots,\mathfrak a_n)=\mathfrak t\), then the ideals \(\frac{\mathfrak a_i}{\mathfrak t}\) are relatively prime. Starting from this observation, one obtains an extension of the concept ``greatest common divisor'' to fractional ideals. For even when such ideals occur among the \(\mathfrak a_i\), there exists a definite ideal \(\mathfrak t\) for which the ideals \(\frac{\mathfrak a_1}{\mathfrak t},\cdots,\frac{\mathfrak a_n}{\mathfrak t}\) are integral and relatively prime. In this case \(\mathfrak t\) is always fractional. For integral or fractional ideals the formula \NFolio{11}{330}\[(\mathfrak a_1\mathfrak q,\mathfrak a_2\mathfrak q,\cdots,\mathfrak a_n\mathfrak q) =(\mathfrak a_1,\mathfrak a_2,\cdots,\mathfrak a_n)\mathfrak q, \tag{2}\]
holds, as does the more general formula
\[\begin{aligned} &(\mathfrak a_1,\cdots,\mathfrak a_n)\cdot(\mathfrak b_1,\cdots,\mathfrak b_m)\\ &\quad=(\mathfrak a_1\mathfrak b_1,\mathfrak a_1\mathfrak b_2,\cdots, \mathfrak a_1\mathfrak b_m,\cdots, \mathfrak a_n\mathfrak b_1,\cdots,\mathfrak a_n\mathfrak b_m). \end{aligned} \tag{3}\]
When restricting ourselves to integral ideals, one should further note: even a system \(\mathfrak S\) of infinitely many ideals has a greatest common divisor \(\mathfrak t\), and one can specify a finite subsystem of \(\mathfrak S\) having the same greatest common divisor \(\mathfrak t\). The ideal \(\mathfrak t\) is \(0\) if all ideals in \(\mathfrak S\) equal \(0\). Otherwise, if \(\mathfrak a\ne0\) is an ideal in \(\mathfrak S\), if \(\mathfrak p_1,\cdots,\mathfrak p_l\) are the distinct prime factors of \(\mathfrak a\), and if \(\mathfrak a_i\ (i=1,\cdots,l)\) denotes an ideal in \(\mathfrak S\) containing \(\mathfrak p_i\) to the lowest possible power, then \(\mathfrak t=(\mathfrak a,\mathfrak a_1,\cdots,\mathfrak a_l)\).

7. Let \(\mathfrak p_1,\cdots,\mathfrak p_l\) be \(l\) distinct prime ideals and \(e_1,\cdots,e_l\) nonnegative rational integers. Choose \(l\) integral numbers \(x_1,\cdots,x_l\) from \(\mathfrak K\) so that \(x_i\) is divisible by \(\mathfrak p_i^{e_i}\), but not by \(\mathfrak p_i^{e_i+1}\), and then choose \(x\) according to the congruences
\[ x\equiv x_i\pmod{\mathfrak p_i^{e_i+1}} \qquad(i=1,\cdots,l) \]
Then \(x\), or equivalently the principal ideal \(\mathfrak x\) represented by \(x\), contains each prime ideal \(\mathfrak p_i\) exactly \(e_i\) times. Further, let \(\varkappa,\varkappa'\) be two reciprocal \Example{37}ideal classes, let \(\mathfrak b\) be an ideal in \(\varkappa'\), and let \(\mathfrak y\) be a principal ideal containing every prime ideal \(\mathfrak p_i\), as well as every prime ideal dividing \(\mathfrak b\), just as often as \(\mathfrak b\) does. Then \(\mathfrak y\) has the form \(\mathfrak y=\mathfrak a\cdot\mathfrak b\), where \(\mathfrak a\) denotes an integral ideal in \(\varkappa\) not divisible by \(\mathfrak p_1,\cdots,\mathfrak p_l\). The ideal \(\mathfrak a\cdot\mathfrak x\) likewise belongs to the class \(\varkappa\) and contains each prime ideal \(\mathfrak p_i\) exactly \(e_i\) times. Thus in every class there are ideals containing prescribed prime ideals to exactly prescribed powers; in particular, there are ideals divisible by a given ideal \(\mathfrak a\ (\ne0)\), and ideals relatively prime to \(\mathfrak a\).

8. Let \(a_1,\cdots,a_n\) be integral or fractional numbers from \(\mathfrak K\), not all equal to \(0\), let
\[ (a_1,a_2,\cdots,a_n)=\mathfrak t, \]
and let \(c\) denote any nonzero integral or fractional number from \(\mathfrak K\). Then the principal ideal \(\mathfrak c\) determined by \(c\) ranges over every integral or fractional ideal of the principal class, the system
\[ a_1c,a_2c,\cdots,a_nc \]
ranges over every system proportional to \(a_1,a_2,\cdots,a_n\), and the ideal
\[ (a_1c,a_2c,\cdots,a_nc)=\mathfrak t\mathfrak c \]
ranges over every integral or fractional ideal in the ideal class determined by \(\mathfrak t\). The ideal \(\mathfrak t\mathfrak c\) is integral if and only if all \(n\) numbers \(a_1c,\cdots,a_nc\) are integral. Since every class contains ideals relatively prime to a given \NFolio{11}{331}nonzero ideal \(\mathfrak a\) (No. 7), for every system \(a_1,\cdots,a_n\) one can specify a proportional integral system whose elements do not all have a divisor in common with \(\mathfrak a\).

\section*{§ 2. Elementary divisors, row class, and column class.}

9. If \(A\) is a rectangular system of integral numbers from \(\mathfrak K\), the greatest common divisor \(\mathfrak d_k\) of the minors of order \(k\) is called the ``\(k\)th \Example{14}determinantal divisor of \(A\).'' For every integer \(k\) greater than the number of rows or columns of \(A\), set \(\mathfrak d_k=0\). Laplace's determinant theorem shows that \(\mathfrak d_k\) divides \(\mathfrak d_{k+1}\). If \(\mathfrak d_{r+1}\) is the first vanishing determinantal divisor, then \(r\) denotes the ``\Example{63}rank of the rectangle \(A\)'' (``\(\operatorname{Rg.}A\)''). The integral ideals
\[ \mathfrak e_1=\mathfrak d_1, \quad \mathfrak e_2=\frac{\mathfrak d_2}{\mathfrak d_1}, \quad\cdots,\quad \mathfrak e_r=\frac{\mathfrak d_r}{\mathfrak d_{r-1}}, \quad \mathfrak e_{r+1}=0,\quad \mathfrak e_{r+2}=0,\cdots \]
are called the ``\Example{23}elementary divisors of \(A\).''

10. If \(B\) is divisible by \(A\),
\[ B=PAQ, \]
then, as the general multiplication theorem for determinants immediately shows, every determinantal divisor of \(B\) is divisible by the corresponding one of \(A\). It follows further:

\emph{Equivalent rectangular systems agree in their determinantal divisors, and therefore also in their elementary divisors.} (First condition of equivalence.)

11. Let \(A=(a_{ik})\) be an integral rectangular system from \(\mathfrak K\) with \(m\) rows and \(n\) columns, and let its rank be \(r\geq1\). From the determinants of order \(r\) that can be taken from \(A\), form a rectangular system \(A'=(a'_{ik})\) with \(m'=\binom mr\) rows and \(n'=\binom nr\) columns, so that each row (column) of \(A'\) contains the determinants from \(r\) fixed rows (columns) of \(A\). If \(r=m=n\), \(A'\) consists of a single element; if \(r=m\), of a single row; if \(r=n\), of a single column. In every case, however, as is known from elementary determinant theory, the rank of \(A'\) equals \(1\). Hence the rows of \(A'\) (insofar as they do not consist entirely of zeros, which cannot be true of all rows) are mutually proportional; consequently the greatest common divisors formed from the elements of the separate rows of \(A'\) belong to one and the same ideal class \(\varkappa\) (No. 8). Likewise the greatest common divisors \NFolio{11}{332}of the elements of the separate columns belong to an ideal class \(\varkappa'\). We call \(\varkappa\) and \(\varkappa'\) the ``row (column) class'' of \(A\); in symbols
\[\varkappa=\operatorname{Zkl.}A,\qquad \varkappa'=\operatorname{Kkl.}A. \tag{4}\]

12. Let \(a'_{pq}\) be any nonzero element of \(A'\), and let \(a'_{pq}=u\cdot v\) be a decomposition of \(a'_{pq}\) into two integral or fractional numbers from \(\mathfrak K\). Then there are \(m'+n'\) integral or fractional numbers \(u_1,\cdots,u_{m'};v_1,\cdots,v_{n'}\) satisfying
\[ u_p=u,\qquad v_q=v,\qquad u_iv_k=a'_{ik} \qquad(i=1,\cdots,m';\ k=1,\cdots,n') \]
The elements of every row of \(A'\) are proportional to the system \(v_1,\cdots,v_{n'}\), and those of every column to the system \(u_1,\cdots,u_{m'}\). Thus, if
\[ (u_1,\cdots,u_{m'})=\mathfrak u,\qquad (v_1,\cdots,v_{n'})=\mathfrak v, \]
then
\[\operatorname{Kl.}\mathfrak u=\varkappa',\qquad \operatorname{Kl.}\mathfrak v=\varkappa. \tag{5}\]
But
\[ \mathfrak u\cdot\mathfrak v =(u_1,\cdots,u_{m'})(v_1,\cdots,v_{n'}) \]
equals the greatest common divisor of the \(m'\cdot n'\) numbers \(u_iv_k=a'_{ik}\), that is, the \(r\)th determinantal divisor \(\mathfrak d_r\) of \(A\). From \(\mathfrak u\cdot\mathfrak v=\mathfrak d_r\) and equations (4), (5) we obtain the theorem:

\emph{If \(\mathfrak d_r\) is the \(r\)th determinantal divisor of a rectangular system \(A\) of rank \(r\) (\(r\geq1\)), then}
\[ \operatorname{Zkl.}A\cdot\operatorname{Kkl.}A=\operatorname{Kl.}\mathfrak d_r. \]

13. Now let \(B=(b_{ik})\) be a rectangular system left-divisible by \(A\):
\[ B=PA,\qquad P=(p_{ik}) \qquad(i=1,\cdots,l;\ k=1,\cdots,m). \]
The rank \(\operatorname{Rg.}B\) cannot be \(>r\); suppose \(\operatorname{Rg.}B=r\). From the determinants of order \(r\) of \(P\), form a rectangular system \(P'=(p'_{i\lambda})\) with \(l'=\binom lr\) rows and \(m'\) columns. The rectangle \(B=PA\) has \(l\) rows and \(n\) columns, corresponding to the \(l\) rows of \(P\) and the \(n\) columns of \(A\). Let \(b'_{ik}\) denote that determinant of order \(r\) from \(B\) whose \(r\) rows correspond to the rows of \(P\) occurring in \(p'_{i1},\cdots,p'_{im'}\), and whose \(r\) columns correspond to the \(r\) columns of \(A\) occurring in \(a'_{1k},\cdots,a'_{m'k}\). Then, by the general multiplication theorem for determinants,
\[ b'_{ik}=\sum_{\lambda=1}^{m'}p'_{i\lambda}a'_{\lambda k} =v_k\sum_{\lambda=1}^{m'}p'_{i\lambda}u_\lambda. \]
This shows that the rows of the rectangle \(B'=(b'_{ik})\) are proportional to the system \(v_1,\cdots,v_{n'}\). Consequently
\[ \operatorname{Zkl.}B=\operatorname{Kl.}(v_1,\cdots,v_{n'})=\operatorname{Kl.}\mathfrak v=\operatorname{Zkl.}A. \]
\NFolio{11}{333}That is: \emph{If the rectangles \(A\) and \(B=PA\) have the same rank, then they have the same row class.}

In exactly the same way, of course: \emph{If the rectangles \(A\) and \(AQ\) have the same rank, then they have the same \Example{45}column class.}

14. Let \(A\) and \(B=PAQ\) now be equivalent rectangular systems, of rank \(r\geq1\). Then their determinantal divisors are equal; and since every determinantal divisor of \(PA\) must be divisible by the corresponding one of \(A\) and must divide the corresponding one of \(B=(PA)Q\), \(PA\) too has the same determinantal divisors as \(A\) and \(B\). Let \(\mathfrak d_r\) be the \(r\)th determinantal divisor of \(A,PA,B\). Then (No. 13)
\[ \operatorname{Zkl.}A=\operatorname{Zkl.}PA,\qquad \operatorname{Kkl.}PA=\operatorname{Kkl.}B, \]
and by No. 12
\[ \operatorname{Kl.}\mathfrak d_r=\operatorname{Zkl.}A\cdot\operatorname{Kkl.}A =\operatorname{Zkl.}PA\cdot\operatorname{Kkl.}PA =\operatorname{Zkl.}B\cdot\operatorname{Kkl.}B, \]
whence
\[ \operatorname{Zkl.}A=\operatorname{Zkl.}B,\qquad \operatorname{Kkl.}A=\operatorname{Kkl.}B, \]
and therefore:

\emph{Equivalent rectangular systems have the same row class and the same column class.} (Second condition of equivalence.)

\section*{§ 3. Linear forms, equations, and congruences.}

15. Let \(m\) linear forms
\[\begin{aligned} y_1&=a_{11}x_1+\cdots+a_{1n}x_n,\\ &\ \vdots\hspace{8em}\vdots\\ y_m&=a_{m1}x_1+\cdots+a_{mn}x_n \end{aligned} \tag{6}\]
with integral coefficients from \(\mathfrak K\) be given; let \(\mathfrak t\) be the greatest common divisor of all coefficients \(a_{ik}\). If we substitute for the indeterminates \(x\) integral numbers from \(\mathfrak K\), all divisible by a given ideal \(\mathfrak u\), then all \(y_i\) are divisible by \(\mathfrak t\mathfrak u\). We shall now prove:

\emph{If the rank of the coefficient system \(A=(a_{ik})\geq2\), then one can substitute for the indeterminates \(x\) numbers divisible by \(\mathfrak u\) such that}
\[ (y_1,y_2,\cdots,y_m)=\mathfrak t\mathfrak u \]
\emph{holds.}

\emph{Proof.} Since the case \(\mathfrak u=0\) may be excluded as meaningless, \(\mathfrak t\mathfrak u\) contains only finitely many prime factors. Let
\[\mathfrak p_1,\mathfrak p_2,\cdots,\mathfrak p_l \tag{7}\]
be a system of \(l\) distinct prime ideals that includes, at any rate, all prime factors dividing \(\mathfrak t\mathfrak u\). Let \NFolio{11}{334}\(\mathfrak p_i^{e_i}\), for \(i=1,\cdots,l\), denote the highest power of \(\mathfrak p_i\) contained in \(\mathfrak t\), and \(\mathfrak p_i^{f_i}\) the highest power contained in \(\mathfrak u\). Every coefficient \(a_{ik}\) is then divisible by \(\mathfrak p_1^{e_1}\), but at least one coefficient is not divisible by \(\mathfrak p_1^{e_1+1}\). Suppose this is the case for \(a_{pq}\), and choose \(n\) numbers \(\xi_{11},\xi_{12},\cdots,\xi_{1n}\) so that \(\xi_{1q}\) contains the factor \(\mathfrak p_1\) exactly \(f_1\) times, while the remaining numbers \(\xi_{1k}\) are divisible by \(\mathfrak p_1^{f_1+1}\). Then, for \(x_1=\xi_{11},\cdots,x_n=\xi_{1n}\), the corresponding values of \(y_1,\cdots,y_m\) all contain the factor \(\mathfrak p_1^{e_1+f_1}\), but \(y_p\) is not divisible by \(\mathfrak p_1^{e_1+f_1+1}\); thus the greatest common divisor \((y_1,\cdots,y_m)\) of these values contains the prime factor \(\mathfrak p_1\) exactly \(e_1+f_1\) times. In the same way, for \(i=1,\cdots,l\), one can determine \(n\) numbers \(\xi_{i1},\cdots,\xi_{in}\), divisible by \(\mathfrak p_i^{f_i}\), so that \((y_1,\cdots,y_m)\), for \(x_1=\xi_{i1},\cdots,x_n=\xi_{in}\), contains the factor \(\mathfrak p_i\) exactly \(e_i+f_i\) times. Now determine \(n\) numbers \(\xi_1,\cdots,\xi_n\) satisfying the congruences
\[\xi_k\equiv\xi_{ik}\pmod{\mathfrak p_i^{f_i+1}} \qquad(i=1,\cdots,l;\ k=1,\cdots,n) \tag{8}\]
and set \(x_1=\xi_1,\cdots,x_n=\xi_n\). If the corresponding values of the \(y_i\) are denoted by
\[\eta_i=\sum_{k=1}^{n}a_{ik}\xi_k \qquad(i=1,\cdots,m), \tag{9}\]
then all \(x\) are divisible by \(\mathfrak u\), and \((\eta_1,\cdots,\eta_m)\) contains every prime ideal \(\mathfrak p_i\) exactly \(e_i+f_i\) times, that is, just as often as \(\mathfrak t\mathfrak u\). Hence
\[(\eta_1,\eta_2,\cdots,\eta_m)=\mathfrak t\mathfrak u\mathfrak r, \tag{10}\]
where \(\mathfrak r\) is an integral ideal containing none of the prime factors (7).

We now use the hypothesis that the rank of the coefficient system \(A=(a_{ik})\geq2\). Since the order both of the linear forms \(y\) and of the indeterminates \(x\) is immaterial, we may assume
\[ d=a_{11}a_{22}-a_{12}a_{21} \]
to be nonzero. We may further suppose that the prime factors dividing \(d\) occur among the prime ideals (7). It also follows from \(d\ne0\) that one of the numbers \(a_{21},a_{22}\) must be nonzero, and therefore, when choosing the numbers \(\xi_k\), which are constrained only by the congruences (8), we may arrange that \(\eta_2\ne0\). We henceforth assume this. Besides the prime ideals (7), \(\eta_2\) may contain finitely many others \(\mathfrak q_1,\mathfrak q_2,\cdots\). Let \(\mu\) now denote a number divisible by
\[ \mathfrak v=\mathfrak p_1^{f_1+1}\cdot\mathfrak p_2^{f_2+1}\cdots \mathfrak p_l^{f_l+1} =\mathfrak u\cdot\mathfrak p_1\cdot\mathfrak p_2\cdots\mathfrak p_l \]
but not divisible by the prime factors \(\mathfrak q_1,\mathfrak q_2,\cdots\). Then both \((\mu,\eta_2)\) and \((\mu d,\eta_2)\) contain only prime factors from the list (7). One can therefore choose an integral number \(\alpha\) so that \((\eta_1+\alpha\cdot\mu d,\eta_2)\) likewise contains no other prime factors. But from \(a_{11}a_{22}-a_{12}a_{21}=d\), the equations \NFolio{11}{335}\[a_{11}\sigma+a_{12}\tau=\alpha d,\qquad a_{21}\sigma+a_{22}\tau=0 \tag{11}\]
determine \(\sigma\) and \(\tau\) as integral numbers. Replace \(\xi_1\) by \(\xi'_1=\xi_1+\sigma\mu\) and \(\xi_2\) by \(\xi'_2=\xi_2+\tau\mu\). Then \(\xi'_1\) and \(\xi'_2\), like \(\xi_1\) and \(\xi_2\), satisfy the congruences (8). The system of values
\[ x_1=\xi'_1,\quad x_2=\xi'_2,\quad x_3=\xi_3,\cdots,\quad x_n=\xi_n \]
consists entirely of numbers divisible by \(\mathfrak u\), and for the corresponding values \(y_1,y_2,\cdots,y_m\) we obtain, just as before for the \(\eta\), a relation of the form
\[ (y_1,y_2,\cdots,y_m)=\mathfrak t\mathfrak u\mathfrak r', \]
where \(\mathfrak r'\) contains none of the prime factors (7). By (11), however,
\[ y_1=\eta_1+a_{11}\sigma\mu+a_{12}\tau\mu =\eta_1+\alpha\mu d,\qquad y_2=\eta_2+a_{21}\sigma\mu+a_{22}\tau\mu=\eta_2, \]
and since, as we saw, \((y_1,y_2)=(\eta_1+\alpha\mu d,\eta_2)\) has no prime factor outside the list (7), we have \(\mathfrak r'=1\), hence
\[ (y_1,y_2,\cdots,y_m)=\mathfrak t\mathfrak u. \]
This completes the proof.

The case \(\mathfrak u=1\) gives the theorem that one can assign values to the indeterminates in the linear forms (6), provided the coefficient system has rank at least \(2\), so that the greatest common divisor of the values taken by the linear forms agrees with the greatest common divisor of the coefficients.

16. The theorem of the preceding number permits many applications, whose derivation we now undertake. --- Let a rectangle
\[ A=(a_{ik})\qquad(i=1,\cdots,m;\ k=1,\cdots,n) \]
be given; let \(m\leq n-2\), \(\operatorname{Rg.}A=m\), so that the \(m\)th determinantal divisor \(\mathfrak d\) of \(A\) is nonzero. If \(A\) is enlarged to a rectangle \(A'\) by adjoining a new row of \(n\) indeterminates \(x_1,\cdots,x_n\), then the determinants of order \(m+1\) from \(A'\) are linear forms in the indeterminates \(x\), whose coefficient system consists of the determinants of order \(m\) of \(A\) and has rank at least \(2\). For if \(\delta\) is a nonzero determinant of order \(m\) from \(A\), then, since \(m\leq n-2\), one can specify two different determinants \(\delta_1,\delta_2\) of order \(m+1\) from \(A'\) that contain \(\delta\) as a minor. The linear forms \(\delta_1,\delta_2\) are then, as is easily seen, linearly independent. The theorem of the preceding number therefore gives immediately:

\emph{A rectangle of \(n\) columns and \(m\leq n-2\) rows whose \(m\)th determinantal divisor is \(\mathfrak d\) can, by adjoining a further row all of whose elements are divisible by a prescribed ideal \(\mathfrak u\), be enlarged to a rectangle having \((m+1)\)st determinantal divisor \(\mathfrak d\cdot\mathfrak u\).}

\NFolio{11}{336}If the elements of the new row are subjected to no condition, they can be chosen so that the \((m+1)\)st determinantal divisor of the new rectangle is again \(\mathfrak d\). This process can be repeated until the number of rows has become \(n-1\). In the case \(\mathfrak d=1\), adjoining an \(n\)th row of \(n\) indeterminates \(x_1,\cdots,x_n\) then gives a linear form with relatively prime coefficients, to which one can assign the value \(1\) by a suitable choice of the \(x\). This gives the theorem:

\emph{A rectangle \(A\) of \(n\) columns and \(m<n\) rows whose minors of order \(m\) are relatively prime (in particular, a row with relatively prime elements) can be completed, by adjoining further rows, to a square system of determinant \(1\).}

17. Let \(m\) linear forms in \(n\) indeterminates be given,
\[y_i=\sum_{k=1}^{n}a_{ik}x_k \qquad(i=1,\cdots,m). \tag{12}\]
Then the following theorem holds:

\emph{If the rank of the coefficient system \((a_{ik})\) in the linear forms (12) is \(\leq n-2\), then the equations}
\[ y_i=0\qquad(i=1,\cdots,m) \]
\emph{can be satisfied by relatively prime numbers.}

\emph{Proof.} It is known from elementary determinant theory that one can specify two linearly independent solutions \(\alpha_1,\cdots,\alpha_n\) and \(\beta_1,\cdots,\beta_n\), whose elements can be expressed rationally in terms of the coefficients and, since only their ratios matter, may be taken as integral numbers from \(\mathfrak K\). If
\[ (\alpha_1,\cdots,\alpha_n)=\mathfrak t,\qquad (\beta_1,\cdots,\beta_n)=\mathfrak u, \]
then one can specify a system proportional to \(\beta_1,\cdots,\beta_n\) whose greatest common divisor is relatively prime to \(\mathfrak t\) (No. 8). We may therefore assume from the outset that \(\mathfrak t\) and \(\mathfrak u\) are relatively prime. The coefficient system in the linear forms
\[ \alpha_k\xi+\beta_k\eta\qquad(k=1,\cdots,n) \]
then has rank \(2\), the greatest common divisor of the \(2n\) coefficients \(\alpha_k,\beta_k\) is \(1\), and by the theorem in No. 15 one can choose \(\xi\) and \(\eta\) so that the \(n\) numbers \(\alpha_k\xi+\beta_k\eta\) are relatively prime. These numbers, however, form a solution of the equations \(y_i=0\). This proves our theorem.

18. \emph{If the rank of the coefficient system \((a_{ik})\) in the linear forms (12) is \(\leq n-1\), and \(\mathfrak m\) is a nonzero ideal, then the congruences}
\[y_i\equiv0\pmod{\mathfrak m}\qquad(i=1,\cdots,m) \tag{13}\]
\emph{are solvable in relatively prime numbers.}

\NFolio{11}{337}\emph{Proof.} First, the equations
\[ y_i=0\qquad(i=1,\cdots,m) \]
have a solution in integral numbers \(\alpha_1,\cdots,\alpha_n\) that do not all vanish, and \((\alpha_1,\cdots,\alpha_n)=\mathfrak t\) may be assumed relatively prime to \(\mathfrak m\), since among the proportional systems, all of which satisfy the equation, there occur systems whose greatest common divisor is relatively prime to \(\mathfrak m\) (No. 8). If we seek only a solution of the congruences (13), we may replace the \(\alpha\) by numbers congruent to them modulo \(\mathfrak m\); the greatest common divisor then always remains relatively prime to \(\mathfrak m\). Now choose a nonzero number \(\alpha'_1\) congruent to \(\alpha_1\), and a number \(\alpha'_2\) congruent to \(\alpha_2\) that is divisible by no prime factor dividing \(\alpha'_1\) but not also \(\mathfrak m\). Then
\[ (\alpha'_1,\alpha'_2,\alpha_3,\cdots,\alpha_n)=1, \]
and the numbers \(\alpha'_1,\alpha'_2,\alpha_3,\cdots,\alpha_n\) satisfy the congruences (13).

19. \emph{If \(\mathfrak e_n\) is the \(n\)th elementary divisor of the coefficient system \((a_{ik})\) in the linear forms (12), then every solution of the congruences}
\[y_i\equiv0\pmod{\mathfrak m}\qquad(i=1,\cdots,m) \tag{13}\]
\emph{consists of numbers divisible by \(\frac{\mathfrak m}{(\mathfrak m,\mathfrak e_n)}\).}

\emph{Proof.} If \(\mathfrak e_n=0\), then \(\frac{\mathfrak m}{(\mathfrak m,\mathfrak e_n)}=1\), and the theorem is trivial; we therefore assume \(\mathfrak e_n\ne0\), and hence \(m\geq n\). Let \(\mathfrak d_n\) be the \(n\)th and \(\mathfrak d_{n-1}\) the \((n-1)\)st determinantal divisor of the coefficient system \((a_{ik})\), so that
\[ \mathfrak e_n=\frac{\mathfrak d_n}{\mathfrak d_{n-1}}, \]
and let \(x_1=\xi_1,\cdots,x_n=\xi_n\) be a solution system of the congruences (13), so that the numbers
\[\eta_i=\sum_{k=1}^{n}a_{ik}\xi_k \qquad(i=1,\cdots,m) \tag{14}\]
are all divisible by \(\mathfrak m\). From the \(m\) equations (14), one can select \(\binom mn\) systems of \(n\) equations each. Among them let there be \(l\) for which the determinant of the coefficients \(a_{ik}\) is nonzero. Denote these systems by \(S_1,\cdots,S_l\), and the corresponding determinants by \(d_1,\cdots,d_l\). Then
\[ (d_1,\cdots,d_l)=\mathfrak d_n; \]
the principal ideal represented by \(d_q\ (q=1,\cdots,l)\) therefore has the form \(\mathfrak u_q\mathfrak d_n\), where
\[(\mathfrak u_1,\cdots,\mathfrak u_l)=1 \tag{15}\]
Choose any \(S_q\) from the systems \(S\), and any \(\xi\) from the numbers \(\xi_1,\cdots,\xi_n\). From the system of equations \(S_q\) we obtain \NFolio{11}{338}an expression for \(\xi\) as a fraction whose denominator is \(d_q\), while the numerator is a linear form in the quantities \(\eta\) (divisible by \(\mathfrak m\)), whose coefficients are determinants of order \(n-1\) from the coefficient system \((a_{ik})\), and hence divisible by \(\mathfrak d_{n-1}\). The principal ideal \(\mathfrak x\) represented by \(\xi\) therefore has the form
\[ \mathfrak x =\frac{\mathfrak t_q\mathfrak d_{n-1}\mathfrak m} {\mathfrak u_q\mathfrak d_n} =\frac{\mathfrak t_q}{\mathfrak u_q}\cdot \frac{\mathfrak m}{\mathfrak e_n}. \]
Corresponding to the \(l\) systems \(S_q\), we obtain \(l\) such representations of \(\mathfrak x\). If \(\frac{\mathfrak t}{\mathfrak u}\) is the reduced form of the quotient \(\frac{\mathfrak t_q}{\mathfrak u_q}\ (q=1,\cdots,l)\), then \(\mathfrak u\) divides \(\mathfrak u_1,\cdots,\mathfrak u_l\), and (15) gives \(\mathfrak u=1\),
\[\mathfrak x=\mathfrak t\cdot\frac{\mathfrak m}{\mathfrak e_n}. \tag{16}\]
It follows further (using formula (2)) that
\[ \mathfrak x =\left[\frac{\mathfrak t}{\mathfrak e_n}(\mathfrak m,\mathfrak e_n)\right] \cdot\frac{\mathfrak m}{(\mathfrak m,\mathfrak e_n)} =\left(\frac{\mathfrak t}{\mathfrak e_n}\cdot\mathfrak m,\mathfrak t\right) \frac{\mathfrak m}{(\mathfrak m,\mathfrak e_n)} =(\mathfrak x,\mathfrak t)\frac{\mathfrak m}{(\mathfrak m,\mathfrak e_n)} \]
or, setting the integral ideal \((\mathfrak x,\mathfrak t)=\mathfrak f\),
\[ \mathfrak x=\mathfrak f\cdot\frac{\mathfrak m}{(\mathfrak m,\mathfrak e_n)}. \]
Thus \(\xi\) is divisible by \(\frac{\mathfrak m}{(\mathfrak m,\mathfrak e_n)}\); which was to be proved.

20. \emph{In order that the homogeneous linear congruences}
\[ y_i=\sum_{k=1}^{n}a_{ik}x_k\equiv0\pmod{\mathfrak m} \qquad(i=1,\cdots,m;\ \mathfrak m\ne0) \]
\emph{be solvable in relatively prime numbers, it is necessary and sufficient that \(\mathfrak m\) divide the \(n\)th elementary divisor \(\mathfrak e_n\) of the coefficient system \((a_{ik})\).}

\emph{Proof.} The condition is necessary. For by the theorem of the preceding number, the elements of every solution are divisible by \(\frac{\mathfrak m}{(\mathfrak m,\mathfrak e_n)}\), and therefore can be relatively prime only if
\[ \frac{\mathfrak m}{(\mathfrak m,\mathfrak e_n)}=1,\qquad (\mathfrak m,\mathfrak e_n)=\mathfrak m, \]
that is, if \(\mathfrak m\) divides \(\mathfrak e_n\). --- The proof that the conditions are sufficient is already contained in No. 18 for the case \(\mathfrak e_n=0\). We therefore assume \(\mathfrak e_n\ne0\) and need only show that the congruences
\[ y_i\equiv0\pmod{\mathfrak e_n}\qquad(i=1,\cdots,m) \]
are solvable in relatively prime numbers; for the same congruences then hold for every modulus dividing \(\mathfrak e_n\). Let
\[ \mathfrak e_n=\mathfrak p_1^{r_1}\cdot\mathfrak p_2^{r_2}\cdots\mathfrak p_l^{r_l} \]
\NFolio{11}{339}be the decomposition of \(\mathfrak e_n\) into powers of distinct prime ideals. We first show that the congruences \(y_i\equiv0\) for the separate powers \(\mathfrak p_1^{r_1},\cdots,\mathfrak p_l^{r_l}\) are solvable in relatively prime numbers. To carry this out, for example, for \(\mathfrak p_1^{r_1}\), let \(\mathfrak d_{n-1}\) and \(\mathfrak d_n\) denote the \((n-1)\)st and the \(n\)th determinantal divisors of \((a_{ik})\), and let \(\mathfrak p_1^{f_{n-1}}\) and \(\mathfrak p_1^{f_n}\) denote the highest powers of \(\mathfrak p_1\) contained in \(\mathfrak d_{n-1}\) and \(\mathfrak d_n\), respectively, so that \(\mathfrak e_n=\frac{\mathfrak d_n}{\mathfrak d_{n-1}}\), \(r_1=f_n-f_{n-1}\). Arrange the linear forms \(y\) and the indeterminates \(x\) so that the determinant
\[\left| \begin{array}{ccc} a_{11}&\cdots&a_{1,n-1}\\ \vdots&&\vdots\\ a_{n-1,1}&\cdots&a_{n-1,n-1} \end{array} \right| \tag{17}\]
contains the prime factor \(\mathfrak p_1\) only \(f_{n-1}\) times, and first solve, as is possible by No. 18, the first \(n-1\) congruences
\[ y_i\equiv0\pmod{\mathfrak p_1^{r_1}} \qquad(i=1,\cdots,n-1) \]
in relatively prime numbers \(\xi_{11},\cdots,\xi_{1n}\). Then, if we put
\[\sum_{k=1}^{n}a_{ik}\xi_{1k}=\eta_i \qquad(i=1,\cdots,m) \tag{18}\]
the numbers \(\eta_1,\cdots,\eta_{n-1}\) are divisible by \(\mathfrak p_1^{r_1}\). Let \(\nu\) denote one of the numbers \(n,n+1,\cdots,m\), and let \(\Delta\) be the determinant
\[ \Delta= \left| \begin{array}{cccc} a_{11}&\cdots&a_{1,n-1}&\eta_1\\ \vdots&&\vdots&\vdots\\ a_{n-1,1}&\cdots&a_{n-1,n-1}&\eta_{n-1}\\ a_{\nu1}&\cdots&a_{\nu,n-1}&\eta_\nu \end{array} \right|, \]
Then (18) gives
\[\Delta=\xi_{1n} \left| \begin{array}{ccc} a_{11}&\cdots&a_{1n}\\ \vdots&&\vdots\\ a_{n-1,1}&\cdots&a_{n-1,n}\\ a_{\nu1}&\cdots&a_{\nu n} \end{array} \right| \equiv0\pmod{\mathfrak p_1^{f_n}}. \tag{19}\]
On the other hand, expanding \(\Delta\) with respect to the \(\eta\), we obtain
\[\Delta=\delta_1\eta_1+\cdots+\delta_{n-1}\eta_{n-1}+\delta_\nu\eta_\nu. \tag{20}\]
Now
\[\delta_1\eta_1+\cdots+\delta_{n-1}\eta_{n-1} \equiv0\pmod{\mathfrak p_1^{f_n}}, \tag{21}\]
because \(\delta_1,\cdots,\delta_{n-1}\), as minors of order \(n-1\) from \((a_{ik})\), are divisible by \(\mathfrak p_1^{f_{n-1}}\), while \(\eta_1,\cdots,\eta_{n-1}\) contain the factor \(\mathfrak p_1^{r_1}\).

From (19), (20), (21) it follows that
\[ \delta_\nu\eta_\nu\equiv0\pmod{\mathfrak p_1^{f_n}}, \]
\NFolio{11}{340}and since \(\delta_\nu\) represents the determinant (17), and thus contains the factor \(\mathfrak p_1\) exactly \(f_{n-1}\) times, \(\eta_\nu\) is divisible by \(\mathfrak p_1^{r_1}\). Since this holds for \(\nu=n,\cdots,m\), equations (18) give the congruences
\[ \sum_k a_{ik}\xi_{1k}\equiv0\pmod{\mathfrak p_1^{r_1}} \qquad(i=1,\cdots,m). \]
Similarly, let \(\xi_{q1},\cdots,\xi_{qn}\) denote a relatively prime solution system of the congruences
\[ y_i\equiv0\pmod{\mathfrak p_q^{r_q}} \qquad(q=1,\cdots,l), \]
and determine \(\xi_1,\cdots,\xi_n\) by the congruences
\[ \xi_k\equiv\xi_{qk}\pmod{\mathfrak p_q^{r_q}} \qquad(k=1,\cdots,n;\ q=1,\cdots,l), \]
Then \(\xi_1,\cdots,\xi_n\) form a solution of the congruences
\[ y_i\equiv0\pmod{\mathfrak e_n} \qquad(i=1,\cdots,m) \]
and \((\xi_1,\cdots,\xi_n)\) is relatively prime to \(\mathfrak e_n\). But since \(\xi_1,\cdots,\xi_n\) may be replaced by numbers congruent to them modulo \(\mathfrak e_n\), one can also arrange (cf. p. 337, lines 7--14) that \((\xi_1,\cdots,\xi_n)=1\).\footnote{This conclusion assumes \(n>1\). For \(n=1\), however, the correctness of the theorem follows immediately, since then \(x=1\) satisfies the conditions of the problem.}

21. \emph{In order that the system of equations}
\[\sum_{k=1}^{n}a_{ik}x_k=c_i \qquad(i=1,\cdots,m) \tag{22}\]
\emph{be solvable in integral numbers, it is necessary and sufficient that the coefficient system \(A=(a_{ik})\) and the system \(A'\) obtained from \(A\) by adjoining \(c_1,\cdots,c_m\) as the last column have the same rank \(r\) and the same \(r\)th determinantal divisor \(\mathfrak d\).}

\emph{Proof.} If \(\xi_1,\cdots,\xi_n\) form an integral solution system of equations (22), then, as elementary determinant theory shows, every minor of order \(r\) from \(A'\) containing the last column is a linear form in the \(\xi\), with determinants of order \(r\) from \(A\) as coefficients; it is therefore divisible by \(\mathfrak d\). It follows that, in passing from \(A\) to \(A'\), the \(r\)th determinantal divisor (and likewise every other one) remains unchanged. In the same way, the rank is seen not to increase. The conditions of the theorem are therefore necessary.

Now suppose that the conditions of the theorem are fulfilled and that \(\delta\) is a nonzero minor of order \(r\) from \(A\). Arrange the equations and unknowns so that
\[ \left| \begin{array}{ccc} a_{11}&\cdots&a_{1r}\\ \vdots&&\vdots\\ a_{r1}&\cdots&a_{rr} \end{array} \right|=\delta \]
\NFolio{11}{341}holds. Then the equations
\[ \sum_{k=1}^{r}a_{ik}x_k=\delta c_i \qquad(i=1,\cdots,r) \]
have an integral solution system \(\xi_1,\cdots,\xi_r\). But since \(r\) is the rank of the entire coefficient system, the equations
\[ \sum_{k=1}^{r}a_{ik}\xi_k=\delta c_i \]
hold, or, if we set \(\xi_{r+1}=\xi_{r+2}=\cdots=\xi_n=0\), the equations
\[\sum_{k=1}^{n}a_{ik}\xi_k=\delta c_i \tag{23}\]
hold for \(i=1,\cdots,m\).

Now let \(\mathfrak p_1,\mathfrak p_2,\cdots,\mathfrak p_l\) be the prime factors contained in \(\delta\), let \(\mathfrak p_q\) be one of them, and let \(\delta_q\) be a minor of order \(r\) from \(A\) containing the prime factor \(\mathfrak p_q\) just as often as \(\mathfrak d\) does. Further, let \(\mathfrak d_q=\mathfrak r_q\cdot\mathfrak d\) be the principal ideal represented by \(\delta_q\), so that \(\mathfrak r_q\) is not divisible by \(\mathfrak p_q\); finally, let \(\mu_q\) be a number divisible by \(\mathfrak r_q\) but not by \(\mathfrak p_q\). Again arranging the equations and unknowns, to simplify the presentation, so that
\[ \left| \begin{array}{ccc} a_{11}&\cdots&a_{1r}\\ \vdots&&\vdots\\ a_{r1}&\cdots&a_{rr} \end{array} \right|=\delta_q \]
holds, the solutions of the equations
\[ \sum_{k=1}^{r}a_{ik}x_k=\mu_qc_i \qquad(i=1,\cdots,r) \]
are integral; and if we set the remaining unknowns equal to \(0\), we obtain equations of the form
\[\sum_{k=1}^{n}a_{ik}\xi_{qk}=\mu_qc_i \qquad(i=1,\cdots,m). \tag{24}\]
Such equations can be constructed for each of the prime factors \(\mathfrak p_1,\cdots,\mathfrak p_l\). The numbers \(\delta,\mu_1,\cdots,\mu_l\) are then relatively prime; and if we determine \(\alpha,\beta_1,\cdots,\beta_l\) so that
\[\alpha\delta+\beta_1\mu_1+\cdots+\beta_l\mu_l=1 \tag{25}\]
and set
\[\alpha\xi_k+\beta_1\xi_{1k}+\cdots+\beta_l\xi_{lk}=\bar\xi_k \qquad(k=1,\cdots,n) \tag{26}\]
\NFolio{11}{342}then (23), (24), (25), and (26) give
\[\sum_{k=1}^{n}a_{ik}\bar\xi_k=c_i \qquad(i=1,\cdots,m), \tag{27}\]
which proves our theorem.

\section*{§ 4. Modules.}

22. Henceforth, by the ``degree of a rectangle'' we mean the number of its columns. This is to apply in particular when the rectangle consists of only one row, whose degree is therefore to be set equal to the number of its elements. We use small Greek letters to denote rows. The equation \(\sigma=0\) says that all elements of \(\sigma\) equal zero. A factor of a row \(\sigma\) is any ideal that divides all elements of \(\sigma\); the greatest common divisor of these elements is called the greatest factor of \(\sigma\). By \(a\cdot\sigma\) we mean the row whose elements arise from those of \(\sigma\) by multiplication by the number \(a\); \(\sigma+\tau,\ \sigma-\tau\) (where \(\sigma\) and \(\tau\) are rows of the same degree) denote the rows obtained from \(\sigma\) and \(\tau\) by termwise addition and subtraction, respectively. --- If a relation of the form
\[ \sigma=a_1\sigma_1+\cdots+a_m\sigma_m, \]
holds among the (integral) rows \(\sigma,\sigma_1,\sigma_2,\cdots,\sigma_n\),\Sic{11-1} with integral coefficients \(a\), then \(\sigma\) is called ``composable from \(\sigma_1,\cdots,\sigma_m\).''

23. Modules. --- A system \(\mathfrak S\) of (integral) rows of degree \(n\) is called a ``module of degree \(n\)'' if it has the following properties:

1) If \(\sigma\) belongs to \(\mathfrak S\), then so does every row \(a\sigma\), where \(a\) denotes an arbitrary integral number from \(\mathfrak K\),

2) If \(\sigma\) and \(\tau\) belong to \(\mathfrak S\), then so does \(\sigma+\tau\).

We use capital German letters to denote modules; a subscript gives the degree of the module. The row \(\sigma=0\) by itself forms a module, the ``module 0.''

Two rows \(\sigma,\tau\) are called congruent modulo a module \(\mathfrak A_n\), in symbols
\[ \sigma\equiv\tau\operatorname{mod.}\mathfrak A_n, \]
if \(\sigma-\tau\) belongs to the module. The module \(\mathfrak A_n\) is called divisible by the module \(\mathfrak B_n\) (\(\mathfrak B_n\) a divisor of \(\mathfrak A_n\), \(\mathfrak A_n\) a multiple of \(\mathfrak B_n\)) if all rows in \(\mathfrak A_n\) are also contained in \(\mathfrak B_n\). A congruence that holds modulo a module \(\mathfrak A_n\) also holds modulo every divisor of \(\mathfrak A_n\).

\NFolio{11}{343}24. Rank, determinantal divisors, elementary divisors of a module. --- Let a module \(\mathfrak A_n\) be given. We consider all rectangles \(A\) composed of rows of \(\mathfrak A_n\). If among them there are some of rank \(r\), but none of rank \(r+1\), then \(r\) is called the rank of the module (\(\operatorname{Rg.}\mathfrak A_n\)). --- Let \(k\) be any natural number. The \(k\)th determinantal divisors of all rectangles \(A\) have a greatest common divisor \(\mathfrak d_k\), which we call the \(k\)th determinantal divisor of \(\mathfrak A_n\). We see immediately that \(\mathfrak d_k\) divides \(\mathfrak d_{k+1}\), and that if \(\operatorname{Rg.}\mathfrak A_n=r\), the first \(r\) determinantal divisors are nonzero and the remaining ones are zero. In connection with this, we also define the concept of ``elementary divisor'' for modules as above (No. 9) for rectangular systems.

25. Basis of a module. --- If \(\sigma_1,\sigma_2,\cdots,\sigma_m\) are rows of degree \(n\), the totality of all rows composable from \(\sigma_1,\sigma_2,\cdots,\sigma_m\) plainly forms a module of degree \(n\). But it is also easy to show that all rows of any module \(\mathfrak A_n\) are composable from a finite number of them. Let \(\operatorname{Rg.}\mathfrak A_n=r\), and let \(\mathfrak d_r\) be the \(r\)th determinantal divisor. From the rectangles \(A\) composed of rows of \(\mathfrak A_n\), we can select an \(r\)-rowed rectangle \(A_0\) whose \(r\)th determinantal divisor \(\mathfrak d_{0r}\) is nonzero. If \(\mathfrak p_1,\cdots,\mathfrak p_l\) are the distinct prime factors of \(\mathfrak d_{0r}\), then, as follows from the definition of determinantal divisors for modules, we can determine \(l\) rectangles \(A_1,\cdots,A_l\), each composed of \(r\) rows of \(\mathfrak A_n\), so that the \(r\)th determinantal divisor \(\mathfrak d_{qr}\) of \(A_q\) \((q=1,\cdots,l)\) contains the prime factor \(\mathfrak p_q\) just as often as it is contained in \(\mathfrak d_r\). Then
\[ (\mathfrak d_{0r},\mathfrak d_{1r},\cdots,\mathfrak d_{lr})=\mathfrak d_r, \]
and the rectangle composed of the \((l+1)\cdot r\) rows of \(A_0,A_1,\cdots,A_r\)\Sic{11-2} has \(\mathfrak d_r\) as its \(r\)th determinantal divisor. Now let
\[ A=(a_{ik}) \qquad(i=1,\cdots,m;\ k=1,\cdots,n) \]
be any rectangle whose rows, also denoted by \(\sigma_1,\cdots,\sigma_m\), belong to the module \(\mathfrak A_n\), and whose \(r\)th determinantal divisor is \(\mathfrak d_r\). Enlarge it by adjoining an arbitrary row \(\sigma\) from \(\mathfrak A_n\), consisting of the elements \(c_1,\cdots,c_n\), to form a rectangle \(A'\). Neither the rank \(r\) nor the \(r\)th determinantal divisor can change. By the theorem in No. 21, the equations
\[ \sum_{i=1}^{m}a_{ik}x_i=c_k \qquad(k=1,\cdots,n) \]
are therefore solvable in integral numbers \(a_1,\cdots,a_m\), and we obtain the equation
\[ \sigma=a_1\sigma_1+\cdots+a_m\sigma_m, \]
\NFolio{11}{344}which says that every row of the module \(\mathfrak A_n\) is composable from \(\sigma_1,\cdots,\sigma_m\).

We now call every system of \(m\) rows \(\sigma_1,\cdots,\sigma_m\) of a module \(\mathfrak A_n\) from which all rows can be composed, and likewise the rectangle \(A\) formed from \(\sigma_1,\cdots,\sigma_m\), a ``basis of the module \(\mathfrak A_n\),'' in symbols
\[ \mathfrak A_n=\operatorname{Md.}(\sigma_1,\cdots,\sigma_m)=\operatorname{Md.}A. \]
The basis is called irreducible if there is no other basis with fewer rows.

26. Let \(\mathfrak A_n=\operatorname{Md.}A\), \(\mathfrak B_n=\operatorname{Md.}B\) be two modules of degree \(n\). For \(\mathfrak B_n\) to be divisible by \(\mathfrak A_n\), it is plainly necessary and sufficient that the rows of \(B\) be composable from those of \(A\), or, in other words, that an equation of the form
\[ B=PA \]
hold, that is, that \(B\) be left-divisible by \(A\). It follows further that left equivalence of \(A\) and \(B\) is the necessary and sufficient condition for the equation
\[ \operatorname{Md.}B=\operatorname{Md.}A \]
to hold.

If \(C\) is a rectangle formed from \(k\) rows of \(\mathfrak A_n\), then there is an equation \(C=PA\), so the \(k\)th determinantal divisor of \(A\) divides the \(k\)th determinantal divisor of \(C\). From this and the definition of determinantal divisors for modules, it follows immediately that the basis \(A\) has the same determinantal divisors, and therefore also the same elementary divisors, as the module \(\mathfrak A_n\).

Since all bases of a module \(\mathfrak A_n\) are equivalent and thus have the same row class and the same column class (No. 14), these concepts can also be transferred to the module \(\mathfrak A_n\). Of these two classes we give preference to the latter, which we also call simply the ``class of the module'': \(\operatorname{Kkl.}\mathfrak A_n=\operatorname{Kl.}\mathfrak A_n\). Accordingly, modules fall into as many classes as the ideals of the field \(\mathfrak K\).

27. Let \(A=(a_{ik})\) be a rectangle of \(m\) rows \(\sigma_1,\cdots,\sigma_m\) of degree \(n\), let \(\operatorname{Rg.}A=r\), \(\operatorname{Md.}A=\mathfrak A\), let \(a_1,\cdots,a_m\) be a system of relatively prime numbers, and put
\[a_1\sigma_1+\cdots+a_m\sigma_m=\sigma \tag{28}\]
Then one can form a square system \(P\) of degree \(m\), with determinant \(1\), whose first row consists of the elements \(a_1,\cdots,a_m\) (No. 16). The reciprocal system \(P^{-1}\) is then also integral; the systems \(B=PA\) and \(A=P^{-1}B\) are therefore left-equivalent. Consequently \(B=PA\), like \(A\), represents an \(m\)-rowed basis of \(\mathfrak A\), and \(\sigma\) is the first row of this basis. If the relatively prime numbers \(a_1,\cdots,a_m\) can be chosen so that \(\sigma=0\), then from \(B\) one obtains an \((m-1)\)-rowed basis of \(\mathfrak A\) by omitting the row \(\sigma=0\). \NFolio{11}{345}The basis \(\sigma_1,\cdots,\sigma_m\) is therefore reducible in this case. But the theorem from No. 17 says that if \(r\leq m-2\), the equations
\[ \sum_{i=1}^{m}a_{ik}x_i=0 \qquad(k=1,\cdots,n) \]
or, equivalently, the equation
\[ x_1\sigma_1+\cdots+x_m\sigma_m=0 \]
can be satisfied by relatively prime numbers. An irreducible basis of a module of rank \(r\) can therefore contain no more than \(r+1\) rows. Since it plainly cannot contain fewer than \(r\) rows, only the question remains of when it consists of \(r\) rows and when of \(r+1\) rows.

To decide this question, first consider a nonzero module \(\mathfrak A\) of rank \(r\) having an \(r\)-rowed basis \(A\). If, as in No. 11, we form the rectangular system \(A'\) from the determinants of order \(r\) from \(A\), then this consists of a single row and each column of a single element. The greatest common divisor of the elements of a column is therefore a principal ideal; that is, the class (column class) of \(\mathfrak A\) is the principal class. Conversely, consider a module \(\mathfrak A\) of rank \(r\) which we assume belongs to the principal class, and let \(A=(a_{ik})\) denote a basis of \(\mathfrak A\) consisting of the rows \(\sigma_1,\cdots,\sigma_r,\sigma_{r+1}\). If \(c_1,\cdots,c_{r+1}\) is a nonzero column of the rectangle \(A'\) of determinants of order \(r\) from \(A\), then
\[c_1\sigma_1+\cdots+c_{r+1}\sigma_{r+1}=0 \tag{29}\]
and
\[(c_1,c_2,\cdots,c_{r+1}) \tag{30}\]
is a principal ideal, which can be represented by an integral number \(a\). The numbers \(c'_k=\frac{c_k}{a}\) \((k=1,\cdots,r+1)\) are integral and relatively prime, and
\[ c'_1\sigma_1+\cdots+c'_{r+1}\sigma_{r+1}=0. \]
Hence the basis \(\sigma_1,\cdots,\sigma_{r+1}\) is reducible and the module \(\mathfrak A\) has an \(r\)-rowed basis.

We thus obtain the theorem:

\emph{An irreducible basis of a module \(\mathfrak A\) of rank \(r\) consists of \(r\) rows if \(\mathfrak A\) belongs to the principal class, and otherwise of \(r+1\) rows.}

\section*{§ 5. The conditions of equivalence.}

\NFolio{11}{346}28. In § 2 we established two conditions necessary for the equivalence of rectangular systems. The task now is to show that the two conditions together are also sufficient for equivalence. The proof rests on the fact that a certain normal form can be established for the basis of a module, which, though not uniquely fixed, is characterized by simple features.

To facilitate the presentation below, we collect once more the most important results from the preceding investigations for the derivation of the normal form, partly in altered form.

Let
\[ A=(a_{ik}) \qquad(i=1,\cdots,m;\ k=1,\cdots,n) \]
be a rectangular system of \(m\) rows \(\sigma_1,\cdots,\sigma_m\) and \(n\) columns; let \(\operatorname{Md.}A=\mathfrak A\), \(\operatorname{Rg.}A=r\geq1\), let \(\mathfrak d_r\) be the \(r\)th determinantal divisor and \(\mathfrak e_r\) the \(r\)th elementary divisor of \(A\), and let \(\sigma'\) denote every row of the form
\[ \sigma'=c_1\sigma_1+\cdots+c_m\sigma_m, \]
where the coefficients \(c\) are subject to the condition
\[(c_1,\cdots,c_m)=1 \tag{31}\]
but are otherwise arbitrary. Then the following theorems hold:

a) The module \(\mathfrak A\) has a basis consisting of any arbitrarily prescribed row of the form \(\sigma'\) and another \(m-1\) rows (No. 27).

b) If \(m\geq r+1\) and \(\mathfrak m\) is any nonzero ideal, there are rows of the form \(\sigma'\) containing the factor \(\mathfrak m\) (No. 18).

c) If \(m=r\), the greatest factor \(\mathfrak t\) of a row \(\sigma'\) is a divisor of \(\mathfrak e_r\), and there are rows \(\sigma'\) for which \(\mathfrak t=\mathfrak e_r\) (No. 20).

d) A row \(\sigma\) of degree \(n\) belongs to the module \(\mathfrak A\) if and only if the rectangle obtained from \(A\) by adjoining the row \(\sigma\) has rank \(r\) and \(r\)th determinantal divisor \(\mathfrak d_r\) (No. 21).

e) A rectangle \(B\) composed of rows of the module \(\mathfrak A\) represents a basis of \(\mathfrak A\) if and only if (\(\operatorname{Rg.}B=r\) and) the \(r\)th determinantal divisor of \(B\) equals \(\mathfrak d_r\) (No. 25).

29. Modules of the principal class. --- Let \(\mathfrak A=\mathfrak M^{(r)}\) be a module of rank \(r\geq1\) belonging to the principal class, hence possessing a basis \(A=(a_{ik})\) of \(r\) rows
\[\sigma_1,\sigma_2,\cdots,\sigma_r \tag{32}\]
\NFolio{11}{347}(No. 27), and let \(\mathfrak e_r\) denote the \(r\)th elementary divisor of \(\mathfrak M^{(r)}\). From theorems a) and c) of the preceding number it follows that we may choose the basis so that the greatest factor of \(\sigma_r\) equals \(\mathfrak e_r\). We now make this assumption and put
\[ \operatorname{Md.}(\sigma_1,\cdots,\sigma_{r-1})=\mathfrak M^{(r-1)}. \]
It is clear that from the basis (32) of the module \(\mathfrak A=\mathfrak M^{(r)}\) one again obtains a basis of this module if \(\sigma_1,\cdots,\sigma_{r-1}\) are replaced by any basis of the module \(\mathfrak M^{(r-1)}\). If \(\mathfrak e_{r-1}\) denotes the \((r-1)\)st elementary divisor of \(\mathfrak M^{(r-1)}\), then, as before, we conclude that \(\mathfrak M^{(r-1)}\) has a basis of \(r-1\) rows whose last row contains \(\mathfrak e_{r-1}\) as its greatest factor. The basis (32) may therefore be chosen so that \(\mathfrak e_r\) and \(\mathfrak e_{r-1}\) represent the greatest factors of \(\sigma_r\) and \(\sigma_{r-1}\), respectively. Continuing this reasoning, we arrive at the following result:

The module \(\mathfrak A=\mathfrak M^{(r)}\) has a basis
\[ \sigma_1,\sigma_2,\cdots,\sigma_r \]
such that the greatest factor \(\mathfrak e_k\) of \(\sigma_k\) \((k=1,\cdots,r)\) equals the \(k\)th elementary divisor of the module
\[ \mathfrak M^{(k)}=\operatorname{Md.}(\sigma_1,\cdots,\sigma_k) \]

Assume such a basis. If \(c_1,\cdots,c_k\) \((k=1,\cdots,r)\) are relatively prime numbers, then (No. 28, c)) the greatest factor of
\[\sigma'=c_1\sigma_1+\cdots+c_k\sigma_k \tag{33}\]
is a divisor of \(\mathfrak e_k\). But if \(k>1\), and \(c_{k-1}=1\) is set while the remaining coefficients in (33) are taken equal to \(0\), then \(\sigma'=\sigma_{k-1}\), and hence has \(\mathfrak e_{k-1}\) as its greatest factor. Thus:
\[ \mathfrak e_{k-1}\text{ divides }\mathfrak e_k \qquad(k=2,\cdots,r). \]

Let \(A_k\) denote the rectangle formed from the rows \(\sigma_1,\cdots,\sigma_k\), let \(\mathfrak d_k\) be its \(k\)th determinantal divisor, and, if \(k>1\), let \(\mathfrak d'_{k-1}\) be its \((k-1)\)st determinantal divisor. Then
\[\mathfrak d_1=\mathfrak e_1, \qquad \mathfrak d_k=\mathfrak d''_{k-1}\cdot\mathfrak e_k.\Sic{11-4} \tag{34}\]
Since in the rectangle \(A_k\) \((k>1)\) the last row has the factor \(\mathfrak e_k\), while the determinants of order \(k-1\) formed from the first \(k-1\) rows contain the factor \(\mathfrak d_{k-1}\), it follows that \(\mathfrak d_k\) is divisible by \(\mathfrak d_{k-1}\cdot\mathfrak e_k\), and hence (by (34)) that \(\mathfrak d'_{k-1}\) is divisible by \(\mathfrak d_{k-1}\). On the other hand, \(\mathfrak d_{k-1}\) is the greatest common divisor of the determinants of order \(k-1\) from \(A_{k-1}\), while \(\mathfrak d'_{k-1}\) has the same meaning for the rectangle \(A_k\) containing \(A_{k-1}\). Therefore \(\mathfrak d_{k-1}\) must be divisible by \(\mathfrak d'_{k-1}\). Hence
\[ \mathfrak d'_{k-1}=\mathfrak d_{k-1}, \qquad \mathfrak d_k=\mathfrak d_{k-1}\cdot\mathfrak e_k, \]
\NFolio{11}{348}and consequently
\[\mathfrak d_k=\mathfrak e_1\cdot\mathfrak e_2\cdots\mathfrak e_k \qquad(k=1,\cdots,r). \tag{35}\]
Since \(\mathfrak e_{k-1}\) divides \(\mathfrak e_k\), every product of \(k\) factors from the list
\[ \mathfrak e_1,\mathfrak e_2,\cdots,\mathfrak e_r \]
is divisible by \(\mathfrak d_k\), and hence every determinant of order \(k\) from \(A=A_r\) contains the factor \(\mathfrak d_k\). Since, on the other hand, \(\mathfrak d_k\) is already the greatest common divisor of the determinants of order \(k\) from \(A_k\), \(\mathfrak d_k\) is the \(k\)th determinantal divisor, and \(\mathfrak e_k\) the \(k\)th elementary divisor, of the rectangle \(A\), or equivalently of the module \(\mathfrak A\). We may now summarize the results of this section in the theorem:

\emph{A module \(\mathfrak A\) of the principal class and of rank \(r\) has a basis \(\sigma_1,\cdots,\sigma_r\) such that the greatest factors of these rows equal the elementary divisors \(\mathfrak e_1,\cdots,\mathfrak e_r\) of the module. Each of these divides the next.}

30. Normal basis of an arbitrary module. --- Let \(\mathfrak A\) now be an arbitrary module of rank \(r\) (\(\geq1\)); let its determinant and elementary divisors be \(\mathfrak d_k\) and \(\mathfrak e_k\) \((k=1,2,\cdots)\). The module \(\mathfrak A\) has a basis of \(r+1\) rows \(\sigma_1,\cdots,\sigma_r,\sigma_{r+1}\), and from No. 28, a) and b), it follows that we may choose this basis so that the elements of \(\sigma_{r+1}\) are divisible by a prescribed ideal \(\mathfrak m\ (\ne0)\). We assume that \(\sigma_{r+1}\) contains the factor \(2\mathfrak d_r^2\). Let \(A_k\) \((k=1,\cdots,r+1)\) denote the rectangle formed from the rows \(\sigma_1,\cdots,\sigma_k\), and let \(\mathfrak d'_k\) denote the \(k\)th determinantal divisor of \(A_r\). Then \(\mathfrak d'_k\) is divisible by \(\mathfrak d_k\), and \(\mathfrak d_k\) is the greatest common divisor of \(\mathfrak d'_k\) and those determinants of order \(k\) from \(A_{r+1}\) in which elements of \(\sigma_{r+1}\) occur. But all these determinants are divisible by \(2\mathfrak d_r^2\), and therefore contain every prime factor of \(2\mathfrak d_r\), or of \(2\mathfrak d_k\), to a higher power than \(\mathfrak d_k\) (assuming \(k\leq r\)). Thus \(\mathfrak d_k\) must contain each of these prime factors exactly as often as \(\mathfrak d'_k\). Hence
\[ \mathfrak d'_k=\mathfrak d_k\cdot\mathfrak q_k, \]
where \(\mathfrak q_k\) is relatively prime to \(2\mathfrak d_r\). If \(k<r\), then in forming every determinant of order \(k+1\) from \(A_{r+1}\), at least \(k\) rows from \(A_r\) occur. All these determinants therefore contain the factor \(\mathfrak d'_k=\mathfrak d_k\cdot\mathfrak q_k\), which must consequently divide \(\mathfrak d_{k+1}\). But since \(\mathfrak q_k\) is relatively prime to \(\mathfrak d_{k+1}\), it follows that \(\mathfrak q_k=1\). The rectangle \(A_r\) therefore has determinantal divisors
\[ \mathfrak d_1,\cdots,\mathfrak d_{r-1},\mathfrak d_r\cdot\mathfrak q_r, \]
and elementary divisors
\[\mathfrak e_1,\cdots,\mathfrak e_{r-1},\mathfrak e_r\cdot\mathfrak q_r. \tag{36}\]
Now \(\operatorname{Md.}A_r\) is a module of rank \(r\) with an \(r\)-rowed basis, hence a module of the principal class. By the results of the preceding number, \NFolio{11}{349}each of the ideals (36) divides the next; and since \(\mathfrak q_r\) is relatively prime to \(\mathfrak e_{r-1}\), \(\mathfrak e_{r-1}\) also divides \(\mathfrak e_r\). Now \(\mathfrak e_1,\cdots,\mathfrak e_r\) are the elementary divisors of the arbitrarily chosen module \(\mathfrak A\), and every rectangle is the basis of a module having the same elementary divisors as the rectangle. Thus the following theorem holds quite generally:

\emph{The elementary divisors}
\[ \mathfrak e_1,\mathfrak e_2,\cdots \]
\emph{of a rectangle or module form a system of ideals, each of which divides the next.}

31. (Continuation.) We now perform a transformation on the basis \(\sigma_1,\cdots,\sigma_r,\sigma_{r+1}\) of the module treated in the preceding number, first replacing \(\sigma_1,\cdots,\sigma_r\) by another \(r\)-rowed basis of the module \(\operatorname{Md.}(\sigma_1,\cdots,\sigma_r)\). Since this module belongs to the principal class and has elementary divisors \(\mathfrak e_1,\cdots,\mathfrak e_{r-1},\mathfrak e_r\cdot\mathfrak q\) (where \(\mathfrak q\) is substituted for \(\mathfrak q_r\)), we can choose the \(r\) rows of the new basis, by No. 29, so that their greatest factors are precisely these elementary divisors. We again denote these rows by \(\sigma_1,\cdots,\sigma_r\), denote by \(A_r\) the rectangle formed from them, and by \(A_{r+1}\) the rectangle obtained from \(A_r\) by adjoining \(\sigma_{r+1}\) as the last row, so that \(\mathfrak A=\operatorname{Md.}A_{r+1}\). If \(\mathfrak q'\) is an ideal in the same class as \(\mathfrak q\) and relatively prime to \(\mathfrak q\), then there is a row \(\sigma'_r\), proportional to \(\sigma_r\), with greatest factor \(\mathfrak e_r\cdot\mathfrak q'\). Enlarge \(A_{r+1}\) by adjoining the row \(\sigma'_r\) to form a rectangle \(A_{r+2}\). From the proportionality of \(\sigma_r\) and \(\sigma'_r\), it follows that
\[ \operatorname{Rg.}A_{r+2}=\operatorname{Rg.}A_{r+1}=r \]
Further, the \(r+2\) rows of \(A_{r+2}\) have the factors
\[ \mathfrak e_1,\cdots,\mathfrak e_{r-1}, \mathfrak e_r\cdot\mathfrak q,\mathfrak d_r^2, \mathfrak e_r\mathfrak q' \]
and the product of any \(r\) of these factors is divisible by \(\mathfrak e_1\cdot\mathfrak e_2\cdots\mathfrak e_r=\mathfrak d_r\). Thus \(A_{r+2}\), like \(A_{r+1}\), has \(\mathfrak d_r\) as its \(r\)th determinantal divisor. It follows (No. 28, d)) that the row \(\sigma'_r\) belongs to the module \(\mathfrak A\). We now consider the rectangle \(A'_{r+1}\) formed from the \(r+1\) rows
\[ \sigma_1,\sigma_2,\cdots,\sigma_r,\sigma'_r \]
Among its determinants one must distinguish: 1) those in which both \(\sigma_r\) and \(\sigma'_r\) occur --- they all vanish --- ; 2) those formed from the rows \(\sigma_1,\cdots,\sigma_r\), with greatest common divisor \(\mathfrak d_r\cdot\mathfrak q\); 3) those formed from the rows \(\sigma_1,\cdots,\sigma_{r-1},\sigma'_r\), whose greatest common divisor is plainly \(\mathfrak d_r\cdot\mathfrak q'\). It follows that the rectangle \(A'_{r+1}\) has rank \(r\), and that its \(r\)th determinantal divisor equals
\[ (\mathfrak d_r\cdot\mathfrak q,\mathfrak d_r\cdot\mathfrak q') =\mathfrak d_r(\mathfrak q,\mathfrak q')=\mathfrak d_r \]
\NFolio{11}{350}But it follows (No. 28, e)) that the rows
\[ \sigma_1,\sigma_2,\cdots,\sigma_r,\sigma'_r \]
form a basis of \(\mathfrak A\), and we obtain the theorem:

\emph{Every module \(\mathfrak A\) of rank \(r\) with elementary divisors \(\mathfrak e_1,\cdots,\mathfrak e_r\) has a basis of \(r+1\) rows}
\[ \sigma_1,\sigma_2,\cdots,\sigma_r,\sigma'_r \]
\emph{with the following properties:}

1) \emph{The rows \(\sigma_1,\cdots,\sigma_{r-1}\) have as their greatest factors the elementary divisors \(\mathfrak e_1,\cdots,\mathfrak e_{r-1}\);}

2) \emph{The rows \(\sigma_r\) and \(\sigma'_r\) are proportional, and the greatest common divisor of their \(2n\) elements is \(\mathfrak e_r\).}

Such a basis will henceforth be called ``normal.''

32. Let \(\mathfrak A\) again be a module of rank \(r\geq1\), and let \(A\) be a basis of \(\mathfrak A\) consisting of the rows \(\sigma_1,\cdots,\sigma_r,\sigma_{r+1}\). Then one can specify \(r+1\) numbers \(c_1,\cdots,c_{r+1}\), not all equal to \(0\), for which
\[c_1\sigma_1+\cdots+c_{r+1}\sigma_{r+1}=0 \tag{37}\]
holds. The numbers \(c\) are determined as to their ratios. If the rectangle of determinants of order \(r\) from \(A\) is formed, its nonvanishing columns are proportional to the system \(c_1,\cdots,c_{r+1}\); the class \(\varkappa\) of the greatest common divisor
\[ \mathfrak t=(c_1,\cdots,c_{r+1}) \]
of these numbers is therefore at the same time the (column) class of \(\mathfrak A\). If the basis \(A\) is normal, the last two rows, which we again denote by \(\sigma_r,\sigma'_r\), are proportional, and relation (37) takes the simple form
\[c_r\sigma_r+c'_r\sigma'_r=0 \tag{38}\]
so that
\[\operatorname{Kl.}\mathfrak A=\operatorname{Kl.}(c_r,c'_r) \tag{39}\]
holds. If \(\mathfrak e_r\) is the \(r\)th determinantal divisor\Sic{11-7} of \(\mathfrak A\), hence the greatest common divisor of the \(2n\) elements of \(\sigma_r\) and \(\sigma'_r\), and if \(\tau,\tau'\) are two rows proportional to \(\sigma_r\) for which the greatest common divisor of the \(2n\) elements is likewise \(\mathfrak e_r\), then
\[\operatorname{Md.}(\sigma_r,\sigma'_r)=\operatorname{Md.}(\tau,\tau'). \tag{40}\]
This follows from No. 28, d), on observing that both modules have rank \(1\), have \(\mathfrak e_1\)\Sic{11-6} as their first determinantal divisor, and that the rectangle formed from \(\sigma_r,\sigma'_r,\tau,\tau'\) also has rank \(1\) and \(\mathfrak e_r\) as its first determinantal divisor. It follows from (40) that a normal basis of \(\mathfrak A\) is obtained by replacing \(\sigma_r,\sigma'_r\) by \(\tau,\tau'\).

\NFolio{11}{351}If \(\mathfrak e_r\cdot\mathfrak q\) and \(\mathfrak e_r\cdot\mathfrak q'\) are the greatest factors of \(\sigma_r\) and \(\sigma'_r\), then
\[(\mathfrak q,\mathfrak q')=1, \tag{41}\]
and the ideals \(\mathfrak q,\mathfrak q'\) belong to the same class \(\lambda\). If \(\mathfrak c_r\) and \(\mathfrak c'_r\) are the principal ideals represented by \(c_r\) and \(c'_r\), then \(\mathfrak e_r\cdot\mathfrak q\cdot\mathfrak c_r\) and \(\mathfrak e_r\cdot\mathfrak q'\cdot\mathfrak c'_r\) are the greatest factors in \(c_r\sigma_r\) and \(c'_r\sigma'_r\), and from (38) it follows that
\[ \mathfrak e_r\cdot\mathfrak q\cdot\mathfrak c_r =\mathfrak e_r\cdot\mathfrak q'\cdot\mathfrak c'_r, \qquad \mathfrak q\cdot\mathfrak c_r=\mathfrak q'\cdot\mathfrak c'_r. \]
From this and (41), it follows further that
\[ \mathfrak c_r =\mathfrak c_r\cdot(\mathfrak q,\mathfrak q') =(\mathfrak q\mathfrak c_r,\mathfrak q'\mathfrak c_r) =(\mathfrak q'\mathfrak c'_r,\mathfrak q'\mathfrak c_r) =\mathfrak q'(\mathfrak c_r,\mathfrak c'_r), \]
\[ \operatorname{Kl.}\mathfrak c_r =\operatorname{Kl.}(\mathfrak c_r,\mathfrak c'_r)\cdot \operatorname{Kl.}\mathfrak q' =\varkappa\cdot\lambda \]
and, since \(\mathfrak c_r\) is a principal ideal,
\[ \operatorname{Kl.}\mathfrak q=\lambda=\frac{1}{\varkappa}, \]
or
\[\operatorname{Kl.}\mathfrak A=\operatorname{Kl.}\frac{1}{\mathfrak q}. \tag{42}\]

Now let \(c\) and \(c'\) be any two numbers whose greatest common divisor \(\mathfrak u\) belongs to the class \(\varkappa\) (and which, even if \(\varkappa\) is the principal class, we shall assume nonzero), and let \(\mathfrak c,\mathfrak c'\) be the principal ideals represented by \(c,c'\). If we set
\[ \mathfrak t=\frac{\mathfrak c'}{\mathfrak u}, \qquad \mathfrak t'=\frac{\mathfrak c}{\mathfrak u}, \]
then \(\mathfrak t,\mathfrak t'\) are integral ideals in the class \(\frac{1}{\varkappa}\), to which \(\mathfrak q,\mathfrak q'\) also belong, and \((\mathfrak t,\mathfrak t')=1\). One can therefore determine two systems \(\tau,\tau'\), proportional to \(\sigma_r\), with greatest factors \(\mathfrak e_r\cdot\mathfrak t,\mathfrak e_r\cdot\mathfrak t'\). The systems \(c\tau\) and \(c'\tau'\) then both have greatest factor \(\mathfrak e_r\cdot\frac{\mathfrak c\mathfrak c'}{\mathfrak u}\), and hence differ only by a unit as factor. But since the systems \(\tau,\tau'\) are in any event determined only up to a unit factor, they can be chosen so that \(c\tau=-c'\tau'\), hence
\[ c\tau+c'\tau'=0 \]
The rows \(\sigma_1,\cdots,\sigma_{r-1},\tau,\tau'\) then form a normal basis of \(\mathfrak A\). We thus obtain the theorem:

\emph{If \(\mathfrak A\) is a module of rank \(r\), if \(\operatorname{Kl.}\mathfrak A=\varkappa\), and if \(c,c'\) are any two numbers whose greatest common divisor belongs to the class \(\varkappa\), then a normal basis}
\[ \sigma_1,\cdots,\sigma_r,\sigma'_r \]
\emph{of \(\mathfrak A\) can be chosen so that}
\[ c\sigma_r+c'\sigma'_r=0 \]
\emph{holds.}

33. The equivalence theorem. --- The preceding results now lead us immediately to the proof of the theorem:

\NFolio{11}{352}\emph{For the equivalence of two rectangular systems \(A\) and \(B\), it is necessary and sufficient that they agree in their elementary divisors, in their row class, and in their column class.}\footnote{Rectangles of rank \(0\) belong to no row or column class. It is immediately clear that all such rectangles, all of whose elements, elementary divisors, and determinantal divisors vanish, are mutually equivalent. They may therefore be disregarded below.}

\emph{Proof.} The necessity of the stated conditions was already proved in No. 10 and No. 14. Moreover, we see that the conditions are not independent; it follows from No. 12 that rectangles agreeing in their elementary divisors and column class (respectively, row class) must also have the same row class (respectively, column class).

Let \(A\) and \(B\) now be two rectangles (of equal or different degrees) of rank \(r\geq1\), with elementary divisors \(\mathfrak e_1,\mathfrak e_2,\cdots\) and determinantal divisors \(\mathfrak d_1,\mathfrak d_2,\cdots\), and let their column class be \(\varkappa\). We must prove the equivalence of \(A\) and \(B\). For this purpose choose two nonzero numbers \(c,c'\) whose greatest common divisor belongs to the class \(\varkappa\) (No. 7), and choose a normal basis
\[ \sigma_1,\cdots,\sigma_r,\sigma'_r \]
of \(\mathfrak A=\operatorname{Md.}A\) and a normal basis
\[ \tau_1,\cdots,\tau_r,\tau'_r \]
of \(\mathfrak B=\operatorname{Md.}B\) so that
\[c\sigma_r+c'\sigma'_r=0, \qquad c\tau_r+c'\tau'_r=0\Sic{11-9} \tag{42}\]
holds (No. 32). Let
\[ \begin{aligned} A'&=(a_{ik}) &&(i=1,\cdots,r+1;\ k=1,\cdots,n),\\ B'&=(b_{ik}) &&(i=1,\cdots,r+1;\ k=1,\cdots,n') \end{aligned} \]
be the rectangles composed from the rows \(\sigma\) and \(\tau\), respectively. Then \(A'\) and \(A\) are left-equivalent, and likewise \(B'\) and \(B\), and we need only prove the equivalence of \(A'\) and \(B'\). If we enlarge the rectangle \(A'\) by adjoining a column \(b_{1q},\cdots,b_{r+1,q}\) of \(B\)\Sic{11-8} to form a rectangle \(A'_q\), it follows from (42) that the last two rows are also proportional in \(A'_q\). Thus \(\operatorname{Rg.}A'_q=r\). Further, the rows of \(A'_q\) contain the factors
\[ \mathfrak e_1,\mathfrak e_2,\cdots,\mathfrak e_r,\mathfrak e_r, \]
and all determinants of order \(r\) from \(A'_q\) are divisible by \(\mathfrak d_r=\mathfrak e_1\cdot\mathfrak e_2\cdots\mathfrak e_r\). Therefore the \(r\)th determinantal divisor \(\mathfrak d_r\) undergoes no change in passing from \(A'\) to \(A'_q\). It follows (No. 21) that the equations \NFolio{11}{353}\[ \sum_{k=1}^{n}a_{ik}x_k=b_{iq} \qquad(i=1,\cdots,r+1) \]
are solvable in integral numbers \(p_{1q},\cdots,p_{nq}\). This holds for all \(n'\) columns of \(B'\), and gives \((r+1)n'\) equations
\[\sum_{k=1}^{n}a_{ik}p_{kq}=b_{iq} \qquad(i=1,\cdots,r+1;\ q=1,\cdots,n'). \tag{43}\]
If we put
\[ P=(p_{ik}) \qquad(i=1,\cdots,n;\ k=1,\cdots,n'), \]
then equations (43) are combined into one equation
\[ A'P=B' \]
In the same way, the existence of an equation
\[ B'Q=A' \]
can be proved. Thus the rectangles \(A'\) and \(B'\) are right-equivalent, and our theorem is proved.

34. The elementary divisors
\[ \mathfrak e_1,\mathfrak e_2,\cdots \]
of a rectangle or module form, as was shown, a sequence of ideals each of which divides the next, and of which only finitely many are nonzero. Conversely, every sequence of ideals with the stated properties is the elementary-divisor system of modules (or rectangles), indeed of modules of every class, and shall therefore be called briefly an ``elementary-divisor system.''

Let
\[ \mathfrak e_1,\mathfrak e_2,\cdots,\mathfrak e_r \]
be \(r\) nonzero ideals, each a divisor of the next; let \(\varkappa\) be an arbitrary ideal class; let \(\mathfrak q,\mathfrak q'\) be two ideals from the class reciprocal to \(\varkappa\), with \((\mathfrak q,\mathfrak q')=1\); and put \(\mathfrak e_1\cdot\mathfrak e_2\cdots\mathfrak e_k=\mathfrak d_k\) \((k=1,\cdots,r)\). If \(n\) is a natural number \(>r\), then (No. 16) we can construct a rectangle \(A_r\) of degree \(n\), with \(r\) rows \(\sigma_1,\cdots,\sigma_r\), so that these rows contain the factors
\[\mathfrak e_1,\cdots,\mathfrak e_{r-1},\mathfrak e_r\cdot\mathfrak q \tag{44}\]
and the rectangle \(A_k\) formed from the first \(k\) rows, \(k<r\), has \(k\)th determinantal divisor \(\mathfrak d_k\), while\Sic{11-10} the \(r\)th determinantal divisor of \(A_r\) becomes \(\mathfrak d_r\cdot\mathfrak q\). It is then immediately seen that the ideals listed in (44) are the elementary divisors of \(A_r\) and at the same time the greatest factors of the individual rows of \(A_r\). Since \(\mathfrak q,\mathfrak q'\) are ideals in the same class, one can determine a row \(\sigma'_r\), proportional to \(\sigma_r\), with \NFolio{11}{354}greatest factor \(\mathfrak e_r\cdot\mathfrak q'\). The rectangle \(A_{r+1}\), consisting of the rows \(\sigma_1,\cdots,\sigma_r,\sigma'_r\), then has elementary divisors
\[ \mathfrak e_1,\cdots,\mathfrak e_r, \]
and the same is true of the module \(\mathfrak A=\operatorname{Md.}A_{r+1}\). Since \(\mathfrak q,\mathfrak q'\) belong to the class \(\frac{1}{\varkappa}\), it follows from the results of No. 32 that
\[ \operatorname{Kl.}\mathfrak A=\varkappa. \]

If one wants a module of degree and rank \(r\) with elementary divisors \(\mathfrak e_1,\cdots,\mathfrak e_r\), then naturally one may not prescribe the class; for since the row class of such a module is plainly the principal class, its (column) class must become \(=\operatorname{Kl.}\mathfrak d_r\). But modules of this class can also be constructed. If, namely, one forms (by No. 16) a rectangle \(A'\) of \(r\) rows of degree \(r+1\) so that these rows have the factors \(\mathfrak e_1,\cdots,\mathfrak e_r\), and so that \(\mathfrak d_r\) becomes the \(r\)th determinantal divisor, then \(A'\) has the elementary divisors \(\mathfrak e_1,\cdots,\mathfrak e_r\); and the same is true of the rectangle \(A\) obtained from \(A'\) by interchanging rows and columns, and of the module of degree \(r\), \(\mathfrak A=\operatorname{Md.}A\).

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{12}{1912}{\texorpdfstring{Rectangular Systems and Modules in Algebraic Number Fields. II}{Rectangular Systems and Modules in Algebraic Number Fields. II}}
\PaperTitle{Rectangular Systems and Modules in Algebraic Number Fields. II\footnote{Continuation of the paper of the same title in Math. Ann. 71, pp. 328--354.}}\SourceLine{Mathematische Annalen 72 (1912), 297--345}
\begin{center} By Ernst Steinitz in Breslau. \end{center}

\section*{§ 6. Fundamental modules.}

\NFolio{12}{297}35. Least common multiple and \Example{34}greatest common divisor. --- Let \(S\) denote a system of finitely or infinitely many modules of the same degree \(n\). Those rows which occur in every one of these modules --- and there is at least one such row, the row 0 --- then form a module \(\mathfrak B\), as follows immediately from the definition of modules (No. 23). \(\mathfrak B\) is a common multiple of all the modules in \(S\), and indeed the \emph{\Example{44}least common multiple}; for every common multiple \(\mathfrak B'\) of the modules in \(S\) must, since it may contain only rows that occur in all the modules in \(S\) and hence also in \(\mathfrak B\), be a multiple of \(\mathfrak B\). The modules of the system \(S\) possess at least \emph{one} common divisor, namely the ``unit module \(\mathfrak E_n\),'' which comprises all rows of degree \(n\) and hence divides all modules of degree \(n\). Now let \(S'\) be the system of all common divisors of the modules in \(S\), and let \(\mathfrak T\) be the least common multiple of the modules in \(S'\). Then \(\mathfrak T\) has not only the property of being divisible by all common divisors of the modules in \(S\); \(\mathfrak T\) itself belongs to the common divisors. For if \(\mathfrak A\) is any module in \(S\), then \(\mathfrak A\) is a common multiple of all the modules in \(S'\), and is therefore divisible by their least common multiple \(\mathfrak T\). We shall therefore call \(\mathfrak T\) the \emph{greatest common divisor} of the modules of the system \(S\).

If \(S\) consists of finitely many modules \(\mathfrak A^{(1)}\), \(\mathfrak A^{(2)},\cdots,\mathfrak A^{(k)}\), we denote the greatest common divisor by
\[ (\mathfrak A^{(1)},\mathfrak A^{(2)},\cdots,\mathfrak A^{(k)}). \]
If \(\mathfrak A^{(i)}=\operatorname{Md.}A_i \ (i=1,2,\cdots,k)\), then, as is immediately seen, one obtains a basis of the greatest common divisor by joining the rows of the rectangles \NFolio{12}{298}\(A_i\) into a single rectangle. Every row of this module can be represented in the form \(\alpha_1+\alpha_2+\cdots+\alpha_k\), where \(\alpha_i\) (\(i=1,\cdots,k\)) is taken from the module \(\mathfrak A^{(i)}\).

For two modules \(\mathfrak A\) and \(\mathfrak B\), the equation
\[ (\mathfrak A,\mathfrak B)=\mathfrak A \]
plainly expresses that \(\mathfrak A\) divides \(\mathfrak B\). If \(A\) represents a basis of \(\mathfrak A\), \(B\) a basis of \(\mathfrak B\), and if \(r\) is the rank and \(\mathfrak d_r\) the \(r\)th determinantal divisor of \(A\), then it follows from No. 21 and No. 28d), respectively, that \(\mathfrak B\) is divisible by \(\mathfrak A\) if and only if the rectangle formed from all the rows of \(A\) and \(B\) likewise has rank \(r\) and \(r\)th determinantal divisor \(\mathfrak d_r\). If these conditions are satisfied, and if also \(\operatorname{Rg.}\mathfrak B=r\) and \(\mathfrak d_r\) is the \(r\)th determinantal divisor of \(\mathfrak B\), then \(\mathfrak A\) is likewise divisible by \(\mathfrak B\), and hence \(\mathfrak A=\mathfrak B\). Thus the following theorem holds:

\emph{If the modules \(\mathfrak A\) and \(\mathfrak B\) have the same rank \(r\) and the same \(r\)th determinantal divisor, and if \(\mathfrak B\) is divisible by \(\mathfrak A\), then \(\mathfrak A=\mathfrak B\).}

If further rows \(\sigma_1,\sigma_2,\cdots,\sigma_k\) are adjoined to a basis of a module \(\mathfrak M\), one obtains a basis of the module \(\mathfrak M'\) that is the greatest common divisor of \(\mathfrak M\) and \(\operatorname{Md.}(\sigma_1,\sigma_2,\cdots,\sigma_k)\). We put:
\[ \mathfrak M'=(\mathfrak M,\sigma_1,\sigma_2,\cdots,\sigma_k). \]
Plainly this module is unchanged if the rows \(\sigma_i\) (\(i=1,\cdots,k\)) are replaced by rows congruent to them modulo \(\mathfrak M\).

36. Fundamental modules. --- Let \(C\) be a rectangle of degree \(n\) and rank \(r\), consisting of \(m\) rows \(\sigma_1,\cdots,\sigma_m\) of integral or fractional numbers from \(\mathfrak K\). Let \(\Sigma\) be the system of all rows \(\sigma\) of the form
\[ \sigma=c_1 \sigma_1+\cdots+c_m \sigma_m,\]
where arbitrary integral or fractional numbers from \(\mathfrak K\) are admitted as the coefficients \(c\). It is known from the elements of determinant theory that a row belongs to the system \(\Sigma\) if and only if it can be adjoined to the rectangle \(C\) without increasing its rank. Infinitely many rectangles \(A\) of rank \(r\) can be formed from the rows of the system \(\Sigma\), and the entire system \(\Sigma\) is determined by every such rectangle \(A\), just as it is by \(C\). If the rectangle \(A\) is integral, it represents a basis of an (integral) module \(\mathfrak A\) of rank \(r\). In this way we obtain a system \(S\) of infinitely many modules of rank \(r\). Every module \(\mathfrak A\) in \(S\) determines the system \(\Sigma\) and hence also \(S\). For the module \(\mathfrak B\) of rank \(r\) to belong to the system determined by \(\mathfrak A\), it is necessary and sufficient that \(\operatorname{Rg.}(\mathfrak A,\mathfrak B)=r\), that is, \(=\operatorname{Rg.}\mathfrak A\). Among all these modules there is one which comprises all integral rows in \(\Sigma\) and therefore divides all modules \NFolio{12}{299}in \(S\). We call it the \emph{fundamental module} belonging to \(S\), or also to each module in \(S\); conversely, we say of every module in \(S\) that it belongs to this same fundamental module. If \(\mathfrak A\) is an arbitrary module, then henceforth \(\overline{\mathfrak A}\) shall always mean the associated fundamental module. By the foregoing, the equation \(\overline{\mathfrak A}=\overline{\mathfrak B}\) is then equivalent to the equations \(\operatorname{Rg.}\mathfrak A=\operatorname{Rg.}\mathfrak B=\operatorname{Rg.}(\mathfrak A,\mathfrak B)\). It is further seen that the fundamental module belonging to \(\mathfrak A\) can be characterized by any of the following properties:

a) \(\overline{\mathfrak A}\) consists of all (integral) rows \(\sigma\) satisfying the condition \(\operatorname{Rg.}(\mathfrak A,\sigma)=\operatorname{Rg.}\mathfrak A\),

b) \(\overline{\mathfrak A}\) consists of all integral rows which can be composed from a basis of \(\mathfrak A\) by means of integral or fractional coefficients.

Observing further that every fractional coefficient system is proportional to an integral one, b) gives:

c) \(\overline{\mathfrak A}\) consists of the row 0 and all rows proportional to some row of \(\mathfrak A\).

If \(\mathfrak A\) is a fundamental module, then \(\overline{\mathfrak A}=\mathfrak A\). It follows from a), b), and c) that any of the following properties may be used to characterize a fundamental module \(\mathfrak A\):

1) every row satisfying the condition \(\operatorname{Rg.}(\mathfrak A,\sigma)=\operatorname{Rg.}\mathfrak A\) belongs to \(\mathfrak A\);

2) every integral row composable from a basis of \(\mathfrak A\) by means of fractional numbers can also be composed by means of integral numbers;

3) every row proportional to some row of \(\mathfrak A\) itself belongs to \(\mathfrak A\).

If \(\mathfrak e_r\) is the \(r\)th elementary divisor of a module \(\mathfrak A\) of rank \(r\), and \(\sigma_1,\cdots,\sigma_r,\sigma'_r\) is a normal basis of \(\mathfrak A\), then, because \(\sigma_1,\cdots,\sigma_r\) are linearly independent, every row of \(\mathfrak A\) proportional to \(\sigma_r\) can be represented in the form \(c_r \sigma_r+c'_r \sigma'_r\), and therefore has the factor \(\mathfrak e_r\). Thus, if \(\mathfrak A\) is to be a fundamental module, 3) requires that \(\mathfrak e_r=1\). Conversely, if \(\mathfrak e_r\), and hence also the \(r\)th determinantal divisor, is assumed to be \(=1\), then every row \(\sigma\) satisfying the condition \(\operatorname{Rg.}(\mathfrak A,\sigma)=\operatorname{Rg.}\mathfrak A\) belongs to \(\mathfrak A\), because adjoining \(\sigma\) to a basis of \(\mathfrak A\) cannot change the \(r\)th determinantal divisor. Thus \(\mathfrak A\) is a fundamental module. Hence:

4) A module is a fundamental module if and only if it has no elementary divisor different from \(0\) and \(1\).

Let \(\mathfrak A\) and \(\mathfrak B\) be modules of the same rank, with \(\mathfrak A\) divisible by \(\mathfrak B\), so that \((\mathfrak A,\mathfrak B)=\mathfrak B\). It follows from \(\operatorname{Rg.}(\mathfrak A,\mathfrak B)=\operatorname{Rg.}\mathfrak A=\operatorname{Rg.}\mathfrak B\) that
\NFolio{12}{300}\[\overline{\mathfrak A}=\overline{\mathfrak B} \tag{45}\]
holds. If \(\mathfrak B\) is therefore assumed to be a fundamental module, it follows that \(\mathfrak B=\overline{\mathfrak A}\), that is,

\emph{\(\overline{\mathfrak A}\) is the only fundamental module of rank \(r\) which divides \(\mathfrak A\).}

If, on the other hand, \(\mathfrak A\) is assumed to be a fundamental module, then (45) gives \(\mathfrak A=\overline{\mathfrak B}\); and since \(\mathfrak A\) is divisible by \(\mathfrak B\) and \(\mathfrak B\) by \(\overline{\mathfrak B}\), it follows that \(\mathfrak A=\mathfrak B\). This says:

5) A fundamental module is characterized by having no divisor of the same rank other than itself.

If \(\overline{\mathfrak A}\) is a fundamental module and \(\mathfrak m\) an ideal, we denote by \(\mathfrak m\cdot\overline{\mathfrak A}\) the module comprising all rows of \(\overline{\mathfrak A}\) which contain \(\mathfrak m\) as a factor. If \(\mathfrak m=0\), the module \(0\) is to be understood by \(\mathfrak m\cdot\overline{\mathfrak A}\); otherwise \(\mathfrak m\cdot\overline{\mathfrak A}\) is a module belonging to the fundamental module \(\overline{\mathfrak A}\).

37. Fundamental modules of rank 1. --- A fundamental module of rank 1 consists of all rows proportional to a nonzero row \(\sigma\), together with the row 0. We denote it by \(\overline{\sigma}\). If \(\mathfrak A\) is a module of rank 1, \(\mathfrak e_1\) its first elementary divisor, and \(\sigma\ne0\) any row of \(\mathfrak A\), then \(\overline{\mathfrak A}=\overline{\sigma}\); every row of \(\mathfrak A\) belongs to the fundamental module \(\overline{\sigma}\) and has the factor \(\mathfrak e_1\). But every row \(\tau\) of \(\overline{\sigma}\) which contains the factor \(\mathfrak e_1\) also belongs to \(\mathfrak A\), because for such a row \(\operatorname{Rg.}(\mathfrak A,\tau)=1=\operatorname{Rg.}\mathfrak A\) and the first determinantal divisor of \((\mathfrak A,\tau)\) is equal to \(\mathfrak e_1\). According to the notation introduced at the end of No. 36, we therefore put \(\mathfrak A=\mathfrak e_1\overline{\sigma}\). We thus obtain a one-to-one relation between all nonzero ideals \(\mathfrak e\) and all modules \(\mathfrak e\overline{\sigma}\) belonging to the same fundamental module \(\overline{\sigma}\). Plainly the relation
\[(\mathfrak a\overline{\sigma},\mathfrak b\overline{\sigma})=(\mathfrak a,\mathfrak b)\cdot\overline{\sigma}. \tag{46}\]
holds here.

38. Let \(\sigma_1,\cdots,\sigma_r\) be \(r\) linearly independent rows of degree \(n\); for \(i=1,\cdots,r\), let \(\mathfrak q_i\) denote the greatest factor of \(\sigma_i\), let \(\sigma'_i\) be a row proportional to \(\sigma_i\), let \(\mathfrak q'_i\) be the greatest factor of \(\sigma'_i\), and put
\[(\mathfrak q_i,\mathfrak q'_i)=\mathfrak a_i \tag{47}\]
Then
\[\operatorname{Md.}(\sigma_i,\sigma'_i)=\mathfrak a_i\overline{\sigma}_i. \tag{48}\]
The \(r\)th determinantal divisor of the module \(\operatorname{Md.}(\sigma_1,\cdots,\sigma_r)\) is divisible by \(\mathfrak q_1\cdot\mathfrak q_2\cdots \mathfrak q_r\). If we set it equal to \(\mathfrak q_1\cdot\mathfrak q_2\cdots \mathfrak q_r\cdot\mathfrak d\), then the \(r\)th determinantal divisor of each of the \(2^r\) rectangles formed by selecting one row from every pair \(\sigma_i,\sigma'_i\) is plainly equal to the product of \(\mathfrak d\) and the greatest factors of the rows of that rectangle. The greatest common divisor of the resulting \(2^r\) products is (by equation (2))
\[ (\mathfrak q_1,\mathfrak q'_1)\cdot(\mathfrak q_2,\mathfrak q'_2)\cdots(\mathfrak q_r,\mathfrak q'_r)\cdot\mathfrak d=\mathfrak a_1\cdot\mathfrak a_2\cdots \mathfrak a_r\cdot\mathfrak d, \] \NFolio{12}{301}and this is therefore also the \(r\)th determinantal divisor of the module
\[\mathfrak M=\operatorname{Md.}(\sigma_1,\sigma'_1,\sigma_2,\sigma'_2,\cdots,\sigma_r,\sigma'_r). \tag{49}\]
By (48), this module represents the greatest common divisor of the modules \(\mathfrak a_i \overline{\sigma}_i\); hence
\[\mathfrak M=(\mathfrak a_1 \overline{\sigma}_1,\mathfrak a_2 \overline{\sigma}_2,\cdots,\mathfrak a_r \overline{\sigma}_r). \tag{50}\]
If only the rows \(\sigma_i\) are regarded as given, we can choose the proportional rows \(\sigma'_i\) so that all \(\mathfrak a_i\) become equal to \(1\). Then \(\mathfrak M=(\overline{\sigma}_1,\overline{\sigma}_2,\cdots,\overline{\sigma}_r)\) and has \(\mathfrak d\) as its \(r\)th determinantal divisor. For \(\mathfrak M\) to be a fundamental module, it is necessary and sufficient that \(\mathfrak d=1\), that is, that the \(r\)th determinantal divisor of \(\operatorname{Md.}(\sigma_1,\sigma_2,\cdots,\sigma_r)\) equal \(\mathfrak q_1\cdot\mathfrak q_2\cdots \mathfrak q_r\). This gives the theorem:

a) \emph{If \(\mathfrak A=\operatorname{Md.}(\sigma_1,\cdots,\sigma_r)\) is a module of rank \(r\), then}
\[ (\overline{\sigma}_1,\cdots,\overline{\sigma}_r) \]
\emph{is a fundamental module if and only if the \(r\)th determinantal divisor of \(\mathfrak A\) is equal to the product of the greatest factors of the rows \(\sigma_1,\cdots,\sigma_r\); in that event \((\overline{\sigma}_1,\cdots,\overline{\sigma}_r)\) is the fundamental module \(\overline{\mathfrak A}\) belonging to \(\mathfrak A\).}

(The latter follows from No. 36 because the indicated fundamental module divides \(\mathfrak A\) and has the same rank as \(\mathfrak A\).) If the assumption \(\mathfrak d=1\) is satisfied, known determinant theorems show that the \(s\)th determinantal divisor of a rectangle formed from any \(s\) of the rows \(\sigma_1,\cdots,\sigma_r\) is again equal to the product of the greatest factors of those \(s\) rows. Hence:

b) \emph{If \((\overline{\sigma}_1,\cdots,\overline{\sigma}_r)\) is a fundamental module of rank \(r\), then any \(s\) of the modules \(\overline{\sigma}_i\) have as their greatest common divisor a fundamental module of rank \(s\).}

39. We retain the notation of the preceding number and further assume that \(\mathfrak d=1\), or, equivalently, that \((\overline{\sigma}_1,\cdots,\overline{\sigma}_r)\) is a fundamental module, but drop the assumption that the ideals \(\mathfrak a_i\) in equation (47) are to equal \(1\). The module denoted by (49) and (50) then has the \(r\)th determinantal divisor \(\mathfrak a_1\cdot\mathfrak a_2 \cdots \mathfrak a_r\). Thus:

a) \emph{If \((\overline{\sigma}_1,\cdots,\overline{\sigma}_r)\) is a fundamental module of rank \(r\), then the module}
\[ \mathfrak A=(\mathfrak a_1 \overline{\sigma}_1,\cdots,\mathfrak a_r \overline{\sigma}_r) \]
\emph{has the \(r\)th determinantal divisor \(\mathfrak a_1\cdot\mathfrak a_2 \cdots \mathfrak a_r\), and, provided all \(\mathfrak a_i\ne0\),}
\[ \overline{\mathfrak A}=(\overline{\sigma}_1,\cdots,\overline{\sigma}_r). \]
This and No. 38b) further give:

b) \emph{If \(\mathfrak e_1,\cdots,\mathfrak e_r\) are \(r\) ideals, each of which divides the next, and if \((\overline{\sigma}_1,\cdots,\overline{\sigma}_r)\) is a fundamental module of rank \(r\), then the module \((\mathfrak e_1 \overline{\sigma}_1,\cdots,\mathfrak e_r \overline{\sigma}_r)\) has elementary divisors \(\mathfrak e_1,\cdots,\mathfrak e_r\).}

\NFolio{12}{302}This remains true, of course, when not all \(\mathfrak e_k\ne0\). But the following also holds:

c) \emph{If \(\mathfrak A\) is a module of rank \(r\) with elementary divisors \(\mathfrak e_1,\cdots,\mathfrak e_r\), then \(\mathfrak A\) can be represented in the form}
\[ \mathfrak A=(\mathfrak e_1 \overline{\sigma}_1,\cdots,\mathfrak e_r \overline{\sigma}_r) \]
\emph{with}
\[ \overline{\mathfrak A}=(\overline{\sigma}_1,\cdots,\overline{\sigma}_r) \]
\emph{holding.}

Indeed, if \(\sigma_1,\cdots,\sigma_r,\sigma'_r\) is a normal basis of \(\mathfrak A\), then (Nos. 29, 30, 31) the rows \(\sigma_1,\cdots,\sigma_r\) are linearly independent, and the \(r\)th determinantal divisor of the rectangle formed from them equals the product of their greatest factors. Thus the module \((\overline{\sigma}_1,\cdots,\overline{\sigma}_r)\) is a fundamental module of rank \(r\) and, since it divides \(\mathfrak A\), equals \(=\overline{\mathfrak A}\). Furthermore,
\[ \operatorname{Md.}(\sigma_r,\sigma'_r)=\mathfrak e_r \overline{\sigma}_r,\quad \operatorname{Md.}(\sigma_i)=\mathfrak e_i \overline{\sigma}_i \quad (i=1,\cdots,r-1),\]
and hence \(\mathfrak A=(\mathfrak e_1 \overline{\sigma}_1,\cdots,\mathfrak e_r \overline{\sigma}_r)\). In this representation of \(\mathfrak A\) derived from the normal basis, the modules \(\mathfrak e_1 \overline{\sigma}_1,\cdots,\mathfrak e_{r-1} \overline{\sigma}_{r-1}\) belong to the principal class because each has a one-row basis, whereas \(\mathfrak e_r \overline{\sigma}_r\) belongs to the same class as \(\mathfrak A\). More generally, however, we can show:

d) \emph{In every representation of the module \(\mathfrak A\) in the form given under c), the following relation holds:}
\[ \operatorname{Kl.}\mathfrak A=\prod_{i=1}^r \operatorname{Kl.}\mathfrak e_i \overline{\sigma}_i. \]
Indeed, let \(\mathfrak B\) be any module belonging to the fundamental module \(\overline{\mathfrak A}\), so that \(\overline{\mathfrak B}=\overline{\mathfrak A}\), and let \(\overline{\mathfrak A}=\operatorname{Md.}A\), \(\mathfrak B=\operatorname{Md.}B\). Then there is a relation of the form \(B=PA\), and since \(\operatorname{Rg.}B=\operatorname{Rg.}A\), \(\overline{\mathfrak A}\) and \(\mathfrak B\) have the same row class (No. 13). Thus first:

e) \emph{All modules belonging to the same fundamental module have the same row class;} and this, together with the theorem in No. 12, gives:

f) \emph{The (column) classes of two modules of rank \(r\) which belong to the same fundamental module are in the same ratio as the classes of their \(r\)th determinantal divisors.}

We now obtain a module \(\mathfrak B\) belonging to the fundamental module \(\overline{\mathfrak A}\) by selecting a nonzero row \(\sigma'_i\) from each of the modules \(\overline{\sigma}_i \ (i=1,\cdots,r)\) and putting
\[ \mathfrak B=\operatorname{Md.}(\sigma'_1,\cdots,\sigma'_r) \]
If \(\mathfrak b_i\) is the greatest factor of \(\sigma'_i\), it follows from No. 38a) that the \(r\)th determinantal divisor of \(\mathfrak B\) equals \(\mathfrak b_1\cdot\mathfrak b_2 \cdots \mathfrak b_r\). By theorem f), therefore,
\NFolio{12}{303}\[\frac{\operatorname{Kl.}\mathfrak A}{\operatorname{Kl.}\mathfrak B}=\operatorname{Kl.}\frac{\mathfrak e_1\cdot\mathfrak e_2 \cdots \mathfrak e_r}{\mathfrak b_1\cdot\mathfrak b_2 \cdots \mathfrak b_r}=\prod_{i=1}^r \operatorname{Kl.}\frac{\mathfrak e_i}{\mathfrak b_i}. \tag{51}\]
Furthermore \(\operatorname{Md.}(\sigma'_i)=\mathfrak b_i \overline{\sigma}_i\), and this module, like \(\mathfrak e_i \overline{\sigma}_i\), belongs to the fundamental module \(\overline{\sigma}_i\), whence
\[ \frac{\operatorname{Kl.}\mathfrak e_i \overline{\sigma}_i}{\operatorname{Kl.}\mathfrak b_i \overline{\sigma}_i}=\operatorname{Kl.}\frac{\mathfrak e_i}{\mathfrak b_i},\]
and therefore, by (51),
\[ \frac{\operatorname{Kl.}\mathfrak A}{\operatorname{Kl.}\mathfrak B}=\prod_{i=1}^r \frac{\operatorname{Kl.}\mathfrak e_i \overline{\sigma}_i}{\operatorname{Kl.}\mathfrak b_i \overline{\sigma}_i} \]
But since \(\mathfrak B\) has a basis of only \(r\) rows and each module \(\mathfrak b_i \overline{\sigma}_i\) has a basis of only one row, all these modules belong to the principal class (No. 27). The last equation therefore becomes
\[\operatorname{Kl.}\mathfrak A=\prod_{i=1}^r \operatorname{Kl.}\mathfrak e_i \overline{\sigma}_i, \tag{52}\]
which proves d).

40. The only fundamental module of degree and rank \(n\) is the unit module \(\mathfrak E_n\) comprising all rows of degree \(n\). If it is represented in the form
\[ \mathfrak E_n=(\overline{\sigma}_1,\cdots,\overline{\sigma}_n) \]
and if \(\sigma_i\) (\(i=1,\cdots,n\)) denotes a nonzero row from \(\overline{\sigma}_i\) and \(\mathfrak q_i\) its greatest factor, then (No. 38a)) \(\mathfrak q_1\cdot\mathfrak q_2 \cdots \mathfrak q_n\) is the \(n\)th determinantal divisor of the square system formed by \(\sigma_1,\sigma_2,\cdots,\sigma_n\), and hence the principal ideal represented by the determinant of this system.

Conversely, suppose that \(n\) nonzero ideals \(\mathfrak q_1,\cdots,\mathfrak q_n\) are given. By the procedure specified in No. 16 we can first determine \(n-1\) rows of degree \(n\), \(\sigma_1,\cdots,\sigma_{n-1}\), with greatest factors \(\mathfrak q_1,\cdots,\mathfrak q_{n-1}\), so that the \((n-1)\)th determinantal divisor of the rectangle formed from these rows equals \(\mathfrak q_1\cdot\mathfrak q_2 \cdots \mathfrak q_{n-1}\). If we adjoin an \(n\)th row \(\sigma_n\) consisting of \(n\) variables \(x_1,\cdots,x_n\), the determinant of the resulting square takes the form
\[c_1 x_1+\cdots+c_n x_n \tag{53}\]
and
\[ (c_1,\cdots,c_n)=\mathfrak q_1\cdot\mathfrak q_2 \cdots \mathfrak q_{n-1}. \]
If only numbers divisible by \(\mathfrak q_n\) are admitted for \(x_1,\cdots,x_n\), then the form \(c_i x_i\) represents every number divisible by \(c_i\mathfrak q_n\), and hence the form (53) represents every number divisible by
\[ (c_1\mathfrak q_n,\cdots,c_n\mathfrak q_n)=\mathfrak q_1\cdot\mathfrak q_2 \cdots \mathfrak q_n \]
If \(\mathfrak q_1\cdot\mathfrak q_2 \cdots \mathfrak q_n\) is now a principal ideal and \(d\) is a \NFolio{12}{304}number representing this principal ideal, we can choose \(\sigma_n\) so that the determinant assumes the value \(d\), and hence so that \(\mathfrak q_1 \cdots \mathfrak q_n\) is the \(n\)th determinantal divisor of the square system. By No. 38a), then, \((\overline{\sigma}_1,\cdots,\overline{\sigma}_n)=\mathfrak E_n\). Thus:

\emph{If the product of the \(n\) ideals \(\mathfrak q_1,\cdots,\mathfrak q_n\) is a principal ideal, then \(n\) rows \(\sigma_1,\cdots,\sigma_n\) having greatest factors \(\mathfrak q_1,\cdots,\mathfrak q_n\) can be chosen so that}
\[ (\overline{\sigma}_1,\cdots,\overline{\sigma}_n)=\mathfrak E_n \]
\emph{holds.}

Let \(\overline{\mathfrak A}=(\overline{\sigma},\cdots,\overline{\sigma}_r)\)\Sic{12-1} be a fundamental module of degree \(n\) and rank \(r\), \(r<n\). Select nonzero rows \(\sigma_1,\cdots,\sigma_r\) from the modules \(\overline{\sigma}_1,\cdots,\overline{\sigma}_r\), and let \(\mathfrak q_1,\cdots,\mathfrak q_r\) be the greatest factors contained in \(\sigma_1,\cdots,\sigma_r\). Then \(\mathfrak q_1\cdot\mathfrak q_2\cdots \mathfrak q_r\) is the \(r\)th determinantal divisor of the rectangle formed from the rows \(\sigma_1,\cdots,\sigma_r\). If another \(n-r\) ideals \(\mathfrak q_{r+1},\cdots,\mathfrak q_n\) are then chosen so that \(\mathfrak q_1\cdot\mathfrak q_2 \cdots \mathfrak q_n\) is a principal ideal, one can choose \(n-r\) rows \(\sigma_{r+1},\cdots,\sigma_n\) with greatest factors \(\mathfrak q_{r+1},\cdots,\mathfrak q_n\) so that \((\overline{\sigma}_1,\cdots,\overline{\sigma}_n)=\mathfrak E_n\). Then \(\overline{\mathfrak B}=(\overline{\sigma}_{r+1},\cdots,\overline{\sigma}_n)\) is a fundamental module of rank \(n-r\), and \((\overline{\mathfrak A},\overline{\mathfrak B})=\mathfrak E_n\). \emph{Thus for every fundamental module \(\overline{\mathfrak A}\) of degree \(n\) and rank \(r\), one can give fundamental modules \(\mathfrak B\)\Sic{12-2} of degree \(n\) and rank \(n-r\) such that \((\overline{\mathfrak A},\overline{\mathfrak B})=\mathfrak E_n\).} We add: \emph{the classes of the modules \(\overline{\mathfrak A}\) and \(\overline{\mathfrak B}\) are always reciprocal.} For if we put
\[ \overline{\mathfrak A}=(\overline{\sigma}_1,\cdots,\overline{\sigma}_r),\qquad \overline{\mathfrak B}=(\overline{\sigma}_{r+1},\cdots,\overline{\sigma}_n),\]
then No. 39d) gives
\[ \operatorname{Kl.}\overline{\mathfrak A}\cdot\operatorname{Kl.}\overline{\mathfrak B}=\prod_{i=1}^n \operatorname{Kl.}\overline{\sigma}_i=\operatorname{Kl.}(\overline{\sigma}_1,\cdots,\overline{\sigma}_n)=\operatorname{Kl.}\mathfrak E_n. \]
This, however, is the principal class.

41. \emph{A module of degree \(n\) with elementary divisors \(\mathfrak e_k\) can always be represented in the form}
\[\mathfrak A=(\mathfrak e_1 \overline{\sigma}_1,\cdots,\mathfrak e_n \overline{\sigma}_n) \tag{54}\]
\emph{in such a way that \((\overline{\sigma}_1,\cdots,\overline{\sigma}_n)=\mathfrak E_n\).}

Indeed, if \(\operatorname{Rg.}\mathfrak A=r\), we may first put (No. 39c))
\[\mathfrak A=(\mathfrak e_1 \overline{\sigma}_1,\cdots,\mathfrak e_r \overline{\sigma}_r) \tag{55}\]
where \((\overline{\sigma}_1,\cdots,\overline{\sigma}_r)=\overline{\mathfrak A}\). In the case \(r=n\), we have \(\overline{\mathfrak A}=\mathfrak E_n\). But if \(r<n\), we can choose a fundamental module \(\overline{\mathfrak B}=(\overline{\sigma}_{r+1},\cdots,\overline{\sigma}_n)\) of rank \(n-r\) so that
\[ (\overline{\mathfrak A},\overline{\mathfrak B})=(\overline{\sigma}_1,\cdots,\overline{\sigma}_n)=\mathfrak E_n \]
Since \(\mathfrak e_{r+1}=\mathfrak e_{r+2}=\cdots=0\), equation (55) can also be written in the form (54).

\NFolio{12}{305}Now let \(\mathfrak m\) be any nonzero ideal. Then the first \(n\) elementary divisors of the module
\[ (\mathfrak m\overline{\sigma}_1,\mathfrak m\overline{\sigma}_2,\cdots,\mathfrak m\overline{\sigma}_n) \]
are equal to \(\mathfrak m\); every row of this module contains the factor \(\mathfrak m\), but, as follows from No. 28d), this module also comprises all rows of degree \(n\) which contain the factor \(\mathfrak m\). Hence
\[ (\mathfrak m\overline{\sigma}_1,\mathfrak m\overline{\sigma}_2,\cdots,\mathfrak m\overline{\sigma}_n)=\mathfrak m\mathfrak E_n. \]
Taking into account the equation
\[ (\mathfrak e_i\overline{\sigma}_i,\mathfrak m\overline{\sigma}_i)=(\mathfrak e_i,\mathfrak m)\cdot\overline{\sigma}_i,\]
which remains valid when \(\mathfrak e_i=0\), it follows that
\[ (\mathfrak A,\mathfrak m\mathfrak E_n)=((\mathfrak e_1,\mathfrak m)\overline{\sigma}_1,(\mathfrak e_2,\mathfrak m)\overline{\sigma}_2,\cdots,(\mathfrak e_n,\mathfrak m)\overline{\sigma}_n). \]
We have thus shown:

\emph{If the module \(\mathfrak A\) of degree \(n\) has elementary divisors \(\mathfrak e_k\), then \((\mathfrak A,\mathfrak m\mathfrak E_n)\) has elementary divisors \((\mathfrak e_k,\mathfrak m)\) (\(k=1,\cdots,n\)).}

42. Relative basis. --- The concepts of \emph{basis} and \emph{rank of a module} admit a very simple generalization. If \(\mathfrak A\) and \(\mathfrak M\) are modules of the same degree, we say that the rows
\[\alpha,\cdots,\alpha_m\Sic{12-3} \tag{56}\]
belonging to \(\mathfrak A\) form a \emph{(relative) basis of} ``\(\mathfrak A|\mathfrak M\)'' --- read: ``\(\mathfrak A\) relative to \(\mathfrak M\)'' --- if for every row \(\alpha\) of \(\mathfrak A\) there is a congruence of the form
\[ \alpha\equiv c_1\alpha_1+\cdots+c_m\alpha_m \quad\operatorname{mod.}\mathfrak M \]
or, what plainly says the same thing, if \(\mathfrak A\) is divisible by the module
\[\mathfrak A'=(\mathfrak M,\alpha_1,\cdots,\alpha_m) \tag{57}\]
Since in every case \(\mathfrak A'\) divides \(\mathfrak M\), if (56) represents a basis of \(\mathfrak A|\mathfrak M\), then \((\mathfrak A,\mathfrak M)\) will also be divisible by \(\mathfrak A'\). Equation (57), however, shows that \(\mathfrak A'\) is divisible by \((\mathfrak A,\mathfrak M)\). Thus the assertion that the rows \(\alpha_1,\cdots,\alpha_m\) belonging to \(\mathfrak A\) form a basis of \(\mathfrak A|\mathfrak M\) finds its exact expression in the equation
\[(\mathfrak M,\alpha_1,\cdots,\alpha_m)=(\mathfrak A,\mathfrak M). \tag{58}\]

Again assume that \(\alpha_1,\cdots,\alpha_m\) is a basis of \(\mathfrak A|\mathfrak M\). These rows then also belong to the module \((\mathfrak A,\mathfrak M)\), and since \((\mathfrak A,\mathfrak M)\) divides \(\mathfrak M\),
\[ (\mathfrak M,\alpha_1,\cdots,\alpha_m)=(\mathfrak A,\mathfrak M)=((\mathfrak A,\mathfrak M),\mathfrak M),\]
which says that the rows \(\alpha_1,\cdots,\alpha_m\) also form a basis of \((\mathfrak A,\mathfrak M)|\mathfrak M\). Conversely, if \(\alpha'_1,\cdots,\alpha'_m\) is any basis of \((\mathfrak A,\mathfrak M)|\mathfrak M\), so that
\[(\mathfrak M,\alpha'_1,\cdots,\alpha'_m)=(\mathfrak A,\mathfrak M), \tag{59}\] \NFolio{12}{306}then each row \(\alpha'_i\) can be written in the form \(\alpha'_i=\alpha_i+\mu_i\), where \(\alpha_i\) belongs to \(\mathfrak A\) and \(\mu_i\) to \(\mathfrak M\). We then have \(\alpha_i\equiv\alpha'_i\quad\operatorname{mod.}\mathfrak M\), and
\[ (\mathfrak M,\alpha_1,\cdots,\alpha_m)=(\mathfrak M,\alpha'_1,\cdots,\alpha'_m)=(\mathfrak A,\mathfrak M),\]
that is, the rows \(\alpha_1,\cdots,\alpha_m\) form a basis of \(\mathfrak A|\mathfrak M\).

For some investigations, the minimum number of rows of a module \(\mathfrak A\) which must be adjoined to a module \(\mathfrak M\) in order to obtain \((\mathfrak A,\mathfrak M)\) is of interest. This number is \(0\) when \(\mathfrak A\) is divisible by \(\mathfrak M\); otherwise it indicates the minimum number of rows a basis of \(\mathfrak A|\mathfrak M\) must contain. From the foregoing discussion it is clear that this minimum number is unchanged if the module \(\mathfrak M\)\Sic{12-17} is replaced by \((\mathfrak A,\mathfrak M)\).

43. Relative rank. --- What we have just defined as a basis of \(\mathfrak A|\mathfrak M\) is a basis of \(\mathfrak A\) in the ordinary sense if we take the module 0 for \(\mathfrak M\). In a similar way we now define the concept of \emph{(relative) rank of \(\mathfrak A|\mathfrak M\)} so that, when \(\mathfrak M=0\), it coincides with the ordinary concept of rank. Namely, we put
\[ \operatorname{Rg.}\mathfrak A|\mathfrak M=r,\]
if \(r\) is the least number having the property that, among any \(r+1\) rows \(\alpha_1,\cdots,\alpha_{r+1}\) of \(\mathfrak A\), there is always a congruence
\[c_1\alpha_1+\cdots+c_{r+1}\alpha_{r+1}\equiv0\quad\operatorname{mod.}\mathfrak M \tag{60}\]
in which not all coefficients vanish. For every divisor \(\mathfrak T\) of \(\mathfrak A\), plainly
\[ \operatorname{Rg.}\mathfrak T|\mathfrak M\geq\operatorname{Rg.}\mathfrak A|\mathfrak M,\]
and thus also for \(\mathfrak T=(\mathfrak A,\mathfrak M)\). Conversely, if \(\operatorname{Rg.}\mathfrak A|\mathfrak M=r\) and \(\alpha'_1,\cdots,\alpha'_{r+1}\) are rows of \((\mathfrak A,\mathfrak M)\), rows \(\alpha_1,\cdots,\alpha_{r+1}\) can be chosen within \(\mathfrak A\) so that
\[\alpha_i\equiv\alpha'_i\quad\operatorname{mod.}\mathfrak M\qquad(i=1,\cdots,r+1) \tag{61}\]
There is now a relation of the form (60) among \(\alpha_1,\cdots,\alpha_{r+1}\), and by (61) it remains valid when \(\alpha_i\) is replaced by \(\alpha'_i\). Hence \(\operatorname{Rg.}(\mathfrak A,\mathfrak M)|\mathfrak M\) cannot be \(>r\) either, and therefore
\[\operatorname{Rg.}\mathfrak A|\mathfrak M=\operatorname{Rg.}(\mathfrak A,\mathfrak M)|\mathfrak M. \tag{62}\]

Let \(\mathfrak A\) be a divisor of \(\mathfrak M\), \(\operatorname{Rg.}\mathfrak A|\mathfrak M=r\), and \(\operatorname{Rg.}\mathfrak M=s\). Assume \(r>0\), \(s>0\). Then we can choose \(r\) rows \(\alpha_1,\cdots,\alpha_r\) from \(\mathfrak A\) and \(s\) rows \(\mu_1,\cdots,\mu_s\) from \(\mathfrak M\) so that there is no linear congruence modulo \(\mathfrak M\) among the rows \(\alpha\) and no linear equation among the rows \(\mu\). Then there is also no linear equation among the \(r+s\) rows \(\alpha_1,\cdots,\alpha_r\), \(\mu_1,\cdots,\mu_s\), all of which belong to \(\mathfrak A\). For from such an equation
\[c_1\alpha_1+\cdots+c_r\alpha_r+c_{r+1}\mu_1+\cdots+c_{r+s}\mu_s=0 \tag{63}\] \NFolio{12}{307}there would first follow the congruence
\[ c_1 \alpha_1+\cdots+c_r \alpha_r\equiv0 \quad\operatorname{mod.}\mathfrak M,\]
from this
\[ c_1=c_2=\cdots=c_r=0,\]
from this and (63)
\[ c_{r+1} \mu_1+\cdots+c_{r+s} \mu_s=0 \]
and hence
\[ c_{r+1}=c_{r+2}=\cdots=c_{r+s}=0 \]
This proves that
\[\operatorname{Rg.}\mathfrak A\geq r+s \tag{64}\]
Further, if \(\alpha\) is an arbitrary row of \(\mathfrak A\), then, since \(\operatorname{Rg.}\mathfrak A|\mathfrak M=r\), there is a linear congruence mod. \(\mathfrak M\) among \(\alpha,\alpha_1,\cdots,\alpha_{r+1}\),\Sic{12-4} which we can write in the form
\[c \alpha\equiv q_1 \alpha_1+\cdots+q_r \alpha_r \quad\operatorname{mod.}\mathfrak M \tag{65}\]
Here \(c\) cannot be \(0\), because otherwise all the coefficients on the right-hand side would also have to vanish. Put
\[c \alpha=q_1 \alpha_1+\cdots+q_r \alpha_r+\mu, \tag{66}\]
Then \(\mu\) belongs to the module \(\mathfrak M\), and there is a linear equation among \(\mu\), \(\mu_1,\cdots,\mu_s\),
\[c' \mu=c_{r+1} \mu_1+\cdots+c_{r+s} \mu_s, \tag{67}\]
in which again \(c'\ne0\). From (65), (66), and (67), if we put
\[ c' q_i=c_i \qquad (i=1,\cdots,r) \]
it follows that
\[c c' \alpha=c_1 \alpha_1+\cdots+c_r \alpha_r+c_{r+1} \mu_1+\cdots+c_{r+s} \mu_s, \tag{68}\]
and this equation shows that every row of the module \(\mathfrak A\) can be composed from \(\alpha_1,\cdots,\alpha_r\), \(\mu_1,\cdots,\mu_s\) by means of integral or fractional numbers. Hence \(\operatorname{Rg.}\mathfrak A\leq r+s\), and therefore, by (64),
\[ \operatorname{Rg.}\mathfrak A=r+s=\operatorname{Rg.}\mathfrak A|\mathfrak M+\operatorname{Rg.}\mathfrak M. \]
It is immediately seen that this proof also applies when \(r\) or \(s\) equals \(0\). Thus the equation \(\operatorname{Rg.}\mathfrak A=\operatorname{Rg.}\mathfrak A|\mathfrak M+\operatorname{Rg.}\mathfrak M\) always holds when \(\mathfrak A\) is a divisor of \(\mathfrak M\). If \(\mathfrak A\) and \(\mathfrak M\) are arbitrary modules of the same degree, then \((\mathfrak A,\mathfrak M)\) is nevertheless a divisor of \(\mathfrak M\), and hence, using (62),
\[ \operatorname{Rg.}(\mathfrak A,\mathfrak M)=\operatorname{Rg.}(\mathfrak A,\mathfrak M)|\mathfrak M+\operatorname{Rg.}\mathfrak M=\operatorname{Rg.}\mathfrak A|\mathfrak M+\operatorname{Rg.}\mathfrak M \]
or
\[\operatorname{Rg.}\mathfrak A|\mathfrak M=\operatorname{Rg.}(\mathfrak A,\mathfrak M)-\operatorname{Rg.}\mathfrak M. \tag{69}\]

Again let \(\mathfrak A\) and \(\mathfrak M\) be arbitrary modules of the same degree, and put \((\mathfrak A,\mathfrak M)=\mathfrak T\). Every row belonging to the fundamental module \(\overline{\mathfrak A}\) can be composed from the rows of a basis of \(\mathfrak A\) and, since \(\mathfrak T\) is a divisor of \(\mathfrak A\), also from \NFolio{12}{308}the rows of a basis of \(\mathfrak T\) by means of integral or fractional coefficients, and hence belongs to \(\overline{\mathfrak T}\). Thus \(\overline{\mathfrak A}\), and for the same reason \(\overline{\mathfrak M}\), is divisible by \(\overline{\mathfrak T}\); hence \(\overline{\mathfrak T}\) is a divisor of \((\overline{\mathfrak A},\overline{\mathfrak M})\),
\[ \operatorname{Rg.}\overline{\mathfrak T}\geq\operatorname{Rg.}(\overline{\mathfrak A},\overline{\mathfrak M}) \]
and, since \((\overline{\mathfrak A},\overline{\mathfrak M})\) is a divisor of \((\mathfrak A,\mathfrak M)\),
\[ \operatorname{Rg.}(\overline{\mathfrak A},\overline{\mathfrak M})\geq\operatorname{Rg.}(\mathfrak A,\mathfrak M). \]
Since \((\mathfrak A,\mathfrak M)=\mathfrak T\) and \(\operatorname{Rg.}\mathfrak T=\operatorname{Rg.}\overline{\mathfrak T}\), it follows that
\[ \operatorname{Rg.}(\overline{\mathfrak A},\overline{\mathfrak M})\geq\operatorname{Rg.}(\mathfrak A,\mathfrak M)=\operatorname{Rg.}\mathfrak T=\operatorname{Rg.}\overline{\mathfrak T}\geq\operatorname{Rg.}(\overline{\mathfrak A},\overline{\mathfrak M}),\]
and therefore
\[ \operatorname{Rg.}(\mathfrak A,\mathfrak M)=\operatorname{Rg.}(\overline{\mathfrak A},\overline{\mathfrak M}). \]
From this and (69) it further follows that
\[ \operatorname{Rg.}\mathfrak A|\mathfrak M=\operatorname{Rg.}(\mathfrak A,\mathfrak M)-\operatorname{Rg.}\mathfrak M=\operatorname{Rg.}(\overline{\mathfrak A},\overline{\mathfrak M})- \operatorname{Rg.}\overline{\mathfrak M}=\operatorname{Rg.}\overline{\mathfrak A}|\overline{\mathfrak M}, \]
hence
\[\operatorname{Rg.}\mathfrak A|\mathfrak M=\operatorname{Rg.}\overline{\mathfrak A}|\overline{\mathfrak M}. \tag{70}\]
This equation shows that the relative rank \(\operatorname{Rg.}\mathfrak A|\mathfrak M\) is unchanged when each of the modules \(\mathfrak A,\mathfrak M\) is replaced by a module belonging to the same fundamental module.

An equation of the form
\[ \operatorname{Rg.}\mathfrak A|\mathfrak M=0 \]
expresses that for every row \(\alpha\) of \(\mathfrak A\) there is a congruence
\[ c\alpha\equiv0\quad\operatorname{mod.}\mathfrak M\qquad(c\ne0) \]
But since \(\alpha\) and \(c\alpha\) are proportional rows, this congruence says that \(\alpha\) must belong to the module \(\overline{\mathfrak M}\) (No. 36c)). Thus the equation \(\operatorname{Rg.}\mathfrak A|\mathfrak M=0\), like \((\mathfrak A,\overline{\mathfrak M})=\overline{\mathfrak M}\), represents the condition that \(\mathfrak A\) is a multiple of \(\overline{\mathfrak M}\). It follows from the generally valid equation \(\operatorname{Rg.}(\mathfrak A|\mathfrak M)=\operatorname{Rg.}(\overline{\mathfrak A}|\mathfrak M)\)\Sic{12-5} that \(\overline{\mathfrak A}\) is then also divisible by \(\overline{\mathfrak M}\).

\section*{§ 7. The divisibility conditions.}

44. In No. 27 it was shown that a module of rank \(r\) always has a basis of \(r+1\) rows. If the module belongs to the principal class, then an irreducible basis even consists of only \(r\) rows, and therefore, in forming a basis of \(r+1\) rows, one may choose one row within the module quite arbitrarily. We shall now prove generally:

\NFolio{12}{309}\emph{In forming an \((r+1)\)-rowed basis of a module \(\mathfrak A\) of rank \(r\), \emph{one row} within \(\mathfrak A\) may be chosen arbitrarily; only, if \(\mathfrak A\) does not belong to the principal class, it must be taken different from \(0\).}

The necessity of the last restriction is clear. For if one row of the basis is \(0\), the basis is reducible; on the other hand, a basis of \(r+1\) rows of a module of rank \(r\) not belonging to the principal class is irreducible. Now let
\[ \alpha_1,\cdots,\alpha_{r+1} \]
be a basis of \(\mathfrak A\), and let \(\alpha\ne0\) be a row of \(\mathfrak A\). Then there is an equation of the form
\[\alpha=a_1 \alpha_1+\cdots+a_{r+1} \alpha_{r+1}, \tag{71}\]
and also an equation
\[0=b_1 \alpha_1+\cdots+b_{r+1} \alpha_{r+1}, \tag{72}\]
in which not all coefficients \(b\) vanish. Since only their ratios matter, these coefficients may be chosen so that their greatest common divisor is relatively prime to the greatest common divisor of the coefficients \(a\) in (71). The coefficient system in the linear forms
\[ a_1 x+b_1 y,\cdots,a_{r+1} x+b_{r+1} y \]
is then relatively prime, its rank is \(2\) (because \(\alpha\ne0\)), and therefore (No. 15) values \(x_0,y_0\) can be substituted for \(x,y\) such that the numbers
\[c_1=a_1 x_0+b_1 y_0,\cdots,c_{r+1}=a_{r+1} x_0+b_{r+1} y_0 \tag{73}\]
are relatively prime. It follows (No. 28a)) that \(\mathfrak A\) has a basis consisting of \(c_1 \alpha_1+\cdots+c_{r+1} \alpha_{r+1}\) and another \(r\) rows \(\beta_1,\cdots,\beta_r\) from \(\mathfrak A\). But by (71), (72), and (73),
\[ c_1 \alpha_1+\cdots+c_{r+1} \alpha_{r+1}=x_0 \alpha,\]
and since the rows
\[ x_0 \alpha,\beta_1,\cdots,\beta_r \]
thus form a basis of \(\mathfrak A\), the same is true of the rows
\[ \alpha,\beta_1,\cdots,\beta_r. \]

45. Stage of one module relative to another. --- We use the notation
\[ \operatorname{St.}\mathfrak A|\mathfrak M \]
(\emph{stage of} \(\mathfrak A|\mathfrak M\)) only when
\[ \operatorname{Rg.}\mathfrak A|\mathfrak M=0,\]
so that \(\mathfrak A\) is divisible by \(\overline{\mathfrak M}\) (No. 43). We then understand \(\operatorname{St.}\mathfrak A|\mathfrak M\) to mean the minimum number of rows that must be adjoined to \(\mathfrak M\) in order to obtain \((\mathfrak A,\mathfrak M)\). By (62), the assumption \(\operatorname{Rg.}\mathfrak A|\mathfrak M=0\) implies that also \NFolio{12}{310}\(\operatorname{Rg.}(\mathfrak A,\mathfrak M)|\mathfrak M=0\); and by the final discussion in No. 42, the number here denoted by \(\operatorname{St.}\mathfrak A|\mathfrak M\) remains unchanged when \(\mathfrak A\) is replaced by \((\mathfrak A,\mathfrak M)\). Thus
\[\operatorname{St.}\mathfrak A|\mathfrak M=\operatorname{St.}(\mathfrak A,\mathfrak M)|\mathfrak M. \tag{74}\]
If \(\operatorname{St.}\mathfrak A|\mathfrak M=0\), then \(\mathfrak A\) is divisible by \(\mathfrak M\), and conversely.

In general,
\[\operatorname{St.}\mathfrak A|\mathfrak M\leq\operatorname{Rg.}\mathfrak A. \tag{75}\]
Indeed, put \(\operatorname{Rg.}\mathfrak A=r\). When \(r=0\), \(\mathfrak A=0\) and is therefore divisible by \(\mathfrak M\), and hence \(\operatorname{St.}\mathfrak A|\mathfrak M=0\). Now let \(r>0\), and let \(\alpha\) be a nonzero row of \(\mathfrak A\). Since the fundamental module \(\overline{\mathfrak M}\) is assumed to be a divisor of \(\mathfrak A\), \(\alpha\) also belongs to \(\overline{\mathfrak M}\). We can therefore choose a number \(c\ne0\) such that \(c\alpha\) belongs to \(\mathfrak M\), and then a basis of \(\mathfrak A\) consisting of \(c\alpha\) and another \(r\) rows \(\alpha_1,\cdots,\alpha_r\) (No. 44). But then
\[ (\mathfrak M,c\alpha)=\mathfrak M,\qquad (\mathfrak M,\alpha_1,\cdots,\alpha_r)=(\mathfrak M,c\alpha,\alpha_1,\cdots,\alpha_r)=(\mathfrak M,\mathfrak A),\]
and thus the minimum number of rows whose adjunction to \(\mathfrak M\) yields \((\mathfrak M,\mathfrak A)\) is \(\leq r\), which was to be proved.

46. Let \(\operatorname{Rg.}\mathfrak A|\mathfrak M=0\) and \(\operatorname{Rg.}\mathfrak B|\mathfrak M=0\). We prove:

\emph{If \(\mathfrak A\) is a divisor of \(\mathfrak B\), then}
\[\operatorname{St.}\mathfrak B|\mathfrak M\leq\operatorname{St.}\mathfrak A|\mathfrak M. \tag{76}\]
This is self-evident when \(\operatorname{St.}\mathfrak B|\mathfrak M=0\); we therefore now assume \(\operatorname{St.}\mathfrak B|\mathfrak M>0\). Then \(\mathfrak M\) is not a divisor of \(\mathfrak B\), hence not a divisor of \(\mathfrak A\) either, and consequently \(\operatorname{St.}\mathfrak A|\mathfrak M>0\). Put
\[\begin{cases} \operatorname{St.}\mathfrak A|\mathfrak M=s,& \operatorname{St.}\mathfrak B|\mathfrak M=t,\\ (\mathfrak A,\mathfrak M)=\mathfrak A',& (\mathfrak B,\mathfrak M)=\mathfrak B',\end{cases} \tag{77}\]
Then
\[\begin{cases} \operatorname{Rg.}\mathfrak A'|\mathfrak M=0,& \operatorname{Rg.}\mathfrak B'|\mathfrak M=0,\\ \operatorname{St.}\mathfrak A'|\mathfrak M=s,& \operatorname{St.}\mathfrak B'|\mathfrak M=t \end{cases} \tag{78}\]
and \(\mathfrak A'\) is a divisor of \(\mathfrak B'\). Now let (No. 42)
\[ \alpha_1,\cdots,\alpha_s \]
be a basis of \(\mathfrak A'|\mathfrak M\), and let
\[ \beta'_1,\cdots,\beta'_t \]
be a basis of \(\mathfrak B'|\mathfrak M\). Since the rows \(\beta'_1,\cdots,\beta'_t\) also belong to the module \(\mathfrak A'\), there are \(t\) congruences
\[ \beta'_i\equiv\sum_{k=1}^sc_{ik}\alpha_k\quad\operatorname{mod.}\mathfrak M \qquad(i=1,\cdots,t); \]
and if we put
\[\sum_{k=1}^sc_{ik}\alpha_k=\beta_i \qquad(i=1,\cdots,t) \tag{79}\]

\NFolio{12}{311}then it follows from the congruences \(\beta_i\equiv\beta'_i \quad\operatorname{mod.}\mathfrak M\) and the fact that \(\mathfrak B'\) is a divisor of \(\mathfrak M\) that the rows
\[ \beta_1,\cdots,\beta_t \]
also belong to the module \(\mathfrak B'\) and form a basis of \(\mathfrak B'|\mathfrak M\). If we therefore put
\[ \operatorname{Md.}(\beta_1,\cdots,\beta_t)=\mathfrak B'',\]
then
\[\quad (\mathfrak M,\mathfrak B'')=(\mathfrak M,\beta_1,\cdots,\beta_t)=\mathfrak B', \tag{80}\]
and \(\mathfrak B''\) is divisible by \(\mathfrak B'\) and hence also by \(\overline{\mathfrak M}\). Equations (80) and (78) further give
\[ \operatorname{St.}\mathfrak B''|\mathfrak M=\operatorname{St.}\mathfrak B'|\mathfrak M=t,\]
and therefore, by (75),
\[ t\leq\operatorname{Rg.}\mathfrak B''. \]
But since by (79) the basis rows \(\beta_1,\cdots,\beta_t\) of \(\mathfrak B''\) can be composed from the \(s\) rows \(\alpha_1,\cdots,\alpha_s\), \(\operatorname{Rg.}\mathfrak B''\) cannot be \(>s\), and we obtain
\[ t\leq s,\]
which was to be proved.

47. Let \(\mathfrak A\) be a module of degree \(n\), and let \(\mathfrak m\) be a nonzero ideal. Then \(n=\operatorname{Rg.}\mathfrak m \mathfrak E_n=\operatorname{Rg.}(\mathfrak A,\mathfrak m \mathfrak E_n)\), and hence by (69), \(\operatorname{Rg.}\mathfrak A|\mathfrak m \mathfrak E_n=0\). We now wish to determine the number \(s=\operatorname{St.}\mathfrak A|\mathfrak m \mathfrak E_n\). For this purpose let \(\mathfrak e_k\) (\(k=1,\cdots\)) denote the elementary divisors of \(\mathfrak A\), let \(r\) be the number of those not divisible by \(\mathfrak m\), represent \(\mathfrak A\) in the form
\[ \mathfrak A=(\mathfrak e_1 \overline{\sigma}_1,\cdots,\mathfrak e_n \overline{\sigma}_n) \]
so that \((\overline{\sigma}_1,\cdots,\overline{\sigma}_n)=\mathfrak E_n\), and put
\[ (\mathfrak A,\mathfrak m \mathfrak E_n)=\mathfrak A',\quad (\mathfrak e_k,\mathfrak m)=\mathfrak e'_k \qquad (k=1,\cdots,n). \]
Then \(\mathfrak A'=(\mathfrak e'_1 \overline{\sigma}_1,\cdots,\mathfrak e'_n \overline{\sigma}_n)\) and has elementary divisors \(\mathfrak e'_k\). If \(r=0\), so that already \(\mathfrak e_1\) is divisible by \(\mathfrak m\), then \(\mathfrak A'=\mathfrak m \mathfrak E_n\), \(\mathfrak A\) is a multiple of \(\mathfrak m \mathfrak E_n\), and hence \(s=\operatorname{St.}\mathfrak A|\mathfrak m \mathfrak E_n=0\). If, however, \(r>0\), the first \(r\) elementary divisors of \(\mathfrak A'\) are proper divisors of \(\mathfrak m\) and the following \(n-r\) are equal to \(\mathfrak m\). In this case put
\[ (\mathfrak e'_1 \overline{\sigma}_1,\cdots,\mathfrak e'_r \overline{\sigma}_r)=\mathfrak A'',\]
Then \(\operatorname{Rg.}\mathfrak A''=r\), \((\mathfrak A'',\mathfrak m \mathfrak E_n)=\mathfrak A'=(\mathfrak A,\mathfrak m \mathfrak E_n)\), and hence by (74), (75),
\[ s=\operatorname{St.}\mathfrak A|\mathfrak m \mathfrak E_n=\operatorname{St.}\mathfrak A''|\mathfrak m \mathfrak E_n\leq\operatorname{Rg.}\mathfrak A''=r,\]
so that \(s\leq r\).

Conversely, if \(\alpha_1,\cdots,\alpha_s\) is a basis of \(\mathfrak A|\mathfrak m \mathfrak E_n\), and if
\[ \operatorname{Md.}(\alpha_1,\cdots,\alpha_s)=\mathfrak A''' \]
is put, then \((\mathfrak A''',\mathfrak m \mathfrak E_n)=(\mathfrak A,\mathfrak m \mathfrak E_n)=\mathfrak A'\). But \(\operatorname{Rg.}\mathfrak A'''\leq s\), and hence at most \(s\) elementary divisors of \(\mathfrak A'''\) are nonzero, \NFolio{12}{312}and consequently at most \(s\) elementary divisors of \(\mathfrak A'=(\mathfrak A''',\mathfrak m\mathfrak E_n)\) are proper divisors of \(\mathfrak m\). Since the number of these elementary divisors is \(r\), it now follows that \(r\leq s\). Thus \(s=r\), that is:

\emph{\(\operatorname{St.}\mathfrak A|\mathfrak m\mathfrak E_n\) is equal to the number of elementary divisors of \(\mathfrak A\) not divisible by \(\mathfrak m\).}

48. Let \(\mathfrak A\) and \(\mathfrak B\) be modules of degree \(n\), with \(\mathfrak A\) a divisor of \(\mathfrak B\). Let \(\mathfrak A\) have elementary divisors \(\mathfrak a_k\), and \(\mathfrak B\) elementary divisors \(\mathfrak b_k\) (\(k=1,\cdots\)). Then \(\operatorname{Rg.}\mathfrak B\leq\operatorname{Rg.}\mathfrak A\), and consequently, if \(\mathfrak a_k=0\), then also \(\mathfrak b_k=0\). If \(\mathfrak a_k\ne0\), then (No. 46)
\[\operatorname{St.}\mathfrak B|\mathfrak a_k\mathfrak E_n\leq\operatorname{St.}\mathfrak A|\mathfrak a_k\mathfrak E_n. \tag{81}\]
Since at most the first \(k-1\) elementary divisors of \(\mathfrak A\) are not divisible by \(\mathfrak a_k\), No. 47 gives \(\operatorname{St.}\mathfrak A|\mathfrak a_k\mathfrak E_n\leq k-1\), and hence by (81) the number of elementary divisors of \(\mathfrak B\) not divisible by \(\mathfrak a_k\) is likewise at most \(k-1\). Consequently \(\mathfrak b_k\) is divisible by \(\mathfrak a_k\). Thus:

\emph{If the module \(\mathfrak B\) is divisible by the module \(\mathfrak A\), then every elementary divisor of \(\mathfrak B\) is divisible by the corresponding elementary divisor of \(\mathfrak A\).}

49. \emph{The divisibility conditions.}

\emph{For the rectangle \(B\) to be divisible by the rectangle \(A\), it is necessary that every elementary divisor of \(B\) be divisible by the corresponding one of \(\mathfrak A\). This condition is also sufficient if \(\operatorname{Rg.}A\ne\operatorname{Rg.}B\), that is, if \(\operatorname{Rg.}A>\operatorname{Rg.}B\). If, however, \(\operatorname{Rg.}A=\operatorname{Rg.}B=r\), one further condition is necessary and sufficient: if \(\mathfrak d_r\) and \(\mathfrak d'_r\) denote the \(r\)th determinantal divisors of \(A\) and \(B\), the (integral) ideal \(\mathfrak d'_r:\mathfrak d_r\) must possess (at least) \emph{one} divisor belonging to the class \(\operatorname{Kkl.}B:\operatorname{Kkl.}A\).}

\emph{Proof of the necessity of the stated conditions.} Assume that \(B\) is divisible by \(A\), and hence that an equation
\[B=PAQ \tag{82}\]
holds. If in general we denote by a star the rectangle obtained from a rectangle by interchanging rows and columns, then (82) gives
\[ B^*=Q^*(PA)^*. \]

\(\operatorname{Md.}PA\) is divisible by \(\operatorname{Md.}A\), and \(\operatorname{Md.}B^*\) by \(\operatorname{Md.}(PA)^*\); hence every elementary divisor of \(PA\) is divisible by the corresponding elementary divisor of \(A\), and every elementary divisor of \(B^*\) by the corresponding elementary divisor of \((PA)^*\). Since \(B^*\) has the same elementary divisors as \(B\), and \((PA)^*\) the same as \(PA\), it follows: \emph{Every elementary divisor of \(B\) is divisible by the corresponding elementary divisor of \(A\).}

\NFolio{12}{313}Furthermore,
\[ \operatorname{Rg.}A\geq\operatorname{Rg.}PA\geq\operatorname{Rg.}B. \]
Thus, if we now assume \(\operatorname{Rg.}A=\operatorname{Rg.}B=r\), then also \(\operatorname{Rg.}PA=r\). It follows that
\[\operatorname{Zkl.}A=\operatorname{Zkl.}PA,\qquad \operatorname{Kkl.}PA=\operatorname{Kkl.}B. \tag{83}\]
If the \(r\)th determinantal divisors of \(A\), \(PA\), and \(B\) are denoted by \(\mathfrak d\), \(\mathfrak d''\), and \(\mathfrak d'\), respectively, then \(\mathfrak d'\) is divisible by \(\mathfrak d''\), \(\mathfrak d''\) by \(\mathfrak d\), \(\frac{\mathfrak d''}{\mathfrak d}\) is a divisor of \(\frac{\mathfrak d'}{\mathfrak d}\), and (No. 12)
\[\begin{aligned} \operatorname{Zkl.}A\cdot\operatorname{Kkl.}A&=\operatorname{Kl.}\mathfrak d,\\ \operatorname{Zkl.}PA\cdot\operatorname{Kkl.}PA&=\operatorname{Kl.}\mathfrak d'',\\ \operatorname{Zkl.}B\cdot\operatorname{Kkl.}B&=\operatorname{Kl.}\mathfrak d'. \end{aligned} \tag{84}\]
Equations (83), (84) give
\[ \operatorname{Kl.}\frac{\mathfrak d''}{\mathfrak d}=\operatorname{Kkl.}B : \operatorname{Kkl.}A,\]
That is, within the class \(\operatorname{Kkl.}B:\operatorname{Kkl.}A\), \(\frac{\mathfrak d'}{\mathfrak d}\) possesses the divisor \(\frac{\mathfrak d''}{\mathfrak d}\). This proves that the stated conditions are necessary.

\emph{Proof that the stated conditions are sufficient.}

Let \(\mathfrak a_k\), \(\mathfrak d_k\) be the elementary and determinantal divisors of \(A\), and let \(\mathfrak b_k\), \(\mathfrak d'_k\) be the elementary and determinantal divisors of \(B\) (\(k=1,2,\cdots\)). Further let
\[ \operatorname{Rg.}A=r,\quad \operatorname{Rg.}B=r',\]
\[ \operatorname{Kkl.}A=\varkappa,\quad \operatorname{Kkl.}B=\varkappa'. \]
We now assume that \(\mathfrak a_k\) divides \(\mathfrak b_k\), from which it first follows that \(r\geq r'\) and \(\frac{\mathfrak d'_r}{\mathfrak d_r}\) is an integral ideal. We assume further that either \(r>r'\), or that \(r=r'\) and \(\frac{\mathfrak d'_r}{\mathfrak d_r}\) has a divisor in the class \(\varkappa' : \varkappa\). Under these assumptions it is to be proved that \(B\) is divisible by \(A\).

\emph{First case:} \(r>r'\).

We choose \(r\) ideals \(\mathfrak q_1,\cdots,\mathfrak q_r\) so that
\[\operatorname{Kl.}\mathfrak q_1\cdot\mathfrak q_2\cdots\mathfrak q_{r'}=\operatorname{Kl.}\mathfrak d'_r:\varkappa',\Sic{12-6}\qquad \operatorname{Kl.}\mathfrak q_1\cdot\mathfrak q_2\cdots\mathfrak q_r=\operatorname{Kl.}\mathfrak d_r:\varkappa \tag{85}\]
holds. We then take a natural number \(n>r\) and \(r\) rows of degree \(n\), \(\sigma_1,\cdots,\sigma_r\), such that \(\mathfrak q_k\) is the greatest factor of \(\sigma_k\) (\(k=1,\cdots,r\)) and \(\mathfrak q_1\cdot\mathfrak q_2\cdots \mathfrak q_r\) is the \(r\)th determinantal divisor of the rectangle formed from the rows \(\sigma_1,\cdots,\sigma_r\). Then the modules
\[ \mathfrak M=\operatorname{Md.}(\sigma_1,\cdots,\sigma_r),\quad \mathfrak N=\operatorname{Md.}(\sigma_1,\cdots,\sigma_{r'}) \]
belong to the principal class, and (No. 38)
\[ \overline{\mathfrak M}=\operatorname{Md.}\Sic{12-7}(\overline{\sigma}_1,\cdots,\overline{\sigma}_r),\quad \overline{\mathfrak N}=(\overline{\sigma}_1,\cdots,\overline{\sigma}_{r'}),\]
\[ \mathfrak M=\operatorname{Md.}\Sic{12-7}(\mathfrak q_1\overline{\sigma}_1,\cdots,\mathfrak q_r\overline{\sigma}_r),\quad \mathfrak N=(\mathfrak q_1\overline{\sigma}_1,\cdots,\mathfrak q_{r'}\overline{\sigma}_{r'}). \] \NFolio{12}{314}Now put
\[\mathfrak A'=(\mathfrak a_1\overline{\sigma}_1,\cdots,\mathfrak a_r\overline{\sigma}_r),\quad \mathfrak B'=(\mathfrak b_1\overline{\sigma}_1,\cdots,\mathfrak b_{r'}\overline{\sigma}_{r'}), \tag{86}\]
and let \(A'\) denote a basis of \(\mathfrak A'\) and \(B'\) a basis of \(\mathfrak B'\). By No. 39b), \(A\) and \(A'\), as well as \(B\) and \(B'\), have the same elementary divisors. Furthermore (No. 39a)), \(\overline{\mathfrak A'}=\overline{\mathfrak M}\), \(\overline{\mathfrak B'}=\overline{\mathfrak N}\), and therefore (No. 39f) and equation (85))
\[ \operatorname{Kkl.}A'=\operatorname{Kl.}\mathfrak A'=\operatorname{Kl.}\mathfrak A':\operatorname{Kl.}\mathfrak M=\operatorname{Kl.}\mathfrak d_r:\operatorname{Kl.}\mathfrak q_1\cdot\mathfrak q_2\cdots\mathfrak q_r=\varkappa=\operatorname{Kkl.}A \]
and likewise \(\operatorname{Kkl.}B'=\varkappa'=\operatorname{Kkl.}B\). Thus \(A\) and \(A'\), as well as \(B\) and \(B'\), also agree in their column class, so \(A\) is equivalent to \(A'\) and \(B\) to \(B'\). Since, as equations (86) show, \(\mathfrak B'=\operatorname{Md.}B'\) is divisible by \(\mathfrak A'=\operatorname{Md.}A'\), and hence \(B'\) by \(A'\), it follows that \(B\) is divisible by \(A\), which was to be proved.

\emph{Second case.}

Let now \(r=r'\), let \(\mathfrak t\) be a divisor of \(\frac{\mathfrak d'_r}{\mathfrak d_r}\), and let \(\operatorname{Kl.}\mathfrak t=\frac{\varkappa'}{\varkappa}\).

By \(S\) we mean any system of \(r\) ideals
\[ \mathfrak c_1,\cdots,\mathfrak c_r, \]
satisfying the following conditions:

1. \(\mathfrak c_k\) (\(k=1,\cdots,r\)) is divisible by \(\mathfrak a_k\) and divides \(\mathfrak b_k\);

2. \(\mathfrak c_k\) (\(k=1,\cdots,r-1\)) divides \(\mathfrak c_{k+1}\);

3. \(\mathfrak c_1\cdot \mathfrak c_2 \cdots \mathfrak c_r\) divides \(\mathfrak d_r\cdot \mathfrak t\).

These conditions are satisfied by putting \(\mathfrak c_1=\mathfrak a_1,\mathfrak c_2=\mathfrak a_2,\cdots,\mathfrak c_r=\mathfrak a_r\); such systems \(S\) therefore exist. Now suppose that a system \(S\) is given, that the product \(\mathfrak c_1\cdot \mathfrak c_2 \cdots \mathfrak c_r\) is a \emph{proper} divisor of \(\mathfrak d_r\cdot \mathfrak t\), and that \(\mathfrak p\) is a prime ideal contained more often in \(\mathfrak d_r\cdot \mathfrak t\) than in that product. Then \(\mathfrak p\) divides at least one of the quotients \(\frac{\mathfrak b_1}{\mathfrak c_1},\cdots,\frac{\mathfrak b_r}{\mathfrak c_r}\). If \(\frac{\mathfrak b_m}{\mathfrak c_m}\) is the last of these quotients divisible by \(\mathfrak p\), a new system is obtained from the given system \(S\), as is easily seen, by replacing \(\mathfrak c_m\) by \(\mathfrak c_m\cdot \mathfrak p\). If in this new system \(S\) the product is still a proper divisor of \(\mathfrak d_r\cdot \mathfrak t\), the procedure can be repeated. In this way one finally obtains a system of \(r\) ideals satisfying conditions 1., 2., and the equation
\[ \mathfrak c_1\cdot \mathfrak c_2 \cdots \mathfrak c_r=\mathfrak d_r\cdot\mathfrak t. \]

We now represent the two modules \(\mathfrak A=\operatorname{Md.}A\) and \(\mathfrak B=\operatorname{Md.}B^*\) in the form
\[ \mathfrak A=(\mathfrak a_1\overline{\sigma}_1,\cdots,\mathfrak a_r\overline{\sigma}_r),\quad \mathfrak B=(\mathfrak b_1\overline{\tau}_1,\cdots,\mathfrak b_r\overline{\tau}_r) \]
put
\[ \mathfrak C=(\mathfrak c_1\overline{\sigma}_1,\cdots,\mathfrak c_r\overline{\sigma}_r),\quad \mathfrak D=(\mathfrak c_1\overline{\tau}_1,\cdots,\mathfrak c_r\overline{\tau}_r) \] \NFolio{12}{315}and let \(C\) denote a basis of \(\mathfrak C\) and \(D\) a basis of \(\mathfrak D\). Then \(\mathfrak C\) is a multiple of \(\mathfrak A\) and \(\mathfrak D\) a divisor of \(\mathfrak B\), so \(C\) is divisible by \(A\), \(B^*\) by \(D\), and hence \(B\) by \(D^*\). Furthermore, the relations
\[ \operatorname{Kl.}\mathfrak A=\operatorname{Kkl.}A=\varkappa,\qquad \operatorname{Zkl.}\mathfrak B=\operatorname{Zkl.}B^*=\operatorname{Kkl.}B=\varkappa',\]
\[ \overline{\mathfrak C}=\overline{\mathfrak A}=(\overline{\sigma},\cdots,\overline{\sigma}_r)\Sic{12-8},\qquad \overline{\mathfrak D}=\overline{\mathfrak B}=(\overline{\tau}_1,\cdots,\overline{\tau}_r). \]
hold. Hence by No. 39e) and f),
\[ \operatorname{Kkl.}C=\operatorname{Kl.}\mathfrak C=\operatorname{Kl.}\mathfrak A\cdot\frac{\operatorname{Kl.}\mathfrak C}{\operatorname{Kl.}\mathfrak A}=\varkappa\cdot\operatorname{Kl.}\frac{\mathfrak c_1\cdots\mathfrak c_r} {\mathfrak a_1\cdots\mathfrak a_r}=\varkappa\cdot\operatorname{Kl.}\frac{\mathfrak d_r\mathfrak t}{\mathfrak d_r}=\varkappa\cdot\operatorname{Kl.}\mathfrak t=\varkappa',\]
\[ \operatorname{Kkl.}D^*=\operatorname{Zkl.}D=\operatorname{Zkl.}\mathfrak D=\operatorname{Zkl.}\mathfrak B=\operatorname{Zkl.}B^*=\operatorname{Kkl.}B=\varkappa'. \]
Thus the rectangles \(C\) and \(D^*\) agree in the column class \(\varkappa'\) and in their elementary divisors \(\mathfrak c_1,\cdots,\mathfrak c_r,0,0,\cdots\); they are therefore equivalent. Since \(B\) is divisible by \(D^*\) and \(C\) by \(A\), it follows that \(B\) is divisible by \(A\), which was to be proved.

\section*{§ 8. Ideal systems.}

50. Ideal systems. --- In No. 22 the addition of two rows of degree \(n\) and the multiplication of a row by a number were defined. On the basis of the stipulations made there, all rows of degree \(n\) constitute a system \(\mathfrak S\) with two modes of composition, whose characteristic features we once more collect here:

1. Any two equal or distinct elements \(\alpha,\beta\) of \(\mathfrak S\) always determine another element of \(\mathfrak S\), denoted by \(\alpha+\beta\) and called the ``sum of \(\alpha\) and \(\beta\).'' The associative and commutative laws hold for this addition. Furthermore, for every pair \(\alpha,\beta\) in \(\mathfrak S\) there exists one and only one element \(\gamma\) in \(\mathfrak S\) satisfying \(\beta+\gamma=\alpha\). We also write \(\alpha-\beta\) for \(\gamma\).

2. Any element \(\alpha\) of \(\mathfrak S\), together with any integral number \(a\) from \(\mathfrak K\), determines an element of \(\mathfrak S\), denoted by \(a\cdot\alpha\) and called the ``product of \(a\) and \(\alpha\).'' The general equations
\[ 1\cdot\alpha=\alpha,\qquad a\cdot(b\cdot\alpha)=(a\cdot b)\cdot\alpha,\]
\[ a\cdot(\alpha+\beta)=a\cdot\alpha+a\cdot\beta,\qquad (a+b)\cdot\alpha=a\cdot\alpha+b\cdot\alpha,\]
hold, where the Greek letters denote elements of \(\mathfrak S\) and the Latin letters, here and throughout what follows, denote integral numbers from \(\mathfrak K\).

Henceforth we call an ``\emph{ideal system (belonging to the field \(\mathfrak K\))}'' any system for whose elements two modes of composition (addition and multiplication by an integral number from \(\mathfrak K\)) are defined and have the characteristics specified under 1. and 2.

\NFolio{12}{316}From 1. it follows that every ideal system \(\mathfrak J\) contains an element ``\(0\)'' for which the general equation \(\alpha+0=0\)\Sic{12-9} holds. If \(\mathfrak J\) consists only of the element \(0\), we also write \(\mathfrak J=0\).

It is clear from No. 23 that every module is an ideal system, and that the modules of degree \(n\) are the only ideal systems that can be formed from rows of degree \(n\) (when the rules of composition given in No. 22 are taken as the basis). When \(n=1\), the individual integral numbers from \(\mathfrak K\) take the place of the rows; a system of integral numbers from \(\mathfrak K\) is an ideal system in our sense if it constitutes an ideal in the usual Dedekind sense.

51. Isomorphism. --- Two ideal systems \(\mathfrak J\) and \(\mathfrak J_1\) are to be called ``\emph{isomorphic}'' or ``\emph{of the same type}'' if a one-to-one relation between them is possible which satisfies the following two requirements:

1. If the elements \(\alpha_1\), \(\beta_1\) of \(\mathfrak J_1\) correspond to the elements \(\alpha\), \(\beta\) of \(\mathfrak J\), then \(\alpha+\beta\) and \(\alpha_1+\beta_1\) are also to correspond.

2. If \(\alpha\), \(\alpha_1\) are corresponding elements of \(\mathfrak J\) and \(\mathfrak J_1\), and \(a\) is an arbitrary integral number from \(\mathfrak K\), then \(a\cdot\alpha\) and \(a\cdot\alpha_1\) are also to correspond.

In the preceding sections we introduced a number of concepts and notations relating to modules whose definitions can naturally be framed so as to have meaning for arbitrary ideal systems. In particular, these concern properties of an ideal system which belong to the type of the system itself, that is, which do not change when the system is replaced by an isomorphic one.

52. Ideal subsystems. --- A subsystem \(\mathfrak T\) of an ideal system \(\mathfrak J\) can itself be an ideal system. For this it is necessary and also sufficient that every ``multiple'' \(a\cdot\alpha\) of an element \(\alpha\) of \(\mathfrak T\) (where \(a\) denotes any integral number from \(\mathfrak K\)), and likewise every sum of two elements of \(\mathfrak T\), again belong to \(\mathfrak T\). We include the system \(\mathfrak J\) among its own subsystems. If \(\mathfrak J\) is a module, the ideal subsystems are identical with the multiples of the module. An isomorphic relation between two ideal systems simultaneously maps every ideal subsystem of one isomorphically onto an ideal subsystem of the other.

Let \(S\) denote a system of finitely or infinitely many ideal systems, all of which are subsystems of one and the same ideal system \(\mathfrak J\). Then the system \(\mathfrak B\) of all elements common to the systems in \(S\) is again an ideal system. If the ideal systems in \(S\) are modules of degree \(n\), hence subsystems of \(\mathfrak E_n\), then \(\mathfrak B\) is their least common multiple. Let \(\mathfrak S\) be an ideal or nonideal subsystem of the ideal \NFolio{12}{317}system \(\mathfrak J\), let \(S\) be the system of all ideal subsystems of \(\mathfrak J\) which contain \(\mathfrak S\) as a subsystem, and let \(\mathfrak T\) be the system of those elements common to all the systems in \(S\). Then \(\mathfrak T\) is the smallest ideal subsystem of \(\mathfrak J\) containing \(\mathfrak S\). If \(\mathfrak S\) consists of finitely many elements
\[ \alpha_1,\cdots,\alpha_m,\]
then \(\mathfrak T\) must contain all elements of the form
\[c_1 \alpha_1+\cdots+c_m \alpha_m \tag{87}\]
where all integral numbers from \(\mathfrak K\) are to be substituted for \(c_1,\cdots,c_m\). Conversely, all elements of the form (87) plainly form an ideal system, from which it follows that these elements exhaust \(\mathfrak T\). If \(\mathfrak J\), and hence also \(\mathfrak T\), is a module, then \(\alpha_1,\cdots,\alpha_m\) form a basis of \(\mathfrak J\) if and only if \(\mathfrak T\) is identical with \(\mathfrak J\). Generalizing our earlier definition (No. 25), we shall therefore call a subsystem \(\mathfrak S\) of an ideal system \(\mathfrak J\) a basis of \(\mathfrak J\) if there is no ideal subsystem of \(\mathfrak J\) other than \(\mathfrak J\) itself which contains all elements of \(\mathfrak S\). If the ideal system \(\mathfrak J\) contains the ideal subsystems \(\mathfrak A^{(1)},\cdots,\mathfrak A^{(k)}\), and \(\mathfrak T\) denotes the system of all elements of the form
\[ \alpha_1+\cdots+\alpha_k,\]
where \(\alpha_i\) (\(i=1,\cdots,k\)) denotes any element of \(\mathfrak A^{(i)}\), then it is immediately seen that \(\mathfrak T\) is itself an ideal system, that \(\mathfrak A^{(1)},\cdots,\mathfrak A^{(k)}\) are subsystems of \(\mathfrak T\), and that every ideal subsystem of \(\mathfrak J\) containing \(\mathfrak A^{(1)},\cdots,\mathfrak A^{(k)}\) must also contain \(\mathfrak T\). Thus \(\mathfrak T\) is the smallest ideal subsystem of \(\mathfrak J\) containing \(\mathfrak A^{(1)},\cdots,\mathfrak A^{(k)}\). We put
\[ \mathfrak T=(\mathfrak A^{(1)},\cdots,\mathfrak A^{(k)}),\]
as we already did in No. 35 when \(\mathfrak A^{(1)},\cdots,\mathfrak A^{(k)}\) are modules of the same degree and \(\mathfrak T\) therefore represents their greatest common divisor.

If \(\mathfrak J\) is an ideal system and \(\mathfrak m\) an ideal, then by \(\mathfrak m\cdot\mathfrak J\) we mean the smallest ideal subsystem of \(\mathfrak J\) containing all elements of the form \(m \alpha\), where \(\alpha\) ranges over all elements of \(\mathfrak J\) and \(m\) over all numbers divisible by \(\mathfrak m\). We introduced this notation earlier (No. 36) for the special case in which \(\mathfrak J\) represents a fundamental module. It is easily seen that the general definition now given agrees with the earlier one.

53. Congruences and residue-class systems. --- Let \(\mathfrak M\) be an ideal subsystem of the ideal system \(\mathfrak J\). In agreement with No. 23, we call two elements \(\alpha,\beta\) of \(\mathfrak J\) ``\emph{congruent modulo \(\mathfrak M\)}'' if their difference belongs to the system \(\mathfrak M\). All elements congruent to one element \NFolio{12}{318}are also congruent to one another. It is therefore possible to combine the elements of \(\mathfrak J\) into classes of congruent elements, so-called ``\emph{residue classes}.'' One then readily verifies the following assertions:

1) If \(\alpha\) ranges over all elements of a residue class \(\Alpha\) and \(\beta\) over all elements of a residue class \(\Beta\), then \(\alpha+\beta\) always belongs to one and the same residue class;

2) If \(\alpha\) ranges over all elements of a residue class \(\Alpha\) and \(a\) denotes a fixed number, then \(a\cdot\alpha\) always belongs to one and the same residue class.

In the first case we denote the residue class traversed by \(\alpha+\beta\) by \(\Alpha+\Beta\), and in the second the residue class traversed by \(a\cdot\alpha\) by \(a\cdot\Alpha\).

Having thus defined addition and multiplication by a number for the system of residue classes, we see that:

3) The system of residue classes modulo \(\mathfrak M\) of the ideal system \(\mathfrak J\) is itself an ideal system.

We denote this ideal system by \(\mathfrak J|\mathfrak M\).

Let \(\mathfrak A\) further be an ideal subsystem of \(\mathfrak J\). Then those residue classes modulo \(\mathfrak M\) which contain elements of \(\mathfrak A\) form a subsystem of \(\mathfrak J|\mathfrak M\) and, as is immediately seen, an ideal one. We denote it by \(\mathfrak A|\mathfrak M\). If \(\mathfrak B\) is an ideal system contained in \(\mathfrak J\) and containing \(\mathfrak A\), then \(\mathfrak A|\mathfrak M\) is a subsystem of \(\mathfrak B|\mathfrak M\). This is the case, for example, if we take \(\mathfrak B=(\mathfrak A,\mathfrak M)\). But every element of \((\mathfrak A,\mathfrak M)\) can be put in the form \(\alpha+\mu\), where \(\alpha\) belongs to \(\mathfrak A\) and \(\mu\) to \(\mathfrak M\), and therefore belongs to a residue class which also contains the element \(\alpha\) of \(\mathfrak A\). Hence \((\mathfrak A,\mathfrak M)|\mathfrak M\) is identical with \(\mathfrak A|\mathfrak M\).

54. By the preceding stipulations, the symbol \(\mathfrak A|\mathfrak M\), which earlier for modules occurred only in the expressions ``basis of \(\mathfrak A|\mathfrak M\),'' ``\(\operatorname{Rg.}\mathfrak A|\mathfrak M\),'' and ``\(\operatorname{St.}\mathfrak A|\mathfrak M\),'' has acquired an independent meaning, namely in all cases where \(\mathfrak A\) and \(\mathfrak M\) are ideal subsystems of the same ideal system \(\mathfrak J\).

If \(R(\sigma)\) denotes the residue class modulo \(\mathfrak M\) to which the element \(\sigma\) of \(\mathfrak J\) belongs, then instead of a congruence of the form
\[ c_1 \sigma_1+\cdots+c_m \sigma_m\equiv0 \quad\operatorname{mod.}\mathfrak M \]
one may write the equation
\[ c_1 R(\sigma_1)+\cdots+c_m R(\sigma_m)=0 \]
and conversely. If \(\alpha_1,\cdots,\alpha_m\) are elements of \(\mathfrak A\), so that \(R(\alpha_1),\cdots,R(\alpha_m)\) are elements of \(\mathfrak A|\mathfrak M\), and if for every element \(\alpha\) of \(\mathfrak A\) there is a congruence
\[ \alpha\equiv c_1 \alpha_1+\cdots+c_m \alpha_m \quad\operatorname{mod.}\mathfrak M, \] \NFolio{12}{319}then for every element \(R(\alpha)\) of \(\mathfrak A|\mathfrak M\) there is an equation
\[ R(\alpha)=c_1 R(\alpha_1)+\cdots+c_m R(\alpha_m). \]
When modules are involved, in No. 42 we called \(\alpha_1,\cdots,\alpha_m\) a basis of \(\mathfrak A|\mathfrak M\), whereas under the general definition given in No. 52 it is not the system \(\alpha_1,\cdots,\alpha_m\) but the system \(R(\alpha_1),\cdots,R(\alpha_m)\) that is to be regarded as a basis of \(\mathfrak A|\mathfrak M\). Apart from this slight modification, however, the two definitions agree.

To extend the concept of rank to arbitrary ideal systems in agreement with the earlier definitions (No. 24 and No. 43), we further stipulate that \(\operatorname{Rg.}\mathfrak J=r\) shall denote the least number with the property that for any \(r+1\) elements \(\alpha_1,\cdots,\alpha_{r+1}\) of \(\mathfrak J\) there is always an equation
\[ c_1 \alpha_1+\cdots+c_{r+1} \alpha_{r+1}=0 \]
in which not all coefficients vanish. It should be noted, however, that such a number does not always exist; it may be possible to give arbitrarily many elements of \(\mathfrak J\) among which no equation holds. We then call \(\mathfrak J\) an ideal system of infinite rank.

Finally, for ideal systems of rank \(0\), the concept of stage is to be defined in agreement with No. 45. We do this by putting \(\operatorname{St.}\mathfrak J=s\) if the ideal system \(\mathfrak J\), whose rank is assumed to be \(0\), has a basis of \(s\) elements but none of fewer than \(s\) elements. The case \(\mathfrak J=0\) (that is, when it consists only of the element \(0\)) must, however, be excepted. In that case one also puts \(\operatorname{St.}\mathfrak J=0\). If no basis of finitely many elements exists, \(\mathfrak J\) is called a \emph{system with an infinite basis}.

55. Order of an element. --- Let an ideal system \(\mathfrak J\) be given. If \(\alpha\) is an element of \(\mathfrak J\) and the equation \(x\cdot\alpha=0\) is satisfied by \(a\) and \(b\), then \((a+b)\alpha=a\alpha+b\alpha=0+0=0\); hence \(a+b\) is also a solution of the equation \(x\cdot\alpha=0\). Likewise, for every \(c\), \((ca)\cdot\alpha=c\cdot(a\alpha)=c\cdot0=0\). Thus the solutions of \(x\cdot\alpha=0\) constitute an ideal \(\mathfrak a\). We call \(\mathfrak a\) the ``\emph{order}'' of the element \(\alpha\). The order is \(0\) if \(x\cdot\alpha=0\) is satisfied only by \(x=0\). The element \(0\) is the only one of order \(1\).

If \(\alpha\) has order \(0\) and \(c\) is nonzero, then
\[ x\cdot(c\alpha)=(xc)\cdot\alpha \]
is \(0\) only for \(xc=0\), that is, for \(x=0\); thus \(c\alpha\) also has order \(0\). But assume that the order of \(\alpha\) is \(\mathfrak a\ne0\) and let \(c\) be arbitrary. Then \NFolio{12}{320}the equation \(x\cdot(c\alpha)=0\) holds if and only if \(xc\) is divisible by \(\mathfrak a\), or equivalently if \(x\) is divisible by \(\frac{\mathfrak a}{(c,\mathfrak a)}\). Thus:

a) \emph{If the order \(\mathfrak a\) of the element \(\alpha\) is nonzero, then the order of \(c\alpha\) equals \(\frac{\mathfrak a}{(c,\mathfrak a)}\), and is therefore a divisor of \(\mathfrak a\) and likewise nonzero.}

If the orders \(\mathfrak a,\mathfrak b\) of two elements \(\alpha,\beta\) are nonzero, and if \(\mathfrak c\) denotes the least common multiple of \(\mathfrak a\) and \(\mathfrak b\), then for any number \(c\) divisible by \(\mathfrak c\) we have \(c\alpha=0\), \(c\beta=0\), and hence also \(c\cdot(\alpha+\beta)=0\). It follows that the order of \(\alpha+\beta\) is a divisor of \(\mathfrak c\). If \(x\) is any solution of \(x\cdot(\alpha+\beta)=0\), then \(x\alpha=-x\beta\) shows that \(x\alpha\) and \(x\beta\) have the same order. By a), however, the order of \(x\alpha\) divides \(\mathfrak a\) and that of \(x\beta\) divides \(\mathfrak b\). Thus if \(\mathfrak a\) and \(\mathfrak b\) are now assumed relatively prime, \(x\alpha\) and \(x\beta\) have order \(1\), that is, \(x\alpha=0\), \(x\beta=0\), and hence \(x\) is divisible by \(\mathfrak a\) and \(\mathfrak b\), and therefore by \(\mathfrak c=\mathfrak a\mathfrak b\). This says that the order of \(\alpha+\beta\) is divisible by \(\mathfrak c\), and since it was shown above to be a divisor of \(\mathfrak c\), it must equal \(\mathfrak c\). Thus:

b) \emph{If the orders \(\mathfrak a,\mathfrak b\) of \(\alpha\) and \(\beta\) are nonzero, and \(\mathfrak c\) is the least common multiple of \(\mathfrak a\) and \(\mathfrak b\), then the order of \(\alpha+\beta\) is a divisor of \(\mathfrak c\) and hence likewise nonzero. The order of \(\alpha+\beta\) is \(\mathfrak a\cdot\mathfrak b\) when \(\mathfrak a\) and \(\mathfrak b\) are relatively prime.}

This theorem can of course be extended, by repeated application, to sums of arbitrarily many elements.

If the order \(\mathfrak a\) of an element \(\alpha\) is nonzero, \(\mathfrak p\) is any prime ideal, \(\mathfrak p^e\) (\(e\geq0\)) is the highest power of \(\mathfrak p\) contained in \(\mathfrak a\), and \(\mathfrak a=\mathfrak p^e\cdot\mathfrak b\), so that \(\mathfrak p^e\) is relatively prime to \(\mathfrak b\), then the congruences
\[x\equiv1\pmod{\mathfrak p^e},\qquad x\equiv0\pmod{\mathfrak b} \tag{88}\]
have exactly one common solution modulo \(\mathfrak a\). Thus, if \(x=c\) and \(x=c'\) are solutions of (88), then \((c-c')\cdot\alpha=0\) and \(c\alpha=c'\alpha\). The element \(c\alpha\) is therefore uniquely determined by \(\alpha\) and the prime ideal \(\mathfrak p\) if we require \(c\) to satisfy the congruences (88). We denote this element by \(\alpha_{\mathfrak p}\). From \((c,\mathfrak p^e)=1\) and \((c,\mathfrak b)=\mathfrak b\) it follows that \((c,\mathfrak a)=\mathfrak b\), and hence by a),
\[ \frac{\mathfrak a}{(c,\mathfrak a)}=\frac{\mathfrak a}{\mathfrak b}=\mathfrak p^e \]
is the order of \(\alpha_{\mathfrak p}\).

If \(\mathfrak p\) does not divide \(\mathfrak a\), then \(\mathfrak p^e=1\) and hence \(\alpha_{\mathfrak p}=0\). It follows that the expression written in the form of an infinite sum
\[ \sum_{\mathfrak p}\alpha_{\mathfrak p},\] \NFolio{12}{321}in which \(\mathfrak p\) is to range over all prime ideals, actually represents only a finite sum. If
\[ \mathfrak a=\mathfrak p_1^{e_1}\cdot\mathfrak p_2^{e_2}\cdots\mathfrak p_l^{e_l} \]
is the decomposition of \(\mathfrak a\) into powers of distinct prime factors, then
\[\sum_{\mathfrak p}\alpha_{\mathfrak p}=\sum_{i=1}^l\alpha_{\mathfrak p_i}. \tag{89}\]
Here we may put
\[\alpha_{\mathfrak p_i}=c_i\alpha \tag{90}\]
where \(c_i\) satisfies the congruences
\[c_i\equiv1\pmod{\mathfrak p_i^{e_i}},\qquad c_i\equiv0\pmod{\mathfrak p_k^{e_k}} \quad(i,k=1,\cdots,l;\ i\ne k) \tag{91}\]
From (89), (90), and (91) it follows that
\[ \sum_{\mathfrak p}\alpha_{\mathfrak p}=\left(\sum_{i=1}^lc_i\right)\cdot\alpha,\qquad \sum_{i=1}^lc_i\equiv c_k\equiv1\pmod{\mathfrak p_k^{e_k}} \quad(k=1,\cdots,l),\]
and hence
\[ \sum_{i=1}^lc_i\equiv1\pmod{\mathfrak a},\qquad \left(\sum_{i=1}^lc_i\right)\cdot\alpha=\alpha,\]
so that
\[ \sum_{\mathfrak p}\alpha_{\mathfrak p}=\alpha. \]
We call an element \emph{primary} if its order is a power of a prime ideal, and call the elements \(\alpha_{\mathfrak p}\) the \emph{primary components} of \(\alpha\). The last results may then be stated as follows:

c) \emph{Every element \(\alpha\) of nonzero order equals the sum of its primary components \(\alpha_{\mathfrak p}\). The order of \(\alpha_{\mathfrak p}\) equals the highest power of \(\mathfrak p\) dividing the order of \(\alpha\).}

56. Two distinguished classes are to be singled out among ideal systems; they stand in a certain opposition to each other:

1) \emph{Systems of rank \(0\);} these are characterized by the fact that none of their elements has order \(0\);

2) \emph{systems in which every element other than the element \(0\) has order \(0\).}

A system consisting only of the zero element belongs to both classes.

From No. 55a) and b) it follows immediately that:

a) \emph{The elements of an ideal system \(\mathfrak J\) whose order is \(\ne0\) form an ideal subsystem of \(\mathfrak J\).}

We shall always denote this distinguished subsystem by appending a prime, thus in our case by \(\mathfrak J'\).

\NFolio{12}{322}Consider now the ideal system \(\mathfrak J|\mathfrak J'\). Any element of \(\mathfrak J|\mathfrak J'\) can be written in the form \(R(\alpha)\), where \(\alpha\) is an element of \(\mathfrak J\) and \(R(\alpha)\) denotes the corresponding residue class mod. \(\mathfrak J'\). If \(R(\alpha)\ne0\), then \(\alpha\) does not belong to \(\mathfrak J'\) and hence has order \(0\). Therefore, for \(c\ne0\), \(c\alpha\) also has order \(0\) (No. 55), so it too is not an element of \(\mathfrak J'\). It follows that \(cR(\alpha)=R(c\alpha)\ne0\). This proves that the equation \(x\cdot R(\alpha)=0\) has only the solution \(x=0\), that is, that \(R(\alpha)\) has order \(0\). Thus:

b) \emph{In \(\mathfrak J|\mathfrak J'\) every nonzero element has order \(0\).}

Accordingly, \(\mathfrak J'\) and \(\mathfrak J|\mathfrak J'\) are systems of the classes characterized under 1) and 2).

An ideal system is called \emph{primary} if the orders of all its elements are powers of one and the same prime ideal \(\mathfrak p\). From No. 55a), b) it follows that the elements of \(\mathfrak J\) --- or, what amounts to the same thing, of \(\mathfrak J'\) --- whose order is a power of a given prime ideal \(\mathfrak p\) form an ideal system. We denote it by \(\mathfrak J'_{\mathfrak p}\) and call it a \emph{primary component of \(\mathfrak J'\)}. If \(\alpha\) is an element of \(\mathfrak J'\), then \(\alpha_{\mathfrak p}\) is an element of \(\mathfrak J'_{\mathfrak p}\), and the equation \(\alpha=\sum_{\mathfrak p}\alpha_{\mathfrak p}\) shows that every element of \(\mathfrak J'\) can be represented as a sum whose individual terms belong to the individual components \(\mathfrak J'_{\mathfrak p}\). Such a representation is possible in only one way. For if we select any \(l\) elements \(\gamma_1,\cdots,\gamma_l\) from \(\mathfrak J'\) which belong to \(l\) distinct components \(\mathfrak J_{\mathfrak p_1},\cdots,\mathfrak J_{\mathfrak p_l}\),\Sic{12-10} and put
\[\gamma_1+\cdots+\gamma_l=\alpha \tag{92}\]
then No. 55b) shows that no prime factors other than \(\mathfrak p_1,\cdots,\mathfrak p_l\) can divide the order of \(\alpha\), and hence
\[\alpha=\sum_{\mathfrak p}\alpha_{\mathfrak p}=\sum_{i=1}^l\alpha_{\mathfrak p_i} \tag{93}\]
From (92), (93) it follows that
\[ \sum_{i=1}^l(\gamma_i-\alpha_{\mathfrak p_i})=0,\]
and since the elements \(\gamma_1-\alpha_{\mathfrak p_1},\cdots,\gamma_l-\alpha_{\mathfrak p_l}\) belong to \(\mathfrak J'_{\mathfrak p_1},\cdots,\mathfrak J'_{\mathfrak p_l}\), their orders are pairwise relatively prime. By No. 55b), the order of their sum therefore equals the product of their orders. But the sum is \(0\) and has order \(1\); consequently, the order of \(\gamma_i-\alpha_{\mathfrak p_i}\) (\(i=1,\cdots,l\)) is also \(1\), and hence \(\gamma_i=\alpha_{\mathfrak p_i}\).

57. Addition of types of ideal systems. --- When, in treating an ideal system \(\mathfrak J\), we wish to express that only its type matters, so that \(\mathfrak J\) may be replaced by any \NFolio{12}{323}isomorphic system (No. 51), we sometimes use the symbol \([\mathfrak J]\) (read: ``type of \(\mathfrak J\)''). An equation of the form
\[ [\mathfrak J]=[\mathfrak J_1] \]
is therefore merely another way of saying that \(\mathfrak J\) and \(\mathfrak J_1\) are isomorphic.

Let \(\mathfrak J,\mathfrak J_1\) be ideal systems, and let \(\mathfrak A,\mathfrak B,\mathfrak C\) be ideal subsystems of \(\mathfrak J\), while \(\mathfrak A_1,\mathfrak B_1,\mathfrak C_1\) are ideal subsystems of \(\mathfrak J_1\). Suppose that each element \(\sigma\) of \(\mathfrak J\) is representable in one and only one way in the form
\[\sigma=\alpha+\beta+\gamma, \tag{94}\]
and each element \(\sigma_1\) of \(\mathfrak J_1\) in one and only one way in the form
\[ \sigma_1=\alpha_1+\beta_1+\gamma_1 \]
where \(\alpha\) is an arbitrary element of \(\mathfrak A\), and similarly \(\beta,\gamma,\alpha_1,\beta_1,\gamma_1\) denote arbitrary elements of \(\mathfrak B\), \(\mathfrak C\), \(\mathfrak A_1\), \(\mathfrak B_1\), and \(\mathfrak C_1\), respectively. Finally, suppose that
\[ [\mathfrak A]=[\mathfrak A_1],\qquad [\mathfrak B]=[\mathfrak B_1],\qquad [\mathfrak C]=[\mathfrak C_1]. \]
Choose a particular isomorphic relation between \(\mathfrak A\) and \(\mathfrak A_1\), likewise one between \(\mathfrak B\) and \(\mathfrak B_1\), and finally one between \(\mathfrak C\) and \(\mathfrak C_1\). To each element \(\sigma\) of \(\mathfrak J\), assign the element \(\sigma_1\) of \(\mathfrak J_1\) obtained by starting from the representation (94) of \(\sigma\) and replacing \(\alpha,\beta,\gamma\) by the elements corresponding to them in the three isomorphic relations. This creates a relation between \(\mathfrak J\) and \(\mathfrak J_1\) which is immediately recognized as an isomorphic one. Thus
\[ [\mathfrak J]=[\mathfrak J_1]. \]
This shows that if an ideal system \(\mathfrak J\) stands in the relation specified above to the ideal subsystems \(\mathfrak A,\mathfrak B,\mathfrak C\), then \([\mathfrak J]\) is uniquely determined by \([\mathfrak A],[\mathfrak B],[\mathfrak C]\) alone. We express this by putting
\[ [\mathfrak J]=[\mathfrak A]+[\mathfrak B]+[\mathfrak C] \]

This addition can be performed with arbitrary types. Indeed, let \([\mathfrak A],[\mathfrak B],[\mathfrak C]\) be any three types, so that \(\mathfrak A,\mathfrak B,\mathfrak C\) are any three ideal systems, not necessarily parts of one and the same system. Consider all three-element rows of the form
\[ \alpha,\beta,\gamma,\]
where \(\alpha,\beta,\gamma\) are elements of \(\mathfrak A\), \(\mathfrak B\), and \(\mathfrak C\), respectively. For these we define ``addition'' and ``multiplication by a number'' just as in No. 22 for rows whose elements are numbers. The rows \(\alpha,\beta,\gamma\) then form an ideal system \(\mathfrak J\), while those in which the second and third elements are \(0\) form an ideal subsystem \(\mathfrak A_1\) of \(\mathfrak J\) isomorphic to \(\mathfrak A\). Two other subsystems \(\mathfrak B_1,\mathfrak C_1\), isomorphic to \(\mathfrak B\) and \(\mathfrak C\), are formed by the rows \NFolio{12}{324}in which the first and third, or the first and second element, respectively, are \(0\). Every element of \(\mathfrak J\) can be represented in one and only one way as the sum of three elements belonging to the subsystems \(\mathfrak A_1,\mathfrak B_1,\mathfrak C_1\). It follows that
\[ [\mathfrak J]=[\mathfrak A_1]+[\mathfrak B_1]+[\mathfrak C_1]=[\mathfrak A]+[\mathfrak B]+[\mathfrak C]. \]

This addition can of course be performed with any finite number of types, and proves to be an associative and commutative operation. If \([0]\) denotes the type of systems consisting only of the zero element, then identically
\[ [\mathfrak J]=[\mathfrak J]+[0]. \]

58. Ideal systems with a finite basis. --- In what follows we restrict ourselves to the study of ideal systems having a basis of only finitely many elements. Only such systems are relevant to module theory, and they will be considered here in connection with that theory, although an independent treatment could also easily be carried out. Every module represents an ideal system with a finite basis. More generally, every system \(\mathfrak A|\mathfrak M\), where \(\mathfrak A\) and \(\mathfrak M\) are modules (of the same degree), has a finite basis. In particular this holds for the system of all residue classes of a module \(\mathfrak M\) of degree \(n\), that is, for \(\mathfrak E_n|\mathfrak M\). This is especially important, for conversely: Every ideal system \(\mathfrak J\) with a finite basis is isomorphic to the residue-class system of a module, or more precisely:

\emph{If the ideal system \(\mathfrak J\) has a basis of \(n\) elements}
\[\alpha_1,\cdots,\alpha_n, \tag{95}\]
\emph{then one can give a module \(\mathfrak M\) of degree \(n\) whose residue-class system is isomorphic to \(\mathfrak J\).}

Since (95) is a basis of \(\mathfrak J\), every element of \(\mathfrak J\) can be represented in the form
\[ x_1\alpha_1+\cdots+x_n\alpha_n \]
where \(x_1,\cdots,x_n\) are arbitrary integral numbers from \(\mathfrak K\). If \(\sigma\) is a row of degree \(n\) consisting of the numbers \(x_1,\cdots,x_n\), we now put
\[ x_1\alpha_1+\cdots+x_n\alpha_n=\psi(\sigma),\]
thus associating with every row \(\sigma\) of degree \(n\) an element \(\psi(\sigma)\) of \(\mathfrak J\). If \(\sigma,\tau\) are rows of degree \(n\), the general equations
\[ \psi(\sigma)\pm\psi(\tau)=\psi(\sigma\pm\tau),\qquad c\cdot\psi(\sigma)=\psi(c\sigma),\]
hold, and from them it follows immediately that:

1) The rows \(\sigma\) for which \(\psi(\sigma)=0\) form a module \(\mathfrak M\) of degree \(n\);

\NFolio{12}{325}2) The equation \(\psi(\sigma)=\psi(\tau)\) holds if and only if \(\sigma\) and \(\tau\) belong to the same residue class mod. \(\mathfrak M\);

3) The isomorphic\Sic{12-11} relation thereby given between the residue-class system \(\mathfrak E_n|\mathfrak M\) of the module \(\mathfrak M\) and the ideal system \(\mathfrak J\) is an isomorphic one.

This proves our theorem. We further see that:

4) If \(\sigma\) ranges over all rows of a module \(\mathfrak A\) of degree \(n\), then \(\psi(\sigma)\) ranges over an ideal subsystem \(\mathfrak T\) of \(\mathfrak J\). Under the present relation, \(\mathfrak T\) appears mapped isomorphically onto \(\mathfrak A|\mathfrak M=(\mathfrak A,\mathfrak M)|\mathfrak M\). The module \((\mathfrak A,\mathfrak M)\), which is a divisor of \(\mathfrak M\), comprises all rows \(\sigma\) for which \(\psi(\sigma)\) is an element of \(\mathfrak T\).

5) Conversely, starting from any ideal subsystem \(\mathfrak T\) of \(\mathfrak J\), the rows \(\sigma\) for which \(\psi(\sigma)\) is an element of \(\mathfrak T\) form a module that is a divisor of \(\mathfrak M\).

6) Thus there is a one-to-one relation between the ideal subsystems \(\mathfrak T\) of \(\mathfrak J\) and the divisors \(\mathfrak A\) of \(\mathfrak M\). If \(\mathfrak T\) and \(\mathfrak A\) correspond, then \(\mathfrak T\) is isomorphic to \(\mathfrak A|\mathfrak M\). If \(\sigma,\tau\) are rows of degree \(n\), then the congruence \(\psi(\sigma)\equiv\psi(\tau)\quad\operatorname{mod.}\mathfrak T\) holds if and only if \(\sigma\equiv\tau\quad\operatorname{mod.}\mathfrak A\). The one-to-one relation so obtained between \(\mathfrak J|\mathfrak T\) and \(\mathfrak E_n|\mathfrak A\) is again an isomorphic one.

7) Since \(\mathfrak E_n\), \(\mathfrak A\), and \(\mathfrak M\) are modules, so that the systems \(\mathfrak E_n|\mathfrak A\) and \(\mathfrak A|\mathfrak M\) have finite bases, the systems \(\mathfrak J|\mathfrak T\) and \(\mathfrak T\) isomorphic to them also have finite bases.

59. Continuation. Finite ideal systems and systems of module type. --- If we denote the subsystem of \(\mathfrak J\) corresponding to a divisor \(\mathfrak A\) of \(\mathfrak M\) by \(\psi(\mathfrak A)\), then
\[\psi(\mathfrak E_n)=\mathfrak J,\ \psi(\mathfrak M)=0. \tag{96}\]
Among the divisors of \(\mathfrak M\), the fundamental module \(\overline{\mathfrak M}\) belonging to \(\mathfrak M\) is distinguished; among the ideal subsystems of \(\mathfrak J\), the system \(\mathfrak J'\) comprising all elements of nonzero order is distinguished. A row \(\sigma\) belongs to \(\overline{\mathfrak M}\) (No. 36) if and only if one can choose \(c\ne0\) so that \(c\sigma\) is an element of \(\mathfrak M\), and hence \(c\psi(\sigma)=\psi(c\sigma)=0\). But this is also the condition that the order of \(\psi(\sigma)\) be nonzero, or that \(\psi(\sigma)\) be an element of \(\mathfrak J'\). Thus
\[\psi(\overline{\mathfrak M})=\mathfrak J', \tag{97}\]
and therefore (No. 58, 6)) \(\mathfrak J'\) is isomorphic to \(\overline{\mathfrak M}|\mathfrak M\), and \(\mathfrak J|\mathfrak J'\) to \(\mathfrak E_n|\overline{\mathfrak M}\), or
\[[\mathfrak J']=[\overline{\mathfrak M}|\mathfrak M],\ [\mathfrak J|\mathfrak J']=[\mathfrak E_n|\overline{\mathfrak M}]. \tag{98}\]

The system \(\mathfrak J'\) has rank \(0\), and if \(\mathfrak J\) itself has rank \(0\), then \(\mathfrak J=\mathfrak J'\). By (96), (97), this equation is equivalent to the condition \NFolio{12}{326}\(\overline{\mathfrak M}=\mathfrak E_n\), which in turn is satisfied if and only if \(\operatorname{Rg.}\mathfrak M=n\). Since \(\mathfrak J\) is isomorphic to \(\mathfrak E_n|\mathfrak M\), we see: \emph{Systems with a finite basis and rank \(0\) are characterized by being isomorphic to the residue-class systems of modules whose rank and degree agree. --- Another characteristic property of these systems is that they are finite,} that is, possess only finitely many elements altogether. Indeed, if the basis elements of \(\mathfrak J\) have the nonzero orders \(\mathfrak a_1,\cdots,\mathfrak a_n\), then, as \(x_i\) ranges over all numbers, \(x_i\alpha_i\) (\(i=1,\cdots,n\)) assumes only as many distinct values as there are distinct residues mod. \(\mathfrak a_i\). This number is finite and is represented by \(\operatorname{Nm.}\mathfrak a_i\) (the norm of \(\mathfrak a_i\)). Hence the number of all elements of \(\mathfrak J\) is \(\leq\prod_{i=1}^n \operatorname{Nm.}\mathfrak a_i=\operatorname{Nm.}(\mathfrak a_1\cdot\mathfrak a_2 \cdots \mathfrak a_n)\). Conversely, if \(\mathfrak J\) is assumed finite, it is clear that \(\mathfrak J\) has a finite basis and that \(\operatorname{Rg.}\mathfrak J=0\), for otherwise \(\mathfrak J\) would contain an element \(\alpha\) of order \(0\), and then \(x\alpha\), as \(x\) ranges over all numbers, would represent infinitely many distinct elements.

We now assume \(\mathfrak J\ne\mathfrak J'\) and put \(\operatorname{Rg.}\mathfrak M=r\). Then \(r<n\), \(\operatorname{Rg.}\overline{\mathfrak M}=r\), and we can choose a fundamental module \(\overline{\mathfrak N}\) of degree \(n\) and rank \(n-r\) so that
\[(\overline{\mathfrak M},\overline{\mathfrak N})=\mathfrak E_n \tag{99}\]
From \(r\) linearly independent rows \(\mu_1,\cdots,\mu_r\) of \(\overline{\mathfrak M}\), every row of \(\overline{\mathfrak M}\) can be composed, and from \(n-r\) linearly independent rows \(\nu_1,\cdots,\nu_{n-r}\) of \(\overline{\mathfrak N}\), every row of \(\overline{\mathfrak N}\) can be composed, using integral or fractional coefficients. It follows from (99) that every row of degree \(n\) can be represented in the form
\[\sigma=\mu+\nu \tag{100}\]
where \(\mu\) belongs to \(\overline{\mathfrak M}\) and \(\nu\) to \(\overline{\mathfrak N}\). Thus \(\sigma\) can also be composed from the \(n\) rows \(\mu_1,\cdots,\mu_r,\allowbreak \nu_1,\cdots,\nu_{n-r}\) by means of integral or fractional numbers. These rows are therefore linearly independent, and an equation of the form
\[ a_1\mu_1+\cdots+a_r\mu_r+b_1\nu_1+\cdots+b_{n-r}\nu_{n-r}=0 \]
is possible only for \(a_1=a_2=\cdots=a_r=b_1=\cdots=b_{n-r}=0\). Since \(\mu\) has the form \(a_1\mu_1+\cdots+a_r\mu_r\) and \(\nu\) the form \(b_1\nu_1+\cdots+b_{n-r}\nu_{n-r}\) (with integral or fractional coefficients), \(\mu+\nu\) can equal \(0\) only if \(\mu=0\), \(\nu=0\). Thus the representation of a row \(\sigma\) in the form (100) is possible in only one way. It follows that every row \(\sigma\) of degree \(n\) is congruent modulo \(\overline{\mathfrak M}\) to one and only one row of the module \(\overline{\mathfrak N}\), namely the row \(\nu\) obtained in the \NFolio{12}{327}representation (100) of \(\sigma\). Thus, if \(R(\sigma)\) denotes the residue class mod. \(\overline{\mathfrak M}\) to which \(\sigma\) belongs, \(R(\nu)\) ranges over all these residue classes, each exactly once, as \(\nu\) ranges over all rows of the module \(\overline{\mathfrak N}\). The general equations
\[ R(\nu_1)+R(\nu_2)=R(\nu_1+\nu_2),\quad cR(\nu)=R(c\nu) \]
further show that we obtain an isomorphic relation between \(\overline{\mathfrak N}\) and \(\mathfrak E_n|\overline{\mathfrak M}\) by assigning to each row \(\nu\) of \(\overline{\mathfrak N}\) the residue class \(R(\nu)\). Consequently \([\overline{\mathfrak N}]=[\mathfrak E_n|\overline{\mathfrak M}]\), or by (98),
\[[\overline{\mathfrak N}]=[\mathfrak J|\mathfrak J']. \tag{101}\]
Furthermore, \(\psi(\nu)\) ranges over all elements of an ideal subsystem \(\mathfrak T\) of \(\mathfrak J\) as \(\nu\) ranges over all rows of \(\overline{\mathfrak N}\). Here too, every element of \(\mathfrak T\) is obtained only once, because two distinct rows of \(\overline{\mathfrak N}\) are incongruent mod. \(\overline{\mathfrak M}\) and hence, a fortiori, mod. \(\mathfrak M\). Assigning the element \(\psi(\nu)\) to each row \(\nu\) gives an isomorphic relation between \(\overline{\mathfrak N}\) and \(\mathfrak T\); hence
\[[\overline{\mathfrak N}]=[\mathfrak T]. \tag{102}\]
If an arbitrary row \(\sigma\) of degree \(n\) is represented in the form (100), then
\[\psi(\sigma)=\psi(\mu)+\psi(\nu), \tag{103}\]
where \(\psi(\sigma)\) represents an arbitrary element of \(\mathfrak J\), while \(\psi(\mu)\) belongs to \(\mathfrak J'\) and \(\psi(\nu)\) to \(\mathfrak T\). Since the elements of \(\overline{\mathfrak N}\) are rows, and the order of a row is \(0\) unless the row itself is \(0\), all nonzero elements of the isomorphic system \(\mathfrak T\) also have order \(0\). Conversely, no element of \(\mathfrak J'\) has order \(0\), so \(\mathfrak J'\) and \(\mathfrak T\) have only the element \(0\) in common. Hence the decomposition (103) of an arbitrary element of \(\mathfrak J\) into an element of \(\mathfrak J'\) and an element of \(\mathfrak T\) is unique; thus
\[ [\mathfrak J]=[\mathfrak J']+[\mathfrak T],\]
or, by (101), (102),
\[[\mathfrak J]=[\mathfrak J']+[\mathfrak J|\mathfrak J']. \tag{104}\]
This equation also holds in the previously excluded case \(\mathfrak J=\mathfrak J'\), since then \(\mathfrak J|\mathfrak J'=0\). The preceding equations likewise remain valid if in this case we put \(\overline{\mathfrak N}=0\).

Now consider the special case in which all nonzero elements of \(\mathfrak J\) have order \(0\). The condition for this can be written as \(\mathfrak J'=0\), or, by (96), (97), as \(\mathfrak M=\overline{\mathfrak M}\). This equation, however, expresses the condition \NFolio{12}{328}that \(\mathfrak M\) is a fundamental module. \emph{Thus the systems under consideration are characterized by being isomorphic to the residue-class systems of fundamental modules. --- They are also characterized by being isomorphic to modules themselves.} For, as already noted, in every system isomorphic to a module, \(0\) is the only element of nonzero order. Conversely, if \(\mathfrak J\) has no elements other than \(0\) except elements of order \(0\), then \(\mathfrak J'=0\), hence \([\mathfrak J|\mathfrak J']=[\mathfrak J]\), and (101) gives \([\mathfrak J]=[\overline{\mathfrak N}]\), that is, \(\mathfrak J\) is isomorphic to the module \(\overline{\mathfrak N}\). We therefore call such systems \emph{systems of module type}.

Returning to the general case, equation (101) shows that \([\mathfrak J|\mathfrak J']\) represents a module type, while equation (104) teaches \emph{that every type \([\mathfrak J]\) with a finite basis is decomposable into a finite type,} namely \([\mathfrak J']\), \emph{and a module type,} namely \([\mathfrak J|\mathfrak J']\).

We show that \emph{such a decomposition is possible in only one way.} Suppose first that an arbitrary decomposition
\[ [\mathfrak J]=\Alpha+\Beta \]
is given. Then \(\mathfrak J\) has two ideal subsystems \(\mathfrak A,\mathfrak B\) such that
\[ [\mathfrak A]=\Alpha,\qquad[\mathfrak B]=\Beta \]
and every element \(\gamma\) of \(\mathfrak J\) can be represented in one and only one way in the form
\[\gamma=\alpha+\beta \tag{105}\]
where \(\alpha\) belongs to \(\mathfrak A\) and \(\beta\) to \(\mathfrak B\). It follows that every element \(\gamma\) of \(\mathfrak J\) is congruent modulo \(\mathfrak A\) to one and only one element of \(\mathfrak B\), and further that an isomorphic relation between \(\mathfrak B\) and \(\mathfrak J|\mathfrak A\) is obtained by assigning to each element of \(\mathfrak B\) the residue class modulo \(\mathfrak A\) represented by it. Thus
\[ [\mathfrak J|\mathfrak A]=[\mathfrak B]=\Beta. \]
Now assume that \(\Alpha\) represents a finite type and \(\Beta\) a module type. Every element of \(\mathfrak A\), since its order is \(\ne0\), is then contained in \(\mathfrak J'\). Conversely, if \(\gamma\) is any element of \(\mathfrak J'\), represent \(\gamma\) in the form (105). The orders of \(\alpha\) and \(\gamma\) are nonzero, and the same is therefore true of the order of \(\beta=\gamma-\alpha\); since \(\mathfrak B\) is of module type, it follows that \(\beta=0\), \(\gamma=\alpha\), and hence \(\mathfrak A=\mathfrak J'\),
\[ \Alpha=[\mathfrak A]=[\mathfrak J'],\qquad \Beta=[\mathfrak J|\mathfrak A]=[\mathfrak J|\mathfrak J'],\]
that is, equation (104) is the only possible decomposition of \([\mathfrak J]\) into a finite type and a module type.

\NFolio{12}{329}Finally, we note that, as follows immediately from the general definition of the addition of types, sums of types with finite bases are again types with finite bases. It follows from all this that, in order to obtain every type with a finite basis exactly once, one must form all sums of one finite type and one module type.

60. Decomposition of finite types into primary types. --- By the last results, the enumeration of all types with a finite basis is accomplished once it has been carried out for finite types and module types. We therefore consider these two kinds of ideal systems in turn.

If \(\Alpha\) and \(\Beta\) are finite types, and \(a\) and \(b\) denote respectively the numbers of elements in a system of type \(\Alpha\) and one of type \(\Beta\), then the definition of addition of types immediately shows that a system of type \(\Alpha+\Beta\) has \(a\cdot b\) elements. It follows next from No. 55a), b) that by adding finite primary types belonging to the same prime ideal \(\mathfrak p\), one again obtains a primary type belonging to \(\mathfrak p\). The further results in Nos. 55 and 56 show that for the finite type \(\mathfrak J\) the decomposition
\[ [\mathfrak J]=\sum_{\mathfrak p}[\mathfrak J_{\mathfrak p}] \]
holds, with only finitely many summands on the right different from \([0]\), and that this equation represents the only possible decomposition of \([\mathfrak J]\) into primary types belonging to distinct prime ideals.

61. Decomposition of finite types into one-stage types. --- Let \(\mathfrak A\) be a finite system, \(\operatorname{St.}\mathfrak A=1\), let \(\alpha\) be a basis of \(\mathfrak A\), let \(\mathfrak a\) be the order of \(\alpha\), and let \(R(c)\) denote the residue class to which the number \(c\) belongs mod. \(\mathfrak a\). Then \(c_1 \alpha=c_2 \alpha\) if \(R(c_1)=R(c_2)\), and conversely. From
\[ R(c_1)+R(c_2)=R(c_1+c_2),\quad c_1 R(c_2)=R(c_1\cdot c_2) \]
it follows that \(\mathfrak A\) is isomorphic to the system of residue classes mod. \(\mathfrak a\). The order of every element of \(\mathfrak A\) is a divisor of \(\mathfrak a\), and every element whose order is \(=\mathfrak a\) is a basis of \(\mathfrak A\). Thus, if we put \([\mathfrak A]=T_{\mathfrak a}\), then every ideal \(\mathfrak a\) different from \(0\) and \(1\) corresponds to a definite one-stage type \(T_{\mathfrak a}\), and if the ideals \(\mathfrak a,\mathfrak b\) are distinct, then \(T_{\mathfrak a},T_{\mathfrak b}\) are also distinct types. (The type \(T_1\) of the residue-class system mod. \(1\) is \([0]\), and therefore \(\operatorname{St.}T_1=0\).) We call \(\mathfrak a\) the order of \(T_{\mathfrak a}\).

Let \(\mathfrak p_1,\mathfrak p_2,\cdots,\mathfrak p_l\) be the distinct prime ideals dividing \(\mathfrak a\), let \(\mathfrak a=\mathfrak p_1^{e_1}\cdot\mathfrak p_2^{e_2} \cdots \mathfrak p_l^{e_l}\), and let \(\alpha\) be a basis of the one-stage system \(\mathfrak A\) of type \(T_{\mathfrak a}\). It follows from Nos. 55 and 56 that the primary component \(\alpha_{\mathfrak p_i}\) has order \(\mathfrak p_i^{e_i}\), and
\NFolio{12}{330}\[ c\alpha=\sum_{i=1}^l c\alpha_{\mathfrak p_i} \]
represents the decomposition of \(c\alpha\) into primary components. Hence \(\alpha_{\mathfrak p_i}\) is a basis of \(\mathfrak A_{\mathfrak p_i}\), so \([\mathfrak A_{\mathfrak p_i}]=T_{\mathfrak p_i^{e_i}}\), and
\[ T_{\mathfrak a}=T_{\mathfrak p_1^{e_1}}+\cdots+T_{\mathfrak p_l^{e_l}}. \]

Now let \(\mathfrak J\) be any finite ideal system and let \(\alpha'_1,\cdots,\alpha'_n\) be a basis of \(\mathfrak J\). Put again
\[ x_1\alpha'_1+\cdots+x_n\alpha'_n=\psi(\sigma),\]
where \(\sigma\) denotes the row consisting of the numbers \(x_1,\cdots,x_n\). Then \(\mathfrak J\) is isomorphic to the residue-class system of the module \(\mathfrak M\) formed by the rows satisfying \(\psi(\sigma)=0\). Since \(\mathfrak J\) is finite, \(\operatorname{Rg.}\mathfrak M=n\). Thus the first \(n\) elementary divisors \(\mathfrak e_1,\cdots,\mathfrak e_n\) of \(\mathfrak M\) are \(\ne0\). We now represent \(\mathfrak M\) in the form
\[ \mathfrak M=(\mathfrak e_1\overline{\sigma}_1,\cdots,\mathfrak e_n\overline{\sigma}_n) \]
and put
\[ \mathfrak e_k=\mathfrak a_{n+1-k},\quad \overline{\sigma}_k=\overline{\tau}_{n+1-k} \qquad (k=1,\cdots,n),\]
so that \(\mathfrak a_k\) is divisible by \(\mathfrak a_{k+1}\) and
\[\mathfrak M=(\mathfrak a_1\overline{\tau}_1,\cdots,\mathfrak a_n\overline{\tau}_n), \tag{106}\]
\[\mathfrak E_n=(\overline{\tau}_1,\cdots,\overline{\tau}_n) \tag{107}\]
hold. Equation (107) shows that every row \(\tau\) of degree \(n\) can be represented in the form
\[\tau=\tau_1+\cdots+\tau_n \tag{108}\]
with \(\tau_i\) belonging to the module \(\overline{\tau}_i\). Such a representation is possible in only one way, for otherwise \(\tau_1+\cdots+\tau_n\) could equal \(0\) without all \(\tau_i\) vanishing. That is impossible because the nonzero \(\tau_i\) are linearly independent (No. 38), and hence their sum cannot be \(0\). It follows from (106) that every row \(\tau\) of \(\mathfrak M\) can be formed by adding \(n\) rows taken from the modules \(\mathfrak a_1\overline{\tau}_1,\cdots,\mathfrak a_n\overline{\tau}_n\). This is at the same time the unique representation of \(\tau\) in the form (108). Therefore, if an arbitrary row \(\tau\) is written in the form (108), then \(\tau\) belongs to \(\mathfrak M\) if and only if \(\tau_i\) (\(i=1,\cdots,n\)) contains the factor \(\mathfrak a_i\). As \(\tau_i\) ranges over all rows of \(\overline{\tau}_i\), \(\psi(\tau_i)\) ranges over all elements of an ideal subsystem \(\mathfrak A_i\) of \(\mathfrak J\). From (108) it follows that
\[ \psi(\tau)=\psi(\tau_1)+\cdots+\psi(\tau_n) \]
that is, every element \(\alpha\) of \(\mathfrak J\) can be represented in the form
\[\alpha=\alpha''_1+\cdots+\alpha''_n \tag{109}\] \NFolio{12}{331}where \(\alpha''_i\) (\(i=1,\cdots,n\)) is an element of \(\mathfrak A_i\). Let \(\tau_i\) denote an arbitrary row of \(\overline{\tau}_i\), so that \(\psi(\tau_i)\) is an arbitrary element of \(\mathfrak A_i\). Then
\[ \psi(\tau_1)+\cdots+\psi(\tau_n) \]
is \(0\) only when the row \(\tau\) given by (108) belongs to \(\mathfrak M\). But then every row \(\tau_i\) (\(i=1,\cdots,n\)) belongs to the module \(\mathfrak a_i\overline{\tau}_i\), and hence also to \(\mathfrak M\), so that
\[ \psi(\tau_1)=0,\cdots,\psi(\tau_n)=0. \]
Thus the representation of \(\alpha\) in the form (109) is unique, and consequently
\[[\mathfrak J]=[\mathfrak A_1]+\cdots+[\mathfrak A_n]. \tag{110}\]

We now choose from each module \(\overline{\tau}_i\) a row \(\tau'_i\) whose greatest factor \(\mathfrak q_i\) is relatively prime to \(\mathfrak a_i\), and put \(\psi(\tau'_i)=\alpha_i\). Then \(c\alpha_i=\psi(c\tau'_i)\) is \(0\) if and only if \(c\) is divisible by \(\mathfrak a_i\). The element \(\alpha_i\) therefore has order \(\mathfrak a_i\). Now take a number \(a\) divisible by \(\mathfrak q_i\) and relatively prime to \(\mathfrak a_i\), and then a number \(b\) satisfying the congruence \(ab\equiv1\quad\operatorname{mod.}\mathfrak a_i\). If \(\tau_i\) denotes any row of \(\overline{\tau}_i\), and hence \(\psi(\tau_i)\) any element of \(\mathfrak A_i\), there is an equation \(a\cdot b \tau_i=c \tau'_i\) (with integral \(c\)), and it follows that
\[ \psi(\tau_i)=\psi(\tau_i)+\psi((ab-1)\tau_i)=\psi(ab\tau_i)=\psi(c\tau'_i)=c\psi(\tau'_i)=c\alpha_i. \]
This shows that the element \(\alpha_i\) is a basis of \(\mathfrak A_i\). Hence \([\mathfrak A_i]=T_{\mathfrak a_i}\) and, by (110),
\[ [\mathfrak J]=T_{\mathfrak a_1}+\cdots+T_{\mathfrak a_n},\]
or, if \(s\) denotes the number of the ideals \(\mathfrak a_i\) that are \(\ne1\),
\[[\mathfrak J]=T_{\mathfrak a_1}+\cdots+T_{\mathfrak a_s}. \tag{111}\]

The elements \(\alpha_1,\cdots,\alpha_s\) form a basis of \(\mathfrak J\), and the expression
\[\alpha=a_1\alpha_1+\cdots+a_s\alpha_s \tag{112}\]
represents every element \(\alpha\) of \(\mathfrak J\) exactly once when each coefficient \(a_i\) ranges through a complete residue system modulo \(\mathfrak a_i\). The condition \(c\alpha=0\) is satisfied when, for \(i=1,\cdots,s\), \(c\cdot a_i\) is divisible by \(\mathfrak a_i\), that is, when \(c\) is divisible by \(\frac{\mathfrak a_i}{(a_i,\mathfrak a_i)}\). Thus the order of the element \(\alpha\) given by (112) is the least common multiple of the \(s\) ideals \(\frac{\mathfrak a_i}{(a_i,\mathfrak a_i)}\). For the order to divide a given ideal \(\mathfrak m\), it is necessary and sufficient that \(\mathfrak m\) be divisible by \(\frac{\mathfrak a_i}{(a_i,\mathfrak a_i)}\) (\(i=1,\cdots,s\)), or, since \(\frac{\mathfrak a_i}{(a_i,\mathfrak a_i)}\) divides \(\mathfrak a_i\), that \((\mathfrak m,\mathfrak a_i)\) be divisible by \(\frac{\mathfrak a_i}{(a_i,\mathfrak a_i)}\). From
\[ (\mathfrak m,\mathfrak a_i):\frac{\mathfrak a_i}{(a_i,\mathfrak a_i)}=(a_i,\mathfrak a_i):\frac{\mathfrak a_i}{(\mathfrak m,\mathfrak a_i)} \] \NFolio{12}{332}and because \(\mathfrak a_i\) is divisible by \(\frac{\mathfrak a_i}{(\mathfrak m,\mathfrak a_i)}\), it follows: \emph{The order of \(\alpha\) divides \(\mathfrak m\) when, for \(i=1,\cdots,s\), \(a_i\) is divisible by \(\frac{\mathfrak a_i}{(\mathfrak m,\mathfrak a_i)}\).} Now \(a_i\) is relevant only modulo \(\mathfrak a_i\); and if \(t\) denotes a number whose greatest common divisor with \(\mathfrak a_i\) is \(\mathfrak t=\frac{\mathfrak a_i}{(\mathfrak m,\mathfrak a_i)}\), then \(xt\) ranges once through all incongruent residues divisible by \(\mathfrak t\) as \(x\) ranges through a complete residue system modulo \(\frac{\mathfrak a_i}{\mathfrak t}\). The number of these residues is therefore
\[=\operatorname{Nm.}\frac{\mathfrak a_i}{\mathfrak t}=\operatorname{Nm.}(\mathfrak m,\mathfrak a_i),\]
and consequently the number of all elements of \(\mathfrak J\) whose order divides \(\mathfrak m\) is
\[ \operatorname{Nm.}((\mathfrak m,\mathfrak a_1)\cdot(\mathfrak m,\mathfrak a_2) \cdots (\mathfrak m,\mathfrak a_s)). \]

Equation (111) shows that an arbitrary finite type \([\mathfrak J]\) can be decomposed into a sequence of one-stage types whose orders \(\mathfrak a_1,\cdots,\mathfrak a_s\) are such that each is divisible by the next. Although the subsystems \(\mathfrak A_i\) themselves on which this decomposition is based are by no means uniquely determined within \(\mathfrak J\), as the primary components are, the kind of decomposition of the type \([\mathfrak J]\) described here is nevertheless completely determined. For suppose there were a second decomposition
\[ [\mathfrak J]=T_{\mathfrak b_1}+\cdots+T_{\mathfrak b_{s'}} \]
where again \(\mathfrak b_k\) is divisible by \(\mathfrak b_{k+1}\). Starting from this decomposition, the number of elements whose order divides \(\mathfrak m\) would be
\[ \operatorname{Nm.}((\mathfrak m,\mathfrak b_1)\cdot(\mathfrak m,\mathfrak b_2) \cdots (\mathfrak m,\mathfrak b_{s'})) \]
Accordingly, for every ideal \(\mathfrak m\) the equation
\[\operatorname{Nm.}((\mathfrak m,\mathfrak a_1)\cdots(\mathfrak m,\mathfrak a_s))=\operatorname{Nm.}((\mathfrak m,\mathfrak b_1)\cdots(\mathfrak m,\mathfrak b_{s'})) \tag{113}\]
must hold. Let \(\mathfrak a_i=1\) for every natural number \(i>s\), and likewise \(\mathfrak b_i=1\) for \(i>s'\), and take \(n\) satisfying \(n\geq s\), \(n\geq s'\). Equation (113) can then be written
\[\operatorname{Nm.}((\mathfrak m,\mathfrak a_1)\cdots(\mathfrak m,\mathfrak a_n))=\operatorname{Nm.}((\mathfrak m,\mathfrak b_1)\cdots(\mathfrak m,\mathfrak b_n)) \tag{114}\]
If in (114) we put for \(\mathfrak m\) an ideal divisible by \(\mathfrak a_1\) and \(\mathfrak b_1\), we obtain
\[\operatorname{Nm.}(\mathfrak a_1\cdot\mathfrak a_2\cdots\mathfrak a_n)=\operatorname{Nm.}(\mathfrak b_1\cdot\mathfrak b_2\cdots\mathfrak b_n). \tag{115}\]
This is the number of all elements of \(\mathfrak J\), since the order of every element divides \(\mathfrak a_1\). Putting \(\mathfrak m=\mathfrak a_1\) in (114) gives
\[ \operatorname{Nm.}(\mathfrak a_1 \cdots \mathfrak a_n)=\operatorname{Nm.}((\mathfrak a_1,\mathfrak b_1)\cdot(\mathfrak a_1,\mathfrak b_2) \cdots (\mathfrak a_1,\mathfrak b_n)) \] \NFolio{12}{333}and hence, by (115),
\[\operatorname{Nm.}(\mathfrak b_1\cdot\mathfrak b_2\cdots\mathfrak b_n)=\operatorname{Nm.}((\mathfrak a_1,\mathfrak b_1)\cdot(\mathfrak a_1,\mathfrak b_2)\cdots(\mathfrak a_1,\mathfrak b_n)). \tag{116}\]
But the ideal \((\mathfrak a_1,\mathfrak b_1)\cdot(\mathfrak a_1,\mathfrak b_2)\cdots(\mathfrak a_1,\mathfrak b_n)\) divides the ideal \(\mathfrak b_1\cdot\mathfrak b_2\cdots\mathfrak b_n\), and is equal to it only when \(\mathfrak b_1\) divides \(\mathfrak a_1\). Only in that case can the norms of the two ideals be equal. It follows from (116) that \(\mathfrak b_1\) divides \(\mathfrak a_1\). The same argument shows that \(\mathfrak a_1\) divides \(\mathfrak b_1\), so \(\mathfrak a_1=\mathfrak b_1\); from this and (114) we obtain
\[ \operatorname{Nm.}((\mathfrak m,\mathfrak a_2)\cdot(\mathfrak m,\mathfrak a_3)\cdots(\mathfrak m,\mathfrak a_n))=\operatorname{Nm.}((\mathfrak m,\mathfrak b_2)\cdot(\mathfrak m,\mathfrak b_3)\cdots(\mathfrak m,\mathfrak b_n)) \]
for every ideal \(\mathfrak m\). Proceeding with this equation as with (114), one obtains successively \(\mathfrak a_2=\mathfrak b_2\), \(\mathfrak a_3=\mathfrak b_3\), and so forth. Thus the identity of the two decompositions is proved.

The ideals \(\mathfrak a_1,\mathfrak a_2,\cdots\) ad infinitum, only \(s\) of which differ from \(1\), shall be called the \emph{invariants} of \(\mathfrak J\). \emph{Equality of the invariants is the necessary and sufficient condition for the isomorphism of finite ideal systems.}

The system \(\mathfrak J\) has a basis of \(s\) elements \(\alpha_1,\cdots,\alpha_s\), but none of fewer elements. For the basis \(\alpha'_1,\cdots,\alpha'_n\) from which we started was arbitrary, and we obtained \(s\leq n\). Thus \(\operatorname{St.}\mathfrak J=s\).

We have therefore reached the following result:

\emph{Every finite type \([\mathfrak J]\)} (different from \(0\)) \emph{can be represented in one and only one way as a sum of one-stage types, with each of their orders divisible by the next. The number of summands, that is, the number of invariants different from \(1\), equals the stage of \([\mathfrak J]\).}

We may add:

\emph{If \(\mathfrak M\) is a module of degree and rank \(n\), then the system of elementary divisors of \(\mathfrak M\) different from \(0\) and \(1\) is identical with the system of invariants of \(\mathfrak E_n|\mathfrak M\) different from \(1\).}

62. Continuation. The invariants of an ideal subsystem. --- Let \(s\) ideals \(\mathfrak n_1,\cdots,\mathfrak n_s\) be given. Starting from equation (112), let each coefficient \(a_i\) range only through numbers divisible by \(\mathfrak n_i\). Then \(a_i\alpha_i\) ranges over an ideal subsystem \(\mathfrak B_i\) of \(\mathfrak A_i\), while \(\alpha\) ranges over an ideal subsystem \(\mathfrak T\) of \(\mathfrak J\), and
\[ [\mathfrak T]=[\mathfrak B_1]+\cdots+[\mathfrak B_s]. \]
The order of the element \(a_i\alpha_i\) of \(\mathfrak B_i\) is \(\frac{\mathfrak a_i}{(a_i,\mathfrak a_i)}\), and hence divides \(\frac{\mathfrak a_i}{(\mathfrak n_i,\mathfrak a_i)}\). Choose from the class reciprocal to \(\operatorname{Kl.}\mathfrak n_i\) an ideal \(\mathfrak q_i\) relatively prime to \(\mathfrak a_i\), and take for \(a_i\) a number representing the principal ideal \(\mathfrak n_i\mathfrak q_i\). Then \((a_i,\mathfrak a_i)=(\mathfrak n_i,\mathfrak a_i)\), and the element \(\beta_i=a_i\alpha_i\) \NFolio{12}{334}has exactly the order \(\frac{\mathfrak a_i}{(\mathfrak n_i,\mathfrak a_i)}\). Put \(\frac{\mathfrak a_i}{(\mathfrak n_i,\mathfrak a_i)}=\mathfrak b_i\). The one-stage system \(\mathfrak B'_i\) with basis \(\beta_i\) then has \(\operatorname{Nm.}\mathfrak b_i\) elements. The system \(\mathfrak B'_i\) is a subsystem of \(\mathfrak B_i\). But, as shown above, \(\operatorname{Nm.}\mathfrak b_i=\operatorname{Nm.}(\mathfrak b_i,\mathfrak a_i)\) is the number of all elements \(c\alpha_i\) (with arbitrary \(c\)) whose order divides \(\mathfrak b_i\); and since this holds for the elements of \(\mathfrak B_i\), the latter cannot contain more than \(\operatorname{Nm.}\mathfrak b_i\) elements. Hence \(\mathfrak B_i=\mathfrak B'_i\), \([\mathfrak B_i]=T_{\mathfrak b_i}\), and
\[[\mathfrak T]=T_{\mathfrak b_1}+\cdots+T_{\mathfrak b_s}. \tag{117}\]

If each ideal \(\mathfrak b_i\) is divisible by the next, they are the invariants of \(\mathfrak T\). But the ideal \(\mathfrak n_i\) can be chosen so that \(\mathfrak b_i=\frac{\mathfrak a_i}{(\mathfrak n_i,\mathfrak a_i)}\) is any divisor of \(\mathfrak a_i\). It follows that:

a) \emph{If a sequence of ideals}
\[ \mathfrak b_1,\mathfrak b_2,\cdots \]
\emph{is given such that in general \(\mathfrak b_i\) is divisible by \(\mathfrak b_{i+1}\) and divides the \(i\)th invariant \(\mathfrak a_i\) of \(\mathfrak J\), then this sequence is the system of invariants of at least one ideal subsystem of \(\mathfrak J\).}

Conversely, as will be shown below, we also have:

b) \emph{The invariants of every ideal subsystem of \(\mathfrak J\) divide the corresponding invariants of \(\mathfrak J\).}

Now consider the special case in which the ideals \(\mathfrak n_i\) are all equal, say \(=\mathfrak n\). Since in this case the quotients
\[ \mathfrak b_i:\mathfrak b_{i+1}=\frac{\mathfrak a_i}{(\mathfrak n,\mathfrak a_i)}:\frac{\mathfrak a_{i+1}}{(\mathfrak n,\mathfrak a_{i+1})}=\frac{(\mathfrak n,\mathfrak a_{i+1})\cdot\mathfrak a_i}{(\mathfrak n,\mathfrak a_i)\cdot\mathfrak a_{i+1}}=\frac{(\mathfrak n\mathfrak a_i,\mathfrak a_i\mathfrak a_{i+1})}{(\mathfrak n\mathfrak a_{i+1},\mathfrak a_i\mathfrak a_{i+1})} \]
are integral, the ideals \(\mathfrak b_i=\frac{\mathfrak a_i}{(\mathfrak n,\mathfrak a_i)}\) are the invariants of the ideal subsystem \(\mathfrak T\) whose elements are obtained by restricting the coefficients \(a_i\) in
\[ a_1\alpha_1+\cdots+a_s\alpha_s \]
to numbers divisible by \(\mathfrak n\). Again let \(\mathfrak q\) denote an ideal relatively prime to \(\mathfrak n\) and belonging to the class reciprocal to \(\operatorname{Kl.}\mathfrak n\), and let \(a\) represent the principal ideal \(\mathfrak q\mathfrak n\). Then \(a\alpha_i\) is a basis of the subsystem denoted above by \(\mathfrak B_i\), and
\[ a\alpha_1,\cdots,a\alpha_s \]
is a basis of \(\mathfrak T\). Thus \(a\sigma\) ranges over all elements of \(\mathfrak T\) as \(\sigma\) ranges over all elements of \(\mathfrak J\). Every element of \(\mathfrak T\) can therefore be written in the form \(c\sigma\), where \(\sigma\) is an element of \(\mathfrak J\) and \(c\) is divisible by \(\mathfrak n\). Conversely, every such element \(c\sigma\) plainly belongs to \(\mathfrak T\), so \(\mathfrak T=\mathfrak n\cdot\mathfrak J\) (in the notation introduced in No. 52). We may therefore formulate the theorem:

\NFolio{12}{335}c) \emph{If the ideal system \(\mathfrak J\) has invariants \(\mathfrak a_i\), then \(\mathfrak n\mathfrak J\) has the invariants \(\frac{\mathfrak a_i}{(\mathfrak n,\mathfrak a_i)}\) (\(i=1,2,\cdots\)).}

For \(\operatorname{St.}(\mathfrak n\mathfrak J)\) to be smaller than a given natural number \(k\), the \(k\)th invariant of \(\mathfrak n\mathfrak J\) must equal \(1\), and hence \(\mathfrak n\) must be divisible by \(\mathfrak a_k\). Thus we obtain the theorem:

d) \emph{The inequality \(\operatorname{St.}(\mathfrak n\mathfrak J)<k\) holds if and only if \(\mathfrak n\) is divisible by the \(k\)th invariant of \(\mathfrak J\).}

The \(k\)th invariant of \(\mathfrak J\) may therefore be described as ``the smallest ideal satisfying the condition \(\operatorname{St.}(\mathfrak n\mathfrak J)<k\).''

Let \(\mathfrak T\) now be any ideal subsystem of \(\mathfrak J\). If \(\mathfrak J\) is mapped isomorphically onto the residue-class system \(\mathfrak E_n|\mathfrak M\) of a module \(\mathfrak M\), there is a divisor \(\mathfrak A\) of \(\mathfrak M\) such that \(\mathfrak T\) is isomorphic to \(\mathfrak A|\mathfrak M\). Hence \(\operatorname{St.}\mathfrak J=\operatorname{St.}\mathfrak E_n|\mathfrak M\) and \(\operatorname{St.}\mathfrak T=\operatorname{St.}\mathfrak A|\mathfrak M\). Since \(\mathfrak E_n\) divides \(\mathfrak A\), No. 46 gives \(\operatorname{St.}\mathfrak A|\mathfrak M\leq\operatorname{St.}\mathfrak E_n|\mathfrak M\), and therefore \(\operatorname{St.}\mathfrak T\leq\operatorname{St.}\mathfrak J\). For every ideal \(\mathfrak n\), \(\mathfrak n\mathfrak T\) is plainly a subsystem of \(\mathfrak n\mathfrak J\), so \(\operatorname{St.}\mathfrak n\mathfrak T\leq\operatorname{St.}\mathfrak n\mathfrak J\). Put \(\mathfrak n=\mathfrak a_k\). By theorem d), \(\operatorname{St.}\mathfrak a_k\mathfrak J<k\), hence also \(\operatorname{St.}\mathfrak a_k\mathfrak T<k\), and consequently, by the same theorem, \(\mathfrak a_k\) is divisible by the \(k\)th invariant of \(\mathfrak T\). This proves b).

63. Decomposition of a finite type into irreducible types. --- A type different from \([0]\) is called irreducible or indecomposable if it cannot be represented as the sum of two types different from \([0]\).

If the finite type \([\mathfrak J]\) can be decomposed as \(\Alpha+\Beta\), then both \(\Alpha\) and \(\Beta\) have fewer elements than \([\mathfrak J]\). Continued decomposition of a finite type must therefore eventually lead to irreducible types. Since every nonprimary type can be decomposed into primary types, and every type of more than one stage into one-stage types, an irreducible type must be both one-stage and primary. If a primary type \([\mathfrak J_{\mathfrak p}]\) is represented in any way as a sum of one-stage types, the orders of those types are powers of one and the same prime ideal, and can therefore be arranged so that each is divisible by the next. It follows from No. 61 that this representation is possible in only one way, and that the number of summands equals the stage of \([\mathfrak J_{\mathfrak p}]\). Thus every one-stage primary type is irreducible. If an arbitrary finite type \([\mathfrak J]\) is decomposed in any way into irreducible types, and the irreducible types whose orders are powers of the same prime ideal \(\mathfrak p\) are then combined into a single sum, one obtains the primary components \([\mathfrak J_{\mathfrak p}]\) of \([\mathfrak J]\). Since the primary components \([\mathfrak J_{\mathfrak p}]\) are uniquely determined by \([\mathfrak J]\), and each primary type can be decomposed into one-stage, and hence irreducible, types in only one way, the decomposition of an arbitrary finite type into irreducible types is itself uniquely determined. If \(\mathfrak a_1,\mathfrak a_2,\cdots\) are the invariants \NFolio{12}{336}of \([\mathfrak J]\), and \(\mathfrak a_{i,\mathfrak p}\) denotes the highest power of the prime ideal \(\mathfrak p\) contained in \(\mathfrak a_i\), then the decomposition is
\[ [\mathfrak J]=\sum_{i,\mathfrak p} T_{\mathfrak a_{i,\mathfrak p}},\]
where the sum extends over all natural numbers \(i\) and all prime ideals \(\mathfrak p\) for which \(\mathfrak a_{i,\mathfrak p}\ne1\).

We state the result once more: \emph{Among finite types, the one-stage primary types, and only these, are irreducible. Every finite type can be represented in one and only one way as a sum of irreducible types.}

64. Module types. --- The question of the different module types is settled by the theorem:

\emph{For two modules of the same or different degrees to be isomorphic, equality of rank and class is necessary and sufficient.}

Let \(\mathfrak A\) and \(\mathfrak B\) be two modules, \(\operatorname{Rg.}\mathfrak A=r\), \(\operatorname{Kl.}\mathfrak A=\varkappa\). Let \(c,c'\) be two numbers whose greatest common divisor belongs to the class \(\varkappa\), and let \(\sigma_1,\cdots,\sigma_r,\sigma'_r\) be a normal basis of \(\mathfrak A\), chosen so that \(c\sigma_r+c'\sigma'_r=0\) (No. 32). This equation is then the only relation among \(\sigma_1,\cdots,\sigma_r,\sigma'_r\).

First suppose that an isomorphism between \(\mathfrak A\) and \(\mathfrak B\) is given, and let \(\tau_1,\cdots,\tau_r,\tau'_r\) be the rows of \(\mathfrak B\) corresponding to the rows \(\sigma_1,\cdots,\sigma_r,\sigma'_r\) of \(\mathfrak A\). Then the rows
\[x_1\sigma_1+\cdots+x_r\sigma_r+x'_r\sigma'_r, \tag{118}\]
\[x_1\tau_1+\cdots+x_r\tau_r+x'_r\tau'_r \tag{119}\]
correspond to one another. Since every row of \(\mathfrak A\) occurs in the form (118), (119) represents every row of \(\mathfrak B\); thus \(\tau_1,\cdots,\tau_r,\tau'_r\) is a basis of \(\mathfrak B\). Since the zero row of one module corresponds to the zero row of the other, \(c\tau_r+c'\tau'_r=0\) is the only relation among \(\tau_1,\cdots,\tau_r,\tau'_r\). Consequently
\[ \operatorname{Rg.}\mathfrak B=r=\operatorname{Rg.}\mathfrak A,\quad \operatorname{Kl.}\mathfrak B=\operatorname{Kl.}(c,c')=\varkappa=\operatorname{Kl.}\mathfrak A. \]

Second, suppose that
\[ \operatorname{Rg.}\mathfrak B=\operatorname{Rg.}\mathfrak A=r,\quad \operatorname{Kl.}\mathfrak B=\operatorname{Kl.}\mathfrak A=\varkappa\]
We can choose a (normal) basis \(\tau_1,\cdots,\tau_r,\tau'_r\) of \(\mathfrak B\) so that \(c\tau_r+c'\tau'_r\) is the only relation among \(\tau_1,\cdots,\tau_r,\tau'_r\). The conditions for the equation
\[ x_1\tau_1+\cdots+x_r\tau_r+x'_r\tau'_r=y_1\tau_1+\cdots+y_r\tau_r+y'_r\tau'_r \]
are then the same as those for the equation
\[ x_1\sigma_1+\cdots+x_r\sigma_r+x'_r\sigma'_r=y_1\sigma_1+\cdots+y_r\sigma_r+y'_r\sigma'_r. \] \NFolio{12}{337}They are
\[ x_1=y_1,\cdots,x_{r-1}=y_{r-1},\quad c'(x_r - y_r)=c(x'_r - y'_r). \]
Thus we obtain a one-to-one correspondence between the rows of \(\mathfrak A\) and those of \(\mathfrak B\) by making the rows denoted by (118) and (119) correspond, and this correspondence is plainly an isomorphism.

Accordingly, each natural number \(r\) as rank and each ideal class \(\varkappa\) determine a module type. We denote it by \(U_{r,\varkappa}\), and in the case \(r=1\) also by \(U_\varkappa\).

Let \(\mathfrak a_1,\cdots,\mathfrak a_r\) be \(r\) arbitrary nonzero ideals, and let \(\sigma_1,\cdots,\sigma_r\) be \(r\) rows of degree \(r\) forming a basis of \(\mathfrak E_r\), so that
\[ \mathfrak E_r=\operatorname{Md.}(\sigma_1,\cdots,\sigma_r)=(\overline{\sigma}_1,\cdots,\overline{\sigma}_r). \]
Put
\[ (\mathfrak a_1 \overline{\sigma}_1,\cdots,\mathfrak a_r \overline{\sigma}_r)=\mathfrak M,\quad \operatorname{Kl.}\mathfrak a_i=\varkappa_i \qquad (i=1,\cdots,r) \]
Then \(\operatorname{Rg.}\mathfrak M=r\), and every row of \(\mathfrak M\) can be represented in one and only one way as a sum \(\sigma'_1+\cdots+\sigma'_r\) in which \(\sigma'_i\) (\(i=1,\cdots,r\)) is taken from the module \(\mathfrak a_i \overline{\sigma}_i\). It follows that
\[[\mathfrak a_1 \overline{\sigma}_1]+\cdots+[\mathfrak a_r \overline{\sigma}_r]=[\mathfrak M]. \tag{120}\]
Since both \(\overline{\mathfrak M}=\mathfrak E_r\) and the fundamental modules \(\overline{\sigma}_i\) belonging to the rank-one modules \(\mathfrak a_i \overline{\sigma}_i\) belong to the principal class, No. 39f) gives
\[ \operatorname{Kl.}\mathfrak a_i\overline{\sigma}_i=\operatorname{Kl.}\mathfrak a_i=\varkappa_i,\quad \operatorname{Kl.}\mathfrak M=\operatorname{Kl.}(\mathfrak a_1\cdot\mathfrak a_2 \cdots \mathfrak a_r)=\varkappa_1\cdot \varkappa_2 \cdots \varkappa_r,\]
\[ [\mathfrak a_i \overline{\sigma}_i]=U_{\varkappa_i},\quad [\mathfrak M]=U_{r,\varkappa_1\cdot \varkappa_2 \cdots \varkappa_r},\]
and therefore, by (120),
\[U_{\varkappa_1}+U_{\varkappa_2}+\cdots+U_{\varkappa_r}=U_{r,\varkappa_1\cdot \varkappa_2 \cdots \varkappa_r}. \tag{121}\]

This equation shows the following:

\emph{Among module types, those of rank \(1\), and only those, are irreducible. Every module type of rank \(r\) is the sum of \(r\) irreducible module types, of which \(r-1\) may be chosen arbitrarily, while the last is determined by the others. For the addition of arbitrary module types the formula}
\[ U_{r,\varkappa}+U_{r',\varkappa'}=U_{r+r',\varkappa\cdot \varkappa'}. \]
\emph{holds.}

Every ideal subsystem of an ideal system of type \(U_{r,\varkappa}\) represents a module type of rank \(\leq r\). Conversely, all module types of rank \(\leq r\) are represented by these subsystems. Let \(r'\leq r\), let \(\varkappa'\) be an arbitrary class, let \(\mathfrak a\) be an ideal in the class \(\varkappa\), and let \(\mathfrak a'\) be an ideal divisible by \(\mathfrak a\) and belonging to the class \(\varkappa'\). Choose the rows \(\sigma_1,\cdots,\sigma_r\) again so that \(\operatorname{Md.}(\sigma_1,\cdots,\sigma_r)=\mathfrak E_r\), and put
\[ (\overline{\sigma}_1,\cdots,\overline{\sigma}_{r-1},\mathfrak a \overline{\sigma}_r)=\mathfrak M,\quad (\overline{\sigma}_1,\cdots,\overline{\sigma}_{r'-1},\mathfrak a'\overline{\sigma}_{r'})=\mathfrak N \] \NFolio{12}{338}Then \(\mathfrak N\) is an ideal subsystem of \(\mathfrak M\), and
\[ [\mathfrak M]=U_{r,\varkappa},\qquad[\mathfrak N]=U_{r',\varkappa'}. \]

65. Arbitrary types with finite basis. --- Let \(\mathfrak J\) be an arbitrary ideal system with a finite basis, let \(\mathfrak J'\) be the system of those elements of \(\mathfrak J\) whose order is \(\ne0\), let \(\operatorname{Rg.}\mathfrak J=r\), \(\operatorname{St.}\mathfrak J'=s\), let \(\mathfrak M\) be a module whose residue-class system is isomorphic to \(\mathfrak J\), and let \(n\) be the degree of \(\mathfrak M\). Then (Nos. 59, 43)
\[ [\mathfrak J]=[\mathfrak J|\mathfrak J']+[\mathfrak J'],\]
\[ [\mathfrak J]=[\mathfrak E_n|\mathfrak M],\qquad [\mathfrak J|\mathfrak J']=[\mathfrak E_n|\overline{\mathfrak M}],\qquad [\mathfrak J']=[\overline{\mathfrak M}|\mathfrak M],\]
\[ r=\operatorname{Rg.}\mathfrak J=\operatorname{Rg.}\mathfrak E_n|\mathfrak M=\operatorname{Rg.}\mathfrak E_n|\overline{\mathfrak M}=\operatorname{Rg.}\mathfrak J|\mathfrak J'=\operatorname{Rg.}\mathfrak E_n-\operatorname{Rg.}\mathfrak M=n-\operatorname{Rg.}\mathfrak M,\]
\[ \operatorname{Rg.}\mathfrak M=n-r. \]
Of the elementary divisors \(\mathfrak e_k\) of the module \(\mathfrak M\), the first \(n-r\) are therefore nonzero. If we put
\[ \mathfrak a_k=\mathfrak e_{n-r+1-k}\quad(k=1,\cdots,n-r),\qquad \mathfrak a_k=1\quad(k>n-r) \]
we can represent \(\mathfrak M\) in the form
\[ \mathfrak M=(\mathfrak a_1\overline{\sigma}_1,\cdots,\mathfrak a_{n-r}\overline{\sigma}_{n-r}) \]
so that \(\overline{\mathfrak M}=(\overline{\sigma}_1,\cdots,\overline{\sigma}_{n-r})\). Then, as in No. 61,
\[ [\mathfrak J']=[\overline{\mathfrak M}|\mathfrak M]=[\overline{\sigma}_1|\mathfrak a_1\overline{\sigma}_1]+\cdots+[\overline{\sigma}_{n-r}|\mathfrak a_{n-r}\overline{\sigma}_{n-r}]=T_{\mathfrak a_1}+\cdots+T_{\mathfrak a_{n-r}}. \]
The ideals \(\mathfrak a_k\) are the invariants of \(\mathfrak J'\). Since \(\operatorname{St.}\mathfrak J'=s\), the first \(s\) invariants are \(\ne1\), and therefore \(n-r\geq s\), or
\[n\geq r+s. \tag{122}\]
Put \(\operatorname{Kl.}[\mathfrak J|\mathfrak J']=\varkappa\) and \(\mathfrak a_1\cdot\mathfrak a_2\cdots\mathfrak a_s=\mathfrak d\), and let \(\overline{\mathfrak N}\) be a fundamental module of rank \(r\) and degree \(n\), chosen so that \((\overline{\mathfrak M},\overline{\mathfrak N})=\mathfrak E_n\). Then (Nos. 39f), 40, 59)
\[ \operatorname{Kl.}\overline{\mathfrak M}=\operatorname{Kl.}\mathfrak M: \operatorname{Kl.}\mathfrak d,\qquad \operatorname{Kl.}\overline{\mathfrak M}\cdot\operatorname{Kl.}\overline{\mathfrak N}=1,\qquad \operatorname{Kl.}\overline{\mathfrak N}=\operatorname{Kl.}\mathfrak J|\mathfrak J'=\varkappa,\]
and hence
\[\operatorname{Kl.}\mathfrak M=\frac{\operatorname{Kl.}\mathfrak d}{\varkappa}. \tag{123}\]
The module type \([\mathfrak J|\mathfrak J']\) is determined by its class \(\varkappa\) and rank \(r\), and the finite type \(\mathfrak J'\) by its invariants \(\mathfrak a_k\). Thus the determining elements of \([\mathfrak J]=[\mathfrak E_n|\mathfrak M]\) are
\[ \varkappa;\ r;\ \mathfrak a_1,\mathfrak a_2,\cdots. \]
Now the ideals \(\mathfrak a_k\) are the elementary divisors of \(\mathfrak M\) apart from ones and zeros, \(r=n-\operatorname{Rg.}\mathfrak M=\operatorname{degree}\mathfrak M-\operatorname{Rg.}\mathfrak M\), and, by equation (123), in which \(\mathfrak d\) denotes the product of the nonzero elementary divisors of \(\mathfrak M\), \(\operatorname{Kl.}\mathfrak M\) may replace \(\varkappa\) as a determining element. Thus:

\NFolio{12}{339}\emph{For the residue-class systems of two modules \(\mathfrak M_1,\mathfrak M_2\) to be isomorphic, it is necessary and sufficient that}

\emph{1. the two modules have the same elementary divisors, apart from those that reduce to \(1\);}

\emph{2. the difference between degree and rank be the same for the two modules;}

\emph{3. the two modules belong to the same class.}

When rank and degree are equal, the third condition need not be stated, since it is then always satisfied when the first is satisfied. \emph{For modules of the same degree, equality of elementary divisors and class is the necessary and sufficient condition for the isomorphism of the residue-class systems.}

Each basis of \(\mathfrak J\) corresponds to a definite module whose residue-class system is isomorphic to \(\mathfrak J\) and whose degree equals the number of basis elements (No. 58). It follows from (122) that a basis of \(\mathfrak J\) cannot contain fewer than \(r+s\) elements. In the case \(s=0\), \([\mathfrak J]\) is a module type, and No. 27 showed that an irreducible basis then has \(r\) \((=r+s)\) or \(r+1\) elements according as \(\mathfrak J\) does or does not belong to the principal class. We shall show that \emph{when \(s>0\), an irreducible basis always has only \(r+s\) elements.} When \(r=0\) this follows immediately from the definition of stage. Suppose therefore that \(r>0\). By No. 59 we can choose a subsystem \(\mathfrak T\) of \(\mathfrak J\), isomorphic to \(\mathfrak J|\mathfrak J'\), so that every element of \(\mathfrak J\) is representable as the sum of an element of \(\mathfrak J'\) and an element of \(\mathfrak T\). The system \(\mathfrak J'\) has a basis of \(s\) elements
\[ \alpha_1,\cdots,\alpha_s, \]
whose orders \(\mathfrak a_1,\cdots,\mathfrak a_s\) are the invariants of \(\mathfrak J'\). Further, from
\[ \operatorname{Rg.}\mathfrak T=\operatorname{Rg.}\mathfrak J|\mathfrak J'=r,\quad \operatorname{Kl.}\mathfrak T=\operatorname{Kl.}\mathfrak J|\mathfrak J'=\varkappa \]
it follows (No. 32) that, after choosing two numbers \(c,c'\) of which the first is relatively prime to \(\mathfrak a_1\) and whose greatest common divisor belongs to the class \(\varkappa\), we can choose a basis of \(\mathfrak T\)
\[ \tau_1,\tau_2,\cdots,\tau_r,\tau'_r \]
so that
\[ c\tau_r+c'\tau'_r=0. \]
The \(r+s+1\) elements
\[\tau_1,\cdots,\tau_r,\tau'_r,\alpha_1,\cdots,\alpha_s \tag{124}\]
then form a basis of \(\mathfrak J\). Now take any element of the form
\[q\tau_r+q'\tau'_r+m\alpha_1, \tag{125}\] \NFolio{12}{340}where \(q,q',m\) are arbitrary integers of \(\mathfrak K\), and let \(l\) denote any solution of the congruence
\[ cx\equiv q - m \pmod{\mathfrak a_1},\]
Then \((cl - q+m)\alpha_1=0\), and hence
\[ \begin{aligned} q\tau_r+q'\tau'_r+m\alpha_1 &=q\tau_r+q'\tau'_r+(q-cl)\alpha_1\\ &=(q-cl)(\tau_r+\alpha_1)+cl\tau_r+q'\tau'_r\\ &=(q-cl)(\tau_r+\alpha_1)+l(c\tau_r+c'\tau'_r)+(q'-c'l)\tau'_r\\ &=(q-cl)(\tau_r+\alpha_1)+(q'-c'l)\tau'_r. \end{aligned} \]
Thus an element of the form (125) can also be represented in the form
\[ a(\tau_r+\alpha_1)+b\tau'_r \]
We therefore obtain from (124) a basis of \(r+s\) elements by replacing the two elements \(\tau_r\) and \(\alpha_1\) by the single element \(\tau_r+\alpha_1\).

\section*{§ 9. Supplements.}

66. Unimodular systems and equivalence. --- A unimodular system is a square system whose elements are integers of \(\mathfrak K\) and whose determinant is a unit. Unimodular systems of the same degree \(m\) reproduce under multiplication. The reciprocal system \(E^{-1}\) of a unimodular system \(E\) is again unimodular.

Let \(A\) be an \(m\)-rowed rectangle of degree \(n\), let \(E\) be any unimodular system of degree \(m\), and put \(EA=B\). Then \(E^{-1}B=A\); hence \(A\) and \(B\) are left-equivalent. The rectangles of the form \(EA\) that are left-equivalent to \(A\) have, like \(A\), \(m\) rows. We shall show conversely that every \(m\)-rowed rectangle left-equivalent to \(A\) can be represented in the form \(EA\), and thus prove the theorem:

I. \emph{If \(A\) and \(B\) are left-equivalent rectangles having the same number of rows, then there is a relation}
\[ B=EA,\]
\emph{where \(E\) is unimodular.}

Let \(n\) denote the degree, \(r\) the rank, and \(m\) the number of rows of the rectangles \(A,B\), so that \(m\geq r\). Our assumption first gives a relation
\[B=SA, \tag{126}\]
where \(S\) is a square system of degree \(m\). If \(\mathfrak d_r\) is the \(r\)th determinantal divisor of \(A\) and \(B\), and \(\mathfrak d\) is the principal ideal represented by the determinant of \(S\), it follows that
\[ \mathfrak d_r\Sic{12-14}=\mathfrak d\cdot\mathfrak d_r. \]
If \(m=r\), then \(\mathfrak d_r\ne0\) and \(\mathfrak d=1\); that is, \(S\) is unimodular.

\NFolio{12}{341}Now let \(m>r\). We shall prove the following theorem, which contains theorem I:

II. \emph{If \(A\) and \(B\) are left-equivalent \(m\)-rowed rectangles of rank \(r\), if \(m>r\), and if \(g\) is any integer of \(\mathfrak K\), then there is a relation}
\[ B=GA,\]
\emph{in which the determinant of \(G\) is equal to \(g\).}

We begin the proof with equation (126), and, denoting the rows of the rectangles \(A,B,S\) by
\[ \alpha_i,\beta_i,\sigma_i \qquad (i=1,\cdots,m) \]
write that equation as
\[\beta_i=\sigma_i A \qquad (i=1,\cdots,m). \tag{127}\]
Here the products \(\sigma_i A\) are to be understood according to the general definition of multiplication of rectangular systems, with rows regarded as one-rowed rectangles.

First let \(m=r+1\). Then there is a relation among the rows \(\alpha_1,\cdots,\alpha_m\), which we may write
\[\tau A=0 \tag{128}\]
All rows \(\tau\) satisfying this equation form a fundamental module \(\overline{\tau}\) of degree \(m=r+1\) and rank \(1\). If \(\varrho\) is any row of degree \(m\), then \(\varrho A\) belongs to the module \(\operatorname{Md.}A=\operatorname{Md.}B\). Hence there is an equation
\[ \varrho A=c_1\beta_1+\cdots+c_m\beta_m=(c_1\sigma_1+\cdots+c_m\sigma_m)A,\]
from which it follows that \(\varrho-c_1\sigma_1-\cdots-c_m\sigma_m\) belongs to the module \(\overline{\tau}\). Since \(\varrho\) can therefore be composed from the basis rows of \(\operatorname{Md.}S\) and rows of the module \(\overline{\tau}\), it follows that
\[ (\operatorname{Md.}S,\overline{\tau})=\mathfrak E_m \]
or, if the proportional rows \(\tau,\tau'\) form a basis of \(\tau\)\Sic{12-16} and \(T\) denotes the rectangle formed from \(\sigma_1,\cdots,\sigma_m,\tau,\tau'\), then
\[\operatorname{Md.}T=\mathfrak E_m. \tag{129}\]

Let the rows \(\sigma_i\) (\(i=1,\cdots,m\)), \(\tau,\tau'\) consist of the numbers
\[ c_{ik},\,t_k,\,t'_k \qquad (k=1,\cdots,m) \]
Let \(\overline c_{ik}\) be the cofactor of \(c_{ik}\) in the square system \(S=(c_{ik})\), let \(d\) be the determinant of this system, and put
\[\sum_k \overline{c}_{ik} t_k=u_i,\quad \sum_k \overline{c}_{ik} t'_k=u'_i \qquad (i,k=1,\cdots,m) \tag{130}\] \NFolio{12}{342}Then the numbers
\[ d,u_1,\cdots,u_m,u'_1,\cdots,u'_m \]
are the determinants of degree \(m\) that can be taken from the rectangle \(T\), apart from those determinants containing both proportional rows \(\tau,\tau'\) and therefore vanishing. It follows from (129) that
\[(d,u_1,\cdots,u_m,u'_1,\cdots,u'_m)=1. \tag{131}\]
Furthermore, (130) gives
\[ \sum_i u_i c_{il}=\sum_{ik} c_{il} \overline{c}_{ik} t_k=d\cdot t_l,\quad \sum_i u'_i c_{il}=\sum_{ik} c_{il} \overline{c}_{ik} t'_k=d\cdot t'_l \quad (i,k,l=1,\cdots,m),\]
and since the \(2m\) numbers \(t_1,\cdots,t_m,t'_1,\cdots,t'_m\) have no common factor, it follows that every common factor of the \(2m\) numbers \(u_1,\cdots,u_m,u'_1,\cdots,u'_m\) must also divide \(d\). By (131), therefore,
\[ (u_1,\cdots,u_m,u'_1,\cdots,u'_m)=1 \]
Hence we can choose \(2m\) integers \(q_1,\cdots,q_m,q'_1,\cdots,q'_m\) so that
\[ d+q_1 u_1+\cdots+q_m u_m+q'_1 u'_1+\cdots+q'_m u'_m=g \]
where \(g\) is the number specified in theorem II. By (130), \(q_i u_i+q'_i u'_i\) is the determinant of the square system obtained from \(S=(c_{ik})\) by replacing the \(i\)th row \(\sigma_i\) with \(\tau_i=q_i \tau+q'_i \tau'\). Thus \(g\) is the determinant of the square system \(G\) whose rows are
\[ \sigma_1+\tau_1,\cdots,\sigma_m+\tau_m \]
But
\[ (\sigma_i+\tau_i) A=\sigma_i A+\tau_i A=\sigma_i A=\beta_i,\]
and hence
\[ GA=B. \]
This proves our theorem for the case \(m=r+1\).

Now let \(m>r+1\). The rows \(\tau\) satisfying the equation \(\tau A=0\) then form a module of degree \(m\) and rank \(m - r\geq2\), and again a fundamental module, because every row proportional to such a row also satisfies \(\tau A=0\). If \(\tau_1,\cdots,\tau_{m-r},\tau'_{m-r}\) is a normal basis of this module, the \((m-r-1)\)th determinantal divisor of the rectangle formed by the \(m - r - 1\) rows \(\tau_1,\cdots,\tau_{m-r-1}\) is \(1\). We can therefore form a square system \(E\) of degree \(m\) whose last \(m - r - 1\) rows are \(\tau_1,\cdots,\tau_{m-r-1}\) and whose determinant is \(1\). The last \(m - r - 1\) rows of \(EA\) are then zero. Similarly, a square system \(\overline E\) can be chosen with \NFolio{12}{343}determinant \(1\) so that the last \(m - r - 1\) rows of \(\overline E B\) are zero. Put
\[EA=C,\qquad \overline E B=D, \tag{132}\]
and let \(C',D'\) denote the rectangles formed from the first \(r+1\) rows of \(C,D\), respectively. Then
\[ \operatorname{Md.}C'=\operatorname{Md.}C=\operatorname{Md.}A=\operatorname{Md.}B=\operatorname{Md.}D=\operatorname{Md.}D'. \]
Thus \(C'\) and \(D'\) are left-equivalent rectangles. Since they have rank \(r\) and \(r+1\) rows, the case already proved permits us to choose a square system
\[ G'=(q_{ik})\qquad(i,k=1,\cdots,r+1) \]
of determinant \(g\) such that
\[G'C'=D' \tag{133}\]
We now extend \(G'\) to a square system
\[ G=(q_{ik})\qquad(i,k=1,\cdots,m) \]
of degree \(m\) by making all added elements outside the diagonal equal to \(0\) and those on the diagonal equal to \(1\). It follows from (133) that
\[ GC=D,\]
and therefore, by (132),
\[ (\overline E^{-1}GE)A=B,\]
where \(\overline E^{-1}GE\) has determinant \(g\). This proves theorem II, and hence also theorem I, in general.

Analogous theorems hold for right equivalence. If \(A\) and \(B\) are any two equivalent rectangles, there is an equation
\[ B=PAQ,\]
and \(A\) and \(PA\) are left-equivalent, while \(B\) and \(PA\) are right-equivalent. If \(A\) and \(B\) have the same number of rows and the same number of columns, \(P\) and \(Q\) are square and, by the preceding results, may be taken to be unimodular.

67. Extensions. --- The subject treated in the present paper can be extended in various ways. It is natural to remove the restriction to \emph{finite} algebraic fields, and thus to take for \(\mathfrak K\) any field constituted by algebraic numbers. The conditions for the equivalence and divisibility of rectangular systems are then exactly the same as in the domain of finite fields. Only the definition of the concept of a module given in No. 23 requires a restriction. That definition amounts to declaring a module of degree \(n\) to be an ideal subsystem of the system of all rows of degree \(n\). \NFolio{12}{344}In No. 25 it is then shown that every module has a finite basis. This theorem need no longer hold when \(\mathfrak K\) is not finite, so it becomes necessary to include the requirement of a finite basis in the definition of a module. (It then follows again that a module of rank \(r\) has a basis of \(r+1\) rows.) Correspondingly, an ideal, that is, a module of degree one, is to mean any ideal subsystem of the system of all integers of \(\mathfrak K\) that has a finite basis. The division of ideals into ideal classes proceeds according to the same principle as for finite fields; the only difference is that the number of classes need not be finite. The necessity of the conditions stated for the divisibility of a rectangle \(B\) by a rectangle \(A\), and for the equivalence of \(A\) and \(B\), follows exactly as in the case of a finite field. To show that the conditions are sufficient, one need only observe that there is always a \emph{finite} subfield \(\mathfrak K'\) (containing all elements of the rectangles \(A,B\)) in which these conditions hold whenever they hold in \(\mathfrak K\). If \(\mathfrak K\) is the field of all algebraic numbers, the number of ideal classes is \(1\); in all such cases, for \(B\) to be divisible by \(A\) it is necessary and sufficient that every elementary divisor of \(B\) be divisible by the corresponding elementary divisor of \(A\).

68. Earlier literature. --- The oldest investigations concerning the divisibility of rectangular systems go back fifty years. In a paper by Stephen Smith from 1861 (On Systems of Linear Indeterminate Equations and Congruences, London Philos. Trans. 151, pp. 293--326), the concepts, though not the names, of determinantal divisors and elementary divisors first appear for rectangular systems with integral elements of the natural rational domain. The proof that every elementary divisor divides the next is also given in that paper. In 1873 Smith showed (Proc. London Math. Soc. 4, p. 236 ff.) that for the equivalence of rectangular systems, agreement in the elementary divisors is not only necessary but also sufficient. The divisibility conditions, however, were first completely settled by Frobenius (J. f. Math. 88 (1879), p. 96).

The investigations carried out here in the section on ideal systems differ only formally, in the case of the natural rational domain, from the theory of groups of commuting elements. This theory was developed by Kronecker and by Frobenius and Stickelberger (J. f. Math. 86 (1878), p. 217), who also uncovered its connection with module theory. The term ``isomorphism,'' borrowed from group theory, is also found in my paper \NFolio{12}{345}``On the Theory of Modules'' (Math. Ann. 52 (1898), p. 1), where it is used somewhat differently from the present paper. There, namely, two modules are called isomorphic when, in the terminology introduced here, the systems of their residue classes are isomorphic.

In the domain of algebraic fields these investigations have probably been carried out here for the first time. That such an extension is also of interest for other questions is shown by I. Schur's important recent investigations on the theory of linear substitution groups (Math. Ann. 71, p. 355), which use the results of the first part of this paper.

Breslau, 10 December 1911.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{13}{1913}{\texorpdfstring{Conditionally Convergent Series and Convex Systems I}{Conditionally Convergent Series and Convex Systems I}}
\PaperTitle{Conditionally Convergent Series and Convex Systems.}\SourceLine{Journal für die reine und angewandte Mathematik 143 (1913), 128--175} \begin{center} \NFolio{13}{128}By Ernst Steinitz in Breslau. \end{center}

\section*{Introduction.}

Cauchy first observed that the convergence of certain series depends on the ordering of their terms, and thereby discovered the phenomenon now usually called \emph{conditional convergence}. Dirichlet showed that every absolutely convergent series converges unconditionally and gives the same sum under every ordering. He further recognized that, for certain not absolutely convergent series, a rearrangement of the terms can produce a convergent series with another sum. These two observations were supplemented by the investigations of Riemann, who first established the complete equivalence of absolute and unconditional convergence, and secondly proved that a \Example{8}conditionally convergent series of real numbers can be rearranged into a convergent series with any prescribed real sum; or, as we shall say, that the ``range of sums'' of such a series comprises all real numbers.

It is natural to raise the question of the range of sums in the complex domain. Here two different types of conditionally convergent series appear at once. Let \(g\) denote a line in the complex number-plane, \(\alpha\) a point on \(g\), \(\omega\ne0\) a point on the parallel through the origin, and finally
\[ a_1+a_2+\cdots+a_n+\cdots \]
a conditionally convergent real series. It follows immediately from Riemann's theorem that the complex series
\[ \alpha+a_1\omega+a_2\omega+\cdots+a_n\omega+\cdots \]
\NFolio{13}{129}can have every complex value of the form \(\alpha+r\omega\), where \(r\) denotes any real number; that is, \emph{the range of sums of the series is the line \(g\)}. If, further,
\[ b_1+b_2+\cdots+b_n+\cdots \]
is any second real conditionally convergent series, then
\[ b_1 i+b_2 i+\cdots+b_n i+\cdots \]
can assume every purely imaginary value, and the range of sums of the series formed from the numbers
\[ a_1,b_1 i,a_2,b_2 i,\ldots a_n,b_n i,\ldots \]
comprises \emph{the whole plane}.

The question now arises whether these two types exhibited by examples exhaust all types of conditionally convergent complex series. This is indeed the case; that is, \emph{the range of sums of a conditionally convergent complex series is either a line or the whole plane}. Extending the investigation to complex numbers with \(n\) units, which are interpreted in the usual way as points of an \(n\)-dimensional space, gives the analogous result: \emph{The range of sums of a conditionally convergent series is always a linear manifold}.

I arrived at this result seven years ago and communicated it at that time to E. Landau, who soon afterward pointed me to a then newly published paper of P. Lévy\footnote{Sur les séries semi-convergentes, Nouv. ann. d. Math. 64, 4. Sér. 5 (1905).}, in which the same subject is treated. After a brief look at that paper, which follows a train of thought related to mine but simpler, I believed that I should refrain from publication. But my treatment of the problem of series is closely related to my essay ``Über diejenigen konvexen Polyeder mit \(n\) Grenzflächen, welche nicht durch \(n-4\) ebene Schnitte aus einem Tetraeder abgeleitet werden können'',\footnote{Arch. d. Math. und Phys., III. Reihe, XIV, p. 1 (1907).} which I published a year later. In more recent times the theory of convex point-sets has proved itself more and more to be an important tool for investigations in the most diverse areas of mathematics. It therefore seemed appropriate to me to present its foundations in this connection.\footnote{Recently C. Carathéodory, in the paper ``Über den Variabilitätsbereich der Fourierschen Konstanten von positiven harmonischen Funktionen,'' Rend. del Circ. mat. di Palermo XXXII (1911), gave a short and clear presentation of the fundamental theorems on convex point-sets, insofar as he needs them for his purposes. I should like to point out already here that I understand the notion convex somewhat differently from Minkowski and Carathéodory, in that I do not restrict it to closed point-sets lying wholly in the finite. This is essential for the treatment of the problem of series.} \NFolio{13}{130}This is what will be done here. If, in connection with this, I now nevertheless treat the problem of series, the prompting for this goes back to Landau, who found plainly false statements in more recent analysis textbooks concerning complex series and also could not convince himself, on reading Lévy's paper, of their correctness. This caused me to study that paper again most carefully. It is very concise, indeed abrupt, and often unclear in expression. A reader who does not already know the solution will scarcely be able in places to guess what is meant. If one does know the solution, one is readily convinced that the viewpoints in whose discovery the chief difficulties of the problem lie, insofar as it concerns ordinary complex numbers, were indeed found. But to verify that the details are correct, although they do not suffice for the complete settlement of the problem, remains quite laborious. However much it is to be disapproved when publications appear in so defective a form that detailed commentaries are still necessary for understanding them, it must be conceded that in the cited paper Lévy has proved the stated theorem for series with ordinary complex numbers to a large extent. The situation is different for the theorem on general complex numbers, since there only results are stated. This is not to say that Lévy did not find a proof for the general case also, still less that he could not have found it. But one cannot say that this proof is contained in his paper, since supplementary investigations in \(n\)-dimensional space become necessary, and these are trivial only in the case \(n=2\). In order to explain this in detail, I have given the general proof in Section V of the present paper essentially in the form in which I \NFolio{13}{131}originally found it, and have there indicated precisely which points essential to the proof are found also in Lévy and which are missing in him. In Section IV a proof is given which rests on an entirely different foundation and which I found only a few years ago. It has the advantage of attacking the problem more directly and is also shorter for arbitrary \(n\). Here a simple geometric interpretation is also given for the point that is the sum of an unconditionally convergent series, and more generally for the linear manifold that represents the range of sums of a conditionally convergent series. The foundations of \(n\)-dimensional geometry that are used throughout here could have been assumed known. I have preferred, however, to derive them again. Naturally, everything depends on the form of the presentation. I believe that the one chosen here has its advantages and therefore will not appear superfluous.

\section*{I. Linear Manifolds.}

§ 1. We consider side by side two number systems:

1) the field \(R\) of real numbers,

2) a system \(\mathrm P_n=\mathrm P\) of complex numbers with \(n\) units \(\varepsilon_1,\varepsilon_2,\ldots \varepsilon_n\), derived from \(R\), that is, a system for which the following conventions hold:

\emph{Every element of \(\mathrm P\) is an expression of the form}
\[ \gamma=c_1\varepsilon_1+c_2\varepsilon_2+\cdots+c_n\varepsilon_n, \]
\emph{where \(c_1,c_2,\ldots c_n\) are arbitrary real numbers. If}
\[ \alpha=a_1\varepsilon_1+\cdots+a_n\varepsilon_n, \qquad \beta=b_1\varepsilon_1+\cdots+b_n\varepsilon_n \]
\emph{are any two complex numbers, then \(\alpha=\beta\) is to hold only if \(a_1=b_1,\ldots a_n=b_n\). Further,}
\[ \alpha+\beta=(a_1+b_1)\varepsilon_1+\cdots+(a_n+b_n)\varepsilon_n, \qquad \alpha-\beta=(a_1-b_1)\varepsilon_1+\cdots+(a_n-b_n)\varepsilon_n \]
\emph{and, when \(c\) denotes an arbitrary real number,}
\[ c\alpha=(ca_1)\varepsilon_1+\cdots+(ca_n)\varepsilon_n \]
\emph{are to be set.}

In what follows we shall always denote real numbers by lower-case Latin letters and complex numbers by lower-case Greek letters; upper-case Latin and Greek letters denote systems of real and complex numbers respectively. The two kinds of numbers are \NFolio{13}{132}regarded as entirely distinct; thus \(R\) is not to be regarded as a subsystem of \(\mathrm P\). But by 0 we denote both the real number and the complex number \(c_1\varepsilon_1+\cdots+c_n\varepsilon_n\) whose coefficients \(c\) are all equal to 0. Since we also interpret the complex numbers as points of an \(n\)-dimensional space, we call the coefficients \(c\) of a complex number \(\gamma\) the \emph{coordinates of \(\gamma\)}. \(p\) complex numbers \(\gamma_1,\ldots \gamma_p\) are called \emph{linearly dependent} if there exists a linear relation \(c_1\gamma_1+\cdots+c_p\gamma_p=0\) in which not all the coefficients \(c\) vanish; otherwise they are called \emph{\Example{51}linearly independent}. If between the complex numbers \(\gamma,\gamma_1,\ldots \gamma_p\) there is a relation of the form \(\gamma=c_1\gamma_1+\cdots+c_p\gamma_p\), then \(\gamma\) is called \emph{composable from} \(\gamma_1,\ldots \gamma_p\).

§ 2. \emph{Modules.} --- A system \(\mathrm M\) of complex numbers shall be called a \emph{module} if it satisfies the two requirements:

a) If \(\alpha\) is an element of \(\mathrm M\) and \(c\) is an arbitrary real number, then \(c\alpha\) also belongs to \(\mathrm M\).

b) If \(\alpha,\beta\) are elements of \(\mathrm M\), then \(\alpha+\beta\) also belongs to \(\mathrm M\).

From this definition it is immediately clear:

\emph{Every module contains the element \(0\), and this element by itself forms a module.}

\emph{If one has a system of finitely or infinitely many modules, then the totality of complex numbers common to all these modules again forms a module}. --- This will be called the \emph{intersection} of the given modules.

Let \(\mathrm A\) be any system of complex numbers and let \(\Delta\) be the intersection of all modules that contain \(\mathrm A\) (and there is at least one such module, namely the system \(\mathrm P\) of all complex numbers). Then \(\Delta\) is likewise a module containing \(\mathrm A\) and can accordingly be called the \emph{smallest module containing \(\mathrm A\)}. Thus \emph{for every system \(\mathrm A\) of complex numbers there is a smallest module containing \(\mathrm A\)} --- denote it by \(\mathit{Md.}\mathrm A\) --- \emph{which is contained in every module containing \(\mathrm A\)}. The system \(\mathrm A\) is also called a \emph{basis of} \(\mathit{Md.}\mathrm A\).

\emph{If \(\mathrm A\) is a finite system consisting of the numbers}
\[ \alpha_1,\ldots \alpha_p, \]
\emph{then \(\mathit{Md.}\mathrm A\) consists of all numbers composable from \(\alpha_1,\ldots \alpha_p\)}. Indeed, it follows immediately from the module definition that every module containing \(\mathrm A\) must also contain all numbers \NFolio{13}{133}composable from \(\mathrm A\), and that the totality of these numbers itself constitutes a module.

Keeping the assumption that \(\mathrm A\) consists of the numbers \(\alpha_1,\ldots \alpha_p\), suppose that in \(\mathrm M=\mathit{Md.}\mathrm A\) there occur \(r\) linearly independent numbers \(\beta_1,\ldots \beta_r\). Let \(k\ge0\) be the number of those among the numbers \(\beta\) which are also contained in \(\mathrm A\). If \(k<r\), let, say, \(\beta_r\) not be contained in \(\mathrm A\). Now write \(\beta_r\) in the form
\[\beta_r=c_1\alpha_1+\cdots+c_p\alpha_p . \tag{1.}\]
If on the right-hand side all terms with coefficient 0 are omitted, at least one \(\alpha_i\) must remain which is distinct from \(\beta_1,\ldots \beta_r\), since otherwise there would be a linear relation among the \(\beta\)'s. We can then solve equation (1.) for \(\alpha_i\); if \(\mathrm A'\) denotes the system obtained from \(\mathrm A\) by replacing \(\alpha_i\) by \(\beta_r\), it follows that \(\mathit{Md.}\mathrm A'=\mathit{Md.}\mathrm A=\mathrm M\). \(\mathrm A'\) is a basis of \(\mathrm M\) which again contains \(p\) numbers, and now \(k+1\) of the numbers \(\beta_1,\ldots \beta_r\). If \(k+1<r\), the same conclusion can be repeated. Thus finally:

\emph{If the module \(\mathrm M\) has a basis of \(p\) numbers and contains \(r\) linearly independent numbers \(\beta_1,\ldots \beta_r\), then it also has a basis of \(p\) numbers among which the numbers \(\beta_1,\ldots \beta_r\) all occur.}

It follows further:

\emph{In a module that has a basis of \(p\) numbers, no more than \(p\) linearly independent numbers can occur}; and since the system \(\mathrm P\) of all complex numbers has the basis \(\varepsilon_1,\ldots \varepsilon_n\),

\emph{There are no more than \(n\) linearly independent complex numbers.}

The greatest number of linearly independent elements that can be taken from a module is called the \emph{rank} or \emph{dimension of the module}. Accordingly \(\mathrm P\) has dimension \(n\), while the number 0 represents the sole module of dimension 0.

If \(\mathrm M\) is a module of dimension \(r>0\), then, by the preceding, a basis of \(\mathrm M\) cannot contain fewer than \(r\) elements. If a system \(\mathrm A\) of \(r\) numbers is to be a basis of \(\mathrm M\), these numbers may not be linearly dependent; otherwise one of them could be composed from the others and the basis \(\mathrm A\) could therefore be reduced by omitting this number. But if \(\mathrm A\) consists of \(r\) linearly independent numbers \(\alpha_1,\ldots \alpha_r\)\NFolio{13}{134} , and if \(\alpha\) is an arbitrary element of \(\mathrm M\), then, since \(r\) is the dimension of \(\mathrm M\), there is a relation among \(\alpha,\alpha_1,\ldots \alpha_r\) in which the coefficient of \(\alpha\) cannot vanish. Thus \(\alpha\) is composable from \(\alpha_1,\ldots \alpha_r\), and hence \(\mathit{Md.}\mathrm A=\mathrm M\). Therefore:

\emph{If \(\mathrm M\) is a module of dimension \(r>0\), then \(r\) numbers \(\alpha_1,\ldots \alpha_r\) from \(\mathrm M\) form a basis of \(\mathrm M\) if and only if they are linearly independent}. We can, as is immediately seen, add that \emph{in the latter case every number from \(\mathrm M\) is representable in exactly one way in the form \(c_1\alpha_1\cdots+c_r\alpha_r\)\Sic{13-1}}.

It follows further: \emph{If, of two modules \(\mathrm M\) and \(\mathrm N\) of the same dimension \(r\), one, \(\mathrm M\), contains the other, \(\mathrm N\), then they are identical}. For a basis of \(\mathrm N\) consisting of \(r\) elements is, by the preceding theorem, at the same time a basis of \(\mathrm M\). --- Hence \emph{the system \(\mathrm P\) of all complex numbers is the unique module of dimension \(n\)}. ---

Let \(\mathrm A,\mathrm B\) be any two modules, let \(\Delta\) be their intersection, and let \(\Gamma\) be the smallest module containing both \(\mathrm A\) and \(\mathrm B\). If \(a,b,c,d\) are the dimensions of \(\mathrm A,\mathrm B,\Gamma,\Delta\), then
\[ a+b=c+d. \]
Indeed, if \(\delta_1,\ldots \delta_d\) form a basis of \(\Delta\), then by adjoining \(a-d\) numbers \(\alpha_1,\ldots \alpha_{a-d}\) from \(\mathrm A\), respectively \(b-d\) numbers \(\beta_1,\ldots \beta_{b-d}\) from \(\mathrm B\), one obtains a basis of \(\mathrm A\) respectively \(\mathrm B\). The \(a+b-d\) numbers \(\delta_1,\ldots \delta_d,\alpha_1,\ldots \alpha_{a-d},\beta_1,\ldots \beta_{b-d}\) then form, as is easily seen, an irreducible basis of \(\Gamma\).

§ 3. \emph{Linear Transformations.}

Definition. If \(\alpha=a_1\varepsilon_1+\cdots+a_n\varepsilon_n\) and \(\beta=b_1\varepsilon_1+\cdots+b_n\varepsilon_n\) are any two complex numbers, then by \(\alpha\beta\) we denote the real number \(a_1b_1+\cdots+a_nb_n\) (\emph{Grassmann's inner product}).

The identities hold:
\begin{align} \alpha\beta&=\beta\alpha,\quad c(\alpha\beta)=(c\alpha)\beta,\quad c(\alpha+\beta)=c\alpha+c\beta,\quad (\alpha+\beta)\gamma=\alpha\gamma+\beta\gamma,\tag{2.}\\ \xi&=(\varepsilon_1\xi)\varepsilon_1+\cdots+(\varepsilon_n\xi)\varepsilon_n.\tag{3.} \end{align}

Definition. The complex variable \(\eta=\varphi(\xi)\) is called a \emph{linear (homogeneous) function of the variable \(\xi\)} if \(\varphi(\xi)\) is uniquely defined for every \(\xi\) and the equations
\[ \varphi(c\xi)=c\varphi(\xi),\qquad \varphi(\xi_1+\xi_2)=\varphi(\xi_1)+\varphi(\xi_2) \]
hold for arbitrary \(c,\xi,\xi_1,\xi_2\).

Let \(\alpha_1,\ldots \alpha_n\) be \(n\) fixed linearly independent complex numbers, so that the expression \(c_1\alpha_1+\cdots+c_n\alpha_n\) assumes \NFolio{13}{135}every complex value exactly once as the coordinates \(c\) run through the real numbers. If, taking \(\beta_1,\ldots \beta_n\) to be arbitrary fixed complex numbers, we set
\[ \xi=c_1\alpha_1+\cdots+c_n\alpha_n, \qquad \varphi(\xi)=c_1\beta_1+\cdots+c_n\beta_n, \]
then it follows immediately from the definition of linear functions that \(\varphi(\xi)\) is a linear function of \(\xi\), and indeed the unique one that assumes the values \(\beta_1,\ldots \beta_n\) at the positions \(\alpha_1,\ldots \alpha_n\). Thus \emph{a linear function \(\varphi(\xi)\) can be determined by prescribing its values at \(n\) linearly independent positions}. In order that \(\varphi(\xi)\) be capable of every complex value --- or also in order that \(\varphi(\xi)\) vanish only for \(\xi=0\) --- it is necessary and sufficient that the numbers \(\beta_1,\ldots \beta_n\) be linearly independent. In this case, conversely, \(\xi\) is a unique linear function of \(\varphi(\xi)\). One then speaks of a \emph{linear (homogeneous) transformation} \(\varphi\) by which to every \(\xi\) there is assigned, reversibly and uniquely, an \(\eta=\varphi(\xi)\).

Also as immediate consequences of the definition of the linear function \(\varphi(\xi)\) one obtains: \emph{The sum of linear functions is a linear function. If \(\varphi(\xi)\) is a linear function of \(\xi\), then so is \(c\cdot\varphi(\xi)\). A linear function of a linear function of \(\xi\) is a linear function of \(\xi\). The expression \((\alpha\xi)\cdot\beta\), where \(\alpha,\beta\) are arbitrary constants, represents a linear function of \(\xi\). If \(\xi\) runs through an \(r\)-dimensional module with basis \(\alpha_1,\ldots \alpha_r\), then \(\varphi(\xi)\) runs through all numbers of the module with basis \(\varphi(\alpha_1),\ldots \varphi(\alpha_r)\), hence through a module whose dimension is \(\le r\). In the case of a linear transformation, the two modules must have the same dimension.}

Let now \(\mathrm M\) be any module, and suppose that the numbers \(\alpha_1,\ldots \alpha_r\) form a basis of \(\mathrm M\). Then the numbers \(\xi\) satisfying the \(r\) equations
\[ \alpha_1\xi=0,\ldots \alpha_r\xi=0 \]
constitute a second module \(\mathrm N\); and if \(\alpha\) is any number from \(\mathrm M\), the equation \(\alpha\xi=0\) is also satisfied by every number from \(\mathrm N\). Hence the module \(\mathrm N\) is uniquely determined by the module \(\mathrm M\). We call \(\mathrm N\) the \emph{module complementary to \(\mathrm M\)}. If \(\mathrm M\) consists only of the number 0, then \(\mathrm N\) comprises all complex numbers; if \(\mathrm M\) comprises all complex numbers, then \(\mathrm N\), as follows from identity (3.), consists only of the number 0. Suppose that \(\mathrm M\) has dimension \(r\), that \(0<r<n\)\NFolio{13}{136} , and that the numbers \(\alpha_1,\ldots \alpha_r\) form a basis of \(\mathrm M\); choose further \(n-r\) numbers \(\alpha_{r+1},\ldots \alpha_n\) so that \(\alpha_1,\ldots \alpha_n\) are linearly independent. Then every complex number \(\gamma\) is composable from \(\alpha_1,\ldots \alpha_n\), and since, for \(\xi\ne0\), \(\gamma\xi\) is not equal to 0 for every \(\gamma\), at least one of the numbers \(\alpha_1\xi,\ldots \alpha_n\xi\) must in this case be different from 0. Thus, setting
\[ \eta=\varphi(\xi)=(\alpha_1\xi)\varepsilon_1+\cdots+(\alpha_n\xi)\varepsilon_n, \]
we get a linear function of \(\xi\) which vanishes only for \(\xi=0\) and hence assumes every value exactly once. Since the equations
\[ \alpha_1\xi=0,\ldots \alpha_r\xi=0 \]
hold for and only for the numbers \(\xi\) from \(\mathrm N\), the value \(\eta\), as \(\xi\) runs through the module \(\mathrm N\), describes the \((n-r)\)-dimensional module with basis \(\varepsilon_{r+1},\ldots \varepsilon_n\). Hence \(\mathrm N\) also has dimension \(n-r\). The module \(\mathrm M'\) complementary to \(\mathrm N\) must therefore have dimension \(n-(n-r)=r\), and, since it evidently contains all elements of the \(r\)-dimensional module \(\mathrm M\), it is identical with \(\mathrm M\). \emph{Thus all modules group themselves into pairs of complementary modules. Of the two modules of such a pair, each consists of the numbers whose product with every number of the other module gives 0. The sum of the dimensions of two complementary modules is \(n\).}

§ 4. \emph{Linear Manifolds.}

Definition. Let \(\delta\) be a complex number and let \(\mathrm A\) be a system of complex numbers. We denote by \(\mathrm A+\delta\) and \(\mathrm A-\delta\) respectively the system of all numbers \(\alpha+\delta\) and \(\alpha-\delta\), where \(\alpha\) denotes any number from \(\mathrm A\). The systems \(\mathrm A\) and \(\mathrm A+\delta\) (or \(\mathrm A-\delta\)) are called \emph{parallel}. --- It is therefore clear that two systems parallel to a third must also be parallel to one another.

Definition. If \(\mathrm M\) is a module, two numbers \(\alpha,\beta\) are called \emph{congruent modulo \(\mathrm M\)} --- in symbols
\[ \alpha\equiv\beta\quad\operatorname{mod.}\mathrm M \]
--- if the difference \(\beta-\alpha\) belongs to the module \(\mathrm M\).

The following theorems follow immediately from the definition of module: \emph{From \(\alpha\equiv\beta\quad\operatorname{mod.}\mathrm M\) follows \(\beta\equiv\alpha\quad\operatorname{mod.}\mathrm M\) and \(c\alpha\equiv c\beta\quad\operatorname{mod.}\mathrm M\) for arbitrary \(c\). From \(\alpha\equiv\beta\quad\operatorname{mod.}\mathrm M\) and \(\gamma\equiv\delta\quad\operatorname{mod.}\mathrm M\) follows \(\alpha+\gamma\equiv\beta+\delta\quad\operatorname{mod.}\mathrm M\). Every number is congruent to itself, and two numbers congruent modulo \(\mathrm M\) to a third are also congruent to one another modulo \(\mathrm M\).}

\NFolio{13}{137}This gives the possibility of combining the complex numbers mod. \(\mathrm M\) into \emph{residue classes}, that is, into systems of congruent numbers. When \(\mathrm M\) is given, such a class is determined by any one of its elements; it coincides with \(\mathrm M\) if it contains the number 0, and is represented by \(\mathrm M+\alpha\) if it contains the number \(\alpha\).

Definition. By a \emph{linear manifold} we understand a system of complex numbers which is parallel to a module \(\mathrm M\), or --- what is the same by the preceding --- a system of complex numbers constituting a residue class of a module \(\mathrm M\).

If we also say ``point'' for ``complex number,'' we can express the last theorems in geometric form as follows:

\emph{Two parallel linear manifolds coincide if they have a point in common. Through a given point exactly one parallel can be drawn to a given linear manifold. Among the manifolds parallel to a linear manifold there is a module, namely the manifold passing through the point \(0\).}\footnote{We use the designation parallel only for manifolds of the same dimension number.}

By the \emph{dimension of a linear manifold} we mean the dimension of the corresponding parallel module. Accordingly there are linear manifolds of \(0,1,2,\ldots n\) dimensions. The 0-dimensional manifolds are the individual points, while the totality \(\mathrm P\) of all points represents the unique \(n\)-dimensional manifold. In what follows we call the 1-dimensional and \((n-1)\)-dimensional linear manifolds \emph{lines} and \emph{planes}.

\emph{If a system of finitely or infinitely many linear manifolds \(\Lambda\) has at least one common point \(\alpha_0\), then the intersection of these manifolds is again a linear manifold}. For if one replaces each manifold \(\Lambda\) of the system by the parallel module \(\Lambda-\alpha_0\), then the modules thus obtained have a module \(\mathrm M\) as their intersection, and \(\mathrm M+\alpha_0\) is then the intersection of the system of linear manifolds. --- Let \(\mathrm A\) denote any point-set (= set of complex numbers), and let \(\mathit{Ln.}\mathrm A\) denote the intersection of all linear manifolds containing \(\mathrm A\), that is, the \NFolio{13}{138}\emph{smallest} among these manifolds. Then evidently
\[ \mathit{Ln.}(\mathrm A-\alpha_0)=\mathit{Ln.}\mathrm A-\alpha_0 \]
or
\[ \mathit{Ln.}\mathrm A=\mathit{Ln.}(\mathrm A-\alpha_0)+\alpha_0. \]
If \(\alpha_0\) is an element of \(\mathrm A\), then \(\mathit{Ln.}(\mathrm A-\alpha_0)\) is a module and \(\mathrm A-\alpha_0\) --- or also the system left after removing 0 from \(\mathrm A-\alpha_0\) --- is a basis of this module. Thus if \(\mathrm A\) consists of the points \(\alpha_0,\alpha_1,\ldots \alpha_r\), then \(\mathit{Ln.}(\mathrm A-\alpha_0)=\mathit{Md.}(\mathrm A-\alpha_0)\) comprises all points
\[ c_1(\alpha_1-\alpha_0)+\cdots+c_r(\alpha_r-\alpha_0) \]
with arbitrary coefficients \(c\), and \(\mathit{Ln.}\mathrm A\) comprises all points
\[ \alpha_0+c_1(\alpha_1-\alpha_0)+\cdots+c_r(\alpha_r-\alpha_0)=c_0\alpha_0+c_1\alpha_1+\cdots+c_r\alpha_r, \]
where \(c_0\) is set equal to \(1-c_1-\cdots-c_r\). \(\mathit{Ln.}\mathrm A\), like \(\mathit{Ln.}(\mathrm A-\alpha_0)=\mathit{Md.}(\mathrm A-\alpha_0)\), has dimension at most \(r\). \emph{The smallest linear manifold \(\Lambda\) which contains (or ``connects'') \(r+1\) given points \(\alpha_0,\alpha_1,\ldots \alpha_r\) therefore consists of all points}
\[ c_0\alpha_0+c_1\alpha_1+\cdots+c_r\alpha_r, \]
\emph{where the coefficients \(c\) are subject only to the condition}
\[ c_0+c_1+\cdots+c_r=1, \]
\emph{and has dimension at most \(r\).} --- \emph{Conversely, every \(r\)-dimensional linear manifold \(\Lambda\) can be represented as the smallest linear manifold connecting \(r+1\) points \(\alpha_0,\alpha_1,\ldots \alpha_r\)}. For this, after \(\alpha_0\) is arbitrarily chosen in \(\Lambda\), it is necessary and sufficient to choose \(\alpha_1,\ldots \alpha_r\) so that the differences \(\alpha_1-\alpha_0,\ldots \alpha_r-\alpha_0\) belong to the module \(\Lambda-\alpha_0\) and are linearly independent, hence form a basis of this module. If this is the case, each point of \(\Lambda\) is represented once by \(\alpha_0+c_1(\alpha_1-\alpha_0)+\cdots+c_r(\alpha_r-\alpha_0)\). The condition of independence of \(\alpha_1-\alpha_0,\ldots \alpha_r-\alpha_0\) says that the equation \(a_1(\alpha_1-\alpha_0)+\cdots+a_r(\alpha_r-\alpha_0)=0\) holds only for \(a_1=a_2=\cdots=a_r=0\). If one sets \(1-c_1-\cdots-c_r=c_0\) and \(-a_1-\cdots-a_r=a_0\), so that
\begin{align*} \alpha_0+c_1(\alpha_1-\alpha_0)+\cdots+c_r(\alpha_r-\alpha_0)&=c_0\alpha_0+c_1\alpha_1+\cdots+c_r\alpha_r,\\ a_1(\alpha_1-\alpha_0)+\cdots+a_r(\alpha_r-\alpha_0)&=a_0\alpha_0+a_1\alpha_1+\cdots+a_r\alpha_r, \end{align*}
then we obtain: \emph{\(r+1\) points \(\alpha_0,\alpha_1,\ldots \alpha_r\) of an \(r\)-dimensional linear manifold \(\Lambda\) determine this manifold if and only if there is no relation \(a_0\alpha_0+\cdots+a_r\alpha_r=0\) in which the sum of the coefficients \(a\) is 0, without all these coefficients vanishing.} \NFolio{13}{139}\emph{In this case every point of \(\Lambda\) is represented exactly once in the form \(c_0\alpha_0+\cdots+c_r\alpha_r\) when the coefficients \(c\) are subjected to the condition \(c_0+\cdots+c_r=1\).}

If the dimension \(r\) of a linear manifold \(\Lambda\) is less than \(n\), if \(\alpha_0\) is a point of \(\Lambda\), if \(\mathrm M\) is the module parallel to \(\Lambda\), and if \(\mathrm N\) is the module complementary to \(\mathrm M\) (whose dimension is \(n-r\)), and if \(\beta_1,\ldots \beta_{n-r}\) is a basis of \(\mathrm N\), then \(\Lambda\) consists of all points \(\xi\) for which \(\xi-\alpha_0\) belongs to \(\mathrm M\), and \(\mathrm M\) consists of all points \(\xi-\alpha_0\) for which
\[ \beta_i(\xi-\alpha_0)=0 \qquad (i=1,\ldots n-r) \]
holds. Thus, setting \(\beta_i\alpha_0=c_i\) \((i=1,\ldots n-r)\), we see that \emph{the points of an \(r\)-dimensional manifold \((r<n)\) appear as the simultaneous solutions of \(n-r\) equations}
\[ \beta_i\xi=c_i \qquad (i=1,\ldots n-r), \]
\emph{where \(\beta_1,\ldots \beta_{n-r}\) are linearly independent}. Geometrically speaking: \emph{the \(r\)-dimensional manifold presents itself as the intersection of \(n-r\) planes}. Conversely, starting from \(n-r\) equations
\[\beta_i\xi=c_i \qquad (i=1,\ldots n-r) \tag{4.}\]
where \(\beta_1,\ldots \beta_{n-r}\) are linearly independent and hence form the basis of an \((n-r)\)-dimensional module \(\mathrm N\), and choosing, if \(r>0\), \(r\) numbers \(\beta_{n-r+1},\ldots \beta_n\) so that the \(n\) numbers \(\beta_1,\ldots \beta_n\) are linearly independent, then
\[ \varphi(\xi)=(\beta_1\xi)\varepsilon_1+\cdots+(\beta_n\xi)\varepsilon_n \]
runs through all complex numbers as \(\xi\) does. This shows that equations (4.) are solvable. If now \(\xi=\alpha_0\) is a solution, one can again give the equations the form
\[ \beta_i(\xi-\alpha_0)=0 \qquad (i=1,\ldots n-r) \]
and see from this that the totality of their solutions fills the \(r\)-dimensional linear manifold \(\mathrm M+\alpha_0\), where \(\mathrm M\) denotes the module complementary to \(\mathrm N\). If the \(\beta_i\) are kept fixed while the \(c_i\) are varied, then \(\mathrm M\) remains fixed, while \(\alpha_0\) can take on every prescribed value (by taking \(c_i=\beta_i\alpha_0\)), and one therefore obtains all manifolds parallel to \(\mathrm M\), and only these.

Finally, we mention the following theorem, almost immediate from the earlier theorems, which is also suitable as a definition of linear manifolds. \emph{A point-set \(\Lambda\) is a linear manifold if it \NFolio{13}{140}satisfies the requirement: if \(\alpha\) and \(\beta\) are any two (equal or distinct) points from \(\Lambda\), and \(a,b\) are two real numbers whose sum is \(1\), then \(a\alpha+b\beta\) is always contained in \(\Lambda\).}

§ 5. \emph{Introduction of Metric Notions.} --- In deriving all the preceding theorems, one of the assumptions that we made in § 1, namely that \(R\) is the field of real numbers, is superfluous. One easily convinces oneself that everything preceding remains unchanged if the underlying system \(R\), whose elements were still denoted by small Latin letters, is a \emph{field} in the general sense in which this concept is used in more recent works.\footnote{See especially H. Weber, Math. Ann. 43, p. 521; E. Steinitz, this journal 137, p. 167.} Only in what follows will special properties of the field of \emph{real} numbers be used.

If \(\alpha\) is an arbitrary number, then \(\alpha\alpha\), for which we also write \(\alpha^2\), is \(\geq 0\) and is \(=0\) only when \(\alpha=0\). The absolute value of \(\sqrt{\alpha^2}\) is called the \emph{absolute value of \(\alpha\)} and is denoted by \(|\alpha|\). The absolute value of a difference \(|\alpha-\beta|=|\beta-\alpha|\) is called the \emph{distance} or \emph{separation of the points \(\alpha,\beta\)}. --- One has \(|c\alpha|=|c|\cdot|\alpha|\).

If \(\alpha\ne0\), then \(\frac{\alpha}{|\alpha|}\) is a number of absolute value 1. We say of such numbers that they represent \emph{directions}. The direction represented by a number \(\alpha\) of absolute value 1 is called \emph{direction \(\alpha\)}. The directions \(\alpha\) and \(-\alpha\) are called \emph{opposite}. If \(\alpha\) and \(\beta\) are two distinct points, then the direction \(\frac{\beta-\alpha}{|\beta-\alpha|}\) is called the \emph{direction from \(\alpha\) to \(\beta\)}; it is opposite to the direction from \(\beta\) to \(\alpha\). If \(\Lambda\) is an \(r\)-dimensional manifold, \(r>0\), then the directions between the points of \(\Lambda\) are called the \emph{directions of \(\Lambda\)}. If \(\mathrm M\) is the module parallel to \(\Lambda\), then the directions of \(\Lambda\) are represented by the numbers of absolute value 1 contained in \(\mathrm M\). It follows at once from this that parallel linear manifolds, as such, can be characterized by the same system of directions, and that in a line only two opposite directions occur.

The line through the point \(\alpha\) with the directions \(\delta,-\delta\) \NFolio{13}{141}consists of all points \(\alpha+c\delta\). A point of the line different from \(\alpha\) lies from \(\alpha\) in the direction \(\delta\) or \(-\delta\) according as \(c\) is positive or negative. Thus the point \(\alpha\) gives occasion to divide the line into two point-sets, which will be called \emph{half-lines} or \emph{rays}. We count the point \(\alpha\) with each of these \emph{opposite rays} and call it their \emph{origin}. \emph{A ray is determined by its origin and its direction.} --- If, in a sequence of points \(\alpha_1,\alpha_2,\ldots \alpha_p\), the direction from each point \(\alpha_i\) to the next \(\alpha_{i+1}\) is the same \(\delta\), then, as follows immediately, \(\delta\) is also the direction from \(\alpha_1\) to \(\alpha_p\). Among three distinct points \(\alpha,\beta,\gamma\) of a line, one is therefore always distinguished by lying between the two others, that is, by having the directions from it to the two other points opposite. If \(\delta,-\delta\) are again the directions of the line, one has two equations
\[ \alpha=\gamma+a\delta, \qquad \beta=\gamma+b\delta, \]
from which
\[ \gamma={b\over b-a}\alpha+{a\over a-b}\beta \]
follows. Put \(\frac{b}{b-a}=a'\), \(\frac{a}{a-b}=b'\). Then \(\gamma=a'\alpha+b'\beta\) and \(a'+b'=1\). \(\gamma\) lies between \(\alpha\) and \(\beta\) when \(a\) and \(b\) have different signs, that is, when \(a'>0\), \(b'>0\). --- Among the points lying between \(\alpha\) and \(\beta\) we shall always include \(\alpha\) and \(\beta\) themselves, and, when \(\alpha=\beta\), we shall regard the point \(\alpha=\beta\) as lying between \(\alpha\) and \(\beta\). Thus in general: \emph{The points \(\gamma\) lying between \(\alpha\) and \(\beta\) are the points of the form \(\gamma=a'\alpha+b'\beta\), where \(a'+b'=1\), \(a'\geq0\), \(b'\geq0\).}

From the identity \((\alpha\pm\beta)^2=\alpha^2+\beta^2\pm2\alpha\beta\) it follows, if \(\alpha\) and \(\beta\) are directions, that
\[ (\alpha\pm\beta)^2=2(1\pm\alpha\beta); \]
and since \((\alpha\pm\beta)^2\geq0\) and is \(=0\) only when \(\alpha\pm\beta=0\), one obtains: \emph{For two directions \(\alpha,\beta\) one has \(|\alpha\beta|\leq1\); the equations \(\alpha\beta=1\), \(\alpha\beta=-1\) occur only in the cases \(\alpha=\beta\) and \(\alpha=-\beta\), respectively.} The value of \(\operatorname{arc\,cos}\alpha\beta\) taken \(\geq 0\) and \(\leq\pi\) is called the \emph{angle between the directions \(\alpha\) and \(\beta\)} \((\sphericalangle(\alpha,\beta))\). Thus
\[ \sphericalangle(\alpha,\beta)= {\pi\over2}-{\alpha\beta\over1}-{1\over2}{(\alpha\beta)^3\over3}-{1\over2}\cdot{3\over4}{(\alpha\beta)^5\over5}-\cdots . \]

\NFolio{13}{142}If \(\alpha,\beta\) are arbitrary but \(\ne0\), then \(\frac{\alpha}{|\alpha|}\), \(\frac{\beta}{|\beta|}\) are directions; hence \(\frac{\alpha}{|\alpha|}\cdot\frac{\beta}{|\beta|}\leq1\), and therefore
\[ \alpha\beta\leq|\alpha|\cdot|\beta|, \]
where equality holds only in the case \(\frac{\alpha}{|\alpha|}=\frac{\beta}{|\beta|}\). If one of the numbers \(\alpha,\beta\) is 0, then \(\alpha\beta=|\alpha|\cdot|\beta|=0\). The inequality \(\alpha\beta\leq |\alpha|\cdot|\beta|\) (and also \(|\alpha\beta|\leq |\alpha|\cdot|\beta|\)) therefore holds without restriction. From this it follows further that
\begin{align*} |\alpha+\beta| &=\sqrt{(\alpha+\beta)^2} =\sqrt{\alpha^2+\beta^2+2\alpha\beta} \leq \sqrt{|\alpha|^2+|\beta|^2+2|\alpha||\beta|} =|\alpha|+|\beta|,\\ |\alpha+\beta|&\leq |\alpha|+|\beta|, \end{align*}
where equality holds only when one of the numbers \(\alpha,\beta\) is 0, or when the directions \(\frac{\alpha}{|\alpha|}\) and \(\frac{\beta}{|\beta|}\) are equal. --- Hence for three points \(\alpha,\beta,\gamma\) one has
\[ |\alpha-\beta|+|\beta-\gamma|\geq |\alpha-\gamma|; \]
and equality here holds only when \(\beta\) lies between \(\alpha\) and \(\gamma\). Thus in a triangle the sum of two sides is greater than the third.

A system of directions will be called \emph{orthogonal} if it either consists of a single direction or if every two directions of the system include the angle \(\frac{\pi}{2}\). --- If \(\alpha_1,\ldots \alpha_r\) form a system of orthogonal directions, then from \(\alpha_i^2=1\), \(\alpha_i\alpha_k=0\) \((i\ne k)\), for arbitrary coefficients \(c\) one obtains
\[ (c_1\alpha_1+\cdots+c_r\alpha_r)^2=c_1^2+\cdots+c_r^2, \]
which shows that \emph{the elements of a system of orthogonal directions are linearly independent}. --- The units \(\varepsilon_1,\ldots \varepsilon_n\) represent a system of orthogonal directions.

Let \(\mathrm M\) be an \(r\)-dimensional module, \(r>0\). If \(\alpha\ne0\) is a number in \(\mathrm M\), then the direction \(\frac{\alpha}{|\alpha|}\) also belongs to the module \(\mathrm M\). An orthogonal system of directions contained in \(\mathrm M\) cannot contain more than \(r\) elements, since in \(\mathrm M\) there are not more than \(r\) linearly independent numbers. Conversely, if one has \(k\) orthogonal directions \(\alpha_1,\ldots \alpha_k\) in \(\mathrm M\), and if \(k<r\), one can specify in \(\mathrm M\) a number \(\beta\) not composable from \(\alpha_1,\ldots \alpha_k\). If \(c_1,\ldots c_k\) are at first chosen arbitrarily, \NFolio{13}{143}and if \(\beta'=\beta-(c_1\alpha_1+\cdots+c_k\alpha_k)\) is put, then \(\beta'\ne0\) and \(\alpha_{k+1}=\frac{\beta'}{|\beta'|}\) is a direction contained in \(\mathrm M\). But then
\[ \alpha_{k+1}\cdot\alpha_i={\beta'\alpha_i\over |\beta'|}={\beta\alpha_i-c_i\over |\beta'|}\qquad (i=1,\ldots k). \]
If one therefore chooses \(c_i=\beta\alpha_i\) \((i=1,\ldots k)\), then \(\alpha_{k+1}\alpha_i=0\), and \(\alpha_1,\ldots \alpha_k,\alpha_{k+1}\) is a system of orthogonal directions contained in \(\mathrm M\). It follows that \emph{in an \(r\)-dimensional module \(\mathrm M\) one can find \(r\) orthogonal directions}, and more precisely, \emph{that if one already has a system of \(k\) such directions, one can complete it within \(\mathrm M\) to such a system of \(r\) directions}. This system \(\alpha_1,\ldots \alpha_r\) then represents a basis of \(\mathrm M\). Since the module of all numbers is \(n\)-dimensional, in the case \(r<n\) one can further adjoin \(n-r\) directions \(\alpha_{r+1},\ldots \alpha_n\) (not occurring in \(\mathrm M\)) so that the system \(\alpha_1,\ldots \alpha_n\) is orthogonal. \(\alpha_{r+1},\ldots \alpha_n\) then form the basis of an \((n-r)\)-dimensional module \(\mathrm N\), and from \(\alpha_i\alpha_k=0\) \((i\ne k)\) it follows that the modules \(\mathrm M\) and \(\mathrm N\) are complementary to one another, that is, every direction in \(\mathrm M\) is orthogonal to every direction in \(\mathrm N\). But each of the modules \(\mathrm M,\mathrm N\) also contains all directions that are orthogonal to every direction of the other. --- Every complex number \(\gamma\) can be represented in exactly one way in the form
\[ \gamma=c_1\alpha_1+\cdots+c_n\alpha_n=(c_1\alpha_1+\cdots+c_r\alpha_r)+(c_{r+1}\alpha_{r+1}+\cdots+c_n\alpha_n), \]
hence in exactly one way in the form \(\gamma=\mu+\nu\) with \(\mu\) belonging to \(\mathrm M\) and \(\nu\) to \(\mathrm N\).

Now let \(\Lambda\) be a manifold parallel to \(\mathrm M\), and \(\Lambda^*\) a manifold parallel to \(\mathrm N\), say
\[ \Lambda=\mathrm M+\alpha, \qquad \Lambda^*=\mathrm N+\beta. \]
If one represents \(\alpha\) and \(\beta\) in the form
\[ \alpha=\mu_1+\nu_1, \qquad \beta=\mu_2+\nu_2 \]
with \(\mu_1,\mu_2\) belonging to \(\mathrm M\) and \(\nu_1,\nu_2\) to \(\mathrm N\), and puts \(\mu_2+\nu_1=\gamma\), then \(\mathrm M+\mu_1=\mathrm M=\mathrm M+\mu_2\), \(\mathrm N+\nu_2=\mathrm N=\mathrm N+\nu_1\), hence
\[ \Lambda=\mathrm M+\gamma, \qquad \Lambda^*=\mathrm N+\gamma, \]
and therefore \(\gamma\) is a common point of \(\Lambda\) and \(\Lambda^*\). If furthermore \(\lambda\) is any point of \(\Lambda\) and \(\lambda^*\) any point of \(\Lambda^*\), then \(\lambda-\gamma\) belongs to the module \(\mathrm M\), \(\lambda^*-\gamma\) to the complementary module \(\mathrm N\), and the square of the distance between the points \(\lambda,\lambda^*\) is
\[ (\lambda^*-\lambda)^2=[(\lambda^*-\gamma)-(\lambda-\gamma)]^2=(\lambda^*-\gamma)^2+(\lambda-\gamma)^2. \]
\NFolio{13}{144}In the case \(\lambda=\lambda^*\), therefore, one must have \(\lambda=\lambda^*=\gamma\), that is, \emph{\(\gamma\) is the unique common point of \(\Lambda\) and \(\Lambda^*\)}. Further, our equation shows, if \(\lambda^*\) is fixed and \(\lambda\) is allowed to vary within \(\Lambda\), that \(\gamma\) is closer to \(\lambda^*\) than every other point of \(\Lambda\). If \(\lambda^*\) is different from \(\gamma\), then the connecting line of \(\lambda^*\) and \(\gamma\) is also the unique line through \(\lambda^*\) that cuts \(\Lambda\) and is perpendicular to \(\Lambda\) (that is, to all directions of \(\Lambda\)). For if \(\xi\) is the point of intersection of such a line with \(\Lambda\), then \(\xi-\lambda^*\) must belong to \(\mathrm N\), hence \(\xi\) to \(\mathrm N+\lambda^*=\Lambda^*\), whence \(\xi=\gamma\). Thus it has been shown: \emph{If \(\Lambda\) is a linear manifold (its dimension \(r>0\) and \(<n\)), then through every point \(\lambda^*\) outside \(\Lambda\) there passes exactly one line cutting \(\Lambda\) and perpendicular to \(\Lambda\). Its point of intersection \(\gamma\) with \(\Lambda\) is the point of \(\Lambda\) nearest to \(\lambda^*\).} --- The distance \(|\lambda^*-\gamma|\) is called the \emph{distance of the point \(\lambda^*\) from the manifold \(\Lambda\)}.

If \(\Lambda\), and hence also the module \(\mathrm M\) parallel to \(\Lambda\), is a plane, then the module \(\mathrm N\) complementary to \(\mathrm M\) is a line. If \(\alpha,-\alpha\) are the directions of this line, then \(\Lambda\) is filled by all points \(\xi\) satisfying an equation of the form
\[ \alpha\xi=c. \]
Every point \(\lambda^*\) outside \(\Lambda\) lies on a definite \emph{normal} of \(\Lambda\), that is, on a ray (a half-line) that is perpendicular to \(\Lambda\) and whose origin \(\gamma\) lies in \(\Lambda\). The direction \(\frac{\lambda^*-\gamma}{|\lambda^*-\gamma|}\) of this normal is \(\alpha\) or \(-\alpha\) according as \(\alpha\cdot\frac{\lambda^*-\gamma}{|\lambda^*-\gamma|}=\frac{\alpha\lambda^*-c}{|\lambda^*-\gamma|}\) is positive or negative. (In every case \(1=\alpha^2=\frac{|\alpha\lambda^*-c|}{|\lambda^*-\gamma|}\), so \(|\alpha\lambda^*-c|\) is the distance of the point \(\lambda^*\) from the plane \(\Lambda\).) Thus the plane \(\Lambda\) determines a division of the whole point-set outside \(\Lambda\) into two regions, the \emph{two sides of \(\Lambda\)}, which are assigned to the two directions \(\alpha,-\alpha\) perpendicular to \(\Lambda\). The ``\emph{\(\alpha\)-side}'' is filled by the points \(\lambda^*\) for which \(\alpha\lambda^*>c\).

\section*{II. Limits.}

§ 6. \emph{Bounds of a Point-Set.}

If \(A\) is a set of real numbers, then \(m\) is called \NFolio{13}{145}an \emph{upper (lower) bound} of \(A\) if all numbers of \(A\) are \(\leq m\) (respectively \(\geq m\)). A set of numbers \(A\) that has an upper (lower) bound is called \emph{bounded above (below)}. The set \(A\) is \emph{absolutely bounded}, that is, the absolute values of its elements lie below a fixed magnitude, if it is bounded above and below. If \(A\) is bounded above (below), then among all upper (lower) bounds there is a least (greatest), called the \emph{upper (lower) limit}.

We introduce here some notation that we shall use in part only later. Let \(a\) be a real number, \(\alpha\) a complex number, \(B\) a real set of numbers, \(\mathrm B\) a complex set of numbers (point-set), and let \(b\) denote each number from \(B\), \(\beta\) each number from \(\mathrm B\). Then by \(aB\), respectively \(\alpha\mathrm B\), respectively \(|\mathrm B|\), we understand the system formed from the real numbers \(ab\), respectively \(\alpha\beta\), respectively \(|\beta|\); by \(a\mathrm B\), respectively \(B\alpha\), the system formed from the complex numbers \(a\beta\), respectively \(b\alpha\).

A plane \(\Lambda\) with normal directions \(\alpha,-\alpha\), filled by all points \(\xi\) satisfying the equation \(\alpha\xi=c\), will be called a \emph{bound of a point-set \(\mathrm Z\) in direction \(\alpha\)} if no point of \(\mathrm Z\) lies on the \(\alpha\)-side of \(\Lambda\), that is, if \(c\) is an upper bound of \(\alpha \mathrm Z\). The point-set \(\mathrm Z\) is called \emph{bounded in direction \(\alpha\)} if it has a bound in the direction \(\alpha\), that is, if the real number-set \(\alpha \mathrm Z\) is bounded above. If \(g\) is then the upper limit of \(\alpha \mathrm Z\), then the plane with equation \(\alpha\xi=g\) is called the \emph{limiting} or \emph{\Example{74}supporting plane of \(\mathrm Z\) in direction \(\alpha\)}. It belongs to the bounds in direction \(\alpha\) and is distinguished among them by containing either points of \(\mathrm Z\) or points of \(\mathrm Z\) coming arbitrarily near to it.

From the identically valid equations and inequalities
\[ |(c\gamma)\zeta|=|c|\cdot|\gamma\zeta|, \qquad |(\gamma_1+\gamma_2)\zeta|\leq |\gamma_1\zeta|+|\gamma_2\zeta| \]
(and from the module definition in No.~2), it follows that those complex numbers \(\gamma\) for which \(\gamma \mathrm Z\) is absolutely bounded form a module. --- Of special importance for the theory of series of complex numbers are certain point-sets that we shall call \emph{symmetrically extended}. The point-set \(\mathrm Z\) will be called symmetrically extended if, with respect to each pair of opposite directions \(\alpha,-\alpha\), it behaves in the same way in the sense that it is either bounded in both directions or unbounded in both directions. --- Let \(\mathrm Z\) be a symmetrically extended point-set, \(\gamma\ne0\). If \(\gamma \mathrm Z\) is bounded above, \NFolio{13}{146}then \(\mathrm Z\) is bounded in direction \(\frac{\gamma}{|\gamma|}\), hence also in the opposite direction. Therefore \(-\gamma \mathrm Z\) is bounded above, hence \(\gamma \mathrm Z\) is bounded below. Thus \(\gamma \mathrm Z\) is absolutely bounded. Since the complex numbers \(\gamma\) for which \(\gamma \mathrm Z\) is absolutely bounded form a module in any case, we may assert the same here for the numbers \(\gamma\) for which \(\gamma \mathrm Z\) is bounded above. This module \(\mathrm M\) then contains all directions, and only those directions, in which \(\mathrm Z\) is bounded.

Of course it may also be that \(\mathrm Z\) is bounded in no direction, or, as we shall say, is \emph{totally unbounded}. Then the module \(\mathrm M\) reduces to 0. --- If the dimension of \(\mathrm M\) is \(r\), then \(\mathrm Z\) is to be called a \emph{symmetrically extended point-set of class \((n-r)\)} (or of class \(n-r\)). The \(n\)th class then comprises the totally unbounded point-sets, the 0th class those that are bounded in all directions. The latter are nothing other than the absolutely bounded point-sets. For if \(\mathrm Z\) is absolutely bounded and \(m\) is the upper limit of \(|\mathrm Z|\), then from the general inequality (§ 5) \(\alpha\zeta\leq|\alpha||\zeta|\), where \(\alpha\) represents a direction and \(\zeta\) a number from \(\mathrm Z\), it follows that \(\alpha\zeta\leq |\zeta|\leq m\), that is, \(\mathrm Z\) is bounded in every direction. Conversely, if \(\mathrm Z\) is assumed bounded in every direction, then applying this assumption to the directions \(\varepsilon_1,\ldots \varepsilon_n\) and to the opposite directions gives that \(|\varepsilon_1\zeta|,\ldots |\varepsilon_n\zeta|\) remain below a fixed value \(m\), and from the identity
\[ \zeta=(\varepsilon_1\zeta)\varepsilon_1+\cdots+(\varepsilon_n\zeta)\varepsilon_n \]
it follows that
\[ |\zeta|\leq |(\varepsilon_1\zeta)\varepsilon_1|+\cdots+|(\varepsilon_n\zeta)\varepsilon_n|=|\varepsilon_1\zeta|+\cdots+|\varepsilon_n\zeta|\leq nm, \]
that is, \(\mathrm Z\) is absolutely bounded. --- Every linear \(r\)-dimensional manifold is, as one sees at once, a symmetrically extended point-set of class \(r\); the module denoted above by \(\mathrm M\), containing the directions in which \(\Lambda\) is bounded, is complementary to the module parallel to \(\Lambda\).

§ 7. \emph{Closed Point-Sets.}

A \emph{\Example{78}neighborhood} of a point \(\alpha\) means any set of all points whose distance from \(\alpha\) does not exceed a given \NFolio{13}{147}positive value \(m\). --- An \emph{accumulation point} of a point-set \(\mathrm Z\) means a point \(\alpha\) (whether belonging to \(\mathrm Z\) or not) such that every arbitrarily small neighborhood of \(\alpha\) contains at least one point of \(\mathrm Z\) distinct from \(\alpha\). --- A point-set \(\mathrm Z\) is called \emph{closed} (after G. Cantor) if it has no accumulation points or only such as are themselves points of \(\mathrm Z\).

We note explicitly: since here we introduce neither infinitely large (real or complex) numbers nor infinitely distant points, we also know no infinitely distant accumulation points. Thus, for example, we shall say of the set of all points with integral coordinates that it has no accumulation point, and shall accordingly regard it as closed, even though for other investigations it may be expedient to frame the definitions so that such sets are not considered closed.\footnote{Only in Section VII, where we consider the relations in projective space, will the definitions expedient for that case be introduced.}

Every linear manifold \(\Lambda\) is a closed point-set, since every point outside \(\Lambda\) has a shortest distance from \(\Lambda\) (§ 5), and therefore is not an accumulation point of \(\Lambda\). Further, if a point \(\alpha\) and a positive number \(m\) are given, then both the points \(\xi\) satisfying \(|\xi-\alpha|\leq m\) and those satisfying \(|\xi-\alpha|\geq m\) constitute a closed point-set.

If a system of finitely or infinitely many closed point-sets \(\Pi\) has at least one common point, then the intersection \(\Delta\) of the system is again a closed point-set. For an accumulation point of \(\Delta\) is also an accumulation point of each of the sets \(\Pi\), hence a point of each of these sets and therefore a point of \(\Delta\). --- To every point-set \(\mathrm Z\) there belongs a smallest closed point-set containing \(\mathrm Z\), namely the intersection of all closed point-sets containing \(\mathrm Z\). We shall indicate this point-set from now on by an added prime. \(\mathrm Z'\) must contain all points of \(\mathrm Z\) and also all accumulation points of \(\mathrm Z\). Conversely, if a point \(\alpha\) is neither a point nor an accumulation point of \(\mathrm Z\), then one can choose \(m>0\) such that for every point \(\zeta\) from \(\mathrm Z\) one has \(|\zeta-\alpha|\geq m\). All points \(\xi\) satisfying \(|\xi-\alpha|\geq m\) then form a closed point-set containing \(\mathrm Z\) but not the point \(\alpha\). Thus \(\alpha\) cannot belong to the \NFolio{13}{148}intersection \(\mathrm Z'\) of all closed point-sets containing \(\mathrm Z\). Therefore \(\mathrm Z'\) consists of all points and accumulation points of \(\mathrm Z\).

§ 8. \emph{Convergence.}

Let there be a sequence of complex numbers
\[ \gamma_0,\gamma_1,\ldots \gamma_p,\ldots. \]
--- From \(|\gamma(\xi_1+\xi_2)|\leq |\gamma\xi_1|+|\gamma\xi_2|\) and \(|\gamma(c\xi)|=|c|\cdot|\gamma\xi|\) it follows that those numbers for which the real sequence
\[ \gamma_0\xi,\gamma_1\xi,\ldots \gamma_p\xi,\ldots \]
has limit 0 form a module. Therefore, if for \(n\) linearly independent values \(\xi\) one has \(\lim_{p=\infty}\gamma_p\xi=0\), this equation holds for every \(\xi\). In this case one writes \(\lim_{p=\infty}\gamma_p=0\). Thus the equation \(\lim_{p=\infty}\gamma_p=0\) says that the \(n\) coordinate sequences \(\gamma_0\varepsilon_i,\gamma_1\varepsilon_i,\ldots\) \((i=1,\ldots n)\) have limit 0. From
\[|\gamma_p\varepsilon_i|\leq |\gamma_p|\leq |\gamma_p\varepsilon_1|+\cdots+|\gamma_p\varepsilon_n| \qquad (i=1,\ldots n;\ p=0,1,\ldots) \tag{1.}\]
it follows further that the equation \(\lim_{p=\infty}\gamma_p=0\) is equivalent to \(\lim_{p=\infty}|\gamma_p|=0\).

The statement \(\lim_{p=\infty}\gamma_p=\gamma\) is declared to mean the same as \(\lim_{p=\infty}(\gamma_p-\gamma)=0\). It is also equivalent to saying that the coordinate sequences \(\gamma_0\varepsilon_i,\gamma_1\varepsilon_i,\ldots\) \((i=1,\ldots n)\) have the coordinates of \(\gamma\) as limits, or that for every \(\xi\) one has \(\lim_{p=\infty}\gamma_p\xi=\gamma\xi\).

If two complex number sequences \(\alpha_0,\alpha_1,\ldots\); \(\beta_0,\beta_1,\ldots\) and a real sequence \(c_0,c_1, \ldots\) are given and have limits, then the known theorems on real number sequences immediately give
\[ \lim_{p=\infty}(\alpha_p\pm\beta_p)=\lim_{p=\infty}\alpha_p\pm\lim_{p=\infty}\beta_p, \qquad \lim_{p=\infty}(c_p\alpha_p)=\lim_{p=\infty}c\Sic{13-3}\cdot\lim_{p=\infty}\alpha_p, \]
\[ \lim_{p=\infty}(\alpha_p\beta_p)=\lim_{p=\infty}\alpha_p\cdot\lim_{p=\infty}\beta_p \]
and, for every linear function \(\varphi(\xi)\),
\[ \lim_{p=\infty}\varphi(\alpha_p)=\varphi\!\bigl(\lim_{p=\infty}\alpha_p\bigr). \]

Let \(\gamma_0,\gamma_1,\ldots\) be any sequence of complex numbers. If the real sequence \(\gamma_0\xi,\gamma_1\xi,\ldots\) has limits for \(\xi=\xi_1\) and \(\xi=\xi_2\), then from \(\lim_{p=\infty}\gamma_p(\xi_1+\xi_2)=\lim_{p=\infty}\gamma_p\xi_1+\lim_{p=\infty}\gamma_p\xi_2\) and \(\lim_{p=\infty}\gamma_p(c\xi_1)=c\lim_{p=\infty}\gamma_p\xi_1\) one obtains: the numbers \(\xi\) for which the sequence \(\gamma_0\xi,\gamma_1\xi,\ldots\) has a limit fill a \NFolio{13}{149}module \(\mathrm M\). If \(r\) is the rank of \(\mathrm M\), then there is a definite \((n-r)\)-dimensional manifold \(\Lambda\) having the property that, for every number \(\gamma\) from \(\Lambda\) and every number \(\xi\) from \(\mathrm M\), the equation \(\lim_{p=\infty}\gamma_p\xi=\gamma\xi\) holds. For if \(r=0\), then \(\xi\) can only have the value 0, and the equation \(\lim_{p=\infty}\gamma_p\xi=\gamma\xi\) holds for every value of \(\gamma\). If \(r>0\), \(\alpha_1,\ldots \alpha_r\) is a basis of \(\mathrm M\), and \(\lim_{p=\infty}\gamma_p\alpha_i=c_i\) \((i=1,\ldots r)\) is put, then the equation \(\lim_{p=\infty}\gamma_p\xi=\gamma\xi\) requires that \(\gamma\) satisfy the \(r\) equations \(\gamma\alpha_i=c_i\) \((i=1,\ldots r)\). But these equations define an \((n-r)\)-dimensional manifold \(\Lambda\). Conversely, if \(\gamma\) is any element of this manifold and \(\xi\) a number from \(\mathrm M\), then \(\xi\) has the form \(\xi=a_1\alpha_1+\cdots+a_r\alpha_r\), and
\begin{align*} \lim_{p=\infty}\gamma_p\xi &=\lim_{p=\infty}a_1\gamma_p\alpha_1+ \cdots+\lim_{p=\infty}a_r\gamma_p\alpha_r =a_1\lim_{p=\infty}(\gamma_p\alpha_1)+\cdots+a_r\lim_{p=\infty}(\gamma_p\alpha_r)\\ &=a_1c_1+\cdots+a_rc_r=a_1\gamma\alpha_1+ \cdots+a_r\gamma\alpha_r=\gamma\xi. \end{align*}

If \(\gamma_0+\gamma_1+\cdots+\gamma_p=\sigma_p\) is put \((p=0,1,\ldots)\), then the series
\[ \gamma_0+\gamma_1+\cdots+\gamma_p+\cdots \]
is called convergent if the sequence \(\sigma_0,\sigma_1,\ldots \sigma_p, \ldots\) has a limit \(\sigma\); \(\sigma\) is called the sum of the series. The requirement that the complex series converge is equivalent to the requirement that the real series \(\gamma_0\xi+\gamma_1\xi+ \cdots\) converge for every \(\xi\), or that the \(n\) coordinate series \(\gamma_0\varepsilon_i+\gamma_1\varepsilon_i+ \cdots\) \((i=1,\ldots n)\) converge. The sums of these series are then the coordinates \(\sigma\varepsilon_i\) of the sum \(\sigma\) of the complex series. --- In every case the numbers \(\xi\) for which the series \(\gamma_0\xi+\gamma_1\xi+ \cdots\) converges form a module \(\mathrm M\), and for every number \(\xi\) of this module one has \(\gamma_0\xi+\gamma_1\xi+ \cdots=\sigma\xi\), where \(\sigma\) is freely choosable within a definite linear manifold \(\Lambda\) whose dimension is \(n-r\), if \(r\) denotes the dimension of \(\mathrm M\).

For the complex series \(\gamma_0+\gamma_1+\cdots\) to converge unconditionally, that is, under every ordering of its terms, it is necessary and sufficient that the \(n\) coordinate series converge unconditionally, hence absolutely. The series then has the same sum under every ordering of its terms. From inequalities (1.) it follows that the convergence of \(|\gamma_0|+|\gamma_1|+ \cdots\), hence absolute convergence, may also be stated as the necessary and sufficient condition for unconditional convergence of the series.

\section*{III. Convex Point-Sets.}

\NFolio{13}{150}§ 9. A point-set \(\mathrm Z\) is to be called \emph{convex} if it satisfies the requirement: if \(\alpha\) and \(\beta\) are points of \(\mathrm Z\), then every point between \(\alpha\) and \(\beta\) also belongs to the set \(\mathrm Z\).

Here \(\alpha\) and \(\beta\) need not be distinct. Accordingly, we also regard a single point as a convex point-set.

1. \emph{The intersection \(\Delta\) of a system of finitely or infinitely many convex point-sets \(\Pi\)} (having at least one common point) \emph{is a convex point-set.}

For if \(\alpha\) and \(\beta\) belong to \(\Delta\), then they also belong to every set \(\Pi\). Hence every point between \(\alpha\) and \(\beta\) is also a point of every set \(\Pi\), and therefore a point of \(\Delta\). --- Every point-set is contained in a convex point-set, namely in the system \(\mathrm P\) of all points. From 1. one immediately obtains:

2. \emph{For every point-set \(\mathrm Z\) there is a smallest convex point-set containing \(\mathrm Z\), namely the intersection of all convex point-sets containing \(\mathrm Z\).}

We shall denote this point-set from now on by a superposed bar, in the present case by \(\overline{\mathrm Z}\).

3. \emph{If the point-set \(\mathrm Z\) is convex, then \(\mathrm Z'\)} (the smallest closed point-set containing \(\mathrm Z\), § 7) \emph{is also convex.}

Let \(\alpha\) and \(\beta\) be points of \(\mathrm Z'\), and \(\gamma\) a point between \(\alpha\) and \(\beta\). \(\alpha\) and \(\beta\) are points or accumulation points of \(\mathrm Z\). Hence, if an arbitrarily small positive number \(d\) is given, there are in \(\mathrm Z\) two points \(\alpha_1,\beta_1\) (which may possibly coincide with \(\alpha,\beta\)) for which
\[|\alpha_1-\alpha|<d, \qquad |\beta_1-\beta|<d \tag{1.}\]
holds. Since \(\gamma\) lies between \(\alpha\) and \(\beta\), one has an equation
\[\gamma=c\alpha+(1-c)\beta. \qquad (0\leq c\leq1) \tag{2.}\]
By the convexity of \(\mathrm Z\), the point between \(\alpha_1\) and \(\beta_1\)
\[\gamma_1=c\alpha_1+(1-c)\beta_1 \tag{3.}\]
then belongs to \(\mathrm Z\). From (1.), (2.), (3.) it follows that
\[ |\gamma_1-\gamma|=|c(\alpha_1-\alpha)+(1-c)(\beta_1-\beta)| \leq c|\alpha_1-\alpha|+(1-c)|\beta_1-\beta|\leq cd+(1-c)d=d. \]
This shows that in every neighborhood of \(\gamma\) there is a point \(\gamma_1\) of \(\mathrm Z\), so \NFolio{13}{151}that \(\gamma\) must be a point or accumulation point of \(\mathrm Z\), hence a point of \(\mathrm Z'\). Thus \(\mathrm Z'\) is convex.

Let \(\mathrm Z\) be an arbitrary point-set. If a point-set \(\Pi\) containing \(\mathrm Z\) is to be convex and closed, then it must contain \(\overline{\mathrm Z}\) and therefore also the smallest closed point-set containing \(\overline{\mathrm Z}\), namely \((\overline{\mathrm Z})'\), which we denote briefly by \(\overline{\mathrm Z}'\). But since, by 3., \(\overline{\mathrm Z}'\) is also convex, it follows that:

4. \emph{\(\overline{\mathrm Z}'=(\overline{\mathrm Z})'\) is the smallest of all point-sets containing \(\mathrm Z\) that are both convex and closed} (the intersection of all of them).

The linear manifolds are examples of convex, closed point-sets. If, further, \(\alpha\) denotes a direction, then the system \(\mathrm A\) of all points \(\xi\) satisfying \(\alpha\xi\leq c\), that is, the ``\Example{35}half-space'' comprising all points \(\xi\) of the plane \(\alpha\xi=c\) and all points lying on the \((-\alpha)\)-side of this plane, is convex and closed. For if \(\xi_1,\xi_2\) are points of \(\mathrm A\), and \(\xi\) is a point between \(\xi_1\) and \(\xi_2\), then
\[ \alpha\xi_1\leq c, \quad \alpha\xi_2\leq c, \quad \xi=a\xi_1+(1-a)\xi_2, \qquad (0\leq a\leq1), \]
hence
\[ \alpha\xi=a\alpha\xi_1+(1-a)\alpha\xi_2\leq ac+(1-a)c=c. \]
Thus \(\xi\) belongs to \(\mathrm A\), and \(\mathrm A\) is convex. If \(\beta\) is a point not belonging to \(\mathrm A\), \(\alpha\beta=c_1\), then \(c_1>c\), and for every point \(\xi\) from \(\mathrm A\)
\[ |\beta-\xi|=|\alpha|\,|\beta-\xi|\geq \alpha(\beta-\xi)=\alpha\beta-\alpha\xi\geq c_1-c. \]
Therefore \(\beta\) is not an accumulation point of \(\mathrm A\). Thus \(\mathrm A\) is closed.

Let \(\mathrm Z\) be a convex point-set that does not comprise all points of the space. If \(\alpha\) is a point not belonging to \(\mathrm Z\) and \(a>0\), \(b>0\), then \(\alpha\) lies between \(\alpha+a\varepsilon_1\) and \(\alpha-b\varepsilon_1\), and therefore these two points cannot both belong to the set \(\mathrm Z\). Hence from the two numbers \(\varepsilon_1,-\varepsilon_1\) one can choose one --- we call it \(\varepsilon_1'\) --- such that the system of points \(\alpha+c_1\varepsilon_1'\) \((c_1>0)\) contains no point of \(\mathrm A\).\Sic{13-4} --- Let \(k\) now be one of the numbers \(1,2,\ldots n\). Suppose that it is possible to choose from each of the \(k\) pairs \(\varepsilon_1,-\varepsilon_1; \ldots; \varepsilon_k,-\varepsilon_k\) a number \(\varepsilon_1',\ldots \varepsilon_k'\) such that the set \(\Delta_k\) of all points
\[ \alpha+c_1\varepsilon_1'+\cdots+c_k\varepsilon_k' \qquad (c_1>0,\ldots c_k>0) \]
has no point in common with \(\mathrm Z\) --- an assumption that, as we saw, is certainly \NFolio{13}{152}fulfilled for \(k=1\). If \(k<n\) and one considers two points
\[ \gamma=\alpha+c_1\varepsilon_1'+\cdots+c_k\varepsilon_k'+a\varepsilon_{k+1}, \]
\[ \delta=\alpha+d_1\varepsilon_1'+\cdots+d_k\varepsilon_k'-b\varepsilon_{k+1}, \]
where \(a,b\) and all coefficients \(c_i,d_i\) are positive, then the point lying between \(\gamma\) and \(\delta\),
\[ {b\over a+b}\gamma+{a\over a+b}\delta =\alpha+{bc_1+ad_1\over a+b}\varepsilon_1'+\cdots+{bc_k+ad_k\over a+b}\varepsilon_k', \]
belongs to the set \(\Delta_k\), hence not to the set \(\mathrm Z\), and therefore at least one of the points \(\gamma,\delta\) must lie outside \(\mathrm Z\). Thus one can choose the number \(\varepsilon_{k+1}'\) from the two numbers \(\varepsilon_{k+1},-\varepsilon_{k+1}\) so that the system \(\Delta_{k+1}\) of all points
\[ \alpha+c_1\varepsilon_1'+\cdots+c_{k+1}\varepsilon_{k+1}' \qquad (c_1>0,\ldots c_{k+1}>0) \]
contains no point of \(\mathrm Z\). This inference from \(k\) to \(k+1\) shows that systems satisfying the assumptions made about \(\Delta_k\) exist for each of the values \(k=1,\ldots n\). --- Now consider a system \(\Delta_n\) and any fixed point
\[ \omega=\alpha+c_1\varepsilon_1'+\cdots+c_n\varepsilon_n' \qquad (c_1>0,\ldots c_n>0) \]
from \(\Delta_n\). Let \(c_p\) be the least of the coefficients \(c_1,\ldots c_n\). Since \(\varepsilon_1',\ldots \varepsilon_n'\) are linearly independent, every point \(\zeta\) from \(\mathrm Z\) has a representation
\[ \zeta=\alpha+a_1\varepsilon_1'+\cdots+a_n\varepsilon_n', \]
where not all coefficients \(a\) can be positive. Say \(a_i\leq0\). Then
\[ |\zeta-\omega|\geq c_i-a_i\geq c_i\geq c_p. \]
This inequality shows that no point of \(\Delta_n\) is an accumulation point of \(\mathrm Z\). Thus \(\Delta_n\) also has no point in common with \(\mathrm Z'\). --- The sole purpose of these considerations was to prove the theorem:

5. \emph{If a convex point-set \(\mathrm Z\) does not contain all points, then \(\mathrm Z'\) also does not contain all points.}

§ 10. \emph{Analytic Representation of the Smallest Convex Point-Set Containing a Point-Set \(\mathrm Z\).} --- Suppose that the non-zero number \(\gamma\) can be composed from the numbers \(\alpha_1,\ldots \alpha_p\) by means of positive coefficients; that is, suppose that there is an equation
\[\gamma=a_1\alpha_1+ \cdots+a_p\alpha_p. \qquad (a_1>0,\ldots a_p>0) \tag{4.}\]
If the numbers \(\alpha\) are not linearly independent, that is, if they belong to a module of fewer than \(p\) dimensions, one has a relation
\[0=b_1\alpha_1+\cdots+b_p\alpha_p, \tag{5.}\]
\NFolio{13}{153}in which not all coefficients \(b\) vanish. If \(c'\) is then the greatest of the values \(\frac{|b_1|}{a_1},\ldots \frac{|b_p|}{a_p}\), and for instance \(\frac{|b_i|}{a_i}=c'\), put \(c=c'\) or \(c=-c'\) according as \(b_i\) is positive or negative. Then
\[ \left|{b_k\over c}\right|={|b_k|\over c'}=a_k {|b_k|\over a_k}\cdot {1\over c'}\leq a_k, \quad a_k-{b_k\over c}\geq0, \qquad (k=1,\ldots p) \]
\[ a_i-{b_i\over c}=a_i-{|b_i|\over c'}=0, \]
and therefore in the relation following from (4.) and (5.)
\[\gamma=\left(a_1-{b_1\over c}\right)\alpha_1+ \cdots+ \left(a_p-{b_p\over c}\right)\alpha_p \tag{6.}\]
no coefficient is negative, at least one is 0 and, since \(\gamma\ne0\), at least one is positive. If one omits from (6.) the terms with vanishing coefficients, one obtains a representation of \(\gamma\) of the same kind as under (4.), except that not all the numbers \(\alpha\) occur. Since such a reduction is possible as long as the remaining numbers \(\alpha\) are linearly dependent, it follows that:

1. \emph{If the non-zero number \(\gamma\) is composable from the numbers \(\alpha_1,\ldots \alpha_p\) by means of positive coefficients, then from the numbers \(\alpha_1,\ldots \alpha_p\) one can choose \(n\) or fewer than \(n\) (if these numbers belong to a module of dimension \(r\), \(r\) or fewer than \(r\)) such that \(\gamma\) is also composable from these by means of positive coefficients.}

If the \(p+1\) points \(\alpha_0,\ldots \alpha_p\) belong to an \(r\)-dimensional manifold \(\Lambda\), then the differences \(\alpha_1-\alpha_0,\ldots \alpha_p-\alpha_0\) belong to the module parallel to \(\Lambda\). If \(p>r\), these differences are linearly dependent, and one has a relation
\[ b_1(\alpha_1-\alpha_0)+ \cdots+b_p(\alpha_p-\alpha_0)=0 \]
or
\[b_0\alpha_0+\cdots+b_p\alpha_p=0, \tag{7.}\]
where
\[b_0+\cdots+b_p=0 \tag{8.}\]
and not all coefficients \(b\) vanish. Now if \(\gamma\) (\(\gamma=0\) not excluded) is representable in the form
\[\gamma=a_0\alpha_0+ \cdots+a_p\alpha_p \tag{9.}\]
so that the coefficients \(a\) are positive and their sum
\[a_0+ \cdots+a_p=1 \tag{10.}\]
is 1, then it follows that
\[\gamma=\left(a_0-{b_0\over c}\right)\alpha_0+ \cdots+ \left(a_p-{b_p\over c}\right)\alpha_p \tag{11.}\]
\NFolio{13}{154}for arbitrary \(c\ne0\), and by (8.), (10.) the sum of the coefficients on the right-hand side of (11.) is equal to 1. Again choose \(c\) so that \(|c|\) is the greatest among the numbers \(\frac{|b_0|}{a_0},\ldots \frac{|b_p|}{a_p}\) and the sign of \(c\) agrees with the sign of one of the numbers \(b_i\) for which \(\frac{|b_i|}{a_i}=|c|\). Then in (11.) no coefficient is negative, but at least one is 0 and at least one is positive. By omitting from (11.) the terms with vanishing coefficients and, if more than \(r+1\) remain, repeating the procedure, one obtains the theorem:

2. \emph{If \(\gamma\) can be composed from \(\alpha_0,\ldots \alpha_p\) by means of positive coefficients whose sum is 1, then among the points \(\alpha\) one can choose \(n+1\) or fewer than \(n+1\) (if the points \(\alpha\) belong to an \(r\)-dimensional manifold, \(r+1\) or fewer than \(r+1\)) such that \(\gamma\) can already be composed from these by means of positive coefficients whose sum is 1.}

3. \emph{The smallest convex point-set containing the points \(\alpha_0,\ldots \alpha_p\) consists of all points \(\gamma\) of the form}
\[\gamma=a_0\alpha_0+ \cdots+a_p\alpha_p \qquad (a_0\geq0,\ldots a_p\geq0; a_0+ \cdots+a_p=1). \tag{12.}\]
\emph{Proof.} Let \(\mathrm A\) denote the system of the \(p+1\) points \(\alpha_0,\ldots \alpha_p\), and \(\mathrm B\) the system of all points \(\gamma\) of the form (12.). The task is to prove the equation \(\overline{\mathrm A}=\mathrm B\). --- First let
\[ \gamma=a_0\alpha_0+ \cdots+a_p\alpha_p \quad (a_0\geq0,\ldots a_p\geq0; a_0+ \cdots+a_p=1), \]
\[ \gamma'=a'_0\alpha_0+ \cdots+a'_p\alpha_p \quad (a'_0\geq0,\ldots a'_p\geq0; a'_0+ \cdots+a'_p=1) \]
be any two points of \(\mathrm B\), and let \(\delta\) be a point between \(\gamma\) and \(\gamma'\). Then
\[ \delta=c\gamma+c'\gamma' \qquad (c\geq0, c'\geq0; c+c'=1), \]
or, putting \(ca_i+c'a_i'=d_i\) \((i=0,\ldots p)\),
\[ \delta=d_0\alpha_0+ \cdots+d_p\alpha_p \quad (d_0\geq0,\ldots d_p\geq0; d_0+ \cdots+d_p=1); \]
thus \(\delta\) is a point of \(\mathrm B\), and \(\mathrm B\) is therefore a convex point-set. Taking in (12.) one coefficient equal to 1 and the others equal to 0, one sees that \(\mathrm B\) contains the system \(\mathrm A\), and hence also \(\overline{\mathrm A}\). --- Conversely, if one represents any element \(\gamma\) of \(\mathrm B\) in the form (12.) and omits the terms with vanishing coefficients, one has an equation
\[ \gamma=b_0\beta_0+ \cdots+b_k\beta_k \qquad (b_0>0,\ldots b_k>0, b_0+ \cdots+b_k=1), \]
\NFolio{13}{155}where all the points \(\beta\) are contained in \(\mathrm A\), hence also in \(\overline{\mathrm A}\). Put
\[ b_0+ \cdots+b_i=s_i, \qquad {b_0\beta_0+ \cdots+b_i\beta_i\over b_0+ \cdots+b_i}=\gamma_i, \qquad (i=0,\ldots k). \]
Then for \(i=0,\ldots k-1\), \(0<s_i<1\), \(s_k=1\), \(\gamma_0=\beta_0\), \(\gamma_k=\gamma\):
\[ \gamma_{i+1}={s_i\over s_{i+1}}\gamma_i+{b_{i+1}\over s_{i+1}}\beta_{i+1}, \qquad (i=0,\ldots k-1), \]
so that \(\gamma_{i+1}\) lies between \(\gamma_i\) and \(\beta_{i+1}\). From this one concludes successively that the points \(\gamma_1,\ldots \gamma_k=\gamma\) must belong to \(\overline{\mathrm A}\). Thus every point \(\gamma\) from \(\mathrm B\) is also contained in \(\overline{\mathrm A}\), and it follows that \(\mathrm B=\overline{\mathrm A}\).

A convex point-set \(\mathrm Z\) is called \emph{\(r\)-dimensional} if the smallest linear manifold \(\mathit{Ln.} \mathrm Z\) in which \(\mathrm Z\) is contained has dimension \(r\).

Now let \(\mathrm Z\) be any finite or infinite point-set, let \(r\) be the dimension of \(\overline{\mathrm Z}\), and let \(\mathrm A\) denote any subsystem of \(\mathrm Z\) containing not more than \(r+1\) points. Let \(\Gamma\) be the system of all those points that occur in at least one of the smallest convex point-sets \(\overline{\mathrm A}\) belonging to the systems \(\mathrm A\). Then \(\mathrm Z\) is contained in \(\Gamma\), and \(\Gamma\) in \(\overline{\mathrm Z}\). --- If \(\gamma_1,\gamma_2\) are two points of \(\Gamma\), then among the systems \(\mathrm A\) there are two, \(\mathrm A_1,\mathrm A_2\), such that \(\gamma_1\) occurs in \(\overline{\mathrm A}_1\) and \(\gamma_2\) in \(\overline{\mathrm A}_2\). The system \(\mathrm B\) of all points belonging to \(\mathrm A_1\) or \(\mathrm A_2\) comprises finitely many, namely at most \(2r+2\), points. The convex system \(\overline{\mathrm B}\) contains \(\gamma_1\) and \(\gamma_2\), hence also every point \(\gamma\) lying between \(\gamma_1\) and \(\gamma_2\). Every such point \(\gamma\) is, by applying theorems 3 and 2, composable from \(r+1\) or fewer than \(r+1\) points of the system \(\mathrm B\) by means of positive coefficients whose sum is 1. Since \(\mathrm B\) is a subsystem of \(\mathrm Z\), every system consisting of \(r+1\) or fewer points of \(\mathrm B\) represents a system \(\mathrm A\), and therefore \(\gamma\) is a point of a system \(\overline{\mathrm A}\) and hence belongs to \(\Gamma\). It follows that \(\Gamma\) is convex; and since \(\mathrm Z\) is contained in \(\Gamma\), \(\overline{\mathrm Z}\) must also be contained in \(\Gamma\). Hence \(\Gamma=\overline{\mathrm Z}\), and we obtain the theorem:

4. \emph{If \(\mathrm Z\) is an arbitrary finite or infinite point-set and \(r\) is the dimension of \(\overline{\mathrm Z}\), then for every point \(\zeta\) from \(\overline{\mathrm Z}\) one can determine a subset \(\mathrm A\) of \(\mathrm Z\) consisting of not more than \(r+1\) points (in every case, therefore, of not more than \(n+1\) points) such that \(\zeta\) is contained in \(\overline{\mathrm A}\).}

\NFolio{13}{156}§ 11. \emph{The smallest convex and closed point-set containing a point-set \(\mathrm Z\), \(\overline{\mathrm Z}'\).}

In what follows we shall use a theorem from the elements of the theory of real functions of \(n\) real variables: \emph{If \(\mathrm Z\) is a closed point-set and \(\gamma\) a point not belonging to \(\mathrm Z\), then there is at least one point \(\zeta\) in \(\mathrm Z\) for which the distance \(|\zeta-\gamma|\) is a minimum.} --- If \(\mathrm Z\) is also convex, we may add that there can be \emph{only one} such point. For if for two distinct points \(\zeta_1,\zeta_2\) of \(\mathrm Z\) one had
\[ |\zeta_1-\gamma|=|\zeta_2-\gamma|=d, \]
then \(\zeta_1\) and \(\zeta_2\) cannot lie from \(\gamma\) in the same direction, and
\[ d={d\over2}+{d\over2}=\left|{\zeta_1-\gamma\over2}\right|+ \left|{\zeta_2-\gamma\over2}\right|> \left|{\zeta_1-\gamma\over2}+{\zeta_2-\gamma\over2}\right| =\left|{\zeta_1+\zeta_2\over2}-\gamma\right|; \]
that is, the point \(\tfrac12(\zeta_1+\zeta_2)\), lying between \(\zeta_1\) and \(\zeta_2\) and therefore belonging to \(\mathrm Z\), is nearer to \(\gamma\) than are the points \(\zeta_1,\zeta_2\).

Let \(\mathrm Z\) be a convex, closed set which does not comprise all points, let \(\gamma\) be a point not belonging to \(\mathrm Z\), let \(\beta\) be the point of \(\mathrm Z\) nearest to \(\gamma\), let \(d\) be the distance between \(\beta\) and \(\gamma\), let \(\alpha\) be the direction from \(\beta\) to \(\gamma\), and put \(\alpha\beta=c\). Then
\[\gamma=\beta+d\alpha,\qquad \alpha\beta=c, \qquad \alpha\gamma=c+d,\qquad d>0. \tag{13.}\]
The points \(\xi\) which satisfy the inequality
\[\alpha\xi\leq c \tag{14.}\]
fill a half-space, namely the plane \(\Lambda\) with equation \(\alpha\xi=c\) together with all points lying on the \((-\alpha)\)-side of this plane. The point \(\beta\) lies in \(\Lambda\), and \(\gamma\) lies on the \(\alpha\)-side of \(\Lambda\). If \(\zeta\) is an arbitrary point of \(\mathrm Z\) and \(p\) an arbitrary positive number \(<1\), then the point
\[\eta=p\zeta+(1-p)\beta=\beta-p(\beta-\zeta) \tag{15.}\]
lying between \(\beta\) and \(\zeta\) also belongs to \(\mathrm Z\), and from (13.) and (15.), in view of the minimal property of \(d\), one obtains
\[ \begin{split} d^2\leq(\gamma-\eta)^2 &= (d\alpha+p(\beta-\zeta))^2 \\ &= d^2+p(2d\alpha(\beta-\zeta)+p(\beta-\zeta)^2) \\ &= d^2+p(2d(c-\alpha\zeta)+p(\beta-\zeta)^2), \end{split} \]
hence
\[ 2d(c-\alpha\zeta)+p(\beta-\zeta)^2\geq0. \]
Since the positive number \(p\) may be taken arbitrarily small, this is possible only if \(c-\alpha\zeta\geq0\), that is, if \(\xi=\zeta\) \NFolio{13}{157}satisfies (14.). Thus \(\mathrm Z\) lies wholly in the half-space defined by (14.), and \(\Lambda\) is a supporting plane of \(\mathrm Z\) in the direction \(\alpha\). Since \(\gamma\) does not belong to the half-space in question, we have the theorem:

1. \emph{If \(\mathrm Z\) is a convex closed point-set and \(\gamma\) is a point not belonging to \(\mathrm Z\), then there is a half-space which contains the point-set \(\mathrm Z\) but not the point \(\gamma\).}

Let \(\mathrm Z\) now denote an arbitrary point-set. If \(\mathrm Z\), and therefore also \(\overline{\mathrm Z}'\), is totally unbounded and hence is contained in no half-space, then by theorem 1 the set \(\overline{\mathrm Z}'\) must comprise all points of the space. By § 9, theorem 5, the same is then already true of \(\overline{\mathrm Z}\). --- If, on the other hand, \(\mathrm Z\) is not totally unbounded, there are half-spaces containing \(\mathrm Z\). Every such half-space, being convex and closed, must also contain \(\overline{\mathrm Z}'\). Conversely, if \(\xi\) is a point common to all these half-spaces, then \(\xi\) must also belong to \(\overline{\mathrm Z}'\), since otherwise theorem 1 would give a half-space containing \(\overline{\mathrm Z}'\) but not \(\xi\). Thus the two following theorems result:

2. \emph{If \(\mathrm Z\) is a totally unbounded point-set, then \(\overline{\mathrm Z}'\), and therefore also \(\overline{\mathrm Z}\), comprises all points of the space,}

and

3. \emph{If the point-set \(\mathrm Z\) is not totally unbounded, then \(\overline{\mathrm Z}'\) is the intersection of all half-spaces containing \(\mathrm Z\).}

Remark: If bounds and supporting planes are regarded as ``oriented'' planes, whose normals have been given a definite sense of direction, then the last result may be expressed as follows: \(\overline{\mathrm Z}'\) \emph{is the largest point-set which has the same bounds (or supporting planes) as \(\mathrm Z\).}

\section*{IV. Convergent series.}

§ 12. \emph{Preliminary remarks.} --- If, for an infinite sequence of real or complex numbers, one abstracts from the order of the elements, there remains a countable set of numbers, which can be arranged into a sequence in infinitely many other ways. It must of course not be overlooked that the countable set of which we speak here is not yet determined when it is known, for each number, whether or not it is represented in the set; it must also be known how often this is the case. In investigations concerning \NFolio{13}{158}sequences one must distinguish between properties which depend on the order of the elements and properties which are independent of the order and therefore belong to the countable set itself. For properties of the second category one may demand that they be introduced, or proved, from the outset in such a form that their independence of the order is immediately evident.

In the definition of the limit of a sequence of numbers, reference is usually made to the order. However, to say that the sequence has a limit means nothing other than that there exists a number, precisely this limit, from which at most finitely many terms of the sequence differ (in absolute value) by more than a given positive quantity \(p\), no matter how small \(p\) is taken. Thus it is clear that this is a property of the sequence which is invariant under every rearrangement. Accordingly, Heine's designations \emph{fundamental} for sequences with a limit and \emph{elementary} especially for sequences with limit 0 can be transferred to the countable systems constituted by the terms of the sequence.

In the general definition of the convergence (or of the sum) of an infinite series
\[\gamma_0+\gamma_1+\cdots+\gamma_p+\cdots \tag{1.}\]
reference to the order of the terms cannot be avoided, as will become clear afterwards from the proof of the occurrence of conditional convergence. If \(\Gamma\) denotes the system of the terms of the series (1.), and \(\Sigma\) the system of the numbers
\[ \sigma_p=\gamma_0+\gamma_1+\cdots+\gamma_p\qquad (p=0,1,\ldots), \]
then for the question whether the series (1.) converges, that is, whether the sequence \(\sigma_0,\sigma_1,\ldots \sigma_p, \ldots\) has a limit, the system \(\Sigma\) as such is decisive, i.e. the order of its elements is immaterial; but the system \(\Sigma\) itself is determined by the order of the elements of \(\Gamma\). We are led to a system independent of this order if we simultaneously consider the elements of all the different systems \(\Sigma\) which correspond to the different arrangements of \(\Gamma\) as an infinite series. All these elements have in common that they are sums \NFolio{13}{159}of finitely many elements of \(\Gamma\). Such a sum, that is, the sum of any finite subsystem of \(\Gamma\), will be called a \emph{partial sum} of \(\Gamma\), and the system of all partial sums of \(\Gamma\) will be denoted by \(\Gamma_*\). Here we count the empty system among the finite subsystems and accordingly always count the number 0 among the partial sums. We shall use these designations also when \(\Gamma\) itself is finite; if in this case \(k\) is the number of elements of \(\Gamma\), then \(\Gamma_*\) consists of \(2^k\) elements, which of course need not be numerically distinct.

The system \(\Gamma_*\) of the partial sums of a countable system \(\Gamma\) plays an essential role in the following investigations, which concern the totality of all series into which the system \(\Gamma\) can be arranged. The most important notions occurring here are (unconditional and conditional) \emph{summability} and the \emph{range of sums}. We call a countable set of numbers \emph{summable} if at least one of the series into which it can be arranged converges. We call a summable set of numbers \emph{unconditionally} or \emph{conditionally summable} according as all, or not all, series formed from it converge. We call the \emph{range of sums} of a summable set of numbers the totality of all numbers which can be represented as the sum of a series formed from (all) the numbers of the given set.

§ 13. \emph{Unconditional summability.}

Let \(C\) be a countable system of real, non-negative numbers,
\[c_0+c_1+\cdots+c_p+\cdots \tag{2.}\]
let this be a series formed from all elements of \(C\), and put
\[c_0+c_1+\cdots+c_p=s_p. \tag{3.}\]
Then the sums \(s_p\) are elements of the system \(C_*\) of partial sums. Moreover, if \(t\) is any partial sum, the elements of \(C\) occurring in it have definite indices in the series (2.), one of which, since there are only finitely many, is largest. If \(k\) is this largest index, then \(s_k\) contains all summands of \(t\), and \(s_k\geq t\). It follows that the system \(C_*\) of all partial sums and the system of partial sums \(s_p\) are either both unbounded above or have the same upper limit. In the \NFolio{13}{160}first case no \(\lim_{p=\infty}s_p\) can exist, while in the second \(\lim_{p=\infty}s_p\) exists and is equal to this upper limit. Since the order of the terms in the series (2.) was arbitrary, this means:

\emph{A countable system \(C\) of real, non-negative numbers is either not summable at all or unconditionally summable, according as the system \(C_*\) of partial sums is unbounded or bounded (above). In the second case the range of sums of \(C\) is a single number, namely the upper limit of \(C_*\).}

If \(C\) is a countable system of real numbers and \(C_*\) is not absolutely bounded, then either the positive or the negative numbers in \(C\) form a system whose partial sums are not bounded above or below, respectively. In the usual way one then shows that the elements of \(C\) can be arranged into a divergent series, and hence that \(C\) is not unconditionally summable. --- Now suppose that \(C_*\) is absolutely bounded, and let \(s'\) be the upper, \(s''\) the lower limit of \(C_*\). Let
\[ c_0+c_1+\cdots+c_p+\cdots \]
be any series formed from the elements of \(C\), and let \(s_p\) again have the meaning given in (3.). If \(s'_p\) denotes the sum of the positive elements and \(s''_p\) the sum of the negative elements occurring in \(s_p\), the corresponding sum being taken as 0 if no such elements occur, then
\begin{align} s_p&=s'_p+s''_p, \qquad (p=0,1,\ldots), \tag{4.}\\ 0\leq s'_0\leq s'_1\leq\cdots,\qquad 0\geq s''_0\geq s''_1\geq\cdots . \tag{5.} \end{align}

If \(t\) is any partial sum of \(C\), one may choose \(p\) so that all elements of \(C\) entering into \(t\) also occur in \(s_p\). Then \(s'_p\geq t\geq s''_p\). Since each \(s'_p\) and each \(s''_p\) is a partial sum, it follows that the upper limit of \(C_*\) is at the same time the upper limit of all the \(s'_p\), and the lower limit of \(C_*\) the lower limit of all the \(s''_p\). Taking (4.) and (5.) into account, one therefore obtains \(\lim_{p=\infty}s'_p=s'\), \(\lim_{p=\infty}s''_p=s''\) and hence
\[ \lim_{p=\infty}s_p=s'+s''. \]
This says: \emph{For the unconditional summability of a system \(C\) of real numbers it is necessary and sufficient that the system \(C_*\) of partial sums be absolutely bounded. The range of sums of \(C\) then consists of a single number, namely the sum of the upper and lower limits of \(C_*\).}

\NFolio{13}{161}We now consider a countable system \(\Gamma\) of complex numbers and a series
\[\gamma_0+\gamma_1+\cdots+\gamma_p+\cdots \tag{6.}\]
formed from all numbers of \(\Gamma\).

If \(\xi\) is any complex number, then the terms of the series
\[\gamma_0\xi+\gamma_1\xi+\cdots+\gamma_p\xi+\cdots \tag{7.}\]
constitute the real system \(\xi\Gamma\). The series (6.) is convergent if the series (7.) is convergent for every \(\xi\); it is unconditionally convergent if the series (7.) is unconditionally convergent for every \(\xi\). In other words, for the system \(\Gamma\) to be unconditionally summable it is necessary and sufficient that, for every value of \(\xi\), the real system \(\xi\Gamma\) be unconditionally summable. But this requires that the system of partial sums of \(\xi\Gamma\), i.e. \(\xi\Gamma_*\), be absolutely bounded for every value of \(\xi\), and this occurs if and only if \(\Gamma_*\) itself is absolutely bounded (§ 6).

We now assume that \(\Gamma_*\) is absolutely bounded, denote for every \(\xi\) by \(g(\xi)\) the upper limit of \(\xi\Gamma_*\), and put
\[g(\xi)-g(-\xi)=h(\xi), \tag{8.}\]
\[h(\varepsilon_1)\varepsilon_1+\cdots+h(\varepsilon_n)\varepsilon_n=\sigma, \tag{9.}\]
so that \(\sigma\) is a number completely determined in itself by the system \(\Gamma\). Now \(h(\xi)\) is the sum of the upper and the lower limit of \(\xi\Gamma_*\); one therefore obtains as the sum of the unconditionally convergent series (7.)
\[\gamma_0\xi+\gamma_1\xi+\cdots+\gamma_p\xi+\cdots=h(\xi). \tag{10.}\]
From (10.) it follows further that
\[ (\gamma_0\varepsilon_i)\varepsilon_i+(\gamma_1\varepsilon_i)\varepsilon_i+\cdots+(\gamma_p\varepsilon_i)\varepsilon_i+\cdots=h(\varepsilon_i)\varepsilon_i,\qquad(i=1,\ldots n) \]
and from this, using the identity \((\gamma\varepsilon_1)\varepsilon_1+\cdots+(\gamma\varepsilon_n)\varepsilon_n=\gamma\) and the equation (9.),
\[ \gamma_0+\gamma_1+\cdots+\gamma_p+\cdots=\sigma \]
and, taking account of (10.),
\[h(\xi)=\sigma\xi. \tag{11.}\]

The number \(\sigma\), which results as the sum of the arbitrarily ordered system \(\Gamma\), has a simple geometric meaning, which emerges when one considers the smallest convex and closed point-set \(2\overline{\Gamma}'_*\) containing the point-set \(2\Gamma_*\). By § 11, theorem 3., this set is formed by the points common to all half-spaces \NFolio{13}{162}containing \(2\Gamma_*\). Now a half-space is filled by all points \(\xi\) that satisfy an inequality of the form
\[\delta\xi\leq c, \tag{12.}\]
where \(\delta\) denotes a direction or also an arbitrary complex number different from 0. Since the upper limit of \(2\delta\Gamma_*\) is given by \(2g(\delta)\), the half-space represented by (12.) contains the point-set \(2\Gamma_*\) when \(c\geq2g(\delta)\). A point \(\eta\) therefore belongs to the set \(2\overline{\Gamma}'_*\) if and only if, for every value of \(\delta\),
\[\delta\eta\leq2g(\delta). \tag{13.}\]
If we put \(\eta-\sigma=\xi\), then, using the equations (8.), (11.), we have
\[ \delta\eta=\delta\sigma+\delta\xi=\delta\xi+h(\delta)=\delta\xi+g(\delta)-g(-\delta), \]
and the inequality (13.) passes into
\[\delta\xi\leq g(\delta)+g(-\delta). \tag{14.}\]
This inequality must therefore hold for every value of \(\delta\) if the point \(\eta=\sigma+\xi\) is to belong to the set \(2\overline{\Gamma}'_*\). If we set up the condition for the point \(\sigma-\xi\) to belong to the set \(2\overline{\Gamma}'_*\), we have to put \(-\xi\) in the place of \(\xi\) in (14.). Since \(\delta\) can have any value whatever, we may moreover write \(-\delta\) in place of \(\delta\). But then we obtain exactly the condition (14.) again. If, therefore, of two points \(\sigma+\xi\), \(\sigma-\xi\), that is, of two points whose joining segment has the point \(\sigma\) as its midpoint, one belongs to the point-set \(2\overline{\Gamma}'_*\), then the other also belongs to this point-set. But this says nothing other than that \(\sigma\) is a center of \(2\overline{\Gamma}'_*\).

In the same way, of course, \(\frac\sigma2\) is a center of \(\overline{\Gamma}'_*\). Since the number 0 also belongs to the partial sums of \(\Gamma\), \(\frac\sigma2-\frac\sigma2\) and therefore also \(\frac\sigma2+\frac\sigma2=\sigma\) is contained in \(\overline{\Gamma}'_*\). As a center of the convex point-set \(2\overline{\Gamma}'_*\), the point \(\sigma\) of course also belongs to this set. \(2\overline{\Gamma}'_*\) cannot have a second center. For if \(\sigma'=\sigma+\tau\) were such a center and \(k\) an integer, then, in case \(\sigma+k\tau\) were a point of \(2\overline{\Gamma}'_*\) (which would be true for \(k=0\), \(k=1\)), \(\sigma-k\tau=\sigma'-(k+1)\tau\) and therefore also \(\sigma'+(k+1)\tau=\sigma+(k+2)\tau\) would be a point of \(2\overline{\Gamma}'_*\). Thus \(2\overline{\Gamma}'_*\) would contain all points \(\sigma+k\tau\) with integral \(k\) (and, because of the convexity, also all points \(\sigma+k\tau\) \NFolio{13}{163}with real \(k\), that is, the points of the line joining \(\sigma\) and \(\sigma'\)). But this is not possible, because the point-set \(2\overline{\Gamma}'_*\) is absolutely bounded. We therefore obtain the following result:

\emph{For the unconditional summability of a system \(\Gamma\) of complex numbers it is necessary and sufficient that the system \(\Gamma_*\) of partial sums be absolutely bounded. If this condition is fulfilled, the range of sums of \(\Gamma\) consists of a single number \(\sigma\). \(\sigma\) is the (only) center of the smallest convex and closed point-set \(2\overline{\Gamma}'_*\) containing the system \(2\Gamma_*\).}\footnote{In the case \(n=2\), that is, for the ordinary complex numbers, the perimeter of the piece of surface \(\overline{\Gamma}'_*\) is equal to twice the sum of the absolute values of the numbers of \(\Gamma\).}

§ 14. \emph{Summability and range of sums.}

The question of the summability and of the range of sums of a countable set \(\Gamma\) of complex numbers finds its complete answer in the following theorem:

A) \emph{For the countable system \(\Gamma\) to be summable, it is necessary and sufficient that \(\Gamma\) be elementary and that the system \(\Gamma_*\) of partial sums be symmetrically extended. If this condition is fulfilled, and if \(r\) is the class of \(\Gamma_*\), then the point-set \(2\overline{\Gamma}'_*\) (just like \(\overline{\Gamma}'_*\)) possesses centers, which in their totality fill an \(r\)-dimensional linear manifold. This manifold represents the range of sums of \(\Gamma\).}

First it is easy to see that the conditions for summability given in theorem A) are necessary. For if the system \(\Gamma\) is summable and
\[\gamma_0+\gamma_1+\cdots+\gamma_p+\cdots \tag{15.}\]
is a convergent series formed from all the elements of \(\Gamma\), then it follows in the well-known way that \(\lim_{p=\infty}\gamma_p=0\), so that \(\Gamma\) is an elementary system (§ 12). Further, the convergence of the real series
\[\gamma_0\xi+\gamma_1\xi+\cdots+\gamma_p\xi+\cdots \tag{16.}\]
results for every \(\xi\). This convergence could not take place if, on decomposing the series (16.) into its positive and its negative part, one obtained a convergent and a divergent series or, what evidently says the same, if the system \(\xi\Gamma_*\) of partial sums were bounded on the one \NFolio{13}{164}side and unbounded on the other. If one chooses for \(\xi\) a number of absolute value 1, it is thereby shown that \(\Gamma_*\) is bounded in the two directions \(\xi,-\xi\) or unbounded in both. \(\Gamma_*\) is therefore a system of symmetric extension.

Let us now assume that \(\Gamma\) fulfils the two conditions proved to be necessary for summability, and let us denote by \(r\) the class of the symmetrically extended system \(\Gamma_*\), by \(\mathrm M\) the system of the numbers \(\xi\) for which \(\xi\Gamma_*\) is bounded. Then \(\mathrm M\) is a module of dimension \(n-r\), and the module \(\mathrm N\) complementary to \(\mathrm M\) has dimension \(r\).

If \(r=0\), then \(\Gamma_*\) is absolutely bounded. For this case we have shown in the preceding section that \(\Gamma\) is summable, that the range of sums of \(\Gamma\) is a single point (that is, a 0-dimensional manifold), and that this point is at the same time the only center of \(2\overline{\Gamma}'_*\). But thereby the correctness of theorem A) is proved for the case \(r=0\).

If \(r=n\), then \(\Gamma_*\) is totally unbounded; therefore \(\overline{\Gamma}'_*\), and likewise \(2\overline{\Gamma}'_*\), comprises all points of the space (§ 11, theorem 2). But then every point of the space is also a center of \(2\overline{\Gamma}'_*\); the centers fill an \(n\)-dimensional linear manifold. What still remains to be proved is the assertion:

B) If \(\Gamma\) is elementary and \(\Gamma_*\) totally unbounded, then every number can be represented as the sum of a series formed from all the elements of \(\Gamma\).

We shall now assume \(0<r<n\).

The two complementary modules \(\mathrm M,\mathrm N\) have only the number 0 in common, and every number \(\xi\) can be represented, and that in one single way, as the sum of two numbers of which one belongs to \(\mathrm M\), the other to \(\mathrm N\) (§ 5). We call these two summands the \(\mu\)-component and the \(\nu\)-component of \(\xi\) and denote them by \(\xi_\mu\) and \(\xi_\nu\), so that the equation
\[ \xi=\xi_\mu+\xi_\nu \]
holds identically. For arbitrary numbers \(\xi,\eta\) there hold further the identities
\[\xi_\mu\eta_\nu=0,\quad \xi\eta=\xi_\mu\eta_\mu+\xi_\nu\eta_\nu. \tag{17.}\]
In particular one has \(\xi^2=(\xi_\mu)^2+(\xi_\nu)^2\) and therefore
\[|\xi|\geq|\xi_\mu|,\quad |\xi|\geq|\xi_\nu|. \tag{18.}\]

If one decomposes every number of \(\Gamma\) into its two components, and denotes by \(\Gamma_\mu=\mathrm A\) the system of the \(\mu\)-components, \NFolio{13}{165}by \(\Gamma_\nu=\mathrm B\) the system of the \(\nu\)-components, then \(\mathrm A_*\) and \(\mathrm B_*\) represent the systems of the \(\mu\)- and of the \(\nu\)-components of \(\Gamma_*\), respectively. If \(\delta\) denotes any complex number, so that \(\delta_\mu\) is a number of \(\mathrm M\), it results from (17.) that \(\delta_\mu\Gamma\) is identical with \(\delta_\mu\mathrm A\), and in the same way the further identities listed here result:
\[\begin{aligned} \delta\mathrm A&=\delta_\mu\mathrm A=\delta_\mu\Gamma,&\quad \delta\mathrm B&=\delta_\nu\mathrm B=\delta_\nu\Gamma,\\ \delta\mathrm A_*&=\delta_\mu\mathrm A_*=\delta_\mu\Gamma_*,&\quad \delta\mathrm B_*&=\delta_\nu\mathrm B_*=\delta_\nu\Gamma_*. \end{aligned} \tag{19.}\]
From the general inequalities (18.), and because the system \(\Gamma\) was assumed to be elementary, it follows that \(\mathrm A\) and \(\mathrm B\) are also elementary systems. We know further that the system \(\xi\Gamma_*\) is bounded or not according as \(\xi\) belongs to the module \(\mathrm M\) or not. From the identities (19.) it is therefore to be seen that the system \(\delta\mathrm A_*\) is bounded for any choice of \(\delta\), but the system \(\delta\mathrm B_*=\delta_\nu\mathrm B_*\) only when \(\delta\) belongs to \(\mathrm M\), that is, when \(\delta_\nu=0\). \(\mathrm A_*\) is therefore absolutely bounded, and it follows that \(\mathrm A\) is unconditionally summable and, when arranged as a series, always yields the same sum \(\sigma\), the point \(\sigma=\sigma_\mu\) being the only center of \(2\overline{\mathrm A}'_*\) (§ 13.). --- If we denote by \(g(\delta)\) the upper limit of \(\delta\mathrm A_*\), then (19.) shows that
\[g(\delta)=g(\delta_\mu) \tag{20.}\]
and is equal to the upper limit of \(\delta_\mu\Gamma_*\).

The points \(\xi\) that satisfy an inequality of the form
\[ \delta\xi\leq c\qquad(\delta\ne0) \]
fill a half-space. If this half-space is to contain the point-set \(2\Gamma_*\), then \(\delta\) must belong to the module \(\mathrm M\) and \(c\geq2g(\delta)\) must hold. Since the smallest convex and closed point-set \(2\overline{\Gamma}'_*\) containing \(2\Gamma_*\) is the intersection of all half-spaces containing \(2\Gamma_*\), it follows that the point \(\xi\) belongs to the point-set \(2\overline{\Gamma}'_*\) when the condition
\[\delta_\mu\xi\leq2g(\delta) \tag{21.}\]
is fulfilled for every value of \(\delta\). From \(\delta_\mu\xi=\delta_\mu\xi_\mu\) it results further: \(\xi\) is a point of \(2\overline{\Gamma}'_*\) if and only if \(\xi_\mu\) belongs to this set. --- If a point \(\xi\) is to belong to the intersection of \(2\overline{\Gamma}'_*\) with the module \(\mathrm M\), then besides the inequality (21.) the equation \(\xi=\xi_\mu\) must also hold. But then \(\delta_\mu\xi=\delta_\mu\xi+\delta_\nu\xi=\delta\xi\), and (21.) passes into
\[\delta\xi\leq2g(\delta). \tag{22.}\]
If, on the other hand, this inequality is fulfilled for every value of \(\delta\), then from \NFolio{13}{166}it and (20.) (on putting \(\delta_\mu\) for \(\delta\)) there follows first the inequality (21.) again. But further it follows from (22.), if one substitutes \(\xi_\nu\) for \(\delta\) and observes that the system \(\xi_\nu\mathrm A_*\) consists only of zeros and that accordingly \(g(\xi_\nu)=0\), that
\[ \xi_\nu^2=\xi_\nu\xi\leq2g(\xi_\nu)=0, \]
hence \(\xi_\nu=0\), \(\xi=\xi_\mu\). The condition (22.) is therefore equivalent to the two conditions \(\delta_\mu\xi\leq2g(\delta)\), \(\xi=\xi_\mu\). But one is also led at once to the inequality (22.) if one seeks the condition for \(\xi\) to belong to the point-set \(2\overline{\mathrm A}'_*\). Thus \(2\overline{\mathrm A}'_*\) represents the intersection of \(2\overline{\Gamma}'_*\) and \(\mathrm M\), and we can now say: \(\xi\) is a point of \(2\overline{\Gamma}'_*\) if and only if \(\xi_\mu\) is a point of \(2\overline{\mathrm A}'_*\).

A point \(\omega\) is a center of \(2\overline{\Gamma}'_*\) if, for arbitrary \(\xi\), the points \(\omega+\xi\), \(\omega-\xi\) both belong or both do not belong to \(2\overline{\Gamma}'_*\). By the last results this requirement is equivalent to the requirement that the points \(\omega_\mu+\xi_\mu\), \(\omega_\mu-\xi_\mu\) must both belong or both not belong to \(2\overline{\mathrm A}'_*\). This in turn expresses that \(\omega_\mu\) must be a center of \(2\overline{\mathrm A}'_*\), that is, equal to \(\sigma\). It follows from this that the centers of \(2\overline{\Gamma}'_*\) constitute the \(r\)-dimensional manifold \(\sigma+\mathrm N\).

If the system \(\Gamma\) is arranged as a series
\[\gamma_0+\gamma_1+\cdots+\gamma_p+\cdots, \tag{23.}\]
and if \(\alpha_p,\beta_p\) denote the components of \(\gamma_p\), then the series
\[ \alpha_0+\alpha_1+\cdots+\alpha_p+\cdots \]
is convergent and its sum equal to \(\sigma\). The series (23.) therefore converges when the series
\[\beta_0+\beta_1+\cdots+\beta_p+\cdots \tag{24.}\]
is convergent. The terms of this series constitute the system \(\mathrm B\), which belongs to the module \(\mathrm N\). If, then, the series (24.) converges, its sum is a number of \(\mathrm N\), and the sum of the series (23.) therefore belongs to the linear manifold \(\sigma+\mathrm N\). But now the module \(\mathrm N\) can be regarded as a system of complex numbers with \(r\) units \(\varepsilon'_1,\ldots \varepsilon'_r\). For one need only select for \(\varepsilon'_1,\ldots \varepsilon'_r\) any system of orthogonal directions of \(\mathrm N\); then every number of \(\mathrm N\) can be represented in one way in the form \(c_1\varepsilon'_1+\cdots+c_r\varepsilon'_r\), and for operating with these numbers there hold all the rules which in § 1 and § 3 (definition \NFolio{13}{167}of the product \(\alpha\beta\) and of the absolute value) we had laid down for operating with the numbers of the form \(c_1\varepsilon_1+\cdots+c_n\varepsilon_n\). For every number \(\delta_\nu\) of \(\mathrm N\) different from 0, the system \(\delta_\nu\mathrm B_*\) is, as was shown, unbounded.

We can therefore say that the system \(\mathrm B_*\), considered within \(\mathrm N\), is totally unbounded. Since, further, the system \(\mathrm B\) is elementary, it follows --- provided that the assertion B) is correct --- that \(\mathrm B\) can be arranged as a convergent series whose sum has a value prescribed arbitrarily within \(\mathrm N\). But thereby it would be shown that the range of sums of \(\Gamma\) comprises the whole manifold \(\sigma+\mathrm N\). We see, therefore, that in order to complete the proof of theorem A) we have only to furnish the proof of the assertion B). This proof is, to be sure, the only more difficult point in these investigations. We must preface it with a series of lemmas.

§ 15. \emph{Lemmas for the proof of the assertion B).}

1. \emph{If the number \(\gamma\) can be composed from the numbers \(\alpha_1,\ldots \alpha_p\) with coefficients lying between 0 and 1, if, that is, there is an equation of the form}
\[\gamma=a_1\alpha_1+\cdots+a_p\alpha_p\quad(0\leq a_1\leq1,\ldots 0\leq a_p\leq1), \tag{25.}\]
\emph{then among the equations of this kind there are also some in which not more than \(n\) coefficients have a value different from 0 and 1.}

\emph{Proof:} If in the given equation (25.) more than \(n\) numbers \(\alpha\) have a coefficient different from 0 and 1, then one can select from these numbers \(\alpha\) \(n+1\) or fewer than \(n+1\) between which there is a linear relation with non-vanishing coefficients. Without restriction of generality we may assume that the first \(r\) \((r\leq n+1)\) numbers \(\alpha\) have this property, so that
\[ 0<a_1<1,\ldots 0<a_r<1\quad(1\leq r\leq n+1) \]
and an equation
\[b_1\alpha_1+\cdots+b_r\alpha_r=0\quad(b_1\ne0,\ldots b_r\ne0) \tag{26.}\]
holds. From (25.), (26.) it follows for arbitrary \(x\) that
\[\gamma=(a_1-b_1x)\alpha_1+\cdots+(a_r-b_rx)\alpha_r+a_{r+1}\alpha_{r+1}+\cdots+a_p\alpha_p. \tag{27.}\]
The coefficient \(a_i-b_ix\) \((i=1,\ldots r)\) lies between 0 and 1 when \(x\) lies between \(\frac{a_i}{b_i}\) and \(\frac{a_i-1}{b_i}\). These two numbers are \(\ne0\) and have different \NFolio{13}{168}signs. If we denote the positive one by \(c_i\), the negative one by \(-d_i\), by \(c\) and \(d\) the smallest of the numbers \(c_i\) and of the numbers \(d_i\) \((i=1,\ldots r)\), respectively, and if we put \(x=c\) or \(x=-d\), then in (27.) the coefficients of \(\alpha_1,\ldots \alpha_p\) all lie between 0 and 1, but of the coefficients of the numbers \(\alpha_1,\ldots \alpha_r\) at least one is equal to 0 or equal to 1. The number of the coefficients different from 0 and 1 is therefore certainly smaller in (27.) than in (25.). If it is still greater than \(n\), we can repeat the argument, and so arrive at the proof of our theorem.

2. \emph{If between the numbers \(\alpha_1,\ldots \alpha_p\) there is an equation}
\[a_1\alpha_1+\cdots+a_p\alpha_p=0, \tag{28.}\]
\emph{in which the \(p\) coefficients satisfy the two conditions:}
\Li{1)}{\emph{they all lie between 0 and 1 (the limits included),}}
\Li{2)}{\emph{not more than \(2n\) of them are different from 1}\footnote{If \(p\leq2n\), such an equation always exists, since we do not wish to exclude the case that all coefficients in (28.) vanish.},}
\noindent \emph{then it is possible to remove from the numbers \(\alpha_1,\ldots \alpha_p\) one of them in such a way that between the remaining ones there is again an equation whose \(p-1\) coefficients satisfy the conditions} 1) \emph{and} 2).

\emph{Proof.} We denote by \(k\) the number of those coefficients in (28.) that are different from 0 and 1. By condition 2), \(k\leq2n\). If \(k>n\), we again assume, without prejudice to generality, that the first \(k\) coefficients are different from 0 and 1. If we put
\[\gamma=a_1\alpha_1+\cdots+a_k\alpha_k, \tag{29.}\]
it follows from theorem 1. that there is also an equation
\[\gamma=a'_1\alpha_1+\cdots+a'_k\alpha_k \tag{30.}\]
in which all coefficients \(a'\) lie between 0 and 1 and at most \(n\) among them are different from 0 and 1. From (28.), (29.), (30.) follows the equation
\[ a'_1\alpha_1+\cdots+a'_k\alpha_k+a_{k+1}\alpha_{k+1}+\cdots+a_p\alpha_p=0, \]
whose \(p\) coefficients again fulfil the conditions 1) and 2), but moreover also the following:
\Li{3)}{\emph{not more than \(n\) of them are different from 0 and 1.}}

In continuing our proof we can therefore assume that the \(p\) coefficients in (28.) satisfy the conditions 1), 2), 3). \NFolio{13}{169}If now a coefficient \(a_i\) vanishes, then the equation (28.) itself, when we strike out the term with \(\alpha_i\), represents the equation between the remaining numbers \(\alpha\) whose existence our theorem 2. asserts. --- We therefore need concern ourselves only with the case that all coefficients in (28.) are positive. From 3) it now follows that at most \(n\) coefficients are different from 1. If we divide the equation (28.) by \(a_1+\cdots+a_p\), we see that the number 0 can be composed from the numbers \(\alpha_1,\ldots \alpha_p\) by means of positive coefficients with the sum 1. But then it follows (§ 10, theorem 2.) that among the numbers \(\alpha\) one can find \(n+1\) or fewer than \(n+1\) from which 0 can be composed by means of positive coefficients. We imagine these numbers \(\alpha\) again placed at the beginning, and so have an equation of the form
\[ b_1\alpha_1+\cdots+b_r\alpha_r=0\quad(b_1>0,\ldots b_r>0;\ 1\leq r\leq n+1). \]
From this and (28.) it follows that
\[(a_1-b_1x)\alpha_1+\cdots+(a_r-b_rx)\alpha_r+a_{r+1}\alpha_{r+1}+\cdots+a_p\alpha_p=0 \tag{31.}\]
for arbitrary \(x\). Of the coefficients in (28.) at most \(n\), and hence of the coefficients in (31.) at most \(2n+1\), are different from 1. If we take for \(x\) the smallest of the numbers \(\frac{a_1}{b_1},\ldots \frac{a_r}{b_r}\), then in (31.) all coefficients lie between 0 and 1, and at least one of them, say that of \(\alpha_i\), is 0. If we now omit the term with \(\alpha_i\) in (31.), we have an equation between the remaining numbers \(\alpha\) which satisfies the conditions 1) and 2). --- Theorem 2. is thereby proved.

3. \emph{If \(\mathrm A\) denotes a system of \(p\) numbers \(\alpha_1,\ldots \alpha_p\), then \(\overline{\mathrm A}_*\) consists of all numbers that can be composed from \(\alpha_1,\ldots \alpha_p\) by means of coefficients lying between 0 and 1.}\footnote{The geometric interpretation of the theorem is that \(\overline{\mathrm A}_*\) can be regarded as the projection of a \(p\)-dimensional parallelepiped, the elements of \(\mathrm A_*\) becoming the projections of the vertices.}

\emph{Proof:} We denote by \(\Gamma\) the system of all numbers of the form
\[ \gamma=c_1\alpha_1+\cdots+c_p\alpha_p\qquad(0\leq c_1\leq1,\ldots 0\leq c_p\leq1); \]
our task is then to prove the identity \(\Gamma=\overline{\mathrm A}_*\). --- First one recognizes that \(\overline{\mathrm A}_*\) is contained in \(\Gamma\), because, as one sees at once, every partial sum of \(\mathrm A\) belongs to \(\Gamma\) and \(\Gamma\) is convex. For if \NFolio{13}{170}\[ \begin{aligned} \gamma&=c_1\alpha_1+\cdots+c_p\alpha_p\quad(0\leq c_1\leq1,\ldots 0\leq c_p\leq1),\\ \gamma'&=c'_1\alpha_1+\cdots+c'_p\alpha_p\quad(0\leq c'_1\leq1,\ldots 0\leq c'_p\leq1) \end{aligned} \]
are points of \(\Gamma\) and \(\delta\) lies between \(\gamma\) and \(\gamma'\), then one has
\[ \delta=a\gamma+(1-a)\gamma'\quad(0\leq a\leq1), \]
hence
\[ \delta=(ac_1+(1-a)c'_1)\alpha_1+\cdots+(ac_p+(1-a)c'_p)\alpha_p, \]
where
\[ 0\leq(ac_i+(1-a)c'_i)\leq a+(1-a)=1\qquad(i=1,\ldots p). \]
\(\delta\) is therefore a point of \(\Gamma\). --- It still remains to show that \(\overline{\mathrm A}_*\) contains all points of \(\Gamma\). We carry out this proof by induction. In the case \(p=1\), \(\mathrm A_*\) consists of the two points 0 and \(\alpha_1\), and \(\overline{\mathrm A}_*\) therefore of the points lying between 0 and \(\alpha_1\), that is, of all points \(c_1\alpha_1\) \((0\leq c_1\leq1)\), as our theorem asserts. If \(p>1\), we denote by \(\mathrm B\) the system consisting of the points \(\alpha_1,\ldots \alpha_{p-1}\). Then it is to be regarded as proved that \(\overline{\mathrm B}_*\) comprises all points \(\gamma'\) of the form
\[ \gamma'=c_1\alpha_1+\cdots+c_{p-1}\alpha_{p-1}\quad(0\leq c_1\leq1,\ldots 0\leq c_{p-1}\leq1). \]
The system \(\mathrm A_*\) consists of the points of the two systems \(\mathrm B_*\) and \(\mathrm B_*+\alpha_p\); in \(\overline{\mathrm A}_*\) there are therefore contained all points of \(\overline{\mathrm B}_*\), and likewise all points of the smallest convex point-set containing \(\mathrm B_*+\alpha_p\), that is, \(\overline{\mathrm B}_*+\alpha_p\). If now
\[ \gamma=c_1\alpha_1+\cdots+c_p\alpha_p\quad(0\leq c_1\leq1,\ldots 0\leq c_p\leq1) \]
is any point of \(\Gamma\), then
\[ \gamma'=c_1\alpha_1+\cdots+c_{p-1}\alpha_{p-1} \]
belongs to the system \(\overline{\mathrm B}_*\), and \(\gamma'+\alpha_p\) to the system \(\overline{\mathrm B}_*+\alpha_p\). Both points are accordingly contained in \(\overline{\mathrm A}_*\), and since \(\overline{\mathrm A}_*\) is convex, the point \((1-c_p)\gamma'+c_p(\gamma'+\alpha_p)=\gamma'+c_p\alpha_p=\gamma\) lying between \(\gamma'\) and \(\gamma'+\alpha_p\) is also a point of \(\overline{\mathrm A}_*\). Theorem 3 is thereby proved.

I. \emph{If \(\mathrm A\) is a finite or infinite system of complex numbers whose absolute values do not exceed the positive number \(m\), then for every number \(\gamma\) of \(\overline{\mathrm A}_*\) there is at least one number \(\sigma\) of \(\mathrm A_*\) for which}
\[ |\gamma-\sigma|\leq nm \]
\emph{holds.}\footnote{One can go still further and replace the given number \(nm\) by \(\frac12\sqrt n\cdot m\). This is the smallest number for which the above theorem is still generally correct.}

\NFolio{13}{171}\emph{Proof:} Let \(\gamma\) be a number of \(\overline{\mathrm A}_*\). Then one can find (§ 10, theorem 4.) a system \(\Gamma\) of \(n+1\) or fewer than \(n+1\) numbers of \(\mathrm A_*\) such that \(\gamma\) belongs to the point-set \(\overline{\Gamma}\). Every element of \(\Gamma\) is a sum of finitely many elements of \(\mathrm A\). There is therefore a finite subsystem \(\mathrm B\) of \(\mathrm A\) such that \(\mathrm B_*\) contains all elements of \(\Gamma\). \(\gamma\) then belongs to the point-set \(\overline{\mathrm B}_*\). Let \(\mathrm B\) consist of the numbers \(\alpha_1,\ldots \alpha_p\). Then, by theorem 3., \(\gamma\) can be represented in the form
\[\gamma=c_1\alpha_1+\cdots+c_p\alpha_p\qquad(0\leq c_1\leq1,\ldots 0\leq c_p\leq1), \tag{32.}\]
and by theorem 1. we may assume that among the coefficients \(c\) in (32.) not more than \(n\) are different from 0 and 1. If we now put
\[ \gamma=\sigma+\tau, \]
where \(\sigma\) comprises those terms of (32.) whose coefficient is 0 or 1, and \(\tau\) the remaining ones, then \(\sigma\) represents a partial sum of the system \(\mathrm A\), and \(\tau\) consists of at most \(n\) terms \(c_i\alpha_i\); and since \(|\alpha_i|\leq m\), \(0<c_i<1\), it follows that \(|\tau|\leq nm\), hence
\[ |\gamma-\sigma|\leq nm, \]
which was to be proved.

4. \emph{If one has a finite number of complex numbers whose absolute values are \(\leq m\) and whose sum is 0, then these admit an ordering}
\[ \alpha_1,\ldots \alpha_p \]
\emph{such that the absolute values of the numbers}
\[\alpha_1+\alpha_2+\cdots+\alpha_k=\sigma_k\qquad(k=1,\ldots p) \tag{33.}\]
\emph{are all \(\leq2nm\).}

\emph{Proof:} By assumption there is between the given numbers, whose number may be \(p\), a linear relation in which all coefficients are equal to 1, and so conform to the conditions 1) and 2) of theorem 2. By this theorem we can therefore omit from the given numbers, one after another, first one number --- let it be called \(\alpha_p\) ---, then a second number --- let it be called \(\alpha_{p-1}\) --- and so on, in such a way that each time there is again between the numbers \(\alpha_1,\ldots \alpha_k\) still remaining a relation whose coefficients satisfy the conditions 1) and 2). If we subtract this relation between \(\alpha_1,\ldots \alpha_k\) from the equation (33.), we obtain \(\sigma_k\) on the right, while on the left side at most \(2n\) terms (with non-vanishing coefficients) are left over. Each of these \NFolio{13}{172}terms has the form \(c_i\alpha_i\), where \(0<c_i\leq1\), \(|\alpha_i|\leq m\). From this it follows that \(|\sigma_k|\leq2nm\), as was asserted.

If one has a system \(\mathrm A\) of \(p\) numbers whose absolute values are \(\leq m\), and if their sum \(\sigma\) has an absolute value \(\leq qm\), where \(q\) denotes a natural number, then, by adding to it \(q\) times the number \(-\frac\sigma q\), one obtains a system \(\mathrm B\) whose numbers are again \(\leq m\) in absolute value and have the sum 0. By theorem 4. one can arrange the numbers of \(\mathrm B\) in a sequence
\[\beta_1,\ldots \beta_{p+q} \tag{34.}\]
such that the absolute values of the sums
\[\beta_1+\cdots+\beta_r\qquad(r=1,\ldots p+q) \tag{35.}\]
are \(\leq2nm\). If one omits again from the sequence (34.) the \(q\) numbers \(-\frac\sigma q\), then the system \(\mathrm A\) is left over in an ordering
\[ \alpha_1,\ldots \alpha_p \]
such that every sum
\[\alpha_1+\cdots+\alpha_k\qquad(k=1,\ldots p) \tag{36.}\]
can be obtained from a sum (35.) by the omission of at most \(q\) numbers \(-\frac\sigma q\). It follows from this that the absolute values of the sums (36.) cannot exceed the number \(2nm+q\left|\frac\sigma q\right|\), and hence also not the number \((2n+q)m\), and we obtain the theorem:

II. \emph{If one has a finite number of complex numbers whose absolute values are \(\leq m\), and if their sum \(\sigma\) has an absolute value \(\leq qm\), where \(q\) denotes an integral non-negative number}\footnote{One easily sees that the restriction to an integral value is not necessary.}, \emph{then the given numbers admit an ordering}
\[ \alpha_1,\ldots \alpha_p \]
\emph{such that the absolute values of the sums}
\[ \sigma_k=\alpha_1+\cdots+\alpha_k\qquad(k=1,\ldots p) \]
\emph{are all \(\leq(2n+q)m\).}

§ 16. \emph{Proof of the assertion B).}

On the basis of the theorems I, II of the preceding section the proof of the assertion B) is easily furnished. Let \(\Gamma\), then, now be an elementary \NFolio{13}{173}countable system of complex numbers, and \(\Gamma_*\) totally unbounded. It is then to be shown that \(\Gamma\) can be arranged as a convergent series of arbitrarily prescribed sum.

First it is clear that, if one omits finitely many elements from \(\Gamma\), the partial sums of the remaining system \(\mathrm B\) are still totally unbounded. It follows from this that \(\overline{\mathrm B}_*\) comprises all points of the space, and from this, if \(\sigma\) denotes an arbitrary point and \(g\) the upper limit of the absolute values of the numbers of \(\mathrm B\), that there is a partial sum \(\pi\) of the system \(\mathrm B\) which satisfies the condition \(|\sigma-\pi|\leq ng\) (§ 15, I). Of this partial sum \(\pi\) we can moreover require that it contain a given element \(\beta\) of \(\mathrm B\) (as a summand). For we can pick out from the remaining elements of \(\mathrm B\) a partial sum \(\pi'\) which satisfies the condition \(|(\sigma-\beta)-\pi'|\leq ng\). Then the partial sum \(\pi=\beta+\pi'\) possesses the required properties.

We now imagine an arbitrary ordering
\[\gamma_0,\gamma_1,\ldots \gamma_p,\ldots \tag{37.}\]
of the system \(\Gamma\) taken as a basis, and wish to derive from it a definite new ordering in which the sum converges to a prescribed value \(\sigma\). For this purpose we undertake a numbering of the partial sums. (We leave the empty system aside.) As the number of a partial sum \(\pi\) we designate the natural number that we obtain when we replace every summand \(\gamma_k\) by \(2^k\). Since every natural number can be written in one way in the dyadic system, that is, can be represented as a sum of distinct powers of 2 with integral, non-negative exponents, every natural number is the number of a definite partial sum. To this ordering of the partial sums we refer in what follows.

If we denote by \(g_k\) (\(k=0,1,\ldots\) in inf.) the upper limit of the set of numbers
\[ |\gamma_k|,|\gamma_{k+1}|,\ldots |\gamma_{k+p}|,\ldots, \]
then
\[g_k>0,\ g_k\geq g_{k+1},\qquad(k=0,1,\ldots) \tag{38.}\]
\[\lim_{k=\infty}g_k=0, \tag{39.}\]
and among the partial sums \(\pi\) that contain \(\gamma_0\) there are some which satisfy the condition \(|\pi-\sigma|\leq ng_0\). Let the first partial sum that \NFolio{13}{174}possesses this property be denoted by \(\pi_0\), and by \(\Gamma_1\) the system that remains when the elements entering into \(\pi_0\) are omitted from \(\Gamma\). The upper limit of the absolute values of the elements of \(\Gamma_1\) is then \(\leq g_1\). We can therefore pick out from \(\Gamma_1\) a partial sum \(\pi\) which contains the first element of \(\Gamma_1\) and satisfies the condition \(|\pi_0+\pi-\sigma|\leq ng_1\). Let \(\pi_1\) be the first such partial sum, \(\Gamma_2\) the system that remains when we remove from \(\Gamma_1\) the elements of \(\pi_1\), \(\pi_2\) the first partial sum of \(\Gamma_2\) which contains the first element of \(\Gamma_2\) and satisfies the condition \(|\pi_0+\pi_1+\pi_2-\sigma|\leq ng_2\), and so on. We thus obtain a sequence of partial sums
\[ \pi_0,\pi_1,\pi_2,\ldots \]
of such a nature that every element of \(\Gamma\) occurs in one and only one of these partial sums and that
\[|\pi_0+\pi_1+\cdots+\pi_k-\sigma|\leq ng_k\qquad(k=0,1,\ldots). \tag{40.}\]
From \(\pi_k=(\pi_0+\pi_1+\cdots+\pi_k-\sigma)-(\pi_0+\pi_1+\cdots+\pi_{k-1}-\sigma)\) and (40.) it follows that
\[\pi_k\Sic{13-6}\leq n(g_k+g_{k-1})\leq2ng_{k-1}.\qquad(k=1,2,\ldots) \tag{41.}\]

Let \(p_k\) be the number of the summands of which \(\pi_k\) is composed. If then \(k\geq1\), it follows from (41.) and § 15, II, since the elements \(\gamma\) contained in \(\pi_k\) are \(\leq g_k\leq g_{k-1}\) in absolute value, that one can give these elements an ordering
\[\gamma_{k1},\gamma_{k2},\ldots \gamma_{kp_k} \tag{42.}\]
such that the inequalities
\[|\gamma_{k1}+\gamma_{k2}+\cdots+\gamma_{kl}|\leq4ng_{k-1}\qquad(l=1,\ldots p_k) \tag{43.}\]
hold. There can of course be several orderings of this kind. In order to fix a definite one, we imagine the \(p_k!\) permutations of the elements of \(\pi_k\) arranged lexicographically, the ordering (37.) playing the role of the alphabet, and assume that the permutation given under (42.) is the first that satisfies the conditions (43.). The elements of \(\pi_0\) we take in the order which they have in (37.). We thus obtain a definite arrangement of the elements of \(\Gamma\) as an infinite series
\[\gamma_{01}+\cdots+\gamma_{0p_0}+\gamma_{11}+\cdots+\gamma_{1p_1}+\cdots+\gamma_{k1}+\cdots+\gamma_{kp_k}+\cdots. \tag{44.}\]
If \(\sigma_{kl}\) denotes the sum of the section of this series that ends with the term \(\gamma_{kl}\), it follows from (40.), (43.), if \(k\geq1\), that \NFolio{13}{175}\[ |\sigma_{kl}-\sigma|\leq5ng_{k-1}, \]
and from this and from (39.) it results that the series (44.) converges and has the sum \(\sigma\).

With this, theorem A) too is now completely proved, and we see that the range of sums of a system of complex numbers must always be a linear manifold. --- To show that every linear manifold can occur as a range of sums, one does not need the preceding developments; rather, this results easily from Riemann's theorem, according to which a real countable and elementary system whose partial sums are unbounded above and below has the whole real domain as its range of sums. For let \(C\) denote such a system, and \(A\) any unconditionally summable system with the sum 1. If then an arbitrary manifold \(\Lambda\) is given, one can put \(\Lambda=\sigma+\mathrm N\), where \(\mathrm N\) is the module parallel to \(\Lambda\) and \(\sigma\) belongs to the module complementary to \(\mathrm N\). If \(r\) is the dimension of \(\mathrm N\), and if the \(r\) orthogonal directions \(\varepsilon'_1,\ldots \varepsilon'_r\) represent a basis of \(\mathrm N\), then a simple consideration shows that the \(r+1\) complex number systems \(A\sigma,C\varepsilon'_1,\ldots C\varepsilon'_r\) together constitute a countable system \(\Gamma\) which is summable and has the manifold \(\sigma+\mathrm N=\Lambda\) as its range of sums.

\begin{center} (To be continued.) \end{center}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{14}{1914}{\texorpdfstring{Conditionally Convergent Series and Convex Systems II}{Conditionally Convergent Series and Convex Systems II}}
\PaperTitle{Conditionally Convergent Series and Convex Systems.}\SourceLine{Journal für die reine und angewandte Mathematik 144 (1914), 1--40} \begin{center} \NFolio{14}{1}By E. Steinitz in Breslau.\\ (Continuation.)\footnote{See vol. 143, pp. 128--175.} \end{center}

\section*{V. Convex ray systems.}

§ 17. \emph{Ray systems.}

By a \Example{73}ray system we understand first a system of rays (half-lines, § 5) with the same origin \(\omega\), which is also to be called the \emph{origin of the ray system}, and then also the set of points lying on the rays of such a system. In this sense we speak of ``convex'', ``closed'' ray systems, and the like. A single point \(\omega\) is also to count as a ray system with origin \(\omega\).

If we write the system in the form \(\omega+\mathrm A\), then \(\mathrm A\) denotes a ray system with origin 0; from it \(\omega+\mathrm A\) arises by parallel displacement. In treating such properties of ray systems as, like convexity and closedness, are not lost under parallel displacement, one can therefore, without restriction of generality, take a ray system with origin 0 as the basis of the consideration. --- Such a system \(\mathrm A\) is characterized by the fact that it contains the zero point and for every positive \(c\) satisfies the condition \(c\mathrm A=\mathrm A\). A ray of \(\mathrm A\) is determined by specifying a point \(\alpha\) different from 0 --- in particular by its direction ---, and it will therefore sometimes be called briefly the ``ray \(\alpha\)''.

The identity \NFolio{14}{2}\[((\beta\gamma)\alpha+(\gamma\alpha)\beta-(\alpha\beta)\gamma)^2 =(\beta\gamma)^2\alpha^2+(\gamma\alpha)^2\beta^2+(\alpha\beta)^2\gamma^2-2(\beta\gamma)(\gamma\alpha)(\alpha\beta), \tag{1.}\]
which results from direct calculation, shows that the function \(h(\alpha,\beta,\gamma)\) defined by the equation
\[h(\alpha,\beta,\gamma)=((\beta\gamma)\alpha+(\gamma\alpha)\beta-(\alpha\beta)\gamma)^2 \tag{2.}\]
is symmetric with respect to \(\alpha,\beta,\gamma\). If \(\gamma\) is composable from \(\alpha\) and \(\beta\),
\[ \gamma=p\alpha+q\beta, \]
then it follows that
\[ \begin{aligned} (\beta\gamma)\alpha+(\gamma\alpha)\beta-(\alpha\beta)\gamma &=(p\alpha\beta+q\beta^2)\alpha+(p\alpha^2+q\alpha\beta)\beta-(\alpha\beta)(p\alpha+q\beta)\\ &=q\beta^2\alpha+p\alpha^2\beta, \end{aligned} \]
\[ \begin{aligned} h(\alpha,\beta,\gamma)&=(q\beta^2\alpha+p\alpha^2\beta)^2\\ &=q^2\alpha^2\beta^2\beta^2+2pq\alpha^2\beta^2(\alpha\beta)+p^2\alpha^2\alpha^2\beta^2\\ &=\alpha^2\beta^2(p\alpha+q\beta)^2, \end{aligned} \]
hence
\[ h(\alpha,\beta,\gamma)=\alpha^2\beta^2\gamma^2, \]
and the symmetry of this equation makes it clear that it must always hold when one of the numbers \(\alpha,\beta,\gamma\) is composable from the two others, that is, when \(\alpha,\beta,\gamma\) are linearly dependent. --- Let us now assume \(\alpha,\beta,\gamma\) to be linearly independent, let us denote by \(\mathrm M\) the module with the basis \(\alpha,\beta\), by \(\mathrm N\) the complementary module, and let us decompose \(\gamma\) into \(\gamma_1+\gamma_2\) in such a way that \(\gamma_1\) belongs to \(\mathrm M\), \(\gamma_2\) to \(\mathrm N\). Then
\[ \begin{gathered} \alpha\gamma_2=0,\quad \beta\gamma_2=0,\quad \gamma_1\gamma_2=0,\quad \gamma_2\ne0,\quad \gamma_2^2>0,\\ \beta\gamma=\beta\gamma_1,\quad \alpha\gamma=\alpha\gamma_1,\quad \gamma^2=\gamma_1^2+\gamma_2^2 \end{gathered} \]
and, because \(\alpha,\beta,\gamma_1\) are linearly dependent,
\[ h(\alpha,\beta,\gamma_1)=\alpha^2\beta^2\gamma_1^2. \]
Therefore
\[ (\beta\gamma)\alpha+(\gamma\alpha)\beta-(\alpha\beta)\gamma =((\beta\gamma_1)\alpha+(\gamma_1\alpha)\beta-(\alpha\beta)\gamma_1)-(\alpha\beta)\gamma_2, \]
and if we square, we obtain
\[ \begin{aligned} h(\alpha,\beta,\gamma)&=h(\alpha,\beta,\gamma_1)+(\alpha\beta)^2\gamma_2^2\\ &=\alpha^2\beta^2\gamma_1^2+(\alpha\beta)^2\gamma_2^2\\ &=\alpha^2\beta^2\gamma^2-\alpha^2\beta^2\gamma_2^2+(\alpha\beta)^2\gamma_2^2\\ &=\alpha^2\beta^2\gamma^2+((\alpha\beta)^2-\alpha^2\beta^2)\gamma_2^2. \end{aligned} \]
Since \(\gamma_2^2>0\), \((\alpha\beta)^2<\alpha^2\beta^2\) (§ 5), it follows in this case that \(h(\alpha,\beta,\gamma)<\alpha^2\beta^2\gamma^2\). We thus obtain the following result: \emph{We have}
\[(\beta\gamma)^2\alpha^2+(\gamma\alpha)^2\beta^2+(\alpha\beta)^2\gamma^2-2(\beta\gamma)(\gamma\alpha)(\alpha\beta)\leq \alpha^2\beta^2\gamma^2, \tag{3.}\]
\emph{where the sign of equality holds if and only if \(\alpha,\beta,\gamma\) are linearly dependent.}

If \(\alpha,\beta,\gamma\) are directions, and if we put \(\angle(\beta,\gamma)=a\), \(\angle(\gamma,\alpha)=b\), \(\angle(\alpha,\beta)=c\), then (3.) takes the form \NFolio{14}{3}\[ \cos^2 a+\cos^2 b+\cos^2 c-2\cos a\cdot\cos b\cdot\cos c\leq 1. \]
From this it follows further that
\[ \begin{aligned} \cos^2 c&\leq 1-\cos^2 a-\cos^2 b+2\cos a\cos b\cos c\\ &=\sin^2 a\sin^2 b-\cos^2 a\cos^2 b+2\cos a\cos b\cos c \end{aligned} \]
or
\[ (\cos a\cos b-\cos c)^2\leq \sin^2 a\sin^2 b, \]
and, since \(\sin a\geq0\), \(\sin b\geq0\),
\[ -\sin a\sin b\leq \cos a\cos b-\cos c\leq \sin a\sin b. \]
By subtracting moreover \(\cos a\cos b\) throughout and reversing the signs, we obtain
\[\cos(a-b)\geq \cos c\geq \cos(a+b), \tag{4.}\]
and from the foregoing it is clear that \(\cos c\) attains one of the two limits \(\cos(a-b)\), \(\cos(a+b)\) when the three directions are linearly dependent. Since \(a,b,c\) lie between 0 and \(\pi\), \(\cos(a-b)\geq\cos c\) says that \(a\leq b+c\), \(b\leq a+c\); \(\cos c\geq\cos(a+b)\) expresses that \(c<a+b\)\Sic{14-1}, \(c\leq 2\pi-(a+b)\). In words:

\emph{Of the angles which three directions form with one another, none can be greater than the sum of the other two, and their sum cannot exceed \(2\pi\). The case that one angle is equal to the sum of the other two, or that the sum of the three angles is \(2\pi\), can occur only when \(\alpha,\beta,\gamma\) are linearly dependent; and then one of these cases always occurs.}

Let us now consider the case of linear dependence more closely. --- If \(\alpha=\beta\), then \(c=0\), \(a=b\); if \(\alpha=-\beta\), then \(\alpha\beta=-1\), \(\alpha\gamma=-\beta\gamma\), hence \(\cos b=-\cos a\), and therefore \(a+b=\pi\), \(c=\pi\). If we now leave aside the cases of two equal or opposite directions, then in the relation holding between \(\alpha,\beta,\gamma\)
\[p\alpha+q\beta+r\gamma=0 \tag{5.}\]
the coefficients are different from 0 and determined as regards their ratios. By multiplication of (5.) by \(\alpha\) and by \(\gamma\) respectively one obtains
\[ p+q\cos c+r\cos b=0, \qquad p\cos b+q\cos a+r=0 \]
and from this, by elimination of \(r\),
\[ \begin{aligned} \frac{p}{q} &=\frac{\cos a\cdot\cos b-\cos c}{\sin^2 b}\\ &=\frac{\sin a\cdot\sin b+\cos(a+b)-\cos c}{\sin^2 b}\\ &=\frac{-\sin a\sin b+\cos(a-b)-\cos c}{\sin^2 b}, \end{aligned} \]
hence, since \(\cos c\) must be equal to one of the limits \(\cos(a+b)\), \NFolio{14}{4}\(\cos(a-b)\) given in (4.), \(\frac{p}{q}=\pm\frac{\sin a}{\sin b}\); and likewise \(\frac{p}{r}=\pm\frac{\sin a}{\sin c}\). If \(p,q,r\) have the same sign, one can give the equation (5.) the form
\[ \sin a\cdot\alpha+\sin b\cdot\beta+\sin c\cdot\gamma=0 \]
In this case we must have \(\cos c=\cos(a+b)\), likewise \(\cos a=\cos(b+c)\), \(\cos b=\cos(c+a)\), which is possible only if \(a+b+c=2\pi\). --- If \(r\) has a sign different from that of \(p\) and \(q\), then one has
\[ \sin c\cdot\gamma=\sin a\cdot\alpha+\sin b\cdot\beta, \]
\(\cos c=\cos(a+b)\), but \(\cos a=\cos(b-c)\), \(\cos b=\cos(a-c)\), and therefore \(c=a+b\). In this case \(\gamma\) is composable from \(\alpha\) and \(\beta\) by means of positive numbers; every point of the ray \(\gamma\) therefore lies between points of the rays \(\alpha\) and \(\beta\). We therefore say also that the ray \(\gamma\) lies between the rays \(\alpha\) and \(\beta\).

Accordingly, convexity for ray systems can also be explained as follows: a ray system \(\mathrm A\) is called convex when every ray lying between two rays of \(\mathrm A\) itself belongs to \(\mathrm A\).

If \(\mathrm A\) is an arbitrary point-set, \(c\) a real number, and \(c\mathrm A=\mathrm B\), then, as is immediately seen, the equations \(c\mathrm A'=\mathrm B'\), \(c\overline{\mathrm A}=\overline{\mathrm B}\) hold. If now \(\mathrm A\) is a ray system with origin 0 and \(c>0\), then \(c\mathrm A=\mathrm A\), hence \(c\mathrm A'=\mathrm A'\), \(c\overline{\mathrm A}=\overline{\mathrm A}\), and consequently \(\mathrm A'\) and \(\overline{\mathrm A}\) are also ray systems with origin 0. From this it follows more generally: \emph{If \(\mathrm A\) is a ray system with origin \(\omega\), then the same holds for \(\mathrm A'\) and \(\overline{\mathrm A}\).}

If \(\mathrm A\) is a ray system with origin 0 (which, however, does not consist only of the point 0), \(\gamma\ne0\) a point of \(\mathrm A'\), and if \(\alpha\) runs through the numbers of \(\mathrm A\) different from 0, then it follows from \(|\gamma|\alpha-|\alpha|\gamma=(|\gamma|-|\alpha|)\alpha+|\alpha|(\alpha-\gamma)\) that \(\bigl||\gamma|\alpha-|\alpha|\gamma\bigr|\leq2|\alpha|\,|\alpha-\gamma|\), hence
\[ \left|\frac{|\gamma|}{|\alpha|}\alpha-\gamma\right|\leq2|\alpha-\gamma| \]
Since now \(|\alpha-\gamma|\) can be arbitrarily small, the same holds for \(\left|\frac{|\gamma|}{|\alpha|}\alpha-\gamma\right|\), and since \(\frac{|\gamma|}{|\alpha|}\alpha\) belongs to \(\mathrm A\) and has the absolute value \(|\gamma|\), the result is:

\emph{If in every neighborhood of a point \(\gamma\) there lie points of the ray system \(\mathrm A\), then in every neighborhood of \(\gamma\) there also lie such points of \(\mathrm A\) as have the same distance from the origin of the ray system as \(\gamma\).}

\NFolio{14}{5}Let \(\mathrm A\) be a ray system with origin 0, \(\mathrm A_1\) the system of the directions of its rays, that is, the intersection of \(\mathrm A\) with the unit sphere (= set of all points of absolute value 1). Since the latter represents a closed point-set, \(\mathrm A_1\) must also be closed when \(\mathrm A\) is closed. If, on the other hand, \(\mathrm A_1\) is assumed to be closed, and if \(\gamma\ne0\) is any point of \(\mathrm A'\), then the direction \(\frac{\gamma}{|\gamma|}\) also belongs to \(\mathrm A'\). By the theorem last proved there must therefore also be points of \(\mathrm A_1\) in every neighborhood of \(\frac{\gamma}{|\gamma|}\). \(\frac{\gamma}{|\gamma|}\) accordingly itself belongs to \(\mathrm A_1\), hence also to \(\mathrm A\), and consequently \(\gamma\) also belongs to \(\mathrm A\). Since the latter also holds in the case \(\gamma=0\), \(\mathrm A\) is closed. \emph{A ray system is} therefore \emph{closed if and only if the system of its directions is closed.} --- From the equations holding for two directions \(\alpha,\beta\)
\[ (\alpha-\beta)^2=2(1-\alpha\beta)=2(1-\cos(\alpha,\beta))=4\sin^2\frac{(\alpha,\beta)}{2}, \]
\[ |\alpha-\beta|=2\sin\frac{(\alpha,\beta)}{2}, \]
of which the last shows that \(|\alpha-\beta|\) and \(\angle(\alpha,\beta)\) mutually determine each other uniquely, and that each of these quantities becomes infinitely small together with the other, it follows: \emph{A system of directions is closed if and only if every direction whose angles with the directions of the system have zero as their lower limit itself belongs to the system.}

Let \(\Gamma\) be an arbitrary point-set, \(\omega\) an arbitrary point. The system \(\omega+\mathrm A\) of those rays issuing from \(\omega\) which contain at least \emph{one} point of \(\Gamma\) different from \(\omega\) (if no such rays exist, the point \(\omega\) alone) can be designated as \emph{the smallest ray system containing \(\Gamma\) with the origin \(\omega\)}. Let us assume that \(\Gamma\) is absolutely bounded and closed and that \(\omega\) does not belong to the system \(\Gamma\), and let us consider, understanding by \(\alpha\) a direction not occurring in the ray system \(\mathrm A\), the two real, non-negative and continuous functions \(|\xi-\omega|\) and
\[ \varphi(\xi)=\bigl|(\xi-\omega)-|\xi-\omega|\alpha\bigr|. \]
If we let the variable \(\xi\) run only through the set of numbers \(\Gamma\), then by a known theorem both functions are bounded and attain their upper and lower limits. Let \(g_1\) be the upper limit of \(|\xi-\omega|\), \(g_2\) the lower limit of \(\varphi(\xi)\). \(g_1\) is positive, but so is \(g_2\). For \(\frac{\xi-\omega}{|\xi-\omega|}\) represents the \NFolio{14}{6}direction of the ray of \(\omega+\mathrm A\) passing through \(\xi\), is therefore different from \(\alpha\), and consequently \(\varphi(\xi)\) cannot become 0. It now follows that
\[ \left|\frac{\xi-\omega}{|\xi-\omega|}-\alpha\right| \]
does not fall below the positive value \(\frac{g_2}{g_1}\), and hence that the angle between \(\alpha\) and the directions of the rays of \(\omega+\mathrm A\) remains above a positive limit. The ray system \(\omega+\mathrm A\) is therefore closed, and we obtain the theorem:

\emph{If \(\Gamma\) is an absolutely bounded and closed point-set, and \(\omega\) a point not belonging to \(\Gamma\), then the smallest ray system containing \(\Gamma\) with origin \(\omega\) is closed.}

§ 18. \emph{Ray systems of different stages.}

It may happen that one and the same point-set can be conceived as a ray system in more than one way. Thus, for example, every linear manifold \(\Lambda\) is a ray system as whose origin any point of \(\Lambda\) can be regarded. --- If \(\mathrm B\) is a ray system as whose origin each of the two points \(\omega_1,\omega_2\) can count, and if one puts
\[ \mathrm B=\omega_1+\mathrm A_1=\omega_2+\mathrm A_2, \]
then for \(a>0\)
\[ (\omega_1-\omega_2)+\mathrm A_1=\mathrm A_2=a\mathrm A_2=a[(\omega_1-\omega_2)+\mathrm A_1]=a(\omega_1-\omega_2)+a\mathrm A_1=a(\omega_1-\omega_2)+\mathrm A_1, \]
hence, if \(b\) is likewise \(>0\),
\[ a(\omega_1-\omega_2)+\mathrm A_1=b(\omega_1-\omega_2)+\mathrm A_1 \]
or, if one puts \(a-b=c\), \((1-c)\omega_1+c\omega_2=\omega_3\),
\[\mathrm B=\omega_1+\mathrm A_1=\omega_1-c(\omega_1-\omega_2)+\mathrm A_1=\omega_3+\mathrm A_1. \tag{6.}\]
Thus \(\omega_3\) too can count as an origin of \(\mathrm B\); and since \(c\) can represent every real number, \(\omega_3\) every point of the line joining \(\omega_1\) and \(\omega_2\), it follows: \emph{Those points which can count as the origin of a ray system \(\mathrm B\) form a linear manifold \(\Lambda\).}

We call \(\Lambda\) the \emph{total origin} of \(\mathrm B\), while we designate as ``\emph{origin}'' simply every point of \(\Lambda\), and likewise every linear manifold contained in \(\Lambda\). By the \emph{stage} of a ray system we understand the dimension of its total origin. The ordinary ray systems are thus of the 0th stage.

If we put \(c=1\), it follows from (6.) that
\[ \omega_2+\mathrm A_1=\omega_1+\mathrm A_1=\mathrm B=\omega_2+\mathrm A_2, \qquad \mathrm A_1=\mathrm A_2, \qquad \mathrm B=(\omega_2-\omega_1)+\mathrm B. \]
\NFolio{14}{7}This shows that a ray system \(\mathrm B\) passes into itself under every parallel displacement that puts one point of origin in the place of another, and that the system of the directions of the rays of \(\mathrm B\) is independent of the point of origin to which one refers.

We can conceive the ray systems of higher stage in a somewhat different way. --- A linear manifold \(\Lambda\) of \(r<n\) dimensions, which is obtained as the join of \(r+1\) points \(\alpha_1,\ldots \alpha_{r+1}\), and a point \(\alpha_0\) outside \(\Lambda\) determine a linear manifold \(\mathrm A\) of \(r+1\) dimensions. In the form
\[ c_0\alpha_0+c_1\alpha_1+\cdots+c_{r+1}\alpha_{r+1} \]
with the condition \(c_0+c_1+\cdots+c_{r+1}=1\), the points of \(\mathrm A\) are represented, each once. Corresponding to the three possibilities \(c_0>0\), \(c_0=0\), \(c_0<0\), \(\mathrm A\) breaks up into three systems \(\mathrm A_+\), \(\Lambda\), \(\mathrm A_-\). This division depends only on \(\Lambda\), but not on the special choice of the points \(\alpha\), since every segment joining a point of \(\mathrm A_+\) with one of \(\mathrm A_-\) contains a point of \(\Lambda\), whereas the systems \(\mathrm A_+\) and \(\mathrm A_-\) are convex. The system \(\mathrm A_+'\) comprising \(\mathrm A_+\) and \(\Lambda\) (and likewise \(\mathrm A_-'\)) we designate as a (linear) \((r+1)\)-dimensional half-manifold with the origin \(\Lambda\). It is determined by \(\Lambda\) and one point not lying on \(\Lambda\) (say \(\alpha_0\)). As one sees at once, \(\mathrm A_+'\) is a ray system with the (total) origin \(\Lambda\), and indeed the smallest such system containing \(\alpha_0\). Every ray system with the origin \(\Lambda\) can accordingly also be regarded as a system of \((r+1)\)-dimensional half-manifolds with this origin.

Let \(\mathrm M_1,\mathrm M_2\) be two complementary modules (§ 3), and let, if \(\xi\) is an arbitrary complex number, \(\xi=\xi_1+\xi_2\) represent the decomposition of \(\xi\) into the two ``components'' belonging to \(\mathrm M_1\) and \(\mathrm M_2\) respectively. If \(\eta_1\) runs through the module \(\mathrm M_1\), then from \(\xi_2\eta_1=0\), \(\xi_2\xi_1=0\) it follows that
\[ (\xi-\eta_1)^2=(\xi_2+(\xi_1-\eta_1))^2=\xi_2^2+(\xi_1-\eta_1)^2, \]
and hence further that \(|\xi-\eta_1|\) is a minimum for \(\eta_1=\xi_1\), so that \(\xi_1\) is the projection of \(\xi\) on \(\mathrm M_1\), and similarly \(\xi_2\) the projection of \(\xi\) on \(\mathrm M_2\) (§ 5). --- If one has an equation \(\gamma=p\alpha+q\beta\), then, since \(p\alpha_1+q\beta_1\) belongs to \(\mathrm M_1\) and \(p\alpha_2+q\beta_2\) to \(\mathrm M_2\), and since the sum of the two numbers is \(=\gamma\), it follows that
\[ \gamma_1=p\alpha_1+q\beta_1, \qquad \gamma_2=p\alpha_2+q\beta_2. \]
This shows, among other things, that the projection of a line is a line \NFolio{14}{8}or a point, and hence that the projection of a linear manifold is a linear manifold. One sees further that the projection of a segment becomes a segment of at most the same length or a point, and therefore that every convex point-set projects again to a convex point-set. --- To every point-set \(\Gamma_1\) contained in \(\mathrm M_1\) we can assign a point-set (containing \(\Gamma_1\)) consisting of all points whose projection on \(\mathrm M_1\) belongs to \(\Gamma_1\). We shall denote the set assigned to \(\Gamma_1\) in this way by \(\Gamma_1+\mathrm M_2\), because it consists of all points of the form \(\gamma_1+\mu_2\), where \(\gamma_1\) is an element of \(\Gamma_1\) and \(\mu_2\) an element of \(\mathrm M_2\). If \(\alpha_1,\beta_1\) are two different points of \(\mathrm M_1\), then \(\alpha_1+\mathrm M_2\) and \(\beta_1+\mathrm M_2\) have no common point. If \(\xi=\xi_1+\xi_2\) is an arbitrary point and \(\eta=\alpha_1+\eta_2\) is a variable point of \(\alpha_1+\mathrm M_2\), then, since \((\xi-\eta)^2=(\xi_1-\alpha_1)^2+(\xi_2-\eta_2)^2\) assumes its minimum \((\xi_1-\alpha_1)^2\) for \(\eta_2=\xi_2\), it follows that \(|\xi_1-\alpha_1|\) represents the distance of the point \(\xi\) from \(\alpha_1+\mathrm M_2\). Thus if points of \(\Gamma_1\) lie in every neighborhood of \(\xi_1\), then points of \(\Gamma_1+\mathrm M_2\) lie in every neighborhood of \(\xi\), and conversely. Since, moreover, \(\xi_1\) belongs to \(\Gamma_1\) if and only if \(\xi\) belongs to \(\Gamma_1+\mathrm M_2\), the point-sets \(\Gamma_1\) and \(\Gamma_1+\mathrm M_2\) are either both closed or both not closed. If \(\Gamma_1+\mathrm M_2\) is convex, then \(\Gamma_1\), as the projection of \(\Gamma_1+\mathrm M_2\), must also be convex. Here too, as is seen at once, the converse holds. --- If \(\Gamma_1\) is a ray lying in \(\mathrm M_1\) with origin \(\omega_1\), then \(\Gamma_1+\mathrm M_2\) is a half-manifold with the (total) origin \(\omega_1+\mathrm M_2\), and conversely. --- Let \(\Gamma\) first be an arbitrary point-set, let \(\Gamma_1\) be the projection of \(\Gamma\) on \(\mathrm M_1\), let \(\xi_1\) be a point of \(\mathrm M_1\), and suppose that points of \(\Gamma_1\) lie in every neighborhood of \(\xi_1\). Then there are points in \(\Gamma\) whose distance from \(\xi_1+\mathrm M_2\) is below every prescribed magnitude. If now \(\Gamma\) is assumed closed and absolutely bounded, then, by a known theorem, at least one point of \(\Gamma\) must also lie in \(\xi_1+\mathrm M_2\); hence \(\xi_1\) belongs to \(\Gamma_1\). Thus \(\Gamma_1\) is also closed. That is, \emph{the projection of a closed and absolutely bounded point-set is closed} (and of course also absolutely bounded). --- Retaining the assumptions, and taking \(\omega_1\) to be a point of \(\mathrm M_1\) not belonging to \(\Gamma_1\), so that \(\omega_1+\mathrm M_2\) is any manifold parallel to \(\mathrm M_2\) which contains no point of \(\Gamma\), and denoting by \(\omega_1+\mathrm A_1\) the smallest ray system containing \(\Gamma_1\) with origin \(\omega_1\), it follows from the last theorem in § 17 that \(\omega_1+\mathrm A_1\) is closed. Hence \(\omega_1+\mathrm A_1+\mathrm M_2\) \NFolio{14}{9}is also closed. But \(\omega_1+\mathrm A_1+\mathrm M_2\) consists of all half-manifolds with origin \(\omega_1+\mathrm M_2\) which contain points of \(\Gamma\), and so is the smallest ray system containing \(\Gamma\) with this origin. We therefore obtain the more general theorem: \emph{If \(\Gamma\) is a closed and absolutely bounded point-set, and \(\Lambda(=\omega_1+\mathrm M_2)\) a linear manifold which contains no point of \(\Gamma\), then the smallest ray system containing \(\Gamma\) with the origin \(\Lambda\) is also closed.}

§ 19. \emph{Convex ray systems.}

1. \emph{If \(\Gamma\) is an arbitrary point-set and \(g\) an arbitrary real number, then the set \(\mathrm A\) of all points \(\alpha\) for which \(g\) is an upper bound of \(\alpha\Gamma\) is convex and closed.}

For an inequality of the form \(\gamma\xi\leq g\) defines a half-space, and \(\mathrm A\) is evidently the intersection of all the half-spaces corresponding to the different numbers \(\gamma\) from \(\Gamma\).

2. \emph{If \(\Gamma\) is an arbitrary point-set, then the system \(\mathrm A\) of all points \(\alpha\) for which \(\alpha\Gamma\) is bounded above is a convex ray system with origin 0.}

A convex ray system with origin 0 may plainly be characterized as a point-set \(\mathrm M\) such that, whenever \(\mu_1,\mu_2\) are two (equal or different) elements of \(\mathrm M\) and \(c_1,c_2\) are non-negative numbers, \(c_1\mu_1+c_2\mu_2\) also always belongs to \(\mathrm M\). If now \(\alpha_1,\alpha_2\) are elements of the system \(\mathrm A\) mentioned in our theorem, and if \(g\) denotes an upper bound of \(\alpha_1\Gamma\) and \(\alpha_2\Gamma\), then \((c_1+c_2)g\) is an upper bound of \((c_1\alpha_1+c_2\alpha_2)\Gamma\), whence the assertion follows. --- If \(\alpha\) is an element of \(\mathrm A\) and \(g\) is the upper limit of \(\alpha\Gamma\), then \(\Gamma\) is contained in the half-space defined by the inequality \(\alpha\xi\leq g\), and since this half-space is convex and closed it also contains \(\overline{\Gamma}'\). Thus \(g\) is therefore at the same time the upper limit of \(\alpha\overline{\Gamma}'\). --- Further, if \(c>0\), then \(cg\) is the upper limit of \(\alpha(c\overline{\Gamma})\). If now \(\Gamma\) itself is assumed to be a ray system with origin 0, then \(c\Gamma=\Gamma\), and hence \(cg=g\), \(g=0\). Thus \(\xi\Gamma\) is either unbounded above or has the upper limit 0. It follows from the first theorem of this section that the system \(\mathrm A\) of points \(\alpha\) for which \(\alpha\Gamma\) is bounded above must be closed. This proves the first part of the following theorem:

\NFolio{14}{10}3. \emph{If \(\Gamma\) is a ray system with origin 0, then the system \(\mathrm A\) of all points \(\alpha\) for which \(\alpha\Gamma\) is bounded above is a closed convex ray system with origin 0. If \(\Gamma\) is also closed and convex, then conversely \(\Gamma\) consists of all points \(\gamma\) for which \(\gamma \mathrm A\) is bounded above.}

To prove the second part, we note that for any two points \(\alpha,\gamma\) from \(\mathrm A\) and \(\Gamma\) respectively one must have \(\alpha\gamma\leq0\), since 0 is the upper limit of \(\alpha\Gamma\). It follows that for every \(\gamma\) in \(\Gamma\), \(\gamma \mathrm A\) is bounded above. Conversely, let \(\gamma_1\) be any number for which \(\gamma_1 \mathrm A\) is bounded above, hence (since \(\mathrm A\) is a ray system with origin 0) has 0 as upper limit, and let the inequality \(\delta\xi\leq c\) represent any half-space containing \(\Gamma\). Then \(c\geq0\), \(\delta\Gamma\) is bounded above, and therefore \(\delta\) is an element of \(\mathrm A\); hence \(\gamma_1\delta\leq0\leq c\), so that \(\gamma_1\) is also a point of this half-space. Thus \(\gamma_1\) belongs (§ 11,3.) to the system \(\overline{\Gamma}'=\Gamma\). --- We call \(\mathrm A\) and \(\Gamma\) \emph{complementary ray systems} (a designation which we use only for closed convex ray systems with origin 0). According to the preceding, of two complementary ray systems each contains the numbers which, multiplied by every number of the other, give a non-positive value. Or, geometrically expressed: each contains all the rays (from origin 0) which form a right or obtuse angle with every ray of the other. --- The complementary modules introduced earlier (§ 3) are also complementary ray systems.

The circumstance observed in the proof of 3., that when the ray system \(\Gamma\) with origin 0 is bounded in the direction \(\alpha\), the upper limit of \(\alpha\Gamma\) must be 0, shows that \(\alpha\xi=0\) is the equation of the supporting plane in this direction, and hence that every supporting plane passes through the origin 0 of \(\Gamma\). This gives in general:

4. \emph{Every supporting plane of a ray system passes through its (total) origin.}

We now show:

5. \emph{If a linear manifold \(\mathrm M\) is contained in a convex ray system \(\mathrm A\) and passes through an origin point \(\omega\) of \(\mathrm A\), then the whole manifold \(\mathrm M\) is an origin of \(\mathrm A\).}

In the proof we may assume, without restriction of generality, that \(\omega=0\), so that \(\mathrm M\) is a module and \(\mathrm A\) a convex ray system with \NFolio{14}{11}origin 0. By the characterization of such a ray system given above (p. 9, line 18), if \(\mu\), and therefore also \(-\mu\), belongs to \(\mathrm M\) and \(\alpha\) belongs to \(\mathrm A\), then the points \(\mu+\alpha\) and \(-\mu+\alpha\) must also be contained in \(\mathrm A\). Consequently the point-sets \(\mu+\mathrm A\) and \(-\mu+\mathrm A\) are contained in \(\mathrm A\), and since \(-\mu+\mathrm A\) is part of \(\mathrm A\), \(\mathrm A=\mu+(-\mu+\mathrm A)\) is part of \(\mu+\mathrm A\). It follows that \(\mu+\mathrm A=\mathrm A\), and this equation shows that \(\mu\), that is, every point of \(\mathrm M\), is to be regarded as an origin of \(\mathrm A\).

Let \(\mathrm B\) be the smallest ray system with origin 0 which contains a given point-set \(\mathrm A\). If \(\beta_1,\beta_2\) are two points of \(\mathrm B\) and \(p_1,p_2\) two arbitrary positive numbers, then one can put \(\beta_1=c_1\alpha_1\), \(\beta_2=c_2\alpha_2\), where \(c_1>0\), \(c_2>0\) and \(\alpha_1,\alpha_2\) are points of \(\mathrm A\). If \(\mathrm A\) is convex, then also
\[ \frac{p_1c_1\alpha_1+p_2c_2\alpha_2}{p_1c_1+p_2c_2} \]
belongs to \(\mathrm A\), and hence \(p_1c_1\alpha_1+p_2c_2\alpha_2=p_1\beta_1+p_2\beta_2\) belongs to \(\mathrm B\). This shows that in this case \(\mathrm B\) is also convex. Thus:

6. \emph{If \(\mathrm A\) is a convex point-set, then the smallest ray system \(\mathrm B\) containing \(\mathrm A\) with origin \(\omega\) is also convex.}

\emph{Addendum:} If instead of a point \(\omega\) a linear manifold \(\omega+\mathrm M\) (\(\mathrm M\) a module) is given, the same result follows. For if in this case \(\mathrm B\) denotes the smallest ray system containing \(\mathrm A\) with origin \(\omega+\mathrm M\), and if \(\mathrm A_1,\mathrm B_1,\omega_1\) denote the projections of \(\mathrm A,\mathrm B,\omega\) on the module \(\mathrm N\) complementary to \(\mathrm M\), then (§ 18) \(\mathrm A_1\) is convex, and \(\mathrm B_1\) is the smallest ray system containing \(\mathrm A_1\) with origin \(\omega_1\), hence by 6. convex; consequently \(\mathrm B\) is also convex (§ 18).

Let \(\mathrm A,\mathrm B\) and \(\mathrm M,\mathrm N\) be two pairs of complementary ray systems (thus with 0 as origin point). If \(\mathrm M\) is contained in \(\mathrm A\), then the explanation of complementary systems immediately gives that \(\mathrm B\) must be contained in \(\mathrm N\). If, as we now suppose, \(\mathrm M\) is the total origin of \(\mathrm A\), hence a module and, by theorem 5., the largest module contained in \(\mathrm A\), then \(\mathrm N\) is the smallest module containing \(\mathrm B\) and, since \(\mathrm B\) contains the zero point, is in general the smallest linear manifold containing \(\mathrm B\). If \(s\) denotes the stage of \(\mathrm A\) and \(r\) the dimension of \(\mathrm B\), then \(s\) and \(r\) are at the same time the dimensions of the modules \(\mathrm M\) and \(\mathrm N\), and since these are complementary, \(r+s=n\). --- If \(\mathrm A\) does not comprise the whole space, then \(s<n\), \(r>0\), and from \(\mathrm B\) we can select \(r\) linearly independent numbers \(\beta_1,\ldots \beta_r\). These then form a basis of the module \(\mathrm N\), and the equations \NFolio{14}{12}\[ \beta_i\xi=0\qquad (i=1,\ldots r) \]
therefore have only the numbers of the module \(\mathrm M\) as common solutions. Since moreover for every element \(\alpha\) of \(\mathrm A\),
\[ \beta_i\alpha\leq0\qquad (i=1,\ldots r), \]
it follows that
\[ (\beta_1+\beta_2+\cdots+\beta_r)\alpha\leq0, \]
with equality only when \(\alpha\) belongs to the module \(\mathrm M\). Therefore the plane defined by the equation
\[ (\beta_1+\beta_2+\cdots+\beta_r)\xi=0 \]
is a supporting plane of \(\mathrm A\) and has in common with \(\mathrm A\) only the points of \(\mathrm M\). --- We formulate these results in the two following theorems:

7. \emph{If \(\mathrm A\) and \(\mathrm B\) are complementary ray systems, and if \(s\) denotes the stage of \(\mathrm A\) and \(r\) the dimension of \(\mathrm B\), then \(r+s=n\).}

8. \emph{A convex, closed ray system \(\mathrm A\) which does not comprise the whole space possesses supporting planes which have in common with \(\mathrm A\) only the points of the total origin.}

We shall call such supporting planes ``external supporting planes''. (This designation will be used only for convex closed ray systems).

A convex ray system with origin 0 contains every point which is composable from two, or more generally from finitely many, of its points by means of non-negative coefficients. If now \(\mathrm A\) is an arbitrary point-set and \(\mathrm B\) the system of all points which are composable from finitely many points of \(\mathrm A\) with non-negative numbers, then a convex ray system with origin 0 containing \(\mathrm A\) must also contain \(\mathrm B\). Conversely, \(\mathrm B\) itself has the characteristic properties of such a system. This says:

9. \emph{If \(\mathrm A\) is an arbitrary point-set, then the smallest convex ray system containing \(\mathrm A\) with origin 0 consists of the points composable from finitely many points of \(\mathrm A\) with non-negative coefficients.}

According to § 10,1., no more than \(n\) points from \(\mathrm A\) are needed for the representation of any single point of this system.

§ 20. \emph{Omnidirectional ray systems.}

If through the origin \(\omega\) of a ray system \(\mathrm A\) one lays an arbitrary plane \(\Lambda\), then, provided \(\mathrm A\) is totally unbounded, at least one ray of \(\mathrm A\) will always lie on each side of \NFolio{14}{13}\(\Lambda\). If, on the other hand, \(\mathrm A\) is not totally unbounded, then one may choose \(\Lambda\) as a supporting plane; then one side of \(\Lambda\) is free of rays. For this reason we also call the totally unbounded ray systems \emph{omnidirectional} ray systems\footnote{Cf. my paper cited in the introduction, Arch. f. Math. u. Phys., 3rd series, 14. p. 7.}. A ray system containing an omnidirectional subsystem is, of course, itself omnidirectional. If an omnidirectional ray system \(\mathrm A\) contains no smaller omnidirectional system as a part, that is, if by omitting a single ray of \(\mathrm A\), chosen in any way whatever, omnidirectionality is destroyed, we call \(\mathrm A\) irreducible\footnote{Loc. cit., p. 9.}.

We prove:

1. \emph{In order that a ray system \(\mathrm A\) with origin 0 be omnidirectional, it is necessary and sufficient that one can take from it a finite number of rays}
\[\alpha_1,\alpha_2,\ldots \alpha_m \tag{7.}\]
\emph{among which there are \(n\) linearly independent ones and among which there exists a linear relation with exclusively positive coefficients. The number \(m\) may here be assumed to be \(\leq 2n\).}

We first show that the stated conditions are sufficient. For this purpose we denote by \(\mathrm B\) the assumed system of rays (7.). Then \(\overline{\mathrm B}\) is a convex ray system with origin 0, containing the numbers (7.) and hence also all numbers composable from them by means of positive coefficients. If now \(\gamma\) is an arbitrary number, then, since among the numbers (7.) there occur \(n\) linearly independent ones, one first has an equation
\[\gamma=c_1\alpha_1+\cdots+c_m\alpha_m, \tag{8.}\]
in which negative coefficients may also occur. But since, by our hypothesis, an equation
\[ 0=a_1\alpha_1+\cdots+a_m\alpha_m \]
with exclusively positive coefficients exists, by multiplying this equation by a sufficiently large positive number and adding it to (8.) we obtain a new representation of \(\gamma\) with exclusively positive coefficients. Thus \(\gamma\) is contained in \(\overline{\mathrm B}\), and \(\overline{\mathrm B}\) contains the whole space. It follows \NFolio{14}{14}that \(\mathrm B\) is totally unbounded (§ 11), hence omnidirectional. Therefore the ray system \(\mathrm A\) containing \(\mathrm B\) is also omnidirectional.

Conversely, suppose that \(\mathrm A\) is an omnidirectional ray system. Then \(\overline{\mathrm A}\) contains all points. Since not all rays of \(\mathrm A\) lie in one plane, one may find among them \(n\) linearly independent rays
\[ \alpha_1,\ldots \alpha_n. \]
Using positive coefficients \(a\), form a number
\[\delta=a_1\alpha_1+\cdots+a_n\alpha_n. \tag{9.}\]
Then \(\delta\ne0\), and \(-\delta\), like every number, is contained in \(\overline{\mathrm A}\); hence by § 10,4. it is composable from no more than \(n+1\), and by § 10,1. in fact from \(r\leq n\) numbers
\[ \alpha_{n+1},\ldots \alpha_{n+r} \]
of the system \(\mathrm A\), which of course may be assumed to be non-zero, by means of positive coefficients. We therefore have an equation
\[-\delta=a_{n+1}\alpha_{n+1}+\cdots+a_{n+r}\alpha_{n+r}\qquad(a_{n+1}>0,\ldots a_{n+r}>0), \tag{10.}\]
and from (9.) and (10.) obtain the relation to be proved
\[ a_1\alpha_1+\cdots+a_{n+r}\alpha_{n+r}=0\qquad(a_1>0,\ldots a_{n+r}>0) \]
among the rays \(\alpha_1,\ldots \alpha_{n+r}\). Since here \(n+r\leq2n\), it is also shown that the number denoted by \(m\) in our theorem may be assumed to be \(\leq 2n\). This proves theorem 1. --- Since, by this theorem, the rays \(\alpha_1,\ldots \alpha_{n+r}\) already form an omnidirectional system, and since every omnidirectional system therefore contains one consisting of no more than \(2n\) rays, an irreducible omnidirectional system can consist of at most \(2n\) rays. That it must contain at least \(n+1\) rays follows from the fact that from \(n\) numbers, if negative coefficients are not admitted, not all numbers are composable, and hence \(n\) rays cannot form an omnidirectional system. An omnidirectional system of \(n+1\) rays is therefore necessarily irreducible. One also sees at once how such a system may be constructed: choose \(\alpha_1,\ldots \alpha_n\) linearly independent and \(n+1\) arbitrary positive numbers \(a_0,a_1,\ldots a_n\), and then determine \(\alpha_0\) from the equation
\[ a_0\alpha_0+a_1\alpha_1+\cdots+a_n\alpha_n=0; \]
then the system of the \(n+1\) rays \(\alpha_0,\alpha_1,\ldots \alpha_n\) is omnidirectional. --- An irreducible omnidirectional ray system of \(2n\) elements is formed by \(n\) pairs of opposite rays \NFolio{14}{15}\[ \begin{array}{llll} \alpha_1,&\alpha_2,&\ldots&\alpha_n,\\ \beta_1=-\alpha_1,&\beta_2=-\alpha_2,&\ldots&\beta_n=-\alpha_n \end{array} \]
provided that they do not all lie in one plane. For under this hypothesis \(\alpha_1,\ldots \alpha_n\) are linearly independent, and since
\[ \alpha_1+\cdots+\alpha_n+ \beta_1+\cdots+\beta_n=0, \]
the system is omnidirectional by theorem 1. If, however, one omits a ray, then its opposite ray lies on one side of the plane \(\Lambda\) which one can lay through the remaining rays, while on the other side of \(\Lambda\) no ray is now situated. Thus the system of the \(2n\) rays is irreducible.

We summarize these results once more in the theorem:

2. \emph{In every omnidirectional ray system (also in every one containing infinitely many rays) there is contained at least \emph{one} irreducible one. Such a system consists of at least \(n+1\) and at most \(2n\) rays; and there exist irreducible omnidirectional ray systems of \(n+1\) rays and such systems of \(2n\) rays.}

We add moreover the following theorem:

3. \emph{If an omnidirectional ray system \(\Gamma\) contains no (irreducible) omnidirectional ray system of fewer than \(2n\) elements, then it consists of \(n\) pairs of opposite rays.}

\emph{Proof:} Let the ray system \(\Gamma\) satisfy the hypotheses of theorem 3. and have the zero point as origin. By theorem 2. there is then contained in \(\Gamma\) an irreducible omnidirectional ray system \(\mathrm A\) consisting of \(2n\) rays. We denote by \(\alpha_1,\ldots \alpha_n\) \(n\) linearly independent rays from \(\mathrm A\), the others by \(\alpha_{n+1},\ldots \alpha_{2n}\), and put \(-\alpha_{n+k}=\beta_k\) \((k=1,\ldots n)\). We further denote by \(\mathrm A_1\) and \(\mathrm B_1\) respectively the set of all points
\[ c_1\alpha_1+ \cdots+c_n\alpha_n\quad\hbox{and}\quad c_1\beta_1+ \cdots+c_n\beta_n \]
with positive (non-vanishing) coefficients \(c\). The point-sets \(\mathrm A_1\) and \(\mathrm B_1\) are convex, and \(\mathrm A_1\) is \(n\)-dimensional. Let now
\[\gamma=c_1\alpha_1+\cdots+c_n\alpha_n \tag{11.}\]
be an arbitrary point of \(\mathrm A_1\). Then \(\gamma\ne0\), and, since \(\mathrm A\) is omnidirectional, \(-\gamma\) can be composed from \(n\) or fewer than \(n\) of the numbers \(\alpha_1,\ldots \alpha_{2n}\) by means of positive coefficients. We therefore have an equation
\[-\gamma=c_{n+1}\gamma_1+\cdots+c_{n+r}\gamma_r\qquad(c_{n+1}>0,\ldots c_{n+r}>0), \tag{12.}\]
where the numbers \(\gamma_1,\ldots \gamma_r\) occur among the numbers \(\alpha_1,\ldots \alpha_{2n}\) and \(r\leq n\). From (11.), (12.) it follows that \NFolio{14}{16}\[ c_1\alpha_1+ \cdots+c_n\alpha_n+c_{n+1}\gamma_1+ \cdots+c_{n+r}\gamma_r=0, \]
and hence, by theorem 1., that the rays \(\alpha_1,\ldots \alpha_n,\gamma_1,\ldots \gamma_r\) form an omnidirectional system. But since this is part of the irreducible system \(\mathrm A\), it must be identical with \(\mathrm A\). We therefore obtain \(r=n\), and, since the order of the elements has not yet been fixed, may assume
\[ \gamma_1=\alpha_{n+1}=-\beta_1,\ldots \gamma_n=\alpha_{2n}=-\beta_n. \]
Equation (12.) now becomes
\[ \gamma=c_{n+1}\beta_1+ \cdots+c_{2n}\beta_n, \]
and this shows that \(\gamma\) belongs to the point-set \(\mathrm B_1\). Thus \(\mathrm A_1\) is part of \(\mathrm B_1\), and therefore \(\mathrm B_1\) is also \(n\)-dimensional; we can now show in exactly the same way that \(\mathrm B_1\) is contained in \(\mathrm A_1\), hence that \(\mathrm A_1=\mathrm B_1\).

Every arbitrary number \(\gamma\) can be represented in the form
\[ \gamma=a_1\alpha_1+\cdots+a_n\alpha_n, \]
and likewise in the form
\[ \gamma=b_1\beta_1+ \cdots+b_n\beta_n, \]
when the coefficients are subject to no restriction. Both representations are uniquely determined. If in the one all coefficients turn out positive, then \(\gamma\) belongs to \(\mathrm A_1=\mathrm B_1\), and the coefficients in the other representation are likewise all positive. --- Now let
\[ \gamma'=a'_1\alpha_1+\cdots+a'_n\alpha_n=b'_1\beta_1+\cdots+b'_n\beta_n \]
be an arbitrary number from \(\mathrm A_1=\mathrm B_1\), so that \(a'_i>0\), \(b'_i>0\) \((i=1,\ldots n)\), and let
\[ \gamma=a_1\alpha_1+\cdots+a_n\alpha_n=b_1\beta_1+\cdots+b_n\beta_n \]
be an entirely arbitrary number. Then for each \(x\) one obtains
\[ \gamma'+x\gamma=(a'_1+xa_1)\alpha_1+ \cdots+(a'_n+xa_n)\alpha_n=(b'_1+xb_1)\beta_1+ \cdots+(b'_n+xb_n)\beta_n. \]
If a coefficient \(b_i\) is negative, then for large positive \(x\) also \(b'_i+xb_i<0\), and hence not all coefficients \(a'_k+xa_k\) can be positive. But from \(a'_k+xa_k\leq0\) it follows that \(a_k<0\); that is, a negative coefficient \(a_k\) must also occur. Consider now a number
\[\gamma_1=a_1\alpha_1+\cdots+a_k\alpha_k=b_1\beta_1+ \cdots+b_n\beta_n, \tag{13.}\]
where \(a_1>0,\ldots a_k>0\), \(a_{k+1}=0,\ldots a_n=0\); then no coefficient \(b\) can be negative. This also holds if we represent the numbers \(\alpha_1,\ldots \alpha_k\) themselves in the form
\[\alpha_i=c_{i1}\beta_1+ \cdots+c_{in}\beta_n\qquad(i=1,\ldots k). \tag{14.}\]
The numbers \(\alpha_1,\ldots \alpha_k\) are linearly independent; hence in the equations (14.) at least \(k\) of the numbers \(\beta\) must actually (that is, \NFolio{14}{17}with non-vanishing, hence positive coefficients) occur. Since we can obtain equation (13.) from equations (14.) by multiplying them by the positive numbers \(a_1,\ldots a_k\) and adding, the number \(l\) of positive coefficients \(b_i\) in (13.) must be greater than or equal to \(k\). Since in the same way \(k\geq l\) can be proved, one must have \(k=l\). Applied to the case \(k=1\), this shows that each of the numbers \(\alpha_i\) agrees, up to a positive factor, with one of the numbers \(\beta_i\). Thus the rays \(\alpha_1,\ldots \alpha_n\) are, apart from their order, identical with the rays \(\beta_1=-\alpha_{n+1},\ldots \beta_n=-\alpha_{2n}\), and hence it is shown that the system \(\mathrm A\) is composed of \(n\) pairs of opposite rays.

Let now \(\delta\) be any ray with origin 0 not belonging to \(\mathrm A\),
\[ \delta=a_1\alpha_1+\cdots+a_n\alpha_n. \]
Then the number \(k\) of non-vanishing coefficients \(a\) is greater than or equal to 2. Without loss of generality we may assume \(a_1\ne0,\ldots a_k\ne0\); further put \(|a_i|=c_i\) \((i=1,\ldots k)\) and \(\alpha_i=\gamma_i\) or \(=-\gamma_i\) \((i=1,\ldots n)\) according as \(a_i\geq0\) or \(<0\). Then one obtains
\[ \delta=c_1\gamma_1+\cdots+c_k\gamma_k. \]
Here the coefficients \(c_1,\ldots c_k\) are all \(>0\), and
\[ \gamma_1,\ldots \gamma_n, -\gamma_1,\ldots -\gamma_n \]
are, in new notation, again the \(2n\) rays of \(\mathrm A\). If \(k<n\), choose in addition \(n-k\) arbitrary positive numbers \(c_{k+1},\ldots c_n\); then
\[ \delta+c_{k+1}\gamma_{k+1}+ \cdots+c_n\gamma_n+c_1\cdot(-\gamma_1)+ \cdots+c_n\cdot(-\gamma_n)=0, \]
and from this equation it follows by theorem 1. that the \(2n-k+1\) rays
\[ \delta, \gamma_{k+1},\ldots \gamma_n, -\gamma_1,\ldots -\gamma_n \]
form an omnidirectional ray system. Except for \(\delta\), all these rays belong to \(\mathrm A\), hence also to \(\Gamma\). If \(\delta\) too belonged to \(\Gamma\), then \(\Gamma\) would contain an omnidirectional ray system of \(2n-k+1\), that is, of fewer than \(2n\) elements. Since this contradicts the hypothesis, it is thereby shown that a ray \(\delta\) not contained in \(\mathrm A\) cannot belong to \(\Gamma\) either. Consequently \(\Gamma=\mathrm A\), and theorem 3. is proved\footnote{For a synthetic derivation of all irreducible ray systems in the cases \(n=2\) and \(n=3\), cf. loc. cit., pp. 9--17.}.

§ 21. \emph{Relatively omnidirectional ray systems.}

A ray system \(\mathrm A\) with origin \(\omega\) shall be called \emph{relatively omnidirectional} if there exists at least one linear (at least one-dimensional\NFolio{14}{18}) manifold \(\Lambda\) through \(\omega\) of such a kind that on each side of every plane through \(\omega\) which does not contain \(\Lambda\) there lies at least one ray of the system \(\mathrm A\) contained in \(\Lambda\). To be more precise, we shall say that \(\mathrm A\) is \emph{omnidirectional within \(\Lambda\)}. Every omnidirectional ray system also counts as relatively omnidirectional; for the conditions imposed on \(\Lambda\) are fulfilled for such a system if one takes \(\Lambda\) to be the whole space. --- In particular, every ray system containing two opposite rays is relatively omnidirectional. --- If \(\omega_1+\mathrm A\) is a ray system of higher stage and \(\omega_1\) and \(\omega_2\) are origin points, then \(\omega_1+\mathrm A=\omega_2+\mathrm A\) (§ 18.), from which one sees that, for deciding the question whether a ray system is relatively omnidirectional or not, it is immaterial which origin point is taken as basis.

If the ray system \(\mathrm A\) is omnidirectional within the \(r\)-dimensional manifold \(\Lambda\), then the part \(\mathrm B\) of \(\mathrm A\) which falls into the manifold \(\Lambda\) is also omnidirectional within \(\Lambda\). A plane \(\mathrm M\) through the origin \(\omega\) and not containing \(\Lambda\) cuts \(\Lambda\) in a linear manifold \(\mathrm M_1\) of \(r-1\) dimensions; likewise every \((r-1)\)-dimensional manifold \(\mathrm M_1\) lying in \(\Lambda\) and passing through \(\omega\) can be obtained as the intersection of \(\Lambda\) and a plane \(\mathrm M\). Two points, or two rays issuing from \(\omega\), which belong to \(\Lambda\), lie on different sides of \(\mathrm M_1\) when they lie on different sides of \(\mathrm M\), and conversely. For the ray system \(\mathrm B\) lying in \(\Lambda\) and omnidirectional within \(\Lambda\), the theorems proved in the preceding section for omnidirectional ray systems must therefore hold; only the space \(\mathrm P\) is everywhere to be replaced by \(\Lambda\) and \(n\) by \(r\). In particular the equation \(\overline{\mathrm B}=\Lambda\) holds. Further, there must --- if we again assume 0 as origin --- exist in \(\mathrm B\) finitely many rays \(\beta_1,\ldots \beta_m\), among which at least \(r\) are linearly independent, and among which there is a relation \(c_1\beta_1+ \cdots+c_m\beta_m=0\) with exclusively positive coefficients. At the same time this proves the necessity of the condition stated in the following theorem:

1. \emph{In order that a ray system \(\mathrm A\) with origin 0 be relatively omnidirectional, it is necessary and sufficient that \(\mathrm A\) contain a finite system of rays}
\[ \alpha_1,\alpha_2,\ldots \alpha_m \]
\emph{among which there exists a relation \(c_1\alpha_1+ \cdots+c_m\alpha_m=0\) with exclusively positive coefficients.}

\NFolio{14}{19}By § 10,2. one may moreover prescribe that \(m\leq n+1\). --- To show that the stated condition is sufficient, suppose that among the numbers \(\alpha_1,\alpha_2,\ldots \alpha_m\) there are \(r\) and no more linearly independent ones. The numbers \(\alpha_1,\ldots \alpha_m\) then form the basis of an \(r\)-dimensional module \(\mathrm M\), and it follows exactly as in the proof of theorem § 20,1. that every number of this module is composable from \(\alpha_1,\ldots \alpha_m\) by means of positive coefficients; hence the rays \(\alpha_1,\ldots \alpha_m\) form a system omnidirectional within \(\mathrm M\), and consequently \(\mathrm A\) is relatively omnidirectional.

If a ray system \(\mathrm A\) is omnidirectional within a linear manifold \(\Lambda\) (passing through its origin), then a plane through the origin and not containing \(\Lambda\) cannot be a supporting plane of \(\mathrm A\). Since, further, the planes through \(\Lambda\) contain rays of \(\mathrm A\), it follows that \emph{a relatively omnidirectional ray system has no supporting plane free of rays.} It is now important that, on restriction to \emph{closed} ray systems, the converse also holds:

2. \emph{If a closed ray system \(\mathrm A\) has no supporting plane free of rays, then it is relatively omnidirectional.}

\emph{Proof:} If \(\mathrm A\) has no supporting plane, then \(\mathrm A\) is omnidirectional. Thus only the case remains to be discussed in which supporting planes do exist, but in every supporting plane there lies at least one ray of \(\mathrm A\). We take 0 as the origin of \(\mathrm A\) and denote by \(\mathrm A_0\) the intersection of \(\mathrm A\) with the unit sphere (the system of the directions of the rays of \(\mathrm A\)). \(\mathrm A_0\) is absolutely bounded and, like \(\mathrm A\), closed. --- We now consider systems of (finitely many) numbers in a definite order
\[\beta_1,\beta_2,\ldots \beta_r, \tag{15.}\]
which satisfy the following conditions:
\Li{1)}{\emph{the numbers \(\beta_1,\ldots \beta_r\) are linearly independent;}}
\Li{2)}{\emph{there is in \(\mathrm A_0\) at least one number \(\alpha\) for which the products}
\[\beta_1\alpha,\ldots \beta_r\alpha \tag{16.}\]
\emph{all vanish;}}
\Li{3)}{\emph{if there are in \(\mathrm A_0\) numbers \(\alpha\) for which the products (16.) do not all vanish, then for every such number \(\alpha\) the first non-vanishing product has a negative value.}}

\NFolio{14}{20}First one sees that systems of this kind really exist. For if \(\beta_1\) denotes a direction in which \(\mathrm A\) is bounded, then \(\beta_1\xi=0\) is the equation of the supporting plane in direction \(\beta_1\); for every number \(\alpha\) from \(\mathrm A_0\) one has \(\beta_1\alpha\leq0\), and \(\beta_1\alpha=0\) when for \(\alpha\) one substitutes the direction of a ray falling into the supporting plane. Thus the number \(\beta_1\) by itself forms a system satisfying conditions 1), 2), 3). --- One further sees that the number \(r\) of elements of such a system must be \(<n\), because for \(r=n\) the conditions 1), 2) are incompatible. --- Now let (15.) be any system satisfying conditions 1), 2), 3). Let \(\mathrm A_k\) \((k=1,\ldots r)\) denote the system of those numbers from \(\mathrm A_0\) which satisfy the equations
\[ \beta_1\xi=0, \beta_2\xi=0,\ldots \beta_k\xi=0, \]
and let \(\delta\) be any number not composable from \(\beta_1, \beta_2,\ldots \beta_k\). The systems \(\mathrm A_k\) are, as intersections of closed point-sets, themselves closed and, as parts of the absolutely bounded system \(\mathrm A_0\), themselves absolutely bounded. Hence, when the complex variable \(\xi\) runs through one of the systems \(\mathrm A_k\) \((k=0,1,\ldots r)\), the continuous function \(\delta\xi\) is bounded and attains its upper limit. If the upper limit of \(\delta \mathrm A_k\) is denoted by \(g_k\), then
\[ g_0\geq g_1\geq \cdots \geq g_r, \]
since each system in the sequence \(\mathrm A_0,\mathrm A_1,\ldots \mathrm A_r\) contains the following one. --- Our next aim is to prove that \(g_r\geq0\) must hold. We carry out this proof by induction, thus assuming either that \(r=1\), or that \(r>1\) and that the proof has already been given for every system of fewer than \(r\) numbers satisfying conditions 1), 2), 3). We also argue indirectly; we suppose that \(g_r<0\), say
\[ g_r=-2p, \qquad p>0. \]
We then denote by \(\Gamma\) the system of all those numbers from \(\mathrm A_{r-1}\) which satisfy the condition \(\delta\xi\geq-p\). The system \(\Gamma\) may be empty; but if it is not empty, then, as the intersection of the half-space defined by the inequality \(\delta\xi\geq-p\) with \(\mathrm A_{r-1}\), it is a closed and absolutely bounded point-set having no point in common with \(\mathrm A_r\). For every number \(\xi\) from \(\Gamma\) one has, in the case \(r>1\), since it belongs to \(\mathrm A_{r-1}\) but not to \(\mathrm A_r\),
\[ \beta_1\xi=0,\ldots \beta_{r-1}\xi=0, \]
\NFolio{14}{21}whereas \(\beta_r\xi\ne0\) and therefore, by 3),
\[ \beta_r\xi<0. \]
This last conclusion also holds in the case \(r=1\). From this, and since \(\Gamma\) is closed and absolutely bounded, it follows that \(\beta_r\Gamma\) has a negative upper limit. We denote it by \(-h\); further, let \(q\) be a number which, if \(m\) is the upper limit of \(\delta\Gamma\), is to satisfy \(q>\frac{|m|}{h}\), while if \(\Gamma\) is empty it is to satisfy \(q\geq0\), and otherwise is arbitrary. Now consider the expression
\[ (\delta+q\beta_r)\xi, \]
where \(\xi\) runs through the set \(\mathrm A_{r-1}\). Then, in the case \(r>1\), \(\beta_1\xi=0,\ldots \beta_{r-1}\xi=0\), and consequently by condition 3) always \(\beta_r\xi\leq0\). This again also holds in the case \(r=1\). If, moreover, \(\xi\) is an element of \(\Gamma\), then \(\delta\xi\leq m\leq |m|\), \(\beta_r\xi\leq -h\)
\[ (\delta+q\beta_r)\xi\leq |m|-qh<|m|-\frac{|m|}{h}h=0, \]
so that \((\delta+q\beta_r)\xi<0\). If \(\xi\) is not an element of \(\Gamma\), then \(\delta\xi<-p\), \(\beta_r\xi\leq0\), hence likewise \((\delta+q\beta_r)\xi<0\). Thus, if we put
\[ \delta+q\beta_r=\delta', \]
then \(\delta'\mathrm A_{r-1}\) has a negative upper limit. In the case \(r=1\) this is impossible, since otherwise the equation \(\delta'\xi=0\) would represent a supporting plane of \(\mathrm A\) containing no ray. Thus the asserted inequality \(g_r\geq0\) is proved for the case \(r=1\). If, however, \(r>1\), then the numbers
\[ \beta_1,\ldots \beta_{r-1} \]
form a system which likewise satisfies conditions 1), 2), 3). But then, since \(\delta'=\delta+q\beta_r\) is not composable from \(\beta_1,\ldots \beta_r\), and a fortiori not from \(\beta_1,\ldots \beta_{r-1}\), \(\delta'\mathrm A_{r-1}\) cannot have a negative upper limit, because our assertion is to be regarded as proved for the case \(r-1\). Hence the inequality \(g_r\geq0\) is proved.

If \(g_r=0\), then \(\delta\xi\), when \(\xi\) runs through the system \(\mathrm A_r\), that is, through all those numbers from \(\mathrm A_0\) for which \(\beta_1\xi,\ldots \beta_r\xi\) vanish, assumes the value 0 at least once but never a positive value. From this, and since \(\beta_1,\ldots \beta_r,\delta\) are linearly independent, it follows that these \(r+1\) numbers likewise satisfy conditions 1), 2), 3). --- We shall now assume, however, that the system \(\beta_1,\ldots \beta_r\) is already one with as many elements as possible. Then \(g_r>0\) must hold. \NFolio{14}{22}Let now \(\mathrm M\) denote the module with basis \(\beta_1,\ldots \beta_r\), \(\mathrm N\) the module complementary to \(\mathrm M\), and \(\Lambda\) a plane through the zero point not containing the module \(\mathrm N\). Then \(\Lambda\) is represented by an equation \(\delta\xi=0\), where \(\delta\) (and therefore also \(-\delta\)) is not composable from \(\beta_1,\ldots \beta_r\). Hence in \(\mathrm A_r\) there is an element \(\alpha_1\) for which \(\delta\alpha_1>0\), and likewise an element \(\alpha_2\) for which \(-\delta\alpha_2>0\). Now \(\mathrm A_r\) is the intersection of \(\mathrm A_0\) and \(\mathrm N\); thus \(\alpha_1\) and \(\alpha_2\) are the directions of two rays of \(\mathrm A\) lying in \(\mathrm N\), and these rays lie on both sides of the plane \(\Lambda\). Hence \(\mathrm A\) is omnidirectional within \(\mathrm N\), hence a relatively omnidirectional ray system. --- Thus theorem 2. is proved.

Let \(\mathrm A\) be an arbitrary point-set and let \(\omega\) be a point not belonging to \(\mathrm A\). We put \(\mathrm A=\omega+\mathrm A_1\) and denote by \(\mathrm B=\omega+\mathrm B_1\) the smallest ray system containing \(\mathrm A\) with origin \(\omega\). Then \(\mathrm B_1\) is the smallest ray system containing \(\mathrm A_1\) with origin 0, and the rays of this system are denoted by the numbers of \(\mathrm A_1\) (among which 0 does not occur). An equation among numbers \(\alpha_1,\ldots \alpha_m\) from \(\mathrm A_1\),
\[ c_1\alpha_1+ \cdots+c_m\alpha_m=0, \]
with positive coefficients would express the fact that \(\mathrm B_1\), and hence also \(\mathrm B\), is relatively omnidirectional (theorem 1.); but since we may make the sum of the coefficients equal to 1, it also states the condition that 0 belongs to \(\overline{\mathrm A}_1\), and hence that \(\omega\) belongs to \(\overline{\mathrm A}\). Thus follows:

3. \emph{The smallest convex point-set \(\overline{\mathrm A}\) containing a point-set \(\mathrm A\) consists of all points of \(\mathrm A\) and of those points \(\omega\) for which the smallest ray system containing \(\mathrm A\) with origin \(\omega\) is relatively omnidirectional.}

Let now \(\omega\) be a point not belonging to \(\overline{\mathrm A}\), so that the smallest ray system \(\mathrm B\) containing \(\mathrm A\) with origin \(\omega\) is not relatively omnidirectional. If we now suppose \(\mathrm A\) to be closed and absolutely bounded, then \(\mathrm B\) is closed (§ 17), and one can lay through \(\omega\) a supporting plane \(\Lambda\) of \(\mathrm B\) (theorem 2.) which contains no ray of \(\mathrm B\) and hence no point of \(\mathrm A\). If \(\alpha\) is a point of \(\mathrm A\) whose distance from \(\Lambda\) is a minimum, then the plane through \(\alpha\) parallel to \(\Lambda\) bounds a half-space which contains \(\mathrm A\), and hence also \(\overline{\mathrm A}\), but not \(\omega\). Thus \(\omega\) does not belong to \(\overline{\mathrm A}'\) either, and hence \(\overline{\mathrm A}=\overline{\mathrm A}'\). Therefore:

4. \emph{If \(\mathrm A\) is a closed and absolutely bounded point-set, then \(\overline{\mathrm A}\) is also closed.}

In a similar way we show:

5. \emph{If \(\mathrm A\) is a closed ray system and not relatively omnidirectional, then \(\overline{\mathrm A}\) is also closed.}

\NFolio{14}{23}In the proof we take 0 as the origin of \(\mathrm A\) and lay through 0 a supporting plane \(\Lambda\) which contains no ray of \(\mathrm A\) and hence no point of the system \(\mathrm A_0\) comprising the directions of the rays of \(\mathrm A\). \(\mathrm A_0\) is closed and absolutely bounded; the same is true of \(\overline{\mathrm A}_0\). If \(\alpha\) is a point of \(\mathrm A_0\) whose distance from \(\Lambda\) is a minimum, then, as in the preceding proof, we conclude that the plane through \(\alpha\) parallel to \(\Lambda\) bounds a half-space which contains \(\mathrm A_0\), hence also \(\overline{\mathrm A}_0\), but not the zero point. Accordingly, the smallest ray system \(\mathrm B\) containing \(\overline{\mathrm A}_0\) with origin 0 is closed and convex. \(\mathrm B\) contains \(\mathrm A_0\), hence also \(\mathrm A\) and \(\overline{\mathrm A}\). Conversely, every convex ray system containing \(\mathrm A\) must contain \(\mathrm A_0\), hence also \(\overline{\mathrm A}_0\), hence also \(\mathrm B\). Thus \(\mathrm B\) is contained in \(\overline{\mathrm A}\), and therefore \(\mathrm B=\overline{\mathrm A}\). Since \(\mathrm B\) is closed, theorem 5. is proved.

To show that in theorem 4. the words ``and absolutely bounded'' may not be omitted (if \(n>1\)), we consider a closed but not absolutely bounded point-set \(\mathrm A\) consisting of a plane \(\Lambda\) and a point \(\omega\) outside \(\Lambda\). If \(\Lambda_1\) is the plane parallel to \(\Lambda\) through \(\omega\), then \(\overline{\mathrm A}'\) consists of \(\Lambda\), \(\Lambda_1\), and all points between these planes, whereas \(\overline{\mathrm A}\) contains, of the points of the plane \(\Lambda_1\), only the point \(\omega\), and hence is not closed.

That the addition ``and not relatively omnidirectional'' in theorem 5. is likewise indispensable (if \(n\geq3\)) is shown by the following example, whose geometric interpretation and more exact calculation we leave to the reader. Let \(\alpha\) and \(\beta\) be two perpendicular directions. The points \(\xi\) which satisfy at least one of the two inequalities
\[ (\alpha+\beta)\xi\geq |\xi|, \qquad (\alpha-\beta)\xi\geq |\xi| \]
constitute a closed ray system \(\Gamma\), but one which is relatively omnidirectional. Those points \(\xi\) which satisfy the equation \(\alpha\xi=0\) but are not of the form \(c\beta\) then belong to the point-set \(\overline{\Gamma}'\), but not to \(\overline{\Gamma}\). Thus \(\overline{\Gamma}\) is not closed.

§ 22. \emph{Series of decided divergence.}

We now turn again to investigations about series, and in doing so shall have occasion to apply the results just derived. In what follows we frequently use capital letters to denote series in which the order of the terms must be carefully observed. Lower-case letters, as before, denote individual numbers.

\NFolio{14}{24}If \(A\) and \(B\) denote two series, then by \(A+B\) and \(A-B\) respectively we shall mean the series obtained by adding, respectively subtracting, the corresponding terms of \(A\) and \(B\); \(pA\) denotes the series obtained from \(A\) by multiplying all terms by \(p\). --- Two series \(A\), \(B\) are to be called \emph{equivalent} if the series \(A-B\) converges; \emph{properly equivalent} if \(A-B\) converges \emph{unconditionally}. One sees at once that these notions of equivalence satisfy the conditions under which alone one is accustomed to introduce the term ``equivalent''. That is, the relation of (proper) equivalence is reciprocal, and if two series are (properly) equivalent to a third, then they are (properly) equivalent to one another. --- What has been said so far is to apply in the same way to real as to complex series and numbers. From now on, however, in the notation we shall again distinguish real and complex quantities by Latin and Greek letters.

We first consider a real series \(C\)
\[ c_0+c_1+ \cdots \]
and put
\[ c_0+c_1+ \cdots+c_k=s_k\qquad(k=0,1, \ldots). \]
If for every real \(p\) an index \(n\) can be determined such that for \(k>n\) always \(s_k>p\) (respectively always \(s_k<p\)), then the series \(C\) is said to \emph{diverge to \(+\infty\)} (respectively \emph{to \(-\infty\)}). If \(C\) diverges to \(+\infty\) or to \(-\infty\), then the same is true for every equivalent series. If the positive (negative) terms of the series \(C\) form a divergent series, then from it one can in the familiar way, by rearranging the terms, produce a series which diverges to \(+\infty\) (respectively to \(-\infty\)). Thus, if \(C\) is to diverge \emph{unconditionally}, that is, also after every rearrangement of the terms, to \(+\infty\), then it is necessary and sufficient that the positive terms of \(C\) form a divergent series and the negative terms (if any exist) a convergent series. If \(C\) diverges unconditionally to \(+\infty\), the same holds for every series properly equivalent to \(C\).

A divergent real series without negative terms will be called, for short, a \emph{positive divergent series}. Such a series diverges unconditionally to \(+\infty\), and so does every series properly equivalent to it. Conversely, if a series \(C\) diverges unconditionally to \(+\infty\), then it is properly equivalent to the positive divergent series obtained by replacing all negative terms of \(C\) by zeros.

\NFolio{14}{25}We say that the series \(C\) \emph{diverges decidedly to \(+\infty\)} if it is equivalent to a positive divergent series (properly or improperly). Every series which diverges unconditionally to \(+\infty\) also diverges decidedly to \(+\infty\). An example showing that the converse of this theorem is not valid is the series
\[ \frac32-\frac14+\frac36-\frac18+\frac3{10}-\frac1{12}+\cdots. \]
It is (improperly) equivalent to the series
\[ \frac12+\frac14+\frac16+\frac18+\frac1{10}+\frac1{12}+\cdots \]
and has a divergent negative component; hence it diverges decidedly, but not unconditionally, to \(+\infty\).

If the series denoted by \(C\)
\[ c_1+c_2+\cdots \]
is positive and divergent, \(p\) a positive number, \(k\) the least index for which
\[ s_k=c_1+c_2+\cdots+c_k>p \]
and if \(D\) denotes the series
\[ c_1+c_2+\cdots+c_{k-1}+(p-s_{k-1})+0+0+0+\cdots, \]
where in the case \(k=1\) one is to put \(s_{k-1}=0\), then \(C\) is equivalent to the positive series \(C_1=C-D\) and \(C_2=C+D\), and the convergent series \(C-C_1\) and \(C-C_2\) have the numbers \(p\) and \(-p\) as their sums. To every series \(C\) decidedly divergent to \(+\infty\) one can therefore find an equivalent positive series \(C_1\) such that \(C-C_1\) has an arbitrarily prescribed sum.

We now come to complex series. A series \(\Gamma\) is to be called \emph{decidedly divergent in the direction \(\alpha\)} if it is equivalent to a series of the form \(C\alpha\), where \(C\) diverges decidedly to \(+\infty\). In this case one has an equation
\[\Gamma=C\alpha+\mathrm B, \tag{17.}\]
where \(\mathrm B\) converges. Multiplication by a direction \(\delta\) gives from (17.) the equation \(\Gamma\delta=C\alpha\delta+\mathrm B\delta\), which shows that the real series \(\Gamma\delta\) is equivalent to \(C\alpha\delta\), and therefore diverges decidedly to \(+\infty\) if \(\angle(\alpha,\delta)<\frac\pi2\), diverges decidedly to \(-\infty\) if \(\angle(\alpha,\delta)>\frac\pi2\), and converges if \(\angle(\alpha,\delta)=\frac\pi2\). Since a direction is uniquely determined by those directions with which it forms acute angles, it also follows that one and the same series cannot \NFolio{14}{26}diverge decidedly in two different directions. --- From (17.), in particular by multiplication by \(\alpha\), one obtains
\[\Gamma\alpha=C+\mathrm B\alpha, \tag{18.}\]
and, multiplying once more by \(\alpha\), \((\Gamma\alpha)\alpha=C\alpha+(\mathrm B\alpha)\alpha\), hence, by (17.),
\[\Gamma-(\Gamma\alpha)\alpha=\mathrm B-(\mathrm B\alpha)\alpha. \tag{19.}\]
Since the series \(\mathrm B\), \(\mathrm B\alpha\), \((\mathrm B\alpha)\alpha\) converge, (18.) says that \(\Gamma\alpha\) is equivalent to \(C\), and so diverges decidedly to \(+\infty\), whereas (19.) shows that \(\Gamma-(\Gamma\alpha)\alpha\) converges. Conversely, for every series \(\Gamma\), if one puts \(\Gamma\alpha=C\) and \(\Gamma-(\Gamma\alpha)\alpha=\mathrm B\), the equation
\[ \Gamma=C\alpha+\mathrm B \]
holds. \emph{Thus, in order that \(\Gamma\) diverge decidedly in the direction \(\alpha\), it is necessary and sufficient that \(\Gamma\alpha\) diverge decidedly to \(+\infty\) and that \(\Gamma-(\Gamma\alpha)\alpha\) converge.}

Let \(\Gamma\) be a series decidedly divergent in the direction \(\alpha\). If there are then two equations \(\Gamma=C\alpha+\mathrm B\), \(\Gamma=C_1\alpha+\mathrm B_1\), where \(C,C_1\) diverge decidedly to \(+\infty\) and \(\mathrm B,\mathrm B_1\) converge, then \(C,C_1\) are equivalent to \(\Gamma\alpha\), and hence also to each other. If \(\beta,\beta_1\) and \(r\) denote the sums of the convergent series \(\mathrm B,\mathrm B_1\) and \(C-C_1\), then from \(\mathrm B_1=\mathrm B+(C-C_1)\alpha\) follows the equation \(\beta_1=\beta+r\alpha\). Conversely, if the representation \(\Gamma=C\alpha+\mathrm B\) and a real number \(r\) are given, then, as shown above, one can find a series \(C_1\) equivalent to \(C\), and which may also be required to be positive, such that the series \(C-C_1\) has the sum \(r\). Putting \(\mathrm B+(C-C_1)\alpha=\mathrm B_1\), one obtains \(\Gamma=C_1\alpha+\mathrm B_1\), and \(\beta+r\alpha\) is the sum of the series \(\mathrm B_1\). As \(r\) runs through the real numbers, \(\beta+r\alpha\) describes a line, one of whose directions is \(\alpha\). \emph{Thus to a series \(\Gamma\) decidedly divergent in the direction \(\alpha\) there belongs a definite line of this direction. The points of this line represent the sums of those series \(\mathrm B\) which are obtained when one writes \(\Gamma\) in the form \(\Gamma=C\alpha+\mathrm B\), where \(C\) denotes a positive divergent series (or also a series decidedly divergent to \(+\infty\)), and \(\mathrm B\) a convergent series.}

If not only the series \(\Gamma\) itself but also every series obtained from it by rearrangement diverges decidedly in the direction \(\alpha\), we say: \(\Gamma\) \emph{diverges unconditionally decidedly in the direction \(\alpha\)}. For this, as is clear from the foregoing, it is necessary and sufficient \NFolio{14}{27}that \(C_1=\Gamma\alpha\) diverge decidedly to \(+\infty\) in every ordering, hence unconditionally to \(+\infty\), and that \(\mathrm B_1=\Gamma-(\Gamma\alpha)\alpha\) converge in every ordering, hence unconditionally. But to \(C_1\) one can find a properly equivalent positive divergent series \(C\). Thus we obtain, as a necessary and, as is immediately seen, also sufficient condition for the unconditionally decided divergence of the series \(\Gamma\) in the direction \(\alpha\), the existence of an equation of the form \(\Gamma=C\alpha+\mathrm B\), where \(C\) denotes a positive divergent series and \(\mathrm B\) an unconditionally convergent series.

\emph{Remark.} In the foregoing the concept of decided divergence in a direction \(\alpha\) was introduced, whereas there was no mention of divergence in the direction \(\alpha\) without qualification. If one wished to introduce this concept, it would be natural to formulate it as follows: ``The series
\[ \gamma_0+\gamma_1+\cdots \]
diverges in the direction \(\alpha\) if the absolute values of the sums
\[ \sigma_k=\gamma_0+\cdots+\gamma_k \]
diverge to \(+\infty\) as \(k\) increases, and if in addition the relation
\[ \lim_{k=\infty}\frac{\sigma_k}{|\sigma_k|}=\alpha \]
holds.'' One easily verifies that the series which are decidedly divergent in the direction \(\alpha\) according to the earlier definition satisfy this condition. A series would then be called unconditionally divergent in the direction \(\alpha\) if, for every ordering of its terms, it diverges in the direction \(\alpha\). But while in the real domain the theorem holds that every series which diverges unconditionally to \(+\infty\) also diverges decidedly to \(+\infty\), a complex series unconditionally divergent in the direction \(\alpha\) need not diverge decidedly in the direction \(\alpha\), as is shown by the series
\[ (\alpha+\beta)+\left(\frac{\alpha}{\sqrt2}+\frac{\beta}{2}\right)+\left(\frac{\alpha}{\sqrt3}+\frac{\beta}{3}\right)+\cdots, \]
where \(\beta\) denotes a direction different from \(\pm\alpha\).

§ 23. \emph{Interlacing of series.}

All terms of two series \(A,B\) can be arranged in many ways into a single series \(C\). If this is done in such a way that from the series \(C\), by deleting all terms belonging to \(B\) or all terms belonging to \(A\), one again obtains the series \(A\) or \(B\) respectively in its original ordering, we say: ``\(C\) has arisen from \(A\) and \(B\) by \emph{interlacing}\NFolio{14}{28}''. The interlacing of more than two series is to be understood correspondingly.

If \(C\) has arisen by interlacing two (unconditionally) convergent series \(A\) and \(B\), then, as is immediately seen, \(C\) is also (unconditionally) convergent, and between the sums \(a,b,c\) of the series \(A,B,C\) there is the relation \(c=a+b\). It follows further: if \(C\) is formed from \(A\) and \(B\) by interlacing, and in \(C\) the terms of \(A\) and \(B\) are replaced by the corresponding terms of two series \(A_1,B_1\), of which \(A_1\) is (properly) equivalent to \(A\) and \(B_1\) to \(B\), then \(C\) also passes into a (properly) equivalent series. --- This holds in the complex domain as in the real one.

In what follows we consider exclusively series whose terms converge to 0. This property is preserved under interlacing of series and under replacement by equivalent ones.

Let \(A,B,C\) be three real series
\[ a_0+a_1+\cdots,\qquad b_0+b_1+\cdots,\qquad c_0+c_1+\cdots \]
which satisfy the conditions \(\lim_{k=\infty}a_k=\lim_{k=\infty}b_k=\lim_{k=\infty}c_k=0\), and suppose \(A\) to be positive divergent and \(B\) negative divergent. Then a simple modification of Riemann's procedure shows that one can interlace \(A,B,C\) into a convergent series with prescribed sum \(s\): begin with \(c_0\); according as \(c_0\leq s\) or \(>s\), let first a group of terms \(a\) follow until the sum has become \(>s\), and then a group of terms \(b\) until the sum is again \(<s\), or vice versa. Then take \(c_1\); after that, according as the value obtained is \(\leq s\) or \(>s\), take first a group of terms \(a\), then a group of terms \(b\), or vice versa, according to the same principle as before. Then take \(c_2\) and proceed in the same way. In this way one is led to a uniquely determined series. If one stops at the end of a group from \(A\) or \(B\), then the deviation from \(s\) is at most equal to the last term; if one stops in the middle of a group from \(A\) or \(B\), and the term immediately preceding this group belongs to \(B\) or \(A\), respectively, then the deviation is at most equal to that term; finally, if one stops in the middle of a group from \(A\) or \(B\) which is immediately preceded by a term \(c\), or directly after a term \(c\), \NFolio{14}{29}then the deviation is at most equal to the absolute value of \(c\) increased by the absolute value of the term preceding \(c\). It follows that the constructed series converges to \(s\). --- The same can be achieved if the series \(A\) and \(B\) are not assumed to be positive or negative divergent, respectively, but only to diverge decidedly to \(+\infty\) and \(-\infty\). For then one can choose a positive series \(A_1\) equivalent to \(A\) and a negative series \(B_1\) equivalent to \(B\) such that the sums of the series \(A-A_1\) and \(B-B_1\) are both 0. If the series \(A_1,B_1,C\) are interlaced by the described procedure into a series with sum \(s\), and if in this series the elements from \(A_1\) and \(B_1\) are replaced by the corresponding ones from \(A\) and \(B\), the desired result is obtained. Thus:

1. \emph{If \(A,B,C\) are real series whose terms converge to 0, and if \(A\) diverges decidedly to \(+\infty\) and \(B\) decidedly to \(-\infty\), then by interlacing the three series one can obtain a convergent series with arbitrarily prescribed sum \(s\).}

We now prove:

2. \emph{If \(A_1,\ldots A_k\) are positive divergent series whose terms converge to 0, \(\alpha_1,\ldots \alpha_k\) arbitrary complex numbers, \(\gamma\) a number which can be composed from \(\alpha_1,\ldots \alpha_k\) by means of positive coefficients, and finally \(\mathrm A_1,\ldots \mathrm A_k\) are series equivalent to the series \(A_1\alpha_1,\ldots A_k\alpha_k\), then from \(\mathrm A_1,\ldots \mathrm A_k\) one can form, by interlacing, a series \(\Gamma\) equivalent to a series of the form \(C\gamma\), where \(C\) is again positive and divergent.}

It is enough to prove the theorem for the special case \(k=2\), since repeated application of the special case plainly gives the general case for arbitrary \(k\). Moreover it is enough to prove the theorem for the case in which the series \(\mathrm A_i\) are identical with the series \(A_i\alpha_i\) \((i=1,\ldots k)\); for then it follows immediately that the same theorem also holds when equivalence, instead of identity, is assumed. --- Let then \(\alpha,\beta,\gamma\) be three complex numbers satisfying an equation
\[ \gamma=p\alpha+q\beta\qquad(p>0,\ q>0), \]
and let \(\mathrm A\) and \(\mathrm B\) be two complex series of the form
\[ \mathrm A=A\alpha,\qquad \mathrm B=B\beta, \]
where \(A\) and \(B\) are positive divergent series whose terms converge to 0. The point is to form from \(\mathrm A\) and \(\mathrm B\), by interlacing, \NFolio{14}{30}a series \(\Gamma\) equivalent to a series of the form \(C\gamma\), where \(C\) again denotes a positive divergent series. We put
\[ p\alpha-q\beta=\delta,\quad \frac1{2p}=k,\quad \frac1{2q}=l. \]
Then
\[ \alpha=k\gamma+k\delta,\quad \beta=l\gamma-l\delta,\quad \mathrm A=kA\gamma+kA\delta,\quad \mathrm B=lB\gamma-lB\delta. \]
Every series formed from \(\mathrm A\) and \(\mathrm B\) by interlacing has the form
\[ \Gamma=P\gamma+Q\delta, \]
where \(P\) has arisen from \(kA\) and \(lB\), and \(Q\) from \(kA\) and \(-lB\), by interlacing. Since \(kA\) and \(lB\) are positive divergent series, \(P\) has this same property in every case; and since the terms of the series converge to 0, the interlacing can be arranged so that \(Q\) comes out convergent. Then \(\Gamma\) is equivalent to \(P\gamma\), and the theorem is proved.

Suppose that the numbers \(\alpha_1,\ldots \alpha_k,\gamma\) occurring in theorem 2. are directions. Then it may be stated as follows:

2a. \emph{If the series \(\mathrm A_1,\ldots \mathrm A_k\), whose terms converge to 0, diverge decidedly in the directions \(\alpha_1,\ldots \alpha_k\), respectively, and if the direction \(\gamma\) can be composed from the directions \(\alpha_1,\ldots \alpha_k\) by means of positive coefficients, then the series can be interlaced into a series which diverges decidedly in the direction \(\gamma\).}

§ 24. \emph{Principal rays of a set of numbers.}

In the following considerations we take as basis an elementary countable system \(\Gamma\) of complex numbers.

If \(\alpha\) is a direction and \(x\) a real value between 0 and \(\pi\) (the limits included), let \(f(\alpha,x)\) denote the sum of the absolute values of those (nonzero) numbers \(\gamma\) of \(\Gamma\) for which \(\angle(\alpha,\gamma)\leq x\)\footnote{The symbol \(\angle(\alpha,\gamma)\), when \(\alpha,\gamma\) are arbitrary nonzero numbers, denotes the angle between the directions \(\frac{\alpha}{|\alpha|}\) and \(\frac{\gamma}{|\gamma|}\).}. If \(\Gamma\) contains no such numbers, then \(f(\alpha,x)\) is to be put equal to 0; if the named absolute values have no finite sum, we write \(f(\alpha,x)=\infty\). \(f(\alpha,\pi)\) is the sum of the absolute values of all numbers in \(\Gamma\). Thus, excluding from now on the case \NFolio{14}{31}of absolute summability, \(f(\alpha,\pi)=\infty\). By \(g(\alpha)\) we denote the greatest number \(x\) of the interval from 0 to \(\pi\) for which \(f(\alpha,x)\) is still finite, or the least one for which \(f(\alpha,x)\) is infinite. Those directions \(\alpha\) for which \(g(\alpha)=0\) are to be called \emph{principal directions}, and the rays from the origin 0 determined by them \emph{principal rays} of the set of numbers \(\Gamma\).

Let \(u\) be the angle of two directions \(\alpha,\beta\), and let \(x\) be a number between 0 and \(\pi-u\). Then every number \(\gamma\) for which \(\angle(\beta,\gamma)\leq x\) also satisfies the inequality \(\angle(\alpha,\gamma)\leq u+x\) (§ 17). Hence \(f(\alpha,u+x)\geq f(\beta,x)\), and therefore \(g(\alpha)\leq g(\beta)+u\). Likewise \(g(\beta)\leq g(\alpha)+u\), so that
\[ |g(\alpha)-g(\beta)|\leq \angle(\alpha,\beta). \]
This shows that \(g(\xi)\) is a continuous function of the direction \(\xi\).

Let \(\mathrm A\) be a closed ray system with origin 0, and let \(\mathrm A_0\) be the system of the directions of its rays. Suppose that \(\mathrm A\) contains no principal ray of \(\Gamma\), so that \(\mathrm A_0\) has no zero of \(g(\xi)\). Then the continuous function \(g(\xi)\) has, within the closed and absolutely bounded point-set \(\mathrm A_0\), a positive minimum \(p\). \(\mathrm A_0\) is contained in the ``\(n\)-dimensional cube'' which comprises the points whose absolute coordinates do not exceed the value 1, and which is therefore bounded by the \(2n\) planes with equations \(\varepsilon_i\xi=\pm1\) \((i=1,\ldots n)\). Taking \(m\) to be a natural number, add also the \(n(2m-1)\) planes with equations
\[ \varepsilon_i\xi=\frac{k}{m}\qquad(i=1,\ldots n;\ k=-m+1,-m+2,\ldots 0,\ldots m-2,m-1). \]
They decompose the cube into \((2m)^n\) subcubes. Points lying on the boundary of several cubes may be counted as belonging to all of them. If \(\alpha\) and \(\beta\) belong to the same subcube, then the absolute coordinates of \(\alpha-\beta\) do not exceed \(\frac1m\); hence the distance \(|\alpha-\beta|\) is \(\leq\frac{\sqrt n}{m}\). Choose, from each of the subcubes which contain points of \(\mathrm A_0\), one such point. We then have a finite number of points \(\alpha_1,\ldots \alpha_s\) of \(\mathrm A_0\) such that for every point \(\alpha\) of \(\mathrm A_0\) at least one of the distances
\[ |\alpha-\alpha_i|\qquad(i=1,\ldots s) \]
is \(\leq\frac{\sqrt n}{m}\). Now \(|\alpha-\alpha_i|=2\sin\frac{(\alpha,\alpha_i)}{2}\). Thus \(i\) can therefore be chosen so that \NFolio{14}{32}\[ \frac{\angle(\alpha,\alpha_i)}{2}\leq\operatorname{arc\,sin}\frac{\sqrt n}{2m} \]
holds. Here the arcus is to be taken between 0 and \(\frac\pi2\). Choose \(m\) so large that \(\operatorname{arc\,sin}\frac{\sqrt n}{2m}<\frac p2\); then, putting \(2\operatorname{arc\,sin}\frac{\sqrt n}{2m}=p'\), it follows that
\[ \angle(\alpha,\alpha_i)\leq p'<p. \]
The absolute value of every number of \(\Gamma\) belonging to the ray system \(\mathrm A\) therefore occurs as a summand in at least one of the expressions
\[ f(\alpha_1,p'),\ldots f(\alpha_s,p'). \]
All these sums are finite, since the values \(g(\alpha_1),\ldots g(\alpha_s)\) are all \(\geq p\) and hence \(>p'\). Thus we obtain:

1. \emph{If a closed ray system \(\mathrm A\) with origin 0 contains no principal ray of the set of numbers \(\Gamma\), then the sum of the absolute values of all those numbers of \(\Gamma\) which belong to \(\mathrm A\) is finite.}

Since \(\Gamma\) is not unconditionally summable, this implies the existence of at least one principal ray. Since the principal directions are the zeros of the continuous function \(g(\xi)\), they, like the principal rays, constitute a closed system. Let therefore \(\alpha\) be a fixed direction and \(\xi\) a variable one, and let \(\xi\) run through the principal directions. Then the continuous function \(\angle(\alpha,\xi)\) has a minimum \(w\). If the real number \(x\) satisfies \(0\leq x<w\), the closed system of directions defined by \(\angle(\alpha,\xi)\leq x\) contains no principal direction, and \(f(\alpha,x)\) is finite. If, however, \(w<x\leq\pi\) and \(\beta\) is a principal ray making angle \(w\) with \(\alpha\), then the sum \(f(\beta,x-w)\) is part of the sum \(f(\alpha,x)\). Since \(f(\beta,x-w)=\infty\), also \(f(\alpha,x)=\infty\). Hence \(g(\alpha)=w\), i.e.

2. \emph{\(g(\alpha)\) is equal to the least of the angles which the direction \(\alpha\) makes with the principal directions.}

As before, let \(\Gamma_*\) denote the system of partial sums of \(\Gamma\). If for a direction \(\alpha\) the real system \(\alpha\Gamma_*\) is bounded above, then its upper limit is equal to the sum of the positive elements of \(\alpha\Gamma\); if \(\alpha\Gamma_*\) is unbounded above, then that sum is divergent. Accordingly we call the direction (or ray) \(\alpha\) in \NFolio{14}{33}the first case a direction of convergence (ray of convergence), in the second a direction of divergence (ray of divergence) of \(\Gamma\).

3. \emph{If \(g(\alpha)<\frac\pi2\), then \(\alpha\) is a direction of divergence; if \(g(\alpha)>\frac\pi2\), then \(\alpha\) is a direction of convergence.}

Indeed, let \(g(\alpha)=u<\frac\pi2\), let \(\beta\) be a principal direction satisfying \(\angle(\alpha,\beta)=u\), let \(v\) be a positive number \(<\frac\pi2-u\), and let \(\delta\) denote each nonzero number of \(\Gamma\) satisfying \(\angle(\beta,\delta)\leq v\). Then \(\sum |\delta|=f(\beta,v)=\infty\), \(\angle(\alpha,\delta)\leq u+v<\frac\pi2\), and \(\alpha\delta=|\delta|\cos(\alpha,\delta)\geq |\delta|\cos(u+v)>0\), so that
\[ \sum\alpha\delta\geq \cos(u+v)\sum |\delta|=\infty. \]
On the other hand, if \(g(\alpha)>\frac\pi2\), and if \(\delta\) denotes each number satisfying \(\angle(\alpha,\delta)\leq\frac\pi2\), or equivalently each number satisfying \(\alpha\delta\geq0\), then from \(\alpha\delta\leq|\delta|\) it follows that \(\sum\alpha\delta\leq\sum|\delta|=f(\alpha,\frac\pi2)\), and hence is finite.

Suppose that a series formed from the elements of the system \(\Gamma\) diverges unconditionally decidedly in the direction \(\alpha\). For the moment denote this series itself by \(\Gamma\) and use the symbolism introduced in § 22. Then we have an equation
\[ \Gamma=C\alpha+\mathrm B, \]
where \(C\) diverges unconditionally to \(+\infty\) and \(\mathrm B\) converges unconditionally. Since the positive terms of \(C\) form a divergent series, the negative ones a convergent series, and \(\mathrm B\xi\) converges unconditionally for every \(\xi\), the positive terms in \(\Gamma\xi=C\alpha\xi+\mathrm B\xi\) form a divergent series if and only if \(\alpha\xi>0\). Thus the rays of convergence of the system \(\Gamma\) constitute the half-space defined by the inequality \(\alpha\xi\leq0\). --- Conversely, suppose that the rays of convergence of the system \(\Gamma\) constitute the half-space \(\alpha\xi\leq0\). If a series formed from the elements of this system is again denoted by \(\Gamma\) and if we put \(\Gamma\alpha=C\), \(\Gamma-C\alpha=\mathrm B\), then, since \(\alpha\) is a direction of divergence and \(-\alpha\) a direction of convergence, \(C=\Gamma\alpha\) will diverge unconditionally to \(+\infty\). Further, for every number \(\eta\) satisfying \(\alpha\eta=0\), since the rays \(\eta\) and \(-\eta\) are both rays of convergence, \(\Gamma\eta\) converges unconditionally. If now \(\xi\) is an arbitrary \NFolio{14}{34}number and one puts \(\alpha\xi=c\), \(\xi-c\alpha=\eta\), then \(\alpha\eta=\alpha\xi-c=0\); hence \(\mathrm B\xi=(\Gamma-C\alpha)(c\alpha+\eta)=c(\Gamma\alpha-C)+\Gamma\eta-C\alpha\eta=\Gamma\eta\) converges unconditionally for every \(\xi\), so that \(\mathrm B\) itself converges unconditionally, and therefore \(\Gamma=C\alpha+\mathrm B\) is unconditionally decidedly divergent in the direction \(\alpha\). Thus:

4. \emph{In order that the series formed from the elements of \(\Gamma\) diverge unconditionally decidedly in the direction \(\alpha\), it is necessary and sufficient that the rays of convergence of \(\Gamma\) constitute the half-space \(\alpha\xi\leq0\).}

Since by theorems 2. and 3. every direction which forms an acute angle with a principal direction is a direction of divergence, and since \(\alpha\) is the only direction which forms no acute angle with any direction satisfying \(\alpha\xi\leq0\), we can also formulate theorem 4. as follows:

4a. \emph{In order that the series formed from the elements of \(\Gamma\) diverge unconditionally decidedly in the direction \(\alpha\), it is necessary and sufficient that \(\alpha\) be the unique principal direction and that all directions perpendicular to \(\alpha\) be directions of convergence.}

Let again \(\Gamma\) be a countable elementary system and \(\alpha\) a principal direction of \(\Gamma\). If we omit from \(\Gamma\) all elements \(\gamma\) for which \(\angle(\alpha,\gamma)\) lies above a fixed positive number, then \(\alpha\) is still a principal direction of the remaining system. The same is true if we omit all elements whose absolute value lies above a fixed positive number, since there are only finitely many such elements. We now arrange the system \(\Gamma\) (omitting the zeros) into an infinite sequence
\[\gamma_0,\gamma_1,\ldots \tag{20.}\]
and denote by
\[c_0+c_1+\cdots+c_k+\cdots \tag{21.}\]
a convergent series of positive monotonically decreasing numbers, whose first term \(c_0\) is already to be \(<1\). We now omit from the elements of the sequence (20.) all those \(\gamma\) for which \(|\gamma|>c_0\) or \(\angle(\alpha,\gamma)>\operatorname{arc\,sin} c_0\) (the arc being taken between 0 and \(\frac\pi2\)). From the remaining sequence \(\Gamma_0\), preserving the order, we take just enough terms so that the sum of their absolute values first exceeds 1. The group of elements so obtained is denoted by \(\Delta_0\). If we omit it, and also all terms \(\gamma\) for which \(|\gamma|>c_1\) or \(\angle(\alpha,\gamma)>\operatorname{arc\,sin} c_1\), from \(\Gamma_0\), \NFolio{14}{35}a sequence \(\Gamma_1\) remains. From this we again take just enough terms so that the sum of their absolute values is \(>1\) (group \(\Delta_1\)); and by omitting in addition the elements \(\gamma\) for which \(|\gamma|>c_2\) or \(\angle(\alpha,\gamma)>\operatorname{arc\,sin} c_2\), we arrive at a sequence \(\Gamma_2\), and so on. The finite sequences \(\Delta_0,\Delta_1,\Delta_2,\ldots\) obtained by this procedure are joined together to form an infinite sequence \(\Delta\). In each partial sequence the sum of the absolute values is \(>1\) and \(<2\), namely \(\leq1+c_k\) in \(\Delta_k\). As \(\delta\) runs through all numbers of \(\Delta\), \(\sum|\delta|=\infty\). For every \(\delta\ne0\) the equations
\[\alpha\delta=|\delta|\cos(\alpha,\delta),\quad (\alpha\delta)^2=\delta^2\cos^2(\alpha,\delta), \tag{22.}\]
\[ \begin{aligned} (\delta-(\alpha\delta)\alpha)^2&=\delta^2+(\alpha\delta)^2-2(\alpha\delta)^2=\delta^2-(\alpha\delta)^2\\ &=\delta^2(1-\cos^2(\alpha,\delta))=\delta^2\sin^2(\alpha,\delta), \end{aligned} \]
\[|\delta-(\alpha\delta)\alpha|=|\delta|\sin(\alpha,\delta) \tag{23.}\]
hold. Since \(c_0<1\), \(\operatorname{arc\,sin} c_0<\frac\pi2\), and therefore \(\cos(\operatorname{arc\,sin} c_0)=p\) is a positive value, and since for every element \(\delta\) of \(\Delta\) one has \((\alpha,\delta)\leq\operatorname{arc\,sin} c_0\), \(\cos(\alpha,\delta)\geq p\), and \(\alpha\delta=|\delta|\cos(\alpha,\delta)\geq p|\delta|\), it follows from \(\sum|\delta|=\infty\) that also
\[\sum\alpha\delta=\infty \tag{24.}\]
holds. Moreover, for every element \(\delta\) of \(\Delta_k\), \((\alpha,\delta)\leq\operatorname{arc\,sin} c_k\), \(\sin(\alpha,\delta)\leq c_k\), and therefore by (23.) \(|\delta-(\alpha\delta)\alpha|\leq|\delta|c_k\). Hence, if \(\sum_k\) denotes summation over the elements of \(\Delta_k\), \(\sum_k|\delta-(\alpha\delta)\alpha|\leq c_k\sum_k|\delta|\leq2c_k\); and, if \(s\) denotes the sum of the convergent series (21.),
\[\sum|\delta-(\alpha\delta)\alpha|\leq2s. \tag{25.}\]
If by \(\Delta\) we now also understand the series formed from the terms of the sequence \(\Delta\), and if we put \(\Delta\alpha=D\), \(\Delta-D\alpha=\mathrm B\), then \(D\) is a positive series divergent by (24.), whereas the series \(\mathrm B\) converges unconditionally, as (25.) shows. The series \(\Delta=D\alpha+\mathrm B\), whose terms form a subsystem of \(\Gamma\), is therefore unconditionally decidedly divergent in the direction \(\alpha\). --- Conversely, if the existence of such a subsystem \(\Delta\) is assumed, it follows in turn that \(\alpha\) must be a principal direction of \(\Gamma\), since then, by theorem 4a., \(\alpha\) is the (unique) principal direction of the subsystem \(\Delta\). --- We remain under our assumptions and return once more to the equation \(\Delta=D\alpha+\mathrm B\). Since the terms of the positive divergent series \(D\) can plainly be distributed over two series in such a way that each of these series diverges, and since under every distribution of the terms of the unconditionally convergent series \(\mathrm B\) into two series both \NFolio{14}{36}of them again converge unconditionally, the system \(\Delta\) can be decomposed into two subsystems \(\Delta_1,\Delta_2\) such that each of the two series \(\Delta_1,\Delta_2\) is unconditionally decidedly divergent in the direction \(\alpha\). Let \(\Delta_3\) be the system which remains after the elements of \(\Delta\) are omitted from \(\Gamma\), and let \(\Gamma_1\) be the system arising from the union of \(\Delta_2\) and \(\Delta_3\). Since \(\Delta_1\) and \(\Delta_2\) have the same (unique) principal direction \(\alpha\) and the same directions of divergence (the directions which form an acute angle with \(\alpha\)), and since \(\Delta_2\) is part of \(\Gamma_1\), \(\alpha\) is also a principal direction of \(\Gamma_1\), and the directions of divergence of \(\Delta_1\) are also directions of divergence of \(\Gamma_1\). The underlying system \(\Gamma\) decomposes into \(\Gamma_1\) and \(\Delta_1\); a direction \(\delta\) is therefore a principal or divergence direction of \(\Gamma\) if and only if it occurs as a principal or divergence direction in at least one of the systems \(\Gamma_1,\Delta_1\), and hence in \(\Gamma_1\). --- We summarize these results once more:

5. \emph{The direction \(\alpha\) is a principal direction of \(\Gamma\) if and only if there exists a subsystem of \(\Gamma\) whose elements form the terms of a series unconditionally decidedly divergent in the direction \(\alpha\). Among subsystems of this kind there are always some such that, after their removal from \(\Gamma\), the remaining system \(\Gamma_1\) still possesses the same principal and divergence rays as \(\Gamma\) itself.}

§ 25. \emph{Second proof of theorem B in chapter IV.}

We can formulate this theorem as follows:

\emph{If the countable elementary system \(\Gamma\) possesses only directions of divergence, then it can be arranged as a convergent series with arbitrarily prescribed sum \(\sigma\).}

For \(n=1\) the theorem is settled by Riemann's theorem on real series. We now prove the general theorem by complete induction. --- Assume that the system \(\Gamma\) satisfies the hypothesis of our theorem, and denote by \(\mathrm A\) the system of principal rays. If \(\mathrm A\) has a supporting plane in direction \(\delta\), then for every principal direction \(\alpha\) one has \(\delta\alpha\leq0\), hence \(g(\delta)\geq\frac\pi2\) (§ 24,2.). But since \(\delta\) is a direction of divergence, \(g(\delta)\) cannot be \(>\frac\pi2\) (§ 24,3.). \NFolio{14}{37}Thus \(g(\delta)=\frac\pi2\), and there is therefore at least one principal ray perpendicular to \(\delta\), that is, at least one principal ray lies in the supporting plane. Hence the closed system \(\mathrm A\) has either no supporting plane, or at least no supporting plane free of rays. It follows (§ 21,2.) that \(\mathrm A\) \emph{is relatively omnidirectional.} Therefore there are \(m\) \((2\leq m\leq n+1)\) principal rays \(\alpha_0,\alpha_1,\ldots \alpha_{m-1}\) between which an equation
\[c_0\alpha_0+c_1\alpha_1+\cdots+c_{m-1}\alpha_{m-1}=0\qquad(c_0>0,\ldots c_{m-1}>0) \tag{26.}\]
with positive coefficients \(c\) holds (§ 21,1.). Repeated application of theorem § 24,5. shows that the set of numbers \(\Gamma\) can be decomposed into \(m+1\) subsystems \(\mathrm A_0,\mathrm A_1,\ldots \mathrm A_{m-1},\Gamma_0\) such that the elements of each subsystem \(\mathrm A_k\) \((k=0,\ldots m-1)\) are the terms of a series which diverges unconditionally decidedly in the direction \(\alpha_k\), whereas for \(\Gamma_0\) every direction is a direction of divergence. We denote these series again by \(\mathrm A_0,\mathrm A_1,\ldots \mathrm A_{m-1}\). Since by (26.) the direction \(-\alpha_0\) can be composed from the directions \(\alpha_1,\ldots \alpha_{m-1}\) by means of positive coefficients, we can (§ 23,2a.) obtain, by interlacing the series \(\mathrm A_1,\ldots \mathrm A_{m-1}\), a series \(\mathrm B_0\) which diverges decidedly (even if not unconditionally decidedly) in the direction \(-\alpha_0\). Thus for \(\mathrm A_0\) and \(\mathrm B_0\) we obtain two equations
\[\mathrm A_0=A_0\alpha_0+\Delta_1,\qquad \mathrm B_0=-B_0\alpha_0+\Delta_2, \tag{27.}\]
where \(A_0\) and \(B_0\) diverge decidedly to \(+\infty\), and \(\Delta_1,\Delta_2\) are convergent series whose sums may be \(\delta_1\) and \(\delta_2\). --- From the terms of the system \(\Gamma_0\) form, first in arbitrary order, a series \(\Gamma_0\) and put
\[\Gamma_0\alpha_0=C_0,\quad \Gamma_0-C_0\alpha_0=\Delta_3, \tag{28.}\]
\[\sigma-\delta_1-\delta_2=\tau,\quad \tau\alpha_0=t,\quad \tau-t\alpha_0=\delta_3, \tag{29.}\]
where \(\sigma\) is to mean the number designated in the theorem. From (28.), (29.) follow \(\Delta_3\alpha_0=\Gamma_0\alpha_0-C_0=0\) and \(\delta_3\alpha_0=\tau\alpha_0-t=0\); this says that \(\delta_3\) and the elements of \(\Delta_3\) belong to the module \(\mathrm M\) defined by the equation \(\alpha_0\xi=0\), hence to a system of numbers to which the laws of complex numbers with \(n-1\) units apply. For every number \(\xi\ne0\) of this module one has \(\Delta_3\xi=\Gamma_0\xi-C_0\alpha_0\xi=\Gamma_0\xi\). Since the system \(\Gamma_0\) has only directions of divergence, the positive (as well as the negative) terms in \(\Delta_3\xi=\Gamma_0\xi\) form a divergent series. This shows that, for the system \(\Delta_3\) belonging to \(\mathrm M\), every direction of the module \(\mathrm M\) is a direction of \NFolio{14}{38}divergence. Since the system \(\Delta_3\) is moreover elementary and our theorem is assumed proved for the case \(n-1\), it follows that we can arrange the series \(\Delta_3\) so that it converges and its sum is an arbitrarily prescribed value within the module \(\mathrm M\). We can now realize every ordering of \(\Delta_3\) by a corresponding ordering of \(\Gamma_0\), and we now suppose this has been done so that the series \(\Delta_3\) converges to the value \(\delta_3\). The terms of the three series \(\mathrm A_0,\mathrm B_0\) and
\[ \Gamma_0=C_0\alpha_0+\Delta_3 \]
constitute the system \(\Gamma\). By § 23,1., by interlacing the three series \(A_0,B_0,C_0\) we can obtain a convergent series with arbitrarily prescribed sum \(s\); by interlacing the three series \(\Delta_1,\Delta_2,\Delta_3\) one always obtains a convergent series with sum \(\delta_1+\delta_2+\delta_3\). Thus from \(\mathrm A_0,\mathrm B_0,\Gamma_0\) one can obtain by interlacing a convergent series with sum \(s\alpha_0+\delta_1+\delta_2+\delta_3\), where \(s\) is arbitrary. Taking for \(s\) the value \(t\) defined in (29.), one obtains \(t\alpha_0+\delta_1+\delta_2+\delta_3=\sigma\). --- The theorem is proved.

It was already mentioned in the introduction that for the case \(n=2\) there is a treatment of the series problem by P. Lévy. The results of that work may now be set out in detail. The author begins with a series \(\Gamma\) for which only the convergence of its terms to 0 is assumed, and first shows that, in the special case in which this series can be decomposed into three subseries of the form \(A\alpha,B\beta,C\gamma\), where \(A,B,C\) are positive divergent series and \(\alpha,\beta,\gamma\) are three rays forming an omnidirectional system, by interlacing these series one can obtain a convergent series with arbitrarily prescribed sum\footnote{The terminology in Lévy is quite different. We have translated everything above into our terminology.}. A later remark shows that the same holds when the three subseries have the more general form \(A\alpha+\Delta_1\), \(B\beta+\Delta_2\), \(C\gamma+\Delta_3\), where \(\Delta_1,\Delta_2,\Delta_3\) converge. The general case is to be reduced to this case. To this end the concept of a principal direction (point d'indétermination) is introduced. It is remarked that, apart from the case of unconditional convergence, principal rays must exist, that they form a closed system, \NFolio{14}{39}and that, if convergence is to be possible, the principal rays cannot all lie within an angle \(<\pi\) (from which one can immediately infer that among the principal rays there must occur either an opposite pair or an omnidirectional triple). It is further shown that, if the subsystem of \(\Gamma\) lying in an angle \(w<\pi\) has two principal rays \(\alpha,\beta\), then this subsystem can be arranged into a series of the form \(C\gamma+\Delta\), where \(\gamma\) is any direction distinct from \(\alpha\) and \(\beta\) between \(\alpha\) and \(\beta\), \(C\) is a positive divergent series, and \(\Delta\) a convergent series. When it is further said: ``En général on pourra diviser le circle\Sic{14-5} en trois arcs et opérer la même réduction, en choisissant les trois directions \(O_x,O_y,O_z\) comme il a été dit plus haut. On sera alors ramené au cas particulier déjà étudié'', the ordinary case is evidently meant, namely that among the principal rays there occurs an omnidirectional triple \(\alpha,\beta,\gamma\). The division of the plane into the three angle-regions \((\beta,\gamma)\), \((\gamma,\alpha)\), \((\alpha,\beta)\) then corresponds to a decomposition of \(\Gamma\) into three subsystems \(\mathrm A_0,\mathrm B_0,\Gamma_0\), where the numbers situated on the rays \(\alpha,\beta,\gamma\) may first be assigned at will to one or another adjacent region. If each of the rays \(\alpha,\beta,\gamma\) is a principal ray for each of the subsystems lying in the two adjacent regions, then these can, by the theorem proved above, be represented in the form
\[ \mathrm A_0=-A\alpha+\Delta_1,\quad \mathrm B_0=-B\beta+\Delta_2,\quad \Gamma\Sic{14-6}=-C\gamma+\Delta_3, \]
and the assertion made in the cited passage is correct. If, for example, \(\gamma\) is only an accumulation ray for \(\mathrm A_0\) and not for \(\mathrm B_0\), then one cannot proceed immediately in this way; but a slight modification also leads to the goal here. Namely, if \(\gamma'\) is a ray between \(\beta\) and \(\gamma\) forming with \(\gamma\) a small angle \((<\pi-(\alpha,\gamma))\), one can distribute the numbers of \(\mathrm A_0\) lying between \(\gamma\) and \(\gamma'\) into two subsystems \(\mathrm T_1,\mathrm T_2\) so that in each of them the sum of the absolute values is infinite. If one now removes one of these systems, say \(\mathrm T_1\), from \(\mathrm A_0\) and transfers it to \(\mathrm B_0\), then each of the two systems \(\mathrm A_0,\mathrm B_0\) will have a principal ray between \(\gamma\) and \(\gamma'\). If necessary the same exchange procedure is to be carried out at \(\alpha\) and \(\beta\). Then one can proceed with \(\mathrm A_0,\mathrm B_0,\Gamma_0\) as in the first case.

The case in which two opposite pairs occur as principal rays is not mentioned; but it can be treated quite similarly. For the case \NFolio{14}{40}in which two opposite rays occur as principal rays and (at least) one of the half-planes bounded by them contains no further principal ray, a theorem is proved, but it is not sufficient for disposing of this case\footnote{Also in a new, not yet printed work of W. Threlfall, which was available to me in March of this year (1913), the problem in the domain of the ordinary complex numbers is treated correctly up to this case. In a particularly simple way, the first part of the work shows that every conditionally convergent series can be rearranged into a convergent series with another sum.}. Here one reaches the goal by using also theorem 5. of the preceding section. This theorem also serves, in the treatment of the general problem, principally to dispose of the cases in which the principal rays do not form an omnidirectional system.

As regards the series theorems derived in § 23, there is no essential difference between treating the case \(n=2\) and treating the general case. Matters stand otherwise, however, with the theorems concerning the system of principal rays. Above all, it is necessary to prove that this system is relatively omnidirectional, and for that, in addition to the theorems of the preceding section, it was especially necessary to bring in theorem 2. of § 21. The absence, in Lévy's work, of the theorems concerning the system of principal rays is the principal reason why I do not regard the general case there as settled, and would not regard it as settled for a long time even if the treatment of the case \(n=2\) were carried through without gaps.

\begin{center} (To be concluded.) \end{center}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{15}{1916}{\texorpdfstring{Conditionally Convergent Series and Convex Systems III}{Conditionally Convergent Series and Convex Systems III}}
\PaperTitle{Conditionally Convergent Series and Convex Systems.}\SourceLine{Journal für die reine und angewandte Mathematik 146 (1916), 1--52} \begin{center} \NFolio{15}{1}By E. Steinitz in Breslau.\\ (Conclusion.)\footnote{See vol. 143, pp. 128--175, and vol. 144, pp. 1--40.} \end{center}

\section*{VI. Convex bodies.}

§ 26. \emph{Interior points and boundary.}

By an \emph{\(r\)-dimensional neighborhood}, or more precisely a \emph{spherical} neighborhood, of a point \(\alpha\) we understand the set of all points that belong to an \(r\)-dimensional linear manifold passing through \(\alpha\) and whose distance from \(\alpha\) does not exceed a fixed positive value. If the dimension is not specified, an \(n\)-dimensional neighborhood is meant.

If \(\mathrm A\) is a point-set, \(r\geq1\) the dimension of \(\mathit{Ln.}\mathrm A\) (§ 4), which we also call briefly the dimension of \(\mathrm A\), then a point \(\alpha\) is to be called an \emph{interior point} of \(\mathrm A\) if there exists an \(r\)-dimensional neighborhood of \(\alpha\) all of whose points belong to \(\mathrm A\). --- If \(p\) is the radius of this neighborhood, then each of its points \(\xi\) for which \(|\xi-\alpha|<p\) is likewise an interior point. If, therefore, \(\mathrm B\) is the system of the interior points of \(\mathrm A\), then every point of \(\mathrm B\) is also an \emph{interior} point of \(\mathrm B\). The point-set \(\mathrm B\) thus contains only interior points.

If \(\mathrm A\) is a system of \(r+1\) points \(\alpha_0,\alpha_1,\ldots \alpha_r\) which belong to no linear manifold of fewer than \(r\) dimensions, then the \(r\)-dimensional convex system \(\overline{\mathrm A}\) is to be called an \(r\)-dimensional \emph{\Example{70}simplex}\footnote{P. Schoute, Mehrdimensionale Geometrie II (Sammlung Schubert), p. 1.}.

\NFolio{15}{2}If \(\mathrm A_i\) \((i=0,1,\ldots r)\) denotes the system that remains after the omission of \(\alpha_i\) from \(\mathrm A\), and \(\Lambda\) and \(\Lambda_i\) the linear manifolds of \(r\) and of \(r-1\) dimensions determined by \(\mathrm A\) and by \(\mathrm A_i\) respectively, then in the form
\[\gamma=c_0 \alpha_0+\cdots+c_r \alpha_r\qquad(c_0+\cdots+c_r=1) \tag{1.}\]
every point of \(\Lambda\) is represented once. If one prescribes \(c_i=0\), one obtains the manifold \(\Lambda_i\). By this \(\Lambda\) is divided into two half-manifolds, of which the one, \(\Delta_i\), that contains \(\alpha_i\) is obtained by the prescription \(c_i\geq0\). The simplex \(\overline{\mathrm A}\) is the intersection of the \(r+1\) half-manifolds \(\Delta_i\). If a point \(\gamma\) of the simplex lies on \(\Lambda_i\), then in every neighborhood of \(\gamma\) there lie points of \(\Lambda\) that do not belong to \(\Delta_i\), and hence not to \(\overline{\mathrm A}\). But if \(\gamma_0\), as we shall now assume, is a point of \(\overline{\mathrm A}\) that belongs to none of the manifolds \(\Lambda_i\) (to none of the simplexes \(\overline{\mathrm A}_i\)), that is, a point in whose representation in the form (1.) all the coefficients \(c\) turn out positive, and if \(p\) is the smallest of the \(r+1\) distances of the point \(\gamma\)\Sic{15-1} from \(\Lambda_i\) \((i=0,\ldots r)\), then the neighborhood \(|\xi-\gamma_0|\leq p\) lying in \(\Lambda\) belongs to \(\overline{\mathrm A}\); \(\gamma_0\) is therefore an interior point of \(\overline{\mathrm A}\). If, on the other hand, \(q\) is the greatest of the distances \(|\alpha_i-\gamma_0|\) \((i=0,1,\ldots r)\), then \(\overline{\mathrm A}\) is contained in the spherical neighborhood of \(\gamma_0\) lying in \(\Lambda\) which is defined by the inequality \(|\xi-\gamma_0|\leq q\). If we denote these two neighborhoods by \(\mathrm T_1\) and \(\mathrm T_2\), by \(m\) a positive number, by \(\gamma_1\) a point of \(\Lambda\), by \(\Sigma\) the neighborhood of \(\gamma_1\) lying in \(\Lambda\) with the radius \(m\), then \(\Sigma\) is represented by each of the two equations
\[\Sigma=\gamma_1+\frac{m}{p}\cdot(-\gamma_0+\mathrm T_1), \quad \Sigma=\gamma_1+\frac{m}{q}\cdot(-\gamma_0+\mathrm T_2) \tag{2.}\]
The point-sets
\[ \mathrm B_1=\gamma_1+\frac{m}{p}\cdot(-\gamma_0+\overline{\mathrm A}), \quad \mathrm B_2=\gamma_1+\frac{m}{q}\cdot(-\gamma_0+\overline{\mathrm A}) \]
represent \(r\)-dimensional simplexes lying in \(\Lambda\) (similar to \(\overline{\mathrm A}\)) for which \(\gamma_1\) is an interior point. Since \(\mathrm T_1\) is contained in \(\overline{\mathrm A}\), \(\overline{\mathrm A}\) in \(\mathrm T_2\), it follows: \(\mathrm B_2\) is contained in \(\Sigma\), \(\Sigma\) in \(\mathrm B_1\). To every spherical neighborhood of a point \(\gamma_1\) one can thus determine two simplexes of the same dimension, of which one contains the neighborhood, the other is contained in it, and both of which have \(\gamma_1\) as an interior point.

In accordance with this one can arrive in the following way at a non-metric explanation of the concept ``interior point''. One starts from the \NFolio{15}{3}definition of the \(r\)-dimensional simplex \(\overline{\mathrm A}\) given above, and first designates specially as an interior point of the simplex \(\overline{\mathrm A}\) every one that belongs to \(\overline{\mathrm A}\) but to none of the simplexes \(\overline{\mathrm A}_i\) \((i=0,\ldots r)\). Then one explains generally as an interior point of an \(r\)-dimensional point-set \(\Gamma\) every point that is an interior point of an \(r\)-dimensional simplex contained in \(\Gamma\). --- In the same way one can formulate the concept ``absolutely bounded'' non-metrically as follows: \emph{The point-set \(\Gamma\) is called absolutely bounded if it belongs to a simplex.} --- A point-set \(\Gamma\) that contains only \emph{one} point may count as a 0-dimensional simplex, but this point is not to be regarded as an interior one. --- If we designate as a \emph{simple \(r\)-dimensional neighborhood} of a point \(\gamma\) every \(r\)-dimensional simplex that has \(\gamma\) as an interior point, then for the applications that we have hitherto made of the concept of neighborhood it is immaterial whether we mean a spherical or a simple one, because in every spherical one a simple one, in every simple one a spherical one is contained. If we interpret the expression \emph{neighborhood} occurring in the definition of the accumulation point in the sense of \emph{simple neighborhood}, then the accumulation point too is defined non-metrically.

1. \emph{Every convex point-set \(\Gamma\) which contains more than one point has interior points.}

Indeed, if the point-set \(\Gamma\) is \(r\)-dimensional, one can take from it a system \(\mathrm A\) of \(r+1\) points which do not belong to a manifold of fewer than \(r\) dimensions. The \(r\)-dimensional simplex \(\overline{\mathrm A}\) is then contained in \(\Gamma\) and has interior points; these are also interior points of \(\Gamma\).

Let \(\alpha\) be an arbitrary point, \(\beta\) an interior point of a convex point-set \(\mathrm A\). If then every point \(\xi\) of \(\mathit{Ln.}\mathrm A\) satisfying the inequality \(|\xi-\beta|\leq p\) \((p>0)\) belongs to \(\mathrm A\), if \(\gamma=(1-c)\alpha+c\beta\) is a point between \(\alpha\) and \(\beta\) different from \(\alpha\), so that \(0<c\leq1\), if \(\delta\) is a point of \(\mathit{Ln.}\mathrm A\) whose distance from \(\gamma\) is not greater than \(cp\), and if \(\beta'\) is determined by the equation \(\delta=(1-c)\alpha+c\beta'\), then \(\delta\) lies between \(\alpha\) and \(\beta'\), and \(|\beta'-\beta|=\frac{|\delta-\gamma|}{c}\leq p\). Therefore \(\beta'\) and, because of the convexity of \(\mathrm A\), also \(\delta\) belongs to \(\mathrm A\). This says:

2. \emph{Between two points of a convex point-set, at least one of which is an interior point, all intervening points are interior points.}

\NFolio{15}{4}The non-interior points of a convex point-set \(\mathrm A\) are called \emph{boundary points}; their totality is called the \emph{boundary} and, when \(\mathrm A\) is closed and \(n\)-dimensional, also the \emph{surface} of \(\mathrm A\). It follows from 2. that a ray issuing from an interior point can contain at most one boundary point, and a line through an interior point at most two boundary points.

A segment joining a point \(\alpha\) of a point-set \(\mathrm A\) to a point \(\beta\) not belonging to \(\mathrm A\) must contain at least one point \(\gamma\) such that, in every neighborhood of \(\gamma\), the segment has points belonging to \(\mathrm A\) and points not belonging to \(\mathrm A\). If \(\mathrm A\) is closed, then \(\gamma\) belongs to \(\mathrm A\), and hence, if \(\mathrm A\) is convex and the segment lies in \(\mathit{Ln.}\mathrm A\), belongs to the boundary. The points of the segment between \(\alpha\) and \(\gamma\) then lie inside \(\mathrm A\), and the others outside it.

Let \(\mathrm A\) again be an arbitrary point-set, \(\omega\) a point in \(\mathit{Ln.}\mathrm A\), \(\mathrm B\) the smallest ray system with the origin \(\omega\) containing \(\mathrm A\). \(\overline{\mathrm B}\) is then likewise a ray system with the origin \(\omega\) and contains \(\overline{\mathrm A}\); and indeed \(\overline{\mathrm B}\) is the smallest such ray system; for the latter contains \(\mathrm A\), hence \(\mathrm B\), and, since it must be convex (§ 19, 6.), also \(\overline{\mathrm B}\). \(\overline{\mathrm B}\) accordingly consists of all rays of the point \(\omega\) that contain at least one point of \(\overline{\mathrm A}\) different from \(\omega\). If \(\mathrm B\) is omnidirectional within \(\mathit{Ln.}\mathrm A\), then \(\overline{\mathrm B}=\mathit{Ln.}\mathrm A\). If in this case, \(r\) denoting the dimension of \(\mathit{Ln.}\mathrm A\), one takes \(r+1\) points \(\omega+\alpha_0,\ldots \omega+\alpha_r\) in \(\mathit{Ln.}\mathrm A\) in such a way that \(\omega\) is an interior point of the \(r\)-dimensional simplex determined by them, then there is an equation
\[\omega=c_0(\omega+\alpha_0)+\cdots+c_r(\omega+\alpha_r)\quad(c_0+\cdots+c_r=1,\ c_0>0,\ldots c_r>0). \tag{3.}\]
If one then chooses, on the rays with the origin \(\omega\) passing through the points \(\omega+\alpha_i\), the points \(\omega+c_0'\alpha_0,\ldots \omega+c_r'\alpha_r\) within \(\overline{\mathrm A}\) and \(\ne\omega\), and if one puts
\[ \frac{c_0}{c_0'}+\cdots+\frac{c_r}{c_r'}=s, \]
then the simplex \(\mathrm T\) determined by the points \(\omega+c_i'\alpha_i\) belongs to \(\overline{\mathrm A}\), and from (3.) follows \(c_0\alpha_0+\cdots+c_r\alpha_r=0\) and further
\[ \omega=\frac{c_0}{s c'_0} (\omega+c'_0 \alpha_0)+\cdots+\frac{c_r}{s c'_r} (\omega+c'_r \alpha_r). \]
This equation shows that \(\omega\) is an interior point of \(\mathrm T\), hence also of \(\overline{\mathrm A}\). If, conversely, one starts from the assumption that \(\omega\) is an interior point of \(\overline{\mathrm A}\), then it follows immediately that \(\overline{\mathrm B}=\mathit{Ln.}\mathrm A\), and from this that \(\mathrm B\) is \NFolio{15}{5}omnidirectional within \(\mathit{Ln.}\mathrm A\). --- If we assume \(\mathrm A\) to be convex, then \(\overline{\mathrm A}=\mathrm A\), \(\overline{\mathrm B}=\mathrm B\). If \(\omega\) is not an interior point of \(\mathrm A\), then, as we saw, the convex ray system \(\mathrm B\) does not fill the whole manifold \(\mathit{Ln.}\mathrm A\). Hence the ray system \(\mathrm B'\) too is only a proper part of \(\mathit{Ln.}\mathrm A\). But a ray with the origin \(\omega\) lying in \(\mathit{Ln.}\mathrm A\) that does not belong to \(\mathrm B'\) contains, apart from \(\omega\), no point of \(\mathrm B'\), hence, since \(\mathrm A\) is a part of \(\mathrm B\) and therefore \(\mathrm A'\) a part of \(\mathrm B'\), also no point of \(\mathrm A'\). In this case \(\omega\) therefore cannot be an interior point of \(\mathrm A'\) either. --- We summarize these results in the following theorems.

3. \emph{If \(\mathrm A\) is an arbitrary point-set, then a point \(\omega\) of \(\mathit{Ln.}\mathrm A\) is an interior point of \(\overline{\mathrm A}\) if and only if the smallest ray system containing \(\mathrm A\) with the origin \(\omega\) is omnidirectional within \(\mathit{Ln.}\mathrm A\).}

4. \emph{If \(\mathrm A\) is a convex point-set, then every interior point of \(\mathrm A'\) is also an interior point of \(\mathrm A\).}

Let \(\mathrm A\) be a convex point-set containing more than one point, and let \(\mathrm B\) be the system of its interior points (theorem 1.). Then \(\mathrm B\) is convex (theorem 2.). Every point \(\alpha\) of \(\mathrm A\) belongs to \(\mathrm B'\), since on the segment joining \(\alpha\) to a point of \(\mathrm B\), except possibly for \(\alpha\) itself, only points of \(\mathrm B\) occur. Thus \(\mathrm B'\) contains \(\mathrm A\), hence also \(\mathrm A'\). But \(\mathrm B\) is a part of \(\mathrm A\), so \(\mathrm B'\) is a part of \(\mathrm A'\), and hence \(\mathrm B'=\mathrm A'\).

Let \(\mathrm A\) again be a convex point-set, let \(r\) be its dimension, and put \(\mathit{Ln.}\mathrm A=\Lambda\). Project onto a linear manifold \(\mathrm M\), obtaining as the projection of \(\Lambda\) a linear manifold \(\Lambda_1\), and as the projection of \(\mathrm A\) a convex point-set \(\mathrm A_1\). Let \(\omega\) be an interior point of \(\mathrm A\), and let \(\omega_1\) be its projection. If \(\Lambda_1\) does not reduce to a point, then from \(\omega_1\) one can draw rays within \(\Lambda_1\). Each such ray is the projection of at least one ray lying in \(\Lambda\) and having origin \(\omega\). On that ray choose a point \(\eta\ne\omega\) lying in \(\mathrm A\). Its projection is \(\eta_1\ne\omega_1\) and lies in \(\mathrm A_1\) as well as on the ray drawn through \(\omega_1\). Since that ray was arbitrary, the smallest ray system containing \(\mathrm A_1\) and having origin \(\omega_1\) is omnidirectional within \(\Lambda_1\); hence \(\omega_1\) is an interior point of \(\mathrm A_1\). This result must still hold if, while retaining the other assumptions, we drop the convexity of \(\mathrm A\); for the interior point \(\omega\) is then an interior point of a convex \(r\)-dimensional part of \(\mathrm A\), namely \NFolio{15}{6}of a certain spherical or simple neighborhood. --- Let us now reintroduce the assumption that \(\mathrm A\) is convex, and denote by \(\mathrm B\) the system of the interior points of \(\mathrm A\), and by \(\mathrm B_1\) its projection. Then \(\mathrm B_1\), like \(\mathrm B\), is convex and, as just shown, contains only interior points of \(\mathrm A_1\). But \(\mathrm B_1\) also contains all interior points of \(\mathrm A_1\). For if \(\alpha_1\) is at first an arbitrary point of \(\mathrm A_1\), then \(\alpha_1\) is the projection of a point \(\alpha\) of \(\mathrm A\); \(\alpha\) is an accumulation point of \(\mathrm B\), hence, since projection never lengthens segments, \(\alpha_1\) is an accumulation point of \(\mathrm B_1\). Thus \(\mathrm A_1\) is part of \(\mathrm B'_1\). Every interior point of \(\mathrm A_1\) is therefore an interior point of \(\mathrm B'_1\) and hence (theorem 4.) also an (interior) point of \(\mathrm B_1\), that is, the projection of an interior point of \(\mathrm A\). Thus:

5. \emph{If the projection of a point-set \(\mathrm A\) onto a linear manifold \(\mathrm M\) does not reduce to a single point, then the projection of every interior point of \(\mathrm A\) is an interior point of the projection. If \(\mathrm A\) is convex, then every interior point of the projection is also the projection of at least one interior point of \(\mathrm A\).}

Let \(\mathrm A\) be an \(r\)-dimensional convex and closed point-set, \(\Lambda=\mathit{Ln.}\mathrm A\), \(\omega\) an interior point of \(\mathrm A\). We put \(\Lambda=\omega+\mathrm M\). A ray lying in \(\Lambda\) with the origin \(\omega\) either lies wholly in \(\mathrm A\), or a definite piece of this ray belongs to \(\mathrm A\). The length of this piece we denote by \(l(\alpha)\), when \(\alpha\) is the direction of the ray. \(l(\alpha)\) remains above a fixed positive quantity and is possibly to be put \(=\infty\). We further define a function \(f(\xi)\) for all numbers \(\xi\) of the module \(\mathrm M\) by the equations
\[ f(0)=0, \quad f(\xi)=|\xi|:l\left(\frac{\xi}{|\xi|}\right) \qquad (\xi\ne0), \]
where in the case \(l\left(\frac{\xi}{|\xi|}\right)=\infty\) one is to put \(f(\xi)=0\)\footnote{Cf. H. Minkowski, Geometrie der Zahlen, § 4.}. Accordingly, for \(c>0\), \(f(c\xi)=cf(\xi)\), \(\lim_{\xi=0} f(\xi)=0\), and the inequality \(f(\xi)\leq1\) expresses that the point \(\omega+\xi\) belongs to \(\mathrm A\), the inequality \(f(\xi)<1\) that it is an interior point of \(\mathrm A\). If \(f(\gamma)>0\), \(f(\delta)>0\), and if one puts \(f(\gamma)=c\), \(f(\delta)=d\), \(\gamma=c\gamma'\), \(\delta=d\delta'\), then \(f(\gamma')=1\), \(f(\delta')=1\). Therefore the points \(\omega+\gamma'\), \(\omega+\delta'\), and likewise the point lying between them \NFolio{15}{7}\(\omega+\frac{c\gamma'+d\delta'}{c+d}=\omega+\frac{\gamma+\delta}{c+d}\) belong to \(\mathrm A\), and it follows that \(f\left(\frac{\gamma+\delta}{c+d}\right)\leq1\), \(f(\gamma+\delta)\leq c+d=f(\gamma)+f(\delta)\),
\[f(\gamma+\delta)\leq f(\gamma)+f(\delta). \tag{4.}\]
In order to show that this inequality also holds in the previously excluded cases \(f(\gamma)=0\), \(f(\delta)=0\), we denote by \(c_1\) and \(d_1\) any two numbers satisfying the inequalities \(c_1>f(\gamma)\), \(d_1>f(\delta)\), so that \(c_1+d_1\) can be any number above \(f(\gamma)+f(\delta)\), and put \(\gamma=c_1 \gamma_1\), \(\delta=d_1 \delta_1\). Then \(f(\gamma_1)<1\), \(f(\delta_1)<1\); \(\omega+\gamma_1\), \(\omega+\delta_1\), \(\omega+\frac{c_1 \gamma_1+d_1 \delta_1}{c_1+d_1}=\omega+\frac{\gamma+\delta}{c_1+d_1}\) are interior points of \(\mathrm A\); we have \(f(\gamma+\delta)<c_1+d_1\). That is, every number that is \(>f(\gamma)+f(\delta)\) is also \(>f(\gamma+\delta)\), from which (4.) follows again. If in (4.) one puts \(\gamma+\delta=\beta\), one obtains \(f(\beta)-f(\gamma)\leq f(\beta-\gamma)\), and likewise \(f(\gamma)-f(\beta)\leq f(\gamma-\beta)\), from which, in conjunction with \(\lim_{\xi=0} f(\xi)=0\), it follows that the function \(f(\xi)\) is continuous in its whole course. --- Since for every direction \(\alpha\) of \(\mathrm M\) we have \(f(\alpha)=1 : l(\alpha)\), \(l(\alpha)=1 : f(\alpha)\), the function \(l(\alpha)\) too is continuous, so far as it is finite. If, therefore, the function \(l(\alpha)\) is finite everywhere, it is also bounded. That is, a convex point-set that contains no half-ray is absolutely bounded. ---

Let \(\omega\) be a point of a convex closed point-set \(\mathrm A\), \(\omega+\mathrm B\) the system of those rays with the origin \(\omega\) that lie wholly in \(\mathrm A\), \(\Gamma\) the system of all points \(\gamma\) for which \(\gamma\mathrm A\) is bounded above. Then \(\Gamma\) is a convex ray system with the origin 0 (§ 19, 2.), and likewise \(\Gamma'\). For every number \(\gamma\) of \(\Gamma\), \(\gamma\mathrm A\) is bounded above, and, since \(\omega+\mathrm B\) is part of \(\mathrm A\), also \(\gamma(\omega+\mathrm B)\) and therefore also \(\gamma \mathrm B\). Since \(\mathrm B\) is a ray system with the origin 0, 0 is the upper limit of \(\gamma \mathrm B\) (§ 19). For every pair of numbers \(\beta\), \(\gamma\) of \(\mathrm B\), \(\Gamma\) we therefore have \(\beta \gamma\leq0\). Hence 0 is an upper bound of \(\beta \Gamma\) and, since \(\Gamma\) is a ray system with the origin 0, also the upper \emph{limit} of \(\beta \Gamma\), and likewise of \(\beta \Gamma'\). If, on the other hand, it is assumed of a number \(\beta\) that \(\beta \Gamma'\) has 0 as its upper limit, and if the inequality \(\gamma \xi\leq g\) represents any half-space containing \(\mathrm A\), then \(\gamma\) belongs to \(\Gamma\), and therefore for \(p>0\) we have
\[ \gamma(\omega+p\beta)\leq\gamma \omega\leq g. \]
The point \(\omega+p\beta\) accordingly belongs to every half-space containing \(\mathrm A\), and hence to \(\mathrm A\) itself. \(\beta\) is therefore a point of \(\mathrm B\). Thus \(\mathrm B\) and \(\Gamma'\) are complementary\NFolio{15}{8} ray systems. From this it is also to be seen that the ray system \(\mathrm B\) is convex, closed, and independent of which point \(\omega\) was chosen in \(\mathrm A\). It is thus shown:

6. \emph{If \(\mathrm A\) is a convex closed point-set, \(\Gamma\) is the system of all points \(\gamma\) for which \(\gamma\mathrm A\) is bounded above (and hence a convex ray system with origin 0), \(\mathrm B\) is the ray system complementary to \(\Gamma'\), and \(\omega\) is any point of \(\mathrm A\), then \(\omega+\mathrm B\) consists of all rays with origin \(\omega\) which lie entirely in \(\mathrm A\).}

7. \emph{Through every point \(\omega\) on the surface of an \(n\)-dimensional convex closed point-set \(\mathrm A\) there passes at least one supporting plane.}

For the smallest ray system \(\mathrm B\) containing \(\mathrm A\) with the origin \(\omega\) is not omnidirectional (theorem 3.), and so possesses supporting planes. These pass through \(\omega\) and are supporting planes of \(\mathrm A\). --- From the remark made on p. 253\Sic{15-2}, line 7 ff., it follows:

8. \emph{A convex closed point-set without boundary is a linear manifold.} ---

9. \emph{If \(\Phi\) is the boundary of a convex closed point-set \(\mathrm A\), and \(\mathrm A\) is not a half-manifold, then \(\overline{\Phi}=\mathrm A\).}

In the proof we may assume, without loss of generality, that \(\mathrm A\) is \(n\)-dimensional. Then, since \(\mathrm A\) is not a half-space, it follows that \(\mathrm A\) is bounded in at least two directions \(\alpha\), \(\beta\) (§ 11, 3.). One can then choose a third direction \(\gamma\) so that \(\alpha\gamma>0\) and \(\beta\gamma<0\). If \(\alpha\xi=a\), \(\beta\xi=b\) are the equations of supporting planes in the directions \(\alpha\), \(\beta\), then for an interior point \(\omega\) of \(\mathrm A\) one has \(\omega\alpha<a\), \(\omega\beta<b\). As \(x\) runs through the positive numbers, the expressions \((\omega+x\gamma)\alpha\) and \((\omega-x\gamma)\beta\) eventually exceed the values \(a\) and \(b\), respectively. This means that on the line through \(\omega\) in the directions \(\pm \gamma\), on both sides of \(\omega\), there are exterior points, and hence also points of the boundary \(\Phi\). It follows that \(\omega\) belongs to \(\overline\Phi\), which proves 9.

Let \(\mathrm A\) be a convex, closed, \(n\)-dimensional point-set that does not fill the whole space. --- If \(\mathrm A\) is bounded in only one direction, then \(\mathrm A\) is a half-space, and so on its surface one can pass from any point to any other along a straight path. If \(\mathrm A\) is bounded in two opposite directions \(\alpha,-\alpha\), then \(\mathrm A\) consists of all points \(\xi\) that satisfy an inequality of the form \NFolio{15}{9}\(a\leq\alpha \xi\leq b\). The surface consists of the two parallel planes \(\alpha\xi=a\), \(\alpha \xi=b\), that is, of two separate pieces. We shall show that in all other cases the surface runs continuously, that is, that on it one can pass from any point to any other along a continuous path. --- For this purpose we consider two surface points and denote by \(\omega\) the midpoint, by \(\pm \alpha\) the direction, by \(2a\) the length of the segment joining them, by \(\Lambda\) the line in which they lie. If the joining segment lies wholly on the surface, then it itself represents a path of the required kind. This case we now leave aside. The joining segment then contains, besides the surface points \(\omega \pm a\alpha\), only interior points. --- Let \(\mathrm T_1\), \(\mathrm T_2\) be supporting planes through \(\omega+a\alpha\) and \(\omega-a\alpha\) respectively. These cannot both lie completely in \(\mathrm A\); otherwise they would have to be parallel (because a convex point-set that contains two non-parallel planes necessarily comprises the whole space), and \(\mathrm A\) would consist of the points between them. Since we have excluded this, at least one of the supporting planes \(\mathrm T_1\), \(\mathrm T_2\), say \(\mathrm T_1\), will contain points that do not belong to \(\mathrm A\). Then let \(\Lambda_1\) be a line passing through \(\omega+a\alpha\) and lying in \(\mathrm T_1\), but not completely in \(\mathrm A\), \(\mathrm N\) the linear two-dimensional manifold that joins \(\Lambda\) and \(\Lambda_1\), \(\mathrm A_1\) the intersection of \(\mathrm A\) and \(\mathrm N\). \(\mathrm A_1\) lies wholly in the one of the two half-manifolds into which \(\mathrm N\) is divided by \(\Lambda_1\). If, therefore, there are in \(\mathrm N\) rays with the origin \(\omega+a\alpha\) that lie wholly in \(\mathrm A\), they must belong to just this half-manifold; further, they form a convex system (theorem 6.). Two rays \(\Sigma_1\) and \(\Sigma_2\) of this system, which we shall call \((\omega+a\alpha)+\Sigma\), cannot fall in the line \(\Lambda_1\), since this does not lie wholly in \(\mathrm A\). Nor can the ray with the origin \(\omega+a\alpha\) lying in \(\Lambda\) and passing through \(\omega\), since only a finite piece of it belongs to \(\mathrm A\), lie between \(\Sigma_1\) and \(\Sigma_2\). Therefore the whole system \((\omega+a\alpha)+\Sigma\) lies on one side of the line \(\Lambda\), and the same holds of the system \(\omega+\Sigma\), which comprises the rays of \(\mathrm N\) with the origin \(\omega\) lying wholly in \(\mathrm A\). Of the two half-manifolds into which \(\mathrm N\) is divided by \(\Lambda\), at least the one, \(\mathrm N_1\), therefore has only an absolutely bounded point-set in common with \(\mathrm A\). If \(\beta\) is the direction of the ray perpendicular to \(\Lambda\) lying in \(\mathrm N_1\), \(x\) a variable that runs through the interval from 0 to \(\pi\), and if one puts \NFolio{15}{10}\[ \cos x\cdot\alpha+\sin x\cdot\beta=\xi \]
then
\[ \xi^2=1, \quad \beta \xi=\sin x\geq0. \]
\(\xi\) thus represents the direction of a ray with the origin \(\omega\) that lies wholly in \(\mathrm N_1\), and of which therefore only a finite piece, which we shall call \(l(\xi)\), belongs to \(\mathrm A\). \(l(\xi)\) is a continuous function of \(\xi\), hence also of \(x\). Likewise
\[ \omega+l(\xi)\cdot\xi \]
is a continuous function of \(x\). But this expression represents the point of intersection of the ray with the surface. For \(x=0\) and \(x=\pi\) we obtain the two given surface points \(\omega+a\alpha\), \(\omega-a\alpha\). The variable point \(\omega+l(\xi)\cdot\xi\) therefore describes a continuous line lying in \(\mathrm N\) which runs wholly on the surface and joins the two given points. We give this result the following form:

10. \emph{Apart from those cases in which the boundary of a closed convex point-set splits into two parallel manifolds, the boundary consists of \emph{one} piece. Any two of its points can be joined by a continuous line belonging wholly to the boundary and lying in a two-dimensional linear manifold.}

§ 27. \emph{Convex bodies.}

By a \Example{46}convex \(r\)-dimensional body we understand an \(r\)-dimensional, convex, closed and absolutely bounded point-set. If the dimension is not specified, an \(n\)-dimensional body is always meant. --- With respect to a convex body \(\mathrm K\) the points of the space fall into three kinds: \emph{interior points}, \emph{surface points} and \emph{exterior} ones, that is, those not belonging to \(\mathrm K\). Likewise three kinds of linear manifolds are to be distinguished: 1) those that contain interior points and (apart from the whole space \(\mathrm P\)) are to be called \emph{cutting}, 2) those that contain no interior point but at least one surface point, 3) those that contain only exterior points, and which we therefore call \emph{exterior} manifolds. --- If a plane \(\Lambda\) cuts the body \(\mathrm K\), and so contains an interior point \(\alpha\), then a certain (\(n\)-dimensional) neighborhood of \(\alpha\) belongs to the body \(\mathrm K\), and there therefore lie points of \(\mathrm K\) on both sides of \(\Lambda\). Conversely: if points of \(\mathrm K\) lie on both sides of a plane \(\Lambda\), then \(\Lambda\) cuts the body. For since in every neighborhood of a point of \(\mathrm K\) there also lie \NFolio{15}{11}interior points of \(\mathrm K\), there are, under the assumption made, two interior points \(\alpha\), \(\beta\) on the two sides of \(\Lambda\). The segment joining \(\alpha\) and \(\beta\) then cuts \(\Lambda\) in an interior point. If \(\Lambda\) is an exterior plane, then there must exist a positive lower limit for the distance of the points of the body from the plane \(\Lambda\), so that \(\Lambda\) is not a supporting plane. A plane thus belongs to the category mentioned under 2) if and only if it is a supporting plane. We shall now also designate as \emph{supporting} the manifolds of fewer than \(n-1\) dimensions that correspond to case 2). --- Among the cutting manifolds we also reckon the interior points, among the supporting ones the surface points.

For the relations among manifolds of the several kinds one first has:

1. \emph{If \(\Lambda_r\) is a linear \(r\)-dimensional manifold \((r\geq1)\) and \(s<r\), then among the linear manifolds of \(s\) dimensions contained in \(\Lambda_r\) there are,}
\Li{a)}{\emph{if \(\Lambda_r\) is an exterior manifold, only exterior ones,}}
\Li{b)}{\emph{if \(\Lambda_r\) supports the body, exterior and supporting ones,}}
\Li{c)}{\emph{if \(\Lambda_r\) cuts the body, exterior, supporting and cutting ones.}}

\emph{Proof:} Assertion a) is self-evident. It is likewise clear that in case b) \(\Lambda_r\) cannot contain cutting manifolds, and that among the \(s\)-dimensional manifolds contained in \(\Lambda_r\) there are supporting ones in case b) and cutting ones in case c). If \(\alpha\) is the direction of a line lying in \(\Lambda_r\), and \(\mathrm N\) is an exterior bound of \(\mathrm K\) in direction \(\alpha\), then \(\Lambda_r\) is cut by the plane \(\mathrm N\) in an exterior \((r-1)\)-dimensional manifold, and this contains one of dimension \(s\). Exterior \(s\)-dimensional manifolds are therefore always present. Finally, in case c), \(\Lambda_r\) contains interior and exterior points, and hence surface points. A supporting plane through such a point cuts \(\Lambda_r\) in a supporting \((r-1)\)-dimensional manifold, which contains one of dimension \(s\).

The following theorem is dual to theorem 1.:

2. \emph{If \(\Lambda_r\) is a linear \(r\)-dimensional manifold, \(0\leq r<n-1\) and \(n>s>r\), then among the linear manifolds of \(s\) dimensions passing through \(\Lambda_r\) there are, \NFolio{15}{12}}
\Li{a)}{\emph{if \(\Lambda_r\) cuts the body, only cutting ones,}}
\Li{b)}{\emph{if \(\Lambda_r\) supports the body, cutting and supporting ones,}}
\Li{c)}{\emph{if \(\Lambda_r\) is an exterior manifold, cutting, supporting and exterior ones.}}

Here the correctness of a) is immediate. Moreover, in every case there are cutting \(s\)-dimensional manifolds through \(\Lambda_r\), and in case b) no exterior manifolds can pass through \(\Lambda_r\). It remains only to prove the existence, in case b), of supporting, and in case c), of supporting and exterior \(s\)-dimensional manifolds through \(\Lambda_r\). It suffices to prove this for supporting or exterior planes through \(\Lambda_r\). For if an exterior plane \(\Lambda_{n-1}\) is drawn through \(\Lambda_r\), then every manifold through \(\Lambda_r\) lying in \(\Lambda_{n-1}\) is also exterior; if a supporting plane \(\Lambda_{n-1}\) is drawn through \(\Lambda_r\), and if \(\omega\) is a point common to \(\Lambda_{n-1}\) and \(\mathrm K\), then every manifold containing \(\Lambda_r\) and \(\omega\), and lying in \(\Lambda_{n-1}\), is supporting. --- If now \(r=0\), so that \(\Lambda_r\) is a point \(\omega\), then in case b) this point lies on the surface and at least one supporting plane passes through \(\omega\). In case c), \(\omega\) is exterior and there is a point \(\alpha\) of the body \(\mathrm K\) for which the distance \(|\alpha-\omega|\) is minimal. The plane \(\mathrm N\) through \(\omega\) perpendicular to the line joining \(\omega\) and \(\alpha\) is then exterior. --- The case \(r>0\) is reduced to \(r=0\) by choosing a point \(\omega\) on \(\Lambda_r\), which in case b) is to belong to the surface, putting \(\Lambda_r=\omega+\mathrm M\), and projecting onto the module \(\mathrm M_1\) complementary to \(\mathrm M\). The projection \(\mathrm K_1\) of \(\mathrm K\) is then a convex \((n-r)\)-dimensional body, the projection of \(\Lambda_r\) is a point \(\omega_1\), and every point of space whose projection is \(\omega_1\) lies in \(\Lambda_r\). By § 26, 5. we may conclude that in case b) \(\omega_1\) belongs to the boundary of \(\mathrm K_1\), while in case c) \(\omega_1\) is an exterior point of \(\mathrm K_1\). Applying the results obtained for \(r=0\), we conclude that among the \((n-r-1)\)-dimensional manifolds through \(\omega_1\) lying in \(\mathrm M_1\) there are in case b) some which support \(\mathrm K_1\), and in case c) exterior ones. These manifolds are the projections of planes which pass through \(\Lambda_r\) and are, with respect to \(\mathrm K\), supporting or exterior. --- Let \(\mathrm B\) be the smallest ray system containing \(\mathrm K\) and having origin \(\Lambda_r\) \((r\geq0)\). It is convex and, if \(\Lambda_r\) is exterior, also \NFolio{15}{13}closed (§ 18). If, in this case, \(\mathrm N\) is an exterior plane with respect to \(\mathrm K\) and passing through \(\Lambda_r\), then \(\mathrm B\) lies wholly in the half-space bounded by \(\mathrm N\) to which \(\mathrm K\) belongs. The system \(\mathrm B\) consists of all half-manifolds with origin \(\Lambda_r\) which contain points of \(\mathrm K\). Since \(\mathrm N\) contains no such points, it has in common with \(\mathrm B\) only the points of \(\Lambda_r\); and since \(\mathrm N\) must contain every origin point of \(\mathrm B\), \(\Lambda_r\) is the total origin of \(\mathrm B\). If further \(\beta\) is a surface point of \(\mathrm B\) not lying in \(\Lambda_r\), and \(\mathrm N_1\) is a supporting plane of \(\mathrm B\) through \(\beta\), then \(\mathrm N_1\) also contains points of \(\mathrm K\), and so is a supporting plane of \(\mathrm K\) passing through \(\Lambda_r\). This settles the rest of theorem 2. --- Since in case b) a supporting plane can be drawn through \(\Lambda_r\), the ray system \(\mathrm B\), and likewise \(\mathrm B'\), is in a half-space in that case. In case a), however, \(\mathrm B\) cannot have a supporting plane, for such a plane would pass through \(\Lambda_r\) and would also have to be a bound for \(\mathrm K\), although in this case every plane through \(\Lambda_r\) cuts the body. Thus the convex system \(\mathrm B\) fills the whole space \(\mathrm P\). Hence:

3. \emph{The smallest ray system \(\mathrm B\), containing a convex body and having origin \(\Lambda\), is equal to \(\mathrm P\) if and only if \(\Lambda\) cuts the body. If the manifold \(\Lambda\) is exterior, then it is the total origin of \(\mathrm B\).}

We divide the supporting manifolds \(\Lambda\) of the convex body \(\mathrm K\) according to ``\emph{order}'' and ``\emph{class}''. The order \(r\) denotes the dimension of the intersection of \(\Lambda\) with \(\mathrm K\); the class is put equal to \(k\) when the stage of the smallest closed ray system containing \(\mathrm K\) and having origin \(\Lambda\) is given by \(n-1-k\). For example, for a sphere the order and class of all supporting manifolds are \(=0\). For a polyhedron in three-dimensional space, one has supporting lines of zeroth and first order, and supporting planes of zeroth, first, and second order. Manifolds of second class are the vertices; those of first class are the remaining points lying on the edges, together with the lines in which the edges lie. For a circular cone, the base has order 2 and the vertex class 2. The generators and the lines lying in the plane of the base circle and cutting it have order 1 and class 0; the tangents of the base circle and the lines having only the vertex in common with the cone have order 0 and class 1.

\NFolio{15}{14}§ 28. \emph{Relatively interior points; relatively cutting manifolds.}

With respect to an \(r\)-dimensional body \(\mathrm K_r\), too, we can divide all linear manifolds \(\Lambda\) of \(n\)-dimensional space into three kinds: exterior manifolds, that is, those containing no point of \(\mathrm K_r\); supporting manifolds; and cutting manifolds. In agreement with the definition previously given for supporting planes, however, we call the manifold \(\Lambda\) cutting only when it contains interior points without containing the body \(\mathrm K_r\) entirely. Thus, if \(\mathrm K_r\) is wholly contained in \(\Lambda\), then \(\Lambda\) is to count as a supporting manifold.

The body \(\mathrm K_r\) contains convex subbodies (of the same or a smaller dimension). We say that the linear manifold \(\Lambda\) \emph{cuts the body \(\mathrm K_r\) relatively} if it cuts a convex subbody of \(\mathrm K_r\). Among the relatively cutting manifolds we also include the \emph{relatively interior points}, that is, those which are interior points of a convex subbody. Those supporting manifolds (surface points) which do not cut relatively (are not relatively interior points) we call \emph{essential supporting manifolds}.

\emph{Example:} For a convex polyhedron in three-dimensional space the essential supporting manifolds are: the vertices; the lines through a vertex which otherwise have no point in common with the body; the lines in which the edges lie; all supporting planes; and the whole space.

We now prove:

1. \emph{With respect to the \(r\)-dimensional body \(\mathrm K_r\), the linear manifold \(\Lambda\) is relatively cutting if and only if, after all points lying in \(\Lambda\) are removed from \(\mathrm K_r\), the remaining point-set is not convex.}

Indeed, let \(\Sigma\) denote the (possibly empty) system of points which belong to \(\mathrm K_r\) but not to \(\Lambda\). If \(\Lambda\) cuts the body relatively, then \(\Lambda\) contains a point \(\alpha\) of \(\mathrm K_r\) for which some neighborhood, say of dimension \(r_1\), belongs to \(\mathrm K_r\) without lying wholly in \(\Lambda\). Within this neighborhood one can draw through \(\alpha\) a segment which lies in \(\mathrm K_r\) and has only the point \(\alpha\) in common with \(\Lambda\). If \(\beta,\gamma\) are two points of this segment on opposite sides of \(\alpha\), then \(\beta\) and \(\gamma\) belong to \(\Sigma\), whereas \(\alpha\) does not. Hence \(\Sigma\) is not convex. Conversely, suppose that \(\Sigma\) is not convex. \NFolio{15}{15}Then two points \(\beta,\gamma\) can be found in \(\Sigma\) such that the segment joining them contains a point \(\alpha\) not belonging to \(\Sigma\). The segment is then a one-dimensional subbody of \(\mathrm K_r\), cut at \(\alpha\) by \(\Lambda\); thus \(\Lambda\) cuts \(\mathrm K_r\) relatively.

Let \(\mathrm K_r\) again denote an \(r\)-dimensional convex body. Let \(\omega\) be a relatively interior point ``of \emph{degree \(p\)}'' (\(p>0\)), that is, an interior point of a \(p\)-dimensional subbody \(\mathrm K_p\), but of no subbody of more than \(p\) dimensions. Let \(\gamma\) be any point of the \(p\)-dimensional linear manifold \(\Lambda_p=\mathit{Ln.}\mathrm K_p\) determined by \(\mathrm K_p\), and let \(\alpha,\beta\) be two points, on opposite sides of \(\gamma\), of a line through \(\gamma\) which does not lie in \(\Lambda_p\). The manifold \(\Lambda_p\) and this line determine a linear \((p+1)\)-dimensional manifold \(\Lambda_{p+1}\), divided by \(\Lambda_p\) into two half-manifolds, one containing \(\alpha\), the other \(\beta\). The ray system with origin \(\omega\), consisting of all rays lying in \(\Lambda_p\) together with the two rays of this origin passing through \(\alpha\) and \(\beta\), is omnidirectional within \(\Lambda_{p+1}\). If both \(\alpha\) and \(\beta\) belonged to \(\mathrm K_r\), then on every ray of this system there would lie a point of that body different from \(\omega\), and \(\omega\) would be an interior point of a \((p+1)\)-dimensional subbody lying in \(\Lambda_{p+1}\). Since this contradicts the hypothesis, a one-dimensional, and hence also a higher-dimensional, neighborhood of a point \(\gamma\) in \(\Lambda_p\) can belong to the body \(\mathrm K_r\) only if it lies wholly in \(\Lambda_p\). This also shows (by applying the result to \(\gamma=\omega\)) that \(\Lambda_p\) is uniquely determined by \(\omega\), and that \(\Lambda_p\) can contain no relatively interior point of degree higher than \(p\). Now let \(\mathrm K_p\) mean the convex \(p\)-dimensional subbody which is the intersection of \(\mathrm K_r\) and \(\Lambda_p\), and draw through \(\omega\) a line in \(\Lambda_p\). This line contains two boundary points \(\alpha_1,\beta_1\) of \(\mathrm K_p\). The points \(\alpha_1\) and \(\beta_1\) are accumulation points, within \(\Lambda_p\), of points not belonging to \(\mathrm K_r\); thus, if they are relatively interior points at all, their degree is at most \(p-1\). Hence \(\omega\) lies between two points \(\alpha_1,\beta_1\), each of which is either an essential boundary point of \(\mathrm K_r\) or a relatively interior point of degree less than \(p\). If \(\mathrm K_0\) is therefore the system of essential boundary points of \(\mathrm K_r\), then \(\overline{\mathrm K}_0=\mathrm K_r\). Moreover, after the removal of an essential boundary point from \(\mathrm K_r\), the remaining point-set is convex (theorem 1.). We thus obtain:

\NFolio{15}{16}2. \emph{If \(\mathrm K_0\) is the system of essential boundary points of a convex (\(r\)-dimensional) body \(\mathrm K\), then \(\overline{\mathrm K}_0=\mathrm K\). A point-set \(\mathrm A\) satisfies the condition \(\overline{\mathrm A}=\mathrm K\) if and only if it is contained in \(\mathrm K\) and contains \(\mathrm K_0\).}

§ 29. \emph{Tangents of a convex body.}

Let \(\mathrm K\) be an \(n\)-dimensional convex body. A linear manifold \(\Lambda\) is to be called \emph{relatively exterior} with respect to \(\mathrm K\) if there exists a convex, closed ray system \(\mathrm A\), containing \(\mathrm K\), such that \(\Lambda\) has either no point or only origin points in common with \(\mathrm A\), without belonging wholly to the total origin.

Let \(\Lambda\) be a relatively exterior manifold and \(\mathrm A\) a ray system of the kind just described. Then \(\mathrm A\) can have no interior point of \(\mathrm K\) as an origin; otherwise \(\mathrm A=\mathrm P\). Its total origin would then be \(\mathrm P\), and \(\Lambda\) would be contained in it, contrary to the hypothesis. Moreover, since every point of \(\mathrm K\) also belongs to \(\mathrm A\), whereas every common point of \(\mathrm A\) and \(\Lambda\) is an origin of \(\mathrm A\), the manifold \(\Lambda\) can contain no interior point of \(\mathrm K\) at all. Thus a cutting manifold cannot be relatively exterior. --- On the other hand, every exterior manifold \(\Lambda\) is also relatively exterior. For in this case we can draw through \(\Lambda\) an exterior plane \(\mathrm M\), and a plane \(\mathrm N\) parallel to \(\mathrm M\), so that \(\mathrm M\) is separated from \(\mathrm K\) by \(\mathrm N\). The half-space bounded by \(\mathrm N\) and containing \(\mathrm K\) is then a convex, closed ray system containing \(\mathrm K\) and having no point in common with \(\Lambda\).

Among the supporting manifolds of \(\mathrm K\), however, both relatively exterior and non-relatively-exterior ones may occur. The supporting manifolds of a convex body \(\mathrm K\) which are not relatively exterior we call \emph{tangents} of \(\mathrm K\); the following considerations will justify this name.

1. \emph{Every surface point \(\omega\) of a convex body \(\mathrm K\) belongs to the tangents.}

For, according to the definitions given earlier, \(\omega\) is to be counted among the supporting manifolds. Furthermore, \(\omega\) belongs to every ray system \(\mathrm A\) containing \(\mathrm K\); it is therefore either contained in the origin of \(\mathrm A\), or has in common with \(\mathrm A\) a point, namely \(\omega\), which does not belong to the origin. Hence \(\omega\) is not a relatively exterior manifold.

\NFolio{15}{17}2. \emph{The whole space \(\mathrm P\) belongs to the tangents.}

For it is a supporting manifold of \(\mathrm K\). Moreover, if a ray system \(\mathrm A\) containing \(\mathrm K\) has only origin points in common with \(\mathrm P\), then it must consist entirely of such points; and since it contains interior points of \(\mathrm K\), it must be identical with \(\mathrm P\). But then \(\mathrm P\) is also an origin of \(\mathrm A\), hence contained in its origin, and therefore is not a relatively exterior manifold.

3. \emph{Through every \(r\)-dimensional tangent \(\Lambda_r\) (\(0\leq r<n\)) of \(\mathrm K\), one can draw \((r+1)\)-dimensional tangents. If \(r\leq n-2\), and if \(\mathrm B\) is the smallest convex and closed ray system with origin \(\Lambda_r\) which contains \(\mathrm K\), then the \((r+1)\)-dimensional tangents of \(\mathrm K\) through \(\Lambda_r\) are identical with those \((r+1)\)-dimensional manifolds which contain, besides \(\Lambda_r\), at least one surface point of \(\mathrm B\).}

\emph{Proof:} If \(r=n-1\), the only \((r+1)\)-dimensional manifold through \(\Lambda_r\), namely \(\mathrm P\), is a tangent (theorem 2.). Now suppose \(r<n-1\). The ray system denoted by \(\mathrm B\) in our theorem does not fill the whole space; it is closed and \(n\)-dimensional, and thus has a surface \(\Phi\). If \(\mathrm B\) is a half-space, then \(\Phi\) is a plane; otherwise \(\overline{\Phi}=\mathrm B\). In neither case can \(\Phi\) be contained in \(\Lambda_r\). Thus there are surface points of \(\mathrm B\) outside \(\Lambda_r\) as well. Let \(\mathrm K_1\) be the system of interior points of \(\mathrm K\), and \(\mathrm B_1\) the smallest ray system with origin \(\Lambda_r\) which contains \(\mathrm K_1\). Then \(\mathrm K'_1=\mathrm K\). Successively, one sees that \(\mathrm B\) contains the point-sets \(\mathrm K,\mathrm K_1,\mathrm B_1,\mathrm B'_1\); on the other hand \(\mathrm K'_1=\mathrm K\), and therefore \(\mathrm B\) must also be contained in \(\mathrm B'_1\). Hence \(\mathrm B'_1=\mathrm B\). It follows (§ 26, 4.) that every interior point of \(\mathrm B\) belongs to \(\mathrm B_1\). But \(\mathrm B_1\) consists of those half-manifolds with origin \(\Lambda_r\) which contain interior points of \(\mathrm K\). Now let \(\Lambda_{r+1}\) denote a linear \((r+1)\)-dimensional manifold through \(\Lambda_r\). If it contains interior points of \(\mathrm B\), it also contains interior points of \(\mathrm K\), and hence is not a tangent. If \(\Lambda_{r+1}\) has only the points of \(\Lambda_r\) in common with \(\mathrm B\), it is relatively exterior, and again is not a tangent. Apart from these two cases, \(\Lambda_{r+1}\) must contain a point of the surface of \(\mathrm B\) which does not lie in \(\Lambda_r\). --- We shall now assume that \(\Lambda_{r+1}\) does in fact contain such a surface point \(\omega\), and let us prove that \(\Lambda_{r+1}\) is then a tangent of \(\mathrm K\). For this purpose, consider first a point \(\eta\), different from \(\omega\), in \(\Lambda_{r+1}\), and choose on the line joining \(\omega\) and \(\eta\) a point \(\zeta\) such that \(\omega\) lies between \(\eta\) and \(\zeta\), and \(\zeta\) belongs to the half-manifold with origin \(\Lambda_r\) determined by \(\omega\). \NFolio{15}{18}Then \(\zeta\) belongs to \(\mathrm B\). The point \(\eta\) cannot be an interior point of \(\mathrm B\), for otherwise \(\omega\) too would be an interior point (§ 26, 2.). Thus \(\Lambda_{r+1}\) has no interior point of \(\mathrm B\), or of \(\mathrm K\). It remains to show that \(\Lambda_{r+1}\) is not relatively exterior. To this end, consider a convex, closed ray system \(\mathrm A\) containing \(\mathrm K\), and suppose that \(\Lambda_{r+1}\) has only origin points in common with \(\mathrm A\). Then \(\Lambda_r\) too has only such points in common with \(\mathrm A\), and, since it is not relatively exterior, must belong wholly to the origin of \(\mathrm A\). Now \(\mathrm B\) is the smallest closed ray system with origin \(\Lambda_r\) that contains \(\mathrm K\), so \(\mathrm B\) is a part of \(\mathrm A\). Consequently \(\mathrm A\) has in common with \(\Lambda_{r+1}\) all points of \(\Lambda_r\), as well as \(\omega\). By our assumption, all these points belong to the total origin of \(\mathrm A\); therefore the linear manifold \(\Lambda_{r+1}\) determined by \(\Lambda_r\) and \(\omega\) is wholly contained in this origin (§ 18). This proves the required assertion and completes the proof of theorem 3.

4. \emph{If \(\Lambda_r,\Lambda_s\) are tangents of the convex body \(\mathrm K\), if \(r\) and \(s\) are their dimensions, if \(s\geq r+2\), and if \(\Lambda_r\) lies in \(\Lambda_s\), then there exist \((r+1)\)-dimensional tangents \(\Lambda_{r+1}\) which pass through \(\Lambda_r\) and lie in \(\Lambda_s\).}

Indeed, if \(\mathrm B\) is the smallest closed ray system with origin \(\Lambda_r\) which contains \(\mathrm K\), then \(\Lambda_s\) can contain no interior point of \(\mathrm B\). Moreover, since it is not relatively exterior, it must have in common with \(\mathrm B\) a point \(\omega\) which does not lie in \(\Lambda_r\). The point \(\omega\) and \(\Lambda_r\) then determine an \((r+1)\)-dimensional manifold \(\Lambda_{r+1}\), lying in \(\Lambda_s\), which is a tangent of \(\mathrm K\) by theorem 3.

From theorems 1. to 4., on also taking into account that every tangent contains at least one surface point, it follows: through (in) an \(r\)-dimensional tangent there pass (lie) tangents of every dimension \(>r\) (\(<r\)).

\emph{Examples.} 1) The tangents of a sphere \(\mathrm K\) are those lines and planes which have exactly one point in common with \(\mathrm K\).

2) For a circular cone the tangent planes are: the plane of the base circle, and those planes which have one and only one generator in common with the cone. The tangent lines are those \NFolio{15}{19}which lie in a tangent plane and have in common with the cone at least one point different from the vertex.

3) Let \(\mathrm K_1\) be a sphere, let \(\Lambda\) be a plane which cuts \(\mathrm K_1\) but does not pass through its center, let \(\mathrm K_2\) be the reflection of \(\mathrm K_1\) in the plane \(\Lambda\), and let \(\mathrm K\) be the intersection of \(\mathrm K_1\) and \(\mathrm K_2\). --- Here the tangents of \(\mathrm K\) are the tangents of \(\mathrm K_1\) and \(\mathrm K_2\), insofar as they contain a point of \(\mathrm K\). Thus through every point of the circle in which the surfaces of \(\mathrm K_1\) and \(\mathrm K_2\) meet, there pass two tangent planes of \(\mathrm K\), whereas through every other surface point of \(\mathrm K\) there passes one.

If \(\mathrm K_r\) is a convex body of \(r\) dimensions and \(\Lambda_r=\mathit{Ln.}\mathrm K_r\), then the concepts ``relatively exterior manifold'' and ``tangent'', insofar as manifolds in \(\Lambda_r\) are concerned, are to be defined exactly as in the case \(r=n\). An arbitrary linear manifold \(\Lambda\) is called relatively exterior, respectively a tangent, if its intersection with \(\Lambda_r\) is a relatively exterior manifold, respectively a tangent.

Let \(\mathrm K\) be a convex \(n\)-dimensional body, and \(\omega\) an interior point. Since on every segment joining \(\omega\) to an exterior point there lies a surface point, and since through that surface point there passes at least one tangent plane, \(\mathrm K\) consists of all points which are not separated from \(\omega\) by any tangent plane. --- We now consider the case in which the number of tangent planes is finite. Let \(\gamma\) be a surface point, \(\Sigma_1\) the system of tangent planes through \(\gamma\), \(\Sigma_2\) the system of the remaining tangent planes, and \(d\) the least of the distances from \(\gamma\) to the planes in \(\Sigma_2\). If the planes of the system \(\Sigma_1\) have in common more than the single point \(\gamma\), and hence at least one line through \(\gamma\), mark off on such a line from \(\gamma\), on both sides, a segment of length \(<d\), thereby obtaining two points \(\alpha,\beta\). The point \(\gamma\) is separated from none of \(\alpha,\beta,\omega\) by a plane of \(\Sigma_2\). The segments from \(\omega\) to \(\alpha\) and \(\beta\) are therefore cut by none of the planes in \(\Sigma_2\); and since they meet all the planes of \(\Sigma_1\) only at the endpoints \(\alpha,\beta\), these endpoints belong to the body, and the point \(\gamma\) between \(\alpha\) and \(\beta\) is thus relatively interior. Conversely, suppose that \(\gamma\) is a relatively interior surface point. There is then a neighborhood of \(\gamma\) belonging to \(\mathrm K\); and since it can be cut by none of the planes in \(\Sigma_1\), it must lie wholly in all these \NFolio{15}{20}planes. Thus the necessary and sufficient condition for \(\gamma\) to be an essential surface point is that it be uniquely determined by the tangent planes through it. It follows that only finitely many essential points exist. --- We now start from the assumption that there exist only finitely many essential surface points. Let \(\Lambda\) be a supporting plane, \(\mathrm K_1\) the system of essential points lying in \(\Lambda\), and \(\mathrm K_2\) the system of the remaining essential points. Then \(\overline{\mathrm K}_1\) is contained in \(\Lambda\), whereas \(\overline{\mathrm K}_2\) has no point in common with \(\Lambda\). Hence \(\mathrm K\) is neither \(=\overline{\mathrm K}_1\) nor \(=\overline{\mathrm K}_2\), from which by § 28, 2. it follows that neither of the systems \(\mathrm K_1,\mathrm K_2\) is empty. Let \(\Lambda_1=\mathit{Ln.}\mathrm K_1\), and let \(\mathrm B\) be the smallest ray system with origin \(\Lambda_1\) which contains \(\overline{\mathrm K}_2\). Then \(\mathrm B\) is convex and closed (§ 21, 4.; § 18) and contains \(\mathrm K_1\) and \(\mathrm K_2\), hence also \(\mathrm K\). It consists of all half-manifolds with origin \(\Lambda_1\) which contain points of \(\overline{\mathrm K}_2\). Since \(\Lambda\) contains no such point, it has in common with \(\mathrm B\) only the points of the origin \(\Lambda_1\). If \(\Lambda_1\) is only a proper part of \(\Lambda\), then \(\Lambda\) is a relatively exterior supporting plane. Furthermore, let \(\mathrm A\) be any convex, closed ray system which contains \(\mathrm K\) and has only origin points in common with \(\Lambda\). Since the common points include those of \(\mathrm K_1\), the linear manifold \(\Lambda_1\) determined by \(\mathrm K_1\) must also belong to the origin of \(\mathrm A\). In the case \(\Lambda_1=\Lambda\), therefore, \(\Lambda\) belongs to the total origin of every such ray system, and hence is a tangent plane. Thus a supporting plane is a tangent plane if and only if it is the smallest linear manifold determined by the essential points of \(\mathrm K\) lying in it. It follows that the number of tangent planes is finite. Thus we see:

5. \emph{The convex bodies with finitely many essential points are identical with those having finitely many tangent planes.}

These bodies are called \emph{convex polyhedra}. The essential points of a polyhedron are called its vertices, and its tangent planes simply polyhedral planes.

Let \(\mathrm K\) be a convex \(n\)-dimensional polyhedron, \(\Lambda\) a plane of the polyhedron, \(\mathrm K_1\) the system of vertices lying in \(\Lambda\), and \(\mathrm K_2\) the system of all points of \(\mathrm K\) which do not lie in \(\Lambda\). The point-sets \(\overline{\mathrm K}_1\) and \(\mathrm K_2\) are convex; and the same is true of the point-set formed from \(\overline{\mathrm K}_1\) and \(\mathrm K_2\) together, because every point of a segment joining a point \(\alpha\) of \(\overline{\mathrm K}_1\) to a \NFolio{15}{21}point \(\beta\) of \(\mathrm K_2\) belongs to \(\mathrm K\), and, apart from \(\alpha\) itself, to \(\mathrm K_2\). This convex point-set composed of \(\overline{\mathrm K}_1\) and \(\mathrm K_2\) contains all the vertices of \(\mathrm K\), and is therefore identical with \(\mathrm K\). Thus \(\overline{\mathrm K}_1\) is the system of all points of \(\mathrm K\) lying in \(\Lambda\), and is also called a \emph{polyhedral face}. Since the plane \(\Lambda\) is uniquely determined by the points of \(\mathrm K_1\), and every point of \(\mathrm K_1\), as is immediately seen, is also essential with respect to \(\overline{\mathrm K}_1\), the polyhedral face \(\overline{\mathrm K}_1\) is to be regarded as an \((n-1)\)-dimensional convex polyhedron with vertex-system \(\mathrm K_1\). Since at least \emph{one} tangent plane passes through every surface point of a convex body, and since for convex polyhedra the tangent planes are identical with the polyhedral planes, every surface point belongs to at least \emph{one} polyhedral face. If it is an interior point of a polyhedral face, then it is a relatively interior point of degree \(n-1\); otherwise its degree is smaller. Furthermore, since the \(p\)-dimensional manifold in which a \(p\)-dimensional neighborhood belonging to the body lies is uniquely determined by a relatively interior point of degree \(p\), an interior point of one polyhedral face can lie on no second face. The polyhedral faces are also called the \((n-1)\)-dimensional \emph{boundary configurations} of the convex polyhedron \(\mathrm K\). Since each of them is an \((n-1)\)-dimensional convex polyhedron, its boundary is composed of a finite number of \((n-2)\)-dimensional boundary configurations. In this way one obtains a finite number of boundary configurations of dimensions \(n-1,n-2,\ldots 1,0\), and it follows immediately that every relatively interior point of \(\mathrm K\) of degree \(k\) is an interior point of a definite \(k\)-dimensional boundary configuration. The boundary configurations of dimension 0 are the vertices of the polyhedron. --- The (\(k\)-dimensional) linear manifolds in which the (\(k\)-dimensional) boundary configurations lie can be characterized in various ways: for example, as those manifolds for which the order (§ 27) equals the dimension, while class and dimension together equal \(n-1\); or as those manifolds which are both essential and tangent. We omit the simple proof of these statements. We shall not pursue the theory of convex polyhedra further; our purpose here was merely to indicate briefly the place they occupy among convex bodies in general.

\NFolio{15}{22}\section*{VII. The convex figures of projective geometry.}

§ 30. \emph{Fundamental concepts of projective geometry.}

In the geometry of three-dimensional projective space it is customary to introduce, besides the point, the line and the plane as \emph{elements}, which are to be distinguished from the point-sets lying in them that we have hitherto designated by these names. In higher-dimensional projective geometry there is a correspondingly larger number of different kinds of elements. We shall distinguish them as elements of different ``\emph{index}'', in such a way that ``element of index 1'' is synonymous with ``point'', ``element of index 2'' with ``line'', and so on. For the analytic treatment we again use the system \(\mathrm P\) of complex numbers with \(n\) units \(\varepsilon_1,\ldots \varepsilon_n\), but now it serves us to represent the geometry of a projective space of \(n-1\) dimensions. To every module of rank \(r\geq1\) there corresponds an element of index \(r\), which we denote in the same way as the module, and conversely. The element \(\mathrm A\) lies in the element \(\mathrm B\) (\(\mathrm B\) passes through \(\mathrm A\)) if the module \(\mathrm A\) is contained in the module \(\mathrm B\). To the module consisting solely of the number 0, which we also denote by 0, there corresponds no element. We also designate a point by a nonzero complex number which represents a basis of the corresponding module and is therefore determined only up to a real factor.

The intersection of two modules \(\mathrm A,\mathrm B\) will be denoted by \((\mathrm A,\mathrm B)\), and the smallest module containing \(\mathrm A\) and \(\mathrm B\) by \([\mathrm A,\mathrm B]\). Between the ranks \(a,b,c,d\) of the modules \(\mathrm A,\mathrm B,\Gamma=[\mathrm A,\mathrm B],\Delta=(\mathrm A,\mathrm B)\) there is the relation
\[ a+b=c+d \]
(§ 2). If \(a>0,b>0\), and hence \(c>0\), the element \(\Gamma\) is called the \emph{join} (the joining element) of the elements \(\mathrm A\) and \(\mathrm B\). If also \(d>0\), the element \(\Delta\) is called the \emph{intersection} of \(\mathrm A\) and \(\mathrm B\). In the case \(d=0\), \(\mathrm A\) and \(\mathrm B\) have no point in common.

If the module \(\mathrm A\) is contained in the module \(\Gamma\), we denote by \(\{\mathrm A,\Gamma\}\) the system of modules, or of the corresponding elements, lying between \(\mathrm A\) and \(\Gamma\), that is, containing \(\mathrm A\) and contained in \(\Gamma\). Furthermore, if \(a\geq0\) is the rank of \(\mathrm A\), \(c=a+r+1\) the rank of \(\Gamma\), and \(r\geq1\), we denote by \NFolio{15}{23}\(\{\mathrm A,\Gamma\}_1\) and \(\{\mathrm A,\Gamma\}_2\) the systems of elements of index \(a+1\), respectively \(c-1\), passing through \(\mathrm A\)\footnote{The words ``passing through \(\mathrm A\)'' naturally have a meaning only when \(a>0\); in the case \(a=0\) they are simply to be deleted. This applies likewise below, where we shall no longer expressly mention it. Thus \(\{0,\Gamma\}_1\) means the system of points lying in \(\Gamma\), and \(\{0,\Gamma\}_2\) the system of elements of index \(r\) lying in \(\Gamma\), when \(r+1\) is the index of \(\Gamma\).} and lying in \(\Gamma\). The systems \(\{\mathrm A,\Gamma\}_1\) and \(\{\mathrm A,\Gamma\}_2\) are called \emph{\(r\)-dimensional linear (projective) systems of the first} and \emph{of the second kind} respectively. For \(r=1\) the two systems are identical, so the distinction between two kinds of system disappears. --- As an example we take three-dimensional space (\(n=4\)). Here there are three one-dimensional linear systems: a range of points (\(a=0,c=2\)), a pencil of lines (\(a=1,c=3\)), and a pencil of planes (\(a=2,c=4\)); furthermore, two two-dimensional systems of the first kind: the system of points of a plane (\(a=0,c=3\)) and a bundle of lines (\(a=1,c=4\)); two two-dimensional systems of the second kind: the system of lines of a plane (\(a=0,c=3\)) and a bundle of planes (\(a=1,c=4\)); and finally, corresponding to the case \(a=0,c=4\), one three-dimensional system of the first and one of the second kind: the system of all points and of all planes of space, respectively.

Suppose that the relations
\[[\mathrm A,\mathrm B]=\Gamma,\qquad (\mathrm A,\mathrm B)=\Delta, \tag{1.}\]
hold among the modules \(\mathrm A,\mathrm B,\Gamma,\Delta\). Then the two systems \(\{\mathrm A,\Gamma\}\) and \(\{\Delta,\mathrm B\}\) can be placed in a very simple one-to-one relation. Namely, if \(\mathrm M\) is a module in \(\{\mathrm A,\Gamma\}\), and if
\[(\mathrm M,\mathrm B)=\mathrm N,\qquad [\mathrm N,\mathrm A]=\mathrm M_1 \tag{2.}\]
is set, it follows immediately that \(\mathrm N\) belongs to the system \(\{\Delta,\mathrm B\}\), and from this in turn that \(\mathrm M_1\) occurs in the system \(\{\mathrm A,\Gamma\}\). By the first equation (2.), \(\mathrm N\), and by hypothesis also \(\mathrm A\), is contained in \(\mathrm M\). The second equation (2.) now shows that \(\mathrm M_1\) too must be a part of \(\mathrm M\). Furthermore, one immediately obtains the equations
\[[\mathrm M,\mathrm B]=\Gamma,\qquad (\mathrm N,\mathrm A)=\Delta. \tag{3.}\]
If \(a,b,c,d,m,n,m_1\) denote the ranks of the modules \(\mathrm A,\mathrm B,\Gamma,\Delta,\mathrm M,\mathrm N,\mathrm M_1\), then from (1.), (2.), and (3.) it follows that
\[ \begin{gathered} a+b=c+d,\qquad m+b=c+n,\qquad n+a=m_1+d,\\ m_1-n=a-d=c-b=m-n,\qquad m_1=m \end{gathered} \]
and hence, since \(\mathrm M_1\) is a part of \(\mathrm M\), \(\mathrm M_1=\mathrm M\). The equations \NFolio{15}{24}\[ (\mathrm M,\mathrm B)=\mathrm N,\qquad [\mathrm N,\mathrm A]=\mathrm M \]
show that there is a one-to-one correspondence between \(\{\mathrm A,\Gamma\}\) and \(\{\Delta,\mathrm B\}\), in which each element \(\mathrm N\) (respectively \(\mathrm M\)) of the second (first) system is obtained from the corresponding \(\mathrm M\) (\(\mathrm N\)) of the first (second) by intersecting it with \(\mathrm B\) (joining it to \(\mathrm A\)). The difference \(m-n\) remains constant, equal to \(a-d=c-b\), as \(\mathrm M\) and \(\mathrm N\) range over the systems. The correspondence is called a \emph{perspectivity}; when \(\mathrm A\) is contained in \(\mathrm B\), it becomes the identity transformation of the system \(\{\mathrm A,\mathrm B\}\).

For the exposition of collineations and correlations we need some theorems about linear functions (§ 3). Such a function \(\varphi(\xi)\) maps the numbers of a module \(\Gamma\) to numbers which again form a module \(\Gamma_1\). We write \(\Gamma_1=\varphi(\Gamma)\). If \(\mathrm A,\mathrm B\) are arbitrary modules, then, as \(\alpha\) ranges over \(\mathrm A\) and \(\beta\) over \(\mathrm B\), \(\alpha+\beta\) represents only numbers of the module \([\mathrm A,\mathrm B]\), and every number of that module at least once. Hence \(\varphi(\alpha)\), \(\varphi(\beta)\), \(\varphi(\alpha)+\varphi(\beta)\), and \(\varphi(\alpha+\beta)\) range over the modules \(\varphi(\mathrm A)\), \(\varphi(\mathrm B)\), \([\varphi(\mathrm A),\varphi(\mathrm B)]\), and \(\varphi([\mathrm A,\mathrm B])\), respectively. But since \(\varphi(\alpha+\beta)=\varphi(\alpha)+\varphi(\beta)\), it follows that
\[ \varphi([\mathrm A,\mathrm B])=[\varphi(\mathrm A),\varphi(\mathrm B)]. \]
If \(\Gamma\) has rank \(c\), and the module \(\Gamma_1=\varphi(\Gamma)\) has rank \(c_1\), then \(c\geq c_1\). Conversely, given two modules \(\Gamma,\Gamma_1\) of ranks \(c,c_1<c\), one can always find linear functions which map \(\Gamma\) onto \(\Gamma_1\). For if \(\gamma_1,\ldots \gamma_c\) is a basis of \(\Gamma\) and \(\gamma'_1,\ldots \gamma'_c\) a basis of \(\Gamma_1\), then, since a linear function may be prescribed arbitrarily at \(n\) linearly independent places, one may require \(\varphi(\gamma_i)=\gamma'_i\). Then \(\varphi(\Gamma)=\Gamma_1\). In the case \(c=c_1\), the mapping of \(\Gamma\) onto \(\Gamma_1\) effected by \(\varphi(\xi)\) is uniquely invertible, and its inverse is likewise effected by a linear function. In this case \(\varphi(\xi)\) vanishes within \(\Gamma\) only at \(\xi=0\). If, however, \(c_1<c\), there is a linear relation \(a_1\gamma'_1+\cdots+a_c\gamma'_c=0\), and
\[ 0=a_1\gamma'_1+\cdots+a_c\gamma'_c=\varphi(a_1\gamma_1+\cdots+a_c\gamma_c),\qquad a_1\gamma_1+\cdots+a_c\gamma_c\ne0; \]
thus \(\varphi(\xi)\) has nonzero zeros in \(\Gamma\). In every case these zeros form a module \(\Delta\). If \(d\) is the rank of \(\Delta\), a basis of \(\Delta\) can be enlarged, by adjoining \(c-d\) numbers, to a \NFolio{15}{25}basis of \(\Gamma\). These \(c-d\) numbers then form a basis of a module \(\mathrm Z\) of rank \(c-d\), for which
\[ [\Delta,\mathrm Z]=\Gamma,\qquad (\Delta,\mathrm Z)=0 \]
holds. Since \(\Delta\) comprises all the zeros which \(\varphi(\xi)\) has in \(\Gamma\), the second of these relations shows that \(\varphi(\xi)\) vanishes in \(\mathrm Z\) only at \(\xi=0\); hence \(\varphi(\mathrm Z)\) has the same rank as \(\mathrm Z\), namely \(c-d\). By the first relation,
\[ \Gamma_1=\varphi(\Gamma)=\varphi([\Delta,\mathrm Z])=[\varphi(\Delta),\varphi(\mathrm Z)]=[0,\varphi(\mathrm Z)]=\varphi(\mathrm Z). \]
Thus \(c-d\) is the rank of \(\Gamma_1\). That is, \emph{the difference between the ranks of \(\Gamma\) and \(\varphi(\Gamma)\) is equal to the rank of the module formed by the zeros of \(\varphi(\xi)\) lying in \(\Gamma\).}

Let \(\Gamma\) be any module, and \(\varphi(\xi)\) a linear function which for the moment we suppose to be defined only for the numbers of \(\Gamma\); let \(\Delta\) be the module formed by the zeros of \(\varphi(\xi)\). If \(\mathrm A\) is a submodule of \(\Gamma\), then \((\Delta,\mathrm A)\) is the system of zeros of \(\varphi(\xi)\) contained in \(\mathrm A\). The rank difference between \(\Gamma\) and \(\varphi(\Gamma)\) equals the rank of \(\Delta\), while that between \(\mathrm A\) and \(\varphi(\mathrm A)\) equals the rank of \((\Delta,\mathrm A)\). The latter is therefore at most equal to the former, and is equal to it only when \(\mathrm A\) contains \(\Delta\), that is, when \(\mathrm A\) belongs to the system \(\{\Delta,\Gamma\}\). If \(\mathrm A_1\) is a submodule of \(\Gamma_1=\varphi(\Gamma)\), then the numbers \(\xi\) in \(\Gamma\) for which \(\varphi(\xi)\) belongs to \(\mathrm A_1\) again constitute a module \(\mathrm A\) in the system \(\{\Delta,\Gamma\}\). Since \(\varphi(\xi)\) actually assumes every value in \(\mathrm A_1\), \(\varphi(\mathrm A)=\mathrm A_1\). Conversely, every module \(\mathrm A\) of the system \(\{\Delta,\Gamma\}\) always contains all the numbers \(\xi\) for which \(\varphi(\xi)\) belongs to \(\varphi(\mathrm A)\). For every such number \(\xi\) there must be a number \(\alpha\) in \(\mathrm A\) for which \(\varphi(\xi)=\varphi(\alpha)\). Hence \(\varphi(\xi-\alpha)=\varphi(\xi)-\varphi(\alpha)=0\), and therefore \(\xi=\alpha+\delta\), where \(\delta\) denotes a number in \(\Delta\). But since \(\mathrm A\) contains the module \(\Delta\), \(\xi\) itself is a number in \(\mathrm A\). --- The function \(\varphi(\xi)\) thus effects a uniquely invertible correspondence between the modules of the systems \(\{\Delta,\Gamma\}\) and \(\{0,\varphi(\Gamma)\}\). If \(\mathrm A\) is any module (element) in \(\{\Delta,\Gamma\}\), then under this correspondence the two systems \(\{\mathrm A,\Gamma\}\) and \(\{\varphi(\mathrm A),\varphi(\Gamma)\}\) are mapped onto each other one-to-one. This mapping is called a \emph{collineation}. --- Thus, \emph{in order that a linear function \(\varphi\) effect a collineation between the systems \(\{\mathrm A,\Gamma\}\) and \(\{\varphi(\mathrm A),\varphi(\Gamma)\}\), it is necessary and sufficient that all zeros of \(\varphi(\xi)\) occurring in \(\Gamma\) also be contained in \(\mathrm A\), or, equivalently, that the rank difference between \NFolio{15}{26}\(\Gamma\) and \(\varphi(\Gamma)\) equal that between \(\mathrm A\) and \(\varphi(\mathrm A)\). As \(\mathrm M\) ranges over the system \(\{\mathrm A,\Gamma\}\), the rank difference between \(\mathrm M\) and \(\varphi(\mathrm M)\) remains constant.} --- If \(c,c_1\) are the ranks of \(\Gamma,\Gamma_1=\varphi(\Gamma)\), if \(c<n\), and if \(\mathrm P_1\) is a module of rank \(c_1+n-c\) containing \(\Gamma_1\), then a basis of \(\Gamma\) may be extended to a basis of the system \(\mathrm P\) of all complex numbers by adjoining \(n-c\) independent numbers \(\gamma_1,\ldots \gamma_{n-c}\), and a basis of \(\Gamma_1\) may be extended to a basis of \(\mathrm P_1\) by adjoining \(n-c\) independent numbers \(\gamma'_1,\ldots \gamma'_{n-c}\). The function \(\varphi\), hitherto defined only within \(\Gamma\), can then be extended as a linear function over the whole system \(\mathrm P\) by requiring \(\varphi(\gamma_i)=\gamma'_i\) (\(i=1,\ldots n-c\)). The function \(\varphi(\xi)\) then maps the system \(\{\Delta,\mathrm P\}\) collinearly onto the system \(\{0,\mathrm P_1\}\). \emph{Thus every collineation can be regarded as part of a collineation between two systems of the form \(\{\Delta,\mathrm P\}\) and \(\{0,\mathrm P_1\}\).}

If \(\mathrm B,\mathrm B_1\) are modules of the same rank \(r+1\), then \(\{0,\mathrm B\}\) and \(\{0,\mathrm B_1\}\) can be related collinearly. To obtain a particular collineation, one may arbitrarily assign to \(r+2\) points \(\beta_0,\beta_1,\ldots \beta_{r+1}\) in \(\mathrm B\), every \(r+1\) of which are linearly independent, \(r+2\) such points \(\beta'_0,\beta'_1,\ldots \beta'_{r+1}\) in \(\mathrm B_1\). There is a linear relation among \(\beta_0,\ldots \beta_{r+1}\) all of whose coefficients are nonzero; since the numbers \(\beta\) designating the points are determined only up to a real factor, we may suppose it to have the form \(\beta_0+\beta_1+\cdots+\beta_{r+1}=0\). Similarly, we may suppose that the unique relation among the numbers \(\beta'\) has the form \(\beta'_0+\beta'_1+\cdots+\beta'_{r+1}=0\). If the linear function \(\varphi(\xi)\) is to map the points \(\beta_i\) onto the corresponding \(\beta'_i\), then \(r+2\) equations of the form \(\varphi(\beta_i)=c_i\beta'_i\) must hold. But then
\[ 0=\varphi(\beta_0+\beta_1+\cdots+\beta_{r+1})=c_0\beta_0\Sic{15-3}+c_1\beta_1+\cdots+c_{r+1}\beta_{r+1}. \]
It must therefore be the case that \(c_0=c_1=\cdots=c_{r+1}\). Now let \(\psi(\xi)\) denote the function uniquely determined within the module \(\mathrm B\) by the \(r+1\) conditions \(\psi(\beta_1)=\beta'_1,\ldots \psi(\beta_{r+1})=\beta'_{r+1}\). Then also \(\psi(\beta_0)=\beta'_0\). The required function \(\varphi(\xi)\) must have the form \(\varphi(\xi)=c\psi(\xi)\), and is therefore determined up to the factor \(c\). But since \(c\mathrm M=\mathrm M\) for every module \(\mathrm M\), the different functions \(c\psi(\xi)\) all give the same collineation.

Suppose that the relations \NFolio{15}{27}\[ (\mathrm A,\mathrm B)=\Delta,\qquad [\mathrm A,\mathrm B]=\Gamma, \]
hold among the modules \(\mathrm A,\mathrm B,\Gamma,\Delta\), and determine the module \(\mathrm Z\) so that
\[ (\Delta,\mathrm Z)=0,\qquad [\Delta,\mathrm Z]=\mathrm B \]
Then the system \(\{\mathrm A,\Gamma\}\) is perspective to \(\{\Delta,\mathrm B\}\), and the latter to \(\{0,\mathrm Z\}\). If \(\mathrm M,\mathrm N,\Sigma\) are corresponding modules of the systems \(\{\mathrm A,\Gamma\}\), \(\{\Delta,\mathrm B\}\), and \(\{0,\mathrm Z\}\), then
\[ \mathrm N=(\mathrm M,\mathrm B),\qquad \mathrm M=[\mathrm N,\mathrm A],\qquad \Sigma=(\mathrm N,\mathrm Z),\qquad \mathrm N=[\Sigma,\Delta]. \]
The module \(\mathrm Z\) lies in \(\mathrm B\), so \((\mathrm M,\mathrm Z)\) lies in \((\mathrm M,\mathrm B)=\mathrm N\), and hence also in \((\mathrm N,\mathrm Z)=\Sigma\). But since \(\mathrm N\) lies in \(\mathrm M\), it follows that
\[(\mathrm M,\mathrm Z)=\Sigma. \tag{4.}\]
The module \([\Sigma,\mathrm A]\) contains \([\Sigma,\Delta]=\mathrm N\), and therefore also \([\mathrm N,\mathrm A]=\mathrm M\). But since \(\mathrm N\) contains \(\Sigma\), it follows that
\[[\Sigma,\mathrm A]=\mathrm M. \tag{5.}\]
For \(\mathrm M=\mathrm A\) we have \(\Sigma=0\), and for \(\mathrm M=\Gamma\), \(\Sigma=\mathrm Z\). In these cases equations (4.) and (5.) give
\[ (\mathrm A,\mathrm Z)=0,\qquad [\mathrm A,\mathrm Z]=\Gamma. \]
These equations show that a basis of \(\Gamma\) consisting of linearly independent numbers is obtained by choosing such a basis from each of the modules \(\mathrm A,\mathrm Z\) and combining them. Since a linear function \(\varphi(\xi)\) may be prescribed arbitrarily at linearly independent places, it can be chosen so that \(\varphi(\mathrm A)=\Delta\) and \(\varphi(\xi)=\xi\) for every number \(\xi\) in \(\mathrm Z\). It then follows that
\[ \varphi(\mathrm M)=\varphi([\Sigma,\mathrm A])=[\varphi(\Sigma),\varphi(\mathrm A)]=[\Sigma,\Delta]=\mathrm N. \]
The equation \(\varphi(\mathrm M)=\mathrm N\) shows: \emph{Every perspective relation is a collinear one.}

We now consider two systems \(\{\mathrm A,\Gamma\}\)\footnote{This notation already includes the assumption that \(\mathrm A\) is a submodule of \(\Gamma\).} and \(\{\mathrm A_1,\Gamma_1\}\), denote the ranks of the modules \(\mathrm A,\Gamma,\mathrm A_1,\Gamma_1\) by \(a,c,a_1,c_1\), and suppose the differences \(c-a,c_1-a_1\) to be equal. We obtain a system \(\{0,\mathrm B\}\) perspective to \(\{\mathrm A,\Gamma\}\), and a system \(\{0,\mathrm B_1\}\) perspective to \(\{\mathrm A_1,\Gamma_1\}\), if \(\mathrm B\) and \(\mathrm B_1\) are chosen so that
\[ (\mathrm A,\mathrm B)=0,\quad [\mathrm A,\mathrm B]=\Gamma,\quad (\mathrm A_1,\mathrm B_1)=0,\quad [\mathrm A_1,\mathrm B_1]=\Gamma_1 \]
holds. Then \(\mathrm B\) and \(\mathrm B_1\) have the same rank \(c-a=c_1-a_1\), and the systems \(\{0,\mathrm B\}\), \(\{0,\mathrm B_1\}\) can be related collinearly. --- Suppose that such a \NFolio{15}{28}collineation is given. In its analytic representation we may choose whether to use a function mapping \(\mathrm B\) into \(\mathrm B_1\), or one mapping \(\mathrm B_1\) into \(\mathrm B\). Under the assumption \(a\geq a_1\), we choose the first form. The function \(\varphi(\xi)\) which effects the mapping need at first be defined only for the numbers \(\xi\) in \(\mathrm B\). We then extend the domain of \(\varphi(\xi)\) over the whole module \(\Gamma\), and require \(\varphi(\mathrm A)=\mathrm A_1\), which is possible in view of the relations \((\mathrm A,\mathrm B)=0\), \(a\geq a_1\). In the collineation, every module \(\mathrm N\) in \(\{0,\mathrm B\}\) corresponds to the module \(\mathrm N_1=\varphi(\mathrm N)\) in \(\{0,\mathrm B_1\}\); in the two perspectivities, \(\mathrm N\) and \(\mathrm N_1\) correspond to the modules \(\mathrm M=[\mathrm N,\mathrm A]\), \(\mathrm M_1=[\mathrm N_1,\mathrm A_1]\). We thereby obtain a uniquely invertible mapping of the systems \(\{\mathrm A,\Gamma\}\) and \(\{\mathrm A_1,\Gamma_1\}\). This mapping is again collinear, for it is effected by the function \(\varphi(\xi)\), since
\[ \varphi(\mathrm M)=\varphi([\mathrm N,\mathrm A])=[\varphi(\mathrm N),\varphi(\mathrm A)]=[\mathrm N_1,\mathrm A_1]=\mathrm M_1 \]
--- We now show conversely that a collinear mapping of the two systems \(\{\mathrm A,\Gamma\}\), \(\{\mathrm A_1,\Gamma_1\}\) also relates collinearly the systems \(\{0,\mathrm B\}\), \(\{0,\mathrm B_1\}\) perspective to them. In the present case a linear function \(\varphi(\xi)\) is given which maps \(\mathrm A\) and \(\Gamma\) onto \(\mathrm A_1\) and \(\Gamma_1\); what must be shown is the existence of a linear function \(\psi(\xi)\) which maps \(\{0,\mathrm B\}\) collinearly onto \(\{0,\mathrm B_1\}\) in such a way that the modules \([\mathrm N,\mathrm A]\) and \([\psi(\mathrm N),\mathrm A_1]\), belonging in the perspectivities to corresponding modules \(\mathrm N\) and \(\psi(\mathrm N)\) of those systems, are assigned to each other in the collineation between \(\{\mathrm A,\Gamma\}\) and \(\{\mathrm A_1,\Gamma_1\}\) effected by \(\varphi(\xi)\). Since \(\varphi([\mathrm N,\mathrm A])=[\varphi(\mathrm N),\varphi(\mathrm A)]=[\varphi(\mathrm N),\mathrm A_1]\), the requirement placed on \(\psi(\xi)\) is: \emph{There shall be}
\[ [\varphi(\mathrm N),\mathrm A_1]=[\psi(\mathrm N),\mathrm A_1] \]
\emph{for every submodule \(\mathrm N\) of \(\mathrm B\)}. Put \(\varphi(\mathrm B)=\mathrm B_2\). Then \(\Gamma_1=\varphi(\Gamma)=\varphi([\mathrm A,\mathrm B])=[\mathrm A_1,\mathrm B_2]\). If \(b_2\) is the rank of \(\mathrm B_2\), and \(d_1\) the rank of \((\mathrm A_1,\mathrm B_2)\), then \(b_2=c_1-a_1+d_1=c-a+d_1\). But the rank \(b_2\) of \(\mathrm B_2=\varphi(\mathrm B)\) cannot exceed the rank \(c-a\) of \(\mathrm B\), and \(d_1\) cannot be \(<0\). Thus \(d_1=0\), \(b_2=c-a\), and \((\mathrm A_1,\mathrm B_2)=0\). The equations
\[ (\mathrm A_1,\mathrm B_1)=0,\quad [\mathrm A_1,\mathrm B_1]=\Gamma_1,\quad (\mathrm A_1,\mathrm B_2)=0,\quad [\mathrm A_1,\mathrm B_2]=\Gamma_1 \]
show that every number in \(\Gamma_1\), and hence every number in \(\mathrm B_2\), can be represented in one and only one way in the form \(\alpha_1+\beta_1\), and likewise every number in \(\mathrm B_1\) in \NFolio{15}{29}one and only one way in the form \(\alpha_1+\beta_2\), when \(\alpha_1,\beta_1,\beta_2\) are required to belong respectively to the modules \(\mathrm A_1,\mathrm B_1,\mathrm B_2\). This means that the numbers of the modules \(\mathrm B_1,\mathrm B_2\) correspond one-to-one in such a way that corresponding numbers are congruent modulo \(\mathrm A_1\). Denote by \(\chi(\xi)\) the number in \(\mathrm B_1\) congruent to a number \(\xi\) in \(\mathrm B_2\). As is immediately seen, \(\chi(\xi)\) is a linear function of \(\xi\) (within \(\mathrm B_2\)). Consequently, as \(\xi\) ranges over the module \(\mathrm B\), \(\psi(\xi)=\chi(\varphi(\xi))\) is a linear function by which \(\{0,\mathrm B\}\) is mapped collinearly onto \(\{0,\mathrm B_1\}\). If \(\mathrm N\) is a submodule of \(\mathrm B\), then the numbers of \(\varphi(\mathrm N)\) are congruent modulo \(\mathrm A_1\) to those of \(\psi(\mathrm N)\). It follows that \(\psi(\mathrm N)\) is contained in \([\varphi(\mathrm N),\mathrm A_1]\), and likewise \(\varphi(\mathrm N)\) in \([\psi(\mathrm N),\mathrm A_1]\). Hence \([\varphi(\mathrm N),\mathrm A_1]=[\psi(\mathrm N),\mathrm A_1]\). The function \(\psi(\xi)\) therefore satisfies the required condition.

It is now immediately apparent \emph{that}, quite generally, \emph{two systems collinear with a third are also collinear with each other.} For suppose first that \(\{\mathrm A,\Gamma\}\) and \(\{\mathrm A_1,\Gamma_1\}\), and second that \(\{\mathrm A_1,\Gamma_1\}\) and \(\{\mathrm A_2,\Gamma_2\}\), are collinear with each other; and determine three systems \(\{0,\mathrm B\}\), \(\{0,\mathrm B_1\}\), \(\{0,\mathrm B_2\}\) perspective respectively to \(\{\mathrm A,\Gamma\}\), \(\{\mathrm A_1,\Gamma_1\}\), and \(\{\mathrm A_2,\Gamma_2\}\). One obtains a collineation between \(\{0,\mathrm B\}\) and \(\{0,\mathrm B_1\}\), and one between \(\{0,\mathrm B_1\}\) and \(\{0,\mathrm B_2\}\). The first can be effected by a function \(\psi(\xi)\) mapping \(\mathrm B\) into \(\mathrm B_1\), and the second by a function \(\psi_1(\xi)\) mapping \(\mathrm B_1\) into \(\mathrm B_2\). The result is a collineation between \(\{0,\mathrm B\}\) and \(\{0,\mathrm B_2\}\), effected by the function \(\psi_1(\psi(\xi))\); hence the corresponding relation between \(\{\mathrm A,\Gamma\}\) and \(\{\mathrm A_2,\Gamma_2\}\), which is identical with the relation resulting from the two given collineations, is also collinear.

To obtain the so-called \emph{correlations} as well, we introduce the concepts of ``\emph{conjugate functions}'' and ``\emph{polar elements}''. By the function conjugate to a linear function \(\varphi(\xi)\) (defined over the whole complex domain \(\mathrm P\)) we mean the linear function
\[ \psi(\xi)=(\varphi(\varepsilon_1)\cdot\xi)\cdot\varepsilon_1+\cdots+(\varphi(\varepsilon_n)\cdot\xi)\varepsilon_n. \]
From this equation it follows that \(\psi(\xi)\varepsilon_i=\varphi(\varepsilon_i)\xi\), and for an arbitrary complex number \(\eta=c_1\varepsilon_1+\cdots+c_n\varepsilon_n\),
\[ \psi(\xi)\cdot\eta=c_1\psi(\xi)\varepsilon_1+\cdots+c_n\psi(\xi)\varepsilon_n=(c_1\varphi(\varepsilon_1)+\cdots+c_n\varphi(\varepsilon_n))\xi=\varphi(\eta)\cdot\xi, \]
\[\psi(\xi)\eta=\varphi(\eta)\xi. \tag{6.}\]
\NFolio{15}{30}If \(\xi,\varepsilon_i\) are substituted here for \(\eta,\xi\), the result is multiplied by \(\varepsilon_i\), and the terms are summed, one obtains (using the identity § 3, (3.)) the equation
\[ (\psi(\varepsilon_1)\xi)\varepsilon_1+\cdots+(\psi(\varepsilon_n)\xi)\varepsilon_n=(\varphi(\xi)\varepsilon_1)\varepsilon_1+\cdots+(\varphi(\xi)\varepsilon_n)\varepsilon_n=\varphi(\xi), \]
which shows that \(\varphi(\xi)\) is the function conjugate to \(\psi(\xi)\). --- \emph{Polar elements} we call those that correspond to complementary modules (§ 3). In what follows, the element polar to an element \(\mathrm A\) (respectively, the module complementary to \(\mathrm A\)) will be denoted by \(\mathrm A^*\). From the theorems on complementary modules it follows that the indices of polar elements add to \(n\). If \(\mathrm A\) lies in \(\Gamma\), then \(\mathrm A^*\) passes through \(\Gamma^*\). The elements polar to those of a system \(\{\mathrm A,\Gamma\}\) form the ``polar system'' \(\{\Gamma^*,\mathrm A^*\}\).

Let \(\varphi(\xi),\psi(\xi)\) be two conjugate linear functions; set \(\varphi(\mathrm P)=\Sigma\), \(\psi(\mathrm P)=\mathrm T\) (\(\mathrm P={}\)system of all complex numbers), and let \(m\) denote the rank of the module formed by the zeros of \(\varphi(\xi)\). Then \(n-m\) is the rank of \(\Sigma\). If \(\delta\) is a zero of \(\varphi(\xi)\), then for every \(\xi\), by (6.),
\[ 0=\varphi(\delta)\xi=\psi(\xi)\delta. \]
Since \(\psi(\xi)\) can be any number in \(\mathrm T\), \(\delta\) belongs to the module \(\mathrm T^*\). Conversely, if \(\delta\) is assumed to belong to \(\mathrm T^*\), then for every \(\xi\),
\[ 0=\psi(\xi)\delta=\varphi(\delta)\xi, \]
and hence \(\varphi(\delta)=0\). Thus \(\mathrm T^*\) is formed by the zeros of \(\varphi(\xi)\), and similarly \(\Sigma^*\) by the zeros of \(\psi(\xi)\). The ranks of the modules \(\mathrm T^*,\Sigma^*,\Sigma\) are \(m,m,n-m\). The function \(\varphi(\xi)\) maps the system \(\{\mathrm T^*,\mathrm P\}\) collinearly onto \(\{0,\Sigma\}\), and \(\psi(\xi)\) maps \(\{\Sigma^*,\mathrm P\}\) collinearly onto \(\{0,\mathrm T\}\). Under these mappings, the rank of every module is reduced by \(m\). --- Let \(\mathrm A\) be a module in the system \(\{\mathrm T^*,\mathrm P\}\), of rank \(a\). Then \(\mathrm A_1=\varphi(\mathrm A)\) belongs to the system \(\{0,\Sigma\}\), \(\mathrm A_1^*\) to its polar system \(\{\Sigma^*,\mathrm P\}\), and therefore \(\psi(\mathrm A_1^*)\) to the system \(\{0,\mathrm T\}\). The ranks of the modules \(\mathrm A_1,\mathrm A_1^*,\psi(\mathrm A_1^*)\) are \(a-m,n-a+m,n-a\). If \(\alpha_1^*\) is a number in \(\mathrm A_1^*\), then for every number \(\alpha\) in \(\mathrm A\),
\[ 0=\varphi(\alpha)\cdot\alpha_1^*=\psi(\alpha_1^*)\cdot\alpha. \]
Thus \(\psi(\alpha_1^*)\) belongs to the module \(\mathrm A^*\), and \(\psi(\mathrm A_1^*)\) is a part of that module. But since both modules have the same rank \(n-a\), \(\psi(\mathrm A_1^*)=\mathrm A^*\). If \(\Gamma\) is a second module in \(\{\mathrm T^*,\mathrm P\}\), and if \(\varphi(\Gamma)=\Gamma_1\) is \NFolio{15}{31}set, then \(\psi(\Gamma_1^*)=\Gamma^*\). Suppose that \(\Gamma\) contains the module \(\mathrm A\). The function \(\varphi(\xi)\) then relates the systems \(\{\mathrm A,\Gamma\}\) and \(\{\mathrm A_1,\Gamma_1\}\) collinearly, and \(\psi(\xi)\) relates their polar systems \(\{\Gamma_1^*,\mathrm A_1^*\}\) and \(\{\Gamma^*,\mathrm A^*\}\) collinearly, in such a way that from a corresponding pair in the first systems one obtains a corresponding pair in the second systems by replacing both elements by their polars. The collineation between \(\{\mathrm A,\Gamma\}\) and \(\{\mathrm A_1,\Gamma_1\}\) is completely general, since it was shown above that every collineation may be regarded as part of a collineation between two systems of the form \(\{\Delta,\mathrm P\}\) and \(\{0,\Sigma\}\). Hence: \emph{If every pair of elements in a collineation is replaced by its polar pair, the result is again a collineation.}

Suppose two systems \(\{\mathrm A,\Gamma\}\), \(\{\mathrm A_1,\Gamma_1\}\) are mapped one-to-one onto each other. One then obtains a one-to-one relation between \(\{\Gamma^*,\mathrm A^*\}\) and \(\{\mathrm A_1,\Gamma_1\}\), and a one-to-one relation between \(\{\mathrm A,\Gamma\}\) and \(\{\Gamma_1^*,\mathrm A_1^*\}\), by replacing in each pair \(\mathrm M,\mathrm M_1\) of corresponding elements of \(\{\mathrm A,\Gamma\}\) and \(\{\mathrm A_1,\Gamma_1\}\) only the first, respectively only the second, by its polar element. If either of these two relations is a collineation, then by the theorem just proved the other is one as well. In this case the one-to-one relation between \(\{\mathrm A,\Gamma\}\) and \(\{\mathrm A_1,\Gamma_1\}\) is called a \emph{correlation}. Collineation and correlation have the common name \emph{projectivity}. It now follows immediately \emph{that two systems projective to a third are also projective to each other}, and \emph{that among these three projectivities there are either no correlations or two correlations.} Furthermore, equality of the rank differences between \(\Gamma\) and \(\mathrm A\), and between \(\Gamma_1\) and \(\mathrm A_1\), is necessary and sufficient for a projectivity between the two systems \(\{\mathrm A,\Gamma\}\), \(\{\mathrm A_1,\Gamma_1\}\) to be possible; and when this condition is satisfied, both collinear and correlative mappings are possible. If the rank difference is \(=r+1\geq2\), then, in the case of a collineation, the two linear systems \(\{\mathrm A,\Gamma\}_1\) and \(\{\mathrm A_1,\Gamma_1\}_1\), and likewise the two systems \(\{\mathrm A,\Gamma\}_2\) and \(\{\mathrm A_1,\Gamma_1\}_2\), are mapped one-to-one onto each other; in the case of a correlation, the systems \(\{\mathrm A,\Gamma\}_1\) and \(\{\mathrm A_1,\Gamma_1\}_2\), and likewise the systems \(\{\mathrm A,\Gamma\}_2\) and \(\{\mathrm A_1,\Gamma_1\}_1\), are mapped one-to-one onto each other. These mappings of linear systems too are called collineations and correlations, or together projectivities. Equality of dimension is necessary and sufficient for two linear systems to stand in a projective relation. It also follows immediately now (after this was shown above for \NFolio{15}{32}a particular case), quite generally, that a projective relation between two \(r\)-dimensional linear systems can be fixed by arbitrarily prescribing \(r+2\) corresponding pairs, subject only to the restriction that, in each of the two systems, every \(r+1\) of the \(r+2\) elements must be independent; that is, they must belong to no linear system of fewer than \(r\) dimensions. The projective relation is collinear if both systems are of the same kind (first or second, respectively), and correlative if they are of different kinds. For one-dimensional systems, where there is no distinction between the two kinds, the distinction between collineations and correlations also disappears. Indeed, let \(\mathrm M\) denote the module of rank 2 with basis \(\varepsilon_1,\varepsilon_2\). Then the function \(\varphi(\xi)=(\varepsilon_2\xi)\cdot\varepsilon_1 -(\varepsilon_1\xi)\cdot\varepsilon_2\) effects a collineation between the one-dimensional linear systems \(\{\mathrm M^*,\mathrm P\}_1\;(=\{\mathrm M^*,\mathrm P\}_2)\) and \(\{0,\mathrm M\}_1\;(=\{0,\mathrm M\}_2)\). But for arbitrary \(\xi\), \(\varphi(\xi)\cdot\xi=0\); hence every two corresponding elements are polar, so the mapping may also be regarded as a correlation. It follows readily, first, that every projective relation between \(\{0,\mathrm M\}_1\) and an arbitrary one-dimensional system, and then that every projective relation between any two one-dimensional systems, is at once collinear and correlative.

§ 31. \emph{Closed and convex point-sets in projective space.}

Let \(\mathrm A\) denote a set of complex numbers with the following properties:
\Li{a)}{If \(\alpha_1,\alpha_2\) are numbers in \(\mathrm A\), then every number \(c_1\alpha_1+c_2\alpha_2\) with nonnegative coefficients \(c\) also belongs to \(\mathrm A\);}
\Li{b)}{there is at least one complex number \(\gamma\) such that all products \(\gamma\alpha\), where \(\alpha\) denotes a nonzero number in \(\mathrm A\), are positive.}

The set of numbers \(-\mathrm A\) then also has properties a) and b), and represents the same point-set in projective space as \(\mathrm A\). But the following also holds:

\Sic{15-4}\emph{If two sets of numbers \(\mathrm A,\mathrm B\) have the properties} a) \emph{and} b)\emph{, and if they represent the same point-set in projective space, then \(\mathrm A=+\mathrm B\) or \(=-\mathrm B\).} For, if \(\alpha_1\ne0\) is any \NFolio{15}{33}number in \(\mathrm A\), then \(\mathrm B\) must contain either all numbers \(c\alpha_1\) or all numbers \(-c\alpha_1\), where \(c\) ranges over the positive numbers. In the first case \(\alpha_1\) belongs to \(\mathrm B\), and in the second it belongs to \(-\mathrm B\). Suppose the first case holds. Then \(\mathrm A\) and \(\mathrm B\) contain all numbers \(c\alpha_1\) (\(c>0\)), but, by property b), none of the numbers \(-c\alpha_1\). Let \(\alpha_2\) now be any number in \(\mathrm A\) independent of \(\alpha_1\), and choose \(\gamma\) so that \(\gamma\alpha\) is positive for every nonzero \(\alpha\) in \(\mathrm A\). On putting \(\gamma\alpha_2=c_1\), \(\gamma\alpha_1=c_2\), we have
\[ c_1\alpha_1-c_2\alpha_2\ne0,\qquad \gamma(c_1\alpha_1-c_2\alpha_2)=0,\qquad \gamma(c_2\alpha_2-c_1\alpha_1)=0. \]
Thus neither of the two numbers \(c_1\alpha_1-c_2\alpha_2\), \(c_2\alpha_2-c_1\alpha_1\) can belong to \(\mathrm A\), and therefore neither can belong to \(\mathrm B\). By a), however, \(c_1\alpha_1-c_2\alpha_2\) would belong to \(\mathrm B\) if \(-\alpha_2\) occurred in \(\mathrm B\). Hence \(\alpha_2\) must belong to \(\mathrm B\). Thus \(\mathrm B=\mathrm A\). If \(\alpha_1\) belongs to \(-\mathrm B\), the same argument gives \(-\mathrm B=\mathrm A\).

Suppose that the numbers \(\alpha_1,\ldots \alpha_r\) are linearly independent. By \(T(\alpha_1,\ldots \alpha_r)\) we mean the system \(\mathrm A\) of all numbers
\[c_1\alpha_1+\cdots+c_r\alpha_r \qquad(c_1\geq0,\ldots c_r\geq0) \tag{7.}\]
which can be composed from \(\alpha_1,\ldots \alpha_r\) with nonnegative numbers. The system \(\mathrm A\) has property a). It also has property b), since the independence of the numbers \(\alpha_i\) guarantees at least one number satisfying the equations \(\alpha_i\gamma=1\) (\(i=1,\ldots r\)), and, for such a number, the function \(\gamma\xi\) is always positive as \(\xi\) ranges over the nonzero numbers in \(\mathrm A\). A system \(T(\alpha_1,\ldots \alpha_r)\) does not change if the numbers \(\alpha_i\) are permuted or multiplied by positive factors. Let \(\tau\) be a fixed number in \(\mathrm A\) which is not of the form \(c_i\alpha_i\), so that at least two coefficients in its representation in the form (7.) are positive. Then \(\tau\) can be composed from two linearly independent numbers of the system \(\mathrm A\) using positive numbers. Thus, if all numbers of the form \(c\tau\) (\(c>0\)) are removed from \(\mathrm A\), the remaining system no longer has property a). By contrast, it retains this property when, with \(i\) denoting one of the numbers \(1,\ldots r\), all numbers \(c\alpha_i\) (\(c>0\)) are deleted from \(\mathrm A\). The numbers of the form \(c_i\alpha_i\) (\(i=1,\ldots r\)) are therefore distinguished from the others. Consequently, a system \(T(\beta_1,\ldots \beta_r)\) can be identical with \(T(\alpha_1,\ldots \alpha_r)\) only if the numbers \(\beta_i\), apart from their order and positive factors, agree with the numbers \(\alpha_i\). The system of points represented by the numbers of \(T(\alpha_1,\ldots \alpha_r)\) is called a \emph{simplex}, namely \NFolio{15}{34}an \((r-1)\)-dimensional one. In general, an \((r-1)\)-dimensional point-set \(\mathrm A\) is to mean one for which the smallest module containing the corresponding numbers \((\mathit{Md.}\mathrm A)\) has rank \(r\). --- If \(r>1\), those points of the simplex represented by numbers of the form (7.) with all coefficients positive, and hence belonging to none of the simplexes determined by \(r-1\) of the numbers \(\alpha_i\), are called \emph{interior points}; the others are called \emph{boundary points} of the simplex. The systems \(\mathrm A=T(\alpha_1,\ldots \alpha_r)\) and \(-\mathrm A\) both represent the same simplex, and by theorem 1. these are the only two systems of numbers with properties a) and b) that represent this simplex. The \((r-1)\)-dimensional simplex shares its ``vertices'' \(\alpha_1,\ldots \alpha_r\) with \(2^{r-1}-1\) other simplexes, corresponding to the different combinations of signs in \(\pm\alpha_1,\ldots \pm\alpha_r\); every two combinations obtained from one another by reversing all signs give the same simplex. The \(2^{r-1}\) simplexes fill without gaps the linear system of points lying in \(\mathit{Md.}\mathrm A\), and have no interior points in common.

An \emph{\(r\)-dimensional neighborhood} of a point \(\alpha\) is any \(r\)-dimensional simplex for which \(\alpha\) is an interior point. A point \(\alpha\) is called an \emph{interior point} of an arbitrary \(r\)-dimensional point-set \(\mathrm A\) if it is an interior point of an \(r\)-dimensional simplex belonging wholly to \(\mathrm A\). A point \(\alpha\) is an \emph{accumulation point} of a point-set \(\mathrm A\) if every \((n-1)\)-dimensional neighborhood of \(\alpha\) contains points \(\ne\alpha\) which belong to \(\mathrm A\). A point-set \(\mathrm A\) is called \emph{closed} if no point not belonging to \(\mathrm A\) is an accumulation point of \(\mathrm A\).

A one-dimensional simplex is called a \emph{segment}. Two points \(\alpha,\beta\) determine two segments, which together fill the whole line determined by \(\alpha,\beta\). A point-set \(\mathrm A\) is called \emph{convex} if, of the two segments determined by any two points of \(\mathrm A\), one belongs wholly to \(\mathrm A\), \emph{and if at least one exterior plane exists} (plane \(=\) element of index \(n-1\)), that is, a plane containing no point of \(\mathrm A\). (This restrictive addition is necessary; otherwise point-sets such as those on one side of a hyperbolically curved quadric surface, which differ completely from the sets otherwise called convex, would be counted among them.) If \(\Lambda\) is an exterior plane of a convex point-set \(\mathrm A\), then, of the two segments determined by two points of \(\mathrm A\), \NFolio{15}{35}one must belong to \(\mathrm A\), while the other cuts \(\Lambda\). The intersection of convex point-sets having a common exterior plane is a convex point-set. This need no longer hold when no common exterior plane exists. For example, the intersection of the two segments determined by two points consists of those two points alone, and is therefore not convex. Naturally, the concept of the smallest containing \emph{convex} point-set also becomes meaningless in general, whereas the theorem on the intersection of \emph{closed} point-sets, and the concept of the smallest containing \emph{closed} point-set, hold in projective geometry as in Euclidean geometry.

A collinear relation between two linear \(r\)-dimensional point-manifolds \(\{0,\mathrm M\}_1\) can always be effected by a uniquely invertible linear function \(\varphi(\xi)\). Such a function maps every system of numbers \(T(\alpha_1,\ldots \alpha_r)\) onto another system of the same kind. It follows that the concepts defined above---``simplex'', ``neighborhood'', ``interior point'', ``accumulation point'', and ``closed'' or ``convex point-set''---are invariant under such collineations. \emph{This makes it possible to transfer these concepts to arbitrary projective linear systems.} Thus an \(r\)-dimensional subset of an \(r\)-dimensional linear system \(\{\mathrm A,\Gamma\}_1\) or \(\{\mathrm A,\Gamma\}_2\) can be called a simplex, or convex, or closed, if its collinear or correlative mapping onto an \(r\)-dimensional linear point-set gives a simplex, or respectively a convex or closed point-set.

We now consider side by side a Euclidean space \(\mathfrak E\) of \(n\) dimensions and a projective space \(\mathfrak P\) of \(n-1\) dimensions. The same system \(\mathrm P\) of complex numbers with \(n\) units \(\varepsilon_1,\ldots \varepsilon_n\) serves to represent the geometries of both spaces. A module of rank \(r>0\) denotes in \(\mathfrak P\) an element of index \(r\), and in \(\mathfrak E\) an \(r\)-dimensional linear manifold containing the zero point. Thus these linear manifolds of \(\mathfrak E\) stand in a one-to-one relation with the elements of \(\mathfrak P\). In particular, every plane of \(\mathfrak P\) corresponds to a plane through 0 in \(\mathfrak E\), and every point \(\alpha\) of \(\mathfrak P\) to a line through 0 in \(\mathfrak E\). This line decomposes into the two opposite rays \(\alpha,-\alpha\) with origin 0. Thus the image in \(\mathfrak E\) of a point-set in \(\mathfrak P\) is a ray system with origin 0, composed of pairs of opposite rays. If \NFolio{15}{36}the rays are intersected with the surface of the unit sphere given by \(\xi^2=1\), one obtains a mapping of the point-space \(\mathfrak P\) onto this surface in which the two antipodal points \(\displaystyle\pm\frac{\alpha}{|\alpha|}\) of the sphere correspond to each point \(\alpha\) of \(\mathfrak P\).

Let \(\mathrm A\) be a point-set in \(\mathfrak E\), \(\alpha\) a point of \(\mathrm A\), and \(c\ne0\). It follows immediately that if \(\alpha\) is an interior point of \(\mathrm A\), then \(c\alpha\) must be an interior point of \(c\mathrm A\), and conversely. Now let \(\mathrm A\) be a ray system with origin 0. If \(c>0\), then \(c\mathrm A=\mathrm A\); and since the point \(c\alpha\) ranges over the ray \(\alpha\) as \(c\) ranges over all positive numbers, a ray of a ray system either consists entirely of interior points (apart from the origin), or belongs wholly to the boundary. Thus one may distinguish \emph{interior rays} and \emph{boundary rays}. If the ray system \(\mathrm A\) consists entirely of pairs of opposite rays, then \(c\mathrm A=\mathrm A\) holds also for negative \(c\), and two opposite rays are either both interior rays or both boundary rays. Assume this case. Let \(\alpha_0\) denote an interior ray of \(\mathrm A\), and at the same time a point of this ray; let \(r\) be the rank of \(\mathit{Md.}\mathrm A\); and let \(p\) be the radius of a spherical \(r\)-dimensional neighborhood of \(\alpha_0\) lying wholly in \(\mathrm A\). Choose numbers \(\alpha_1,\ldots \alpha_r\) in \(\mathit{Md.}\mathrm A\) so that \(\alpha_0,\alpha_1,\ldots \alpha_{r-1}\) form a basis of \(\mathrm A\), and \(\alpha_0+\alpha_1+\cdots+\alpha_{r-1}+\alpha_r=0\); and choose a positive number \(c\) smaller than the least of the numbers \(\frac{p}{|\alpha_i|}\) (\(i=1,\ldots r\)). Then the \(r\) numbers \(\alpha_i'=\alpha_0-c\alpha_i\) (\(i=1,\ldots r\)) form a basis of \(\mathit{Md.}\mathrm A\), and the points \(\alpha_i'\), and therefore all points
\[ c_1\alpha_1'+\cdots+c_r\alpha_r' \qquad (c_1\geq0,\ldots c_r\geq0,\ c_1+\cdots+c_r=1) \]
belong to the spherical neighborhood of \(\alpha_0\), and hence to \(\mathrm A\); moreover,
\[ \alpha_1'+\cdots+\alpha_r'=r\alpha_0-c(\alpha_1+\cdots+\alpha_r)=(r+c)\alpha_0. \]
Thus the ray \(\alpha_0\) can be composed with positive coefficients from the \(r\) independent rays \(\alpha_1',\ldots \alpha_r'\), and all rays composable from \(\alpha_1',\ldots \alpha_r'\) with nonnegative coefficients---or, stated otherwise, all rays represented by the numbers in \(T(\alpha_1',\ldots \alpha_r')\)---belong to \(\mathrm A\). Conversely, if the ray \(\alpha_0\) can be composed positively from the independent rays \(\alpha_1',\ldots \alpha_r'\), and if all rays represented by the numbers in \(T(\alpha_1',\ldots \alpha_r')\) belong to \(\mathrm A\), then \(\alpha_0\) is an interior ray of \(\mathrm A\). For in this case \(\mathit{Md.}\mathrm A\) is the smallest linear manifold determined by the \NFolio{15}{37}\(r+1\) points \(0,\alpha_1',\ldots \alpha_r'\), and these points are the vertices of an \(r\)-dimensional simplex lying wholly in \(\mathrm A\). Since there is an equation \(\alpha_0=c_1\alpha_1'+\cdots+c_r\alpha_r'\) with positive coefficients, which, on setting \(c_1+\cdots+c_r=s\), can be put in the form
\[ \frac{\alpha_0}{2s}=\frac12\cdot0+\frac{c_1}{2s}\alpha_1'+\cdots+\frac{c_r}{2s}\alpha_r' \]
where the sum of the coefficients on the right is 1, the point \(\frac{\alpha_0}{2s}\) is an interior point of the simplex, and the ray \(\alpha_0\) is an interior ray of \(\mathrm A\). But the condition for \(\alpha_0\) to be an interior ray of the ray system \(\mathrm A\) is the same as the condition for the point \(\alpha_0\) of projective space to be an interior point of the point-set represented by the set of numbers \(\mathrm A\). Thus, in the mapping from \(\mathfrak P\) to \(\mathfrak E\), interior points correspond to interior rays, and conversely.

Let \(\mathrm A\) again be a set of numbers which represents in \(\mathfrak E\) a ray system composed of pairs of opposite rays, and in \(\mathfrak P\) a point-set. To a point \(\alpha\) in \(\mathfrak P\) which is not an accumulation point of \(\mathrm A\) there belongs an \((n-1)\)-dimensional neighborhood having at most the point \(\alpha\) in common with \(\mathrm A\). To this neighborhood there corresponds in \(\mathfrak E\) an \(n\)-dimensional ray system having at most the rays \(\pm \alpha\) in common with the ray system \(\mathrm A\), and for which these rays are interior. Thus every nonzero point of these rays has an \(n\)-dimensional neighborhood which, apart from possible points lying on the rays \(\pm \alpha\), has no point in common with \(\mathrm A\). The rays \(\pm \alpha\) are therefore not accumulation rays of \(\mathrm A\). Conversely, if in \(\mathfrak E\) the ray \(\alpha\) is not an accumulation ray of \(\mathrm A\), then a point \(\alpha\) of this ray has an \(n\)-dimensional neighborhood having at most points of the ray \(\alpha\) in common with \(\mathrm A\). The same is then true of the smallest ray system with origin 0 which contains this neighborhood. To it there corresponds in \(\mathfrak P\) a point-set having at most \(\alpha\) in common with the point-set \(\mathrm A\), and containing \(\alpha\) in its interior. Thus \(\alpha\) is not an accumulation point of \(\mathrm A\). It follows further that closed point-sets correspond to closed ray systems, and conversely, under the mapping from \(\mathfrak P\) to \(\mathfrak E\). --- Since the linear manifolds of \(\mathfrak E\) may be regarded as closed ray systems, linear projective point-sets, and more generally linear projective systems, are also closed.

\NFolio{15}{38}Let \(\mathrm A\) denote a convex point-set of projective space, and at the same time the set of all corresponding numbers (including 0). Let \(\gamma\xi=0\) be the equation of the points of an exterior plane. Then the function \(\gamma\xi\) has only the zero 0 within \(\mathrm A\). If \(\mathrm A_0\) denotes the system of numbers \(\xi\) in \(\mathrm A\) for which \(\gamma\xi\geq0\), then \(\mathrm A\) is composed of the sets of numbers \(\mathrm A_0\) and \(-\mathrm A_0\), which have only 0 in common. If \(\alpha_1,\alpha_2\) are two linearly independent numbers in \(\mathrm A_0\), then, as \(c_1,c_2\) range over all positive numbers, \(c_1\alpha_1+c_2\alpha_2\) and \(c_1\alpha_1-c_2\alpha_2\) represent the two segments determined by \(\alpha_1\) and \(\alpha_2\). One of these must cut the exterior plane, while the other must belong to the convex point-set. Since \(\gamma(c_1\alpha_1+c_2\alpha_2)\) is always positive, the segment \(c_1\alpha_1+c_2\alpha_2\) cannot cut the plane \(\gamma\xi=0\); hence it lies wholly in \(\mathrm A\), and all the numbers \(c_1\alpha_1+c_2\alpha_2\) belong to \(\mathrm A_0\). Thus the system of numbers \(\mathrm A_0\), like \(-\mathrm A_0\), has properties a) and b), and by theorem 1. these are the only sets of numbers having those properties which represent the given point-set. It follows that the division into \(\mathrm A_0\) and \(-\mathrm A_0\) is independent of the choice of the exterior plane. --- Let us now interpret \(\mathrm A_0\) in Euclidean space. Property a) is the exact expression of the fact that \(\mathrm A_0\) represents a convex ray system with origin 0, while b) says that this ray system has supporting planes with which it has only the point 0 in common. Conversely, starting with such a ray system \(\mathrm A_0\), the set of numbers \(\mathrm A_0\) has properties a) and b), and, as is immediately seen, represents in \(\mathfrak P\) a convex point-set to which only the numbers in \(\mathrm A_0\) and \(-\mathrm A_0\) belong. Let \(\Lambda\) denote in \(\mathfrak E\) a supporting plane of the convex ray system \(\mathrm A_0\), having only the point 0 in common with \(\mathrm A_0\). Apart from that point, \(\mathrm A_0\) lies wholly on one side of \(\Lambda\), and \(-\mathrm A_0\) wholly on the other. Hence a point of \(-\mathrm A_0\) cannot be an accumulation point of \(\mathrm A_0\). Now, if the ray system \(\mathrm A\) composed of \(\mathrm A_0\) and \(-\mathrm A_0\) is closed, and if \(\alpha\ne0\) is an accumulation point of \(\mathrm A_0\), then \(\alpha\) is an accumulation point, and therefore also a point, of \(\mathrm A\). Since its belonging to \(-\mathrm A_0\) is excluded, it must belong to \(\mathrm A_0\). Thus \(\mathrm A_0\) too is closed. Conversely, the closedness of \(\mathrm A_0\) immediately implies that of \(-\mathrm A_0\) and of \(\mathrm A\). But the ray system \(\mathrm A\) is closed if and only if the point-set \(\mathrm A\) is closed in \(\mathfrak P\). By theorems 4. and 8. of § 19, the convex closed ray systems\NFolio{15}{39} which possess supporting planes having only one point in common with them coincide with the convex closed ray systems of stage 0. We thus see \emph{that every closed convex ray system \(\mathrm A_0\) of stage 0 (with origin 0) in \(\mathfrak E\) corresponds in \(\mathfrak P\) to a convex point-set, and conversely that every such point-set corresponds to two opposite convex and closed ray systems \(\mathrm A_0,-\mathrm A_0\) of stage 0.} The convex closed point-sets in \(\mathfrak P\) will also be called \emph{convex bodies}. If such a body has dimension \(n-1\), the associated ray system \(\mathrm A_0\) has dimension \(n\), and the ray system \(\mathrm B_0\) complementary to \(\mathrm A_0\) likewise has stage 0 and dimension \(n\) (§ 19, 7.). At the same time \(-\mathrm A_0\) and \(-\mathrm B_0\) are complementary systems. To the paired occurrence of convex closed ray systems of stage 0 and dimension \(n\) there corresponds in \(\mathfrak P\) a paired occurrence of \((n-1)\)-dimensional convex bodies. We shall call two bodies related in this way \emph{conjugate}\footnote{The relation of conjugate bodies, like that of polar elements, naturally does not express a purely projective property. It can be lost under a collineation. This is connected with the fact that, for the sake of a more convenient computational representation, the system of units \(\varepsilon_i\) was distinguished from other systems of linearly independent numbers when the multiplication of complex numbers was introduced.}.

Let \(\mathrm A\) and \(\mathrm B\) denote two conjugate \((n-1)\)-dimensional convex bodies in \(\mathfrak P\), and at the same time the systems of all corresponding numbers. Let \(\mathrm A_0,-\mathrm A_0,\mathrm B_0,-\mathrm B_0\) be the corresponding convex ray systems in \(\mathfrak E\) and their associated systems of numbers, with \(\mathrm A_0\) and \(\mathrm B_0\) complementary. An interior point of \(\mathrm A\) in \(\mathfrak P\) can be represented by a number \(\alpha\) which at the same time represents an interior ray of \(\mathrm A_0\). One can then choose in \(\mathrm A_0\) \(n\) independent rays \(\alpha_1,\ldots \alpha_n\) so that
\[ \alpha=\alpha_1+\alpha_2+\cdots+\alpha_n \]
For every ray \(\beta\) in \(\mathrm B\) one then obtains
\[ \alpha\beta=\alpha_1\beta+\cdots+\alpha_n\beta<0, \]
since none of the products \(\alpha_i\beta\) is positive and they cannot all be 0. Thus the equation \(\alpha\xi=0\) has no solution in \(\mathrm B_0\), and hence none in \(\mathrm B\), apart from 0. Since the solutions of this equation represent in \(\mathfrak P\) the points of the plane polar to \(\alpha\), the polar plane of an interior point of the body \(\mathrm A\) \NFolio{15}{40}is an exterior plane for the body \(\mathrm B\). If \(\alpha\) represents an arbitrary boundary ray of \(\mathrm A_0\), and hence also an arbitrary surface point of the convex body \(\mathrm A\), then \(\alpha\beta<0\) for every interior ray \(\beta\) of \(\mathrm B_0\), since here one may write \(\alpha\beta=\alpha\beta_1+\cdots+\alpha\beta_n\), where \(\beta_1,\ldots \beta_n\) are independent rays in \(\mathrm B\). On the other hand, \(\alpha\beta=0\) must hold for at least \emph{one} boundary ray \(\beta\) of \(\mathrm B\). For let \(\gamma\xi=0\) be the equation of a supporting plane of \(\mathrm A_0\) through \(\alpha\), and choose \(\gamma\) so that the rays in \(\mathrm A_0\) lie on the \(-\gamma\) side of the plane. Then \(\gamma\alpha=0\), and \(\gamma\xi\leq0\) as \(\xi\) ranges over the rays in \(\mathrm A_0\); this says that \(\gamma\) belongs to the ray system \(\mathrm B\). We may therefore put \(\gamma=\beta\), obtaining \(\alpha\beta=0\). This shows that in \(\mathfrak P\) the polar plane of a surface point of \(\mathrm A\) is a supporting plane of \(\mathrm B\). Finally, if \(\alpha\) represents in \(\mathfrak P\) a point outside the body \(\mathrm A\), then in \(\mathfrak E\) neither of the rays \(\alpha,-\alpha\) belongs to \(\mathrm A_0\). Therefore, as \(\xi\) ranges over \(\mathrm B_0\), both \(\alpha\xi\) and \(-\alpha\xi\) can assume positive values. Hence rays of \(\mathrm B_0\) lie on both sides of the plane defined by \(\alpha\xi=0\); the plane is a cutting plane. Since the interior rays of \(\mathrm B_0\) lying in it correspond in \(\mathfrak P\) to interior points of \(\mathrm B\), it follows that the polar plane of a point outside the body \(\mathrm A\) cuts the body \(\mathrm B\).

Since every correlation involving the whole projective space \(\mathfrak P\), and hence the system \(\{0,\mathrm P\}\), can be composed from a collineation and the correlation which interchanges polar elements, it follows that \emph{under an arbitrary correlation the systems of interior, exterior, and surface points of a convex \((n-1)\)-dimensional body \(\mathrm A\) are mapped onto the systems of exterior, cutting, and supporting planes, respectively, of another such body \(\mathrm B\). At the same time, the exterior, cutting, and supporting planes of \(\mathrm A\) are mapped onto the interior, exterior, and surface points, respectively, of the same body \(\mathrm B\).} For a supporting plane of \(\mathrm A\), since it contains no interior point but at least one surface point of \(\mathrm A\), must be mapped onto a point which lies in no exterior plane of \(\mathrm B\), but in at least one supporting plane, that is, onto a surface point of \(\mathrm B\). --- According to our definition above of convex subsystems in an arbitrary linear projective system, \emph{a convex \((n-1)\)-dimensional system in the projective plane-space \(\{0,\mathrm P\}_2\)} is, as is now apparent, \emph{nothing other than the system of the (supporting and exterior) bounds of a convex\NFolio{15}{41} \((n-1)\)-dimensional body.} Likewise, a convex \(r\)-dimensional subsystem in a linear system \(\{0,\mathrm B\}_2\) is the system of those elements of \(\{0,\mathrm B\}_2\) which are bounds of a convex \(r\)-dimensional body contained in \(\{0,\mathrm B\}_1\). Finally, as regards the more general systems \(\{\mathrm A,\Gamma\}\), the possibility of relating them perspectively to systems \(\{0,\mathrm B\}\), together with the fact that convex and closed systems correspond to systems of the same kind, gives the following general construction of convex closed subsystems of \(\{\mathrm A,\Gamma\}_1\) and \(\{\mathrm A,\Gamma\}_2\): take a system \(\{0,\mathrm B\}\) perspective to \(\{\mathrm A,\Gamma\}\), choose in \(\{0,\mathrm B\}_1\) a convex body, and join to \(\mathrm A\) the points of this body and those elements of \(\{0,\mathrm B\}_2\) which support the body.

If \(\alpha_1,\ldots \alpha_n\) are linearly independent numbers, the same is true of the numbers \(\beta_1,\ldots \beta_n\) defined by the equations
\[ \alpha_i\beta_k=0\ \text{for }i\ne k,\qquad \alpha_i\beta_i=-1 \qquad(i,k=1,\ldots n) \]
Put \(\mathrm A_0=T(\alpha_1,\ldots \alpha_n)\), \(\mathrm B_0=T(\beta_1,\ldots \beta_n)\). Then \(\alpha\beta\leq0\) for every pair of numbers \(\alpha,\beta\) from \(\mathrm A_0\) and \(\mathrm B_0\). Furthermore, if \(\gamma\) is a number such that \(\gamma\xi\leq0\) as \(\xi\) ranges over the system \(\mathrm B_0\), then, on putting
\[ \gamma=c_1\alpha_1+\cdots+c_n\alpha_n \]
one obtains
\[ c_i=-(c_1\alpha_1+\cdots+c_n\alpha_n)\beta_i=-\gamma\beta_i\geq0. \]
It follows that \(\gamma\) belongs to \(\mathrm A_0\). Thus \(\mathrm A_0,\mathrm B_0\) represent complementary ray systems in \(\mathfrak E\), and conjugate simplexes in \(\mathfrak P\). The body conjugate to an \((n-1)\)-dimensional simplex is therefore again such a simplex. It follows further that a simplex within \(\{0,\mathrm P\}_2\) consists of all planes which have no interior point in common with a point-simplex.

Let \(\mathrm A\) and \(\mathrm B\) be two closed point-sets in \(\mathfrak E\) with no point in common, and suppose at least one of them, \(\mathrm A\), is absolutely bounded. Then the distance between two points \(\xi,\eta\) ranging over these sets remains above a fixed positive number. For every point \(\xi\) of \(\mathrm A\) first has a least positive distance \(f(\xi)\) from \(\mathrm B\); and \(f(\xi)\) is a continuous function which attains a minimum within the closed and absolutely bounded point-set \(\mathrm A\), and that minimum is therefore also positive. \NFolio{15}{42}In projective geometry, where metric concepts are absent, the following may serve as an equivalent of the preceding theorem:

\emph{If \(\mathrm A\) and \(\mathrm B\) are two closed point-sets in projective space having no point in common, then one can determine a \emph{finite} number of \((n-1)\)-dimensional simplexes \(\Sigma_1,\Sigma_2,\ldots \mathrm T_1,\mathrm T_2,\ldots\) such that}
\Li{1)}{\emph{every point of \(\mathrm A\) is contained in at least one simplex \(\Sigma\), every point of \(\mathrm B\) in at least one simplex \(\mathrm T\), and}}
\Li{2)}{\emph{no simplex \(\Sigma\) has a point in common with a simplex \(\mathrm T\).}}

We add the following remarks. The prohibition of common points in the second condition naturally applies to the surface points of the simplexes as well. As for the first condition, it is immaterial whether every point of \(\mathrm A\), respectively \(\mathrm B\), is required to be an \emph{interior} point of a simplex \(\Sigma\), respectively \(\mathrm T\), or whether a position on the surface is also allowed. If the latter is chosen, one may impose the further condition that the simplexes of the same system, \(\Sigma\) or \(\mathrm T\), do not overlap, that is, have at most surface points in common. --- In the proof we use the mapping of the point-space \(\mathfrak P\) onto the surface \(\xi^2=1\) of the unit sphere in \(\mathfrak E\), under which the pair of points \(\displaystyle\pm\frac{\alpha}{|\alpha|}\) in \(\mathfrak E\) corresponds to each point \(\alpha\) of \(\mathfrak P\). The point-sets \(\mathrm A,\mathrm B\) in \(\mathfrak P\) correspond on the sphere to two closed point-sets \(\mathrm A_1,\mathrm B_1\) having no point in common. Since \(\mathrm A_1,\mathrm B_1\) are also absolutely bounded, one can choose \(p>0\) so that every point of \(\mathrm A_1\) is at distance \(\geq p\) from every point of \(\mathrm B_1\). Now choose a system \(\Gamma\) of \emph{finitely many} points on the sphere \(\xi^2=1\), so that every point of the sphere is at distance \(\leq\frac p8\) from the nearest point of \(\Gamma\). This can be achieved, for example, by subdividing, as in § 24, a cube circumscribed about the sphere by \(n\) systems of parallel planes into \((2m)^n\) congruent subcubes, and choosing for \(\Gamma\) one point from each subcube which contains points of the sphere in its interior or on its boundary. If \(m>\frac{8\sqrt n}{p}\), the distance between two points of the same subcube is always \(<\frac p8\), and the system \(\Gamma\) has the required \NFolio{15}{43}properties. Since these properties are not lost if finitely many further points of the surface \(\xi^2=1\) are added, we may suppose that the antipodal point \(-\gamma\) of every point \(\gamma\) in \(\Gamma\) again belongs to \(\Gamma\) (so that \(\Gamma=-\Gamma\)), and that \(\mathit{Md.}\Gamma=\mathrm P\). Denote the points of \(\Gamma\) by \(\pm\gamma_1,\pm\gamma_2,\ldots\), where \(\gamma_1,\ldots \gamma_n\) are to be linearly independent. If the pairs of points \(\pm\gamma_i\) on the sphere are displaced into new pairs \(\pm\delta_i\), with all displacements \(|\delta_i-\gamma_i|<\frac p8\), a new system \(\Delta\) is obtained, and the distance from any point of the sphere to the nearest point of \(\Delta\) is then less than \(\frac p4\). We now determine the new system so that no \(n+1\) of its points lie in a common plane, unless they include a pair of antipodal points. This is easy to arrange. First put \(\delta_1=\gamma_1,\ldots \delta_n=\gamma_n\). Suppose further that \(\delta_1,\ldots \delta_k\) (\(k\geq n\)) have already been determined so that the system of \(2k\) points \(\pm\delta_1,\ldots \pm\delta_k\) satisfies the stated conditions, and that \(\delta_{k+1}\) is now to be determined. Choose \(n\) points from \(\pm\delta_1,\ldots \pm\delta_k\) which include no antipodal pair. They determine a plane \(\Lambda\). In this way a finite number (namely \(m=2^n\binom{k}{n}\)) of such planes \(\Lambda\) is obtained; paired planes are at the same distance from the zero point and parallel to one another. If \(\gamma_{k+1}\) lies in none of these planes, we may choose \(\delta_{k+1}=\gamma_{k+1}\). Otherwise, let \(q\) be the number of planes \(\Lambda\) containing \(\gamma_{k+1}\), let \(d\) be the least distance from \(\gamma_{k+1}\) to the remaining planes \(\Lambda\), and let \(x\) be a positive number which may be arbitrarily small, but in any case satisfies \(x<\frac d2\). Let \(\alpha(\xi-\gamma_{k+1})=0\) be the equation of a plane \(\Lambda\) through \(\gamma_{k+1}\), where we may assume \(\alpha^2=1\), \(\alpha\gamma_{k+1}\leq0\). Let \(\eta\) be a number satisfying \(\eta^2=1\), \(\gamma_{k+1}\eta=0\), and, if \(\alpha\ne-\gamma_{k+1}\), and hence \(\alpha\) is linearly independent of \(\gamma_{k+1}\), also the inequality \(\alpha\eta>0\). Put \(\xi=\gamma_{k+1}\cos x+\eta\sin x\). Then
\[ \xi^2=\cos^2x+\sin^2x=1, \]
\[ |\xi-\gamma_{k+1}|=|\gamma_{k+1}(\cos x-1)+\eta\sin x|\leq1-\cos x+\sin x<2x<d, \]
\[ \alpha(\xi-\gamma_{k+1})=\alpha\gamma_{k+1}(\cos x-1)+\alpha\eta\sin x>0. \]
Thus \(\xi\) is a point of the sphere which (since \(x\) is arbitrarily small) belongs to an \NFolio{15}{44}arbitrarily small neighborhood of \(\gamma_{k+1}\), and lies in at most \(q-1\) planes \(\Lambda\). Hence the point \(\delta_{k+1}\) on the sphere can be chosen so that \(|\delta_{k+1}-\gamma_{k+1}|<\frac{p}{8}\), and so that \(\delta_{k+1}\) lies in \emph{no} plane \(\Lambda\). The system \(\Delta\) can therefore be chosen in accordance with the stated conditions, and will now be so chosen. --- From \(\Delta=-\Delta\) it follows that \(\overline{\Delta}=-\overline{\Delta}\). The set \(\overline{\Delta}\) is a convex \(n\)-dimensional polyhedron, lying wholly in the unit sphere \(\xi^2\leq1\), and containing the zero point in its interior, since the \(2n\) rays \(\pm\delta_1,\ldots \pm\delta_n\) form an omnidirectional system. If \(\delta\) is a point of \(\Delta\), the equation \(\delta\xi=1\) represents the tangent plane to the sphere through \(\delta\), since for the points \(\xi\) of the sphere \(\delta\xi=|\xi|\cos(\delta,\xi)\leq1\), and the value 1 is attained only for \(\xi=\delta\). Thus \(\delta\) is an essential point (§ 28), and hence a vertex of the polyhedron; \(\Delta\) is the system of all its vertices. Since the zero point is an interior point, a polyhedral plane can contain no pair \(\pm\delta_i\), and therefore, by the condition imposed in choosing the points \(\delta_i\), it can contain no more than \(n\) vertices \(\delta_i\). But since it is uniquely determined by the vertices lying in it, it contains exactly \(n\) vertices. The numbers representing these vertices are linearly independent. Consider an arbitrary polyhedral plane; let the vertices lying in it again be denoted by \(\delta_1,\ldots \delta_n\). The polyhedral face lying in the plane consists of the points
\[ c_1\delta_1+\cdots+c_n\delta_n \qquad (c_1\geq0,\ldots c_n\geq0;\ c_1+\cdots+c_n=1), \]
and hence is an \((n-1)\)-dimensional simplex. The rays from the origin 0 to the points of the face form a ray system represented by the set of numbers \(\Delta_0=T(\delta_1,\ldots \delta_n)\), which in turn represents an \((n-1)\)-dimensional simplex in \(\mathfrak P\). Every interior point of the face corresponds to an interior ray of the ray system, and to this in \(\mathfrak P\) there corresponds an interior point of the simplex, and conversely. The opposite face with vertices \(-\delta_1,\ldots -\delta_n\) corresponds to the ray system \(-\Delta_0\), which represents the same simplex in \(\mathfrak P\). To every point of \(\mathfrak E\) not belonging to \(\Delta_0\) or \(-\Delta_0\) there corresponds in \(\mathfrak P\) a point outside the simplex. Since every ray in \(\mathfrak E\) intersects the surface of the polyhedron in one point, and this belongs to at least \emph{one} polyhedral face, while every point in the interior of a polyhedral face lies on no other face, the simplexes in \(\mathfrak P\) corresponding to the pairs of faces of the polyhedron fill the whole \NFolio{15}{45}projective space and have no interior points in common. --- Let \(\alpha\) be the direction, and \(c\) the length, of the perpendicular from the zero point to the polyhedral plane \(\Lambda\) containing the vertices \(\delta_1,\ldots \delta_n\). Then \(0<c<1\), \(c\alpha\) is the foot of the perpendicular, \(\alpha\xi=c\) is the equation of the plane \(\Lambda\), and the inequality \(\alpha\xi\leq c\) represents the half-space containing the polyhedron. For a vertex \(\delta\) of the polyhedron one obtains
\[\alpha\delta\leq c,\qquad (\delta-\alpha)^2\geq2(1-c), \tag{8.}\]
where equality holds for the vertices lying in \(\Lambda\). On the other hand, for the points \(\xi\) in which the ray system \(\Delta_0\) intersects the sphere one obtains
\[\alpha\xi\geq c,\qquad (\xi-\alpha)^2\leq2(1-c), \tag{9.}\]
where equality again holds only for the vertices lying in \(\Lambda\). For the rays to the points \(\xi\) intersect the plane \(\Lambda\) between 0 and \(\xi\). Since the distance from \(\alpha\) to the nearest point of \(\Delta\) is less than \(\frac{p}{4}\), it follows from (8.) that \(\sqrt{2-2c}<\frac{p}{4}\), and from (9.) that \(|\xi-\alpha|<\frac{p}{4}\). Hence, for two points \(\xi_1,\xi_2\) of the intersection of \(\Delta_0\) with the sphere,
\[ |\xi_2-\xi_1|<\frac{p}{2}. \]
Now consider in \(\mathfrak P\) a second one of the simplexes into which \(\mathfrak P\) has been divided. If it has a point in common with the simplex represented by \(\Delta_0\), then in \(\mathfrak E\) it corresponds to two convex ray systems \(\pm\Delta_1\), one of which, say \(\Delta_1\), has a ray in common with \(\Delta_0\). If \(\xi'\) is the intersection of this ray with the sphere, and if \(\xi_0\), respectively \(\xi_1\), is a point in which the sphere is intersected by a ray of \(\Delta_0\), respectively \(\Delta_1\), then
\[ |\xi_0-\xi'|<\frac{p}{2},\qquad |\xi_1-\xi'|<\frac{p}{2},\qquad |\xi_1-\xi_0|<p. \]
The last inequality excludes the possibility that one of the points \(\xi_0,\xi_1\) belongs to \(\mathrm A_1\) and the other to \(\mathrm B_1\), and hence excludes the possibility that one of the two simplexes in \(\mathfrak P\) contains a point of \(\mathrm A\), and the other a point of \(\mathrm B\). \emph{Thus we have a division of the space \(\mathfrak P\) into finitely many simplexes such that two simplexes, one of which contains points of \(\mathrm A\) and the other points of \(\mathrm B\), have no point in common.} This proves our theorem. --- If in \(\mathfrak P\) one has a system of finitely many simplexes with no common points, then \NFolio{15}{46}the corresponding pieces of the sphere in \(\mathfrak E\) have a positive minimum distance. From this it follows readily that the simplexes can be enlarged to simplexes which contain the originals wholly in their interiors and still have no points in common. Thus the simplexes denoted by \(\Sigma,\mathrm T\) in our theorem can also be chosen so that every point of \(\mathrm A\), respectively \(\mathrm B\), lies in the \emph{interior} of at least one simplex \(\Sigma\), respectively \(\mathrm T\); in general, however, overlap among simplexes of the same system is then naturally unavoidable.

§ 32. \emph{Projective space as an extension of Euclidean space.}

The extension of Euclidean \(n\)-dimensional space \(\mathfrak E_n\) to projective \(n\)-dimensional space \(\mathfrak P_n\), by the introduction of \emph{improper elements}, can be represented analytically as follows. Enlarge the complex system \(\mathrm P=\mathrm P_n\) of \(n\) units, whose numbers represented the points of \(\mathfrak E_n\), by adjoining a new independent unit \(\varepsilon_0\), to form a system \(\mathrm P_{n+1}\). A point of \(\mathfrak E_n\), hitherto represented by the number \(\xi\), is now represented by the module with basis \(\varepsilon_0+\xi\). In this way one obtains precisely all modules of rank 1 which are not contained in the module \(\mathrm P_n\). The modules of rank 1 contained in \(\mathrm P_n\) represent the ``improper'' points. Together they form a projective point-space \(\mathfrak P_{n-1}\) of \(n-1\) dimensions, which, when added to \(\mathfrak E_n\), gives the space \(\mathfrak P_n\), and in that space plays the role of a plane (the improper plane). --- A linear \(r\)-dimensional manifold \(\Lambda\) in \(\mathfrak E_n\) is determined by \(r+1\) points. The numbers \(\alpha_0,\alpha_1,\ldots \alpha_r\) formerly assigned to them were subject to the restriction that they be connected by no linear relation \(a_0\alpha_0+\cdots+a_r\alpha_r=0\) whose coefficients have sum 0; and the numbers
\[ c_0\alpha_0+\cdots+c_r\alpha_r \qquad (c_0+\cdots+c_r=1) \]
gave the points of \(\Lambda\). The restrictive condition on the numbers \(\alpha_0,\ldots \alpha_r\) can now be expressed as follows: the numbers \(\varepsilon_0+\alpha_0,\ldots \varepsilon_0+\alpha_r\) must be linearly independent. The module \(\mathrm M\) determined by these numbers represents in \(\mathfrak P_n\) an element of index \(r+1\); the point-set lying in this element, insofar as it belongs to \(\mathfrak E_n\), is identical with \(\Lambda\). The remaining points, lying in \(\mathfrak P_{n-1}\), constitute a linear projective \NFolio{15}{47}manifold of \(r-1\) dimensions. The linear manifolds \(\Lambda\) of \(\mathfrak E_n\) correspond to all elements \(\mathrm M\) of \(\mathfrak P_n\), except those lying in \(\mathfrak P_{n-1}\), which are called improper. The elements of \(\mathfrak P_n\) corresponding to two parallel manifolds are, as is easily seen, those which contain the same improper points.

A comparison of the definitions given for the concepts of Euclidean and projective geometry shows the following. A point-set \(\mathrm A\) contained wholly in \(\mathfrak E_n\), which, when regarded as a point-set of \(\mathfrak E_n\), is a simplex or a convex set, is also, when regarded in \(\mathfrak P_n\), a simplex or convex, respectively, and conversely. Similarly, a point lying in \(\mathfrak E_n\) which is an accumulation point of \(\mathrm A\) in \(\mathfrak E_n\) is also one in \(\mathfrak P_n\), and conversely. It follows further that a point-set wholly contained in \(\mathfrak E_n\), and closed as a point-set in \(\mathfrak P_n\), is also closed in \(\mathfrak E_n\). Conversely, however, if \(\mathrm A\) is assumed closed in \(\mathfrak E_n\), this says only that there are no accumulation points in \(\mathfrak E_n\) which do not belong to \(\mathrm A\). In order that \(\mathrm A\) also be closed in \(\mathfrak P_n\), it is further necessary that \(\mathrm A\) have no accumulation point outside \(\mathfrak E_n\), that is, in \(\mathfrak P_{n-1}\). One obtains readily: \emph{A point-set \(\mathrm A\), contained wholly in \(\mathfrak E_n\) and closed there, is also closed in \(\mathfrak P_n\) if and only if it is absolutely bounded.} For if \(\mathrm A\) is closed in \(\mathfrak P_n\), then, since the set of all points of \(\mathfrak P_{n-1}\) is also closed and by hypothesis has no point in common with \(\mathrm A\), \(\mathrm A\) can be enclosed in a finite number of simplexes having no point of \(\mathfrak P_{n-1}\) (§ 31), and therefore lying wholly in \(\mathfrak E_n\). Since the number of vertices of these simplexes is finite, one can describe about the zero point a sphere containing the vertices, the simplexes themselves, and hence \(\mathrm A\). Thus \(\mathrm A\) is absolutely bounded. Conversely, suppose \(\mathrm A\) absolutely bounded. Then \(\mathrm A\) can be enclosed in a simplex \(\Sigma\) lying wholly in \(\mathfrak E_n\). Since this is also a simplex in \(\mathfrak P_n\), and hence closed, and has no point in common with \(\mathfrak P_{n-1}\), a point of \(\mathfrak P_{n-1}\) cannot be an accumulation point of \(\Sigma\), and a fortiori cannot be an accumulation point of \(\mathrm A\). Thus \(\mathrm A\) is also closed when regarded in \(\mathfrak P_n\). --- This also shows that a point-set contained wholly in \(\mathfrak E_n\), and forming a convex body in either of the spaces \(\mathfrak E_n,\mathfrak P_n\), forms one in the other as well.

\NFolio{15}{48}To simplify the terminology, we shall henceforth make no distinction in notation between a linear manifold \(\Lambda\) in \(\mathfrak E_n\) and the projective space-element which contains the points of \(\Lambda\) and no other points of \(\mathfrak E_n\). --- We consider in \(\mathfrak E_n\) a convex, closed ray system \(\Sigma_1\) of dimension \(n\) and stage \(s\leq n-2\). Let \(\mathrm A\) be the total origin of \(\Sigma_1\); let \(\Sigma\) be the system of those elements of \(\{\mathrm A,\mathfrak P_n\}_1\) in which lie the \((s+1)\)-dimensional half-manifolds of which the ray system \(\Sigma_1\) is composed; and let \(\mathrm T\) be the system of supporting planes of \(\Sigma_1\). Let \(\Lambda\) be an exterior supporting plane of \(\Sigma_1\), that is, one having only the origin \(\mathrm A\) in common with \(\Sigma_1\) (§ 19). Let \(\mathrm B_1\) be an \((n-1-s)\)-dimensional linear manifold lying in \(\Lambda\), having one and only one proper point in common with \(\mathrm A\); and let \(\mathrm B\) be a manifold parallel to \(\mathrm B_1\), lying in the same half-space bounded by \(\Lambda\) as the ray system \(\Sigma_1\). Then \([\mathrm A,\mathrm B_1]=\Lambda\), \([\mathrm A,\mathrm B]=\mathfrak P_n\), \((\mathrm A,\mathrm B)=0\), and there is a perspective relation between \(\{\mathrm A,\mathfrak P_n\}\) and \(\{0,\mathrm B\}\). Every element of \(\{\mathrm A,\mathfrak P_n\}_1\) intersects \(\mathrm B\) in a point; in particular, every element belonging to \(\Sigma\) intersects \(\mathrm B\) in a point belonging to \(\Sigma_1\), which is proper because the join of \(\mathrm A\) with an improper point of \(\mathrm B\) (or \(\mathrm B_1\)) lies wholly in \(\Lambda\), and therefore outside \(\mathrm A\) contains no point of \(\Sigma_1\). These proper points form a convex body \(\Sigma_0\) of \(n-1-s\) dimensions. Likewise, every element of \(\mathrm T\) (every supporting plane of \(\Sigma_1\)) belongs to \(\{\mathrm A,\mathfrak P_n\}_2\) and intersects \(\mathrm B\) in an \((n-2-s)\)-dimensional bound of \(\Sigma_0\), the exterior supporting planes of \(\Sigma_1\) corresponding to the exterior bounds of \(\Sigma_0\). Since the concepts convex and closed have been introduced in § 30 for arbitrary linear systems, we may say that \(\Sigma\) and \(\mathrm T\) are convex closed \((n-1-s)\)-dimensional subsystems of the \((n-1-s)\)-dimensional systems \(\{\mathrm A,\mathfrak P_n\}_1\) and \(\{\mathrm A,\mathfrak P_n\}_2\). An element \(\mathrm M\) of \(\{\mathrm A,\mathfrak P_n\}\) having with \(\Sigma_1\) only the points of the total origin \(\mathrm A\), and therefore containing no element of \(\Sigma\), intersects \(\mathrm B\) in an element having no point in common with the convex body \(\Sigma_0\). An exterior bound of \(\Sigma_0\) can therefore be drawn through this element (§ 27, 2). The exterior supporting plane of \(\Sigma_1\) corresponding to that exterior bound passes through \(\mathrm M\). We can formulate this result as follows: \emph{Through a linear manifold which passes through the total origin of \(\Sigma_1\), and which has only the origin points\NFolio{15}{49} in common with \(\Sigma_1\), an exterior supporting plane of \(\Sigma_1\) can always be drawn.} Under a correlation of the whole projective space, \(\mathrm T\) is transformed into a convex body, and \(\Sigma\) into the system of \((n-2-s)\)-dimensional bounds of that body. The interior points of the body then correspond to those planes of \(\mathrm T\) which were called exterior bounds with respect to \(\Sigma_1\), but which, with respect to \(\mathrm T\) itself, are to be called \emph{interior} elements. --- It is easily seen that every convex closed subsystem \(\Sigma\), respectively \(\mathrm T\), of a system \(\{\mathrm A,\mathfrak P_n\}_1\) or \(\{\mathrm A,\mathfrak P_n\}_2\), where \(\mathrm A\) denotes a proper element, can be obtained (twice) by starting, in the manner just described, from an \(n\)-dimensional convex and closed ray system \(\Sigma_1\). One obtains \(\Sigma_1\) by removing from the set of all points contained in the elements of \(\Sigma\) the improper points, and likewise those lying on one side of an interior plane of \(\mathrm T\); or, more simply, as the intersection of all half-spaces bounded by the planes of \(\mathrm T\) and having in common a point lying on none of these planes. --- In exactly the same relation stand the \(r\)-dimensional convex closed ray systems to the convex closed parts of systems of the form \(\{\mathrm A,\Gamma\}_1\), \(\{\mathrm A,\Gamma\}_2\), where \(\Gamma\) denotes an element of index \(r+1\).

The duality of various concepts occurring in the treatment of convex bodies can now readily be established in full. As shown above, a correlation in \(\mathfrak P_n\) assigns to an \(n\)-dimensional body \(\mathrm A\) a second body \(\mathrm B\) in such a way that the interior, exterior, and surface points of either correspond respectively to the exterior, cutting, and supporting planes of the other. From this and from theorems 1. and 2. of § 27 it follows immediately that, in general, every supporting element of \(\mathrm A\) corresponds to a supporting element of \(\mathrm B\), while every element exterior with respect to \(\mathrm A\) is assigned an element cutting \(\mathrm B\), and every element cutting \(\mathrm A\) an element exterior with respect to \(\mathrm B\). --- Let \(\Lambda\) be an element which does not cut \(\mathrm A\). Then bounds (a bound means a supporting or an exterior plane) of \(\mathrm A\) pass through \(\Lambda\). The system \(\mathrm T\) formed by them is closed and convex, for the correlation maps it onto the point-set which the element \(\Lambda_1\) corresponding to \(\Lambda\) has in common with \(\mathrm B\), and that point-set is closed and convex. Suppose that \(\mathrm A\) lies wholly in \(\mathfrak E_n\) and that \(\Lambda\) is a proper element, and denote \NFolio{15}{50}by \(\Sigma_1\) the smallest closed ray system with origin \(\Lambda\) which contains \(\mathrm A\). Every supporting plane of \(\Sigma_1\) is a bound of \(\mathrm A\). Conversely, every bound of \(\mathrm A\) through \(\Lambda\) is a supporting plane of \(\Sigma_1\); for the half-space bounded by that bound and containing \(\mathrm A\) is itself a (convex) closed ray system with origin \(\Lambda\), and must therefore contain \(\Sigma_1\). Thus \(\mathrm T\) is the system of supporting planes of \(\Sigma_1\). As shown above, the dimension \(k\) of \(\mathrm T\) is \(=n-1-s\), where \(s\) is the stage of \(\Sigma_1\). In the case where \(\Lambda\) is a supporting element, however, the number \(k\) given by the equation \(k=n-1-s\) was called in § 27 the class of \(\Lambda\). Hence the class of a supporting element \(\Lambda\) can also be defined as the dimension of the system \(\mathrm T\) of bounds through \(\Lambda\); this definition is to apply also when \(\mathrm A\) contains improper points and \(\Lambda\) is an improper element. The number \(k\) is at the same time the dimension of the point-set which \(\mathrm B\) has in common with \(\Lambda_1\), and hence the order of the supporting element \(\Lambda_1\) of \(\mathrm B\). Thus the duality of order and class is obtained.

\emph{Let \(\mathrm K\) be a convex \(n\)-dimensional body, \(\Phi\) the system of bounds of \(\mathrm K\), and \(\mathrm T\) a convex subsystem of \(\Phi\). Then an interior element \(\Gamma\) of \(\mathrm T\) can have in common with \(\mathrm K\) only points belonging to the intersection \(\Delta\) of all the planes of \(\mathrm T\).}

Indeed, consider a correlation which maps an interior point of \(\mathrm K\) onto the improper plane. The latter will be an exterior bound of the body \(\Theta\) into which \(\Phi\) is mapped; that is, \(\Theta\) lies wholly in \(\mathfrak E_n\). Let the correlation map \(\Delta\) onto \(\Delta_1\), \(\mathrm T\) onto \(\mathrm T_1\), and the plane \(\Gamma\) onto the point \(\gamma\). Then \(\mathrm T_1\) is a convex part of the body \(\Theta\) lying in \(\Delta_1\), and \(\gamma\) is an interior point of \(\mathrm T_1\). A plane through \(\gamma\) either contains all points of \(\mathrm T_1\), or these points lie on different sides of the plane, in which case the plane cuts the body \(\Theta\). It follows that a point lying in \(\Gamma\) either lies in all planes of \(\mathrm T\), and hence belongs to \(\Delta\), or lies outside \(\mathrm K\). This proves the preceding theorem.

We now prove:

\emph{The definition of a ``relatively exterior element'' given in § 29 is equivalent to the following: an element \(\Lambda\) is a relatively exterior element of the convex body \(\mathrm K\) if a plane \(\Gamma\) passes through \(\Lambda\) which \NFolio{15}{51}is an interior element of a closed convex subsystem \(\mathrm T\) of the system \(\Phi\) of bounds of \(\mathrm K\), and if \(\Lambda\) does not lie in all planes of \(\mathrm T\) (in their intersection).}

In the proof we shall suppose \(\mathrm K\) to lie in \(\mathfrak E_n\), and \(\Lambda\) to be a proper element, since the earlier definition was given only for this case. It is first clear that every element \(\Lambda\) exterior in the absolute sense is also relatively exterior according to the new definition. For one may draw through \(\Lambda\) an exterior bound \(\Gamma\), choose in it a point \(\omega\), which must differ from \(\Lambda\) if \(\Lambda\) is a point, and then obtain a system \(\mathrm T\) of the required kind as the system of bounds of \(\mathrm K\) through \(\omega\). For this system, \(\omega\) is the intersection and \(\Gamma\) an interior element. --- Now let \(\Lambda\) be a supporting element. Suppose first that \(\Lambda\) is a relatively exterior element according to the old definition. Then there is a convex closed ray system \(\Sigma_1\), containing \(\mathrm K\), with which \(\Lambda\) has only origin points in common. Moreover, \(\Lambda\) does not lie in the total origin \(\Lambda_1\) of \(\Sigma_1\). From this, and from the fact that \(\Lambda\) is not a point (§ 29, 1.), it follows that the stage of \(\Sigma_1\) must be \(\leq n-2\). If \(\xi\) denotes a point moving outside \(\Lambda_1\), then, whenever \(\xi\) lies in \(\Sigma_1\), the half-manifold \(\Xi\) through \(\xi\) with origin \(\Lambda_1\) belongs wholly to the point-set \(\Sigma_1\). If \(\xi\) moves in the joining element \(\mathrm M=[\Lambda,\Lambda_1]\), then, as is easily seen, \(\Xi\) always contains points which belong to \(\Lambda\) but not to \(\Lambda_1\), and hence do not belong to \(\Sigma_1\). Thus the manifold \(\mathrm M\) through \(\Lambda_1\) has only the origin points \(\Lambda_1\) in common with \(\Sigma_1\). Consequently, as shown earlier, an exterior supporting plane \(\Gamma\) of \(\Sigma_1\) can be drawn through \(\mathrm M\). Hence through \(\Lambda\) there passes a plane \(\Gamma\) which is an interior element of the system \(\mathrm T\) of supporting planes of \(\Sigma_1\), and therefore of a convex closed subsystem of \(\Phi\); and \(\Lambda\) does not lie in \(\Lambda_1\), the intersection of the planes of \(\mathrm T\). Thus \(\overline{\Lambda}\)\Sic{15-8} is a relatively exterior element according to the new definition as well. --- Now suppose that \(\Lambda\) is a relatively exterior element according to the new definition. Let \(\Gamma\) denote a plane through \(\Lambda\) which is an interior element of a convex subsystem \(\mathrm T\) of \(\Phi\), in whose intersection \(\Lambda_1\) the element \(\Lambda\) does not lie. By the lemma proved above, all points which \(\Gamma\) has in common with \(\mathrm K\) must lie in \(\Lambda_1\). Since \(\Gamma\) contains the supporting element \(\Lambda\), there must be such points; and since \(\mathrm K\) contains only proper points, \(\Lambda_1\) is a proper element. The system \(\mathrm T\) is a convex \NFolio{15}{52}closed part of the system \(\{\Lambda_1,\mathfrak P_n\}_2\), and hence is the system of supporting planes of a ray system \(\Sigma_1\). This ray system can be obtained as the intersection of all half-spaces bounded by the planes of \(\mathrm T\) and having in common a point \(\omega\), which lies on no plane of \(\mathrm T\) and may otherwise be chosen arbitrarily. Choose \(\omega\) to be a point of \(\mathrm K\). Then the whole body \(\mathrm K\) is contained in \(\Sigma_1\). The element \(\Lambda_1\) is the total origin of \(\Sigma_1\); it contains all points which \(\Gamma\) has in common with \(\Sigma_1\), but not the element \(\Lambda\). Thus \(\Lambda\) is relatively exterior according to the earlier definition as well.

Under a correlation which assigns to the body \(\mathrm K\) a body \(\Theta\), and thus maps \(\Phi\) onto \(\Theta\), suppose that an element \(\mathrm N\), regarded as belonging to \(\Theta\), is to correspond to a relatively exterior element \(\Lambda\) of \(\mathrm K\). Then the following condition, reciprocal to that contained in the new definition of relatively exterior elements, must be satisfied: \(\mathrm N\) must contain a point \(\gamma\) which is an interior point of a convex closed part \(\mathrm T_1\) of \(\Theta\) not wholly contained in \(\mathrm N\). In other words, \(\mathrm N\) must cut a convex part of \(\Theta\), and hence must be an element relatively cutting \(\Theta\). \emph{There thus results the duality of the concepts: ``relatively cutting'' and ``relatively exterior'' element}, and from it there follows \emph{that under correlations the essential elements are interchanged with the tangents.}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{16}{1922}{\texorpdfstring{III A B 12. Polyhedra and Divisions of Space}{III A B 12. Polyhedra and Divisions of Space}}
\PaperTitle{III A B 12. Polyhedra and Divisions of Space.}\SourceLine{Encyklopädie der mathematischen Wissenschaften III 1, 2, article III AB 12, 1--139}

\begin{center} \NFolio{16}{1}By\\ \textsc{Ernst Steinitz}\\ in Kiel. \end{center}

\section*{Contents.}

\MidHead{I. Polygons.} \STZtoc{1}{Plane polygons. Historical remarks.} \STZtoc{2}{The species of a plane polygon.} \STZtoc{3}{The area of plane polygons.} \STZtoc{4}{The double points of plane polygons.} \STZtoc{5}{The forms of polygons.} \STZtoc{6}{Spherical polygons.} \STZtoc{7}{Class and area of spherical polygons.}

\MidHead{II. The Development of Polyhedron Theory.} \STZtoc{8}{Polyhedra; general definitions.} \STZtoc{9}{Euler's foundation of a general theory of polyhedra.} \STZtoc{10}{On the history of Euler's polyhedron theorem.} \STZtoc{11}{The generalized Euler theorem. Elements of analysis situs.} \STZtoc{12}{One-sided polyhedra.} \STZtoc{13}{Volume and determination of species for polyhedra.} \STZtoc{14}{Legendre's determination of the number of constants of a polyhedron.} \STZtoc{15}{Cauchy's theorem on convex polyhedra. Flexible polyhedra.} \STZtoc{16}{The isoperimetric problems.} \STZtoc{16*}{Applications to the theory of plane frameworks.}

\MidHead{III. Morphology of Polyhedra.} \STZtoc{17}{Schematic representations of polyhedron types.} \STZtoc{18}{Constructive derivation of convex \((f+1)\)-hedra from \(f\)-hedra.} \STZtoc{19}{Trihedral and triangular (trigonal) polyhedra.} \STZtoc{20}{Determinations of number for polyhedra.} \STZtoc{21}{The general problem of the combinatorial enumeration of the types of convex polyhedra.} \STZtoc{22}{Ordered complexes.} \STZtoc{23}{Edge complexes.} \STZtoc{24}{Polyhedral complexes.} \STZtoc{25}{Finite completely connected polyhedral complexes.}

\NFolio{16}{2}\STZtoc{26}{Eulerian complexes and elementary complexes.} \STZtoc{27}{Multiple isomorphism; splitting processes.} \STZtoc{28}{Polyhedra in the narrower sense.} \STZtoc{29}{Some processes by which further polyhedron types are derived from given ones.} \STZtoc{30}{Polyhedra without overlapping elements.} \STZtoc{31}{Eulerian polyhedra without overlapping elements. (\(K\)-polyhedra.)} \STZtoc{32}{Critical comparison of the schematic methods of representing polyhedron types.} \STZtoc{33}{Realization of polyhedra without overlapping elements.} \STZtoc{34}{The fundamental theorem of convex types.} \STZtoc{35}{Division of convex trihedral polyhedra into stems and domains.}

\MidHead{IV. Polyhedra in Higher-Dimensional Spaces.} \STZtoc{36}{General formation of concepts.} \STZtoc{37}{Convex polytopes: elementary and topological investigations.} \STZtoc{38}{Convex bodies.} \STZtoc{39}{Ray systems.} \STZtoc{40}{Convex polyhedra with given normal directions.} \STZtoc{41}{Families of polyhedra.}

\MidHead{V. The Polyhedra Distinguished by Symmetry Properties\\ and the Divisions of Space.} \STZtoc{42}{Regular polyhedra. General survey of the further investigations.} \STZtoc{43}{Regular polygons and polyhedra of higher species.} \STZtoc{44}{The concept of symmetry. Historical remarks.} \STZtoc{45}{Finite groups of motions.} \STZtoc{46}{Fundamental regions and isogonal and isohedral polyhedra and spherical nets.} \STZtoc{47}{Möbius nets and crystallographic groups.} \STZtoc{48}{Groups of isomorphisms.} \STZtoc{49}{Reciprocal relations.} \STZtoc{50}{Regular polytopes.} \STZtoc{51}{Finite groups of motions in \(R_n\) and the associated divisions of space.} \STZtoc{52}{Groups of motions and divisions of space under Euclidean and hyperbolic metric determination.} \STZtoc{53}{Further details for the case of the Euclidean \(R_n\).} \STZtoc{54}{Further details for the case of the hyperbolic \(H_n\).} \STZtoc{55}{Investigations of various kinds.}

\section*{Literature.}

\MidHead{Textbooks.}

Max Brückner, Vielecke und Vielflache. Theorie und Geschichte, Leipzig 1900.

\MidHead{Monographs.}

Simon Lhuilier, De relatione mutua capacitatis et terminorum figurarum, geometrice considerata: seu de maximis et minimis, Varsaviae 1782.

Christian Wiener, Über Vielecke und Vielflache, Leipzig 1864.

\NFolio{16}{3}Edmund Heß, Einleitung in die Lehre von der Kugelteilung, Leipzig 1883.

Viktor Eberhard, Zur Morphologie der Polyeder, Leipzig 1891.

Arthur Schoenflies, Krystallsysteme und Krystallstruktur, Leipzig 1891.

Pieter Henrik Schoute, Mehrdimensionale Geometrie, II. Teil: Die Polytope (Sammlung Schubert), Leipzig 1905.

\section*{I. Polygons.}

\textbf{1. Plane polygons. Historical remarks.} In the elementary conception, a plane \emph{many-sided figure} or \emph{polygon} is a (simply connected) portion of the plane bounded by straight lines; its perimeter is therefore a broken, closed chain of segments whose individual segments (sides or edges), apart from the common vertices of successive ones, have no point in common. By contrast, L. Poinsot\footnote{J. éc. polyt. 10 (1809), p. 16.} defines a plane polygon as a figure obtained by taking \(n\) arbitrary points \(A_1,\ldots,A_n\) in the plane and joining each to the next, and the last to the first, by a segment.\footnote{To avoid cumbersome language, the word \emph{polygon}, wherever misunderstanding is excluded, will denote sometimes the \emph{plane region} and sometimes the \emph{chain of segments}. Likewise, by a \emph{polyhedron} below we mean both the \emph{solid region} bounded by plane faces and its \emph{boundary}.} This agrees with A. F. Möbius's definition of a polygon as a system of finitely many segments, each of which has each endpoint in common with another segment; he adds that it must be possible to pass continuously from any edge to any other when passage from one edge to another is permitted only at a common endpoint.\footnote{Leipz. Ber. 17 (1865), p. 31 = Werke 2, p. 475.} Omitting this addition means that a system of several (\emph{continuous}) polygons is also admitted as one (\emph{discontinuous}) polygon.

The transition from the elementary conception to the more general one took place only in comparatively recent times.\footnote{A detailed account of this development is given by S. Günther, Vermischte Untersuchungen zur Geschichte der mathematischen Wissenschaften, Leipzig 1876, chap. I.} The first impulse came from the study of \emph{regular} polygons. Extending the sides of an ordinary regular polygon to the corresponding intersections led to the regular \emph{star polygons}. Such figures were already recorded in writings of antiquity and the Middle Ages, but at first probably arose from artistic rather than \NFolio{16}{4}mathematical interest. Although Campanus, Bradwardinus, and others later correctly determined the sum of the angles in certain star polygons, they were nevertheless far removed from the modern conception of the polygon. This appears, first, in their indiscriminate enumeration of continuous and discontinuous polygons and, second, in the fact that vertices are always designated in the order in which they occur on the circumference of the circumscribed circle. Only J. Kepler numbers the vertices by following the course of the perimeter,\footnote{Harmonice mundi 1619.} and shortly after him A. Girard\footnote{Tables des sinus, tangentes et secantes, selon le raid de 10000 parties avec un traité succinct de la trigonométrie tant des triangles plans que sphériques, A la Haye 1626.} not only clearly grasped the general concept of the polygon but also gave a thoroughly consistent division of polygons of the same order (number of sides) according to their different ``\emph{forms}''. His ideas, sketched only in passing, received no attention; his principle of classification has not been fully understood even down to the most recent period, as is shown by the work of later authors moving in the same direction but not quite attaining Girard's standpoint.

Independently of Girard, A. L. F. Meister rediscovered the general concept of the polygon. He was the first to show how the area of an arbitrary polygon is to be defined in an appropriate way.\footnote{Göttingen, Novi Comm. Soc. Reg. Sc. I (1769/70), p. 144.} His investigations too remained unnoticed for a long time; Möbius, who established the theory of area anew, appears to have become acquainted with Meister's work only later. Other investigations of Meister, concerning the definition of interior and exterior angles, the determination of the angle sum, and a general treatment of regular polygons, were later taken up again by L. Poinsot and developed above all by Ch. Wiener,\footnote{Über Vielecke und Vielflache, Leipzig 1864.} to whom we owe the first systematic treatment of the entire foundations of a general theory of polygons; he himself enriched it by a series of theorems that are also important for the topology of curves.

\textbf{2. The species of a plane polygon.} A line (or curve) is ``\emph{oriented}'' by fixing a \emph{positive sense of direction}, and a (Euclidean) plane by fixing a \emph{positive sense of rotation}. At every point of a line lying in a surface one can distinguish two \NFolio{16}{5}\emph{banks} or \emph{sides}. If an oriented segment in an oriented plane is under consideration, the bank into which the points of the segment enter under a small rotation about its initial point is called positive. For a plane polygon the two banks may, following Meister and Möbius, be distinguished by coloring or hatching. If we restrict ourselves to ordinary polygons, that is, polygons without double points, which divide the plane into a finite and an infinite region, the distinction between the two banks as \emph{inner} and \emph{outer} is naturally given. For arbitrary polygons, however, neither bank is distinguished from the other, and the choice of which bank is to count as inner is arbitrary. It is often expedient to regard the polygon as given only after this choice has been made. Only then is it determined which of the two angles at a vertex, whose sum is \(2\pi\), is to count as the \emph{interior angle}. An ordinary polygon all of whose interior angles are \(<\pi\) (\emph{salient}) is \emph{convex in the ordinary sense of the word}: no straight line intersects it in more than two points. Poinsot extends the designation \emph{convex} to all \emph{extraordinary polygons having only salient angles}.

In an oriented plane it is customary not to choose the positive sense of traversal and the inner bank of a polygon independently, but so that the inner bank is at the same time the positive one. This convention will always be assumed below. Let a straight line move in the plane so that it successively coincides with the successive edges of the polygon, rotating about their common vertex in passing from one edge to the next. The angle of rotation at the vertex is then determined only up to an integral multiple of \(2\pi\). The value of the rotation angle between \(-\pi\) and \(+\pi\) is called the \emph{exterior angle},\footnote{Ch. Wiener, loc. cit., p. 2. No uniform terminology has yet become established. M. Brückner understands by exterior angle the angle lying on the outside, so that exterior and interior angles add to \(2\pi\). (Vielecke und Vielflache, Theorie und Geschichte, Leipzig 1900, p. 3, hereafter cited as ``V. u. V.''.) This is certainly a more suitable interpretation of the word; but then there is no designation for the exterior angle in Wiener's sense, and we therefore retain his terminology.} and the value between \(0\) and \(2\pi\) the \emph{perimetric angle}. Under this definition ambiguity arises for the exterior angle only when the two successive sides are oppositely directed, and for the perimetric angle when they have the same direction. At every vertex, \NFolio{16}{6}\[ \text{Innenwinkel}+\text{Außenwinkel}=\pi, \]
whereas
\[ \text{Innenwinkel}+\text{Umfangswinkel}=\pi\ \text{oder}\ 3\pi, \]
according as these angles (both) are \(<\pi\) or \(>\pi\). Let the sum of the exterior angles be \(=a\cdot2\pi\), and that of the perimetric angles \(=a'\cdot2\pi\). The numbers \(a\) and \(a'\) are integers, and \(a'-a=q\) gives the number of reentrant angles of the polygon. Following Wiener, the number \(a\) is called the \emph{species of the polygon}, whereas E. Heß understands by species the number \(a'\).\footnote{Schriften d. Ges. z. Beförd. d. Naturw. in Marburg, Kassel 1874, p. 613. M. Brückner follows Heß.} We follow Wiener's terminology, which can be used uniformly for polygons and for closed curves. Indeed, if the curve is generated by the motion of a point \(P=(x,y)\), and \(x,y\) are functions of a parameter \(t\) with continuous first derivative, then the total rotation of the tangent or normal direction in traversing the closed curve, provided it has no cusps (which in generation by a point is to be regarded as an exceptional case), is a multiple of \(2\pi\). This quantity, called the \emph{total curvature} or \emph{curvatura integra}, is therefore the product of \(2\pi\) and the \emph{species}. For an \(n\)-gon the species \(a\) may have any integral value whose absolute value is \(\leq\frac{n-1}{2}\). The triangle alone is exceptional. Here \(a\) can be only \(=\pm1\), not \(=0\). The value of \(a\), including its sign, is completely determined when the plane and the polygon are oriented; it is also enough, however, to specify which bank is to be regarded as inner. Interchanging the banks changes \(a\) into \(-a\).

Brückner divides the \(n\)-gons into \emph{classes} according to the values of \(a\) and \(q\) (the number of reentrant angles). The integers \(n\ (\geq3)\), \(a\), and \(q\ (0\leq q\leq n)\) are subject only to the conditions
\[ -\frac q2<a<\frac{n-q}{2}, \]
and, when \(a=0\), also to the condition \(1<q<n-1\). If orientation or the choice of the inner bank is disregarded, the number of classes is reduced and is \(\frac{n^2-4}{4}\) when the number of sides is even, and \(\frac{n^2-5}{4}\) for odd \(n\).\footnote{Brückner, V. u. V., p. 5.}

\textbf{3. The area of plane polygons.} The area of a triangle is reckoned positive or negative according as the finite triangular region lies on the positive (inner) or negative (outer) \NFolio{16}{7}bank. The area of an arbitrary \(n\)-gon \(A_1,A_2,\ldots,A_n\) can then be defined as a sum of triangles,
\[ A_1A_2\cdots A_n=OA_1A_2+OA_2A_3+\cdots+OA_nA_1 \]
where \(O\) denotes an arbitrary point in the plane of the \(n\)-gon. Möbius justifies this definition by showing not only that the indicated sum is independent of the choice of \(O\), but also that for ordinary polygons the new definition of area agrees with the older one.\footnote{Möbius assumes it known here that an ordinary polygon divides the plane into two regions.} --- A polygon \(\mathfrak{P}\) divides the plane into a number of \emph{regions} (or \emph{cells}), one of which extends to infinity while the others are finite. If the \emph{absolute} areas of the finite cells are denoted by \(F_1,\ldots,F_n\), the area of \(\mathfrak{P}\) has the form \(\sum c_iF_i\), where the \(c_i\) are integers called the \emph{coefficients of the cells}. If, from a point \(O\) inside a cell, the polygon is projected by rays onto a circle about \(O\), the coefficient of the cell gives the \emph{number of coverings of the circle, taken algebraically}. To determine the coefficients of all cells it is better to use the following rule of Möbius: \emph{Of two cells bordering along a segment, the one lying on the inner bank has a coefficient larger by 1 than the other; the unbounded region has coefficient 0.}

Möbius also gave another formula for the area of a polygon, reciprocal to the preceding one. If \(a_1,\ldots,a_n\) are the straight lines containing the edges of the \(n\)-gon, and \(g\) is any line in the plane parallel to none of the lines \(a\), then the \(n\)-gon is also represented as the sum of the triangles \(ga_1a_2,ga_2a_3,\ldots,ga_na_1\).

\textbf{4. The double points of plane polygons.} A polygon that is not ordinary has multiple points. To avoid prolixity, cases in which a point lies on more than two edges will be excluded below. This also excludes a vertex falling on another vertex or in the interior of an edge, and besides simple points only double points are admitted. For a polygon with \(\delta\) double points, the number of finite cells is \(\delta+1\). --- Let \(a\;(\gtrless 0)\) be the species of the oriented polygon \(\mathfrak{P}\). Two points \(A,B\) of the perimeter divide \(\mathfrak{P}\) into two chains of segments. If \(A\) and \(B\) coincide at a double point, \NFolio{16}{8}we obtain a decomposition into two polygons \(\mathfrak{P}_1,\mathfrak{P}_2\); and if \(a_1,a_2\) denote their species and \(\delta_1,\delta_2\) the numbers of their double points, then
\[ a=a_1+a_2,\qquad \delta>\delta_1+\delta_2. \]
The decomposition may be continued until \(\mathfrak{P}\) has been resolved into a sequence of ordinary polygons \(\mathfrak{P}',\mathfrak{P}'',\ldots\). This can be done in many ways. Among all possible decompositions, one is distinguished by the fact that the polygons \(\mathfrak{P}',\mathfrak{P}'',\ldots\) merely meet one another without crossing. It is obtained by traversing every part of \(\mathfrak{P}\) in the prescribed direction, but turning into the other branch through a double point whenever such a point is reached.\footnote{C. G. J. Jacobi, in a note published from his papers, J. f. Math. 65 (1866), p. 173. O. Hermes, ibid., p. 177, extends the rule to polygons with multiple vertices.} Whichever decomposition is used, the two numbers \(r\) and \(s\), indicating how many of the polygons \(\mathfrak{P}',\mathfrak{P}'',\ldots\) have their finite region on the positive and negative bank respectively, always have the same values. The difference \(r-s\) is equal to the species of \(\mathfrak{P}\).

The following further point should be noted. The \emph{distinguishability of two senses of rotation or traversal} for ordinary polygons is based solely on the axioms of \emph{incidence} and \emph{order} and is independent of the special \emph{metric} axioms of Euclidean geometry. By the preceding statements the same is true of the \emph{concept of species}; thus its definition need not use special theorems peculiar to Euclidean \emph{metric geometry}, as does the customary definition from which we began.

The question of the possible values of \(\delta\) for a prescribed \emph{absolute} species \(a\) is answered by Wiener.\footnote{Loc. cit., p. 8.} The necessary and sufficient condition is that \(\delta-a+1\) \emph{must be even and} \(\geq0\), \emph{in the case} \(a=0\), \emph{however}, \(\geq2\) \emph{must hold}. When \(a\geq2\), one may prescribe in addition that the polygon be \emph{convex}. --- The question of the \emph{possible values of \(\delta\) for a prescribed number of edges \(n\)} is considered by G. Brunel and M. Brückner.\footnote{Brunel, Bordeaux Mém. de la soc. d. sc. phys. et math. (4) 4 (1894), p. 273. Proofs only in Brückner, V. u. V., pp. 10--12.} Naturally, \(\delta\) cannot exceed the number of pairs of nonadjacent edges, namely \(\frac{n(n-3)}2\). If \(n\) is odd, then \(\delta\) may have any of the values \NFolio{16}{9}\(0,1,\ldots,\frac{n(n-3)}2\), with the exception of \(\frac{n(n-3)}2-1\). If \(n\) is even, \(\delta\) assumes every value \(0,1,\ldots,\frac{n(n-4)}2+1\). No proof has been given for the assertion that the number \(\frac{n(n-4)}2+1\) cannot be exceeded; it is nevertheless correct.

\textbf{5. The forms of polygons.} Attempts have been made in various ways to classify polygons according to their ``\emph{form}''. To obtain a common fundamental principle for these classifications, consider a \emph{continuous displacement of the \(n\)-gon}. If every position of the vertices is permitted, or at most the coincidence of two successive vertices is forbidden, then every \(n\)-gon can be transformed into every other: \emph{all \(n\)-gons form a continuum}. This continuum breaks up, however, when certain special cases are excluded, and different \emph{forms} of \(n\)-gons are thereby obtained, the excluded cases taking the character of \emph{transitional forms}. Among the special cases to be considered are:
\Li{1.}{the case in which the direction reverses at a vertex,}
\Li{2.}{that in which the direction is retained at a vertex,}
\Li{3.}{that in which some point of the perimeter lies on more than two edges at once.}

Excluding case 1 gives the \emph{classification by species}, where species is to be understood in the \emph{algebraic} or \emph{absolute} sense according as \emph{oriented} or \emph{unoriented} polygons are used. Excluding case 2 gives, for oriented polygons, the \emph{classification by the number \(a'\)} (\(a'=\) species in the sense of Heß; for unoriented polygons the values \(a'\) and \(n-a'\) cannot be distinguished). If cases 1 and 2 are excluded simultaneously, two oriented \(n\)-gons can be transformed into one another precisely when they have the same species and their vertices can be put into correspondence, preserving cyclic order and sense of traversal, so that each pair of corresponding vertices is simultaneously reentrant or salient.

Now let cases 1, 2, and 3 all be excluded, and disregard an orientation of the \(n\)-gon. Two \(n\)-gons are said to have the same form if, under the stated conditions, one can be transformed into the other or into its mirror image. This gives\NFolio{16}{10} exactly the classification intended by A. Girard (no. 1). The numbers of different forms for \(n=4,5,6\) are \(3,11,70\). The figures show the different forms of quadrilaterals and pentagons.

\begin{center} \Fig{16-1} \end{center}

\begin{center} \Fig{16-2} \end{center}

\textbf{6. Spherical polygons.} Take \(n\) arbitrary points \(A_1,\ldots,A_n\) on a sphere with center \(O\), and join them \emph{cyclically} by \emph{arcs of great circles}, with a free choice between the two arcs for every join. The result is a \emph{spherical polygon}; just as for a plane polygon, an inner and an outer bank may be distinguished at will and the interior angles thereby fixed. If a positive sense of rotation is fixed on the sphere, which may be designated by a point and a small surrounding circle with a sense of traversal, then, after the polygon has been oriented, its two banks may also be distinguished as positive and negative, and the concepts of \emph{exterior} and \emph{perimetric angle} may be defined as in the plane (no. 2).

From the center \(O\), the spherical polygon is projected by an \emph{\(n\)-hedral angle (\Example{65}solid angle)}. Conversely, if one wishes to start from the \(n\)-hedral angle, one may proceed as follows. Through \(O\) draw \(n\) straight lines \(g_1,\ldots,g_n\) and their \(n\) joining planes \(\varepsilon_1=\overline{g_1g_2}\), \(\varepsilon_2=\overline{g_2g_3},\ldots,\varepsilon_n=\overline{g_ng_1}\). To determine the angle completely, each of these \(2n\) elements must then be oriented by fixing a sense of direction or rotation. Let an oriented line \(g\), initially coinciding with \(g_i\), rotate in \(\varepsilon_i\) in the positive sense until it coincides with \(g_{i+1}\); a \emph{side} of the \(n\)-hedral angle has then been described. In the same way a perimetric angle is obtained by letting an oriented plane rotate about \(g_{i+1}\), in the positive sense, from the position \(\varepsilon_i\) to the position \(\varepsilon_{i+1}\).\footnote{Cf. the discussion of the Möbius concept of the spherical triangle in III A B 8 (J. Sommer), no. 20.}

\NFolio{16}{11}Here, of course, oriented elements are regarded as coincident only when their orientations also agree, and the positive sense of rotation about the line \(g\) is taken to be the one corresponding to the positive sense of rotation on the sphere at the point where the positive part of \(g\) intersects the sphere. This procedure brings clearly into view the \emph{law of duality} that prevails here. The \emph{side} of a spherical polygon corresponds dually to its \emph{perimetric angle}. Orienting the sphere at the same time \emph{orients space}; that is, to every direction represented by a ray issuing from \(O\) there is assigned a sense of rotation about that direction, namely the one marked at the corresponding point of the sphere. Furthermore, every oriented line \(g\) through \(O\) corresponds to the plane \(\varepsilon\) perpendicular to it, likewise with a definite orientation. In this way every solid angle \(E\) is assigned a second one, its \emph{polar solid angle \(E'\)}. The edges of either angle correspond to the planes of the other, and each side of either to an equal perimetric angle of the other.

\textbf{7. Class and area of spherical polygons.} With regard to the concepts of \emph{species} and \emph{area}, there is an essential difference between the \emph{plane} and the \emph{sphere}, based on the \emph{topological difference} between the two manifolds.\footnote{This point is treated in greater detail because the situation, it appears, has nowhere been represented correctly. All accounts would rather suggest that, just as in the plane, a general and unique definition of species that respects continuity is also possible on the sphere. Statements of this kind seem first to occur in E. Heß, in the papers ``Über gleicheckige und gleichkantige Polygone'', Marburg. Ber. 10 (1874), p. 616, and ``Über die zugleich gleicheckigen und gleichflächigen Polyeder'', ibid. 11 (1876), p. 13; later writers refer to him. The definition given in his book ``Einleitung in die Lehre von der Kugelteilung'', Leipzig 1883, p. 431, is erroneous; he himself also seems already to have had doubts (cf. ibid., p. 434, line 4).} If a plane polygon \(\mathfrak{P}\) is projected from a point \(O\) outside its plane by rays onto the unit sphere about \(O\), a spherical polygon \(\mathfrak{P}_s\) results. It is natural to stipulate that the species of \(\mathfrak{P}_s\) is to mean the species \(a\) of \(\mathfrak{P}\), and to give each cell of the sphere divided by \(\mathfrak{P}_s\) the coefficient of the corresponding plane cell. The area \(F\) of \(\mathfrak{P}_s\) is then also determined, and the relation
\[F=w-n\pi+2a\pi, \tag{1}\]
holds, where \(w\) denotes the sum of the interior angles of \(\mathfrak{P}_s\). Formula (1) says \emph{that the area of a spherical polygon is equal to its spherical\NFolio{16}{12} excess}. --- The spherical polygons arising in the indicated way are, however, of a \emph{special} nature: they are distinguished by lying entirely within a hemisphere. For them the stated definition of area amounts to applying Möbius's rule for the cell coefficients (no. 3) also to spherical polygons, with the second part referring, instead of to the \emph{unbounded} region, to the region \emph{occupying more than a hemisphere}. Since an arbitrary polygon \(\mathfrak{P}_s\) need not possess any such distinguished cell, only the first part of the Möbius rule can enter into a \emph{general} treatment. It determines only the \emph{differences of the coefficients}, so that one coefficient may still be chosen as an arbitrary integer. Accordingly, the area \(F\) is determined only up to multiples of \(4\pi\). That it is in fact appropriate to regard \(F\) as an infinitely multivalued function of \(\mathfrak{P}_s\) follows from the continuous connection among the different values of \(F\): starting from a \(\mathfrak{P}_s\) with a specified initial value of \(F\), one can vary \(\mathfrak{P}_s\) and \(F\) continuously so that \(\mathfrak{P}_s\) finally returns to its initial position while \(F\) has increased by an arbitrary multiple of \(4\pi\).

If formula (1) is allowed to hold generally, the species \(a\) of \(\mathfrak{P}_s\) is determined as soon as a value of \(F\) has been chosen. Otherwise one can distinguish only \emph{polygons of even and odd species}. If \(\mathfrak{P}_s\) and \(F\) are varied continuously, \(a\) changes only when \(\mathfrak{P}_s\) passes through a position in which the direction reverses at a vertex. The angle at that vertex then jumps from \(0\) to \(2\pi\), or conversely, and \(a\) must accordingly be increased or decreased by 1.\footnote{This is of course also true for plane polygons.}

One may now try to transfer the concept of species from the plane to the sphere in the following way. In accordance with the classification discussed in no. 5 (see case 1 there), exclude all polygons in which the direction reverses at a vertex, thereby causing the continuum of spherical \(n\)-gons to split, and regard all polygons belonging to the same subdomain \(\mathfrak{B}\) as having the same species. Within such a subdomain \(\mathfrak{B}\), \(F\) can indeed be defined uniquely and continuously, and the number \(a\) defined by formula (1) is then constant. It remains doubtful, however, which of the possible ``branches'' of the function \(F\) should expediently be chosen\NFolio{16}{13}, and hence what value should be assigned to \(a\). For only two subdomains \(\mathfrak{B}\) and \(\mathfrak{B}'\) are obtained, yielding, as before, the division into polygons of even and odd species. --- Even if the continuum of spherical polygons is split by excluding case 2 of no. 5, or even cases 1 and 2 simultaneously, the same subdomain may still contain polygons that are central projections of plane polygons agreeing neither in the value of \(a\) nor in that of \(a'\). --- It is therefore impossible to define the concept of species for spherical polygons uniquely in general, in the sense of Wiener or Heß.

The situation is different if from the outset only certain kinds of spherical polygons \(\mathfrak{P}_s\) are considered. Under some circumstances it may then be possible and advantageous to fix the concept of species uniquely. The case in which one restricts attention to those \(\mathfrak{P}_s\) lying wholly in the interior of a hemisphere (which need not be the same hemisphere for all \(\mathfrak{P}_s\)) has already been mentioned. Here it is expedient to set the species equal to that of the corresponding plane polygon. Another case is that in which only \emph{ordinary} polygons are used; then one must set \(a=1\). In both cases \(F\) is thereby uniquely defined on the basis of (1).

These conventions become important for the theory of polyhedra when one seeks to define \emph{the spatial analogue of the exterior angle}. The exterior angle gives the \emph{rotation of the normal} in passing from one side to the next and, by analogy with the theory of curves, is therefore called the (\emph{total} or \emph{equivalent}\footnote{This expression occurs in W. Boy, loc. cit., p. 20.}) \emph{curvature} of the vertex. Correspondingly, the \emph{curvature of the solid angle \(E\)} is the \emph{spherical area of its polar solid angle \(E'\)}. In a general treatment of the subject, however, this is determined only up to multiples of \(4\pi\). We consider two cases in which the curvature can be fixed uniquely.

Suppose that the perimeter of \(E'\) lies wholly on one side of a plane \(\varepsilon\) through the vertex \(O\) (so that the corresponding spherical polygon \(\mathfrak{P}_s\) lies wholly inside a hemisphere). It then cuts from a plane parallel to \(\varepsilon\) on this side a plane polygon of a definite species \(a\). As explained above, we shall here regard \(a\) as the species of \(\mathfrak{P}_s\), and then obtain for the area of \(\mathfrak{P}_s\), or \(E'\), and hence for the curvature of \(E\), the value
\[\varkappa=w'-n\pi+2a\pi=2a\pi-s, \tag{2}\]
\NFolio{16}{14}where \(w'\) denotes the sum of the interior angles of \(\mathfrak{P}_s\), or \(E'\), and \(s\) the sum of the sides of \(E\). Following Heß, the number \(a\) is also called here the \emph{species of the solid angle \(E\) (not \(E'\))}.\footnote{Cf. Brückner, V. u. V., no. 123.} From the hypothesis made about \(E'\), the dual property follows for \(E\): the solid angle \(E\) is \emph{convex in Poinsot's sense} (it has only salient angles), and a ray can be drawn through \(O\) that lies on the inner side of every bounding plane of \(E\). If \(E'\) also has these properties (as happens, for example, for regular solid angles), then \(E\) and \(E'\) have the same species.

The second case to be considered here is that of an ordinary solid angle \(E\). If \(E\) is also convex, \(E'\) is likewise an ordinary convex solid angle; setting the species of both solid angles equal to 1 then gives the curvature of \(E\) as \(2\pi-s\) (\(s=\) the sum of the sides of \(E\)). If \(E\) is not convex, one can start from an ordinary convex solid angle \(E_1\) and pass continuously to \(E\) without leaving the domain of ordinary solid angles. It is then expedient, however, to formulate the concept of the polar solid angle differently from before (no. 6). First let \(E'_1\) be the polar solid angle of \(E_1\) in the former sense. Then, while \(E_1\) varies continuously, let \(E'_1\) also vary continuously, in such a way that the edges of \(E'_1\) are always perpendicular to the faces of \(E_1\). When \(E_1\) has passed into \(E\), \(E'_1\) has passed into a solid angle \(E'\), which is to count as the polar solid angle of \(E\). Its spherical area is likewise to be determined so that it arises by continuous variation from that of \(E_1\). The curvature of \(E\) is then represented in this case also by the expression \(2\pi-s\).

\section*{II. The Development of Polyhedron Theory.}

\textbf{8. Polyhedra; general definitions.} Let a system \(\mathfrak{S}\) of finitely many plane polygons in space be given with the following properties:
\Li{1.}{Every polygon has each of its edges in common with one further polygon.}
\Li{2.}{If \(\alpha,\beta\) are two polygons of \(\mathfrak{S}\), there is always to be a sequence of polygons \(\alpha_0=\alpha,\alpha_1,\ldots,\alpha_n=\beta\) in \(\mathfrak{S}\), each \emph{adjacent} to the next, that is, having at least one edge in common with it.}
\Li{3.}{The polygons through a vertex \(E\) are to form only one \NFolio{16}{15}cycle, in which every two adjacent polygons have an edge through \(E\) in common.}

Such a system of polygons is called a \emph{(closed, continuous) polyhedron} or \emph{many-faced figure}.\footnote{This definition is due to Möbius, Leipz. Ber. (1865), p. 31 ff. = Werke 2, p. 476, and Ch. Wiener, V. u. V., p. 16. Condition 2 is absent in Wiener; condition 3 is absent in Wiener and Möbius, but is tacitly assumed by both. Incidentally, condition 3 is not intended to exclude the accidental coincidence of two vertices (that is done only by 5.); they merely count as two different vertices in that case. The concept of a polyhedron can of course be extended still further, for example by admitting discontinuous polygons or abandoning condition 3, which amounts to admitting discontinuous vertices.} The polyhedron is called \emph{ordinary}, or a \emph{polyhedron without double points}, if the following conditions also hold:
\Li{4.}{The polygons are ordinary; each therefore bounds a definite plane region (a face of the polyhedron).}
\Li{5.}{a) An interior point of a face belongs to no other face (either as an interior or as a boundary point).\quad b) A point in the interior of an edge occurs in only two faces, namely those passing through that edge.\quad c) No vertex coincides with another.}

An \emph{ordinary} polyhedron forms a closed surface that divides space into two regions, one finite (inner) and one infinite (outer).\footnote{See, for example, N. J. Lennes, Amer. J. 33 (1911), pp. 37--62.} The finite solid region is also often called the (ordinary) polyhedron. The \emph{convex polyhedra in the narrower sense} are among the ordinary polyhedra.

\textbf{9. Euler's foundation of a general theory of polyhedra.} Whereas ordinary polygons are characterized topologically by the number of their edges, the number of faces of an ordinary, or even of a convex ordinary,\footnote{Below, a convex polyhedron always means an ordinary convex polyhedron unless the qualification ``in the sense of Poinsot'' is added.} polyhedron, apart from the tetrahedron, does not suffice to characterize it completely topologically. Polyhedra therefore give rise to topological investigations having no analogue in plane geometry. The foundation of a general theory of polyhedra in this sense, a \emph{morphology of polyhedra}, was laid by L. Euler in two papers dating from 1752/53.\footnote{Elementa doctrinae solidorum, Novi comm. acad. sc. imp. Petropolitanae 4, pp. 109--140, and Demonstratio nonnullarum insignium proprietatum, quibus solida hedris planis inclusa sunt praedita, ibid., pp. 140--160.}

\NFolio{16}{16}Euler seeks a \emph{classification of polyhedra into different kinds (species)}, with metric distinctions disregarded. What is meant by \emph{species} is not explained more precisely; the intended meaning is \emph{distinction according to the grouping of the boundary elements}, which are expressly given as \emph{faces (hedrae), edges (acies)}, and \emph{vertices (anguli solidi)}. Thus Euler's \emph{species} is identical with the concept of \emph{kind} (Steiner) or \emph{type} (Eberhard; see nos. 17 and 22). Since the principle of classification used by the older authors, based solely on the number \(f\) of faces, fails already for the pentahedra, which exhibit two different \emph{species} (triangular prism and quadrilateral pyramid), a further division of polyhedra with the same number of faces is made according to the number \(e\) of vertices (division into \emph{genera}). This too very soon proves inadequate.\footnote{The genus specified by the numbers \(e=6,\ f=6\) is the first to contain two species.} It was then natural for Euler to employ the number \(k\) of edges for a further distinction. He soon had to observe that this provides no additional principle of classification but is codetermined by \(e\) and \(f\). He was thus led, at first inductively, to the formula named after him,
\[e+f=k+2 \tag{3}\]
which he already communicates in the first paper and uses in the further investigations, although its proof succeeded only later.

To make a further distinction among polyhedra possible, Euler also introduces the numbers \(f_3,f_4,\ldots\) of triangles, quadrilaterals, \ldots\ bounding the polyhedron, and the numbers \(e_p\) of its \(p\)-hedral vertices. The relations
\[\left\{ \begin{aligned} e_3+e_4+\cdots&=e\\ f_3+f_4+\cdots&=f \end{aligned} \right. \tag{4}\]
and
\[\left\{ \begin{aligned} 3e_3+4e_4+\cdots&=2k\\ 3f_3+4f_4+\cdots&=2k, \end{aligned} \right. \tag{5}\]
hold. The former follow immediately from the definition, and the latter from the observation that each of the expressions
\[ \sum pe_p,\qquad \sum pf_p,\qquad 2k \]
denotes the number of plane angles of the polyhedron. They further imply
\[\text{a) }3e\leq2k,\qquad \text{b) }3f\leq2k. \tag{6}\]
\NFolio{16}{17}They also give for the sum \(w\) of the plane angles the value
\[w=2(k-f)\pi. \tag{7}\]

The derivation of relations (4) through (7) does not require use of (3).\footnote{In contrast to (3), relations (4) through (7) naturally hold for polyhedra of arbitrary connectivity. Equations (4) and (5) are sometimes called the \emph{fundamental equations of polyhedron theory}.} The same is true of the observation that the number of faces (vertices) with an odd number of edges is always even. By combining these relations with (3), however, Euler draws a series of further conclusions. He obtains the equation
\[w=(2e-4)\pi, \tag{7a}\]
which shows \emph{that the angle sum for polyhedra, as for plane polygons, is determined solely by the number of vertices}. He values this fact so highly that he recommends classification by the number of vertices as the first division of polyhedra.\footnote{In four-dimensional space, however, the analogue already fails.} From (3) and (6) the inequalities
\begin{align} \text{a) }e&\leq2f-4, & \text{b) }f&\leq2e-4, \tag{8}\\ \text{a) }k&\leq3f-6, & \text{b) }k&\leq3e-6. \tag{9} \end{align}
follow for \(e\) and \(f\). If equation (3) is assumed, inequalities (6a), (8a), and (9a) are mutually equivalent, as are (6b), (8b), and (9b). They show that if one of the numbers \(e,f,k\) is given, the other two must lie between definite bounds.

Euler did not prove that every system of values \(e,f,k\) so determined actually corresponds to a polyhedral genus, but he appears to have believed it. In fact, \emph{relations (3) and (6) give not only the necessary, but} (if integrality is also assumed) \emph{also the sufficient conditions for the existence of convex polyhedra with \(e\) vertices, \(f\) faces, and \(k\) edges}.\footnote{E. Steinitz, Arch. Math. Phys. (3) 11 (1906), p. 86.} If only the numbers \(e\) and \(f\) are used, inequalities (8) give the necessary and sufficient conditions. Inequalities (6a), (9b), or (6b), (9a), have the same significance for the pairs \(e,k\) and \(f,k\), respectively.

From the cited relations Euler also derives the following facts: \emph{There can be no (convex) polyhedron in which every face has 6 or more than 6 sides, or in which 6 \NFolio{16}{18}or more edges pass through every vertex. There is no polyhedron with 7 edges, whereas \(k\) may have every other value \(\geq6\).}

This is the content of Euler's first paper; the second contains chiefly the still outstanding proof of equation (3) and its equivalent (7a). The proof proceeds by induction from \(e-1\) to \(e\): a part is cut from the original body in such a way that one vertex is lost and none is added, and the changes in \(f,k\) are then determined. Since no restrictive hypotheses are made about the polyhedron, the proof naturally requires supplementation. To complete it without overly extensive modifications, one must restrict attention to \emph{convex} polyhedra. It must then also be shown that the cutting process can be carried out so that the remaining polyhedron is convex.

The five linear relations listed in (3), (4), and (5) among the numbers \(e,f,k,e_p,f_p\) are independent. From them A. M. Legendre\footnote{Éléments de géométrie, 8th ed., 1809.} and E. Catalan\footnote{J. éc. polyt. 24 (1865), pp. 1--71.} derive others that admit simple interpretations. Eliminating \(e,f,k\) gives the two equations
\[3e_3+4e_4+\cdots=3f_3+4f_4+\cdots \tag{10}\]
\[e_3+f_3=8+(e_5+f_5)+2(e_6+f_6)+3(e_7+f_7).\Sic{16-4} \tag{11}\]

The second shows \emph{that a (convex) polyhedron cannot lack both triangles and trihedral vertices}; there must be at least 8 in all. Similarly one obtains the equations
\[\left\{ \begin{aligned} \text{a) }3e_3+2e_2\Sic{16-5}+e_5 &=12+2f_4+4f_5+6f_6+\cdots\\ &\quad+e_7+2e_8+3e_9+\cdots\\ \text{b) }3f_3+2f_2\Sic{16-6}+f_5 &=12+2e_4+4e_5+6e_6+\cdots\\ &\quad+f_7+2f_8+3f_9+\cdots \end{aligned} \right. \tag{12}\]
and
\[\left\{ \begin{aligned} \text{a) }4e_3+2e_4+f_3 &=20+2f_4+5f_5+8f_6+\cdots\\ &\quad+2e_6+4e_7+\cdots\\ \text{b) }4f_3+2f_4+e_3 &=20+2e_4+5e_5+8e_6+\cdots\\ &\quad+2f_6+4f_7+\cdots \end{aligned} \right. \tag{13}\]
which are likewise of interest through the inequalities following from them, some of which already occur in Euler, such as \(3e_3+2e_2\Sic{16-7}+e_5\geq12\). Although among the numbers \(e,f,k,e_p,f_p\) there are no \NFolio{16}{19}further independent \emph{linear} relations, not every positive solution system of those equations actually corresponds to a polyhedron. This observation leads Catalan to seek further conditions. By simple considerations he finds, among others, the following:
\[ f_p^2-(p+1)f_p+e\geq0,\qquad f_p^2-2(p+1)f_p+2k\geq0, \]
but he notes that establishing conditions that are also sufficient is a difficult problem. Only V. Eberhard succeeded in taking an essential step forward here (no. 35). It should also be noted that Catalan expressly restricts himself to convex polyhedra, and that the stated inequalities need not be satisfied by nonconvex ones, even when they are simply connected.

\textbf{10. On the history of Euler's polyhedron theorem.} It has been known since 1860, when Prouhet drew the attention of the Paris Academy to an incomplete copy made by Leibniz of Descartes' now-lost manuscript, that R. Descartes had found and proved equation (3) about one hundred years before Euler.\footnote{Cf. especially R. Baltzer, Berlin. Monatsber. d. Akad. (1861), p. 1043.} It follows that Descartes was led to his discovery by a route quite different from Euler's, evidently beginning with the effort to find spatial analogues of the theorems on the angle sum of plane figures. He already observed that the \emph{curvature of a} (convex) \emph{vertex} should be regarded as the \emph{spherical area of its polar solid angle}; and by setting the \emph{total curvature} of the whole polyhedron, which amounts to a complete sphere, equal to the sum of the curvatures of its vertices, he obtained equation (7a). Since the curvature of a vertex whose side sum is \(s\) is \(2\pi-s\) (no. 7, p. 14), we have
\[ 4\pi=\sum(2\pi-s)=e\mathbin{\cdot}2\pi-\sum s=e\mathbin{\cdot}2\pi-w. \]
Equation (3) then follows from (7a) and equation (7), which is independent of (3) and holds for arbitrary polyhedra.

Only after the rediscovery of theorem (3) by Euler, after whom we continue to name it as usual, did it become generally known. But the general considerations from which Euler had started, the idea of the \emph{characterization of the different polyhedron types}, were disregarded even in his time, and another hundred years elapsed before they were taken up again.

\NFolio{16}{20}At first, interest was concentrated solely on Euler's theorem (3), for which simple and more rigorous proofs were sought. For it could not remain unnoticed that the theorem does not hold in complete generality. Efforts consequently proceeded in two directions: first, to formulate exactly the conditions for its validity; second, while avoiding special hypotheses, to replace formula (3) by a more general one. As regards the first point, it was an unnecessarily severe restriction to consider only convex polyhedra. Yet this was the simplest recourse so long as the concept of \emph{surface connectivity} had not been clearly grasped. The assumption of convexity is therefore expressly stated in many of the later proofs, as in that of A. Cauchy. A detailed and lucid compilation of the various proofs, divided into four classes, is given by M. Brückner.\footnote{V. u. V., p. 60 ff. The first class includes Euler's inductive proof and proofs which, like it, use a decomposition of the polyhedral body into simpler bodies, especially pyramids. The procedure reciprocal to Euler's, by induction from \(f-1\) to \(f\) (see no. 18), also belongs here. The Steiner proof falls in the second class, that of M. Hirsch and Legendre in the third. The proof of Descartes must also be placed here. The fourth class comprises proofs which, like those of Cauchy and v. Staudt, operate directly with the surface.} Only the most important are mentioned here.

J. Steiner's proof aims at calculating the angle sum \(w\).\footnote{J. f. Math. 1 (1826), p. 364 = Werke 1, p. 97. Similarly already S. A. J. Lhuilier, Gergonne Ann. d. Math. 3 (1812/13), p. 169.} When the polyhedron is projected onto a plane, one obtains a doubly covered plane region bounded by a polygon \(\mathfrak{P}\). The angle sum \(w\) is unchanged by the projection. If it is calculated in the projection by grouping together the angles at each vertex, and if \(e',e''\) denote the numbers of vertices in the interior and on the boundary respectively, one obtains
\[ w=e'\mathbin{\cdot}2\pi+2(e''-2)\pi=2(e-2)\pi, \]
and hence, in conjunction with (7), equation (3).

Meier Hirsch\footnote{Sammlung geometrischer Aufgaben, 2. Teil, Berlin 1807, p. 93.} and A. M. Legendre\footnote{Éléments de géométrie, 8th ed., 1809, p. 228.} project the polyhedron from an interior point onto a surrounding \emph{unit sphere} and determine the \emph{angle sum \(w_1\)} in the resulting \emph{spherical net}. Grouping the angles around each vertex gives \(w_1=e\mathbin{\cdot}2\pi\). But if one always groups together the angles belonging to \NFolio{16}{21}one polygon, which for an \(n\)-gon of spherical area \(F\) gives the value \(F+n\pi-2\pi\), one obtains
\[ w_1=\sum F+\bigl(\sum n\bigr)\pi-f\mathbin{\cdot}2\pi =4\pi+2k\pi-f\mathbin{\cdot}2\pi =(2+k-f)2\pi \]
and equating the two values yields formula (3).

A. Cauchy\footnote{J. éc. polyt. 16 (1812), p. 76 ff.} reduces the theorem to the following one: \emph{Between the numbers \(e,k,f\) of vertices, edges, and pieces of surface obtained by dividing a plane polygon into \(f\) component polygons, there is the relation}\footnote{Lhuilier, loc. cit., also proves this formula, by calculating the angle sum of all the component polygons.}
\[ e-k+f=1. \]

The proof proceeds by successively building up the net: starting with an arbitrary component polygon, a second is placed against it, then another, and so on, while the value of the expression \(e-k+f\), which initially is \(=1\), remains unchanged. Care must be taken that after each addition the resulting net still has only \emph{one} boundary. It is not proved that this prescription can always be followed. The same gap occurs in many later investigations. That caution is necessary is shown by the fact that, in proving the analogous relation for space,
\[ e-k+f-r=1, \]
which holds for a sphere-like polyhedron divided into \(r\) \emph{spatial cells}, Cauchy postulates the same possibility, although here it does not always exist.

In his Geometrie der Lage (1847), § 4, v. Staudt first gives a proof based directly on the assumption that every closed cut separates the polyhedral surface. Imagine all the edges divided into two systems \(\mathfrak K_1,\mathfrak K_2\). Regard the edges of \(\mathfrak K_1\) as connections between the vertices and those of \(\mathfrak K_2\) as connections between the faces. If the edge system \(\mathfrak K_1\) is just sufficient to connect all the vertices with one another, then \(\mathfrak K_2\) is likewise just sufficient to connect all the faces; for in either case it is necessary that the edges of \(\mathfrak K_1\) alone should not yet form a closed polygon, whereas the addition of one further edge does form one. But then \(\mathfrak K_1\) consists of \(e-1\) edges and \(\mathfrak K_2\) of \(f-1\) edges, and hence
\[ k=(e-1)+(f-1)=e+f-2. \]

\textbf{11. The generalized Euler theorem. Elements of analysis situs.} The criticism of Euler's theorem begins at the start of the \NFolio{16}{22}last century with S. A. J. Lhuilier. Naturally, the prevailing conception at first was that of a polyhedron as a \emph{solid} bounded by plane faces. Accordingly, we shall initially speak here of a polyhedral solid \(K\), assuming that its surface satisfies conditions 1 through 5 of no. 8 and thus represents an ordinary polyhedron. If such a solid is called \emph{sphere-like} when every closed curve lying in its interior can be contracted there to a point, then it may be said that Euler's theorem (3) holds for sphere-like polyhedra, and only for these. Thus the number \(c=e-k+f\), which is also called the \emph{characteristic} (III A B 3 (Dehn--Heegaard), p. 195), has the value 2 here. Now let \(K\) be an arbitrary polyhedral solid and \(K_1\) a sphere-like one. If \(K_1\) is a part of \(K\), and if the surface of \(K_1\) also lies in the interior of \(K\) except for two completely separated parts, each bounded by a spatial polygon without double points and belonging to the surface of \(K\), then removing \(K_1\) from \(K\) leaves a polyhedral solid \(K-K_1\). By imagining \(K_1\) in an elongated form, one may say that \(K-K_1\) is obtained from \(K\) by making a \emph{channel-like perforation}. \emph{Such a perforation decreases the characteristic by 2.} If the solid \(K\) can be derived from a sphere-like polyhedron by \(p\) perforations, or, briefly, has \(p\) channels, then its characteristic is \(c=2-2p\). This formula is due to Lhuilier.\footnote{Gergonne, Ann. d. Math. 3 (1812/13), p. 169.} It is important that every polyhedral solid can be derived in this way from a sphere-like one. This can indeed be done in different ways; but the count will always give the same number \(p\) of channels, since this count is \(=1-\frac c2\) and is therefore given by the number \(c\), which is independent of the genesis of \(K\).\footnote{For this reason the criticism directed by J. B. Listing, among others, at Lhuilier appears largely unjustified. For the literature on the field concerned here, see again Brückner, V. u. V., p. 62 ff.} Moreover, conceptions quite similar to Lhuilier's reappear in more recent times, and his representation of the solid \(K\) as a ``\emph{sphere with \(p\) channels}'' is not essentially different from Klein's representation as a ``\emph{sphere with \(p\) handles}''.\footnote{This becomes particularly clear when Euclidean space is made closed by adjoining a point at infinity. The surface of \(K\) divides it into two parts \(K\) and \(\overline K\), which are equivalent in the sense of analysis situs. If \(K\) is sphere-like, so is \(\overline K\). Drilling a channel through one solid means attaching a handle to the other.} The number \(p\) is called the genus of the polyhedron.\footnote{A. Clebsch, J. f. Math. 64 (1865).}

\NFolio{16}{23}Lhuilier gives another extension of Euler's equation by also allowing the faces to be bounded by \emph{several} mutually nonintersecting ordinary polygons. Such a face can be obtained by cutting out from the region bounded by the outer polygon the regions bounded by the respective inner ones. If \(l\) is the total number of ``holes'' occurring in all the faces, then
\[ c=2-2p+l. \]

He also considers the case in which the solid contains \emph{cavities}, and gives as the most general formula \(c=2+2h-2p+l\), where \(h\) denotes the number of cavities, which are tacitly assumed to be sphere-like. This case, however, is handled more simply and in full generality by considering the surface, which here is \emph{discontinuous}. The characteristic of the whole surface is then equal to the sum of the characteristics of the individual parts into which it decomposes. --- In what follows, discontinuous polyhedra and discontinuous face polygons will again be excluded.

If the polyhedral surface is considered instead of the polyhedral solid, then the condition for an Eulerian polyhedron, that is, one satisfying equation (3), is that every ordinary (generally spatial) polygon formed from its edges cuts it into two parts. To avoid unnecessarily restricting the discussion, we may abandon condition 5 of no. 8 here; that is, we also admit extraordinary polyhedra, but retain the requirement that the faces be ordinary polygons. In addition to \emph{closed} polyhedra, we shall also consider \emph{bounded} ones. For this purpose condition 1 must be modified so that, besides edges belonging to two faces (\emph{interior edges}), we also admit edges with only one face (\emph{boundary edges}). Condition 3 must correspondingly be changed so that it is required only that the faces belonging to a vertex form a system within which one can pass from any one to any other by proceeding only through adjacent faces. We must then distinguish \emph{interior} and \emph{boundary vertices}. The boundary elements form a number of ordinary polygons without common points (\emph{boundary polygons}, or \NFolio{16}{24}\emph{boundaries}). The two parts into which an Eulerian polyhedron is cut by a polygon are polyhedra with \emph{one} boundary and characteristic 1. Such a polyhedron is also called an \emph{elementary polyhedron} or \emph{elementary surface} (III A B 3 (Dehn--Heegaard), p. 160), and, after Riemann, is called \emph{simply connected}, because every \emph{cross-cut} --- by which is meant here a \emph{chain of segments without double points that lies in the interior except for its endpoints, which belong to the boundary} --- splits it into two parts. A polyhedron with \(r\) boundaries can be converted into a closed one by inserting \(r\) elementary polyhedra; in doing so the characteristic increases by \(r\).

If \(c\) denotes the characteristic and \(r\) the number of boundaries of a polyhedron (which is of course to be set \(=0\) for a closed one), and if
\[c=2-g \tag{14}\]
\[g=d+r \tag{15}\]
is set, then the integers \(d\) and \(r\) (and hence also \(g\)) are always \(\geq0\). But \emph{polyhedra also correspond to every pair of nonnegative integers \(d,r\).} If a face of a polyhedron is divided by segments into a number of ordinary polygons, or more generally is replaced by an elementary surface, the numbers \(d,r\) (and therefore also \(c,g\)) undergo no change. The number \(g\) is called the \emph{fundamental number}\footnote{C. Neumann, Theorie der Abelschen Integrale, Leipzig 1865.} of the polyhedron, or also its \emph{\Example{88}connectivity number}.\footnote{F. Klein, Math. Ann. 7 (1874), p. 550. This agrees with Riemann's ``\emph{connectivity}'' for surfaces with boundary, whereas for closed surfaces his number is larger by 1.} For a polyhedron with boundary it is \(\geq1\), and is \(=1\) only when the polyhedron is simply connected; otherwise, if the polyhedron is transformed into a new one by making a nonseparating cross-cut, it is decreased by 1, so that altogether \(g-1\), but no more, nonseparating cross-cuts can be made successively.

C. Jordan\footnote{J. f. Math. 66 (1866), p. 86.} divides polyhedra into \emph{classes} according to the values of \(d\) and \(r\), but considers only \emph{two-sided} polyhedra. Then \(d\) is always even \(\geq0\); \(\frac d2=p\), when an ordinary closed polyhedron is concerned, represents the number of channels of the polyhedral solid (see above), but is also called the genus for the polyhedra with boundary considered here. At the same time, \(p\) is an \NFolio{16}{25}upper bound for the number of mutually nonintersecting polygons without double points, lying wholly in the interior of the surface and made up of its edges, along which the surface can be cut without falling apart. For \(p\) such polygons actually to exist, it may be necessary to divide the original polyhedral faces into smaller polygons. Moreover (possibly after a similar transformation), it is possible to cut the polyhedron by \(p+1\) such polygons into two polyhedra of genus 0, each having \(p+1\) boundaries. Such a polyhedron can be obtained from an Eulerian one by removing \(p+1\) mutually separated elementary surfaces, and is called by Möbius\footnote{Leipzig. Ber. d. Kgl. sächs. Ges. d. Wiss. 15 (1863), pp. 18--57 \(=\) Werke 2, pp. 433--471.} a \emph{fundamental form of the \((p+1)\)th class}. Möbius starts from these fundamental forms in order to assemble from them the polyhedra of the different classes.

For \emph{one-sided} polyhedra \(d\) may be any natural number (no. 12). If these polyhedra are also taken into account, two polyhedra are assigned to the same class when they agree in the numbers \(r\) and \(d\) and are either both one-sided or both two-sided. In all classes except the closed one-sided classes, there are ordinary polyhedra (without double points). By contrast, \emph{closed one-sided polyhedra without double points are impossible in Euclidean space.} Among them, however, for every value of \(d=g\), there are nonsingular polyhedra, that is, ones in which not only all polygons but also all vertices are ordinary.\footnote{W. Boy, Über die Curva integra und die Topologie geschlossener Flächen, Diss. Göttingen 1901.} In projective space there are closed one-sided polyhedra without double points for every odd, but for no even, value of \(d=g\).

Equation (14) is the generalized Euler theorem. It readily gives, for the case in which all faces are triangles --- something that can always be achieved by dividing the original faces ---
\[ f=2e'+e''+2g-4, \]
where \(e'\) denotes the number of interior vertices and \(e''\) the number of boundary vertices.\footnote{J. K. Becker, Ztschr. Math. Phys. 14 (1869), p. 337.} Two polyhedra of the same class can always be transformed, by subdivision into triangles, into isomorphic polyhedra (no. 22). Mapping each pair of corresponding triangles affinely onto one another then gives a \emph{one-to-one} and \emph{continuous} correspondence between the two surfaces. \emph{Polyhedra of the same class are therefore equivalent (homeomorphic) in the sense of analysis\NFolio{16}{26} situs.} This is the significance of the division into classes.\footnote{For further details, see III A B 3 (Dehn--Heegaard), pp. 189--204.}

\textbf{12. One-sided polyhedra.}

1. \emph{The side.} --- The neighborhood of a point \(P\) of a surface, in particular of a plane, is divided by the surface itself into two parts, which represent \emph{the two sides at the point \(P\)}. In many cases, however, two sides can be distinguished along the whole surface; for example, always when the surface divides the whole space into two regions \(\mathfrak G_1,\mathfrak G_2\), as is the case with an ordinary closed polyhedron, or a plane, or a surface composed of two half-planes proceeding from the same straight line. Every continuous path joining two points \(P,Q\) on such a surface then carries each of the two sides at \(P\) into a definite side at \(Q\), namely the side belonging to the same region \(\mathfrak G_1\) or \(\mathfrak G_2\). Now let \(\alpha\) and \(\beta\) be two ordinary plane polygonal faces having an edge \(a\) in common. Within the plane containing \(\alpha\), the line \(a\) bounds a half-plane \(\alpha'\) containing the inner bank situated at the edge \(a\) (though not necessarily the whole face \(\alpha\)). In the same way, \(a\) defines in the plane containing \(\beta\) a half-plane \(\beta'\). A path leading from \(\alpha\) across the edge \(a\) to \(\beta\) then also carries each of the two sides of \(\alpha\) into a definite side of \(\beta\), where the correspondence between the sides of \(\alpha\) and \(\beta\) is to be that given by the correspondence between \(\alpha'\) and \(\beta'\). These conventions also explain what is meant, on a polyhedron \(\mathfrak P\) composed of ordinary polygons, by the \emph{continuation of the side along a path} \(\alpha_0,a_1,\alpha_1,a_2,\ldots,a_n,\alpha_n\), when \(\alpha_{i-1},\alpha_i\) are faces of \(\mathfrak P\) joined by the edge \(a_i\). If the path is closed, so that \(\alpha_n=\alpha_0\), then it leads either back to the original side or to the other side of \(\alpha_0\). If every closed path on \(\mathfrak P\) returns to the original side, two sides can be distinguished along the entire polyhedron; the polyhedron is then called \emph{two-sided}; otherwise it is called \emph{one-sided}.

2. \emph{The indicatrix.} --- On an ordinary or extraordinary polygon, two \emph{indicatrices (senses of traversal)} can be distinguished. If \(a\) is an edge of the polygon with vertices \(A,B\), then the indicatrix is determined by specifying whether \(a\) is to be traversed in the sense \(AB\) or \(BA\). If \(\beta\) is a second polygon containing the edge \(a\), it is stipulated that a path leading from \(\alpha\) across \(a\) to \(\beta\) \NFolio{16}{27}carries the indicatrix \(AB\) (\(BA\)) of \(\alpha\) into the indicatrix \(BA\) (\(AB\)) of \(\beta\) (\emph{Möbius's edge law}). If the indicatrix is continued in this way along a closed path on an arbitrary polyhedron, one arrives either at the original indicatrix or at the opposite one. If every closed path returns to the original indicatrix, \emph{two indicatrices} can be distinguished for the whole polyhedron; otherwise one has a \emph{polyhedron with reversible indicatrix}.

3. \emph{The relation between side and indicatrix in Euclidean space.} --- In explaining the concepts of \emph{indicatrix} and \emph{continuation of the indicatrix}, reference was made only to the surface; by contrast, the concept of \emph{side}, which was explained independently of the indicatrix, expresses a \emph{relation of the surface to the surrounding space}. \emph{In Euclidean} (and likewise in \emph{projective}) \emph{space, however, there is a simple connection between indicatrix and side}, which accounts for the fact that the two concepts are generally regarded as essentially identical. By assigning an indicatrix to a plane polygon, one has at the same time assigned a definite sense of rotation to its plane. One may stipulate, for example: \emph{to each sense of rotation of the plane there shall correspond that side from which, when viewed, it agrees with the sense of rotation of the hands of a clock}; one can then show that a path joining a definite side of one polyhedral face \(\alpha\) to a definite side of another at the same time carries the indicatrices corresponding to those sides into one another. But this argument appeals to intuition. The logical route is the reverse. By means of the axioms (of a suitable axiomatic system), it must first be proved that for every plane a correspondence between the two sides and the two indicatrices can be established so that the theorem just stated holds. Only on the basis of this theorem can two opposite senses of rotation, or \emph{orientations of space (indicatrices of space)}, be distinguished at all. --- The relation between side and indicatrix shows that \emph{in Euclidean space} the one-sided surfaces are identical with those having a reversible indicatrix. This is not true, however, for arbitrary three-dimensional manifolds. (For more, see no. 36.)

A. F. Möbius first recognized the existence of one-sided surfaces and the relation between side and indicatrix (1858),\footnote{Über die Bestimmung des Inhalts eines Polyeders, Leipz. Verh. d. Kgl. Sächs. Ges. d. Wiss. 17 (1865), p. 31 \(=\) Werke 2, p. 473, and Nachlaß, Werke 2, p. 519. --- P. Stäckel found, Math. Ann. 52 (1899), p. 598, that J. B. Listing had also mentioned such surfaces in 1858 in the (posthumously published) preparatory work for the Census räumlicher Komplexe, as well as in the Census itself (Göttingen 1862, p. 12).} whereas \NFolio{16}{28}W. Dyck was the first to point out the necessity of keeping the two concepts distinct.\footnote{``This latter property (one- or two-sidedness), however --- as I intend to explain on another occasion --- is only a positional property of the surface in our three-dimensional space, and it may be lost if we disregard that position.'' Math. Ann. 32 (1888), p. 474, footnote.}

Imagine a congruent face laid on one side of a face of a one-sided polyhedron \(\mathfrak P\), and continue this covering from face to face. One obtains a new connected polyhedron \(\mathfrak P'\), which covers the original everywhere on both sides and is two-sided, since the side lying on \(\mathfrak P\) can be distinguished from the other. \(\mathfrak P'\) also has the property that its points coincide in pairs, a circumstance that is irrelevant when only the type is considered. \emph{In this way every one-sided type is associated with a definite two-sided type having twice the number of vertices, edges, faces, and boundaries.} It follows further \emph{that}, in the division of polyhedra into classes discussed in no. 11, \emph{each one-sided class \((d,r)\) corresponds to a definite two-sided class \((d'=2d-2,r'=2r)\).}

Examples:

1. Join \(n\) arbitrary points \(1,2,\ldots,n\) in space cyclically to form a \emph{band of triangles} \(123,\allowbreak\ 234,\allowbreak\ 345,\allowbreak\ldots,\allowbreak\ n-1\,n\,1,\allowbreak\ n\,1\,2\). When \(n\) is odd, the edge law cannot be satisfied throughout. Starting from the indicatrix \(123\) and following the law, one obtains \(432,\allowbreak\ 345,\allowbreak\ 654,\allowbreak\ldots\) and finally arrives at \(321\). \emph{The one-sided band of triangles has a single boundary}
\[ 1\quad3\quad5\quad\ldots\quad n-2\quad n\quad2\quad4\quad\ldots\quad n-1\quad1. \]
If one now takes a point 0 and joins it to every boundary edge by a triangle, one obtains a \emph{closed one-sided polyhedron}. The smallest relevant value of \(n\) is 5. Here one has a polyhedron \(\mathfrak P\) with 10 triangles\footnote{A. F. Möbius, Werke 2, p. 482.}
\[ \begin{array}{ccccc} 123&234&345&451&512\\ 013&035&052&024&041. \end{array} \]

All 15 joining segments between the 6 vertices are edges of \(\mathfrak P\). The 20 joining triangles are grouped into 10 opposite pairs; one triangle from each pair is a face of \(\mathfrak P\), while the remaining 10 triangles form a polyhedron \(\mathfrak P_1\) of the same type.\footnote{C. Reinhardt, Leipz. Ber. d. Kgl. sächs. Ges. d. Wiss. (1885), p. 114.} At every vertex of \(\mathfrak P\) lie 5 triangles; the other 5 form a one-sided band.

\NFolio{16}{29}The type \(\mathfrak P'\) obtained from \(\mathfrak P\) by the \emph{doubling process} is that of the \emph{regular icosahedron}. This is seen by labeling one vertex of the latter 0, its neighbors in cyclic order \(1,3,5,2,4\), and each remaining vertex with the same digit as the vertex diametrically opposite it.

2. The 8 faces of the regular octahedron fall into two groups in such a way that adjacent faces belong to different groups. If one group is omitted and the three squares that can be formed from the vertices of the octahedron are added, one obtains a \emph{one-sided heptahedron}.\footnote{C. Reinhardt, loc. cit., p. 107. As F. Klein remarks, this polyhedron exhibits a certain kinship with Steiner's surface. --- For the following discussion compare E. Steinitz, J. f. Math. 130 (1906), p. 281.} It is isomorphic to the division produced in the projective plane by the lines of a complete quadrilateral, and can be mapped onto the plane so that the correspondence in each of the 7 parts is collinear. The double covering of the heptahedron is isomorphic to the cuboctahedron obtained from a cube by cutting off its vertices as far as the midpoints of the edges. If the edge of the cuboctahedron is taken equal to that of the heptahedron, the corresponding faces are even congruent. Thus the cuboctahedron can be cut open along certain edges, folded together in a definite way, and finally sewn together again at the same points that were separated by the cut, thereby transforming it into the double surface of a heptahedron without altering the shape or size of the individual faces.

\textbf{13. Volume and determination of species for polyhedra.} In oriented space, \emph{positive} and \emph{negative tetrahedra} can be distinguished. The tetrahedron \(ABCD\) counts as positive if the vertex \(A\) lies on that side of the plane \(BCD\) which, under the orientation of space, corresponds to the sense of rotation of the plane indicated by the order \(BCD\), and which is also called the positive side of the oriented plane. An odd permutation of \(ABCD\) reverses the sign.

Let \(\mathfrak P\) be an arbitrary polyhedron composed of ordinary or extraordinary polygons. At first, no choice of inner bank is to be made for these polygons. \(\mathfrak P\) has a definite characteristic \(c=e-k+f\), and, if as in no. 11 we also admit polyhedra with boundary, a definite number \(r\) of boundaries. Finally, it can be determined\NFolio{16}{30} by experiment whether it is possible to assign each polygon a sense of traversal such that Möbius's edge law is satisfied, or whether this is impossible. The polyhedron can therefore be placed in a definite class of the division discussed in no. 11. --- Now let \(\mathfrak P\) be closed and let the edge law be satisfiable. A definite indicatrix is then assigned to \(\mathfrak P\) by giving one polygon an indicatrix, whereupon the indicatrices of all the polygons are fixed by the edge law. Let \(O\) be an arbitrary point in space, \(\alpha\) a plane of the polyhedron, \(A_1A_2\ldots A_n\) the polygon lying in \(\alpha\), written in accordance with its indicatrix, and \(P\) an arbitrary point in \(\alpha\). In oriented space the tetrahedra \(OPA_1A_2, OPA_2A_3,\ldots,OPA_nA_1\) then have volumes definite also as to sign. Their sum is independent of the choice of \(P\) and is set \(=(O\alpha)\). Moreover, the sum \(\sum(O\alpha)\), extended over all planes \(\alpha\) of the polyhedron, is independent of the choice of the point \(O\). It represents the volume \(V\) of the polyhedron \(\mathfrak P\).\footnote{A. F. Möbius, Leipz. Ber. 17 (1865) \(=\) Werke 2, p. 491 ff. Here too, as in the plane, Möbius also gives the dual method of determining content.} Reversing the indicatrix of \(\mathfrak P\) or the orientation of space naturally merely changes the sign of \(V\).

Now let an inner and an outer bank be distinguished on the polygons of \(\mathfrak P\), and denote the polyhedron \(\mathfrak P\), more fully specified in this way, by \(\overline{\mathfrak P}\). Given the generality of the concept of polyhedron used here, the choice of inner bank for each individual polygon is entirely arbitrary, so that \(2^f\) different \(\overline{\mathfrak P}\) can be derived from \(\mathfrak P\). The area of each polygon of \(\overline{\mathfrak P}\) can be calculated by Möbius's \emph{coefficient rule} (no. 3); the sum of these areas is the \emph{surface area} of \(\overline{\mathfrak P}\). This also holds when \(\overline{\mathfrak P}\) has a boundary or a reversible indicatrix.\footnote{With this general concept of polyhedron there is no reason to set the surface area of one-sided polyhedra \(=0\), even if this is the case for volume, insofar as it is meaningful to speak of such a volume at all. --- The \(2^f\) different \(\overline{\mathfrak P}\) naturally have, in general, just as many different surface areas.} By choosing the inner banks of the polygons of \(\overline{\mathfrak P}\), the continuation of the side in passing from one polygon across an edge to an adjacent one is also defined as in no. 12, whereas this was not yet the case for \(\mathfrak P\). Nevertheless: If Möbius's edge law can be satisfied on \(\mathfrak P\), then all \(\overline{\mathfrak P}\) derivable from \(\mathfrak P\) are two-sided; otherwise they are all one-sided. For suppose the first case holds. If space is then oriented, \NFolio{16}{31}and if \(\overline{\mathfrak P}\) is given a definite indicatrix, then according to the prescription in no. 2 every polygonal plane must be oriented so that the inner bank of its polygon coincides with the positive one. The positive sides of the oriented planes of the polyhedron then always pass into one another when the side is continued along \(\overline{\mathfrak P}\); they form the positive side of \(\overline{\mathfrak P}\), which is also to count as the \emph{inner} side. If no orientation of space has been given, the inner side of \(\overline{\mathfrak P}\) is defined by first choosing it arbitrarily for any one plane of \(\overline{\mathfrak P}\). The planes of the polyhedron divide space into a number of finite and infinite cells. A coefficient can be assigned to every spatial cell so that the difference \(c_1-c_2\) between the coefficients of two cells \(Z_1,Z_2\), the first lying on the inner and the second on the outer side of the same plane cell, equals the coefficient of that plane cell, while all cells extending to infinity have coefficient 0. The volume \(V\) of \(\overline{\mathfrak P}\) (or \(\mathfrak P\)) is then represented by the sum
\[ \sum c_i\varphi_i \]
where the \(\varphi_i\) denote the absolute volumes of the finite cells and the \(c_i\) the corresponding coefficients.\footnote{M. Brückner, V. u. V., p. 71.} --- Two characteristic differences between plane and spatial geometry may be mentioned here. Whereas two plane polygons of equal area can always be divided into component polygons so that the individual parts are congruent in pairs, a corresponding division of polyhedra of equal volume is, as M. Dehn has proved,\footnote{Götting. Nachr. 1900 and Math. Ann. 55 (1902), p. 465.} not possible in general (III A B 9 (M. Zacharias), no. 11). A second difference concerns ordinary polygons and polyhedra. An ordinary polygon whose area is taken as positive can always be divided into positive triangles all of whose vertices are at the same time vertices of the polygon. By contrast, an analogous division of an ordinary (but nonconvex) polyhedron into positive tetrahedra is not always possible.\Fn{57a}{N. J. Lennes, Americ. J. 33 (1911), pp. 37--62.}

At every edge of the closed two-sided polyhedron \(\overline{\mathfrak P}\), the half-planes determined by the inner banks form two angles whose sum is \(2\pi\); the angle situated on the inner side is called the \emph{\Example{25}dihedral angle} of the polyhedron. If all dihedral angles are \(<\pi\), the polyhedron is called \emph{convex in Poinsot's sense}.\Fn{57b}{In a nonconvex polyhedron, however, all the plane angles may very well be \(<\pi\).}

\NFolio{16}{32}The \emph{curvature} of a vertex \(E\) of \(\overline{\mathfrak P}\) is equal to the spherical area of its polar solid angle \(E'\). This is given by the expression \(2\mathfrak a\pi-s\), where \(s\) is the sum of the sides of the vertex \(E\), and \(\mathfrak a\) denotes its species. Following Heß, the \emph{species} of \(E\) means here the species of the polygon cut out by \(E'\) on a sphere about the vertex (cf. no. 7). The \emph{total curvature} of the polyhedron, that is, the sum of the curvatures of its vertices, is a multiple of the full sphere and therefore has the form \(A\mathbin{\cdot}4\pi\). By analogy with the terminology introduced for plane geometry, the integer \(A\) is called the \emph{species of the polyhedron}. Thus
\[ A\mathbin{\cdot}4\pi =\left(\sum_{i=1}^{e}\mathfrak a_i\right)2\pi-\sum_{i=1}^{e}s_i. \]
Here \(\sum s_i\) equals the sum \(w\) of the plane angles of \(\overline{\mathfrak P}\); and since the angle sum in a single polygon with \(n\) edges and of species \(a\) equals \((n-2a)\pi\),
\[ w=\left(k-\sum_{i=1}^{f}a_i\right)2\pi, \]
and one obtains the formula
\[2A=\sum_{i=1}^{e}\mathfrak a_i-k+\sum_{i=1}^{f}a_i, \tag{17}\]
which may also be regarded as a generalization of Euler's formula (3). Equation (17), first stated in this generality by E. Heß,\footnote{Marburg. Schriften d. Ges. z. Bef. des Naturw. 11 (1876), p. 15; cf. Ch. Wiener, V. u. V., p. 30; E. Fedorow, Elemente der Gestaltenlehre, Petersburg. Verh. d. k. russ. mineral. Ges. 21 (1885), chap. 15.} is valid for arbitrary polyhedra \(\overline{\mathfrak P}\); but it must not be forgotten that it \emph{expresses only a relation between the species of the vertices, the faces, and the polyhedron itself}, and by no means serves to determine the species of the polyhedron uniquely. For the species of each individual vertex --- unless the investigation is restricted to special kinds of polyhedra for which particular conventions can be made concerning a unique specification of vertex species --- is determined only up to multiples of 2, so that any value can be obtained for \(A\). --- If attention is restricted to polyhedra with ordinary faces and ordinary vertices (\emph{nonsingular} polyhedra), it is expedient (cf. the last paragraph of no. 7) to set all the \(\mathfrak a_i\) equal to 1. Since here all the \(a_i\) for the faces are likewise equal to 1, we obtain
\[2A=e-k+f, \tag{17a}\]
so that \emph{\(A\) equals half the characteristic}. If \(\overline{\mathfrak P}\) represents the double covering of a \NFolio{16}{33}one-sided polyhedron \(\overline{\mathfrak P}_1\) (with half as many vertices, edges, and faces), then each of the two vertices of \(\overline{\mathfrak P}\) coinciding with the same vertex of \(\overline{\mathfrak P}_1\) contributes the same amount to the total curvature. For this reason it appears justified, with W. Boy,\footnote{Loc. cit., p. 36.} to let equation (17a) hold also for \emph{nonsingular one-sided} polyhedra, so that \(A\) may also be half an odd integer.

The determination of species for a \emph{spherical net} is similar to that for a polyhedron. By this is meant a \emph{system of spherical polygons} satisfying conditions 1, 2, and 3 in no. 8. If, as will be assumed, two indicatrices can be distinguished on the net, the inner bank of each polygon may be fixed so that each bank of a net edge occurs as the inner bank for one of the two polygons belonging to it. The choice of bank for \emph{one} polygon is still free. Once the interior angles of the polygons have thus been fixed, the sum of the interior angles at a vertex of the net is found to be a positive multiple of \(2\pi\), say \(\mathfrak a\mathbin{\cdot}2\pi\). The natural number \(\mathfrak a\) is called the \emph{species of the net vertex}. Whereas this is completely determined here, the species \(a\) of each polygon is determined only up to multiples of 2. Once a choice has also been made here, a point \(P\) of the sphere, if it lies on no edge of the net, belongs with respect to each polygon to a cell having a definite coefficient. The sum \(A\) of these coefficients is independent of the choice of \(P\); it indicates how many times the net covers the sphere and is called the \emph{species of the net}. Under this definition formula (17) also holds for spherical nets.\footnote{E. Heß, Kugelteilung, Leipzig 1883, p. 432.}

If a closed two-sided polyhedron \(\overline{\mathfrak P}\) is projected from a point \(O\) by rays onto the unit sphere about \(O\), a spherical net \(\mathfrak N\) is obtained. Here, however, the species of \emph{this} net and the species of its faces are completely determined by declaring that every face-cell of \(\overline{\mathfrak P}\) shall retain its coefficient in the projection or take the opposite one according as \(O\) lies on the inner or the outer side of the plane of the cell. This is accomplished by taking the species of each polygon of \(\mathfrak N\), in the first case, equal to the species of the corresponding polygon of \(\overline{\mathfrak P}\), and in the second case opposite to it, while in the second case also interchanging the inner and outer banks. Moreover, as is readily seen, the species \(A\) of the net \(\mathfrak N\) equals the coefficient of the spatial cell of \(\overline{\mathfrak P}\) to which the center of projection \(O\) belongs. If the \NFolio{16}{34}polyhedron possesses a cell lying on the inner side of every plane, it is natural to take the point \(O\) in this cell and to understand by the species of the polyhedron the species of the net \(\mathfrak N\) so obtained. This case occurs, for example, with the \emph{regular} polyhedra (no. 43), and more generally with the \emph{isohedral} ones (no. 46); here the center of the polyhedron may be taken for \(O\). If the polyhedron is moreover \emph{convex in Poinsot's sense}, and if a plane can be passed through every vertex such that the edges and faces of the vertex lie wholly on \emph{one} side of the plane, then this determination of the species of \(\overline{\mathfrak P}\) agrees with that discussed first, provided the species of the vertices are fixed as indicated in no. 7, p. 14, line 2.

\textbf{14. Legendre's determination of the number of constants of a polyhedron.} A. M. Legendre calculates the number of data required to determine an (Eulerian) polyhedron of given type.\footnote{Élém. d. Géom., 8th ed. (1809), p. 309.} Since every point and every plane is determined by 3 numbers, and the number of \emph{incidences} between the vertices and planes of a closed polyhedron (the number of plane angles) is \(=2k\), the number \(C\) of further determining data required is
\[ C=3e+3f-2k=k+3c. \]
Thus for an Eulerian polyhedron \(C=k+6\), and for a two-sided polyhedron of genus \(p\), \(k+6-6p\). This number is reduced by 6 if the polyhedron is to be determined only in shape and size, with its position in space disregarded. It is therefore natural to determine an Eulerian polyhedron by specifying its \emph{edge lengths}. Legendre does note that the \(k\) data must not be dependent, and that the \(k\) edge lengths do not always suffice for determination, since, for example, there are infinitely many prisms with edges of the same lengths. But he seems not to have noticed \emph{that the entire calculation is not conclusive} and that the \emph{independence of the incidence conditions} still has to be investigated. In fact, among polyhedra of higher genus there are types for which the calculation does not apply, even though these appear to form only exceptions. In the domain of \emph{convex} polyhedra, however, such exceptions do not occur, as can be shown (no. 34).

One further point must be indicated here. If the \(3e\) coordinates of the vertices of a polyhedron are regarded as the coordinates of a point in the \(3e\)-dimensional space \(R_{3e}\), then the equations expressing the incidence conditions define an algebraic manifold in \(R_{3e}\). In general, however, this manifold is not irreducible, \NFolio{16}{35}but decomposes into components of different dimensions. To eliminate the unusable components, one may distinguish \emph{proper} and \emph{improper} solutions. A proper solution is one yielding \(e\) points that are not only distinct from one another but are distributed among \(f\) planes uniquely determined by them in such a way that each of these planes actually contains only the points that it is prescribed to contain. The \emph{algebraic polyhedron manifold} then consists of all proper solutions and those improper solutions that arise as limiting cases of proper ones. --- For example, according to Legendre's calculation there are \(\infty^{18}\) hexahedra of the type of the cube; this calculation still applies when polyhedra whose faces pass through one another are admitted, provided the observation just made is taken into account. But if every system of 8 points satisfying the prescribed incidence conditions were admitted, then every system of 8 points in a plane would also be admissible. Yet there are even \(\infty^{19}\) such \emph{apparently special} solutions.

Legendre further requires that the determining data be chosen so that the polyhedron is uniquely determined, without of course explaining how this is to be done. The conjecture that a \emph{general linear construction} is possible for the polyhedra of a given type appears repeatedly in the literature; for the \emph{convexly realizable types} it also proves correct. If this problem too is conceived analytically, it amounts to proving \emph{that the polyhedron manifold is rational}, so that the coordinates of the elements can be represented as rational functions of \(k+6\) parameters (see no. 34, p. 81).

\textbf{15. Cauchy's theorem on convex polyhedra. Flexible polyhedra.} In Euclid's Elements, two (isomorphically corresponding) polyhedra are defined as \emph{congruent} when their corresponding faces are congruent.\Fn{61a}{An addition of the original text has evidently been omitted here.} This definition was already rejected by A. M. Legendre. The question then arose whether the statement ``Two polyhedra are congruent if their corresponding faces are congruent'', with congruence interpreted appropriately (III A B 1 (F. Enriques), no. 5), might hold as a \emph{theorem}. As Legendre observed, however, it is easy to prove that this is not the case without qualification. For example, place on a face \(\alpha\) of a cube \(\mathfrak W\) a regular pyramid \(\mathfrak P\) whose height is less than the edge of the cube, \NFolio{16}{36}and denote by \(\mathfrak P'\) its reflection in \(\alpha\). The surfaces of the polyhedral solids \(\mathfrak W+\mathfrak P\) and \(\mathfrak W-\mathfrak P'\) are then congruent face by face, without the solids themselves being congruent. Legendre nevertheless conjectured that the theorem might be true for convex polyhedra; at his suggestion A. Cauchy supplied the proof by comparing the dihedral angles at corresponding edges of two isomorphic convex polyhedra \(\mathfrak P,\mathfrak P'\), which, in an indirect proof, he assumes to be \emph{incongruent in space} but \emph{congruent face by face}. Give an edge of \(\mathfrak P\) the sign \(+\) or \(-\) according as its dihedral angle is greater or less than the corresponding angle of \(\mathfrak P'\), leaving the edge unmarked when the angles are equal. Investigations of the changes possible in the dihedral angles of a convex solid angle with fixed sides then yield the following condition: unless all edges issuing from a vertex of \(\mathfrak P\) remain unmarked --- and because \(\mathfrak P\) and \(\mathfrak P'\) are incongruent this exceptional case cannot occur at every vertex --- they must, when considered in cyclic order, exhibit at least 4 changes of sign. The remainder of the proof is purely topological: it is shown that a signature satisfying these conditions is incompatible with the Eulerian relations (3) through (5).\footnote{A. Cauchy, J. éc. polyt. 16 (1812), II. Mém. The conclusion of the proof is not fully carried out by Cauchy, but the missing part is readily supplied. This topological investigation coincides, translated into its \emph{dual}, with the last part of the proof of L. Lindelöf's theorem discussed in no. 16.}

It follows readily from Cauchy's proof \emph{that an infinitesimal flexing of a convex polyhedron is likewise impossible}. More recently M. Dehn\footnote{Math. Ann. 77 (1916), pp. 466--473.} proved this by a quite different method. As is readily seen, in this question one may restrict attention to \emph{trigonal polyhedra}. Here the relations between \(e,f,k\) are
\[ f=2e-4,\qquad k=3e-6. \]
If the vertices of one triangle are held fixed, the remaining \(e-3\) vertices, with their \(3e-9\) coordinates, are subject to just as many conditions through the \(k-3=3e-9\) rigid edges joining them to one another and to the fixed vertices. The mobility of the system therefore depends on the behavior of a \emph{functional determinant} of degree \((3e-9)\). On the basis of auxiliary topological considerations, Dehn shows that for a \emph{convex} polyhedron \NFolio{16}{37}this determinant cannot vanish, whence the immobility of the vertices follows.\footnote{The conjecture that Cauchy's theorem holds generally for convex bodies, that is, that two such bodies must be congruent if their surfaces can be put into one-to-one, continuous correspondence preserving the length element, has recently been confirmed in full by H. Weyl, Zürich. Vierteljahrsschr. d. Nat. Ges. 61 (1916), pp. 40--72. For the sphere the proof was given by D. Hilbert, Amer. Math. Soc. Trans. 2 (1901), p. 87. On the proof of the impossibility of infinitesimal flexing, see III D 6a (A. Voss), no. 19. The general proof of this was first supplied by W. Blaschke, Gött. Nachr. 1912.}

Once Cauchy's theorem had in particular proved the \emph{impossibility of a finite deformation} of convex polyhedra with rigid individual faces, it was natural to ask \emph{whether flexible polyhedra} (in this sense) \emph{occur among the nonconvex ones}. R. Bricard\footnote{Liouville Journ. (5) 3 (1897), pp. 113--148.} showed that they do. In this connection a paper by L. Poinsot on Eulerian trigonal polyhedra may also be mentioned. If such a polyhedron \(\mathfrak P\) has three vertices \(A,B,C\) joined by edges, without the triangle \(ABC\) belonging to the surface, then \(\mathfrak P\) can be divided into two polyhedra \(\mathfrak P_1,\mathfrak P_2\) with common face \(ABC\), and is therefore called \emph{reducible}.\footnote{Note sur la théorie des polyèdres, Paris C. R. 56 (1858), pp. 65--79. Poinsot determines the numbers of \emph{irreducible} types for \(e=4,5,6,7,8,9,10\) and finds \(1,0,1,1,2,4,8\). The last number must be corrected to 10; the error rests on Poinsot's failure to distinguish three polyhedra that agree in the numbers \(e_i\) (no. 9).} If \(\mathfrak P_1,\mathfrak P_2\) are rigid, then so is \(\mathfrak P\). The question of the existence of \emph{flexible} (Eulerian) polyhedra can therefore be reduced to the investigation of \emph{irreducible trigonal polyhedra}. Among these, however, next to the tetrahedron, the type represented by the \emph{regular octahedron} has the smallest number of elements. Bricard investigated this type completely\footnote{Thus Eulerian, hence \emph{two-sided}, polyhedra are concerned; the contrary remark in III D 6a (A. Voss), note 187, must therefore be corrected. Further literature: A. Mannheim, Liouville Journ. (5) 3 (1897), p. 149; G. T. Bennett treats \emph{infinitesimal} deformability in particular, London Math. Soc. Proc. (2) 10 (1911), pp. 309--343.} and proved that it has three different kinds of flexible polyhedra. Three arbitrary points and their reflections in an arbitrary line form the pairs of opposite vertices of the octahedron of the first kind. In the second kind, the vertices of two pairs are situated symmetrically with respect to a plane containing the third pair. In \NFolio{16}{38}both cases deformability is easy to recognize; it is more difficult for octahedra of the third kind, distinguished by the fact that at each vertex two pairs of opposite angles are respectively equal or supplementary. All octahedra of this kind are \emph{extraordinary}. Whether this is a property of all flexible closed polyhedra remains undecided.

\textbf{16. The isoperimetric problems.} Investigations of \emph{maxima and minima for polygons and polyhedra}, especially of \emph{isoperimetric problems}, are already found among the Greek mathematicians. In modern times the most significant advances were made by S. A. J. Lhuilier and, after him, by J. Steiner. In his extensive work \emph{De relatione mutua capacitatis et terminorum figurarum, geometrice considerata: seu de maximis et minimis} (Varsaviae 1782), Lhuilier gives a historical introduction in which the earlier literature from the most ancient period onward is discussed critically.\footnote{Steiner repeatedly refers to this work. Nevertheless, it has probably not often been read since the appearance of Steiner's writings. In recent works, so far as I can see, all of Lhuilier's achievements are attributed to Steiner.} Pappus proved \emph{that among all polygons of given perimeter and given number of sides, the regular polygon has the greatest area}, and that the area of the regular polygon increases with the number of sides.\footnote{The simple observation that the second theorem follows from the first, since the regular \(n\)-gon, on dividing one side, can also be regarded as an irregular \((n+1)\)-gon, occurs, remarkably, only in Steiner. Even Lhuilier gives a separate proof.} It was further concluded from this that among all figures of given perimeter the circle has the greatest area. Later it was recognized (Lhuilier cites Moula) that among all \(n\)-gons with given sides, the one inscribed in a circle has the greatest area (\emph{the theorem of the cyclic \(n\)-gon}). Lhuilier gives simple proofs of all these theorems, although, as in all earlier work and even in Steiner's, the \emph{existence of the maximum} is assumed. Since, however, the figures concerned depend \emph{continuously} on \emph{finitely many} parameters, this gap is easy to fill. Lhuilier's method is synthetic. Its starting point is the two lemmas that, among all triangles for which one side and the sum of the other two are given, the isosceles triangle with the given side as base has greatest area, and that among all triangles with two given sides, the one in which these sides enclose a right angle has greatest area. From the second lemma it is inferred: \emph{Among all \(n\)-gons with \(n-1\) given sides, the greatest is that in which\NFolio{16}{39} the side not given is a diameter of a circle circumscribed about the \(n\)-gon}, by showing that every other \(n\)-gon admits an enlargement. The theorem of the cyclic \(n\)-gon follows,\footnote{According to Lhuilier, the method of proof is due to Th. Simpson.} and finally, by means of the first lemma, the theorem of the regular \(n\)-gon.

Quite peculiar to Lhuilier is the \emph{theorem of the tangential \(n\)-gon: Among all convex \(n\)-gons with given angles, the one circumscribed about a circle has the property of possessing the greatest area for a given perimeter, or respectively the least perimeter for a given area.} Lhuilier proves it by calculation using complete induction (loc. cit., p. 274).

J. Steiner\footnote{J. f. Math. 24 (1842) \(=\) Werke 2, pp. 177--308.} completes Lhuilier's methods in such a way that they remain valid also for \emph{spherical} figures.\footnote{Under hyperbolic metric determination one can proceed quite similarly.} This is accomplished by first proving the two \emph{lemmas} also for spherical triangles, the second now taking the following form: \emph{Among all triangles with two given sides, the greatest is that whose circumcircle has the third side as a diameter.} For the \emph{theorem of the tangential \(n\)-gon}, Steiner gives a geometric proof. In the case of a \emph{spherical} \(n\)-gon, the area is already determined by the angles, and the theorem states \emph{that the perimeter of the tangential \(n\)-gon is a minimum}. A prerequisite for the validity of the spherical theorems is always that the given data be chosen so that the figure whose extremal property is asserted can lie within a \emph{hemisphere}. Steiner also gave a number of further methods with the same aim, one of which, like the method discussed, applies to spherical figures as well.

The treatment of \emph{isoperimetric problems for polyhedra} presents great difficulties and has so far advanced little beyond its beginnings. Lhuilier and Steiner confine themselves to investigations of \emph{prisms, pyramids}, and \emph{bipyramids}. A \emph{regular prism} is here to mean a right prism with regular base; a \emph{regular pyramid}, one with regular base and apex vertically above the center of the base; and a \emph{regular bipyramid}, one composed of two congruent regular pyramids with common base. \emph{Among all \(n\)-sided prisms of given surface area, the regular one circumscribed about a sphere has the greatest volume}; or equivalently, the one whose base area is one sixth of the surface area. \NFolio{16}{40}The theorem is easily reduced to the plane problems and occurs first (according to Lhuilier) in Tommasinus, but was first rigorously proved by Lhuilier. The investigation of pyramids and bipyramids is more difficult. Here too, those of greatest volume for a given number of faces and surface area are found among the regular ones. But since a sphere can be inscribed in every regular pyramid or bipyramid, a further distinguishing feature is required. It consists either in the ratio of the radius of the circle inscribed in the base polygon to the height of the solid or of the lateral face having a certain value that is independent of the number of faces (Lhuilier); or in the ratio of the base to the entire surface having a certain value, namely \(1:4\) for the pyramid and \(1:2\sqrt{3}\) for the bipyramid (Steiner); or finally in the fact \emph{that the inscribed sphere touches the faces at their centroids} (Steiner).

Lhuilier is also responsible for the first approach to a proof of the theorem \emph{that, among all solids of given surface area, the sphere has the greatest volume}. His procedure was simplified by Steiner. The basis is a theorem concerning pentahedra having three parallel edges of given length that are movable along their respective lines. The volume of such a pentahedron is constant; its boundary consists of 3 trapezoids of constant area and 2 triangles. The sum of these triangles, and hence the total surface area, is a minimum when the solid has a \emph{plane of symmetry} perpendicular to the parallel edges. This yields a procedure for transforming a given solid \(\mathfrak K\), while retaining its volume, into another \(\mathfrak K'\) having a plane of symmetry of prescribed direction and, if it is not congruent to \(\mathfrak K\), a smaller surface area. A solid that admits no reduction of surface area for prescribed volume must therefore have planes of symmetry of every direction, and hence must be a sphere. From this the extremal property of the sphere is concluded.\footnote{In this form the proof is due to Steiner. Lhuilier's proof is not quite so transparent, but does not differ in principle. How the missing proof of the existence of the maximum can be supplied by the more recent methods of D. Hilbert has lately been shown by W. Blaschke, Kreis und Kugel, Jahresber. d. D. Math.-Ver. 24 (1915), pp. 195--207. Analogous investigations of the circle were given by C. Carathéodory and E. Study, Math. Ann. 68 (1910), pp. 133--140. As early as 1882, however, F. Edler proved by elementary geometry that the regular \(2^n\)-gon is larger than every \(n\)-gon of the same perimeter, from which the extremal property of the circle follows immediately, Gött. Nachr. (1882), pp. 73--80. Other supplements to Steiner's work are given by R. Sturm in his book Maxima und Minima in der elementaren Geometrie, Leipzig 1910. See also the references in W. Blaschke, loc. cit.}

\NFolio{16}{41}Steiner simplified Lhuilier's investigations of pyramids and bipyramids at individual points and replaced various minor calculations by geometric considerations. He also used the \emph{symmetrization procedure} described above for a very substantial extension, namely to show that the maximal bipyramid possesses the maximum property not only among all bipyramids (with the same number of faces), but also \emph{among all isomorphic polyhedra}. This proves, for example, \emph{that the regular octahedron has the greatest volume among all isomorphic polyhedra of equal surface area}. The investigations of pyramids require no such extension, since every polyhedron isomorphic to a pyramid is itself a pyramid. The situation is different for prisms. Here Steiner reaches no result, but only formulates the problem: to show that the regular \(n\)-sided prism circumscribed about a sphere has the greatest volume among all isoperimetric polyhedra of the same type, and in particular to prove this for \(n=3\) and \(n=4\) (the cube). It can be shown, however, that Steiner's conjecture is \emph{false} for \(n\geq 8\); \emph{for \(n=3\) it is true}; what happens for \(n=4,5,6,7\) remains undecided.

The question of those figures of a given system in the plane which, for a given perimeter \(U\), have the greatest area \(F\), or for a given area have the greatest\Sic{16-15} perimeter, can be formulated as follows: determine the figures for which the expression \(\frac{F}{U^2}\) is a maximum. This expression does not change when the figure is replaced by a similar one. Its spatial analogue is \(\frac{V^2}{F^3}\), where \(V\) denotes the volume and \(F\) the surface area. For polygons circumscribed about a fixed circle, and respectively polyhedra circumscribed about a fixed sphere, the area is proportional to the perimeter and the volume to the surface area; it follows that for these figures \(\frac{F}{U^2}\), respectively \(\frac{V^2}{F^3}\), increases as the area or volume decreases. Consequently, for the circle and the sphere themselves these expressions are greater than for any figure circumscribed about a circle or sphere (Lhuilier). In the plane, the theorem of the tangential \(n\)-gon then serves to prove the extremal property of the circle completely.

\NFolio{16}{42}To obtain the same result for the sphere, this theorem must be transferred to space, where it states \emph{that among all \(f\)-hedra with prescribed normal directions, the one circumscribed about a sphere attains the maximum of \(\frac{V^2}{F^3}\)}. Apparently Lhuilier had already attempted to prove this theorem for the purpose just mentioned. The proof was achieved only by L. Lindelöf,\footnote{Petersburg Bullet. de l'ac. imp. d. sc. 14 (1870), p. 257 ff.; Math. Ann.\Sic{16-16}} who, however, being unfamiliar with Lhuilier's work, did not make the application to the sphere. Lindelöf represents \(V\) and \(F\) as functions of the perpendiculars \(r_i\) dropped from an interior point to the faces \(F_i\) \((i=1,\ldots,f)\), and obtains for the differentials \(dV\) and \(dF\) the expressions
\[ \begin{aligned} dV&=\sum F_i\,dr_i,\\ dF&=\sum c_{ij}\operatorname{ctg}\frac{\alpha_{ij}}2\,(dr_i+dr_j), \end{aligned} \]
where the last sum extends over all edges \(c_{ij}\), and \(\alpha_{ij}\) denotes the dihedral angle at the edge \(c_{ij}\) (\(c_{ij},r_i\) give respectively the length of the edge and the perpendicular, while \(F_i\) gives the area of the face). From this one obtains for \(V\) and \(F\) the equations
\[ 3V=\sum F_i r_i, \]
\[ 2F=\sum c_{ij}\operatorname{ctg}\frac{\alpha_{ij}}2\,(r_i+r_j). \]
According to the theory of relative maxima and minima, \(dV\) must vanish together with \(dF\). Hence
\[ 2F_i=R\sum_j c_{ij}\operatorname{ctg}\frac{\alpha_{ij}}2\qquad(i=1,\ldots,f), \]
where the sum extends over all edges of the face \(F_i\), and \(R=\frac{3V}{F}\). A transformation of the conditions obtained for each individual face leads to the equation
\[ \sum_j\left(\frac1{\varrho_{ij}}-\frac1R\right)h_{ij}=0, \]
where \(\varrho_{ij}\) denotes the radius of a sphere touching on the inner side the face \(F_i\) and those three adjacent faces that have in common with \(F_i\) either the edge \(c_{ij}\) or one of its vertices, while \(h_{ij}\) denotes the distance of an arbitrary point of the plane \(F_i\) from its edges \(c_{ij}\). To complete the proof, it remains to show that all \(\varrho_{ij}\) equal \(R\). Lindelöf proves this by deriving from the contrary assumption a contradiction with relations (3), (4), and (5).

\NFolio{16}{43}Lindelöf further shows \emph{that if a convex \(f\)-hedron is to have maximal volume among all polyhedra with the same number of faces and the same surface area, it must necessarily be circumscribed about a sphere in such a way that the points of contact coincide with the centroids of the faces.} --- This proof has been misunderstood. Thus E. Heß believes it necessary to add that the comparison concerns polyhedra of the same type.\footnote{Marburger Ber. 1880, pp. 55--58.} This is not so.\footnote{The stated condition must, however, also be satisfied when the polyhedron has \emph{only trihedral} vertices and is required to have maximal volume merely among all polyhedra of the same type and surface area.} Above all it must be observed that the stated condition is only necessary, but not sufficient, for the extremal property. In particular, Lindelöf's theorem therefore by no means implies that the regular polyhedra have the greatest volume among all polyhedra of the same type and surface area. This has so far been established only for the tetrahedron and octahedron.

\textbf{16*. Applications to the theory of plane frameworks.} The important role played by polar-\Example{69}reciprocal polyhedra in the theory of plane frameworks is explained in detail in IV 5 (Henneberg). Since that article was completed, however, various related questions concerning \emph{polyhedra of higher genus} and \emph{one-sided polyhedra} have been discussed, especially by F. Klein.\Fn{76a}{F. Klein and K. Wieghardt, Arch. Math. Phys. (3) 8 (1905), p. 95; F. Klein, Math. Ann. 67 (1909), p. 433; F. Pfeiffer, Zeitschr. Math. Phys. 58 (1910), p. 262.} These will be discussed here.

At the joints of a plane framework let forces acting in its plane be applied and form a system in equilibrium. The problem is to determine the stresses occurring in the individual bars in the state of equilibrium. At first let the framework be arbitrary, statically determinate or indeterminate, so that the problem may have infinitely many solutions or no solution. If solutions exist, their determination can be reduced to determining the ``\emph{self-stresses}'' in an \emph{extended} framework obtained by constructing a funicular polygon for the system of external forces and adding to the framework, as new bars, the sides of this polygon and the portions of the lines of action extending between its vertices and the joints of the framework. One may therefore restrict attention from the outset to the problem of self-stresses, that is, ask for the stresses \NFolio{16}{44}possible when no external forces are present. Here there is at least the trivial solution in which all stresses vanish; and in general all possible systems of stress can be composed linearly and homogeneously from a certain number of independent ones (IV 5 (Henneberg), no. 31).

Now make the following assumption: \emph{The framework can be resolved into a system of polygons in such a way that every bar is a side of two polygons.} If a plane sheet is imagined stretched into each of these polygons, one obtains a (degenerate) polyhedron \(P\), all of whose faces lie in the same plane. Further, let \(P\) be \emph{connected} in the sense that, starting from a face \(\alpha_0\), every other face can be reached along a ``path'' \(\alpha_0,\alpha_1,\alpha_2,\ldots\) in which each face is adjacent to the next. Likewise, the faces belonging to a vertex shall always form only a single cycle. For the construction of \Example{48}force diagrams, fix once and for all a null system whose axis is perpendicular to the plane of the framework. If this plane is taken as the \(xy\)-plane of an orthogonal \(xyz\)-coordinate system, the simplest choice is the null system assigning to each plane \(z=ax+by+c\) the point \(x=b,\ y=-a,\ z=c\) as its pole. --- We further agree that if \(\varepsilon,\varepsilon'\) are two arbitrary planes, neither perpendicular to the \(xy\)-plane nor parallel to one another, then \((\varepsilon,\varepsilon')\) denotes the force whose line of action is the projection of their line of intersection onto the \(xy\)-plane, while its magnitude and direction are given by the projection of the segment leading from the pole of \(\varepsilon\) to the pole of \(\varepsilon'\). To designate an arbitrary force acting in the \(xy\)-plane in this way, \(\varepsilon\) may still be chosen arbitrarily, whereupon \(\varepsilon'\) is uniquely determined.

At first let the polyhedron \(P\) be \emph{two-sided} and orient it by fixing a sense of traversal. Of the two faces \(\alpha,\beta\) belonging to an edge \(AB\), one --- say \(\alpha\) --- then immediately precedes the other in the cycle of faces belonging to the vertex \(A\). Given a definite self-stress, let \(\overline{\alpha\beta}\) denote the stress prevailing in the edge \(AB\), more precisely the force applied at \(A\). (To simplify notation, it is assumed here that every edge is determined by specifying its two faces, so that these faces do not have a second edge in common.) Thus \(\overline{\alpha\beta}\) and \(\overline{\beta\alpha}\), like \((\varepsilon\varepsilon')\) and \((\varepsilon'\varepsilon)\) above, denote opposite forces. Once the plane \(\varepsilon_0\) in space is chosen arbitrarily, a path \(\alpha_0,\alpha_1,\ldots,\alpha_n\) on \(P\) corresponds uniquely to a sequence of planes \(\varepsilon_0,\varepsilon_1,\ldots,\varepsilon_n\), if it is required\NFolio{16}{45} that \((\varepsilon_i\varepsilon_{i+1})\) always represent the same force as \(\overline{\alpha_i\alpha_{i+1}}\). A \emph{closed} path \(\alpha_0,\alpha_1,\ldots,\alpha_n=\alpha_0\), however, corresponds to a \emph{closed} sequence of planes \((\varepsilon_n=\varepsilon_0)\) if and only if the \(n\) forces \(\overline{\alpha_i\alpha_{i+1}}\) cancel one another. This is certainly the case when \(\alpha_0,\alpha_1,\ldots,\alpha_n=\alpha_0\) form the cycle of faces belonging to a vertex \(A\). The corresponding planes \(\varepsilon\) then form an \(n\)-hedral angle whose vertex lies vertically above \(A\). If every closed path on \(P\) corresponds to a system of forces in equilibrium, then, after \(\varepsilon_0\) has been chosen, one obtains a one-to-one correspondence between all the faces of \(P\) and an equal number of planes \(\varepsilon\) in space. These form a polyhedron \emph{isomorphic} to \(P\), having \(P\) as its projection. Conversely, every such polyhedron belongs to a definite self-stress of the framework (where, corresponding to the arbitrary choice of \(\varepsilon_0\), \(\infty^3\) polyhedra correspond to the same stress); the associated force diagram is obtained by projecting onto the plane of the framework the polyhedron reciprocal to it with respect to the null system.

The special assumption just made, that the forces corresponding to every arbitrary closed path on \(P\) cancel one another, is satisfied by every self-stress when \(P\) has genus 0. If \(P\) has higher genus, however, other self-stresses may also occur. Given one of these, the plane \(\varepsilon\) assigned to a face \(\alpha\) of \(P\) by the procedure described above depends on the path by which one passes from \(\alpha_0\) to \(\alpha\). If all paths are considered, the planes \(\varepsilon\) form, instead of a closed polyhedron, an \emph{infinite polyhedral complex}. Here too, however, the projection of the complex gives the polyhedron \(P\), and the projection of the reciprocal complex represents an associated force diagram. But in general\Fn{76b}{In special cases a finite closed force diagram is obtained here too, namely when every closed path on \(P\) corresponds to a force system that is in equilibrium or equivalent to a couple.} the force diagram too will be a net, in which every bar stress is recorded infinitely often, recurring periodically. Correspondingly, the net admits certain translations into itself, while the corresponding periodicity of the spatial complex is expressed in certain affine relations.

If the polyhedron \(P\) is \emph{one-sided}, this method at first fails. It is true that, if a polyhedron isomorphic to \(P\) and projecting onto \(P\) is reciprocated \NFolio{16}{46}and projected, one again obtains a diagram reciprocal to the framework; but this no longer represents the force diagram of a self-stress. This case can nevertheless be reduced to the former one by constructing, in the manner described in no. 12, a polyhedron \(P'\) that covers \(P\) everywhere on both sides. The edge complex of \(P'\) then represents a new framework doubly covering the original. Since \(P'\) is two-sided, its stress system can be treated by the former method. Every self-stress of the new framework obtained in this way yields one of the original framework by assigning to each bar the sum of the two stresses prevailing in the two bars of the new framework lying over it. It can be shown that all self-stresses of the original framework are obtained in this way.

The solutions become especially transparent when the polyhedron \(P\) has characteristic 1 (no. 11), as in the example developed in detail by Klein, loc. cit. For then the polyhedron \(P'\) has genus 0. It is therefore necessary only to determine the polyhedra isomorphic to \(P'\) and projecting onto \(P'\) (or \(P\)); the polyhedra reciprocal to them, when projected, give the force diagrams of all self-stresses belonging to the double framework. Among these polyhedra isomorphic to \(P'\) there are some that themselves represent the double surface of a one-sided polyhedron (isomorphic to \(P\)), and therefore have vertices, faces, and edges coinciding in pairs. They all yield only the zero self-stress for the original framework, and with their aid one can readily derive from one another all polyhedra isomorphic to \(P\) that lead to one and the same solution of the stress problem. These investigations also yield the interesting theorem: \emph{If \(P\) is a one-sided polyhedron, then polyhedra isomorphic to the double surface of \(P\) can always be constructed that are symmetric with respect to a plane and whose projection onto the plane of symmetry coincides with the projection of \(P\).}

One circumstance must still be emphasized concerning the method of determining stresses explained here. In this method the framework, which geometrically considered is at first merely a complex of segments, is developed into a polyhedron by inserting plane sheets. In the simpler cases, namely when bars do not cross, this procedure arises quite naturally. The task of inserting faces will then naturally be made precise by requiring that one of the sheets fill the outline polygon and that all the others \NFolio{16}{47}cover the same region simply and without gaps. In the more complicated cases, however, there is no such definite prescription, and the entire procedure therefore appears artificial. In fact, the connection between framework and polyhedron is not so close that concepts such as genus and one- or two-sidedness could be transferred to the framework itself. For the sheets to be inserted can generally be chosen in very different ways, and among the polyhedra arising in this way from the same framework one frequently finds both polyhedra of different genera and one-sided as well as two-sided polyhedra. In this connection recall only the one-sided heptahedron mentioned in no. 12, which has its vertices and edges in common with a regular octahedron, and the star-cornered dodecahedron (no. 43) of genus 4, which has the same vertices and edges as a regular icosahedron.

\section*{III. Morphology of Polyhedra.}

\textbf{17. Schematic representations of polyhedron \Example{77}types.} The \emph{problem of enumerating the different types}, especially those of \emph{convex} polyhedra, posed by Euler, is not taken up again until the middle of the last century, by Kirkman, Cayley, Möbius, and Catalan. The first concern is to specify a polyhedron type unambiguously through the manner of its \emph{notation}. Since attempts to characterize the type merely by numerical data such as \(e,f,k,e_i,k_i\) (no. 9) appeared hopeless, other methods had to be sought. The most usual form of representation is by \emph{face} or \emph{vertex expressions}, found in Kirkman, Cayley, and Möbius.\footnote{Th. P. Kirkman, Manchester mem. (2) 12 (London 1855), pp. 47--70; A. Cayley, ibid. (3) 1 (1862), pp. 248--256; A. F. Möbius, Leipz. Ber. 17 (1865) \(=\) Werke 2, pp. 478 and 500.} Let the (closed) polyhedron \(\mathfrak P\) have vertices \(A_1,\ldots,A_e\) and faces \(\alpha_1,\ldots,\alpha_f\). The vertices lying in the face \(\alpha_i\) are cyclically ordered into a polygon. Writing down the \(f\) polygons in the usual manner fixes the type. For every polyhedron isomorphic to \(\mathfrak P\), and only such a polyhedron,\footnote{Here and below it is assumed that every edge is uniquely determined both by its two vertices and by its two faces. The first condition is always satisfied for straight-edged plane-faced polyhedra in Euclidean space if coincident edges are not admitted. Otherwise exceptions may occur. --- For more precise details on the determination of the type by face or vertex expressions, see no. 32.} \NFolio{16}{48}admits the same notation. Given the schemes of two polyhedra, one can test whether one can be transformed into the other by a permutation of the letters, and hence whether the polyhedra are isomorphic. Frequently the scheme is written in the form of \emph{symbolic equations}. Thus the equations
\[\left\{ \begin{aligned} \alpha_1&=A_1A_2A_3A_4, & \alpha_2&=A_5A_6A_7A_8\\ \alpha_3&=A_1A_4A_6A_5, & \alpha_4&=A_2A_8A_7A_3\\ \alpha_5&=A_3A_7A_6A_4, & \alpha_6&=A_1A_5A_8A_2 \end{aligned} \right. \tag{18}\]
represent the type of the cube. The first equation says that the vertices lying in \(\alpha_1\) form the polygon \(A_1A_2A_3A_4\). The representation \emph{reciprocal} to this, giving in cyclic order the faces belonging to each vertex, is for the same hexahedron
\[\left\{ \begin{alignedat}{4} A_1&=\alpha_1\alpha_3\alpha_6,\quad& A_2&=\alpha_1\alpha_6\alpha_4,\quad& A_3&=\alpha_1\alpha_4\alpha_5,\quad& A_4&=\alpha_1\alpha_5\alpha_3,\\ A_5&=\alpha_3\alpha_2\alpha_6,& A_6&=\alpha_2\alpha_3\alpha_5,& A_7&=\alpha_2\alpha_5\alpha_4,& A_8&=\alpha_2\alpha_4\alpha_6. \end{alignedat} \right. \tag{19}\]
If the polyhedron is two-sided, it is advisable, as has been done here, to observe the \emph{edge law} when writing down the vertex or face cycles. A third form, the representation by \emph{edge expressions} given by Cayley, is here
\[\left\{ \begin{alignedat}{3} A_1A_2&=\alpha_1\alpha_6,\quad& A_1A_4&=\alpha_1\alpha_3,\quad& A_1A_5&=\alpha_3\alpha_6,\\ A_2A_3&=\alpha_1\alpha_4,& A_2A_8&=\alpha_4\alpha_6,& A_3A_4&=\alpha_1\alpha_5,\\ A_3A_7&=\alpha_4\alpha_5,& A_4A_6&=\alpha_3\alpha_5,& A_5A_6&=\alpha_2\alpha_3,\\ A_5A_8&=\alpha_2\alpha_6,& A_6A_7&=\alpha_2\alpha_5,& A_7A_8&=\alpha_2\alpha_4, \end{alignedat} \right. \tag{20}\]
that is, the \emph{joining edge} \(A_1A_2\) is identical with the \emph{intersection edge} of \(\alpha_1\) and \(\alpha_6\), and so on. Given any one of the three schemes, the other two can be derived from it.

Another method, which we shall call \emph{representation by a rectangular scheme}, is the following (Kirkman,\footnote{London Proceed. (1856), pp. 413--418.} Catalan\footnote{J. éc. polyt. 24 (1865), pp. 11 f.}): let \((c_{ij})\) be a \emph{rectangular matrix of ones and zeros}, whose \emph{rows} and \emph{columns} correspond to the \emph{faces} and \emph{vertices} of the polyhedron. \(c_{ij}=1\) means that \(\alpha_i\) and \(A_j\) are \emph{incident} (\(A_j\) lies on \(\alpha_i\)); \(c_{ij}=0\), that \(\alpha_i\) and \(A_j\) are \emph{not incident}. The scheme of our hexahedron is
\[\left\{ \begin{array}{cccccccc} 1&1&1&1&0&0&0&0\\ 0&0&0&0&1&1&1&1\\ 1&0&0&1&1&1&0&0\\ 0&1&1&0&0&0&1&1\\ 0&0&1&1&0&1&1&0\\ 1&1&0&0&1&0&0&1. \end{array} \right. \tag{21}\]

\NFolio{16}{49}Each row gives the vertices lying in a face, but in general not in their cyclic order. In many cases, however, this order can be reconstructed. Only then is the scheme useful for designating the type. For example, if attention is restricted to convex polyhedra, the other schemes can be recovered from the last one. For then every square submatrix of order two consisting entirely of ones corresponds to an edge (as, for example, in (21), \(\begin{smallmatrix}c_{34}&c_{36}\\c_{54}&c_{56}\end{smallmatrix}\) corresponds to the edge \(\alpha_3\alpha_5=A_4A_6\)); thus scheme (20), and hence the other two, can first be constructed. The rectangular scheme is determined up to the order of its rows and columns. Interchanging rows and columns gives the \emph{reciprocal type}.

If the polyhedron contains an edge polygon passing through every vertex exactly once, and if the vertices \(A_1,A_2,\ldots\) are ordered as they follow one another in this polygon, then, as Kirkman observes, each row of the rectangular scheme also gives the vertices of the corresponding face polygon in cyclic order. This observation is of incidental importance, since such an edge polygon does not always exist (even for convex polyhedra); but the establishment of this very fact is all the more valuable, if only because it puts an end to many futile attempts to prove the contrary. Thus, for example, the vertices cannot all be traversed without repetition in a closed edge path when, as in the convex 10-hedron shown in the figure, the total number of vertices is odd but the number in every individual face is even. (Kirkman, loc. cit., p. 417.)

\begin{center} \Fig{16-3} \end{center}

\textbf{18. Constructive derivation of convex \((f+1)\)-hedra from \(f\)-hedra.} To obtain all the different types of convex polyhedra, Kirkman, Cayley, and Möbius employ methods that may be called \emph{genetic}, and that are closely related to those proofs of Euler's theorem (3) which, like Euler's own, use an inference from \(e\) to \(e+1\) or from \(f\) to \(f+1\). --- If a piece is cut from a convex \(f\)-hedron \(\mathfrak P_f\) by a plane \(\alpha\), but in such a way that none of its faces disappears completely, an \((f+1)\)-hedron \(\mathfrak P_{f+1}\) remains. Conversely, suppose a convex \((f+1)\)-hedron \(\mathfrak P_{f+1}\) is given and \(\alpha\) is one of its bounding planes. In Euclidean space, \NFolio{16}{50}\(\mathfrak P_{f+1}\) cannot always be produced from an \(f\)-hedron by a cut with the plane \(\alpha\), because after the plane \(\alpha\) is omitted, the remaining planes need not enclose a finite region containing \(\mathfrak P_{f+1}\) (see no. 39). But unless \(\mathfrak P_{f+1}\) is a pyramid and \(\alpha\) its base plane, among the polyhedra \emph{collinear} with \(\mathfrak P_{f+1}\), and hence also \emph{isomorphic} to it, there are always some that arise by a cut with the corresponding plane \(\alpha'\) from an \(f\)-hedron. Thus \emph{every \((f+1)\)-faced type can be derived from certain \(f\)-faced types by a plane cut.} Moreover, the cutting face may be required to be a \emph{triangle, quadrilateral}, or \emph{pentagon}, since these kinds of faces cannot all be absent (no. 9).

\textbf{19. Trihedral and triangular (trigonal) polyhedra.} To these considerations, which concern \emph{arbitrary} convex polyhedra, must now be added others relating specifically to \emph{\Example{19}trihedral polyhedra}, that is, convex polyhedra at each of whose vertices 3 edges issue. For such a polyhedron any one of the numbers \(e,f,k\) determines the other two; one has
\[ e=2f-4,\qquad k=3f-6 \]
(these are the greatest values that \(e\) and \(k\) can have for given \(f\)). If, as in the constructions just discussed, the planes of the polyhedron are regarded as the \emph{primary} elements, and the edges and vertices as determined by them, then it will be regarded as a \emph{special case} when more than three planes have a common vertex. For this reason, in V. Eberhard's \emph{Morphologie der Polyeder} (Leipzig 1891), which after a few introductory remarks deals exclusively with trihedral polyhedra, these are called \emph{general}, and all others \emph{singular}. The \emph{degree of singularity} of a polyhedron is taken to be the number
\[ e_4+2e_5+3e_6+\ldots=2k-3e \]
that is, the number of independent conditions to which the \(f\) planes are subject. If the planes of a convex \(f\)-hedron are moved in space, they do not cease to form a convex \(f\)-hedron as long as the displacements are sufficiently small; but the displacements can be arranged, however small they are required to remain, so that no 4 planes pass through a point. Every arbitrary convex polyhedron can therefore be obtained as a \emph{limiting case of convex trihedral polyhedra}. A trihedral polyhedron, on the other hand, remains one under small displacements of its planes.

\NFolio{16}{51}These considerations also yield a procedure that in principle permits the derivation of all trihedral polyhedra. For if \(\mathfrak P_{f+1}\) is such a polyhedron with \(f+1\) faces, arising from an \(f\)-hedron by cutting with a plane \(\alpha\), then one may assume not only, as before, that the section is a triangle, quadrilateral, or pentagon, but also that among the 3, 4, or 5 planes of \(\mathfrak P_f\) affected by the cut, no 4 pass through a point. Otherwise a small displacement of these planes could remove the defect without changing the type of \(\mathfrak P_{f+1}\). In other words, \(\mathfrak P_f\) too may be assumed to be a trihedral polyhedron. According as the section is a triangle, quadrilateral, or pentagon, \(\alpha\) cuts from \(\mathfrak P_f\) one vertex, two adjacent vertices, or three successive vertices of a face having at least four sides.\footnote{V. Eberhard, Morphologie, §~3; Brückner, V. u. V., pp. 84--85.} The figures illustrate these processes. The type of the resulting \(\mathfrak P_{f+1}\) depends only on the choice of the vertices to be cut off and can be fixed at once, for example by writing down the face expressions, if \(\mathfrak P_f\) was specified in this way. If all types \(\mathfrak P_f\) are known, then applying the three different ``\emph{fundamental operations}'' to each in all possible ways yields all types \(\mathfrak P_{f+1}\). Naturally, each type is obtained more than once at first; the resulting schemes must therefore still be tested for isomorphism.

\begin{center} \Fig{16-4} \end{center}

If the planes of two convex \(f\)-hedra \(\mathfrak P_f,\mathfrak P'_f\), \((f>4)\), are put into arbitrary one-to-one correspondence, it is always possible to transform one continuously into the other while preserving its character as a convex \(f\)-hedron, so that, first, every plane passes into the corresponding plane; second, apart from a finite number of moments, the moving polyhedron is trihedral; \NFolio{16}{52}and third, at each of these moments it has, besides trihedral vertices, only a single four-edged vertex. Passage through this stage is called a \emph{crossing}. Only at a crossing does a \emph{change in the type} of the polyhedron occur. If at this moment \(O\) is the four-edged vertex and \(\alpha,\beta,\gamma,\delta\) are the faces through it in cyclic order, then before the crossing two opposite faces, say \(\alpha\) and \(\gamma\), have an edge \(p=(\alpha,\gamma)\) in common, while \(\beta\) and \(\delta\) are not adjacent and each contains one endpoint of the edge \(p\). After the crossing, \(\beta\) and \(\delta\) are adjacent, whereas \(\alpha\) and \(\gamma\) are no longer so. --- An edge \(p=(\alpha,\gamma)\) is called a \emph{crossing edge} if the two faces \(\beta,\delta\), each containing one endpoint of the edge \(p\), are not adjacent. For then a motion of the planes can produce a crossing in which the edge \((\alpha,\gamma)\) is removed and \((\beta,\delta)\) inserted in its place, while the remaining edge set undergoes no change. Here too the type of the \(\mathfrak P_f\) produced by the crossing is determined by the original type and the choice of crossing edge. \emph{Starting with a definite type, for example that of the \((f-2)\)-sided prism, and repeatedly applying the crossing process to it and to every newly obtained type until no new ones arise gives a second method of deriving all trihedral \(f\)-hedra.} It has the advantage that it does not presuppose the prior determination of the \((f+1)\)\Sic{16-41}-hedra.\footnote{Morphologie, p. 21 ff.; Brückner, V. u. V., pp. 81 f.}

\begin{center} \Fig{16-5} \end{center}

An edge occurring in a triangle cannot be a crossing edge. Apart from the tetrahedron, there is no trihedral polyhedron without crossing edges, and none in which adjacent triangles occur. The number of crossing edges issuing from a vertex is 1 if a triangle lies at the vertex, and otherwise 2 or 3. For \(f\geq 6\) there are polyhedra \emph{all of whose \(3f-6\) edges are crossing edges}; the \((f-2)\)-sided prism is an example. The question of the \emph{minimum number of crossing edges} for given \(f\) is closely connected with the question of the \emph{minimum number of triangles}. The latter is (for \(f>5\)) \NFolio{16}{53}\(\left[\frac{2f-4}{3}\right]\); the former is \(f-2\) when \(f\equiv 2\pmod 3\), and in all other cases is \(f-1\).\Fn{82a}{Morphologie, p. 26; Brückner, V. u. V., p. 82. The case \(f\equiv 0\pmod 3\) was first fully settled by Brückner. --- The symbol \([x]\) means the greatest integer \(\leq x\).}

For two convex polyhedra \(\mathfrak P,\mathfrak P'\) placed in isomorphic correspondence, one can distinguish \emph{proper} and \emph{improper isomorphism} according as two points traversing corresponding faces correspondingly (as viewed from outside) exhibit the same or opposite senses of traversal. For properly isomorphic trihedral polyhedra, Eberhard proved the \emph{continuity theorem}: \emph{One can be transformed into the other while continually preserving the type.} The proof proceeds by induction.\footnote{Morphologie, p. 26.}

\emph{Triangular polyhedra} can be treated analogously to \emph{trihedral polyhedra}. The \emph{fundamental constructions} by which the convex triangular polyhedra \(\mathfrak P_e\) with \(e\) vertices yield those with \(e+1\) vertices consist in removing from \(\mathfrak P_e\) one triangle, or two adjacent triangles, or three successive triangles at a vertex incident with at least four edges, and joining the 3, 4, or 5 edges of the resulting boundary by triangles to a newly introduced vertex. This vertex can be chosen so that the resulting polyhedron is again convex. Here one also has the advantage that in Euclidean space not only all \emph{types} of trigonal polyhedra, but all \emph{individual instances}, can be obtained starting from the tetrahedron; whereas, as noted (no. 18), for trihedral polyhedra this holds only in projective space. The mode of generation described here is due to Möbius (1858), who also derived the different types of trigonal polyhedra through 8 vertices.\footnote{Werke 2, pp. 522--538 (from the posthumous papers).} Cayley solved the same problem (1860),\footnote{Manchester mem. (3) 1 (1862), pp. 248--256.} while Kirkman had earlier (1855) carried out the corresponding determination of the trihedral polyhedra, likewise through \(f=8\).\footnote{Manchester mem. (2) 12 (1855), pp. 47--70.} For \(f=4\) one obtains one type (the tetrahedron); for \(f=5\), one type (that of the triangular prism); and for \(f=6\), 2 types, one of which is represented by the cube. Two distinct types for every \(f>6\) are the \((f-2)\)-sided prism and the ``normal \(f\)-hedron'',\footnote{V. Eberhard, J. f. Math. 106 (1890), p. 100.} the unique \(f\)-hedron \NFolio{16}{54}possessing two \((f-1)\)-gons. The figure shows one for \(f=9\). For the total number \(\psi(f)\) of all types of convex \(f\)-hedra with trihedral vertices one further obtains \(\psi(7)=5,\ \psi(8)=14\). M. Brückner also determined the values \(\psi(9)=50,\ \psi(10)=233\).\footnote{V. u. V. Plates II through V contain drawings of all trihedral polyhedra through \(f=10\).} These results may be regarded as secure. O. Hermes further gives \(\psi(11)=1250,\ \psi(12)=7533\).\footnote{J. f. Math. 120 (1899), p. 59.}

\begin{center} \Fig{16-6} \end{center}

\textbf{20. Determinations of number for polyhedra.} The investigations just discussed leave little doubt that, despite its tendency to grow with \(f\), the function \(\psi(f)\) has a wholly irregular course in the manner of \emph{number-theoretic functions}, so that the question repeatedly posed by J. Steiner concerning the \emph{general law of formation} of \(\psi(f)\) is scarcely answerable in this form. The question of the \emph{asymptotic behavior} of \(\psi(f)\) has apparently never been attacked. Th. P. Kirkman studied in detail the enumeration of a special class of convex trihedral polyhedra, the \emph{base-hedra}.\footnote{London Phil. Trans. (1856), pp. 399--411. The term ``base-hedron'' is due to O. Hermes, Berlin Progr. d. Köllnischen Gymn. 1894 and 1896.} These are polyhedra having among their \(f\) faces an \((f-1)\)-gon (the \emph{base face}), which is therefore adjacent to all remaining faces. At least \emph{two} of these must be triangles. Let \(a_1,\ldots,a_{f-1}\) denote their numbers of edges in the cyclic order in which the faces are grouped around the base, and suppose, say, \(a_i=3\). The base \(f\)-hedron then arises by a triangular cut from a base \((f-1)\)-hedron whose number cycle is obtained by deleting \(a_i\) and decreasing each of the two neighboring numbers \(a\) by 1. Applying this reduction process \((f-4)\) times to the cyclic sequence \(a_1,\ldots,a_{f-1}\) must finally lead to the cycle \(3,3,3\) corresponding to the tetrahedron. This gives a method for testing whether a given number cycle really corresponds to a base-hedron; it is also readily seen that it can correspond to at most one, if isomorphic polyhedra are not distinguished.

\NFolio{16}{55}The base \(f\)-hedron may exhibit certain symmetries (\emph{isomorphisms onto itself}), expressed by the number cycle \(a_1,\ldots,a_{f-1}\) remaining unchanged under certain cyclic permutations or under reversal of order. It turns out that only cyclic permutations of order two or three are possible, and this leads to a division of the base-hedra into 6 classes. The division proves useful for setting up \emph{recurrence formulas to determine the number of base \(f\)-hedra}. These formulas are very complicated, however, so that the calculation becomes laborious even for small values of \(f\). As a simple result only the following may be mentioned: the number of base \(f\)-hedra \((f>6)\) with 2 triangles is
\[ 2^{\frac{f-8}{2}}\left(2^{\frac{f-6}{2}}+1\right) \quad\text{oder}\quad 2^{\frac{f-7}{2}}\left(2^{\frac{f-7}{2}}+1\right), \]
according as \(f\) is even or odd. The problem of the base \(f\)-hedra is essentially identical with that of determining the different (allomorphic) triangulations of a convex plane \((f-1)\)-gon by diagonals.\footnote{London Phil. Trans. (1859), pp. 145--161.}

\textbf{21. The general problem of the combinatorial enumeration of the types of convex polyhedra.} In the schematic representations of a polyhedron discussed in no. 17, the polyhedron was thought of as geometrically given. It is natural to reverse the problem, that is, \emph{to start from a given scheme and seek a corresponding polyhedron}. But this of course requires first \emph{investigating the conditions a scheme must satisfy in order to be realizable by a polyhedron, especially by a convex one}. Suppose, then, that a rectangular matrix of zeros and ones is given. How does one decide whether a corresponding convex polyhedron exists? It is comparatively easy to state these conditions, since their necessity is evident; but only when they have also been proved \emph{sufficient} is one entitled to describe the \emph{problem of enumerating the different (convex) polyhedron types}, as has often been done, as a \emph{purely combinatorial} problem.\footnote{Thus, for example, Kirkman, Manchester mem. (2) 12 (1855), p. 70.} The first discussions of the conditions on a polyhedral scheme are probably found in Kirkman. Concerning the scheme of face expressions, he observes that no point (point-symbol) may occur more than once in the same expression, and that every pair of points occurring adjacently in one expression must occur adjacently in a second one as \NFolio{16}{56}well. But it does not even follow from this that the faces belonging to a vertex form a single cycle. Cayley adds that two points occurring nonadjacently in one face expression must not both occur in a second face expression.\footnote{On the Analytic Problem of the Polyhedra. Note to Kirkman's paper On autopolar Polyedra, Phil. Trans. 1857.} He believed he had recognized in this a condition valid for all polyhedra. When he later noticed that it is not satisfied for some of Poinsot's star polyhedra, he restricted his earlier statement by saying that it applies to \emph{ordinary} polyhedra.\footnote{London, Edinb. and Dublin, Phil. Magaz. 17 (1859).} But this too is false, if it is assumed --- and the context in which Cayley writes this seems to justify the assumption --- that the qualification ``ordinary'' is intended only to exclude self-intersection of the polyhedron and of its polygons.\footnote{Even restriction to Eulerian polyhedra would not suffice (cf. no. 28). For convex polyhedra the condition is satisfied.}

If attention is restricted to \emph{convex trihedral polyhedra} (or trigonal polyhedra), then the methods discussed in no. 19 provide, though very laboriously, a \emph{procedure for testing the realizability of a given scheme}, such as a rectangular matrix. If it contains \(f\) rows, all convex trihedral polyhedra with \(f\) faces can be derived (no. 19). Their schemes can then be written down and tested to see whether one agrees with the given scheme. For the much wider domain of \emph{all} convex polyhedra, however, not even \emph{such} a procedure can be extracted from the material in the literature. On closer examination, the restriction to trihedral polyhedra made in using the method of fundamental constructions to derive \((f+1)\)-hedra from \(f\)-hedra proves \emph{absolutely essential}. This must be emphasized because various methods have been proposed that are supposed to derive all convex polyhedron types. They mostly aim to reduce the general problem to the special case of trihedral polyhedra, but do not withstand closer examination. Thus O. Hermes\footnote{J. f. Math. 120 (1899), p. 305 ff.} starts from the observation that a convex polyhedron \(\mathfrak P\) with \(r\) many-edged vertices (that is, vertices with more than three edges) \(O_1,\ldots,O_r\) can be reduced to a trihedral polyhedron \(\mathfrak P'\) by cutting off \(r\) small pyramids, each having one of these vertices as apex. In \NFolio{16}{57}\(\mathfrak P'\), the many-edged \emph{vertices} have been replaced by the same number of many-sided \emph{faces} \(\omega_1,\ldots,\omega_r\). The polyhedron \(\mathfrak P\) is recovered from \(\mathfrak P'\) by extending the faces adjacent to each face \(\omega\) to their common point of intersection. To base on this a derivation of all convex polyhedra from the trihedral ones, however, it is not enough to know their types; \emph{one must in addition know whether, among the infinitely many representatives of such a type possessing the many-sided faces \(\omega_1,\ldots,\omega_r\), there are some for which the faces adjacent to each \(\omega\), when extended, pass through a point}. Hermes does not investigate this, but only gives some cases in which such representatives plainly do \emph{not} exist, while his other statements about how the neighboring faces might be brought into the desired position by rotation are \emph{incorrect}. --- M. Brückner attempts the reduction to trihedral polyhedra in another way.\footnote{V. u. V., pp. 82 f.} Generalizing a concept introduced by Eberhard, he calls an edge \(AB\) of an arbitrary convex polyhedron \(\mathfrak P\) a \emph{crossing edge} if, apart from the faces \(\alpha,\beta\) through \(AB\), no face through \(A\) has a vertex in common with a face through \(B\). It is now required \emph{to vary the polyhedron so that the crossing edge \(AB\) shrinks to a point}. By repeated application of this process, all convex polyhedra can indeed, as is readily seen, be derived from those having only trihedral vertices. The same procedure already occurs in 1857 in Th. P. Kirkman,\footnote{Phil. Trans. 1857.} who introduces the crossing edges under the designation \emph{edges convanescibles}. But neither there nor in Brückner is any attempt made to prove that the required variation of the polyhedron can always be carried out. In connection with these investigations, however, Kirkman proved a theorem that can be used as a lemma in settling the problem discussed here (see no. 31).

\textbf{22. Ordered complexes.} To settle the questions raised in the last section, it appears necessary to precede the \emph{geometric} investigations by \emph{combinatorial} ones, and to treat, instead of \emph{actual} polyhedra, \emph{schemes} on which certain \emph{conditions of a combinatorial kind}, abstracted from the consideration of actual polyhedra, are imposed, but of which nothing further is required than that they satisfy the conditions once fixed. Only after this treatment has advanced to a certain point can the geometric\NFolio{16}{58} investigation of whether and how such a scheme is \emph{geometrically realizable} begin successfully. These preliminary studies are naturally very closely related to analysis situs (in its combinatorial part); but that discipline, as ordinarily conceived, takes no account of whether its configurations are \emph{curved} or \emph{plane-faced}, whereas precisely this feature is essential here and gives rise also to \emph{special combinatorial questions}. --- First it will be necessary to introduce some simple concepts and notation.

Let \(\mathfrak C\) be a \emph{system of elements} \(\mathfrak a\). To each element \(\mathfrak a\) one of the numbers 0, 1, 2 is to be assigned and called the \emph{dimension} of the element. Elements of dimension 0, 1, 2 are also called (\emph{ideal}) \emph{points, lines}, and \emph{faces}. Points are in general denoted by capital Latin letters, lines by lowercase Latin letters, faces by lowercase Greek letters; lowercase German letters are used when the dimension is left open and uppercase German letters to denote systems of elements. Further, for every pair of elements \(\mathfrak a,\mathfrak b\), a stipulation is to be made according to which they count either as \emph{incident} --- in symbols \((\mathfrak a,\mathfrak b)=1\) or \((\mathfrak b,\mathfrak a)=1\) --- or as \emph{nonincident} --- in symbols \((\mathfrak a,\mathfrak b)=0,(\mathfrak b,\mathfrak a)=0\). This stipulation, otherwise arbitrary, is to be subject only to the following conditions: 1. Two distinct elements of the same dimension are not incident, whereas every element is incident with itself. 2. If a face \(\alpha\) is incident with a line \(a\), and the latter with a point \(A\), then \(\alpha\) is also incident with \(A\).

Every system \(\mathfrak C\) satisfying the foregoing conditions is to be called an \emph{ordered complex}. Instead of saying ``the point \(A\) and the face \(\alpha\) are incident'', it shall also be permissible to say ``\(A\) lies on \(\alpha\)''; and elsewhere too the familiar expressions borrowed from geometry will be used. It must again be noted, however, that the terms \emph{point, incidence}, and so on are here \emph{mere names}. Thus, although in what follows (in view of the ultimate purpose) preference will be given in choosing examples to those in which the ordered complex is realized by a system of \emph{actual} points, lines, and faces with corresponding \emph{actual} incidences, such realizability is by no means a prerequisite for using the terms ordered complex, point, incidence, and so forth.

The ordered complex \(\mathfrak C\) may be \emph{finite} (that is, consist of finitely many elements) or \emph{infinite}. --- Every \emph{subcomplex} \(\mathfrak C'\) of an ordered complex \(\mathfrak C\) is itself an ordered complex.

\NFolio{16}{59}\(\mathfrak C-\mathfrak C'\) denotes the complex remaining from \(\mathfrak C\) when \(\mathfrak C'\) is omitted. Instead of \(\mathfrak C-\mathfrak C'=\mathfrak B\), one also writes \(\mathfrak C=\mathfrak C'+\mathfrak B\). This notation will be used only when \(\mathfrak C'\) and \(\mathfrak B\) have no elements in common.

\emph{Isomorphism, type, reciprocity.} Two ordered complexes are called \emph{isomorphic}, or \emph{of the same type}, if their elements can be put into one-to-one correspondence in such a way that corresponding elements have the same dimension and incident elements always correspond to incident elements. The correspondence itself is called an \emph{isomorphism}. Two ordered complexes \(\mathfrak C\) and \(\mathfrak C'\) are called \emph{reciprocal} if a one-to-one correspondence is possible under which the points, lines, and faces of one correspond respectively to the faces, lines, and points of the other, while incident elements always correspond to incident elements.

\emph{Connection.} A sequence of \(n\) specified elements \(\mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_n\) of an ordered complex \(\mathfrak C\) forms a \emph{path from \(\mathfrak a_1\) to \(\mathfrak a_n\)} if \(\mathfrak a_i\ (i=1,\ldots,n-1)\) is incident with \(\mathfrak a_{i+1}\). Two elements \(\mathfrak a,\mathfrak b\) of \(\mathfrak C\) are called \emph{connected (within \(\mathfrak C\))} if a path from \(\mathfrak a\) to \(\mathfrak b\) exists. The complex \(\mathfrak C\) is called \emph{connected} if all its elements are connected with one another. A disconnected ordered complex \(\mathfrak C\) decomposes in a definite way into connected subcomplexes such that two elements belonging to different parts are not incident.

An ordered complex \(\mathfrak C\) containing at least one element of each of dimensions 0, 1, 2 is called \emph{completely connected} if it is connected and, for every face, the system of points and lines lying on it, and for every point, the system of faces and lines through it, is connected. --- Let \(\mathfrak E,\mathfrak K,\mathfrak F\) denote the systems of points (vertices), lines (edges), and faces contained in the ordered complex \(\mathfrak C\). If \(\mathfrak C=\mathfrak E+\mathfrak K+\mathfrak F\) is \emph{completely} connected, it follows that each of the complexes \(\mathfrak E+\mathfrak F,\ \mathfrak E+\mathfrak K,\ \mathfrak F+\mathfrak K\) is connected.

\textbf{23. Edge complexes.} An \emph{edge} (or \emph{segment}) \emph{complex} is an ordered complex without faces in which every line is incident with \emph{two} points. Here a \emph{line} is called an \emph{edge}, and a \emph{point} a \emph{vertex}. A \emph{polygon} (\emph{digon, triangle}, and so on) is a connected finite edge complex in which two edges pass through every vertex. If the condition of connectedness is dropped, the complex may decompose into several polygons. A connected finite edge complex in which no more than two edges pass through any vertex either consists of only one vertex, or is a polygon, \NFolio{16}{60}or contains exactly two vertices \(A,B\) through which only one edge passes, while two edges pass through every other vertex (if any). In the latter case the complex is called a \emph{simple edge path}; the vertices \(A,B\) are called its \emph{endpoints}, and all other elements the \emph{interior elements of the path}.

Among the edges of an edge complex \(\mathfrak C\), one must distinguish \emph{polygon edges} and \emph{bridges}, that is, edges occurring in no polygon of \(\mathfrak C\). If \(\mathfrak C\) is connected and \(a\) is an edge, then \(\mathfrak C-a\) decomposes into two complexes or remains connected according as \(a\) is a bridge or a polygon edge. In a connected complex \(\mathfrak C\) containing no polygon, removal of every edge causes a decomposition: the complex is \emph{only just connected}; it is also called a \emph{tree}. If it is finite, its \emph{characteristic}\footnote{The characteristic of a finite complex is the number \(e-k+f\), where \(e,k,f\) are the numbers of vertices (points), edges (lines), and faces. These three systems will always be denoted below by \(\mathfrak E,\mathfrak K,\mathfrak F\).} \(e-k\) is \(=1\) in this case, and otherwise \(<1\) (cf. III A B 3 (Dehn--Heegaard), p. 171 ff.).

\textbf{24. Polyhedral complexes.} An ordered complex is called \emph{polyhedral} if it satisfies the following conditions:
\Li{1.}{Every edge is incident with two vertices and with one or two faces.}
\Li{2.}{For every incident pair consisting of a vertex \(A\) and a face \(\alpha\), there are exactly two edges \(a,b\) of the complex incident with both \(A\) and \(\alpha\).}
\Li{3.}{Isolated vertices and faces, that is, ones incident with no other element, do not occur.}

An edge of an ordered complex \(\mathfrak C=\mathfrak E+\mathfrak K+\mathfrak F\) is called a \emph{boundary edge} if it is incident with only \emph{one} face. The vertices occurring on boundary edges are called \emph{boundary vertices}. All other elements, including all faces, are called \emph{interior elements} of \(\mathfrak C\). The polyhedral complex \(\mathfrak C\) is called \emph{closed} if it has no boundary elements, and otherwise \emph{bounded}.

An \emph{angle} of \(\mathfrak C\) means any pair consisting of a vertex \(A\) and a face \(\alpha\) incident with it; \(A\) is called the \emph{vertex}, \(\alpha\) the \emph{face} of the angle; the corresponding edges \(a,b\) under condition 2 are called its \emph{sides}. --- An \emph{incidence triple} or \emph{incidence group} means a triple \(A,a,\alpha\) of mutually incident elements. The following are called \emph{adjacent}: a) the two vertices of an edge; b) the two faces of an edge; c) the two edges (sides) of an angle; d) two (distinct) angles that have (at least) one side and \NFolio{16}{61}also have either the vertex or the face in common; e) two (distinct) incidence groups that have two elements in common.

The vertices and edges of a polyhedral complex form an edge complex, as do the boundary elements. --- The simplest polyhedral complex consists of one face and a digon incident with it; the simplest closed complex consists of two faces and a digon common to both.

\textbf{25. Finite completely connected polyhedral complexes.} In what follows, only \emph{finite, completely connected} (no. 22) polyhedral complexes\footnote{This concept coincides with what is called a two-dimensional manifold in III A B 3 (Dehn--Heegaard), no. 1.} will be considered. Unless otherwise stated, only such complexes are meant.

For such a complex
\[ \mathfrak C=\mathfrak E+\mathfrak K+\mathfrak F \]
the following theorems hold: the vertices and edges lying in a face constitute a polygon\footnote{To distinguish such a polygon from other polygons contained in \(\mathfrak C\), it is called a \emph{face polygon}.}
\[ A_0a_1A_1a_2\ldots a_nA_n=A_0; \]
the edges and faces through an interior vertex are arranged in a cycle
\[ a_0\alpha_1a_1\alpha_2\ldots\alpha_na_n=a_0, \]
and likewise the vertices and faces incident with an interior edge in a cycle
\[ A\alpha B\beta A \]
in such a way that only neighboring elements of the cycle are incident. At a \emph{boundary} vertex or \emph{boundary} edge, the cyclic order is replaced by an order in a simple sequence
\[ a_0\alpha_1a_1\alpha_2\ldots\alpha_na_n\qquad\text{bzw.}\qquad A\alpha B. \]
respectively. In every case, the cycle or sequence into which the system \(\mathfrak S\) of elements incident with an element \(\mathfrak a\) and distinct from \(\mathfrak a\) is arranged can be traversed in two senses; in other words, two \emph{indicatrices} can be distinguished at each element \(\mathfrak a\). The indicatrix is determined by specifying, for any two mutually incident elements of \(\mathfrak S\), which is to count as the \emph{preceding} one.

This can be used to assign to each \emph{incidence group} \(Aa\alpha\) a definite\NFolio{16}{62} \emph{indicatrix} at each of the three elements \(A,a,\alpha\). Let \(Aa\alpha\) belong: 1. to that indicatrix of \(A\) in which the edge \(a\) precedes the face \(\alpha\); 2. to the indicatrix of \(a\) in which the face \(\alpha\) precedes the vertex \(A\); 3. to the indicatrix of \(\alpha\) in which the vertex \(A\) precedes the edge \(a\). Corresponding to the two indicatrices of \(\mathfrak a\), the incidence groups containing a given element \(\mathfrak a\) fall into two classes, with adjacent groups always belonging to different classes. In passing from an element \(\mathfrak a\) to an incident element \(\mathfrak b\), every indicatrix of \(\mathfrak a\) is also made to pass into a definite indicatrix of \(\mathfrak b\), namely so that the two indicatrices of \(\mathfrak a\) and \(\mathfrak b\) belonging to an incidence group containing the elements \(\mathfrak a,\mathfrak b\) are assigned to one another. This determines how the indicatrix is to be \emph{continued} along an arbitrary path. If all incidence triples of \(\mathfrak C\) can be distributed into two classes in such a way that adjacent triples always belong to different classes, two indicatrices can be distinguished for the whole complex; otherwise \(\mathfrak C\) has a \emph{reversible} indicatrix. --- This treatment of the indicatrix by means of incidence groups naturally accomplishes essentially the same thing as Möbius's edge law. Because it treats the elements of all dimensions uniformly, however, it appears especially suitable when the investigations are extended to higher-dimensional manifolds (no. 36).

If the polyhedral complex \(\mathfrak C\) has a boundary, the system \(\mathfrak R\) of boundary elements consists of one polygon or decomposes into several polygons. On the basis of the preceding definitions, the theorems stated in no. 11 concerning the numbers \(c,r,d,g\) and the \emph{division of polyhedra according to the values \(d,r\) and the behavior of the indicatrix} are readily proved for polyhedral complexes. In particular:

If the polyhedral complex \(\mathfrak C\) is closed and \(\mathfrak P\) is any polygon contained in \(\mathfrak C\), then \(\mathfrak C-\mathfrak P\) is either connected or decomposes into two complexes. (In the latter case \(\mathfrak P\) is called \emph{separating}.) \emph{If \(\mathfrak C\) contains only separating polygons, the characteristic \(c\) attains its greatest value, 2.} Then \(\mathfrak C\) is called an \emph{Eulerian complex}. --- If \(\mathfrak C\) has a boundary and every \emph{cross-cut} (that is, simple edge path whose endpoints are boundary elements and whose other elements are interior elements) is separating, or if there is no cross-cut at all, which occurs only when \(f=1\), then \(c=1,r=1\); conversely, \(c=1,r=1\) implies that one of these cases holds. In this case \(\mathfrak C\) is called an \emph{elementary complex}.

\NFolio{16}{63}\textbf{26. Eulerian complexes and elementary complexes.} A polygon \(\mathfrak E\)\Sic{16-21} contained in an Eulerian complex \(\mathfrak C\) is the common boundary of two elementary complexes \(\mathfrak C_1,\mathfrak C_2\) contained in \(\mathfrak C\), and
\[ \mathfrak C=(\mathfrak C_1-\mathfrak P)+(\mathfrak C_2-\mathfrak P)+\mathfrak P. \]
In particular, omitting one face from an Eulerian complex produces an elementary complex; conversely, adjoining to an elementary complex a face incident with its boundary transforms it into an Eulerian complex. If the face system \(\mathfrak F\) of an Eulerian complex \(\mathfrak C\) is divided into two parts \(\mathfrak F=\mathfrak F_1+\mathfrak F_2\) so that within either part one can pass from any face to any other, proceeding always from a face to an adjacent face, then \(\mathfrak F_1\) and \(\mathfrak F_2\) are the face systems of two elementary complexes contained in \(\mathfrak C\) and having a common boundary.

Every polygon \(\mathfrak P\) contained in an elementary complex \(\mathfrak C\) is the boundary of an elementary complex \(\mathfrak C'\) contained in \(\mathfrak C\). If \(f,f'\) are the numbers of faces of \(\mathfrak C\) and \(\mathfrak C'\), one can always specify at least \emph{one} sequence of elementary complexes
\[ \mathfrak C=\mathfrak C_f,\ \mathfrak C_{f-1},\ \mathfrak C_{f-2},\ldots,\mathfrak C_{f'}=\mathfrak C' \]
in which each succeeding complex is a part of the preceding one and has one face fewer.\footnote{This theorem is tacitly assumed in many investigations, including those of Cauchy and Möbius.}

We emphasize the following theorem as especially important for the later investigations: \emph{If \(\mathfrak C=\mathfrak E+\mathfrak K+\mathfrak F\) is an Eulerian complex and \(\mathfrak P\) a polygon contained in \(\mathfrak C\), then a necessary (but not sufficient) condition for the complex \(\mathfrak E+\mathfrak K-\mathfrak P\) to be connected is that \(\mathfrak P\) be a face polygon.}

If the two indicatrices of an elementary complex \(\mathfrak C\) are distinguished as \emph{positive} and \emph{negative}, then every polygon \(\mathfrak P\) of \(\mathfrak C\), as the boundary polygon of a definite elementary subcomplex \(\mathfrak C'\) of \(\mathfrak C\), acquires a definite positive sense of traversal. Now assign to every edge with a definite direction a numerical value \(z\), and to the oppositely directed edge the value \(-z\). Every traversed edge path, and in particular every positively traversed polygon \(\mathfrak P\), then likewise corresponds to a definite value: the sum of the values corresponding to the traversed edges. A number of theorems follow readily by applying this procedure. Thus two theorems of V. Eberhard: if in a convex trihedral polyhedron (in an Eulerian complex with trihedral vertices) the number of edges of \NFolio{16}{64}every face is even, the faces can be distributed into three classes so that the faces at every vertex belong to the different classes. If the number of edges of every face is divisible by 3, the edges can be distributed into three classes 1, 2, 3 so that the edges at every vertex belong to the three classes and, when taken in the order 1, 2, 3, present the same sense of traversal.\footnote{Morphologie, pp. 42 and 84. The theorems are formulated differently there and include several other statements, but these are readily verified.} The theorems on \emph{facewise collinear mapping of trigonal polyhedra} also belong in this category.\footnote{E. Steinitz, Verh. d. Ges. Deutsch. Nat. u. Ärzte (1904), Nat. Abt., p. 11.}

\textbf{27. Multiple isomorphism; splitting processes.} Let \(\mathfrak C\) and \(\mathfrak C'\) be polyhedral complexes. To say that \(\mathfrak C'\) is \emph{\Example{54}multiply isomorphic} to \(\mathfrak C\) means a correspondence of the following kind:

\Li{1.}{Each element of \(\mathfrak C'\) corresponds to an element of \(\mathfrak C\): every face to a face, every edge to a face or edge, and every vertex to a face, edge, or vertex.}

\Li{2.}{Incident elements of \(\mathfrak C'\) correspond to incident elements of \(\mathfrak C\).}

\Li{3.}{Every vertex of \(\mathfrak C\) corresponds to a vertex of \(\mathfrak C'\); every edge of \(\mathfrak C\) corresponds to the system of elements of a simple edge path of \(\mathfrak C'\), excluding the endpoints of this path (thus possibly to a single edge); and every face of \(\mathfrak C\) corresponds to the system of interior elements of an elementary complex of \(\mathfrak C'\) (which may consist of a single face).}

(\emph{Holohedral} or \emph{simple}) isomorphism is a special case of multiple isomorphism. --- It follows from the stated conditions that every simple edge path \(\mathfrak Z\) of \(\mathfrak C\) corresponds to a simple edge path \(\mathfrak Z'\) of \(\mathfrak C'\), with the endpoints of \(\mathfrak Z\) assigned to those of \(\mathfrak Z'\); that every polygon of \(\mathfrak C\) corresponds to a polygon of \(\mathfrak C'\), and every elementary complex \(\mathfrak T\) of \(\mathfrak C\) to an elementary complex \(\mathfrak T'\) of \(\mathfrak C'\), with the boundary polygon of \(\mathfrak T\) assigned to that of \(\mathfrak T'\). --- If the polyhedral complex \(\mathfrak C''\) is put into multiply isomorphic correspondence with \(\mathfrak C'\), and the latter with \(\mathfrak C\), the resulting correspondence of \(\mathfrak C''\) with \(\mathfrak C\) is multiply isomorphic.

Closely related to multiple isomorphism are the \emph{splitting processes},\footnote{In III A B 3 (Dehn--Heegaard), p. 159, these processes are introduced under the name ``\emph{internal transformations}''.} of which there are two kinds.

\Li{1.}{\emph{Edge splitting.} Let the edge \(a\) of \(\mathfrak C\) be incident with the vertices \(A_1,A_2\) and the face \(\alpha\), and, if it is an interior edge, also with the \NFolio{16}{65}face \(\beta\). The \emph{splitting of the edge \(a\) by means of a new vertex \(A\)} consists in removing it from \(\mathfrak C\) and replacing it by two new edges \(a_1,a_2\) and a new vertex \(A\), with the stipulations that \(A\) be incident with \(a_1,a_2,\alpha\) (and \(\beta\)); that \(a_1\) and \(a_2\) also be incident with \(\alpha\) (and \(\beta\)); and, further, that \(a_1\) be incident with \(A_1\), and \(a_2\) with \(A_2\).}

\begin{center} \Fig{16-7} \end{center}

\Li{2.}{\emph{Face splitting.} Let \(\alpha\) be a face of \(\mathfrak C\), let \(\mathfrak P\) be the polygon lying in \(\alpha\), let \(A,B\) be any two distinct vertices of \(\mathfrak P\), and let \(\mathfrak T_1,\mathfrak T_2\) be the two parts into which \(\mathfrak P-A-B\) decomposes. A face splitting is obtained by omitting \(\alpha\) and introducing a new edge \(a\) and two faces \(\alpha_1,\alpha_2\) through it, with the stipulations that \(a,\alpha_1,\alpha_2\) be incident with \(A\) and \(B\), and in addition that \(\alpha_1\) be incident with the elements of \(\mathfrak T_1\) and \(\alpha_2\) with those of \(\mathfrak T_2\).}

\begin{center} \Fig{16-8} \end{center}

Splittings transform a polyhedral complex \(\mathfrak C\) into a new one \(\mathfrak C'\) multiply isomorphic to it. Conversely: \emph{If \(\mathfrak C'\) is multiply isomorphic to \(\mathfrak C\), then splittings can derive from \(\mathfrak C\) a complex (simply) isomorphic to \(\mathfrak C'\).} Splitting processes alter neither the characteristic, the number of boundaries, nor the behavior of the indicatrix; that is, the latter remains reversible or nonreversible. Thus if two polyhedral complexes \(\mathfrak C_1,\mathfrak C_2\) are to be transformable by splittings into isomorphic complexes, \(\mathfrak C_1\) and \(\mathfrak C_2\) must agree in these three invariants. \emph{This condition is also sufficient} (III A B 3 (Dehn--Heegaard), pp. 189--196). Compare the end of no. 11. --- It follows readily that every polyhedral complex can be \emph{realized} in such a way that its vertices are represented by actual points, its edges by actual (in general curved) arcs ending at the vertices, and its faces by actual (in general curved) simply connected surface patches \NFolio{16}{66}bounded by the corresponding polygons; only in the case of a closed complex with reversible indicatrix is it unavoidable (in Euclidean space) that the surface patches intersect one another or themselves.\footnote{To justify the equation \(\mathfrak C=\mathfrak E+\mathfrak K+\mathfrak F\) also from the \emph{geometric} standpoint, the endpoints of an arc and the boundary of a surface patch must not be counted as parts of the arc or patch.}

\textbf{28. Polyhedra in the narrower sense.} The discussion of the last sections could have been made shorter by reference to the article on analysis situs; but a somewhat more detailed presentation was needed to prepare the ground properly for what follows.

The conditions imposed on a polyhedral complex do not exclude the possibility that two distinct angles (no. 24) may have both sides in common. The requirement that this not occur is equivalent to the stipulation that no \emph{face} polygon be a digon and likewise that no interior vertex be incident with only two edges. Polyhedral complexes satisfying this condition will briefly be called (\emph{ideal}) \emph{polyhedra}. Even so, the concept of polyhedron is still very general, and by no means can every complex falling under it be realized by a plane-faced configuration. The following two figures, the first representing the division of the projective plane by 3 lines, and the second the division of a sphere by 6 meridians and by the parts of the equator lying between the second and third and between the fifth and sixth, represent polyhedra in the stated sense and show that the occurrence of digons is not excluded altogether; they are forbidden only as \emph{face} polygons.

\begin{center} \Fig{16-9}\qquad \Fig{16-10} \end{center}

Depending on the kind of investigation, further conditions may be imposed on the polyhedron. Some of the most important are given below in dual juxtaposition:

\Li{1 a)}{Two faces shall not have two or more than two edges in common.}
\Li{1 b)}{Two vertices shall not be joined by two or more edges.}
\Li{2 a)}{\NFolio{16}{67}If two faces have an edge \(a\) and a vertex \(A\) in common, then \(A\) shall lie on \(a\).}
\Li{2 b)}{If an edge joins two vertices lying in a face, then it shall lie in the face.}
\Li{3 a)}{Two faces shall not have more than two vertices in common.}
\Li{3 b)}{Two vertices shall not have more than two common faces, and if they are joined by a boundary edge, only one.}

Conditions 1a, 2a, 3a (and likewise 1b, 2b, 3b) are ordered so that each succeeding one includes the preceding. That each demands \emph{more} than the preceding is shown by the following figures. One again represents the division of the projective plane by 3 lines; all the others show Eulerian polyhedra, realized in the simplest way as surfaces of solids obtained from a tetrahedron by attaching or removing other tetrahedra.\footnote{In Fig. I condition 1a is not satisfied; in II, 1b. The following figures satisfy these conditions, but III fails 2a and IV fails 2b. In V and VI it is only the next conditions, 3a and 3b respectively, that are not satisfied.}

\begin{center} \Fig{16-11} \end{center}

Of greater importance than these conditions is a fourth, self-dual condition that contains all the preceding ones but goes beyond them and is in a sense the converse of the theorem \NFolio{16}{68}that the vertices lying on an edge \(a\) are incident with the faces through \(a\):

4. \emph{If the two vertices \(A,B\) are incident with the two faces \(\alpha,\beta\), then there shall be an edge incident with \(A,B,\alpha,\beta\).}\footnote{In another formulation, this is Cayley's requirement (no. 21).}

The next figure represents a polyhedron obtained from a tetrahedron \(ABCD\) by removing another \(ABEF\), where \(E\) and \(F\) belong to the triangular faces \(ABC\) and \(ABD\), respectively. Although the polyhedron satisfies the preceding requirements, it does not satisfy condition 4, since the quadrilateral faces \(\alpha,\beta\) have the two vertices \(A,B\) in common without a corresponding edge. The faces \(\alpha,\beta\) (and likewise the vertices \(A,B\)) will be called ``\emph{overlapping}'', a term perhaps justified by the appearance of the figure. Thus \emph{condition 4 requires that overlapping elements do not occur.}

\begin{center} \Fig{16-12} \end{center}

\emph{Splitting processes for polyhedra.} The processes concerned here are those that transform a polyhedron \(\mathfrak C\) (the word taken in the sense defined above) into another polyhedron, and that are composed of the edge and face splittings discussed in no. 27. Four kinds are distinguished:

\Li{1.}{Splitting a face \(\alpha\) by means of an edge joining two nonconsecutive vertices of the face.}
\Li{2.}{The edge \(a\) belonging to \(\alpha\) is split by introducing a new vertex \(A\); then \(\alpha\) itself is split by means of an edge joining \(A\) to one of the vertices not originally lying on \(a\).}
\Li{3.}{Two distinct edges of \(\alpha\) are split; then \(\alpha\) itself is split by an edge joining the two newly introduced vertices.\footnote{Cf. Brückner, V. u. V., p. 92.}}

\begin{center} \Fig{16-13} \end{center}

\NFolio{16}{69}For polyhedra with boundary there is in addition:

\Li{4.}{Splitting a boundary edge.}

The four processes are called \emph{proper} splittings.

\textbf{29. Some processes by which further polyhedron types are derived from given ones.} \emph{The \(\Theta\)-process.} A procedure important for many applications, by which a closed polyhedral complex \(\mathfrak C\) yields a new one \(\Theta(\mathfrak C)\), is contained in the following prescription. The following are to be put into one-to-one correspondence: each vertex of \(\mathfrak C\) with a face of \(\Theta(\mathfrak C)\); each face of \(\mathfrak C\) with a face of \(\Theta(\mathfrak C)\); each edge with a vertex; and each angle with an edge. Two elements of different dimensions in \(\Theta(\mathfrak C)\) are to be incident when the corresponding elements or angles of \(\mathfrak C\) are incident. Here an angle counts as incident with its sides, its vertex, its face, and itself. --- The process is easily visualized geometrically: imagine \(\mathfrak C\) geometrically represented, choose a point in each edge, join the points chosen on each pair of adjacent edges (avoiding intersections of these lines), and then remove the original edges. The net of the complex \(\Theta(\mathfrak C)\) has thereby been drawn. Application of the \(\Theta\)-process does not even require \(\mathfrak C\) to be finite, completely connected, or connected at all; but it is immediately seen that if \(\mathfrak C\) has any one of these properties, so does \(\Theta(\mathfrak C)\). All vertices of \(\Theta(\mathfrak C)\) are \emph{four-edged}. Of each two adjacent faces of \(\Theta(\mathfrak C)\), one corresponds to a face of \(\mathfrak C\) and the other to a vertex lying in that face. Adjacent vertices and edges of \(\Theta(\mathfrak C)\) correspond respectively to adjacent edges and angles of \(\mathfrak C\) (no. 24). If \(\mathfrak C_1,\mathfrak C_2\) are two closed polyhedral complexes,\footnote{Here and below the complexes will again always be assumed finite and completely connected, although this assumption is dispensable in many cases.} then \(\Theta(\mathfrak C_1)\) and \(\Theta(\mathfrak C_2)\) are \emph{isomorphic} if and only if \(\mathfrak C_1\) and \(\mathfrak C_2\) are \emph{isomorphic or reciprocal}. --- If \(\mathfrak C\) is a polyhedron (no. 28), so is \(\Theta(\mathfrak C)\). The latter always satisfies conditions 2a and 3b (but not necessarily 3a) of no. 28, and if \(\mathfrak C\) satisfies conditions 1a and 1b, it even satisfies condition 4. The polyhedron \(\Theta(\Theta(\mathfrak C))\) is therefore certainly free of overlapping elements.

In V. Eberhard's Morphologie, two related processes \(\Pi_1,\Pi_2\) play an important role.\footnote{Pp. 180--186.} Although there they are applied only to convex trihedral polyhedra, in general they can serve to \NFolio{16}{70}derive two new complexes \(\Pi_1(\mathfrak C),\Pi_2(\mathfrak C)\) from a closed polyhedral complex \(\mathfrak C\). If \(Aa\alpha\) is any incidence group of \(\mathfrak C\) (no. 24), let \(\Pi_1(a\alpha)\) denote a vertex, \(\Pi_1(a)\) an edge, \(\Pi_1(A\alpha)\) an edge, \(\Pi_1(A)\) a face, and \(\Pi_1(\alpha)\) a face of \(\Pi_1(\mathfrak C)\). The following are to be incident: \(\Pi_1(a\alpha)\) with \(\Pi_1(a),\Pi_1(A\alpha),\Pi_1(A)\), and \(\Pi_1(\alpha)\); \(\Pi_1(a)\) also with \(\Pi_1(A)\); and \(\Pi_1(A\alpha)\) also with \(\Pi_1(A)\) and \(\Pi_1(\alpha)\). --- Further, let \(\Pi_2(A)\) denote a vertex, \(\Pi_2(A\alpha)\) a vertex, \(\Pi'_2(A\alpha)\) an edge, \(\Pi_2(a\alpha)\) an edge, \(\Pi_2(a)\) a face, and \(\Pi_2(\alpha)\) a face of \(\Pi_2(\mathfrak C)\), where the following are to be incident: \(\Pi_2(A)\) with \(\Pi'_2(A\alpha)\) and \(\Pi_2(a)\); \(\Pi_2(A\alpha)\) with \(\Pi'_2(A\alpha),\Pi_2(a\alpha),\Pi_2(\alpha),\Pi_2(a)\); \(\Pi'_2(A\alpha)\) also with \(\Pi_2(a)\); and \(\Pi_2(a\alpha)\) also with \(\Pi_2(a)\) and \(\Pi_2(\alpha)\). No other elements and no other incidences between distinct elements are to occur in \(\Pi_1(\mathfrak C)\) or \(\Pi_2(\mathfrak C)\) beyond those obtained in the stated way from all incidence groups of \(\mathfrak C\). --- To obtain the nets of \(\Pi_1(\mathfrak C)\) and \(\Pi_2(\mathfrak C)\) from that of \(\mathfrak C\) in a graphic way, imagine a polygon \(\mathfrak P'\) drawn in every face \(\alpha\) of \(\mathfrak C\), with the same number of edges as the boundary polygon \(\mathfrak P\) of \(\alpha\). If, in cyclic correspondence, each vertex of \(\mathfrak P\) is joined to a vertex of \(\mathfrak P'\), then after omission of the edges of \(\mathfrak P\) one has the net of \(\Pi_2(\mathfrak C)\). To obtain the net of \(\Pi_1(\mathfrak C)\), the vertices of \(\mathfrak P'\) must be assigned cyclically to the edges of \(\mathfrak P\) (imagine the vertex of \(\mathfrak P'\) chosen near the midpoint of the corresponding edge), so that each edge of \(\mathfrak C\) corresponds to a new pair of vertices (one vertex in each face through the edge). Each such pair is to be joined. --- If \(e,k,f\) are the numbers of vertices, edges, and faces of \(\mathfrak C\), then \(\Pi_1(\mathfrak C)\) has \(2k\) vertices, \(3k\) edges (namely \(k\) edges \(\Pi_1(a)\) and \(2k\) edges \(\Pi_1(A\alpha)\)), and \(e+f\) faces; for \(\Pi_2(\mathfrak C)\) the corresponding numbers are \(e+2k,4k,k+f\).

Given an (actual) convex trihedral polyhedron \(\mathfrak C\), the processes \(\Theta,\Pi_1,\Pi_2\) can be realized by cutting off certain parts of \(\mathfrak C\) so that \(\Theta(\mathfrak C),\Pi_1(\mathfrak C),\Pi_2(\mathfrak C)\) likewise appear as convex polyhedra; the latter two are \emph{trihedral} polyhedra in which the original face set of \(\mathfrak C\) has been augmented entirely by hexagonal faces. A polyhedron of type \(\Theta(\mathfrak C)\) is obtained most simply by cutting off all vertices of \(\mathfrak C\) as far as the midpoints of the edges.

\textbf{30. Polyhedra without overlapping elements.} Proper splittings (no. 28) applied to a polyhedron without overlapping elements always produce another such polyhedron. Now if a polyhedron \(\mathfrak C'\) is put into multiply isomorphic correspondence with another \(\mathfrak C\), it may very well happen that \(\mathfrak C'\) contains overlapping elements, \NFolio{16}{71}while \(\mathfrak C\) contains none. The type of \(\mathfrak C'\) then cannot be derived from \(\mathfrak C\) by proper splittings. For closed polyhedra, however, the following theorem, important for realization by plane-faced configurations, holds:

\emph{If the polyhedron type \(\mathfrak C'\) is multiply isomorphic to \(\mathfrak C\) and is free of overlapping elements, then it can be derived from \(\mathfrak C\) by proper splittings.}

For polyhedra with boundary this theorem has a single exception, readily recognized as such. It occurs when the boundary of \(\mathfrak C'\) is a triangle and \(\mathfrak C\) consists of a single face with a triangle.

Let \(\mathfrak C_1=\mathfrak E_1+\mathfrak K_1+\mathfrak F_1\) and \(\mathfrak C_2=\mathfrak E_2+\mathfrak K_2+\mathfrak F_2\) be two polyhedra without overlapping elements, and suppose there is an isomorphism between the subcomplexes \(\mathfrak E_1+\mathfrak F_1\) and \(\mathfrak E_2+\mathfrak F_2\). This is contained in an isomorphism of the whole complexes \(\mathfrak C_1\), \(\mathfrak C_2\). \emph{Thus such a type is completely determined by the incidences between its vertices and faces}; consequently, when attention is restricted to polyhedra without overlapping elements, \emph{representation by a rectangular matrix} (no. 17) is always sufficient.

The following forms a counterpart to the theorem on Eulerian complexes on p. 63, line 23: \emph{If \(\mathfrak C=\mathfrak E+\mathfrak K+\mathfrak F\) is a closed polyhedron without overlapping elements, and \(\mathfrak P\) a face polygon of \(\mathfrak C\), then the edge complex \((\mathfrak E+\mathfrak K)-\mathfrak P\) is connected.}

\textbf{31. Eulerian polyhedra without overlapping elements (\Example{43}\(K\)-polyhedra).} Among closed polyhedral complexes, the \emph{Eulerian} ones are distinguished by particular simplicity with respect to their \emph{connectivity as a whole}, whereas the \emph{polyhedra without overlapping elements} occupy a prominent place with respect to \emph{behavior in the neighborhood of an individual element}. We shall now discuss the polyhedra belonging simultaneously to both of the kinds named: \emph{the Eulerian polyhedra without overlapping elements}. The abbreviated term \emph{\(K\)-polyhedra} used here for them is intended to indicate their close relation to (actual) convex polyhedra (no. 34).

Proper splittings applied to a \(K\)-polyhedron always yield further \(K\)-polyhedra. On the other hand, the theorem on p. 71, line 5 readily implies:

I. \emph{All \(K\)-polyhedra can be derived from the simplest among them, the (ideal) tetrahedron, by proper splittings.}

The type reciprocal to a \(K\)-polyhedron is again a \(K\)-polyhedron. Th. P. Kirkman proved a theorem that may be formulated as follows:

\NFolio{16}{72}II. \emph{All \(K\)-polyhedra can, by repeated application of the two processes}
\Li{1.}{\emph{proper splitting of the first kind,}}
\Li{2.}{\emph{passage to the reciprocal polyhedron,}}
\noindent \emph{be derived from the (ideal) pyramids.}\footnote{On Autopolar Polyhedra, London Phil. Trans. 147 (1857), p. 225. Instead of passage to the reciprocal polyhedron one can also introduce (as Kirkman does) the process dual to the splitting process of the first kind. Naturally, Kirkman always operates with actual convex polyhedra, but only properties of the scheme are involved; and his proofs are correct only insofar as his investigations are referred to the scheme.}

Like every type free of overlapping elements, that of a \(K\)-polyhedron \(\mathfrak C=\mathfrak E+\mathfrak K+\mathfrak F\) is already determined when the ordered complex \(\mathfrak E+\mathfrak F\) is known. For \(K\)-polyhedra, however, the same is true with respect to either of the complexes \(\mathfrak E+\mathfrak K\) and \(\mathfrak K+\mathfrak F\). In other words:

III. \emph{If the vertices (or the faces) of two \(K\)-polyhedra \(\mathfrak C_1\), \(\mathfrak C_2\) can be put into one-to-one correspondence so that adjacent elements correspond to adjacent elements, then this correspondence is contained in an isomorphism between \(\mathfrak C_1\) and \(\mathfrak C_2\).}

Thus Cayley's notation by edge expressions (no. 17) can be simplified for \(K\)-polyhedra; it is enough to specify the edges by means of their vertices (\emph{or} faces). Scheme (20) of the hexahedron may therefore be replaced by the simpler one
\[12,\ 14,\ 15,\ 23,\ 28,\ 34,\ 37,\ 46,\ 56,\ 58,\ 67,\ 78, \tag{22}\]
if, to simplify the notation further, the vertices are denoted by the digits \(1,\ldots,8\).

The proof of theorem III follows from the fact that when only the ordered complex \(\mathfrak E+\mathfrak K\) of a \(K\)-polyhedron is known, the missing faces can readily be reconstructed: by the theorems in nos. 26 and 30, a polygon \(\mathfrak P\) contained in \(\mathfrak E+\mathfrak K\) is a face polygon if and only if the complex \(\mathfrak E+\mathfrak K-\mathfrak P\) does not decompose.

IV. \emph{If the edges (or the angles) of two \(K\)-polyhedra can be put into one-to-one correspondence so that adjacent elements correspond to adjacent elements, then this correspondence is contained in an isomorphism or reciprocal correspondence between the two polyhedra.}

\textbf{32. Critical comparison of the schematic methods of representing polyhedron types.} In the proof of theorem III in no. 31, from which follows the possibility of a simplified edge representation\NFolio{16}{73} such as that carried out for the cube type in (22), for all \(K\)-polyhedra, both assumptions --- that the polyhedron is Eulerian and that it has no overlapping elements --- are essential. Neither assumption alone suffices, as the following examples show.

The Eulerian polyhedron represented in Fig. 14 still satisfies conditions 3a and 3b in no. 28, but not condition 4. If the vertices 5 and 6 are assigned to each other and every other vertex to itself, adjacent vertices again correspond to adjacent vertices, without this assignment being contained in an isomorphic correspondence of the polyhedron with itself. That under the same circumstances two polyhedra need not be isomorphic at all is shown by the two Eulerian polyhedra in Figs. 15 and 16, for which the complexes \(\mathfrak E+\mathfrak K\) are isomorphic. The polyhedra represented in Figs. 17 and 18 are reciprocal to these and therefore, \emph{without being isomorphic}\NFolio{16}{74}, admit a correspondence of the faces in which adjacent faces again correspond. (Digits in parentheses denote faces not visible from the front.)

\begin{center} \Fig{16-14} \end{center}

\begin{center} \Fig{16-15}\qquad \Fig{16-16} \end{center}

\begin{center} \Fig{16-17}\qquad \Fig{16-18} \end{center}

In the two Möbius 10-hedra \(\mathfrak P,\mathfrak P_1\) described in the first example of no. 12, which have the same 6 vertices and 15 edges while each contains the faces opposite to those of the other, assigning each pair of coincident vertices or edges to one another puts the systems \(\mathfrak E+\mathfrak K\) into isomorphic correspondence. If, on the other hand, opposite faces are assigned to one another, adjacent faces of \(\mathfrak P\) correspond to adjacent faces of \(\mathfrak P_1\), giving an isomorphism of the systems \(\mathfrak K+\mathfrak F\). But in neither case is the resulting correspondence contained in an isomorphism of \(\mathfrak P\) and \(\mathfrak P_1\). In the second case, the 5 faces at a vertex of \(\mathfrak P\) correspond to 5 faces of \(\mathfrak P_1\) that form a \emph{one-sided band}. If tetrahedra are erected on each of these 5 faces of \(\mathfrak P_1\), and likewise on the corresponding faces of \(\mathfrak P\), and the faces are then removed, one obtains two \emph{nonisomorphic} 20-hedra whose systems \(\mathfrak K+\mathfrak F\) are isomorphic. These examples concern polyhedra that are free of overlapping elements but are not Eulerian polyhedra.

Of the theorems stated under IV in no. 31, the one concerning angles holds for \emph{all} Eulerian polyhedra, and the one concerning edges for all Eulerian polyhedra satisfying conditions 1a and 1b. Their failure in other cases can be demonstrated by examples.

The question for which polyhedron types the \emph{representation by a rectangular matrix} (no. 17) is sufficient coincides with the question of how far isomorphism of the systems \(\mathfrak E+\mathfrak F\) implies isomorphism of the polyhedra themselves. This is always the case for polyhedra without overlapping elements (no. 30), but no longer for all polyhedra that still satisfy conditions 3a and 3b (no. 28). Examples are provided by the regular star polyhedra (no. 43). If attention is restricted to Eulerian polyhedra, however, it suffices to add conditions 1a and 1b. An example of \emph{nonisomorphic Eulerian polyhedra with isomorphic systems \(\mathfrak E+\mathfrak F\)} is shown in Figs. 19 and 20. Here condition 1a is not satisfied.

The last two polyhedra show still more, namely \emph{that representation by vertex (or face) expressions too can fail when condition 1a (or 1b) is not satisfied} (even for Eulerian polyhedra). For if the \NFolio{16}{75}faces containing equally numbered vertices are denoted by the same letters in these polyhedra, their vertex expressions become identical (even when the sense of traversal is taken into account). But \emph{if condition 1a or 1b is satisfied, then (as is immediately seen) specification of the vertex or face expressions, respectively, is in every case sufficient to characterize the type.}

\begin{center} \Fig{16-19} \end{center}

\begin{center} \Fig{16-20} \end{center}

Finally, as regards \emph{Cayley's representation by edge equations} (no. 17, (20)), it is immediately seen that it always characterizes the type completely, since it expresses all incidences that occur.

\textbf{33. Realization of polyhedra without overlapping elements.} We shall now approach the question of the \emph{realizability of ideal polyhedra by plane-faced configurations}, considering for simplicity only \emph{polyhedra without overlapping elements}. --- First let
\[ \mathfrak C=\mathfrak E+\mathfrak F \]
denote a connected ordered complex of \(e\) points and \(f\) faces, in which every face contains at least three points and any two faces have no more than two points in common. Let the number of incidences between points and faces be \(i\). Choose three points on every face containing more than three points, and form all quadruples of points on that face that contain those three points. Then the total number \(q\) of the resulting quadruples is
\[ q=i-3f. \]

Suppose that it has been possible to realize the complex by a system of \emph{actual} points and planes between which the prescribed\NFolio{16}{76} incidences and \emph{no others} occur, and that no three of the points in a plane lie on a line. We shall then say: \emph{the geometric complex satisfies conditions \(B\).} Refer the complex to a Cartesian coordinate system, and seek to vary it continuously while conditions \(B\) continue to be satisfied. This leads to \(q\) condition equations. If one of the quadruples comprises the points \(A_l,A_m,A_n,A_p\) with coordinates \(x_l,y_l,z_l\), and so on, the corresponding condition equation is
\[ (l,m,n,p): \begin{vmatrix} x_l&y_l&z_l&1\\ x_m&y_m&z_m&1\\ x_n&y_n&z_n&1\\ x_p&y_p&z_p&1 \end{vmatrix}=0. \]

These equations are independent if the \(q\) differentials \(d(l,m,n,p)\), as linear forms in \(dx_1,\ldots,dz_e\), are linearly independent. If this is the case for the geometric complex in question, we shall say that it satisfies \emph{Legendre's condition}. This definition is legitimate because under the assumptions made it can be shown to be independent not only of the coordinate system but also of which three points were chosen on each face.

Now let \(\mathfrak C=\mathfrak E+\mathfrak K+\mathfrak F\) be an (ideal) closed polyhedron without overlapping elements, and let \(\mathfrak C'\) arise from it by a proper splitting (no. 28). Suppose it is possible to realize the complex \(\mathfrak E+\mathfrak F\) by a system of points and planes satisfying conditions \(B\). Then to each \emph{ideal} edge of \(\mathfrak C\) assign the \emph{geometric} edge (segment) joining the actual points corresponding to the endpoints of the ideal edge, and call the resulting complex \(\overline{\mathfrak C}\) of actual points, edges, and planes a \emph{realization of the polyhedron \(\mathfrak C\) satisfying conditions \(B\)}. --- The face polygons of \(\mathfrak C\) correspond here to actual plane polygons. Such a polygon may have multiple points. Suppose, however, that all these polygons are \emph{ordinary}, so that each bounds a region in its plane. Then we call the system \(\overline{\mathfrak C}_1\) of geometric points, edges, and plane regions a \emph{realization} of \(\mathfrak C\) \emph{satisfying conditions \(B'\)}. We say that \emph{the stronger conditions \(B''\)} are satisfied if the polyhedron \(\overline{\mathfrak C}_1\) is ordinary (no. 8); and finally that \emph{the still stronger conditions \(B'''\) are satisfied} if the polyhedron \(\overline{\mathfrak C}_1\) is convex.\footnote{Naturally, conditions \(B''\) can be satisfiable only if the indicatrix of \(\mathfrak C\) is nonreversible, and \(B'''\) only if \(\mathfrak C\) is a \(K\)-polyhedron.} --- The following theorem now holds:

\NFolio{16}{77}\emph{If an (ideal) closed polyhedron \(\mathfrak C\) without overlapping elements can be realized so that one of the systems of conditions \(B,B',B'',B'''\), and in addition Legendre's condition, is satisfied, then every polyhedron derived from \(\mathfrak C\) by proper splittings (every polyhedron multiply isomorphic to \(\mathfrak C\) and without overlapping elements) admits a realization satisfying the same system of conditions.}

To emphasize the significance of Legendre's condition for the preceding theorem, consider as an example a polyhedron of genus 1 with 9 vertices \(1,\ldots,9\) and face expressions
\[ \begin{gathered} 1254,\ 2365,\ 3146,\\ 4587,\ 5698,\ 6479,\\ 7821,\ 8932,\ 9713 \end{gathered} \]
It is representable as an ordinary polyhedron (for example, take three meridians and three parallels on a ring surface and place the vertices at their intersections), but has the peculiarity that \emph{Legendre's condition cannot be satisfied}. Of the 36 incidences between vertices and faces, one follows from the others.\footnote{G. Fontené, Bull. de la Soc. Math. de France 32 (1904), pp. 284--296; Nouv. Ann. (4) 4 (1904), pp. 433--439.} If a proper splitting of the first or second kind is applied, the new type can no longer be realized with 9 or 10 distinct vertices, respectively, and 10 distinct planes.

\textbf{34. The \Example{28}fundamental theorem of convex types.} The theorem of the preceding section is most important in the case \(B'''\), where, together with theorem I or II of no. 31, it gives the fundamental result for convex types:
\begin{center} \emph{Every \(K\)-polyhedron is realizable as a convex polyhedron.} \end{center}
The converse, that every convex polyhedron represents a \(K\)-polyhedron, is evident.

When attention is restricted to \emph{trihedral polyhedra}, the proof of this theorem is very simple. For let \(\mathfrak C\) be a \(K\)-polyhedron with \(f\) faces. It can be derived by a proper splitting from a \(K\)-polyhedron \(\mathfrak C_1\) with \(f-1\) faces. Assume the theorem proved for polyhedra with \(f-1\) faces, and accordingly let \(\mathfrak C_1\) be realized by a convex polyhedron \(\overline{\mathfrak C}_1\). A face \(\alpha\) of \(\mathfrak C_1\) can then be split in the prescribed way into two faces \(\alpha_1,\alpha_2\) by drawing a segment \(s\). The resulting configuration fails to satisfy the requirements of the problem only because \(\alpha_1\) and \(\alpha_2\) lie in the same plane. If \(\alpha_1\) (with the possible exception of the vertices lying on \(s\)) contains only trihedral vertices,\NFolio{16}{78} this defect can be remedied by a small rotation of the plane of \(\alpha_1\) about \(s\). If many-edged vertices occur, however, they would be destroyed by the rotation. Then changing one plane does not suffice, nor can a fixed number of planes be specified whose alteration would suffice in every case. But it can be shown, by invoking known theorems on the \emph{functional determinant} (with whose aid the general theorem of the preceding no. 35\Sic{16-23} is proved), that the goal can in every case be reached by arbitrarily small variations of the elements of the polyhedron.

The method just discussed has the disadvantage that it does not yet provide a procedure for \emph{constructing by elementary geometry a convex polyhedron of prescribed type}; nor does it reveal on which \emph{axioms} the fundamental theorem rests. In fact, this theorem can be proved solely on the basis of the \emph{axioms of incidence and order}; thus it is independent both of the Archimedean axiom and of the validity of the fundamental theorem of projective geometry. The topological preliminary investigations required for this begin with the proof of a lemma generalizing the statement that an Eulerian polyhedron \(\mathfrak C=\mathfrak E+\mathfrak K+\mathfrak F\) must have trihedral vertices or triangular faces (no. 9). The lemma states that among the elements of any subsystem \(\mathfrak E'+\mathfrak F'\) of \(\mathfrak E+\mathfrak F\) there is at least \emph{one} vertex or face incident with no more than three faces or vertices, respectively, of \(\mathfrak E'+\mathfrak F'\). On this basis all elements of \(\mathfrak E+\mathfrak F\) can be numbered
\[ \mathfrak a_1,\mathfrak a_2,\ldots,\mathfrak a_{e+f}, \]
so that none is incident with more than three preceding elements. Consequently, if one first attempts, proceeding in this order in projective space, to construct a system of points and planes satisfying the prescribed incidence conditions, one at least encounters no impossibility.

A third proof of the fundamental theorem of convex types, which assumes the \emph{axioms of incidence and order of projective space}, will be discussed in more detail because it leads to a particularly simple \emph{general linear construction of a given \(K\)-type} and permits other important conclusions. --- Let \(\mathfrak C\) be a \(K\)-polyhedron having (at least) \emph{one} trihedral vertex \(D\), whose edges and faces in cyclic order are \(a=DA,\gamma,b=DB,\alpha,c=DC,\beta\). Let the number of triangles among the faces \(\alpha,\beta,\gamma\) be \(i(=0,1,2,3)\), where in the case \(i=1\) the face \(\alpha\), and in the case \(i=2\) the faces \(\alpha\) and \(\beta\), may be assumed triangular. \NFolio{16}{79}Omit from \(\mathfrak C\) the elements \(D,a,b,c\), and also those of the faces \(\alpha,\beta,\gamma\) that are triangular, while giving to each many-sided one a new edge joining the vertices among \(A,B,C\) that lie in it. One obtains a polyhedron with triangular boundary \(ABC\), which is transformed into a \(K\)-polyhedron \(\mathfrak C'\) by adjoining a face \(\delta\) incident with the boundary. If \(\mathfrak C\) is realized as a convex polyhedron, this operation, to be denoted by the letter \(\omega\), or more precisely by \(\omega_i(i=0,1,2,3)\), consists in cutting off the tetrahedron \(ABCD\). --- Conversely, if \(\mathfrak C'\) is represented as a convex polyhedron, then in projective space the planes containing the face \(\delta\) and its three adjacent faces determine 8 tetrahedra \(ABCD'\); denote by \(\mathfrak T\) the one entered from the interior of the polyhedron after piercing the face \(\delta\). In the most general way one then passes from \(\mathfrak C'\) to \(\mathfrak C\) by erecting on the face \(\delta\) a tetrahedron \(ABCD\) contained in \(\mathfrak T\), where \(D\) is to be chosen: for \(i=0\), at \(D'\); for \(i=1\), as an interior point of the tetrahedral edge \(D'A\); for \(i=2\), as an interior point of the triangle \(ABD'\); and for \(i=3\), as an interior point of \(\mathfrak T\).

The process dual to \(\omega\), or \(\omega_i\), is denoted by \(\omega'\), or \(\omega_i'\), respectively. If applying the process \(\omega_i'\) to a \(K\)-polyhedron produces \(\mathfrak C'\), a triangular face \(\delta\) of \(\mathfrak C\) has been replaced by a trihedral vertex \(D\). If a general linear construction is known for convex polyhedra of type \(\mathfrak C'\), one immediately obtains one for \(\mathfrak C\). It is necessary only to construct an arbitrary convex polyhedron of type \(\mathfrak C'\) and cut off a tetrahedron \(A'B'C'D\) at the vertex \(D\), where the points \(A',B',C'\) lie on the edges issuing from \(D\) and \(3-i\) of them coincide with the endpoint of the edge.

It is now clear that the fundamental theorem is proved and a general linear construction for every \(K\)-type found as soon as the following is proved:

\emph{By applying the processes \(\omega,\omega'\), every \(K\)-polyhedron can be reduced to a tetrahedron.}

That \(\omega\)- or \(\omega'\)-processes are always possible follows from the fact that trihedral vertices and triangular faces cannot both be absent. It is also seen that an operation with index \(i\) reduces the number of edges by \(i\), and thus effects a certain reduction when \(i>0\). But the possibility of a process with index \(i>0\) requires that the polyhedron contain \emph{incident trihedral vertices and triangular faces}. Otherwise one is restricted to \(\omega_0\)- and \(\omega_0'\)-operations\NFolio{16}{80}, under which the number of edges remains unchanged. To complete the problem, it therefore remains to prove:

\emph{If no trihedral vertex and triangular face of the \(K\)-polyhedron \(\mathfrak C\) are incident, then repeated application of \(\omega_0\)- and \(\omega_0'\)-processes nevertheless derives from \(\mathfrak C\) a \(K\)-polyhedron in which such an incidence occurs.}

Admittedly all the difficulties of this investigation are concentrated in the proof of this theorem. First some lemmas are needed concerning Eulerian complexes all of whose vertices are four-edged. Let \(\mathfrak C\) be such a complex and \(\mathfrak C_1\) an elementary complex contained in \(\mathfrak C\). Among the boundary vertices of \(\mathfrak C_1\), ones incident with one, two, and three faces can be distinguished. The complex \(\mathfrak C_1\) is called a ``\emph{spindle}'' if it has two boundary vertices incident with one face and all its other boundary vertices are incident with two faces. The figure illustrates such a spindle with the one-face boundary vertices \(A,B\). It can be shown \emph{that the complex \(\mathfrak C\) must contain spindles}. Such a spindle with \(m\) faces is called \emph{irreducible} if no proper part of it is a spindle, and \emph{minimal} (with respect to \(\mathfrak C\)) if \(\mathfrak C\) contains no spindle with fewer than \(m\) faces. If \(\mathfrak C\) contains a face \(\alpha\) with a digon, this system itself constitutes a spindle. But if attention is restricted to \emph{polyhedra} (in the sense of no. 28), thus excluding face digons, the smallest possible spindles are those consisting of two adjacent triangles. The following theorem, important for the present purpose, also holds:

\begin{center} \Fig{16-21} \end{center}

\emph{Among the faces having boundary edges in an irreducible spindle, at least two are triangles.}

Now let \(\mathfrak C\) be an arbitrary \(K\)-polyhedron. Then \(\Theta(\mathfrak C)\) (no. 29) is a \(K\)-polyhedron all of whose vertices are four-edged. The number \(m\) of faces in a minimal spindle of \(\Theta(\mathfrak C)\) is called the \emph{order number} of \(\mathfrak C\). When \(m=2\), the two triangular faces of a minimal spindle of \(\Theta(\mathfrak C)\) correspond in \(\mathfrak C\) to an incident triangular face and trihedral vertex, whereas when \(m>2\) no incidences\NFolio{16}{81} between trihedral vertices and triangular faces occur. It remains only to show that when \(m>2\), an \(\omega_0\)- or \(\omega_0'\)-process can decrease the order number. \emph{And this is always accomplished by applying the process to a trihedral vertex or triangular face of \(\mathfrak C\) corresponding in \(\Theta(\mathfrak C)\) to a triangular face lying on the boundary of a minimal spindle.}

In connection with this proof one also obtains a method for representing the \emph{coordinates of the elements of the polyhedron as rational functions of \(k+6\) independent parameters}. Apart from the pyramids,\footnote{The special position occupied here by the pyramids rests on the fact that all their vertices, edges, and faces can be transformed into themselves by collineations distinct from the identity.} which can be handled by a simple special treatment, it is expedient first to combine mutually collinear polyhedra into one class. The arrangement can then be made so that \(k-9\) parameters determine the class and, conversely, every class corresponds to a positive system of values of these parameters, while the remaining 15 parameters distinguish the polyhedra within the same class.

Finally, this also readily yields the validity of the \emph{continuity theorem} proved by V. Eberhard for trihedral polyhedra (no. 19) for \emph{every convex type}, first in \emph{projective} and then also in \emph{Euclidean} space.

\textbf{35. Division of convex trihedral polyhedra into stems and domains.} As already emphasized in no. 19, and again in discussing the proofs of the fundamental theorem in the preceding section, among convex polyhedra (or \(K\)-polyhedra) those having only trihedral vertices are distinguished by particular simplicity, for which reason their theory has in some respects advanced further than the general theory of convex polyhedra. Thus V. Eberhard treated the question \emph{under what conditions a convex trihedral polyhedron can be assembled from \(f\) faces specified by their numbers of edges}. For these polyhedra equation (12b) of no. 9 takes the form
\[3f_3+2f_4+f_5=12+f_7+2f_8+3f_9+\cdots; \tag{23}\]
it shows that \emph{one} of the numbers \(f_i(i\gtrless6)\) is determined by the others. By contrast, two such polyhedra agreeing in the numbers \(f_i(i\gtrless6)\) may differ in the number of hexagonal faces. Taking this circumstance as his point of departure, V. Eberhard\NFolio{16}{82} combines all convex trihedral polyhedra agreeing in the numbers \(f_i(i\gtrless6)\) into a ``\emph{polyhedron stem}'', and all stems for which the number
\[m=f_7+2f_8+3f_9+\cdots \tag{24}\]
has the same value into a ``\emph{domain}'' \(B_m\).\footnote{Morphologie, § 11.} Equations (24) and
\[3f_3+2f_4+f_5=12+m \tag{25}\]
show that each domain contains only finitely many stems. Eberhard proved \emph{that not only does a domain correspond to every integer \(m\geq0\), but a polyhedron stem actually corresponds to every solution of equation (23) in nonnegative integers \(f_i\)}. He does this by showing how, from polyhedra of the domain \(B_0\), the processes \(\Pi_1,\Pi_2\) (no. 29) and splittings (or fundamental constructions, no. 19) construct a polyhedron whose prescribed numbers \(f_i(i\gtrless6)\) satisfy condition (23).\footnote{Morphologie, §§ 25--28.} The number \(f_6\) of hexagons is in general not arbitrary.

Let \(\mathfrak C=\mathfrak E+\mathfrak K+\mathfrak F\) be a \(K\)-polyhedron all of whose vertices are trihedral; suppose that \(\mathfrak C\) contains the connected polyhedral subcomplexes \(\mathfrak C_i\) \((i=1,2,\ldots,q;\ q>1)\), and that every face of \(\mathfrak C\) occurs in exactly one \(\mathfrak C_i\). The number \(r_i\) of boundary polygons of \(\mathfrak C_i\) is then \(>0\); any two polyhedra \(\mathfrak C_i\) have at most boundary elements in common, and every boundary edge of a \(\mathfrak C_i\) is also a boundary edge of a second one. Now suppose a second \(K\)-polyhedron \(\mathfrak C'\), likewise with trihedral vertices throughout, exists and contains \(q\) parts \(\mathfrak C_i'\) respectively isomorphic to the polyhedra \(\mathfrak C_i\), but such that no two of them have any element (interior or boundary) in common. If \(\mathfrak S\) is the complex of the interior elements of the \(\mathfrak C_i'\) \((i=1,\ldots,q)\), then \(\mathfrak C'-\mathfrak S\) consists of one polyhedron or decomposes into several polyhedra having altogether \(\sum r_i\) boundary polygons. Following Eberhard, the polyhedron \(\mathfrak C'\) is said to be \emph{derived from \(\mathfrak C\) by ``extension'' or ``insertion''}, or also \emph{to contain} \(\mathfrak C\), while \(\mathfrak C\) is said to be \emph{contained in \(\mathfrak C'\)}. The complex \(\mathfrak C'-\mathfrak S\) is called the \emph{insertion surface}, and the segment complex in \(\mathfrak C\) formed by the boundary elements of the polyhedra \(\mathfrak C_i\) the \emph{extension net}. The extension of a convex trihedral polyhedron can be realized so that the convex solid \(\mathfrak C'\) is a part of \(\mathfrak C\), every interior vertex of a subcomplex \(\mathfrak C_i'\) is identical with the corresponding vertex of \(\mathfrak C_i\), and every face or interior edge of \(\mathfrak C_i'\) coincides with a part of the corresponding face or edge of \(\mathfrak C_i\), or with the whole of it. The extension \NFolio{16}{83}and the extension net are called \emph{elementary} when the insertion surface is composed entirely of hexagons.\footnote{Morphologie, § 14.} If an elementary extension net consists of only one polygon, it is called an \emph{elementary polygon}. Every polyhedron \(\mathfrak C\) admits elementary extensions. Thus, for example, the processes \(\Pi_1\) and \(\Pi_2\) produce \emph{elementary extensions in which the extension net comprises the entire edge complex of \(\mathfrak C\)}. Since all polyhedra derived from \(\mathfrak C\) by elementary extension belong to the same stem as \(\mathfrak C\), every polyhedron stem must contain ``\emph{irreducible polyhedra}'' (or ``\emph{stem polyhedra}''), that is, polyhedra not derivable from others by elementary extension.

\emph{The number of irreducible polyhedra in a stem is always finite.}\footnote{Morphologie, § 29. The \emph{division of a polyhedron stem into families} intended to correspond to the individual \emph{stem polyhedra} is, however, \emph{illusory}, since one and the same polyhedron may be derivable from different stem polyhedra.}

This theorem is a principal result of the Morphologie; its proof requires extensive investigations, especially into the nature of insertion surfaces composed of hexagons, the so-called \emph{hexagonoids} (no. 55).

\section*{IV. Polyhedra in Higher-Dimensional Spaces.}

\textbf{36. General formation of concepts.} The general theory of polyhedra (or \emph{polytopes}) in \(n\)-dimensional space \(R_n\) is still little developed. As regards definitions, an even greater variety of conceptual formations is possible here than in \(R_3\). It seems simplest to begin by generalizing the concepts introduced in nos. 22--24.\footnote{For what follows compare: E. Steinitz, Berlin. Math. Ges. 7 (1908), pp. 29--49.} An \emph{ordered \((n-1)\)-dimensional complex} \(\mathfrak C\) is then to mean a system of elements \(\mathfrak a\), to each of which a \emph{dimension} \([\mathfrak a]\) is assigned that may be \(0,1,2,\ldots,n-1\), and among whose pairs \emph{incident} and \emph{nonincident} pairs are distinguished. It is required that every element be incident with itself but with no other element of the same dimension, and that if \(\mathfrak b\) is incident with \(\mathfrak a\) and \(\mathfrak c\), and \([\mathfrak a]>[\mathfrak b]>[\mathfrak c]\), then \(\mathfrak a\) is always incident with \(\mathfrak c\). --- The concepts of \emph{isomorphism, type, reciprocity, path}, and \emph{connection} are then defined exactly as before. --- \emph{Completely connected} will be the designation for an ordered complex \(\mathfrak C\) containing elements of all \NFolio{16}{84}dimensions \(0,\ldots,n-1\) if the following conditions also hold:

1. If \([\mathfrak a]\geq2\) (or \([\mathfrak a]\leq n-3\)), there exist elements incident with \(\mathfrak a\) of every dimension \(<[\mathfrak a]\) (or \(>[\mathfrak a]\)); and these form a connected complex.
2. If \(\mathfrak a\) is incident with \(\mathfrak b\) and \([\mathfrak a]\geq[\mathfrak b]+3\), then there exist elements of every dimension \(<[\mathfrak a]\) and \(>[\mathfrak b]\) simultaneously incident with \(\mathfrak a\) and \(\mathfrak b\), and these form a connected complex. --- Finally, a \emph{polyhedral} complex will be required to possess elements of all dimensions \(0,1,\ldots,n-1\); every element of dimension 1 (each segment) must be incident with \emph{two} elements of dimension 0 (vertices); every element of dimension \(n-2\) must be incident with 1 or 2 elements of dimension \(n-1\) (always 2 if the complex is to be called closed); and, finally, for two incident elements \(\mathfrak a,\mathfrak b\) with \([\mathfrak a]=[\mathfrak b]+2\), there must be exactly 2 elements of dimension \([\mathfrak b]+1\) incident with both \(\mathfrak a\) and \(\mathfrak b\). --- Here too, however, the concept of \emph{polyhedral complex} is to be further restricted by the requirements of \emph{finiteness} and \emph{complete connectedness}.

If one wishes to generalize to \(R_n\) the conception of an \emph{ordinary} polygon or polyhedron as a \emph{surface region} or \emph{spatial region}, one can proceed inductively. Assuming the \((n-1)\)-dimensional ordinary polyhedron already defined, define the \(n\)-dimensional one as a region of \(R_n\) whose boundary is formed by a finite number of \((n-1)\)-dimensional ordinary polyhedra \(\mathfrak a^{(n-1)}\), although some supplementary conditions must still be added. It will be required that these \((n-1)\)-dimensional polyhedra, together with their boundary configurations of lower dimension, form a system satisfying the conditions of a completely connected polyhedral complex; and that a point \(P\) of \(R_n\) occurring in a \(q\)-dimensional boundary element \(\mathfrak a^{(q)}\), but in none of lower than \(q\) dimensions, occur only in those elements of dimensions \(\geq q\) that are incident with \(\mathfrak a^{(q)}\) according to the conditions of the complex \(\mathfrak C\).

The \emph{general} concept of polyhedron, as defined for \(n=3\) at the beginning of no. 8, can be formulated for arbitrary \(n\) as a system of points, lines, planes, \(\ldots\), \((n-1)\)-dimensional linear manifolds of \(R_n\), whose incidence relations correspond to those of a polyhedral complex \(\mathfrak C\). With reference to the definition of the indicatrix given below, it may be noted at once that when the indicatrix is nonreversible, \NFolio{16}{85}\emph{Möbius's definition of volume} can also be transferred to these general polyhedra of \(R_n\).

The boundary or surface of the ordinary \(n\)-dimensional polyhedron is an \((n-1)\)-dimensional manifold \(F\). If the ordinary polyhedron is no longer understood as the \emph{spatial region} of \(R_n\) but as its \emph{boundary}, then the next more general kind of polyhedron is reached by retaining only the requirements that every \((n-1)\)-dimensional element \(\mathfrak a^{(n-1)}\) be an ordinary polyhedron in the former sense and, together with its boundary elements of lower dimension, satisfy the requirements of a polyhedral complex. Exactly as in the case \(n=3\) (no. 12, 1), one can then distinguish two \emph{sides} at every point of such a polyhedron and define the \emph{continuation of the side}; this leads to the distinction between \emph{one-sided} and \emph{two-sided} polyhedra. The proof that an ordinary polyhedron divides \(R_n\) into two parts was given by Lilly Hahn\Fn{120a}{Monatsh. Math. Phys. 25 (1914), p. 303.} and O. Veblen.\Fn{120b}{Am. Trans. 14, p. 65.}

For \(n>3\), however, an essential difference from the case \(n=3\) appears (even if attention is restricted to ordinary polyhedra). For whereas when \(n=3\) the neighborhood belonging to the manifold \(F\) of every point of \(F\) is \emph{disk-like}, that is, it can be mapped one-to-one and continuously onto the interior of a circle, for \(n>3\) the neighborhood of every point need not be \emph{ball-like}. (When \(n=4\), exceptions may occur at the vertices. Cf. III A B 3 (Dehn--Heegaard), pp. 162 and 183.) Thus requiring every point of \(F\) to have a ball-like neighborhood narrows the concept of polyhedron again. It is then expedient also to require the polyhedral elements of the different dimensions to be ball-like.

A corresponding remark applies to the \emph{combinatorial} concept of a \emph{polyhedral complex}. In the case \(n=3\), its significance rests on its realizability (not by a plane-faced polyhedron, to be sure, but) by a two-dimensional manifold \(F\) in which every point has a disk-like neighborhood and every face of the complex corresponds to a disk-like region of \(F\). The analogous statement no longer holds for \(n>3\). Thus, if analogous realizability is required here too, new conditions must be added to the combinatorial ones already given. For \(n>4\), however, finding a complete system of conditions is still an unsolved problem.\footnote{For \(n=4\) it suffices to add the following conditions: the elements incident with an element of dimension 3 shall form an Eulerian complex; the elements incident with a vertex shall form a complex reciprocal to an Eulerian or elementary complex according as the vertex is an interior or boundary vertex.}

\NFolio{16}{86}Individual conditions can nevertheless be formulated easily. \emph{One} such condition is suggested by considering \emph{incidence groups}. This term now means a system of \(n\) elements \(\mathfrak a^{(0)},\mathfrak a^{(1)},\ldots,\mathfrak a^{(n-1)}\) of the polyhedral complex, of dimensions \(0,1,\ldots,n-1\), all mutually incident. Two such groups are called \emph{adjacent} when they have \(n-1\) elements in common. It is now to be required that all incidence groups containing a fixed element \(\mathfrak a\) can be distributed into two classes such that \emph{adjacent} groups always belong to \emph{different classes}.\footnote{It is necessary to impose this requirement only in the cases \([\mathfrak a]=0\) and \([\mathfrak a]=n-1\), since it is then satisfied for all others as well. In what follows, a polyhedral complex is always understood to satisfy the new condition too.} These two classes are called the \emph{indicatrices of \(\mathfrak C\) at the place \(\mathfrak a\)}. The \emph{continuation of the indicatrix} along a path can then be defined exactly as in the case \(n=3\). Whether two indicatrices can be distinguished on the \emph{whole} complex again depends on the possibility of distributing all incidence groups into two classes so that adjacent groups belong to different classes.

For many investigations the conditions thus far imposed on polyhedral complexes are sufficient; for example, for the general definition of the concept of \emph{side}.\footnote{The definitions of \emph{side} and \emph{continuation of the side} (loc. cit.\textsuperscript{120}) are formulated so that, in cases where the complexes are realized by manifolds, they agree with the intuitive conception. The concept of side is introduced there as a special case of a \emph{more general} concept expressing a relation between a manifold of \(\nu\) dimensions and one of \(\nu+p\) dimensions containing it. When \(p=1\), this is precisely the \emph{side}; when \(p=2\), it may appropriately be called the \emph{sense of screw}.} If \(\mathfrak C\) is an \((n-1)\)-dimensional polyhedral complex and \(\mathfrak C'\) an \((n-2)\)-dimensional polyhedral subcomplex of \(\mathfrak C\), then at every place (every element) of \(\mathfrak C\)\Sic{16-25} two sides with respect to \(\mathfrak C\) can be distinguished. Along a path lying in \(\mathfrak C'\), the side is continued in a definite way. Given a \emph{closed} path \(w\) in \(\mathfrak C'\), this occasions an examination, on traversing \(w\), of the behavior of: first, the \emph{indicatrix of \(\mathfrak C'\)}; second, the \emph{indicatrix of \(\mathfrak C\)}; and third, the \emph{side of \(\mathfrak C'\) with respect to \(\mathfrak C\)}. In all three cases the question is whether or not one returns to the indicatrix or side from which one started. The theorem holds that the answer is either affirmative in all three cases, or \NFolio{16}{87}affirmative in one case and negative in the other two. Thus four combinations are possible, and all four actually occur. \emph{This theorem governs the relations between side and indicatrix.} --- If two indicatrices can be distinguished on the whole complex \(\mathfrak C\), then the first and third questions always have the same answer. This is the basis for the fact that in \emph{Euclidean} \(n\)-dimensional space, and likewise \emph{for odd \(n\) in projective space}, one-sided and two-sided manifolds are identical with those having reversible and nonreversible indicatrix, respectively.

Some simple examples may illustrate what has been said. --- A simple example of a manifold appearing sometimes one-sided and sometimes two-sided is the line of projective geometry. It is \emph{one-sided within the projective plane and two-sided within a ruled surface of the second order}. --- Take 8 points \(1,\ldots,8\) in general position in \(R_7\). Then the 8 tetrahedra
\[ 1234,\ 2345,\ 3456,\ 4567,\ 5678,\ 6781,\ 7813,\ 8132 \]
constitute a three-dimensional manifold \(\mathfrak M^{(3)}\) with boundary \(\mathfrak M^{(2)}\) composed of 16 triangles
\[ \begin{gathered} 124,\ 134,\ 235,\ 245,\ 346,\ 356,\ 457,\ 467,\ 568,\ 578,\\ 671,\ 681,\ 783,\ 713,\ 812,\ 832 \end{gathered} \]
Considering \(\mathfrak M^{(3)}\) within a larger three-dimensional manifold (which can also readily be taken closed), one sees that \(\mathfrak M^{(2)}\) is a \emph{two-sided} surface in it, since the inner side facing the solid \(\mathfrak M^{(3)}\) can be distinguished from the outer. The manifold \(\mathfrak M^{(2)}\) can be mapped continuously into (\emph{Euclidean}) \(R_3\). But since, as is shown for example by the cyclic sequence of triangles
\[ 352,\ 254,\ 457,\ 875,\ 783,\ 238,\ 325 \]
\(\mathfrak M^{(2)}\) has a reversible indicatrix, the image surface will be \emph{one-sided}.

\emph{All manifolds can appear two-sided};\footnote{Let \(\mathfrak M^{(n-1)}\) be an arbitrary \((n-1)\)-dimensional manifold and \(\mathfrak K\) a circle. Every pair \((P,Q)\) consisting of a point \(P\) of \(\mathfrak K\) and a point \(Q\) of \(\mathfrak M^{(n-1)}\) may be regarded as a point of a new \(n\)-dimensional manifold \(\mathfrak M^{(n)}\). Hold a point \(P=P_0\) fixed while \(Q\) traverses \(\mathfrak M^{(n-1)}\). Then \((P_0,Q)\) describes a manifold \(\mathfrak M_1^{(n-1)}\) lying in \(\mathfrak M^{(n)}\), equivalent in the sense of analysis situs to \(\mathfrak M^{(n-1)}\), and \emph{two-sided in \(\mathfrak M^{(n)}\)}. The two parts into which a neighborhood of \(P_0\) on \(\mathfrak K\) is divided by \(P_0\) correspond to the two \emph{sides of \(\mathfrak M_1^{(n-1)}\) within \(\mathfrak M^{(n)}\)}.} most can also appear one-sided. Among the two-dimensional manifolds, those of genus\NFolio{16}{88} 0 that are closed or have only one boundary (Eulerian and elementary complexes) are the only ones that appear two-sided within \emph{every} three-dimensional manifold.

\textbf{37. Convex polytopes: elementary and topological investigations.} In \(R_n\), as in \(R_3\), it is chiefly the \emph{convex} polyhedra that have been treated. The simplest polytope, the ``\emph{simplex}'', with \(n+1\) vertices and the same number of bounding \((n-1)\)-dimensional cells, is the generalization of the triangle and tetrahedron. This and several others, such as the generalizations of the parallelepiped and prism, have often been treated elementarily. (See especially P. H. Schoute, Mehrdimensionale Geometrie II, Leipzig 1905.) An \(n\)-dimensional convex polytope can be projected from an exterior point onto one of its bounding \(R_{n-1}\)'s in such a way that the \((n-1)\)-dimensional boundary polytope lying in it is filled by the projections of the others. This gives a graphic representation of four-dimensional polyhedra by their projections in \(R_3\).\footnote{The Schlegel models mentioned in no. 50 are constructed in this way.}

If \(a_k\) denotes the number of \(k\)-dimensional elements of an \(n\)-dimensional convex polyhedron, and \(a_n=1\) is set, then the relation
\[\sum_{k=0}^{n}(-1)^k a_k=1, \tag{26}\]
holds, the \emph{generalization of Euler's formula} (3) \emph{to \(R_n\)}, probably first derived by L. Schläfli.\footnote{Theorie der vielfachen Kontinuität, 1850--1852; Schweiz. Naturf. Ges. Denkschr. 1901.}

In other respects, however, the theory of convex polyhedra, as regards \emph{topological} questions, is already much more difficult in \(R_4\) than in \(R_3\). Some noteworthy differences may be emphasized. Whereas in \(R_2\) and \(R_3\) only the triangle and tetrahedron, respectively, have the property that all edges or boundary faces are mutually adjacent, already in \(R_4\) there are convex polyhedra with arbitrarily large numbers of three-dimensional boundary cells having the same property. These all belong to the category of polytopes in which only four edges (and hence also only 4 spatial boundary cells) pass through each vertex. M. Brückner made some investigations of these, in particular deriving the four-edged polytopes through those having 8 cells and representing their projections onto \(R_3\).\footnote{Amsterdam Verh. d. Kon. Akad. (1. Sect.) 10 (1909), no. 1.} Between the numbers \(e,k,f,r\) of vertices, edges, \NFolio{16}{89}faces, and spatial cells of a four-edged polytope there are the relations
\[ k=2e,\qquad f=e+r. \]
This raises the question of which pairs of numbers \(e,r\) actually occur. Clearly \(r\geq5\). Brückner states the conditions
\[ 3r-10\leq e\leq\frac{r(r-3)}{2}, \]
the second of which, \(e\leq\frac{r(r-3)}{2}\), follows readily; and he shows that, after \(r\) has been chosen, \(e\) can take either of the two values \(3r-10\) and \(\frac{r(r-3)}{2}\).\footnote{When \(e=\frac{r(r-3)}{2}\), one has \(f=\frac{r(r-1)}{2}\), from which it is readily seen that all spatial cells are adjacent.} It can further be shown that \(e\) can also take every \emph{intermediate value}. For the asserted inequality \(e\geq3r-10\), on the other hand, no adequate proof has been given, although several considerations make it probable.

\textbf{38. Convex bodies.} In what follows, whenever a convex polyhedron in \(R_n\) is mentioned, the \(n\)-dimensional \emph{region of space} bounded by planes is meant. A plane in \(R_n\) means an \((n-1)\)-dimensional linear manifold, that is, a point set defined by a linear equation between the Cartesian coordinates of a point. To characterize the position of \emph{convex polyhedra} among \emph{convex bodies}, some general discussion is necessary.\footnote{For what follows compare: H. Minkowski, Theorie der konvexen Körper, insbesondere Begründung ihres Oberflächenbegriffs (Nachlaß), Ges. Abhandl. 2, pp. 131--229; also Geometrie der Zahlen, Leipzig 1893. --- E. Steinitz, Bedingt konvergente Reihen und konvexe Systeme, J. f. Math. 143 (1913), pp. 128--175; 144 (1914), pp. 1--40; 146 (1915), pp. 1--52. --- C. Carathéodory, Über d. Variabilitätsber. der Fourierschen Konst. usw., Rend. di Palermo 32 (1911).}

A point set \(\mathfrak P\) in (Euclidean) \(R_n\) is called \emph{convex} if the segment joining any two points of \(\mathfrak P\) is always wholly contained in \(\mathfrak P\). If \(\mathfrak P\) is any point set, there always exist convex point sets containing \(\mathfrak P\) (for example, the set of all points of \(R_n\)). Among them there is a \emph{smallest} one, \(\overline{\mathfrak P}\); a point \(A\) belongs to \(\overline{\mathfrak P}\) if every convex set containing \(\mathfrak P\) also contains \(A\). If \(\mathfrak P\) is \emph{closed} and \emph{bounded} (enclosable in a sphere, lying wholly at finite distance), the same is true of \(\overline{\mathfrak P}\). If it is further assumed that not all points of \(\mathfrak P\) lie in a plane, then \(\overline{\mathfrak P}\) can also be determined by means of the \emph{supporting planes} of \(\mathfrak P\). A plane \(\alpha\) is so called if it contains at least \emph{one} point of \(\mathfrak P\) and \NFolio{16}{90}has all points of \(\mathfrak P\) not lying in it on the same side.\footnote{Geom. d. Zahlen, § 8.} Associated with such a plane \(\alpha\) is a definite \emph{half-space} containing \(\mathfrak P\), bounded by \(\alpha\), with all points of \(\alpha\) also counted as belonging to it. \(\overline{\mathfrak P}\) consists of all points common to all half-spaces belonging to the supporting planes of \(\mathfrak P\).

If \(\mathfrak P\) consists of finitely many points and they do not all lie in a plane, then \(\overline{\mathfrak P}\) is a convex \emph{polyhedron}. Every vertex of \(\overline{\mathfrak P}\) occurs in \(\mathfrak P\); conversely, a point of \(\mathfrak P\) is a vertex if a supporting plane of \(\mathfrak P\) can be passed through it that contains no other point of \(\mathfrak P\). A plane \(\alpha\) is a \emph{bounding plane} of the polyhedron \(\overline{\mathfrak P}\) if it is a supporting plane of \(\mathfrak P\) and is uniquely determined by the points of \(\mathfrak P\) lying in it. The plane \(\alpha\) then contains a \emph{boundary cell} of \(\overline{\mathfrak P}\), which is an \((n-1)\)-dimensional convex polyhedron. The \((n-1)\)-dimensional boundary cells are themselves bounded by \((n-2)\)-dimensional convex polyhedra, and so on. In this way one obtains the \emph{(boundary) elements of the different dimensions}. A \(d\)-dimensional linear manifold \(\mathfrak M^{(d)}\) contains a \(d\)-dimensional element if it is uniquely determined by the points of \(\mathfrak P\) lying in it and a supporting plane can be passed through it containing no points of \(\mathfrak P\) other than those occurring in \(\mathfrak M^{(d)}\).

A point set \(\mathfrak P\) is called \emph{\(d\)-dimensional} if the smallest linear manifold \(\mathfrak M(\mathfrak P)\) containing \(\mathfrak P\) is \(d\)-dimensional. A point \(P\) of \(\mathfrak P\) is called an \emph{interior} point of \(\mathfrak P\) if all points of \(\mathfrak M(\mathfrak P)\) whose distance from \(P\) is less than some fixed positive magnitude belong to \(\mathfrak P\). The point \(P\) is called a \emph{relatively interior point} of \(\mathfrak P\) if it is an interior point of a segment belonging wholly to \(\mathfrak P\). (Thus every \emph{interior} point is also a \emph{relatively interior} one.) Every convex point set containing more than one point has interior points.

A \emph{convex body of \(R_n\)} is any \emph{\(n\)-dimensional, convex, closed}, and \emph{bounded point set}. In \emph{projective} \(R_n\), a \emph{convex body} means a point set that can be transformed by a collineation into a convex body of Euclidean \(R_n\). With respect to a convex body \(\mathfrak K\), the points of space fall into three classes: 1. \emph{interior} points of \(\mathfrak K\); 2. \emph{surface} points; 3. \emph{exterior} points, that is, points not belonging to \(\mathfrak K\). Likewise the planes (and all linear manifolds) fall into three \NFolio{16}{91}classes: 1. \emph{exterior} planes, which contain no point of \(\mathfrak K\); 2. \emph{supporting} planes, which contain at least one surface point but no interior point; and 3. \emph{cutting} planes. Through every surface point (and likewise through every supporting manifold) there passes at least one supporting plane. Through every exterior point (every exterior manifold) there pass supporting and exterior planes. A supporting plane \(\eta\) is called a \emph{tangent plane} if through every \((n-2)\)-dimensional linear manifold lying in \(\eta\) one can pass a plane that intersects the body and forms with \(\eta\) an angle smaller than any prescribed positive magnitude.\footnote{On the general concept of a tangent manifold, see J. f. Math. 146 (1915), p. 16.} Through every surface point there passes at least one tangent plane. Every supporting plane contains at least one \emph{extreme} point of \(\mathfrak K\), that is, a point that is not relatively interior. If \(\mathfrak E\) is the system of extreme points of \(\mathfrak K\) and \(\mathfrak P\) any point set, then the necessary and sufficient condition for \(\overline{\mathfrak P}=\mathfrak K\) is that \(\mathfrak P\) be contained in \(\mathfrak K\) and contain \(\mathfrak E\).

Under a correlation, the system of planes that do not intersect \(\mathfrak K\) is transformed into a convex body \(\mathfrak K_1\), lying wholly at finite distance if an interior point of \(\mathfrak K\) is assigned to the plane at infinity. The following concepts then prove \emph{dual}: interior point and exterior plane, surface point and supporting plane, exterior point and cutting plane, extreme point and tangent plane.

For a convex \emph{polyhedron}, the extreme points are identical with the vertices and the tangent planes with the bounding planes. The \emph{convex polyhedra} are characterized among \emph{convex bodies} by either of the two properties: 1. they have \emph{only finitely many extreme points}; 2. they have \emph{only finitely many tangent planes}.

In accordance with the dualistic nature of convex bodies, H. Minkowski introduced two analytic representations for them. Let an interior point \(O\) of the convex body \(\mathfrak K\) be chosen as the origin of coordinates. The \emph{distance function}\footnote{Ges. Abh. 2, p. 131 ff.; similarly already in Geom. d. Zahlen.} of \(\mathfrak K\) is the function \(f(P)=f(x_1,\ldots,x_n)\) that equals 0 when the point \(P=(x_1,\ldots,x_n)\) coincides with \(O\), and otherwise is represented by the positive ratio \(\frac{OP}{OP_1}\), where \(P_1\) denotes the point at which the ray issuing from \(O\) and containing \(P\) meets the surface of \(\mathfrak K\). The \emph{supporting-plane function}\footnote{Ibid., p. 144 ff.} \(H(u_1,\ldots,u_n)\) is defined as the maximum of the linear form \NFolio{16}{92}\(u_1x_1+\cdots+u_nx_n\) over all points \(P=(x_1,\ldots,x_n)\) of \(\mathfrak K\). According as \(f(P)<1,=1,>1\), the point \(P\) lies inside, on the surface of, or outside \(\mathfrak K\); according as \(H(u_1,\ldots,u_n)<1,=1,>1\), the plane \(u_1x_1+\cdots+u_nx_n=1\) is cutting, supporting, or exterior. Of two convex bodies reciprocal-polar with respect to the unit sphere about \(O\), each has the distance function of the other as its supporting-plane function. The characteristic properties of the function \(f\) are
\Li{1.}{\(f(x_1,\ldots,x_n)\geq0\), and it is \(=0\) only when \(x_1=x_2=\cdots=x_n=0\),}
\Li{2.}{\(f(tx_1,\ldots,tx_n)=t f(x_1,\ldots,x_n)\) for \(t>0\),}
\Li{3.}{\(f(x_1,\ldots,x_n)+f(x'_1,\ldots,x'_n)\geq f(x_1+x'_1,\ldots,x_n+x'_n)\),}
\noindent that is, every function having these properties is the distance function of a definite convex body. The function \(H\) has the same characteristic properties with respect to \(u_1,\ldots,u_n\).

H. Brunn found a theorem on convex bodies important for many applications:

Let \(\alpha,\beta,\gamma\) be 3 parallel planes, the middle one \(\beta\) dividing the distance between the other two in the ratio \(t:(1-t)\) and intersecting the convex \(n\)-dimensional body \(\mathfrak K\), while the other two intersect or support it; and let \(A,B,C\) be the \((n-1)\)-dimensional contents of the sections. Then
\[\sqrt[n-1]{B}\geq(1-t)\sqrt[n-1]{A}+t\sqrt[n-1]{C}. \tag{27}\]
Equality holds when the part of the body between \(\alpha\) and \(\gamma\) is a cylinder, cone, or truncated cone that at the same time is the smallest convex point set containing \(A\) and \(C\), \Sperr{and only in this case}.\footnote{H. Brunn, Über Ovale und Eiflächen, Diss. München 1887, p. 23; Über Kurven ohne Wendepunkte, Hab. München 1889, p. 50; report on the paper Exakte Grundlagen für eine Theorie der Ovale, Bayr. Akad. d. Wiss., Sitzungsber. d. math.-phil. Kl. 24 (1894), p. 101. H. Minkowski, Geom. d. Zahlen, §§ 56, 57; the last part of the theorem, marked in the text by spaced type, is rigorously proved here for the first time.}

\textbf{39. Ray systems.} Here a \emph{ray} means a half-line issuing from a point \(O\), the \emph{origin}. Two rays with the same origin and opposite directions are called \emph{opposite rays}. \emph{Ray system} means a system of rays with the same origin. A ray system \(\mathfrak S\) is called \emph{omnidirectional} if on each side of every plane through the origin there lies at least one ray of \(\mathfrak S\); in other words, if \(\mathfrak S\) has no supporting plane. \NFolio{16}{93}Make the origin the origin of a rectangular coordinate system and determine each ray \(s_i\) by its \(n\) direction cosines \(\alpha_{i1},\ldots,\alpha_{in}\). The condition for a system of \(f\) rays \(s_1,\ldots,s_f\), not lying in one plane, to be omnidirectional is: it must be possible to determine \(f\) positive numbers \(c_1,\ldots,c_f\) such that
\[ \sum_{i=1}^{f}c_i\alpha_{ik}=0\qquad(k=1,\ldots,n) \]
A ray system is called \emph{convex} if the set of points on its rays is convex. To every ray system \(\mathfrak S\) there belongs a \emph{smallest convex ray system containing \(\mathfrak S\)}, \(\overline{\mathfrak S}\), with the same origin. It comprises all rays from the origin (fills the whole space) if and only if \(\mathfrak S\) is omnidirectional.

The Euclidean \(R_n\) is divided by \(f\) planes \(\eta_1,\ldots,\eta_f\) into a number of polyhedral regions. Such a region \(\mathfrak G\) is determined when a point \(O\), lying on none of the planes \(\eta_i\), is specified as belonging to \(\mathfrak G\). The boundary of \(\mathfrak G\) is to be counted as belonging to \(\mathfrak G\). The region \(\mathfrak G\) has \(f\), or fewer than \(f\), boundary faces and, if it does not extend to infinity, represents a \emph{convex polyhedron}. The \emph{normal system (system of perpendiculars)} of \(\mathfrak G\) is the ray system \(\mathfrak S\), determined up to translation, whose rays have the directions of the outward normals to the bounding planes. If \(\mathfrak G\) is a polyhedron (and thus bounded), then \(\mathfrak S\) is omnidirectional, and conversely. On the other hand, every finite omnidirectional ray system is the normal system of convex polyhedra.

Every \emph{infinite} omnidirectional ray system contains a \emph{finite} omnidirectional subsystem; such a system consists of at least \(n+1\) rays (the normal system of the simplex). In general one can find in an omnidirectional ray system \(\mathfrak S\) \(n+1\) rays that already form an omnidirectional system; if this is not the case, \(\mathfrak S\) is called \emph{simplex-free}. An omnidirectional ray system \(\mathfrak S\) is called \emph{irreducible} if no ray can be removed without destroying omnidirectionality. In this case \(\mathfrak S\) consists of at most \(2n\) rays, and when this number is attained it represents the normal system of a parallelepiped. A \emph{complete omnidirectional simplex-free ray system} is one to which no ray can be added without its ceasing to be simplex-free. --- In general a convex \(f\)-hedron \(\mathfrak P\), \(f>n+1\), can be derived from an \((f-1)\)-hedron by a plane cut (no. 18). An exception occurs only when the normal system \(\mathfrak N\) of \(\mathfrak P\) is irreducible. Likewise, the \(f\)-hedron \(\mathfrak P\) can be derived by \(f-n-1\) plane cuts from a simplex, except when \(\mathfrak N\) is simplex-free.

\NFolio{16}{94}In \(R_3\) there are only the following irreducible omnidirectional ray systems: the normal system 1. of the tetrahedron; 2. of the triangular prism; 3. of the roof polyhedron; 4. of the parallelepiped. Here \emph{roof polyhedron} means a polyhedron of the type of the triangular prism which, like it, has three parallel edges, but of which only two are equal while the third is shorter and may shrink to a point, producing a pyramid with a parallelogram as base. --- Further, in \(R_3\) there are three kinds of \emph{complete tetrahedron-free omnidirectional} ray systems: the first consists of all rays from the origin \(O\) lying in a plane \(\eta\), and two opposite rays; the second, of the rays in two half-planes having an interior ray \(s\) in common, and its opposite ray \(s'\); the third, of three pairs of opposite rays \(aa',bb',cc'\), not all belonging to one plane, and the rays within the plane angles \((a',b'),(b',c'),(c',a')\). Correspondingly, three classes of tetrahedron-free \emph{polyhedra} can be distinguished; the first comprises the prisms, while the polyhedra of the other two classes can be represented as intersections of two and three prisms, respectively. The parallelepiped is the only polyhedron that can be obtained neither from a tetrahedron by \(f-4\), nor from a pentahedron by \(f-5\), plane cuts.\footnote{E. Steinitz, Arch. Math. Phys. (3) 14 (1908), pp. 1--48.}

\textbf{40. Convex polyhedra with given normal directions.}\footnote{H. Minkowski, Allgemeine Lehrsätze über die konvexen Polyeder, Götting. Nachr. (1897), pp. 198--219 = Ges. Abh. 2, pp. 103--121.} Let \(\mathfrak S\) be an omnidirectional ray system in \(R_n\), with origin \(O\), consisting of \(f\) rays \(s_i\), \(i=1,\ldots,f\), with direction cosines \(\alpha_{i1},\ldots,\alpha_{in}\). The totality of convex polyhedra having \(\mathfrak S\) as normal system forms a unity important in several respects, including from the standpoint of crystallography.\footnote{Starting from crystallography, E. v. Fedorow was led to this system, which he introduces under the name polyhedron species: Elemente der Gestaltenlehre, Zeitschr. f. Krist. u. Min. 21 (1893), pp. 679--694.} By translating such a polyhedron, one can arrange that the point \(O\) lies in its interior. Combine into a system \(S\) the polyhedra with normal system \(\mathfrak S\) satisfying this condition.\footnote{This and several other conventions differing from Minkowski's serve only to simplify the presentation.} The rays of \(\mathfrak S\) then appear as the perpendiculars from \(O\) to the bounding planes of the polyhedron. The polyhedron is determined by the lengths \(r_1,\ldots,r_f\) of these perpendiculars and is therefore denoted by \(\mathfrak P(r_1,\ldots,r_f)\), \NFolio{16}{95}or more briefly \(\mathfrak P(r_i)\). The \(r_i\) are positive. Conversely, given \(f\) positive numbers \(r_i\), they determine \(f\) planes \(\eta_i\) cutting the rays \(s_i\) perpendicularly at distances \(r_i\); and the points that can be reached from \(O\) without crossing the planes \(\eta_i\) form a convex polyhedron \(\mathfrak P\). But \(\mathfrak P\) belongs to \(S\) only when all \(f\) planes \(\eta_i\) actually become bounding planes of \(\mathfrak P\), as occurs, for example, when all \(r_i\) are equal. Otherwise, if some of the \(\eta_i\) lie outside \(\mathfrak P\) or merely support \(\mathfrak P\), the normal system of \(\mathfrak P\) is only a part of \(\mathfrak S\).

The polyhedra in \(S\) are not in general all isomorphic. Let \(\mathfrak P\) be a polyhedron in \(S\) with vertices \(A_1,\ldots,A_e\), and let \(\mathfrak S_i\) denote the part of \(\mathfrak S\) comprising the normals to the planes through \(A_i\). Then the convex ray systems \(\overline{\mathfrak S}_1,\ldots,\overline{\mathfrak S}_e\)\footnote{The bar over the letter means, as before, the smallest containing convex set.} fill the whole space without having interior rays in common. The \emph{type} is determined only by the way the rays of \(\mathfrak S\) are grouped into the systems \(\mathfrak S_i\).

If \(V=V(r_i)\) denotes the volume of the polyhedron \(\mathfrak P(r_i)\) and \(F_i\) the content of the face normal to the ray \(s_i\), then
\[nV=F_1r_1+\cdots+F_fr_f, \tag{28}\]
\[dV=F_1\,dr_1+\cdots+F_f\,dr_f, \tag{29}\]
\[F_1\alpha_{1k}+\cdots+F_f\alpha_{fk}=0\qquad(k=1,\ldots,n). \tag{30}\]

The positive systems of values \(r_i\) corresponding to polyhedra \(\mathfrak P(r_i)\) of the system \(S\), interpreted as coordinates in an \(f\)-dimensional space, form a convex point set. Further, take a space \(R_{f+1}\) of \(f+1\) dimensions with coordinates \(r_1,\ldots,r_f,w\), and at every point \(r_1,\ldots,r_f,0\) of the plane \(w=0\) corresponding to a polyhedron \(\mathfrak P(r_i)\) in \(S\), erect a perpendicular of length \(\sqrt[n]{V(r_i)}\). Application of Brunn's theorem (no. 38) shows that the point set \(\mathfrak W\) filled by these perpendiculars is also convex. The endpoints of the perpendiculars form an \(f\)-dimensional surface \(\mathfrak B\) of \(R_{f+1}\), whose points correspond one-to-one to the polyhedra in \(S\). At every point \(\mathfrak B\) has a tangent plane, which is at the same time the \emph{unique} supporting plane of \(\mathfrak W\). Its equation
\[nV^{\frac{n-1}{n}}\bar w=F_1\bar r_1+\cdots+F_f\bar r_f, \tag{31}\]
where \(\bar r_1,\ldots,\bar r_f,\bar w\) are the variable coordinates, while \(F_1,\ldots,F_f,V\) denote the contents of the faces and the volume of the polyhedron \(\mathfrak P(r_i)\) corresponding to the point of \(\mathfrak B\), is obtained from (28), (29), \NFolio{16}{96}on also observing that the point set \(\mathfrak W\), when the origin is included, is formed entirely of rays through that point. Plane (31) touches \(\mathfrak B\) at all points corresponding to polyhedra in \(S\) homothetic to \(\mathfrak P(r_i)\), that is, similar and similarly situated (with an external center of similitude), and intersects the plane \(w=0\) in an \((f-1)\)-dimensional manifold with equation
\[F_1\bar r_1+\cdots+F_f\bar r_f=0. \tag{32}\]
No other tangent plane of \(\mathfrak B\) passes through this manifold. The coefficients \(F_i\) occurring in (32) are positive and satisfy relations (30). Conversely, however, it is also found that if any positive values satisfying conditions (30) are substituted for the \(F_i\) in (32), a tangent plane to \(\mathfrak B\) can be passed through the represented manifold. One further concludes:

1. \emph{Up to translation, a convex polyhedron is determined by its normal system \(\mathfrak S\) and the contents \(F_i\) of its faces. These are subject only to the conditions that they be positive and satisfy equations (30).}\footnote{A second proof is given by Minkowski in ``Volumen und Oberfläche'', Math. Ann. 57 (1903), pp. 447--495; Ges. Abh. 2, pp. 230--276, § 9.}

Alongside the polyhedron \(\mathfrak P(r_i)\), to which the quantities \(F_i,V\) occurring in (31) refer, consider a second \(\mathfrak P(r'_i)\) with volume \(V'\) and surface area \(F'\), and in \(R_{f+1}\) erect at the point \(r'_1,\ldots,r'_f,0\) of the plane \(w=0\) the perpendicular. This cannot be cut by the tangent plane (31) in the interior of the region \(\mathfrak W\). The segment \(w'\) cut off on this perpendicular is therefore \(\geq\sqrt[n]{V'}\), and if \(\mathfrak P(r'_i)\) is not homothetic to \(\mathfrak P(r_i)\), then
\[w'>\sqrt[n]{V'}. \tag{33}\]
On the other hand, (31) gives for \(w'\) the value
\[ w'=\frac{F_1r'_1+\cdots+F_fr'_f}{nV^{\frac{n-1}{n}}}. \]
Now take in particular \(r'_1=r'_2=\cdots=r'_f=1\), so that the polyhedron \(\mathfrak P(r'_i)\) is circumscribed about a sphere. The last equation then gives for \(w'\) the value
\[w'=\frac{F}{nV^{\frac{n-1}{n}}}, \tag{34}\]
\NFolio{16}{97}where \(F\) means the surface area of \(\mathfrak P(r_i)\), while on the other hand application of (28) to \(\mathfrak P(r'_i)\) gives
\[ nV'=F' \]
and hence
\[\sqrt[n]{V'}=\frac{F'}{nV'^{\frac{n-1}{n}}} \tag{35}\]
From (33), (34), and (35) it now follows that
\[ \frac{F^n}{V^{n-1}}>\frac{F'^n}{V'^{n-1}}, \]
so that the expression \(\frac{F^n}{V^{n-1}}\) attains its minimum \(M\) for the polyhedron \(\mathfrak P(r'_i=1)\). This says:

2. \emph{Among all convex polyhedra with a given normal system, those circumscribed about a sphere have the greatest volume for a given surface area.}

For \(n=2\) this theorem was proved by Lhuilier, and for \(n=3\) by L. Lindelöf. Minkowski added several supplements. Let \(\mathfrak P(r_i)\) be any polyhedron in \(S\), but not one circumscribed about a sphere, and let \(l\) run increasingly through the positive numbers. Then the expression \(\frac{F^n}{V^{n-1}}\), taken for the polyhedron \(\mathfrak P(r_1+l,\ldots,r_f+l)\), decreases continually toward its minimum \(M\) as limit. Further, let \(F_i\) be the contents of the faces of \(\mathfrak P(r_i)\), and \(F'_i\) those of the polyhedron \(\mathfrak P(r'_i=r')\) with normal system \(\mathfrak S\) that can be circumscribed about a sphere and has the same surface area as \(\mathfrak P(r_i)\). Then for every \(t\) between 0 and 1,
\[ (1-t)F_i+tF'_i\qquad(i=1,\ldots,f) \]
are positive values satisfying conditions (30), so that, up to translation, a definite polyhedron \(\mathfrak P\) with normal system \(\mathfrak S\) exists for which these values are the contents of the faces. As \(t\) runs from 0 to 1, \(\mathfrak P\) passes from \(\mathfrak P(r_i)\) to \(\mathfrak P(r'_i=r')\); and \emph{during this process the surface area remains constant while the volume increases continually to its maximum.}

Applying theorem 1 to cases in which \(\mathfrak S\) is composed of pairs of opposite rays gives the theorems:

3. \emph{A convex polyhedron with pairwise parallel faces of equal content has a center.}

4. \emph{A convex polyhedron composed entirely of polyhedra having centers itself has a center.}

\NFolio{16}{98}\textbf{41. Families of polyhedra.}\footnote{H. Minkowski, Theorie der konv. Körper, chaps. III and IV; Volumen und Oberfläche, §§ 4--8.} Let an arbitrary parallel coordinate system with origin \(O\) be chosen in \(R_n\). If \(P=(x_1,\ldots,x_n)\) is any point and \(s\) a real number, then \(sP\) is to mean the point with coordinates \(sx_1,\ldots,sx_n\); and if \(P'=(x'_1,\ldots,x'_n)\) is another arbitrary point, \(P+P'\) is to mean the point with coordinates \(x_1+x'_1,\ldots,x_n+x'_n\). Thus, if \(P_1,\ldots,P_p\) are points and \(s_1,\ldots,s_p\) numbers, the point
\[s_1P_1+\cdots+s_pP_p \tag{36}\]
is also defined. Apart from the points \(P_i\) and numbers \(s_i\), it depends only on the choice of the point \(O\) (III A B 11 (H. Rothe)); in the special case \(s_1+\cdots+s_p=1\), it is independent of \(O\) as well. If \(\mathfrak K_1,\ldots,\mathfrak K_p\) are arbitrary point sets and \(s_1,\ldots,s_p\) real numbers, let
\[s_1\mathfrak K_1+\cdots+s_p\mathfrak K_p \tag{37}\]
denote the set of all points obtained (once or repeatedly) by substituting in (36), for \(P_i\), \(i=1,\ldots,p\), every point of \(\mathfrak K_i\). If the \(\mathfrak K_i\) are convex bodies, the \(s_i\geq0\), and not all are 0, then (37) is also a convex body. Its supporting-plane function is \(s_1H_1+\cdots+s_pH_p\), where \(H_i\) is the supporting-plane function of \(\mathfrak K_i\). Moving the origin would translate the body (37). The same happens if the individual bodies \(\mathfrak K_i\) are translated. Thus, if bodies differing by translations are not distinguished, the body represented by (37) may be regarded as determined by the \(\mathfrak K_i\) and the \(s_i\).

Given the convex bodies \(\mathfrak K_1,\ldots,\mathfrak K_p\), and allowing \(s_1,\ldots,s_p\) to run through the numbers \(\geq0\) (excluding the system \(0,0,\ldots,0\)), expression (37) represents a \emph{family of convex bodies}. \emph{The volume of the body is a homogeneous function of degree \(n\) in the \(s_i\), with constant positive coefficients}; for example, when \(n=3\), it can be represented in the form
\[\sum V_{ikl}s_is_ks_l \tag{38}\]
where \(i,k,l\) run independently from 1 to \(p\), and those \(V_{ikl}\) obtained from one another by permuting the indices \(ikl\) are equal. The quantity \(V_{ikl}\), also written \(V(\mathfrak K_i,\mathfrak K_k,\mathfrak K_l)\), depends only on the bodies \(\mathfrak K_i,\mathfrak K_k,\mathfrak K_l\), is unchanged by arbitrary translations of them, \NFolio{16}{99}and is called the \emph{mixed product} of the bodies \(\mathfrak K_i,\mathfrak K_k,\mathfrak K_l\). If these are all one and the same body \(\mathfrak K\), then \(V(\mathfrak K_i,\mathfrak K_k,\mathfrak K_l)\) is the volume of that body. Thus \(V_{iii}\) is the volume of \(\mathfrak K_i\). The important inequality
\[ V_{ikl}^3\geq V_{iii}V_{kkk}V_{lll}, \]
holds, with equality only when all three bodies are homothetic. The \Example{30}mixed volume of \(n\) convex bodies in \(R_n\) is defined quite analogously, and the corresponding remarks hold.\footnote{The case \(n=2\) has been treated in different graphic forms, differing from Minkowski's, by E. Blaschke\Sic{16-28}, Jahresber. d. Deutsch. Math.-Ver. 23 (1914), pp. 210--234, and G. Frobenius, Berlin. Sitzungsber. der Akad. (1915), pp. 387--404.}

In general a point \(P\) of a body (37) can be represented in many ways in the form (36). But if \(P\) is an \emph{extreme} point (no. 38) and all \(s_i\neq0\), hence \(>0\), this is possible in only one way, and the \(P_i\) are then also extreme points of the \(\mathfrak K_i\). It follows further that if the \(\mathfrak K_i\) are \emph{polyhedra}, the whole family (37) consists of polyhedra. Let \(E\) be a vertex of a polyhedron \(\mathfrak K\) of the family for which all coefficients \(s_i>0\), and let \(E_1,\ldots,E_p\) be the vertices of \(\mathfrak K_1,\ldots,\mathfrak K_p\) for which \(E=\sum s_iE_i\). Further, let \(\mathfrak S,\mathfrak S_i\) be the ray systems from the origin \(O\) formed by the normals to the planes through \(E\) and \(E_i\) of \(\mathfrak K\) and \(\mathfrak K_i\), respectively. Then \(\overline{\mathfrak S}\) consists of the rays common to \(\overline{\mathfrak S}_1,\ldots,\overline{\mathfrak S}_p\). Thus \(\mathfrak S\) is determined by \(\mathfrak S_1,\ldots,\mathfrak S_p\), and hence independent of the coefficients \(s_i\). It follows further that the polyhedra for which all \(s_i>0\) are all of the same type.

If \(\mathfrak K,\mathfrak K'\) are convex bodies in \(R_n\), the volume of \(\mathfrak K+t\mathfrak K'\), \(t\geq0\), is
\[V(\mathfrak K+t\mathfrak K')=\sum_{k=0}^{n}\binom nk V_kt^k, \tag{39}\]
where \(V_0,V_n\) are the volumes of \(\mathfrak K\) and \(\mathfrak K'\), and \(V_k\) is the mixed volume of \(n\) bodies, \(k\) of which coincide with \(\mathfrak K'\) and the rest with \(\mathfrak K\). For \(n=3\), Minkowski derived the inequalities
\[V_1^2\geq V_0V_2,\qquad V_2^2\geq V_1V_3 \tag{40}\]
Equality holds only when \(\mathfrak K\) and \(\mathfrak K'\) \NFolio{16}{100}are homothetic. In the inequalities following from them,
\[ V_1^3\geq V_0^2V_3,\qquad V_2^3\geq V_0V_3^2 \]
equality likewise holds only in this case.

If, of the two convex bodies \(\mathfrak K,\mathfrak K'\) in \(R_n\), the second is a part of the first, then the \(V_i\) occurring in (39) satisfy
\[ V_0\geq V_1\geq\cdots\geq V_n. \]
Minkowski stated the conditions under which \(V_0=V_k\) still holds. They can be formulated especially simply for \emph{polyhedra}. The necessary and sufficient condition for the equation \(V_0=V_k\) is then that \(\mathfrak K'\) contain at least one point of every \((n-k)\)-dimensional boundary element of \(\mathfrak K\).

In the special case in which only the convex body \(\mathfrak K\) is arbitrary, while \(\mathfrak K'\) is the \emph{unit sphere}, consideration of the supporting-plane function immediately shows that the body \(\mathfrak K+t\mathfrak K'\) can be obtained from \(\mathfrak K\) as the body whose surface runs parallel to that of \(\mathfrak K\) at distance \(t\). Starting from this definition, J. Steiner had already derived the volume formula (39) for \(n=3\)\footnote{Über parallele Flächen, Berlin. Akad. Monatsber. (1840), pp. 114--118.} and recognized the meaning of the coefficients. Then \(3V_1\) (in the general case \(nV_1\)) represents the \emph{surface area} of \(\mathfrak K\). According to Minkowski, \(\frac{3V_2}{4\pi}\) is the \emph{mean curvature of the entire surface}, or the \emph{mean supporting-plane distance}. Since \(V_0=V\) is the volume of \(\mathfrak K\) and \(V_3=\frac43\pi\), if the surface area is denoted by \(F\), inequalities (40) take the form
\[ F^2\geq9VV_2,\qquad 9V_2^2\geq4\pi F, \]
from which follows
\[ F^3\geq36\pi V^2 \]
which contains the \emph{isoperimetric property of the sphere}.

If \(\mathfrak K\) is a convex polyhedron in \(R_n\) and \(\mathfrak K'\) the unit sphere, then all coefficients \(\binom nk V_k\) in (39) admit a simple interpretation if, as earlier for the vertices, the concept of \emph{curvature} is introduced for every boundary element of \(\mathfrak K\). If \(\mathfrak a^{(k)}\) is such an element of \(k\) dimensions, the outward normals from \(O\) to the supporting planes that can be passed through \(\mathfrak a^{(k)}\) fill a convex region in an \((n-k)\)-dimensional linear manifold and cut out there on the unit \NFolio{16}{101}sphere about \(O\) an \((n-k-1)\)-dimensional region, whose content is appropriately called the \emph{curvature of \(\mathfrak K\) at the element \(\mathfrak a^{(k)}\)}. Further, if \(k>0\), the set of points lying in \(\mathfrak a^{(k)}\) has a definite \emph{\(k\)-dimensional content}. If the product of this content (to be set equal to 1 when \(k=0\)) and the curvature is called briefly the \emph{weight} of \(\mathfrak a^{(k)}\), then the theorem may be stated: \emph{The coefficient \(\binom nk V_k\) in (39) equals the \(k\)th part of the sum of the weights of the \((n-k)\)-dimensional boundary elements of the polyhedron \(\mathfrak K\).}

\section*{V. The Polyhedra Distinguished by Symmetry Properties\\ and the Divisions of Space.}

\textbf{42. Regular polyhedra. General survey of the further investigations.} Polyhedra distinguished by regularity attracted the interest of mathematicians at an early date. In Book XIII of the \emph{Elements}, Euclid treats the \emph{regular polyhedra (Platonic solids)}. He defines them as solids bounded by regular and congruent polygons, but in his proofs assumes, besides convexity, that the vertices too are regular and incident with equal numbers of edges. He gives geometric constructions for these polyhedra, shows that no more than 5 are possible, determines their edge lengths in relation to the radius of the circumscribed sphere, and observes that these lengths decrease as the number of vertices increases.

The problem of regular polyhedra can be extended in various ways. We enumerate \emph{five possible extensions}. First, the conditions of regular vertices and faces can be replaced by less restrictive ones. This path is said to have been taken already by Archimedes in the problem of the \emph{semiregular} polyhedra, which have regular faces and congruent vertices. In modern times this was developed further into the problem of \emph{isohedral} and \emph{isogonal} polyhedra, respectively, and into investigations that consider the possible \emph{symmetry relations} of polyhedra generally. Second, abandoning the restriction to ordinary polyhedra leads from the Platonic solids to \emph{regular polyhedra of higher species}. The remaining extensions arose from the development of three newer geometric disciplines: \emph{\(n\)-dimensional geometry}, \emph{non-Euclidean geometry}, and \emph{analysis situs}. Thus arose the problems of \emph{regular solids in \(R_n\)}, of \emph{regular divisions of the Euclidean, elliptic, and hyperbolic planes}, and finally the \emph{topological} investigations\NFolio{16}{102} in which, instead of \emph{metric} regularity, only regularity in the \emph{arrangement of the elements of the polyhedron} is required. Combining these different points of view opens a broad field to geometric research.

\textbf{43. Regular polygons and polyhedra of higher species.} Number consecutively the vertices and likewise the edges of an \emph{ordinary} regular plane \(n\)-gon \(\mathfrak P\). A regular \(n\)-gon of species \(a\) (where one may assume \(0<a<\frac n2\), no. 2) is formed both by the segments joining, in each case, the \(p\)th and \((p+a)\)th vertices of \(\mathfrak P\), and by the segments obtained by extending the \(p\)th and \((p+a)\)th edges to their intersection. The regular polygon is determined by the two numbers \(n\) and \(a\). Since discontinuous polygons are ordinarily excluded, \(a\) must be taken relatively prime to \(n\). The number of regular \(n\)-gons is therefore \(\frac12\varphi(n)\), where \(\varphi(n)\) denotes the number of integers relatively prime to \(n\) and less than \(n\).\footnote{Poinsot, J. éc. pol. 10 (1809).}

The \emph{extraordinary regular polyhedra} can be derived from the \emph{ordinary regular polyhedra} in a similar way. There are four of them; they were given by L. Poinsot,\footnote{Ibid.} after two had already been found 200 years earlier by J. Kepler (Harmonice mundi, 1619). These are the two having star-shaped faces but ordinary vertices. The two first found by Poinsot are reciprocal to the other two.

Extending the edges of each face of the regular dodecahedron produces a regular pentagram. The 12 pentagrams so obtained form the \emph{twelve-cornered \Example{66}star dodecahedron}.\footnote{The designations given here for the four regular polyhedra of higher species are due to Ch. Wiener, V. u. V.} The vertices of each pentagram are also those of an ordinary pentagon, which is therefore derived from a face of the original dodecahedron by extension. The 12 ordinary pentagons so obtained form the \emph{star-cornered dodecahedron}. Each of these two reciprocal polyhedra has its vertices in common with a regular icosahedron and can be derived from it by joining, at each icosahedral vertex, the neighboring vertices into pentagrams or ordinary pentagons, respectively. --- If a pentagram is again derived by extending the edges of every face of the star-cornered dodecahedron, these pentagrams form the \NFolio{16}{103}\emph{twenty-cornered star dodecahedron}. It has its vertices in common with another regular dodecahedron and can be obtained from it by joining into a pentagram the 5 vertices at which terminate the edges issuing from, but not lying in, a dodecahedral face. Three pentagons meet at each vertex of this star polyhedron. The reciprocal \emph{star-cornered icosahedron} can be derived in two ways from a regular icosahedron. First, extend each icosahedral face to its intersection with the three faces adjacent to its opposite face; second, join into a triangle the three further vertices, outside a given icosahedral face, possessed by the faces adjacent to it. --- The principal numbers concerning the regular polyhedra are assembled in the following table, which occurs with minor differences in A. Cayley's paper mentioned below. (Here \(e,k,f\) have their usual meanings; \(n,n'\) denote the numbers of edges of each face and vertex respectively; \(a,a'\) their species; and \(A\) and \(p\) the species and genus of the polyhedron.)
\begin{center} \begin{tabular}{@{}c@{\;}l|rrr|rr|rr|r|r@{}} \hline & Name & \(f\) & \(e\) & \(k\) & \(n\) & \(n'\) & \(a\) & \(a'\) & \(A\) & \(p\) \\ \hline & Tetrahedron & 4 & 4 & 6 & 3 & 3 & 1 & 1 & 1 & 0 \\ \Zwei & Hexahedron & 6 & 8 & 12 & 4 & 3 & 1 & 1 & 1 & 0 \\ & Octahedron & 8 & 6 & 12 & 3 & 4 & 1 & 1 & 1 & 0 \\ \Zwei & Dodecahedron & 12 & 20 & 30 & 5 & 3 & 1 & 1 & 1 & 0 \\ & Icosahedron & 20 & 12 & 30 & 3 & 5 & 1 & 1 & 1 & 0 \\ \Zwei & Star-cornered dodecahedron & 12 & 12 & 30 & 5 & 5 & 1 & 2 & 3 & 4 \\ & Twelve-cornered star dodecahedron & 12 & 12 & 30 & 5 & 5 & 2 & 1 & 3 & 4 \\ \Zwei & Star-cornered icosahedron & 20 & 12 & 30 & 3 & 5 & 1 & 2 & 7 & 0 \\ & Twenty-cornered star dodecahedron & 12 & 20 & 30 & 5 & 3 & 2 & 1 & 7 & 0 \\ \hline \end{tabular} \end{center}
These constructions also show that each star-cornered dodecahedron has its vertices and edges in common with an icosahedron, and each twelve-cornered star dodecahedron with a star-cornered icosahedron; likewise, each twelve-cornered star dodecahedron has its planes and edges (more precisely, the lines containing the edges) in common with an ordinary dodecahedron, and each star-cornered dodecahedron with a twenty-cornered star dodecahedron; and finally each twelve-cornered star dodecahedron has its vertices and planes in common with a star-cornered dodecahedron.\footnote{Here is an example of two polyhedra satisfying conditions 3a and 3b of no. 28 for which there is an isomorphism between the systems \(\mathfrak E+\mathfrak F\) that is not contained in an isomorphism of the polyhedra, so that schematic representation by a rectangle becomes unusable (no. 32).} If \NFolio{16}{104}only the \emph{types} of the star polyhedra are considered, it is seen that the star-cornered icosahedron is isomorphic to the ordinary icosahedron, and the twenty-cornered star dodecahedron to the dodecahedron; the former can be mapped pointwise and one-to-one onto an icosahedron so that the mapping on each face is congruent. The twelve-cornered star dodecahedron and the star-cornered dodecahedron are isomorphic and reciprocal to one another; their genus is 4.\footnote{A. F. Möbius (posthumous papers), Werke 2, p. 555 ff.}

The proof, unsuccessfully sought by Poinsot, that there are no other (continuous) regular polyhedra was supplied by A. L. Cauchy (1811),\footnote{J. éc. pol. 16 (1813), pp. 68--86.} who showed that every regular polyhedron must have its planes in common with an ordinary regular polyhedron. Instead one can prove that the vertices must coincide with those of an ordinary regular polyhedron, or that the same holds for the centers of the faces.\footnote{J. Bertrand, Paris C. R. 46 (1858), pp. 79--82.}

Poinsot already considered the determination of the species of a regular polyhedron. By it he means the number indicating how many times a sphere about the center of the polyhedron is covered by its central projection. But he correctly determines this number only for the two star-cornered polyhedra with 12 and 20 faces, as 3 and 7; for the other two, composed of pentagrams, he counts only once the middle cell whose coefficient is 2. The values 2 and 4 that he gives for the 12-cornered and 20-cornered star polyhedra must therefore be corrected to 3 and 7. A. Cayley, who resumed Poinsot's investigations, gave the correct values.\footnote{London Phil. Mag. 17 (1859), pp. 123--128.}

\emph{Group-theoretic} ideas are already heard in Cauchy's paper. He considers the \emph{motions that bring the polyhedron into coincidence with itself} and shows that the definition ordinarily given for \emph{regular} is identical, for continuous polyhedra, with the following: a polyhedron is regular if its covering motions can carry every face with a specified vertex in it into every other face with a prescribed vertex. It is advisable, however, to modify the definition somewhat by also considering \emph{symmetric operations} (composed of motions and reflections). A polyhedron will then be called regular if its \Example{13}symmetry operations\NFolio{16}{105} (motions and symmetric operations) permit every \emph{incidence group} (no. 24) to be carried into every other. Naturally this definition will also be applied to \emph{discontinuous} polyhedra. There is then only one regular one among them, namely the \emph{system of two tetrahedra} that are mirror images of one another with respect to their common center (J. Kepler's \emph{stella octangula}, Harmonice mundi). There is in addition a polyhedron that does not satisfy the last definition, but does satisfy Cauchy's. It is composed of 5 tetrahedra. Its vertices (faces) coincide with those of a regular dodecahedron (icosahedron). From the vertices (faces) of the dodecahedron (icosahedron) one can form two such polyhedra that are symmetric to one another but cannot be transformed into one another by a motion.\footnote{The system composed of both polyhedra does not satisfy Cauchy's definition. Following E. Heß, M. Brückner nevertheless counts it among the regular polyhedra (V. u. V., p. 167). But the definition underlying his enumeration --- according to which a discontinuous polyhedron is called regular when its vertices and faces are regular and congruent and, in addition, its \emph{hull polyhedron} (the convex polyhedron determined by the vertices) and its \emph{inner cell} (the polyhedron enclosed by the planes) are regular --- appears less natural than the definition given above following Cauchy, which applies uniformly to discontinuous and continuous polyhedra. In agreement with this definition, E. v. Fedorow lists only the stella octangula (Elem. d. Gestaltenlehre, chap. XV).} The tetrahedra of the two systems correspond in a definite way; each two corresponding tetrahedra form a stella octangula. Collecting either their vertices or their faces produces 5 cubes or octahedra, whose vertices or faces coincide in pairs with those of a dodecahedron or icosahedron, respectively. The 30 vertices of the 5 octahedra are also the midpoints of the edges of another regular icosahedron.

\textbf{44. The concept of symmetry. Historical remarks.} \emph{Crystallography} first prompted a more exact study of the possible \emph{symmetry relations} of polyhedra. J. Hessel first gave (1830) not only a complete enumeration of all 32 \emph{crystal classes}, but of all symmetry relations possible for polyhedra in general.\footnote{Article ``Krystall'' in Gehler's physik. Wörterbuch, vol. 5.} Because of its cumbersome treatment and terminology, his work remained entirely unnoticed. A. Bravais gave (1849) an elementary solution of the same problem,\footnote{Liouville Journ. 14 (1849), pp. 137--180.} but it is not quite complete. He distinguishes three kinds of symmetries. A polyhedron is called \emph{symmetric with respect to a plane (plane of symmetry)} or \emph{a point} \NFolio{16}{106}\emph{(center of symmetry)} if it coincides with its mirror image in the plane or point; it is called \emph{symmetric with respect to a line (axis of symmetry)} if a rotation through an angle \(<360^\circ\) about this line carries it into itself. If \(\frac{360^\circ}{q}\) is the smallest angle of rotation producing this effect, then \(q\) is an integer. According as \(q=2,3,\ldots\), the axis is called \emph{binary, ternary}, \(\ldots\), or \emph{\(q\)-fold} (L. Sohncke). Bravais divides polyhedra solely according to their elements of symmetry: two polyhedra are assigned to the same class if they can be placed so as to have the same elements of symmetry, coincident axes being required to have the same order. --- At the same time as Bravais, A. F. Möbius studied the same subject.\footnote{Über d. Ges. d. Symmetrie d. Kristalle usw., Leipzig. Ber. d. Kgl. Sächs. Ges. d. W. 1 (1849), pp. 65--75 = Werke 2, pp. 351--360; Über symmetrische Figuren, ibid. 3 (1851), pp. 19--28 = Werke 2, pp. 363--372; Theorie der symmetrischen Figuren (posthumous papers), Werke 2, pp. 567--708.} He bases the concept of symmetry on the uniform definition: \emph{A figure is called symmetric if it is congruent to itself in more than one way (properly or mirror-congruently)}, and accordingly assigns two figures to the same class if they can be placed so as to have the same \emph{symmetry operations}. It is evident that a polyhedron symmetric in Bravais's sense is also symmetric in Möbius's; the converse, which is likewise valid, requires proof. It is equally clear that two polyhedra belonging to the same class under Möbius's classification are also assigned to the same class by Bravais. But in one special case the converse no longer holds. Möbius's classification, which in content agrees with Hessel's, is now generally accepted.

Among the details of Möbius's investigations, those concerning the concept of regular polygons deserve emphasis. The \(n\) points \(A_1,\ldots,A_n\) in the plane form a regular polygon if a symmetry operation cyclically permutes them. If this condition is also adopted as the definition for \emph{nonplane} regular polygons, the following results: such polygons exist if and only if \(n=2m\) is even. One is obtained by erecting at the vertices of a regular plane polygon \(A_1,\ldots,A_n\) perpendiculars of equal length to its plane, alternately on one side and the other, and joining their endpoints. If \(m\) \NFolio{16}{107}is odd, there is another kind of regular \(2m\)-gon: at every vertex \(A_i\) of a regular plane \(m\)-gon \(A_1,\ldots,A_m\), erect perpendiculars of equal length on both sides of its plane, \(A_iA_i'\) and \(A_iA_{i+m}'\); choose the notation so that the points \(A'\) with even index lie on one side and those with odd index on the other. Then \(A_1',\ldots,A_{2m}'\) is a regular \(n\)-gon. This exhausts all nonplane regular \(n\)-gons.

Möbius's treatment of the symmetry problem is complete,\footnote{The contrary assertion of E. v. Fedorow is incorrect.} but lengthy, since he does not yet directly use the \emph{concept of a group (composition of the symmetry operations)}. Use of this concept considerably simplified the treatment of the problem, especially after F. Klein brought it into closer connection with analysis.\footnote{Erlang. Ber. 1874; Math. Ann. 9 (1875), p. 183.} He showed that, when complex numbers are represented on the Riemann sphere, the motion groups to be considered here appear as \emph{finite groups of linear fractional substitutions}, and conversely every such finite substitution group can be interpreted as a motion group.

\textbf{45. Finite groups of motions} (cf. V 7 B I (A. Schönflies)). All \emph{motions (operations of the first kind)} and \emph{symmetric operations (operations of the second kind)} carrying a geometric configuration into itself form a group \(\mathfrak G\). If the configuration is a \emph{polyhedron}, the corresponding group is \emph{finite}. Conversely, \emph{polyhedra belong to every finite group}. --- The group \(\mathfrak G\) is either a \emph{pure group of motions (group of the first kind)}, or it also contains \emph{symmetric operations (group of the second kind} or \emph{extended group of motions)}. In the second case it contains equal numbers of operations of both kinds, and those of the first kind form an \emph{invariant subgroup} \(\mathfrak G'\).

The system of points obtained from an arbitrary point \(P\) by applying the operations of a group \(\mathfrak G\) is carried into itself by every operation of \(\mathfrak G\). Hence if \(\mathfrak G\) is \emph{finite}, the \emph{centroid \(O\)} of the system remains invariant.\footnote{Möbius, Werke 2, p. 571.} The motions of \(\mathfrak G\) are therefore \emph{rotations about \(O\)}, while every \emph{symmetric} operation is either reflection in a plane through \(O\), or the product of such a reflection with a rotation about an axis through \(O\) perpendicular to the plane of reflection. This plane of reflection\NFolio{16}{108} is determined in general (an \emph{improper plane of reflection}), and is indeterminate only when the angle of rotation is \(=\pi\). One then has the \emph{inversion}, or \emph{reflection in the point \(O\)}, the only operation of the second kind commutative with all operations.

Central projection of a regular polyhedron onto a concentric sphere produces a \emph{regular spherical net}; it has the same group as the polyhedron. Besides those obtained in this way there are two further regular spherical nets: the \emph{dihedral net}, obtained by dividing a great circle (equator) into \(n\) equal parts, and the \emph{digonal net}, formed by joining two opposite points (poles) by \(n\) semicircles (meridians) at equal angles. The motion groups belonging to the regular nets are called the \emph{dihedral} (or \emph{digonal}), \emph{tetrahedral, octahedral} (or \emph{hexahedral}), and \emph{icosahedral} (or \emph{dodecahedral}) groups. Adjoining the \emph{symmetric} operations gives the \emph{extended}, or \emph{complete}, dihedral group, and so forth. It turns out that these groups and their subgroups exhaust all finite groups.

Accordingly, all finite groups can first be divided into three \emph{principal classes} \(\mathfrak D,\mathfrak O,\mathfrak I\): \(\mathfrak D\) contains all groups contained in the complete group of some dihedron; \(\mathfrak O\), those among the remaining groups contained in the complete octahedral group; and \(\mathfrak I\), all others. Only \(\mathfrak D\) comprises infinitely many groups and is expediently subdivided into \(\mathfrak D_1,\mathfrak D_2,\ldots\). The class \(\mathfrak D_1\) is to include: 1. the group consisting only of the identity; 2. the group containing in addition a reflection in a plane. For \(n>1\), \(\mathfrak D_n\) includes all groups contained in the complete group of the \(n\)-gonal dihedron that have not already been assigned to a \(\mathfrak D_i\) of smaller index.

\emph{Discussion of the individual groups.} The complete group of the \(n\)-gonal dihedron consists of \(4n\) operations. This whole complex divides into four subcomplexes \(A,B,C,D\), each of \(n\) operations, such that \(A+B\) comprises the motions; \(C+D\), the symmetric operations; \(A+C\), those operations carrying each of the two dihedral faces into itself; and \(B+D\), those interchanging them. Not every one of these complexes is a group, but the following are:

1. \(A\) (cyclic group of order \(n\)); 2. \(A+B\) (dihedral group of order \(2n\)); 3. \(A+C\) (first extension of the cyclic group); 4. \(A+D\) (second extension of the cyclic group); 5. \(A+B+C+D\)\NFolio{16}{109} (complete dihedral group of order \(4n\), first extension of the dihedral group). --- \(A\) consists of the identity and rotations about the ``\(n\)-fold principal axis'' joining the centers of the faces of the dihedral net (the vertices of the digonal net). The angles of rotation are multiples of \(\frac{2\pi}{n}\). The operations in \(B\) are rotations through \(\pi\). With respect to the corresponding 2-fold ``secondary axes'', the cases of even and odd \(n\) must be distinguished. If \(n\) is odd, all secondary axes are of the same kind, that is, every one can be carried into every other by operations of the group. Each passes through a vertex and the midpoint of the opposite edge of the dihedron and therefore has unlike ends. If \(n\) is even, there are two kinds of secondary axes: those ending at vertices and those ending at midpoints of edges. Each of these axes has like ends. The operations in \(C\) are reflections; their planes of symmetry join the principal axis to one secondary axis each. The reflection in the plane of the dihedron occurs in \(D\); the other operations result from combining this reflection with the operations in \(A\). When \(n=2\), where the principal axis also becomes binary, there is no distinction between it and the secondary axes; the dihedral group \(A+B\) is also called the four-group in this case. --- The groups numbered 1 through 5 all belong to the system \(\mathfrak D_n\), and exhaust it when \(n\) is odd. For even \(n>2\), however, two further groups occur. In this case two \(\frac n2\)-gonal dihedra \(\Delta',\Delta''\) can be formed from the \(n\) vertices of the dihedron, taken alternately, and each complex \(A,B,C,D\) divided into two halves \(A=A_1+A_2\), and so on, in such a way that \(A_1,B_1,C_1,D_1\) have for each dihedron \(\Delta',\Delta''\) the same meaning as \(A,B,C,D\) for the original. The operations in \(A_2,B_2,C_2,D_2\) then interchange \(\Delta'\) and \(\Delta''\). The system \(\mathfrak D_n\) then also contains the two groups: 6. \(A_1+D_2\) (third extension of the cyclic group); and 7. \(A_1+B_1+C_2+D_2\) (second extension of the dihedral group). When \(n=2\), by contrast, only one group is added to groups 1 through 5, consisting of the identity and inversion.

The axes occurring for the other regular nets and their groups will be distinguished, according as they end at vertices, midpoints of edges, or centers of faces, as \emph{vertex, edge}, or \emph{face axes}. The octahedron has 3 four-fold vertex axes (face axes of the cube), 6 two-fold edge axes, and 4 three-fold face axes. For the two tetrahedra \(T_1,T_2\) that can be formed from the centers of the faces (the vertices of the corresponding cube), the vertex axes of the octahedron are two-fold edge axes (stella\NFolio{16}{110} octangula). The \(2\cdot2\cdot12\) operations of the complete octahedral group can again be divided into four complexes \(A,B,C,D\), each of 12 operations, so that \(A+B\) and \(C+D\) comprise the operations of the first and second kinds, respectively; and further, an operation belongs to \(A+C\) or \(B+D\) according as it carries each tetrahedron \(T_1,T_2\) into itself or interchanges the two. --- The system \(\mathfrak O\) comprises the groups: 1. \(A\) (tetrahedral group); 2. \(A+B\) (octahedral group); 3. \(A+C\) (complete tetrahedral group, or first extension of the tetrahedral group); 4. \(A+D\) (second extension of the tetrahedral group); 5. \(A+B+C+D\) (complete octahedral group).

The octahedron has 3 planes of symmetry perpendicular to the vertex axes and 6 planes of symmetry perpendicular to the edge axes. The corresponding reflections belong to the complexes \(D\) and \(C\), respectively. The planes perpendicular to the face axes are improper planes of symmetry; the corresponding 8 \Example{18}rotary reflections are contained in \(D\), which also contains inversion. The operations of \(A+B\) subject the 4 face axes, and the operations of \(A+C\) the 4 vertices of each tetrahedron \(T_1,T_2\), to all permutations (the even permutations belonging to \(A\)). Each of these groups is therefore isomorphic to the symmetric group on 4 objects (the tetrahedral group \(A\) to the alternating group).

The system \(\mathfrak I\) comprises only two groups, the simple and the complete icosahedral groups. Its axes are 6 five-fold vertex axes, 15 two-fold edge axes, and 10 three-fold face axes. Only the median planes perpendicular to the edge axes are \emph{proper} planes of symmetry. The 5 octahedra whose vertices fall at the midpoints of the edges of the icosahedron (no. 43) undergo all even permutations under the operations of the icosahedral group; this group is therefore isomorphic to the alternating group on 5 objects. The 5 octahedra correspond to 5 tetrahedral groups. These are the only groups of the octahedral system \(\mathfrak O\) occurring in the complete icosahedral group.

\textbf{46. Fundamental regions and \Example{31}isogonal and \Example{32}isohedral polyhedra and spherical nets.} With respect to a group \(\mathfrak G\), two points are called equivalent if operations of the group transform one into the other. When a \emph{group of motions}\footnote{For brevity, the expression is also used when the group contains symmetric operations as well as motions.} is concerned, the system of all points equivalent to a given point is also called a \emph{regular point system}. A \emph{\Example{26}fundamental region}\Fn{159a}{F. Klein, Math. Ann. 14 (1879), p. 133. Later Fricke introduced the term ``region of discontinuity'' instead of ``fundamental region''; Klein--Fricke, Automorphe Funktionen I, Leipzig 1897, p. 62.} in the most general sense is a point set containing exactly one point from every system of equivalent points.

\NFolio{16}{111}Let \(\mathfrak G\) be a \emph{finite} group of motions in Euclidean \(R_3\). A point \(O\) then remains fixed under all operations of \(\mathfrak G\). Consider a sphere \(K\) about \(O\). The group \(\mathfrak G\) is represented on \(K\) as a group of motions of \(K\) into itself. A surface region \(F\) can be chosen as a fundamental region (only part of the boundary of \(F\) will be counted as belonging to the fundamental region). If \(\mathfrak G\) consists only of the identity, the \emph{whole sphere} is naturally a fundamental region. In all other cases the fundamental region can be chosen in different ways. For the groups containing besides the identity only a half-turn (rotation through \(\pi\)), or a reflection, or inversion, the fundamental region can be taken as a \emph{hemisphere}; in the first case its boundary circle must pass through the endpoints of the axis, in the second it must lie in the plane of symmetry, and in the third it may be chosen arbitrarily. For the cyclic group of order \(n\), a \emph{digon} of angle \(\frac{2\pi}{n}\), whose vertices are the axis points, may be taken as a fundamental region. In all other cases it can be chosen as a \emph{spherical triangle}. In each of the systems \(\mathfrak D_n,\mathfrak O,\mathfrak I\) there is a \emph{group of greatest order}, the \emph{complete} group of the dihedron, octahedron, or icosahedron. The \emph{proper} planes of symmetry of these groups divide the sphere into congruent or mutually symmetric triangles whose number equals the order of the group. Each such triangle (whose vertices coincide with a vertex, the midpoint of an edge, and the center of a face of the net) represents a fundamental region. Every other group in the same system comprises either half or one quarter of the operations of the complete group, and is accordingly called \emph{hemihedral} or \emph{tetartohedral}. Its fundamental region is a triangle composed of 2 or 4 triangles, respectively, of the complete group.

A polyhedron or spherical net is called \emph{isogonal} or \emph{isohedral} if its group permits every vertex or face, respectively, to be carried into every other.\footnote{The definition sometimes encountered of such a polyhedron as one with congruent vertices or faces is of course inadequate. Among the polyhedra satisfying this requirement there are some that are not inscribed in or circumscribed about a sphere, respectively. E. v. Fedorow, Grundlagen der Morphologie u. d. Systematik d. Polyeder, St. Petersburg Min. Ges. 30 (1893), pp. 241--342.} Since a point \(O\) \NFolio{16}{112}remains fixed under all operations of the group, the isogonal polyhedron is inscribed in a sphere about \(O\), and the isohedral one circumscribed about it. Every pair of such polyhedra corresponds reciprocally, the planes of the second being the tangent planes at the vertices of the first. --- To construct an isogonal polyhedron for a group \(\mathfrak G\), begin with a point \(P\). The system of equivalent points is carried into itself by \(\mathfrak G\). But there may be other operations that also carry the system into itself. This is the case for every choice of \(P\) if \(\mathfrak G\) is a cyclic group or one of the three extensions of such a group. Thus no isogonal or isohedral polyhedron belongs to these groups. For every other group \(\mathfrak G\), however, \(P\) can be chosen so that the resulting point system admits no further operations and the points do not all lie in a plane. They then form the vertices of a definite convex isogonal polyhedron belonging to \(\mathfrak G\). Besides the regular polyhedra, especially noteworthy among these are those whose vertices lie at the midpoints of the edges of a regular polyhedron: one (Kepler's \emph{cuboctahedron}) is formed by cutting off the vertices of an octahedron or cube as far as the edge midpoints; the other is derived in the same way from the icosahedron or dodecahedron. The reciprocal polyhedra are known as the \emph{rhombic dodecahedron} and \emph{rhombic triacontahedron}.

The finite group \(\mathfrak G\) belongs to one of the systems \(\mathfrak D_n,\mathfrak O,\mathfrak I\). If \(F\) is the fundamental triangle of the complete group of the system, then, to obtain an isogonal polyhedron belonging to \(\mathfrak G\), the initial point \(P\) can be chosen arbitrarily in the \emph{interior} of \(F\), but on an \emph{edge} only when the corresponding plane of symmetry of the complete group is also a plane of symmetry for \(\mathfrak G\). Thus, if \(\mathfrak G\) contains only motions, \(P\) is restricted to the interior of \(F\), and only \emph{one} isogonal polyhedron is obtained if two are not regarded as distinct when one can be transformed continuously into the other or its mirror image while preserving the type and the property of being isogonal. For the complete octahedral and icosahedral groups, by contrast, there belong 7 types each, corresponding to the fact that the initial point may be taken in the interior of \(F\), on any edge, or at any vertex. Altogether one obtains 15 isogonal polyhedra in the octahedral system, 8 in the icosahedral system, 4 in each system \(\mathfrak D_{2m+1}\), 5 in each system \(\mathfrak D_{2m}\) \((m>1)\), and 2 in \(\mathfrak D_2\). Projected onto the sphere, they give the same numbers of isogonal nets. The faces of an isogonal polyhedron can fall into at most 3 different kinds under the group, \NFolio{16}{113}so that such a polyhedron can be regarded as a combination of at most 3 different isohedral polyhedra.

Clear surveys of the isogonal and isohedral polyhedra were given by J. Hessel (Übersicht der gleicheckigen Polyeder usw., Marburg 1871), E. Heß (Einleitung in die Lehre von der Kugelteilung, Leipzig 1883), and M. Brückner (V. u. V., nos. 112--122). --- Those varieties of isogonal polyhedra whose faces are regular are the \emph{Archimedean} ones, which, together with the reciprocal isohedral polyhedra having regular vertices, are known as \emph{semiregular} polyhedra. There are 7 of them in the octahedral system, 6 in the icosahedral system, and 2 in each system \(\mathfrak D_n\) (prism and antiprism).

The number of possible isogonal and isohedral polyhedra increases enormously if the requirement of convexity in the ordinary sense is abandoned. Many among them are then \emph{discontinuous} and \emph{one-sided}. Every isogonal (isohedral) polyhedron has its vertices (faces) in common with a convex isogonal (isohedral) one. But the number of possible ways of joining them that must be tested is so considerable that this direct path hardly leads to the goal. Nor has a complete enumeration of all polyhedra belonging here yet been made. E. Heß treated in particular those that are at once isogonal and isohedral, and in addition continuous and \emph{convex in Poinsot's sense}, with convex faces.\footnote{Über die zugleich gleicheckigen und gleichflächigen Polyeder, Marburg Schriften d. Ges. z. Beförd. d. Naturw. 11 (1876), first paper.} Among the polyhedra convex in the \emph{ordinary} sense, those belonging here are, besides the 5 regular ones, only the \emph{sphenoid}, a tetrahedron formed by 4 congruent (arbitrarily acute-angled) triangles and consequently also having 4 congruent vertices. The four regular extraordinary polyhedra also belong here. In addition, Heß lists 8 extraordinary polyhedra reciprocal in pairs, all likewise belonging to the icosahedral system. This list is probably complete. --- A much larger number of isogonal-isohedral polyhedra is obtained if continuity and convexity in Poinsot's sense (at vertices and faces) are no longer required. Heß gave some examples of such polyhedra, and M. Brückner devoted a detailed monograph to the problem without bringing it to completion.\footnote{Über die gleicheckig-gleichflächigen diskontinuierlichen und nichtkonvexen Polyeder, Nova acta Leop.-Carol. 86, no. 1, Halle 1906.} Among polyhedra or spherical nets that are only isohedral, \NFolio{16}{114}E. Heß treats in particular those \emph{with directly symmetric edges}, that is, those all of whose edges lie in the planes of symmetry of the corresponding group.\footnote{Kugelteilung, chap. VII.} The problem can also be formulated as follows: determine the spherical polygons whose congruent and symmetric repetitions produce a net covering the sphere once or several times.\footnote{For the case in which the sphere is to be covered once and the polygon is a triangle, the problem was posed and solved in this form by H. A. Schwarz, J. f. Math. 75 (1873), p. 323.} For the isohedral polyhedra with directly symmetric edges belonging to the complete octahedral group, A. Rosenthal gave a treatment conclusive in a certain sense.\footnote{Untersuchungen über gleichflächige Polyeder, Diss., Nova acta Leop. Carol. 93, no. 2, Halle 1910. --- For further literature see Brückner, V. u. V., nos. 137 and 151.}

\textbf{47. Möbius nets and crystallographic groups.} A spatial \emph{Möbius net} is a system of infinitely many points, lines, and planes of projective space, closed in itself in such a way that the joining lines and planes, and the intersection points and lines, of elements of the system always again belong to the system.\footnote{A. F. Möbius, Baryzentrischer Kalkül (1827).} The additional condition must be imposed that 5 points in general position (that is, no 4 in a plane) occur in the system. A Möbius net in the plane, or in the bundle of lines and planes through a point \(O\), is defined analogously. All cross-ratios occurring for any 4 points or planes on a line of a net constitute a \emph{number field} (I B 1c (G. Landsberg), no. 2), the \emph{field belonging to the net}. From any system \(S\) of points among which 5 are in general position, a spatial net is generated comprising all elements each of which can be obtained from \(S\) by finitely many intersection or joining processes. The net generated by 5 points in general position is \emph{rational}, that is, its associated field consists only of rational numbers. The corresponding statement holds for plane and bundle nets. These nets are important for \emph{crystallography}. The crystallographic \emph{law of rational indices} (V 7 A, Th. Liebisch) can be formulated as follows: \emph{If lines and planes are passed through a point \(O\) parallel to the faces and edges of a crystal, the bundle net generated by them is rational.}

\NFolio{16}{115}The operations of the first and second kinds that bring a bundle net into coincidence with itself form a group, which need not be finite. But to every finite group \(\mathfrak G\) of symmetry operations belongs a definite number field \(\mathfrak K\) related to \(\mathfrak G\) as follows:
\Li{1.}{There is a bundle net belonging to the field \(\mathfrak K\) that admits the operations of \(\mathfrak G\) (but possibly others as well);}
\Li{2.}{the number field of every bundle net admitting the operations of \(\mathfrak G\) contains the field \(\mathfrak K\).}
\noindent \emph{The groups belonging to the field of rational numbers are crystallographic.} To every finite group belongs a \emph{cyclotomic field}; the same field belongs to all groups of the same system \(\mathfrak D_n\), \(\mathfrak O\), or \(\mathfrak I\). For \(\mathfrak D_n\) it consists of all real numbers in the field of the \(n\)th roots of unity, and its degree is therefore, for \(n>2\), \(=\frac12\varphi(n)\). The field of rational numbers belongs to \(\mathfrak O\), and the field obtained by adjoining \(\sqrt5\) belongs to \(\mathfrak I\). This yields \emph{the 6 crystallographic systems}
\[ \mathfrak D_1,\ \mathfrak D_2,\ \mathfrak D_3,\ \mathfrak D_4,\ \mathfrak D_6,\ \mathfrak O \]
with \(2+6+5+7+7+5=32\) \emph{groups},\footnote{The law of rational indices does not, however, exclude an individual crystal polyhedron from belonging to another group. But only prismatic polyhedra from \(\mathfrak D_8\) and \(\mathfrak D_{12}\) occur, namely the right prism with regular 8- or 12-sided base and combination forms of several such 8- or 12-sided prisms with common axis.} or \emph{crystal classes}.

Two spatial nets \(N_1,N_2\) are put into \emph{isomorphic} correspondence if their elements of the same kind are assigned one-to-one while preserving incidences. But two cases must be distinguished. If the correspondence is such that two pairs of points separating one another on a line of one net always correspond to such pairs in the other net, it is simply a \emph{collinear} correspondence. Otherwise such an isomorphism is also called a \emph{pseudocollineation} (cf. III A B 5a (E. Steinitz), no. 14). For a \emph{collineation} between \(N_1\) and \(N_2\), it is necessary and sufficient that both nets have the \emph{same} number field; for an arbitrary \emph{isomorphism}, it is necessary only that the two number fields themselves be \emph{isomorphic}, that is, capable of correspondence so that the sum and product of two numbers in one field always correspond to the sum and product of the corresponding numbers in the other. If the net \(N\) is referred to a homogeneous coordinate system so that the planes of the coordinate tetrahedron and the unit plane belong to the net, then every collinear\NFolio{16}{116} mapping of \(N\) onto itself is represented analytically by a \emph{linear homogeneous substitution} with coefficients in the associated field \(\mathfrak K\). Every isomorphism, however, is composed in a definite way of such a substitution and a mapping obtained by choosing any \emph{isomorphism \(\varphi\) of the field \(\mathfrak K\) onto itself} and assigning to every point \(x_i\) \((i=1,2,3,4)\) the point \(x_i'\), where \(x_i'\) denotes the number corresponding to \(x_i\) under the isomorphism \(\varphi\). If \(\mathfrak K\) has no isomorphism other than the identity, the net has no isomorphisms other than collineations. This is the case, for example, when \(\mathfrak K\) is the field of rational or of real numbers. In the latter case \(N\) comprises all elements of (real) projective space. The same holds for plane nets. The net generated by the vertices of a regular plane \(n\)-gon \((n>3)\) has, for example, an isomorphism carrying the regular \(n\)-gon of the first species into any one of higher species. The spatial net generated by a regular icosahedron contains regular dodecahedra and the 4 regular polyhedra of higher species. If these polyhedra are regarded merely as systems of points, lines, and planes, those that are isomorphic, such as the ordinary icosahedron and the star-cornered icosahedron, can also be transformed into one another by an isomorphism of the whole net onto itself. Analytically this correspondence is expressed by a linear homogeneous substitution combined with interchanging \(\sqrt5\) and \(-\sqrt5\).

\textbf{48. Groups of isomorphisms.} A symmetry operation permutes the elements of a polyhedron while preserving incidences. Corresponding edges and angles are also equal. Disregarding this last metric requirement leads to the \emph{topological} problem of investigating the different isomorphic mappings of a polyhedron, or more generally a polyhedral complex, onto itself (no. 25). If the complex has two distinguishable indicatrices, one can distinguish \emph{isomorphisms of the first and second kinds} according as an isomorphism carries each indicatrix into itself or interchanges the two. This distinction corresponds exactly to that of \emph{symmetry operations} into operations of the first and second kinds. Naturally no such distinction exists for complexes with reversible indicatrix.

If an incidence group (no. 24) remains fixed under an isomorphism, all elements remain fixed. Thus there can be at most \emph{one} isomorphism carrying a given incidence group into a given other one. The number of incidence groups in a closed polyhedron is \NFolio{16}{117}\(4k\) \((k=\text{number of edges})\); this is therefore the maximum order of the isomorphism group, attained only when all incidence groups are equivalent. The polyhedron is then called \emph{regular in the topological sense}. For a polyhedron with two indicatrices, it is also conceivable --- and actually occurs for polyhedra of higher genus --- that of the two systems into which the incidence groups divide according to the indicatrices, each separately consists entirely of equivalent groups.

Th. P. Kirkman\footnote{On the theory of the polyhedra, Phil. Trans. (1862), p. 121 ff.} and C. Jordan\footnote{J. f. Math. 66 (1866), p. 22 ff., and 68 (1868), p. 297 ff. The first paper treats groups of the first kind, the other those of the second. The survey taken from the latter in Brückner, V. u. V., pp. 219 f., concerns only the second.} undertook the problem of dividing Eulerian complexes into classes on the basis of their isomorphism groups. But only Jordan actually carried out this task without tacitly borrowing assumptions from intuition. The result of the lengthy investigations is easily stated. In brief: no groups arise other than those obtained under the stronger requirement of congruent or symmetric mapping. Namely, the following theorem holds: \emph{Every Eulerian complex can be represented as a spherical net in such a way that every isomorphism (of the first or second kind) is realized by a symmetry operation (of the first or second kind) of the net.} Although a certain latitude remains in representing the complex as a spherical net, the group of symmetry operations is always the same. Thus one can say \emph{that every Eulerian complex belongs to a definite group of motions (of the first or second kind)}. All preceding theorems that lead to this result in a systematic development can be derived immediately from this last theorem of Jordan. Thus one sees that an isomorphism \(J\) of the first kind leaves two elements fixed and cyclically permutes all others in sets of \(n\), where \(n\) is the order of \(J\). The fixed elements can be vertices or faces, and when \(n=2\), also edges.

Jordan also investigated the isomorphism groups of polyhedral complexes of genus 1.\footnote{J. f. Math. 66 (1866), p. 86 ff., and 68 (1868), p. 350 ff.} His results here are not complete; supplements were given by P. Godt.\footnote{Untersuchungen über Polyeder von mehrfachem Zusammenhange, Programm, Lübeck 1881.}
\NFolio{16}{118}More important than these investigations is a general theorem of Jordan concerning polyhedral complexes of genus \(p>1\). It turns out that for all of these (in contrast to the cases \(p=0\) and \(p=1\)) there is a definite bound, depending only on \(p\), for the order an isomorphism group may have. The proof given by Jordan applies moreover to all polyhedral complexes of negative characteristic, including those with reversible indicatrix. The existence of one-sided surfaces, however, was evidently not yet known to Jordan when he wrote his paper.

\textbf{49. Reciprocal relations.} Some of the groups considered thus far can be extended by adjoining \emph{reciprocal operations}. If \(\mathfrak G\) is a finite group of motions, or more generally any finite group of spatial collineations, all leaving a point \(O\) invariant, then there is always a family of quadrics (with a common imaginary conic along which the surfaces touch) invariant under the group. For groups of symmetry operations these are the real and imaginary spheres with center \(O\). Combining the operations of \(\mathfrak G\) with the polarity of such a surface yields correlations that together with \(\mathfrak G\) form a group.\footnote{E. Heß, Über die Korrelationen d. reg. Gruppen, Marburg Ber. (1894), no. 1.}

Starting, on the other hand, from a closed polyhedral complex \(\mathfrak C\), there is a reciprocal complex \(\mathfrak C'\). If in particular \(\mathfrak C'\) is isomorphic to \(\mathfrak C\), so that \(\mathfrak C\) is reciprocal to itself, then the isomorphism group of \(\mathfrak C\) extends to a larger one through the addition of an equal number of reciprocal correspondences. Given the correspondence between \emph{isomorphism groups} and \emph{motion groups} for Eulerian complexes, it is natural to ask whether it can be maintained for the extended problem as well. This question can be answered in the affirmative only by half. Although every group of isomorphisms and reciprocities corresponds to a finite group of symmetry operations extended by correlations, and there are always convex polyhedra carried into themselves by its operations, not every extended motion group corresponds to a group of isomorphisms and reciprocal relations. This is not the case, for example, for the extension of the simple or complete icosahedral group. The Eulerian polyhedra reciprocal to themselves were treated by Th. P. Kirkman, who calls them \emph{autopolar}. His paper, however, contains several errors. First, his \NFolio{16}{119}assertion that the correspondence between two elements of an autopolar polyhedron is always \emph{mutual} amounts to giving the concept \emph{autopolar} a \emph{more special meaning} than it had in the definition; for there are polyhedra reciprocal to themselves that admit no reciprocal relation \emph{of involutory character}. But even if the designation autopolar is taken in this narrower sense, Kirkman's further discussion is faulty. He distinguishes \emph{two} kinds of autopolarity according as a vertex does or does not lie in its corresponding face. If the first case holds and \(A,\alpha\) are such a pair, then the two edges passing through \(A\) in \(\alpha\) are either assigned to one another or each corresponds to itself. Kirkman regards the second case as excluded, claiming that it contradicts the most elementary laws of projective geometry. But this case too is possible and provides a \emph{third} kind of autopolarity (if the word is taken here in its \emph{narrower} meaning). The three kinds of this relation correspond exactly to the three kinds of real \emph{polarities}: 1. with an imaginary, 2. with a real non-ruled, 3. with a ruled order surface. --- Kirkman gives methods for deriving other autopolar polyhedra from given ones.

In a \emph{general treatment of reciprocal relations}, \emph{two kinds} must first be distinguished, as for isomorphisms: those carrying each indicatrix into itself and those interchanging the two. It must be observed, however, that when the two indicatrices (which we imagine given by designating the sense of traversal) are carried into themselves, the two systems of incidence groups (no. 25) are interchanged, and conversely. In an analytic treatment by substitutions, reciprocities of the first kind correspond to correlations with negative determinant. It should also be noted that neither kind is distinguished from the other as are the isomorphisms of the first kind, which form a group, from those of the second. If the whole group of a self-reciprocal polyhedral complex contains isomorphisms of both kinds, then reciprocities of both kinds also occur, equally many of each. If only isomorphisms of the first kind occur, then only reciprocities of one kind occur, either the first or the second.

To enumerate all possible groups, it is again advantageous to use the \(\Theta\)-process (no. 29). Let \(\mathfrak P\) be a self-reciprocal Eulerian complex, \(\mathfrak G\) the group of all its isomorphisms and reciprocities, and \(\mathfrak G'\) that of the isomorphisms\NFolio{16}{120} alone. To every operation \(A\) of \(\mathfrak G\) there corresponds an isomorphism \(\Theta(A)\) in the polyhedron \(\Theta(\mathfrak P)\). The faces of \(\Theta(\mathfrak P)\) divide, corresponding to the vertices and faces of \(\mathfrak P\), into two systems such that adjacent faces belong to different systems. According as \(A\) is an isomorphism or a reciprocity, \(\Theta(A)\) carries the two systems into themselves or into one another. The isomorphism \(\Theta(A)\) is of the first or second kind according as the isomorphic or reciprocal relation \(A\) is of the first or second kind. To the groups \(\mathfrak G,\mathfrak G'\) there correspond in \(\Theta(\mathfrak P)\) two groups \(\Theta(\mathfrak G),\Theta(\mathfrak G')\), both belonging to the same principal class \(\mathfrak D\) or \(\mathfrak O\) or \(\mathfrak I\) (no. 45), with the second contained in the first as a subgroup of index 2. Thus all possible combinations of pairs of such groups of symmetry operations must first be listed; but only further discussion decides whether a combination can actually occur for \(\Theta(\mathfrak G),\Theta(\mathfrak G')\).

The following results are obtained:

\(\Theta(\mathfrak G),\Theta(\mathfrak G')\) cannot belong to the icosahedral system.

In the octahedral system, 3 combinations are realizable:
\Li{1.}{\(\Theta(\mathfrak G)=\) complete octahedral group, \(\Theta(\mathfrak G')=\) complete tetrahedral group;}
\Li{2.}{\(\Theta(\mathfrak G)=\) octahedral group, \(\Theta(\mathfrak G')=\) tetrahedral group;}
\Li{3.}{\(\Theta(\mathfrak G)=\) second extension of the tetrahedral group, \(\Theta(\mathfrak G')=\) tetrahedral group.}
\noindent In the dihedral system there are first 5 series, each of infinitely many cases: \(\Theta(\mathfrak G')\) may be the cyclic group of order \(n\) \((n\geq2)\), and \(\Theta(\mathfrak G)\) the dihedral group of order \(2n\), or the second or third extension of the cyclic group \(\Theta(\mathfrak G')\). --- Further, \(\Theta(\mathfrak G')\) may be the first extension of the cyclic group of order \(n\), while \(\Theta(\mathfrak G)\) is a first or second extension of a dihedral group and is obtained from \(\Theta(\mathfrak G')\) by reflecting in the planes of symmetry of this group or in planes bisecting the angles between the planes of symmetry.

In addition there are 20 individual cases: in these the order of \(\mathfrak G\) has one of the values 2, 4, 8, 16; the numbers of corresponding cases are 3, 5, 8, 4.

\textbf{50. Regular polytopes.} The (convex) regular bodies, or polytopes, in higher-dimensional spaces were determined by W. J. Stringham.\footnote{Amer. J. of math. 3 (1880), p. 1. See also R. Hoppe, Arch. f. Math. (1), 67 (1881), p. 28; 68 (1882), p. 151; V. Schlegel, Nova acta Leop.-Carol. 44 (1883), p. 403; A. Puchta, Wien. Ber. 89, p. 806, and 90 (1884), p. 168; K. Rudel, Vom Körper höherer Dimensionen, Kaiserslautern (1882); O. Biermann, Wien. Ber. 90 (1884), p. 144.} To characterize such a body \(\mathfrak K\) in \(R_n\), \NFolio{16}{121}there serve two regular \((n-1)\)-dimensional bodies \(p(\mathfrak K)\) and \(q(\mathfrak K)\); \(p(\mathfrak K)\) denotes the bounding cell of \(\mathfrak K\), and \(q(\mathfrak K)\) the regular polyhedron whose vertices are the endpoints of the edges issuing from one vertex of \(\mathfrak K\). The number of possible cases is, however, restricted by two conditions. First, as is readily seen, \(q(p(\mathfrak K))=p(q(\mathfrak K))\). The second condition follows from the fact that, for every \emph{convex} body in \(R_n\), the corners of the \((n-1)\)-dimensional bounding cells meeting at a vertex \(A\) must have spherical contents whose sum is smaller than the \((n-2)\)-dimensional area of the unit sphere. Applying this for \(n=4\), one obtains, on the basis of the first condition, 11 possible combinations for \(p(\mathfrak K)\) and \(q(\mathfrak K)\): 1. tetrahedron, tetrahedron; 2. tetrahedron, octahedron; 3. tetrahedron, icosahedron; 4. octahedron, hexahedron; 5. hexahedron, tetrahedron; 6. dodecahedron, tetrahedron; 7. hexahedron, octahedron; 8. icosahedron, dodecahedron; 9. hexahedron, icosahedron; 10. dodecahedron, octahedron; 11. dodecahedron, icosahedron. Closer examination shows that 4, 8, or 12 tetrahedra, 6 octahedra, 4 hexahedra, or 4 dodecahedra do not yet fill the space about a point in \(R_3\); that 8 hexahedra are exactly sufficient for this purpose; while for 12 icosahedra, 20 hexahedra, and 8 or 20 dodecahedra respectively, there is not enough room. Thus only cases 1 through 6 remain. That regular bodies actually correspond to these cases follows from further discussion, which may be carried out analytically by setting up the coordinates of the vertices, or purely geometrically. --- The 6 regular polytopes and their most important features are collected in the following table.
\begin{center} \begin{tabular}{@{}c@{\;}r|r|r|r|r|r|l|l@{}} \hline & Name & \(e\) & \(k\) & \(f\) & \(r\) & \(i\) & \(p(\mathfrak K)\) & \(q(\mathfrak K)\) \\ \hline & 5-cell & 5 & 10 & 10 & 5 & 120 & Tetrahedron & Tetrahedron \\ \Zwei & 8-cell & 16 & 32 & 24 & 8 & 384 & Hexahedron & Tetrahedron \\ & 16-cell & 8 & 24 & 32 & 16 & 384 & Tetrahedron & Octahedron \\ & 24-cell & 24 & 96 & 96 & 24 & 1152 & Octahedron & Hexahedron \\ \Zwei & 120-cell & 600 & 1200 & 720 & 120 & 14400 & Dodecahedron & Tetrahedron \\ & 600-cell & 120 & 720 & 1200 & 600 & 14400 & Tetrahedron & Icosahedron \\ \hline \end{tabular} \end{center}
The polytope is named for the number \(r\) of its three-dimensional bounding cells. The letter \(i\) denotes the number of incidence groups (combinations of one vertex, edge, face, and spatial cell in incident position); this is also the number of symmetry operations of the polytope, half of which are motions and half symmetric\NFolio{16}{122} operations. Two of the polytopes, the \emph{5-cell} and the \emph{24-cell}, are reciprocal to themselves, while the \emph{8-cell} and \emph{16-cell}, and the \emph{120-cell} and \emph{600-cell}, form reciprocal pairs. If the regular polytope is centrally projected onto its circumscribed sphere, a \emph{regular spherical net} is obtained. These nets occur in conjugate pairs, the cell centers of one being the vertices of the other; the associated polytopes are reciprocal. Models of projections of the regular bodies onto \(R_3\) have been constructed according to the specifications of V. Schlegel.

E. Heß determined the \emph{regular star polytopes of \(R_4\)} and calculated their species, that is, the number of coverings produced by their central projection onto the circumscribed sphere.\footnote{Marburg. Ber. (1885), pp. 31--57.} There are 10 of them: two self-reciprocal ones and four reciprocal pairs. They all belong to the group of the 120-cell and 600-cell.

In every \(R_n(n>4)\), there are, as Stringham likewise found at the place cited, only three regular bodies \(A_n,B_n,C_n\), which fall into three series \(A,B,C\). To them correspond, in \(R_2\), the triangle, square, square; in \(R_3\), the tetrahedron, hexahedron, octahedron; and in \(R_4\), the 5-cell, 8-cell, 16-cell. The regular simplex \(A_n\) has \(n+1\) vertices at equal distances from one another and is reciprocal to itself. With a suitable choice of rectangular coordinate system, the coordinates \(x_i=\pm1\) \((i=1,\ldots,n)\) give the \(2^n\) vertices of \(B_n\); the \(2n\) vertices of the reciprocal \(C_n\) are obtained by marking equal segments in both directions on all axes of the rectangular system.

\textbf{51. Finite groups of motions in \(R_n\) and the associated divisions of space.} Since a point \(O\) remains fixed under the groups to be discussed here, they appear as \emph{rotation groups} (or extended rotation groups), or also as groups of motions of an \((n-1)\)-dimensional spherical space. Among the groups of motions of such a space, the finite groups \(\mathfrak G\) are characterized by containing no \emph{infinitesimal} operations (that is, by being \emph{discontinuous}). This terminology can be explained geometrically as follows: for every \((n-1)\)-dimensional piece \(S\) of the sphere, a positive \(\varepsilon\) can be chosen so that, under every operation of \(\mathfrak G\) other than the identity, there are points in \(S\) that undergo a displacement \(>\varepsilon\). Taking \(O\) as the origin of an orthogonal coordinate system, the motions and symmetric operations appear as precisely those linear homogeneous substitutions that leave unchanged the positive quadratic form \(E=\sum x_i^2\) (the \NFolio{16}{123}unit form), that is, as orthogonal substitutions. The \emph{problem of enumerating the finite groups of motions in \(R_n\)}, or all finite motion groups of the \emph{spherical \((n-1)\)-dimensional space \(S_{n-1}\)}, is contained as a special case in the more general problem of enumerating all finite real groups of linear substitutions, or matrices, in \(n\) variables. Conversely, the more general problem can immediately be reduced to the special one. For every finite real group \(\mathfrak G\) there is a \emph{positive definite quadratic form \(F\)} left unchanged by all operations of \(\mathfrak G\). It is obtained by applying all operations of \(\mathfrak G\) to an arbitrary positive definite form and adding the resulting forms (I B 3f (A. Wiman), no. 8). By a real substitution \(S\), \(F\) can be transformed into the unit form \(E\), which is then left unchanged by all operations of \(\mathfrak H=S^{-1}\mathfrak G S\). Thus the group \(\mathfrak H\), similar to \(\mathfrak G\), is orthogonal. Something analogous holds in the complex domain. Here every finite group leaves a \emph{positive Hermitian form} unchanged and is therefore similar to a group of \emph{unitary} substitutions. A substitution or matrix \(U\) is called unitary when it leaves invariant the Hermitian form \(\sum x_i\bar{x}_i\), where \(\bar{x}_i\) denotes the complex conjugate of \(x_i\). A unitary substitution can in turn be interpreted as a rotation in complex \(R_n\), provided the distance between two points \(x_1,\ldots,x_n\) and \(y_1,\ldots,y_n\) is defined by the expression \(\sqrt{\sum(x_k-y_k)(\bar{x}_k-\bar{y}_k)}\). --- For the solution of the general problem of determining all finite groups of linear substitutions in \(n\) variables, C. Jordan proposed an approach (cf. I B 3f (A. Wiman), no. 5) by showing that every such group possesses an invariant commutative subgroup whose index does not exceed a certain bound depending only on \(n\). Simpler proofs of the same theorem were given by L. Bieberbach and G. Frobenius.\footnote{L. Bieberbach, Berlin. Sitzungsber. d. Akad. d. W. 1911, pp. 231--240; G. Frobenius, Berlin. Sitzungsber. d. Akad. d. W. 1911, pp. 241--248.}

If the spherical (real) manifold \(S_{n-1}\) is projected from its center \(O\) onto a \emph{projective \(R_{n-1}\)} and thereby mapped \emph{two-to-one} onto it, and if the coordinates of a point of \(S_{n-1}\) are at the same time regarded as \emph{homogeneous} coordinates of a point of \(R_{n-1}\), then the \emph{motions} of \(S_{n-1}\) correspond in \(R_{n-1}\) to \emph{collineations}. These too may be interpreted as motions if the invariant configuration \(\sum x_i^2=0\) is taken as the \emph{fundamental configuration of an elliptic metric determination} of \(R_{n-1}\). Every operation of \(R_{n-1}\) then corresponds to two operations of \(S_{n-1}\), each obtained from the other \NFolio{16}{124}by multiplication with the inversion \(J\) at the center \(O\). If \(n\) is odd, \(J\) is a symmetric operation, so that one of the two operations of \(S_{n-1}\) is a motion and the other is symmetric. In \(R_{n-1}\), whose indicatrix is reversible in this case, two kinds of operation can no longer be distinguished, and the whole group is isomorphic to the motion group of \(S_{n-1}\). But if \(n\) is even, \(J\) is a motion; in \(R_{n-1}\) two indicatrices, and accordingly motions and symmetric operations, can be distinguished; each operation of \(R_{n-1}\) corresponds to two operations of the same kind in \(S_{n-1}\).

Besides \(n=3\), the case \(n=4\) has also been treated in detail. E. Goursat devoted an extensive paper to it which, although entitled ``Sur les substitutions orthogonales et les divisions réguliers\Sic{16-33} de l'espace'',\footnote{Ann. Éc. Norm. (3) 6 (1889), pp. 9--102.} concerns the spherical \(S_3\) less than the elliptic \(R_3\). \emph{In the latter}, as was probably first observed by Clifford and F. Klein,\footnote{Klein, Math. Ann. 37 (1890), p. 548; see also the references there, p. 546.} \emph{the group \(\mathfrak G\) of all motions decomposes into the direct product of two subgroups \(\mathfrak G_1,\mathfrak G_2\)}, corresponding to the two reguli of the imaginary order surface \(F\). Each subgroup permutes the lines of one ruling and leaves those of the other unchanged. Under \emph{symmetric operations}, the two rulings are interchanged. The groups \(\mathfrak G_1\) and \(\mathfrak G_2\) can be put into holohedric isomorphism with the \emph{group of (real) rotations in Euclidean \(R_3\)}, hence with the motion group of \(S_2\). Selecting two finite subgroups of this group and combining the corresponding subgroups of \(\mathfrak G_1\) and \(\mathfrak G_2\) yields a finite motion group of elliptic space \(E_3\). The groups so obtained and their subgroups exhaust all finite motion groups of this \(E_3\). As is readily seen, not every such group can be extended to a group of the second kind. To obtain all \emph{these} groups, start from a finite subgroup \(\mathfrak H_1\) of \(\mathfrak G_1\). If \(S\) denotes any involutory operation of the second kind, hence an involutory collineation carrying \(F\) into itself while interchanging its two rulings, and consequently transforming \(\mathfrak H_1\) into an isomorphic subgroup \(\mathfrak H_2\) of \(\mathfrak G_2\), then adjoining \(\mathfrak H_1,\mathfrak H_2,S\) yields a group of the second kind; and every group of the second kind is identical with a group so obtained, or with a subgroup of one.

The structure of the full motion \NFolio{16}{125}group of the spherical \(S_3\) is not quite so simple. The analytic treatment becomes very simple through use of the \emph{quaternion calculus}. Quaternions are complex numbers of the form
\[ \xi=x_0+x_1i+x_2j+x_3k \]
with real coefficients \(x\) and the 4 units \(1,i,j,k\), for which the multiplication laws
\[ \begin{gathered} i^2=j^2=k^2=-1\\ jk=-kj=i,\qquad ki=-ik=j,\qquad ij=-ji=k \end{gathered} \]
hold. They are distinguished by the fact that multiplication is \emph{uniquely reversible} in the sense that each of the two equations \(\alpha\xi=\beta\), \(\xi\alpha=\beta\), where \(\alpha,\beta\) are given quaternions and \(\xi\) is sought, always has one and only one solution provided \(\alpha\neq0\) (I A 4, no. 9). (Because multiplication is not commutative, these two solutions are in general different.) The nonzero quaternions therefore form a \emph{group}. A distinguished subgroup \(\mathfrak G\) is formed by the quaternions \(\xi\) whose absolute value
\[ |\xi|=\sqrt{x_0^2+x_1^2+x_2^2+x_3^2} \]
equals 1. \emph{\(\mathfrak G\) is doubly isomorphic to the group of rotations in \(R_3\).} Namely, interpret every quaternion of the form \(\xi=x_1i+x_2j+x_3k\) as a point \((x_1,x_2,x_3)\) in \(R_n\)\Sic{16-34}, and, if \(\alpha\) is any quaternion of absolute value 1, let \((\alpha)\) denote the operation carrying \(\xi\) into \(\alpha^{-1}\xi\alpha\). Then \((\alpha)\) represents a \emph{rotation}, and \((-\alpha)\) represents the \emph{same} rotation. If instead every quaternion \(\xi=x_0+x_1i+x_2j+x_3k\) is interpreted as a point \((x_0,x_1,x_2,x_3)\) in (Euclidean) \(R_4\), then the operation \((\alpha,\beta)\) \((|\alpha|=1,\ |\beta|=1)\), carrying \(\xi\) into \(\alpha\xi\beta\), represents a \emph{rotation in \(R_4\)} (about the origin). Here too each rotation is represented twice, since \((\alpha,\beta)=(-\alpha,-\beta)\). Composition of this operation with inversion gives \((\alpha,-\beta)=(-\alpha,\beta)\). Every finite motion group of \(S_2\) corresponds to a finite quaternion group of twice the order, which always contains \(-\alpha\) together with \(\alpha\). Corresponding to the icosahedral, octahedral, and included tetrahedral groups, one thereby obtains three groups \(\mathfrak H_{120},\mathfrak H_{48},\mathfrak H_{24}\). The elements of \(\mathfrak H_{120}\), interpreted as points in \(R_4\), are the vertices of a regular 600-cell; its motion group is obtained by allowing \(\alpha\) and \(\beta\) in \((\alpha,\beta)\) to run through all elements of \(\mathfrak H_{120}\). The elements of \(\mathfrak H_{24}\) and \(\mathfrak H_{48}\), respectively, give the vertices of one and of two conjugate 24-cells. The operations \((\alpha,\beta)\), where \(\alpha,\beta\) are taken from the group \(\mathfrak H_{48}\), carry each of the two polytopes into itself if \(\alpha\) and \(\beta\) either both belong to \(\mathfrak H_{24}\) or both do not; otherwise \NFolio{16}{126}the two polytopes are interchanged. The groups can be arranged so that, together with \(\alpha=a_0+a_1i+a_2j+a_3k\), they always contain the conjugate quaternion \(\bar\alpha=a_0-a_1i-a_2j-a_3k\); adjoining the operation that interchanges conjugate quaternions then gives all symmetry operations of the second kind.

Instead of the \emph{quaternion calculus}, the \emph{matrix calculus} (linear substitutions) may equally well be used. To every quaternion
\[a+bi+cj+dk \tag{41}\]
assign both a real matrix of degree four
\[\begin{pmatrix} a&-b&-c&-d\\ b&a&-d&c\\ c&d&a&-b\\ d&-c&b&a \end{pmatrix} \tag{42}\]
and a matrix of degree two with ordinary complex numbers
\[\begin{pmatrix} a+bi&c+di\\ -c+di&a-bi \end{pmatrix} = \begin{pmatrix} p&q\\ -\bar q&\bar p \end{pmatrix} \tag{43}\]
Then the product of two quaternions corresponds to the product of the associated matrices of form (42) or (43). In particular, the quaternions of absolute value 1 correspond to the \emph{unitary} substitutions \(\begin{pmatrix}p&q\\-\bar q&\bar p\end{pmatrix}\) \((|p|^2+|q|^2=1)\), which, like the quaternions, can therefore be used to denote rotations.\footnote{Cf. the presentation in F. Klein, Vorlesungen über das Ikosaeder, Leipzig 1884, section I, chap. II, § 3, where the connection among the different calculational forms is also clarified and the relevant literature is listed.}

For a group \(\mathfrak G\) of \(m\) symmetry operations of a spherical manifold \(S_{n-1}\) (or an elliptic \(E_{n-1}\)), imagined as lying in \(R_n\) with center \(O\), \emph{fundamental regions} (no. 46) can always be constructed in many ways, even if the boundary of the regions is required to consist of pieces of greatest spherical \(S_{n-2}\)'s. Choose, as is always possible, a point \(P_1\) in \(S_{n-1}\) that the operations of \(\mathfrak G\) carry into mutually distinct points \(P_1,\ldots,P_m\), and draw at the points \(P_i\) the tangent planes \(\alpha_i\) to \(S_{n-1}\). This gives a definite ``\emph{normal}'' division of the group into regions, belonging to this system of equivalent points. In each plane \(\alpha_i\) there is then a region \(F_i'\), containing \(P_i\) and bounded by the intersections with the other planes; its central projection onto \(S_{n-1}\) gives a fundamental region \(F_i\). The fundamental regions \NFolio{16}{127}\(F_1,\ldots,F_m\) fill \(S_{n-1}\) without gaps and without common interior points, and are permuted by the group \(\mathfrak G\). An operation of \(\mathfrak G\) is determined by prescribing that it carry a given region \(F_i\) into another given region \(F_k\). The region \(F_i\) consists of all points of \(S_{n-1}\) whose (spherical) distance from \(P_i\) is no greater than their distance from any of the other points in the sequence \(P_1,\ldots,P_m\).\footnote{The designation ``normal'' for such fundamental regions is used by R. Fricke, II B 4, no. 9.} Special investigations exist, besides those for \(S_2\) (no. 46), also for \(S_3\). In particular, E. Goursat derived (at the place cited) the cases in which the fundamental region is a spherical tetrahedron and the whole division can be obtained by repeated reflections in its bounding faces, hence the analogue of the problem treated by H. A. Schwarz for \(S_2\). Yet fundamental regions for every arbitrary group \(\mathfrak G\) cannot be obtained by combining such tetrahedra, as they can for \(S_2\).

\textbf{52. Motion groups and divisions of space under Euclidean and hyperbolic metric determination.} If a finite group \(\mathfrak G\) of motions (and symmetric operations) is given in \emph{Euclidean \(R_n\)} or \emph{hyperbolic space \(H_n\)}, at least one point \(O\) remains invariant. These groups are therefore rotation groups carrying every sphere about \(O\) into itself. The geometry on such a sphere is the same whether the sphere is considered in Euclidean or hyperbolic space. Thus in the latter case one obtains the same groups already considered. Now let \(\mathfrak G\) be an infinite group. If \(P\) is an arbitrary point and \(\mathfrak M\) the set of all points equivalent to it with respect to \(\mathfrak G\), that is, all points carried into \(P\) by the operations of \(\mathfrak G\), two cases must be distinguished according as \(P\)\Sic{16-35} has accumulation points (at finite distance) or not. In the first case every point of \(\mathfrak M\) is itself an accumulation point. This distinction depends solely on the nature of the group, not on the choice of the point \(P\). If there are no accumulation points, the group is called properly discontinuous.\footnote{H. Poincaré, Mémoire sur les groupes Kleinéens, Acta math. 3 (1883), p. 57.} A \emph{motion} group that is \emph{discontinuous} in the sense explained in no. 51 is also always \emph{properly} discontinuous. If \(\mathfrak G\) is not discontinuous, every point is an accumulation point of equivalent points.

A \emph{regular point system}, or a \emph{regular division of space}, means a system of isolated points or of regions filling \NFolio{16}{128}the whole space whose symmetry operations (that is, operations of the first or second kind carrying the whole system into itself) allow any point or region of the system to be brought into the place of any other. These symmetry operations together form a discontinuous group. The concepts of \emph{regular point system}, or \emph{regular division}, and of \emph{discontinuous group} are most closely connected. \emph{Historically}, regular systems were the starting point; it was only through their investigation that groups were reached. A more advanced development clearly requires placing the group concept first, since the group belonging to a regular system is completely determined, whereas conversely several regular point systems (systems of equivalent points) and divisions of space (fundamental regions) belong to every group. This standpoint, however, has not yet been completely attained, and in \emph{hyperbolic} geometry in particular one is still generally obliged to define the groups \emph{by fundamental regions}.

For every arbitrary point set \(\mathfrak M\) in \(R_n\) or \(H_n\) having no accumulation points, the following holds. Assign to every point \(P_i\) of \(\mathfrak M\) the spatial region \(F_i\) consisting of all points no nearer to any point of \(\mathfrak M\) than to \(P_i\). Then the \(F_i\) are convex pieces that fill space without gaps and have no interior points in common. If the space is Euclidean and \(\mathfrak M\) has no \emph{planar bound}, that is, if points of \(\mathfrak M\) lie on each side of every plane (in which case we say that \(\mathfrak M\) is \emph{distributed without bound through space}), every region \(F_i\) lies wholly at finite distance and is bounded by only finitely many planes, hence is a convex \emph{polyhedron}.

Let a discontinuous motion group \(\mathfrak G\) be given. Choose, as is possible, a point \(P\) left unchanged by no operation of \(\mathfrak G\), and construct the associated \(F_i\) for the system of all equivalent points \(P_i\). This yields \emph{a regular (normal) division of space belonging to \(\mathfrak G\)}. Two fundamental regions \(F_i,F_k\) uniquely determine an operation of \(\mathfrak G\) carrying \(F_i\) into \(F_k\).

Naturally, the indicated method gives only special kinds of fundamental regions or divisions of space. Let \(P_1\) be an arbitrary point of space and \(\mathfrak G_1\) the subgroup of all operations of \(\mathfrak G\) that leave \(P_1\) unchanged. If \(\mathfrak G_1\) does not reduce to the identity, then \(P_1\), in every division into \NFolio{16}{129}fundamental regions, must lie on the \emph{boundary} of such regions; and if no second point besides \(P_1\) remains fixed under all operations of \(\mathfrak G_1\), it must even occur as a \emph{vertex of the division}. Such a point is therefore called a \emph{fixed} vertex, in contrast to the \emph{accidental} vertices of a division, which are not vertices in other divisions belonging to \(\mathfrak G\) (II B 4 (R. Fricke), no. 8). The discontinuous groups \(\mathfrak G\) can be divided into those for which one, and then every, system of equivalent points is \emph{distributed without bound} in space, and those for which this is not the case; they can further be divided according as they possess a \emph{finite} fundamental region or not. In \(R_n\) the two principles of classification coincide; in \(H_n\), the unbounded distribution of the systems of equivalent points is a necessary but not a sufficient condition for the existence of a finite fundamental region.

\textbf{53. Further details for the case of the Euclidean \(R_n\).} The simplest groups to be considered here are those containing only translations. The operations of such a group \(\mathfrak T\) commute with one another and can be represented uniquely in the form
\[ T_1^{r_1}\cdot T_2^{r_2}\cdots T_k^{r_k} \]
where the exponents \(r\) run through all integers. Here \(k\leq n\), and if the group has a finite fundamental region, \(k=n\). The operations \(T_1,\ldots,T_n\) are then translations in \(n\) independent directions. A system of equivalent points forms a \emph{\Example{64}space lattice} constituted by the intersection points of \(n\) families of equidistant parallel planes. They divide space into congruent (\emph{elementary}) parallelepipeds, which are at the same time fundamental regions for the group. From one system of \emph{fundamental translations} \(T_1,\ldots,T_n\), any other is obtained in the form
\[ U_i=T_1^{p_{i1}}\cdots T_n^{p_{in}}\qquad(i=1,\ldots,n), \]
by choosing for \((p_{ik})\) a matrix of determinant \(\pm1\).

The lattices in \(R_2\) and \(R_3\) were studied by A. Bravais.\footnote{J. éc. pol. 33 (1848), pp. 1--128.} Besides translations, a lattice is also carried into coincidence with itself by \emph{inversions}; other symmetry operations may possibly occur as well. Bravais divides the lattices into kinds according to their \emph{symmetry relations}, counting as of the same kind those that can be continuously transformed into one another without alteration of their symmetry relations. There are 5 kinds of plane lattices. The symmetry of the ordinary lattice is increased when the \emph{elementary parallelogram} becomes a rectangle or rhombus, and a \NFolio{16}{130}further increase occurs when the rhombus becomes a square or is composed of two equilateral triangles. In \(R_3\) there are 14 different kinds\footnote{M. L. Frankenheim had found these earlier (1835); see V 7, note 109.} (V 7 (Liebisch--Schönflies--Mügge), no. 36). --- The problem of the fundamental regions belonging to a translation group can be formulated as follows: the different \emph{divisions of space into congruent and parallelly situated polyhedra} are to be specified. Since affinity carries such a division into another of the same kind, affinely related divisions will not be regarded as distinct. There are then only 5 \emph{convex} divisions of this kind in \(R_3\).\footnote{E. v. Fedorow, Elem. d. Gestaltenlehre, Ztschr. f. Krist. 21 (1893), pp. 691, 692 (V 7, no. 44). H. Minkowski also treats this problem, Werke 2, p. 120.}

In this connection it may also be mentioned that the problem of \emph{regular divisions of space in the narrower sense}, in which both all cells and all vertices are regular, has only \emph{one} solution in \(R_3\), and likewise in \(R_n(n\geq5)\): the analogue of the division of the plane into squares and of space into cubes. In the plane there are in addition the \emph{divisions into regular triangles or hexagons}; in \(R_4\), those into \emph{regular 16-cells or 24-cells}.\footnote{P. H. Schoute, Mehrdim. Geom. II, Leipzig 1905, p. 261.}

C. Jordan first determined the motion groups of the first kind in \(R_3\).\footnote{Ann. di mat. (2) 2 (1868/69), p. 180.} After him, and initially independently of him, L. Sohncke\footnote{J. f. Math. 77 (1874), p. 47; Die unbegrenzten regelmäßigen Punktsysteme, Karlsruhe 1876; Entwicklung einer Theorie der Kristallstruktur, Leipzig 1879.} arrived at the same question from an effort to provide a unified foundation for the \emph{theory of crystal structure}. His hypothesis that the \emph{centers of gravity of the crystal molecules} (when the crystal is imagined without bound) form a \emph{regular point system} led him at first, under the tacit assumption that equivalent lines must be parallel, to the Bravais lattices. By contrast, investigation freed from that unnecessary restriction gives the result that such a system consists of one or more interpenetrating space lattices. Sohncke revised Jordan's paper, filled several gaps, and excluded those groups that contain infinitesimal operations. A. Schönflies and E. Fedorow added the groups of the second \NFolio{16}{131}kind\footnote{A. Schönflies, Math. Ann. 28 (1887), p. 319; 29 (1887), p. 50; 34 (1889), p. 173; Kristallsysteme u. Kristallstruktur, Leipzig 1891. E. v. Fedorow, Symmetrie d. regelm. Systeme von Figuren, Petersburg 1890.} and determined the associated divisions of space. L. Bieberbach treated the problem for \(R_n\),\footnote{Math. Ann. 70 (1910), p. 297; Gött. Nachr. (1918\Sic{16-37}); Math. Ann. 72 (1912), p. 400.} while G. Frobenius substantially simplified his presentation and modified it so that it also applies to \emph{complex \(R_n\)}.\footnote{Berlin. Sitzungsber. d. Akad. d. W. (1911), p. 654.}

Every operation of a discontinuous group \(\mathfrak G\) of the first or second kind can be represented in the form \(T\cdot H\), where \(T\) denotes a \emph{translation} and \(H\) a \emph{rotation} about the origin. The operations \(T\) and \(H\) need not, however, belong separately to \(\mathfrak G\). Analytically the operation appears as a linear nonhomogeneous substitution
\[ y_i=p_i+\sum_{k=1}^{n}a_{ik}x_k\qquad(i=1,\ldots,n) \]
Here the \emph{orthogonal} matrix \((a_{ik})\) corresponds to the rotation \(H\), while \(T\) is determined by the numbers \(p_i\). In extending to the complex domain, \emph{unitary} matrices take the place of orthogonal ones. If the coordinate system can be chosen so that some of the variables \(y\), say \(y_1,\ldots,y_k\) \((0<k<n)\), can be expressed homogeneously in terms of the corresponding \(x\)'s alone, so that in \emph{all} substitutions of the group the quantities \(p_i,a_{ir}\) \((i=1,\ldots,k;\ r=k+1,\ldots,n)\) vanish, the group is called \emph{decomposable}; otherwise it is \emph{indecomposable}. The requirement that the group be \emph{discontinuous} is expressed analytically by demanding that the absolute values of the quantities \(p_i\) and \(a_{ik}-e_{ik}\) \((i,k=1,\ldots,n;\ e_{ik}=1\) or \(0\), according as \(i=k\) or \(i\neq k)\), in all substitutions of the group, whenever nonzero, lie above a fixed positive quantity. The further requirement of the \emph{existence of a finite fundamental region} is equivalent to the \emph{indecomposability} of the group. The rotations \(H\), which are independent of the choice of origin, form the \emph{auxiliary group \(\mathfrak H\)} belonging to \(\mathfrak G\); the translations occurring in \(\mathfrak G\) form an \emph{invariant subgroup \(\mathfrak T\)}. The quotient \(\mathfrak G:\mathfrak T\) is holohedrically isomorphic to \(\mathfrak H\). The following fundamental theorems hold:

\emph{A discrete motion group \(\mathfrak G\) with a finite fundamental region possesses \(n\) independent translations.} Thus its translation group \(\mathfrak T\) already has a finite fundamental region. \emph{Its auxiliary group \(\mathfrak G:\mathfrak T\), or \(\mathfrak H\), is finite.}

\NFolio{16}{132}Further insight into the nature of these groups is obtained through a suitable choice of coordinate system. Let \(h\) denote the order of \(\mathfrak H\). First, the origin can be chosen so that, in representing the operations in the form \(T\cdot H\), the \(h\)-fold multiple of every translation \(T\), hence \(T^h\), itself occurs in \(\mathfrak G\), and therefore in \(\mathfrak T\). It is then advantageous to abandon the requirement of an orthogonal coordinate system and introduce parallel coordinates: let the directions of the axes coincide with the directions of \(n\) translations \(T_1,\ldots,T_n\) generating the group \(\mathfrak T\), and take as unit on each axis the \(h\)th part of the displacement produced by the associated translation \(T_k\). In this way the linear substitutions representing the group \(\mathfrak G\) become \emph{integral}. The finite auxiliary group \(\mathfrak H\) is thus written in linear \emph{homogeneous} integral substitutions. By a theorem of C. Jordan, for every \(n\) there are only \emph{finitely many inequivalent groups} of this kind.\footnote{C. Jordan, J. éc. polyt. 48 (1880). Other proofs were given by H. Minkowski, J. f. Math. 129 (1905), p. 220; L. Bieberbach, Über die Minkowskische Reduktion usw., Gött. Nachr. (1912).} Further, it can be shown by simple reasoning that only finitely many motion groups belong to each such integral group. From all this it follows that:

\emph{The number of discontinuous motion groups with a finite fundamental region in \(R_n\) is finite.}

It must be carefully observed, however, that two groups count as \emph{not distinct} when they can be transformed into one another by a linear substitution, or, geometrically expressed, when they are \emph{affine}.\footnote{This sharper formulation is due to Frobenius, whereas Bieberbach regards the groups as equal whenever they are isomorphic.} (If only \emph{congruent} groups, or groups \emph{similar in the geometric sense}, were counted as equal, the number of translation groups alone would already be infinite.) --- An important result for \emph{crystallography} obtained from these investigations is \emph{that precisely those finite groups occur as auxiliary groups \(\mathfrak H\) which can be represented rationally in a suitable coordinate system}. For \(n=3\), these are exactly the 32 \emph{crystallographic} groups, and it follows that the \emph{law of rational indices} is a consequence of the \emph{structural hypothesis}.

\textbf{54. Further details for the case of the hyperbolic \(H_n\).} In all cases in which the discrete motion group (of the first or second kind) \(\mathfrak G\) of \(H_n\) possesses a fundamental region \(F_0\) bounded by only \NFolio{16}{133}\emph{finitely} many planes, and in particular whenever a finite fundamental region exists, \(\mathfrak G\) can be generated by a \emph{finite number of generating operations} between which there are a \emph{finite number of independent relations}.\footnote{H. Poincaré, Acta math. 1 (1882), pp. 1--62, and 3 (1883), pp. 49--92.} If \(F_1,\ldots,F_m\) are the fundamental regions neighboring \(F_0\), and \(\varphi_k\) denotes the operation carrying \(F_0\) into \(F_k\), then
\[\varphi_1,\ldots,\varphi_m \tag{44}\]
form a \emph{system of generating operations}. Apart from order, however, \(\varphi_1^{-1},\ldots,\varphi_m^{-1}\) agree with \(\varphi_1,\ldots,\varphi_m\). The number of generating operations can therefore immediately be reduced to \(\frac{m+\delta}{2}\) when \(\delta\) of the operations (44) are reciprocal to themselves. Further, let \(\mathfrak a\) be an \((n-2)\)-dimensional boundary element of \(F_0\), hence for \(n=2\) a vertex and for \(n=3\) an edge of \(F_0\). The fundamental regions incident with \(\mathfrak a\) are then arranged in a cycle
\[ F_0=F'_0,F'_1,F'_2,\ldots,F'_{p-1},F'_p=F'_0 \]
If \(\sigma_k\) is the operation carrying \(F_0\) into \(F'_k\), then \(\sigma_k\sigma_{k+1}^{-1}\) is an operation from the sequence (44), and if \(\sigma_k\sigma_{k+1}^{-1}=\varphi_{r_{k+1}}\), then
\[ \varphi_{r_1}\cdot\varphi_{r_2}\cdots\varphi_{r_p}=1. \]
If \(m'\) is the number of \((n-2)\)-dimensional boundary elements of \(F_0\), so that \(m'\leq\frac{m(m-1)}{2}\), one obtains \(m'\) such relations; and \emph{every relation among the generating operations (44) can be derived from these}.

All this applies in the same way to groups of the first and second kinds. Now suppose that \(\mathfrak G\) contains only \emph{motions}. If \(\alpha_k\) denotes the face along which \(F_0\) and \(F_k\) border one another, each reciprocal pair \(\varphi_r,\varphi_s=\varphi_r^{-1}\) from (44) corresponds to a \emph{pair of congruent faces} \(\alpha_r,\alpha_s\); the motion \(\varphi_s\) carries \(\alpha_r\) into \(\alpha_s\). Viewed from the interior of \(F_0\), the faces \(\alpha_r\) and \(\alpha_s\) appear mapped symmetrically onto one another. The points of the boundary of \(F_0\) are thereby paired. Further, the \((n-2)\)-dimensional boundary elements of \(F_0\) fall into \emph{cycles of equivalent elements}. Thus from the element denoted above by \(\mathfrak a\) there arises a cycle
\[\mathfrak a=\mathfrak a_0,\mathfrak a_1,\ldots,\mathfrak a_{p-1},\mathfrak a_p=\mathfrak a_0 \tag{45}\]
where \(\mathfrak a_k\) is carried into \(\mathfrak a_{k+1}\) by \(\varphi_{r_{k+1}}\). The elements (45) need not all be distinct. If \(\mathfrak a_q\) is the first one already \NFolio{16}{134}encountered, then \(\mathfrak a_q=\mathfrak a_0\), and in general \(\mathfrak a_{q+k}=\mathfrak a_k\). The integer \(r=\frac{p}{q}\) gives the number of operations of \(\mathfrak G\) that leave the element \(\mathfrak a\) unchanged. The interior dihedral angles of \(F_0\) at the edges \(\mathfrak a_0,\mathfrak a_1,\ldots,\mathfrak a_{q-1}\) have sum \(\frac{2\pi}{r}\).

It is of the greatest importance that the properties of a fundamental region of a motion group derived in this way \emph{characterize it completely} as such. That is, suppose a convex region \(F_0\), bounded by finitely many planes, is given, with its boundary faces congruently paired, while its \((n-2)\)-dimensional boundary elements fall into cycles of congruent elements, in such a way that, whenever \(\mathfrak a,\mathfrak a'\) belong to the same cycle and \(\alpha\) is one boundary face through \(\mathfrak a\), a motion can bring \(\mathfrak a\) into coincidence with \(\mathfrak a'\) and simultaneously \(\alpha\) with the congruent boundary face; and suppose the sum of the dihedral angles at the elements of each cycle is an aliquot part of \(2\pi\). Then \(F_0\) is the \emph{fundamental region of a discrete motion group}.\footnote{Among other things, it follows that in \(H_3\) the regular divisions of space in the narrower sense listed under 8 through 11 in no. 50 are possible; likewise, in \(H_2\), the division into regular \(p\)-gons, \(q\) of which meet at each vertex, is possible when \(\frac1p+\frac1q<\frac12\). This was already asserted by V. Schlegel at the place cited, but not proved.}

\emph{A completely determined manifold \(\mathfrak M\), in the sense of analysis situs, belongs to a discontinuous motion group}; it is obtained by not regarding equivalent points as distinct. One may realize \(\mathfrak M\) by deforming a fundamental region \(F_0\), through stretching and bending, so that each pair of associated points on its boundary coincide. In particular, when \(n=2\), \(\mathfrak M\) is a surface with a definite genus, the ``\emph{genus of the group}''.\footnote{Everything up to this point applies to Euclidean \(R_n\) as well as to \(H_n\).}

The investigations in \(H_n\) can be brought closer to intuition by \emph{mapping \(H_n\) onto the interior of a surface \(\Phi\) of the second degree of elliptic curvature lying in Euclidean \(R_n\)}, the \emph{fundamental surface}, whose equation may be taken in the form
\[ \sum_{k=1}^{n}\frac{x_k^2}{a_k^2}=1 \]
in particular onto the interior of a \emph{sphere}. Following F. Klein, this can be done so that every plane of \(H_n\) corresponds to a \emph{plane} cutting \(\Phi\), insofar as it runs within \(\Phi\). \NFolio{16}{135}The \emph{motions} and \emph{symmetric operations} of \(H_n\) then correspond to the \emph{collineations that carry \(\Phi\) into itself}; in particular, every involutory collineation that fixes the points of a plane cutting \(\Phi\) represents a reflection in that plane. If \(\Phi\) is taken to be a sphere, one may also proceed, following H. Poincaré, so that the planes of \(H_n\) appear as the \emph{spheres orthogonal to \(\Phi\)}, insofar as they run within \(\Phi\). Here the symmetry operations appear as those \emph{circle transformations} (transformations that carry circles into circles\footnote{A. F. Möbius, Leipz. Kgl. Sächs. Ges. d. W. 2 (1855), p. 529 = Werke 2, p. 243.}) that carry \(\Phi\) into itself. Reflection in a plane corresponds to transformation by reciprocal radii in the associated orthogonal sphere. While the Klein mapping has the advantage that planes are again represented as planes, in the Poincaré mapping the \emph{angles are reproduced in their natural magnitude}. If \(H_n\) is extended by adjoining \emph{infinitely distant} points (which correspond to bundles of parallel rays), then under the mapping these pass into the points of the fundamental sphere \(\Phi\). Hence, if the fundamental region of a group \(\mathfrak G\) of \(H_n\) extends to infinity, under the mapping it appears bounded not only by pieces of planes or orthogonal spheres, respectively, but also by pieces of the surface \(\Phi\), or at least reaches as far as that surface.

Both mappings of \(H_n\) onto the interior of the sphere \(\Phi\), whose center and radius we now denote by \(O\) and \(\varrho\), may be made simultaneously, and in such a way that the same point on \(\Phi\) corresponds in both mappings to each infinitely distant point of \(H_n\). Let \(P_1,P_2\) be the points corresponding to an arbitrary point \(P\) of \(H_n\) under the Klein and Poincaré mappings, respectively, and put \(OP_1=r_1,\ OP_2=r_2\). Then \(P_1\) and \(P_2\) lie on the same ray issuing from \(O\), and
\[r_2=\frac{\varrho}{r_1}\left(\varrho-\sqrt{\varrho^2-r_1^2}\right), \qquad r_1=\frac{2r_2\varrho^2}{r_2^2+\varrho^2}. \tag{45\Sic{16-38}}\]
If one does not restrict attention to the interior of \(\Phi\), then, as is also evident from (45), the relation between \(P_1\) and \(P_2\) becomes \emph{one-to-two}. To each \(P_1\) in the interior of \(\Phi\) there correspond two points \(P_2\) on opposite sides of \(\Phi\), which are interchanged by the transformation by reciprocal radii belonging to \(\Phi\). But to the points \(P_1\) of the \emph{exterior space} there correspond \emph{imaginary} points \(P_2\).\footnote{The connection between \(P_1\) and \(P_2\) can be illustrated clearly by a geometric construction in \(R_{n+1}\); see W. Dyck, Leipz. Ber. d. Kgl. Sächs. Ges. d. W. (1883), p. 61.}

\NFolio{16}{136}By \emph{rotation groups} \(\mathfrak D_n\) of \(H_n\), F. Klein\footnote{Automorphe Funkt. I, p. 164.} means in general those (discontinuous) groups of \(H_n\) to which, under the mapping, there corresponds a group with a fixed point \(P_0\), whether this point lies inside, on, or outside \(\Phi\). The bundle of rays belonging to \(P_0\) corresponds in \(H\)\Sic{16-39}, in the first case, to an ordinary bundle of rays, and in the other two cases to one with an ideal point of intersection (infinitely distant in the second case). Those (\((n-1)\)-dimensional) surfaces having the bundle as their normals are carried into themselves by the operations of \(\mathfrak D_n\). In the first case these are spheres \(S_{n-1}\); in the second, surfaces with the metric geometry of a Euclidean \(R_{n-1}\) (Lobachevsky's horospheres); and in the third, surfaces with the metric geometry of an \(H_{n-1}\) (surfaces at constant distance from a plane of \(H_n\), that plane itself being included among them). Accordingly, the \emph{special} groups \(\mathfrak D_n\) of \(H_n\), taken altogether, prove equivalent to \emph{all} groups of an \(S_{n-1},R_{n-1}\), and \(H_{n-1}\).

The historical point of departure for the study of the discontinuous groups of hyperbolic space was formed by Poincaré's \emph{function-theoretic} investigations.\footnote{For this historical development, and for the part played in it especially by Poincaré and Klein, see II B 4 (R. Fricke).} In the case of \(H_2\), regard the plane of the fundamental circle \(\Phi\) as the \emph{plane of the complex numbers} \(z=x+yi\). Under Poincaré's mapping, the motions then appear as \emph{linear fractional substitutions} \(z'=\frac{\alpha z+\beta}{\gamma z+\delta}\). If \(\Phi\) is taken to be the real axis, all motions correspond to all substitutions with real coefficients and positive determinant. The symmetric operations are obtained by also adjoining the substitution \(z'=-\bar z\). --- In the case of \(H_3\), take the \emph{fundamental sphere} \(\Phi\) as the carrier of the complex values \(z\). The transformation undergone by the surface \(\Phi\) under a motion of \(H_3\) then appears as a substitution \(z'=\frac{\alpha z+\beta}{\gamma z+\delta}\); conversely, \emph{every} such \emph{substitution with arbitrary complex coefficients} corresponds to a definite \emph{motion} of \(H_3\).

The transformations undergone by \(\Phi\) itself, however, are no longer motions in the sense of any of the metric geometries; and the same is true of the \emph{exterior space} of \(\Phi\) if it is allowed to participate in the \emph{collineations} by which, following F. Klein, the motions of \(H_3\) or \(H_n\) are represented. In considering groups of such transformations it proves necessary to distinguish \emph{proper}\NFolio{16}{137} and \emph{improper discontinuity}.\footnote{The necessity of such a distinction was pointed out by F. Klein, Math. Ann. 21 (1883), p. 176. H. Poincaré then formulated the concepts \emph{properly} and \emph{improperly discontinuous}, Acta math. 3 (1883), p. 57.} The group \(\mathfrak G\) is called \emph{discontinuous} (properly or improperly) if it contains no infinitesimal operations (in the sense specified in no. 51);\footnote{\emph{Analytically}, when the collineations are denoted by matrices \((a_{ik})\) of determinant \(\pm1\), the condition of discontinuity is again expressed as follows: all quantities \(|a_{ik}-e_{ik}|\) occurring in all the matrices, insofar as they are not 0, must lie above a fixed positive quantity.} it is called \emph{properly discontinuous} at a point \(P\) if that point is not an accumulation point of equivalent points. A collineation group \(\mathfrak G\) that carries \(\Phi\) into itself can be considered in the three regions \emph{inside, on}, and \emph{outside} \(\Phi\). If it is discontinuous in one of these regions, it is so in the other two as well; and it is then \emph{everywhere properly discontinuous} in the \emph{interior} of \(\Phi\). Here, where \(\mathfrak G\) can be interpreted as a motion group of an \(H_n\), the concepts \emph{discontinuous} and \emph{properly discontinuous} coincide. By contrast, on and outside \(\Phi\), the discontinuous group \(\mathfrak G\) need not be properly discontinuous.

Let \(M\) now be the set of all points \emph{on} \(\Phi\), or also \emph{outside} \(\Phi\), at which the group \(\mathfrak G\) is \emph{properly} discontinuous. Assuming that this set \(M\) exists at all, it consists entirely of \emph{interior} points; that is, every point of \(M\) has a neighborhood belonging wholly to \(M\). But \(M\) need not be a connected region in which one can pass from every point to every other along a continuous line. In general, rather, \(M\) will decompose into a finite or countably infinite number of such regions
\[G_1,G_2,\ldots \tag{46}\]
The boundary of such a region is in general \emph{not an analytic} manifold. An operation of \(\mathfrak G\) carries a region \(G_1\) either into itself or into another from the sequence (46). In this way one obtains a system of regions equivalent to \(G_1\). If \(\mathfrak G_1\) is the subgroup of \(\mathfrak G\) whose operations carry \(G_1\) into itself, then \(G_1\) can be divided into fundamental regions, none of which contains equivalent points in its interior, and all of which are permuted among themselves by the operations of \(\mathfrak G_1\). In every region equivalent to \(G_1\), one thereby also obtains a corresponding division into which the division of \(G_1\) is carried by an operation of \(\mathfrak G\). Thus here \NFolio{16}{138}again something similar holds as for the interior of \(\Phi\), except that the latter is a \emph{single} region \(G\) and is \emph{equivalent only to itself}. These circumstances were indicated by F. Klein at the place cited; W. Dyck illustrated the different possibilities by individual examples in the paper already cited.

\textbf{55. Investigations of various kinds.} If only the arrangement of its vertices, edges, and faces is considered, a division of a Euclidean or hyperbolic plane proves to be an (in general) \emph{infinite polyhedral complex of complete connectivity}. W. Dyck uses such complexes to represent an abstract group of operations (I A 6 (H. Burkhardt), no. 15).\footnote{Gruppentheoretische Studien, Math. Ann. 20 (1882), pp. 1--44; 22 (1883), p. 70.} He assumes that the group can be derived from a finite number of generating operations between which only a finite number of independent relations exist. In the polyhedral complexes he uses, every face is incident with only finitely many elements, which therefore form a polygon, whereas at a vertex (in general) infinitely many faces meet. He shows how, for every abstract group, one can find a complex \(\mathfrak C\) of this kind whose isomorphism group has a subgroup \(\mathfrak G'\), simply isomorphic to \(\mathfrak G\), of such a character that every face \(\alpha\) is carried into every other face \(\beta\) by a definite operation of \(\mathfrak G'\).

Among the closed\footnote{\emph{Closed} means only that \emph{two} faces pass through every edge.} infinite, completely connected polyhedral complexes, those in which every element is incident with only finitely many elements are especially noteworthy. Only these will now be considered. With respect to connectivity, the simplest among them are those separated by every polygon (\emph{complexes of genus 0}). Among these, the simplest in turn are those for which, in every such separation, one of the component complexes is \emph{finite} (as, for example, in the divisions of the Euclidean or hyperbolic plane). These may be called complexes \emph{of first order}; while a complex of genus 0 is to be called \emph{of \(r\)th order} if there exist in it \(r-1\), but not \(r\), polygons that neither intersect themselves nor one another and that separate it into exclusively \emph{infinite} component complexes. --- From another point of view, those complexes are noteworthy for which the number of faces at every vertex, and likewise the number of vertices on every face, is the same. For Eberhard's extension process\NFolio{16}{139} (no. 35), the infinite \emph{hexagonoids}\footnote{Morphologie, § 18--21. A. Schönflies, Gött. Nachr. (1894), p. 316.} are important: \emph{complexes of genus 0 having only trihedral vertices and hexagonal faces}. The division of the Euclidean plane into regular hexagons represents such a hexagonoid of \emph{first} order, and indeed the only one. From it, hexagonoids of \emph{second} order (cylinder-like ones) can be derived as follows. In the plane of the regular hexagonal division, take a system of parallel coordinates so that the points with integral coordinates coincide with the centers of the hexagons. Further, let \(a,b\) be two integers, one of which may be \(=0\), and for which \(a^2+b^2\geq4\). Stipulate that two points \(x,y\) and \(x',y'\) are not to count as distinct if two relations of the form
\[ x'=x+ka,\qquad y'=y+kb \]
hold, where \(k\) is an integer. The plane has thereby been made into a cylinder-like manifold, and the hexagonoid of first order passes into one of second order. Eberhard showed that an insertion surface belonging to an elementary polygon (no. 35) is a piece of a second-order hexagonoid obtained in this way, and thus also showed how one can recognize whether a given edge polygon of a convex trihedral polyhedron is an elementary polygon.

J. Steiner\footnote{J. f. Math. 1 (1826), p. 349.} treats the division of space by arbitrary planes and spheres. The decisive question is solely that of the greatest possible number of parts for a given number of dividing elements. Insofar as division by planes is concerned, these investigations were carried further by V. Eberhard.\footnote{J. f. Math. 106 (1890), p. 89.} The number of parts into which projective space is divided by \(n\) planes in general position is always \(\frac16n(n^2-3n+8)\). The further problem is to characterize the different possible systems. Two systems of planes are here regarded as equal when they can be carried continuously into one another without loss of general position.

\begin{center} (Completed on 31 August 1916.) \end{center}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{17}{1927}{\texorpdfstring{On Isoperimetric Problems for Convex Polyhedra I}{On Isoperimetric Problems for Convex Polyhedra I}}
\PaperTitle{On Isoperimetric Problems for Convex Polyhedra.}\SourceLine{Journal für die reine und angewandte Mathematik 158 (1927), 129--153} \begin{center} By Ernst Steinitz in Kiel. \end{center}

\section*{§ 1.}

\NFolio{17}{129}In volume 24 of this Journal, J. Steiner published two papers in which, continuing investigations of Lhuilier dating far back, he treats a wealth of problems concerning maxima and minima for plane, spherical, and spatial figures\footnote{Steiner, Works 2, pp. 177--308. Lhuilier, ``De relatione mutua capacitatis et terminorum figurarum'' (Varsaviae 1782).}. The \Example{42}isoperimetric problems occupy a large part of these papers: from a class of figures, one seeks the figure which, for a given volume \(V\), has the smallest surface area, or, for a given surface area \(F\), has the greatest volume. The expression
\[ \varkappa=\frac{F^3}{V^2}, \]
which is a pure number and has the same value for similar figures, becomes a minimum for the figure sought.

To express ourselves conveniently, we shall call the one of two figures for which \(\varkappa\) has the smaller value the ``\emph{better}'' one. In this sense, the sphere is then the best figure of all. Lhuilier and Steiner made important advances toward proving this long-conjectured fact. A complete proof was achieved only by the later investigations of Schwarz, Minkowski, and others.

Whereas the isoperimetric problem for polygons is settled by the theorem that the regular \(n\)-gon, or \(n\)-side, is also the best (that is, for a given perimeter it has the greatest area), the corresponding problems in space take many different forms and encounter great difficulties. Nor have the investigations yet advanced beyond the first beginnings\footnote{Cf. the introduction to the first of the Steiner papers cited above.}. We obtain, first of all, \emph{two} problems according as we seek to determine the best polyhedron for a given number of \emph{faces} or of \emph{vertices}. But the classification of polyhedra solely by the number of faces or vertices is too superficial. In correctly recognizing the \emph{topological} principle of classification, Euler already distinguished polyhedra according to \emph{types}; accordingly, Steiner formulated the isoperimetric problem as follows: \emph{To find the best among all polyhedra of a given type.} This is to be understood as follows. Imagine that the vertices of a polyhedron are labeled in some fashion, and list the individual polygons bounding the polyhedron by writing down their vertices in cyclic order. In this way we obtain \NFolio{17}{130}a schematic representation of the polyhedron, or, more precisely, of the polyhedron \emph{type}. All polyhedra which, with a suitable labeling of the vertices, yield the same scheme are regarded as \emph{isomorphic}, or as \emph{of the same type}. Thus
\[A_1A_2,\ldots,A_n;\quad SA_1A_2;\quad SA_2A_3;\ldots;\quad SA_{n-1}A_n;\quad SA_nA_1 \tag{1}\]
is the scheme of an \emph{\(n\)-gonal pyramid} with base \(A_1A_2,\ldots,A_n\) and apex \(S\). The isoperimetric problem for this type was already solved by Lhuilier. The best \(n\)-gonal pyramid is characterized by three properties: 1. its base is a regular \(n\)-gon; 2. the line joining the apex \(S\) to the center \(M\) of the base is perpendicular to the latter; 3. the altitude from \(S\) in a lateral face stands to the radius of the circle inscribed in the base as \(3:1\). The third condition may also be replaced by either of the following conditions given by Steiner: 3a. the base is one fourth of the entire surface area; or 3b. the inscribed sphere touches the faces at their centroids. --- The case \(n=3\) yields the theorem \emph{that, among tetrahedra, the regular tetrahedron is the best.}

Besides \emph{pyramids}, Lhuilier and Steiner also treat \emph{bipyramids} and \emph{prisms} (the latter first). A bipyramid is formed by joining two simple pyramids having a common base. If this base is an \(n\)-gon, the surface of the bipyramid is composed of \(2n\) triangles; we obtain the scheme
\[\begin{aligned} &SA_1A_2;\ SA_2A_3;\ldots;\ SA_nA_1;\\ &S'A_1A_2;\ S'A_2A_3;\ldots;\ S'A_nA_1, \end{aligned} \tag{2}\]
where \(S,S'\) are the apices of the two simple pyramids. As the scheme of the \(n\)-gonal prism we obtain
\[\begin{aligned} &A_1A_2,\ldots,A_n;\quad B_1B_2,\ldots,B_n;\\ &A_1A_2B_2B_1;\quad A_2A_3B_3B_2;\ldots;\quad A_nA_1B_1B_n, \end{aligned} \tag{3}\]
where the first two faces listed are the bases and the remaining faces are the lateral faces. It is easy to see that the types designated by (2) and (3) are \emph{dual} to one another. --- The best bipyramid with \(2n\) triangles is now obtained by starting with a pyramid that has properties 1 and 2 stated above for the best pyramid, while the altitude from the apex in a lateral triangle stands to the radius of the circle inscribed in the base in the ratio \(\sqrt3:1\), and adjoining to this pyramid its mirror image with respect to the base. The best \(n\)-gonal prism, on the other hand, is characterized by having regular bases, lateral faces perpendicular to them, and being circumscribed about a sphere.

Lhuilier had already reached these results. \emph{Yet, in contrast to the pyramid case, this does not settle the isoperimetric problem in Steiner's sense,} because ``bipyramid'' and ``prism'' are not designations of \emph{types}. For a polyhedron \emph{of the type of the bipyramid} with \(2n\) triangles, that is, a polyhedron corresponding to scheme (2), is in general not itself a bipyramid when \(n>3\); it is such only if the vertices designated by \(A_1,\ldots,A_n\) all lie in the same plane. Likewise, a polyhedron \emph{of the type of the \(n\)-gonal prism} (\(n\geq3\)) need not itself be a prism. If, for example, from a tetrahedron \(A_1A_2A_3S\) a plane which meets the edges \NFolio{17}{131}\(SA_1,SA_2,SA_3\) at the points \(B_1,B_2,B_3\) cuts off the tetrahedron \(B_1B_2B_3S\), then the remaining pentahedron corresponds to scheme (3) for \(n=3\), and hence is of the type of the triangular prism without itself being one.

Steiner now achieved an essential advance beyond Lhuilier by showing that the best bipyramid with \(2n\) triangles is at the same time the best among all isomorphic polyhedra. \emph{The isoperimetric problem for the bipyramid types was thereby solved.} --- The case \(n=4\) yields the theorem \emph{that the regular octahedron is the best among all isomorphic polyhedra.}

Under these circumstances, it was natural to conjecture that the best \(n\)-gonal \emph{prism} might also be the \Example{9}best polyhedron within the entire type. Steiner stated this conjecture without being able to decide its correctness in a single case. We shall return to this question below (§ 5).

Steiner also emphatically pointed out one further circumstance: for pyramids, bipyramids, and prisms alike, the best polyhedron is circumscribed about a sphere, in such a way that each face is touched at its centroid. He accordingly poses the question: \emph{For every type of convex polyhedra, does the best polyhedron possess an inscribed sphere which touches the faces at their centroids?}

\section*{§ 2.}

For later reference, we assemble here the values of the expression
\[ \varkappa=\frac{F^3}{V^2} \]
for a series of solids. Let \(A_n,B_n,C_n\) denote the values of \(\varkappa\) for the best polyhedron within, respectively, 1) the \(n\)-gonal pyramids, 2) the \(n\)-gonal prisms, and 3) the bipyramids with \(2n\) triangles (\(n\geq3\)). Elementary calculation gives the formulas
\[ A_n=72n\operatorname{tg}\frac{\pi}{n},\qquad B_n=54n\operatorname{tg}\frac{\pi}{n},\qquad C_n=27\sqrt3\cdot n\operatorname{tg}\frac{\pi}{n}. \]
Since \(\sin u\cdot\cos u-u\) is always negative for positive \(u\),
\[ \frac{d}{dx}\left(x\operatorname{tg}\frac{\pi}{x}\right) =\frac{\sin\frac{\pi}{x}\cdot\cos\frac{\pi}{x}-\frac{\pi}{x}} {\cos^2\frac{\pi}{x}} \]
and
\[ \lim_{x\to\infty}x\operatorname{tg}\frac{\pi}{x}=\pi \]
the quantities \(A_n,B_n,C_n\), as \(n\) increases, decrease steadily toward their limiting values
\[ A_\infty=72\pi,\qquad B_\infty=54\pi,\qquad C_\infty=27\sqrt3\pi. \]
\NFolio{17}{132}These themselves are the values of \(\varkappa\) for the \emph{best cone, cylinder,} and \emph{double cone}, respectively.

\(A_3,B_4,C_4\) are the values of \(\varkappa\) for the \emph{regular tetrahedron, hexahedron,} and \emph{octahedron}. For the \emph{regular dodecahedron} and \emph{icosahedron} we obtain for \(\varkappa\) the values
\[ D=540\frac{\sqrt{10-2\sqrt5}(\sqrt5-1)}{(\sqrt5+1)^2} \qquad\text{and}\qquad J=270\sqrt3(7-3\sqrt5). \]
Finally, the \emph{sphere} gives the smallest value of \(\varkappa\), namely
\[ K=36\pi. \]
The identity
\[B_3\Sic{17-1}=C_4=108\sqrt3 \tag{4}\]
is particularly noteworthy.

A numerical calculation carried through to two decimal places gives the following values, arranged in descending order:
\[ \begin{array}{llll} A_3=374{,}12. & A_4=288. & B_3=280{,}59. & A_5=261{,}55.\\ A_6=249{,}41. & C_3=243. & A_7=242{,}71. & A_\infty=226{,}19.\\ B_4=216. & B_6=C_4=187{,}06. & B_{12}=173{,}63. & B_{13}=173{,}02.\\ B_{33}=170{,}16. & B_{34}=170{,}11. & B_{48}=169{,}89. & C_5=169{,}88.\\ B_{49}=169{,}87. & B_\infty=169{,}64. & C_6=162. & C_{13}=150{,}19.\\ D=149{,}86. & C_{14}=149{,}78. & C_\infty=146{,}92. & J=136{,}46.\\ &&K=113{,}10.& \end{array} \]

\section*{§ 3.}

In a paper published in volume 2 of the Mathematische Annalen, L. Lindelöf derived a result which has been regarded, both by him and by others, as an answer to the question posed by Steiner and stated at the end of § 1. This is not quite correct, for the Steiner question concerns \emph{polyhedra of one and the same type}, whereas Lindelöf considers all (convex) \emph{polyhedra with a specified \emph{number} \(n\) \emph{of faces}}. His theorem reads:

``\emph{Among all convex polyhedra with the same number \(n\) of faces, the one which, for a given surface area, has the greatest volume possesses the property of being circumscribed about a sphere in such a way that each face is touched by the sphere at its centroid.}''

What Lindelöf actually proves is that the differential of the expression
\[ \varkappa=\frac{F^3}{V^2},\qquad \text{i.e.}\qquad d\varkappa=\frac{F^2}{V^3}(3V\,dF-2F\,dV), \]
when the faces are freely variable\footnote{Here \(\varkappa\) is to be regarded as a function of \(3n\) independent parameters. The coefficients in the equations \(a_i x+b_i y+c_i z=1\ (i=1,\ldots,n)\) of the faces may be chosen as such parameters. If another system \(p_1,\ldots,p_{3n}\) is used, then, for the systems of values under consideration, the \(a_i,b_i,c_i\) must be single-valued functions of the \(p\)'s, and the functional determinant \(\dfrac{\partial(a_1,\ldots,c_n)}{\partial(p_1,\ldots,p_{3n})}\) must be \(\ne0\).}, can vanish only if the polyhedron has the property just described, if, as we \NFolio{17}{133}shall say for short, it satisfies the \emph{Lindelöf condition}. Lindelöf arrives at this result in two steps:

He first regards the faces as capable only of parallel displacement and shows that, under these circumstances, it is necessary and sufficient for the differential \(d\varkappa\) to vanish that the polyhedron be circumscribed about a sphere. Second, he shows that if the planes of the polyhedron are assumed to be tangent planes of a fixed sphere but otherwise freely variable, the vanishing of the differential \(d\varkappa\) requires the contacts to occur at the centroids\footnote{Here too the condition is sufficient. Thus the condition \(d\varkappa=0\) and the Lindelöf condition are completely equivalent when the faces vary independently.}. It follows, of course, that the best (convex) polyhedron with a given number of faces must satisfy the Lindelöf condition, provided that such a best polyhedron exists at all. Lindelöf did not pursue the \emph{questions of existence} any further.

By a quite different route, Minkowski treated once more the part of the Lindelöf investigations concerning convex polyhedra whose bounding planes are capable of parallel displacement, doing so in a way that at the same time also establishes existence. Given a convex polyhedron \(\mathfrak P\) and a sphere \(\mathfrak K\), it is clear that there exists a definite polyhedron \(\mathfrak P_1\) whose planes are parallel to those of \(\mathfrak P\) (with the inward normals of corresponding planes of \(\mathfrak P\) and \(\mathfrak P_1\) required to have the same direction) and touch the sphere \(\mathfrak K\). Minkowski now shows directly that \(\mathfrak P_1\) is better than \(\mathfrak P\) unless \(\mathfrak P\) is already circumscribed about a sphere, in which case \(\mathfrak P\) and \(\mathfrak P_1\) are, of course, similar and hence of equal quality. --- For the second part of the Lindelöf investigations as well, it is not difficult to supply the missing proof of existence. We shall return to this matter later.

Since the vanishing of the differential gives only a \emph{necessary} condition for an extremum to occur, \emph{the Lindelöf condition likewise represents only a necessary condition for the best polyhedron with a given number of faces.} The remarks made by E. Hess on the Lindelöf theorem rest on a failure to recognize this fact\footnote{Marburger Sitzungsber. 1880, p. 55.}. The best polyhedra encountered among pyramids, bipyramids, and prisms all satisfy the Lindelöf condition. Yet among them, two or three at a time always have the same number \(m\) of faces: for odd \(m\), a prism and a pyramid; for even \(m\), a prism, a pyramid, and a bipyramid. In this Hess believes that he sees a contradiction with the wording of the Lindelöf theorem, and he considers a correction necessary:

``In formulating this theorem, Lindelöf did not add the restrictive provision that the convex polyhedra to be compared, while having the same number of lateral faces, must also display the same arrangement and nature of these faces; yet this necessary addition is almost self-evident from the preceding considerations and from the proof that was given.''

\NFolio{17}{134}The Lindelöf theorem is, however, perfectly correct; the addition which Hess regards as necessary is not merely superfluous, but even gives a false theorem. The contradiction which Hess thinks he notices does not exist, for the Lindelöf theorem by no means says that a polyhedron with the stated property is the best among all polyhedra with the same number of faces; nor, as Hess assumes, need it be the best among the polyhedra of the same \emph{type}, as we shall see below (§ 5 ff.). Naturally, it is likewise impermissible to draw conclusions about the \emph{regular polyhedra} from the Lindelöf theorem. In light of experience from plane geometry and from the tetrahedron, it is very natural to suppose that every regular polyhedron might be the best among polyhedra having the same number of faces. Yet closer consideration readily shows that such a conjecture has no foundation. One might initially make the same conjecture, with equal justification, about polyhedra having the same number of vertices; it would, however, very soon prove false. The ordering of the regular polyhedra by decreasing values of \(\varkappa\) agrees with their ordering by increasing numbers of faces. By contrast, the numbers of vertices in this ordering are 4, 8, 6, 20, 12. Thus there are polyhedra with only 6 vertices, and therefore of course also ones with 8 vertices, which are better than the cube. But equation (4) teaches further that not every regular polyhedron is better than every other polyhedron with the same number of faces; for this equation shows us \emph{that there is at least one polyhedron with 8 faces which, for the same surface area, also has the same volume as the regular octahedron, namely the best 6-gonal prism}\footnote{Incidentally, there are also polyhedra with 8 faces that are better than the regular octahedron.}. This fact, emphasized by E. Hess, was presumably also known to Steiner and gave rise to his assuming only that the \emph{regular polyhedron,\Sic{17-3} dodecahedron,} and \emph{icosahedron} are the \emph{best polyhedra within their types}\footnote{Works 2, p. 295.}. There is not even the slightest beginning of a proof for this assumption, and since experience in this field recommends the utmost restraint in stating conjectures, we must describe this question, especially insofar as it concerns the dodecahedron and icosahedron, as still wholly unresolved.

\section*{§ 4.}

In this paper we take up various Steiner conjectures (see § 1). First we shall treat the question concerning prisms: ``Is the best \(n\)-gonal prism also the best polyhedron within its type?'' As will be explained elsewhere, this is indeed the case when \(n=3\). What happens in the cases \(n=4,5,6,7\) is left open. Here we shall show that the Steiner conjecture is false for every \(n\geq8\); that is, for every \(n\geq8\) there are polyhedra of the type of the \(n\)-gonal prism having a greater volume than every \(n\)-gonal prism with the same surface area\footnote{This does not exclude the possibility that, for the best \(n\)-gonal prism, \(\varkappa\) has a \emph{relative} minimum even within the type. Throughout, we have only the absolute minimum in view.}. The continuation of this article, which the next volume of this Journal \NFolio{17}{135}will bring, treats two more general problems: first, the question whether a best polyhedron must exist within every polyhedron type, and second, whether in all cases where such a polyhedron exists it always satisfies the Lindelöf condition. It will be shown that both questions must be answered in the negative\footnote{I have known the facts concerning the prism types for 11 years and have already reported them (without proof) in my encyclopedia article III AB 12, no. 16. It was only recently, however, that I succeeded in settling the two more general problems just mentioned.}.

We have already called attention above to the remarkable fact expressed by the equation \(B_4=C_6\)\Sic{17-4}. This very fact first made the Steiner conjecture suspect to me. --- Consider a regular octahedron with the two parallel faces \(\alpha=PQR\), \(\beta=P'Q'R'\) (see Figs. 1 and 2), whose distance apart we denote by \(h\). Every plane parallel to the faces \(\alpha,\beta\) and lying between them cuts from the octahedron a semiregular hexagon. Suppose that we take two such planes \(\alpha',\beta'\). The part of the octahedron bounded by them is a convex polyhedron enclosed by two hexagons \(A_1,\ldots,A_6\), \(B_1,\ldots,B_6\) and the six quadrilaterals \(A_1A_2B_2B_1,A_2A_3B_3B_2,\ldots,A_6A_1B_1B_6\); it is therefore a polyhedron \(\mathfrak P\) of the type of the 6-gonal prism. Let \(\alpha\) and \(\alpha'\), and likewise \(\beta\) and \(\beta'\), be at distance \(\delta<h/2\). If, while the octahedron is held fixed, we let \(\delta\) decrease and become zero, then the polyhedron \(\mathfrak P\) passes into the octahedron and the value associated with \(\mathfrak P\) for \(\varkappa\) passes into the value \(C_4\), so that for sufficiently small \(\delta\) its \(\varkappa\) differs arbitrarily little from \(C_4\). If \(C_4\) were not equal to \(B_6\), but even only a little smaller, the octahedron thus better than the best 6-gonal prism, then for sufficiently small \(\delta\), \(\mathfrak P\) too would be better than this prism, and the Steiner assumption would already have been disproved for the case \(n=6\). Now it is true that we do not have \(C_4<B_6\), but rather \(C_4=B_6\); nevertheless, these considerations already reveal a path along which one may expect first to refute the Steiner assumption \emph{for an even \(n>6\)}.

\begin{center} \Fig{17-1}\qquad \Fig{17-2} \end{center}

For this purpose we shall consider certain very special polyhedra, which we call ``\emph{antiprisms}''\footnote{This designation is probably also customary elsewhere, although it is not always used in precisely the same sense.}. In a plane \(\varepsilon\), which we shall imagine to be horizontal, let there lie the regular \(2m\)-gon \(A_1B'_1A_2B'_2,\ldots,A_mB'_m\). \(\alpha=A_1,\ldots,A_m\), \NFolio{17}{136}\(\beta'=B'_1,\ldots,B'_m\) are then congruent regular \(m\)-gons. Projecting \(\beta'\) onto a plane parallel to \(\varepsilon\), namely \(\varepsilon'\), at distance \(h\), we obtain in it a congruent regular \(m\)-gon \(\beta=B_1,\ldots,B_m\). \(\alpha\) and \(\beta\), together with the \(2m\) triangles
\[ A_1A_2B_1,\ B_1B_2A_2,\ A_2A_3B_2,\ B_2B_3A_3,\ldots,\ A_mA_1B_m,\ B_mB_1A_1 \]
bound a convex polyhedron (see Fig. 3). This is our ``\emph{antiprism}'' \(\mathfrak A_m\).

\begin{center} \Fig[\Sic{17-13}]{17-3} \end{center}

Let \(r\) be the radius of the circle circumscribed about the base \(\alpha\). The quantities \(h\) and \(r\) determine \(\mathfrak A_m\) in shape and size, while the ratio \(h:r\) alone already determines its shape; the value which \(\varkappa\) assumes for \(\mathfrak A_m\) thus depends (apart from \(m\)) only on this ratio. It becomes infinitely large both when this ratio becomes infinitely small and when it becomes infinitely large. For if, with the base held fixed, we let \(h\) become infinitely small, the volume becomes infinitely small while the surface area \(F\) approaches twice the area of the base as its limiting value. If, on the other hand, we let \(h\) become infinitely large, \(F\) and \(V\) become infinitely large of the same order as \(h\), and hence \(\frac{F^3}{V^2}\) becomes infinitely large. There will therefore be (at least) one value of \(\frac hr\) for which \(\varkappa\) has its minimum\footnote{\Sic{17-6}The following calculation shows that in fact only one minimum occurs.}; we shall denote this minimum by \(S_m\). We then have \emph{the best antiprism} \(\mathfrak A_m\). Again take, parallel to the bases \(\alpha,\beta\) and lying between them, two planes \(\alpha',\beta'\) at distance \(\delta<h/2\) from \(\alpha\) and \(\beta\), respectively. The part of the antiprism bounded by these planes is bounded by two semiregular \(2m\)-gons and \(2m\) isosceles trapezoids and is a polyhedron \(P\)\Sic{17-5}, hence isomorphic to a \(2m\)-gonal prism. As we let \(\delta\) tend to zero, \(\mathfrak P\) passes into \(\mathfrak A_m\). It follows that there must be polyhedra of the type of the \(2m\)-gonal prism for which \(\varkappa\) comes arbitrarily close to the value \(S_m\).

We may also let our definition of the antiprism apply already for \(m=2\). The bases \(\alpha,\beta\) are then replaced by two segments of equal length which are skew and perpendicular to one another and perpendicular to the line joining their midpoints; \(\mathfrak A_2\) becomes a tetrahedron bounded by four congruent isosceles triangles, and the \emph{best} \(\mathfrak A_2\) a regular tetrahedron. Consequently \(S_2=A_3>B_4=B_{2\cdot2}\). In the case \(m=3\), \(\mathfrak A_3\) is of the type of the regular octahedron; the \emph{best} \(\mathfrak A_3\) is itself a regular octahedron and hence \(S_3=C_4=B_6=B_{2\cdot3}\). \emph{But in the case \(m>3\)}, as we shall prove, \(S_m<B_{2\cdot m}\). This will also establish the existence of polyhedra of the type of the \(2m\)-gonal prism for which \(\varkappa<B_{2\cdot m}\); and to show this is precisely our task.

\section*{§ 6.}

\NFolio{17}{137}To provide a convenient introduction to the following calculations, we shall give here a short derivation for the best \(n\)-gonal prism. Let an arbitrary \(n\)-gonal prism first be given. If it is an oblique prism, then replacing it by a right prism with the same base and the same height leaves the volume unchanged while reducing the lateral surface, and thus also the total surface area. If the right prism does not have a regular base, we replace it by a right prism with the same height and a regular base of equal area. Since the perimeter of the base is thereby reduced, the lateral surface and total surface area are also reduced, while the volume again remains unchanged. Thus it now remains only to determine, among all right \(n\)-gonal prisms with regular base, the one having the minimum value of \(\varkappa\). Let \(\varrho\) be the radius of the circle inscribed in the base and \(h\) the height of the prism. Then the edge length of the base is \(2\varrho\cdot\operatorname{tg}\frac{\pi}{n}\), its perimeter \(2n\cdot\varrho\operatorname{tg}\frac{\pi}{n}\), its area \(n\cdot\varrho^2\operatorname{tg}\frac{\pi}{n}\), and the surface area of the prism is
\[ \begin{aligned} F&=2n\cdot\varrho^2\operatorname{tg}\frac{\pi}{n} +2n\varrho\cdot h\operatorname{tg}\frac{\pi}{n}\\ &=2n\varrho(\varrho+h)\operatorname{tg}\frac{\pi}{n}, \end{aligned} \]
while its volume is
\[ V=n\varrho^2h\operatorname{tg}\frac{\pi}{n}. \]
Thus for \(\varkappa\) we obtain
\[ \begin{aligned} \varkappa &=8n\cdot\frac{(\varrho+h)^3}{\varrho\cdot h^2} \cdot\operatorname{tg}\frac{\pi}{n}\\ &=8n\cdot\frac{(1+\omega)^3}{\omega^2} \cdot\operatorname{tg}\frac{\pi}{n}, \end{aligned} \]
where \(\frac h\varrho=\omega\) has been set.

The task is to determine the value of the ratio \(\omega\) for which the expression \(\frac{(1+\omega)^3}{\omega^2}\) becomes a minimum. Differentiating with respect to \(\omega\), we obtain
\[ \frac{(1+\omega)^2}{\omega^3}\cdot(\omega-2). \]
The only positive zero of this derivative is \(\omega=2\), and since the derivative changes from negative to positive at this point, we have here the minimum point of \(\varkappa\). It therefore occurs for \(\omega=2\), \(h=2\varrho\), that is, when a sphere can be inscribed in the prism; and the minimum value of \(\varkappa\) is
\[ 8n\cdot\frac{27}{4}\cdot\operatorname{tg}\frac{\pi}{n} =54n\operatorname{tg}\frac{\pi}{n}, \]
and hence equals the value \(B_n\) given earlier.

We now consider an antiprism \(\mathfrak A_m\).

Let \(r\) be the radius of the circle circumscribed about its base, \(\varrho\) the radius of the inscribed circle, \(s\) the edge of the base, \(h'\) the altitude with respect to the base in each of the bounding isosceles triangles, and \(h\) the height of the solid \(\mathfrak A_m\). Then\ \NFolio{17}{138}\[\left\{ \begin{aligned} \varrho&=r\cos\frac{\pi}{m},\\ h'&=\sqrt{(r-\varrho)^2+h^2} =\sqrt{r^2\left(1-\cos\frac{\pi}{m}\right)^2+h^2},\\ s&=2r\sin\frac{\pi}{m}. \end{aligned} \right. \tag{5}\]
The area of each base is
\[ \frac12m\varrho s=mr^2\sin\frac{\pi}{m}\cdot\cos\frac{\pi}{m}, \]
and the area of each bounding triangle is
\[ \frac12sh'=r\sin\frac{\pi}{m} \sqrt{r^2\left(1-\cos\frac{\pi}{m}\right)^2+h^2}. \]

For the surface area \(F\), therefore, we obtain
\[\begin{aligned} F=2m\cdot r\sin\frac{\pi}{m}\cdot\biggl( r\cos\frac{\pi}{m} +\sqrt{r^2\left(1-\cos\frac{\pi}{m}\right)^2+h^2}\biggr). \end{aligned} \tag{6}\]
The plane parallel to the bases and midway between them cuts from \(\mathfrak A_m\) a regular \(2m\)-gon of edge length \(\frac s2\). The area \(M\) of this section is
\[ \begin{aligned} M&=2m\cdot\frac{s}{4}\cdot\frac{s}{4}\cdot \operatorname{ctg}\frac{\pi}{2m} =\frac12mr^2\sin^2\frac{\pi}{m}\cdot \operatorname{ctg}\frac{\pi}{2m}\\ &=\frac12mr^2\sin\frac{\pi}{m}\cdot\left(1+\cos\frac{\pi}{m}\right). \end{aligned} \]
By a familiar theorem of elementary geometry, the volume \(V\) of \(\mathfrak A_m\) is obtained by adding the areas of the two bases to \(4M\) and multiplying this sum by \(\frac h6\). We therefore obtain
\[V=\frac13mr^2h\sin\frac{\pi}{m}\cdot\left(1+2\cos\frac{\pi}{m}\right). \tag{7}\]
It follows from (6) and (7) that
\[\begin{aligned} \frac{F^3}{V^2} &=\frac{72m\sin\frac{\pi}{m}} {\left(1+2\cos\frac{\pi}{m}\right)^2}\\ &\quad\cdot \frac{\left(r\cos\frac{\pi}{m} +\sqrt{r^2\left(1-\cos\frac{\pi}{m}\right)^2+h^2}\right)^3} {rh^2} \end{aligned} \tag{8}\]
or
\[\frac{F^3}{V^2} =\frac{72m\sin\frac{\pi}{m}} {\left(1+2\cos\frac{\pi}{m}\right)^2}\cdot Q, \tag{9}\]
where
\[Q=\frac{\left(r\cos\frac{\pi}{m} +\sqrt{r^2\left(1-\cos\frac{\pi}{m}\right)^2+h^2}\right)^3} {rh^2} \tag{10}\]
has been set.

\NFolio{17}{139}For further abbreviation, set
\[\cos\frac{\pi}{m}=u,\qquad u+\sqrt{(1-u)^2+\left(\frac{h}{r}\right)^2}=w, \tag{11}\]
then
\[ Q=\frac{w^3}{\left(\frac{h}{r}\right)^2},\qquad (w-u)^2=(1-u)^2+\left(\frac{h}{r}\right)^2, \]
\[\left(\frac{h}{r}\right)^2=w^2-2uw+2u-1, \tag{12}\]
and therefore
\[Q=\frac{w^3}{w^2-2uw+2u-1}. \tag{13}\]
The value of \(\frac{F^3}{V^2}\), when \(m\), and hence also \(u=\cos\frac{\pi}{m}\), is given, depends only on the ratio \(h:r\), which may assume every positive value. If we now let this ratio run increasingly through all positive values, then, as equation (11) shows, \(w\) likewise runs increasingly through all values \(>1\). Our task is to determine the value \(w>1\) for which \(Q\), and hence \(\frac{F^3}{V^2}\), becomes a minimum. Differentiating equation (12),\Sic{17-7} we obtain
\[ \frac{dQ}{dw} =\frac{w^2(w^2-4uw+6u-3)}{(w^2-2uw+2u-1)^2}. \]
The zeros of \(w^2-4uw+6u-3\) are
\[ w=2u\pm\sqrt{4u^2-6u+3}. \]
Since \(u=\cos\frac{\pi}{m}<1\), a simple rearrangement shows that
\[ 2u-\sqrt{4u^2-6u+3}<1. \]
This zero, which would give a maximum, therefore does not come into consideration at all. The other zero --- which we shall call \(v\), or, when its dependence on \(m\) is to be emphasized, \(v_m\) --- gives the minimum sought. The minimum thus occurs when \(w\) assumes the value
\[v=2u+\sqrt{4u^2-6u+3} =2u+\sqrt{\left(2u-\frac32\right)^2+\frac34} \tag{14}\]
If we substitute this value for \(w\) in \(Q\), equations (9) and (12)\Sic{17-7} give the following expression for the minimum value \(S_m\) of \(\frac{F^3}{V^2}\) sought:
\[S_m=72m\cdot\sin\frac{\pi}{m}\cdot \frac{v^3}{(1+2u)^2\cdot(v^2-2uv+2u-1)}. \tag{15}\]
The introduction of the quantity \(v\) has the advantage that the quotient appearing in (15) can be represented as a rational function of \(v\) alone. Equation (14) gives
\[ (v-2u)^2=4u^2-6u+3, \]
\NFolio{17}{140}\[u=\frac{v^2-3}{4v-6}, \tag{16}\]
\[1+2u=\frac{v^2+2v-6}{2v-3}. \tag{17}\]
From (12) and (16), in the case of the best \(\mathfrak A_m\), we obtain
\[\left(\frac{h}{r}\right)^2 =v^2-2uv+2u-1=\frac{v(v-1)^2}{2v-3}. \tag{18}\]
Finally, from (15), (17), and (18), we obtain for \(S_m\) the expression most useful for the subsequent investigations:
\[\begin{aligned} S_m &=72m\sin\frac{\pi}{m}\cdot \frac{v^2(2v-3)^3}{(v^2+2v-6)^2(v-1)^2}\\ &=72m\sin\frac{\pi}{m}\cdot \frac{v^2(2v-3)^3} {\bigl[(v+1+\sqrt7)(v+1-\sqrt7)(v-1)\bigr]^2}. \end{aligned} \tag{19}\]
If one wishes to express \(S_m\) entirely as a function of \(v\), one must set
\[ \begin{aligned} \sin\frac{\pi}{m} &=\sqrt{1-u^2} =\sqrt{27-48v+22v^2-v^4}:(4v-6)\\ &=\sqrt{(v-1)(3-v)(v+2+\sqrt{13})(v+2-\sqrt{13})}:(4v-6) \end{aligned} \]
and finally
\[ m=\frac{\pi}{\operatorname{arc\,cos}u} =\frac{\pi}{\operatorname{arc\,cos}\dfrac{v^2-3}{4v-6}} \]

It is preferable, however, to stop with expression (19).

We had \(u=\cos\frac{\pi}{m}\), where \(m\) assumes only natural values. But let us for the moment regard \(u\) as an unrestricted real variable and regard \(v\) as defined by equation (14), in which the root is always to be taken positive. Then equation (16) follows, and from it
\[ \frac{du}{dv} =\frac{v^2-3v+3}{(2v-3)^2} =\frac{\left(v-\frac32\right)^2+\frac34}{(2v-3)^2}. \]
It follows that \(u\) and \(v\) are single-valued functions of one another and that either of these quantities increases together with the other. Equations (14) and (16) further give
\[ \sqrt{4u^2-6u+3}=v-2u =\frac{2v^2-6v+6}{4v-6} =\frac{\left(v-\frac32\right)^2+\frac34}{2v-3}. \]
Since the root is positive, the last equation shows that \(v\) can assume only values \(>\frac32\). One also sees that when \(v\) runs through all values \(>\frac32\), \(u\) runs through the entire real domain. If we again take \(u=\cos\frac{\pi}{m}\) and let \NFolio{17}{141}\(m\) range through all real numbers from 2 to \(+\infty\), then \(u\) increases steadily from 0 to 1, and \(v\) increases steadily from \(\sqrt3\) to 3. In particular, the following corresponding values of \(m,u,v\) are obtained:
\[\left\{ \begin{aligned} m&=\frac32, & u&=-\frac12, & v&=-1+\sqrt7,\\ m&=2, & u&=0, & v&=\sqrt3,\\ m&=3, & u&=\frac12, & v&=2,\\ m&=4, & u&=\frac12\sqrt2, & v&=\sqrt2+\sqrt{5-3\sqrt2},\\ m&=6, & u&=\frac12\sqrt3, & v&=\sqrt3+\sqrt{6-3\sqrt3},\\ m&=\infty, & u&=1, & v&=3. \end{aligned} \right. \tag{20}\]

\section*{§ 7.}

The value \(-1+\sqrt7\) assumed by \(v\) for \(m=\frac32\) is the greatest zero in the denominator of the quotient on the right-hand side of equation (19). Thus, if we regard this equation as the definition of \(S_m\) for arbitrary real \(m\), then \(S_m\) has a definite finite value for every \(m>\frac32\). For \(m=2\), \(\sin\frac{\pi}{m}\) is equal to \(\frac12\sqrt2\)\Sic{17-8}, and substituting the corresponding value \(v=\sqrt3\) into (19), we obtain
\[ S_2=216\sqrt3=72\cdot3\cdot\operatorname{tg}\frac{\pi}{3}=A_3, \]
in agreement with our earlier result that the best \(\mathfrak A_2\) is the regular tetrahedron.

For \(m=3\) we obtain \(v=2\), \(\sin\frac{\pi}{m}=\sin\frac{\pi}{3} =\frac12\sqrt3\), and hence
\[ S_3=108\sqrt3=B_6=C_4, \]
as we likewise know from before.

For \(m=\infty\) we have \(v=3\), and since \(\lim_{m\to\infty}m\sin\frac{\pi}{m}=\pi\), (19) gives
\[ S_\infty=72\pi\cdot\frac34=54\pi=B_\infty. \]

In order to compare \(S_m\) with \(B_{2m}\) in general, we set, in our formula \(B_n=54n\operatorname{tg}\frac{\pi}{n}\), \(n=2m\), which gives
\[ B_{2m}=108m\operatorname{tg}\frac{\pi}{2m} =108m\frac{\sin\frac{\pi}{m}}{1+\cos\frac{\pi}{m}} \]
\NFolio{17}{142}and again introduce
\[ u=\cos\frac{\pi}{m},\qquad v=2u+\sqrt{4u^2-6u+3} \]
whereupon
\[ u=\frac{v^2-3}{4v-6},\qquad 1+u=\frac{v^2+4v-9}{4v-6}, \]
and therefore
\[B_{2m}=108m\sin\frac{\pi}{m}\cdot \frac{2(2v-3)}{v^2+4v-9} \tag{21}\]

Here \(v\) has the same meaning as in equation (19). Equations (19) and (21) now give
\[ \frac{S_m}{B_{2m}} =\frac{v^2(2v-3)^2(v^2+4v-9)} {3(v^2+2v-6)^2(v-1)^2}=\frac ZN, \]
where
\[ Z=v^2(2v-3)^2(v^2+4v-9), \qquad N=3(v^2+2v-6)^2(v-1)^2 \]

For \(m=3\) and \(m=\infty\) --- or, what amounts to the same thing, for \(v=2\) and \(v=3\) --- the quantities \(Z\) and \(N\) must be equal. The polynomial \(N-Z\) must therefore contain the linear factors \((v-2)\) and \((v-3)\).

Indeed, one obtains
\begin{align*} N-Z &=-v^6+2v^5+30v^4-156v^3+309v^2-288v+108\\ &=-(v-2)(v-3)(v^4+3v^3-21v^2+33v-18)\\ &=-(v-2)(v-3)\{(v-2)^4+11(v-2)^3+21(v-2)^2+17(v-2)+4\}. \end{align*}

As is clear from the last expression, \(N-Z\) is positive for all values of \(v\) between 2 and 3. These values correspond to the finite values \(m>3\). \emph{Consequently, for every \(m>3\) we have \(Z<N\), and hence \(S_m<B_{2m}\)}, which was to be proved.

\section*{§ 8.}

\emph{The assertion that, for \(n\geq8\), the best \(n\)-gonal prism is not the best polyhedron of its type has now been proved for even \(n\).} We may formulate it somewhat differently. Denote by \(\lambda_n\) \emph{the lower bound of the value of \(\varkappa\) over the polyhedra of the type of the \(n\)-gonal prism}; then the assertion is
\[\lambda_n<B_n\qquad(n\geq8). \tag{22}\]

The proof for even \(n=2m\) was obtained, on the one hand, from the fact that the antiprism \(\mathfrak A_m\) represents a limiting case of a polyhedron of the type of the \(2m\)-gonal prism, which gives the inequality
\[ \lambda_{2m}\leq S_m, \]
and, on the other hand, from our latest investigations, which proved the inequality
\[ S_m<B_{2m} \]

If we now compute \(S_4\) by substituting in (19)
\[ m=4\quad\hbox{and}\quad v=v_4=\sqrt2+\sqrt{5-3\sqrt2}=2{,}28448 \]
we obtain
\[ S_4=173{,}40. \]
\NFolio{17}{143}This is indeed smaller than \(B_8\). Our table on p. 132 even shows that \(S_4\), in the sequence of decreasing values \(B_k\), takes its place only between \(B_{12}\) and \(B_{13}\). Since in general \(\lambda_{2m}\leq S_m\), it follows that \(\lambda_8\leq S_4<B_{12}\); that is, there are polyhedra of the type of the 8-gonal prism which are better than the best 12-gonal prism. This indicates how the proof of (22) can be extended to odd \(n\).

Consider any polyhedron \(\mathfrak P_n\) of the type of the \(n\)-gonal prism for which \(\varkappa<\lambda_n+\varepsilon\), where \(\varepsilon\) denotes an arbitrarily small positive number. Let \(\mathfrak P_n\) have the scheme (3) (see § 1). On the edges \(A_1A_2\), \(B_1B_2\) choose fixed points \(A'_1,B'_1\), and on the edge \(A_nA_1\) choose the variable point \(A_{n+1}\), which is to move from \(A_n\) toward \(A_1\) (see Figure 4).

\begin{center} \Fig{17-4} \end{center}

The variable joining plane \(\xi\) through the points \(A'_1B'_1A_{n+1}\) intersects the line \(B_nB_1\) at a point \(B_{n+1}\) which, when \(A_{n+1}\) has moved sufficiently close to \(A_1\), certainly lies within the edge \(B_nB_1\). Together with the remaining planes of \(\mathfrak P_n\), it then bounds a polyhedron \(\mathfrak P_{n+1}\) of the type of the \((n+1)\)-gonal prism. When, at the end of its motion, \(A_{n+1}\) reaches \(A_1\), \(\mathfrak P_{n+1}\) passes into \(\mathfrak P_n\); the value that \(\varkappa\) has for \(\mathfrak P_{n+1}\) is therefore, when \(A_{n+1}\) is sufficiently close to \(A_1\), likewise \(<\lambda_n+\varepsilon\). It follows that \(\lambda_{n+1}\leq\lambda_n\), so the sequence of values \(\lambda_n\) can nowhere increase. Since, on the other hand, the \(B_n\) form a decreasing sequence, the proved inequality \(\lambda_8<B_{12}\) implies that (22) holds for \(n=8,9,10,11,12\).

For \(m=6\) one obtains \(v=\sqrt3+\sqrt{6-3\sqrt3}=2{,}62863\), \(S_6=170{,}14\), and hence \(B_{33}>S_6>B_{34}\) (see p. 132). This establishes the validity of (22) for the values of \(n\) through \(n=34\). --- The inequality will be proved in general once it has been shown that \(S_m<B_{2m+1}\) \((m\geq4)\).

\section*{§ 9.}

We shall first show that the value \(S_m\), which we again define by equation (19) or (15) for all real \(m\), and which, as we saw, is finite and positive for every \(m>\frac32\), infinite for \(m=\frac32\), and for \(m=\infty\) equal to \(54\pi\), decreases monotonically as \(m\) runs upward from \(\frac32\) to \(+\infty\).

For this purpose we transform the expression given by (15). Since \(u=\cos\frac{\pi}{m}\), equation (17) gives
\[ (1+2u)^2=(1+2u)^{\frac12}\cdot(1+2u)^{\frac32} =\left(1+2\cos\frac{\pi}{m}\right)^{\frac12}\cdot\left(\frac{v^2+2v-6}{2v-3}\right)^{\frac32}. \]
\NFolio{17}{144}Using this equation and equation (18), we obtain from (15) the following expression for \(S_m\):
\[\begin{aligned} S_m &=\frac{72m\sin\frac{\pi}{m}} {\left(1+2\cos\frac{\pi}{m}\right)^{\frac12}} \cdot \frac{v^2(2v-3)^{\frac52}} {(v-1)^2(v^2+2v-6)^{\frac32}}\\ &=X\cdot Y, \end{aligned} \tag{23}\]
where
\[X=\frac{72m\sin\frac{\pi}{m}} {\left(1+2\cos\frac{\pi}{m}\right)^{\frac12}}, \qquad Y=\frac{v^2(2v-3)^{\frac52}} {(v-1)^2(v^2+2v-6)^{\frac32}} \tag{24}\]
For \(m=\frac32\), \(\cos\frac{\pi}{m}=-\frac12\) and \(v=-1+\sqrt7\); here \(X\) and \(Y\) become infinite because \(\left(1+2\cos\frac{\pi}{m}\right)\) and \((v^2+2v-6)\) vanish. Everywhere else in the region under consideration, however, \(X\) and \(Y\) are finite and positive. We shall show that each of these two expressions decreases monotonically.

We first prove this for \(Y\). As \(m\) runs from \(\frac32\) to \(+\infty\), \(v\) increases monotonically from \(-1+\sqrt7\) to 3. It therefore suffices to show that \(\frac{d\log Y}{dv}\) is negative in this interval. From (24) one obtains
\[\begin{aligned} \frac{d\log Y}{dv} &=\frac2v+\frac5{2v-3}-\frac2{v-1} -\frac{3(v+1)}{v^2+2v-6}\\ &=\frac{-v^4+10v^3-36v^2+57v-36} {v(2v-3)(v-1)(v^2+2v-6)}. \end{aligned} \tag{25}\]
The denominator is positive for \(v>-1+\sqrt7\); hence it remains to show that the numerator is negative in our interval. It is
\[ F(v)=-v^4+10v^3-36v^2+57v-36=(v-3)G(v), \]
where
\[ G(v)=-v^3+7v^2-15v+12 \]
Differentiation gives
\[ G'(v)=-3v^2+14v-15=-3\left(v-\frac53\right)(v-3). \]
Of the two zeros \(\frac53\) and 3 of \(G'(v)\), the first gives a minimum and the second a maximum of \(G(v)\). But at the minimum \(G(v)=G\left(\frac53\right)=\frac{49}{27}>0\); hence \(G(v)\) is positive up to the maximum, that is, up to \(v=3\) (and even beyond it). Consequently, \(F(v)=(v-3)G(v)\) is negative for \(v<3\), and thus throughout our interval.

\NFolio{17}{145}We turn to \(X\). Put
\[ \frac{\pi}{m}=z, \]
Then
\[ X=\frac{72\pi\sin z}{z(1+2\cos z)^{\frac12}}. \]
As \(m\) runs upward from \(\frac32\) to \(+\infty\), \(z\) decreases from \(\frac23\pi\) to 0. We must show that \(X\) decreases together with \(z\); we do so by proving that \(\frac{d\log X}{dz}\) is positive.

We have
\[\begin{aligned} \frac{d\log X}{dz} &=\frac{\cos z}{\sin z}-\frac1z +\frac{\sin z}{1+2\cos z}\\ &=\frac{\psi(z)}{z\cdot\sin z\cdot(1+2\cos z)}, \end{aligned} \tag{26}\]
where
\[ \psi(z)=z\cdot\cos z\cdot(1+2\cos z)-\sin z\cdot(1+2\cos z)+z\sin^2z \]
Furthermore,
\[ \psi(0)=0,\qquad \psi'(z)=\sin z\cdot[3\sin z-z(1+2\cos z)]=\sin z\cdot\varphi(z). \]
Here
\[ \varphi(z)=3\sin z-z(1+2\cos z), \]
and
\[ \varphi'(z)=\cos z+2z\sin z-1 =2\left(z\sin z-2\sin^2\frac z2\right). \]
Throughout the interior of the relevant interval for \(z\), from 0 to \(\frac23\pi\), we have \(z>\sin z>\sin\frac z2>0\), so \(\varphi'(z)\) is positive there and \(\varphi(z)\) therefore increases. Since \(\varphi(0)=0\), it follows that \(\varphi(z)\) is also \(>0\) in the interval, and the same holds for \(\sin z\cdot\varphi(z)=\psi'(z)\). Thus \(\psi(z)\) also increases in this interval, and \(\psi(z)=0\)\Sic{17-9} implies that \(\psi(z)\) is positive there. Equation (26), whose denominator \(z\cdot\sin z\cdot(1+2\cos z)\) is positive, now shows that \(X\) increases with increasing \(z\), and therefore decreases with increasing \(m\). --- This proves the monotonic decrease of \(S_m\) as \(m\) increases.

Since the expression
\[ B_n=54n\cdot\operatorname{tg}\frac{\pi}{n}, \]
as \(n\) runs from 2 to \(+\infty\), also decreases monotonically from \(+\infty\) to \(54\pi\); each \(m>\frac32\) and \(n>2\) linked by the relation
\[ B_n=S_m \]
correspond uniquely to one another.

\section*{§ 10.}

\NFolio{17}{146}To prove inequality (22) also for every odd \(n>8\), we write equation (19) in the form
\[S_m=54m\cdot\sin\frac{\pi}{m}\cdot R, \tag{27}\]
where
\[R=\frac43\cdot \frac{v^2(2v-3)^3}{(v^2+2v-6)^2(v-1)^2} \tag{27a}\]
If we substitute
\[3-v=t, \tag{28}\]
then
\[R=\frac{972-2592t+2700t^2-1368t^3+336t^4-32t^5} {972-2700t+2955t^2-1608t^3+450t^4-60t^5+3t^6}. \tag{29}\]
Expanding this expression in ascending powers of \(t\), the first two terms are \(1+\frac19t\), and one obtains
\[R=1+\frac19t+\frac{Z_1}{N_1}t^2, \tag{30}\]
where (after multiplication by 3)
\[ \begin{aligned} Z_1&=135-265t+194t^2-66t^3+11t^4-t^5,\\ N_1&=2916-8100t+8865t^2-4824t^3+1350t^4-180t^5+9t^6 \end{aligned} \]
It follows further that
\begin{align*} 2N_1-9Z_1 &=4617-13815t+15984t^2-9054t^3+2601t^4-351t^5+18t^6\\ &=9(1-t)\cdot[28+132(1-t)+200(1-t)^2+124(1-t)^3\\ &\hspace{6em}+27(1-t)^4+2(1-t)^5]. \end{align*}
For \(v\), when we take \(m\geq3\), only the interval from 2 to 3 is relevant, and hence for \(t\) the interval from 0 to 1. Thus, as the last expression shows, \(2N_1-9Z_1>0\), so that
\[ \frac{Z_1}{N_1}<\frac29, \]
Consequently, by (30) and (27),
\[S_m\leq54m\cdot\sin\frac{\pi}{m}\cdot\left(1+\frac19t+\frac29t^2\right). \tag{31}\]
We had \(v=2u+\sqrt{4u^2-6u+3}\) and \(u=\cos\frac{\pi}{m}\). If we again put \(\frac{\pi}{m}=z\), then, according to (29)\Sic{17-10},
\[\begin{aligned} t=3-v &=3-2\cos z-\sqrt{4\cos^2z-6\cos z+3}\\ &=1+2(1-\cos z)-\sqrt{1+(1-\cos z)[6-4(1+\cos z)]}\\ &=1+4\sin^2\frac z2 -\sqrt{1+4\sin^2\frac z2\cdot\left(3-4\cos^2\frac z2\right)}\\ &=1+4\sin^2\frac z2 -\sqrt{1+4\sin^2\frac z2\cdot\left(-1+4\sin^2\frac z2\right)} \end{aligned} \tag{32}\]
\NFolio{17}{147}\[ \begin{aligned} &=1+4\sin^2\frac z2 -\sqrt{1-4\sin^2\frac z2+16\sin^4\frac z2}\\ &\leq1+4\sin^2\frac z2 -\sqrt{1-4\sin^2\frac z2+4\sin^4\frac z2}\\ &=1+4\sin^2\frac z2-\left(1-2\sin^2\frac z2\right)\\ &=6\sin^2\frac z2\leq\frac32z^2. \end{aligned} \]
Thus
\[t\leq\frac32z^2\qquad\left(z=\frac{\pi}{m},\ m\geq3\right). \tag{33}\]
Furthermore,
\[ 54m\sin\frac{\pi}{m}=54\pi\frac{\sin z}{z} \leq54\pi\cdot\left(1-\frac{z^2}{3!}+\frac{z^4}{5!}\right). \]
From this inequality and inequalities (31) and (33), we now obtain
\begin{align*} S_m &\leq54\pi\left(1-\frac{z^2}{6}+\frac{z^4}{120}\right) \left(1+\frac{z^2}{6}+\frac{z^4}{2}\right)\\ &=54\pi\left(1+\frac{173}{360}z^4-\frac{59}{720}z^6 +\frac{z^8}{240}\right)\\ &\leq54\pi\left(1+\frac12z^4\right), \end{align*}
and hence
\[S_m\leq54\pi\left(1+\frac12\left(\frac{\pi}{m}\right)^4\right). \tag{34}\]
For \(B_n\) we obtain
\[ B_n=54n\cdot\operatorname{tg}\frac{\pi}{n} =54\pi\cdot\frac{\operatorname{tg}x}{x}, \]
upon setting \(\frac{\pi}{n}=x\).

Since for \(n\) only values \(>2\) need be considered, we have
\[ \frac{\operatorname{tg}x}{x} =1+\frac13x^2+\frac2{15}x^4+\frac{17}{315}x^6+\cdots. \]
The coefficients in this series are known to be positive; therefore
\[ \frac{\operatorname{tg}x}{x}\geq1+\frac13x^2, \]
and
\[B_n\geq54\pi\cdot\left(1+\frac13\left(\frac{\pi}{n}\right)^2\right). \tag{35}\]
It follows from (34) and (35) that, if \(S_m=B_n\), then
\[ \frac13\left(\frac{\pi}{n}\right)^2 <\frac12\left(\frac{\pi}{m}\right)^4, \]
that is, \(n>\frac1\pi\cdot\sqrt{\frac23}\,m^2>\left(\frac m2\right)^2\) or
\NFolio{17}{148}\[m<2\sqrt n \tag{36}\]
must hold. Let \(n\geq18\) now be an integer, \(n=2k\) or \(n=2k+1\) according as \(n\) is even or odd; let \(\lambda_n\) retain its former meaning. Then
\[\lambda_n\leq\lambda_{2k}\leq S_k. \tag{37}\]
From \(n\geq18\) it follows that
\[ (n-9)^2\geq81;\qquad (n-1)^2>16n;\qquad n-1>4\sqrt n. \]
If \(m\) is now defined by the equation \(S_m=B_n\), then (36) further gives
\[ n-1>4\sqrt n>2m,\qquad n>2m+1, \]
Thus, since \(n\leq2k+1\), we have \(2m+1<2k+1\) and \(k>m\), and therefore
\[S_k<S_m=B_n, \tag{38}\]
Finally, (37) and (38) yield
\[ \lambda_n<B_n. \]
This proves inequality (22) for all \(n\geq18\). Since it was already proved above for \(8\leq n\leq34\), it holds, as asserted, for every \(n\geq8\); that is, \emph{for no \(n\geq8\) is the best \(n\)-gonal prism the best polyhedron of its type.}

\section*{§ 11.}

The two sequences
\[ B_3,B_4,\ldots,B_n,\ldots \qquad\hbox{and}\qquad S_3,S_4,\ldots,S_n,\ldots \]
decrease monotonically, as was shown, toward the same limiting value \(54\pi\), the second much more rapidly than the first. We shall examine this more closely and derive a simple formula by which we can readily determine how the terms of the two sequences are interlaced. We now regard \(B_n\) and \(S_m\) as analytic functions of the complex arguments \(n\) and \(m\), or --- on setting \(\frac{\pi}{n}=x\), \(\frac{\pi}{m}=z\) --- of the complex arguments \(x\) and \(z\). The first function is defined by the equation
\[ B_n=54\pi\cdot\frac{\operatorname{tg}x}{x} \]
throughout the complex plane as a single-valued function of \(x\), having simple poles only at \(x=\frac{\pi}{2}+k\pi\) (\(k\) an integer), and simple zeros at \(x=k\pi\), except at \(x=0\). Its series expansion at \(x=0\) begins
\[B_n=54\pi\left(1+\frac13x^2+\frac2{15}x^4 +\frac{17}{315}x^6+\cdots\right), \tag{39}\]
converges in the circle of radius \(\frac{\pi}{2}\), and therefore represents \(B_n\) for all values of \(n\) relevant to the polyhedra.

\(S_m\) is defined by equations (27), (29), (28), (14), and (11), and, because of the square root that occurs, is a two-valued function. Put
\NFolio{17}{149}\[\sqrt{4\cos^2z-6\cos z+3}=s, \tag{40}\]
where again \(z=\frac{\pi}{m}\). Then \(S_m\) is a single-valued function of \(z\) and \(s\). The function \(s^2\) is regular everywhere in the finite plane and, since
\[ \frac{d(s^2)}{dz}=-8\cos z\cdot\sin z+6\sin z =-4\sin z\left(2\cos z-\frac32\right) \]
and
\[ s^2=\left(2\cos z-\frac32\right)^2+\frac34 \]
cannot vanish simultaneously, it has only simple zeros. These are therefore branch points of \(s\) and at the same time the only singularities of \(s\).

To obtain them, we must solve the equation
\[ 4\cos^2z-6\cos z+3=0 \]
for \(z\). The equation for \(\cos z\) first gives the two conjugate complex values \(\frac34\pm\frac{\sqrt3}{4}i\). It remains to solve
\[\cos z=\frac34\pm\frac{\sqrt3}{4}i \tag{41}\]
If \(z_0=x_0+y_0i\) is any value for which \(\cos z_0=\frac34+\frac{\sqrt3}{4}i\), then all solutions of the equation \(\cos z=\frac34+\frac{\sqrt3}{3}\)\Sic{17-11} are represented in the form \(2k\pi\pm z_0\) (\(k\) an integer), and all solutions of \(\cos z=\frac34-\frac{\sqrt3}{4}i\) in the form \(2k\pi\pm\bar z_0\), where \(\bar z_0=x_0-y_0i\). Divide the complex number plane into vertical strips by lines parallel to the \(y\)-axis through the points \((2k+1)\pi\). Each such strip contains four zeros of \(s^2\). We assume that \(z_0\) is the zero in the strip containing the origin whose coordinates are positive, so that \(0<x_0<\pi\) and \(y_0>0\). The four zeros in this strip are then
\[ x_0+y_0i,\quad -x_0+y_0i,\quad -x_0-y_0i,\quad x_0-y_0i \]
and they lie on the circle of radius \(r_0=\sqrt{x_0^2+y_0^2}\) about the origin. Likewise, the zeros in the strip containing the point \(k\pi\), namely \((2k\pi\pm x_0)\pm y_0i\) (\(k\gtrless0\)), lie on the circle of radius \(r_0\) about that point. Since (because \(0<x_0<\pi\)) \(|2k\pi\pm x_0|>\pi>x_0\), they have absolute value \(>r_0\). The four branch points on each of these circles divide it into four arcs; of these we shall always consider only those which do not intersect the \(x\)-axis. Over the \(z\)-plane imagine two sheets spread out, cut along the arcs just specified and joined together in the usual way. We thus obtain a Riemann surface \(\mathfrak R\) for \(s\). We distinguish the two sheets as upper and lower. The upper sheet is the one containing the point \(z=0\), \(s=+1\). Thus \(s\) denotes, for every real \(z\), the positive square root of \(4\cos^2z-6\cos z+3\) on the upper sheet and the negative square root on the lower sheet.

\NFolio{17}{150}Since \(z_0\) satisfies equation (41), we have
\begin{align*} \frac34\pm\frac{\sqrt3}{4}i &=\cos z_0 =\frac12\left(e^{-z_0i}+e^{z_0i}\right)\\ &=\frac12\left(e^{y_0-x_0i}+e^{-y_0+x_0i}\right)\\ &=\frac12\cos x_0\cdot\left(e^{y_0}+e^{-y_0}\right) -\frac i2\sin x_0\cdot\left(e^{y_0}-e^{-y_0}\right). \end{align*}

Comparing real and imaginary parts, and using \(0<x_0<\pi\), \(y_0>0\), hence \(\sin x_0>0\) and \(e^{y_0}-e^{-y_0}>0\), gives
\[ \cos x_0\cdot\left(e^{y_0}+e^{-y_0}\right)=\frac32, \qquad \sin x_0\cdot\left(e^{y_0}-e^{-y_0}\right)=\frac{\sqrt3}{2}. \]
Consequently \(\cos x_0>0\) and \(0<x_0<\frac\pi2\). Put
\[ e^{y_0}+e^{-y_0}=p,\qquad e^{y_0}-e^{-y_0}=q, \]
Then
\[ p^2-q^2=4,\qquad p>q>0, \]
and
\[ \cos x_0=\frac3{2p},\qquad \sin x_0=\frac{\sqrt3}{2q}. \]
Squaring and adding, we obtain
\[ 1=\frac9{4p^2}+\frac3{4q^2} =\frac9{4(q^2+4)}+\frac3{4q^2}, \]
\[ q^4+q^2=3, \]
and
\[ q^2=\frac{\sqrt{13}-1}{2},\qquad p^2=\frac{\sqrt{13}+7}{2}. \]
The positive quantities \(p\) and \(q\) are thereby determined. It follows that
\[ e^{y_0}=\frac{p+q}{2},\qquad y_0=\log\frac{p+q}{2}. \]
We obtain \(x_0\) from
\[ \sin x_0=\frac{\sqrt3}{2q},\qquad 0<x_0<\frac\pi2; \]
finally,
\[ r_0=\sqrt{x_0^2+y_0^2}. \]
Numerical calculation gives
\[ p=2{,}3028,\qquad q=1{,}1414, \]
\[ x_0=0{,}8615,\qquad y_0=0{,}5435,\qquad r_0=1{,}0186. \]
By (19) and (14),
\[ S_m=72\pi\frac{\sin z}{z}\cdot \frac{v^2(2v-3)^3}{(v^2+2v-6)^2(v-1)^2}, \]
\[ v=2\cos z+s,\qquad s^2=4u^2-6u+3,\qquad u=\cos z, \]
It follows that \(S_m\), as a function of \(z\), apart from the branch points of \(s\), can have singularities only where the denominator \((v^2+2v-6)^2(v-1)^2\) \NFolio{17}{151}vanishes; that is, where \(v\) assumes one of the values \(1\), \(-1\pm\sqrt7\), or, respectively, \(u\) one of the values \(1\), \(-\frac12\) (see equation (16)). The first case occurs for \(z=2k\pi\) (\(k\) an integer) when, in \(v=2\cos z+s\), the root \(s\) is given the negative value, namely \(-1\), hence on the lower sheet. Now
\[ \frac{ds}{dz}=\frac{ds}{du}\cdot\frac{du}{dz} =\frac1{2s}\frac{d(s^2)}{du}\cdot\frac{du}{dz} =\frac{3-4\cos z}{s}\sin z, \]
\[ \frac{d^2s}{dz^2} =\frac{3-4\cos z}{s}\cos z+\frac3{s^3}\sin^3z, \]
\[ \frac{dv}{dz}=-2\sin z+\frac{3-4\cos z}{s}\sin z, \]
and
\[ \frac{d^2v}{dz^2} =-2\cos z+\frac{3-4\cos z}{s}\cos z+\frac3{s^3}\sin^3z, \]
Thus, for \(z=2k\pi\), not only \(v-1\) but also \(\frac{dv}{dz}\) vanishes, whereas \(\frac{d^2v}{dz^2}\) becomes equal to \(-1\). The points \(z=2k\pi\) on the lower sheet are therefore zeros of order two of \(v-1\), poles of order four of
\[ \frac{v^2(2v-3)^3}{(v^2+2v-6)^2(v-1)^2} \]
and, apart from \(z=0\) itself, poles of order three of \(S_m\), since \(\sin z\) vanishes to first order. By contrast, the point \(z=0\) on the lower sheet is a pole of order four because of the \(z\) in the denominator. On the upper sheet, all points \(z=2k\pi\) are regular. --- The other case, namely \(v=-1\pm\sqrt7\), or \(u=-\frac12\), occurs for \(z=\pm\frac23\pi+2k\pi\). Here the factor \(v-1-\sqrt7\) vanishes on the upper sheet, and \(v-1+\sqrt7\) on the lower sheet.\Sic{17-12} Since \(\frac{dv}{dz}\) does not vanish at these points, they are simple zeros of \(v^2+2v-6\) and poles of order two of \(S_m\), on both the upper and lower sheets. Thus, on the upper sheet, the pole nearest to 0 is at distance \(\frac23\pi\) from it. This is \(>r_0\), that is, greater than the distance from 0 to the nearest branch point. Therefore, if \(S_m\) is expanded in powers of \(z\) on the upper sheet, \(r_0\) is the radius of the circle of convergence. Since \(\frac\pi4<1<r_0<\frac\pi3\), this expansion represents the values \(S_4,S_5,\ldots\), but not yet \(S_3\).

We shall now determine the first terms of the series expansion of \(S_m\) at \(z=0\) on the upper sheet. From
\[ \cos z=1-\frac{z^2}{2}+\frac{z^4}{24}-\frac{z^6}{720}+\cdots \]
we first obtain
\[ \cos^2z=1-z^2+\frac13z^4-\frac2{45}z^6+\cdots \]
and further
\NFolio{17}{152}\[ s^2=1-z^2+\frac{13}{12}z^4-\frac{61}{360}z^6+\cdots. \]
Thus \(s\) must have a series of the form
\[ s=c_0+c_1z^2+c_2z^4+c_3z^6+\cdots \]
Since \(s\) has the value \(+1\) at 0 on the upper sheet, \(c_0=1\); the remaining coefficients are obtained by squaring the last series and comparing coefficients:
\[ s=1-\frac12z^2+\frac5{12}z^4+\frac{89}{720}z^6+\cdots. \]
Finally, by (28) and (14),
\[t=3-2\cos z-s=\frac32z^2-\frac12z^4-\frac{29}{240}z^6+\cdots. \tag{42}\]
Expanding the rational function \(R\) of \(t\) given by (29) in ascending powers of \(t\), we obtain
\[ R=1+\frac19t+\frac5{108}t^2+\frac{55}{1458}t^3+\cdots. \]
Substituting here the series for \(t\) given in (42), we have
\[ R=1+\frac16z^2+\frac7{144}z^4+\frac2{45}z^6+\cdots. \]
Since
\[ S_m=54\pi\cdot\frac{\sin z}{z}\cdot R, \]
and
\[ \frac{\sin z}{z}=1-\frac{z^2}{6}+\frac{z^4}{120} -\frac{z^6}{5040}+\cdots \]
we finally obtain
\[S_m=54\pi\cdot\left(1+0\cdot z^2+\frac7{240}\cdot z^4 +\frac{227}{6048}z^6+\cdots\right). \tag{43}\]
The absence of the term in \(z^2\) from this series shows that \(S_m-54\pi\), as \(m\) increases, becomes infinitely small of the same order as \(\frac1{m^4}\), whereas \(B_n-54\pi\) becomes infinitely small only as \(\frac1{n^2}\). Restricting ourselves to real \(m>\frac32\), put
\[ S_m=54\pi\cdot(1+\xi), \]
so that
\[\xi=\frac7{240}z^4+\frac{227}{6048}z^6+\cdots, \tag{44}\]
and define \(n\) by the equation
\[ B_n=S_m, \]
Then (39) and (44) give
\[ \xi=\frac13x^2+\frac2{15}x^4+\frac{17}{315}x^6+\cdots. \]
\NFolio{17}{153}Hence, expressing \(x^2\) conversely as a power series in \(\xi\), we obtain
\[ x^2=3\xi-\frac{18}{5}\xi^2+\frac{747}{175}\xi^3+\cdots, \]
and, on substituting for \(\xi\) the series given by (44),
\[ x^2=\frac7{80}z^4+\frac{227}{2016}z^6+\cdots =z^4\left(\frac7{80}+\frac{227}{2016}z^2+\cdots\right), \]
\[ x=z^2\left(\frac14\sqrt{\frac75} +\frac{227}{1008}\sqrt{\frac57}z^2+\cdots\right), \]
and
\[ \frac1x=\frac1{z^2}\left(4\sqrt{\frac57} -\frac{1135}{441}\sqrt{\frac57}z^2+\cdots\right) \]
Thus, reintroducing for \(x\) and \(z\) the quantities \(\frac\pi n\) and \(\frac\pi m\), we have
\[n=\frac4\pi\cdot\sqrt{\frac57}\cdot m^2 -\frac{1135}{441}\sqrt{\frac57}\,\pi+\sigma, \tag{45}\]
where
\[ \sigma=\frac{c_1}{m^2}+\frac{c_2}{m^4}+\frac{c_3}{m^6}+\cdots \]
proceeds in powers of \(\frac1{m^2}\) and therefore, as \(m\) increases, becomes infinitely small as \(\frac1{m^2}\).

Equation (45) essentially solves the problem posed at the beginning of this section. For if, for a sufficiently large positive integer \(m\), we calculate the greatest integer below
\[ d_m=\frac4\pi\sqrt{\frac57}\,m^2 -\frac{1135}{441}\sqrt{\frac57}\,\pi \]
and call it \(n_0\), then in general \(S_m\) must lie between \(B_{n_0}\) and \(B_{n_0+1}\). Only when \(d_m\) lies very close to \(n_0\) or very close to \(n_0+1\) can we conclude with certainty merely that \(S_m\) must lie, respectively, between \(B_{n_0-1}\) and \(B_{n_0+1}\) or between \(B_{n_0}\) and \(B_{n_0+2}\).

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{18}{1928}{\texorpdfstring{On Isoperimetric Problems for Convex Polyhedra II}{On Isoperimetric Problems for Convex Polyhedra II}}
\PaperTitle{On Isoperimetric Problems for Convex Polyhedra.}\SourceLine{Journal für die reine und angewandte Mathematik 159 (1928), 133--143} \begin{center} (Continuation of the article from vol.~158, pp. 129--153.)\\ By Ernst Steinitz in Kiel. \end{center}

\section*{§ 11\footnote{This section originally had its place immediately after § 3 of the first part. When the work, whose complete manuscript had been sent to the editors in November 1926, was divided for external reasons, a rearrangement appeared advisable. The former § 5 thereby became § 4. Unfortunately, the corresponding renumbering of the following sections was omitted. This explains the absence of § 5. Section numbers 6 through 11 in volume 158 are therefore to be changed to 5 through 10.}.}

\NFolio{18}{133}As was explained in § 3, a convex polyhedron \(\mathfrak P\) must satisfy the Lindelöf condition if the differential \(d\varkappa\) is to vanish \emph{when the planes vary independently}. Suppose now that more than 3 planes meet at some vertex \(A\) of \(\mathfrak P\). After an arbitrary variation, however small, these planes will in general no longer pass through one point, and this will cause the polyhedron to change its type. This is why we cannot apply Lindelöf's results to the \emph{system of polyhedra of an arbitrarily given type}. The situation is different, however, when \(\mathfrak P\) is a ``\emph{trihedral polyhedron},'' that is, when only 3 planes pass through each vertex of \(\mathfrak P\). This cannot change under an infinitesimal variation of the planes; hence the 3 planes \(\alpha,\beta,\gamma\) passing through a vertex \(A\) of \(\mathfrak P\) will, after the variation, intersect at a vertex of the newly formed polyhedron and will be the only planes of that vertex. A further consequence, as is easily seen, is \emph{that the type likewise undergoes no change.} Suppose now that the \emph{trihedral polyhedron} \(\mathfrak P\) is a \emph{best polyhedron of its type}. Since every infinitesimal variation of the planes leaves the type unchanged, it can only produce an increase in \(\varkappa\). Hence \(d\varkappa=0\), and consequently the Lindelöf condition must be satisfied. We therefore have the theorem:

\emph{If a trihedral polyhedron is the best polyhedron of its type, then it must satisfy the Lindelöf condition.}

We shall use this result in § 13 to prove the existence, already mentioned in § 3, of types having no best polyhedron.

\section*{§ 12.}

First, however, we must supply the proof \emph{that among polyhedra with a given number of faces or vertices a best one must always exist.}

We begin with a lemma:

Let \(\mathfrak K\) be a \emph{convex body}, that is, a convex, bounded, and closed set of points which does not lie entirely in a plane. Let \(s\) denote the upper bound for \NFolio{18}{134}the distance between two variable points within the set, \(r\) the upper bound for the radii of the spheres wholly contained in \(\mathfrak K\), \(V\) the volume, and \(F\) the surface area of \(\mathfrak K\). If \(\mathfrak K\) is replaced by a similar body, the quotients
\[ \varkappa=\frac{F^3}{V^2}\quad\text{and}\quad \nu=\frac{s}{r} \]
remain unchanged. We shall show \emph{that \(\frac\varkappa\nu\) remains above a positive lower bound \(c_0\) for all convex bodies.}

It follows from the closedness of \(\mathfrak K\) that we can choose points \(A,B\) of the body such that their distance has the maximum value \(s\). \(\mathfrak K\) then lies entirely between the parallel planes \(\alpha,\beta\) which are perpendicular to the line \(AB\) at the points \(A\) and \(B\).

Next let \(C\) be a point of \(\mathfrak K\) whose distance \(t\) from the line \(AB\) is as large as possible, and let \(D\) be a point of the body whose distance \(u\) from the plane \(\varepsilon\) through the 3 points \(A,B,C\) is as large as possible. Then, as is immediately seen, \(s>t\geq u\), and the body \(\mathfrak K\) is wholly contained in the rectangular parallelepiped whose center \(M\) coincides with the midpoint of the segment \(AB\), whose surface contains the points \(A,C,D\), and whose planes are respectively perpendicular to \(AB\), to the perpendicular from \(C\) to \(AB\), and to the perpendicular from \(D\) to the plane \(ABC\). The volume of this parallelepiped is \(4stu\), and its surface area is \(4st+4su+8tu\leq16st\). The body \(\mathfrak K\) enclosed by the parallelepiped can have neither a greater volume nor, as is known from the elementary theory of convex bodies, a greater surface area. Thus
\[ V\leq4stu,\qquad F\leq16st. \]
The plane \(\varepsilon=ABC\) cuts from \(\mathfrak K\) a plane region which contains the triangle \(ABC\) and whose area is therefore at least the area of the triangle, that is, \(\geq\frac12st\). It divides the surface of \(\mathfrak K\) into 2 parts, each of which is larger than the plane region cut out, so that for the surface area \(F\) we obtain the inequality
\[ F\geq st \]
From this and the inequality for \(V\) it follows that
\[ \varkappa=\frac{F^3}{V^2}\geq \frac{s^3t^3}{16s^2t^2u^2}, \]
\[ \varkappa\geq\frac1{16}\frac{st}{u^2}. \]
The sphere of radius \(\rho\) inscribed in the tetrahedron \(ABCD\) belongs entirely to \(\mathfrak K\), as does the tetrahedron itself. For the volume \(V_1\) and surface area \(F_1\) of the tetrahedron we have \(V_1=\frac13\rho F_1\), and since \(V_1=\frac16stu\), \(F_1<F\leq16st\), it follows that
\[ r\geq\rho=\frac{3V_1}{F_1}\geq \frac12stu:16st=\frac1{32}u, \]
hence
\[ r\geq\frac1{32}u,\qquad \nu=\frac{s}{r}\leq\frac{32s}{u}, \]
\[ \frac{\varkappa}{\nu}\geq \frac1{16}\frac{st}{u^2}:\frac{32s}{u} =\frac1{512}\frac tu\geq\frac1{512}. \]
Our assertion is thereby proved: for every convex body, \(\frac\varkappa\nu\) lies above a positive lower bound \(c_0\). (The true value of \(c_0\), which is of no further interest to us, is of course considerably greater than \(\frac1{512}\).)

\NFolio{18}{135}Let \(\mathfrak S\) now denote a system of \(n\geq4\) variable points \(P_1\ldots P_n\); let \(\mathfrak P\) be the smallest convex set of points containing all the points of \(\mathfrak S\). Then \(\mathfrak P\) is either a convex polyhedron whose vertices form a subsystem of \(\mathfrak S\), or it reduces to a convex plane polygon, a segment, or a point. --- We now restrict the variability of the points \(P_i\) in the following way: we choose an arbitrary fixed sphere \(K_0\) and require that the convex set \(\mathfrak P\) always contain the sphere \(K_0\).

The systems \(\mathfrak S\) satisfying this condition form a closed set. For if a system \(\mathfrak S\) does not satisfy this condition, so that some point of the sphere lies outside the corresponding point set \(\mathfrak P\), this remains true after every sufficiently small variation of \(\mathfrak S\). The condition introduced ensures that \(\mathfrak P\) is always a polyhedron whose volume \(V\) cannot fall below the volume of the sphere \(K_0\). Hence not only \(V\) and the surface area \(F\) of \(\mathfrak P\), but also \(\varkappa=\frac{F^3}{V^2}\), varies continuously with \(\mathfrak S\). The number \(e\) of vertices of \(\mathfrak P\) is always \(\leq n\); it may be less than \(n\) not only because some of the points \(P_i\) may lie in the interior or on the surface of \(\mathfrak P\) without being vertices, but also because coincidence of points \(P_i\) is not excluded. A point \(P_i\) is a vertex of \(\mathfrak P\) if and only if it can be separated by a plane from the remaining points of the system \(\mathfrak S\) (insofar as these do not coincide with \(P_i\)). On the other hand, among the points of \(\mathfrak S\) which lie on one and the same side of any chosen plane, there must be at least one vertex of \(\mathfrak P\). It follows at once that if one starts from any position of \(\mathfrak S\) and makes an infinitesimal variation, the number of vertices of \(\mathfrak P\) may increase but certainly cannot decrease.

The same is true of the number of faces. To see this, begin with any admissible system \(\mathfrak S\) and consider the outward face normals of the corresponding polyhedron \(\mathfrak P\). They all have different directions; let \(\eta\) be the smallest of the angles formed by these directions. Choose an arbitrary point \(O\) in the interior of \(\mathfrak P\), and a point \(A\) in the interior of a bounding face \(\alpha\); choose the latter so that it does not lie on a line joining two (distinct) points of \(\mathfrak S\). Consider all the \(\binom n3\) triples \(\mathfrak T_i\) that can be formed from the points of \(\mathfrak S\). To every \(\mathfrak T_i\) there belongs a smallest convex point set \(\mathfrak D_i\) containing \(\mathfrak T_i\) (a triangle, segment, or point). We divide the triples \(\mathfrak T_i\) and the corresponding \(\mathfrak D_i\) into two classes: \(\mathfrak T_i\) and \(\mathfrak D_i\) shall belong to the first class if \(\mathfrak D_i\) contains the point \(A\), and otherwise to the second. By the condition imposed when \(A\) was chosen, every \(\mathfrak D_i\) of the first class must be a triangle; it must belong to the face \(\alpha\) and contain \(A\) in its interior. It is also immediately clear that there must be at least one \(\mathfrak D_i\) in the first class. The points which belong to at least one \(\mathfrak D_i\) of the second class form a closed point set \(\mathfrak M\) which does not contain \(A\) and is contained in \(\mathfrak P\). Since the ray issuing from \(O\) and passing through \(A\) leaves the polyhedron \(\mathfrak P\) at \(A\), the part of this ray beginning at \(A\) has a positive least distance \(\delta\) from \(\mathfrak M\). On the line \(OA\) choose points \(B,B_1\) so that the segment \(BB_1\) has the same direction as \(OA\), has length \(\delta\), and has midpoint \(A\); let \(h\) be the ray consisting of the segment \(BB_1\) and its continuation beyond \(B_1\). The distance from \(h\) to \(M\)\Sic{18-1} is \(\geq\frac\delta2\). --- While keeping \(O,A,B,B_1\), and hence also \(h\), fixed, we now subject \(S\)\Sic{18-2} to an arbitrary but sufficiently small \NFolio{18}{136}variation by which \(\mathfrak S\) passes into \(\mathfrak S'\) and every \(\mathfrak T_i\) into a \(\mathfrak T_i'\). Let \(\mathfrak P'\) and \(\mathfrak D_i'\) again denote the smallest convex point sets containing, respectively, \(\mathfrak S'\) and \(\mathfrak T_i'\). We transfer the division into classes of the \(\mathfrak T_i,\mathfrak D_i\) to the \(\mathfrak T_i',\mathfrak D_i'\) into which they pass. The following then results: \(O\) is also an interior point of \(\mathfrak P'\); the ray \(h\) has no point in common with any \(\mathfrak D_i'\) of the second class; every \(\mathfrak D_i'\) of the first class is a triangle containing exactly one point of the segment \(BB_1\) in its interior. Among the points thus obtained on \(BB_1\), let \(A'\) be the one having the greatest distance from \(O\). Then \(A'\) lies on the surface of the polyhedron \(\mathfrak P'\); those \(\mathfrak D_i'\) which contain \(A'\) are parts of one and the same bounding face \(\alpha'\) of \(\mathfrak P'\), and the outward normal of \(\alpha'\) makes an angle \(<\frac\eta2\) with the outward normal of the face \(\alpha\) of \(\mathfrak P\). What has been shown here for \(\alpha\) holds for every face of the polyhedron \(\mathfrak P\); to every face \(\alpha\) of \(\mathfrak P\) we may therefore associate, in the manner indicated, a face \(\alpha'\) of \(\mathfrak P'\). From the last observation concerning the angle between the normals it follows that different faces of \(\mathfrak P\) are thereby associated with different faces of \(\mathfrak P\)\Sic{18-3}, so that \(\mathfrak P'\) must have at least as many faces as \(\mathfrak P\).

The system \(\mathfrak S\) of the \(n\) points \(P_i\) was required to be such that the corresponding polyhedron contains the sphere \(K_0\). If we now impose the additional condition that the \emph{number of faces} of \(\mathfrak P\) shall not exceed a given value \(f\geq4\), then it follows from our latest investigations that the admissible systems \(\mathfrak S\) form a closed set. The same conclusion follows if, instead of this condition, we prescribe an upper bound \(\geq4\) for the \emph{number of vertices}. If we add the further condition that the value of \(\varkappa=\frac{F^3}{V^2}\) for the polyhedron \(\mathfrak P\) shall not exceed a prescribed value \(\varkappa_0\), the set of admissible systems \(\mathfrak S\) remains closed; we need only choose \(\varkappa_0\) large enough for such systems to exist at all. It suffices to take \(\varkappa_0=216\sqrt3\). This is the value of \(\varkappa\) for the regular tetrahedron; and if we place 4 points \(P_i\) at the vertices of a regular tetrahedron enclosing the sphere \(K_0\), and the remaining points in the interior of this tetrahedron, we have a system \(\mathfrak S\) satisfying all the conditions. Finally, if we require that \(\mathfrak S\) lie in a given sphere \(K_1\) concentric with \(K_0\), allowing points on the surface of \(K_1\) as well, then, provided \(K_1\) is large enough to contain systems of the required kind at all, the set of these systems is again closed. It is now also bounded. Since the value \(\varkappa\) depends continuously on \(\mathfrak S\), it will attain its lower bound on the set just considered; hence among the polyhedra \(\mathfrak P\) corresponding to the admissible systems \(\mathfrak S\) there is a best one.

Now let \(e\) or \(f\) be given as a natural number \(\geq4\). In the first case set \(n=e\), and in the second \(n=2f-4\), and recall the familiar consequence of Euler's theorem according to which a polyhedron with \(f\) (or fewer) faces can have no more than \(2f-4\) vertices. Further, take \(\varkappa_0\geq216\sqrt3\), an arbitrary sphere \(K_0\) of radius \(r_0\), and a concentric sphere \(K_1\) of radius \(r_1\geq c_0\cdot r_0\cdot\varkappa_0\),\Sic{18-4} where \(c_0\) is the lower bound for \(\frac\varkappa\nu\) mentioned at the beginning of this section. Consider all systems \(\mathfrak S\) of \(n\) points satisfying the following conditions: \(\mathfrak S\) is to be contained in \(K_1\), the corresponding polyhedron \(\mathfrak P\) is to contain \(K_0\) and, according as \(e\) or \(f\) was given, is to have no more than \(e\) vertices or no more than \(f\) faces, and \(\varkappa\leq\varkappa_0\). In the domain \(\mathfrak B\) of these polyhedra there is then a best one \(\mathfrak P_0\). If \(\mathfrak P\) is any convex polyhedron whose number of vertices is \(\leq e\) or whose number of faces is \(\leq f\), then if its \(\varkappa\)-value is greater \NFolio{18}{137}than \(\varkappa_0\), it is certainly worse than \(\mathfrak P\).\Sic{18-5} If, however, \(\varkappa\leq\varkappa_0\), consider the polyhedron \(\mathfrak P_1\) similar to \(\mathfrak P\), and hence of equal quality, for which \(r_0\) is the maximum radius of a sphere wholly contained in \(\mathfrak P_1\). Place this polyhedron so that it contains the sphere \(K_0\) entirely. For the maximum \(s\) of the distance between two points of \(\mathfrak P_1\) we have, as we saw, the formula
\[ \varkappa:\frac{s}{r_0}\geq c_0, \]
and consequently
\[ s\leq c_0\cdot r_0\cdot\varkappa\leq c_0\cdot r_0\cdot\varkappa_0\leq r_1,\Sic{18-4} \]
Since the center of the sphere \(K_1\) of radius \(r_1\) lies in \(\mathfrak P\),\Sic{18-6} no point of \(\mathfrak P_1\) can lie outside \(K_1\). By hypothesis, the number \(e'\) of vertices of \(\mathfrak P_1\) is \(\leq n\), and \(\mathfrak P_1\) is the smallest convex point set containing a system \(\mathfrak S'\) of \(n\) points. Here \(\mathfrak S'\) consists of the \(e'\) vertices of \(\mathfrak P_1\) and, in case \(e'<n\), another \(n-e'\) points chosen arbitrarily in \(\mathfrak P_1\). \(\mathfrak S'\) satisfies all the conditions imposed on the systems \(\mathfrak S\), and hence \(\mathfrak P_1\) belongs to the domain \(\mathfrak B\) and cannot be better than \(\mathfrak P_0\). The same is true of the similar polyhedron \(\mathfrak P\). \emph{Thus among all polyhedra whose number of vertices is \(\leq e\), or whose number of faces is \(\leq f\), there is none better than \(\mathfrak P_0\).}

It remains to show that \(\mathfrak P_0\) must have exactly \(e\) vertices or exactly \(f\) faces, respectively. For this it is enough to prove that for every convex polyhedron with \(e\) vertices a better one with \(e+1\) vertices can be found, and for every one with \(f\) faces a better one with \(f+1\) faces. Let \(\alpha\) be a face of an \(f\)-hedron \(\mathfrak P\), and let \(A\) be an interior point of \(\alpha\). At \(A\) erect the outward normal and let the point \(S\) move along it. By adjoining to \(\mathfrak P\) the pyramid with base \(\alpha\) and apex \(S\), we obtain a polyhedron \(\mathfrak P'\) with \(e+1\) vertices which, as long as \(AS\) is sufficiently small, is convex. \(\mathfrak P'\) is (for small \(AS\)) better than \(\mathfrak P\). Indeed, regard \(V\) and \(F\) as functions of \(x=AS\). In passing from \(\mathfrak P\) to \(\mathfrak P'\), \(\Delta V=ax\), where \(a\) denotes one third of the area of \(\alpha\), so \(\frac{dV}{dx}=a\); but \(\frac{dF}{dx}\) is equal to 0, because \(\Delta F\) is the difference between the lateral surface and the base of the pyramid, or equivalently the sum of the differences between each lateral face and its projection on the base, and these differences are infinitesimal of order \(x^2\). Hence
\[ 3V\frac{dF}{dx}-2F\frac{dV}{dx}=-2Fa<0, \]
which means an improvement of the polyhedron. --- Further, if one has a convex polyhedron with \(f\) faces, passes a plane \(\varepsilon\) through a vertex \(A\) which contains no other point of \(\mathfrak P\), and cuts off a pyramid by a parallel plane at distance \(x\) which separates \(A\) from the other vertices, the resulting polyhedron \(\mathfrak P'\) has \(f+1\) faces. In passing from \(\mathfrak P\) to \(\mathfrak P'\) one has \(\Delta V=-ax^3\), \(\Delta F=-bx^2\), where \(a\) denotes the volume of a pyramid of height 1 similar to the pyramid cut off, while \(b\) denotes the excess of its lateral surface over its base. Thus
\[ 3V\cdot\Delta F-2F\cdot\Delta V=-x^2(3Vb-2Fax). \]
For small \(x\) this is negative, again indicating an improvement. --- We call the two processes used here to improve the polyhedron ``adding a pyramid'' and ``cutting off a vertex.''

\section*{§ 13.}

For the question of the existence of a best polyhedron within a given type \(\mathfrak T\), one can at first proceed in a similar way. If a polyhedron \(\mathfrak P\) of this type is given, and \(\varkappa_0\) is the corresponding value of \(\varkappa\), one need consider only the polyhedra for which \(\varkappa\leq\varkappa_0\). By arguments closely similar to those used for the problem treated in the preceding section, one sees that it is enough to restrict attention to polyhedra which enclose a given sphere \(K_0\) \NFolio{18}{138}and are contained in a second, sufficiently large sphere \(K_1\). If, with this restriction, one considers all polyhedra of type \(\mathfrak T\) and the systems \(\mathfrak S\) of their vertices, these systems will in general not form a closed set. A closed set is obtained only by adjoining all systems which arise as \emph{limiting cases} of those previously admitted. If \(\mathfrak S\) is such an adjoined system, the smallest convex point set containing \(\mathfrak S\) is a polyhedron whose type \(\mathfrak T'\) differs from \(\mathfrak T\) and may be called a ``limiting type'' of \(\mathfrak T\). It can be proved that every polyhedron of type \(\mathfrak T'\) can then be obtained as a limiting case of polyhedra of type \(\mathfrak T\); general theorems can also be established which permit the schemes of the limiting types to be derived by purely combinatorial investigations from the scheme of a type. This cannot be discussed here. It is already clear from the foregoing, however, that from the outset one must allow for the \emph{possibility of the occurrence of such types within which no best polyhedron exists}, and for which the lower bound of \(\varkappa\) is attained only by a polyhedron belonging to a limiting type. Our investigation of prism types (with \(n\geq8\)) suggests that this is the case for them. I have not decided whether it is so; but after long and fruitless attempts I was able to establish that such types do occur at all.

\emph{We shall prove this while at the same time answering a question of Steiner's which is entirely independent of the isoperimetric problem:}

``\emph{For every convex polyhedron, is there an isomorphic convex polyhedron inscribed in a sphere and one circumscribed about a sphere?}''\footnote{In the appendix to Steiner's ``Systematic Developments, etc.'' (Works I, p. 454).}

If the vertices of a convex triangular-faced polyhedron \(\mathfrak P\) are projected from an interior point \(M\) onto a sphere about \(M\), and the projections are joined into triangles in the same way as the vertices of \(\mathfrak P\), one obtains an ordinary polyhedron \(\mathfrak P'\) inscribed in the sphere and isomorphic to \(\mathfrak P\), that is, one which does not intersect itself. But \(\mathfrak P'\) need not be convex, as Steiner requires. On the other hand, the vertices of \(\mathfrak P'\) are at the same time the vertices of a certain convex polyhedron; this, however, need not be isomorphic to \(\mathfrak P\). We mention this only because a cursory consideration can easily lead to the erroneous belief that the first of Steiner's questions must at least be answered affirmatively for all triangular-faced polyhedra\footnote{See M. Brückner, ``Vielecke und Vielflache,'' Leipzig, 1900, p. 163 n.}.

We shall call a type within which there exists a convex polyhedron inscribed in or circumscribed about a sphere, briefly, an ``\emph{\Example{21}inscribable}'' or ``\emph{\Example{79}circumscribable type}'', respectively. The two kinds of type are dual to one another. For if the convex polyhedron \(\mathfrak P\) is circumscribed about a sphere, the points of contact of its faces form the vertices of a convex polyhedron \(\mathfrak P'\) inscribed in the sphere. \(\mathfrak P\) and \(\mathfrak P'\) represent reciprocal types. The center \(M\) of the sphere is here an interior point of \(\mathfrak P'\); for in the polar system of the sphere, which mediates the reciprocal relation between \(\mathfrak P\) and \(\mathfrak P'\), the improper plane corresponds to the point \(M\), hence a plane which does not intersect \(\mathfrak P\). Conversely, suppose that \(\mathfrak P'\) is a convex polyhedron inscribed in a sphere. If the center \(M\) of the sphere is then an interior point of \(\mathfrak P'\), the tangent planes at the vertices of \(\mathfrak P'\) bound a convex polyhedron \(\mathfrak P\) circumscribed about the sphere and reciprocal to \(\mathfrak P'\). If \(M\) is not an interior point of \(\mathfrak P'\), let \(O\) be one. Since \(O\) and \(M\) lie inside the sphere, there are collineations which carry the sphere into itself and \(O\) to \(M\). Such a collineation carries \(\mathfrak P'\) into an isomorphic polyhedron \(\mathfrak P''\) inscribed in \NFolio{18}{139}the same sphere and containing \(M\) in its interior. The tangent planes at the vertices of \(\mathfrak P''\) then bound a polyhedron circumscribed about the sphere which is reciprocal to \(\mathfrak P''\), and hence also to \(\mathfrak P'\).

Now let \(\mathfrak T\) denote any circumscribable type. Let \(\mathfrak P\) be an arbitrary polyhedron of type \(\mathfrak T\), and let \(\mathfrak P'\) be one which is circumscribed about a sphere; let \(\mathfrak J\) denote an isomorphic relation between \(\mathfrak P\) and \(\mathfrak P'\). From the system of faces of \(\mathfrak P\) choose a subsystem \(\mathfrak F_1\) in which no two adjacent faces occur. Let \(\mathfrak K\) be the system of edges occurring in the faces of \(\mathfrak F_1\), and let \(\mathfrak F_2\) be the system of those faces which are adjacent to at least one face of \(\mathfrak F_1\), or --- what amounts to the same thing --- which, without belonging to \(\mathfrak F_1\), contain at least one edge from \(\mathfrak K\). Every edge from \(\mathfrak K\) thus belongs to one face from \(\mathfrak F_1\) and to one from \(\mathfrak F_2\); but a face from \(\mathfrak F_2\) can also contain edges which do not belong to \(\mathfrak K\). Let the number of faces in \(\mathfrak F_1\) be \(p\), and that of the faces in \(\mathfrak F_2\) be \(q\).

We now turn to the polyhedron \(\mathfrak P'\) circumscribed about a sphere. We divide every face of \(\mathfrak P'\) into triangles by joining the point of contact to the vertices. Since every edge of \(\mathfrak P'\) occurs in two faces, it also occurs as a side of two of the triangles so obtained. These are congruent in such a way that one can be carried into the other by rotation about their common edge. We call the angle opposite the edge of \(\mathfrak P'\) in such a triangle \emph{the angle assigned to the edge}.

Under the isomorphism \(\mathfrak J\), systems \(\mathfrak F_1',\mathfrak K_1',\mathfrak F_2'\)\Sic{18-8} correspond to the systems \(\mathfrak F_1,\mathfrak K,\mathfrak F_2\). \(\mathfrak F_1'\) consists of \(p\) faces and \(\mathfrak F_2'\) of \(q\) faces of \(\mathfrak P'\). Every edge in \(\mathfrak K'\) belongs to a face in \(\mathfrak F_1'\) and to one in \(\mathfrak F_2'\). The edges in \(\mathfrak K'\) exhaust all edges of the faces in \(\mathfrak F_1'\), but not necessarily those of all the faces in \(\mathfrak F_2'\). An angle is assigned to every edge in \(\mathfrak K'\). Let the sum of these angles be \(w\). Then \(w=2p\pi\); for all edges of a face in \(\mathfrak F_1'\) belong to \(\mathfrak K'\), the sum of the angles corresponding to them is \(2\pi\), and every edge in \(\mathfrak K'\) occurs in one and only one face of \(\mathfrak F'\).\Sic{18-9} If in the same way we add the angles belonging to the edges of the faces in \(\mathfrak F_2\),\Sic{18-10} we obtain \(2q\pi\). This sum contains all the angles belonging to the edges in \(\mathfrak K'\), but in general also others. Hence \(2q\pi\geq w\), so \(2q\pi\geq2p\pi\), \(q\geq p\). The case \(q=p\) can occur only when all edges of the faces in \(\mathfrak F_2\)\Sic{18-10} also belong to \(\mathfrak K'\). In this case \(\mathfrak F_1',\mathfrak F_2'\) must exhaust all faces, and \(\mathfrak K'\) all edges, of \(\mathfrak P'\); consequently \(\mathfrak K\) exhausts all edges of \(\mathfrak P\).

We thus obtain the theorem:

\emph{If, in a convex polyhedron belonging to a circumscribable type, one selects \(p\) faces no two of which are adjacent, then the number \(q\) of faces adjacent to at least one of those selected is \(\geq p\). If \(p=q\), every edge of the polyhedron must belong to one of the selected faces.}

On the basis of this theorem it is now easy to give types, \emph{including trihedral types}, which are not circumscribable. --- Let \(\mathfrak P\) denote any convex polyhedron with \(e\) vertices and \(f\) faces. From it we derive a second polyhedron \(\mathfrak P'\) with \(e+f\) faces and only trihedral vertices by applying the process of cutting off a vertex (§ 12) to all vertices of \(\mathfrak P\), but in such a way that no edge of \(\mathfrak P\) is cut off completely. Among the \(e\) faces which have taken the place of the \(e\) vertices of \(\mathfrak P\), no two are adjacent; each of the remaining \(f\) faces is adjacent to at least three of the first-mentioned \(e\) faces and contains further edges not occurring in those faces. Thus if \(\mathfrak P'\) is to belong to a circumscribable type, we must have \(f>e\). In other words: \emph{If the polyhedron \(\mathfrak P\) from which we started has more vertices than faces \NFolio{18}{140}or as many vertices as faces, then the type of \(\mathfrak P'\) will not be circumscribable. We see further that within this type there can be no best polyhedron;} for such a polyhedron, since the type is trihedral, would have to be circumscribed about a sphere (§ 4)\Sic{18-11}, and would even have to satisfy the stronger \Example{50}Lindelöf condition.

It may also be mentioned that even among the very familiar semiregular polyhedra there are several which represent non-circumscribable or non-inscribable types. Among the latter are, for example, the rhombic dodecahedron, the triakis tetrahedron, triakis octahedron, and triakis icosahedron.

\section*{§ 14.}

The question of Steiner's mentioned at the end of § 1 must, as the preceding investigations show, be formulated in a way that does not presuppose the existence of a best polyhedron for every type. We therefore ask: \emph{Must a polyhedron, if it is best within its type, satisfy the Lindelöf condition?} As we saw (§ 4)\Sic{18-11}, the question is to be answered affirmatively for trihedral types. From the preceding discussion one may already suspect that this is not so for all types. We shall be content to confirm the conjecture by a single example.

\begin{center} \Fig[\Sic{18-14}]{18-5} \end{center}

We first make some observations concerning polyhedra \(\mathfrak P\) which satisfy the Lindelöf condition. If two adjacent triangles \(ABC\) and \(ABD\) occur in such a polyhedron, they must be congruent in such a way that one can be carried into the other by rotation about their common edge. For if \(S\) and \(S'\) are the centroids, then, because the faces are touched at them by one and the same sphere, the congruence \(ABS\cong ABS'\) follows, and then, by known properties of the centroid of a triangle, the congruence \(ABC\cong ABD\). From this one sees, for example, that if \(\mathfrak P\) is a triangular-faced polyhedron, all the triangles are congruent. If, in addition, \(\mathfrak P\) has a vertex from which an odd number of edges issue, the triangles must be isosceles, and if two adjacent vertices of this kind occur, they must be equilateral. By considerations of this kind one can prove for many types that the Lindelöf condition cannot be satisfied; this of course does not exclude the possibility that the types are circumscribable. We now wish to investigate the type \(\mathfrak T\) of the six-vertex heptahedron shown in the figure, with scheme:
\[\begin{gathered} ABM,\quad BCM,\quad CDM,\quad ABN,\\ BCN,\quad CDN,\quad AMDN \end{gathered} \tag{46}\]
Suppose the Lindelöf condition is satisfied. The congruence of all 6 triangles follows at once. More precisely, if we divide the 11 edges into 3 classes \(a,b,c\) in the manner indicated in the figure, the edges belonging to the same class would have to have equal lengths. In each triangle there is one \(a\)-, one \(b\)-, and one \(c\)-edge; if we divide the triangle from its centroid into 3 triangles, the angles \(\alpha,\beta,\gamma\) opposite these edges are the same for every triangle. Since the centroids are also to be the points of contact of an inscribed sphere, \(\alpha,\beta,\gamma\) are the angles assigned to the edges (§ 13). The angles assigned to the edges of one and the same class \NFolio{18}{141}must therefore all be equal to one another. The sum of the angles corresponding to the edges of a face is always \(2\pi\). For each triangle this would give the equation \(\alpha+\beta+\gamma=2\pi\), and for the quadrilateral \(2\alpha+2\beta=2\pi\). The two equations would imply \(\gamma=\pi\), which is of course impossible. Thus the assumption that the Lindelöf condition is satisfied leads to a contradiction.

We now wish to show that nevertheless there must be a best polyhedron within the type \(\mathfrak T\). For this purpose we recall Steiner's symmetrization procedure. Let a convex body \(\mathfrak K\) and a plane \(\varepsilon\) be given. Consider the lines perpendicular to \(\varepsilon\) which meet \(\mathfrak K\). Every such line \(g\) has in common with \(\mathfrak K\) a segment \(s\) or a point \(P\). In each case imagine the segment \(s\) shifted in \(g\), without change of length, until its midpoint lies in \(\varepsilon\), or, respectively, the point \(P\) moved to the intersection of \(g\) and \(\varepsilon\). In this way \(\mathfrak K\) gives rise to a new convex body \(\mathfrak K'\) which is symmetric with respect to \(\varepsilon\) and has the same volume as \(\mathfrak K\). If \(\mathfrak K\) already has a plane of symmetry parallel to \(\varepsilon\), then \(\mathfrak K'\) is congruent to \(\mathfrak K\); in every other case \(\mathfrak K'\) has a smaller surface area than \(\mathfrak K\) and is therefore better than \(\mathfrak K\).

Applied to polyhedra, the procedure always again produces polyhedra, although in general the numbers of vertices and faces increase. The type considered here is among the few types within which every individual polyhedron admits a symmetrization without change of type. Begin with an arbitrary polyhedron \(\mathfrak P\) of type \(\mathfrak T\); let \(\varepsilon\) be the plane through the midpoint of the quadrilateral diagonal \(MN\) and perpendicular to it. Noting that \(\mathfrak P\) is composed of the 3 tetrahedra \(MNAB,MNBC,MNCD\), we see at once that symmetrization with respect to \(\varepsilon\) produces an isomorphic polyhedron: the vertices \(M,N\) remain fixed, while \(A,B,C,D\) are replaced by their projections \(A',B',C',D'\) onto \(\varepsilon\).

Since an improvement is obtained in this way, we may restrict our investigation to polyhedra already possessing the symmetry just described. Moreover, since similar polyhedra need not be distinguished here, the distance \(MN\) can be prescribed and held fixed. Thus choose the points \(M\) and \(N\) arbitrarily, pass through the midpoint \(O\) of \(MN\) the perpendicular plane \(\varepsilon\), draw in this plane through \(O\) a line \(g\), and call \(g_1,g_2\) the two rays into which \(O\) divides it. Keep these elements fixed; by \(A\) we mean a variable point on \(g_1\), and by \(D\) a variable point on \(g_2\), while \(B\) and \(C\) vary in the same half-plane of \(\varepsilon\) bounded by \(g\), in such a way that the quadrilateral \(ABCD\) remains convex. \(M,N,A,B,C,D\) form the vertex system \(\mathfrak S\) of a convex polyhedron \(\mathfrak P\) with scheme (46), and the task is to prove the existence of a best one in the set of polyhedra so obtained; it will then also be a best one within the whole type. We may further restrict ourselves to systems \(\mathfrak S\) for which the \(\varkappa\)-value of \(\mathfrak P\) is \(\leq\varkappa_0=216\sqrt3\). For every such polyhedron,
\[ r\geq\frac{c_0s}{\varkappa}\geq\frac{c_0s_0}{\varkappa_0}, \]
where \(r\) denotes the radius of a largest sphere contained in \(\mathfrak P\), \(c_0\) the constant introduced in § 12, \(s\) the greatest distance between two points of \(\mathfrak P\), and \(s_0=MN\). Thus a lower bound for \(r\) in the range of the polyhedra considered has been established in the value
\[ r_0=\frac{c_0s_0}{\varkappa_0} \]
On the other hand, \(\frac{s_0}2\) itself is an upper bound for \(r\), since a sphere wholly contained in \(\mathfrak P\) must also lie between the planes parallel to \(\varepsilon\) which pass through \(M\) and \(N\). It follows that\ \NFolio{18}{142}\[ \frac12s_0\geq r\geq\frac{c_0s}{\varkappa} \geq\frac{c_0s}{\varkappa_0}, \qquad s\leq\frac{s_0\varkappa_0}{2c_0}. \]
The last inequality shows that the set of admissible systems \(\mathfrak S\) is bounded. To make it closed, we must still adjoin the limiting positions of the systems admitted thus far. Within the domain \(\mathfrak B\) of the polyhedra belonging to the set of systems \(\mathfrak S\) so enlarged, there is then certainly a best one. The limiting positions possible here are easily surveyed. They can arise only when either 1) one of the points \(A,D\) moves into \(O\), or 2) one of the pairs of points \(AB,BC,CD\) coincides, or 3) one of the triples \(ABC,BCD\) lies on a line. Several of the cases named may also occur at the same time, but it is excluded (by the existence of a positive lower bound for \(r\)) that \(A,B,C,D\) lie on a line. If case 1 occurs, \(\mathfrak P\) becomes a 6-faced bipyramid. If, for example, \(A\) moves to \(O\), the quadrilateral degenerates into the triangle \(MND\), the two triangles having edge \(AB\) merge into the single triangle \(MNB\), and the bipyramid is composed of the triangular pyramids having the common base \(MNC\) and apices \(B\) and \(D\). In cases 2 and 3, \(\mathfrak P\) becomes a quadrilateral pyramid; thus, when \(B\) moves into the segment \(AC\) or coincides with \(A\) or \(C\), it becomes the pyramid with base \(AMDN\) and apex \(C\). When several degeneracies occur simultaneously, \(ABCD\) becomes a triangle one of whose vertices lies at \(O\), and \(\mathfrak P\) becomes a tetrahedron. The best polyhedra are known for the three limiting types under consideration, and among these three the 6-faced bipyramid is again the best. If we can show that there are still better polyhedra of type \(\mathfrak T\), the existence of a best polyhedron of type \(\mathfrak T\) will have been proved.

\begin{center} \Fig[\Sic{18-15}]{18-6}\qquad \Fig[\Sic{18-15}]{18-7} \end{center}

Let \(\mathfrak P_0\) be the best 6-faced bipyramid. It is composed of two tetrahedra \(MNBA\) and \(MNBC\) whose common base is regular. The bounding triangles are isosceles right triangles, with \(A\) and \(C\) the vertices of the right angles. If the lengths of the edges issuing from \(A\) and \(C\) are set \(=1\), we obtain for the surface area \(F\) and volume \(V\) the values
\[ F=6\cdot\frac12=3,\qquad V=2\cdot\frac16=\frac13. \]
In the equilateral triangle \(MNB\) the side is \(=\sqrt2\), and the radius of the inscribed \NFolio{18}{143}circle is \(=\frac1{\sqrt6}\). Call its center \(O\), and call \(E\) the midpoint of the edge \(MN\). Then
\[ OE=\frac1{\sqrt6},\qquad CE=\frac1{\sqrt2},\qquad OC=\frac1{\sqrt3}. \]
\(\sphericalangle AEC\) represents the interior angle of the polyhedron \(\mathfrak P_0\) at the edge \(MN\). Put \(\sphericalangle AEC=\omega\); then
\[ \sphericalangle OEC=\frac\omega2,\qquad \operatorname{ctg}\frac\omega2=\frac{OE}{OC}=\frac1{\sqrt2}. \]
Thus \(\frac\omega2\) is \(>\frac\pi4\), and \(\omega\) is an obtuse angle.

Now draw the segment \(AE\) and extend it beyond \(E\) by a small variable segment \(ED\). Since \(\sphericalangle CED=\pi-\omega\) is acute, the projection \(D'\) of \(D\) onto the plane \(MNC\) falls inside the triangular region \(MNC\), and in fact on the segment \(CE\). If on the face \(MNC\) we erect a tetrahedron with apex \(D\), its face \(MND\) unites with the face \(MNA\) of \(\mathfrak P_0\) to form a quadrilateral \(MANB\)\Sic{18-12}; the resulting polyhedron \(\mathfrak P_1\) has scheme (46) and is therefore of type \(\mathfrak T\). We shall show that if \(ED\), or the altitude \(dh=D'D\) of the erected tetrahedron, is chosen sufficiently small, \(\mathfrak P_1\) is better than \(\mathfrak P_0\).

In passing from \(\mathfrak P_0\) to \(\mathfrak P_1\),
\[ dV=\frac13MNC\cdot dh=\frac16dh. \]
The increase in the surface area is
\[ \begin{gathered} MND+NCD+CMD-MNC\\ =(MND-MND')+(NCD-NCD')+(CMD-CMD'). \end{gathered} \]
Each of the three parenthesized quantities is the difference between a lateral face of the erected tetrahedron and its projection on the base. Since the angles which the faces \(NCD\) and \(CMD\) make with the base become infinitesimal with \(ED\), and hence with \(dh\), the differences \(NCD-NCD'\) and \(CMD-CMD'\) are infinitesimal of order \((dh)^2\) and therefore need not be considered in calculating \(dF\). Further,
\begin{align*} MND-MND' &=MND\bigl(1-\cos(\pi-\omega)\bigr) =MND(1+\cos\omega)\\ &=\frac12MN\cdot ED(1+\cos\omega) =\frac12\sqrt2\,\frac{dh}{\sin\omega}(1+\cos\omega)\\ &=\frac1{\sqrt2}\operatorname{ctg}\frac\omega2\,dh =\frac12dh, \end{align*}
so
\[ dF=\frac12dh, \]
and consequently
\[ 3V\cdot dF-2F\cdot dV=dV\Sic{18-13}-6dV=-\frac12dh<0. \]
This shows that \(\mathfrak P_1\) is indeed better than \(\mathfrak P_0\). There must therefore be a best polyhedron within the type \(\mathfrak T\). We have already seen that it cannot satisfy the Lindelöf condition.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{19}{1897}{\texorpdfstring{Homogeneous Linear Congruences}{Homogeneous Linear Congruences}}
\PaperTitle{Homogeneous Linear Congruences.}\SourceLine{Jahresbericht der Deutschen Mathematiker-Vereinigung 5 (1897), 87} \begin{center} \NFolio{19}{87}By E. Steinitz (Berlin). \end{center}

Suppose we are given a system of homogeneous linear congruences in \(n\) unknowns with a natural number \(m\) as modulus,
\[\left.\begin{array}{ccccc} a_{11}x_1 & + & \cdots & + & a_{1n}x_n \equiv 0 \\ \dots & \dots & \dots & \dots & \dots \\ \dots & \dots & \dots & \dots & \dots \\ a_{k1}x_1 & + & \cdots & + & a_{kn}x_n \equiv 0 \end{array}\right\} \pmod{m}.\]
The \(k\) systems of coefficients then form the basis of a module in Dedekind's sense. If
\[e_1, e_2, \ldots, e_n\]
are the invariants of this module, with \(e_{r+1} = e_{r+2} = \cdots = e_n = 0\) when the rank \(r\) is less than \(n\), and if \((e_i, m)\) denotes the greatest common divisor of the numbers \(e_i\) and \(m\), then all the systems of solutions of the given congruences together form a module with invariants
\[\frac{m}{(e_n, m)}, \frac{m}{(e_{n-1}, m)}, \cdots, \frac{m}{(e_1, m)}.\]

The theorem just stated forms the foundation of the theory of homogeneous linear congruences. All the theorems of this theory either follow from it directly as special cases or can be deduced from it by simple arguments.

The purpose of the talk was to show this. A fuller account of the subject, in connection with other investigations, is to be published elsewhere at a later date.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{20}{1903}{\texorpdfstring{On the Linear Transformations That Carry a Determinant into Itself}{On the Linear Transformations That Carry a Determinant into Itself}}
\PaperTitle{On the Linear Transformations That Carry a Determinant into Itself.}\SourceLine{Sitzungsberichte der Berliner Mathematischen Gesellschaft 2 (1903), 47--52} \begin{center} \NFolio{20}{47}By Ernst Steinitz. \end{center}

If the \(u_{ik}\) \((i, k = 1, \ldots, n)\) are \(n^2\) independent variables, then the determinant \(|u_{ik}|\) is a form of degree \(n\) in them. If the \(n^2\) entries are subjected to a linear transformation with constant coefficients and a nonvanishing determinant,
\[u_{ik} = \sum\limits_{lm} c^{(ik)}_{lm} \cdot v_{lm}, \qquad (i, k, l, m = 1, \ldots, n), \tag{1}\]
the form becomes a form of degree \(n\) in the variables \(v_{ik}\). We now seek, among all transformations (1), those that transform the determinant \(|u_{ik}|\) into itself apart from a constant factor, that is, those that give rise to the equation
\[|u_{ik}| = \varrho\, |v_{ik}|, \tag{2}\]
where \(\varrho\) denotes a constant. Two transformations whose coefficients differ only by a constant factor, that is, by a factor independent of \(i\), \(k\), \(l\), \(m\), are not to be counted as different.

The multiplication theorem for determinants leads to such transformations. Indeed, let \(v_{ik}\) \((i, k = 1, \ldots, n)\) be independent variables, and \(a_{ik}\) and \(b_{ik}\) \((i, k = 1, \ldots, n)\) constants, with the determinants \(|a_{ik}| = A\) and \(|b_{ik}| = B\) both nonzero. If, by the usual rule of composition for square systems, we form
\[(a_{ik}) \cdot (v_{ik}) = \left(\sum\limits_{l=1}^{n} a_{il} \cdot v_{lk}\right), \quad (v_{ik}) \cdot (b_{ik}) = \left(\sum\limits_{m=1}^{n} b_{mk} \cdot v_{im}\right),\]
and then set either
\[u_{ik} = \sum\limits_{l} a_{il} \cdot v_{lk} \tag{3}\]
or
\[u_{ik} = \sum\limits_{m} b_{mk} \cdot v_{im}, \tag{4}\]
with \((i, k, l, m = 1, \ldots, n)\), we have
\[|u_{ik}| = A \cdot |v_{ik}| \quad \text{or} \quad |u_{ik}| = B \cdot |v_{ik}|.\]
That is, transformations (3) and (4) carry the determinant \(|u_{ik}|\) into itself. We can also see that the determinants of transformations (3) and (4) are nonzero because these equations can be solved for the \(v_{ik}\), and it is easy to see that the determinants have the values \(A^n\) and \(B^n\).

The set of all transformations (3) forms a group \(G'\), and the set of all transformations of form (4) likewise forms \NFolio{20}{48}a group \(G''\). \(G'\) and \(G''\) generate a larger group \(G\) of transformations carrying the determinant into itself. Every transformation in \(G\) has the form
\[u_{ik} = \sum\limits_{lm} a_{il} \cdot b_{mk} \cdot v_{lm} \qquad (i, k, l, m = 1, \ldots, n) \tag{5}\]
and arises by composing a transformation (3) with a transformation (4). No two different compositions can lead to the same transformation (5). For if the transformations
\[u_{ik} = \sum\limits_{lm} a_{il} \cdot b_{mk} \cdot v_{lm} \quad \text{and} \quad u_{ik} = \sum\limits_{lm} a'_{il} \cdot b'_{mk} \cdot v_{lm}\]
are to be identical, so that equations of the form
\[a_{il} \cdot b_{mk} = \varrho \cdot a'_{il} \cdot b'_{mk} \qquad (i, k, l, m = 1, \ldots, n)\]
hold, and if, say, the entries \(a_{pq}\) and \(b_{rs}\) are nonzero, it follows from the last equations, on setting
\[\varrho \cdot \frac{a'_{pq}}{a_{pq}} = \sigma, \quad \varrho \cdot \frac{b'_{rs}}{b_{rs}} = \tau,\]
that
\[b_{mk} = \sigma \cdot b'_{mk}, \quad a_{il} = \tau \cdot a'_{il}, \qquad (i, k, l, m = 1, \ldots, n),\]
where \(\sigma\) and \(\tau\) are independent of \(i\), \(k\), \(l\), \(m\).

But for \(n > 1\) the transformations (5) do not exhaust the transformations that leave the determinant invariant. The latter obviously include the transformation
\[u_{ik} = v_{ki}, \qquad (i, k = 1, \ldots, n),\]
and by composing each transformation (5) with it we get the further transformations
\[u_{ik} = \sum\limits_{lm} a_{im} \cdot b_{lk} \cdot v_{lm}. \qquad (i, k, l, m = 1, \ldots, n) \tag{6}\]
These are entirely distinct from the transformations (5). If two transformations \(u_{ik} = \sum\limits_{lm} a_{il} \cdot b_{mk} \cdot v_{lm}\) and \(u_{ik} = \sum\limits_{lm} a'_{im} \cdot b'_{lk} \cdot v_{lm}\) were identical, their identity would be expressed by the equations
\[a_{il} \cdot b_{mk} = \varrho \cdot a'_{im} \cdot b'_{lk} \qquad (i, k, l, m = 1, \ldots, n),\]
and since \(|a_{il}| \neq 0\) and \(|b'_{lk}| \neq 0\), we could take any \(l\) and choose \(i\) and \(k\) so that \(a_{il} \neq 0\) and \(b'_{lk} \neq 0\). Then for a \(j \gtrless i\) it would follow from
\[a_{il} \cdot b_{mk} = \varrho \cdot a'_{im} \cdot b'_{lk} \quad \text{and} \quad a_{jl} \cdot b_{mk} = \varrho \cdot a'_{jm} \cdot b'_{lk} \qquad (m = 1, \ldots, n)\]
that
\[a'_{jm} = \frac{a_{jl}}{\varrho \cdot b'_{lk}} \cdot b_{mk} = \frac{a_{jl}}{\varrho \cdot b'_{lk}} \cdot \frac{\varrho \cdot b'_{lk}}{a_{il}} \cdot a'_{im},\]
\NFolio{20}{49}and hence that
\[a'_{jm} = \frac{a_{jl}}{a_{il}} \cdot a'_{im}, \qquad (m = 1, \ldots, n),\]
which is incompatible with the assumption \(|a'_{ik}| \neq 0\).

We will show, however, that (5) and (6) represent all the transformations that carry the determinant into itself:

\emph{Theorem: If a transformation with a nonvanishing determinant}
\[u_{ik} = \sum\limits_{lm} c^{(ik)}_{lm} \cdot v_{lm} \qquad (i, k, l, m = 1, \ldots, n) \tag{1}\]
\emph{gives rise to the equation}
\[|u_{ik}| = \varrho\, |v_{ik}|, \tag{2}\]
\emph{then the coefficients are either of the form}
\[c^{(ik)}_{lm} = a_{il} \cdot b_{mk} \tag{7}\]
\emph{or of the form}
\[c^{(ik)}_{lm} = a_{im} \cdot b_{lk}. \tag{8}\]

Before giving the proof in general, we give a geometric interpretation for the case \(n = 2\). If in this case we interpret \(u_{11}\), \(u_{12}\), \(u_{21}\), \(u_{22}\) as homogeneous coordinates of the points of space, then the determinant \(u_{11} \cdot u_{22} - u_{12} \cdot u_{21}\), set equal to zero, represents a general surface of the second degree \(F\), and the transformations that leave the determinant invariant become collineations that carry the surface into itself. Let \(R_1\) and \(R_2\) be the two reguli of \(F\). A simple argument then shows that the group \(G'\) of collineations (3) induces all possible projective permutations among the rays of one regulus, say \(R_1\), while every ray of the regulus \(R_2\) remains in place. For the collineations (4) (group \(G''\)), of course, the roles are reversed. It follows that the group of collineations (5) formed by combining \(G'\) and \(G''\) includes all the collineations that carry each of the reguli \(R_1\), \(R_2\) into itself. Apart from these, the only possible collineations are those that interchange \(R_1\) and \(R_2\); and since all these collineations arise by combining \emph{one} of them with each of the preceding ones, they must all be represented by (6). This completes the proof for \(n = 2\).

It would be natural to dress the proof of the general case in geometric garb as well, but we prefer an algebraic treatment.

\textbf{1.} If any homogeneous form \(U\) in variables \(u\) is carried by a linear transformation with a nonvanishing determinant into a homogeneous form \(V\) in variables \(v\), then the partial derivatives of \(V\) of a given order \(r\) with respect to the \(v\) are homogeneous linear functions of the partial derivatives of \(U\) of the same order with respect to the \(u\); and conversely. Thus if, for any system \NFolio{20}{50}of values \(u\) or \(v\), all the partial derivatives of order \(r\) of the corresponding form \(U\) or \(V\) vanish, then for the corresponding system of values \(v\) or \(u\) all the partial derivatives of order \(r\) of the other form \(V\) or \(U\) must vanish. We apply this argument to our case, where \(U = |u_{ik}|\) and \(V = \varrho \cdot |v_{ik}|\) \((i, k = 1, \ldots, n)\). Here the partial derivatives of order \(r\) of \(U\) or \(V\) are nothing but the minors of order \((n - r)\) of the system \((u_{ik})\) or \(\varrho\) times the minors of order \((n - r)\) of the system \((v_{ik})\), respectively. So if, for a system of values \((u_{ik})\), all the minors of a given order vanish, all the minors of the same order vanish for the corresponding system of values \((v_{ik})\); and conversely. We thus have:

\emph{Lemma I. If a transformation (1) gives rise to equation (2), then any two systems \((u_{ik})\) and \((v_{ik})\) that correspond under the transformation have the same rank.}

\textbf{2.} We now consider all and only the systems \((v_{ik})\) of rank one. To this end we set
\[v_{ik} = v'_i \cdot v''_k \qquad (i, k = 1, \ldots, n), \tag{9}\]
where the \(v'\) and \(v''\) are independent variables with the sole restriction that neither the \(v'\) nor the \(v''\) can all vanish at once. For not only is every system \((v'_i \cdot v''_k)\) of rank one, but conversely, every system of rank one can be represented in this form. By (1) and (9) the \(u_{ik}\) now become bilinear forms in the \(v'\) and \(v''\), namely
\[u_{ik} = \sum\limits_{lm} c^{(ik)}_{lm} \cdot v'_l \cdot v''_m. \qquad (i, k, l, m = 1, \ldots, n) \tag{10}\]
Lemma I shows, first, that the \(u_{ik}\), now related by equations (10), can represent only square systems of rank one, but also, second, that they can represent \emph{every} square system of rank one. The second fact implies that none of the \(n^2\) bilinear forms \(u_{ik}\) vanishes identically and that any two of them are essentially different, that is, they do not differ merely by a constant factor.

Let \(i \neq j\), \(k \neq l\). Since the system \((u_{ik})\) of bilinear forms defined by (10) has rank one, it follows that
\[\begin{vmatrix} u_{ik} & u_{il} \\ u_{jk} & u_{jl} \end{vmatrix} = 0 \quad \text{or} \quad u_{ik} \cdot u_{jl} = u_{il} \cdot u_{jk}.\]
The bilinear form \(u_{ik}\) cannot be irreducible; for otherwise, by the last equation, it would have to divide \(u_{il}\) or \(u_{jk}\), and hence agree with \(u_{il}\) or \(u_{jk}\) apart from a constant factor. We therefore have:

\emph{Lemma II. If transformation (1) gives rise to equation (2), then the bilinear forms \(u_{ik}\) defined by (10) are all decomposable.}

\NFolio{20}{51}\textbf{3.} A decomposable bilinear form in the systems of variables \(v'\) and \(v''\) is the product of a linear form in the \(v'\) and a linear form in the \(v''\); these forms are determined up to a constant factor. Let
\[u_{11} = u'_1 \cdot u''_1\]
be the decomposition of \(u_{11}\), with \(u'_1\) a linear form in the \(v'\) and \(u''_1\) a linear form in the \(v''\). From \(u'_1 \cdot u''_1 \cdot u_{22} = u_{11} \cdot u_{22} = u_{12} \cdot u_{21}\) it follows that one of the two linear forms \(u'_1\), \(u''_1\) must divide \(u_{12}\) and the other must divide \(u_{21}\). There are thus two possibilities:

\emph{First case:} \(u'_1\) divides \(u_{12}\) and \(u''_1\) divides \(u_{21}\).

\emph{Second case:} \(u'_1\) divides \(u_{21}\) and \(u''_1\) divides \(u_{12}\).

We treat the first case. Here we can set
\[u_{12} = u'_1 \cdot u''_2, \quad u_{21} = u'_2 \cdot u''_1,\]
where \(u''_2\) and \(u'_2\) are linear forms in the \(v''\) and the \(v'\), respectively, each essentially different from its counterpart \(u''_1\) or \(u'_1\), since \(u_{11}\) is essentially different from \(u_{12}\) and from \(u_{21}\). From the last two equations and from \(u_{11} = u'_1 \cdot u''_1\) we then also get
\[u_{22} = u'_2 \cdot u''_2.\]
Now consider, for \(i > 2\), \(k > 2\), the equations \(u_{11} \cdot u_{i2} = u_{12} \cdot u_{i1}\) and \(u_{11} \cdot u_{2k} = u_{21} \cdot u_{1k}\). Dividing the first by \(u'_1\) and the second by \(u''_1\) gives \(u''_1 \cdot u_{i2} = u''_2 \cdot u_{i1}\) and \(u'_1 \cdot u_{2k} = u'_2 u_{1k}\). It follows that \(u_{i1}\) is divisible by \(u''_1\) and \(u_{1k}\) by \(u'_1\), so we can set
\[u_{i1} = u'_i \cdot u''_1, \quad u_{1k} = u'_1 \cdot u''_k \qquad (i, k = 3, \ldots, n),\]
where \(u'_i\) and \(u''_k\) are linear forms in the \(v'\) and the \(v''\), respectively. Finally we have \(u'_1 \cdot u''_1 \cdot u_{ik} = u_{11} \cdot u_{ik} = u_{i1} \cdot u_{1k} = u'_i \cdot u''_1 \cdot u'_1 \cdot u''_k\) and thus, in full generality, the equation
\[u_{ik} = u'_i \cdot u''_k. \qquad (i, k = 1, \ldots, n) \tag{11}\]
Since \((u_{ik})\) can represent every system of rank one,
\[u_{11} = u'_1 \cdot u''_1, \quad u_{21} = u'_2 \cdot u''_1, \ldots \ldots u_{n1} = u'_n \cdot u''_1\]
and hence also
\[u'_1, \quad u'_2, \ldots, \quad u'_n\]
can take any \(n\) values. The linear forms \(u'_1\), \(u'_2\), \(\ldots\), \(u'_n\) are therefore independent of one another, as are, for the same reason, the linear forms \(u''_1\), \(u''_2\), \(\ldots\), \(u''_n\). So if
\[u'_i = \sum\limits_{l} a_{il} v'_l, \quad u''_k = \sum\limits_{m} b_{mk} v''_m, \qquad (i, k, l, m = 1, \ldots, n), \tag{12}\]
then the determinants \(|a_{ik}|\) and \(|b_{ik}|\) are nonzero. From (11) and (12) it follows that
\[u_{ik} = \sum\limits_{lm} a_{il} b_{mk} v'_l v''_m, \qquad (i, k, l, m = 1, \ldots, n), \tag{13}\]
\NFolio{20}{52}and comparing (10) with (13) shows that the coefficients \(c^{(ik)}_{lm}\) have the form given in (7).

In just the same way, in the second of the cases above we get equations of the form
\[u_{ik} = u'_k \cdot u''_i, \qquad (i, k = 1, \ldots, n), \tag{14}\]
where the \(u'\) and \(u''\) have the same meaning as above. Here we now set
\[u'_k = \sum\limits_{l} b_{lk} \cdot v'_l, \quad u''_i = \sum\limits_{m} a_{im} \cdot v''_m \qquad (i, k, l, m = 1, \ldots, n) \tag{15}\]
to get from (14) and (15)
\[u_{ik} = \sum\limits_{lm} a_{im} \cdot b_{lk} \cdot v'_l \cdot v''_m \qquad (i, k, l, m = 1, \ldots, n), \tag{16}\]
and by comparing (10) and (16) we see that the coefficients have the form given in (8).

This completes the proof of the theorem.

In searching the literature, I found the theorem stated only by S. Kantor (Sitzungsber. d. math.-phys. Klasse d. Akad. d. Wiss. zu München 1897, p. 370), with the remark that it ought to stand on the first pages of every textbook on determinants. J. Schur pointed out to me that it also appears in Frobenius (Sitzungsber. d. Akad. d. Wiss. zu Berlin, 1897, p. 1011).

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{21}{1905}{\texorpdfstring{On the Attraction of Hyperboloidal Shells}{On the Attraction of Hyperboloidal Shells}}
\PaperTitle{On the Attraction of Hyperboloidal Shells.}\SourceLine{Journal für die reine und angewandte Mathematik 129 (1905), 295--316} \begin{center} \NFolio{21}{295}By Mr. E. Steinitz in Berlin. \end{center}

The problem of finding the attraction of a homogeneous ellipsoid has drawn the interest of the foremost mathematicians as scarcely any other special problem in potential theory has. Laplace gave the first complete solution; other solutions by Ivory, Gauss, and Dirichlet followed. All these mathematicians used purely analytical methods; Chasles, on the other hand, solved the problem by very elegant, essentially synthetic geometric arguments.

In Chasles's work there are two theorems in particular from which the whole theory is easily mastered. They concern a mass distributed uniformly in the space bounded by two homothetic ellipsoids, that is, concentric, similar, and similarly situated ellipsoids --- an ellipsoidal shell, as we shall call it for short. The first theorem, already discovered by Newton, says that there is no attraction within the space enclosed by the shell, so the potential is constant. According to the second theorem, which applies only to an infinitesimally thin shell, the confocal ellipsoids in the exterior are the surfaces of constant potential (level surfaces). Chasles's chief merit is to have reduced this theorem to the first with the help of a theorem of Ivory. Once these theorems are proved, the expressions for the potential and attraction of the shell are easy to derive, and we get the corresponding formulas for the solid ellipsoid by dividing it into ellipsoidal shells.

The problem considered here has since been generalized or extended in many ways. Similar investigations, for instance, \NFolio{21}{296}have been carried out in higher-dimensional and non-Euclidean spaces; homogeneity has been replaced by more general assumptions about the density; and finally other laws have been used in place of Newton's law of attraction. The very natural step of extending the investigation to other surfaces of the second degree, on the other hand, does not seem to have been taken. This is what we shall do below, concentrating in particular on the analogues of the two theorems stated above, which stand in the foreground in Chasles's treatment. Because the masses considered here extend to infinity, it is not immediately clear whether some of the operations in the calculations are legitimate. The justification for these operations is given later (in §§ 6, 7), so as not to interrupt the course of the investigation. To make the train of thought clearer still, I preface the treatment of the problem itself with a few remarks on the attraction and potential of a line uniformly covered with mass, which were my own starting point for the investigations that follow.

\section*{1. Attraction and potential of a homogeneous line.}

In a plane, take a line \(g\) and a point \(P\) (see figure), and draw the circle about \(P\) that is tangent to the line. Let \(Q\) be the point of tangency. The rays from \(P\) put the points of the line and the circle in perspective correspondence. Now let \(EF\) and \(E'F'\) be two corresponding elements of the line and the circle, and let the circle drawn about \(P\) with radius \(PE\) meet the segment \(PF\) at \(G\). The similarity of the triangles \(EFG\) and \(PEQ\) then gives the proportion \(EF:EG=PE:PQ=PE:PE'\). Further, \(EG:E'F'=PE:PE'\), and so
\[EF:E'F'=\overline{PE}^2:\overline{PE'}^2.\]

\begin{center} \FigPlain{21-1} \end{center}

\NFolio{21}{297}Corresponding elements of the line and the circle are thus in the ratio of the squares of their distances from \(P\). If covered with mass of the same density, they will therefore exert the same attraction on \(P\), in direction as well as in magnitude. From this we can draw the following conclusions:

1. If a finite segment \(AB\) of the line is covered with mass of constant density \(k\), it exerts the same attraction on \(P\) as the arc \(A'B'\) bounded by the segments \(PA\) and \(PB\) and covered with mass of the same density. From this it is evident that the segment \(AB\) exerts on any point \(P\) a force along the bisector of the angle \(APB\), so the lines of force are hyperbolas with foci \(A\) and \(B\). The lines of equal potential must cross the lines of force at right angles, so they form the corresponding family of confocal ellipses.

2. Let \(PC'\) be the radius of the circle drawn in the direction \(AB\). --- The infinitely long segment of the line \(g\) to the right of \(B\), covered with mass of density \(k\), can be replaced in its effect on \(P\) by the arc \(B'C'\) covered in the same way. The force it exerts on any point \(P\) therefore acts along the bisector of the angle between \(PB\) and the line drawn through \(P\) in the direction of the infinitely long segment. The lines of force form a family of confocal parabolas with \(g\) as axis and \(B\) as focus, extending to infinity to the left.

3. Let \(A''\) and \(C''\) be the points of the circle opposite \(A'\) and \(C'\). If the infinitely long segment of \(g\) to the left of \(A\) is covered with mass of density \(-k\), that is, with an agent exerting a corresponding repulsion, the effect on \(P\) is the same as that of the arc \(C''A'\) covered with mass of density \(-k\), or equally that of the arc \(C'A''\) covered with mass of density \(+k\). Now cover the line \(g\) to the right of \(B\) with mass of density \(+k\) and to the left of \(A\) with mass of density \(-k\) (leaving \(AB\) uncovered). The force exerted on \(P\) will then agree with that exerted on \(P\) by the arc \(B'A''\) covered with mass of density \(k\). It will therefore be directed along the bisector of the angle \(B'PA''\), the adjacent supplement of \(APB\). For the distribution considered here, then, the lines of force are the confocal ellipses with foci \(A\) and \(B\).

But if we try to find the potential of the distribution of mass \NFolio{21}{298}by the integral \(\int\frac{dm}{r}\), it is easy to see that in case 2 it becomes positively infinite, while in case 3 it consists of an infinite positive part and an infinite negative part and is therefore completely indeterminate. It does not follow, however, that in cases 2 and 3 there is no potential function, that is, a function whose derivatives give the components of the force. Such functions exist here as well and are of course completely determined up to an additive constant; it is only the direct representation by the integral \(\int\frac{dm}{r}\) that fails. Nor can we choose the arbitrary constant, as we can for masses of finite extent, so that the function vanishes at infinity; there it instead becomes either infinite or indeterminate. To arrive at such a function, we can first write the integral for the potential difference of two points \(P\) and \(P'\) in the usual way, that is, the expression
\[\int dm\left(\frac{1}{r}-\frac{1}{r'}\right)=\int\frac{r'-r}{rr'}dm,\]
where \(r\) and \(r'\) denote the distances of each element of mass \(dm\) from \(P\) and \(P'\). It is easy to check that this integral has a definite value in cases 2 and 3 as well. If we then keep \(P'\) fixed and let \(P\) vary, differentiating with respect to the coordinates \(x\), \(y\) of \(P\) gives the integrals \(\int dm\frac{\partial\left(\frac{1}{r}\right)}{\partial x}\), \(\int dm\frac{\partial\left(\frac{1}{r}\right)}{\partial y}\), the familiar expressions for the components of the force. The integral \(\int dm\left(\frac{1}{r}-\frac{1}{r'}\right)\) thus represents a potential function, namely the one that vanishes at \(P'\). Once the existence of a potential function has been established, it follows further that the lines of constant potential cross the lines of force at right angles. Thus in case 2 the level lines are the family of confocal parabolas with \(B\) as focus and \(g\) as axis, extending to infinity to the right; in case 3 they are the family of confocal hyperbolas with foci \(A\) and \(B\).

\section*{2. The hyperboloid of two sheets.}

If we consider the line \(g\) in space, we can state the results just found, with a slight change of notation, as \NFolio{21}{299}follows: \emph{If we cover \(g\) from a fixed point \(A\) onward with mass of constant density \(k\) and extend the distribution of mass continuously, so that its endpoint \(B\) moves farther and farther along, then the level surfaces are at first ellipsoids of revolution with foci \(A\) and \(B\). As \(B\) recedes to infinity, they become paraboloids of revolution. If \(B\) then continues on its way, coming from infinity on the other side, with the distribution of mass on that side now to be continued as far as \(B\) at density \(-k\), the level surfaces become hyperboloids of revolution with foci \(A\) and \(B\).}

This suggests that the theorems for ellipsoidal shells also hold for elliptic paraboloidal shells and shells bounded by hyperboloids of two sheets, provided that in the latter case the mass of one shell is taken to be correspondingly negative. In fact, these theorems can be proved in the same way as Chasles proved them for elliptic shells.

The proof of the first theorem rests on the following lemma, which holds for all surfaces of the second degree: Two homothetic surfaces of the second degree have the same system of conjugate diameters and diametral planes. The midpoints of the chords cut out on any line by the two surfaces therefore coincide; in other words, the four points of intersection are arranged so that the distance between the first two is equal to that between the last two.

Let us take a definite case, that of the hyperboloid of two sheets. We start, then, with two such homothetic hyperboloids whose principal axis we take to run from left to right. Imagine the space between the two right-hand halves of the hyperboloids filled with mass of density \(+k\), and the space between the two left-hand halves filled with mass of density \(-k\). The space free of mass then falls into three regions: a \emph{middle} region bounded by both shells and, on the right and on the left, two \emph{lateral regions} each enclosed by one shell. Let \(O\) be a point inside one of the latter two regions. We must show that there is no attraction at \(O\). For this, take a cone of infinitesimal opening with \(O\) as its vertex. It cuts two tubular pieces out of the mass, which by the lemma have the same length \(l\). A simple argument gives equal absolute values for the forces these pieces exert on \(O\), namely \NFolio{21}{300}\(k\cdot l\cdot d\omega\), where \(d\omega\) denotes the piece of surface cut out by the cone from the unit sphere about \(O\). Now the two tubular pieces may lie on \emph{opposite} sides of \(O\); then both belong to the \emph{same shell} and so \emph{both attract} or \emph{both repel}. Or the two pieces may lie on the \emph{same side} of \(O\); then one belongs to the \emph{positive shell} and \emph{attracts}, while the other belongs to the \emph{negative shell} and \emph{repels}. In both cases the effects cancel. It is clear from this that all the forces exerted on \(O\) cancel one another. This proves the first theorem.

Now let
\[\frac{x^2}{\alpha}+\frac{y^2}{\beta}+\frac{z^2}{\gamma}=1 \tag{1.}\]
be the equation of one of the surfaces of the second degree bounding the mass. If we apply to the mass the affine transformation
\[x'=ax,\; y'=by,\; z'=cz \qquad (a, b, c \text{ positive}),\]
that is, if we imagine each particle of mass moved from its original position \((x, y, z)\) to the position \((x', y', z')\) assigned to it by the transformation, then after the transformation the mass will still be bounded by homothetic surfaces and will still be homogeneous, now with density \(\pm\frac{k}{abc}\). If we take the two homothetic surfaces to be infinitesimally close to one another, the infinitesimal thickness of the shell at each point will be proportional to the product of the radius vector \(r\) (drawn from the center) and the cosine of the angle \(\nu\) between this radius and the normal to the surface. It then comes to the same thing if, instead of an infinitesimally thin shell, we speak of a surface covered with mass, except that the surface density \(\varrho\) is no longer constant but proportional to \(r\cdot\cos\nu\). This quantity is also proportional to the distance of the tangent plane from the center. We shall call such a surface distribution \emph{homothetic} for short.

We now apply the affine transformation
\[x_t=\sqrt{\frac{\alpha+t}{\alpha}}\cdot x,\quad y_t=\sqrt{\frac{\beta+t}{\beta}}\cdot y,\quad z_t=\sqrt{\frac{\gamma+t}{\gamma}}\cdot z \tag{2.}\]
to \NFolio{21}{301}the surface (1.) covered homothetically, carrying it into the confocal surface \(F_t\) with equation
\[\frac{x_t^2}{\alpha+t}+\frac{y_t^2}{\beta+t}+\frac{z_t^2}{\gamma+t}=1. \tag{3.}\]
Here \(t\) is a real number subject only to the restriction that the quotients \(\frac{\alpha+t}{\alpha}\), \(\frac{\beta+t}{\beta}\), \(\frac{\gamma+t}{\gamma}\) must be positive. The square roots of these quotients that occur in (2.) are to be taken positive. If we further regard \(t\) as a quantity that varies continuously within the permissible limits --- time --- then transformation (2.) represents a continuous motion of the mass. At every instant the mass forms a homothetic distribution on a surface that runs through the confocal family (3.). We use the symbol \(F_t\) for both the geometric surface and the mass distributed on it. For \(t=0\) we get the surface we started with, denoted by \(F_0\).

Now let \(P=(x, y, z)\) and \(P'=(x', y', z')\) be two points of \(F_0\), and let \(P_t=(x_t, y_t, z_t)\) and \(P'_t=(x'_t, y'_t, z'_t)\) be the corresponding points of \(F_t\) under equations (2.). By Ivory's theorem the segments \(\overline{PP'_t}\) and \(\overline{P'P_t}\) are then equal. Indeed, taking (1.), (2.), (3.) into account, we get
\[\begin{aligned} &\overline{PP'_t}^2=(x'_t-x)^2+(y'_t-y)^2+(z'_t-z)^2=\left(\sqrt{\frac{\alpha+t}{\alpha}}\,x'-x\right)^2+\left(\sqrt{\frac{\beta+t}{\beta}}\,y'-y\right)^2\\ &+\left(\sqrt{\frac{\gamma+t}{\gamma}}\,z'-z\right)^2=x'^2+y'^2+z'^2+x^2+y^2+z^2\\ &\qquad\qquad-2\Bigl(\sqrt{\frac{\alpha+t}{\alpha}}\,xx'+\sqrt{\frac{\beta+t}{\beta}}\,yy'+\Bigl(\sqrt{\frac{\gamma+t}{\gamma}}\,zz'\Bigr)\Sic{21-1}\\ &+t\left(\frac{x'^2}{\alpha}+\frac{y'^2}{\beta}+\frac{z'^2}{\gamma}\right)=x'^2+y'^2+z'^2+x^2+y^2+z^2\\ &\qquad\qquad-2\left(\sqrt{\frac{\alpha+t}{\alpha}}\,xx'+\sqrt{\frac{\beta+t}{\beta}}\,yy'+\sqrt{\frac{\gamma+t}{\gamma}}\,zz'\right)+t; \end{aligned}\]
and since this last expression is unchanged when we interchange primed and unprimed letters, it follows that \(\overline{PP'_t}=\overline{P'P_t}\). The potential difference between the two points \(P\), \(P'\) due to the material surface \(F_t\) is given by the integral \(\int\limits_{F_t}dm_t\left(\frac{1}{r}-\frac{1}{r'}\right)\) taken over \(F_t\), where \(r\) and \(r'\) denote the distances of the element of mass \(dm_t\) from \(P\) and \(P'\). \NFolio{21}{302}(The unconditional convergence of this integral will be proved later.) Likewise, the potential difference between the points \(P_t\), \(P'_t\) due to \(F\)\Sic{21-2} is given by the integral \(\int\limits_{F}dm\left(\frac{1}{r_t}-\frac{1}{r'_t}\right)\). Now compare the two integrals element by element, each time taking \(dm_t\) to be the element into which the transformation carries \(dm\). For corresponding elements of integration, not only is \(dm_t=dm\), but by Ivory's theorem we also have \(r_t=r\), \(r'_t=r'\). It follows that
\[\int\limits_{F_t}dm_t\left(\frac{1}{r}-\frac{1}{r'}\right)=\int\limits_{F_0}dm\left(\frac{1}{r_t}-\frac{1}{r'_t}\right). \tag{4.}\]

As we made no assumption about the signs of the coefficients \(\beta\), \(\gamma\) in these investigations of the transformation, the results of course hold for all central surfaces of the second degree. (For the ellipsoid and the hyperboloid of one sheet, of course, we use densities of only one sign.) But let us stay with the hyperboloid of two sheets and suppose that \(P\) and \(P'\) lie on the same sheet of \(F_0\), so that \(P_t\) and \(P'_t\) lie on the same sheet of \(F_t\). Either \(P\) and \(P'\) lie in one and the same lateral region of \(F_t\), where, as we saw earlier, \(F_t\) exerts no attraction and hence has constant potential, or conversely \(P_t\) and \(P'_t\) lie in the same lateral region of \(F_0\). In either case one of the potential differences must be zero. By (4.) the other is then zero as well. We can sum up the results of this section as follows:

\emph{If a hyperboloid of two sheets is covered homothetically, the potential has a constant value in each of the two lateral regions of space, and in the middle region the sheets of the confocal hyperboloids of two sheets are the surfaces of constant potential.}

\section*{3. The surface integral \(\int\limits_{F}\frac{\partial\left(\frac{1}{r}\right)}{\partial n}d\sigma=-\int\limits_{F}\frac{1}{r^2}\cos\nu\,d\sigma\).}

Let \(F_0\) denote a hyperboloid \emph{of one sheet} covered homothetically, and let \(O\) be a point not on \(F_0\). If we pair the points of \(F_0\) by means of rays through \(O\), then, just as for the elliptically curved surfaces, we can show that two corresponding elements \NFolio{21}{303}of mass have effects on \(O\) equal in absolute magnitude. But wherever \(O\) lies, among the pairs of corresponding elements there will always be some that lie on \emph{opposite} sides of \(O\) and whose effects \emph{cancel} each other, and some that lie on the \emph{same} side of \(O\) and whose effects \emph{reinforce} one another. There is equilibrium on neither side of the surface \(F_0\), and here the confocal surfaces are no longer surfaces of constant potential either. We recover analogues of the earlier results, however, if we cover two confocal surfaces homothetically so that corresponding elements of mass are equal in absolute value but opposite in sign. The procedure we follow here differs essentially from the earlier one. It works for all surfaces of the second degree and so will give us the earlier results again, in a more general form as far as the hyperboloid of two sheets is concerned. We will not use Ivory's theorem.

We begin with a few remarks on the surface integral
\[\int\limits_{F}\frac{\partial\left(\frac{1}{r}\right)}{\partial n}\,d\sigma=-\int\limits_{F}\frac{1}{r^2}\cos\nu\,d\sigma.\]
--- Let \(F\) be any surface on which a positive and a negative side are distinguished, \(n\) the positive normal, \(r\) the radius vector drawn from an arbitrary point \(O\), not on \(F\) and fixed throughout the integration, to the element of surface \(d\sigma\), and \(\nu\) the angle between \(r\) and \(n\). The integral represents the central projection of the surface \(F\) from the point \(O\) onto the unit sphere about \(O\). The projection of an element of surface is counted as positive or negative according as the radius vector approaches the element from the positive or negative side. On each half-ray issuing from \(O\), count with \(+1\) the points of intersection that lead from the positive to the negative side and with \(-1\) the others, and call the sum of these numbers the \emph{characteristic} of the half-ray and of the corresponding point on the unit sphere. The sphere is then divided into regions of different characteristic. Adding up these regions, counting each as many times as its characteristic indicates, gives the projection of \(F\) and hence the value of the integral. The integral is \NFolio{21}{304}a function of the position of \(O\) and obviously varies continuously as long as \(O\) does not pass through the surface itself. To see more precisely how the function behaves, we must see how the characteristic of a half-ray changes as the half-ray moves continuously. At first, three cases suggest themselves as possible:

1. the half-ray passes through a position of tangency,

2. the half-ray crosses a boundary of the surface,

3. the point \(O\) passes through the surface.

We see at once that the first case can be ruled out. For at the moment of tangency there are two coincident points to be counted with \(+1\) and \(-1\), and whether they appear or disappear the characteristic does not change. The second case, by contrast, brings the gain or loss of one point of intersection, and the characteristic changes by \(\pm 1\). This also holds for the boundaries at infinity, which the half-ray crosses at the moment it takes the direction of an asymptote. --- In the third case, finally, it is immediately clear that when \(O\) passes from the positive to the negative (negative to the positive) side, the characteristic decreases (increases) by \(1\).

Now let \(O\) cross the surface \(F\) from its positive to its negative side, carrying along the unit sphere about \(O\) and all the half-rays issuing from \(O\) by a translation. We can entirely disregard the half-rays that cross the boundary at the moment of passage, since they fill only a region of lower dimension. The characteristic of every other half-ray decreases by \(1\), so the value of the integral \(\int\limits_{F}\frac{\partial\left(\frac{1}{r}\right)}{\partial n}\,d\sigma\) decreases by \(4\pi\). \emph{Thus when \(O\) passes from the positive (negative) to the negative (positive) side of \(F\), the function \(\int\limits_{F}\frac{\partial\left(\frac{1}{r}\right)}{\partial n}\,d\sigma\) jumps by \(-4\pi(+4\pi)\).}

Next hold \(O\) fixed and let a half-ray turn about \(O\). Its characteristic changes only when it crosses the boundary of \(F\). On the unit sphere about \(O\), the regions of different characteristic are therefore separated by the curves cut \NFolio{21}{305}out by the boundary cone that issues from \(O\) and passes through the points of the boundary.

Suppose now that the surface has no boundary at a finite distance. Then (if the surface extends to infinity and so has a boundary there) the boundary cone will merely be translated as \(O\) moves. Again, let the bundle of half-rays belonging to \(O\) move by translation as \(O\) moves. The half-rays that were not boundary rays to begin with will never cross the boundary and so will not change their characteristic as long as \(O\) does not pass through \(F\). For as long as this is so, the value of the integral \(\int\limits_{F}\frac{\partial\left(\frac{1}{r}\right)}{\partial n}\,d\sigma\) likewise remains unchanged. Thus we have the theorem: \emph{If the surface \(F\) has no boundary at a finite distance} (as is the case, for example, with an ellipsoid, a paraboloid, a hyperbolic hyperboloid, one sheet of an elliptic hyperboloid, and so on), \emph{then the value of the integral \(\int\limits_{F}\frac{\partial\left(\frac{1}{r}\right)}{\partial n}\,d\sigma\) remains unchanged as long as \(O\) does not pass through the surface.}

\section*{4. Extension of the preceding investigations to all central surfaces of the second degree.}

Equation (1.) of § 2, in which we assume only \(\alpha>0\) and \(\alpha>\beta>\gamma\), can represent an ellipsoid, a hyperboloid of one sheet, or a hyperboloid of two sheets. In the first two cases, by \(F_0\) we mean a positive homothetic distribution on the surface. In the third case, however, \(F_0\) will from now on denote only the sheet of the hyperboloid whose points have positive abscissas, and here too we take the homothetic distribution to be positive. The other sheet, also covered with positive mass and with the same density at corresponding points, we denote by \(F'_0\). Further, let \(F_t\), \(F'_t\) denote the (material) surfaces that result from applying transformation (2.) to \(F_0\), \(F'_0\) and are thus represented geometrically by equation (3.). Finally, let \(-F_0\), \(-F'_0\), \(-F_t\), \(-F'_t\) denote the distributions of mass into which \(F_0\), \(F'_0\), \(F_t\), \(F'_t\) pass when we reverse the sign of the surface density \(\varrho\). Each of these surfaces divides \NFolio{21}{306}space into two regions; the side toward which it moves as \(t\) increases is to count as the positive side.

The tangent plane to \(F_t\) at the point \(x_t\), \(y_t\), \(z_t\) has the equation
\[\frac{x_t}{\alpha+t\Sic{21-3}}\xi+\frac{y_t}{\beta+t}\eta+\frac{z_t}{\gamma+t}\zeta=1. \tag{5.}\]
Since the surface density \(\varrho\) at \(x_t\), \(y_t\), \(z_t\) is proportional to the distance of the tangent plane from the center, it follows that
\[\varrho=\frac{\varphi(t)}{\sqrt{\left(\frac{x_t}{a+t}\right)^2+\left(\frac{y_t}{\beta+t}\right)^2+\left(\frac{z_t}{\gamma+t}\right)^2}}, \tag{6.}\]
where \(\varphi(t)\) is constant on the surface \(F_t\) but is still a function of \(t\). For the components of the displacement \(dn\) of the point \(x_t\), \(y_t\), \(z_t\) in time \(dt\), we find the expressions
\[dx_t=\frac{1}{2}\sqrt{\alpha(\alpha+t)}\,x\,dt\Sic{21-4}=\frac{1}{2}\frac{x_t}{\alpha+t}\,dt,\quad dy_t=\frac{1}{2}\frac{y_t}{\beta+t}\,dt,\quad dz_t=\frac{1}{2}\frac{z_t}{\gamma+t}\,dt. \tag{7.}\]
They are proportional to the coefficients in equation (5.), which shows that the motion is normal to the surface. We further have
\[dn=\sqrt{dx_t^2+dy_t^2+dz_t^2}=\frac{1}{2}\sqrt{\left(\frac{x_t}{\alpha+t}\right)^2+\left(\frac{y_t}{\beta+t}\right)^2+\left(\frac{z_t}{\gamma+t}\right)^2}\,dt,\]
and
\[\varrho\ldotp dn=\frac{1}{2}\varphi(t)\,dt. \tag{8.}\]
Now choose two fixed points \(P_1\), \(P_2\) in space and let \(F_t\) run through the confocal family. The potential difference of \(P_1\) and \(P_2\) with respect to \(F_t\) is then a function of \(t\), given by the expression
\[\psi(t)=\int\limits_{F_t}dm\left(\frac{1}{r_2}-\frac{1}{r_1}\right), \tag{9.}\]
where \(r_1\) and \(r_2\) denote the distances of the element \(dm\) from \(P_1\) and \(P_2\). Differentiation with respect to \(t\) gives
\[\frac{d\psi(t)}{dt}=\int\limits_{F_t}dm\left(\frac{\partial\left(\frac{1}{r_2}\right)}{\partial t}-\frac{\partial\left(\frac{1}{r_1}\right)}{\partial t}\right)=\int\limits_{F_t}\varrho d\sigma\left(\frac{\partial\left(\frac{1}{r_2}\right)}{\partial n}-\frac{\partial\left(\frac{1}{r_1}\right)}{\partial n}\right)\frac{dn}{dt},\]
and
\[\frac{d\psi(t)}{dt}=\frac{1}{2}\varphi(t)\left(\int\limits_{F_t}\frac{\partial\left(\frac{1}{r_2}\right)}{\partial n}\,d\sigma-\int\limits_{F_t}\frac{\partial\left(\frac{1}{r_1}\right)}{\partial n}\,d\sigma\right). \tag{10.}\]

\NFolio{21}{307}Now if \(P_1\) and \(P_2\) lie on the same side of \(F_t\), the last theorem in § 3 says that the two integrals in (10.) have the same value, and we have \(\frac{d\psi(t)}{dt}=0\). This gives the fundamental theorem:

I'. \emph{As long as the fixed points \(P_1\) and \(P_2\) lie on the same side of \(F_t\) during its motion, their potential difference \(\psi(t)\) remains constant.}

If \(P_1\) and \(P_2\) lie on the same surface \(F_{t'}\) of the family, then for every surface of the family, \(P_1\) lies on the same side as \(P_2\). From this we get:

II'. \emph{The potential difference between two points \(P_1\) and \(P_2\) on the same surface of the confocal family has one and the same value for all surfaces of the family.}

Any two surfaces \(F_a\) and \(F_b\) of the family divide space into three regions, a \emph{middle} region and two \emph{lateral regions}. If \(P_1\) and \(P_2\) are either both in the same lateral region or on one and the same confocal surface of the middle region, it follows from I' or II', respectively, that their potential difference has the same value with respect to \(F_a\) as with respect to \(F_b\). Their potential difference is therefore zero for the system \(F_a-F_b\) made up of \(F_a\) and \(-F_b\). This gives us the theorems:

I. \emph{The potential of the system \(F_a-F_b\) has a constant value in each lateral region.}

II. \emph{In the region between \(F_a\) and \(-F_b\), the confocal surfaces are also level surfaces for the system \(F_a-F_b\).}

This is the result we were looking for.

In the case of the hyperboloid of two sheets, where \(F_t\) denotes only the sheet with positive abscissas, theorems I and II of course also hold for a system of the form \(F'_a-F'_b\). That they hold for systems of the form \(F_a-F'_b\) (or \(F'_a-F_b\)) as well is easy to see. For as \(t\) approaches its lower limit \(-\alpha\), the two sheets \(F_t\) and \(F'_t\) come arbitrarily close to the \(yz\)-plane, and there is a distribution on that plane that provides a continuous transition from the surfaces \(F_t\) to the surfaces \(F'_t\). If, then, we group all the surfaces \(F_t\), all the surfaces \(F'_t\), and the distribution on the \(yz\)-plane just mentioned under the name of the confocal family, theorems I' and II' still hold for a surface running through this whole family, and hence theorems I and II also hold for systems of the form \(F_a-F'_b\). For \(a=b\) we recover the result reached by another route in § 2.

\NFolio{21}{308}If \(F_0\) is an ellipsoid and \(P_1\) and \(P_2\) both lie either inside \(F_0\) or on a confocal ellipsoid outside \(F_0\), then as \(t\) increases from \(0\) to \(\infty\), theorems I' and II' say that the potential difference between \(P_1\) and \(P_2\) remains unchanged. But at \(t=\infty\) it becomes zero, because each of the integrals \(\int\frac{dm}{r_1}\), \(\int\frac{dm}{r_2}\) separately becomes zero. So the potential of \(F_0\) already has the same value at \(P_1\) and \(P_2\), and we thus recover the two familiar theorems for the ellipsoid.

\section*{5. Calculation of the potential.}

We now want to find the potential difference between two points \(P_1\), \(P_2\) for a system of the form \(F_a-F_b\). We can confine ourselves to systems of this form even in the case of the elliptic hyperboloid. For the potential difference between \(P_1\), \(P_2\) for a system \(F'_a-F'_b\) is obviously the same as the potential difference for the system \(F_a-F_b\) between the points symmetric to \(P_1\), \(P_2\) across the \(yz\)-plane. And a system of the form \(F_a-F'_b\) can be decomposed into \((F_a-F_{-\alpha})+(F'_{-\alpha}-F'_b)\), since \(F_t\) and \(F'_t\) pass into the same distribution on the \(yz\)-plane for \(t=-\alpha\). Further, since the potential of \(F_a-F_b\) in the lateral region adjoining \(F_a\,(F_b)\) has the same value as on \(F_a\,(F_b)\), we need consider only points between \(F_a\) and \(F_b\). We fix the value of the potential at any point of space as we please; it is then determined for all points. If we write \(V(P)\) for the value of the potential at a point \(P\), or \(V(t)\) for the value common to all the points of a surface \(F_t\), and if \(F_{t_1}\) and \(F_{t_2}\) are the surfaces on which the points \(P_1\) and \(P_2\) lie, then \(V(P_2)-V(P_1)=V(t_2)-V(t_1)\).

As in § 4, let \(\psi(t)\) denote the potential difference between the two (fixed) points \(P_1\), \(P_2\) with respect to a single material surface \(F_t\). Then
\[V(t_2)-V(t_1)=\psi(a)-\psi(b)=\int\limits_{b}^{a}\frac{d\psi(t)}{dt}\,dt. \tag{11.}\]
Suppose \(a\geq t_2\geq t_1\geq b\). Then for \(b\leq t<t_1\) and \(t_2<t\leq a\) the points \(P_1\) and \(P_2\) lie on the same side of \(F_t\), and for \(t_1<t<t_2\) they lie on opposite sides. Now, by § 3, the integral \(\int\frac{\partial\left(\frac{1}{r}\right)}{\partial n}\,d\sigma\) taken over a surface \(F_t\) for a point \(O\) remains constant as \(O\) moves, as \NFolio{21}{309}long as \(O\) does not pass through the surface, but increases by \(4\pi\) when \(O\) passes from the negative to the positive side. Thus the difference \(\int\frac{\partial\left(\frac{1}{r_2}\right)}{\partial n}\,d\sigma-\int\frac{\partial\left(\frac{1}{r_1}\right)}{\partial n}\,d\sigma\) in (10.) is \(4\pi\) for \(t_1<t<t_2\) and zero otherwise, and from (10.) and (11.) we get
\[V(t_2)-V(t_1)=2\pi\int\limits_{t_1}^{t_2}\varphi(t)\,dt. \tag{12.}\]
It remains to determine \(\varphi(t)\). The following argument does this: If an affine transformation \(x'=ax\), \(y'=by\), \(z'=cz\) carries an element of surface \(d\sigma\), whose normal has direction cosines \(\cos A\), \(\cos B\), \(\cos C\), into \(d\sigma'\), a simple calculation gives
\[\frac{d\sigma'}{d\sigma}=abc\sqrt{\frac{\cos^2 A}{a^2}+\frac{\cos^2 B}{b^2}+\frac{\cos^2 C}{c^2}}.\]
Apply this to transformation (2.) and to the element \(d\sigma=d\sigma_0\) at the point \((x, y, z)=(x_0, y_0, z_0)\) of the surface \(F_0\), and let \(d\sigma_t\) be the corresponding element on \(F_t\). If, for brevity, we now set
\[W(t)=\sqrt{(\alpha+t)(\beta+t)(\gamma+t)},\quad \chi(t)=\sqrt{\left(\frac{x_t}{\alpha+t}\right)^2+\left(\frac{y_t}{\beta+t}\right)^2+\left(\frac{z_t}{\gamma+t}\right)^2}, \tag{13.}\]
then
\[\frac{d\sigma_t}{d\sigma_0}=\frac{W(t)}{W(0)}\cdot\frac{\chi(t)}{\chi(0)}. \tag{14.}\]
Since by (6.) the densities of mass in \(d\sigma_0\) and \(d\sigma_t\) are in the ratio \(\frac{\varphi(0)}{\chi(0)}:\frac{\varphi(t)}{\chi(t)}\), their masses are in the ratio \(W(0)\cdot\varphi(0):W(t)\cdot\varphi(t)\). But both elements contain exactly the same mass, so \(\varphi(t)=\frac{W(0)\cdot\varphi(0)}{W(t)}\), and by (12.), (13.) we have
\[\left\{\begin{aligned} V(t_2)-V(t_1)&=2\pi\cdot\varphi(0)\int\limits_{t_1}^{t_2}\frac{dt\,W(0)}{W(t)}\\ &=2\pi\sqrt{|\alpha\beta\gamma|}\,c\int\limits_{t_1}^{t_2}\frac{dt}{\sqrt{|(\alpha+t)(\beta+t)(\gamma+t)|}}, \end{aligned}\right. \tag{15.}\]
where \(c=\varphi(0)\) is of course not determined until the density is assigned arbitrarily at some point of \(F_0\). --- We will not pursue this familiar integral any further here.

\NFolio{21}{310}\section*{6. Cases in which attraction and potential difference have definite finite values for masses of infinite extent.}

Let \(P_0\) be an arbitrary point, \(r_0\) the segment from \(P_0\) to the element of mass \(dm\), and \(\omega\) the angle between \(r_0\) and an arbitrary direction \(\nu\). Then the component in the direction \(\nu\) of the force exerted on \(P_0\) is given by the integral \(\int\frac{dm}{r_0^2}\cos\omega\) taken over the whole mass. For there to be a definite finite force, this integral must converge unconditionally for every direction \(\nu\). A necessary and sufficient condition for this is that the integral formed from the absolute values of its elements, \(\int\frac{|dm|}{r_0^2}|\cos\omega|\), remain finite. Draw from \(P_0\) the half-rays that make a given acute angle, say \(60^0\), with \(\nu\). Then, since \(\cos\omega\geq\frac{1}{2}\) for all \(dm\) inside the cone of revolution formed by these rays, the integral \(\int\frac{|dm|}{r_0^2}\) taken over the interior of this cone must also be finite. Since this holds for every direction \(\nu\), we find that a necessary condition for a definite finite force is that the integral \(\int\frac{|dm|}{r_0^2}\) over the whole mass be finite. Conversely, if this condition is met, it is easy to see by reversing the argument that a definite finite force exists at \(P_0\).

Now assume that for \emph{some point} \(P_0\) the integral \(\int\frac{|dm|}{r_0^2}\) is indeed finite. Let \(P_1\), \(P_2\) be any two points and \(r_1\), \(r_2\) their distances from \(dm\). Then for all \(dm\) outside two spheres of arbitrarily small radius \(\varrho\) drawn around \(P_1\) and \(P_2\), the quotient \(\frac{|dm|}{r_1\cdot r_2}:\frac{|dm|}{r_0^2}=\frac{r_0^2}{r_1\cdot r_2}\) stays below a bound that can be specified once \(\varrho\) is chosen. Thus the integral \(\int\frac{|dm|}{r_1\cdot r_2}\) over the mass outside the spheres must also be finite. We can therefore say that the integral \(\int\frac{|dm|}{r_1\cdot r_2}\) over the whole mass is finite unless the elements near \(P_1\) or \(P_2\) make an infinite contribution. In particular, it is certainly finite if \(P_1\) and \(P_2\) lie outside the mass. Taking \(P_1=P_2\), we see that there is a definite attraction everywhere outside the mass. --- In the same way we see that the integral \(\int dm\left(\frac{1}{r_2}-\frac{1}{r_1}\right)\), the potential difference between the two points \(P_1\) \NFolio{21}{311}and \(P_2\), cannot become infinite or indeterminate on account of the infinite extent of the mass. For \(\left|dm\left(\frac{1}{r_2}-\frac{1}{r_1}\right)\right|=\frac{|dm|}{r_1\cdot r_2}|r_1-r_2|\leq\frac{|dm|}{r_1\cdot r_2}\cdot\overline{P_1P_2}\). Now hold \(P_1\) fixed and let \(P_2\) approach \(P_1\) so that \(\overline{P_1P_2}\) has a fixed direction \(\nu\). Further divide the whole mass \(M\) by a sphere of arbitrarily large radius \(\varrho\) into two parts, \(M_{\varrho}\) inside the sphere and \(M'_{\varrho}\) outside it. Then
\[\frac{1}{P_1P_2}\int\limits_{M}dm\left(\frac{1}{r_2}-\frac{1}{r_1}\right)=\frac{1}{P_1P_2}\int\limits_{M_{\varrho}}dm\left(\frac{1}{r_2}-\frac{1}{r_1}\right)+\frac{1}{P_1P_2}\int\limits_{M'_{\varrho}}dm\left(\frac{1}{r_2}-\frac{1}{r_1}\right).\]

For \(\lim P_2=P_1\) the first term on the right tends to the component in the direction \(\nu\) of the force exerted by \(M_{\varrho}\), that is, \(\int\limits_{M_{\varrho}}\frac{dm}{r_1^2}\cdot\cos\omega\). The absolute value of the second term is \(\leq\frac{1}{P_1P_2}\int\limits_{M'_{\varrho}}\frac{|dm|}{r_1\cdot r_2}|r_1-r_2|\leq\int\limits_{M'_{\varrho}}\frac{|dm|}{r_1\cdot r_2}\) and therefore tends to zero as \(\varrho\) grows. From this we conclude in the usual way that
\[\lim_{P_2=P_1}\frac{1}{P_1P_2}\int\limits_{M}dm\left(\frac{1}{r_2}-\frac{1}{r_1}\right)=\int\limits_{M}\frac{dm}{r_1^2}\cos\omega\]
also holds, so that the component of the force in the direction \(\nu\) is found by differentiating the potential in that direction. We can show in the same way that, under our assumption, all the theorems for masses of finite extent remain valid for higher derivatives as well.

To justify the arguments used earlier, then, we must show that for some point the integral \(\int\frac{dm}{r^2}\) taken over a surface \(F_t\) covered homothetically is finite. This is to be done in § 7. If for the moment we take it as done, all that remains to justify is the differentiation under the integral sign by which equation (10.) was derived from (9.). Of course, we must assume that at the value of \(t\) at which we differentiate, \(F_t\) contains neither of the points \(P_1\), \(P_2\). Otherwise \(\frac{d\psi(t)}{dt}\) does not exist. But when \(F_t\) passes through \(P_1\) or \(P_2\), we need only know that \(\psi(t)\) exists and is continuous. This follows \NFolio{21}{312}readily from the theorem that the potential of a \emph{finite surface distribution} exists even at a point on the surface and is continuous across the surface, a theorem that clearly also applies to \emph{surfaces of infinite extent} if the above condition holds. Furthermore, we can confine ourselves to carrying out the differentiation at \(t=0\), since \(F_0\) can be replaced by any surface of the confocal family. Thus what we need to prove is that \(\lim\limits_{t=0}\frac{\psi(t)-\psi(0)}{t}\) exists and equals \(\int dm\left(\left(\frac{\partial\frac{1}{r_2}}{\partial t}\right)_{t=0}-\left(\frac{\partial\frac{1}{r_1}}{\partial t}\right)_{t=0}\right)\), provided \(P_1\) and \(P_2\) are not on \(F_0\). We can further restrict ourselves to considering just \emph{one} point \(P\) off \(F_0\), in which case we must show that the expression
\[J=\int\frac{\frac{1}{r(t)}-\frac{1}{r(0)}}{t}\,dm\tag{16.}\]
exists as a finite value for \(t\neq 0\) and has the limit \(\int\left(\frac{\partial\frac{1}{r(t)}}{\partial t}\right)_{t=0}dm\) for \(\lim t=0\). Here \(r(t)\) denotes the distance from the point \(P\) to the element \(dm_t\) of the surface \(F_t\) that corresponds to the element \(dm\) of the surface \(F_0\). Once we have proved this, we need only apply it to the points \(P_1\) and \(P_2\) to get the desired result. Now if \(a, b, c\) are the coordinates of \(P\), \(x, y, z\) those of \(dm\), and \(x_t, y_t, z_t\) those of \(dm_t\), then, taking (2.) into account, we have
\[\left\{\begin{aligned}{}&(r(t))^2=(x_t-a)^2+(y_t-b)^2+(z_t-c)^2=x^2+y^2+z^2+t\\&\qquad+a^2+b^2+c^2-2\left(ax\sqrt{1+\frac{t}{\alpha}}+by\sqrt{1+\frac{t}{\beta}}+cz\sqrt{1+\frac{t}{\gamma}}\right),\end{aligned}\right.\tag{17.}\]
Further, by Taylor's theorem,
\[\begin{aligned}\sqrt{1+\frac{t}{\alpha}}&=1+\frac{1}{2}\frac{t}{\alpha}+\frac{1}{2}\Alpha t^2\\\sqrt{1+\frac{t}{\beta}}&=1+\frac{1}{2}\frac{t}{\beta}+\frac{1}{2}\Beta t^2\\\sqrt{1+\frac{t}{\gamma}}&=1+\frac{1}{2}\frac{t}{\gamma}+\frac{1}{2}\Gamma t^2,\end{aligned}\]
where \(\Alpha\), \(\Beta\), \(\Gamma\) are continuous functions of \(t\), and for \(t=0\) the relations
\[\lim\Alpha=-\frac{1}{4\alpha^2},\ \lim\Beta=-\frac{1}{4\beta^2},\ \lim\Gamma=-\frac{1}{4\gamma^2}\ \text{hold.}\tag{18.}\]

\NFolio{21}{313}It follows further that
\[\begin{gathered}\left(r(t)\right)^2-\left(r(0)\right)^2=t\left(1-\frac{ax}{\alpha}-\frac{by}{\beta}-\frac{cz}{\gamma}\right)-t^2(\Alpha ax+\Beta by+\Gamma cz),\\\frac{1}{t}\left(\frac{1}{r(t)}-\frac{1}{r(0)}\right)=\frac{1}{(r(0)+r(t))r(0)r(t)}\left(\frac{ax}{\alpha}+\frac{by}{\beta}+\frac{cz}{\gamma}-1+t(\Alpha ax+\Beta by+\Gamma cz)\right).\end{gathered}\]

Writing for short
\[(r(0)+r(t))\cdot r(0)\cdot r(t)=u,\tag{19.}\]
we will have proved that the integral \(J\) exists once we have proved that the integrals
\[A=\int\frac{x}{u}dm,\quad B=\int\frac{y}{u}dm,\quad C=\int\frac{z}{u}dm,\quad D=\int\frac{dm}{u}\tag{20.}\]
exist; in that case we will have
\[J=\left(\frac{a}{\alpha}+t\Alpha\Sic{21-5}\right)A+\left(\frac{b}{\beta}+t\Beta\right)B+\left(\frac{c}{\gamma}+t\Gamma\right)C-D.\tag{21.}\]
For our present purpose it is enough to choose a positive quantity \(\eta\) and prove that the integrals \(A\), \(B\), \(C\), \(D\) exist for all \(t\) between \(-\eta\) and \(+\eta\). We choose \(\eta\) so that \(P\) lies neither between the surfaces \(F_{\eta}\) and \(F_{-\eta}\) nor on either of them. Since \(P\) does not lie on \(F_0\), this is possible. Then all the \(r(t)\) in question exceed a positive quantity \(\varepsilon\) that can be specified and is different from 0, and hence so does \(u\). The quantity \(\frac{1}{u}\) is a uniformly continuous function of \(t\) in the range under consideration. Now divide the whole mass \(M\) of \(F_0\) by a sphere of arbitrarily large radius \(\varrho\) about the origin of coordinates into two parts, \(M_{\varrho}\) inside the sphere and \(M'_{\varrho}\) outside it. It follows from the last observation that the parts of the integrals \(A\), \(B\), \(C\), \(D\) that come from the \emph{finite} mass \(M_{\varrho}\) are not only definite and finite but also continuous functions of \(t\). Now let \(r'\) denote the distance of the element of mass \(dm\) from the origin. Then \(r'^2=x^2+y^2+z^2\), and from (17.) it follows that, for sufficiently large \(\varrho\), the quotient \(\frac{(r(t))^2}{r'^2}\), and hence the quotient \(\frac{r(t)}{r'}\), can be made as close to 1 as we please for all elements of \(M'_{\varrho}\) and all values of \(t\) under consideration. It then follows from (19.) that \(u\) differs as little as we please from \(2r'^3\), so that it is certainly \(>r'^3\). Now \(|x|\leq r'\), \(|y|\leq r'\), \(|z|\leq r'\), and \NFolio{21}{314}throughout \(M'_{\varrho}\) we have \(r' \geq \varrho\), hence \(r' > 1\) if \(\varrho\) is large enough. Thus the absolute values of the integrands \(\frac{x}{u}\), \(\frac{y}{u}\), \(\frac{z}{u}\), \(\frac{1}{u}\) there are less than \(\frac{1}{r'^2}\). Further, the integral \(\int\limits_{M'_{\varrho}} \frac{dm}{r'^2}\) has a definite finite value, which therefore tends to zero as \(\varrho\) increases. So the integrals \(\int\limits_{M'_{\varrho}} \frac{x}{u} dm\), \(\int\limits_{M'_{\varrho}} \frac{y}{u} dm\), \(\int\limits_{M'_{\varrho}} \frac{z}{u} dm\), \(\int\limits_{M'_{\varrho}} \frac{dm}{u}\) also have definite finite values and tend to zero as \(\varrho\) increases, uniformly for all the values of \(t\) under consideration. From this and the continuity of the parts of the integrals \(A\), \(B\), \(C\), \(D\) corresponding to \(M_{\varrho}\), it now follows that the integrals themselves exist and are continuous functions of \(t\) in the range in question. The right-hand side of (21.) is thus a continuous function of \(t\), so \(J\) exists for \(t \neq 0\) and has a limit at \(t = 0\) which, by (19.), (20.), is given by the integral \(\int \frac{1}{2(r(0))^3} \left(\frac{ax}{\alpha} + \frac{by}{\beta} + \frac{cz}{\gamma} - 1\right) dm\). That the integrand here is \(\frac{\partial \frac{1}{r(t)}}{\partial t}\) for \(t = 0\) is clear as soon as we carry out the differentiation using (17.).

\section*{7. Proof that the integrals \(\int\limits_{F} \frac{dm}{r^2}\) are finite.}

If a straight line \(g\) is covered everywhere with mass of constant density \(k\), \(n\) is any real value, and \(P\) is a point at distance \(e\) from the line, then the integral \(\int\limits_{g} \frac{dm}{r^n}\) taken over the mass on this line for the point \(P\) equals
\[2k \int_0^{\infty} \frac{ds}{(e^2 + s^2)^{\frac{n}{2}}}.\]
Since the integrand becomes infinitesimal of order \(n\) at \(s = \infty\), the integral \(\int\limits_{g} \frac{dm}{r^n}\) is finite if and only if \(n > 1\).

The investigation of the integral \(\int \frac{dm}{r^n}\) over a hyperboloid covered homothetically is easily reduced to this case of the homogeneous line. (For the \NFolio{21}{315}ellipsoid this integral of course has a finite value for every \(n\).) Let \(\cos A\), \(\cos B\), \(\cos C\) be the direction cosines of the normal to the surface \(F_0\) at the point \(x, y, z\), and let \(\varrho\) be the density at that point. Then
\[\frac{\varrho}{\cos A} = \frac{k\alpha}{x}, \quad \frac{\varrho}{\cos B} = \frac{k\beta}{y}, \quad \frac{\varrho}{\cos C} = \frac{k\gamma}{z},\]
where \(k\) has the same value at all points. --- Now let \(F_0\) be one sheet of an elliptic hyperboloid. We can then replace \(\alpha, \beta, \gamma\) in equation (1.) by \(a^2\), \(-b^2\), \(-c^2\), where \(a\), \(b\), \(c\) are positive \((b \leq c)\). Two planes parallel to the \(yz\)-plane at distances \(x\) \((> a)\) and \(x + dx\) cut out of \(F_0\) a piece bounded by two ellipses, whose mass is easy to calculate. For this purpose, imagine the mass projected onto the \(yz\)-plane. It will then fill uniformly, at density \(\frac{\varrho}{\cos A} = \frac{ka^2}{x}\), the piece of surface bounded by the two ellipses with equations
\[\frac{y^2}{b^2} + \frac{z^2}{c^2} = \frac{x^2 - a^2}{a^2}, \quad \frac{y^2}{b^2} + \frac{z^2}{c^2} = \frac{(x + dx)^2 - a^2}{a^2}.\]
Now the first ellipse has semiaxes \(\frac{b}{a} \sqrt{x^2 - a^2}\), \(\frac{c}{a} \sqrt{x^2 - a^2}\), so it has area \(\pi \cdot \frac{bc}{a^2} (x^2 - a^2)\); the second correspondingly has area \(\pi \cdot \frac{bc}{a^2} ((x + dx)^2 - a^2)\). The area of the region bounded by the two ellipses is therefore \(2\pi x dx \frac{bc}{a^2}\), and the mass distributed over it is \(2\pi x dx \frac{bc}{a^2} \cdot \frac{ka^2}{x} = 2\pi kbc dx\). It follows that if we project the mass of \(F_0\) onto the \(x\)-axis, we get a homogeneous distribution on that axis extending from \(x = a\) to \(x = +\infty\), with density \(2\pi kbc\). --- Now let \(r\) denote the distance of an element of the surface \(F_0\) from the origin and \(r'\) the distance of its projection on the \(x\)-axis from the origin. If \(x, y, z\) are the coordinates of the element of \(F_0\), then
\[r^2 = x^2 + y^2 + z^2, \quad r'^2 = x^2,\]
and from the equation \(\frac{x^2}{a^2} - \frac{y^2}{b^2} - \frac{z^2}{c^2} = 1\) \((b \leq c)\) of the hyperboloid it follows that
\[\begin{aligned} 1 \leq \frac{r^2}{r'^2} &= 1 + \frac{y^2 + z^2}{x^2} = 1 + \frac{y^2 + z^2}{c^2} \cdot \frac{c^2}{x^2} \leq 1 + \left(\frac{y^2}{b^2} + \frac{z^2}{c^2}\right) \frac{c^2}{x^2} \\ &= 1 + \left(\frac{x^2}{a^2} - 1\right) \frac{c^2}{x^2} = 1 + \frac{c^2}{a^2} - \frac{c^2}{x^2} < 1 + \frac{c^2}{a^2}. \end{aligned}\]
\NFolio{21}{316}Since the quotient \(\frac{r}{r'}\) always stays between the fixed bounds 1 and \(\sqrt{1 + \frac{c^2}{a^2}}\), it follows that for every \(n\) the integrals \(\int \frac{dm}{r^n}\) and \(\int \frac{dm}{r'^n}\) must either both be finite or both infinite. But we have shown that the latter integral, which is taken over a homogeneous line, is finite whenever \(n > 1\). Since it makes no difference to finiteness which point outside the mass the integral is taken for, it follows that the integral \(\int \frac{dm}{r^n}\) taken over an elliptic hyperboloid covered homothetically is finite outside the mass if and only if \(n > 1\).

In much the same way, the same result can be proved for the hyperboloid of one sheet covered homothetically: one first shows that the projection of its mass onto the \(z\)-axis gives a homogeneous distribution on that axis.

It follows from all this that although the integral \(\int \frac{dm}{r}\) normally used to find the potential becomes infinite for hyperboloidal shells, the integral \(\int \frac{dm}{r^2}\) remains finite, so potential differences and forces of attraction still have a definite meaning.

This holds not only for all genuine surfaces of the second degree \(F_t\) in the family, but also, as is easy to show, in the limiting cases where \(t\) has one of the values \(-\alpha\), \(-\beta\), \(-\gamma\) and the mass covers a plane or part of a plane in a particular way. These arguments can also be extended to paraboloids and to cones and cylinders of the second degree. Although the investigation of paraboloids can of course proceed on exactly the same principles, in detail it calls for more complicated arguments. We must exclude the case of a surface of the second degree that splits into two planes, because in that case the integral \(\int \frac{dm}{r^2}\) is no longer finite.

Berlin-Wilmersdorf, December 7, 1905.

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{22}{1910}{\texorpdfstring{III A B 5a. Configurations of Projective Geometry}{III A B 5a. Configurations of Projective Geometry}}
\PaperTitle{III A B 5a. Configurations of Projective Geometry.}\SourceLine{Encyklopädie der mathematischen Wissenschaften III 1, 1, article III AB 5a, 481--516} \begin{center} \NFolio{22}{481}By\\ \textsc{Ernst Steinitz}\\ in Berlin. \end{center}

\section*{Contents.}

\STZtoc{1}{Definitions.} \STZtoc{2}{History. Reye's problem of configurations. Methods of investigation.} \STZtoc{3}{Schematic construction of configurations \(n_3\).} \STZtoc{4}{Geometric properties of configurations \(n_3\).} \STZtoc{5}{Plane configurations on curves of the third order.} \STZtoc{6}{Configurations of points and planes.} \STZtoc{7}{Combinatorial configurations.} \STZtoc{8}{The Reye configuration and some related configurations.} \STZtoc{9}{The group of the Reye configuration. Relations to elliptic geometry and to the 24-cell of \(R_4\).} \STZtoc{10}{The configuration of Hess.} \STZtoc{11}{The Kummer configuration.} \STZtoc{12}{The Klein configuration and group.} \STZtoc{13}{Configurations from finite groups of collineations: binary domain.} \STZtoc{14}{Configurations from finite groups of collineations: ternary domain.} \STZtoc{15}{Configurations from finite groups of collineations: quaternary domain.}

\textbf{1. Definitions.} Given a point \(P\) and a line \(g\) in the plane, projective geometry distinguishes only two cases as to the position of these elements: the special \emph{incident} position, in which \(P\) lies on \(g\), and the general \emph{nonincident one.} In the same sense, we may take the arrangement of a system of points and lines in the projective plane to be given once the incidences among these elements are given. Accordingly, two systems of elements have \emph{the same arrangement} if the points and lines of one can be put into one-to-one correspondence with the points and lines of the other so \NFolio{22}{482}that incident elements correspond to incident elements. This is always possible, for example, if one system can be carried into the other by a collineation; but a collineation is not needed for the arrangements to be the same. Similarly, the term “\emph{reciprocal}” means only that the points and lines of one system can be put into one-to-one correspondence with the lines and points of the other so that incident elements again correspond to incident elements.

An arrangement of points and lines in the plane is called a plane \emph{configuration} if every point is incident with the same number of lines and every line with the same number of points. We give the configuration the symbol \((p_\gamma, g_\pi)\) if it contains \(p\) points and \(g\) lines, with \(\gamma\) lines through every point and \(\pi\) points on every line\Fn{1}{J. de Vries, Acta math. 12 (1888), p. 63.}. We have \(p \cdot \gamma = g \cdot \pi\). In the case \(p = g = n\), \(\pi = \gamma = \varkappa\), the simpler sign \(n_\varkappa\) is customary\Fn{2}{Th. Reye, Acta math. 1 (1882), p. 94.}. Similarly, a spatial configuration \((A_b^{\mathfrak{c}}, B_a^{\gamma}, C_{\mathfrak{a}}^{\beta})\) is an arrangement of \(A\) points, \(B\) lines, and \(C\) planes in projective \(R_3\), in which each point is incident with \(b\) lines and \(\mathfrak{c}\) planes, each line with \(a\) points and \(\gamma\) planes, and each plane with \(\mathfrak{a}\) points and \(\beta\) lines\Fn{3}{J. de Vries, Wiener Ber. 100 (1891), p. 822.}. Not all three kinds of elements are always taken into account, however.

Several extensions of the concept of configuration suggest themselves: first, we can extend the investigation to spaces of higher dimension; we can also introduce other kinds of elements in place of points, lines, and planes, and another special relation of position in place of incidence. In the plane, for example, we can consider configurations of lines and conics in which each line touches the same number of conics and each conic touches the same number of lines. Unless otherwise stated, however, we shall use the term configuration in the sense first given.

The points, lines, and planes of a configuration are called its \emph{elements.} Alongside these, the \emph{diagonals, diagonal planes, and diagonal points} also play a part in the investigation: these are the lines, planes, and points that are not themselves configuration elements but arise directly by joining or intersecting such elements.

\NFolio{22}{483}The permutations of the configuration elements that carry points into points, lines into lines, planes into planes, and incident elements into incident elements form \emph{the group of the configuration}\Fn{4}{A. Schoenflies, Math. Ann. 31 (1888), p. 43.}. If the configuration is reciprocal to itself, this group can be extended to a group of twice the order by including the \emph{reciprocal relations}. If we consider the permutations of points, lines, or planes separately, we may speak of two or three groups, though in all cases that arise these groups are holohedrically isomorphic. Elements that are carried into one another by the permutations are called \emph{equivalent.} If all elements of one kind, say all points, are equivalent, so that their group is transitive, it by no means follows that the other groups are transitive too\Fn{5}{Plane configurations in which all points are equivalent but the lines are of different kinds were probably first noticed by J. de Vries; Acta math. 12 (1888), p. 75.}. If all the groups are transitive, the configuration is called \emph{regular}\Fn{6}{A. Schoenflies loc. cit.\textsuperscript{4}).}.

The symbol \((p_\gamma, g_\pi)\) or \((A_b^{\mathfrak{c}}, B_a^{\gamma}, C_{\mathfrak{a}}^{\beta})\) will in general not suffice to characterize a particular configuration. For configurations with only two kinds of elements, such as plane configurations, the following notation is generally used. We introduce signs for the elements of one kind and arrange them in columns. Each column represents an element of the other kind by containing the signs of the elements incident with it. For example, the schema
\[\begin{array}{cccccccccccccccc} 1 & 2 & 3 & 4 & 1 & 2 & 3 & 4 & 1 & 2 & 3 & 4 & 1 & 2 & 3 & 4 \\ 5 & 6 & 7 & 8 & 6 & 5 & 8 & 7 & 7 & 8 & 5 & 6 & 8 & 7 & 6 & 5 \\ 9 & 9 & 9 & 9 & 10 & 10 & 10 & 10 & 11 & 11 & 11 & 11 & 12 & 12 & 12 & 12 \end{array}\]
can denote a plane \((12_4, 16_3)\) or \((16_3, 12_4)\), depending on whether the numerals stand for points or lines. Clearly, in the schema of a plane configuration all columns must contain the same number of distinct signs, each sign must occur in the same number of columns, and no two columns may have more than one sign in common. The name configuration, or better \emph{schematic configuration,} is often used for any schema satisfying these conditions, whether or not it is geometrically realizable.

\NFolio{22}{484}\textbf{2. History. Reye's problem of configurations. Methods of investigation.} Apart from trivial cases, two plane configurations have long been familiar: 1) the Desargues configuration \(10_3\), consisting of two perspective triangles, the three points of intersection of corresponding sides, the three joining lines of corresponding vertices, and the center and axis of perspectivity; 2) the Pascal configuration \(9_3\), consisting of a Pascal hexagon whose vertices lie alternately on two lines, those two lines, the three points of intersection of opposite sides of the hexagon, and the Pascal line joining the three points of intersection. --- J. V. Poncelet noticed that the centers of similitude of 4 spheres, together with the lines on which they lie in threes and the planes on which they lie in sixes, form a configuration \((12_4^6, 16_3^3, 12_6^4)\)\Fn{7}{Traité des propriétés projectives des figures, Paris (1822), p. 409.}. J. Steiner\Fn{8}{J. f. Math. 53 (1857), p. 135 \(=\) Werke 2, p. 651.} showed that the 27 lines of a general surface of the third order, their points of intersection, and the planes that contain 3 of the lines form a configuration \((135_2^9, 27_{10}^5\ 45_{27}^3)\Sic{22-1}\), and that we get from it a configuration \((135_{16}^9, 720_3^2, 45_{27}^{32})\) if we replace the 27 lines by the diagonals in which the 45 planes of the first configuration intersect. But A. Cayley\Fn{9}{J. f. Math. 31 (1846), p. 213 \(=\) Coll. math. Papers 1, p. 317.} had already recognized an extensive class of configurations in 1845. His paper attracted little attention, however, and when Th. Reye drew mathematicians' attention to those remarkable arrangements\Fn{10}{First in his \emph{Geometrie der Lage} I, 2nd ed. (1876), p. 4. At first the term \emph{configuration} covers only those spatial (plane) figures in which the number of points equals the number of planes (lines).}, for which he introduced the name configuration, the Cayley configurations (No. \textbf{7}) were rediscovered by \emph{S. Kantor, H. Schubert, G. Veronese}, and others. Reye proposes a systematic study of configurations. His \emph{problem of configurations} calls first of all for finding all the configurations belonging to the different symbols \((p_\gamma, g_\pi)\) or \((A_b^{\mathfrak{c}}, B_a^{\gamma}, C_{\mathfrak{a}}^{\beta})\). To look more closely at this task in a particular case, we restrict ourselves to plane configurations. The most immediate way to find all the configurations belonging to a given symbol \((p_\gamma, g_\pi)\) is to list all possible schematic configurations first and then see whether they can be realized geometrically. For this second part of the task, we must first settle \NFolio{22}{485}what is meant by geometric existence for configurations. The most natural requirement would seem to be that the geometric configuration contain \(p\) \emph{distinct} points and \(g\) \emph{distinct} lines, and that \emph{only} the incidences prescribed by the schema occur among them. The conditions imposed on schematic configurations take account of these requirements only in part. In the construction, 4 points, no 3 of which lie on a line under the conditions of the configuration, may be chosen arbitrarily (if the configuration is to exist geometrically at all). If we bear this in mind and also that the prescribed incidences impose \(p\gamma = g\pi\) conditions according to which the remaining \(p + g - 4\) elements must be chosen, we see that in the case \(2(p + g) - p\gamma - 8 < 0\) the configuration cannot be realized geometrically unless there are enough dependencies among the conditions of incidence. Examining configurations with a small number of elements lends support to the conjecture that such dependencies occur in only a minority of cases. It seems likely that of all schematic configurations \((p_\gamma, g_\pi)\) for which \(2(p + g) - p\gamma - 8 < 0\), only a vanishingly small fraction can be constructed geometrically. On any large scale, then, the approach that starts from the schema seems useful only for those classes of configurations whose indices satisfy the inequality \(2(\pi + \gamma) - \pi\gamma > 0\). Much the same holds for spatial configurations.

The literature on configurations has developed accordingly. Most papers start from particular configurations that some geometric investigation or other has brought to light. They study the circumstances that bring the configurations about, and generalizing from there often leads to a whole class of related configurations. These are almost exclusively regular configurations. There are many ways to derive one configuration from another\Fn{11}{Special methods of this kind were developed by K. Zindler; Wiener Ber. 105 (1896), p. 311.}; we can touch on them only briefly here. Omitting configuration elements often leads to further configurations. This takes only combinatorial reasoning, since the schema of the configuration already shows the configurations it contains. In this respect \NFolio{22}{486}it is particularly J. de Vries who has studied the Cayley configurations\Fn{12}{Math. Ann. 34 (1889), p. 227; 35 (1890), p. 401.}. Note, however, that even if the original configuration has been constructed in full generality, so that varying the elements chosen arbitrarily in the construction gives every configuration of the same kind, the derived configuration need not be general. As for deriving more complicated configurations from simpler ones by adding elements, we shall only mention that for plane configurations the connection with curves of the third order is particularly important, and for spatial configurations the connection with finite groups of collineations and correlations. Finally, by projection and section, more complicated configurations in spaces of lower dimension can be derived from simpler configurations in spaces of higher dimension. Beside all these investigations, those concerned with deriving schematically all the configurations belonging to a given symbol take up little space. In the plane they deal almost exclusively with the configurations \(n_3\). In view of what was said above, configurations with the indices \(\gamma = 3\), \(\pi = 4\) or 5; \(\gamma = 4\) or 5, \(\pi = 3\) would also admit a similar treatment.

\textbf{3. Schematic construction of plane configurations \(n_3\)} Each point of a configuration \(n_3\) is joined to 6 other points by configuration lines, so \(n\) cannot be \(< 7\). For \(n = 7\) we get \emph{one} schematic configuration, and likewise for \(n = 8\). S. Kantor, who was the first to undertake a systematic search for all the configurations \(n_3\) belonging to a given \(n\), went on to show that there are 3 configurations \(9_3\) and 10 configurations \(10_3\)\Fn{13}{Wien. Ber. 84, 2 (1881), p. 915, 1291.}. His proof was completed by H. Schroeter\Fn{14}{Göttinger Nachr. (1889), p. 193.}. The cases \(n = 11\) and \(n = 12\) were also settled; they yield 31 and 228 configurations, respectively\Fn{15}{The case \(n = 11\) was settled by V. Martinetti as a sequel to the investigations described in the text: Ann. di mat. (2) 15 (1887), p. 1. R. Daublebsky v. Sterneck listed the configurations \(12_3\): Monatsh. Math. 6 (1895), p. 223.}. Whereas for \(n \leq 10\) every configuration \(n_3\) is reciprocal to itself, this is no longer true of the configurations \(11_3\). V. Martinetti gave a general method for deriving configurations \(n_3\) from configurations \((n - 1)_3\): take two lines \(ABC\) \NFolio{22}{487}and \(A_1B_1C_1\) of a configuration \((n - 1)_3\) with no point in common. The point \(A\) cannot be joined to all three of \(A_1\), \(B_1\), and \(C_1\) by configuration lines. If \(A\) is not joined to \(A_1\), replace the columns \(ABC\) and \(A_1B_1C_1\) in the schema by \(A_2BC\), \(A_2B_1C_1\), and \(AA_1A_2\), where \(A_2\) denotes a new point. We then have the schema of a configuration \(n_3\). Martinetti calls a configuration \(n_3\) \emph{reducible} or \emph{irreducible} according as it can or cannot be derived by this process from some configuration \((n - 1)_3\). He then succeeds in listing all the irreducible configurations \(n_3\). There are two classes of irreducible configurations \(n_3\), the first containing one configuration for each \(n\), the second one for each \(n = 10m\). The configurations of the first class are characterized by the schema
\[\begin{array}{ccccccccc} 1 & 2 & 3 & 4 & \ldots & n - 3 & n - 2 & n - 1 & n \\ 2 & 3 & 4 & 5 & \ldots & n - 2 & n - 1 & n & 1 \\ 4 & 5 & 6 & 7 & \ldots & n & 1 & 2 & 3 \end{array}\]
as \emph{\(n\)-gons regularly inscribed in and circumscribed about themselves}. Those of the second are formed from \(2m\) triangles \(D_1, D_2, \ldots D_{2m}\), whose vertices are matched in a specified way and each of which is perspective to the next, the last being perspective to the first. Besides the triangles themselves, the configuration contains the joining lines of corresponding points and the centers of perspectivity for the pairs \(D_1D_2; D_3D_4; \ldots; D_{2m-1}D_{2m}\), and the points of intersection of corresponding sides and the axes of perspectivity for the pairs \(D_2D_3; D_4D_5; \ldots; D_{2m}D_1\). For \(n = 10\) we have the Desargues figure. There are only 3 other irreducible configurations: the Pascal configuration \(9_3\) and two of the configurations \(10_3\). With the procedure given by Martinetti, we will of course in general get one and the same configuration several times. Among the ways of making it easier to decide whether configurations are identical, one should single out the \emph{residual figures} introduced by Kantor\Fn{16}{loc. cit.\textsuperscript{13}) p. 1298.}. By the residual figure of a configuration point \(P\), Kantor means all the configuration points not joined to \(P\), together with the configuration lines joining those points. There are 2 different residual figures for \(n = 9\), 3 for \(n = 10\), 6 for \(n = 11\), and 18 for \(n = 12\). All the residual figures belonging to the points of a configuration make up its \emph{residual system}. Of course, two configurations can be identical only if their residual systems are the same. Martinetti shows, however, that even for the configurations \(11_3\) the residual \NFolio{22}{488}figures do not suffice: different configurations occur with the same residual system\Fn{17}{Ann. di mat. (2) 15 (1887), p. 26.}.

A system of simple polygons with \(n\) vertices in all, inscribed in and thus also circumscribed about itself in the most general sense, so that each side of any polygon contains, besides its own vertices, a vertex of the same or another polygon in the system, gives a configuration \(n_3\). Conversely, every configuration \(n_3\) can be viewed (in many ways) as such a system of polygons\Fn{18}{V. Martinetti loc. cit.\textsuperscript{17}) p. 2. Proof in E. Steinitz, Diss. Breslau (1894), p. 7.}. This rests on the fact that the elements in each column of the schema can be arranged so that every horizontal row contains all the elements. Kantor showed that for \(n < 10\) every configuration \(n_3\) can be represented by a single polygon (traversed in a single closed chain). This theorem still holds for \(n = 11\), but, contrary to a statement by Kantor, it does not hold for all configurations \(n_3\). Rather, however large the number \(k\) is taken, one can always give configurations \(n_3\) that cannot be resolved into fewer than \(k\) polygons\Fn{19}{E. Steinitz, Monatsh. Math. Phys. 8 (1897), p. 293.}.

A. Schoenflies undertook to list the regular configurations \(n_3\)\Fn{20}{Math. Ann. 31 (1888), p. 43.}. He classifies them by the number \(\alpha\) of configuration triangles that have a given configuration point as a vertex. The investigation first yields the class of irreducible configurations described above of which there is one for each \(n\); the corresponding values of \(\alpha\) are 12 for \(n = 7\), 9 for \(n = 8\), 8 for \(n = 9\), and 6 for \(n \geq 10\). These are all the regular configurations in which the 3 points of a configuration line are joined by configuration lines to one and the same fourth configuration point. Besides those mentioned, there are only 2 regular configurations for which \(\alpha = 6\): the Desargues and the Pascal; for all the others, \(\alpha \leq 4\). Thus the case \(\alpha = 5\) does not occur, but \(\alpha\) can take each of the values 4, 3, 2, 1, 0\Fn{21}{Schoenflies's statement that the case \(\alpha = 1\) does not occur is mistaken; see E. Steinitz, Arch. f. Math. u. Phys. (3) 16 (1910), No. 28, p. 311.}. Settling the cases \(\alpha = 4\) and \(\alpha = 3\) leads to cycles of polygons regularly inscribed in and circumscribed about one another. All configurations of this sort \NFolio{22}{489}and their permutation groups are then listed. Apart from configurations that can be viewed as a single polygon regularly inscribed in and circumscribed about itself, we have to distinguish two classes with the following properties in common. Let \(P_0, P_1, \ldots P_q\) be the polygons (\((p + 1)\)-gons) and \(E_{i0}, E_{i1}, \ldots E_{ip}\) the (ordered) vertices of \(P_i\). Then in general the side \(E_{ik}E_{i,k+1}\) of \(P_i\) contains the vertex \(E_{i+1,k \cdot l}\), where the second index of \(E\), which gives the number of the vertex within the polygon, is taken modulo \(p + 1\), and \(l\) is a number fixed, like \(p\) and \(q\), independently of \(i\) and \(k\), and must be relatively prime to \(p + 1\). This holds for \(i = 0, 1, \ldots q - 1\). Now, for the polygons of the first class, the side \(E_{q,k}E_{q,k+1}\) of \(P_q\) contains the vertex \(E_{0,r+kl}\), and the relations \(r(l - 1) \equiv 0\), \(l^{q+1} \equiv 1 \pmod{p + 1}\) hold. For the second class the side \(E_{q,k}E_{q,k+1}\) contains the point \(E_{0,r-kl}\), and the relations \((r - 1)(l - 1) \equiv 1\), \(l^{q+1} \equiv -1 \pmod{p + 1}\) hold; it is easy to see why these are necessary. A configuration can sometimes be viewed as belonging to either class. These configurations do not exhaust the regular configurations \(n_3\).

One further point: if all points of a configuration \(n_3\) are equivalent and \(n\) is not divisible by 3, the configuration is regular. For \(n = 3m\), on the other hand, there can be 2 or 3 different kinds of lines. Even among regular configurations \(n_3\) there are some that are not reciprocal to themselves.\Fn{22}{E. Steinitz loc. cit.\textsuperscript{21}) No. 24--27, p. 308--310.}

\textbf{4. Geometric properties of configurations \(n_3\).} The configuration \(7_3\) cannot be realized geometrically. The configuration \(8_3\) can be viewed as a system of two quadrangles inscribed in and circumscribed about one another. Möbius already showed that such a system cannot be entirely real\Fn{23}{J. f. Math. 3 (1828), p. 276 = Werke 1, p. 437.}, but there is an imaginary configuration that fits the schema. Its 4 diagonals meet in a point. Adding this point and the diagonals to the configuration \(8_3\) gives the configuration \((9_4, 12_3)\)\Fn{24}{S. Kantor, loc. cit.\textsuperscript{13}). --- H. A. Schwarz, who treats the third (irregular) configuration \(9_3\) in detail, constructs a special form of it that is carried into itself by rotation through \(120^0\), Berliner Ber. 1910.} (see No. \textbf{5}). All 3 configurations \(9_3\) exist over the reals\textsuperscript{24}). Of the 10 configurations \(10_3\), only 9 exist geometrically\Fn{25}{H. Schroeter, Göttinger Nachr. (1889), p. 193.}, whereas \NFolio{22}{490}the configurations \(11_3\) can again all be constructed geometrically, and over the reals at that. Apparently this holds for all configurations \(n_3\), \(n > 10\); but the question has not yet been settled. As for the construction itself, Martinetti had already concluded, from the fact that configurations \(n_3\) can be resolved into systems of polygons, that it can always be reduced to finding the double elements of incident projective point-rows, and can therefore be carried out with compass and straightedge\Fn{26}{loc. cit.\textsuperscript{17}).}. Many configurations \(n_3\), though, can also be constructed linearly. This is so for the 3 configurations \(9_3\) and, more generally, for all those that can be viewed as cycles of triangles each circumscribed about the next, as well as for the irreducible configurations of the second class, some configurations \(10_3\), \(11_3\), and so on. Even when a general linear construction is not possible, special configurations of the prescribed kind can in many cases still be constructed linearly. Such constructions, based on known properties of curves of the third order, were first given by Schroeter for the irreducible configurations of the first class and then for the configurations \(10_3\)\Fn{27}{loc. cit.\textsuperscript{25}) and Göttinger Nachr. (1888), p. 237.}. Schroeter's method can be extended so that it applies to most configurations \(n_3\)\Fn{28}{E. Steinitz, Diss. Breslau (1894).}.

\textbf{5. Plane configurations on curves of the third order.} Many configurations \((p_\gamma, g_\pi)\) can be inscribed in a \(C_3\). Thus among the \(n\)-gons that are both inscribed in and circumscribed about a \(C_3\) (III C 5, p. 502, G. Kohn), there are many whose vertices form the points of a configuration \(n_3\). A. Schoenflies found that most of the regular configurations \(n_3\) he listed occur on a \(C_3\)\Fn{29}{Gött. Nachr. (1889), p. 334. See also the literature cited in III C 5 (G. Kohn), notes 178, 179.}. Particularly notable are the configurations through whose points a \(C_3\) must pass. Of course, only the case where the number of configuration points is \(> 9\) comes into consideration here. Among configurations with 9 points, however, those through whose points a pencil of \(C_3\) curves passes are also of interest here. These are the configurations \((9_4, 12_3)\)\Fn{30}{See III C 5, No. \textbf{16} ff.} and the Pascal configuration \(9_3\). All configurations \((9_4, 12_3)\) are related to one another by collineations. The four lines \NFolio{22}{491}through a point form an equianharmonic throw. The curves \(C_3\) that pass through the points of a configuration \((9_4, 12_3)\) have their points of inflection there. The configuration cannot be entirely real. It has 12 diagonal points, which together with the 12 configuration lines form 4 triangles \(D\). Any 2 of these triangles are perspective in six ways; the centers and axes of these perspectivities are the vertices and sides of the other two triangles. The figure formed by these 4 triangles is correlative to itself: just as their sides and their points of intersection form a configuration \((9_4, 12_3)\), so their vertices lie 4 at a time on 9 lines and together with them form a configuration \((12_3, 9_4)\)\Fn{31}{For the group of collineations \(G_{216}\) belonging to the configuration, see No. \textbf{14} and Enc. I B 3f. No. \textbf{5} (O. Hölder); III C 5, No. \textbf{18}, (Kohn).}.

The points of the Pascal configuration can be denoted by \(A_i, B_i, C_i (i = 0, 1, 2)\) so that three points \(A_iB_kC_l\) lie on a line if \(i + k + l\) is divisible by 3. The points and diagonals of the configuration form 3 triangles \(A, B, C\) (\(A\) with vertices \(A_0, A_1, A_2\), and so on), any two of which are perspective in three ways. The centers of perspectivity are the vertices of the third\Fn{32}{H. Schroeter, Math. Ann. 2 (1870), p. 555.}. Since the configuration is reciprocal to itself, the corresponding statement holds for the configuration lines. Of the second regular configuration \(9_3\), S. Kantor notes that its points and diagonals form a nonagon that is also circumscribed about the \(C_3\) determined by the points\Fn{33}{S. Kantor loc. cit.\textsuperscript{13}) p. 931.}.

Among the plane configurations \((12_4, 16_3)\) there are two whose points split into sets of four, no two in a set being joined. J. de Vries denotes them by \((12_4, 16_3)A\) and \((12_4, 16_3)B\)\Fn{34}{J. de Vries, Acta math. 12 (1888), p. 63; H. Schroeter, J. f. Math. 108 (1891), p. 269.}. \((12_4, 16_3)A\) is the Hesse configuration (No. \textbf{8}). Its points lie on a \(C_3\) with two components. The points of each set of four have the same tangential point, and the 3 tangential points lie on a line \(g\). Hesse already noticed the converse: the points of contact of the three sets of four tangents belonging to 3 collinear points of a \(C_3\) form a configuration \((12_4, 16_3)\)\Fn{35}{J. f. Math. 36 (1848), p. 153 = Ges. Abh. p. 164.}.

The configuration \((12_4, 16_3)B\) belongs to a series of configurations that arises from considering \emph{cyclically perspective polygons}. Two \(n\)-gons \(A\) and \(B\) are called \NFolio{22}{492}perspective here provided only that, for some matching of their vertices, the joining lines of corresponding vertices pass through a point. If \(A\) and \(B\) are perspective in several ways, then, with the vertices of \(A\) held fixed, the different perspective matchings are obtained from one another by permuting the vertices of \(B\). If the polygons are perspective in \(n\) ways and the different perspectivities are obtained by applying the same cyclic permutation, then \(A\) and \(B\) are called cyclically perspective. The centers of perspectivity form a third \(n\)-gon \(C\). The vertices of the 3 polygons can be denoted by \(A_i, B_i, C_i (i = 0, \ldots n - 1)\) so that \(A_iB_kC_l\) lie on a line whenever \(i + k + l \equiv 0 \;\mathrm{mod}\;n\). This gives a configuration \((3n_n, (n^2)_3)\) whose diagonals form the sides of the (complete) \(n\)-gons \(A, B, C\), and we see that all three play the same part. Such configurations exist over the reals for every value of \(n\), and their points always lie on a \(C_3\). Conversely, on every general real \(C_3\) (and likewise on every one that splits into a conic and a line not meeting it, and on the rational \(C_3\) with an isolated double point), there are \(\infty^2\) real configurations of the kind discussed here\Fn{36}{E. Steinitz, Arch. f. Math. u. Phys. (3) 16 (1910), p. 297, 304--306.}. For \(n = 3\) we have the Pascal configuration, for \(n = 4\) the configuration \((12_4, 16_3)B\)\Fn{37}{The connection of the configuration \((12_4, 16_3)B\) with the \(C_3\) first appears in J. de Vries, Acta math. 12 (1889), p. 68. Further literature on this configuration: H. Schroeter, J. f. Math. 108 (1891), p. 297 ff.}.

\textbf{6. Configurations of points and planes.} The configurations chiefly studied here are those in which no two points (planes) have more than two planes (points) in common. In what follows we assume this unless otherwise stated. If there are equally many points and planes, we again use the simpler symbol \(n_k\). The smallest value of \(k\) of interest is 4, and then \(n \geq 7\) must hold. The schematic treatment of the problem yields a configuration \(7_4\), but it cannot be realized geometrically\Fn{38}{Martinetti, Gi. di mat. 34 (1896), p. 192.}. One of the configurations \(8_4\) has long been known. In 1828 Möbius found that two tetrahedra can be both inscribed in and circumscribed about one another\Fn{39}{J. f. Math. 3 (1828), p. 273 = Werke 1, p. 437.}. They then form a configuration \(8_4\). If, keeping the order, we denote the vertices of one tetrahedron by \(A_0, B_0, C_0, D_0\) and the vertices of the other lying on the opposite faces by \(A_1, B_1, C_1, D_1\), then on the faces of the second tetrahedron opposite \(A_1, B_1, C_1, D_1\) we shall find the vertices of the first either \NFolio{22}{493}in their original order or permuted. Möbius treats only the first case, and points out that \emph{one} condition of incidence follows from the others. Four points \(A_iB_jC_kD_l\) lie in a plane if \(i + j + k + l\) is odd; otherwise they form a tetrahedron inscribed in and circumscribed about the tetrahedron of the four remaining points. The four pairs of tetrahedra thus contained in the configuration correspond to four null systems; each null system interchanges the two tetrahedra of its pair. The four null systems are commuting operations (they are in involution) and generate a group of 8 collineations and 8 correlations, just enough to carry all the elements of the \(8_4\) into one another. --- Among the constructions of the \(8_4\), a particularly transparent one starts from two sets of four lines \(a_i\), \(b_i\) \((i = 1, \ldots 4)\) of a surface of the second order. These lines, together with their points of intersection \(A_{ik} = (a_i, b_k)\) and their joining planes \(\alpha_{ik}\), form a configuration \((16_2^7, 8_4^4, 16_7^2)\) containing 18 Möbius configurations (for example, \(A_{ik}\), \(A_{lm}\), \(\alpha_{ik}\), \(\alpha_{lm}\); \(i, k = 1, 2\); \(l, m = 3, 4\)). Conversely, each Möbius \(8_4\) occurs in 3 configurations \((16_2^7, 8_4^4, 16_7^2)\). This also shows that two Möbius tetrahedra are in threefold hyperbolic position and that the \(8_4\) can be split in three ways into two tetrahedra in fourfold hyperbolic position (for example, \(A_0B_0A_1B_1\), \(C_0D_0C_1D_1\))\Fn{40}{\emph{G. Galucci\Sic{22-2}}, Napoli Rend. fasc. \(3^0\) (1906), p. 29 f.}.

Not long after Möbius's paper appeared, Steiner suggested discussing all cases of inscribed and circumscribed tetrahedra\Fn{41}{Systematische Entw. Art. 58. Berlin 1832 \(=\) Werke 1, p. 405 \(=\) Ostwalds Klassiker 83, p. 91.}. The problem was solved by P. Muth\Fn{42}{Zeitsch Math. Phys. 37 (1892), p. 117.} and G. Bauer\Fn{43}{München. Ber. 27 (1897), p. 359.}. The four different kinds of permutations (i.e., nonconjugate permutations) of four elements \(A_0\), \(B_0\), \(C_0\), \(D_0\) (apart from the identity) give 4 possibilities. All of these can also be realized geometrically, but without the dependency among the conditions of incidence that occurs in the Möbius case. We thus have 5 different configurations \(8_4\), each reciprocal to itself.

V. Martinetti gave a schematic derivation of all the configurations \(8_4\)\Fn{44}{Gi. di mat. 35 (1897), p. 81.}. It turned out, however, that there are only the 5 configurations already mentioned, as long as we retain the condition that two \NFolio{22}{494}configuration elements of one kind are never to have more than two of the other kind in common. If we allow three (but no more) elements in common, 10 further configurations occur, again all geometrically realizable over the reals. Martinetti investigated the configurations \(9_4\) in the same way and found 26 such configurations in the first case and 250 in the second\Fn{45}{Atti R. Acc. Pel. 15 (1901), p. 351.}.

Further investigations by Martinetti concern the case of three tetrahedra, any two of which are inscribed in and circumscribed about one another. Only proper tetrahedra with no common elements are considered, so the figure is a configuration \(12_5\). Of the 37 cases that can be listed schematically, only 28 exist geometrically, and these give only 23 different configurations \(12_5\) altogether\Fn{46}{Atti R. Acc. Pel. 18 (1903), p. 136.}.

The number \(n\) of points and planes of an \(n_k\) cannot be \(< 1 + \frac{k(k-1)}{2}\), and if this minimum is attained, every pair of points must be incident with a pair of planes and every pair of planes with a pair of points. Examining these cases gives a \(4_3\), namely the tetrahedron, and, as already mentioned, a schematic but not a geometric \(7_4\). The case \(11_5\) gives the same result\Fn{47}{Martinetti, Gi. di mat. 34 (1896), p. 193.}. The next case, \(16_6\), is different. Here we have the Kummer configuration (No. \textbf{11}). E. Ciani\Fn{48}{Gi. di mat. 34 (1896), p. 177 and 37 (1899), p. 62. Only Ciani's second proof is complete.} and V. Martinetti\Fn{49}{Gi. di mat. 35 (1897), p. 235.} showed that there is no other configuration \(16_6\).

\textbf{7. Combinatorial configurations.} Taken in pairs, \(s\) points \(1, 2, \ldots\) in general position in projective \(R_n (s > n)\) determine \(\binom{s}{2}\) lines \((R_1)\), taken in threes they determine \(\binom{s}{3}\) planes \((R_2)\), and so on. From this figure, which generalizes the complete plane \(s\)-gon, more complicated configurations can be formed by taking a section with an \(R_r (r \leq n)\) that passes through none of the \(s\) points\Fn{50}{These configurations were first treated by Cayley, J. f. Math. 31 (1846), p. 213 \(=\) Papers 1, p. 317; S. Kantor, Wien. Ber. 80 (1879), p. 715; then by G. Veronese, Math. Ann. 19 (1882), p. 161 ff.; H. Schubert, Hamburg. Mitt. Nr. 4 (1884), p. 82; Fr. Meyer, Württ. Korresp. 1884, Heft 7, 8; J. de Vries, Amst. Versl. en Meded. (3) 6 (1889), p. 8. In connection with the polyhedral configurations, this paper treats the figure of the 60 Pascal lines, 60 Kirkman points, 20 Steiner points, and 20 Cayley lines, which together form a configuration \(80_4\). J. de Vries, Amst. Versl. en Meded. (3) 6, p. 45 (1889), Math. Ann. 34, p. 227 and 35, p. 401 (1889); among others.}. The \NFolio{22}{495}group of such a configuration is holohedrically isomorphic to the symmetric group on \(s\) elements.

For \(r = 2\) we get a plane configuration \(\left(\binom{s}{n-1}_{s-n+1}, \binom{s}{n}_n\right)\). Each point (line) arises by intersecting the plane with an \(R_{n-2}(R_{n-1})\) and is conveniently denoted by the combination of the \(n - 1\) (or \(n\)) elements that determine the \(R_{n-2}(R_{n-1})\). This notation makes the structure of the configuration clear. A point is incident with a line if the combination denoting the point is contained in the one denoting the line. The configuration is completely determined by the two numbers \(n\) and \(s\) or by the two indices \(\gamma = s - n + 1\), \(\pi = n\), so the class has one configuration for each pair of indices \(\pi\), \(\gamma\). \(\pi = 3\), \(\gamma = 3\) gives the Desargues configuration. Interchanging the two indices carries the configuration into its reciprocal. Every configuration contains all the configurations of this class with a smaller pair of indices, but many others as well. These configurations are also easy to construct linearly, without starting from \(R_n\) and without using auxiliary points or lines. One point, the lines through it, and the further \(\gamma(\pi - 1)\) points on those lines may be chosen arbitrarily; the configuration is then determined.

The configurations in which \(\pi\) or \(\gamma\) equals 3 can be derived from \(s\) circles in the plane. In the first case the configuration consists of the external centers of similitude of every pair of circles and, for every triple, the axis of similitude that contains its external centers\Fn{51}{J. de Vries, Math. Ann. 34 (1889), p. 227.}; in the second, it consists of the radical axes of every pair of circles and the radical centers of every triple. G. Jung shows that \(m\) cyclically ordered forces in equilibrium in a plane and \(n\) associated funicular polygons determine a configuration \(\left(\binom{m+n}{3}_3, \binom{m+n}{2}_{m+n-2}\right)\) of the kind discussed here, in which the lines of force and the funicular polygons occur and the other elements also have a simple mechanical meaning\Fn{52}{Ann. di mat. (2) 12 (1884), p. 169. Cf. Art. IV, 5, Graphische Statik, (G. Henneberg).}. Jung calls these configurations \emph{polyhedral}, a name that J. de Vries and others extend to the whole class of configurations discussed here.

\NFolio{22}{496}The polyhedral (Cayley) configurations can be generalized further. Let \(s\) points \(P_1\), \(P_2\), \(\ldots\) \(P_s (s > 3)\) in general position be given in \(R_3\). On each line \(P_1P_i\) choose a point \(1i = i1\). Let the joining line of \(1i\) and \(1k\) be called \(1ik\) and meet the line \(P_iP_k\) at \(ik\). Any 3 points \(ik\), \(il\), \(kl\) lie on a line \(ikl\), and any 4 lines \(ikl\), \(ikm\), \(ilm\), \(klm\) form a complete quadrilateral in a plane \(iklm\). Now let \(\nu\) be any natural number. Then for each set of four points \(P_iP_kP_lP_m\) there are \(\nu^3\) collineations \(\varkappa\) that fix these points and satisfy the condition \(\varkappa^\nu = 1\). As soon as \(\nu > 2\), though, they are no longer all real. These collineations carry each of the points \(ik\), \(il\), \(im\), \(kl\), \(km\), \(lm\) into \(\nu\) points, each of the lines \(ikl\), \(ikm\), \(ilm\), \(klm\) into \(\nu^2\) lines, and the plane \(iklm\) into \(\nu^3\) planes. If we do this for every set of four, the elements formed from the points \(ik\), lines \(ikl\), and planes \(iklm\) make up a certain configuration. We can proceed in the same way in \(R_n\) and then take a section of the resulting figure with an \(R_r (r \leq n)\). If \(\nu = 1\), we get the polyhedral configurations; but the case \(\nu = 2\) also yields real configurations that can be constructed linearly.

The simplest configurations of this kind can again be formed in the plane by starting with \(s\) circles \(1, 2, \ldots s\), but now taking \emph{all} the centers and axes of similitude into account. They form a configuration \(\left(2\binom{s}{2}_{2(s-2)}, 4\binom{s}{3}_3\right)\), which J. de Vries denotes by \(\sigma_s\)\Fn{53}{J. de Vries, Arch. Néerl. 25 (1892), p. 33.}. \(\sigma_4\) is the Hesse configuration (No. \textbf{5} and \textbf{8}). To make the arrangement clear, give each circle two signs \(i\) and \(\bar{i}\) (or \(+i\) and \(-i\)), which can also be interpreted geometrically as the two orientations according to the sense of traversal, and denote the external center of similitude by \(ik = \bar{i}\bar{k}\) and the internal one by \(i\bar{k} = \bar{i}k\). Two oriented circles then determine a center of similitude, three an axis of similitude. If we proceed in the same way with spheres in \(R_3\), there is the further fact that any 4 oriented spheres determine a plane in which their centers and axes of similitude form a complete quadrilateral. This gives a configuration \(\left(2\binom{s}{2}_{2(s-2)}^{4\binom{s-2}{2}}, 4\binom{s}{3}_3^{2(s-3)}, 8\binom{s}{4}_6^4\right)\). It contains further quadrilaterals, formed by all the centers and axes of similitude of any three unoriented \NFolio{22}{497}spheres. If we add the planes of these quadrilaterals, we have a configuration \(\sum_s\) with the symbol
\[\left(2\binom{s}{2}_{2(s-2)}^{s-2+4\binom{s-2}{2}},\ 4\binom{s}{3}_{3}^{1+2(s-3)},\ \left(\binom{s}{3}+8\binom{s}{4}\right)_{6}^{4}\right).\]
For \(s>4\), this configuration, unlike all the others discussed in this section, is no longer regular: all its points and all its lines are equivalent, but its planes are not. The configuration \(\sum_4\), however, is the regular Reye configuration (No. \textbf{8}).

Other kinds of combinatorial configurations were given by J. A. Barrau\Fn{54}{Haarlem, Arch. Musée Teyler (2) 11, 3 (1908), p. 1.}.

\textbf{8. The Reye configuration and some related configurations.} The Reye configuration, which has the symbol \((12_4^6, 16_3^3, 12_6^4)\), was already noticed by Poncelet when he considered the centers of similitude of 4 spheres. The foundational investigations were made by C. Stephanos\Fn{55}{Bull. sc. math. astr. (2) 3 (1879), p. 424.}, G. Veronese\Fn{56}{Memorie Acc. R. Lincei (3) 9 (1881), p. 307.}, and Th. Reye\Fn{57}{Acta math. 1 (1882), p. 97; also A. Vietor, Freiburg. Ber. (8) 2 (1882), p. 206.}. All Reye configurations can be carried into one another by collineations as well as by correlations. The 12 points of the configuration fall into 3 tetrahedra \(A\), \(B\), \(C\), whose edges are all the diagonals of the configuration. The vertices of the tetrahedra can be denoted by \(A_{ik}\), \(B_{ik}\), \(C_{ik}(i, k = 0, 1)\) so that three points \(A_{ik}\), \(B_{lm}\), \(C_{np}\) lie on a configuration line whenever the sums \(i+l+n\), \(k+m+p\) are both even. Thus any two tetrahedra are perspective in four ways (but not cyclically). The centers of perspectivity are the vertices of the third tetrahedron; likewise, for each perspectivity the corresponding planes of the first two tetrahedra meet in the lines of a quadrilateral whose plane belongs to the third tetrahedron. In C. Stephanos's terminology, the 3 tetrahedra form a \emph{desmic system} \(\Delta\): the position just described is the necessary and sufficient condition for them, viewed as reducible surfaces of the fourth order, to belong to a pencil (\(\delta\varepsilon\sigma\mu\acute{\eta}\)). A second desmic system \(\Delta'\) is formed by the planes of the configuration. \(\Delta\) and \(\Delta'\) are called \emph{conjugate} systems. The Reye configurations themselves likewise occur in \emph{conjugate} pairs: \NFolio{22}{498}the vertices of \(\Delta'\) and the planes of \(\Delta\) are the elements of the conjugate configuration\Fn{58}{The vertices, edges, and faces of a cube are elements of a Reye configuration; the vertices, edges, and faces of the regular octahedron inscribed in the cube are elements of the conjugate configuration; Reye loc. cit. p. 99, 100.}. Each tetrahedron of either system has a pair of opposite edges in common with each tetrahedron of the other. The two pairs of vertices lying on an edge separate one another harmonically, as do the pairs of planes of the two tetrahedra that pass through it. The vertices, edges, and faces of all 6 tetrahedra form a configuration \((24_3^9, 18_4^4, 24_9^3)\), the \emph{harmonic} configuration. In the plane, the Hesse configuration and the harmonic configuration \((24_3, 18_4)\) can be viewed as projections of the points and lines of the Reye configuration and the spatial harmonic configuration, respectively\Fn{59}{E. Hess, J. f. Math. 111 (1893), p. 53. The spatial harmonic configuration was studied by Reye loc. cit.\textsuperscript{57}) and A. Vietor loc. cit.\textsuperscript{57}), the plane one by J. de Vries, Amst. Versl. en Meded. (3) 5 (1888); Arch. Néerl. 23 (1888), p. 93; Acta math. 12 (1888), p. 74; Amst. Versl. en Meded. (3) 7 (1890), p. 177; V. Martinetti, Atti Acc. Gioenia Sc. nat. Catania (4) 3 (1891), p. 20. The Hesse configuration is treated in detail by J. de Vries, Acta math. 12 (1888), p. 72; H. Schroeter, J. f. Math. 108 (1891), p. 269; E. Hess, J. f. Math. 111 (1893), p. 53.}. Many of their properties follow directly from those of the spatial configurations. Hesse configurations are “conjugate” in pairs, and their points are the vertices of two systems of three “desmic quadrangles” each. The relations of the Hesse configuration to the curve of the third order were given above (No. \textbf{5}). J. de Vries showed that the points of two conjugate Hesse configurations, that is, the points of the harmonic configuration \((24_3, 18_4)\), lie on a curve of the fourth order.

\textbf{9. The group of the Reye configuration. Relations to elliptic geometry and to the 24-cell of \(R_4\).} To make the regularity of the Reye configuration and its reciprocity plain, we can proceed as follows\Fn{60}{E. Steinitz, Arch. f. Math. u. Phys. (3) 1 (1901), p. 124. G. Gallucci, Atti del IV. congr. internazionale dei mat. Roma (1909) II, p. 290.}. Interpret 16 elements \(a_{ik}(i, k = 1, 2, 3, 4)\) arranged in a square system \((a_{ik})\) as lines in space, with two elements representing skew lines if they belong to the same row or column and intersecting lines otherwise. We then have the lines of a Reye configuration. The positive and negative terms of the determinant serve to denote the points and planes of the \NFolio{22}{499}configuration (or the reverse). Each point (plane) is incident with the lines whose symbols occur in its term.

The geometric meaning of the square system \((a_{ik})\) is unchanged when the rows or columns are permuted, or when rows and columns are interchanged. These \(24 \cdot 24 \cdot 2 = 1152\) operations exhaust all the permutations and reciprocities of the Reye configuration. They are all realized by collineations or correlations. Two important subgroups \(G'_{24}\) and \(G''_{24}\) of the group \(G_{1152}\) correspond to permuting the rows \emph{alone} or the columns \emph{alone}. The operations of \(G'_{24}\) (or \(G''_{24}\)) carry each point and each plane of space into the 12 points and 12 planes of a Reye configuration. The \(2 \cdot 6\) interchanges of two rows or two columns give the only null systems in \(G_{1152}\)\Fn{61}{Reye, loc. cit.\textsuperscript{57}) p. 101.}. The first complete list of the different operations in \(G_{1152}\) was given by J. Feder\Fn{62}{Math. Ann. 47 (1896), p. 375.}.

The operations of \(G_{1152}\) also carry the conjugate configuration into itself. If we include the collineations and correlations that interchange the two conjugate configurations, we get a \(G_{2304}\). Among its correlations is a distinguished polar system \(P\) with an imaginary order surface \(F\), in which the 6 desmic tetrahedra are polar tetrahedra. The reguli of \(F\) are simply related to the groups \(G'_{24}\) and \(G''_{24}\). Each of these groups leaves the lines of one regulus fixed and acts as an \emph{octahedral group}\Fn{63}{Enc. I B 3 f (A. Wiman), No. \textbf{2}, p. 524.} on the other\Fn{64}{Steinitz, loc. cit., p. 132. Two octahedral groups chosen on the reguli of a surface of the second order in turn determine two conjugate Reye configurations.}. The 3 operations other than the identity in the \emph{four-group}\Fn{65}{Enc. I B 3 f., No. \textbf{2}, p. 525.} contained in such an octahedral group give null systems when combined with \(P\). This gives \(2 \cdot 3\) mutually commuting null systems\Fn{66}{They generate the Kummer group (No. \textbf{11}).}.

The order surface \(F\) is carried into itself by all the operations of \(G_{2304}\). This accounts for the simple relations of the Reye configuration to elliptic geometry, which are found in principle in Hess\Fn{67}{Nova acta Leop.-Carol. 75 (1899), p. 241.}. Each configuration plane is divided by the 4 \NFolio{22}{500}configuration lines in it into 3 quadrilaterals and 4 triangles. If all the quadrilaterals are removed, the remaining triangles divide space into 12 octahedra. When the surface \(F\) is taken as the basis of an elliptic metric, the 12 octahedra are regular and congruent. Thus a Reye configuration can also be formed by projecting the regular 24-cell of \(R_4\) from its center onto an \(R_3\).

\textbf{10. The configuration of Hess.} We find similar relations in a configuration \((60_6^{15}, 72_5^5, 60_{15}^6)\) treated in great detail by E. Hess\Fn{68}{Math. Ann. 28 (1886), p. 107; Nova acta Leop.-Carol. 75 (1899), p. 273. Cf. also the review of this paper in Arch. f. Math. u. Phys. (3) 3 (1902), p. 302.}. We can base its description on the schema of a determinant of the 5\textsuperscript{th} order \(|a_{ik}|\). The 60 positive terms of the determinant denote both the 60 points and the 60 planes of the configuration; a point and a plane are incident if their terms have exactly one element \(a_{ik}\) in common. This completely characterizes the configuration. From the schema one can read off the 72 lines, each incident with 5 points and 5 planes, and likewise the 200 diagonals, each incident with 3 points and 3 planes. The configuration contains 25 desmic systems. The 12 positive terms containing a given element \(a_{ik}\) represent the vertices and faces of one such system. The configuration has a distinguished polar system \(P\) with an imaginary order surface \(F\). The two configuration elements denoted by the same term of the determinant are interchanged by \(P\). The 60 even permutations of the rows are realized by a group of 60 collineations (and 60 correlations). These leave the lines of one regulus of \(F\) fixed and act on the lines of the other as an \emph{icosahedral group}. The same holds for the columns. Two icosahedral groups chosen on the two reguli of a surface of the second degree always determine a Hess configuration. The full group of transformations belonging to the Hess configuration comprises \(60 \cdot 60 \cdot 2 \cdot 2 = 14400\) operations.

Each configuration plane is divided by the 6 configuration lines in it into 6 pentagons and 10 triangles. With the pentagons removed, the configuration divides projective space into 300 tetrahedra, which become regular and congruent in the elliptic metric with order surface \(F\). The Hess configuration can \NFolio{22}{501}therefore also be formed by projecting the regular 600-cell of \(R_4\) from its center onto an \(R_3\).

\textbf{11. The Kummer configuration.} As already mentioned at the end of No. \textbf{6}, E. Ciani and V. Martinetti proved that there is only one configuration \(16_6\) of points and planes if no 2 elements of one kind may have more than 2 of the other kind in common. Such a configuration, as E. Kummer found, is formed by the 16 double points and 16 singular planes of the surface of the fourth order named after him\Fn{69}{Berlin. Ber. (1864), p. 247.}. Kummer also noticed that the 6 points lying in a plane belong to a conic, and that the 6 planes through a point are tangent planes of a cone of the second degree. The singular elements determine the Kummer surface, but there are \(\infty^3\) configurations \(16_6\) that are both inscribed in and circumscribed about the surface\Fn{70}{F. Klein, Math. Ann. 27 (1886), p. 106.}.

C. Jordan gave a schema from which the incidences of the configuration \(16_6\) can easily be seen\Fn{71}{J. f. Math. 70 (1869), p. 182.}. The points and planes can be denoted by two square systems \((A_{ik})\) and \((\alpha_{ik})\), \(i, k = 1, 2, 3, 4\), in such a way that \(A_{ik}\) and \(\alpha_{ik}\)\Sic{22-5} are incident when either \(i = l\) and \(k \gtrless m\), or \(i \gtrless l\) and \(k = m\). This shows that each row or column of the first system, together with the corresponding row or column of the second, represents a tetrahedron in which \(A_{ik}\) and \(\alpha_{ik}\) are opposite, and also that any two rows or columns represent a Möbius pair of tetrahedra (No. \textbf{6})\Fn{72}{V. Martinetti, Palermo Rend. 16 (1902), p. 196.}. From this one can further deduce the existence of 6 commuting null systems (in involution) that carry the configuration into itself. The occurrence of the Möbius tetrahedra is the basis of the linear constructions given by V. Martinetti\Fn{73}{loc. cit.\textsuperscript{72}) p. 197.} and L. Berzolari\Fn{74}{Roma Acc. L. Rend. (5) 16, (1907) p. 726 ff.}.

In No. \textbf{9} we pointed out that commuting null systems occur in the group belonging to two conjugate Reye configurations. F. Klein was led directly to these null systems by his treatment of line geometry\Fn{75}{Math. Ann. 2 (1870), p. 212.}. When he represents the linear complexes or null systems of \(R_3\) by points \NFolio{22}{502}in \(R_5\), commuting null systems appear as conjugate points with respect to the quadric \(M^{(2)}\) in \(R_5\) whose points represent the straight lines (or degenerate linear complexes) of \(R_3\). A polar hexatope of \(M^{(2)}\) gives 6 commuting null systems. It is immediately clear from this that any two such sets of six are related by a collineation and that, if we take account of which elements are real, \emph{one} of the 10 possible partitions of such a set into two triples is distinguished: of the 6 conjugate points of \(R_5\), 3 lie on each side of \(M^{(2)}\). The remaining relations are also easy to see in the treatment by line geometry. The product of the 6 null systems is the identity; the null systems therefore generate a group of 32 operations --- let us call it the Kummer group. If the null systems are denoted by \(1 2 3 4 5 6\) and \(iklmnp\) is taken to be a permutation of these numerals, the Kummer group consists of the identity, 6 null systems \(i\), 15 skew involutions \(ik\), and 10 polar systems \(ikl = mnp\). The directrices of \(ik\) are real if the points representing \(i\) and \(k\) in \(R_5\) lie on opposite sides of \(M^{(2)}\), and conjugate complex otherwise\Fn{76}{Here, as before, all 6 null systems are assumed to be real.}. The polar system \(ikl\) for which the points of \(R_5\) corresponding to \(i\), \(k\), \(l\) lie on the same side of \(M^{(2)}\) has an imaginary order surface; the other 9 order surfaces are real and hyperbolic. These 10 surfaces are also called fundamental surfaces\Fn{77}{F. Klein, loc. cit.\textsuperscript{75}), p. 208.}.

The 32 operations of the associated Kummer group carry each element of the configuration \(16_6\) into every other. This gives a clear way to represent the 32 configuration elements: denote any one element by \(0\) and each of the others by the operation that carries \(0\) into it\Fn{78}{H. Weber, J. f. Math. 84 (1878), p. 332.}. This representation shows at once that each of the 10 polar systems has a corresponding Jordan schema (see above); for example, the polar system \(ikl = mnp\) has the schema
\[\begin{array}{cccc} 0 & i & k & l \\ m & mi & mk & ml \\ n & ni & nk & nl \\ p & pi & pk & pl. \end{array}\]

\NFolio{22}{503}There are \(\infty^{18}\) Kummer configurations, of which, of course, only \(\infty^{15}\) at a time are related by collineations. The surplus of 3 shows up in a projective throw of 6 elements on a one-dimensional carrier that belongs to each configuration\Fn{79}{Th. Reye, J. f. Math. 86 (1879), p. 84, 209.}. Two configurations with the same throw are related by a collineation. This throw, whose elements correspond one-to-one to the 6 null systems, appears in the configuration in different ways. First, the 6 points \(i\), \(k\), \(l\), \(m\), \(n\), \(p\) lying in a plane \(0\) have this throw on the conic joining them, and the corresponding statement of course holds for the planes through a point. Then the 6 points (planes) \(0\), \(mn\), \(np\), \(pk\), \(kl\), \(lm\) have exactly the same throw on the space curve of the third order they determine. Sets of six points or planes of this last kind had also arisen in the investigations of C. W. Borchardt\Fn{80}{J. f. Math. 83 (1877), p. 234 \(=\) Werke, p. 341.}, A. Cayley\Fn{81}{J. f. Math. 83 (1877), p. 210 \(=\) Papers 10, p. 157.}, and H. Weber\Fn{82}{J. f. Math. 84 (1878), p. 332.} on the parametric representation of the Kummer surface by theta functions of two variables (cf. II B 6, Krazer-Wirtinger). It turned out that to construct the configuration one can choose such a set of six arbitrarily (in general position); the configuration is then uniquely determined and can be constructed linearly. Th. Reye\Fn{83}{loc. cit.\textsuperscript{79}), p. 209.}, H. Schroeter\Fn{84}{J. f. Math. 100 (1887), p. 231.}, and F. Geiser\Fn{85}{Zürich Naturf. Ges. 41, 2, (1896), p. 24.} derive this result synthetically.

Special Kummer configurations are formed by making a special choice of the characteristic throw. The case of a cyclically projective throw is represented by a configuration given by J. de Vries\Fn{86}{Wiener Ber. 100 (1891), p. 828.}, whose points are the midpoints of the edges and the points at infinity of the space diagonals of a cube. E. Hess\Fn{87}{Nova acta Leop.-Carol. 55 (1890), p. 97. The hexagon can be a 1-, 2-, 3-, 4-, or 6-fold Brianchon hexagon.} and E. Bertini\Fn{88}{Milano R. Ist. Lomb. Rend. (2) 29 (1896), p. 566.} treat the cases in which the Pascal hexagon in the configuration plane is also a Brianchon hexagon.

To each Kummer group there belong \(\infty^3\) configurations \(16_6\), since the 32 operations of the group carry an arbitrary point \(P\) into the elements of a Kummer configuration. \NFolio{22}{504}Degeneracies occur only if \(P\) is chosen on a fundamental surface. The configuration then generally becomes a \(16_7\), in which the conics split and their double point appears in the plane as a further configuration point. It becomes an \(8_5\), in which sets of 4 points and 4 planes are incident with a line, if \(P\) lies on a directrix of an involution \(ik\), and reduces to a fundamental tetrahedron (see No. \textbf{12}) if \(P\) is a vertex of one. G. Veronese\Fn{89}{Memorie Acc. R. Lincei (3) 9 (1881), p. 307.} and E. Hess gave a number of configurations that can be derived from the Kummer configuration. W. Wirtinger\Fn{90}{Gött. Nachr. (1889), p. 474; Monatsh. Math. Phys. 1 (1890), p. 113.} and A. Barrau\Fn{91}{Proceed. Amsterdam (1907/8), p. 263, 503.} investigated analogues of the Kummer surface and configuration in spaces of higher dimension. The complete system of forms of the Kummer group was given by E. Study\Fn{92}{Leipzig. Ber. 44 (1892), p. 122.}.

For the connection between the Kummer configuration and the double tangents of a \(C_4\), see Enc. III C 5 No. \textbf{73} (G. Kohn).

\textbf{12. The Klein configuration and group\Fn{93}{This configuration first appears in F. Klein's dissertation, Bonn (1868), (reprinted in Math. Ann. 23 (1884), p. 539), then in Math. Ann. 2 (1870), p. 212. The group of \(6!\) operations first appears in Math. Ann. 4 (1871) p. 356. For the groups treated in this and the following sections of the text, cf. also R. Bagnera, Palermo Rend. 9 (1905), p. 1.}.} If in a Kummer group \((ik)\) denotes the pair of directrices belonging to the skew involution \(ik\), then two pairs such as \((ik)\), \((il)\) are skew, while two pairs such as \((ik)\), \((lm)\) intersect in 4 points. Three pairs \((ik)\), \((il)\), \((kl)\) belong to one regulus --- let us call it \((ikl)\) --- and separate one another harmonically, so they are never all real at once. \((ikl)\) and \((mnp)\) are the two reguli on the order surface (fundamental surface) belonging to the polar system \(ikl = mnp\). Three pairs of directrices \((ik)(lm)(np)\) form the edges of a tetrahedron, called a “fundamental tetrahedron.” There are 15 such tetrahedra; they form the Klein configuration \((60_3^{15}, 30_6^6, 60_{15}^3)\). In each of the polar systems \(ikl = mnp\), 6 fundamental tetrahedra, namely \((im)(kn)(lp)\), \((in)(kp)(lm)\), \((ip)(km)(ln)\); \((im)(kp)(ln)\), \((ip)(kn)(lm)\), \((in)(km)(lp)\), are polar tetrahedra; they form two conjugate desmic systems. One desmic system determines the whole configuration. If the Kummer group consists only of real operations, a real pair of desmic systems belongs to the imaginary fundamental surface (see No. \textbf{11}); the remaining tetrahedra are imaginary.

The Kummer group, which carries each fundamental \NFolio{22}{505}tetrahedron into itself, is a normal subgroup of the (Klein) group comprising all linear transformations that carry the Klein configuration (or the Kummer group) into itself. In Klein's treatment by line geometry this group is represented by the permutations and changes of sign of 6 homogeneous variables (the homogeneous point coordinates in \(R_5\)). It comprises \(6! \cdot 32 = 23040\) operations\Fn{94}{Enc. I B 3f. No. \textbf{22}, (Wiman).}. The changes of sign alone give the Kummer group.

The 320 lines of the 20 Reye configurations belonging to the desmic systems of the Klein configuration are diagonals in the latter configuration, each incident with 3 points and 3 planes. Each point and each plane of the configuration is incident with 16 of these diagonals, which are the lines of a (special) configuration \((12_4, 16_3)\,B\) (see No. \textbf{5}). The Klein configuration has, in addition, 360 diagonals each incident with 2 points and 2 planes\Fn{95}{F. Klein, loc. cit.\textsuperscript{93}), p. 208.}. C. Stephanos gave its diagonal planes\Fn{96}{Bull. p. 450, see note 55).}. There are 240 on each of which 6 points are arranged in a quadrilateral, and 960 that each contain 4 points, 3 of them on a line. Further extensive investigations of the Klein configuration were carried out by E. Hess; he also gave the geometric meaning of every operation in the Klein group\Fn{97}{Nova acta Leop.-Carol. 55 (1890), p. 97; 75 (1899), p. 5.}.

\textbf{13. Configurations from finite groups of collineations: binary domain.} The configurations discussed in the preceding sections had associated groups of collineations (and correlations). Conversely, one can start from a finite group of collineations and ask what configurations belong to it. This question arose as soon as finite groups of collineations began to be studied at all. In the binary domain F. Klein was the first to list these groups completely\Fn{98}{Cf. the references in Enc. I B 3f, No. \textbf{2}, (Wiman).}. The result was that apart from the cyclic group of arbitrary order, the four-group (dihedral group of order 4), and the dihedral group of order \(2n\,(n \geq 3)\), which are the only groups that can be represented over the reals, there are only three groups, usually named for the regular polyhedra \emph{tetrahedron}, \emph{octahedron}, and \emph{icosahedron}. When a regular octahedron or icosahedron is projected from its center onto its circumscribed sphere, it gives a regular division of \NFolio{22}{506}the sphere. Each of the 24 or 60 rotations that carry this division into itself leaves a pair of points invariant, and these poles are the vertices, edge midpoints, and face centers of the net. If the points of the sphere are denoted in the usual way by complex numbers \(z\), and these are interpreted as coordinates on a rational carrier (line, conic, and so on), the rotation group corresponds to a group of linear fractional substitutions in \(z\), or of projectivities of the rational carrier. We call the three kinds of poles that occur here \emph{vertex,} \emph{face,} and \emph{edge points} and call the whole set the \emph{binary octahedral} or \emph{icosahedral configuration}\Fn{99}{Here and in what follows we often use the term configuration in a sense that differs somewhat from the original one and is specified precisely in each case.}. --- The four pairs of opposite faces of the octahedron are permuted in every possible way by the associated group, so this group is isomorphic to the symmetric group on four things. The \emph{tetrahedral group} is contained in the octahedral group and corresponds to the alternating group on four things. --- The fact that the icosahedral group is isomorphic to the alternating group on five things is reflected in the 30 edge points of the icosahedron: they form the vertices of five octahedra, which undergo all even permutations under the rotations. The two opposite tetrahedra that can be formed from the face points of one such octahedron (which, viewed on the sphere, are also face points of the icosahedron) are not equivalent within the group. Thus we get two different systems of five tetrahedra each into which the 20 face points of the icosahedron can be grouped. Cf. I B 3f., (Wiman).

\textbf{14. Configurations from groups of collineations: ternary domain\Fn{100}{Cf. I B 3f, No. \textbf{5} (Wiman).}.} In the plane, leaving aside trivial cases, we list five groups of collineations: 1. The \emph{ternary octahedral group} \(G_{24}\) (with the \emph{tetrahedral group} \(G_{12}\)), 2. the \emph{ternary icosahedral group} \(G_{60}\), 3. the \emph{Hesse group} \(G_{216}\) (with its subgroups \(G_{72}\), \(G_{36}\), \(G_{18}\)), 4. the \emph{Klein group} \(G_{168}\), 5. the \emph{Valentiner group} \(G_{360}\). --- Each of these groups has an associated algebraic field whose numbers are necessary and sufficient for writing the group. For \(G_{24}\) it is the field \(R\) of rational numbers; for the groups \(G_{60}\), \(G_{116}\Sic{22-6}\), \(G_{168}\) it is in each case a field of degree two, \(R(\omega)\), \(R(\varepsilon)\), \(R(\eta)\); for \(G_{360}\) it is a field of degree four, \(R(\omega, \varepsilon)\). Here we denote by \(\omega\), \(\omega'\); \(\varepsilon\), \(\varepsilon'\); \NFolio{22}{507}\(\eta\), \(\eta'\) the roots of the equations \(x^2 + x - 1 = 0\), \(x^2 + x + 1 = 0\), \(x^2 + x + 2 = 0\), that is,
\[\omega, \omega' = \frac{-1 \pm \sqrt{5}}{2}, \quad \varepsilon, \varepsilon' = \frac{-1 \pm \sqrt{-3}}{2}, \quad \eta, \eta' = \frac{-1 \pm \sqrt{-7}}{2}.\]

We see from this that only the first two groups can be represented over the reals.

The following points matter in treating these groups geometrically. Each operation of order two in a group is an involution; it has a \emph{“principal pole”} \(P\) and a \emph{“principal axis”} \(a\), and all lines through \(P\) and all points on \(a\) are fixed by the operation. If we have two commuting operations of order two \(\sigma\), \(\tau\), then \(\sigma \cdot \tau\) is also of order two. The operations \(\sigma\), \(\tau\), \(\sigma \cdot \tau\) and the identity form the \emph{ternary four-group}. This group has an associated triangle (the \emph{“principal triangle”}), whose vertices and sides are the principal poles and axes of the three involutions. Each \emph{dihedral group} of order \(2n\,(n \geq 3)\) likewise has a “principal pole” and a “principal axis.” These are the only elements (points, lines) fixed by all the operations of the dihedral group. Besides a cyclic group of order \(n\), the dihedral group contains \(n\) involutions whose principal axes are incident with the principal pole of the dihedral group and whose principal poles are incident with its principal axis. If \(n\) is even, the cyclic subgroup also contains an involution with the same principal pole and principal axis as the dihedral group.

We call the system of principal poles and axes of all involutions and dihedral groups contained in a group the \emph{configuration of the group}. A point and a line that are principal elements of the same involution or dihedral group always correspond to one another. This correspondence, which we shall denote by \(\Pi\), is a reciprocal relation (No. \textbf{1}) of the configuration to itself. --- There are no incidences between the configuration elements other than those already mentioned, so the configuration is completely determined by the group given abstractly. Since the configuration elements are uniquely determined by the operations of the group, all their coordinates can be written in the field belonging to the group.

Every collineation of the group induces a permutation of the associated configuration. But only in the case of \(G_{24}\) does the group of collineations exhaust the permutation \NFolio{22}{508}group. For \(G_{60}\), \(G_{216}\), \(G_{168}\), on the other hand, the permutation group has twice the order, and for \(G_{360}\) four times the order. This is connected with the algebraic fields belonging to the groups. The permutations that cannot be realized by collineations can be represented by certain other operations (\emph{“pseudo-collineations”}) formed by combining collineations (not necessarily in the group) with the Galois group of the number field\Fn{101}{The pseudo-collineations also include the antiprojectivities (III A B 5, No. \textbf{20}, Schoenflies). The pseudo-collineations that occur here are always to be understood merely as operations within the net whose elements are expressed by the numbers of the underlying algebraic field.}. All these groups can also be extended in a definite way by correlations and --- except for \(G_{24}\) --- by “pseudo-correlations.”

We now turn to the individual configurations.

In the ternary \emph{octahedral} and \emph{icosahedral configurations}\Fn{102}{Klein-Fricke, Automorphe Funktionen I (1897), p. 69 ff.}, \(\Pi\) is a polar system. The configuration lines meet the associated conic \(\varkappa\) in the pairs of points of a \emph{binary} octahedral or icosahedral configuration (No. \textbf{13}). Conversely, the binary configuration determines the ternary one. This also follows from the fact that every projectivity on a conic is contained in a collineation of the plane, so that every binary group leads to a ternary one. If \(\varkappa\) is a circle, the points of the ternary configurations are formed by projecting the vertices, face centers, and edge midpoints of a regular octahedron or icosahedron from the center \(O\) of the sphere. The planes through \(O\) perpendicular to the projecting rays cut out the corresponding configuration lines. Thus in the ternary configurations too we can distinguish vertex, face, and edge points. We denote them by \(A\), \(B\), \(C\), and the corresponding lines by \(a\), \(b\), \(c\).

The \emph{octahedral configuration} is determined by the four face points \(B\), which may be chosen arbitrarily, and the group consists of the collineations that permute these points\Fn{103}{From this one can immediately derive an analogue of the group and configuration in every \(R_n\). The case of \(R_3\) is treated in a paper by E. Ciani, Palermo Rend. 21 (1906), p. 322.}. The complete quadrangle (complete quadrilateral) of the points \(B\) (lines \(b\)) has the six lines \(c\) (points \(C\)) as its sides (vertices); the three points \(A\) and lines \(a\) form the principal triangle of the configuration, which is the diagonal triangle \NFolio{22}{509}of both the complete quadrangle and the complete quadrilateral. If we take this as the triangle of reference and one point \(B\) as the unit point \((1, 1, 1)\), any two elements matched by \(\varPi\) have the same coordinates. Besides the elements of the ternary configuration, the points of the binary configuration and the corresponding tangents also occur as poles and axes\Fn{104}{Here a pole means a point \(P\) fixed by an operation \(\sigma\), provided it does not lie on a line \(g\) all of whose points are fixed by \(\sigma\). If \(P\) does lie on such a line, it is called a pole only if there is also another operation \(\tau\) that fixes \(P\) but not all the points of \(g\). The same applies to the term “axis.” This is why, for example, in the ternary icosahedral group below, the edge points of the associated binary configuration are not counted among the poles. By this definition there are always only finitely many poles and axes.} of the group. To express all these elements we need the field of the 24th roots of unity (of degree 8).

The \emph{ternary icosahedral configuration} contains 6 points \(A\), 10 points \(B\), and 15 points \(C\), as well as the corresponding numbers of lines \(a\), \(b\), \(c\). Each line \(a\) contains 5 points \(C\), each line \(b\) contains 3 points \(C\), and each line \(c\) contains 2 points \(A\), 2 points \(B\), and 2 points \(C\). Of course, the dual statement holds for the points. The points \(C\) and lines \(c\) form 5 principal triangles. The 24 operations of order 5 in \(G_{60}\) split into two systems \(T\), \(T'\) of 12 each; only operations of the same system are equivalent within \(G_{60}\) (or even within the group of all collineations of the plane). If \(\sigma\) belongs to \(T\), then \(\sigma^2\) belongs to \(T'\). If we take three of the points \(A\) as the vertices of a triangle of reference and give a fourth the coordinates \((\omega, 1, 1)\), the other two have the coordinates \((1, \omega, 1)\) and \((1, 1, \omega)\)\Fn{105}{The 6 points \(A\) can be arranged in 10 pairs of perspective triangles; the points \(B\) and lines \(b\) are the centers and axes of the 10 perspectivities. The hexagon of the points \(A\) is therefore a tenfold Brianchon hexagon. From this point of view the figure appears already in A. Clebsch (Math. Ann. 4 (1871), p. 284 and 476). Papers by H. Schroeter (Math. Ann. 28 (1886), p. 457) and E. Hess (ibid. p. 167) follow. But it is only in F. Klein that we find the group-theoretic point of view and the observation that the figure is the projection of an icosahedron.}. If we apply the transformation
\[y_1 = \omega' x_1 + x_2 + x_3, \quad y_2 = x_1 + \omega' x_2 + x_3, \quad y_3 = x_1 + x_2 + \omega' x_2\Sic{22-7}\]
and then interchange \(\omega\) and \(\omega'\) in the coordinates of all the points, the configuration points are merely permuted among themselves; we thus have a pseudo-collineation belonging to the configuration. The full permutation group of the configuration \NFolio{22}{510}is isomorphic to the symmetric group on five things. The collineations give all even permutations of the five principal triangles and the pseudo-collineations give all odd permutations; the latter interchange the systems \(T\), \(T'\) mentioned above. Among the poles and axes of \(G_{60}\) there are also the vertex and face points of the binary icosahedral configuration on \(\varkappa\) and the corresponding tangents. Again, all these elements can be written in a field of degree 8, that of the 15th (or 30th) roots of unity.

For the groups \(G_{216}\), \(G_{168}\), \(G_{360}\), \(\varPi\) is a pseudo-correlation (specifically, an antireciprocity). Without extending the number field belonging to the group, we can arrange the coordinate system so that any two elements matched by \(\varPi\) have conjugate complex coordinates. The coordinate systems given below for the individual configurations have this property.

All the involutions and dihedral groups contained in \(G_{216}\) already occur in a normal subgroup \(G_{18}\). We therefore also call the associated configuration the “\(G_{18}\) configuration.” It contains two kinds of elements: 9 points \(A\) (lines \(a\)) corresponding to the involutions and 12 points \(B\) (lines \(b\)) corresponding to the dihedral groups (of order \(2 \cdot 3\)). The points \(A\) and lines \(b\) form a \((9_4, 12_3)\), and the points \(B\) and lines \(a\) a \((12_3, 9_4)\) (see No. \textbf{5})\Fn{106}{Cf. III C 5 (Kohn) No. \textbf{15--18}, especially p. 476, next-to-last line ff.}. The points \(B\) and lines \(b\) form four triangles \(\Delta\). These remain invariant under the operations of \(G_{18}\) and undergo all even permutations under the group of collineations \(G_{216}\), and all odd permutations under the pseudo-collineations (as well as the correlations) of the extended group. We can arrange for one triangle \(\Delta\) to be the triangle of reference and for the coordinates \(x_1\), \(x_2\), \(x_3\) of the remaining points \(B\) and lines \(b\) to be defined by \(x_1^3 = x_2^3 = x_3^3 = 1\). Besides the points \(B\), the lines \(a\) and \(b\) meet in 36 points \(C\), of which three lie on each line \(b\) and four on each line \(a\). On each line \(a\) the points \(B\) and \(C\) form the eight vertex and face points of a binary tetrahedral configuration arising from the operations of \(G_{216}\) that leave \(a\) invariant. This configuration has six edge points \(D\). In all there are 54 points \(D\). The points \(C\) and \(D\) have the same numbers of corresponding lines \(c\), \(d\). All these elements are poles and axes of \(G_{216}\). Apart from them there are only 72 more poles \(E\) and axes \(e\), which form 24 triangles. Each of the four equianharmonic \NFolio{22}{511}curves of the third order that have their points of inflection at the points \(A\) passes through the vertices of six of these triangles\Fn{107}{For this and the following statement, cf. III C 5, No. \textbf{33}, (Kohn), where the relevant literature is also given.}. All 72 points \(E\) lie on a curve of the sixth order that is invariant under all operations of \(G_{216}\). Writing all poles and axes of \(G_{216}\) requires the field of the 36th roots of unity (of degree 12).

\(G_{168}\)\Fn{108}{F. Klein, Math. Ann. 14 (1879), p. 428. H. Weber, Algebra II (2nd ed. 1899), § 88, § 133 ff. Cf. I B 3 f., No. \textbf{16}, (Wiman).} is isomorphic to the congruence group
\[y_1 \equiv a x_1 + b x_2, \quad y_2 \equiv c x_1 + d x_2 \pmod{7},\]
if only the ratios of \(x_1\), \(x_2\) \((y_1, y_2)\) are considered, and only substitutions for which \(ad - bc\) is a quadratic residue modulo 7 (and of course not \(\equiv 0\)) are taken. This group is simple\Fn{109}{H. Weber, Algebra II, § 82.}. If we also allow quadratic nonresidues for \(ad - bc\), we have a group of 336 operations. The full permutation group of the configuration belonging to \(G_{168}\) is isomorphic to this group. The configuration contains two kinds of points and lines: 21 points \(A\) (lines \(a\)), corresponding to the dihedral groups of order \(2 \cdot 4\) (or to the involutions), and 28 points \(B\) (lines \(b\)), corresponding to the dihedral groups of order \(2 \cdot 3\). The points \(A\) and lines \(a\) form a \(21_4\), the points \(A\) and lines \(b\) a \((21_4, 28_3)\), and the points \(B\) and lines \(a\) a \((28_3, 21_4)\). No point \(B\) lies on a line \(b\). The four points \(A\) on a line \(a\) form a harmonic throw. With a suitable choice of coordinate system, the points \(A\) are formed from \((1, 0, 0)\), \((0, 1, 1)\), \((\eta, 1, 1)\), and the points \(B\) from \((1, 1, 1)\), \((\eta', 1, 0)\), \((1 - \eta', 1, 1)\) by permuting the coordinates. Interchanging \(\eta\) and \(\eta'\) gives the corresponding line from a point. F. Klein listed all subgroups of \(G_{168}\), among which 14 octahedral groups are particularly notable. These, and their associated configurations, are equivalent within the full permutation group of the \(G_{168}\) configuration, but split into two systems of seven each with respect to the group of collineations. Corresponding to the 14 octahedral configurations, the configuration of \(G_{168}\) has 14 principal triangles. Each point \(A\) occurs in each system as a vertex point in one octahedral configuration and as an edge point in two. For any octahedral configuration, the seven in the other system divide into \NFolio{22}{512}three and four. With each of the three the configuration shares a vertex of the principal triangle (and the corresponding opposite side); with each of the other four, a face point \(B\). Each octahedral configuration has an associated conic \(\varkappa\), and on it a binary octahedral configuration. Its vertex points \(C\) are fourfold poles of \(G_{168}\) and its face points \(D\) are threefold poles. There are 42 points \(C\) and 56 points \(D\). Each conic \(\varkappa\) is met by three conics of the other system in a pair of points \(C\) (and two other points), and is touched by each of the other four in a pair of points \(D\). Besides the points \(A\), \(B\), \(C\), \(D\) and the corresponding lines, \(G_{168}\) has 24 sevenfold poles \(E\), which form eight triangles with the corresponding axes \(e\). These are the fundamental triangles of the eight subgroups of order 7 in \(G_{168}\).

There is a curve of the fourth order that remains invariant under all operations of \(G_{168}\). Its points of inflection are the points \(E\), its inflectional tangents the lines \(e\), its double tangents the lines \(b\), and the points of contact of these tangents the points \(D\)\Fn{110}{F. Klein, loc. cit.\textsuperscript{108}) p. 437 ff.}.

\(G_{360}\) is isomorphic to the alternating group on six elements \(1, \ldots 6\)\Fn{111}{A. Wiman, Math. Ann. 47 (1896), p. 531.}, so its operations may be denoted by substitutions of these elements. The associated configuration was investigated by F. Gerbaldi\Fn{112}{Palermo Rend. 12 (1898), p. 23.} and W. Burnside\Fn{113}{London Math. Soc. Proc. (2) 4 (1906), p. 54.}. It consists of 36 points \(A\) (lines \(a\)) equivalent within \(G_{360}\), 120 points \(B\) (lines \(b\)), and 45 equivalent points \(C\) (lines \(c\)). These elements correspond to the dihedral groups of orders \(2 \cdot 5\), \(2 \cdot 3\), \(2 \cdot 4\), the last also to the involutions, that is, substitutions of the form \((ik)\,(lm)\,(n)\,(p)\). \(A\) and \(c\) form a \((36_5, 45_4)\), \(B\) and \(c\) a \((120_3, 45_8)\), and \(C\) and \(c\) a \(45_4\). The 120 points \(B\) and lines \(b\) form 40 triangles \(\Delta\). There are no other incidences. The 40 triangles split into two systems \(S\), \(S'\) of 20 each; only triangles belonging to the same system (or their 60 points or lines) are equivalent within \(G_{360}\). The triangles of the system \(S\) are the fundamental triangles of the operations of type \((ikl)\,(m)\,(n)\,(p)\), while the others correspond to the operations \((ikl)\,(mnp)\). The configuration also has two systems \(U\), \(U'\) of 15 principal triangles each, formed by the elements \(C\), \(c\). A triangle in \(U\) has three associated involutions \((ik)\,(lm)\), \((il)\,(km)\), \((im)\,(kl)\), and a triangle \NFolio{22}{513}in \(U'\) three involutions \((ik)\,(lm)\), \((ik)\,(np)\), \((lm)\,(np)\). As in the icosahedral group, the operations of order 5 in \(G_{360}\) --- 144 in number --- also split into two systems \(T\), \(T'\) of equal size.

\(G_{360}\) contains ten groups \(G_{18}\), corresponding to the ten possible partitions of six things into two triples. \(G_{360}\) also contains two systems \(I\), \(I'\) of six icosahedral groups each. The groups in \(I\) are formed by fixing one of the six elements in turn and subjecting the others to the even permutations; the other groups are the six possible transitive groups on the six elements of the type of the icosahedral group. The configuration of \(G_{360}\) accordingly contains ten \(G_{18}\) configurations and two systems of six icosahedral configurations each. The points \(A\), \(B\), \(C\) are the vertex, face, and edge points of the icosahedral configurations. The \(G_{18}\) configurations consist only of the elements \(B\), \(b\), \(C\), \(c\), with \(B\), \(b\) having the same meaning as before (p. 510, line 20), but \(C\), \(c\) taking the place of the earlier \(A\), \(a\). The \(10 \cdot 4\) triangles \(\Delta\) occurring in the ten \(G_{18}\) configurations are the 40 triangles \(\Delta\) of the \(G_{360}\) configuration. Each \(G_{18}\) configuration contains two triangles from \(S\) and two from \(S'\). The \(6 \cdot 10\) points \(B\) and lines \(b\) occurring in the six icosahedral configurations of the system \(I\,(I')\) are the elements of the system \(S\,(S')\). Any two of these six configurations always have one of the 15 principal triangles of the system \(U\,(U')\) in common, which is also the common polar triangle of the conics \(\varkappa\) belonging to the icosahedral configurations. The six conics of the system \(I\,(I')\) intersect in the \(4 \cdot 15\) points \(B\) of the system \(S\,(S')\). The points \(B\) are also the face points of the binary icosahedral configurations on the conics \(\varkappa\). The four points of intersection of two conics of the same system mark regular tetrahedra (equianharmonic throws) on those conics. Any two icosahedral configurations from different systems have in common one point \(A\), the corresponding line \(a\), and the lines \(c\) incident with \(A\) and points \(C\) incident with \(a\). The corresponding conics have double contact. In all there are 72 such points of contact \(D\); they are the vertex points of the binary icosahedral configurations on the conics \(\varkappa\)\Fn{114}{The system of \(2 \cdot 6\) conics \(\varkappa\) occurs as early as 1882 in F. Gerbaldi, Torino Atti 17, p. 566.}. On every line \(a\) there are two harmonic pairs of points \(A\), which determine a third pair \(E\) harmonic to both of the first two. There are 90 points \(E\). The points \(A\), \(B\), \(C\), \(D\), \(E\) are all the poles of \(G_{360}\).

Starting with a ternary icosahedral configuration containing 15 \NFolio{22}{514}points \(C\) and lines \(c\), we reach the \(G_{360}\) configuration as follows. Find the face points of the corresponding binary icosahedral configuration. Let \(P_1\), \(P_2\) be the two systems of five regular tetrahedra each into which the 20 face points on \(\varkappa\) can be arranged. Take the \(5 \cdot 4\) points of one of the two systems as the vertices of five complete quadrangles, and form five complete quadrilaterals from the tangents at the \(5 \cdot 4\) points of the other. Then the sides of the complete quadrangles and the vertices of the complete quadrilaterals give the 30 lines \(c\) and points \(C\) still missing. The elements \(A\), \(B\), \(a\), \(b\) are the remaining points of intersection of the lines \(c\) and joining lines of the points \(C\). Thus every icosahedral configuration can be extended in two ways to a \(G_{360}\) configuration. The same holds for the \(G_{18}\) configuration\Fn{115}{W. Burnside starts from the \(G_{18}\) configuration to reach the \(G_{360}\) configuration, loc. cit.\textsuperscript{113}).}.

The full permutation group of the \(G_{360}\) configuration is realized by the group of collineations \(G_{360} = H_0\), a system \(H_1\) of pseudo-collineations interchanging \(\omega\) and \(\omega'\), a system \(H_2\) interchanging \(\varepsilon\) and \(\varepsilon'\), and finally a system \(H_3\) interchanging both \(\omega\) and \(\omega'\) and \(\varepsilon\) and \(\varepsilon'\). Each of these systems comprises 360 pseudo-collineations. Similarly, besides a system \(K_0\) of 360 correlations, there are three systems \(K_1\), \(K_2\), \(K_3\) of 360 pseudo-correlations each. The operation \(\varPi\) belongs to \(K_2\). The systems \(H_0 + H_1\), \(H_0 + H_2\), \(H_0 + H_3\) are normal subgroups of the full permutation group; the last is isomorphic to the symmetric group, since it permutes the icosahedral configurations of each of the systems \(I\), \(I'\) in all possible ways. \(H_1\) and \(H_2\) interchange the systems \(I\), \(I'\) (and with them \(S\), \(S'\) and \(U\), \(U'\)), while \(H_1\) and \(H_3\) interchange the two systems \(T\), \(T'\) of operations of order 5. The correlations also interchange \(I\) and \(I'\).

\textbf{15. Configurations from finite groups of collineations: quaternary domain.} Only a few of the quaternary groups of collineations have been studied more closely for their associated configurations.

For the group \(G_{7!}\) of collineations and correlations, holohedrically isomorphic to the symmetric group on 7 things, H. Maschke gave a remarkable configuration\Fn{116}{Math. Ann. 36 (1890), p. 190.}. F. Klein reached this group by introducing redundant line coordinates that satisfy the two conditions \(\sum\limits_{i=0}^{6} x_i = 0\), \NFolio{22}{515}\(\sum\limits_{i=0}^{6} x_i^2\Sic{22-8}\) (see Enc. I B 3 f., Wiman, No. \textbf{19}). The even permutations of the 7 coordinates represent collineations, the odd ones correlations. The numbers \(3\), \(\eta\), \(\eta\), \(\eta\), \(\eta'\), \(\eta'\), \(\eta'\), where \(\eta\) has the same meaning as in No. \textbf{14}, are the coordinates of a line. The operations of \(G_{7!}\) carry it into 140 lines (\emph{principal lines}). There are 120 points (\emph{principal points}) and 120 planes (\emph{principal planes}), each incident with 7 principal lines; these exhaust the points of intersection and joining planes of principal lines. The principal points, lines, and planes form a configuration \((120_7^{21}, 140_6^6, 120_{21}^7)\) whose points and planes are all permuted among one another by \(G_{7!}\). Each configuration plane is carried into its incident principal points by the 21 null systems contained in \(G_{7!}\) --- those corresponding to interchanges of two coordinates. The 6 points (planes) incident with a configuration line form a particular projective throw. They fall into two triples \(A_1A_2A_3\); \(B_1B_2B_3\) and three pairs \(A_iB_i(i = 1, 2, 3)\) in such a way that \(A_iB_k\) and \(A_kB_i\) separate one another harmonically\Fn{117}{Maschke calls such a throw \emph{metharmonic}. If a sphere is circumscribed about a prism bounded by 2 regular triangles and 3 squares, and the points of the sphere are interpreted as complex numbers in the usual way, the 6 vertices of the prism give the metharmonic throw; loc. cit.\textsuperscript{116}) p. 201 note.}. The 120 principal points also lie in threes on 840 lines (\emph{secondary lines}), and three principal planes likewise pass through each of these lines. The principal points and planes, together with the secondary lines, form a configuration \((120_{21}^{21}, 840_3^3, 120_{21}^{21})\).

E. Meyer considers another system of lines belonging to \(G_{7!}\)\Fn{118}{Math. Ann. 65 (1908), p. 299.}: the 720 lines \(g\) whose coordinates are a permutation of the values \(\gamma^k\left(k = 0, 1, \ldots, 6,\ \gamma = e^{\frac{2\pi i}{7}}\right)\). There are 120 tetrahedra whose edges are lines \(g\). Every line \(g\) occurs in \emph{one} tetrahedron, so these lines fall into 360 pairs of \emph{opposite lines}, which occur as opposite edges in a tetrahedron. Besides the vertices and planes of the tetrahedra, there are 840 points \(P\) and as many planes \(\pi\), each incident with three lines \(g\). Each line \(g\) is incident either with 7 points \(P\) and no plane \(\pi\) (a line \emph{of the first kind}) or with 7 planes \(\pi\) and no point \(P\) (a line \emph{of the second kind}). Two opposite lines are always of different kinds. Thus each tetrahedron has a \emph{distinguished} vertex whose three edges are of the same \NFolio{22}{516}kind. A closer examination shows that they are of the second kind, and the \emph{distinguished} face of the tetrahedron opposite the vertex accordingly contains three lines of the first kind. The distinguished vertices and planes of the 120 tetrahedra are identical with Maschke's principal points and planes.

A. Witting investigated a configuration arising from the group of \(25\,920 = 3 \cdot 40 \cdot 216\) operations\Fn{119}{I B 3 f, No. \textbf{23}, (Wiman).}\Fn{120}{Dissertation, Göttingen 1887, Math. Ann. 29 (1886), p. 168.}. The group has 40 conjugate subgroups of order \(3 \cdot 216\). Each leaves a point \(A\) and a plane \(\alpha\) fixed. There are 90 lines \(g\), each incident with four points \(A\) and four planes \(\alpha\), and paired with one another. The points \(A\), planes \(\alpha\), and lines \(g\) form a configuration \((40_{12}^9, 90_4^4, 40_9^{12})\Sic{22-9}\). There is no other configuration with this symbol. The subgroup of order \(3 \cdot 216\) belonging to a plane \(\alpha\) contains three operations (including the identity) that fix every point of \(\alpha\). Thus this subgroup gives a ternary \(G_{216}\) on \(\alpha\). The associated configuration \((12_3, 9_4)\) is formed by the configuration elements lying in \(\alpha\). The configuration \((40_{12}^9, 90_4^4, 40_9^{12})\Sic{22-9}\) has 240 diagonals \(d\), each incident with two points \(A\) and two planes \(\alpha\). The elements \(A\), \(\alpha\), \(d\) are the vertices, faces, and edges of 40 tetrahedra \(T\). Vertices and opposite faces are corresponding elements of the configuration. The faces of any such tetrahedron contain all the configuration points. We can arrange for one of the tetrahedra to be the tetrahedron of reference and for the remaining configuration points and planes to have coordinates \((0, -\varepsilon_2, \varepsilon_3, \varepsilon_4)\), \((\varepsilon_1, 0, -\varepsilon_3, \varepsilon_4)\), \((-\varepsilon_1, \varepsilon_2, 0, \varepsilon_4)\), \((\varepsilon_1, \varepsilon_2, \varepsilon_3, 0)\), where any third roots of unity (equal or different) may be substituted for \(\varepsilon_1\), \(\varepsilon_2\), \(\varepsilon_3\), \(\varepsilon_4\). Any two corresponding elements \(A\), \(\alpha\) then have conjugate complex coordinates.

\begin{center} (Completed in April 1910.) \end{center}

\setcounter{footnote}{0}\setcounter{equation}{0}\PaperStart{23}{1923}{\texorpdfstring{On the Maximal Number of Double Points in Plane Polygons with an Even Number of Sides}{On the Maximal Number of Double Points in Plane Polygons with an Even Number of Sides}}
\PaperTitle{On the Maximal Number of Double Points in Plane Polygons with an Even Number of Sides.}\SourceLine{Mathematische Zeitschrift 17 (1923), 116--129} \begin{center} \NFolio{23}{116}By\\ Ernst Steinitz in Kiel. \end{center}

The following considerations are meant to give a fuller justification for a remark about the double points of plane polygons in my Encyclopedia article “Polyeder und Raumeinteilungen.”

Let the vertices of a plane \(n\)-gon be denoted in order by \(A_i\), or simply by the index \(i\), and its edges (sides) by \(a_i = A_i A_{i+1}\). Here \(i\) is to run through all the integers, with the convention that for \(i \equiv k \;\mathrm{mod}\;n\) we have \(A_i = A_k\). Each edge \(a_i\) has two \emph{adjacent} edges: \(a_{i-1}\) and \(a_{i+1}\); each point of intersection of \(a_i\) with one of the other \(n-3\) edges counts as a \emph{double point.} Thus the number of double points --- call it \(\vartheta\) --- is the number of intersecting pairs of nonadjacent edges, and a point through which \(r\) nonadjacent edges pass counts as \(\frac{r(r-1)}{2}\) double points. To avoid any ambiguity in calculating \(\vartheta\), we shall rule out once and for all any case in which an edge \(a_i\) contains vertices other than \(A_i\) and \(A_{i+1}\). This also rules out coincident vertices or overlapping edges.

The question of the possible values of \(\vartheta\) for a given \(n\) seems to have been taken up first by R. Baltzer\Fn{1}{Eine Erinnerung an Möbius und seinen Freund Weiske. Ber. d. Kgl. Sächs. Ges. d. Wiss. zu Leipzig (1885) p. 1.}. But his short paper contains several errors. It was G. Brunel\Fn{2}{Mém. de la soc. d. sc. phys. et nat. de Bordeaux (4) \textbf{4} (1891), p. 273.} who finally corrected them and answered the question in full; but his justification for his claims is inadequate. It is easy to show that if a value of \(\vartheta\) is possible, then so is every value smaller by \NFolio{23}{117}an even number. The problem therefore comes down to finding the \emph{largest} values of \(\vartheta\), the largest even one and the largest odd one. In any case, the number \(\frac{n(n-3)}{2}\) is an upper bound for \(\vartheta\), since it is the total number of pairs of nonadjacent edges.

\emph{Suppose first that \(n\) is odd,} \(n = 2k+1\). Then it is easy to see that the upper bound \(\frac{n(n-3)}{2}\) just given is actually attained, so that there are \(n\)-gons in which any two nonadjacent edges intersect. A particularly clear figure of this kind is found among the \emph{regular star polygons.} We get it by dividing a circle into \(n = 2k+1\) equal parts and joining every pair of division points with \(k\) of these parts between them. Fig. 1 shows the case \(n = 9\). The most general way to construct an \(n\)-gon with \(\frac{n(n-3)}{2}\) double points is to draw the chain of segments \(a_0 a_1 a_2 \ldots a_{n-1}\) so that each new segment intersects all those already drawn (Baltzer). Carrying out this procedure also makes it easy to see that an \(n\)-gon with \(\frac{n(n-3)}{2} - 1\) double points is impossible, so that for values of \(\vartheta\) differing from \(\frac{n(n-3)}{2}\) by an odd number, \(\frac{n(n-3)}{2} - 3\) is an upper bound. Brunel was the first to show that this bound can be attained. Starting from the regular \(n\)-gon with \(\frac{n(n-3)}{2}\) double points, we can proceed as follows. Let \(ABCDE\) be five successive vertices (Fig. 1). Leave out the edges \(AB\) and \(DE\). This removes the \(2(n-3)-1\) double points on these edges and breaks the remaining figure into two chains, one with 2 edges and the other with \(n-4\). If we now add the segments \(AD\) and \(EB\) (dashed in \NFolio{23}{118}Fig. 1), which do not intersect each other, we again have a continuous \(n\)-gon (Fig. 2), with \(n-5\) double points on each new edge, so that for this \(n\)-gon we have
\[\vartheta = \frac{n(n-3)}{2} - (2(n-3)-1) + 2(n-5) = \frac{n(n-3)}{2} - 3.\]
All in all, then, the possible values of \(\vartheta\) are all the numbers from 0 to \(\frac{n(n-3)}{2}\) except \(\frac{n(n-3)}{2} - 1\).

\begin{center} \Fig{23-1}\qquad \Fig{23-2} \end{center}

\emph{Now suppose that \(n\) is even,} \(n = 2k\). Here the matter is not quite so simple. If we again try to reach the maximal number for \(\vartheta\) by drawing the chain \(a_0, a_1 \ldots\) so that each new segment intersects those already drawn, then, once we reach the \((n-1)\)th segment \(a_{n-2}\), we find that the initial and final points of the chain must lie on the same side of each of the lines containing the edges \(a_1, \ldots, a_{n-3}\). The last edge \(a_{n-1}\) can therefore contain no more double points, and for the polygon constructed in this way we get
\[\vartheta = 1 + 2 + \ldots + (n-3) = \frac{(n-2)(n-3)}{2}.\]

Baltzer took this value to be the maximum of \(\vartheta\) for even \(n\). It is not the maximum even for \(n = 6\); for, as Fig. 3 shows, there is a hexagon with 7 double points. Starting from this figure, Brunel saw that an \(n\)-gon with \(\frac{n(n-4)}{2} + 1\) double points is possible in general. He also noted that there is an \(n\)-gon with \(\frac{n(n-4)}{2}\) double points. For the more complicated case \(n = 4r+2\), however, it was M. Brückner who first gave a construction of such a polygon, in his well-known book \emph{Vielecke und Vielflache} (Leipzig 1909, p. 12). In the case \(n = 4r\), the regular star polygons already give a simple example. We need only divide a circle into \(n = 2k\) equal parts and join every pair of division points with \(k-1\) parts between them (Fig. 4 for \(n = 12\)). In the resulting \(n\)-gon, each vertex \(A\) has a corresponding vertex \(A'\) diametrically opposite it. The segment (the diameter) \(AA'\) is intersected by all \(n-4\) edges other than those through \(A\) and those through \(A'\). For each edge \(AB\) there is a corresponding second edge joining the opposite vertices \(A'\), \(B'\). It is the only edge not adjacent to \(AB\) that does not intersect \(AB\). So there are \(n-4\) double points on each edge, and \(\frac{n(n-4)}{2}\) \NFolio{23}{119}in all. --- All these statements still hold in the case \(n = 2k = 4r+2\), but then \(k-1\) is not relatively prime to \(n = 2k\), and the \(n\)-gon is no longer continuous; it splits into two \(k\)-gons (see Fig. 5, where \(n = 14\)). But in both cases we can go from the \(n\)-gon with \(\frac{n(n-4)}{2}\) double points to a \emph{continuous} one with \(\frac{n(n-4)}{2} + 1\) in the same way. Let \(AB\) and \(A'B'\) be two parallel sides of the \(n\)-gon, with the same notation as above (Figs. 4 and 5). If, in the case \(n = 4r\), we traverse the polygon so that we go from \(A\) first to \(B\), we traverse the parallel edge in the direction \(A'B'\); in the case \(n = 2k = 4r+2\), on the other hand, one of the two edges belongs to one \(k\)-gon and the other to the other. In both cases, after we remove the edges \(AB\), \(A'B'\), the remaining figure splits into two chains of segments. In the first case one chain ends at \(A\) and \(B'\), the other at \(A'\) and \(B\); in the second case one ends at \(A\) and \(B\), the other at \(A'\) and \(B'\). If we now add the segments \(AA'\) and \(BB'\) as new edges, we have a \emph{continuous} \(n\)-gon in both cases. Removing the edges \(AB\), \(A'B'\) costs us \(2(n-4)\) double points, whereas the two new edges, which intersect each other, add \(2(n-4)+1\) double points, so that the number is now \(\frac{n(n-4)}{2} + 1\).

\begin{center} \Fig{23-3}\qquad \Fig{23-4}\qquad \Fig{23-5} \end{center}

The lines that bisect the angles formed by \(AA'\) and \(BB'\) are axes of symmetry of the polygon. In our figures, the one that passes through the midpoints of the minor arcs \(AB'\), \(A'B\) is vertical, and the other is horizontal. In the case \(n = 4r+2\), the latter passes through two vertices \(CD\) (Fig. 7). If we traverse the \(n\)-gon starting with the edge \(AA'\), then, as we can see from the way it was formed, the vertices come in the order \(AA' \ldots BB' \ldots\) in the case \(n = 4r\), and in the order \(AA'\ldots B'B\ldots\) in the case \(n = 4r+2\). \NFolio{23}{120}Now \(AA'\) is interchanged with \(BB'\) by reflection in the horizontal axis, but with \(B'B\) by reflection in the vertical axis. It follows that in the case \(n=4r\), reflection in the horizontal axis preserves the sense of traversal, while reflection in the vertical axis reverses it; in the case \(n=4r+2\) it is just the other way around.

\begin{center} \Fig{23-6}\qquad \Fig{23-7} \end{center}

Let us now pursue the case \(n=4r+2\) further (Fig. 7). From the vertices \(C, D\) on the horizontal axis, the edges \(CE\) and \(DF\) extend on the same side of that axis; the arcs \(CF\), \(DE\) are each equal to an \(n\)th of the circumference. Reflection in the vertical axis, which preserves the sense of traversal, interchanges \(CE\) and \(DF\). We can therefore traverse the polygon so that the vertices occur in the order \(CE\ldots DF\ldots\). It follows further that we again get a \emph{continuous} \(n\)-gon if we leave out the edges \(CE\), \(DF\) and replace them with \(CD\) and \(EF\) (Fig. 8). We first lose \(2(n-4)-1\) double points, then gain \((n-4)+(n-6)\); their number is therefore now \(\frac{n(n-4)}{2}\). Now that we have shown in this way, for every even value of \(n\), that there are (continuous) \(n\)-gons with \(\frac{n(n-4)}{2}+1\) double points as well as ones with \(\frac{n(n-4)}{2}\) double points, it is easy to show, as noted above, that \(\vartheta\) can take every value from \(0\) to \(\frac{n(n-4)}{2}+1\).

\begin{center} \Fig{23-8} \end{center}

But this does not yet settle the question of the possible values of \(\vartheta\) for even \(n\). \emph{For we have in no way shown that \(\vartheta\) cannot take still larger values.} Nor did Brunel \NFolio{23}{121}directly claim that it cannot: Brückner was the first to call \(\frac{n(n-4)}{2}+1\) explicitly the \emph{maximal number} of double points; but here too no justification is given. We shall now give one.

We write \(\bar{a}_i\) for the line that contains the \(n\)-gon's edge \(a_i\). We call \(a_i\) an “\emph{inflection edge}” if the two edges adjacent to it, \(a_{i-1}\) and \(a_{i+1}\), lie on opposite sides of the line \(\bar{a}_i\), and a “\emph{distinguished edge}” if all \(n-3\) nonadjacent edges intersect \(a_i\). We assume that \(n\) is even. Then it is clear to begin with that every distinguished edge \(a_i\) must also be an inflection edge. For the chain of segments \(a_{i+2}a_{i+3}\ldots a_{i+n-2}=a_{i-2}\) contains \(n-3\) edges, an odd number, all of which intersect \(a_i\); its endpoints \(A_{i+2}\), \(A_{i-1}\), which are also the endpoints of the chain of segments \(a_{i-1}\), \(a_i\), \(a_{i+1}\), therefore lie on opposite sides of the line \(\bar{a}_i\). If \(a_i\) is an inflection edge, \(a_{i-1}\) and \(a_{i+1}\) cannot intersect each other, so neither \(a_{i-1}\) nor \(a_{i+1}\) can be a distinguished edge. Thus two adjacent edges cannot both be distinguished edges.

\emph{We now assign a definite sense of rotation to each inflection edge \(a_i\)} by imagining it turning about one of its interior points, say its midpoint, so that each of its endpoints \(A_i\), \(A_{i+1}\) moves toward the side indicated by the adjacent edge that starts there, \(a_{i-1}\) for the first and \(a_{i+1}\) for the second. The two inflection edges \(1\ 2\) and \(4\ 5\) in Fig. 3 have different senses of rotation, and the same holds for the inflection edges \(AA'\) and \(BB'\) in Figs. 6 and 7.

Now take any polygon with an even number \(n\) of edges and assume only that it contains more than one distinguished edge. Then choose any two of them, \(a_i\) and \(a_k\), \((0\leq i<k\leq n)\). \(a_i\) and \(a_k\) are not adjacent, so they must intersect. If the edges \(a_i\), \(a_k\) are left out, two chains of edges remain; suppose first that each contains at least two edges. Then the six edges \(a_{i-1}\), \(a_i\), \(a_{i+1}\); \(a_{k-1}\), \(a_k\), \(a_{k+1}\) are all distinct. The endpoints \(A_{i-1}\), \(A_{i+2}\) of the chain \(a_{i-1}\), \(a_i\), \(a_{i+1}\) lie on opposite sides of the line \(\bar{a}_i\) because \(a_i\) is an inflection edge; they lie on opposite sides of the line \(\bar{a}_k\) because \(a_k\) is intersected by \(a_{i-1}\), \(a_i\), and \(a_{i+1}\). The lines \(\bar{a}_i\) and \(\bar{a}_k\) divide the plane into four quadrants, which we label I, II, III, IV in cyclic order, so that \(A_{i-1}\) lies in I and I and II are on the same side of the line \(\bar{a}_i\). Then \(A_{i+2}\) lies in III (Fig. 9). Now consider the chain \(A_{i+2}A_{i+3}\ldots A_{k-1}\). If \(k-i=3\), it reduces to the single point \(A_{i+2}=A_{k-1}\); otherwise all the edges of the chain \NFolio{23}{122}intersect both \(a_i\) and \(a_k\), so its vertices lie alternately in III and I. In either case, \emph{\(A_{k-1}\) lies in} I \emph{or} III, \emph{according as \(k-i\) is even or odd.} Let \(U\) be the endpoint of the edge \(a_k\) on the boundary of quadrants I and II, and \(V\) its other endpoint. Since \(A_{k-1}\) and \(A_k\) lie on opposite sides of \(\bar{a}_i\), for even \(k-i\) we must have \(V=A_k\), \(U=A_{k+1}\), and for odd \(k-i\) we must have \(U=A_k\), \(V=A_{k+1}\). In either case, whichever of the two edges \(a_{k-1}\), \(a_{k+1}\) starts at \(U\) must end in III, and the one starting at \(V\) must end in I, since both edges intersect the edge \(a_i\) and lie on opposite sides of \(\bar{a}_k\). If \(S\) is the point of intersection of \(a_i\) and \(a_k\), then \(SA_i\) and \(SU\) lie on the boundary of II, and both the edge \(a_{i-1}\) leaving \(A_i\) and the edge \(a_{k-1}\) or \(a_{k+1}\) leaving \(U\) lead first into this quadrant. \emph{From this we see that the two inflection edges \(a_i\), \(a_k\) have different senses of rotation.} But the same holds, as we see at once, in the case excluded so far, when one of the two chains of edges left after removing \(a_i\) and \(a_k\) reduces to a single edge. Any two distinguished edges must therefore always have opposite senses of rotation. It follows:

\begin{center} \Fig{23-9} \end{center}

\emph{A polygon with an even number \(n\) of edges can have at most two distinguished edges, one for each sense of rotation.}

This gives us at once what we wanted to show. For at best there are two edges with \(n-3\) double points each; on each of the remaining edges there can be at most \(n-4\) double points, so that
\[\frac{2(n-3)+(n-2)(n-4)}{2}=\frac{n^2-4n+2}{2}=\frac{n(n-4)}{2}+1\]
is an upper bound for \(\vartheta\).

We now want to look a little more closely at the polygons for which \(\vartheta\) reaches its maximal value \(\frac{n(n-4)}{2}+1\). It will turn out that they all have essentially the same structure\Fn{3}{This is no longer the case even for polygons with \(\vartheta=\frac{n(n-4)}{2}\). Here, as is easy to see, there are various possibilities for the distribution of the double points; and the number of these possibilities grows without bound as \(n\) increases.}. What we have seen so far already shows that the maximal number can \NFolio{23}{123}be reached only if there are two distinguished edges, while each of the remaining edges \(a\) has exactly one nonadjacent edge \(a'\) that it does not intersect. We call \(a\) and \(a'\) \emph{conjugate edges}, and we call each of the two distinguished edges \emph{conjugate to itself}, so that every edge has its conjugate. We set \(n=2k\) and choose the labeling so that \(a_0\) is a distinguished edge. We shall then show:

\emph{\(a_r\) and \(a_{-r}\) are always conjugate edges} (so \(a_{-k}=a_k\) is the second distinguished edge).

We shall also show \emph{that every edge \(a_r\) that is not distinguished has no point in common with \(a_{-r}\) or even with the line \(\bar{a}_{-r}\).} --- First we see that the edges \(a_1\) and \(a_{-1}\) are conjugate; for they are not adjacent and do not intersect, since \(a_0\) is an inflection edge. Moreover, since \(a_0\) and \(a_2\) intersect, both edges, and hence their endpoints \(A_0\), \(A_3\), lie on the same side of the line \(\bar{a}_1\). Likewise, the endpoints \(A_3\), \(A_{-1}\) of the chain of edges \(a_3a_4\ldots a_{n-2}=a_{-2}\) lie on the same side of the line \(\bar{a}_1\). For the number \(n-4\) of edges in this chain is even and, since the chain includes neither the edge \(a_{-1}\) conjugate to \(a_1\) nor the edges \(a_0\), \(a_2\) adjacent to the latter, all its edges intersect \(a_1\). It follows that \(A_{-1}\) and \(A_0\) lie on the same side of \(\bar{a}_1\), so the edge \(a_{-1}\) does not intersect the line \(\bar{a}_1\). In exactly the same way we see that \(\bar{a}_{-1}\) cannot be intersected by \(a_1\). --- Having proved our assertions for \(r=\pm 1\), we now proceed by mathematical induction. Let \(1<r<k=\frac{n}{2}\), and suppose we have proved for \(0<s<r\) that \(a_s\) and \(a_{-s}\) are conjugate and that there is no intersection of \(\bar{a}_s\) with \(a_{-s}\) or of \(\bar{a}_{-s}\) with \(a_s\). We must now show that the same holds for \(s=r\). Now the edges of the chain
\[a_{-r+1}a_{-r+2}\ldots a_0\ldots a_{r-2}a_{r-1}\]
are conjugate in pairs (\(a_0\) to itself). \(a_r\) does not occur in it, so neither does the edge conjugate to \(a_r\). If we leave out \(a_{r-1}\), the remaining chain
\[a_{-r+1}a_{r-2}\ldots a_{r-2}\Sic{23-3}\]
contains no edge adjacent to \(a_r\) either. Since the number of its edges is even and they all intersect \(a_r\), its endpoints \(A_{-r+1}\) and \(A_{r-1}\) lie on the same side of the line \(\bar{a}_r\). The two rays (ray \(=\) half-line) from \(A_r\) that contain the edges \(a_{r-1}\) and \(a_r\) determine an angle \(\mathfrak{W}\) (Fig. 10). Since the edge \(a_{-r+1}\) is conjugate to \(a_{r-1}\), it does not intersect \(a_{r-1}\), but it does intersect \(a_r\). Hence one of the endpoints of \(a_{-r+1}\) must lie inside \(\mathfrak{W}\), and it \NFolio{23}{124}must be the endpoint \(A_{-r+1}\), since, as we saw, it lies on the same side of the line \(\bar{a}_r\) as the endpoint \(A_{r-1}\) of the edge \(a_{r-1}\). The other edge \(a_{-r}\) from \(A_{-r+1}\) must intersect \(a_{r-1}\) and therefore cannot also intersect \(a_r\). It follows that \emph{\(a_r\) and \(a_{-r}\) are conjugate.} The chain of edges with endpoints at the vertices \(A_{r+2}\), \(A_{-r}\), namely
\[a_{r+2}\, a_{r+3} \ldots a_{n-r-1} = a_{-r-1},\]
contains \(n - 2r - 2\) edges, an even number (when \(r = k - 1 = \frac{n}{2} - 1\) it reduces to the point \(A_{r+2} = A_{k+1} = A_{-r}\)). All these edges intersect \(a_r\), since the chain contains neither the conjugate edge \(a_{-r}\) nor either of the two adjacent edges. So \(A_{r+2}\) and \(A_{-r}\) lie on the same side of the line \(\bar{a}_r\). The same holds for \(A_{r-1}\) and \(A_{r+2}\), since \(a_{r-1}\) and \(a_{r+1}\) intersect, and, as we showed before, for \(A_{r-1}\) and \(A_{-r+1}\). Thus the endpoints \(A_{-r}\) and \(A_{-r+1}\) of the edge \(a_{-r}\) lie on the same side of \(\bar{a}_r\). So \(\bar{a}_r\) is not intersected by \(a_{-r}\). Likewise we show that \(\bar{a}_{-r}\) is not intersected by \(a_r\). Now that we have proved this for \(r = 1, 2, \ldots, k - 1\), it follows that the one remaining edge \(a_k = a_{-k}\) must be the second distinguished edge, conjugate to itself.

\begin{center} \Fig{23-10} \end{center}

\emph{The two distinguished edges \(a_0\), \(a_k\) are also the only inflection edges.} For if \(a_r\) is an inflection edge, \(a_{r-1}\) and \(a_{r+1}\) do not intersect and must therefore be conjugate. It follows that \(r - 1 \equiv -(r + 1)\), \(2r \equiv 0 \;\mathrm{mod}\; n = 2k\), so \(r \equiv 0\) or \(\equiv k\). --- At any vertex \(A_r\), the two edges \(a_{r-1}\), \(a_r\) that start there have conjugates \(a_{-r+1}\), \(a_{-r}\) with a common vertex \(A_{-r+1}\); we now also call the vertices \(A_r\), \(A_{-r+1}\) \emph{conjugate.}

We now prove the following theorem:

\emph{Suppose that in an open chain of segments}
\[c_{-m}\, c_{-m+1} \ldots c_0 \ldots c_{m-1}\, c_m\]
\emph{the point of intersection of the lines \(\bar{c}_r\), \(\bar{c}_{-r}\) \((r = 1 \ldots m)\) containing the segments \(c_r\), \(c_{-r}\) lies outside both segments, and that otherwise any two nonadjacent segments intersect. Adding the segment \(s\) joining the endpoints of the chain then gives a \((2m + 2)\)-gon in which the number of double points reaches the maximal value \(\frac{(2m + 2)(2m - 2)}{2} + 1\).}

\NFolio{23}{125}Obviously all we have to show is that the segment \(s\) is intersected by each of the segments \(c_{-m+1}, \ldots c_0, \ldots c_{m-1}\). Now it is clear from our assumptions that \(c_0\) is the only inflection edge of the given chain\Fn{4}{That \(c_0\) is an inflection edge at all must be assumed separately when \(m = 1\), but when \(m > 1\) it follows from the other assumptions of our theorem.}. The endpoints of the chain \(c_{-1}\, c_0\, c_1\) lie on opposite sides of the line \(\bar{c}_0\), and each of the \(2m - 2\) other segments \(c_{-m}, \ldots c_{-2}, c_2, \ldots c_m\) goes from one side of \(\bar{c}_0\) to the other. The endpoints of the whole chain therefore lie on opposite sides of \(\bar{c}_0\), that is, \(s\) intersects the line \(\bar{c}_0\). Now let \(r \neq 0\), \(-m + 1 \leq r \leq m - 1\). Then the endpoints of the chain \(c_{r-1}\, c_r\, c_{r+1}\) lie on the same side of the line \(\bar{c}_r\); the same is true of the endpoints of the segment \(c_{-r}\). Each of the remaining \(2m - 3\) segments \(c\), by contrast, goes from one side of \(\bar{c}_r\) to the other, so the endpoints of the whole chain again lie on opposite sides of \(\bar{c}_r\). --- This shows that \(s\) intersects the \(2m - 1\) \emph{lines} \(\bar{c}_r\), \((-m + 1 \leq r \leq m - 1)\); but we still have to show that \(s\) intersects the \emph{segments} \(c_r\). For this purpose we consider the lines \(\bar{c}_m\), \(\bar{c}_{-m}\). Their point of intersection \(S\) lies outside the segments \(c_m\), \(c_{-m}\). The two rays from \(S\) that contain the segments \(c_m\), \(c_{-m}\) bound a convex region (angular region) \(\mathfrak{W}\). (If \(\bar{c}_m\) and \(\bar{c}_{-m}\) do not intersect at all, then \(\mathfrak{W}\) is to stand for the region between the full lines \(\bar{c}_m\), \(\bar{c}_{-m}\).) The endpoints of the segment \(s\) lie one on the segment \(c_m\) and the other on \(c_{-m}\). Hence \(s\) lies entirely in \(\mathfrak{W}\). So do the points at which \(s\) intersects the lines \(\bar{c}_r\), \((-m + 1 \leq r \leq m - 1)\). Now every segment \(c_r\) has a point in common with \(c_m\) and a point in common with \(c_{-m}\). It follows that the part of the line \(\bar{c}_r\) that lies in the region \(\mathfrak{W}\) is contained entirely in the segment \(c_r\), and so the point of intersection of \(s\) and \(\bar{c}_r\) lies on the segment \(c_r\) too. That completes the proof.

Let us again take an \(n = 2k\)-gon with \(\frac{n(n - 4)}{2} + 1\) double points and use our earlier notation. Two conjugate vertices \(A_r\), \(A_{-r+1}\) \((1 < r < k)\) are the endpoints of the two chains of edges
\[a_{-r+1}\, a_{-r+2} \ldots a_0 \ldots a_{r-1}\]
and
\[a_r\, a_{r+1} \ldots a_k \ldots a_{n-r} = a_{-r}.\]
Each of these chains satisfies the assumptions of our last theorem; adding the edge \(s = A_r A_{-r+1}\) therefore completes each to a polygon (a \(2r\)-gon in the first case, an \((n - 2r + 2)\)-gon in the second) with the maximal number of double points. The segment \(s\) is intersected by the \(n - 4\) edges \(a\) \NFolio{23}{126}that do not pass through either of its endpoints. As we saw earlier (see Fig. 10), the four remaining edges \(a\) are arranged so that \(a_r\) and \(a_{-r+1}\) lie on one side of the line \(\bar{s} = A_r A_{-r+1}\) and \(a_{r-1}\) and \(a_{-r}\) on the other. In particular, the line \(A_{k-1} A_{-k+2}\) has \(a_{k-1}\) and \(a_{-k+2}\) on one side and \(a_{-k+1}\) and \(a_{k-2}\) on the other.

These considerations lead us to the \emph{general construction of the \(n\)-gon with maximal \(\vartheta\) for even \(n\).} We take the problem as already settled for \(n = 4\), where it is trivial, and, if a larger value of \(n\) is given, for all smaller values as well. If we label the vertices and edges of the \(n = (2k)\)-gon to be constructed as before, then the chain of segments \(a_{-k+2} \ldots a_0 \ldots a_{k-2}\), together with the segment \(s\) joining its endpoints \(A_{-k+2}\), \(A_{k-1}\), will form an \((n - 2)\)-gon with maximal \(\vartheta\), in which \(a_0\) and \(s\) are the distinguished edges. We shall therefore begin our construction by drawing any such \((n - 2)\)-gon. What remains is to choose the missing edges \(a_{-k+1}\), \(a_{k-1}\), \(a_k\) appropriately.

\begin{center} \Fig{23-11} \end{center}

The line \(\bar{s}\) containing the edge \(s\) of the \((n - 2)\)-gon consists of \(s\) and the two infinitely long pieces \(s_1\), \(s_2\) extending from \(A_{-k+2}\) and \(A_{k-1}\) (Fig. 11); it divides the plane into two half-planes \(\mathfrak{U}\) and \(\mathfrak{V}\). The vertices of the chain
\[Z = a_{-k+3} \ldots a_0 \ldots a_{k-3},\]
all of whose edges intersect \(s\), lie alternately in these half-planes, say \(A_{-k+4}, A_{-k+6}, \ldots, A_{k-2}\) in \(\mathfrak{U}\), and \(A_{-k+3}, A_{-k+5}, \ldots, A_{k-3}\) in \(\mathfrak{V}\). Imagine rays drawn from \(A_{-k+2}\) to all the vertices \(A\) in \(\mathfrak{U}\). Let \(u\) be the ray that makes the smallest angle with \(s\), and \(u'\) its opposite ray (which completes it to the line \(\bar{u}\)). The rays \(u\) and \(s + s_2\) bound a convex region \(\mathfrak{P}\), \NFolio{23}{127}and the rays \(u'\) and \(s_1\) bound the corresponding vertically opposite region \(\mathfrak{P}'\). The rays in the region \(\mathfrak{P}\) that start from \(A_{-k+2}\) intersect every edge of the chain \(Z\); but a ray that runs in \(\mathfrak{U}\) without lying in \(\mathfrak{P}\) cannot intersect the edges of \(Z\) that start at a vertex on \(u\). Thus the ray \(p\) that is to contain the edge \(a_{-k+1}\) we are constructing must belong to the region \(\mathfrak{P}\). In the same way we get a definite region \(\mathfrak{Q}\) for the rays from \(A_{k-1}\) in the half-plane \(\mathfrak{V}\) that intersect all the rays of \(Z\); it is bounded by \(s+s_1\) and a second ray \(v\), and it must also contain the ray \(q\) on which the edge \(a_{k-1}\) is to lie. We now choose the rays \(p\) and \(q\) arbitrarily in the regions \(\mathfrak{P}\) and \(\mathfrak{Q}\). If \(p', q'\) are their opposite rays, the point of intersection of the lines \(\bar{p}=p+p'\) and \(\bar{q}=q+q'\) can lie only on \(p\) and \(q'\) or on \(p'\) and \(q\). Let us assume the latter. The point of intersection \(T\) of \(p'\) and \(q\) lies (like the whole ray \(p'\)) in the region \(\mathfrak{P}'\). The ray \(q\) also runs in this region once it reaches the point \(S\) where it intersects \(u'\). But the points where \(q\) intersects the edges of the chain \(Z\), the last of which we call \(Q\), all lie on the segment \(A_{k-1}S\). For the edges of \(Z\) do not enter the region \(\mathfrak{P}'\), since each has a point in common with \(u\) and a point in common with \(s\). \emph{So \(T\) lies on the ray \(q\) \emph{beyond} \(S\).} Let \(P\) be the last point at which \(p\) intersects an edge of \(Z\). The edge \(a_{-k+1}\) that we are to put on \(p\) must intersect every edge of \(Z\), so its endpoint \(A_{-k+1}\) must lie beyond \(P\). For the same reason the endpoint \(A_k\) of \(a_{k-1}\) must lie on \(q\) beyond \(Q\). But \(A_k\) must also lie before \(T\), because \(a_{k-1}\) must not intersect the line \(\bar{a}_{-k+1}\). On the other hand, we see at once that if we choose an arbitrary point of \(p\) beyond \(P\) for \(A_{-k+1}\) and an arbitrary point between \(Q\) and \(T\) for \(A_k\), and set \(A_{-k+1}A_{-k+2}=a_{-k+1}\), \(A_{k-1}A_k=a_{k-1}\), then the chain of edges
\[a_{-k+1}\ldots a_0\ldots a_{k-1}\]
satisfies all the conditions of the theorem on p. 124, so adding the edge \(a_k=A_kA_{-k+1}\) completes it to an \(n\)-gon with maximal \(\vartheta\).

Let us now add a few more statements, which we will not justify in every detail but which follow easily from what has gone before. First, the general construction of the \(n=(2k)\)-gon with maximal \(\vartheta\) makes it easy to show that all these polygons form a single continuum; that is, any one of them can be carried over continuously into any other in such a way that it remains an \(n\)-gon with maximal \(\vartheta\) throughout the motion. And that is really what we meant above when we said that all these \(n\)-gons have the same structure. In other respects, though, there can \NFolio{23}{128}still be some differences. For example, the order of the points at which an edge is intersected by the others (for \(n\geq 8\)) is no longer fully determined, as we can see, for instance, from the edges \(3\,4\) in the two octagons in Figs. 12 and 13.

\begin{center} \Fig{23-12}\qquad \Fig{23-13}\qquad \Fig{23-14} \end{center}

The figures also vary in their outward form, but here too we can identify several features common to all our \(n\)-gons. To explain this in more detail, we begin with a few general remarks.

A polygon \(P\) (see the heptagon \(0\ldots 6\) in Fig. 14) cuts the plane into a number of regions, one of which extends to infinity while the others are bounded. If we leave out the unbounded region, we are left with a piece of the plane whose perimeter is again a polygon \(P'\) (in Fig. 14, the polygon \(0\,1'\,2'\,2\,1\,3'\,3\,4'\,5'\,5\,6\)). The vertices of \(P'\) are either vertices or double points of \(P\), but not every vertex or double point of \(P\) need be a vertex of \(P'\); they may also lie inside \(P'\) (as vertex \(4\) in the figure does). The edges of \(P'\) cannot cross, but two vertices of \(P'\) can coincide (see the vertices \(1', 5'\) in the figure). Among the vertices of \(P'\) we can distinguish \emph{reentrant} and \emph{salient} vertices. But only among those that are \emph{vertices} of \(P\) are both kinds possible (Fig. 14); the \emph{double points} of \(P\) can only be reentrant vertices of \(P'\).

Now we take the original polygon \(P\) to be an \(n=(2k)\)-gon with maximal \(\vartheta\) and return to our earlier notation. The number of sides of the corresponding polygon \(P'\) is not completely determined, as the two octagons in Figs. 12 and 13 show: for \(P'\) the first gives a 19-gon and the second a 17-gon. But the following holds in general: All vertices of \(P\) are also vertices of \(P'\), and all are salient. Two adjacent vertices of \(P'\) cannot both be vertices of \(P\). Above all: \NFolio{23}{129}\emph{The cyclic order in which the vertices of \(P\) appear in \(P'\) is completely determined.} To specify this order exactly, we make the following observations. If \(A_r, A_s\) are two vertices of the \(n\)-gon \(P\), then among the lines \(\bar{a}_i\) that pass through neither vertex there are in general some that separate \(A_r\) from \(A_s\). \emph{But for every vertex \(A_r\) there are exactly two vertices that no line \(\bar{a}_i\) separates from it.} If \(A_r\) lies on neither of the two distinguished edges, these are the two vertices adjacent (in the polygon \(P\)) to its conjugate vertex, that is, \(A_{-r}\) and \(A_{-r+2}\). But if \(A_r\) lies on a distinguished edge and so is one of the vertices \(A_0, A_1, A_k, A_{k+1}=A_{-k+1}\), then this gives only one of the two vertices we are looking for, since in this case \(A_{-r}\) or \(A_{-r+2}\) is \(A_r\) itself. To find the remaining vertex, note that when \(n\equiv 0\;\mathrm{mod}\;4\) no line \(\bar{a}_i\) separates the pair of vertices \(A_0, A_{-k+1}\), or the pair \(A_1, A_k\); whereas when \(n\equiv 2\;\mathrm{mod}\;4\) the same holds for the pairs \(A_0, A_k\) and \(A_1, A_{-k+1}\). If we now join every pair of vertices that no line \(\bar{a}_i\) separates, we get a continuous \(n\)-gon \(P''\) (dashed in Fig. 13), and the order of its vertices is the same as the order in which they appear among the vertices of \(P'\). The edges of \(P''\) run entirely in the exterior of \(P'\), and each cuts a convex polygon off from this region. The polygon \(P''\) need not be convex (Fig. 13), but it has no double points. This is easy to see if we imagine the plane cut up by the lines \(\bar{a}_i\). Each edge of \(P''\) runs entirely in one of the resulting regions, but each in a different one.

Breslau, October 24, 1919.

\begin{center} (Received September 21, 1922.) \end{center}

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{German–English glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{German–English glossary}
\noindent Each entry links to an example in both texts. The two numbers on the right are pages of this reader. The reference below the terms links to a \Go{sources}{work in English} that uses the term or explains the concept. Where that work has another word, the word stands in parentheses.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{German term}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
\newcommand{\TermRow}[7]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{5pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright\foreignlanguage{ngerman}{\Go{de-example-#1}{\bfseries\strut#2}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-example-#1}{\itshape\strut#3}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{de-example-#1}{\PageFor{de-example-#1}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-example-#1}{\PageFor{en-example-#1}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent Paper~#4\enspace\textcolor{Hairline}{/}\enspace\Go{ref-#5}{[#5] #6}, #7\strut\par\endgroup
\vskip 5pt\Rule\end{minipage}\par\penalty0}

\vfill
\TermRow{1}{Abel'sche Gruppe}{Abelian group}{5}{1}{Burnside}{\S\,36}
\vfill
\TermRow{2}{Abschnitt}{segment, initial segment}{10}{3}{Cantor, trans. Jourdain}{\S\,13, p.~141}
\vfill
\TermRow{3}{ähnlich}{similar}{10}{3}{Cantor, trans. Jourdain}{\S\,7, p.~112}
\vfill
\TermRow{4}{algebraisch abgeschlossen}{algebraically closed}{10}{17}{Milne}{p.~25}
\vfill
\TermRow{5}{algebraisch abhängig}{algebraically dependent}{10}{17}{Milne}{Ch. 9, pp.~113--114}
\vfill
\TermRow{6}{alternirende Function}{alternating function}{5}{19}{Netto, trans. Cole}{p.~13}
\vfill
\TermRow{7}{Auswahlprinzip}{principle of choice}{10}{22}{Roquette}{p.~10 (axiom of choice)}
\vfill
\TermRow{8}{bedingt konvergente Reihe}{conditionally convergent series}{13}{9}{Głąb and Marchwicki}{p.~1}
\vfill
\TermRow{9}{bestes Polyeder}{best polyhedron}{17}{18}{Musin}{\S\,5, pp.~7--8}
\vfill
\TermRow{10}{Charakteristik}{characteristic}{10}{17}{Milne}{p.~9}
\vfill
\TermRow{11}{Charakteristik (einer Mannigfaltigkeit)}{characteristic (of a manifold)}{9}{24}{Veblen}{Ch. II, \S\,31, p.~54}
\vfill
\TermRow{12}{Configuration}{configuration}{1}{23}{Veblen and Young}{\S\,15, p.~38}
\vfill
\TermRow{13}{Deckoperation}{symmetry operation}{16}{10}{Hilton}{p.~33}
\vfill
\TermRow{14}{Determinantenteiler, Determinantentheiler}{determinantal divisor}{11}{6}{Ensenbach}{p.~2}
\vfill
\TermRow{15}{Differentialquotient}{differential quotient}{4}{11}{Hobson}{p.~38 (differential coefficient)}
\vfill
\TermRow{16}{Differenzenquotient}{difference quotient}{4}{11}{Hobson}{\S\,277, p.~354 (incrementary ratio)}
\vfill
\TermRow{17}{Doppelelement}{double element}{1}{23}{Veblen and Young}{p.~68}
\vfill
\TermRow{18}{Drehspiegelung}{rotary reflection}{16}{10}{Hilton}{p.~33 (rotatory-reflexion)}
\vfill
\TermRow{19}{dreikantig}{trihedral}{16}{7}{Euclid, trans. Heath}{Book XI, note on Def. 11, p.~264}
\vfill
\TermRow{20}{einfache Erweiterung}{simple extension}{10}{17}{Milne}{p.~16}
\vfill
\TermRow{21}{einschreibbar}{inscribable}{18}{12}{Hodgson, Rivin and Smith}{p.~2}
\vfill
\TermRow{22}{einseitig}{one-sided}{7}{24}{Veblen}{Ch. II, p.~51}
\vfill
\TermRow{23}{Elementarteiler}{elementary divisor}{11}{6}{Ensenbach}{p.~2}
\vfill
\TermRow{24}{erzeugende Operation}{generating operation}{5}{1}{Burnside}{\S\,18}
\vfill
\TermRow{25}{Flächenwinkel}{dihedral angle}{16}{7}{Euclid, trans. Heath}{Book XI, note on Def. 11, p.~264}
\vfill
\TermRow{26}{Fundamentalbereich}{fundamental region}{16}{14}{Klein, trans. Morrice}{Ch. I, \S\,10, p.~23 (fundamental domain)}
\vfill
\TermRow{27}{Fundamentalreihe}{fundamental sequence}{4}{3}{Cantor, trans. Jourdain}{\S\,10, p.~128 (fundamental series)}
\vfill
\TermRow{28}{Fundamentalsatz der konvexen Typen}{fundamental theorem of convex types}{16}{8}{Grünbaum}{p.~3}
\vfill
\TermRow{29}{gebrochenes Ideal}{fractional ideal}{11}{16}{Milne}{Ch. 3, p.~52}
\vfill
\TermRow{30}{gemischte Volumina}{mixed volumes}{16}{13}{Hug and Weil}{\S\,3.3, p.~77}
\vfill
\TermRow{31}{gleicheckig}{isogonal}{16}{8}{Grünbaum}{p.~4}
\vfill
\TermRow{32}{gleichflächig}{isohedral}{16}{8}{Grünbaum}{p.~4}
\vfill
\TermRow{33}{gleichmässig stetig}{uniformly continuous}{4}{11}{Hobson}{\S\,217, p.~274}
\vfill
\TermRow{34}{größter gemeinsamer Teiler}{greatest common divisor}{12}{20}{Noether, trans. Berlyne}{\S\,1, p.~7}
\vfill
\TermRow{35}{Halbraum}{half-space}{13}{13}{Hug and Weil}{p.~14}
\vfill
\TermRow{36}{homöomorph}{homeomorphic}{9}{24}{Veblen}{Ch. I, p.~3}
\vfill
\TermRow{37}{Idealklasse}{ideal class}{11}{16}{Milne}{Ch. 3, p.~52}
\vfill
\TermRow{38}{Indikatrix}{indicatrix}{9}{24}{Veblen}{Ch. V, \S\,10, p.~136}
\vfill
\TermRow{39}{Integritätsbereich}{integral domain}{10}{17}{Milne}{p.~7}
\vfill
\TermRow{40}{inzident}{incident}{9}{24}{Veblen}{Ch. I, p.~4}
\vfill
\TermRow{41}{irreduzibles System}{irreducible system}{10}{17}{Milne}{Definition 9.8, p.~115 (transcendence basis)}
\vfill
\TermRow{42}{isoperimetrisch}{isoperimetric}{17}{18}{Musin}{\S\,5, p.~7}
\vfill
\TermRow{43}{\(K\)-Polyeder}{\(K\)-polyhedron}{16}{8}{Grünbaum}{p.~3}
\vfill
\TermRow{44}{kleinstes gemeinsames Vielfaches}{least common multiple}{12}{20}{Noether, trans. Berlyne}{\S\,2, p.~9}
\vfill
\TermRow{45}{Kolonnenklasse}{column class}{11}{6}{Ensenbach}{p.~2}
\vfill
\TermRow{46}{konvexer Körper}{convex body}{15}{13}{Hug and Weil}{Ch. 3, p.~63}
\vfill
\TermRow{47}{Körper}{field}{10}{17}{Milne}{Definition 1.1, p.~8}
\vfill
\TermRow{48}{Kräfteplan}{force diagram}{16}{5}{Cremona, trans. Beare}{\S\,30, p.~148 (diagram of forces)}
\vfill
\TermRow{49}{Leitschar}{opposite regulus}{6}{23}{Veblen and Young}{\S\,103, p.~299 (conjugate regulus)}
\vfill
\TermRow{50}{Lindelöfsche Bedingung}{Lindelöf condition}{18}{18}{Musin}{Theorem 5.1, p.~7}
\vfill
\TermRow{51}{linear unabhängig}{linearly independent}{13}{2}{Bôcher}{\S\,12, p.~35}
\vfill
\TermRow{52}{Mächtigkeit}{power}{10}{3}{Cantor, trans. Jourdain}{\S\,1, p.~85}
\vfill
\TermRow{53}{Mannigfaltigkeit}{manifold}{9}{24}{Veblen}{Ch. II, p.~47}
\vfill
\TermRow{54}{mehrstufig isomorph}{multiply isomorphic}{16}{1}{Burnside}{\S\,28}
\vfill
\TermRow{55}{Modul}{module}{3}{20}{Noether, trans. Berlyne}{\S\,9, p.~37 (modules relative to a ring)}
\vfill
\TermRow{56}{normale Erweiterung}{normal extension}{10}{17}{Milne}{Definition 3.7, p.~37}
\vfill
\TermRow{57}{Nullsystem}{null system}{6}{23}{Veblen and Young}{\S\,108, p.~324}
\vfill
\TermRow{58}{Ordnungszahl}{ordinal number}{10}{3}{Cantor, trans. Jourdain}{\S\,14, pp.~151--153}
\vfill
\TermRow{59}{Polarsystem}{polar system}{6}{23}{Veblen and Young}{\S\,104, p.~300}
\vfill
\TermRow{60}{primitives Element}{primitive element}{10}{17}{Milne}{Ch. 5, p.~61}
\vfill
\TermRow{61}{Primkörper}{prime field}{10}{17}{Milne}{p.~9}
\vfill
\TermRow{62}{Punktreihe}{point-row}{1}{15}{Lehmer}{\S\S\,7--8}
\vfill
\TermRow{63}{Rang}{rank}{11}{6}{Ensenbach}{p.~2}
\vfill
\TermRow{64}{Raumgitter}{space lattice}{16}{10}{Hilton}{p.~115}
\vfill
\TermRow{65}{räumliche Ecke}{solid angle}{16}{7}{Euclid, trans. Heath}{Book XI, Def. 11, p.~261}
\vfill
\TermRow{66}{regelmäßiges Sternpolyeder}{regular star polyhedron}{16}{4}{Cayley}{pp.~81--85 (great and small stellated dodecahedra, great dodecahedron, great icosahedron)}
\vfill
\TermRow{67}{Regelschar}{regulus}{6}{23}{Veblen and Young}{\S\,103, p.~298}
\vfill
\TermRow{68}{Restklasse}{residue class}{10}{20}{Noether, trans. Berlyne}{p.~5}
\vfill
\TermRow{69}{reziprok}{reciprocal}{16}{5}{Cremona, trans. Beare}{pp.~119--131 (reciprocal figures)}
\vfill
\TermRow{70}{Simplex}{simplex}{15}{13}{Hug and Weil}{p.~18}
\vfill
\TermRow{71}{Strahlbüschel}{pencil of rays}{1}{15}{Lehmer}{\S\S\,7--8}
\vfill
\TermRow{72}{Strahlenkongruenz, Kongruenz}{line congruence}{6}{23}{Veblen and Young}{\S\,107, p.~312 (linear congruence)}
\vfill
\TermRow{73}{Strahlsystem}{ray system}{14}{13}{Hug and Weil}{p.~61 (convex cones)}
\vfill
\TermRow{74}{Stützebene}{supporting plane}{13}{13}{Hug and Weil}{p.~31 (supporting hyperplane)}
\vfill
\TermRow{75}{transzendent}{transcendental}{10}{17}{Milne}{p.~18}
\vfill
\TermRow{76}{Transzendenzgrad}{transcendence degree}{10}{17}{Milne}{Ch. 9, p.~114}
\vfill
\TermRow{77}{Typus}{type}{16}{8}{Grünbaum}{p.~3}
\vfill
\TermRow{78}{Umgebung}{neighborhood}{13}{11}{Hobson}{\S\,51, p.~67}
\vfill
\TermRow{79}{umschreibbar}{circumscribable}{18}{12}{Hodgson, Rivin and Smith}{p.~2}
\vfill
\TermRow{80}{unimodular}{unimodular}{3}{2}{Bôcher}{p.~83}
\vfill
\TermRow{81}{vertauschbar}{permutable}{5}{1}{Burnside}{\S\,10}
\vfill
\TermRow{82}{Vierkant}{complete four-edge}{6}{21}{Reye, trans. Holgate}{pp.~33--36}
\vfill
\TermRow{83}{Vierseit, vollständiges Vierseit}{complete quadrilateral}{7}{23}{Veblen and Young}{p.~44}
\vfill
\TermRow{84}{vollkommen, unvollkommen}{perfect, imperfect}{10}{17}{Milne}{p.~33 (perfect fields)}
\vfill
\TermRow{85}{von der ersten Art}{of the first kind}{10}{17}{Milne}{Definitions 2.22 and 3.6, pp.~33, 37 (separable)}
\vfill
\TermRow{86}{wohlgeordnet}{well-ordered}{10}{3}{Cantor, trans. Jourdain}{\S\,12, p.~137}
\vfill
\TermRow{87}{Wurzelelement}{root element}{10}{17}{Milne}{p.~39 (purely inseparable extensions)}
\vfill
\TermRow{88}{Zusammenhangszahl}{connectivity number}{16}{24}{Veblen}{Ch. II, p.~50 (connectivity)}
\vfill\clearpage
\Drop{symbols}{0}{Notation in the papers}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation in the papers}
\noindent Each paper keeps its own notation in both languages. The entries below explain signs that recur, that differ between the papers, or that are now written in another way. The two links on the right open the printed page on which the sign is introduced.\par
\newcommand{\UseSymbol}[4]{\par\addvspace{10pt}\noindent\begin{minipage}{\linewidth}
\raggedright\noindent{\color{Ink}\large #3}\hfill{\sffamily\small Paper #1\quad\Go{de-f-#1-#2}{Original #2}\quad\Go{en-f-#1-#2}{English #2}}\par\smallskip
#4\par\vskip 8pt\Rule\end{minipage}\par}
\Subhead{Conventions of this edition}
\noindent Words that the prints stress by spaced letters or by italics stand in italics. Names of persons, which the prints often space as well, stand in ordinary type. The old spelling (\emph{giebt}, \emph{Theiler}, \emph{Classe}) and the variants within a paper are kept. The signs \(\leq\) and \(\geq\) have the form of the prints, and the low point of multiplication appears as a raised one. Greek capitals that look like Latin letters are upright, as in \(\Alpha,\Beta,\Epsilon,\Kappa\), while Latin capitals are slanted. A small circle marks a \Go{misprints}{misprint of the original}. Slips of punctuation are corrected without a mark. In the translation the circle appears only where the misprint can be seen there.\par\smallskip
\noindent The Fraktur capitals are \(\mathfrak A\)~(A), \(\mathfrak B\)~(B), \(\mathfrak C\)~(C), \(\mathfrak D\)~(D), \(\mathfrak E\)~(E), \(\mathfrak F\)~(F), \(\mathfrak G\)~(G), \(\mathfrak H\)~(H), \(\mathfrak I\)~(I), \(\mathfrak J\)~(J), \(\mathfrak K\)~(K), \(\mathfrak L\)~(L), \(\mathfrak M\)~(M), \(\mathfrak N\)~(N), \(\mathfrak P\)~(P), \(\mathfrak R\)~(R), \(\mathfrak S\)~(S), \(\mathfrak T\)~(T), \(\mathfrak U\)~(U), \(\mathfrak V\)~(V), \(\mathfrak W\)~(W).\par
\Subhead{Configurations and groups}
\UseSymbol{1}{5}{Cf., Cff.\ \(n_3\)}{Abbreviations of \emph{configuration} and \emph{configurations}. A configuration \(n_3\) consists of \(n\) points and \(n\) lines, with three of the points on each line and three of the lines through each point.}
\UseSymbol{1}{11}{\(\Col{1}{3}{10}\)}{The points of a configuration are numbered. Three numbers one below the other denote the line that contains these three points. A scheme of columns lists the lines.}
\UseSymbol{1}{7}{\(\mathfrak A,\ \mathfrak a_0\quad A,\ a_0\)}{In the proofs Fraktur letters denote points and systems of points. The italic letters denote the corresponding lines and systems of lines.}
\UseSymbol{5}{81}{\(\displaystyle \alpha\cdot\beta=\sum_{\pi}t(\pi;\alpha,\beta)\cdot\pi\)}{The letters denote finite abelian groups. The coefficient \(t(\pi;\alpha,\beta)\) is the number of subgroups of \(\pi\) that are isomorphic to \(\alpha\) with quotient isomorphic to \(\beta\). For groups whose order is a power of a prime these numbers are now called Hall numbers, and their expressions as polynomials in the prime Hall polynomials.}
\clearpage
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Modules and systems of numbers}
\UseSymbol{3}{2}{\(\operatorname{Nm} A,\quad \operatorname{Dg}(a_1\mid\cdots\mid a_n),\quad E,\ E_+\)}{The \emph{norm} of a square system of integers is the absolute value of its determinant. \(\operatorname{Dg}\) denotes a diagonal system. The letter \(E\) always stands for a unimodular system, that is, one of norm \(1\), and \(E_+\) for one of determinant \(+1\).}
\UseSymbol{3}{3}{\(\Alpha=\operatorname{Cl}(a_1\mid a_2\mid\cdots\mid a_n)\)}{Two rectangular systems belong to the same class if each arises from the other by multiplication with unimodular systems. A Greek capital denotes a class. The invariants \(a_1,\ldots,a_n\) are the elementary divisors, each a divisor of the next.}
\UseSymbol{3}{6}{\(\mathfrak a=\operatorname{Md}(\alpha_1,\ldots,\alpha_r)\)}{\(\operatorname{Md}\) denotes the module with the given basis. Here a basis is a finite system of generators, which may be linearly dependent. The same sign before a rectangular system denotes the module generated by its rows.}
\UseSymbol{3}{4}{\((\Alpha,\Beta),\ [\Alpha,\Beta]\quad (\mathfrak a,\mathfrak b),\ [\mathfrak a,\mathfrak b]\)}{Round brackets denote the greatest common divisor in papers 3, 11 and 12. Square brackets denote the least common multiple in paper~3 and a type in paper~12. Following Dedekind, a module contained in another is \emph{divisible} by it. The greatest common divisor of two modules is therefore their sum, the least common multiple their intersection. In \Go{de-f-15-22}{paper~15, p.~22} (\Go{en-f-15-22}{English}) the brackets have the opposite meaning. There \((\mathrm A,\mathrm B)\) is the intersection and \([\mathrm A,\mathrm B]\) the smallest module containing both.}
\UseSymbol{3}{29}{\((|\Alpha_1,\ldots,\Alpha_s|),\quad [|\Alpha_1,\ldots,\Alpha_s|]\)}{The limiting divisor and the limiting multiple of the classes. Modules are taken from the given classes, one from each. Among the classes of their greatest common divisors there is one that divides all others, the limiting divisor. Among the classes of their least common multiples there is one that is divisible by all others, the limiting multiple.}
\UseSymbol{3}{12}{\(\underset{p}{\mathfrak a},\quad \underset{p}{\Alpha}\)}{The component that belongs to the prime \(p\).}
\UseSymbol{3}{27}{\(\psi(\Alpha),\ \chi(\Alpha),\ t(\Alpha\mid\Beta),\ v(\Alpha\mid\Beta),\ \bar\gamma,\ \bar\delta\)}{These functions count modules. \(\psi(\Alpha)\) is the number of modules in the class \(\Alpha\) (\Go{de-f-3-10}{p.~10}), \(\chi(\Alpha)\) the number of isomorphic relations between two modules of the class (\Go{de-f-3-19}{p.~19}), \(t(\Alpha\mid\Beta)\) the number of divisors in \(\Beta\) of a module in \(\Alpha\), and \(v(\Alpha\mid\Beta)\) the number of multiples in \(\Alpha\) of a module in \(\Beta\). The functions with a bar count systems of modules, one from each given class, with a prescribed least common multiple (\Go{de-f-3-28}{p.~28}) or greatest common divisor (\Go{de-f-3-29}{p.~29}).}
\UseSymbol{3}{24}{\(g(x;n,m),\quad \vartheta(x;n)\)}{\(g(x;n,m)\) is the Gaussian binomial coefficient, now often written \(\tbinom{n}{m}_{x}\). The function \(\omega\) introduced on \Go{de-f-3-46}{p.~46} (\Go{en-f-3-46}{English}) is a sum of products of such coefficients.}
\UseSymbol{11}{329}{\(\operatorname{Kl.}\mathfrak a,\ \operatorname{Zkl.}A,\ \operatorname{Kkl.}A,\ \operatorname{Rg.}A\)}{Abbreviations of \emph{Klasse}, \emph{Zeilenklasse}, \emph{Kolonnenklasse} and \emph{Rang}. They denote the ideal class of \(\mathfrak a\), the row class and column class of a rectangular system and its rank. The translation keeps them, since they stand in the formulas. The class of a module in this sense is now called its Steinitz class.}
\UseSymbol{11}{331}{\(\mathfrak d_k,\quad \mathfrak e_k\)}{The \(k\)th determinantal divisor and the \(k\)th elementary divisor. They are ideals of the field, with \(\mathfrak e_1=\mathfrak d_1\) and \(\mathfrak e_k=\mathfrak d_k/\mathfrak d_{k-1}\).}
\UseSymbol{12}{300}{\(\overline{\sigma},\quad \overline{\mathfrak A},\quad \mathfrak m\cdot\overline{\mathfrak A}\)}{\(\overline\sigma\) is the fundamental module of rank \(1\) that consists of all rows with integral elements proportional to \(\sigma\). A bar over a module denotes a fundamental module. Every module has the form \((\mathfrak a_1\overline\sigma_1,\ldots,\mathfrak a_r\overline\sigma_r)\) with ideals \(\mathfrak a_i\).}
\UseSymbol{12}{305}{\(\mathfrak A|\mathfrak M\)}{Read “\(\mathfrak A\) with respect to \(\mathfrak M\)”. The sign is first used for relative bases and relative ranks. On \Go{de-f-12-318}{p.~318} (\Go{en-f-12-318}{English}) \(\mathfrak J|\mathfrak M\) denotes the system of residue classes, now written \(\mathfrak J/\mathfrak M\).}
\UseSymbol{12}{321}{\(\mathfrak J',\ \mathfrak J'_{\mathfrak p},\ [\mathfrak J],\ T_{\mathfrak a},\ U_{r,\varkappa}\)}{An \emph{ideal system} \(\mathfrak J\) is what is now called a module over the ring of integers of the field. \(\mathfrak J'\) is the subsystem of its elements of nonzero order (the torsion submodule), \(\mathfrak J'_{\mathfrak p}\) a primary component of it. \([\mathfrak J]\) is the type of \(\mathfrak J\) (\Go{de-f-12-323}{p.~323}). \(T_{\mathfrak a}\) denotes the type with one basis element of order \(\mathfrak a\) (\Go{de-f-12-329}{p.~329}), and \(U_{r,\varkappa}\) the type of a module of rank \(r\) and class \(\varkappa\) (\Go{de-f-12-337}{p.~337}).}
\clearpage
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Fields}
\UseSymbol{10}{176}{\(\mathfrak K(\mathfrak S),\quad \mathfrak J[\mathfrak S]\)}{Round brackets denote adjunction to a field, square brackets adjunction to an integral domain (\Go{de-f-10-177}{p.~177}). \(\mathfrak K[x]\) is the domain of the integral functions of \(x\), that is, of the polynomials with coefficients in \(\mathfrak K\).}
\UseSymbol{10}{199}{\([\mathfrak L:\mathfrak K],\quad [j:\mathfrak K]\)}{The degree of the finite extension \(\mathfrak L\) and, on \Go{de-f-10-196}{p.~196} (\Go{en-f-10-196}{English}), the degree of the element \(j\), both with respect to \(\mathfrak K\).}
\UseSymbol{10}{181}{\(\mathfrak P_0,\ \mathfrak P_p,\ \mathfrak E_{p,n},\ \mathfrak A_0\)}{Types of fields. \(\mathfrak P_0\) and \(\mathfrak P_p\) are the prime fields of characteristic \(0\) and \(p\), \(\mathfrak E_{p,n}\) the finite field with \(p^n\) elements (\Go{de-f-10-247}{p.~247}), \(\mathfrak A_0\) the field of all algebraic numbers (\Go{de-f-10-261}{p.~261}).}
\UseSymbol{10}{250}{\(G\)-Zahl}{A product \(q_1^{\varkappa_1}q_2^{\varkappa_2}q_3^{\varkappa_3}\cdots\) over all primes in which each exponent may be \(0\), a natural number or \(\infty\). The letter \(G\) stands for \emph{Grad} (degree). These numbers measure the degree of an infinite algebraic extension of \(\mathfrak P_p\). They are now called supernatural numbers or Steinitz numbers.}
\UseSymbol{10}{225}{\(\mathfrak K^{p},\quad \mathfrak K^{p^{-1}},\quad a^{p^{-n}}\)}{The field of the \(p\)th powers, the field of the \(p\)th roots, and the \(p^n\)th root of \(a\) in a field of characteristic \(p\).}
\UseSymbol{10}{231}{von der ersten Art}{An irreducible function or an algebraic element is \emph{of the first kind} if the function has only simple zeros. This is now called \emph{separable}. An element some \(p^n\)th power of which lies in \(\mathfrak K\) is a \emph{root element} (\Go{de-f-10-229}{p.~229}), now called purely inseparable. The number \(n\) of the \emph{reduced degree} is the separable degree.}
\UseSymbol{10}{269}{\(\{a_\nu\}\quad(0\leq\nu<\sigma)\)}{A well-ordered system. The index runs through all ordinal numbers less than the ordinal number \(\sigma\) of the system.}
\UseSymbol{10}{193}{irreduzibel in \(\mathfrak K\)}{The paper says that a function is \emph{from} \(\mathfrak K\) (\emph{aus} \(\mathfrak K\)) if its coefficients belong to \(\mathfrak K\), and that it is irreducible \emph{in} \(\mathfrak K\). The translation keeps both.}
\clearpage
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Analysis situs, series and convex systems}
\UseSymbol{9}{31}{\(\mathfrak M^{(n)},\quad (a,b),\quad [a]\)}{An upper index in parentheses gives the dimension of a manifold. \((a,b)\) is \(1\) if the elements \(a\) and \(b\) are incident and \(0\) if they are not. \([a]\) is the dimension of the element \(a\) (\Go{de-f-9-32}{p.~32}).}
\UseSymbol{9}{32}{\(C=\sum_a(-1)^{[a]}\)}{The \emph{characteristic} of a manifold, now called its Euler characteristic.}
\UseSymbol{13}{132}{\(\gamma=c_1\varepsilon_1+\cdots+c_n\varepsilon_n\)}{In papers 13--15 a \emph{complex number} is a number formed from \(n\) units with real coefficients. It also denotes a point of a space of \(n\) dimensions. Greek letters denote complex numbers and systems of them, Latin letters real numbers. The letters \(\mathrm A,\mathrm B,\mathrm M,\mathrm P\) are Greek capitals.}
\UseSymbol{13}{134}{\(\alpha\beta=a_1b_1+\cdots+a_nb_n\)}{The product of two complex numbers is a real number, now called the scalar product. The square root of \(\alpha^2\) is the absolute value \(|\alpha|\) (\Go{de-f-13-140}{p.~140}).}
\UseSymbol{13}{150}{\(\overline{\mathrm Z},\quad \Gamma_*\)}{\(\overline{\mathrm Z}\) is the smallest convex point set that contains \(\mathrm Z\). The star denotes the system of all partial sums, that is, of the sums of all finite subsystems of \(\Gamma\) (\Go{de-f-13-159}{p.~159}).}
\UseSymbol{13}{144}{Schranke, Grenze}{An \emph{obere Schranke} is any upper bound. The \emph{obere Grenze} is the least of them.}
\UseSymbol{14}{30}{\(f(\alpha,x),\quad g(\alpha)\)}{\(f(\alpha,x)\) is the sum of the absolute values of those terms whose direction makes an angle of at most \(x\) with \(\alpha\). The directions with \(g(\alpha)=0\) are the \emph{principal directions} of the series.}
\UseSymbol{15}{22}{\(\{\mathrm A,\Gamma\},\quad \{\mathrm A,\Gamma\}_1,\quad \{\mathrm A,\Gamma\}_2\)}{The system of the modules between \(\mathrm A\) and \(\Gamma\), read as elements of a projective space. The lower index distinguishes the two kinds of linear systems (\Go{de-f-15-23}{p.~23}).}
\UseSymbol{15}{33}{\(T(\alpha_1,\ldots\alpha_r),\quad \mathrm A^*\)}{\(T\) denotes the system of all sums \(c_1\alpha_1+\cdots+c_r\alpha_r\) with coefficients that are not negative. In the projective space it stands for a simplex. \(\mathrm A^*\) is the module complementary to \(\mathrm A\) (\Go{de-f-15-30}{p.~30}).}
\UseSymbol{15}{46}{\(\mathfrak E_n,\quad \mathfrak P_n\)}{The Euclidean and the projective space of \(n\) dimensions.}
\clearpage
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Polyhedra}
\UseSymbol{16}{21}{\(e,\ k,\ f\)}{The numbers of vertices (\emph{Ecken}), edges (\emph{Kanten}) and faces (\emph{Flächen}). The translation keeps the letters. The characteristic \(e-k+f\) is denoted by \(c\) (\Go{de-f-16-22}{p.~22}).}
\UseSymbol{16}{6}{\(a\), Art}{Following Wiener, the \emph{species} \(a\) of a polygon counts how many times the direction turns round when the polygon is described once. The capital \(A\) denotes the species of a polyhedron (\Go{de-f-16-32}{p.~32}).}
\UseSymbol{16}{5}{V.\ u.\ V.}{Short for M.~Brückner, \emph{Vielecke und Vielflache, Theorie und Geschichte}, Leipzig 1900. References of the form III~A~B~3 point to other articles of the \emph{Encyklopädie der mathematischen Wissenschaften}, and \emph{Nr.} to the numbered sections of this one.}
\UseSymbol{16}{59}{\(\mathfrak C=\mathfrak E+\mathfrak K+\mathfrak F\)}{An ordered complex with its systems of vertices, edges and faces.}
\UseSymbol{16}{71}{\(K\)-Polyeder}{An Eulerian polyhedron without overlapping elements. Section~34 states that every such type can be realized as a convex polyhedron. This is the theorem now named after Steinitz.}
\UseSymbol{16}{79}{\(\omega_i,\quad \omega'_i\)}{The operations in the proof that every \(K\)-polyhedron can be realized as a convex polyhedron. \(\omega_i\) cuts off a three-sided vertex, and \(\omega'_i\) is the dual operation.}
\UseSymbol{16}{108}{\(\mathfrak D,\ \mathfrak O,\ \mathfrak I\)}{The three main classes of the finite groups of motions, named after dihedron, octahedron and icosahedron. The lower index of \(\mathfrak D_n\) is the number of vertices of the dihedron.}
\UseSymbol{16}{98}{\(s_1\mathfrak K_1+\cdots+s_p\mathfrak K_p,\quad V_{ikl}\)}{The linear combination of point sets, now called the Minkowski sum, and the mixed volumes of convex bodies.}
\UseSymbol{16}{128}{\(R_n,\quad H_n\)}{The Euclidean and the hyperbolic space of \(n\) dimensions.}
\UseSymbol{17}{129}{\(\varkappa=F^3/V^2\)}{\(F\) is the surface area and \(V\) the volume. A solid is \emph{better} than another if its value of \(\varkappa\) is smaller. \(A_n\), \(B_n\) and \(C_n\) are the values for the best pyramid and the best prism with \(n\) sides and for the best bipyramid with \(2n\) triangles (\Go{de-f-17-131}{p.~131}), \(S_m\) the value for the best antiprism (\Go{de-f-17-136}{p.~136}).}
\UseSymbol{18}{140}{(46)}{Papers 17 and 18 are two parts of one work. The sections, formulas and figures of the second part continue the numbering of the first.}
\clearpage
\Drop{sources}{0}{References for the glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{References for the glossary}
\noindent The numbers after each reference lead back to the glossary entries that cite it.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize Entries\enspace #3\strut}}\par\vskip 7pt\Rule\end{minipage}\par}
\GRef{1}{William Burnside, Theory of Groups of Finite Order, Cambridge University Press 1897, Project Gutenberg eBook 40395.\enspace\href{https://www.gutenberg.org/ebooks/40395}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1},\enspace \Go{g-24}{24},\enspace \Go{g-54}{54},\enspace \Go{g-81}{81}}
\GRef{2}{Maxime Bôcher, Introduction to Higher Algebra, Macmillan, New York 1907.}{\Go{g-51}{51},\enspace \Go{g-80}{80}}
\GRef{3}{Georg Cantor, Contributions to the Founding of the Theory of Transfinite Numbers, translated by Philip E. B. Jourdain, Open Court, Chicago and London 1915.\enspace\href{https://archive.org/details/contributionstof00cant}{\sffamily\footnotesize [Online]}}{\Go{g-2}{2},\enspace \Go{g-3}{3},\enspace \Go{g-27}{27},\enspace \Go{g-52}{52},\enspace \Go{g-58}{58},\enspace \Go{g-86}{86}}
\GRef{4}{Arthur Cayley, On Poinsot's Four New Regular Solids (1859), The Collected Mathematical Papers IV, Cambridge University Press 1891, no. 241.\enspace\href{https://archive.org/details/collectedmathema04cayluoft}{\sffamily\footnotesize [Online]}}{\Go{g-66}{66}}
\GRef{5}{Luigi Cremona, Graphical Statics, Two Treatises on the Graphical Calculus and Reciprocal Figures in Graphical Statics, translated by Thomas Hudson Beare, Clarendon Press, Oxford 1890.\enspace\href{https://archive.org/details/graphicalstatics00cremuoft}{\sffamily\footnotesize [Online]}}{\Go{g-48}{48},\enspace \Go{g-69}{69}}
\GRef{6}{Marc Ensenbach, Determinantal Divisors of Products of Matrices over Dedekind Domains, arXiv:0904.0524v1, 2009.\enspace\href{https://arxiv.org/abs/0904.0524v1}{\sffamily\footnotesize [Online]}}{\Go{g-14}{14},\enspace \Go{g-23}{23},\enspace \Go{g-45}{45},\enspace \Go{g-63}{63}}
\GRef{7}{The Thirteen Books of Euclid's Elements, translated with introduction and commentary by Thomas L. Heath, volume III, Cambridge University Press 1908.\enspace\href{https://archive.org/details/thirteenbookseu03heibgoog}{\sffamily\footnotesize [Online]}}{\Go{g-19}{19},\enspace \Go{g-25}{25},\enspace \Go{g-65}{65}}
\GRef{8}{Branko Grünbaum, Graphs of Polyhedra; Polyhedra as Graphs, Discrete Mathematics 307 (2007), 445--463. The page numbers refer to the manuscript of 2005.\enspace\href{https://digital.lib.washington.edu/researchworks/handle/1773/2276}{\sffamily\footnotesize [Online]}}{\Go{g-28}{28},\enspace \Go{g-31}{31},\enspace \Go{g-32}{32},\enspace \Go{g-43}{43},\enspace \Go{g-77}{77}}
\GRef{9}{Szymon Głąb and Jacek Marchwicki, Levy--Steinitz Theorem and Achievement Sets of Conditionally Convergent Series on the Real Plane, arXiv:1705.06472v1, 2017.\enspace\href{https://arxiv.org/abs/1705.06472v1}{\sffamily\footnotesize [Online]}}{\Go{g-8}{8}}
\GRef{10}{Harold Hilton, Mathematical Crystallography and the Theory of Groups of Movements, Clarendon Press, Oxford 1903.\enspace\sffamily\footnotesize [Online]}{\Go{g-13}{13},\enspace \Go{g-18}{18},\enspace \Go{g-64}{64}}
\GRef{11}{Ernest William Hobson, The Theory of Functions of a Real Variable and the Theory of Fourier's Series, 2nd edition, volume I, Cambridge University Press 1921.\enspace\href{https://archive.org/details/theoryoffunction01hobsuoft}{\sffamily\footnotesize [Online]}}{\Go{g-15}{15},\enspace \Go{g-16}{16},\enspace \Go{g-33}{33},\enspace \Go{g-78}{78}}
\GRef{12}{Craig D. Hodgson, Igor Rivin and Warren D. Smith, A Characterization of Convex Hyperbolic Polyhedra and of Convex Polyhedra Inscribed in the Sphere, Bulletin of the American Mathematical Society 27 (1992), 246--251, arXiv:math/9210218v1.\enspace\href{https://arxiv.org/abs/math/9210218v1}{\sffamily\footnotesize [Online]}}{\Go{g-21}{21},\enspace \Go{g-79}{79}}
\GRef{13}{Daniel Hug and Wolfgang Weil, A Course on Convex Geometry, lecture notes, University of Karlsruhe, 137 pages. A later version is Lectures on Convex Geometry, Graduate Texts in Mathematics 286, Springer 2020.}{\Go{g-30}{30},\enspace \Go{g-35}{35},\enspace \Go{g-46}{46},\enspace \Go{g-70}{70},\enspace \Go{g-73}{73},\enspace \Go{g-74}{74}}
\GRef{14}{Felix Klein, Lectures on the Icosahedron and the Solution of Equations of the Fifth Degree, translated by George Gavin Morrice, 2nd edition, Kegan Paul, London 1913.\enspace\sffamily\footnotesize [Online]}{\Go{g-26}{26}}
\GRef{15}{Derrick Norman Lehmer, An Elementary Course in Synthetic Projective Geometry, Ginn and Company, Boston 1917, Project Gutenberg eBook 17001.\enspace\href{https://www.gutenberg.org/ebooks/17001}{\sffamily\footnotesize [Online]}}{\Go{g-62}{62},\enspace \Go{g-71}{71}}
\GRef{16}{James S. Milne, Algebraic Number Theory, version 3.08, July 2020.\enspace\href{https://www.jmilne.org/math/CourseNotes/ANT.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-29}{29},\enspace \Go{g-37}{37}}
\GRef{17}{James S. Milne, Fields and Galois Theory, version 5.10, September 2022.\enspace\href{https://www.jmilne.org/math/CourseNotes/FT.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-4}{4},\enspace \Go{g-5}{5},\enspace \Go{g-10}{10},\enspace \Go{g-20}{20},\enspace \Go{g-39}{39},\enspace \Go{g-41}{41},\enspace \Go{g-47}{47},\enspace \Go{g-56}{56},\enspace \Go{g-60}{60},\enspace \Go{g-61}{61},\enspace \Go{g-75}{75},\enspace \Go{g-76}{76},\enspace \Go{g-84}{84},\enspace \Go{g-85}{85},\enspace \Go{g-87}{87}}
\GRef{18}{Oleg R. Musin, Five Essays on the Geometry of László Fejes Tóth, arXiv:1604.02776v6, 2017.\enspace\href{https://arxiv.org/abs/1604.02776v6}{\sffamily\footnotesize [Online]}}{\Go{g-9}{9},\enspace \Go{g-42}{42},\enspace \Go{g-50}{50}}
\GRef{19}{Eugen Netto, The Theory of Substitutions and its Applications to Algebra, translated by F. N. Cole, Ann Arbor 1892.}{\Go{g-6}{6}}
\GRef{20}{Emmy Noether, Ideal Theory in Rings (Idealtheorie in Ringbereichen), English translation by Daniel Berlyne of the 1921 paper, arXiv:1401.2577v1, 2014.\enspace\href{https://arxiv.org/abs/1401.2577v1}{\sffamily\footnotesize [Online]}}{\Go{g-34}{34},\enspace \Go{g-44}{44},\enspace \Go{g-55}{55},\enspace \Go{g-68}{68}}
\GRef{21}{Theodor Reye, Lectures on the Geometry of Position, part I, translated by Thomas F. Holgate, Macmillan, New York 1898.\enspace\href{https://archive.org/details/lectgeomposition00reyerich}{\sffamily\footnotesize [Online]}}{\Go{g-82}{82}}
\GRef{22}{Peter Roquette, In Memoriam Ernst Steinitz (1871--1928), Journal für die reine und angewandte Mathematik 648 (2010), 1--11. The page number refers to the author's copy.\enspace\href{https://www.mathi.uni-heidelberg.de/\string~roquette/STEINITZ.pdf}{\sffamily\footnotesize [Online]}}{\Go{g-7}{7}}
\GRef{23}{Oswald Veblen and John Wesley Young, Projective Geometry, volume I, Ginn and Company, Boston 1910.\enspace\sffamily\footnotesize [Online]}{\Go{g-12}{12},\enspace \Go{g-17}{17},\enspace \Go{g-49}{49},\enspace \Go{g-57}{57},\enspace \Go{g-59}{59},\enspace \Go{g-67}{67},\enspace \Go{g-72}{72},\enspace \Go{g-83}{83}}
\GRef{24}{Oswald Veblen, Analysis Situs, 2nd edition, American Mathematical Society Colloquium Publications 5, part 2, New York 1931.\enspace\sffamily\footnotesize [Online]}{\Go{g-11}{11},\enspace \Go{g-22}{22},\enspace \Go{g-36}{36},\enspace \Go{g-38}{38},\enspace \Go{g-40}{40},\enspace \Go{g-53}{53},\enspace \Go{g-88}{88}}
\clearpage\Drop{misprints}{0}{Misprints of the prints}\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Misprints of the prints}
\noindent The texts follow the prints, misprints included. A small circle in the text marks a misprint and leads to this list, which gives the printed page, the reading of the print and the reading that is meant.\par\medskip
\Subhead{1. Über die Construction der Configurationen \(n_3\), 1894}
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-1}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-5}{p. 5}}configurazione\enspace\(\rightarrow\)\enspace configurazioni\enspace{\small\color{Ink}(in the note)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-2}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-7}{p. 7}}dieses Geraden\enspace\(\rightarrow\)\enspace dieser Geraden\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-3}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-10}{p. 10}}5\enspace\(\rightarrow\)\enspace 15\enspace{\small\color{Ink}(in the column 2 5 18)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-4}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-11}{p. 11}}nnd\enspace\(\rightarrow\)\enspace und\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-5}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-12}{p. 12}}5\enspace\(\rightarrow\)\enspace 15\enspace{\small\color{Ink}(decomposition 2), in 8 19 5 11 17; found by computing the cycles)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-6}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-12}{p. 12}}6 12 13 7\enspace\(\rightarrow\)\enspace 6 8 12 13 7\enspace{\small\color{Ink}(decomposition 7); found by computing the cycles)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-7}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-15}{p. 15}}bezeichen\enspace\(\rightarrow\)\enspace bezeichnen\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-8}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-16}{p. 16}}\(\alpha_{k+1}\)\enspace\(\rightarrow\)\enspace \(\alpha_{k-1}\)\enspace{\small\color{Ink}(twice)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-9}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-20}{p. 20}}erthaltenen\enspace\(\rightarrow\)\enspace enthaltenen\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-10}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-21}{p. 21}}a closing quotation mark without an opening one\enspace\(\rightarrow\)\enspace the opening mark is missing\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-11}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-23}{p. 23}}\((\mathfrak p^h)\)\enspace\(\rightarrow\)\enspace \((\mathfrak p_h)\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-12}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-26}{p. 26}}indentisch\enspace\(\rightarrow\)\enspace identisch\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-13}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-26}{p. 26}}der Element\enspace\(\rightarrow\)\enspace der Elemente\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-14}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-27}{p. 27}}\(r_n\)\enspace\(\rightarrow\)\enspace \(\mathfrak r_n\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-15}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-27}{p. 27}}\(\eta_i\)\enspace\(\rightarrow\)\enspace \(\varepsilon_i\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-16}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-28}{p. 28}}\(\varepsilon_i=r_h\)\enspace\(\rightarrow\)\enspace \(\varepsilon_h=r_h\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-17}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-29}{p. 29}}\(\eta_i\)\enspace\(\rightarrow\)\enspace \(\eta^i\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-18}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-30}{p. 30}}\(r_{i+1}\)\enspace\(\rightarrow\)\enspace \(r_{i-1}\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-19}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-30}{p. 30}}Strahlbüchel\enspace\(\rightarrow\)\enspace Strahlbüschel\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-20}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-32}{p. 32}}\(r_l\)\enspace\(\rightarrow\)\enspace \(\mathfrak r_l\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-21}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-33}{p. 33}}\(r_h\)\enspace\(\rightarrow\)\enspace \(\mathfrak r_h\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-22}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-33}{p. 33}}\(\mathfrak r_{j+1}\)\enspace\(\rightarrow\)\enspace \(\mathfrak r_{j-1}\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-23}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-35}{p. 35}}\(r_{i+1}\)\enspace\(\rightarrow\)\enspace \(r_{i-1}\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-24}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-35}{p. 35}}Gradenpaare\enspace\(\rightarrow\)\enspace Geradenpaare\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-25}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-36}{p. 36}}\(\mathfrak A'\)\enspace\(\rightarrow\)\enspace \(A'\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-26}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-36}{p. 36}}nur\enspace\(\rightarrow\)\enspace nun\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-27}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-38}{p. 38}}anch\enspace\(\rightarrow\)\enspace auch\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-28}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-38}{p. 38}}Punkf\enspace\(\rightarrow\)\enspace Punkt\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-29}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-40}{p. 40}}\(a\)\enspace\(\rightarrow\)\enspace \(A\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-30}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-40}{p. 40}}ermitttelt\enspace\(\rightarrow\)\enspace ermittelt\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-31}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-42}{p. 42}}\(a\)\enspace\(\rightarrow\)\enspace \(b\)\enspace{\small\color{Ink}(in \(a, b_1\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-32}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-44}{p. 44}}18\enspace\(\rightarrow\)\enspace 8\enspace{\small\color{Ink}(in the column 17 8 1)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-33}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-45}{p. 45}}7\enspace\(\rightarrow\)\enspace 17\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-34}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-45}{p. 45}}8\enspace\(\rightarrow\)\enspace 18\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-1-35}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-1-45}{p. 45}}Duppelpunkt\enspace\(\rightarrow\)\enspace Doppelpunkt\par
\Subhead{2. Über die Unmöglichkeit, gewisse Configurationen \(n_3\) in einem geschlossenen Zuge zu durchlaufen, 1897}
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-2-1}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-2-295}{p. 295}}Übergaug\enspace\(\rightarrow\)\enspace Übergang\par
\Subhead{3. Zur Theorie der Moduln, 1899}
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-1}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-9}{p. 9}}\(\Alpha_3\)\enspace\(\rightarrow\)\enspace \(\Alpha_2\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-2}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-10}{p. 10}}\(ma_r\)\enspace\(\rightarrow\)\enspace \(m\alpha_r\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-3}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-10}{p. 10}}\(\alpha_n\)\enspace\(\rightarrow\)\enspace \(\alpha_r\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-4}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-10}{p. 10}}Vielvaches\enspace\(\rightarrow\)\enspace Vielfaches\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-5}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-13}{p. 13}}\(\mathfrak a\)\enspace\(\rightarrow\)\enspace \(\Alpha\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-6}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-16}{p. 16}}Recktecke\enspace\(\rightarrow\)\enspace Rechtecke\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-7}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-16}{p. 16}}\(\left({1\over p^k}\right)\)\enspace\(\rightarrow\)\enspace \(\left(1-{1\over p^k}\right)\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-8}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-17}{p. 17}}\(\mathfrak a'\)\enspace\(\rightarrow\)\enspace \(\mathfrak a''\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-9}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-17}{p. 17}}\(\mathfrak a''\)\enspace\(\rightarrow\)\enspace \(\mathfrak a'\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-10}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-19}{p. 19}}dargestsllt\enspace\(\rightarrow\)\enspace dargestellt\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-11}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-20}{p. 20}}\(\mathfrak a\)\enspace\(\rightarrow\)\enspace \(\mathfrak a'\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-12}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-22}{p. 22}}\({\alpha_{t_i+1}\over\alpha_{t_i}}\)\enspace\(\rightarrow\)\enspace \({a_{t_i+1}\over a_{t_i}}\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-13}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-24}{p. 24}}\(g(x{:}\,n-1,m)\)\enspace\(\rightarrow\)\enspace \(g(x;n-1,m)\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-14}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-24}{p. 24}}\(g(x;n;m)\)\enspace\(\rightarrow\)\enspace \(g(x;n,m)\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-15}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-25}{p. 25}}\(\bar\psi\,\underset{p}{\Alpha}\)\enspace\(\rightarrow\)\enspace \(\bar\psi(\underset{p}{\Alpha})\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-16}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-29}{p. 29}}er hat sich gezeigt\enspace\(\rightarrow\)\enspace es hat sich gezeigt\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-17}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-31}{p. 31}}\(b_{n-1\,n-1}''\)\enspace\(\rightarrow\)\enspace \(b_{n-1\,n-1}'\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-18}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-34}{p. 34}}verhandenen\enspace\(\rightarrow\)\enspace vorhandenen\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-19}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-35}{p. 35}}Betrachung\enspace\(\rightarrow\)\enspace Betrachtung\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-20}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-37}{p. 37}}Umgekeht\enspace\(\rightarrow\)\enspace Umgekehrt\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-21}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-37}{p. 37}}\(n^{\text{trn}}\)\enspace\(\rightarrow\)\enspace \(n^{\text{ten}}\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-22}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-38}{p. 38}}Satze\enspace\(\rightarrow\)\enspace Sätze\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-23}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-39}{p. 39}}\(\vartheta(x;a)\)\enspace\(\rightarrow\)\enspace \(\vartheta(x;n)\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-24}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-40}{p. 40}}\(\varphi(\beta_1)\), \(\varphi(\bar\beta)\)\enspace\(\rightarrow\)\enspace \(\psi(\beta_1)\), \(\psi(\bar\beta)\)\enspace{\small\color{Ink}(in the second fraction the print also has a surplus parenthesis after \(\psi(\bar\beta_1)\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-25}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-40}{p. 40}}\(b_h^{(i)};b_{h-1}^{(i)}\)\enspace\(\rightarrow\)\enspace \(b_h^{(i)},b_{h-1}^{(i)}\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-26}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-41}{p. 41}}\((b_h-a_h\}\)\enspace\(\rightarrow\)\enspace \((b_h-a_h)\}\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-27}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-42}{p. 42}}\(\vartheta(x;a_h\)\enspace\(\rightarrow\)\enspace \(\vartheta(x;a_h)\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-28}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-43}{p. 43}}bezeichet\enspace\(\rightarrow\)\enspace bezeichnet\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-29}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-43}{p. 43}}§ 9, IIa, IIIa\enspace\(\rightarrow\)\enspace § 9, Ia, IIa\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-30}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-45}{p. 45}}\(\delta''\)\enspace\(\rightarrow\)\enspace \(\delta\)\enspace{\small\color{Ink}(since not all conditions (8) hold, \(\mu'\) differs from \(\delta\); \(\mu'=\delta''\) is possible)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-31}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-49}{p. 49}}\(q_1,r_1,\ldots\)\enspace\(\rightarrow\)\enspace \(q_1,r_1;\ldots\)\enspace{\small\color{Ink}(likewise in \((10)\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-32}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-49}{p. 49}}\(g_1\)\enspace\(\rightarrow\)\enspace \(q_1\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-33}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-49}{p. 49}}\(k-1\)\enspace\(\rightarrow\)\enspace \(s-1\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-34}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-49}{p. 49}}\(g_1\)\enspace\(\rightarrow\)\enspace \(q_1\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-35}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-52}{p. 52}}\(v(a\mid\beta)\)\enspace\(\rightarrow\)\enspace \(v(\alpha\mid\beta)\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-36}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-53}{p. 53}}\(\delta(\nu;\beta)\)\enspace\(\rightarrow\)\enspace \(\bar\delta(\nu;\beta)\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-37}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-54}{p. 54}}\(\delta(\mu\mid\delta)\)\enspace\(\rightarrow\)\enspace \(\bar\delta(\mu;\delta)\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-38}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-54}{p. 54}}\(\alpha\)\enspace\(\rightarrow\)\enspace \(\alpha_s\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-39}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-56}{p. 56}}\(r_h\)\enspace\(\rightarrow\)\enspace \(r_h^{(i)}\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-40}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-56}{p. 56}}\(q_h^{(i)}=0\)\enspace\(\rightarrow\)\enspace \(q_h^{(i)}\ge0\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-3-41}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-3-56}{p. 56}}eingentliche\enspace\(\rightarrow\)\enspace eigentliche\par
\Subhead{4. Stetigkeit und Differentialquotient, 1899}
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-4-1}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-4-61}{p. 61}}\((0=0,1,\ldots\infty)\)\enspace\(\rightarrow\)\enspace \((k=0,1,\ldots\infty)\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-4-2}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-4-62}{p. 62}}\(\frac{c_3}{m^{k+2}}\)\enspace\(\rightarrow\)\enspace \(\frac{c_2}{m^{k+2}}\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-4-3}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-4-63}{p. 63}}(14)\enspace\(\rightarrow\)\enspace (15)\enspace{\small\color{Ink}(the number \((14)\) is printed twice)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-4-4}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-4-65}{p. 65}}\(>\delta_i\)\enspace\(\rightarrow\)\enspace \(>|\delta_i|\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-4-5}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-4-66}{p. 66}}der oben Grenze\enspace\(\rightarrow\)\enspace der oberen Grenze\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-4-6}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-4-67}{p. 67}}\(\beta_1,m\beta_1,m^2\beta_2,\ldots\)\enspace\(\rightarrow\)\enspace \(\beta_0,m\beta_1,m^2\beta_2,\ldots\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-4-7}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-4-68}{p. 68}}\(\Delta_{1,l}\)\enspace\(\rightarrow\)\enspace \(\Delta'_{1,l}\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-4-8}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-4-68}{p. 68}}nach den Vorangehenden\enspace\(\rightarrow\)\enspace nach dem Vorangehenden\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-4-9}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-4-69}{p. 69}}\(\frac{l_{k+1}}{m^k}\)\enspace\(\rightarrow\)\enspace \(\frac{l_k+1}{m^k}\)\par
\Subhead{6. Die Geraden der Reyeschen Konfiguration, 1901}
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-6-1}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-6-126}{p. 126}}\(a_{1p}a_{2p}a_{3r}a_{4s}\)\enspace\(\rightarrow\)\enspace \(a_{1p}a_{2q}a_{3r}a_{4s}\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-6-2}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-6-132}{p. 132}}jede Regelscharen\enspace\(\rightarrow\)\enspace jede der Regelscharen\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-6-3}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-6-132}{p. 132}}\((i,k=1,\ldots,4)\)\enspace\(\rightarrow\)\enspace \((i=1,\ldots,4)\)\par
\Subhead{7. Über ein merkwürdiges Polyeder von einseitiger Gesamtfläche, 1905}
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-7-1}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-7-282}{p. 282}}\(D'\)\enspace\(\rightarrow\)\enspace \(D\)\enspace{\small\color{Ink}(Fig. 1, the lower left corner of the cube; also in the second print of the figure on p. 294)}\par
\Subhead{9. Beiträge zur Analysis situs, 1908}
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-9-1}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-9-31}{p. 31}}Mannigtaltigkeit\enspace\(\rightarrow\)\enspace Mannigfaltigkeit\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-9-2}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-9-36}{p. 36}}Indikadrix\enspace\(\rightarrow\)\enspace Indikatrix\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-9-3}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-9-38}{p. 38}}\([x]<a \ldots  [x]>b\)\enspace\(\rightarrow\)\enspace \([x]<[a] \ldots  [x]>[b]\)\enspace{\small\color{Ink}(x, a, \(b\) are elements, [x], [a], [b] their dimensions)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-9-4}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-9-40}{p. 40}}welche a an den verschiedenen Stellen a besitzt\enspace\(\rightarrow\)\enspace welche \(\mathfrak{M}^{(n)}\) an den verschiedenen Stellen a besitzt\enspace{\small\color{Ink}(compare p. 48, line 1)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-9-5}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-9-45}{p. 45}}\((m+n)(m+n-1)/2\)\enspace\(\rightarrow\)\enspace \((m+n)(m+n+1)/2\)\enspace{\small\color{Ink}(sum of the numbers 0 to \(m+n;\) the argument uses only that it is constant)}\par
\Subhead{10. Algebraische Theorie der Körper, 1910}
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-10-1}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-10-183}{p. 183}}\(a_0\alpha _0 + \cdots  + a_n\alpha _n = 0\)\enspace\(\rightarrow\)\enspace \(a_1\alpha _1 + \cdots  + a_n\alpha _n = 0\)\enspace{\small\color{Ink}(the relation is between the \(n\) elements \(\alpha _1, \ldots , \alpha _n\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-10-2}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-10-186}{p. 186}}Eulersche Verfahren\enspace\(\rightarrow\)\enspace Euklidische Verfahren\enspace{\small\color{Ink}(the procedure for the greatest common divisor is Euclid’s algorithm)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-10-3}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-10-186}{p. 186}}Eulerschen Algorithmus\enspace\(\rightarrow\)\enspace Euklidischen Algorithmus\enspace{\small\color{Ink}(\(as 10-2\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-10-4}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-10-205}{p. 205}}\(a_0 + a_1 j + \cdots  + a_{r-1} j^{r-1}\)\enspace\(\rightarrow\)\enspace \(a_0 + a_1 j_1 + \cdots  + a_{r-1} j_1^{r-1}\)\enspace{\small\color{Ink}(the adjoined element is \(j_1\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-10-5}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-10-205}{p. 205}}with \(\bar{j}\)\enspace\(\rightarrow\)\enspace with \(\bar{j}_1\)\enspace{\small\color{Ink}(\(as 10-4\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-10-6}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-10-214}{p. 214}}\((a^p + a^p)^p\)\enspace\(\rightarrow\)\enspace \((a^p + b^p)^p\)\enspace{\small\color{Ink}(in the copy used the letter is corrected by hand)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-10-7}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-10-250}{p. 250}}\(m=\infty , n=\infty \)\enspace\(\rightarrow\)\enspace \(\varkappa _i=\infty , \lambda _i=\infty \)\enspace{\small\color{Ink}(compared with an enlargement of the scan)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-10-8}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-10-254}{p. 254}}\(\bar{\varphi}(x)\)\enspace\(\rightarrow\)\enspace \(\bar{\varphi}_n(x)\)\enspace{\small\color{Ink}(the index \(n\) is missing)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-10-9}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-10-272}{p. 272}}\(\mathfrak{K}(\mathfrak{S}')=\mathfrak{K}(\mathfrak{S})\)\enspace\(\rightarrow\)\enspace \(\mathfrak{K}_0(\mathfrak{S}')=\mathfrak{K}_0(\mathfrak{S})\)\enspace{\small\color{Ink}(the index 0 is missing twice)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-10-10}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-10-274}{p. 274}}zwischen \(\mathfrak{L}_\mu \) und \(\mathfrak{L}_{\mu '}\)\enspace\(\rightarrow\)\enspace zwischen \(\mathfrak{L}_\mu \) und \(\mathfrak{L}'_\mu \)\enspace{\small\color{Ink}(the prime stands at the index)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-10-11}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-10-276}{p. 276}}in bezug auf auf \(\mathfrak{K}_0\)\enspace\(\rightarrow\)\enspace in bezug auf \(\mathfrak{K}_0\)\enspace{\small\color{Ink}(the word auf is printed twice)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-10-12}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-10-282}{p. 282}}Faktor von \(f'_\nu (x)\)\enspace\(\rightarrow\)\enspace Faktor von \(f_\nu (x)\)\enspace{\small\color{Ink}(the prime is superfluous)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-10-13}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-10-282}{p. 282}}\(j_\nu =\psi (i_\nu )=j''_\nu \)\enspace\(\rightarrow\)\enspace \(j'_\nu =\psi (i_\nu )=j''_\nu \)\enspace{\small\color{Ink}(the prime is missing)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-10-14}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-10-295}{p. 295}}geht \(\mathfrak{W}\) aus \(\mathfrak{W}_{\varrho -1}\) hervor\enspace\(\rightarrow\)\enspace geht \(\mathfrak{W}_\varrho \) aus \(\mathfrak{W}_{\varrho -1}\) hervor\enspace{\small\color{Ink}(the index \(\varrho \) is missing)}\par
\Subhead{11. Rechteckige Systeme und Moduln in algebraischen Zahlkörpern. I, 1912}
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-11-1}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-11-342}{p. 342}}\(\sigma , \sigma _1, \sigma _2, \cdots , \sigma _n\)\enspace\(\rightarrow\)\enspace \(\sigma , \sigma _1, \sigma _2, \cdots , \sigma _m\)\enspace{\small\color{Ink}(the formula that follows has \(a_m\sigma _m\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-11-2}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-11-343}{p. 343}}\(A_0, A_1, \cdots , A_r\)\enspace\(\rightarrow\)\enspace \(A_0, A_1, \cdots , A_l\)\enspace{\small\color{Ink}(there are \(l+1\) rectangles)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-11-3}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-11-344}{p. 344}}Reckteck\enspace\(\rightarrow\)\enspace Rechteck\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-11-4}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-11-347}{p. 347}}\(\mathfrak{d}_k=\mathfrak{d}''_{k-1}\cdot \mathfrak{e}_k\)\enspace\(\rightarrow\)\enspace \(\mathfrak{d}_k=\mathfrak{d}'_{k-1}\cdot \mathfrak{e}_k\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-11-5}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-11-349}{p. 349}}Reckteck\enspace\(\rightarrow\)\enspace Rechteck\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-11-6}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-11-350}{p. 350}}\(\mathfrak{e}_1\)\enspace\(\rightarrow\)\enspace \(\mathfrak{e}_r\)\enspace{\small\color{Ink}(the greatest common divisor of the elements of \(\sigma _r\) and \(\sigma '_r\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-11-7}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-11-350}{p. 350}}\(r^te\) Determinantenteiler\enspace\(\rightarrow\)\enspace \(r^te\) Elementarteiler\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-11-9}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-11-351}{p. 351, 352}}(42), (42)\enspace\(\rightarrow\)\enspace (42), (43)\enspace{\small\color{Ink}(two formulas have the number \((42);\) on pp. \(352–353\) it means the second)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-11-8}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-11-352}{p. 352}}von \(B\)\enspace\(\rightarrow\)\enspace von \(B'\)\enspace{\small\color{Ink}(the columns of \(B'\) are added)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-11-10}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-11-353}{p. 353}}\(A_k, k<r,\) den \(k^ten\) Determinantenteiler \(\mathfrak{d}_k\) hat, falls der \(r^te\)\enspace\(\rightarrow\)\enspace \(A_k,\) falls \(k<r,\) den \(k^ten\) Determinantenteiler \(\mathfrak{d}_k\) hat, der \(r^te\)\enspace{\small\color{Ink}(the word falls stands in the wrong place)}\par
\Subhead{12. Rechteckige Systeme und Moduln in algebraischen Zahlkörpern. II, 1912}
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-12-1}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-12-304}{p. 304}}\(\bar{\mathfrak{A}}=(\bar{\sigma}, \cdots , \bar{\sigma}_r)\)\enspace\(\rightarrow\)\enspace \(\bar{\mathfrak{A}}=(\bar{\sigma}_1, \cdots , \bar{\sigma}_r)\)\enspace{\small\color{Ink}(the index 1 is missing)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-12-2}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-12-304}{p. 304}}Grundmoduln \(\mathfrak{B}\)\enspace\(\rightarrow\)\enspace Grundmoduln \(\bar{\mathfrak{B}}\)\enspace{\small\color{Ink}(the bar is missing)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-12-3}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-12-305}{p. 305}}\((56) \alpha , \cdots , \alpha _m\)\enspace\(\rightarrow\)\enspace \(\alpha _1, \cdots , \alpha _m\)\enspace{\small\color{Ink}(the index 1 is missing)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-12-17}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-12-306}{p. 306}}den Modul \(\mathfrak{M}\) durch \((\mathfrak{A},\mathfrak{M})\) ersetzt\enspace\(\rightarrow\)\enspace den Modul \(\mathfrak{A}\) durch \((\mathfrak{A},\mathfrak{M})\) ersetzt\enspace{\small\color{Ink}(as in Nr. 45, p. 310; with \(\mathfrak{M}\) replaced the number would always be 0)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-12-4}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-12-307}{p. 307}}\(\alpha , \alpha _1, \cdots , \alpha _{r+1}\)\enspace\(\rightarrow\)\enspace \(\alpha , \alpha _1, \cdots , \alpha _r\)\enspace{\small\color{Ink}(\((65)\) contains \(\alpha \) and \(\alpha _1\) to \(\alpha _r\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-12-5}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-12-308}{p. 308}}\(Rg. (\mathfrak{A}|\mathfrak{M})=Rg. (\bar{\mathfrak{A}}|\mathfrak{M})\)\enspace\(\rightarrow\)\enspace \(Rg. (\mathfrak{A}|\mathfrak{M})=Rg. (\bar{\mathfrak{A}}|\bar{\mathfrak{M}})\)\enspace{\small\color{Ink}(as \((70);\) the second bar is missing)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-12-6}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-12-313}{p. 313}}\((85) Kl. \mathfrak{d}'_r : \varkappa '\)\enspace\(\rightarrow\)\enspace \(Kl. \mathfrak{d}'_{r'} : \varkappa '\)\enspace{\small\color{Ink}(\(B\) has the rank \(r'\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-12-7}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-12-313}{p. 313}}\(\bar{\mathfrak{M}}=Md. (\bar{\sigma}_1, \cdots ), \mathfrak{M}=Md. (\mathfrak{q}_1\bar{\sigma}_1, \cdots )\)\enspace\(\rightarrow\)\enspace \(\bar{\mathfrak{M}}=(\bar{\sigma}_1, \cdots ), \mathfrak{M}=(\mathfrak{q}_1\bar{\sigma}_1, \cdots )\)\enspace{\small\color{Ink}(Md. is superfluous twice; compare \(\bar{\mathfrak{N}}, \mathfrak{N}\) beside them)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-12-8}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-12-315}{p. 315}}\((\bar{\sigma}, \cdots , \bar{\sigma}_r)\)\enspace\(\rightarrow\)\enspace \((\bar{\sigma}_1, \cdots , \bar{\sigma}_r)\)\enspace{\small\color{Ink}(the index 1 is missing)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-12-9}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-12-316}{p. 316}}\(\alpha +0=0\)\enspace\(\rightarrow\)\enspace \(\alpha +0=\alpha \)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-12-10}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-12-322}{p. 322}}\(\mathfrak{J}_{\mathfrak{p}_1}, \cdots , \mathfrak{J}_{\mathfrak{p}_l}\)\enspace\(\rightarrow\)\enspace \(\mathfrak{J}'_{\mathfrak{p}_1}, \cdots , \mathfrak{J}'_{\mathfrak{p}_l}\)\enspace{\small\color{Ink}(the primes are missing; ten lines below they stand)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-12-11}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-12-325}{p. 325}}Die hierdurch gegebene isomorphe Beziehung \(\ldots \) ist eine isomorphe\enspace\(\rightarrow\)\enspace Die hierdurch gegebene ein-eindeutige Beziehung \(\ldots \) ist eine isomorphe\enspace{\small\color{Ink}(slip of the author: what is given by 2) is a one-to-one relation)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-12-12}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-12-328}{p. 328}}in einem endlichen Typus\enspace\(\rightarrow\)\enspace in einen endlichen Typus\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-12-13}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-12-328}{p. 328}}und und da\enspace\(\rightarrow\)\enspace und da\enspace{\small\color{Ink}(word printed twice at the line end)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-12-14}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-12-340}{p. 340}}\(\mathfrak{d} = \mathfrak{d}\cdot \mathfrak{d}_r\)\enspace\(\rightarrow\)\enspace \(\mathfrak{d}_r = \mathfrak{d}\cdot \mathfrak{d}_r\)\enspace{\small\color{Ink}(the index of the first \(\mathfrak{d}\) has dropped out in the print; it is supplied in the text)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-12-15}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-12-341}{p. 341}}Recktecke\enspace\(\rightarrow\)\enspace Rechtecke\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-12-16}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-12-341}{p. 341}}eine Basis von \(\tau \)\enspace\(\rightarrow\)\enspace eine Basis von \(\bar{\tau}\)\enspace{\small\color{Ink}(the bar is missing)}\par
\Subhead{13. Bedingt konvergente Reihen und konvexe Systeme I, 1913}
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-13-1}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-13-134}{p. 134}}\(c_1\alpha _1 \cdots  + c_r\alpha _r\)\enspace\(\rightarrow\)\enspace \(c_1\alpha _1 + \cdots  + c_r\alpha _r\)\enspace{\small\color{Ink}(the first \(+\) is missing)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-13-2}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-13-148}{p. 148}}Durchnitt\enspace\(\rightarrow\)\enspace Durchschnitt\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-13-3}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-13-148}{p. 148}}lim \((c_p\alpha _p)=lim c \cdot \) lim \(\alpha _p\)\enspace\(\rightarrow\)\enspace lim \(c_p \cdot \) lim \(\alpha _p\)\enspace{\small\color{Ink}(the index p is missing)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-13-4}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-13-151}{p. 151}}keinen Punkt aus \(\Alpha \) enthält\enspace\(\rightarrow\)\enspace keinen Punkt aus \(\mathrm{Z} \) enthält\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-13-5}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-13-153}{p. 153}}Koffizienten\enspace\(\rightarrow\)\enspace Koeffizienten\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-13-6}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-13-174}{p. 174}}\(\pi_k\leq n(g_k+g_{k-1})\) in (41.)\enspace\(\rightarrow\)\enspace \(|\pi_k|\leq n(g_k+g_{k-1})\)\enspace{\small\color{Ink}(absolute-value bars missing)}\par
\Subhead{14. Bedingt konvergente Reihen und konvexe Systeme II, 1914}
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-14-1}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-14-3}{p. 3}}\(c<a+b\)\enspace\(\rightarrow\)\enspace \(c\leq a+b\)\enspace{\small\color{Ink}(the sign of equality is missing; the text before and the theorem after have it)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-14-2}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-14-12}{p. 12}}Strahlsytem\enspace\(\rightarrow\)\enspace Strahlsystem\enspace{\small\color{Ink}(letter missing)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-14-3}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-14-19}{p. 19}}relativ einseitig\enspace\(\rightarrow\)\enspace relativ allseitig\enspace{\small\color{Ink}(the proof shows that \(A\) is relatively omnidirectional)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-14-4}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-14-19}{p. 19}}Strahlsytem\enspace\(\rightarrow\)\enspace Strahlsystem\enspace{\small\color{Ink}(letter missing)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-14-5}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-14-39}{p. 39}}le circle\enspace\(\rightarrow\)\enspace le cercle\enspace{\small\color{Ink}(in the French quotation from Lévy)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-14-6}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-14-39}{p. 39}}\(\Gamma=-C\gamma+\Delta_3\)\enspace\(\rightarrow\)\enspace \(\Gamma_0=-C\gamma+\Delta_3\)\enspace{\small\color{Ink}(index 0 missing; the third of the subsystems is meant)}\par
\Subhead{15. Bedingt konvergente Reihen und konvexe Systeme III, 1916}
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-15-1}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-15-2}{p. 2}}Abstände des Punktes \(\gamma\) von \(\Lambda_i\)\enspace\(\rightarrow\)\enspace des Punktes \(\gamma_0\)\enspace{\small\color{Ink}(index 0 missing; the neighborhood that follows is that of \(\gamma_0\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-15-2}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-15-8}{p. 8}}S. 253 Zeile 7 ff.\enspace\(\rightarrow\)\enspace S. 4 Zeile 7 ff.\enspace{\small\color{Ink}(the paper has pages \(1–52;\) the remark is on p. 4, line 7)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-15-3}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-15-26}{p. 26}}\(c_0\beta_0+c_1\beta_1+\cdots+c_{r+1}\beta_{r+1}\)\enspace\(\rightarrow\)\enspace \(c_0\beta'_0+c_1\beta'_1+\cdots+c_{r+1}\beta'_{r+1}\)\enspace{\small\color{Ink}(primes missing)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-15-4}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-15-32}{p. 32}}(no number)\enspace\(\rightarrow\)\enspace 1.\enspace{\small\color{Ink}(the theorem is cited as "Satz \(1."\) on pp. 34 and 38 but carries no number)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-15-5}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-15-42}{p. 42}}so aus, das jeder Punkt\enspace\(\rightarrow\)\enspace so aus, daß jeder Punkt\enspace{\small\color{Ink}(das for daß)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-15-6}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-15-44}{p. 44}}Oberfäche\enspace\(\rightarrow\)\enspace Oberfläche\enspace{\small\color{Ink}(letter missing)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-15-7}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-15-48}{p. 48}}schneidet \(B\) einer \(\ldots \) Schranke\enspace\(\rightarrow\)\enspace schneidet \(B\) in einer \(\ldots \) Schranke\enspace{\small\color{Ink}(the word "in" is missing)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-15-8}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-15-51}{p. 51}}\(\overline{\Lambda}\) ist somit\enspace\(\rightarrow\)\enspace \(\Lambda\) ist somit\enspace{\small\color{Ink}(bar too much)}\par
\Subhead{16. III A B 12. Polyeder und Raumeinteilungen, 1922}
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-1}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-5}{p. 5}}wennn\enspace\(\rightarrow\)\enspace wenn\enspace{\small\color{Ink}(one \(n\) too many)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-2}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-5}{p. 5, note 9}}Ein einheitliche Bezeichnung\enspace\(\rightarrow\)\enspace Eine einheitliche Bezeichnung\enspace{\small\color{Ink}(letter missing)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-3}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-13}{p. 13}}Analagon\enspace\(\rightarrow\)\enspace Analogon\enspace{\small\color{Ink}(letter)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-4}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-18}{p. 18}}\(+3(e_7+f_7).\)\enspace\(\rightarrow\)\enspace \(+3(e_7+f_7)+\cdots.\)\enspace{\small\color{Ink}(formula \((11):\) the dots for the further terms are missing)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-5}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-18}{p. 18}}\(2e_2\)\enspace\(\rightarrow\)\enspace \(2e_4\)\enspace{\small\color{Ink}(formula \((12a)\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-6}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-18}{p. 18}}\(2f_2\)\enspace\(\rightarrow\)\enspace \(2f_4\)\enspace{\small\color{Ink}(formula \((12b)\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-7}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-18}{p. 18}}\(2e_2\)\enspace\(\rightarrow\)\enspace \(2e_4\)\enspace{\small\color{Ink}(the inequality after \((13)\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-8}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-20}{p. 20}}Éleménts\enspace\(\rightarrow\)\enspace Éléments\enspace{\small\color{Ink}(note 35)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-9}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-29}{p. 29}}isormoph\enspace\(\rightarrow\)\enspace isomorph\enspace{\small\color{Ink}(letters transposed)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-10}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-34}{p. 34}}zweiseiseitiges\enspace\(\rightarrow\)\enspace zweiseitiges\enspace{\small\color{Ink}(at the line break zweisei-seitiges)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-11}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-39}{p. 39}}Hilfsatzes\enspace\(\rightarrow\)\enspace Hilfssatzes\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-12}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-40}{p. 40}}Symmetriebene\enspace\(\rightarrow\)\enspace Symmetrieebene\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-13}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-41}{p. 41}}isormorphen\enspace\(\rightarrow\)\enspace isomorphen\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-14}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-41}{p. 41}}isormophe\enspace\(\rightarrow\)\enspace isomorphe\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-15}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-41}{p. 41}}den größten Umfang\enspace\(\rightarrow\)\enspace den kleinsten Umfang\enspace{\small\color{Ink}(a slip in the sense: at given content the perimeter is to be least)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-16}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-42}{p. 42}}Math. Ann.\enspace\(\rightarrow\)\enspace Math. Ann. 2 (1870), p. 150--159\enspace{\small\color{Ink}(note 74 breaks off in the print; volume and pages supplied here)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-17}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-48}{p. 48}}isormoph\enspace\(\rightarrow\)\enspace isomorph\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-18}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-48}{p. 48}}Polygyon\enspace\(\rightarrow\)\enspace Polygon\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-19}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-49}{p. 49}}reckteckigen\enspace\(\rightarrow\)\enspace rechteckigen\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-41}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-52}{p. 52}}die vorangegangene Ermittlung der \((f+1)\)-Flache\enspace\(\rightarrow\)\enspace die vorangegangene Ermittlung der \((f-1)\)-Flache\enspace{\small\color{Ink}(the first method obtains the \(f\)-Flache from the \((f-1)\)-Flache (Nr. 19))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-20}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-59}{p. 59}}isormorph\enspace\(\rightarrow\)\enspace isomorph\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-21}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-63}{p. 63}}\(\mathfrak E\)\enspace\(\rightarrow\)\enspace \(\mathfrak P\)\enspace{\small\color{Ink}(the polygon; the next formula has \(\mathfrak P\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-22}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-75}{p. 75}}Fächen\enspace\(\rightarrow\)\enspace Flächen\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-23}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-78}{p. 78}}Nr. 35\enspace\(\rightarrow\)\enspace Nr. 33\enspace{\small\color{Ink}(the general theorem is that of No. 33, the number before this one)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-24}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-85}{p. 85}}eine kreisartiges Stück\enspace\(\rightarrow\)\enspace ein kreisartiges Stück\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-25}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-86}{p. 86}}\(\mathfrak C\)\enspace\(\rightarrow\)\enspace \(\mathfrak C'\)\enspace{\small\color{Ink}(the two sides are distinguished at each place of the subcomplex)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-26}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-96}{p. 96}}Relalationen\enspace\(\rightarrow\)\enspace Relationen\enspace{\small\color{Ink}(at the line break Rela-lationen)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-27}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-97}{p. 97}}Polyder\enspace\(\rightarrow\)\enspace Polyeder\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-28}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-99}{p. 99}}E. Blaschke\enspace\(\rightarrow\)\enspace W. Blaschke\enspace{\small\color{Ink}(note 142; the same author is named correctly in notes 64 and 73)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-29}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-103}{p. 103}}Oktoaeder\enspace\(\rightarrow\)\enspace Oktaeder\enspace{\small\color{Ink}(table)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-30}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-105}{p. 105}}Dodokaeders\enspace\(\rightarrow\)\enspace Dodekaeders\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-31}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-109}{p. 109}}gebilden\enspace\(\rightarrow\)\enspace gebildet\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-32}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-112}{p. 112}}Isokaedergruppe\enspace\(\rightarrow\)\enspace Ikosaedergruppe\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-33}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-124}{p. 124}}réguliers\enspace\(\rightarrow\)\enspace régulières\enspace{\small\color{Ink}(title of Goursat's paper)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-34}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-125}{p. 125}}\(R_n\)\enspace\(\rightarrow\)\enspace \(R_3\)\enspace{\small\color{Ink}(three coordinates)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-35}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-127}{p. 127}}\(P\)\enspace\(\rightarrow\)\enspace \(\mathfrak M\)\enspace{\small\color{Ink}(the set of equivalent points is meant)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-36}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-130}{p. 130}}Er gibt\enspace\(\rightarrow\)\enspace Es gibt\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-37}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-131}{p. 131}}1918\enspace\(\rightarrow\)\enspace 1910\enspace{\small\color{Ink}(note 188, year of the Göttinger Nachrichten)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-38}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-135}{p. 135}}(45)\enspace{\small\color{Ink}(the number \((45)\) is given a second time)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-39}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-136}{p. 136}}\(H\)\enspace\(\rightarrow\)\enspace \(H_n\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-16-40}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-16-136}{p. 136}}Poincares\enspace\(\rightarrow\)\enspace Poincarés\par
\Subhead{17. Über isoperimetrische Probleme bei konvexen Polyedern I, 1927}
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-17-1}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-17-132}{p. 132}}\((4) B_3=C_4=108\sqrt 3\)\enspace\(\rightarrow\)\enspace \(B_6=C_4=108\sqrt 3\)\enspace{\small\color{Ink}(so the table below it: \(B_6=C_4=187,06\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-17-2}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-17-134}{p. 134}}dar beste 6-seitige Prisma\enspace\(\rightarrow\)\enspace das beste 6-seitige Prisma\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-17-3}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-17-134}{p. 134}}reguläres Polyeder, Dodekaeder und Ikosaeder\enspace\(\rightarrow\)\enspace reguläres Hexaeder, Dodekaeder und Ikosaeder\enspace{\small\color{Ink}(probable reading)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-17-4}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-17-135}{p. 135}}\(B_4=C_6\)\enspace\(\rightarrow\)\enspace \(B_6=C_4\)\enspace{\small\color{Ink}(the equation \((4)\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-17-5}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-17-136}{p. 136}}Polyeder \(P\)\enspace\(\rightarrow\)\enspace Polyeder \(\mathfrak{P}\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-17-6}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-17-136}{p. 136}}(no mark in the text for the note)\enspace{\small\color{Ink}(the mark of the note is missing in the print; it is placed here by the sense)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-17-13}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-17-136}{p. 136}}\(A_4B_2\), \(B_4B_2\)\enspace\(\rightarrow\)\enspace \(A_4B_4\)\enspace{\small\color{Ink}(Fig. 3: two broken lines in place of the hidden edge)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-17-7}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-17-139}{p. 139}}Gleichung \((12);\) Gleichungen \((9)\) und \((12)\)\enspace\(\rightarrow\)\enspace Gleichung \((13);\) Gleichungen \((9)\) und \((13)\)\enspace{\small\color{Ink}(\(Q\) is given by \((13)\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-17-8}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-17-141}{p. 141}}sin \(\pi /m\) gleich \(\tfrac12 \sqrt 2\)\enspace\(\rightarrow\)\enspace sin \(\pi /m\) gleich 1\enspace{\small\color{Ink}(for \(m=2;\) the value of \(S_2\) is computed with 1)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-17-9}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-17-145}{p. 145}}aus \(\psi (z)=0\) folgt\enspace\(\rightarrow\)\enspace aus \(\psi (0)=0\) folgt\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-17-10}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-17-146}{p. 146}}nach \((29)\)\enspace\(\rightarrow\)\enspace nach \((28)\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-17-11}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-17-149}{p. 149}}cos \(z=3/4+\sqrt 3/3\)\enspace\(\rightarrow\)\enspace cos \(z=3/4+(\sqrt 3/4)i\)\enspace{\small\color{Ink}(compare the line before)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-17-12}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-17-151}{p. 151}}\(v-1-\sqrt 7, v-1+\sqrt 7\)\enspace\(\rightarrow\)\enspace \(v+1-\sqrt 7, v+1+\sqrt 7\)\enspace{\small\color{Ink}(the zeros are \(v=-1\pm \sqrt 7\))}\par
\Subhead{18. Über isoperimetrische Probleme bei konvexen Polyedern II, 1928}
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-18-1}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-18-135}{p. 135}}\(h\) hat von \(M\)\enspace\(\rightarrow\)\enspace \(h\) hat von \(\mathfrak{M}\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-18-2}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-18-135}{p. 135}}nehmen wir mit S\enspace\(\rightarrow\)\enspace nehmen wir mit \(\mathfrak{S}\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-18-3}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-18-136}{p. 136}}auch verschiedene von \(\mathfrak{P}\) entsprechen\enspace\(\rightarrow\)\enspace auch verschiedene von \(\mathfrak{P}'\) entsprechen\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-18-4}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-18-136}{p. 136 f.}}\(r_1\geqq c_0\cdot r_0\cdot \varkappa _0; s\leqq c_0\cdot r_0\cdot \varkappa \leqq c_0\cdot r_0\cdot \varkappa _0\)\enspace\(\rightarrow\)\enspace \(r_1\geqq c_0^{-1}\cdot r_0\cdot \varkappa _0; s\leqq c_0^{-1}\cdot r_0\cdot \varkappa \leqq c_0^{-1}\cdot r_0\cdot \varkappa _0\)\enspace{\small\color{Ink}(from \(\varkappa \) : \(s/r_0 \geqq  c_0\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-18-5}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-18-137}{p. 137}}sicher schlechter als \(\mathfrak{P}\)\enspace\(\rightarrow\)\enspace sicher schlechter als \(\mathfrak{P}_0\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-18-6}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-18-137}{p. 137}}in \(\mathfrak{P}\) liegt\enspace\(\rightarrow\)\enspace in \(\mathfrak{P}_1\) liegt\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-18-7}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-18-138}{p. 138}}Unsere Untersuchung \(\ldots \) legen\enspace\(\rightarrow\)\enspace Unsere Untersuchungen \(\ldots \) legen\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-18-8}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-18-139}{p. 139}}\(\mathfrak{K}'_1\)\enspace\(\rightarrow\)\enspace \(\mathfrak{K}'\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-18-9}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-18-139}{p. 139}}Fläche aus \(\mathfrak{F}'\)\enspace\(\rightarrow\)\enspace Fläche aus \(\mathfrak{F}'_1\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-18-10}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-18-139}{p. 139}}Flächen von \(\mathfrak{F}_2\) (twice)\enspace\(\rightarrow\)\enspace Flächen von \(\mathfrak{F}'_2\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-18-11}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-18-140}{p. 140}}(§ 4) (twice)\enspace\(\rightarrow\)\enspace (§ 11)\enspace{\small\color{Ink}(the section was moved; see the note to § 11)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-18-14}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-18-140}{p. 140}}the three classes \(a,b,c\) of edges are not marked in Figure 5\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-18-15}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-18-142}{p. 142}}the letter \(N\) at the front corner is missing in Figures 6 and 7\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-18-12}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-18-143}{p. 143}}Viereck MANB\enspace\(\rightarrow\)\enspace Viereck MAND\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-18-13}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-18-143}{p. 143}}\(dV-6dV\)\enspace\(\rightarrow\)\enspace \(dF-6dV\)\enspace{\small\color{Ink}(\(3V=1\))}\par
\Subhead{21. Über die Anziehung hyperboloidischer Schalen, 1905}
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-21-1}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-21-301}{p. 301}}\(+(\sqrt ((\gamma +t)/\gamma ) zz')\)\enspace\(\rightarrow\)\enspace \(+\sqrt ((\gamma +t)/\gamma ) zz')\)\enspace{\small\color{Ink}(one opening parenthesis too many)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-21-2}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-21-302}{p. 302}}bezüglich F, and \(F\) under the integral\enspace\(\rightarrow\)\enspace bezüglich \(F_0,\) and \(F_0\) under the integral\enspace{\small\color{Ink}(the comparison is between \(F_t\) and \(F_0\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-21-3}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-21-306}{p. 306}}\(a+t\)\enspace\(\rightarrow\)\enspace \(\alpha +t\)\enspace{\small\color{Ink}(in (6.))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-21-4}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-21-306}{p. 306}}\(\tfrac12 \sqrt (\alpha (\alpha +t)) x dt\)\enspace\(\rightarrow\)\enspace \(x dt/(2\sqrt (\alpha (\alpha +t)))\)\enspace{\small\color{Ink}(in \((7.);\) the next expression is right)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-21-5}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-21-313}{p. 313}}\(a/\alpha +t\Alpha , b/\beta +t\Beta , c/\gamma +t\Gamma \)\enspace\(\rightarrow\)\enspace \(a/\alpha +ta\Alpha , b/\beta +tb\Beta , c/\gamma +tc\Gamma \)\enspace{\small\color{Ink}(in \((21.);\) follows from the display before \((19.)\))}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-21-6}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-21-315}{p. 315}}ein endlichen Wert\enspace\(\rightarrow\)\enspace ein endlicher Wert\par
\Subhead{22. III A B 5a. Konfigurationen der projektiven Geometrie, 1910}
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-22-1}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-22-484}{p. 484}}\((135_2^9, 27_10^5 45_27^3)\)\enspace\(\rightarrow\)\enspace \((135_2^9, 27_10^5, 45_27^3)\)\enspace{\small\color{Ink}(the comma is missing at the end of the line)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-22-2}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-22-493}{p. 493}}G. Galucci\enspace\(\rightarrow\)\enspace G. Gallucci\enspace{\small\color{Ink}(note 40; the name is right in note 60)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-22-3}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-22-495}{p. 495}}einer Konfiguration\enspace\(\rightarrow\)\enspace eine Konfiguration\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-22-4}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-22-497}{p. 497}}Ahnlichkeitspunkte\enspace\(\rightarrow\)\enspace Ähnlichkeitspunkte\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-22-5}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-22-501}{p. 501}}zwischen \(A_ik\) und \(\alpha _ik\)\enspace\(\rightarrow\)\enspace zwischen \(A_ik\) und \(\alpha _lm\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-22-6}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-22-506}{p. 506}}\(G_116\)\enspace\(\rightarrow\)\enspace \(G_216\)\enspace{\small\color{Ink}(the order of the Hesse group)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-22-7}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-22-509}{p. 509}}\(y_3=x_1+x_2+\omega 'x_2\)\enspace\(\rightarrow\)\enspace \(y_3=x_1+x_2+\omega 'x_3\)\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-22-8}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-22-515}{p. 515}}\(\Sigma  x_i^{2}\)\enspace\(\rightarrow\)\enspace \(\Sigma  x_i^{2}=0\)\enspace{\small\color{Ink}(the right-hand side is missing)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-22-9}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-22-516}{p. 516}}\((40_12^9, 90_4^4, 40_9^12)\)\enspace\(\rightarrow\)\enspace \((40_9^12, 90_4^4, 40_12^9)\)\enspace{\small\color{Ink}(twice on the page; every point lies on 9 of the lines and in 12 of the planes)}\par
\Subhead{23. Über die Maximalzahl der Doppelpunkte bei ebenen Polygonen von gerader Seitenzahl, 1923}
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-23-1}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-23-122}{p. 122}}abwechseln\enspace\(\rightarrow\)\enspace abwechselnd\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-23-2}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-23-123}{p. 123}}die Kante \(a_-1,\) also die Gerade\enspace\(\rightarrow\)\enspace die Kante \(a_-1\) also die Gerade\enspace{\small\color{Ink}(a comma too many)}\par
\par\noindent\hangindent=5.2em\hangafter=1\hypertarget{sic-23-3}{}\makebox[5.2em][l]{\sffamily\small\Go{de-f-23-123}{p. 123}}\(a_-r+1 a_r-2 \ldots  a_r-2\)\enspace\(\rightarrow\)\enspace \(a_-r+1 a_-r+2 \ldots  a_r-2\)\enspace{\small\color{Ink}(the second display of the kind on the page)}\par
\clearpage\Drop{edition}{0}{Texts, sources and credits}\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Texts, sources and credits}
\noindent This edition contains twenty-three papers by Ernst Steinitz (1871--1928), from the dissertation of 1894 to the second part of the paper on isoperimetric problems of 1928. Two of his papers are missing, because no scan of them was at hand: \emph{Über diejenigen konvexen Polyeder mit \(n\) Grenzflächen, welche nicht durch \(n-4\) ebene Schnitte aus einem Tetraeder abgeleitet werden können} (1908) and \emph{Über Konfigurationen} (1910), both in the \emph{Archiv der Mathematik und Physik}. Steinitz's lectures on polyhedra appeared in 1934 in an edition by H.~Rademacher and are not included either.

\Subhead{Reading the two texts}
\noindent The \Go{list-1}{contents} give the page of each paper in both parts. The language switch at the head of a page opens the other version of the same paper. The numbers in the outer margin are the page numbers of the original printing. Each opens the corresponding page in the other language. A word divided between two pages of the print stands whole on the earlier page. In paper~1 the numbers begin with p.~5, the first page of the text. References in the papers keep the page numbers of the original printing.\par\smallskip
\noindent Paper~13 is continued by papers 14 and 15, and paper~17 by paper~18. Their sections and formulas are numbered continuously. The notes of papers 16 and 22 carry the numbers of the print. Paper~23 gives the reasons for a remark in \Go{de-16}{paper~16}, and paper~22 surveys the subject of papers 1, 2 and 6.\par

\Subhead{The printed texts}
\noindent The German texts are AI transcriptions of the original publications, which are named at the head of each paper. Papers 1 to 18 were read whole against scans of the prints, page by page, and compared by program with a separate machine reading of the scans. Papers 19 to 23 were read from the scans twice, by two different models. The two readings were compared word by word, and every place where they differed was decided on the scan. Misprints of the prints are kept and \Go{misprints}{listed}. Every entry of that list was read on the page image of the print. The figures are redrawn from the prints, errors in them included. The page and line breaks follow the layout of this reader. A few paragraphs that the prints divide by a displayed formula or a list are set as one paragraph.\par\smallskip
\noindent Two readings are supplied. In \Go{de-f-8-88}{paper~8, p.~88}, the right margin of the scan is cut off. The words \emph{der}, \emph{für} and the ending of \emph{Bedingungen}, and the number (1), were supplied from the context. In \Go{de-f-9-36}{paper~9, p.~36}, the word \emph{von} in the last line was supplied in the same way.\par\smallskip
\noindent The English texts are AI translations. They were read whole against the German, and their formulas were compared with those of the German by program. For papers 19 to 23, fourteen mistakes had been put into the English on purpose before that reading. The readers, who were not told where, found all of them. The four star polyhedra of paper~16 keep the names that Wiener gave them, in literal translation, because the paper refers to Wiener as their author. \Go{ref-4}{Cayley's names} for them are now usual. The star-cornered dodecahedron is the great dodecahedron, the twelve-cornered star dodecahedron the small stellated dodecahedron, the star-cornered icosahedron the great icosahedron, and the twenty-cornered star dodecahedron the great stellated dodecahedron.\par

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent Papers 1 to 18. OpenAI GPT-5.6 Sol (ultra) transcribed the German texts from page images and made the first English translations in August 2026. For papers 1, 3, 7, 8, 10 and 13 it worked from texts that OpenAI models (ultra) had made in June 2026. Anthropic Claude Opus 5.5 (max) prepared pdfLaTeX forms of single papers and checked samples in December 2026.\par\smallskip
\noindent Anthropic Claude Opus 5.6 (max) read the German of all eighteen papers against the prints and the English against the German, on 21 and 22~December 2026. It restored passages that earlier versions had shortened or reworded, among them parts of papers 3, 7, 12, 13 and 18, translated anew what had been condensed, above all in papers 13 to 15, drew the figures, compiled the glossary, the notation guide and the list of misprints, and set the reader.\par\smallskip
\noindent Papers 19 to 23. Anthropic Claude Opus 5.6 (low) transcribed the German texts from page images on 23~December 2026, and Claude Haiku 5.5 (high) made the second reading. OpenAI GPT-6.2 Sol (max) translated them into English on 24~December. Two runs of Claude Opus 5.6 (high) read the English beside the German. Claude Opus 5.6 (max) decided on their remarks, drew the fifteen figures and added the papers to this edition.\par\smallskip
\noindent Editable sources and earlier versions are in the \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/steinitz}{repository of the edition}. A Chinese translation of papers 1 to 18 is there as well. Ernst Steinitz died in 1928, and the papers appeared between 1894 and 1928. They are in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary keep their own terms.\par\endgroup

\end{document}